\documentclass[11pt]{article}
\usepackage[a4paper,left=19.5mm,right=19.5mm,top=21.5mm,bottom=20.5mm,headheight=16pt,headsep=11pt,footskip=25pt]{geometry}
\usepackage{cmap}
\usepackage[LGR,T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{textalpha}
\usepackage{lmodern}
\input{t1lmr.fd}\DeclareFontShape{T1}{lmr}{bx}{sc}{<->ssub*cmr/bx/sc}{}\DeclareFontShape{T1}{lmr}{m}{scit}{<->ssub*lmr/m/sc}{}
\usepackage{textcomp}
\usepackage[latin,french,german,english]{babel}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{array}
\usepackage{graphicx}
\usepackage{needspace}
\usepackage{tikz}
\usepackage[protrusion=true,expansion=false]{microtype}
\microtypesetup{letterspace=150}
\usepackage{xcolor}
\usepackage[unicode,colorlinks=true,linkcolor={blue!50!black},urlcolor={blue!50!black},bookmarksnumbered=false,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage[user,abspage,lastpage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{bookmark}
\usepackage{etoolbox}
\definecolor{Ink}{HTML}{182D3E}
\definecolor{Sea}{HTML}{185966}
\definecolor{Ochre}{HTML}{88471F}
\definecolor{Hairline}{HTML}{A8BCC0}
\hypersetup{pdflinkmargin=0pt,pdftitle={Ernst Eduard Kummer, Papers on the Theory of Numbers, 1837–1874, and Letters. Original text with an AI translation into English},
pdfsubject={Kummer's papers on Fermat's theorem, cyclotomy, ideal numbers, class numbers and the laws of reciprocity, in Latin, German and French, and his letters to his mother and to Leopold Kronecker, with a translation into English. Generated under the coordination of Floris Alderliefste.},
pdfauthor={Ernst Eduard Kummer},pdfdisplaydoctitle=true,pdfstartview=FitH,linkcolor=Sea,urlcolor=Sea}
\pdftrailerid{}
\makeatletter
\newcommand{\AtKey}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\PageFor}[1]{\zref@extractdefault{#1}{abspage}{--}}
\makeatother
\AtBeginDocument{\dimen\footins=690pt\relax}
\newcommand{\NoteDisplays}{\abovedisplayskip=5pt plus 2pt\belowdisplayskip=5pt plus 2pt\abovedisplayshortskip=2pt plus 2pt\belowdisplayshortskip=3pt plus 2pt\relax}
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set}}{\patchcmd{\H@@footnotetext}{\footnotesize}{\footnotesize\NoteDisplays}{\typeout{NOTES: displays set (hyperref)}}{\typeout{NOTES: displays NOT set}}}}\makeatother
\makeatletter\AtBeginDocument{\patchcmd{\@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed}}{\patchcmd{\H@@footnotetext}{\floatingpenalty\@MM}{\floatingpenalty900 }{\typeout{NOTES: floating penalty changed (hyperref)}}{\typeout{NOTES: floating penalty NOT changed}}}}\makeatother
\newcommand{\Go}[2]{\hyperlink{#1}{\textcolor{Sea}{#2}}}
\newcommand{\Drop}[3]{\AtKey{#1}\bookmark[dest=Kummer-#1,level=#2]{#3}}
\newcommand{\Rule}{{\color{Hairline}\hrule height .48pt}}
\newcommand{\Series}[1]{{\sffamily\small\bfseries\color{Ochre}\textls[97]{#1}}}
\newcommand{\Banner}[2]{\par\noindent\Series{#1}\par\vspace{7pt}{\huge\color{Ink}\noindent #2\par}\vspace{9pt}\Rule\vspace{12pt}}
\newcommand{\Subhead}[1]{\par\addvspace{12pt}\Needspace{5\baselineskip}\noindent{\large\bfseries\boldmath\color{Ink}#1}\par\nobreak\smallskip}
\newmarks\UnitMarks
\newcommand{\TopID}{\firstmarks\UnitMarks}
\newcommand{\Here}{or}
\newcommand{\Other}{en}
\newcommand{\HereName}{Original}
\newcommand{\OtherName}{English}
\newcommand{\Languages}{or,en}
\csdef{L@or@code}{ORIGINAL}\csdef{L@en@code}{ENGLISH}
\newcommand{\EnterLanguage}[4]{\renewcommand{\Here}{#1}\renewcommand{\Other}{#2}\renewcommand{\HereName}{#3}\renewcommand{\OtherName}{#4}\setcounter{footnote}{0}}
\makeatletter
\newcommand{\LangCodes}{\@for\LC:=\Languages\do{%
 \ifnum\pdfstrcmp{\LC}{\Here}=0 {\bfseries\csname L@\LC @code\endcsname}\else\Go{\LC-\Current}{\csname L@\LC @code\endcsname}\fi\hskip.5em\relax}\unskip}
\newcommand{\ReadHeader}{%
 \begingroup\normalfont\sffamily\footnotesize\color{Ink}\edef\Current{\TopID}%
 \vbox{\hbox to\textwidth{\Go{cover}{\bfseries Kummer}\quad\ifx\Current\@empty\else\UName{\Current}\fi
 \hfil\Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\qquad\LangCodes}\kern4pt\Rule}\endgroup}
\newcommand{\GuideHeader}{\vbox{\hbox to\textwidth{\normalfont\sffamily\footnotesize\color{Ink}\Go{cover}{\bfseries Kummer}\quad Editorial appendix\hfil
 \Go{list-1}{Contents}\quad\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}}\kern4pt\Rule}}
\def\ps@reading{\def\@oddhead{\ReadHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\def\ps@guide{\def\@oddhead{\GuideHeader}\let\@evenhead\@oddhead
 \def\@oddfoot{\hfil{\normalfont\sffamily\small\color{Ink}\thepage}\hfil}\let\@evenfoot\@oddfoot}
\newlength{\PageCol}
\newcommand{\THead}{\noindent\hbox to\linewidth{\hfil\sffamily\footnotesize\bfseries\color{Ink}\makebox[\PageCol][r]{Original}\makebox[\PageCol][r]{English}}\par\vskip 5pt\Rule}
\newcommand{\ContentsFoot}{\vskip 12pt\par\noindent{\sffamily\small\Go{cover}{Title}\hfill\Go{list-1}{Contents}\hfill\Go{glossary}{Glossary}\quad\Go{symbols}{Notation}\quad\Go{misprints}{Misprints}\quad\Go{edition}{Edition}\hfill\thepage}\par}
\newcommand{\PlacePrint}[5]{\csgappto{PrintSide@#4}{\put(192mm,\dimexpr#5sp-\paperheight\relax){%
 \makebox[13mm][l]{\normalfont\sffamily\footnotesize\Go{#1-f-#2-#3}{#3}}}}}
\AddToHook{shipout/foreground}{\csname PrintSide@\number\c@page\endcsname}
\newcommand{\NFolio}[2]{\AtKey{\Here-f-#1-#2}\pdfsavepos
 \begingroup\edef\X{\endgroup\noexpand\write\noexpand\@auxout{\string\PlacePrint{\Other}{#1}{#2}{\noexpand\number\noexpand\c@page}{\noexpand\number\noexpand\pdflastypos}}}\X}
\makeatother
\input{kummer}
\UnitName{or}{1}{1\enspace De aequatione \(x^{2\lambda}+y^{2\lambda}=z^{2\lambda}\)}
\UnitName{or}{2}{2\enspace Aufgabe über cubische Reste}
\UnitName{or}{3}{3\enspace De residuis cubicis}
\UnitName{or}{4}{4\enspace De numeris complexis}
\UnitName{or}{5}{5\enspace Divisoren gewisser Formen der Zahlen}
\UnitName{or}{6}{6\enspace Zur Theorie der complexen Zahlen}
\UnitName{or}{7}{7\enspace Zerlegung in Primfactoren}
\UnitName{or}{8}{8\enspace Vierecke mit rationalen Seiten}
\UnitName{or}{9}{9\enspace Beweis des Fermatschen Satzes}
\UnitName{or}{10}{10\enspace Lettre à M. Liouville}
\UnitName{or}{11}{11\enspace Anzahl der Classen}
\UnitName{or}{12}{12\enspace Classen-Anzahl und Einheiten}
\UnitName{or}{13}{13\enspace Allgemeiner Beweis des Fermatschen Satzes}
\UnitName{or}{14}{14\enspace Allgemeine Reciprocitätsgesetze}
\UnitName{or}{15}{15\enspace Rationale Entwickelungscoëfficienten}
\UnitName{or}{16}{16\enspace Théorie des nombres complexes}
\UnitName{or}{17}{17\enspace Ergänzungssätze}
\UnitName{or}{18}{18\enspace Irregularität von Determinanten}
\UnitName{or}{19}{19\enspace Ausdrücke aus complexen Einheiten}
\UnitName{or}{20}{20\enspace Résolvante de Lagrange}
\UnitName{or}{21}{21\enspace Perioden und Congruenzwurzeln}
\UnitName{or}{22}{22\enspace Ideale Primfaktoren, \(n\) zusammengesetzt}
\UnitName{or}{23}{23\enspace Anzeige einer Schrift von Reuschle}
\UnitName{or}{24}{24\enspace Fermatscher Lehrsatz, Auszug}
\UnitName{or}{25}{25\enspace Fermatscher Lehrsatz}
\UnitName{or}{26}{26\enspace Reciprocitätsgesetze, erste Mittheilung}
\UnitName{or}{27}{27\enspace Ergänzungssätze, zweite Arbeit}
\UnitName{or}{28}{28\enspace Allgemeine Reciprocitätsgesetze}
\UnitName{or}{29}{29\enspace 29te Einheitswurzeln}
\UnitName{or}{30}{30\enspace Zwei neue Beweise der Reciprocitätsgesetze}
\UnitName{or}{31}{31\enspace Klassenanzahl, \(n\)te Einheitswurzeln}
\UnitName{or}{32}{32\enspace Klassenanzahl, zusammengesetzte Wurzeln}
\UnitName{or}{33}{33\enspace Einfachste Darstellung}
\UnitName{or}{34}{34\enspace 31te Wurzeln der Einheit}
\UnitName{or}{35}{35\enspace Zweiter Faktor der Klassenzahl}
\UnitName{or}{36}{36\enspace Primzahlen \(\lambda\), Klassenzahl durch \(\lambda\) theilbar}
\UnitName{or}{L1}{Briefe an seine Mutter}
\UnitName{or}{L2}{Briefe an Leopold Kronecker}
\UnitName{or}{L3}{Leopold Kronecker an Kummer}
\UnitName{en}{1}{1\enspace On the equation \(x^{2\lambda}+y^{2\lambda}=z^{2\lambda}\)}
\UnitName{en}{2}{2\enspace A problem on cubic residues}
\UnitName{en}{3}{3\enspace On cubic residues}
\UnitName{en}{4}{4\enspace On complex numbers}
\UnitName{en}{5}{5\enspace Divisors of certain forms of numbers}
\UnitName{en}{6}{6\enspace On the theory of complex numbers}
\UnitName{en}{7}{7\enspace Decomposition into prime factors}
\UnitName{en}{8}{8\enspace Quadrilaterals with rational sides}
\UnitName{en}{9}{9\enspace Proof of Fermat's theorem}
\UnitName{en}{10}{10\enspace Letter to Mr. Liouville}
\UnitName{en}{11}{11\enspace The number of classes}
\UnitName{en}{12}{12\enspace Class number and units}
\UnitName{en}{13}{13\enspace General proof of Fermat's theorem}
\UnitName{en}{14}{14\enspace General laws of reciprocity}
\UnitName{en}{15}{15\enspace Rational expansion coefficients}
\UnitName{en}{16}{16\enspace Theory of complex numbers}
\UnitName{en}{17}{17\enspace Supplementary theorems}
\UnitName{en}{18}{18\enspace Irregularity of determinants}
\UnitName{en}{19}{19\enspace Expressions formed from complex units}
\UnitName{en}{20}{20\enspace Lagrange's resolvent}
\UnitName{en}{21}{21\enspace Periods and congruence roots}
\UnitName{en}{22}{22\enspace Ideal prime factors, \(n\) composite}
\UnitName{en}{23}{23\enspace Notice of a work by Reuschle}
\UnitName{en}{24}{24\enspace Fermat's last theorem, abstract}
\UnitName{en}{25}{25\enspace Fermat's last theorem}
\UnitName{en}{26}{26\enspace Laws of reciprocity, first report}
\UnitName{en}{27}{27\enspace Supplementary theorems, second paper}
\UnitName{en}{28}{28\enspace General laws of reciprocity}
\UnitName{en}{29}{29\enspace 29th roots of unity}
\UnitName{en}{30}{30\enspace Two new proofs of the laws of reciprocity}
\UnitName{en}{31}{31\enspace Class number, \(n\)th roots of unity}
\UnitName{en}{32}{32\enspace Class number, composite roots of unity}
\UnitName{en}{33}{33\enspace Simplest representation}
\UnitName{en}{34}{34\enspace 31st roots of unity}
\UnitName{en}{35}{35\enspace Second factor of the class number}
\UnitName{en}{36}{36\enspace Primes \(\lambda\) dividing the class number}
\UnitName{en}{L1}{Letters to his mother}
\UnitName{en}{L2}{Letters to Leopold Kronecker}
\UnitName{en}{L3}{Leopold Kronecker to Kummer}
\UnitName{or}{L1-1}{Halle, 8. Juli 1828}
\UnitName{or}{L1-2}{Halle, 5. August 1831}
\UnitName{or}{L1-3}{Halle, 30. August 1831}
\UnitName{or}{L1-4}{Breslau, 30. Januar 1834}
\UnitName{or}{L2-1}{ohne Datum}
\UnitName{or}{L2-2}{Liegnitz, 16. Januar 1842}
\UnitName{or}{L2-3}{Liegnitz, 9. Februar 1842}
\UnitName{or}{L2-4}{Breslau, 10. April 1844}
\UnitName{or}{L2-5}{Breslau, 2. Oktober 1844}
\UnitName{or}{L2-6}{Breslau, 16. Oktober 1844}
\UnitName{or}{L2-7}{Breslau, 26. Dezember 1844}
\UnitName{or}{L2-8}{Breslau, 18. Oktober 1845}
\UnitName{or}{L2-9}{Breslau, 14. Juni 1846}
\UnitName{or}{L2-10}{Breslau, 13. August 1846}
\UnitName{or}{L2-11}{ohne Datum}
\UnitName{or}{L2-12}{Breslau, 23. September 1846}
\UnitName{or}{L2-13}{Breslau, 7. Dezember 1846}
\UnitName{or}{L2-14}{Breslau, 20. Februar 1847}
\UnitName{or}{L2-15}{Breslau, 2. April 1847}
\UnitName{or}{L2-16}{Breslau, 17. Mai 1847}
\UnitName{or}{L2-17}{Breslau, 25. Februar 1848}
\UnitName{or}{L2-18}{Breslau, 5. Mai 1848}
\UnitName{or}{L2-19}{Breslau, 17. September 1849}
\UnitName{or}{L2-20}{Breslau, 28. Dezember 1849}
\UnitName{or}{L2-21}{Breslau, 14. Januar 1850}
\UnitName{or}{L2-22}{Breslau, 4. Dezember 1851}
\UnitName{or}{L2-23}{Breslau, 2. Januar 1852}
\UnitName{or}{L2-24}{Breslau, 12. März 1853}
\UnitName{or}{L2-25}{Breslau, 24. April 1853}
\UnitName{or}{L2-26}{Berlin, 29. November 1856}
\UnitName{or}{L2-27}{Berlin, 10. Dezember 1856}
\UnitName{or}{L2-28}{Berlin, 6. Juli 1860}
\UnitName{or}{L2-29}{Berlin, 2. Dezember 1860}
\UnitName{or}{L2-30}{Berlin, 14. Januar 1861}
\UnitName{or}{L2-31}{Berlin, 25. Juli 1862}
\UnitName{or}{L2-32}{Berlin, 10. Juni 1865}
\UnitName{or}{L3-1}{Berlin, 9. September 1881}
\UnitName{en}{L1-1}{Halle, July~8, 1828}
\UnitName{en}{L1-2}{Halle, August~5, 1831}
\UnitName{en}{L1-3}{Halle, August~30, 1831}
\UnitName{en}{L1-4}{Breslau, January~30, 1834}
\UnitName{en}{L2-1}{undated}
\UnitName{en}{L2-2}{Liegnitz, January~16, 1842}
\UnitName{en}{L2-3}{Liegnitz, February~9, 1842}
\UnitName{en}{L2-4}{Breslau, April~10, 1844}
\UnitName{en}{L2-5}{Breslau, October~2, 1844}
\UnitName{en}{L2-6}{Breslau, October~16, 1844}
\UnitName{en}{L2-7}{Breslau, December~26, 1844}
\UnitName{en}{L2-8}{Breslau, October~18, 1845}
\UnitName{en}{L2-9}{Breslau, June~14, 1846}
\UnitName{en}{L2-10}{Breslau, August~13, 1846}
\UnitName{en}{L2-11}{undated}
\UnitName{en}{L2-12}{Breslau, September~23, 1846}
\UnitName{en}{L2-13}{Breslau, December~7, 1846}
\UnitName{en}{L2-14}{Breslau, February~20, 1847}
\UnitName{en}{L2-15}{Breslau, April~2, 1847}
\UnitName{en}{L2-16}{Breslau, May~17, 1847}
\UnitName{en}{L2-17}{Breslau, February~25, 1848}
\UnitName{en}{L2-18}{Breslau, May~5, 1848}
\UnitName{en}{L2-19}{Breslau, September~17, 1849}
\UnitName{en}{L2-20}{Breslau, December~28, 1849}
\UnitName{en}{L2-21}{Breslau, January~14, 1850}
\UnitName{en}{L2-22}{Breslau, December~4, 1851}
\UnitName{en}{L2-23}{Breslau, January~2, 1852}
\UnitName{en}{L2-24}{Breslau, March~12, 1853}
\UnitName{en}{L2-25}{Breslau, April~24, 1853}
\UnitName{en}{L2-26}{Berlin, November~29, 1856}
\UnitName{en}{L2-27}{Berlin, December~10, 1856}
\UnitName{en}{L2-28}{Berlin, July~6, 1860}
\UnitName{en}{L2-29}{Berlin, December~2, 1860}
\UnitName{en}{L2-30}{Berlin, January~14, 1861}
\UnitName{en}{L2-31}{Berlin, July~25, 1862}
\UnitName{en}{L2-32}{Berlin, June~10, 1865}
\UnitName{en}{L3-1}{Berlin, September~9, 1881}

\begin{document}
\shorthandoff{"}
\Drop{cover}{0}{Ernst Eduard Kummer}
\noindent\Series{READING EDITION, ORIGINAL AND ENGLISH}\hfill{\sffamily\small\color{Sea}1837 to 1881}\par
\vspace*{8mm}
\noindent{\LARGE\color{Ink}Ernst Eduard Kummer}\par
\vskip 6mm
\noindent{\fontsize{27}{33}\selectfont\color{Ink}\raggedright Arbeiten zur Zahlentheorie\par}
\vskip 1.5mm
\noindent{\Large\itshape\color{Ink}Papers on the Theory of Numbers\par}
\vskip 4.5mm
\noindent{\large\color{Ink}1837--1874, with his letters to Leopold Kronecker\par}
\vskip 5mm\Rule\vskip 4.5mm
\noindent{\large This volume holds what Kummer published on the theory of numbers, and the letters in which he told his pupil Kronecker about it. In 1844 he found that among the numbers formed from roots of unity a number can fail to have a single decomposition into prime factors. Two years later he had restored it by means of ideal factors, and in 1847 he proved Fermat's theorem for every prime exponent that satisfies two conditions; below one hundred only 37, 59 and 67 do not. The papers that follow count the classes of ideal numbers, study the units and find in the Bernoulli numbers the sign by which the exceptions are known. The long memoirs of 1856 to 1861 lead to the laws of reciprocity for power residues, which he had found by calculation ten years before. There are also a short paper on cubic sums, whose question is still studied, and one on quadrilaterals with rational sides and diagonals, which begins with Brahmagupta.\par}
\vskip 5mm
\begingroup
\newcommand{\ReadingChoice}[3]{\par\vskip 7pt\noindent
 \Go{#1}{\hbox to\linewidth{\vbox{\hbox{\fontsize{19}{23}\selectfont #2}\kern 5pt\hbox{\large\color{Ink}#3}}\hfil\raisebox{10pt}{\large\sffamily PDF p.~\PageFor{#1}\enspace{\Large\(\longrightarrow\)}}}}\par\vskip 7pt\Rule}
\noindent\Series{READ THE TEXT}\par\vskip 6pt\Rule
\ReadingChoice{or-1}{Original text, AI-transcribed}{German, Latin and French, after the first printings}
\ReadingChoice{en-1}{English translation}{AI translation of all papers and letters}
\endgroup
\vskip 6mm
\noindent\begin{minipage}[t]{.52\linewidth}
\Series{IN ENGLISH}\par\vskip 7pt
\large\raggedright
\Go{list-1}{Contents: the papers year by year}\par\smallskip
\Go{en-6}{Ideal numbers, in eight pages (1847)}\par\smallskip
\Go{en-13}{Fermat's theorem (1850)}\par\smallskip
\Go{en-16}{The French memoir (1851)}\par\smallskip
\Go{en-28}{The laws of reciprocity (1859)}\par\smallskip
\Go{en-L2}{Letters to Kronecker (1842--1865)}\par
\end{minipage}\hfill
\begin{minipage}[t]{.46\linewidth}
\Series{EDITORIAL APPENDIX}\par\vskip 7pt
\large\raggedright
\Go{glossary}{Glossary}\par\smallskip
\Go{symbols}{Notation}\par\smallskip
\Go{misprints}{Misprints}\par\smallskip
\Go{after}{Notes}\par\smallskip
\Go{edition}{Text, sources and credits}\par
\end{minipage}\par
\vfill
\noindent\begin{minipage}{.91\linewidth}
\raggedright\small The words at the top of a page lead to the same paper in the other language. The numbers in the margin are the page numbers of the print and lead to the same page in the other language.\par
\end{minipage}
\vskip 4mm\Rule\vskip 3mm
\noindent{\sffamily\small\color{Ink}Generated under the coordination of Floris Alderliefste}\par
\clearpage

\Drop{list-1}{0}{Contents}
\Banner{CONTENTS}{The papers in the order of the years}
\THead
\URow{1}{1}{De aequatione \(x^{2\lambda}+y^{2\lambda}=z^{2\lambda}\) per numeros integros resolvenda}{On Solving the Equation \(x^{2\lambda}+y^{2\lambda}=z^{2\lambda}\) in Integers}{\emph{Journal für die reine und angewandte Mathematik} 17 (1837), no.~10, pp.~203--209}
\URow{2}{2}{Eine Aufgabe, betreffend die Theorie der cubischen Reste}{A Problem Concerning the Theory of Cubic Residues}{\emph{Journal für die reine und angewandte Mathematik} 23 (1842), no.~12, pp.~285--286}
\URow{3}{3}{De residuis cubicis disquisitiones nonnullae analyticae}{Some Analytic Investigations on Cubic Residues}{\emph{Journal für die reine und angewandte Mathematik} 32 (1846), no.~31, pp.~341--359}
\URow{4}{4}{De numeris complexis, qui radicibus unitatis et numeris integris realibus constant}{On Complex Numbers Composed of Roots of Unity and Real Integers}{\emph{Gratulationsschrift der Universität Breslau zur Jubelfeier der Universität Königsberg}, 1844, pp.~1--28}
\URow{5}{5}{Über die Divisoren gewisser Formen der Zahlen, welche aus der Theorie der Kreistheilung entstehen}{On the Divisors of Certain Forms of Numbers Arising from the Theory of Cyclotomy}{\emph{Journal für die reine und angewandte Mathematik} 30 (1846), no.~7, pp.~107--116}
\URow{6}{6}{Zur Theorie der complexen Zahlen}{On the Theory of Complex Numbers}{\emph{Journal für die reine und angewandte Mathematik} 35 (1847), no.~15, pp.~319--326}
\URow{7}{7}{Über die Zerlegung der aus Wurzeln der Einheit gebildeten complexen Zahlen in ihre Primfactoren}{On the Decomposition of Complex Numbers Formed from Roots of Unity into Their Prime Factors}{\emph{Journal für die reine und angewandte Mathematik} 35 (1847), no.~16, pp.~327--367}
\URow{8}{8}{Über die Vierecke, deren Seiten und Diagonalen rational sind}{On Quadrilaterals Whose Sides and Diagonals Are Rational}{\emph{Journal für die reine und angewandte Mathematik} 37 (1848), no.~1, pp.~1--20}
\URow{9}{9}{Beweis des Fermatschen Satzes der Unmöglichkeit von \(x^{\lambda}-y^{\lambda}=z^{\lambda}\) für eine unendliche Anzahl von Primzahlen \(\lambda\)}{Proof of Fermat's Theorem of the Impossibility of \(x^{\lambda}-y^{\lambda}=z^{\lambda}\) for an Infinite Number of Primes \(\lambda\)}{\emph{Bericht über die zur Bekanntmachung geeigneten Verhandlungen der Königl. Preuß. Akademie der Wissenschaften zu Berlin} (1847), pp.~132--141, 305--319}
\URow{10}{10}{Extrait d'une lettre de M. Kummer à M. Liouville}{Extract from a Letter from Mr. Kummer to M. Liouville}{\emph{Journal de mathématiques pures et appliquées} 12 (1847), p.~136}
\URow{11}{11}{Bestimmung der Anzahl nicht äquivalenter Classen für die aus \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildeten complexen Zahlen und die idealen Factoren derselben}{Determination of the Number of Non-Equivalent Classes for the Complex Numbers Formed from \(\lambda\)th Roots of Unity and for Their Ideal Factors}{\emph{Journal für die reine und angewandte Mathematik} 40 (1850), no.~6, pp.~93--116}
\URow{12}{12}{Zwei besondere Untersuchungen über die Classen-Anzahl und über die Einheiten der aus \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildeten complexen Zahlen}{Two Special Investigations on the Class Number and on the Units of Complex Numbers Formed from \(\lambda\)th Roots of Unity}{\emph{Journal für die reine und angewandte Mathematik} 40 (1850), no.~7, pp.~117--129}
\URow{13}{13}{Allgemeiner Beweis des Fermatschen Satzes, daß die Gleichung \(x^{\lambda}+y^{\lambda}=z^{\lambda}\) durch ganze Zahlen unlösbar ist, für alle diejenigen Potenz-Exponenten \(\lambda\), welche ungerade Primzahlen sind und in den Zählern der ersten \(\frac{1}{2}(\lambda-3)\) Bernoullischen Zahlen als Factoren nicht vorkommen}{General Proof of Fermat's Theorem That the Equation \(x^{\lambda}+y^{\lambda}=z^{\lambda}\) Has No Solution in Integers, for All Exponents \(\lambda\) That Are Odd Primes and Do Not Occur as Factors in the Numerators of the First \(\frac{1}{2}(\lambda-3)\) Bernoulli Numbers}{\emph{Journal für die reine und angewandte Mathematik} 40 (1850), no.~8, pp.~130--138}
\URow{14}{14}{Allgemeine Reciprocitätsgesetze für beliebig hohe Potenzreste}{General Laws of Reciprocity for Residues of Arbitrarily High Powers}{\emph{Bericht über die zur Bekanntmachung geeigneten Verhandlungen der Königl. Preuß. Akademie der Wissenschaften zu Berlin} (1850), pp.~154--165}
\URow{15}{15}{Über eine allgemeine Eigenschaft der rationalen Entwickelungscoëfficienten einer bestimmten Gattung analytischer Functionen}{On a General Property of the Rational Expansion Coefficients of a Certain Class of Analytic Functions}{\emph{Journal für die reine und angewandte Mathematik} 41 (1851), no.~23, pp.~368--372}
\URow{16}{16}{Mémoire sur la théorie des nombres complexes composés de racines de l'unité et de nombres entiers}{Memoir on the Theory of Complex Numbers Composed of Roots of Unity and Integers}{\emph{Journal de mathématiques pures et appliquées} 16 (1851), pp.~377--498}
\URow{17}{17}{Über die Ergänzungssätze zu den allgemeinen Reciprocitätsgesetzen}{On the Supplementary Theorems to the General Laws of Reciprocity}{\emph{Journal für die reine und angewandte Mathematik} 44 (1852), no.~10, pp.~93--146}
\URow{18}{18}{Über die Irregularität von Determinanten}{On the Irregularity of Determinants}{\emph{Bericht über die zur Bekanntmachung geeigneten Verhandlungen der Königl. Preuß. Akademie der Wissenschaften zu Berlin} (1853), pp.~194--200}
\URow{19}{19}{Über eine besondere Art, aus complexen Einheiten gebildeter Ausdrücke}{On a Special Kind of Expression Formed from Complex Units}{\emph{Journal für die reine und angewandte Mathematik} 50 (1855), no.~13, pp.~212--232}
\URow{20}{20}{Note sur une expression analogue à la résolvante de Lagrange pour l'équation \(z^{p} = 1\)}{Note on an Expression Analogous to Lagrange's Resolvent for the Equation \(z^{p} = 1\)}{\emph{Atti dell'Accademia pontificia de' Nuovi Lincei} 6 (1855), pp.~237--241}
\URow{21}{21}{Über die den Gaußischen Perioden der Kreistheilung entsprechenden Congruenzwurzeln}{On the Congruence Roots Corresponding to the Gaussian Periods of Cyclotomy}{\emph{Journal für die reine und angewandte Mathematik} 53 (1857), no.~6, pp.~142--148}
\URow{22}{22}{Theorie der idealen Primfaktoren der complexen Zahlen, welche aus den Wurzeln der Gleichung \(\omega^n=1\) gebildet sind, wenn \(n\) eine zusammengesetzte Zahl ist}{Theory of the Ideal Prime Factors of Complex Numbers Formed from the Roots of the Equation \(\omega^n=1\) When \(n\) Is a Composite Number}{\emph{Abhandlungen der Königlichen Akademie der Wissenschaften zu Berlin} 1856 (printed 1857), pp.~1--47}
\URow{23}{23}{Anzeige einer Schrift des Herrn Reuschle in Stuttgart}{Notice of a Work by Mr. Reuschle in Stuttgart}{\emph{Journal für die reine und angewandte Mathematik} 53 (1857), p.~379}
\URow{24}{24}{Einige Sätze über die aus den Wurzeln der Gleichung \(\alpha^{\lambda}=1\) gebildeten complexen Zahlen, für den Fall, daß die Klassenanzahl durch \(\lambda\) theilbar ist, nebst Anwendung derselben auf einen weiteren Beweis des letzten Fermatschen Lehrsatzes}{Some Theorems on the Complex Numbers Formed from the Roots of the Equation \(\alpha^{\lambda}=1\) for the Case That the Number of Classes Is Divisible by \(\lambda\), with an Application to a Further Proof of Fermat's Last Theorem}{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} (1857), pp.~275--282}
\URow{25}{25}{Einige Sätze über die aus den Wurzeln der Gleichung \(\alpha^{\lambda}=1\) gebildeten complexen Zahlen, für den Fall daß die Klassenanzahl durch \(\lambda\) theilbar ist, nebst Anwendung derselben auf einen weiteren Beweis des letzten Fermatschen Lehrsatzes}{Some Theorems on the Complex Numbers Formed from the Roots of the Equation \(\alpha^{\lambda}=1\) When the Class Number Is Divisible by \(\lambda\), and Their Application to a Further Proof of Fermat's Last Theorem}{\emph{Abhandlungen der Königlichen Akademie der Wissenschaften zu Berlin} 1857 (printed 1858), pp.~41--74}
\URow{26}{26}{Über die allgemeinen Reciprocitätsgesetze der Potenzreste}{On the General Laws of Reciprocity of the Residues of Powers}{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1858 (printed 1859), pp.~158--171}
\URow{27}{27}{Ueber die Ergänzungssätze zu den allgemeinen Reciprocitätsgesetzen}{On the Supplementary Theorems for the General Laws of Reciprocity}{\emph{Journal für die reine und angewandte Mathematik} 56 (1859), pp.~270--279}
\URow{28}{28}{Über die allgemeinen Reciprocitätsgesetze unter den Resten und Nichtresten der Potenzen, deren Grad eine Primzahl ist}{On the General Laws of Reciprocity among the Residues and Non-Residues of Powers of Prime Degree}{\emph{Abhandlungen der Königlichen Akademie der Wissenschaften zu Berlin} 1859 (printed 1860), pp.~19--159}
\URow{29}{29}{Bemerkungen über die aus 29ten Einheitswurzeln gebildeten complexen Zahlen}{Remarks on the Complex Numbers Formed from 29th Roots of Unity}{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1860 (printed 1861), pp.~734--735}
\URow{30}{30}{Zwei neue Beweise der allgemeinen Reciprocitätsgesetze unter den Resten und Nichtresten der Potenzen, deren Grad eine Primzahl ist}{Two New Proofs of the General Laws of Reciprocity for the Residues and Non-Residues of Powers of Prime Degree}{\emph{Abhandlungen der Königlichen Akademie der Wissenschaften zu Berlin} 1861 (printed 1862), pp.~81--122}
\URow{31}{31}{Über die Klassenanzahl der aus \(n\)ten Einheitswurzeln gebildeten complexen Zahlen}{On the Number of Classes of the Complex Numbers Formed from \(n\)th Roots of Unity}{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1861 (printed 1862), pp.~1051--1053}
\URow{32}{32}{Über die Klassenanzahl der aus zusammengesetzten Einheitswurzeln gebildeten idealen complexen Zahlen}{On the Number of Classes of the Ideal Complex Numbers Formed from Composite Roots of Unity}{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1863 (printed 1864), pp.~21--28}
\URow{33}{33}{Über die einfachste Darstellung der aus Einheitswurzeln gebildeten complexen Zahlen, welche durch Multiplikation mit Einheiten bewirkt werden kann}{On the Simplest Representation of the Complex Numbers Formed from Roots of Unity That Can Be Brought About by Multiplication by Units}{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1870 (printed 1871), pp.~409--420}
\URow{34}{34}{Über die aus 31ten Wurzeln der Einheit gebildeten complexen Zahlen}{On the Complex Numbers Formed from the \(31\)st Roots of Unity}{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1870 (printed 1871), pp.~755--766}
\URow{35}{35}{Über eine Eigenschaft der Einheiten der aus den Wurzeln der Gleichung \(\alpha^{\lambda}=1\) gebildeten complexen Zahlen und über den zweiten Faktor der Klassenzahl}{On a Property of the Units of the Complex Numbers Formed from the Roots of the Equation \(\alpha^{\lambda}=1\) and on the Second Factor of the Class Number}{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1870 (printed 1871), pp.~855--880}
\URow{36}{36}{Über diejenigen Primzahlen \(\lambda\), für welche die Klassenzahl der aus \(\lambda\)ten Einheitswurzeln gebildeten complexen Zahlen durch \(\lambda\) theilbar ist}{On Those Primes \(\lambda\) for Which the Class Number of the Complex Numbers Formed from the \(\lambda\)th Roots of Unity Is Divisible by \(\lambda\)}{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1874 (printed 1875), pp.~239--248}
\par\addvspace{18pt}\Needspace{12\baselineskip}\noindent\Series{LETTERS}\par\nobreak\vskip 6pt\Rule
\URow{L1}{}{Kummers Briefe an seine Mutter}{Kummer's Letters to His Mother}{\emph{Festschrift zur Feier des 100. Geburtstages Eduard Kummers}, Leipzig and Berlin: Teubner, 1910, pp.~41--46}
\vskip 3pt
\LRow{L1-1}{Halle, July~8, 1828}{}
\LRow{L1-2}{Halle, August~5, 1831}{}
\LRow{L1-3}{Halle, August~30, 1831}{}
\LRow{L1-4}{Breslau, January~30, 1834}{}
\vskip 4pt\Rule
\URow{L2}{}{Kummers Briefe an Leopold Kronecker}{Kummer's Letters to Leopold Kronecker}{\emph{Festschrift zur Feier des 100. Geburtstages Eduard Kummers}, Leipzig and Berlin: Teubner, 1910, pp.~46--102}
\vskip 3pt
\LRow{L2-1}{undated}{}
\LRow{L2-2}{Liegnitz, January~16, 1842}{}
\LRow{L2-3}{Liegnitz, February~9, 1842}{}
\LRow{L2-4}{Breslau, April~10, 1844}{}
\LRow{L2-5}{Breslau, October~2, 1844}{}
\LRow{L2-6}{Breslau, October~16, 1844}{}
\LRow{L2-7}{Breslau, December~26, 1844}{}
\LRow{L2-8}{Breslau, October~18, 1845}{}
\LRow{L2-9}{Breslau, June~14, 1846}{}
\LRow{L2-10}{Breslau, August~13, 1846}{}
\LRow{L2-11}{undated}{}
\LRow{L2-12}{Breslau, September~23, 1846}{}
\LRow{L2-13}{Breslau, December~7, 1846}{}
\LRow{L2-14}{Breslau, February~20, 1847}{}
\LRow{L2-15}{Breslau, April~2, 1847}{}
\LRow{L2-16}{Breslau, May~17, 1847}{}
\LRow{L2-17}{Breslau, February~25, 1848}{}
\LRow{L2-18}{Breslau, May~5, 1848}{}
\LRow{L2-19}{Breslau, September~17, 1849}{}
\LRow{L2-20}{Breslau, December~28, 1849}{}
\LRow{L2-21}{Breslau, January~14, 1850}{}
\LRow{L2-22}{Breslau, December~4, 1851}{}
\LRow{L2-23}{Breslau, January~2, 1852}{}
\LRow{L2-24}{Breslau, March~12, 1853}{}
\LRow{L2-25}{Breslau, April~24, 1853}{}
\LRow{L2-26}{Berlin, November~29, 1856}{}
\LRow{L2-27}{Berlin, December~10, 1856}{}
\LRow{L2-28}{Berlin, July~6, 1860}{}
\LRow{L2-29}{Berlin, December~2, 1860}{}
\LRow{L2-30}{Berlin, January~14, 1861}{}
\LRow{L2-31}{Berlin, July~25, 1862}{}
\LRow{L2-32}{Berlin, June~10, 1865}{}
\vskip 4pt\Rule
\URow{L3}{}{Leopold Kronecker an E. Kummer}{Leopold Kronecker to E. Kummer}{\emph{Festschrift zur Feier des 100. Geburtstages Eduard Kummers}, Leipzig and Berlin: Teubner, 1910, pp.~102--103}
\ContentsFoot\clearpage

\pagestyle{reading}
\begingroup\EnterLanguage{or}{en}{Original}{English}
\bookmark[dest=Kummer-or-1,level=0]{AI-transcribed original text}
% Ernst Eduard Kummer, papers on the theory of numbers, 1837 to 1874, and letters. Original text in Latin, German and French, after the first printings.
% AI transcription from the page photographs: read by Claude Opus 5.6 at effort low and, independently, by Claude Sonnet 5.6 at effort low; every difference decided on
% the photographs; searched for misprints and tested by Claude Opus 5.6 at effort high; assembled and checked by Claude Opus 5.6 at effort max, 28 December 2026. CC0 1.0.
\selectlanguage{latin}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{1}{PAPER 1}{1. De aequatione x\string^2λ+y\string^2λ=z\string^2λ (1837)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 17 (1837), no.~10, pp.~203--209}
\PaperTitle{De aequatione \(x^{2\lambda}+y^{2\lambda}=z^{2\lambda}\) per numeros integros resolvenda.}
\NFolio{K08}{203}\Center{(Auctore, \Name{E. E. Kummer}, Dr. phil., praeceptore gymnasii Lignicensis.)}
\noindent Quod clarissimus \Name{Fermat} contendit: aequationem \(x^{n+2}+y^{n+2}=z^{n+2}\) per numeros integros resolvi non posse, haud dubie ad elegantissima theoremata referendum est, quae de numerorum proprietatibus hactenus proposita sunt, cujus autem demonstratio gravissimis difficultatibus videtur laborare. Quamquam enim incrementa permagna nostris temporibus theoria numerorum accepit, tamen geometrae clarissimi, qui huic theoremati operam tribuerunt, paucos solummodo casus simpliciores demonstrationibus munire potuerunt. \Name{Cl. Euler}, \Name{Legendre} et \Name{Lejeune Dirichlet} pro potestatibus tertiis, quartis, quintis et decimis quartis theorematis hujus demonstrationes invenerunt, quae in eo conveniunt, ut ex aequatione proposita alia ejusdem formae aequatio eliciatur, cujus numeri variabiles minores sint quam aequationis datae variabiles; artificia autem per quae ad hanc aequationem similem pervenerunt, pro potestatibus diversis maxime diversa sunt, neque ad alios casus applicationes patiuntur. Itaque res non multum profecit. In re tam difficili, nisi omni proventu carere volumus, a facilioribus incipiendum esse nobis necessarium videtur, itaque aequationem Fermatianam pro potestatum indicibus paribus, nobis tractandam proponimus. Hanc etiam disquisitionem faciliorem ad finem perducere nondum nobis contigit, attamen summas aliquas, quae hanc rem quodammodo promovere videntur cum geometris communicabimus.

Disquisitio nostra praesertim huic theoremati innititur:

\Sp{Theorema} 1. „Si \(n\) est numerus primus, atque \(a\) et \(b\) inter se primi, quantitates \(a\pm b\) et \(\frac{a^{n}\pm b^{n}}{a\pm b}\) non habet\Sic{1} factorem communem, nisi numerum \(n\), si vero \(a^{n}\pm b^{n}\) habet factorem \(n\), eundem etiam \(a\pm b\) habere debet, et numerus factorum \(n\) in \(a^{n}\pm b^{n}\) numerum factorum \(n\) in \(a\pm b\) unitate superat.”

\NFolio{K08}{204}Hujus theorematis veritas facile probatur ex aequatione identica
\[\EqKey{or-eq-4-1}\begin{aligned} &\frac{a^{n}\pm b^{n}}{a\pm b}=(a\pm b)^{n-1}\mp n(a\pm b)^{n-3}ab+\frac{n(n-3}{1.2.}\Sic{2}(a\pm b)^{n-5}a^{2}b^{2}\mp\ldots\\ &\ldots(\mp 1)^{h}\frac{n(n-h-1)(n-h-2)\ldots(n-2h+1)}{1.2.3\ldots h}(a\pm b)^{n-2h-1}a^{h}b^{h}+\ldots(\mp 1)^{\frac{n-1}{2}}n(ab)^{\frac{n-1}{2}}. \end{aligned}\tag*{1.}\]
Si enim \(\frac{a^{n}\pm b^{n}}{a\pm b}\) et \(a\pm b\) factorem communem habent, etiam \(n(ab)^{\frac{n-1}{2}}\) (terminus solus ad dextram aequationis \Go{or-eq-4-1}{(1.)}, qui factorem \(a\pm b\) non continet) per eundem factorem divisibilis esse debet, et quia \(ab\) et \(a\pm b\) inter se primi sunt, maximus factor communis quem quantitates \(\frac{a^{n}\pm b^{n}}{a\pm b}\) et \(a\pm b\) habere possunt, erit numerus \(n\). Ad alteram theorematis partem demonstrandam observo coefficientes omnes
\[\frac{n}{1},\quad \frac{n(n-3)}{1.2.},\ldots\quad \frac{n(n-h-1)(n-h-2)\ldots(n-2h+1)}{1.2.3\ldots h},\ldots\]
quia integri sunt, et numerus primus \(n\) e numeratore per denominatoris factores minores tolli nequit, per \(n\) esse divisibiles. Inde sequitur \(a^{n}\pm b^{n}\) factorem \(n\) continere non posse, nisi simul \(a\pm b\) per \(n\) est divisibilis, positisque \(a^{n}\pm b^{n}=C.n^{\varkappa}\) et \(a\pm b=c.n^{\lambda}\) ex aequatione \Go{or-eq-4-1}{(1.)} sequitur \(\lambda=\varkappa-1\), id quod demonstrandum erat.

Quibus praeparatis ad aequationem propositam vertamur:
\[x^{2\lambda}+y^{2\lambda}=z^{2\lambda}.\tag*{2.}\]
Salva quaestionis generalitate numeros \(x\), \(y\), \(z\) inter se primos accipimus, et \(\lambda\) numerum primum, si enim duo numerorum \(x\), \(y\), \(z\) factorem communem haberent, per eundem etiam tertius numerus divisibilis esset, atque hic factor omnium communis tolleretur, porro si \(\lambda\) esset numerus compositus e factoribus primis \(\lambda=\alpha.\beta.\gamma\ldots\), aequatione \(x^{2\lambda}+y^{2\lambda}=z^{2\lambda}\) satisfieri non posset, nisi aequationes \(x'^{2\alpha}+y'^{2\alpha}=z'^{2\alpha}\), \(x''^{2\beta}+y''^{2\beta}=z''^{2\beta}\) etc. omnes simul per numeros integros solvi possent. Praeterea patet numerorum \(x\), \(y\), \(z\) unum parem ceteros impares esse et quia summa duorum quadratorum inter se primorum per altiorem potestatem ipsius 2 non est divisibilis, sequitur hunc numerum parem non esse \(z\), sed alterum numerorum \(x\) et \(y\). Hunc numerum parem nos ubique accipiemus esse \(y\).

Jam theorema supra demonstratum ad aequationem propositam applicemus. Cui si forma datur:
\[(z^{2}-y^{2})\left(\frac{z^{2\lambda}-y^{2\lambda}}{z^{2}-y^{2}}\right)=x^{2\lambda}.\tag*{3.}\] \NFolio{K08}{205}patet primo, si \(x\) factorem \(\lambda\) non continet, quia \(z^{2}-y^{2}\) et \(\frac{z^{2\lambda}-y^{2\lambda}}{z^{2}-y^{2}}\) inter se primi sunt, esse
\[z^{2}-y^{2}=a^{2\lambda}\tag*{4.}\]
et quia \(z+y\) et \(z-y\) factorem communem non habent
\[z+y=\upsilon^{2\lambda},\quad z-y=\omega^{2\lambda}.\tag*{5.}\]
Si vero \(x\) per \(\lambda\) divisibilis est, maximaque potestas ipsius \(\lambda\) quae in \(x\) continetur est \(\lambda^{\mu}\), \(x^{2\lambda}\), ideoque \(z^{2\lambda}-y^{2\lambda}\) habent factorem \(\lambda^{2\lambda\mu}\), itaque per theorema \Go{or-eq-4-1}{(1.)} \(z^{2}-y^{2}\) continebit factorem \(\lambda^{2\lambda\mu-1}\), denique quia solo factore communi \(\lambda\) excepto \(z^{2}-y^{2}\) et \(\frac{z^{2\lambda}-y^{2\lambda}}{z^{2}-y^{2}}\) inter se primi sunt, esse debet
\[z^{2}-y^{2}=\lambda^{2\lambda\mu-1}a^{2\lambda}\tag*{6.}\]
unde
\[z\pm y=\lambda^{2\lambda\mu-1}\upsilon^{2\lambda},\quad z\mp y=\omega^{2\lambda}.\tag*{7.}\]

Simili modo ex aequatione \(z^{2\lambda}-x^{2\lambda}=y^{2\lambda}\), si \(y\) factorem \(\lambda\) non continet, sequitur
\[z^{2}-x^{2}=b^{2\lambda}.\tag*{8.}\]
Per hypothesin est \(y\) numerus par, \(z\) et \(x\) impares, itaque si maxima potestas ipsius 2, quae in \(y\) continetur est \(2^{\nu}\), \(z^{2\lambda}\Sic{3}\) habet factorem \(2^{2\lambda\nu}\), eundem factorem habet \(z^{2}-x^{2}\), inde quia maximus divisor communis numerorum \(z+x\) et \(z-x\) est 2, sequitur
\[z\pm x=2.p^{2\lambda},\quad z\mp x=2^{2\lambda\nu-1}.q^{2\lambda}.\tag*{9.}\]
Si vero \(y\) per \(\lambda\) divisibilis est, et maxima potestas ipsius \(\lambda\) quae in \(y\) continetur est \(\lambda^{\mu}\), per theorema \Go{or-eq-4-1}{(1.)} erit
\[z^{2}-x^{2}=\lambda^{2\lambda\mu-1}b^{2\lambda}.\tag*{10.}\]
Praeterea si accipimus maximam potestatem numeri 2 quae in \(y\) continetur esse \(2^{\nu}\), quia etiam \(b\) eundem factorem \(2^{\nu}\) habere debet, erit
\[\begin{aligned} &\text{11.}\quad \text{sive } z\pm x=2.p^{2\lambda}\text{ et } z\mp x=2^{2\lambda\nu-1}.\lambda^{2\lambda\mu-1}.q\Sic{4},\\ &\text{12.}\quad \text{sive } z\pm x=2.\lambda^{2\lambda\mu-1}p^{2\lambda}\text{ et } z\pm x\Sic{5}=2^{2\lambda\nu-1}.q^{2\lambda}. \end{aligned}\]

Inde quatuor casus speciales erunt discernendi, primus quo neuter numerornm\Sic{6} \(x\) et \(y\) per \(\lambda\) est divisibilis, secundus quo numerus impar \(x\) factorem \(\lambda\) habet, tertius et quartus casus, quibus numerus par \(y\) per \(\lambda\) divisibilis est. Pro singulis iis casibus est:
\[\EqKey{or-eq-8-13}\left\{\begin{aligned} &\text{I. }z+y=\upsilon^{2\lambda},&&z-y=\omega^{2\lambda},&&z\pm x=2p^{2\lambda},&&z\mp x=2^{2\lambda\nu-1}q^{2\lambda},\\ &\text{II. }z\pm y=\lambda^{2\lambda\mu-1}.\upsilon^{2\lambda},&&z\mp y=\omega^{2\lambda},&&z\pm x=2p^{2\lambda},&&z\mp x=2^{2\lambda\nu-1}q^{2\lambda},\\ &\text{III. }z+y=\upsilon^{2\lambda},&&z-y=\omega^{2\lambda},&&z\pm x=2p^{2\lambda},&&z\mp x=2^{2\lambda\nu-1}.\lambda^{2\lambda\mu-1}.q^{2\lambda},\\ &\text{IV. }z+y=\upsilon^{2\lambda},&&z+y\Sic{7}=\omega^{2\lambda},&&z\pm x=2.\lambda^{2\lambda\mu-1}.p^{2\lambda},&&z\mp x=2^{2\lambda\nu-1}.q^{2\lambda}, \end{aligned}\right.\tag*{13.}\] \NFolio{K08}{206}ex quibus deducuntur formae numerorum \(x\), \(y\), \(z\):
\[\EqKey{or-eq-8-14}\left\{\begin{aligned} &\text{I. }z=\frac{\upsilon^{2\lambda}+\omega^{2\lambda}}{2},&&y=\frac{\upsilon^{2\lambda}-\omega^{2\lambda}}{2},\\ &z=p^{2\lambda}+2^{2\lambda n-2}\Sic{8}.q^{2\lambda},&&\pm x=p^{2\lambda}-2^{2\lambda n-2}\Sic{9}.q^{2\lambda};\\ &\text{II. }z=\frac{\lambda^{2\lambda\mu-1}.\upsilon^{2\lambda}+\omega^{2\lambda}}{2},&&\pm y=\frac{\lambda^{2\lambda\mu-1}\upsilon^{2\lambda}-\omega^{2\lambda}}{2},\\ &z=p^{2\lambda}+2^{2\lambda\nu-2}q^{2\lambda},&&\pm x=p^{2\lambda}-2^{2\lambda\nu-2}q^{2\lambda};\\ &\text{III. }z=\frac{\upsilon^{2\lambda}+\omega^{2\lambda}}{2},&&y=\frac{\upsilon^{2\lambda}-\omega^{2\lambda}}{2},\\ &z=p^{2\lambda}+2^{2\lambda n-2}\Sic{10}.\lambda^{2\lambda\mu-1}.q^{2\lambda},&&\pm x=p^{2\lambda}-2^{2\lambda\nu-2}.\lambda^{2\nu\mu-1}\Sic{11}.q^{2\lambda};\\ &\text{IV. }z=\frac{\upsilon^{2\lambda}+\omega^{2\lambda}}{2},&&y=\frac{\upsilon^{2\lambda}-\omega^{2\lambda}}{2},\\ &z=\lambda^{2\lambda\mu-1}.p^{2\lambda}+2^{2\lambda\nu-2}.q^{2\lambda},&&\pm x=\lambda^{2\lambda\mu-1}.p^{2\lambda}-2^{2\lambda\nu-2}.q^{2\lambda}; \end{aligned}\right.\tag*{14.}\]
formisque binis ipsius \(z\) aequalibus positis est
\[\EqKey{or-eq-8-15}\left\{\begin{aligned} &\text{I. }\upsilon^{2\lambda}+\omega^{2\lambda}&&=2p^{2\lambda}+2^{2\lambda\nu-1}.q^{2\lambda},\\ &\text{II. }\lambda^{2\lambda\mu-1}.\upsilon^{2\lambda}+\omega^{2\lambda}&&=2p^{2\lambda}+2^{2\lambda\nu-1}.q^{2\lambda},\\ &\text{III. }\upsilon^{2\lambda}+\omega^{2\lambda}&&=2p^{2\lambda}+2^{2\lambda n-1}\Sic{12}.\lambda^{2\lambda\mu-1}.q^{2\lambda},\\ &\text{IV. }\upsilon^{2\lambda}+\omega^{2\lambda}&&=2.\lambda^{2\lambda\mu-1}.p^{2\lambda}+2^{2\lambda\nu-1}.q^{2\lambda}. \end{aligned}\right.\tag*{15.}\]
In omnibus iis aequationibus numeri \(\upsilon\), \(\omega\), \(p\) et \(q\) impares et inter se primi sunt, numeri \(\upsilon\) et \(\omega\) factores ipsius \(x\), et \(p\) et \(q\) factores numeri \(y\).

Ex aequatione proposita \(x^{2\lambda}+y^{2\lambda}=z^{2\lambda}\), sequitur etiam \((z^{\lambda}+y^{\lambda})(z^{\lambda}-y^{\lambda})=x^{2\lambda}\), et quia factores \(z^{\lambda}+y^{\lambda}\) et \(z^{\lambda}-y^{\lambda}\) inter se primi sunt:
\[z^{\lambda}+y^{\lambda}=A^{2\lambda},\quad z^{\lambda}-y^{\lambda}=B^{2\lambda},\tag*{16.}\]
simili modo est \((z^{\lambda}\pm x^{\lambda})(z^{\lambda}\mp x^{\lambda})=y^{2\lambda}\), unde quia maximus factor communis numerorum \(z^{\lambda}\pm x^{\lambda}\) et \(z^{\lambda}\mp x^{\lambda}\) est 2, et per hypothesin maxima potestas ipsius 2, quam \(y\) continet est \(2^{\nu}\), habetur
\[\EqKey{or-eq-9-17}z^{\lambda}\pm x^{\lambda}=2.C^{2\lambda},\quad z^{\lambda}\mp x^{\lambda}=2^{2\lambda\nu-1}.D^{2\lambda}.\tag*{17.}\]
Signa ambigua \(\pm\) et \(\mp\) ita accipienda sunt, ut cum signis aequationum \Go{or-eq-8-13}{(13.)}, \Go{or-eq-8-14}{(14.)} et \Go{or-eq-8-15}{(15.)} conveniant, ubi enim in illis aequationibus signa superiora vel inferiora valent, eadem etiam in his valebunt.

Quum probabile sit omnes quatuor casus quos supra separavimus non pro omnibus numeris \(\lambda\) locnm\Sic{13} habituros esse, dijudicandum videtur: quinam casus ad certos numeros \(\lambda\) possint pertinere. Primum accipiamus numerum primum \(\lambda\) talem esse ut etiam \(2\lambda+1\) sit numerus primus, id quod ex. gr. evenit pro numeris \(\lambda=3\), 5, 11, 23, 29, 41, 53, \(\ldots\) et pro alliis\Sic{14} innumeris. Quo posito inquiramus an aequationum \Go{or-eq-8-13}{(13}\Sic{15}.) utraeque partes secundum modulum \(2\lambda+1\) congruae esse possint. Quia per \NFolio{K08}{207}cognitum theorema omnis potestas \(2\lambda^{\text{ta}}\) unitati congrua est modulo \(2\lambda+1\) (numero primo) nisi per \(2\lambda+1\) est divisibilis, facile cognosci potest aequationum \Go{or-eq-8-15}{(15.)} casus I. et III. consistere non posse, nisi \(q\) per \(2\lambda+1\) divisibilis sit, sed casus II. et IV. nullomodo locum habere (casu \(\lambda=3\) excepto). Praeterea demonstrari potest etiam primum casum rejiciendum esse, est enim identice
\[\EqKey{or-eq-10-18}\frac{z^{2\lambda}-x^{2\lambda}}{z^{2}-x^{2}}=(z^{2}-x^{2})^{\lambda-1}+\lambda(z^{2}-x^{2})^{\lambda-3}z^{2}x^{2}+\ldots+\lambda(zx)^{\lambda-1},\tag*{18.}\]
porro est \(z^{2\lambda}-x^{2\lambda}=y^{2\lambda}\), et casu primo, de quo agitur, \(z^{2}-x^{2}=2^{2\lambda\nu}.p^{2\lambda}.q^{2\lambda}\), ergo \(\frac{z^{2\lambda}-x^{2\lambda}}{z^{2}-x^{2}}\) est potestas \(2\lambda^{\text{ta}}\), quae sit \(y'^{2\lambda}\). Cum supra inventum sit casu primo numerum \(q\) per \(2\lambda+1\) divisibilem esse debere, etiam \(z^{2}-x^{2}\) hunc factorem contineat necesse est; itaque ex aequatione \Go{or-eq-10-18}{(18.)}, terminis per \(z^{2}-x^{2}\) sive per \(2\lambda+1\) divisibilibus omissis, habemus congruentiam:
\[y'^{2\lambda}\equiv\lambda(zx)^{\lambda-1}\Mod{2\lambda+1}.\tag*{19.}\]
Denique ex aequationibus \(z=p^{2\lambda}+2^{2\lambda\nu-2}q^{2\lambda}\) et \(\pm x=p^{2\lambda}-2^{2\lambda\nu-2}q^{2\lambda}\) sequitur \(\pm x\equiv 1\) et \(z\equiv 1\) modulo \(2\lambda+1\), unde \((zx)^{\lambda-1}\equiv 1\Mod{2\lambda+1}\); itaque congruentia 19. mutatur in
\[y'^{2\lambda}\equiv\lambda\Mod{2\lambda+1},\tag*{20.}\]
quae congruentia nullomodo locum habere potest. Solus igitur remanet casus tertius, atque habemus

\Sp{Theorema} 2. „Si praeter \(\lambda\) etiam \(2\lambda+1\) est numerus primus, aequatio \(x^{2\lambda}+y^{2\lambda}=z^{2\lambda}\) per numeros integros solvi nequit, nisi \(y\), qui est numerus par, simul per \(\lambda\) et per \(2\lambda+1\) divisibilis est, et numerorum \(x\), \(y\), \(z\) formae sunt: \(z=\frac{\upsilon^{2\lambda}+\omega^{2\lambda}}{2}\), \(y=\frac{\upsilon^{2\lambda}-\omega^{2\lambda}}{2}\), \(z=p^{2\lambda}+2^{2\lambda\nu-2}.\lambda^{2\lambda\mu-1}.q^{2\lambda}\), \(\pm x=p^{2\lambda}-2^{2\lambda\nu-2}\lambda^{2\lambda\mu-1}.q^{2\lambda}\).”

Consideramus etiam residua, quae aequationes \Go{or-eq-8-15}{(15.)} dant modulo 8. Quum numerorum imparium \(p\), \(q\), \(\upsilon\), \(\omega\) quadrata sive potestates pares unitati congrua sint modulo 8, ex aequationibus illis habemus congruentias: pro casu secundo: \(1+\lambda\equiv 2\Mod{8.}\), et pro quarto casu: \(1+1\equiv 2\lambda\Mod{8.}\), unde elucet casum secundum non posse locum habere nisi \(\lambda\) habeat formam \(8n+1\), neque casum quartum nisi sit \(\lambda=4n+1\). Generalius autem demonstrari potest.

\Sp{Theorema} 3. „Casus primus, secundus et quartus non possunt locum habere nisi \(\lambda\) habet formam \(8n+1\), pro ceteris formis numeri \(\lambda\), \(8n+3\), \(8n+5\) et \(8n+7\) solus casus tertius locum habere potest.”

\NFolio{K08}{208}Hoc theorema demonstratur ex aequatione identica
\[\EqKey{or-eq-14-21}\frac{z\mp x^{\lambda}}{z\mp x}\Sic{16}=(z\mp x)^{\lambda-1}\pm\lambda(z\mp x)^{\lambda-3}xz+\ldots+\lambda(\pm xz)^{\frac{\lambda-1}{2}}\tag*{21.}\]
est enim pro casibus I., II. et IV. \(z^{\lambda}\mp x^{\lambda}=2^{2\lambda\nu-2}\Sic{17}D^{2\lambda}\) et \(z\mp x=2^{2\lambda\nu-1}q^{2\lambda}\), ergo
\[\frac{z^{\lambda}\mp x^{\lambda}}{z\mp x}=E^{2\lambda}\tag*{22.}\]
inde, terminis per 8 divisibilibus omissis, aequatio \Go{or-eq-14-21}{(21.)} mutatur in congruentiam
\[\EqKey{or-eq-14-23}E^{2\lambda}\equiv\lambda(\pm xz)^{\frac{\lambda-1}{2}}\Mod{8}\tag*{23.}\]
porro e formis numerorum \(\mp x\Sic{18}\) et \(z\), ad \Go{or-eq-8-14}{(14.)} notatis sequitur esse ubique \(\pm xz\equiv 1\Mod{8}\), itaque congruentia \Go{or-eq-14-23}{(23.)} mutatur in
\[1\equiv\lambda\Mod{8}\tag*{24.}\]
quae congruentia continet theorema pronunciatum.

Revertimur ad aequationes \Go{or-eq-9-17}{(17.)} quae in hanc formam redigi possunt:
\[\EqKey{or-eq-15-25}z^{\lambda}-C^{2\lambda}=2^{2\lambda\nu-2}.D^{2\lambda},\quad C^{2\lambda}\mp x^{\lambda}=2^{2\lambda\nu-2}D^{2\lambda}.\tag*{25.}\]
Casibus I., II., et IV. \(z\mp x\) factorem \(\lambda\) non continet, pro iis igitur casibus neque \(z^{\lambda}\mp x\Sic{19}\), neque \(D\) factorem \(\lambda\) potest continere, itaque per theorema primum ex aequationibus \Go{or-eq-15-25}{(25.)} sequuntur:
\[z-C^{2}=2^{2\lambda\nu-2}r^{2\lambda},\quad C^{2}\mp x=2^{2\lambda\nu-2}.s^{2\lambda},\tag*{26.}\]
ex iisque additis:
\[z\mp x=2^{2\lambda\nu-2}(r^{2\lambda}+s^{2\lambda}),\tag*{27.}\]
et quia pro casibus I. II. et IV. est \(z\mp x=2^{2\lambda\nu-2}\Sic{20}q^{2\lambda}\), habemus
\[\EqKey{or-eq-15-28}r^{2\lambda}+s^{2\lambda}=2.q^{2\lambda}.\tag*{28.}\]
Pro casu tertio \(z\mp x\) continet factorem \(\lambda^{2\lambda\mu-1}\), ergo \(z^{\lambda}\mp x^{\lambda}\) factorem habebit \(\lambda^{2\lambda\mu}\), et \(D\) factorem \(\lambda^{\mu}\), inde per theorema primum ex aequationibus \Go{or-eq-15-25}{(25.)} pro hoc tertio casu deducuntur
\[z-C^{2}=2^{2\lambda\nu-2}.\lambda^{2\lambda\mu-1}.r^{2\lambda},\quad C^{2\lambda}\Sic{21}\mp x=2^{2\lambda\nu-2}.\lambda^{2\lambda\mu-1}.s^{2\lambda},\tag*{29.}\]
quibus additis:
\[z\mp x=2^{2\lambda\nu-2}.\lambda^{2\lambda\mu-2}\Sic{22}.(r^{2\lambda}+s^{2\lambda})\tag*{30.}\]
et quia pro casu tertio invenimus \(z\mp x=2^{2\lambda\nu-1}.\lambda^{2\lambda\mu-1}.q^{2\lambda}\) est
\[\EqKey{or-eq-15-31}r^{2\lambda}+s^{2\lambda}=2.q^{2k}\Sic{23}.\tag*{31.}\]
Numeri \(r\), \(s\), et \(q\) aequationum \Go{or-eq-15-28}{(28.)} et \Go{or-eq-15-31}{(31.)} factores sunt numeri \(D\), ideoque etiam numeri \(D\),\Sic{24} ideoque etiam numeri \(y\), eaeque aequationes continent theorema insigne:

\Sp{Theorema} 4. „Si aequatio \(x^{2\lambda}+y^{2\lambda}=z^{2\lambda}\) per numeros integros solvi potest, semper inveniri possunt numeri tres, \(r\), \(s\) et \(q\),\Sic{25} numeri \(y\), ejusmodi ut satisfaciant aequationi \(r^{2\lambda}+s^{2\lambda}=2.q^{2\lambda}\).”

\NFolio{K08}{209}De numeris \(r\), \(s\), et \(q\) pauca adjicienda esse videntur. Per numeros \(x\), \(y\) et \(z\) determinantur hoc modo:
\[\text{casu I., II. et IV. }\left\{\begin{aligned} &\text{32.}\quad z-\left(\frac{z^{\lambda}\pm x^{\lambda}}{2}\right)^{\frac{1}{\lambda}}=2^{2\lambda\nu-2}.r^{2\lambda},\\ &\text{33.}\quad \left(\frac{z^{\lambda}\pm x^{\lambda}}{2}\right)^{\frac{1}{\lambda}}\mp x=2^{2\lambda\nu-2}.s^{2\lambda},\\ &\text{34.}\quad z\mp x=2^{2\lambda\nu-1}.q^{2\lambda}, \end{aligned}\right.\]
\[\text{casu III. }\left\{\begin{aligned} &\text{35.}\quad z-\left(\frac{z^{\lambda}\pm x^{\lambda}}{2}\right)^{\frac{1}{\lambda}}=2^{2\lambda\nu-2}.\lambda^{2\lambda\mu-1}.r^{2\nu}\Sic{26},\\ &\text{36.}\quad \left(\frac{z^{\lambda}\pm x^{\lambda}}{2}\right)^{\frac{1}{\lambda}}\pm x\Sic{27}=2^{2\lambda\nu-2}.\lambda^{2\lambda\mu-1}.s^{2\lambda},\\ &\text{37.}\quad z\mp x=2^{2\lambda\nu-1}.\lambda^{2\lambda\mu-1}.q^{2\lambda}. \end{aligned}\right.\]

Fieri potest ut numeri \(r\), \(s\), et \(q\), quos hae aequationes praebent, factores communes habeant, qui vero, cum omnium trium communes esse debeant, ex aequatione \(r^{2\lambda}+s^{2\lambda}=2.q^{2\lambda}\) tolli poterunt. Praeterae\Sic{28} contendo, iis factoribus communibus sublatis, numerorum \(r\) et \(s\) factores omnes formam \(2\lambda n+1\) habere. Notum est enim formae \(z^{\lambda}\mp x^{\lambda}\) factores omnes, qui non sunt factores ipsius \(z\mp x\), hanc formam habere, unde sequitur omnes etiam factores ipsius \(D\), qui non sint factores ipsius \(z\mp x\), sive ipsius \(q\), eandem formam habere. Quum vero numeri \(r\) et \(s\) factores sint numeri \(D\), e quibus per hyp. factores cum \(q\) communes sublati sunt, sequitur omnes eorum factores formam \(2\lambda n+1\) habere. Si certum aliquem factorem primum numeri \(r\) accipimus esse \(2\lambda m+1\), ex aequatione \(r^{2\lambda}+s^{2\lambda}=2q^{2\lambda}\) habemus congruentiam
\[s^{2\lambda}\equiv 2.q^{2\lambda}\Mod{2\lambda m+1}\tag*{38.}\]
unde
\[s^{2\lambda m}\equiv 2^{m}.q^{2\lambda m}\Mod{2\lambda m+1}\tag*{39.}\]
et quia per hyp. numerus \(2\lambda m+1\) est primus, esse debet
\[s^{2\lambda m}\equiv 1\text{ et }q^{2\lambda m}\equiv 1\text{ modulo }2\lambda m+1,\]
itaque
\[2^{m}\equiv 1\Mod{2\lambda m+1}\tag*{40.}\]
huic igitur congruentiae omnes factores primi numeri \(r\) satisfacere debent, et apertum est hoc idem de factoribus primis numeri \(s\) valere.

Lignicii Oct. 1835.

\selectlanguage{german}\frenchspacing
\UnitStart{2}{PAPER 2}{2. Aufgabe über cubische Reste (1842)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 23 (1842), no.~12, pp.~285--286}
\PaperTitle{Eine Aufgabe, betreffend die Theorie der cubischen Reste.}
\NFolio{K16}{285}\Center{(Von Herrn Prof. Dr. \Name{Kummer} zu Breslau.)}
\noindent Wenn \(p\) eine Primzahl von der Form \(3n+1\) ist, und \(g\) eine primitive Wurzel derselben, so kann die Reihe 1, \(g\), \(g^{2}\), \(g^{3}\), \(\ldots\) \(g^{n-2}\Sic{29}\) in drei verschiedene Reihen geordnet werden, nämlich 1, \(g^{3}\), \(g^{6}\), \(\ldots\) \(g^{p-4}\), ferner \(g\), \(g^{4}\), \(g^{7}\), \(\ldots\) \(g^{p-3}\) und \(g^{2}\), \(g^{5}\), \(g^{8}\), \(\ldots\) \(g^{p-2}\). Die Reste der ersten Reihe für den Modul \(p\) sind die cubischen Reste, von denen wir einen beliebigen mit \(\alpha\) bezeichnen; die Reste der zweiten und dritten Reihe, welche wir resp. mit \(\beta\) und \(\gamma\) bezeichnen, sind die cubischen Nichtreste. Wenn nun \(\alpha\), \(\beta\) und \(\gamma\) die angegebene Bedeutung haben, so sind, wie \Name{Gauß} gezeigt hat, folgende drei Reihen:
\[z_{1}=\sum\limits_{0}^{p-1}{}_{k}\cos\frac{2\alpha k^{3}\pi}{p},\quad z_{2}=\sum\limits_{0}^{p-1}{}_{k}\cos\frac{2\beta k^{3}\pi}{p},\quad z_{3}=\sum\limits_{0}^{p-1}{}_{k}\cos\frac{2\gamma k^{3}\pi}{p}\]
die drei Wurzeln von folgender cubischen Gleichung:
\[z^{3}=2\Sic{30}pz+pt,\]
wo \(t\) durch die in ganzen Zahlen aufzulösende Gleichung \(4p=t^{2}+27u^{2}\) und durch die Bedingung, daß es positiv oder negativ zu nehmen sei, je nachdem es die Form \(3h+1\) oder \(3h-1\) hat, vollständig bestimmt ist. Die drei Reihen \(z_{1}\), \(z_{2}\), \(z_{3}\) spielen in der Theorie der cubischen Reste eine sehr wichtige Rolle, sind aber durch diese cubische Gleichung noch nicht genau bestimmt, da es ganz unentschieden bleibt, welche der drei Wurzeln dieser Gleichung einer jeden dieser Reihen gleich ist; mit dieser Unbestimmtheit sind daher auch alle Resultate behaftet, welche man mit Hülfe dieser Reihen über cubische Reste gewinnt. Ich habe nun die Aufgabe, diese Unbestimmtheit aufzuheben, allerdings in einem gewissen Sinne gelöset, aber die Lösung genügt nicht recht, weil sie die Kenntniß der Summe aller cubischen Reste, welche kleiner sind als \(\frac{1}{2}p\), und eben so die Kenntniß der Summen der beiden verschiedenen Arten von Nichtresten voraussetzt. Aus diesen berechneten Summen habe ich denn auch \NFolio{K16}{286}die Werthe der drei Reihen \(z_{1}\), \(z_{2}\), \(z_{3}\) für alle Primzahlen von der Form \(3n+1\), unter 400, vollständig bestimmt und will die Resultate hier mittheilen, damit vielleicht ein Anderer durch Induction das allgemeine Gesetz finden könne, welches mir noch verborgen geblieben ist.

Zunächst bemerke ich, daß, da \(t\) in den Grenzen \(-2\sqrt{p}\) und \(+2\sqrt{p}\) liegt, die drei Wurzeln der cubischen Gleichung stets in folgenden drei Intervallen enthalten sein müssen: die eine in den Grenzen \(-2\sqrt{p}\) und \(-\sqrt{p}\), eine der andern in den Grenzen \(-\sqrt{p}\) und \(+\sqrt{p}\) und die dritte in den Grenzen \(+\sqrt{p}\) und \(+2\sqrt{p}\). Ferner bemerke ich, daß, wenn eine der drei Reihen vollständig bestimmt ist, die Bestimmung der beiden anderen keine Schwierigkeiten weiter hat, da diese sich rational durch jene ausdrücken lassen; daher bestimme ich hier nur die Reihe \(z_{1}=\sum\limits_{0}^{p-1}{}_{k}\cos\frac{2\alpha k^{3}\pi}{p}\), in welcher auch \(\alpha=1\) genommen werden kann. Diese Reihe aber liegt nach meiner Berechnung

1) in den Grenzen \(-2\sqrt{p}\) und \(-\sqrt{p}\) für die Primzahlen
\[97,\quad 139,\quad 151,\quad 199,\quad 211,\quad 331;\]

2) in den Grenzen \(-\sqrt{p}\) und \(+\sqrt{p}\) für die Primzahlen
\[13,\quad 19,\quad 37,\quad 61,\quad 109,\quad 157,\quad 193,\quad 241,\quad 283,\quad 367,\quad 373,\quad 379,\quad 397;\]

3) in den Grenzen \(+\sqrt{p}\) und \(+2\sqrt{p}\) für die Primzahlen
\[\begin{gathered} 7,\quad 31,\quad 43,\quad 67,\quad 73,\quad 79,\quad 103,\quad 127,\quad 163,\quad 181,\quad 223,\quad 229,\quad 271,\quad 277,\\ 307,\quad 313,\quad 337,\quad 349. \end{gathered}\]
Es käme nun darauf an, zu suchen, welche Eigenthümlichkeiten jede dieser drei Reihen habe, die keine Primzahl der beiden anderen Reihen theilte. Die lineäre Form der Primzahlen scheint hierbei keine Bedeutung zu haben, wohl aber die quadratische Form \(4p=t^{2}+27u^{2}\); vielleicht auch die Form \(p=r^{2}+3.s^{2}\). Da ich aber auch aus diesen kein Gesetz entdecken konnte, so nahm ich meine Zuflucht zu den Zahlen, welchen \(\beta^{\frac{p-1}{3}}\) und \(\gamma^{\frac{p-1}{3}}\) congruent sind, aber mit eben so wenig Erfolg; auch ob gewisse Zahlen, namentlich 2 und 3 cubische Reste sind, oder nicht, entschied hierbei nichts. Jedenfalls scheint das Gesetz etwas tief zu liegen, genauer Nachforschungen aber wohl werth zu sein.

\selectlanguage{latin}\frenchspacing
\UnitStart{3}{PAPER 3}{3. De residuis cubicis (1846)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 32 (1846), no.~31, pp.~341--359}
\PaperTitle{De residuis cubicis disquisitiones nonnullae analyticae.}
\NFolio{K17}{341}\Center{(Auct. \Name{E. E. Kummer}, prof. math. Vratislaviae.)}
\noindent Quum clarissimus \Name{Gauss} disquisitiones suas arithmeticas edidisset, abhinc annos XLI, perpauci erant geometrae, qui profundissimas ejus cogitationes mathematicas mente capere possent, admirationes autem omnium effecerunt theoremata nova de divisionibus circuli geometrice perficiendis, exempli gratia in septendecim partes, quae omnibus patefecerat. Iis praesertim inventis clarissimis adducti geometrae in doctrinam numerorum, imprimis autem in opus illud Gaussianum, operam maximam impenderunt, sed paucis tantum successit incoeptum, rei ipsius enim difficultas eo augetur, quod in hoc libro omnia ita inter se cohaerent, ut these\Sic{31} aliqua omissa, ea quae sequuntur vix perspici possint. Sero tandem, quum in Germania litterae mathematicae magis effloruissent, nonnulli exstiterunt qui \Name{Gaussii} disquisitiones non solum penitus intelligerent, sed ipsi inventis novis doctrinam numerorum ulterius promoverent. Inter quos prae ceteris duo viri summi commemorandi sunt \Name{Jacobi} et \Name{Lejeune Dirichlet}, quorum inventa et methodi cum iis quae nos hac dissertatione tractabimus arcte connexa sunt. Cl. \Name{Jacobi} pro residuis cubicis primus invenit reciprocitatis legem simplicissimam, qua totius huius doctrinae summa continetur, et Cl. \Name{Lejeune Dirichlet} analysin quantitatum continuarum ad doctrinam numerorum tam prospero successu applicavit, ut omnium admirationem sibi pararet et nomen suum celeberrimum redderet. Disquisitiones, quas hactenus in publicum edidit, praecipue in residuis et formis quadraticis versantur, ideoque a nostris, quae de residuis cubicis instituemus, alienae videntur esse; nihilominus tamen confitemur in omnibus fere nos illius vestigia secutos esse. Magna enim residuorum cubicorum analogia est cum residuis quadraticis, praecipue numerorum formae \(4n+1\), multaque theoremata et methodi, quae pro hisce locum habent, mutatis mutandis ad illa transferri possunt. Nuper etiam audivimus a geometra quodam Gallico \Name{Lebesque\Sic{32}} commentationem de residuis cubicis conscriptam esse, anno 1837, quam vero comparare non potuimus, praeterea de hac re in \Name{Crellii} diario adnotationes nonnullae exstant minoris momenti, quarum auctores sunt viri clarissimi \Name{Clausen} et \Name{Stern}.

\NFolio{K17}{342}\Head{\SecMark{3-s1}{§ 1}§. 1.}
Ante omnia notiones et propositiones nonnullae elementares de residuis cubicis nobis repetendae sunt, quibus disquisitiones nostrae nituntur. Quilibet numerus \(\alpha\), qui cubo alicui congruus est modulo \(p\), numero primo formae \(6n+1\), hujus numeri primi residuum cubicum appellatur, qui vero cubo congrui esse non possunt, appellantur nonresidua; sive si congruentia \(x^{3}\equiv k\), modulo \(p\), radicem aliquam habet, est \(k\) residuum, si vero haec congruentia radicem nullam habet, est \(k\) nonresiduum numeri primi \(p\). Quia numeri inter se congrui semper simul sunt residua, vel nonresidua, hic soli numeri modulo \(p\) minores considerandi sunt. Potestas \(x^{\frac{1}{3}(p-1)}\) pro valoribus variis numeri \(x\) non nisi tria residua incongrua habet, quorum unum est unitas, alterum si ponitur \(=f\), est tertium \(\equiv f^{2}\) et \(1+f+f^{2}\equiv 0\). Eos numeros \(x\), pro quibus est \(x^{\frac{1}{3}(p-1)}\equiv 1\), per \(\alpha\), eos qui dant \(x^{\frac{1}{3}(p-1)}\equiv f\), per \(\beta\), et eos qui dant \(x^{\frac{1}{3}(p-1)}\equiv f^{2}\) per \(\gamma\) designamus, quibus literis ubi opus erit indices addemus. Omnes numeri modulo \(p\) minores aequaliter inter has tres classes distributae\Sic{33} inveniuntur, ita ut numerus ipsorum \(\alpha\) sit \(\frac{1}{3}(p-1)\), idemque numerus ipsorum \(\beta\) et \(\gamma\). Si \(g\) est radix primitiva pro modulo \(p\), residua potestatum \(g^{0}\), \(g^{3}\), \(g^{6}\), \(\ldots\) \(g^{p-4}\) cum numeris \(\alpha\), \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) consentiunt, residua potestatum \(g^{1}\), \(g^{4}\), \(g^{7}\), \(\ldots\), \(g^{p-3}\) cum numeris \(\beta\), \(\beta_{1}\), \(\beta_{2}\), \(\ldots\) et residua potestatum \(g^{2}\), \(g^{5}\), \(g^{8}\), \(\ldots\) \(g^{p-2}\) cum numeris \(\gamma\), \(\gamma_{1}\), \(\gamma_{2}\), \(\ldots\) In serie numerorum \(\alpha\), \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) reperiuntur etiam \(p-\alpha\), \(p-\alpha_{1}\), \(p-\alpha_{2}\), \(\ldots\), qua de causa eos tantum numeros \(\alpha\), \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) cognovisse sufficit, qui minores sunt quam \(\frac{1}{2}p\), cum quibus altera semissis simul data est, idem cadit in numeros \(\beta\), \(\beta_{1}\), \(\beta_{2}\), \(\ldots\) nec non in numeros \(\gamma\), \(\gamma_{1}\), \(\gamma_{2}\), \(\ldots\) Seriei \(\alpha\), \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) termini unitate aucti: \(\alpha+1\), \(\alpha_{1}+1\), \(\alpha_{2}+1\), \(\ldots\) excepto ultimo, qui est \(p\), cujus loco ponimus 1, omnes in aliqua serierum \(\alpha\), \(\beta\), et \(\gamma\) reperiuntur, numerus eorum qui continentur in serie \(\alpha\) sit \(a\), eorum qui in serie \(\beta\) continentur \(=b\), ceterorum qui in serie \(\gamma\) continentur \(=c\). Numeri \(a\), \(b\), \(c\) hoc modo definiti satisfaciunt aequationibus duabus
\[a+b+c=\frac{1}{3}(p-1),\text{ et }(6a-3b-3c-2)^{2}+27(c-b)^{2}=4p;\]
itaque posito \(6a-3b-3c-2=t\), \(c-b=u\), est \(4p=t^{2}+27u^{2}\), et quum numerus \(4p\) unico tantum modo in hanc formam redigi possit, \(t\) et \(u\), neglectis signis \(\pm\), omnino determinati sunt, signum numeri \(t\) eo determinatur, quod \(t=6a-3b-3c-2\) esse debet numerus formae \(3m+1\), sed signum numeri \(u\) hoc modo definiri nequit, quia nondum distinximus quaenam nonresiduorum cubicorum literis \(\beta\) et quae literis \(\gamma\) designandae sint; nam serie numerorum \(\beta\) permutata cum serie numerorum \(\gamma\), signum numeri \(u\) simul mutatur. Hinc autem \NFolio{K17}{343}nos serierum \(\beta\), \(\beta_{1}\), \(\beta_{2}\), \(\ldots\) et \(\gamma\), \(\gamma_{1}\), \(\gamma_{2}\), \(\ldots\) distinctionem accuratam petimus, quas ita semper eligendas esse constituimus, ut \(u=c-b\) sit numerus positivus. Summas tres, quae in theoria residuorum cubicorum maximi momenti sunt:
\[\sum\cos\frac{2a\pi}{p}\Sic{34}=y_{1},\quad \sum\cos\frac{2\beta\pi}{p}=y_{2},\quad \sum\cos\frac{2\gamma\pi}{p}=y_{3},\]
cl. \Name{Gauss} invenit radices esse aequationis cubicae
\[y^{3}+y^{2}-\frac{1}{3}(p-1)y-\frac{1}{27}(pt+3p-1)=0;\]
nos autem in iis quae sequuntur illarum summarum loco accipiemus has:
\[\sum\cos\frac{2\alpha\varkappa^{3}\pi}{p}=z_{1},\quad \sum\cos\frac{2\beta\varkappa^{3}\pi}{p}=z_{2},\quad \sum\cos\frac{2\gamma\varkappa^{3}\pi}{p}=z_{3},\]
in quibus signa summatoria ad valores \(\varkappa=0\), 1, 2, \(\ldots\) \(p-1\) referenda sunt. Hae summae \(z_{1}\), \(z_{2}\) et \(z_{3}\) sunt radices aequationis simplicioris
\[\EqKey{or-eq-29-1}z^{3}=3pz+pt,\tag*{1.}\]
et cum summis \(y_{1}\), \(y_{2}\), \(y_{3}\) ita cohaerent, ut sit \(z_{1}=1+3y_{1}\), \(z_{2}=1+3y_{2}\), \(z_{3}=1+3y_{3}\). Inde efficiuntur aequationes
\[\left\{\begin{aligned} &z_{1}+z_{2}+z_{3}=0,\quad z_{1}z_{2}+z_{2}z_{3}+z_{3}z_{1}=-3p,\quad z_{1}z_{2}z_{3}=pt,\\ &z_{1}^{2}+z_{2}^{2}+z_{3}^{2}=6p,\quad z_{1}^{3}+z_{2}^{3}+z_{3}^{3}=3pt. \end{aligned}\right.\tag*{2.}\]
Porro habentur sex aequationes, quarum ope quaelibet radicum \(z_{1}\), \(z_{2}\), \(z_{3}\) rationaliter per aliam determinatur:
\[\EqKey{or-eq-29-3}\left\{\begin{aligned} &3uz_{2}=-z_{1}^{2}+\frac{1}{2}(t-3u)z_{1}+2p,\quad 3uz_{3}=z_{1}^{2}-\frac{1}{2}(t+3u)z_{1}-2p,\\ &3uz_{3}=-z_{2}^{2}+\frac{1}{2}(t-3u)z_{2}+2p,\quad 3uz_{1}=z_{2}^{2}-\frac{1}{2}(t+3u)z_{2}-2p,\\ &3uz_{1}=-z_{3}^{2}+\frac{1}{2}(t-3u)z_{3}+2p,\quad 3uz_{2}=z_{3}^{2}-\frac{1}{2}(t+3u)z_{3}-2p; \end{aligned}\right.\tag*{3.}\]
quae binae per subtractionem conjunctae dant:
\[\left\{\begin{aligned} &3u(z_{2}-z_{3})=-2z_{1}^{2}+tz_{1}+4p,\\ &3u(z_{3}-z_{1})=-2z_{2}^{2}+tz_{2}+4p,\\ &3u(z_{1}-z_{2})=-2z_{3}^{2}+tz_{3}+4p, \end{aligned}\right.\tag*{4.}\]
iisque multiplicatis, per faciles reductiones fit
\[\EqKey{or-eq-29-5}(z_{1}-z_{2})(z_{2}-z_{3})(z_{3}-z_{1})=27pu.\tag*{5.}\]
Aequatio cubica \Go{or-eq-29-1}{(1.)} rite soluta dat radices tres:
\[z=-\sqrt{p}\cdot\sin\frac{1}{3}\nu-\sqrt{(3p)}\cos\frac{1}{3}\nu,\quad z=2\sqrt{p}\cdot\sin\frac{1}{3}\nu,\quad z=-\sqrt{p}\cdot\sin\frac{1}{3}\nu+\sqrt{(3p)}\cos\frac{1}{3}\nu,\]
in quibus \(\nu\) est arcus minimus cujus sinus \(=\frac{-t}{2\sqrt{p}}\), qui intra limites \(-\frac{1}{2}\pi\) et \(+\frac{1}{2}\pi\) versatur. Inde concluditur harum radicum unam intra limites \(-2\sqrt{p}\) et \(-\sqrt{p}\), alteram intra limites \(-\sqrt{p}\) et \(+\sqrt{p}\), tertiam intra limites \(+\sqrt{p}\) et \(+2\sqrt{p}\) sitam esse, quae autem radicum definitarum \(z_{1}\), \(z_{2}\), \(z_{3}\), ad hos singulos limites pertineat, quaestio est difficillima, de qua infra copiosius agemus.

\NFolio{K17}{344}\Head{\SecMark{3-s2}{§ 2}§. 2.}
In theoria residuorum quadraticorum summae serierum duarum \(\sum\cos\frac{2a\varkappa^{2}\pi}{p}\) et \(\sum\cos\frac{2b\varkappa^{2}\pi}{p}\), quae seriebus \(z_{1}\), \(z_{2}\) et \(z_{3}\) respondent, facile adeo extenduntur, ut \(p\) sit numerus quicunque compositus; eandem summarum amplificationem in seriebus \(z_{1}\), \(z_{2}\) et \(z_{3}\) perficiemus, unde magna earum differentia ab iis, quae ad residua quadratica pertinent, elucebit. Quum enim theoremata, quae de illis pro modulis primis inventa sunt, aucta etiam elegantia pro modulis compositis pronunciari possint, et res tota vertatur in residuis, quae numerus compositus \(p\) habeat, modulo 4: hic non ipsius numeri compositi, sed factorum ejus primorum formae lineares, et numerus factorum inter se aequalium summas determinant. Antequam vero de modulis quomodocunque compositis agemus, casum peculiarem absolvemus, quo modulus est potestas numeri primi, atque in eo seorsim considerabimus factores primos formarum \(6r+1\) et \(6r-1\), et praeterea numeros primos 2 et 3.

Si \(p\) est numerus primus formae \(6r+1\), et \(n\) numerus integer unitate major, residua numerorum \(1^{3}\), \(2^{3}\), \(3^{3}\), \(4^{3}\), \(\ldots\) \((p^{n}-1)^{3}\), modulo \(p^{n}\), separatis multiplis numeri \(p\), omnia continentur forma \(\alpha+\mu p\), ubi \(\alpha\) quodvis residuum cubicum numeri \(p\), et \(\mu\) quemvis numerorum 0, 1, 2, 3, \(\ldots\) \((p^{n-1}-1)\) significat. Nam congruentiae \(x^{3}\equiv A\), modulo \(p^{n}\), satisfieri nequit, nisi sit \(x^{3}\equiv A\), modulo \(p\), sive, quod idem est, \(A=\alpha+\mu p\), numerus autem residuorum cubicorum \(\alpha\) est \(\frac{1}{3}(p-1)\), et numerus omnium valorum numeri \(\mu\), qui formam \(\alpha+\mu p\) modulo \(p^{n}\) minorem reddunt, est \(p^{n-1}\), unde colligitur numerum omnium residuorum cubicorum, pro modulo \(p^{n}\), majorem quam \(\frac{1}{3}p^{n-1}(p-1)\) esse non posse. Praeterea notum est congruentiam \(x^{3}\equiv A\), modulo \(p^{n}\), plures quam tres radices incongruas non habere, qua re, quum terni numeri \(1^{3}\), \(2^{3}\), \(3^{3}\), \(\ldots\) \((p^{n}-1)^{3}\) idem residuum dare possint, neque plures, numerus omnium residuorum non minor esse potest tertia parte numerorum illorum, quae est \(\frac{1}{3}p^{n-1}(p-1)\). Ex iis concluditur, omnes numeros, quos forma \(\alpha+\mu p\) contineat, et praeter hos nullos, residua esse numerorum \(1^{3}\), \(2^{3}\), \(3^{3}\), \(\ldots\) \((p^{n}-1)^{3}\), modulo \(p^{n}\), eaque residua singula ter inveniri. Multipla numeri \(p\), quae series \(0^{3}\), \(1^{3}\), \(2^{3}\), \(3^{3}\), \(\ldots\) \((p^{n}-1)^{3}\) continet, sunt \(0^{3}\), \(1^{3}\cdot p^{3}\), \(3^{3}\Sic{35}\cdot p^{3}\), \(\ldots\) \((p^{n-1}-1)^{3}p^{3}\), eorumque residua, modulo \(p^{n}\), si \(n\) non majus quam 3, omnia sunt aequalia nihilo; si vero \(n>3\), factore communi \(p^{3}\) omisso, quaerenda sunt residua numerorum 0, \(1^{3}\), \(2^{3}\), \(3^{3}\), \(\ldots\) \((p^{n-1}-1)^{3}\), modulo \(p^{n-3}\), quae esse residua numerorum 0, \(1^{3}\), \(2^{3}\), \(3^{3}\), \(\ldots\) \((p^{n-3}-1)^{3}\) toties iterata quot \(p^{2}\) continet unitates, sponte apparet. Quibus positis, \NFolio{K17}{345}si \(n>3\) et \(m\) numerus arbitrarius ad \(p^{n}\) primus, summa quaesita tali modo exhiberi potest:
\[\sum\cos\frac{2m\varkappa 3\pi}{p^{n}}\Sic{36}=p^{2}\sum\cos\frac{2m\lambda^{3}\pi}{p^{n-3}}+3\sum\sum\cos\frac{2m(\alpha+\mu p)\pi}{p^{n}};\]
in qua formula signa summatoria hanc vim habent, ut literae \(\varkappa\) tribuendi sint valores 0, 1, 2, \(\ldots\) \((p^{n}-1)\), literae \(\lambda\) valores 0, 1, 2, \(\ldots\) \((p^{n-3}-1)\), literae \(\mu\) valores 0, 1, 2, 3, \(\ldots\) \((p^{n-1}-1)\) et literae \(\alpha\) valores omnium residuorum cubicorum numeri \(p\). Consummatio secundum literam \(\mu\), quae per notas formulas trigonometricas facillime perficitur, summam dat zero, qua re haec aequationis pars tota evanescit, et formula efficitur simplicissima
\[\EqKey{or-eq-32-6}\sum\cos\frac{2m\varkappa^{3}\pi}{p^{n}}=p^{2}\sum\cos\frac{2m\lambda^{3}\pi}{p^{n-3}}.\tag*{6.}\]

Inde pro quolibet numero \(n\) hujus seriei summa reducta est ad casus quibus \(n=1\), 2 et 3. Pro \(n=2\) et \(n=3\) ex iis, quae modo exposuimus, facile concluditur
\[\sum\cos\frac{2m\varkappa^{3}\pi}{p^{2}}=p,\quad \sum\cos\frac{2m\varkappa^{3}\pi}{p^{3}}=p^{2},\]
itaque formula \Go{or-eq-32-6}{(6.)} adhibita est generaliter
\[\left\{\begin{aligned} &\sum\cos\frac{2m\varkappa^{3}\pi}{p^{n}}=p^{\frac{1}{3}(2n-2)}\sum\cos\frac{2m\varkappa^{3}\pi}{p},\text{ si }n\equiv 1\text{ modulo }3,\\ &\sum\cos\frac{2m\varkappa^{3}\pi}{p^{n}}=p^{\frac{1}{3}(2n-1)},\text{ si }n\equiv 2,\text{ modulo }3,\\ &\sum\cos\frac{2m\varkappa^{3}\pi}{p^{n}}=p^{\frac{2}{3}n},\text{ si }n\equiv 0,\text{ modulo }3. \end{aligned}\right.\tag*{7.}\]

Deinde si \(q\) est numerus primus formae \(6r-1\), residua cuborum \(1^{3}\), \(2^{3}\), \(3^{3}\), \(\ldots\) \((q^{n}-1)^{3}\), omissis multiplis numeri \(q\), eadem sunt ac numeri omnes minores quam \(q^{n}\) et ad \(q\) primi, cujus propositionis demonstrationem eo petimus, quod illorum cuborum duo \(x^{3}\) et \(y^{3}\) eadem residua dare non possunt. Posito enim \(x^{3}\equiv y^{3}\), esset \((x-y)(x^{2}+xy+y^{2})\equiv 0\), et quia forma \(x^{2}+xy+y^{2}\) factorem \(q=6r-1\) habere non potest, esse deberet \(x-y\equiv 0\), \(\ldots\), modulo \(q^{n}\), quod, quia \(x\) et \(y\) minores quam \(q^{n}\) supponuntur, nullo modo fieri potest. Facile inde concluditur, haec residua omnia forma \(\nu+\mu p\Sic{37}\) contineri, in qua \(\nu=1\), 2, 3, \(\ldots\) \(q^{n-1}\Sic{38}-1\). De residuis cuborum qui per \(q\) divisibiles sunt idem valet, quod supra de modulo \(p^{n}\) invenimus, scilicet, si \(n\) non \(>3\), haec residua, quorum numerus est \(q^{n-1}\) omnia nihilo aequalia sunt, si vero \(n>3\), factore communi \(q^{3}\) omisso, residuis numerorum \(0^{3}\), \(1^{3}\), \(2^{3}\), \(3^{3}\), \(\ldots\) \((q^{n-3}-1)^{3}\), totidem sumtis quot \(q^{2}\) continet unitates. Itaque est simili modo ac supra:
\NFolio{K17}{346}\[\sum\cos\frac{2m\varkappa^{3}\pi}{q^{n}}=q^{2}\sum\cos\frac{2m\lambda^{3}\pi}{q^{n-1}}\Sic{39}+\sum\sum\cos\frac{2m(\nu+\mu q)\pi}{q^{n}},\]
ubi \(\varkappa=0\), 1, 2, 3, \(\ldots\) \(q^{n}-1\), \(\lambda=0\), 1, 2, 3, \(\ldots\) \(q^{n-3}-1\), \(\mu=0\), 1, 2, \(\ldots\) \(q^{n-1}-1\), \(\nu=1\), 2, 3, \(\ldots\) \(q-1\). Consummatione secundum omnes valores literae \(\mu\) perfecta, haec summa duplex evanescit, et prodit formula simplex
\[\sum\cos\frac{2m\varkappa^{3}\pi}{q^{n}}=q^{2}\sum\cos\frac{2m\lambda^{3}\pi}{q^{n-3}}.\]
Denique, quum sit
\[\sum\cos\frac{2m\varkappa^{3}\pi}{q}=0,\quad \sum\cos\frac{2m\varkappa^{3}\pi}{q^{2}}=q,\quad \sum\cos\frac{2m\varkappa^{3}\pi}{q^{3}}=q^{2},\]
est generaliter:
\[\left\{\begin{aligned} &\sum\cos\frac{2m\varkappa^{3}\pi}{q^{n}}=0,&&\text{ si }n\equiv 1,\text{ modulo }3,\\ &\sum\cos\frac{2m\varkappa^{3}\pi}{q^{n}}=q^{\frac{1}{3}(2n-1)},&&\text{ si }n\equiv 2,\text{ modulo }3,\\ &\sum\cos\frac{2m\varkappa^{3}\pi}{q^{n}}=q^{\frac{2}{3}n},&&\text{ si }n\equiv 0,\text{ modulo }3. \end{aligned}\right.\tag*{8.}\]

Eaedem summae valent etiam pro \(q=2\), neque alia huius rei est demonstratio, nisi quod forma \(x^{2}+xy+y^{2}\) hic tanquam summa trium numerorum imparium factorem \(q=2\) habere non potest.

Denique pro modulo \(3^{n}\) residua cuborum per 3 non divisibilium \(1^{3}\), \(2^{3}\), \(4^{3}\), \(5^{3}\), \(\ldots\) \((3^{n}-1)^{3}\) formam habent \(9\mu\pm 1\); nam si horum cuborum aliquis accipitur \(x^{3}\), \(x\) habet formam \(3r\pm 1\), et congruentia \(x^{3}\equiv A\), modulo \(3^{n}\), dat \(27r^{3}+27\Sic{40}r^{2}+9r\pm 1\equiv A\), ergo \(A\) divisum per 9, residuum dat \(\pm 1\), uti contendimus. Porro congruentia \(x^{3}\equiv y^{3}\) habet tres radices incongruas, terna igitur residua numerorum \(1^{3}\), \(2^{3}\), \(4^{3}\), \(\ldots\) \((3^{n}-1)^{3}\) inter se aequalia sunt, et numerus inaequalium est \(2\cdot 3^{n-3}\Sic{41}\), qui, quum sit numerus omnium numerorum formae \(9\mu\pm 1\), modulo \(3^{n}\) minorum, concluditur hos omnes in residuis illis reperiri. Cuborum per 3 divisibilium 0, \(1^{3}\cdot 3^{2}\Sic{42}\), \(2^{3}\cdot 3^{3}\), \(3^{3}\cdot 3^{3}\), \(\ldots\) \((3^{n-1}-1)^{3}\cdot 3^{3}\) residua, factore communi \(3^{3}\) omisso, non alia sunt ac residua cuborum 0, \(1^{3}\), \(2^{3}\), \(3^{3}\), \(\ldots\) \((3^{n-3}-1)^{3}\), quae novies iterantur, unde sequitur
\[\sum\cos\frac{2m\varkappa^{3}\pi}{3^{n}}=9\sum\cos\frac{2m\lambda^{3}\pi}{3^{n-3}}+3\sum\cos\frac{2m(9\mu\pm 1)\pi}{3^{n}},\]
ubi \(\varkappa=0\), 1, 2, \(\ldots\) \((3^{n}-1)\), \(\lambda=0\), 1, 2, \(\ldots\) \(3^{n-3}-1\), \(\mu=0\), 1, 2, \(\ldots\) \(3^{n-2}-1\), et \(m\) est numerus arbitrarius factorem 3 non complectens. Etiam hoc casu terminus tertius, consummatione secundum valores literae \(\mu\) peracta, evanescit, unde fit:
\[\sum\cos\frac{2m\varkappa^{3}\pi}{3^{n}}=9\sum\cos\frac{2m\lambda^{3}\pi}{3^{n-3}},\] \NFolio{K17}{347}et quia summa quaesita pro \(n=1\), \(n=2\) et \(n=3\) facile invenitur
\[\sum\cos\frac{2m\varkappa^{3}\pi}{3}=0,\quad \sum\cos\frac{2m\varkappa^{3}\pi}{9}=3\left(1+2\cos\frac{2m\pi}{9}\right),\quad \sum\cos\frac{2m\varkappa^{3}\pi}{27}=9,\]
habemus generaliter:
\[\left\{\begin{aligned} &\sum\cos\frac{2m\varkappa^{3}\pi}{3^{n}}=0,\text{ si }n\equiv 1,\text{ modulo }3,\\ &\sum\cos\frac{2m\varkappa^{3}\pi}{3^{n}}=3^{\frac{1}{3}(2n-1)}\left(1+2\cos\frac{2m\pi}{9}\right),\text{ si }n\equiv 2,\text{ modulo }3,\\ &\sum\cos\frac{2m\varkappa^{3}\pi}{3^{n}}=3^{\frac{2}{3}n},\text{ si }n\equiv 0,\text{ modulo }3. \end{aligned}\right.\tag*{9.}\]

Casibus iis specialibus absolutis, seriei propositae summa pro modulis quomodocunque compositis facile invenitur, theorematis ope quod in hac aequatione continetur:
\[\sum\cos\frac{2mQ^{2}\varkappa^{3}\pi}{P}\cdot\sum\cos\frac{2mP^{2}\lambda^{3}\pi}{Q}=\sum\cos\frac{2m\mu^{3}\pi}{PQ},\tag*{10.}\]
in qua summae extendendae sunt ad numeros \(\varkappa=0\), 1, 2, 3, \(\ldots\) \(P-1\); \(\lambda=0\), 1, 2, 3, \(\ldots\) \(Q-1\); \(\mu=0\), 1, 2, 3, \(\ldots\) \(PQ-1\), et literae \(P\), \(Q\), \(m\) numeros quoscunque inter se primos designant. Primum observamus seriem \(\sum\cos\frac{2m\varkappa^{3}\pi}{P}\) eandem esse ac \(\sum e^{\frac{2m\varkappa^{3}\pi\sqrt{-1}}{P}}\), cujus pars imaginaria per se evanescit, qua de causa in seriebus illis cosinuum loco quantitatibus exponentialibus imaginariis uti licet. Inde per multiplicationem simplicem habemus
\[\sum e^{\frac{2mQ^{2}\varkappa^{3}\pi\sqrt{-1}}{P}}\cdot\sum e^{\frac{2mP^{2}\lambda^{3}\pi\sqrt{-1}}{Q}}=\sum\sum e^{\frac{2m(Q^{3}\varkappa^{3}+P^{3}\lambda^{3})\pi\sqrt{-1}}{PQ}},\]
adjecto factore \(e^{6m\varkappa\lambda(Q\varkappa+P\lambda)\pi\sqrt{-1}}\), qui est \(=1\), haec summa duplex induit formam
\[\sum\sum e^{\frac{2m(Q\varkappa+P\lambda)^{3}\pi\sqrt{-1}}{PQ}}.\]

Formula \(Q\varkappa+P\lambda\) valores congruos, modulo \(PQ\), non habet. Si enim esset \(Q\varkappa+P\lambda\equiv Q\varkappa^{1}+P\lambda^{1}\), modulo \(PQ\), inde sequeretur \(Q(\varkappa-\varkappa^{1})+P(\lambda-\lambda^{1})\equiv 0\), et quum \(P\) et \(Q\) per hypothesin sint inter se primi, haec congruentia subsistere nequit, nisi \(\varkappa-\varkappa^{1}\equiv 0\), modulo \(P\), et \(\lambda-\lambda^{1}\equiv 0\), modulo \(Q\), quod, quia \(\varkappa\) et \(\varkappa^{1}\) sunt minores quam \(P\) et inaequales, \(\lambda\) et \(\lambda^{1}\) minores quam \(Q\) et inaequales, absurdum est. Praeterea patet, numerum omnium valorum formae \(Q\varkappa+P\lambda\) esse \(PQ\), unde sequitur ut, multiplis moduli \(PQ\) omissis, hi valores consentiant cum numeris 0, 1, 2, 3, \(\ldots\) \(PQ-1\). Inde ista summa duplex in simplicem mutatur, partibusque imaginariis, quarum altera alteram tollit, rejectis, provenit aequatio supra allata. Jam si \(R=2^{\alpha}\cdot 3^{\beta}\cdot p^{\gamma}\cdot\overset{1}{p}^{\gamma'}\ldots q^{\delta}\cdot\overset{1}{q}^{\delta'}\ldots\) est numerus quomodocunque \NFolio{K17}{348}compositus, in quo \(p\), \(\overset{1}{p}\), \(\ldots\) designant numeros primos formae \(6m+1\) et \(q\), \(\overset{1}{q}\), \(\ldots\) numeros primos formae \(6r-1\), summa \(\sum\cos\frac{2m\varkappa^{3}\pi}{R}\), per hoc theorema in productum tot summarum diffinditur, quot \(R\) factores habet inter se primos, scilicet
\[\begin{aligned} &\sum\cos\frac{2m\varkappa^{3}\pi}{R}=\sum\cos\frac{2ma\varkappa^{3}\pi}{2^{\alpha}}\cdot\sum\cos\frac{2mb\varkappa^{3}\pi}{3^{\beta}}\cdot\sum\cos\frac{2mc\varkappa^{3}\pi}{p^{\gamma}}\cdot\sum\cos\frac{2mc^{1}\varkappa^{3}\pi}{\overset{1}{p}^{\gamma'}}\ldots\\ &\ldots\sum\cos\frac{2md\varkappa^{3}\pi}{q^{\delta}}\cdot\sum\cos\frac{2md^{1}\varkappa^{3}\pi}{\overset{1}{q}^{\delta'}}\ldots; \end{aligned}\tag*{11.}\]
in qua formula brevitatis causa scriptum est \(\left(\frac{R}{2^{\alpha}}\right)^{2}=a\), \(\left(\frac{R}{3^{\beta}}\right)^{2}=b\), \(\left(\frac{R}{p^{\gamma}}\right)^{2}=c\), etc. easque summas singulas, quarum moduli sunt numerorum primorum potestates, supra invenimus. Indoles igitur summae \(\sum\cos\frac{2m\varkappa^{3}\pi}{R}\) maxime a residuis pendet quae factorum primorum numeri \(R\) exponentes, \(\alpha\), \(\beta\), \(\gamma\), \(\overset{1}{\gamma}\), \(\ldots\) \(\delta\), \(\overset{1}{\delta}\), \(\ldots\) dant modulo 3. Nam si quis numerorum \(\alpha\), \(\beta\), \(\delta\), \(\overset{1}{\delta}\), \(\ldots\) habet formam \(3r+1\), semper est \(\sum\cos\frac{2m\varkappa^{3}\pi}{R}=0\); si vero exponentium \(\alpha\), \(\beta\), \(\gamma\), \(\overset{1}{\gamma}\), \(\ldots\) \(\delta\), \(\overset{1}{\delta}\), \(\ldots\) nullus habet formam \(3r+1\), haec summa aequatur numero integro \(C\), numeri \(R\) divisori, cui, si \(\beta=3r+2\), praeterae\Sic{43} adjicendus\Sic{44} est factor \(1+2\cos\frac{2m\pi}{9}\); deniqne\Sic{45} si qui numerorum \(\gamma\), \(\overset{1}{\gamma}\), \(\ldots\) habent formam \(3r+1\), exempli causa ipsi duo numeri \(\gamma\) et \(\overset{1}{\gamma}\), haec summa numero illi integro \(C\) aequatur, multiplicato per summas \(\sum\cos\frac{2m\varkappa^{3}\pi}{\overset{1}{p}}\cdot\sum\cos\frac{2m\varkappa^{3}\pi}{p}\). Posito \(R=42375500\Sic{46}=2^{2}\cdot 3^{3}\cdot 5^{3}\cdot 7^{4}\cdot 13\), est:
\[\sum\cos\frac{2m\varkappa^{3}\pi}{R}=22050\sum\cos\frac{6m\varkappa^{3}\pi}{7}\cdot\sum\cos\frac{4m\varkappa^{3}\pi}{13};\]
posito \(R=1000=2^{3}\cdot 5^{3}\) est
\[\sum\cos\frac{2m\varkappa^{3}\pi}{1000}=100.\]

\Head{\SecMark{3-s3}{§ 3}§. 3.}
Notissimum est signum \(\left(\frac{m}{p}\right)\) a Cl. \Name{Legendre} residuis quadraticis adhibitum, et propter eximiam elegantiam, quam formulae describendae ideo accipiunt, postea ab omnibus fere geometris receptum, quod statuitur \(=+1\) vel \(=-1\), prout \(m\) est residuum vel nonresiduum quadraticum numeri primi \(p\). Idem signum etiam residuis cubicis maximam utilitatem affert; pro iis vero \(\left(\frac{m}{p}\right)\) non \NFolio{K17}{349}radici quadraticae, sed radici cubicae unitatis aequale statuendum est, ita ut sit \(\left(\frac{m}{p}\right)=1\), si \(m\) est residuum cubicum, sive si \(m\) est aliquis numerorum \(\alpha\), \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\); porro sit \(\left(\frac{m}{p}\right)=\frac{-1+\sqrt{-3}}{2}\), si \(m\) est aliquis numerorum \(\beta\), \(\beta_{1}\), \(\beta_{2}\), \(\ldots\); denique sit \(\left(\frac{m}{p}\right)=\frac{-1-\sqrt{-3}}{2}\), si \(m\) est inter numeros \(\gamma\), \(\gamma_{1}\), \(\gamma_{2}\), \(\ldots\) Haec significationis amplificatio Clo. \Name{Jacobi} debetur, qui in literis de circuli sectionibus earumque applicationibus ad doctrinam numerorum, regiae litterarum academiae Berolinensi mense octobri anni 1837 traditis, hujus signi ope residuorum cubicorum legem reciprocitatis forma simplicissima exhibuit. Pro hoc signo valent aequationes fundamentales:
\[\left(\frac{m}{p}\right)\cdot\left(\frac{n}{p}\right)=\left(\frac{mn}{p}\right),\quad \left(\frac{p-m}{p}\right)=\left(\frac{m}{p}\right),\quad \left(\frac{m+\varkappa p}{p}\right)=\left(\frac{m}{p}\right);\tag*{12.}\]
casu quo \(m=\varkappa p\) est multiplum numeri \(p\), signo \(\left(\frac{m}{p}\right)\) valorem zero tribuimus. Jam nobis problema, cui disquisitiones ulteriores maxime innituntur, solvendum proponimus:

\emph{Data summa seriei}
\[\varphi(v)=A_{1}\cos v+A_{2}\cos 2v+A_{3}\cos 3v+A_{4}\cos 4v+\ldots\]
\emph{invenire hujus seriei summam:}
\[\left(\frac{1}{p}\right)A_{1}+\left(\frac{2}{p}\right)A_{2}+\left(\frac{3}{p}\right)A_{3}+\left(\frac{4}{p}\right)A_{4}+\ldots\]

Quem in finem consideremus summam \(\sum\left(\frac{m\varkappa}{p}\right)^{2}\cos\frac{2m\varkappa\pi}{p}\) pro \(\varkappa=0\), 1, 2, \(\ldots\) \((p-1)\), quae, casibus, quibus \(m\varkappa\) ad seriem numerorum \(\alpha\) vel \(\beta\) vel \(\gamma\) pertinet, separatis, in has tres dilabitur:
\[\sum\left(\frac{m\varkappa}{p}\right)^{2}\cos\frac{2m\varkappa\pi}{p}=\sum\cos\frac{2\alpha\pi}{p}+\frac{-1-\sqrt{-3}}{2}\sum\cos\frac{2\beta\pi}{p}+\frac{-1+\sqrt{-3}}{2}\sum\cos\frac{2\gamma\pi}{p}.\]
Dehinc radicem cubicam unitatis \(\frac{-1+\sqrt{-3}}{2}\) nos ubique litera \(h\) designabimus, unde sequitur ut alteri radici imaginariae \(\frac{-1-\sqrt{-3}}{2}\) signum \(h^{2}\) tribuendum sit. Summas singulas, quas haec formula continet, supra literis \(y_{1}\), \(y_{2}\), \(y_{3}\) designavimus, earumque loco has novas \(z_{1}=1+3y_{1}\), \(z_{2}=1+3y_{2}\), \(z_{3}=1+3y_{3}\) substituimus, quibus signis adhibitis haec formula simpliciorem formam accipit:
\[3\sum\left(\frac{m\varkappa}{p}\right)^{2}\cos\frac{2m\varkappa\pi}{p}=z_{1}+h^{2}z_{2}+hz_{3},\tag*{13.}\] \NFolio{K17}{350}quia \(\left(\frac{m\varkappa}{p}\right)^{2}=\left(\frac{m}{p}\right)^{2}\cdot\left(\frac{\varkappa}{p}\right)^{2}\) et \(\left(\frac{m}{p}\right)^{3}=1\); multiplicando per \(\left(\frac{m}{p}\right)\) habemus
\[\EqKey{or-eq-42-14}3\sum\left(\frac{\varkappa}{p}\right)^{2}\cos\frac{2m\varkappa\pi}{p}=\left(\frac{m}{p}\right)(z_{1}+h^{2}z_{2}+hz_{3});\quad \varkappa=0,1,2,\ldots(p-1).\tag*{14.}\]
Hujus summae termini bini, ab initio et a fine aeque distantes, aequales sunt, quibus binis in unum conjunctis, est
\[\EqKey{or-eq-42-15}6\sum\left(\frac{\varkappa}{p}\right)^{2}\cos\frac{2m\varkappa\pi}{p}=\left(\frac{m}{p}\right)(z_{1}+h^{2}z_{2}+hz_{3});\quad \varkappa=0,1,2,\ldots\frac{1}{2}(p-1).\tag*{15.}\]

Jam si in aequatione
\[\varphi(v)=A_{1}\cos v+A_{2}\cos 2v+A_{3}\cos 3v+A_{4}\cos 4v\Sic{47},\]
quae intra limites \(v=0\) et \(v=2\pi\) valere debet, \(v=\frac{2\varkappa\pi}{p}\) ponitur, per \(3\cdot\left(\frac{\varkappa}{p}\right)^{2}\) multiplicatur et summae formantur pro \(\varkappa=1\), 2, 3, \(\ldots\) \(p-1\), per formulam \Go{or-eq-42-14}{(14.)} fit
\[3\sum\left(\frac{\varkappa}{p}\right)^{2}\varphi\left(\frac{2\varkappa\pi}{p}\right)=(z_{1}+h^{2}z_{2}+hz_{3})\left(\left(\frac{1}{p}\right)A_{1}+\left(\frac{2}{p}\right)A_{2}+\left(\frac{3}{p}\right)A_{3}+\ldots\right)\tag*{16.}\]
pro \(\varkappa=1\), 2, 3, 4, \(\ldots\) \((p-1)\). Simili modo, si aequatio
\[\varphi(v)=A\Sic{48}\cos v+A_{2}\cos 2v+A_{3}\cos 3v+\ldots\]
intra limites \(v=0\) et \(v=\pi\) valet, ex formula \Go{or-eq-42-15}{(15.)} deducitur
\[\EqKey{or-eq-43-17}6\sum\left(\frac{\varkappa}{p}\right)^{2}\varphi\left(\frac{2\varkappa\pi}{p}\right)=(z_{1}+h^{2}z_{2}+hz_{3})\left(\left(\frac{1}{p}\right)A_{1}+\left(\frac{2}{p}\right)A_{2}+\left(\frac{3}{p}\right)A_{3}+\ldots\right)\tag*{17.}\]
pro \(\varkappa=1\), 2, 3, \(\ldots\) \(\frac{1}{2}(p-1)\), eaeque formulae (16. et 17.) problematis propositi solutionem continent.

\Head{\SecMark{3-s4}{§ 4}§. 4.}
Formularum generalium usum exemplis nonnullis illustraturi primum faciamus
\[\varphi(v)=\cos v+\frac{\cos 3v}{3^{2}}+\frac{\cos 5v}{5^{2}}+\ldots,\]
cujus seriei summa intra limites \(v=0\) et \(v=\pi\) est \(\varphi(v)=-\frac{1}{4}\pi v+\frac{1}{8}\pi^{2}\), quibus in formula \Go{or-eq-43-17}{(17.)} substitutis, est
\[6\sum\left(\frac{\varkappa}{p}\right)^{2}\left(\frac{\pi^{2}}{8}-\frac{\pi^{2}\varkappa}{2p}\right)=(z_{1}+h^{2}z_{2}+hz_{3})\left(\left(\frac{1}{p}\right)+\left(\frac{3}{p}\right)\frac{1}{3^{2}}+\left(\frac{5}{p}\right)\frac{1}{5^{2}}+\ldots\right)\]
pro \(\varkappa=0\), 1, 2, 3, \(\ldots\) \(\frac{1}{2}(p-1)\). Separatis casibus, quibus \(\left(\frac{\varkappa}{p}\right)=1\), \(\left(\frac{\varkappa}{p}\right)=h\) et \(\left(\frac{\varkappa}{p}\right)=h^{2}\), fit:
\[\EqKey{or-eq-45-18}-\frac{3\pi^{2}}{p}\left(\sum\alpha+h^{2}\sum\beta+h\sum\gamma\right)=(z_{1}+h^{2}z_{2}+hz_{3})\left(\left(\frac{1}{p}\right)+\left(\frac{3}{p}\right)\frac{1}{3^{2}}+\left(\frac{5}{p}\right)\frac{1}{5^{2}}+\ldots\right)\tag*{18.}\] \NFolio{K17}{351}signaque summarum ad omnes valores numerorum \(\alpha\), \(\beta\), \(\gamma\), minores quam \(\frac{1}{2}p\) extendenda sunt. Simili modo etiam haec series infinita in tres series singulas dilabitur. Posito enim
\[\sum\frac{1}{\alpha^{2}}=A,\quad \sum\frac{1}{\beta^{2}}=B,\quad \sum\frac{1}{\gamma^{2}}=C,\]
ubi summarum signa ad omnes valores impares numerorum \(\alpha\), \(\beta\), \(\gamma\) in infinitum sunt extendenda, fit
\[\left(\frac{1}{p}\right)+\left(\frac{3}{p}\right)\frac{1}{3^{2}}+\left(\frac{5}{p}\right)\frac{1}{5^{2}}+\ldots=A+hB+h^{2}C,\]
ideoque est
\[\EqKey{or-eq-45-19}\frac{-3\pi^{2}}{p}\left(\sum\alpha+h^{2}\sum\beta+h\sum\gamma\right)=(z\Sic{49}+h^{2}z_{2}+hz^{3}\Sic{50})(A+hB+h^{2}C).\tag*{19.}\]

Formulae quae sequuntur multo simpliciores fiunt, si loco ipsarum summarum \(\sum\alpha\), \(\sum\beta\), \(\sum\gamma\) earum differentiis a valore medio arithmetico utimur, quas literis \(m_{1}\), \(m_{2}\) et \(m_{3}\) designabimus. Ponimus igitur
\Wide{\small}{3pt}{\[\frac{1}{3}\left(\sum\beta+\sum\gamma-2\sum\alpha\right)=m_{1},\quad \frac{1}{3}\left(\sum\alpha+\sum\gamma-2\sum\beta\right)=m_{2},\quad \frac{1}{3}\left(\sum\alpha+\sum\beta-2\sum\gamma\right)=m_{3},\]}
sive, quia est \(\sum\alpha+\sum\beta+\sum\gamma=1+2+3+\ldots+\frac{1}{2}(p-1)=\frac{1}{8}(p^{2}-1)\):
\[\frac{1}{24}(p^{2}-1)-\sum\alpha=m_{1},\quad \frac{1}{24}(p^{2}-1)-\sum\beta=m_{2},\quad \frac{1}{24}(p^{2}-1)-\sum\gamma=m_{3}.\]
Numeri \(m_{1}\), \(m_{2}\), \(m_{3}\), quos integros esse patet, ita comparati sunt, ut eorum summa nihilo aequalis sit, sive \(m_{1}+m_{2}+m_{3}=0\), iisque summarum \(\sum\alpha\), \(\sum\beta\), \(\sum\gamma\) loco substitutis, formula \Go{or-eq-45-19}{(19.)} hanc formam accipit:
\[\EqKey{or-eq-46-20}\frac{3\pi^{2}}{p}(m_{1}+h^{2}m_{2}+hm_{3})=(z_{1}+h^{2}z_{2}+hz_{3})(A+hB+h^{2}C).\tag*{20.}\]
Quia \(h\) est forma imaginaria, haec aequatio duas reales complectitur, quibus, si adduntur aequationes \(m_{1}+m_{2}+m_{3}=0\), \(A+B+C=\frac{\pi^{2}(p^{2}-1)}{8p^{2}}\) et \(z_{1}+z_{2}+z_{3}=0\), hae aequationes reales triplici modo exhiberi possunt, prout \(m_{1}\), \(m_{2}\), \(m_{3}\), vel \(A\), \(B\), \(C\), vel \(z_{1}\), \(z_{2}\), \(z_{3}\) pro incognitis habentur. Inde prodeunt aequationes elegantes:
\[\EqKey{or-eq-46-21}\left\{\begin{aligned} &\frac{3\pi^{2}}{p}m_{1}=Az_{1}+Bz_{2}+Cz_{3},\\ &\frac{3\pi^{2}}{p}m_{2}=Az_{2}+Bz_{3}+Cz_{1},\\ &\frac{3\pi^{2}}{p}m_{3}=Az_{3}+Bz_{1}+Cz_{2}, \end{aligned}\right.\tag*{21.}\]
\NFolio{K17}{352}\[\left\{\begin{aligned} &A=\frac{\pi^{2}(p^{2}-1)}{24p^{2}}+\frac{\pi^{2}}{3p^{2}}(m_{1}z_{1}+m_{2}z_{2}+m_{3}z_{3}),\\ &B=\frac{\pi^{2}(p^{2}-1)}{24p^{2}}+\frac{\pi^{2}}{3p^{2}}(m_{1}z_{2}+m_{2}z_{3}+m_{3}z_{1}),\\ &C=\frac{\pi^{2}(p^{2}-1)}{24p^{2}}+\frac{\pi^{2}}{3p^{2}}(m_{1}z_{3}+m_{2}z_{1}+m_{3}z_{2}), \end{aligned}\right.\tag*{22.}\]
\[\EqKey{or-eq-46-23}\left\{\begin{aligned} &z_{1}=\frac{2p^{2}(Am_{1}+Bm_{3}+Cm_{2})}{\pi^{2}(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})}=\frac{-2p((A-B)m_{3}+(A-C)m_{2})}{\pi(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})}\Sic{51},\\ &z_{2}=\frac{2p^{2}(Am_{2}+Bm_{1}+Cm_{3})}{\pi^{2}(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})}=\frac{-2p((A-B)m_{1}+(A-C)m_{3})}{\pi(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})}\Sic{52},\\ &z_{3}=\frac{2p^{2}(Am_{3}+Bm_{2}+Cm_{1})}{\pi^{2}(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})}=\frac{-2p((A-B)m_{2}+(A-C)m_{1})}{\pi(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})}\Sic{53}. \end{aligned}\right.\tag*{23.}\]
His etiam differentias binarum quantitatum \(z_{1}\), \(z_{2}\) et \(z_{3}\) adjungimus, quae consilio nostro inservient:
\[\EqKey{or-eq-46-24}\left\{\begin{aligned} &z_{1}-z_{2}=\frac{2p^{2}((A-2B+C)m_{1}-(A-2C+B)m_{2})}{\pi^{2}(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})},\\ &z_{2}-z_{3}=\frac{2p^{2}((A-2B+C)m_{2}-(A-2C+B)m_{3})}{\pi^{2}(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})},\\ &z_{3}-z_{1}=\frac{2p^{2}((A-2B+C)m_{3}-(A-2C+B)m_{1})}{\pi^{2}(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})}. \end{aligned}\right.\tag*{24.}\]

Jam si praeter numeros \(m_{1}\), \(m_{2}\), \(m_{3}\), etiam series infinitae \(A\), \(B\), \(C\) cognitae essent, per aequationes \Go{or-eq-46-23}{(23.)} valores quantitatum \(z_{1}\), \(z_{2}\), \(z_{3}\) accurate determinari possent; in quaestione vero praesenti sufficit cognovisse \(A-B\), \(A-C\), \(A-2B+C\), \(A-2C+B\) omnes esse positivos, quod inde sequitur ut sit \(A=1+\frac{1}{\alpha_{1}^{2}}+\frac{1}{\alpha_{2}^{2}}+\ldots\), ergo \(A>1\) et \(A+B+C<\frac{1}{8}\pi^{2}<\frac{5}{4}\), itaque \(B+C<\frac{1}{4}\), nec non \(B<\frac{1}{4}\), et \(C<\frac{1}{4}\). Numerorum \(m_{1}\), \(m_{2}\), \(m_{3}\), quorum summa est nihilo aequalis, unus est absolute maximus, reliqui duo minores eadem signa habent, opposita signo maximi. Ponamus primo, \(m_{1}\) esse numerum maximum, eumque positivum, unde \(m_{2}\) et \(m_{3}\) minores et negativi, hinc per aequationes \Go{or-eq-46-23}{(23.)} et \Go{or-eq-46-24}{(24.)} est \(z_{1}\) positivum, \(z_{1}-z_{2}\) positivum et \(z_{1}-z_{3}\) positivum, itaque \(z_{1}\) est aequationis illius cubicae radix maxima positiva, quae intra limites \(+2\sqrt{p}\) et \(+\sqrt{p}\) sita est. Simili modo, si \(m_{1}\) est numerus absolute maximus, sed negativus, \(m_{2}\) et \(m_{3}\) erunt positivi, et per aequationes \Go{or-eq-46-23}{(23.)} et \Go{or-eq-46-24}{(24.)} \(z_{1}\), \(z_{1}-z_{2}\), \(z_{1}-z_{3}\) omnes erunt negativi; unde concluditur \(z_{1}\) esse radicem minimam aequationis cubicae, quae intra limites \(-\sqrt{p}\) et \(-2\sqrt{p}\) sita est. Pro numero absolute maximo \(m_{2}\) habemus eodem modo, si \(m_{2}\) est positivus, \(z_{2}\) intra limites \(+2\sqrt{p}\) et \(+\sqrt{p}\), si vero \(m_{2}\) est negativus, \(z_{2}\) intra limites \NFolio{K17}{353}\(-\sqrt{p}\) et \(-2\sqrt{p}\); denique pro numero absolute maximo \(m_{3}\) est \(z_{3}\) intra limites \(+2\sqrt{p}\) et \(\sqrt{p}\), si \(m_{3}\) est positivus, et \(z_{3}\) intra limites \(-\sqrt{p}\) et \(-2\sqrt{p}\), si \(m_{3}\) est negativus. Semper igitur una radicum \(z_{1}\), \(z_{2}\), \(z_{3}\) omnino determinata est per numeros \(m_{1}\), \(m_{2}\), \(m_{3}\) et quia per unam radicem reliquae rationaliter expressae sunt, omnes jam determinatae sunt. Ceterum notandum est, ad reliquarum duarum radicum limites definiendos non opus esse aequationibus \Go{or-eq-29-3}{(3.)}, sed hanc quaestionem facillime per aequationem \Go{or-eq-29-5}{(5.)} absolvi. In universum enim sex modi dantur quibus singulae tres radices \(z_{1}\), \(z_{2}\), \(z_{3}\) ad tria intervalla \(-2\sqrt{p}\) et \(-\sqrt{p}\), \(-\sqrt{p}\) et \(+\sqrt{p}\), \(+\sqrt{p}\) et \(+2\sqrt{p}\) pertinere possunt. Quum vero per aequationem \Go{or-eq-29-5}{(5.)} \((z_{1}-z_{2})(z_{2}-z_{3})(z_{3}-z_{1})=27pu\) sit, et \(u\) numerus positivus, haec intervalla, quae singulis radicibus respondent, ita eligi debent, ut \((z_{1}-z_{2})(z_{2}-z_{3})(z_{3}-z_{1})\) sit quantitas positiva, unde fit ut tres casus rejiciendi sint, et soli tres sequentes locum habere possint:
\[\begin{aligned} &z_{1}\text{ intra lim. }-2\sqrt{p}\text{ et }-\sqrt{p},&&z_{2}\text{ intra lim. }-\sqrt{p}\text{ et }+\sqrt{p},&&z_{3}\text{ intra lim. }+\sqrt{p}\text{ et }+2\sqrt{p},\\ &z_{1}\text{ intra lim. }-\sqrt{p}\text{ et }+\sqrt{p},&&z_{2}\text{ intra lim. }+\sqrt{p}\text{ et }+2\sqrt{p},&&z_{3}\text{ intra lim. }-2\sqrt{p}\text{ et }-\sqrt{p},\\ &z_{1}\text{ intra lim. }+\sqrt{p}\text{ et }+2\sqrt{p},&&z_{2}\text{ intra lim. }-2\sqrt{p}\text{ et }-\sqrt{p},&&z_{3}\text{ intra lim. }-\sqrt{p}\text{ et }+\sqrt{p}. \end{aligned}\]

Hoc modo aequationis illius radices singulae accurate determinatae sunt; sed haec problematis solutio non ea est, quae peritis ab omni parte satisfacere possit; nam hoc desideratur, ut ex ispsius\Sic{54} numeri primi \(p\) indole dijudicari possit, ad quae intervalla radices \(z_{1}\), \(z_{2}\), \(z_{3}\) referendae sint, neque vero ex indole numerorum \(m_{1}\), \(m_{2}\), \(m_{3}\), qui pro dato numero \(p\) non sine labore computantur. Hunc calculum numerorum \(m_{1}\), \(m_{2}\), \(m_{3}\), pro omnibus numeris primis formae \(6n+1\) usque ad 499, ope tabularum canonis arithmetici a Clo. \Name{Jacobi} editi perfecimus et per methodum modo traditam ex iis invenimus esse I°, \(z_{1}\) intra limites \(-2\sqrt{p}\) et \(-\sqrt{p}\) pro numeris primis \(p=97\), 139, 151, 199, 211, 331, 433. II°, \(z_{1}\) intra limites \(-\sqrt{p}\) et \(+\sqrt{p}\) pro numeris primis \(p=13\), 19, 37, 61, 109, 157, 193, 241, 283, 367, 373, 379, 397, 487. III°, \(z_{1}\) intra limites \(+\sqrt{p}\) et \(+2\sqrt{p}\) pro numeris primis \(p=7\), 31, 43, 67, 73, 79, 103, 127, 163, 181, 223, 229, 271, 277, 307, 313, 337, 349, 409, 421, 439, 457, 463, 499. Omnes numeri primi, formae \(6n+1\), talimodo in tres classes dividuntur, atque ex 45 numeris primis infra 500 ad classem primam pertinent 7, ad classem secundam 14, ed\Sic{55} ad classem tertiam 24, quorum numerorum ratio proxime exprimitur per \(1:2:3\); nec improbabile est, eandem rationem etiam pro majore numero semper servatum iri. Quum doctrinae numerorum historia multis exemplis doceat, veritates arithmeticas per inductionem inventas et tum demum demonstratas esse, nos talem inductionem pro his tribus classibus numerorum primorum dignoscendis multis modis tentavimus, sed hactenus frustra \NFolio{K17}{354}criterium quaesivimus, quo alicujus classis numeri a reliquis numeris primis formae \(6n+1\) discerni possint.

\Head{\SecMark{3-s5}{§ 5}§. 5.}
Ex aequationibus supra allatis (20--23) etiam numerorum \(m_{1}\), \(m_{2}\), \(m_{3}\), et serierum infinitarum \(A\), \(B\), \(C\) proprietates nonnullas deducemus. Trium aequationum \Go{or-eq-46-21}{(21.)} quadrata addita, adhibitis aequationibus \(z_{1}^{2}+z_{2}^{2}+z_{3}^{2}=6p\) et \(z_{1}z_{2}+z_{2}z_{3}+z_{3}z_{1}=-3p\), dant
\[\frac{3\pi^{4}}{2p^{3}}(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})=A^{2}+B^{2}+C^{2}-AB-BC-CA.\tag*{25.}\]
Quantitas \(A^{2}+B^{2}+C^{2}-AB-BC-CA\), quam breviter litera \(\delta\) designabimus, limitibus arctis circumscripta est, quos facillime per repraesentationem hujus quantitatis \(\delta\) in forma producti infiniti invenimus. Quem in finem litera \(r\) designamus omnes numeros primos impares, qui sunt residua cubica numeri \(p\), et litera \(n\) omnes numeros primos impares, qui sunt nonresidua cubica ejusdem numeri \(p\). Inde, per principia, quae jam summus \Name{Eulerus} in introductione in analysin infinitorum exposuit, concluditur
\[\begin{aligned} &\prod\frac{1}{1-\frac{1}{r^{2}}}\prod\frac{1}{1-\left(\frac{n}{p}\right)\frac{1}{n^{2}}}=1+\left(\frac{3}{p}\right)\frac{1}{3^{2}}+\left(\frac{5}{p}\right)\frac{1}{5^{2}}+\left(\frac{7}{p}\right)\frac{1}{7^{2}}+\ldots,\\ &\prod\frac{1}{1-\frac{1}{r^{2}}}\prod\frac{1}{1-\left(\frac{n}{p}\right)^{2}\frac{1}{n^{2}}}=1+\left(\frac{3}{p}\right)^{2}\frac{1}{3^{2}}+\left(\frac{5}{p}\right)^{2}\frac{1}{5^{2}}+\left(\frac{7}{p}\right)^{2}\frac{1}{7^{2}}+\ldots \end{aligned}\]
Harum serierum altera est \(A+hB+h^{2}C\), altera \(A+h^{2}B+hC\), earumque productum est \(\delta\); itaque, duabus iis formulis inter se multiplicatis, habemus
\[\prod\frac{1}{1-\frac{2}{r^{2}}+\frac{1}{r^{4}}}\prod\frac{1}{1-\frac{1}{n^{2}}+\frac{1}{n^{4}}}\Sic{56}=\delta.\]
Praeterea est
\[\begin{aligned} &\prod\frac{1}{1-\frac{1}{r^{2}}}\prod\frac{1}{1-\frac{1}{n^{2}}}=1+\frac{1}{3^{2}}+\frac{1}{5^{2}}+\frac{1}{7^{2}}+\ldots=\frac{\pi^{2}}{8}\left(1-\frac{1}{p^{2}}\right),\\ &\prod\frac{1}{1-\frac{1}{r^{6}}}\prod\frac{1}{1-\frac{1}{n^{6}}}=1+\frac{1}{3^{6}}+\frac{1}{5^{6}}+\frac{1}{7^{6}}+\ldots=\frac{\pi^{6}}{960}\left(1-\frac{1}{p^{6}}\right), \end{aligned}\]
earumque aequationum altera per alteram divisa:
\[\prod\frac{1}{1+\frac{1}{r^{2}}+\frac{1}{r^{4}}}\prod\frac{1}{1+\frac{1}{n^{2}}+\frac{1}{n^{4}}}=\frac{\pi^{4}}{120}\left(1+\frac{1}{p^{2}}+\frac{1}{p^{4}}\right).\] \NFolio{K17}{355}Per hanc aequationem nonresidua ex repraesentatione quantitatis \(\delta\) tolli possunt, unde provenit
\[\delta=\frac{\pi^{4}}{120}\left(1+\frac{1}{p^{2}}+\frac{1}{p^{4}}\right)\prod\left(\frac{1+\frac{1}{r^{2}}+\frac{1}{r^{4}}}{1-\frac{2}{r^{2}}+\frac{1}{r^{4}}}\right);\tag*{26.}\]
simili modo \(\delta\) per nonresidua \(n\) exprimitur
\[\delta=\frac{\pi^{4}}{64}\left(1-\frac{1}{p^{2}}\right)^{2}\prod\left(\frac{1-\frac{2}{n^{2}}+\frac{1}{n^{4}}}{1+\frac{1}{n^{2}}+\frac{1}{n^{4}}}\right).\tag*{27.}\]
Horum productorum infinitorum alterum est majus unitate, alterum minus unitate; qua de causa est \(\delta>\frac{\pi^{4}}{120}\left(1+\frac{1}{p^{2}}+\frac{1}{p^{4}}\right)>\frac{\pi^{4}}{120}\), et \(\delta<\frac{\pi^{4}}{64}\left(1-\frac{1}{p^{2}}\right)^{2}<\frac{\pi^{4}}{64}\); limites igitur, intra quos \(\delta\) continetur, sunt \(\frac{\pi^{4}}{120}\) et \(\frac{\pi^{4}}{64}\), et limites summae quadratorum \(m_{1}^{2}+m_{2}^{2}+m_{3}^{2}\) sunt
\[\EqKey{or-eq-50-28}m_{1}^{2}+m_{2}^{2}+m_{3}^{2}>\frac{p^{3}}{180},\quad m_{1}^{2}+m_{2}^{2}+m_{3}^{2}<\frac{p^{3}}{96}.\tag*{28.}\]

Hinc facile deducuntur limites, quos maximus numerorum \(m_{1}\), \(m_{2}\), \(m_{3}\), quem \(m_{1}\) esse accipimus, excedere nequit. Est enim \(m_{1}+m_{2}+m_{3}=0\), itaque \(m_{1}^{2}+m_{2}^{2}+m_{3}^{2}=2(m_{1}^{2}+m_{1}m_{2}+m_{2}^{2})\); porro \(m_{2}\) habet signum contrarium signo numeri \(m_{1}\), qua re \(m_{1}m_{2}\) est negativum; nec non est \(m_{1}m_{2}+m_{2}^{2}=-m_{2}m_{3}\) quantitas negativa, unde sequitur ut sit \(m_{1}^{2}+m_{2}^{2}+m_{3}^{2}<2m_{1}^{2}\); valorem autem minimum formula \(m_{1}^{2}+m_{1}m_{2}+m_{2}^{2}\) obtinet pro \(m_{2}=-\frac{1}{2}m_{1}\), unde habemus \(m_{1}^{2}+m_{2}^{2}+m_{3}^{2}>\frac{3}{2}m_{1}^{2}\). Quibus cum formulis \Go{or-eq-50-28}{(28.)} comparatis, est
\[\begin{aligned} &2m_{1}^{2}>\frac{p^{3}}{180}\text{ et }\frac{3}{2}m_{1}^{2}<\frac{p^{3}}{96},\\ &\pm m_{1}>\frac{p\sqrt{p}}{6\sqrt{10}}\text{ et }\pm m_{1}<\frac{p\sqrt{p}}{12}. \end{aligned}\]

\Head{\SecMark{3-s6}{§ 6}§. 6.}
Series \(A\), \(B\), \(C\) hoc proprium habent, ut aequationis cubicae radices sint, cujus coëfficientes, si radices \(A\), \(B\) et \(C\) per \(\frac{p^{2}}{\pi^{2}}\) multiplicatae accipiuntur, omnes sunt numeri integri. Formam autem simplicissimam haec aequatio habet, si quantitates
\[\frac{p^{2}}{\pi^{2}}A-\frac{p^{2}-1}{24}=\xi_{1},\quad \frac{p^{2}}{\pi^{2}}B-\frac{p^{2}-1}{24}=\xi_{2},\quad \frac{p^{2}}{\pi^{2}}C-\frac{p^{2}-1}{24}=\xi_{3}\]
pro radicibus accipiuntur, quarum summa est nihilo aequalis. Aequationem \NFolio{K17}{356}quaesitam ex formula \Go{or-eq-46-20}{(20.)} deducemus, lemmatis hujus facile demonstrandi auxilio:

Si \(a\), \(b\), \(c\) quantitates quascunque designant, quarum summa est nihilo aequalis, et \(h\) est radix imaginaria aequationis \(h^{3}=1\), est
\[\begin{aligned} &(a+h^{2}b+hc)^{3}=\frac{1}{2}\cdot 27abc+\frac{1}{2}\cdot 3\sqrt{-3}(a-b)(b-c)(c-a),\\ &(a+h^{2}b+hc)(a+hb+h^{2}c)=-3(ab+bc+ca). \end{aligned}\]

Formula \Go{or-eq-46-20}{(20.)}, si loco quantitatum \(A\), \(B\) et \(C\) novae \(\xi_{1}\), \(\xi_{2}\) et \(\xi_{3}\) introducuntur, hanc formam accipit:
\[3p(m_{1}+h^{2}m_{2}+hm_{3})=(z_{1}+h^{2}z_{2}+hz_{3})(\xi_{1}+h\xi_{2}+h^{2}\xi_{3}),\]
et utraque parte per \((z_{1}+hz_{2}+h^{2}z_{3})\) multiplicata, fit
\[\EqKey{or-eq-55-29}(z_{1}+hz_{2}+h^{2}z_{3})(m_{1}+h^{2}m_{2}+hm_{3})=3(\xi_{1}+h\xi_{2}+h^{2}\xi_{3}).\tag*{29.}\]
Mutato \(h\) in \(h^{2}\), unde \(h^{2}\) mutatur in \(h^{4}=h\), haec aequatio cum priori multiplicata dat
\[p(m_{1}m_{2}+m_{2}m_{3}+m_{3}m_{1})=\xi_{1}\xi_{2}+\xi_{2}\xi_{3}+\xi_{3}\xi_{1}.\tag*{30.}\]
Porro per lemma supra propositum est
\[\begin{aligned} &(m_{1}+h^{2}m_{2}+hm_{3})^{3}=\frac{1}{2}\cdot 27m_{1}m_{2}m_{3}+\frac{1}{2}\cdot 3\sqrt{-3}(m_{1}-m_{2})(m_{2}-m_{3})(m_{3}-m_{1}),\\ &(\xi_{1}+h\xi_{2}+h^{2}\xi_{3})^{3}=\frac{1}{2}\cdot 27\xi_{1}\xi_{2}\xi_{3}-\frac{1}{2}\cdot 3\sqrt{-3}(\xi_{1}-\xi_{2})(\xi_{2}-\xi_{3})(\xi_{3}-\xi_{1}),\\ &(z_{1}+hz_{2}+h^{2}z_{3})^{3}=\frac{1}{2}\cdot 27p(t-3u\sqrt{-3}), \end{aligned}\]
unde aequationis \Go{or-eq-55-29}{(29.)} utraque parte ad tertiam potestatem elevata, efficitur
\[\begin{aligned} &\frac{1}{2}p(t-3u\sqrt{-3})\left(\frac{1}{2}\cdot 27m_{1}m_{2}m_{3}+\frac{1}{2}\cdot 3\sqrt{-3}(m_{1}-m_{2})(m_{2}-m_{3})(m_{3}-m_{1})\right)\\ &=\frac{1}{2}.27\xi_{1}\xi_{2}\xi_{3}-\frac{1}{2}\cdot 3\sqrt{-3}(\xi_{1}-\xi_{2})(\xi_{2}-\xi_{3})(\xi_{3}-\xi_{1}); \end{aligned}\]
quae aequatio, partibus realibus et imaginariis separatis, in has duas dilabitur:
\[\begin{aligned} \xi_{1}\xi_{2}\xi_{3}&=\frac{1}{2}p\left(tm_{1}m_{2}m_{3}+u(m_{1}-m_{2})(m_{2}-m_{3})(m_{3}-m_{1})\right),\\ (\xi_{1}-\xi_{2})(\xi_{2}-\xi_{3})(\xi_{3}-\xi_{1})&=\frac{1}{2}p\left(27um_{1}m_{2}m_{3}-t(m_{1}-m_{2})(m_{2}-m_{3})(m_{3}-m_{1})\right). \end{aligned}\]
Quantitatibus \(\xi_{1}+\xi_{2}+\xi_{3}\), \(\xi_{1}\xi_{2}+\xi_{2}\xi_{3}+\xi_{3}\xi_{1}\), \(\xi_{1}\xi_{2}\xi_{3}\) inventis, statim formatur aequatio cubica
\[\begin{gathered} x^{3}+p(m_{1}m_{2}+m_{2}m_{3}+m_{3}m_{1})x-\frac{1}{2}p\left(tm_{1}m_{2}m_{3}+u(m_{1}-m_{2})(m_{2}-m_{3})(m_{3}-m_{1})\right)\\ =0, \end{gathered}\tag*{31.}\]
cujus radices sunt \(x=\frac{p^{2}}{\pi^{2}}A-\frac{p^{2}-1}{24}\), \(x=\frac{p^{2}}{\pi^{2}}B-\frac{p^{2}-1}{24}\), \(x=\frac{p^{2}}{\pi^{2}}C-\frac{p^{2}-1}{24}\).

Per formulam generalem \Go{or-eq-43-17}{(17.)} serierum infinitarum \(A\), \(B\) et \(C\) summae notatu dignae iuveniuntur\Sic{57}, statuendo
\[\varphi(v)=\cos 8v+2\cos 16v+3\cos 24v+\ldots+\frac{1}{2}(p-1)\cdot\cos 4(p-1)v,\]
cujus seriei summa est
\[\varphi(v)=\frac{p+1}{4}\cdot\frac{\sin 4pv}{\sin 4v}-\frac{1}{2}\left(\frac{\sin 2(p+1)v}{\sin 4v}\right)^{2},\] \NFolio{K17}{357}quae, posito \(v=\frac{2\varkappa\pi}{p}\), dat
\[\varphi\left(\frac{2\varkappa\pi}{p}\right)=-\frac{1}{8}\sec^{2}\frac{4\varkappa\pi}{p},\]
quibus in formula \Go{or-eq-43-17}{(17.)} substitutis, habemus
\[\begin{gathered} -\frac{3}{4}\sum\left(\frac{\varkappa}{\pi}\Sic{58}\right)^{2}\sec^{2}\frac{4\varkappa\pi}{p}\\ =(z_{1}+h^{2}z_{2}+hz_{3})\left(\left(\frac{1}{p}\right)+\left(\frac{2}{p}\right)\cdot 2+\left(\frac{3}{p}\right)\cdot 3+\ldots+\left(\frac{\frac{1}{2}(p-1)}{p}\right)\frac{1}{2}(p-1)\right); \end{gathered}\]
sejunctis casibus, quibus \(\left(\frac{\varkappa}{p}\right)=1\cdot\left(\frac{\varkappa}{p}\Sic{59}\right)=h\) et \(\left(\frac{\varkappa}{p}\right)=h^{2}\), haec formula hoc modo repraesentari potest:
\[\begin{gathered} -\frac{3}{4}\left(\sum\sec^{2}\frac{4\varkappa\pi}{p}\Sic{60}+h^{2}\sum\sec^{2}\frac{4\varkappa\pi}{p}\Sic{61}+h\sum\sec^{2}\frac{4\varkappa\pi}{p}\Sic{62}\right)\\ =(z_{1}+h^{2}z_{2}+hz_{3})\left(\sum\alpha+h\sum\beta+h^{2}\sum\gamma\right). \end{gathered}\]
Substituto valore formulae \(\sum\alpha+h\sum\beta+h^{2}\sum\gamma\), quem aequatio \Go{or-eq-45-19}{(19.)} praebet, in qua \(h\) mutandum est cum \(h^{2}\), haec formula transit in hanc:
\[\sum\sec^{2}\frac{4\alpha\pi}{p}+h^{2}\sum\sec^{2}\frac{4\beta\pi}{p}+h\sum\sec^{2}\frac{4\gamma\pi}{p}=\frac{4p^{2}}{\pi^{2}}(A+h^{2}B+hC),\]
quae, conjuncta cum aequatione facile demonstranda
\[\sum\sec^{2}\frac{4\alpha\pi}{p}+\sum\sec^{2}\frac{4\beta\pi}{p}+\sum\sec^{2}\frac{4\gamma\pi}{p}=\frac{4p^{2}}{\pi^{2}}(A+B+C),\]
in has aequationes simplices dilabitur:
\[A=\frac{\pi^{2}}{4p^{2}}\sum\sec^{2}\frac{4\alpha\pi}{p},\quad B=\frac{\pi^{2}}{4p^{2}}\sum\sec^{2}\frac{4\beta\pi}{p},\quad C=\frac{\pi^{2}}{4p^{2}}\sum\sec^{2}\frac{4\gamma\pi}{p}.\tag*{32.}\]

\Head{\SecMark{3-s7}{§ 7}§. 7.}
Summae numerorum \(\alpha\), \(\beta\), \(\gamma\), qui minores sunt quam \(\frac{1}{2}p\), scilicet \(\sum\alpha\), \(\sum\beta\), \(\sum\gamma\), si numerus \(p\) magnus est, non sine multo labore computantur; singulae enim \(\frac{1}{2}\Sic{63}(p-1)\) terminis constant. Hic autem per applicationem singularem methodi generalis in \Go{or-3-s3}{§. 3}. expositae, formulas simplices inveniemus, quibus hae summae ad similes summas reducuntur, qui\Sic{64} eos tantum numeros \(\alpha\), \(\beta\) et \(\gamma\) continent, qui sunt minores quam \(\frac{1}{4}p\), qua re hic labor dimidio minuitur. Ad hunc finem adhibemus seriem infinitam
\[\varphi(v)=\cos v+\frac{\cos 2v}{2^{2}}+\frac{\cos 3v}{3^{2}}+\frac{\cos 5v}{5^{2}}+\frac{\cos 6v}{6^{2}}+\ldots,\]
in qua omnes termini desunt, quorum denominatores sunt multipla numeri 4. \NFolio{K17}{358}Cujus seriei summa est:
\[\begin{aligned} &\varphi(v)=\frac{-3\pi v}{8}+\frac{5\pi^{2}}{32},\text{ si }v\text{ est intra limites }0\text{ et }\frac{1}{2}\pi,\\ &\varphi(v)=\frac{-\pi v}{8}+\frac{\pi^{2}}{32},\text{ si }v\text{ est intra limites }\frac{1}{2}\pi\text{ et }\pi; \end{aligned}\]
est igitur
\[\begin{aligned} &\varphi\left(\frac{2\varkappa\pi}{p}\right)=\frac{-3\pi^{2}\varkappa}{4}\Sic{65}+\frac{5\pi^{2}}{32},\text{ si }\varkappa\text{ est intra limites }0\text{ et }\frac{1}{4}p,\\ &\varphi\left(\frac{2\varkappa\pi}{p}\right)=\frac{-\pi^{2}\varkappa}{4}\Sic{66}+\frac{\pi^{2}}{32},\text{ si }\varkappa\text{ est intra limites }\frac{1}{4}p\text{ et }\frac{1}{2}p, \end{aligned}\]
quibus in formula generali \Go{or-eq-43-17}{(17.)} substitutis, habemus
\[\EqKey{or-eq-58-33}\begin{aligned} &6\pi^{2}\sum\left(\frac{\varkappa}{p}\right)^{2}\left(\frac{-3\varkappa}{4p}+\frac{5}{32}\right)+6\pi^{2}\sum\left(\frac{\varkappa}{p}\right)^{2}\left(\frac{-\varkappa}{4p}+\frac{1}{32}\right)+\Sic{67}\\ &=(z_{1}+h^{2}z_{2}+hz_{3})\left(\left(\frac{1}{p}\right)+\left(\frac{2}{p}\right)\frac{1}{2^{2}}+\left(\frac{3}{p}\right)\frac{1}{3^{2}}+\left(\frac{5}{p}\right)\frac{1}{5^{2}}+\ldots\right), \end{aligned}\tag*{33.}\]
in qua formula signum summae alterum ad omnes numeros integros \(\varkappa\) extendendum est, qui intra limites 0 et \(\frac{1}{4}p\), alterum autem ad eos qui intra limites \(\frac{1}{4}p\) et \(\frac{1}{2}p\) jacent. Altera pars hujus aequationis facile in hanc formam redigitur:
\[(z_{1}+h^{2}z_{2}+hz_{3})\left(1+\left(\frac{2}{p}\right)\frac{1}{4}\right)\left(\left(\frac{1}{p}\right)+\left(\frac{3}{p}\right)\frac{1}{3^{2}}+\left(\frac{5}{p}\right)\frac{1}{5^{2}}+\left(\frac{7}{p}\right)\frac{1}{7^{2}}+\ldots\right),\]
quae per formulam \Go{or-eq-45-18}{(18.)} transformatur in hanc:
\[-\frac{3\pi^{2}}{p}\left(1+\left(\frac{2}{p}\right)\frac{1}{4}\right)\left(\sum\alpha+h^{2}\sum\beta+h\sum\gamma\right).\]

Etiam in altera parte formulae \Go{or-eq-58-33}{(33.)} sejungendi sunt valores literae \(\varkappa\), pro quibus \(\left(\frac{\varkappa}{p}\right)=1\), \(\left(\frac{\varkappa}{p}\right)=h\) et \(\left(\frac{\varkappa}{p}\right)=h^{2}\). Quem in finem per characterem \(\sum\nolimits_{1}\alpha\) designamus summam eorum numerorum \(\alpha\), qui sunt minores quam \(\frac{1}{4}p\), et per \(\sum\nolimits_{2}\alpha\) summam eorum, qui intra limites \(\frac{1}{4}p\) et \(\frac{1}{2}p\) reperiuntur, unde etiam signorum \(\sum\nolimits_{1}\beta\), \(\sum\nolimits_{2}\beta\), \(\sum\nolimits_{1}\gamma\) et \(\sum\nolimits_{2}\gamma\) vis perspicua est. Praeterea sit \(\lambda\) numerus terminornm\Sic{68} summae \(\sum\nolimits_{1}\alpha\), \(\lambda_{1}\) numerus terminorum summae \(\sum\nolimits_{2}\alpha\), et eodem modo sint \(\mu\) et \(\mu_{1}\), \(\nu\) et \(\nu_{1}\) numeri terminorum quos summae \(\sum\nolimits_{1}\beta\) et \(\sum\nolimits_{2}\beta\), \(\sum\nolimits_{1}\gamma\) et \(\sum\nolimits_{2}\gamma\) habent. Quibus positis formula \Go{or-eq-58-33}{(33.)} hanc formam accipit:
\[\begin{aligned} &\left(-\frac{3}{2}\sum\nolimits_{1}\alpha+\frac{5\lambda p}{16}-\frac{1}{2}\sum\nolimits_{2}\alpha+\frac{\lambda_{1}p}{16}\right)+h^{2}\left(-\frac{3}{2}\sum\nolimits_{1}\beta+\frac{5\mu p}{16}-\frac{1}{2}\sum\nolimits_{2}\beta+\frac{\mu_{1}p}{16}\right)\\ &+h\left(-\frac{3}{2}\sum\nolimits_{1}\gamma+\frac{5\nu p}{16}-\frac{1}{2}\sum\nolimits_{2}\gamma+\frac{\nu_{1}p}{16}\right)=-\left(1+\left(\frac{2}{p}\right)\frac{1}{4}\right)\left(\sum\alpha+h^{2}\sum\beta+h\sum\gamma\right). \end{aligned}\]
Haec formula multo simplicior redditur per aequationes
\[\begin{aligned} &\sum\nolimits_{1}\alpha+\sum\nolimits_{2}\alpha=\sum\alpha,\quad \sum\nolimits_{1}\beta+\sum\nolimits_{2}\beta=\sum\beta,\quad \sum\nolimits_{1}\gamma+\sum\nolimits_{2}\gamma=\sum\gamma,\\ &\lambda+\lambda_{1}=\frac{1}{6}(p-1),\quad \mu+\mu_{1}=\frac{1}{6}(p-1),\quad \nu+\nu_{1}=\frac{1}{6}(p-1), \end{aligned}\] \NFolio{K17}{359}quorum auxilio fit:
\[\left(4\sum\nolimits_{1}\alpha-p\lambda\right)+h^{2}\left(4\sum\nolimits_{1}\beta-p\mu\right)+h\left(4\sum\nolimits_{1}\gamma-p\nu\right)=\left(2+\left(\frac{2}{p}\right)\right)\left(\sum\alpha+h^{2}\sum\beta+h\sum\gamma\right).\]

Haec aequatio, unitatis radicem cubicam imaginariam \(h\) involvens, duas aequationes reales continet, quae cum aequatione \(\sum\alpha+\sum\beta+\sum\gamma=\frac{1}{8}(p^{2}-1)\) conjunctae ad determinandas singulas quantitates \(\sum\alpha\), \(\sum\beta\) et \(\sum\gamma\) sufficiunt. In hac re tres casus distinguendi sunt: primus quo \(\left(\frac{2}{p}\right)=1\), secundus quo \(\left(\frac{2}{p}\right)=h\) et tertius quo \(\left(\frac{2}{p}\right)=h^{2}\), pro quibus singulis calculi indicati sine ulla difficultate perficiuntur, quibus igitur perscribendis supersedebimus. Summae autem hae sunt:

I. Si \(\left(\frac{2}{p}\right)=1\), sive si 2 est residuum cubicum:
\[\begin{aligned} 3\sum\alpha&=4\sum\nolimits_{1}\alpha-p\lambda+\frac{1}{6}p(p-1),\\ 3\sum\beta&=4\sum\nolimits_{1}\beta-p\mu+\frac{1}{6}p(p-1),\\ 3\sum\gamma&=4\sum\nolimits_{1}\gamma-p\nu+\frac{1}{6}p(p-1). \end{aligned}\]

II. Si \(\left(\frac{2}{p}\right)=h\), sive si 2 in serie numerorm\Sic{69} \(\beta\) reperitur:
\[\begin{aligned} 3\sum\alpha&=4\sum\nolimits_{1}\alpha-4\sum\nolimits_{1}\beta-p\lambda+p\mu+\frac{1}{8}(p^{2}-1),\\ 3\sum\beta&=4\sum\nolimits_{1}\beta-4\sum\nolimits_{1}\gamma-p\mu+p\nu+\frac{1}{8}(p^{2}-1),\\ 3\sum\gamma&=4\sum\nolimits_{1}\gamma-4\sum\nolimits_{1}\alpha-p\nu+p\lambda+\frac{1}{8}(p^{2}-1). \end{aligned}\]

III. Si \(\left(\frac{2}{p}\right)=h^{2}\), sive si 2 in serie numerorum \(\gamma\) reperitur:
\[\begin{aligned} 3\sum\alpha&=4\sum\nolimits_{1}\alpha-4\sum\nolimits_{1}\gamma-p\lambda+p\nu+\frac{1}{8}(p^{2}-1),\\ 3\sum\beta&=4\sum\nolimits_{1}\beta-4\sum\nolimits_{1}\alpha-p\mu+p\lambda+\frac{1}{8}(p^{2}-1),\\ 3\sum\gamma&=4\sum\nolimits_{1}\gamma-4\sum\nolimits_{1}\beta-p\nu+p\mu+\frac{1}{8}(p^{2}-1). \end{aligned}\]

Eaedem formulae etiam per methodos directas, in doctrina numerorum usitatas, demonstrari possunt, sed hic earum deductionem methodo analytica tradere placuit, qua primum a nobis inventae sunt. Hae autem disquisitiones, quas de residuis cubicis instituimus, tanquam specimina sufficiant.

\selectlanguage{latin}\frenchspacing
\UnitStart{4}{PAPER 4}{4. De numeris complexis (1844)}
\Source{\emph{Gratulationsschrift der Universität Breslau zur Jubelfeier der Universität Königsberg}, 1844, pp.~1--28}
\PaperTitle{DE NUMERIS COMPLEXIS, QUI RADICIBUS UNITATIS ET NUMERIS INTEGRIS REALIBUS CONSTANT.}
\noindent \NFolio{K20}{1}Numeri complexi, quos summus \Name{Gaussius} primus in doctrinam numerorum introduxit, et quorum auxilio residuorum biquadraticorum theoriam absolvit, formam habent \(a+b\sqrt{-1}\). Praeter hos autem numeros complexos alii etiam innumeri fingi possunt, qui ad alia doctrinae numerorum capita eodem modo pertineant, quo hoc genus simplicissimum numerorum complexorum praecipue ad residua quadratica et biquadratica referendum est. Inter hos praecipue notatu digni videntur numeri complexi altioribus unitatis radicibus, per numeros integros reales multiplicatis, compositi, qui doctrinae de sectione circuli et de residuis potestatum altiorum inserviunt, et cum iis disciplinis tam arcte conjuncti sunt, ut ab ipsis quasi generentur. Quae de iis numeris hactenus in publicum edita sunt summo geometrae \Name{Clo. Jacobi} debentur, qui primus demonstravit quemlibet numerum primum formae \(m\lambda+1\) in duos factores complexos ejus generis discerpi posse. Quod idem numerus primus \(p\) pluribus modis diversis in factores duos diffinditur, et quod producta certa ex iis factoribus formata per alios factores divisibiles fiunt, neque tamen hi ipsi factores cum illis compensari possunt, res maximi momenti, indicat hos factores non esse primos sed compositos. Ulteriorem factorum dissolutionem in factores primos \Name{Cl. Jacobi} pro iis numeris perfecit, qui radices unitatis quintas, octavas et duodecimas continent, ejusque rei notitiam cum regia academia litterarum Berolinensi communicavit. In hoc quaestionum genere etiam ea versantur, quae \Sp{Vobis almae universitatis Albertinae viris doctis illustrissimis} tanquam magnae meae erga \Name{Vos} observantiae et reverentiae documentum, hac occasione solemni data, tradere audeo.

\NFolio{K20}{2}\Head{\SecMark{4-s1}{§ 1}§ 1.}
Si \(\alpha\) est radix quaedam primitiva aequationis \(\alpha^{\lambda}=1\), quamlibet functionem rationalem integram radicis \(\alpha\), cujus omnes coëfficientes numeri integri sint, numerum integrum complexum voco. Talis functio, aequationis \(\alpha^{\lambda}=1\) ope, statim ad gradum \(\lambda-1\) reducitur, itaque numerorum complexorum quos tractaturi sumus forma generalis est haec:
\[f(\alpha)=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1};\]
numerum \(\lambda\) hic ubique numerum primum accipimus, qui est casus maximi momenti, et quasi fons a quo tota haec doctrina derivatur. Inde rejecta radice \(\alpha=1\), quae hac conditione est sola radix non primitiva, habemus aequationem
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0\]
cujus ope ex repraesentatione numeri complexi \(f(\alpha)\) unus terminus removeri potest, ex. gr. ultimus, quo facto numerus complexus respectu radicis \(\alpha\) ad gradum \(\lambda-2\) deprimitur. Hanc autem reductionem, quae summarum symmetriam turbaret, in universum non adoptabimus, sed retentis omnibus terminis et coëfficientibus \(a\), \(a_{1}\), \(a_{2}\), etc. aequatione \(1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0\) ita utemur, ut summa omnium coëfficientium \(a+a_{1}+a_{2}+\ldots+a_{\lambda-1}\) quodam modo in potestate nostra sit. Nam \emph{si coëfficientes numeri complexi \(f(\alpha)\) omnes eodem numero augentur vel minuuntur, hic ipse numerus \(f(\alpha)\) non mutatur}, quia nihil accedit nisi multiplum formae \(1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}\), quae nihilo aequalis est. Vice versa \emph{duo numeri complexi aequales esse nequeunt nisi, coëfficientibus omnibus eodem numero auctis vel minutis, alter prorsus idem fit atque alter.} Positis enim
\[\begin{aligned} &f(\alpha)=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\\ &\varphi(\alpha)=b+b_{1}\alpha+b_{2}\alpha^{2}+\ldots+b_{\lambda-1}\alpha^{\lambda-1} \end{aligned}\]
si est \(f(\alpha)=\varphi(\alpha)\) habemus:
\[0=a-b+(a_{1}-b_{1})\alpha+(a_{2}-b_{2})\alpha^{2}+\ldots+(a_{\lambda-1}-b_{\lambda-1})\alpha^{\lambda-1}\]
haec autem aequatio gradus \(\lambda-1\) idem valere debet atque aequatio \(1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0\), quia, si res aliter se haberet, ex utraque aequatione conjuncta alia aequatio gradus minoris prodiret, cujus coëfficientes rationales essent, quod fieri non posse ex \Name{Gaussii} disquisitionibus arithmeticis notum est. Itaque ex aequalitate numerorum \(f(\alpha)\) et \(\varphi(\alpha)\) sequitur
\[a-b=a_{1}-b_{1}=a_{2}-b_{2}=\ldots=a_{\lambda-1}-b_{\lambda-1}.\]

\NFolio{K20}{3}In numero complexo \(f(\alpha)\) est \(\alpha\) radix quaedam aequationis \(1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0\), cujus ceterae radices unius \(\alpha\) potestates sunt, omnibus iis radicibus loco \(\alpha\) in \(f(\alpha)\) substitutis habemus \(\lambda-1\) numeros complexos \(f(\alpha)\), \(f(\alpha^{2})\), \(f(\alpha^{3})\) \(\ldots\) \(f(\alpha^{\lambda-1})\), quos \emph{numeros conjunctos} appellabimus. Inter hos bini ad radices reciprocas pertinent, scilicet \(f(\alpha^{\mu})\) et \(f(\alpha^{-\mu})\), quos \emph{numeros reciprocos} vocare convenit. Productum omnium numerorum conjunctorum tanquam functio invariabilis integra omnium radicum aequationis \(1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0\), semper est numerus realis integer, qui numeri complexi \emph{norma} appellatur. Ex ipsa normae definitione statim perspici possunt propositiones simplices: \emph{numeros conjunctos eandem normam habere}, et \emph{normam producti aequalem esse producto ex normis singulorum factorum.} Numeri complexi \(f(\alpha)\) normam, praeeunte \Name{Clo. Lejeune-Dirichlet}, praeposita littera \(N\) designamus, ita ut sit:
\[Nf(\alpha)=f(\alpha)f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1})\]
unde hae propositones\Sic{70} tali modo exhiberi possunt:
\[Nf(\alpha^{r})=Nf(\alpha)\text{ et }N(f(\alpha)\varphi(\alpha))=Nf(\alpha).N\varphi(\alpha).\]

\Head{\SecMark{4-s2}{§ 2}§ 2.}
Si omnes coëfficientes numeri complexi \(f(\alpha)\) pro indeterminatis habentur, et productum factorum omnium qui normam constituunt evolvitur, forma homogenea gradus \(\lambda-1\) et \(\lambda\) indeterminatorum prodit, quorum vero unus ex arbitrio eligi potest, ita ut \(\lambda-1\) numeri indeterminati remaneant. Omnes igitur disquisitiones de numeris complexis pro disquisitionibus de talibus formis gradus \(\lambda-1\) totidemque indeterminatorum haberi possunt. De formatione hujus formae notare convenit eam pro aequatione haberi posse, quae ex aequationibus duabus,
\[\begin{aligned} &0=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\\ &0=1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1} \end{aligned}\]
quantitate \(\alpha\) eliminata, efficitur, quam eandem esse atque aequationem \(f(\alpha)f(\alpha^{2})\ldots f(\alpha^{\lambda-1})=0\), ex notissimis regulis algebraicis constat. Alio modo norma tanquam denominator communis invenitur, quem systematis aequationum linearium incognitae evolutae habent. Quales denominatores \Name{Cl. Jacobi} determinantium nomine ornavit et pluribus locis ingeniosissime tractavit. Accipimus systema aequationum linearium hocce:
\NFolio{K20}{4}\[\begin{aligned} &ab+a_{\lambda-1}b_{1}+a_{\lambda-2}b_{2}+\ldots+a_{1}b_{\lambda-1}=c+m\\ &a_{1}b+ab_{1}+a_{\lambda-1}b_{2}+\ldots+a_{2}b_{\lambda-1}=c_{1}+m\\ &a_{2}b+a_{1}b_{1}+ab_{2}+\ldots+a_{3}b_{\lambda-1}=c_{2}+m\\ &\qquad\vdots\qquad\qquad\vdots\\ &a_{\lambda-1}b+a_{\lambda-2}b_{1}+a_{\lambda-3}b_{2}+\ldots+ab_{\lambda-1}=c_{\lambda-1}+m \end{aligned}\tag{A}\]
cujus incognitae sint \(b\), \(b_{1}\), \(b_{2}\), \(\ldots\) \(b_{\lambda-1}\), easque aequationes secundum ordinem multiplicamus per 1, \(\alpha\), \(\alpha^{2}\), \(\ldots\) \(\alpha^{\lambda-1}\), quo facto summa omnium facile in hanc formam redigitur:
\[\begin{gathered} (a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1})(b+b_{1}\alpha+b_{2}\alpha^{2}+\ldots+b_{\lambda-1}\alpha^{\lambda-1})=\\ c+c_{1}\alpha+c_{2}\alpha^{2}+\ldots+c_{\lambda-1}\alpha^{\lambda-1}, \end{gathered}\]
inde positis
\[\begin{aligned} &f(\alpha)=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\\ &\varphi(\alpha)=b+b_{1}\alpha+b_{2}\alpha^{2}+\ldots+b_{\lambda-1}\alpha^{\lambda-1}\\ &\psi(\alpha)=c+c_{1}\alpha+c_{2}\alpha^{2}+\ldots+c_{\lambda-1}\alpha^{\lambda-1} \end{aligned}\]
est
\[f(\alpha).\varphi(\alpha)=\psi(\alpha)\]
et utraque parte per \(f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1})\) multiplicata, fit
\[\varphi(\alpha).Nf(\alpha)=\psi(\alpha)f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1})\]
sive
\[\varphi(\alpha)=\frac{\psi(\alpha)f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1})}{Nf(\alpha)}\]
ex quo apparet quantitatum \(b\), \(b_{1}\), \(b_{2}\), \(\ldots\) \(b_{\lambda-1}\), quae formulam \(\varphi(\alpha)\) constituunt, denominatorem generalem esse normam \(Nf(\alpha)\), uti contendimus.

Quum norma sit forma aliqua gradus \(\lambda-1\) et \(\lambda-1\) indeterminatorum, statim quaestio oboritur de numeris qui hac forma repraesentari possint et qui non possint. Hanc autem quaestionem gravissimam, quae sine dubio inter mysteria doctrinae numerorum maxime recondita referenda est, hactenus non potuimus absolvere, sola haec propositio elementaris ad hanc quaestionem spectans: \emph{normam semper habere formam \(m\lambda+1\), vel \(m\lambda\)}, jam hoc loco, quasi in limine disquisitionum nostrarum, facile demonstrari potest. Quem ad finem adhibemus tres numeros complexos \(f(\alpha)\), \(\varphi(\alpha)\) et \(\psi(\alpha)\), eosdem quibus modo usi sumus, quorum vero \NFolio{K20}{5}coëfficientes omnes integri sint. Si est \(f(\alpha).\varphi(\alpha)=\psi(\alpha)\) inter coëfficientes horum numerorum complexorum aequationes lineares \((A)\) locum habere debent, iisque additis fit:
\[\begin{gathered} (a+a_{1}+a_{2}+\ldots+a_{\lambda-1})(b+b_{1}+b_{2}+\ldots+b_{\lambda-1})=c+c_{1}+c_{2}+\ldots+c_{\lambda-1}\\ +\lambda m \end{gathered}\]
quae aequatio in congruentiam pro modulo \(\lambda\) mutata docet: \emph{summam coëfficientium producti duorum numerorum complexorum producto e summis coëfficientium utriusque factoris congruam esse, modulo \(\lambda\).} Quae propositio facillime ad productum quotcunque factorum extenditur. Norma semper est productum \(\lambda-1\) factorum complexorum, qui easdem coëfficientium summas habent, pro ea igitur productum e summis coëfficientium omnium factorum conflatum in potestatem exponentis \(\lambda-1\) abit, unde habemus:
\[(a+a_{1}+a_{2}+\ldots+a_{\lambda-1})^{\lambda-1}\equiv Nf(\alpha),\mo{\lambda}.\]
itaque per theorema Fermatianum
\[Nf(\alpha)\equiv 1,\mo{\lambda},\]
nisi forte sit \(a+a_{1}+a_{2}+\ldots+a_{\lambda-1}\equiv 0,\mo{\lambda}\), qua conditone\Sic{71} fit \(Nf(\alpha)\equiv 0\mo{\lambda}\).

\Head{\SecMark{4-s3}{§ 3}§ 3.}
Normae usus insignis est in divisione numerorum complexorum, quippe cujus auxilio divisor complexus semper in divisorem realem mutari potest. Posito enim
\[F(\alpha)=f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1})\]
fit
\[\frac{\varphi(\alpha)}{f(\alpha)}=\frac{\varphi(\alpha)F(\alpha)}{Nf(\alpha)}.\]
Si \(\varphi(\alpha)\) per \(f(\alpha)\) divisibilis est, i. e. si hic quotiens numero integro complexo aequalis est, \(\varphi(\alpha).F(\alpha)\) per numerum integrum realem \(Nf(\alpha)\) dividi possit necesse est, numerus autem complexus per numerum realem divisibilis non est, nisi coëfficientes ejus singuli, per hunc numerum divisi, eadem residua habeant. Inde nacti sumus hoc criterium generale, quo dijudicari possit, utrum numerus complexus per alium numerum complexum divisibilis sit, an non: \emph{Numerus complexus \(\varphi(\alpha)\) per alium numerum \(f(\alpha)\) divisibilis est, si in producto evoluto \(\varphi(\alpha)f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1})\) omnes coëfficientes pro modulo \(Nf(\alpha)\) congrui sunt, sin vero hi coëfficientes non omnes congrui sunt, \(\varphi(\alpha)\) certo non divisibilis est per \(f(\alpha)\).}

\NFolio{K20}{6}Alio etiam modo numerorum complexorum divisio perfici potest, ita quidem, ut ad divisionem functionum rationalium integrarum revocetur. Altioribus enim potestatibus radicis \(\alpha\) admissis, numerus \(\varphi(\alpha)\) infinitis modis diversis repraesentari potest, qui omnes hac forma generali continentur:
\[\varphi(\alpha)-(1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1})\psi(\alpha)\]
in qua \(\psi(\alpha)\) functionem integram quamcunque designat, quae pro fine singulorum problematum apte eligi poterit. Jam dico \emph{si \(\varphi(\alpha)\) per \(f(\alpha)\) divisibilis sit, huic numero \(\varphi(\alpha)\) semper formam ejusmodi dari posse, ut pro quolibet valore quantitatis \(\alpha\), quae tanquam variabilis spectanda est, divisio succedat et residuum relinquatur nullum.} Per hypothesin quotiens \(\frac{\varphi(\alpha)}{f(\alpha)}\) aequalis est numero alicui complexo \(F(\alpha)\), itaque
\[\frac{\varphi(\alpha)}{f(\alpha)}=F(\alpha)\text{ sive }\varphi(\alpha)=f(\alpha)F(\alpha).\]
Jam signo \(\alpha\) in \(x\) mutato, videmus functionem rationalem integram variabilis \(x\), \(\varphi(x)-f(x)F(x)\) evanescere, si \(x\) cuilibet radici aequationis \(1+x+x^{2}+\ldots+x^{\lambda-1}=0\) aequalis fit, haec igitur functio integra factorem \(1+x+x^{2}+\ldots+x^{\lambda-1}\) habeat necesse est, quare in hanc formam redigi potest
\[\varphi(x)-f(x)F(x)=(1+x+x^{2}+\ldots+x^{\lambda-1})\psi(x)\]
ex qua theorema enuntiatum sponte manat.

\Head{\SecMark{4-s4}{§ 4}§ 4.}
Inter numeros complexos praecipue notatu digni sunt ii, quorum norma est unitas, quos omnes unitatum complexarum nomine designamus. Hae unitates in doctrina numerorum complexorum easdem fere partes suscipiunt, quas aequationis Pellianae \(x^{2}-Dy^{2}=\pm 1\) solutiones in doctrina formarum secundi gradus determinantis positivi agunt. Numerus harum unitatum, excepto solo casu \(\lambda=3\), semper infinitus est, et simili modo ut in solvenda aequatione Pelliana semper unitates quaedam fundamentales dantur, ex quibus ad potestates evectis et inter se multiplicatis infinitus numerus aliarum unitatum deducitur. Simplicissimae unitates sunt \(\pm 1\), \(\pm\alpha\), \(\pm\alpha^{2}\), \(\ldots\) \(\pm\alpha^{\lambda-1}\), quae sponte se offerunt, praeter has autem aliae facile inveniuntur, ratione habita numeri complexi \(1+\alpha+\alpha^{2}+\ldots+\alpha^{r-1}\), in \NFolio{K20}{7}quo \(r\) est numerus quilibet integer minor quam \(\lambda\), hic numerus fractionis forma exhibetur hoc modo
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{r-1}=\frac{1-\alpha^{r}}{1-\alpha}\]
ejusque norma est
\[\frac{(1-\alpha^{r})(1-\alpha^{2r})(1-\alpha^{3r})\ldots(1-\alpha^{(\lambda-1)r})}{(1-\alpha)(1-\alpha^{2})(1-\alpha^{3})\ldots(1-\alpha^{\lambda-1})}\]
in qua, loco exponentium \(r\), \(2r\), \(3r\), \(\ldots\) \((\lambda-1)r\) residuis minimis modulo \(\lambda\) substitutis, singuli factores numeratoris iidem fiunt atque denominatoris, quae igitur unitati aequalis est. Quum jam \(1+\alpha+\alpha^{2}+\ldots+\alpha^{r-1}\) sit unitas, et norma producti aequalis producto e normis factorum composito, sequitur ut forma generalis
\[\begin{gathered} \pm\alpha^{k}(1+\alpha+\alpha^{2}+\ldots+\alpha^{r-1})^{l}(1+\alpha+\alpha^{2}+\ldots+\alpha^{s-1})^{m}(1+\alpha+\alpha^{2}\\ +\ldots+\alpha^{t-1})^{n}\ldots \end{gathered}\]
pro omnibus numeris \(k\), \(l\), \(m\), \(n\), \(\ldots\) \(r\), \(s\), \(t\), unitates complexas contineat. Numerus factorum diversorum, qui ad potestates evehendi et multiplicandi sunt, ut diversae unitates obtineantur, itemque numeri \(r\), \(s\), \(t\) pro singulis numeris \(\lambda\) accurate definiri possunt, quam vero disquisitionem hoc loco praetereuntes, unitatum proprietatem generalem demonstrabimus, qua in posterum utemur scilicet: \emph{unitates complexas non tam singularum radicum 1, \(\alpha\), \(\alpha^{2}\), \(\ldots\) \(\alpha^{\lambda-1}\), quam periodorum ex binis earum, \(\alpha+\alpha^{\lambda-1}\), \(\alpha^{2}+\alpha^{\lambda-2}\) etc., functiones lineares esse, si ad factorem accedentem \(\pm\alpha^{k}\) non respiciatur}, sive \emph{omnes unitates hanc formam habere}:
\[\pm\alpha^{k}\left\{c+c_{1}(\alpha+\alpha^{\lambda-1})+c_{2}(\alpha^{2}+\alpha^{\lambda-2})+\ldots+c_{\frac{\lambda-1}{2}}\left(\alpha^{\frac{\lambda-1}{2}}+\alpha^{\frac{\lambda+1}{2}}\right)\right\}.\]
E producto \(1=\varphi(\alpha)\varphi(\alpha^{2})\varphi(\alpha^{3})\ldots\varphi(\alpha^{\lambda-1})\) factorum semissem ex arbitrio eligo, ita tamen ut reciproci in eadem semissi non insint, sed cujuslibet factoris reciprocus in altera semissi reperiatur. Horum factorum productum sit \(\psi(\alpha)\), unde alterius semissis productum est \(\psi(\alpha^{-1})\), et \(\psi(\alpha)\psi(\alpha^{-1})=1\). Ponatur
\[\psi(\alpha)=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\]
unde
\[\psi(\alpha^{-1})=a+a_{1}\alpha^{\lambda-1}+a_{2}\alpha^{\lambda-2}+\ldots+a_{\lambda-1}\alpha\]
atque ex multiplicatione oriatur
\[\psi(\alpha)\psi(\alpha^{-1})=A+A_{1}\alpha+A_{2}\alpha^{2}+\ldots+A_{\lambda-1}\alpha^{\lambda-1}\]
\NFolio{K20}{8}\[\begin{aligned} \text{erit }&A=a^{2}+a_{1}^{2}+a_{2}^{2}+\ldots+a_{\lambda-1}^{2}\\ &A_{1}=aa_{1}+a_{1}a_{2}+a_{2}a_{3}+\ldots+a_{\lambda-1}a\\ &A_{2}=aa_{2}+a_{1}a_{3}+a_{2}a_{4}+\ldots+a_{\lambda-1}a_{1}\\ &\text{etc.}\quad\text{etc.} \end{aligned}\]
et summa coëfficientium fit
\[A+A_{1}+A_{2}+\ldots+A_{\lambda-1}=(a+a_{1}+a_{2}+\ldots+a_{\lambda-1})^{2}\]
praeterea quum sit \(A+A_{1}\alpha+A_{2}\alpha^{2}+\ldots\Sic{72} A_{\lambda-1}\alpha^{\lambda-1}=1\), erit \(A_{1}=A_{2}=A_{3}=\ldots=A_{\lambda-1}=m\) et \(A=m+1\), itaque \(m\lambda+1=(a+a_{1}+\alpha_{2}\Sic{73}+\ldots+a_{\lambda-1})^{2}\)
\[\text{et }\pm 1\equiv a+a_{1}+a_{2}+\ldots+a_{\lambda-1}\mo{\lambda}\]
horum coëfficientium summa, quae congrua est \(\pm 1\) modulo \(\lambda\), etiam aequalis \(\pm 1\) accipi potest, quo facto fit \(m=0\), \(A=1\), et quum \(A\) sit summa quadratorum positivorum integrorum \(A=a^{2}+a_{1}^{2}+a_{2}^{2}+\ldots+a_{\lambda-1}^{2}\) unitati aequalis fieri non potest nisi unus numerorum \(a\), \(a_{1}\), \(a_{2}\) etc., unitati aequalis, ceteri nihilo aequales fiunt, habemus igitur
\[\psi(\alpha)=\pm\alpha^{k}.\]
Quum \(\psi(\alpha)\) alteram factorum semissem normae 1 contineat, hac sola conditione eligendam, ut factores reciproci non insint, semper plura producta \(\psi(\alpha)\) erunt, quae unitati simplici \(\pm\alpha^{k}\) aequalia sint. Quorum productorum duo eligo, \(\psi(\alpha)\) et \(\psi_{1}(\alpha)\), quae excepto uno factore ceteros omnes eosdem habeant, atque hic solus factor, quo \(\psi(\alpha)\) differt \emph{a} \(\psi_{1}(\alpha)\), sit \(\varphi(\alpha^{\mu})\), unde factor quem \(\psi_{1}(\alpha)\) continet, neque tamen \(\psi(\alpha)\), erit \(\varphi(\alpha^{-\mu})\). Inde ex conjunctis aequationibus \(\psi(\alpha)=\pm\alpha^{k}\) et \(\psi_{1}(\alpha)=\pm\alpha^{h}\) fit \(\psi_{1}(\alpha)=\pm\alpha^{h-k}\psi(\alpha)\), et factoribus communibus sublatis et posito \(h-k=m\), est
\[\varphi(\alpha^{-\mu})=\pm\alpha^{m}\varphi(\alpha^{\mu})\]
\emph{quaelibet igitur unitas complexa hoc proprium habet, ut a reciproca sua non differat nisi adjecto factore qui ipse est unitas simplex.} Facillime inde theorematis supra propositi veritas perspicitur.

Pro \(\lambda=3\) unitates omnes habere debent formam hanc:
\[\varphi(\alpha)=\pm\alpha^{k}(c+c_{1}(\alpha+\alpha^{2}))\text{ et quia }\alpha+\alpha^{2}=-1,\varphi(\alpha)=\pm\alpha^{k}(c-c_{1})\]
ex quo sequitur ut sit \(c-c_{1}=1\), pro hoc igitur casu praeter unitates simplices \(\pm 1\), \(\pm\alpha\), \(\pm\alpha^{2}\), aliae non dantur.

\NFolio{K20}{9}Pro \(\lambda=5\) unitatum forma generalis haec est:
\[\varphi(\alpha)=\pm\alpha^{k}(c+c_{1}(\alpha+\alpha^{4})+c_{2}(\alpha^{2}+\alpha^{3}))\]
quae adhibita aequatione \(1+\alpha+\alpha^{2}+\alpha^{3}+\alpha^{4}=0\), et posito \(c-c_{2}=t\), \(c_{1}-c_{2}=u\) in hanc simpliciorem mutatur:
\[\varphi(\alpha)=\pm\alpha^{k}(t+u(\alpha+\alpha^{4}))\]
ex qua fit
\[\varphi(\alpha)\varphi(\alpha^{2})=\pm\alpha^{3k}(t^{2}-tu-u^{2})\]
itaque \(t^{2}-tu-u^{2}=\pm 1\). Cognitae hujus aequationis solutiones omnes continentur formis
\[t=\frac{\left(\frac{-1+\sqrt{5}}{2}\right)^{n-1}-\left(\frac{-1-\sqrt{5}}{2}\right)^{n-1}}{\sqrt{5}},\quad u=\frac{\left(\frac{-1+\sqrt{5}}{2}\right)^{n}-\left(\frac{-1-\sqrt{5}}{2}\right)^{n}}{\sqrt{5}}\]
quae, quia \(\alpha+\alpha^{4}=\frac{-1+\sqrt{5}}{2}\), \(\alpha^{2}+\alpha^{3}=\frac{-1-\sqrt{5}}{2}\) etiam hoc modo repraesentari possunt:
\[t=\frac{(\alpha+\alpha^{4})^{n-1}-(\alpha^{2}+\alpha^{3})^{n-1}}{\alpha+\alpha^{4}-\alpha^{2}-\alpha^{3}},\quad u=\frac{(\alpha+\alpha^{4})^{n}-(\alpha^{2}+\alpha^{3})^{n}}{\alpha+\alpha^{4}-\alpha^{2}-\alpha^{3}}\]
per faciles transformationes ex iis fit
\[t+u(\alpha+\alpha^{4})=(\alpha+\alpha^{4})^{n},\quad \varphi(\alpha)=\pm\alpha^{k}(\alpha+\alpha^{4})^{n},\]
itaque pro \(\lambda=5\) unitates complexae omnes unius unitatis fundamentalis potestates existunt, quae praeterea unitatibus simplicibus formae \(\pm\alpha^{k}\) multiplicatae esse possunt, praeter has autem aliae non dantur. Pro majoribus numeris \(\lambda\) unitatum omnium indagatio multo difficilior est, et principia peculiaria poscit, quae nos hactenus nondum satis perscrutati sumus. Eo magis hac quaestione nobis supersedendum videtur, quum compertum habeamus Cl. \Name{Lejeune-Dirichlet} recentissimo tempore in Italia, ubi etiam nunc versatur, de iis unitatibus complexis theoremata fundamentalia elaborasse, quae ut propediem in publicum edat cum desiderio exspectamus. Hic etiam adnotabo geometram juvenilem \Name{Leopoldum Kronecker}, qui nunc Vratislaviae litteris mathematicis studet, pro absolvendis iis unitatibus quae ad numerum \(\lambda=7\) pertinent methodum subtilem invenisse, quae ni fallor felici successu ad altiorum ordinum unitates pertractandas applicari poterit.

\NFolio{K20}{10}\Head{\SecMark{4-s5}{§ 5}§ 5.}
Progredimur ad perscrutandos eos numeros complexos, quorum norma sit numerus primus \(p\), ita ut habeatur
\[p=f(\alpha)f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1}).\]
Numerus primus, qui tali modo in \(\lambda-1\) factores dissolvi potest, secundum theorema paragrapho tertia\Sic{74} propositum, formam linearem \(m\lambda+1\) habere debet, nisi est ipse numerus \(\lambda=p\), qui talimodo\Sic{75} in \(\lambda-1\) factores dissolvitur:
\[\lambda=(1-\alpha)(1-\alpha^{2})(1-\alpha^{3})\ldots(1-\alpha^{\lambda-1}).\]
\emph{Factores \(f(\alpha)\), \(f(\alpha^{2})\) etc., sunt numeri complexi primi qui, si unitates complexae excluduntur, ulterius in factores dissolvi non possunt.} Nam si ponimus \(f(\alpha)\) e factoribus \(\varphi(\alpha).\psi(\alpha)\) constare, habemus \(f(\alpha)=\varphi(\alpha).\psi(\alpha)\), et \(Nf(\alpha)=N\varphi(\alpha).N\psi(\alpha)\), et quia \(Nf(\alpha)=p\) est numerus primus, alter factorum realium integrorum \(N\varphi(\alpha)\) et \(N\psi(\alpha)\) unitati aequalis esse debet, itaque alter factorum \(\varphi(\alpha)\) et \(\psi(\alpha)\) erit unitas complexa, et \(f(\alpha)\) numerus primus complexus. Porro demonstramus \emph{hos factores \(f(\alpha)\), \(f(\alpha^{2})\) etc., omnes inter se diversos esse.} Ex aequalitate duorum factorum \(f\alpha^{\mu})\Sic{76}=f(\alpha^{\nu})\), alia radice idonea loco \(\alpha\) substituta, sequeretur \(f(\alpha)=f(\alpha^{n})\), et repetita substitutione \(\alpha^{n}\) loco \(\alpha\), esset \(f(\alpha)=f(\alpha^{n})=f(\alpha^{n^{2}})=f(\alpha^{n^{3}})=\) etc. Jam si infima potestas numeri \(n\), quae unitati congrua sit modulo \(\lambda\), est \(n^{h}\) in producto \(\lambda-1\) factorum numeri \(p\) erunt \(h\) factores aequales, alia deinde radice substituta, quae inter radices \(\alpha\), \(\alpha^{n}\), \(\alpha^{n^{2}}\) etc. non invenitur, statim alios \(h\) factores aequales obtinemus et ita porro, usque dum omnes factores exhausti sunt. Igitur ex aequalitate duorum factorum primum sequeretur ut \(p\) sit potestas \(h^{\text{ta}}\) producti eorum factorum complexorum, qui inter se diversi sint. Radices \(\alpha\), \(\alpha^{n}\), \(\alpha^{n^{2}}\) etc. periodum \(h\) terminorum efficiunt, atque si functio rationalis integra \(f(\alpha)\), loco \(\alpha\) omnibus periodi radicibus substitutis, immutata manet, hanc ipsam omnium similium periodorum, itaque etiam unius earum, functionem rationalem integram esse constat. Ceteri factores diversi ab hoc non differre possunt, nisi quod ceterarum periodorum functiones sunt, et omnium factorum diversorum productum, tanquam functio invariabilis omnium periodorum similium, esse debet numerus integer realis. Hinc tandem sequeretur ut \(p\) esset potestas numeri realis et exponentis \(h\), quod quum absurdum sit concludimus omnes illos factores primos complexos numeri \(p\) inter se diversos esse.

\NFolio{K20}{11}Si tali factore primo complexo numeri \(p\) tanquam modulo sive divisore utimur, simul productum ceterorum factorum:
\[F(\alpha)=f(\alpha^{2}).f(\alpha^{3})\ldots f(\alpha^{\lambda-1})\]
cujus auxilio divisio per numerum complexum \(f(\alpha)\) ad divisionem per numerum realem \(Nf(\alpha)\) reducitur, magni momenti est, quam ob rem hujus producti proprietates principales praeterire non possumus. Sit \(p=f(\alpha)F(\alpha)\) et producto \(F(\alpha)\) per multiplicationem evoluto habeatur
\[F(\alpha)=A+A_{1}\alpha+A_{2}\alpha^{2}+\ldots+A_{\lambda-1}\alpha^{\lambda-1}\]
unde etiam
\[\begin{aligned} &F(\alpha^{2})=A+A_{1}\alpha^{2}+A_{2}\alpha^{4}+\ldots+A_{\lambda-1}\alpha^{2\lambda-2}\\ &F(\alpha^{3})=A+A_{2}\Sic{77}\alpha^{3}+A_{2}\alpha^{6}+\ldots+A_{\lambda-1}\alpha^{3\lambda-3}\\ &\quad\vdots\\ &F(\alpha^{\lambda-1})=A+A_{1}\alpha^{\lambda-1}+A_{2}\alpha^{2\lambda-2}+\ldots+A_{\lambda-1}\alpha^{(\lambda-1)(\lambda-1)} \end{aligned}\]
iis aequationibus secundum ordinem per \(\alpha^{-n}\), \(\alpha^{-2n}\), \(\alpha^{-3n}\) \(\ldots\) \(\alpha^{-(\lambda-1)n}\) multiplicatis et additione conjunctis, habemus
\[\alpha^{-n}F(\alpha)+\alpha^{-2n}F(\alpha^{2})+\ldots+\alpha^{-(\lambda-1)n}F(\alpha^{\lambda-1})=\lambda A_{n}-(A+A_{1}+A_{2}+\ldots+A_{\lambda-1})\]
inde mutando \(n\) in \(n-1\) et subtrahendo
\[\alpha^{-n}(1-\alpha)F(\alpha)+\alpha^{-2n}(1-\alpha^{2})F(\alpha^{2})+\ldots+\alpha^{-(\lambda-1)n}\Sic{78}F(\alpha^{\lambda-1})=\lambda(A_{n}-A_{n-1})\]
ex hac forma, denuo mutato \(n\) in \(n+1\) et \(n+2\), prodeunt similes formae pro \(\lambda(A_{n+1}-A_{n})\) et \(\lambda(A_{n+2}-A_{n+1})\), quibus inter se multiplicatis formetur evolutio formae
\[\lambda^{2}(A_{n+1}-A_{n})^{2}-\lambda^{2}(A_{n+2}-A_{n+1})(A_{n}-A_{n-1}).\]
Facile perspicitur in hac evolutione quadrata numerorum complexorum \(F(\alpha)\), \(F(\alpha^{2})\) etc. non reperiri, sed sola producta binorum diversorum, quae factores \(f(\alpha)f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1})\) omnes simul, ideoque factorem realem \(p\) continent. Quum igitur \(p\) sit factor communis omnium terminorum hujus formulae evolutae, factore \(\lambda^{2}\) omisso, habemus congruentiam
\[(A_{n+1}-A_{n})^{2}\equiv(A_{n+2}-A_{n+1})(A_{n}-A_{n-1})\mo{p}\]
quae etiam hoc modo repraesentari potest:
\[\frac{A_{n+1}-A_{n}}{A_{n+2}-A_{n+1}}\equiv\frac{A_{n}-A_{n-1}}{A_{n+1}-A_{n}}\mo{p}\]
posito igitur
\NFolio{K20}{12}\[\frac{A_{n+1}-A_{n}}{A_{n+2}-A_{n+1}}\equiv\xi\mo{p}\]
videmus numerum \(\xi\) pro omnibus diversis numeris \(n\) eundem manere. Hanc congruentiam si hoc modo scribimus
\[A_{n+1}\xi-A_{n}\equiv A_{n+2}\xi-A_{n+1}\mo{p}\]
videmus etiam \(A_{n+1}\xi-A_{n}\equiv\eta\mo{p}\) pro omnibus diversis numeris \(n\) non variari, itaque habemus congruentias
\[\begin{aligned} &A\xi&&-A_{\lambda-1}&&\equiv\eta\\ &A_{1}\xi&&-A&&\equiv\eta\\ &A_{2}\xi&&-A_{1}&&\equiv\eta\ldots\mo{p}\\ &\vdots&&&&\quad\vdots\\ &A_{\lambda-1}\xi&&-A_{\lambda-2}&&\equiv\eta \end{aligned}\tag{A}\]
Aliud etiam systema congruentiarum, quibus coëfficientes producti \(F(\alpha)\) satisfacere debent, facile e congruentia
\[A_{n+1}\xi-A_{n}\equiv A_{n+2}\xi-A_{n+1}\mo{p}\text{ deducitur:}\]
\[\begin{aligned} &A_{\lambda-1}-A&&\equiv(A-A_{1})\xi\\ &A_{\lambda-2}-A_{\lambda-1}&&\equiv(A-A_{1})\xi^{2}\\ &A_{\lambda-3}-A_{\lambda-2}&&\equiv(A-A_{1})\xi^{3}\\ &\quad\vdots&&\quad\vdots\\ &A_{1}-A_{2}&&\equiv(A-A_{1})\xi^{\lambda-1} \end{aligned}\tag{B}\]
quibus additis, omisso factore \(A-A_{1}\), qui nihilo congruus esse non potest, sequitur ut \(\xi\) sit una \(\lambda-1\) radicum realium congruentiae
\[1+\xi+\xi^{2}+\xi^{3}+\ldots+\xi^{\lambda-1}\equiv 0\mo{p}.\]

\Head{\SecMark{4-s6}{§ 6}§ 6.}
Singulis congruentiis \((A)\) paragraphi antecedentis secundum ordinem quo scriptae sunt factoribus 1, \(\alpha\), \(\alpha^{2}\), \(\ldots\) \(\alpha^{\lambda-1}\) multiplicatis, earum summa facile in hanc formam redigitur:
\[(\xi-\alpha)(A+A_{1}\alpha+A_{2}\alpha^{2}+\ldots+A_{\lambda-1}\alpha^{\lambda-1})\equiv 0\mo{p}\]
sive
\[(\xi-\alpha)F(\alpha)\equiv 0\mo{p}.\] \NFolio{K20}{13}et factore communi \(F(\alpha)\) e modulo \(p=f(\alpha).F(\alpha)\) et ex ipsa congruentia sublato habemus
\[\xi-\alpha\equiv 0 \mo{f(\alpha)}\]
unde elucet etiam pro quolibet numero complexo \(\varphi(\alpha)\) semper esse
\[\varphi(\alpha)\equiv\varphi(\xi) \mo{f(\alpha)}\]
itaque nacti sumus theorema insigne: \emph{Pro modulo complexo \(f(\alpha)\), cujus norma est numerus primus, omnes numeri complexi realibus numeris congrui sunt.} Hoc theorema omnibus congruentiis numerorum complexorum, quarum modulus normam habet numerum primum, viam patefacit, quam vero patefactam hic statim relinquimus.

E congruentia \(\alpha\equiv\xi \mo{f(\alpha)}\) sequitur \(f(\alpha)\equiv f(\xi) \mo{f(\alpha)}\), itaque \(f(\xi)\equiv 0 \mo{f(\alpha)}\), numerus autem integer realis \(f(\xi)\), qui factorem \(f(\alpha)\) continet, omnes etiam factores huic conjunctos, ideoque factorem \(p\) continere debet, unde concludimus eam esse indolem factorum complexorum numeri \(p\), ut certa radice congruentiae \(1+\xi+\xi^{2}+\ldots+\xi^{\lambda-1}\equiv 0 \mo{p}\). loco \(\alpha\) substituta, horum factorum unus per \(p\) divisibilis fiat. Praeterea adnotamus pro quolibet numero \(\xi\) unum, non plures, factorum \(f(\xi)\), \(f(\xi^{2})\), \(f(\xi^{3})\) etc. per \(p\) divisibilem esse, si enim simul esset \(f(\xi)\equiv 0\) et \(f(\xi^{r})\equiv 0 \mo{p}\), per congruentiam \(\xi\equiv\alpha \mo{f(\alpha)}\) etiam esse deberet \(f(\alpha^{r})\equiv 0 \mo{f(\alpha)}\), duo igitur factores \(f(\alpha)\) et \(f(\alpha^{r})\) aequales esse deberent, quod fieri non posse supra demonstravimus. Quum radices congruentiae \(1+\xi+\xi^{2}+\ldots+\xi^{\lambda-1}\equiv 0 \mo{p}\) omnes tanquam potestates unius radicis repraesentari possint, alia quacunque radice loco \(\xi\) substituta, alium etiam factorem producti \(f(\xi).f(\xi^{2}),\Sic{79}f(\xi^{3})\ldots f(\xi^{\lambda-1})\) per \(p\) divisibilem fieri patet, \emph{singuli igitur \(\lambda-1\) factores \(f(\alpha)f(\alpha^{2})\ldots f(\alpha^{\lambda-1})\) cum singulis \(\lambda-1\) radicibus congruentiae \(1+\xi+\xi^{2}+\ldots+\xi^{\lambda-1}\equiv 0\) ita conjuncti sunt, ut pro certa radice \(\xi\) certus etiam illorum factorum, si \(\xi\) loco \(\alpha\) substituitur, per \(p\) divisibilis fiat, idemque sit divisor numeri \(\xi-\alpha\).}

Jam eo pervenimus ut quaestionem gravissimam absolvere possimus: utrum plures numeri complexi eandem normum\Sic{80}, quae numerus primus est, habere possint an non, sive an idem numerus primus \(p\), pluribus modis diversis in \(\lambda-1\) factores primos complexos dissolvi possit. Fingamus duos numeros complexos \(f(\alpha)\) et \(\varphi(\alpha)\Sic{81}\) eandem normam \(p\), numerum primum, habere, ita ut sit
\[\begin{aligned} p&=f(\alpha)f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1})\\ p&=\psi(\alpha)\psi(\alpha^{2})\psi(\alpha^{3})\ldots\psi(\alpha^{\lambda-1}). \end{aligned}\] \NFolio{K20}{14}Quum singuli factores horum productorum ad singulas radices congruentiae \(1+\xi+\xi^{2}+\ldots+\xi^{\lambda-1}\equiv 0 \mo{p}\) pertineant, alterius producti factores ita dispositos accipiamus, ut \(\psi(\alpha)\) et \(f(\alpha)\) ad eandem radicem \(\xi\) pertineant, quo facto uterque etiam erit divisor numeri \(\xi-\alpha\) atque \(\psi(\xi)\equiv 0\), \(f(\xi)\equiv 0 \mo{p}\). Inde positis
\[\begin{gathered} \psi(\alpha)=c+c_1\alpha+c_2\alpha^{2}+\ldots+c_{\lambda-1}\alpha^{\lambda-1}\\ F(\alpha)=f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1})=A+A_1\alpha+A_2\alpha^{2}+\ldots+A_{\lambda-1}\alpha^{\lambda-1}\\ \text{ et }\psi(\alpha).F(\alpha)=C+C_1\alpha+C_2\alpha^{2}+\ldots+C_{\lambda-1}\alpha^{\lambda-1} \end{gathered}\]
hoc producto per multiplicationem evoluto habemus:
\[\begin{array}{llllll} C&=Ac&+A_{\lambda-1}c_1&+A_{\lambda-2}c_2&+\ldots&+A_1c_{\lambda-1}\\ C_1&=A_1c&+Ac_1&+A_{\lambda-1}c_2&+\ldots&+A_2c_{\lambda-1}\\ \vdots&&&\vdots&&\\ C_{\lambda-1}&=A_{\lambda-1}c&+A_{\lambda-2}c_1&+A_{\lambda-3}c_2&+\ldots&+Ac_{\lambda-1} \end{array}\]
et si harum aequationum binae contiguae subtrahuntur:
\Wide{\normalsize}{3.5pt}{\[\begin{array}{llllll} C-C_1&=(A-A_1)c&+(A_{\lambda-1}-A)c_1&+(A_{\lambda-2}-A_{\lambda-1})c_2&+\ldots&+(A_1-A_2)c_{\lambda-1}\\ C_1-C_2&=(A_1-A_2)c&+(A-A_1)c_1&+(A_{\lambda-1}-A)c_2&+\ldots&+(A_2-A_3)c_{\lambda-1}\\ \vdots&&&\vdots&&\\ C_{\lambda-2}-C_{\lambda-1}&=(A_{\lambda-2}-A_{\lambda-1})c&+(A_{\lambda-3}-A_{\lambda-2})c_1&+(A_{\lambda-1}\Sic{82}-A_{\lambda-3})c_2&+\ldots&+(A_{\lambda-1}-A)c_{\lambda-1} \end{array}\]}
quae per congruentias \((B)\) \Go{or-4-s5}{§ 5} mutantur in
\[\begin{array}{lll} C-C_1&\equiv(A-A_1)(c+c_1\xi+c_2\xi^{2}+\ldots+c_{\lambda-1}\xi^{\lambda-1})&\\ C_1-C_2&\equiv(A_1-A_2)(c+c_1\xi+c_2\xi^{2}+\ldots+c_{\lambda-1}\xi^{\lambda-1})&\mo{p}\\ \vdots&\qquad\vdots&\\ C_{\lambda-2}-C_{\lambda-1}&\equiv(A_{\lambda-2}-A_{\lambda-1})(c+c_1\alpha+c_2\alpha^{2}+\ldots+c_{\lambda-1}\alpha^{\lambda-1}\Sic{83})& \end{array}\]
et quum sit \(\psi(\xi)=c+c_1\xi+c_2\xi^{2}+\ldots+c_{\lambda-1}\xi^{\lambda-1}\equiv 0 \mo{p}\), habemus
\[C\equiv C_1\equiv C_2\equiv\ldots\equiv C_{\lambda-1}, \mo{p}\]
unde sequitur ut productum \(\psi(\alpha).F(\alpha)\) per \(p\) divisibile sit, itaque ponere licet
\[\psi(\alpha).F(\alpha)=p\varphi(\alpha)\]
et quum sit \(p=f(\alpha).F(\alpha)\), factore communi \(F(\alpha)\) sublato habemus
\[\varphi(\alpha)\Sic{84}=f(\alpha).\varphi(\alpha)\]
unde etiam
\[N\psi(\alpha)=Nf\alpha)\Sic{85}N\varphi(\alpha)\]
et quia \(Nf(\alpha)=N\psi(\alpha)=p\), hoc factore omisso est
\[N\varphi(\alpha)=1\] \NFolio{K20}{15}ergo \(\varphi(\alpha)\) est unitas complexa, atque habemus theorema: \emph{Omnes numeri complexi ejusdem normae, quae uumerus\Sic{86} primus est, non inter se differunt nisi unitatibus complexis, quibus multiplicatae\Sic{87} esse possunt.} Ad diverstitatem\Sic{88} numerorum conjunctorum, quae obvia est, hic non respicimus. Idem theorema etiam hoc modo enuntiari potest: \emph{Si numerus primus realis aliquo modo in \(\lambda-1\) factores complexos dissolvi potest, idem semper infinitis aliis modis tanquam productum \(\lambda-1\) factorum complexorum repraesentari potest, qui vero e factoribus unius repraesentationis, unitatum complexarum ope, omnes eruuntur.}

\Head{\SecMark{4-s7}{§ 7}§ 7.}
Facile inveniuntur numeri complexi, quorum normae factorem \(p\), numerum primum formae \(m\lambda+1\), implicant. Nam \emph{si \(\xi\) est radix aliqua congruentiae \(1+\xi+\xi^{2}+\ldots+\xi^{\lambda-1}\equiv 0 \mo{p}\), et si coëfficientes numeri complexi \(\psi(\alpha)=a+a_1\alpha+a_2\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\) congruentiae \(a+a_1\xi+a_2\xi^{2}+\ldots+a_{\lambda-1}\xi^{\lambda-1}\equiv 0\) satisfaciunt, semper est} \(N\psi(\alpha)\equiv 0 \mo{p}\). Etenim si ponimus
\[a_1(\xi-\alpha)+a_2(\xi^{2}-\alpha^{2})+a_3(\xi^{3}-\alpha^{3})+\ldots+a_{\lambda-1}(\xi^{\lambda-1}-\alpha^{\lambda-1})=pP-\psi(\alpha)\]
et si alteri parti hujus aequationis forma datur \((\xi-\alpha)\varphi(\alpha)\) est
\[\psi(a\Sic{89})=pP-(\xi-\alpha)\varphi(\alpha)\]
cujus numeri complexi normam factorem \(p\) habere patet siquidem, quod posuimus, norma numeri \(\xi-\alpha\), i. e. \(1+\xi+\xi^{2}+\ldots\Sic{90}\xi^{\lambda-1}\) per \(p\) divisibilis est.

Hujus theorematis ope \emph{omnes} numeros complexos inveniri, quorum normae factorem \(p\) habeant, inde apparet, quod theorema inversum etiam valet, scilicet: \emph{Si norma numeri complexi \(\psi(\alpha)=a+a_1\alpha+a_2\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\) factorem \(p\) implicat, semper datur radix aliqua \(\xi\) congruentiae \(1+\xi+\xi^{2}+\ldots+\xi^{\lambda-1}\equiv 0 \mo{p}\), quae numerum \(\psi(\xi)=a+a_1\xi+a_2\xi^{2}+\ldots+a_{\lambda-1}\xi^{\lambda-1}\) per \(p\) divisibilem reddat.} Consideremus hanc functionem rationalem integram variabilis \(x\):
\[\psi(x)\psi(x^{2})\psi(x^{3})\ldots\psi(x^{\lambda-1})-N\psi(\alpha)\]
quae quum manifesto evanescat pro \(x=\alpha\), \(\alpha^{2}\), \(\alpha^{3}\), \(\ldots\) \(\alpha^{\lambda-1}\), factorem \(1+x+x^{3}\Sic{91}+\ldots+x^{\lambda-1}\) habere debet, eamque ob causam, si \(x\) radici alicui congruentiae \(1+x+x^{2}+\ldots+x^{\lambda-1}\equiv 0 \mo{p}\) aequalis ponitur per \(p\) divisibisis\Sic{92} est; inde si hujus congruentiae radicem aliquam, uti supra fecimus, littera \(\xi\) denotamus, semper unus factorum producti \(\psi(\xi)\psi(\xi^{2})\psi(\xi^{3})\ldots\psi(\xi^{\lambda-1})\) per \(p\) divisibilis esse \NFolio{K20}{16}debet. Praeterea quia omnes radices illius congruentiae unius radicis \(\xi\) potestates sunt, sponte apparet pro alia radice \(\xi\) alium etiam factorem hujus producti per \(p\) divisibilem fieri, itaque pro quolibet factore certa quaedam radix \(\xi\) exstare debet, qua substituta nihilo congruus reddatur.

\Head{\SecMark{4-s8}{§ 8}§ 8.}
Postquam demonstravimus quo modo infinitus numerus complexorum numerorum omnium inveniatur, quorum normae factorem \(p\) habeant, quaerendum nobis videtur an semper inter hos numeros complexos exstent quarum\Sic{93} norma sit ipse numerus \(p\), sive quod idem est, an quilibet numerus primus \(p\) formae \(m\lambda+1\) in \(\lambda-1\) factores primos conjunctos diffindi possit. Ad hunc finem ponamus esse \(p=f(\alpha)f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1})\), et videamus quae inde pro numero \(p\) sequantur. Hujus producti factores secundum radices unitatis \(\alpha\), \(\alpha^{2}\), \(\alpha^{3}\), \(\ldots\) \(\alpha^{\lambda-1}\), quas continent in periodos dividamus. Productum factorum eorum qui ad eandem periodum pertinent, ex notis \Name{Cl. Gaussii} theorematis, erit functio rationalis integra linearis omnium periodorum similium. Jam si \(\lambda-1\) factoribus \(e\) et \(f\) constat, et \(e\) periodi \(f\) terminorum accipiuntur, quas \Name{Gaussii} signis designamus \((f,1)\), \((f,g)\), \((f,g^{2})\) \(\ldots\) \((f,g^{e-1})\), productum eorum factorum, qui eandem periodum constituunt hanc formam habet:
\[b+b_1(f,1)+b_2(f,g)+\ldots+b_e(f,g^{e-1})\]
et simili modo producta factorum qui ceteras periodos conficiunt
\[\begin{gathered} b+b_1(f,g)+b_2(f,g^{2})+\ldots+b_e(f,1)\\ b+b_1(f,g^{2})+b_2(f,g^{3})+\ldots+b_e(f,g)\\ \text{etc.}\quad\text{etc.} \end{gathered}\]
quarum omnium productum quum sit functio invariabilis (symmetrica) omnium periodorum, ab iis periodis liberum est, et formam certam gradus \(e\) et \(e+1\) indeterminatorum \(b\), \(b_1\), \(b_2\), \(\ldots\) \(b_e\) efficit, qui facile ad \(e\) indeterminatos numeros reducuntur. Igitur si \(e\), \(e'\), \(e''\) \(\ldots\) sunt divisores numeri \(\lambda-1\), numerus \(p\) repraesentari debet per formam certam gradus \(e\) et \(e\) indeterminatorum, idemque per formam gradus \(e'\) et \(e'\) indeterminatorum etc. Hoc autem pro certis numeris \(p\) et \(\lambda\) fieri non posse facillime intelligitur ex forma secundi gradus et duorum indeterminatorum, quam \(p\) habere debet, si in \(\lambda-1\) factores \NFolio{K20}{17}primos complexos diffindi potest; duae enim periodi, quarum altera ad residua quadratica, altera ad nonresidua pertinet, valores habent \(\frac{-1+\sqrt{\pm\lambda}}{2}\) et \(\frac{-1-\sqrt{\pm\lambda}}{2}\), inde productum ex altera semissi factorum complexorum numeri \(p\) compositum hanc formam habebit \(\frac{a\pm b\sqrt{\pm\lambda}}{2}\) et ipse numerus \(p\) habebit formam \(p=\frac{a^{2}\mp\lambda b^{2}}{4}\) seu \(4p=a^{2}\mp\lambda b^{2}\), quam numeri formae \(m\lambda+1\) non semper patiuntur, siquidem praeter formam principalem aliae quoque formae non aequivalentes secundi gradus, determinantis \(\mp\lambda\Sic{94}\), locum habent. Simili modo etiam altiorum graduum formae impedimento esse possunt, quominus numerus \(p\) in \(\lambda-1\) factores primos complexos dissolvi queat.

Quia numeri primi reales formae \(m\lambda+1\) non semper tanquam producta \(\lambda-1\) factorum complexorum repraesentari possunt, multis etiam numerorum integrorum realium proprietatibus simplicibus numeri complexi carent. Pro iis generaliter non valet propositio fundamentalis ut quilibet numerus sit productum factorum complexorum simplicium, qui neglectis unitatibus complexis semper iidem sint, re enim vera nonnunquam idem numerus compositus pluribus modis diversis in factores simplices complexos diffindi potest. Eadem res etiam hoc modo enuntiari potest: si numerus complexus per alium numerum complexum ita dividi potest, ut quotiens sit integer complexus, factores simplices divisoris non ubique cum factoribus simplicibus dividendi compensari possunt. Quod ut demonstremus denuo numerum \(\xi\) cognitae illius congruentiae radicem in auxilium vocamus, quae hoc modo in factores dissolvitur: \((\xi-\alpha)(\xi-\alpha^{2})\ldots(\xi-\alpha^{\lambda-1})\equiv 0 \mo{p}\). Jam si factores divisoris \(p\) cum factoribus dividendi tollerentur, \(p\) cum aliquo factorum \(\xi-\alpha\), \(\xi-\alpha^{2}\) etc., factorem communem haberet, ideoque etiam cum singulo quoque. Sit \(f(\alpha)\) hic factor communis numerorum \(p\) et \(\xi-\alpha\), \(f\alpha^{2}\Sic{95}\) erit factor communis numerorum \(p\) et \(\xi-\alpha^{2}\), et ita porro; omnes igitur numeri complexi conjuncti \(f(\alpha)\), \(f(\alpha^{2})\) \(\ldots\) \(f(\alpha^{\lambda-1})\) factores essent numeri \(p\), omnesque inter se diversi, quia \(\xi-\alpha\), \(\xi-\alpha^{2}\) etc., non possunt factores communes habere nisi eos quorum norma sit \(1\) vel \(\lambda\) scilicet \(\alpha-\alpha^{2}\), \(\alpha-\alpha^{3}\) etc. Inde sequeretur ut quilibet numerus primus \(p=m\lambda+1\) esset productum \(\lambda-1\) factorum complexorum conjunctorum, quod in universum non pro omnibus valoribus numerorum \(p\) et \(\lambda\) valere supra demonstravimus. Maxime dolendum \NFolio{K20}{18}videtur, quod haec numerorum realium virtus, ut in factores primos dissolvi possint, qui pro eodem numero semper iidem sint, non eadem est numerorum complexorum, quae si esset tota haec doctrina, quae magnis adhuc difficultatibus laborat, facile absolvi et ad finem perduci posset. Eam ipsam ob causam numeri complexi, quos hic tractamus, imperfecti esse videntur, et dubium inde oriri posset, utrum hi numeri complexi ceteris qui fingi possint praeferendi, an alii quaerendi essent, qui in hac re fundamentali analogiam cum numeris integris realibus servarent. Attamen hi numeri complexi qui unitatis radicibus et numeris integris realibus componuntur, non ex arbitrio facti sunt, sed ex ipsa doctrina numerorum procreati, atque ipsorum ea ratio est, ut in doctrina sectionis circuli et residuorum potestatum altiorum ulterius promovenda iis carere nullo modo possimus.

\Head{\SecMark{4-s9}{§ 9}§ 9.}
Quum numerorum primorum formae \(m\lambda+1\) alii in \(\lambda-1\) factores complexos discerpi possint, alii non possint, e re est ut inveniatur qui et quales sint ii numeri \(\lambda\) et \(p\), pro quibus talis repraesentatio locum habet, atque ut pro iis qui minorem tantum numerum factorum primorum habent, horum factorum numerus et forma propria indagetur, quod vero problema ulterioribus virorum doctorum perscrutationibus relinquendum est. Ipse ut hanc rem accuratius cognoscerem, et ut exemplis docerer, omnium numerorum primorum infra mille, qui formas habent
\[5m+1, 7m+1, 11m+1, 13m+1, 17m+1, 19m+1 \text{ et } 23m+1\]
factores primos computavi, et methodos quibus usus sum et ipsos factores primos computatos hoc loco in publicum edam.

Altera methodus factore communi duorum numerorum complexorum inveniendo nititur, quod problema simili modo solvendum est atque pro numeris integris realibus. Si \(\varphi(\alpha)\) et \(f(\alpha)\) sunt numeri complexi quorum factor communis maximus investigandus est, et \(N\varphi(\alpha)>Nf(\alpha)\), a numero fracto \(\frac{\varphi(\alpha)}{f(\alpha)}\) numerum certum integrum subtraho \(\psi(\alpha)\), quem siquidem fieri potest ita eligo, ut norma residui sit minor unitate, sive
\[N\left(\frac{\varphi(\alpha)}{f(\alpha)}-\psi(\alpha)\right)<1.\] \NFolio{K20}{19}Ut hoc efficiatur evolvo productum \(F(\alpha)=f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1})\) ejusque auxilio etiam productum
\[\varphi(\alpha)F(\alpha)=C+C_1\alpha+C_2\alpha^{2}+\ldots+C_{\lambda-1}\alpha^{\lambda-1}\]
porro accipio \(\psi(\alpha)=c+c_1\alpha+c_2\alpha^{2}+\ldots+c_{\lambda-1}\alpha^{\lambda-1}\), et simpliciter scribo \(n\) loco \(Nf(\alpha)\). Inde erit
\[\frac{\varphi(\alpha)}{f(\alpha)}-\psi(\alpha)=\frac{\varphi(\alpha)F(\alpha)}{n}-\psi(\alpha)\]
et posito
\[\frac{\varphi(\alpha)F(\alpha)}{n}-\psi(\alpha)=k+k_1\alpha+k_2\alpha^{2}+\ldots+k_{\lambda-1}\alpha^{\lambda-1}\]
erit
\[k=\frac{C}{n}-c, k_1=\frac{C_1}{n}-c_1, k_2=\frac{C_2}{n}-c_2 \text{ etc.}\]
Jam numeros \(c\), \(c_1\), \(c_2\) etc. ita eligo ut integri maximi sint, qui singulis fractionibus \(\frac{C}{n}\), \(\frac{C_1}{n}\), \(\frac{C_2}{n}\) etc., contineantur, quo facto numeri \(k\), \(k_1\), \(k_2\) etc., omnes erunt positivi et minores unitate. Certo talis numeri complexi \(k+k_1\alpha+k_2\alpha^{2}+\ldots+k_{\lambda-1}\alpha^{\lambda-1}\) norma parva erit, sed semper eam unitate minorem fore nondum liquet, neque etiam semper res ita se habet. Hoc autem loco nobis notandum est numeros \(k\), \(k_1\), \(k_2\) etc., iis conditionibus quas posuimus nondum plane determinatos esse, omnibus enim coëfficientibus \(C\), \(C_1\), \(C_2\) etc., eodem numero auctis, \(\varphi(\alpha).F(\alpha)\) non mutatur, sed numeri integri maximi, qui fractionibus \(\frac{C}{n}\), \(\frac{C_1}{n}\), \(\frac{C_2}{n}\) etc., insunt, revera mutari possunt. Nam si numeros \(C\), \(C_1\), \(C_2\) etc. omnes aqualiter\Sic{96} crescentes accipimus, numeri \(k\), \(k_1\), \(k_2\) etc., omnes eodem modo crescent, usque dum maximus eorum unitatem superaverit, quo facto unitate minuendus est, et subito omnium minimus fit. Eadem mutatione repetita patet in universum obtineri \(\lambda\) numeros complexos \(k+k_1\alpha+k_2\alpha^{2}+\ldots+k_{\lambda-1}\alpha^{\lambda-1}\), quorum normae diversae sint. Jam si vel omnium harum normarum nulla unitate minor existet, methodus nostra nos deficit, hunc autem defectum non methodo vitio dandum, sed rei ipsius natura necessarium esse, infra demonstrabitur. Si vero, quod fere semper evenire solet, talis norma unitate minor fit, habemus
\[N\left(\frac{\varphi(\alpha)}{f(\alpha)}-\psi(\alpha)\right)<1 \text{ ideoque } N(\varphi(\alpha)-f(\alpha)\psi(\alpha))<Nf(\alpha).\] \NFolio{K20}{20}Posito \(\varphi(\alpha)-f(\alpha)\psi(\alpha)=R(\alpha)\) patet factorem maximum communem numerorum \(\varphi(\alpha)\) et \(f(\alpha)\) eundem esse numerorum \(f(\alpha)\) et \(R(\alpha)\), unde indagatio factoris communis eo reducta est, ut aliorum duorum numerorum, quorum normae minores sunt, factor communis quaerendus sit. Itaque hac methodo repetita, nisi forte casus ille adversus evenit, quem supra commemoravimus, tandem ad duos numeros pervenimus, quorum alter factor alterius, ideoque hic ipse factor communis est quem quaerimus; cujus norma si unitas est, numeri illi sunt inter se primi.

Facile haec methodus ad factores primos numeri \(p=m\lambda+1\) indagandos applicari potest, siquidem \(p\) revera est productum \(\lambda-1\) factorum conjunctorum. Quem ad finem quaeratur radix aliqua \(\xi\) congruentiae \(1+\xi+\xi^{2}+\ldots+\xi^{\lambda-1}\equiv 0 \mo{p}\), quae si \(p\) in \(\lambda-1\) factores conjunctos diffindi potest, semper talis est, ut \(\xi-\alpha\) et \(p\) factorem complexum communem habeant. Hic igitur, secundum methodum traditam inventus, erit factor simplex complexus numeri \(p\). Supra vidimus pro certis numeris \(p\) et \(\lambda\) talem factorem communem numerorum \(\xi-\alpha\) et \(p\) non adesse, quamvis norma numeri \(\xi-\alpha\) per \(p\) divisibilis sit, porro si per methodum traditam numeri complexi normarum minorum quaeruntur, patet eorum omnium normas per \(p\) divisibiles esse, quam ob rem nullo modo ad normam unitatem pervenire possumus, semper igitur factor communis ab unitate diversus inveniretur, etiam ubi talem factorem non adesse demonstravimus, nisi in omnibus iis calculis eveniret ut norma istius numeri complexi fracti \(k+k_1\alpha+k_2\alpha^{2}+\ldots+k_{\lambda-1}\alpha^{\lambda-1}\) minor unitate fieri non posset, qua conditione methodus nostra ad finem propositum perducere non potest.

Altera methodus minus quidem directa tamen multo faciliori negotio factores primos complexos numeri \(p=m\lambda+1\) praebet. In hac omnes congruentiae \(1+\xi+\xi^{2}+\ldots+\xi^{\lambda-1}\equiv 0 \mo{p}\) radices \(\xi\), \(\xi^{2}\), \(\xi^{3}\) etc., in usum vocamus, quibus e canone arithmetico a \Name{Cl. Jacobi} edito depromtis, sive alio modo inventis, solutiones congruentiae \(a+a_1\xi+a_2\xi^{2}+\ldots+a_{\lambda-1}\xi^{\lambda-1}\equiv 0 \mo{p}\) quaerimus, ex quovis systemate numerorum \(a\), \(a_1\), \(a_2\), \(\ldots\) \(a_{\lambda-1}\), qui huic congruentiae satisfaciunt numerum complexum \(f(\alpha)=a+a_1\alpha+a_2\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\) componimus, et ex omnibus iis numeris, quarum\Sic{97} normae per theorema supra demonstratum \Go{or-4-s7}{§ 7}. factorem \(p\) habent, eam eligimus quae\Sic{98} simplicissima sit, et normam quam minimam habere videatur, quae jam ipsa computanda est, ut appareat utrum revera \NFolio{K20}{21}ipsi numero \(p\) an multiplo ejus aequalis sit. Si eveniret hanc normam non esse ipsum \(p\), sed ejus multiplum e numeris complexis quarum\Sic{99} normae per \(p\) divisibiles sunt alius quaerendus et examinandus esset, et ita porro. Si vero horum numerorum complexorum nullus ipsam normam \(p\) habet, hic numerus primus \(p\) iis adnumerandus est, qui \(\lambda-1\) factoribus complexis conjunctis non sunt compositi.

\Head{\SecMark{4-s10}{§ 10}§ 10.}
Antequam ipsos numerorum primorum realium factores primos complexos quos invenimus literis consignamus pauca de iis praemittere convenit. Pro \(\lambda=5\), \(7\), \(11\), \(13\), \(17\) et \(19\) omnes numeros primos formae \(m\lambda+1\) in primo mille contentos in \(\lambda-1\) factores dissolvimus, primus numerus \(\lambda\), pro quo hoc genus factorum primorum non semper datur, est numerus \(\lambda=23\); inter octo enim numeros primos formae \(23m+1\), qui minores sunt quam mille, tres sunt qui viginti duobus factoribus primis constant, reliquos autem quinque, qui quum formam quadraticam \(4p=a^{2}+23b^{2}\) non patiantur, in viginti duo factores conjunctos dissolvi non possunt, in undecim factores primos complexos discerpere nobis contigit. Tales numeri eundem characterem habere videntur ac numeri primi qui non sunt formae \(m\lambda+1\), quos de hac nostra commentatione exclusimus, hi omnes habent minorem numerum factorum complexorum primorum, qui non tam radicum singularum aequationis \(\alpha^{\lambda}=1\) quam periodorum functiones lineares sunt. Simili enim modo horum quinque numerorum primorum factores primi complexi, quos invenimus, periodos binarum radicum continent. Quibus praemissis ipsos factores inventos tradimus.

\Head{\SecMark{4-h99}{1) Si λ=5, et α radix aequationis α\string^5=1}1) Si \(\lambda=5\), et \(\alpha\) radix aequationis \(\alpha^{5}=1\).}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{rlrl} 11&=N(2+\alpha)&181&=N(4+3\alpha)\\ 31&=N(2-\alpha)&191&=N(4+\alpha+2\alpha^{2})\\ 41&=N(3+2\alpha+\alpha^{2})&211&=N(3-2\alpha)\\ 61&=N(3+\alpha)&241&=N(4-\alpha+\alpha^{2})\\ 71&=N(3-\alpha+\alpha^{2})&251&=N(5+2\alpha+\alpha^{4})\\ 101&=N(3+\alpha-\alpha^{2})&271&=N(3-3\alpha+\alpha^{2})\\ 131&=N(3+\alpha-\alpha^{4})&281&=N(4+\alpha-\alpha^{2})\\ 151&=N(3+2\alpha-\alpha^{4})&311&=N(5+3\alpha+2\alpha^{2}+\alpha^{3}) \end{array}\]
\NFolio{K20}{22}\[\begin{array}{rlrl} 331&=N(4-2\alpha+\alpha^{2})&661&=N(5+\alpha-\alpha^{2}+3\alpha^{3})\\ 401&=N(4+3\alpha-\alpha^{4})&691&=N(3-3\alpha-2\alpha^{2})\\ 421&=N(5+2\alpha+2\alpha^{2})&701&=N(4-\alpha-2\alpha^{2}+\alpha^{3})\\ 431&=N(4-2\alpha-\alpha^{4})&751&=N(6+4\alpha+3\alpha^{2})\\ 461&=N(4-\alpha-\alpha^{2})&761&=N(5-2\alpha+\alpha^{2})\\ 491&=N(5+3\alpha+\alpha^{3})&811&=N(3-3\alpha-2\alpha^{2}+\alpha^{3})\\ 521&=N(5+\alpha)&821&=N(4-\alpha-2\alpha^{2}+2\alpha^{3})\\ 541&=N(3-3\alpha-\alpha^{2})&881&=N(6+2\alpha+\alpha^{2})\\ 571&=N(6+5\alpha+3\alpha^{2})&911&=N(5+\alpha^{2}-2\alpha^{4})\\ 601&=N(5+2\alpha-\alpha^{2})&941&=N(4+3\alpha-3\alpha^{2}-\alpha^{3})\\ 631&=N(4-2\alpha-\alpha^{3})&971&=N(5-2\alpha-\alpha^{4})\\ 641&=N(5+3\alpha+4\alpha^{2})&991&=N(6+\alpha+\alpha^{3}) \end{array}\]\par\endgroup

\Head{\SecMark{4-h101}{2) Si λ=7, et α est radix aequationis α\string^7=1}2) Si \(\lambda=7\), et \(\alpha\) est radix aequationis \(\alpha^{7}=1\).}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{rlrl} 29&=N(1+\alpha-\alpha^{2})&491&=N(3+\alpha+\alpha^{3}-\alpha^{5})\\ 43&=N(2+\alpha)&547&=N(3+\alpha)\\ 71&=N(2+\alpha+\alpha^{3})&617&=N(2+\alpha+\alpha^{2}-\alpha^{5}\Sic{100})\\ 113&=N(2-\alpha+\alpha^{5})&631&=N(2+2\alpha-\alpha^{2}+\alpha^{3}+\alpha^{6})\\ 127&=N(2-\alpha)&659&=N(2+2\alpha-\alpha^{2}+\alpha^{5})\\ 197&=N(3+\alpha+\alpha^{5}+\alpha^{6})&673&=N(4+3\alpha+2\alpha^{2}+\alpha^{4}+2\alpha^{6})\\ 211&=N(3+\alpha+2\alpha^{2})&701&=N(3+\alpha+\alpha^{4}-\alpha^{5}+\alpha^{6})\\ 239&=N(3+2\alpha+2\alpha^{2}+\alpha^{3})&743&=N(3+2\alpha-\alpha^{3}-\alpha^{4})\\ 281&=N(2-\alpha-2\alpha^{3})&757&=N(3+2\alpha+\alpha^{3})\\ 337&=N(2+\alpha-\alpha^{2}-\alpha^{4}\Sic{101})&827&=N(2+2\alpha-\alpha^{4}-\alpha^{6})\\ 379&=N(3+2\alpha+\alpha^{2})&883&=N(2-\alpha^{2}-2\alpha^{3}-\alpha^{5})\\ 421&=N(3+\alpha+\alpha^{2})&911&=N(3+2\alpha-\alpha^{3}+\alpha^{4})\\ 449&=N(2+\alpha-\alpha^{3}-\alpha^{6})&953&=N(3+\alpha-\alpha^{2}-\alpha^{3})\\ 463&=N(3+2\alpha)&967&=N(2+2\alpha-\alpha^{3}+2\alpha^{5}) \end{array}\]\par\endgroup

\Head{\SecMark{4-h103}{3) Si λ=11, et α est radix aequationis α\string^11=1}3) Si \(\lambda=11\), et \(\alpha\) est radix aequationis \(\alpha^{11}=1\).}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{rlrl} 23&=N(1+\alpha+\alpha^{9})&89&=N(1+\alpha+\alpha^{4}+\alpha^{6})\\ 97\Sic{102}&=N(1+\alpha+\alpha^{2}+\alpha^{4}+\alpha^{5})&199&=N1+\alpha-\alpha^{2})\Sic{103} \end{array}\]
\NFolio{K20}{23}\[\begin{array}{rlrl} 331&=N(1-\alpha+\alpha^{3}+\alpha^{5})&661&=N(1+\alpha-\alpha^{2}+\alpha^{4}-\alpha^{8})\\ 353&=N(1+\alpha+\alpha^{3}+\alpha^{4}-\alpha^{7})&683&=N(2+\alpha)\\ 397&=N(1+\alpha+\alpha^{6}-\alpha^{7})&727&=N(1+\alpha+\alpha^{3}-\alpha^{8}-\alpha^{9})\\ 419&=N(1+\alpha-\alpha^{2}+\alpha^{3})&859&=N(1+\alpha+\alpha^{2}+\alpha^{3}+\alpha^{7}-\alpha^{8})\\ 463&=N(1-\alpha-\alpha^{2}+\alpha^{5}+\alpha^{6})&881&=N(1+\alpha+\alpha^{2}+\alpha^{3}-\alpha^{4}-\alpha^{7}-\alpha^{9})\\ 617&=N(2+\alpha+\alpha^{3}+\alpha^{10})&947&=N(2+\alpha^{3}-\alpha^{4}-\alpha^{6})\\ \multicolumn{4}{c}{991=N(2+\alpha+\alpha^{3})} \end{array}\]\par\endgroup

\Head{\SecMark{4-h105}{4) Si λ=13, et α radix aequationis α\string^14=1}4) Si \(\lambda=13\), et \(\alpha\) radix aequationis \(\alpha^{14}\Sic{104}=1\).}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{rlrl} 53&=N(1+\alpha+\alpha^{3})&521&=N(1+\alpha-\alpha^{12})\\ 79&=N(1-\alpha+\alpha^{10})&547&=N(1-\alpha-\alpha^{2}+\alpha^{3}+\alpha^{6})\\ 131&=N(1-\alpha+\alpha^{11})&599&=N(1+\alpha-\alpha^{7}+\alpha^{8}+\alpha^{11}\Sic{105})\\ 157&=N(1+\alpha+\alpha^{2}+\alpha^{5})&677&=N(1-\alpha-\alpha^{4}+\alpha^{6}+\alpha^{9})\\ 313&=N(1-\alpha+\alpha^{3}+\alpha^{6})&959\Sic{106}&=N(1+\alpha-\alpha^{2}-\alpha^{5}+\alpha^{7})\\ 443&=N(1+\alpha-\alpha^{3}+\alpha^{8})&911&=N(1+\alpha^{3}+\alpha^{5}-\alpha^{7}-\alpha^{11})\\ \multicolumn{4}{c}{937=N(1+\alpha^{3}-\alpha^{7}+\alpha^{8}-\alpha^{10})} \end{array}\]\par\endgroup

\Head{\SecMark{4-h107}{5) Si λ=17, et α radix aequationis α\string^17=1}5) Si \(\lambda=17\), et \(\alpha\) radix aequationis \(\alpha^{17}=1\).}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{rlrl} 103&=N(1+\alpha^{2}+\alpha^{9})&443&=N(1+\alpha+\alpha^{2}+\alpha^{3}-\alpha^{15})\\ 137&=N(1+\alpha-\alpha^{3})&613&=N(1+\alpha^{2}-\alpha^{3})\\ 239&=N(1+\alpha+\alpha^{3})&647&=N(1+\alpha+\alpha^{13}+\alpha^{15})\\ 307&=N(1-\alpha+\alpha^{7})&919&=N(1+\alpha+\alpha^{4}+\alpha^{5}+\alpha^{9})\\ 409&=N(1-\alpha^{3}+\alpha^{8})&953&=N(1+\alpha+\alpha^{9}-\alpha^{13}) \end{array}\]\par\endgroup

\Head{\SecMark{4-h109}{6) Si λ=19, et α radix aequationis α\string^19=1}6) Si \(\lambda=19\), et \(\alpha\) radix aequationis \(\alpha^{19}=1\).}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{rlrl} 191&=N(1+\alpha+\alpha^{16})&457&=N(1+\alpha+\alpha^{3})\\ 229&=N(1-\alpha-\alpha^{5})&571&=N(1+\alpha+\alpha^{2}+\alpha^{3}-\alpha^{5})\\ 419&=N(1+\alpha-\alpha^{8})&647&=N(1-\alpha^{2}+\alpha^{9})\\ \multicolumn{4}{c}{761=N(1-\alpha^{2}+\alpha^{12})} \end{array}\]\par\endgroup

\NFolio{K20}{24}\Head{\SecMark{4-h111}{7) Si λ=23, et α radix aequationis α\string^23=1}7) Si \(\lambda=23\), et \(\alpha\) radix aequationis \(\alpha^{23}=1\).}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{rlrl} 599&=N(1+\alpha^{15}-\alpha^{16})&691&=N(1+\alpha+\alpha^{5})\\ \multicolumn{4}{c}{829=N(1+\alpha^{11}+\alpha^{20})} \end{array}\]
reliqui numeri primi formae \(23m+1\) infra mille undecim factoribus primis constant; habet
\[\begin{array}{rcl} 47&\text{factorem}&\alpha^{10}+\alpha^{13}+\alpha^{8}+\alpha^{15}+\alpha^{7}+\alpha^{16}\\ 139&\text{„}&\alpha^{10}+\alpha^{13}+\alpha^{8}+\alpha^{15}+\alpha^{4}+\alpha^{19}\\ 277&\text{„}&2+\alpha+\alpha^{22}+\alpha^{7}+\alpha^{16}\\ 461&\text{„}&\alpha+\alpha^{22}+\alpha^{10}+\alpha^{13}+\alpha^{8}+\alpha^{15}+\alpha^{9}+\alpha^{14}\\ 967&\text{„}&2+\alpha^{11}+\alpha^{12}+\alpha^{4}+\alpha^{19} \end{array}\]\par\endgroup

\Head{\SecMark{4-s11}{§ 11}§ 11.}
Quae de numeris complexis et de eorum factoribus primis commentati sumus ad doctrinam de sectione circuli felicissimo successu applicari possunt. In hac enim doctrina tales numeri complexi eorumque producta maximi momenti sunt, quorum vera indoles in luce clarissima ponitur si in factores primos diffinduntur.

Sit \(p\) numerus primus realis formae \(m\lambda+1\), \(\alpha\) radix imaginaria aequationis \(\alpha^{\lambda}=1\), \(g\) radix primitiva numeri primi \(p\), et
\[(\alpha,x)=x+\alpha x^{g}+\alpha^{2}x^{g^{2}}+\ldots+\alpha^{p-2}x^{g^{p-2}}.\]
Totius fere doctrinae de circuli sectione caput est formae hujus \((\alpha,x)\) potestas exponentis \(\lambda\), quae a radice \(x\) non pendet, sed radicis \(\alpha\) functio rationalis integra est, ideoque numerus complexus ejus generis quod supra tractavimus. Ipsa haec formula \((\alpha,x)\), quam \Name{Cl. Lagrange} primus adhibuit, proprietatibus insignibus gaudet, quarum maximas \Name{Cl. Jacobi} primus invenit:
\[\begin{gathered} (\alpha,x)(\alpha^{-1},x)=p\\ \frac{(\alpha^{m},x)(\alpha^{n},x)}{(\alpha^{m+n},x)}=\psi(\alpha)=A+A_1\alpha+A_2\alpha^{2}+\ldots+A_{\lambda-1}\alpha^{\lambda-1} \end{gathered}\]
numerus complexus \(\psi(\alpha)\) ita semper comparatus est, ut sit
\[\psi(\alpha)\psi(\alpha^{-1})=p.\]

\NFolio{K20}{25}Inde positis
\[\begin{array}{ll} (\alpha,x)(\alpha,x)&=\psi_1(\alpha)(\alpha^{2},x)\\ (\alpha,x)(\alpha^{2},x)&=\psi_2(\alpha)(\alpha^{3},x)\\ (\alpha,x)(\alpha^{3},x)&=\psi_3(\alpha)(\alpha^{4},x)\\ \qquad\vdots&\qquad\vdots\\ (\alpha,x)(\alpha^{\lambda-2},x)&=\psi_{\lambda-2}(\alpha)(\alpha^{\lambda-1},x) \end{array}\]
iisque aequationibus inter se multiplicatis, adhibita formula \((\alpha,x)(\alpha^{-1},x)=p\), fit
\[(\alpha,x)^{\lambda}=p.\psi_1(\alpha)\psi_2(\alpha)\ldots\psi_{\lambda-1}(\alpha)\Sic{107}.\]
Numeri integri complexi, quibus hoc productum constat, \(\psi_1(\alpha)\), \(\psi_2(\alpha)\) etc., a se invicem ita pendent, ut quamvis non singuli, tamen productum omnium per unum eorum exprimi possit. Tali autem reductione non indigemus, si pro numeris complexis \(p\), \(\psi_1(\alpha)\), \(\psi_2(\alpha)\) etc., qui compositi sunt, eorum factores primos adhibemus, quo facto repraesentatio formae \((\alpha,x)^{\lambda}\) solos factores primos conjunctos numeri \(p\) continebit. Disquisitionem nostram ad tales numeros primos \(p\) restringentes, qui in \(\lambda-1\) factores complexos conjunctos diffindi possunt, habemus
\[p=f(\alpha)f(\alpha^{2})f\alpha^{3})\Sic{108}\ldots f(\alpha^{\lambda-1})\]
etiam numeri complexi \(\psi_1(\alpha)\), \(\psi_2(\alpha)\) etc. alios factores primos habere non possunt nisi eos qui in \(p\) reperiuntur, est enim pro quolibet numero \(r\): \(\psi_r(\alpha)\psi_r(\alpha^{-1})=p\) et supra \Go{or-4-s6}{§ 6} demonstravimus numerum \(p\), neglectis unitatibus complexis, quibus factores affecti esse possunt, pluribus modis diversis in \(\lambda-1\) factores primos dissolvi non posse. Quilibet igitur numerorum \(\psi_r(\alpha)\) est productum alterius semissis factorum \(f(\alpha)\), \(f(\alpha^{2})\) etc. et unitas complexa, quae factor accedere potest, si per \(\varphi(\alpha)\) designatur, conditioni \(\varphi(\alpha)\varphi(\alpha^{-1})=1\) satisfacere, ideoque secundum ea quae \Go{or-4-s4}{§ 4} invenimus, simplex unitas \(\pm\alpha^{k}\) esse debet. Inde loco factorum compositorum factoribus simplicibus substitutis, hanc formam habemus:
\[(\alpha,x)^{\lambda}=\pm\alpha^{k}f(\alpha)^{m_1}f(\alpha^{2})^{m_2}f(\alpha^{3})^{m_3}\ldots f\alpha^{\lambda-1})^{m_{\lambda-1}}\Sic{109}\]
in qua \(m_1\), \(m_2\), \(m_3\) etc., sunt exponentes integri positivi, quos jam determinaturi sumus. Primum adhibita formula simplici
\[(\alpha,x)(\alpha^{-1},x)=p=f(\alpha)f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1})\]
sponte elucet esse \(m_1+m_{\lambda-1}=\lambda\), \(m_2+m_{\lambda-2}=\lambda\) etc., i. e. summam binorum exponentium, ab initio et a fine aeque distantium, constantem esse et numero \(\lambda\) \NFolio{K20}{26}aequalem; unde sequitur ut omnes hi exponentes numero \(\lambda\) minores sint. Deinde per formulam generaliorem
\[\frac{(\alpha,x)(\alpha^{r},x)}{(\alpha^{r+1},x)}=\psi_r(\alpha)\]
fit
\[\frac{f(\alpha)^{m_1}f(\alpha^{2})^{m_2}\ldots f(\alpha^{\lambda-1})^{m_{\lambda-1}}.f(\alpha^{r})^{m_1}f(\alpha^{2r})^{m_2}\ldots f(\alpha^{r\lambda-r})^{m_{\lambda-1}}}{f(\alpha^{r+1})^{m_1}f(\alpha^{2r+2})^{m_2}\ldots f(\alpha^{(\lambda-1)(r+1)})^{m_{\lambda-1}}}=(\psi_r(\alpha))^{\lambda}\]
et quia quotiens talium numerorum complexorum, quorum norma est numerus primus, non potest integer esse, nisi singuli factores denominatoris cum factoribus numeratoris compensantur, et quia hic quotiens potestati \(\lambda\) \emph{tae} numeri complexi aequalis est, singulis tribus potestatibus numeri primi \(f(\alpha^{k})\) in unam conjunctis, facile colligitur pro quolibet numero \(k\) esse debere:
\[m_k+m_\mu-m_\nu\equiv 0, \text{ si } \mu\equiv\frac{k}{r}, \nu\equiv\frac{k}{r+1} \mo{\lambda}\]
inde posito \(km_k\equiv n_k\) sive \(m_k\equiv\frac{n_k}{k} \mo{\lambda}\) fit:
\[m_\mu\equiv\frac{n_\mu}{\mu}\equiv\frac{rn_\mu}{k} \text{ et } m_\nu\equiv\frac{n_\nu}{\nu}\equiv\frac{(r+1)n_\nu}{k} \mo{\lambda}\]
iisque substitutis congruentia \(m_k+m_\mu-m_\nu\equiv 0\) mutatur in
\[\frac{n_k}{k}+\frac{r.n_k}{k}\Sic{110}-\frac{(r+1)n_\nu}{k}\equiv 0 \mo{\lambda},\]
unde posito \(k=1\) habemus:
\[n_1+rn_\mu-(r+1)n_\nu\equiv 0, \text{ si } \mu\equiv\frac{1}{r} \text{ et } \nu\equiv\frac{1}{r+1} \mo{\lambda}.\]
Jam si primum facimus \(r=1\), fit \(n_1\) aequale numero \(n\) cujus index congruus est \(1/2\), deinde posito \(r=2\) idem aequalis invenitur numero \(n\) cujus index congruus est \(1/3\), tum posito \(r=3\) etiam \(n\) cujus index \(1/4\) illis aequalis invenitur, et ita porro; numeri autem fracti \(1/1\), \(1/2\), \(1/3\) etc., omnibus numeris integris \(1\), \(2\), \(3\) etc., etsi alio ordine, congrui sunt, modulo \(\lambda\); itaque numeri \(n\) pro omnibus indicibus diversis iidem sunt et omitti possunt, quo facto habemus
\[m_k\equiv\frac{n}{k} \mo{\lambda}\] \NFolio{K20}{27}quae determinatio revera congruentiae \(m_k+m_\mu-m_\nu\equiv 0\) pro quolibet valore numerorum \(k\) et \(r\) satisfacit. Inde habemus theorema insigne: \emph{Si \(f(\alpha)\) est factor primus complexus numeri \(p\), cujus norma est ipse numerus \(p\), est:}
\[(\alpha,x)^{\lambda}=\pm\alpha^{k}f(\alpha)^{m_1}f(\alpha^{2})^{m_2}f(\alpha^{3})^{m_3}\ldots f(\alpha^{\lambda-1})^{m_{\lambda-1}}\tag{C}\]
\emph{et exponentes \(m_1\), \(m_2\), \(m_3\)} etc., \emph{ita determinantur ut sint numeri minimi positivi, qui per exponentes potestatum radicis \(\alpha\), ad quos pertinent, multiplicati omnes eidem numero congrui fiant pro modulo \(\lambda\).} Numerus primus complexus \(f(\alpha)\), alia radice imaginaria aequationis \(\alpha^{\lambda}=1\) accepta, etiam signo \(f(\alpha^{r})\) designari potest, in quo \(r\) est numerus integer arbitrarius, quem si ita eligimus ut sit \(nr\equiv 1 \mo{\lambda}\) exponentes \(m_1\), \(m_2\), \(m_3\) etc. non jam per congruentiam \(m_k\equiv\frac{n}{k}\) sed per hanc simpliciorem \(m_k\equiv\frac{1}{k} \mo{\lambda}\) determinatur\Sic{111}; praeterea quum omnes debeant esse minores quam \(\lambda\), nihil amplius indeterminati relictum est nisi radix \(\alpha\), quae ex omnibus aequationis \(\alpha^{\lambda}=1\) radicibus imaginariis eligenda sit, et unitas simplex \(\pm\alpha^{k}\) qua hoc productum multiplicatum sit. Inde formae \((\alpha,x)^{\lambda}\) repraesentatio, quae sectionis circuli caput est, pro omnibus iis numeris \(p\), qui in \(\lambda-1\) factores complexos conjunctos diffindi possunt, ad simplicitatem maximam perducta est. Omnes enim difficultates et calculi longiores eo revocati sunt, ut numeri \(p=m\lambda+1\) factores primi complexi inveniantur, quod methodorum supra traditarum ope facile perficitur. Quum numerus \(f(\alpha)\) cujus norma est \(p\), siquidem revera talis numerus datur, non plane determinatus sit, sed semper infinite multis modis diversis exhiberi possit, dubium inde oriri posset, quisnam omnium horum numerorum accipiendus sit, nisi productum illud hac virtute gauderet, ut pro omnibus iis diversis numeris semper idem sit. Facile hoc theorematum paragraphi quartae auxilio demonstratur; nam si \(f(\alpha)\) est aliquis numerorum quorum norma est \(p\), ceteros omnes demonstravimus hac forma contineri \(f(\alpha)\varphi(\alpha)\), in qua \(\varphi(\alpha)\) est unitas complexa, inde si \(f(\alpha)\varphi(\alpha)\) loco \(f(\alpha)\) in formula \((C)\) substituitur, accedit factor
\[\varphi(\alpha)^{m_1}\varphi(\alpha^{2})^{m_2}\varphi(\alpha^{3})^{m_3}\ldots\varphi(\alpha^{\lambda-1})^{m_{\lambda-1}}=\Phi(\alpha)\]
Hac unitate \(\Phi(\alpha)\) cum reciproca \(\Phi(\alpha^{-1})\) multiplicata, quia \(m_1+m_{\lambda-1}=\lambda\), \(m_2+m_{\lambda-1}\Sic{112}=\lambda\) etc. fit
\[\Phi(\alpha)\Phi(\alpha^{-1})=(\varphi(\alpha)\varphi(\alpha^{2})\varphi(\alpha^{3})\ldots\varphi(\alpha^{\lambda-1}))^{\lambda}=1,\] \NFolio{K20}{28}unitas autem complexa, quae per reciprocam suam multiplicata unitatem realem efficit, simplici unitati \(\pm\alpha^{n}\) aequalis est, itaque quum sit \(\Phi(\alpha)=\pm\alpha^{n}\) videmus solam mutationem levem, quam substitutis aliis numeris complexis \(f(\alpha)\) aequationi \(Nf(\alpha)=p\) satisfacientibus, formula \((C)\) pati possit, eam esse, ut loco factoris \(\alpha^{k}\) alia quaecunque radix aequationis \(\alpha^{\lambda}=1\) substituenda sit.

Ut methodi in hac paragrapho explicatae indolem veram melius cognoscamus, ad eam respiciamus qua \Name{Cl. Gauss} usus est in sectione septima disquisitionum arithmeticarum, § 358, ubi casum \(\lambda=3\) ingeniosissime pertractavit. Hic totam rem eo reduxit ut numerus \(4p\) in formam \(t^{2}+27u^{2}\) redigatur, et quum eo pervenisset; problema ab omni parte absolutum esse censuit. Simili modo secundum methodum nostram numerus \(p\) in formam certam gradus \(\lambda-1\) totidemque indeterminatorum redigi debet, quo facto difficultates omnes sublatae sunt. Quum enim norma sit forma certa gradus \(\lambda-1\) et \(\lambda-1\) indeterminatorum, talem factorem primum complexum numeri \(p\) invenire idem est atque hunc numerum in formam dictam redigere. Si omnes numeri primi \(p\), formae \(m\lambda+1\), in hanc formam redigi possent, sive quod idem est, si in \(\lambda-1\) factores complexos conjunctos discerpi possent, totius doctrinae de circuli sectione pars major confecta esset, quum vero non omnes numeri \(p\) repraesentationem per formam illam patiantur, restat ut etiam pro iis forma propria expressionis \((\alpha,x)^{\lambda}\) inveniatur. Haec autem res maximis difficultatibus obnoxia est, quae ut superentur magno etiam virorum doctorum labore opus erit.

\selectlanguage{german}\frenchspacing
\UnitStart{5}{PAPER 5}{5. Divisoren gewisser Formen der Zahlen (1846)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 30 (1846), no.~7, pp.~107--116}
\PaperTitle{Über die Divisoren gewisser Formen der Zahlen, welche aus der Theorie der Kreistheilung.\Sic{113} entstehen.}
\NFolio{K23}{107}\Center{(Von Herrn Dr. \Name{E. E. Kummer}, Professor an der Universität zu Breslau.)}
\noindent Wenn man die imaginären Wurzeln der Gleichung \(x^{p}=1\), in welcher \(p\) eine Primzahl ist, in Perioden theilt, und zwar in \(e\) Perioden von je \(f\) Gliedern, wenn \(p-1=e\cdot f\) ist, so sind diese bekanntlich die Wurzeln einer algebraischen Gleichung \(e\)ten Grades, in welcher der Coëfficient des höchsten Gliedes gleich Eins ist und alle übrigen ganze Zahlen sind. Ist \(x\) irgend eine imaginäre Wurzel der Gleichung \(x^{p}=1\) und \(g\) eine primitive Wurzel für die Primzahl \(p\), so haben diese Perioden, welche kurz durch \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{e-1}\) bezeichnet werden sollen, folgende Werthe:
\[\begin{array}{llllll} \eta&=x&+x^{g^{e}}&+x^{g^{2e}}&+\ldots&+x^{g^{(f-1)e}},\\ \eta_1&=x^{g}&+x^{g^{e+1}}&+x^{g^{2e+1}}&+\ldots&+x^{g^{(f-1)e+1}},\\ \hdotsfor{6}\\ \eta_{e-1}&=x^{g^{e-1}}&+x^{g^{2e-1}}&+x^{g^{3e-1}}&+\ldots&+x^{g^{fe-1}}. \end{array}\]
Setzt man nun
\[\varphi(y)=(y-\eta)(y-\eta_1)(y-\eta_2)\ldots(y-\eta_{e-1}),\]
so hat man auch
\[\varphi(y)=y^{e}+a_1y^{e-1}+a_2y^{e-2}+\ldots+a_{e-1}y+a_e,\]
wo \(a_1\), \(a_2\), \(a_3\), \(\ldots\) \(a_e\) ganze Zahlen sind, welche in jedem speciellen Fall bestimmt werden können. Wir werden nun diese ganze rationale Function \(\varphi(y)\) vom \(e\)ten Grade als Form betrachten, unter welcher gewisse Zahlen dargestellt werden können, und namentlich die Divisoren untersuchen, welche diese Form haben kann. Zu diesem Zwecke werden wir Congruenzen anwenden, in welchen nicht nur reale ganze Zahlen, sondern auch die irrationalen, oft imaginären Perioden \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_e\)\Sic{114} vorkommen, und darum müssen wir zunächst den Sinn festhalten, welchen solche Congruenzen haben sollen. Bekanntlich läßt sich jede ganze rationale Function dieser Perioden, welche ganze Zahlen zu Coëfficienten hat, auf die lineäre Form \(c\eta+c_1\eta_1+c_2\eta_2+\ldots+c_{e-1}\eta_{e-1}\) bringen, und zwar nur auf eine einzige Weise. Wir wollen also \NFolio{K23}{108}den Begriff der Congruenz für den gegenwärtigen Zweck dahin ausdehnen, daß zwei ganze rationale Functionen der Perioden für den Modul \(q\), welcher eine ganze Zahl sein soll, congruent heißen sollen, wenn in dem Unterschiede derselben, nachdem er auf die Form \(c\eta+c_1\eta_1+\ldots+c_{e-1}\eta_{e-1}\) gebracht worden ist, alle Coëfficienten \(c\), \(c_1\), \(c_2\), \(\ldots\) \(c_{e-1}\) durch \(q\) theilbar sind. Nach dieser Erklärung kann man hier, ebenso wie bei den gewöhnlichen Congruenzen, alle Glieder, welche den Modul \(q\) als Factor enthalten, weglassen; auch kann man diese Congruenzen ebenso mit einander addiren, subtrahiren, multipliciren und zu Potenzen erheben.

Wir gehen nun von dem bekannten Satze aus, daß, wenn \(q\) eine Primzahl ist, die Coëfficienten \(b\),\Sic{115} \(b_1\), \(b_2\), \(\ldots\) \(b_{q-1}\) des entwickelten Products
\[z(z-1)(z-2)\ldots(z-q+1)=z^{q}-b_1z^{q-1}+b_2z^{q-2}-\ldots+b_{q-1}z\]
alle durch \(q\) theilbar sind, mit Ausnahme des letzten \(b_{q-1}\), welcher durch \(q\) dividirt den Rest \(-1\) läßt. Es ist nemlich für jeden Werth des \(z\) dieses Product, als Product von \(q\) auf einander folgenden ganzen Zahlen, durch \(q\) theilbar, also ist auch
\[z^{q}-b_1z^{q-1}+b_2z^{q-2}-\ldots+b_{q-1}z\equiv 0 \Mo{q},\]
und da nach dem \Name{Fermat}schen Satze \(z^{q}\equiv z\) ist, so ist auch
\[-b_1z^{q-1}+b_2z^{q-2}-\ldots+(b_{q-1}+1)z\equiv 0 \Mo{q}.\]
Diese Congruenz vom Grade \(q-1\) kann aber nicht \(q\) verschiedene Wurzeln haben: also muß sie identisch erfüllt werden, woraus \(b_1\equiv b_2\equiv b_3\equiv\ldots\equiv b_{q-2}\equiv b_{q-1}+1\Sic{116} \Mo{q}\) folgt.

Nimmt man nun in der obigen Gleichung \(z=y-\eta_k\) und läßt die durch \(q\) theilbaren Glieder weg, so erhält man die Congruenz
\[\begin{gathered} (y-\eta_k)(y-1-\eta_k)(y-2-\eta_k)\ldots(y-q+1-\eta_k)\\ \equiv(y-\eta_k)^{q}-(y-\eta_k) \Mo{q}. \end{gathered}\tag{A.}\]
Bekanntlich sind aber in der binomischen Entwickelung einer \(q\)ten Potenz, wenn \(q\) eine Primzahl ist, alle Glieder, mit Ausnahme des ersten und letzten, durch \(q\) theilbar, also ist \((y-\eta_k)^{k}\Sic{117}\equiv y^{q}-\eta_k^{q}\). Ferner, ist \(\eta_k\) ein Polynom von \(f\) Gliedern, und wenn ein solches zur \(q\)ten Potenz erhoben wird, so sind die Coëfficienten aller Glieder durch \(q\) theilbar, mit Ausnahme der \(q\)ten Potenzen der einzelnen \(f\) Glieder, also ist
\[\eta_k^{q}\equiv x^{qg^{k}}+x^{qg^{e+k}}+x^{qg^{2e+k}}+\ldots+x^{qg^{(f-1)e+k}} \Mo{q},\]
und wenn \(q\equiv g^{r} \Mo{p}\) ist, so hat man hiernach
\[\eta_k^{q}\equiv\eta_{r+k} \Mo{q},\] \NFolio{K23}{109}in dem besondern Falle aber, wo \(q=p\) ist,
\[\eta_k^{p}\equiv f \Mo{p}.\]
Die Congruenz \((y-\eta_k)^{q}\equiv y^{q}-\eta_k^{q} \Mo{q}\) geht also allgemein in \((y-\eta_k)^{q}\equiv y-\eta_{k+r} \Mo{q}\) über, und für den besondern Fall \(q=p\) giebt sie \((y-\eta_k)^{p}\equiv y-f \Mo{p}\).

Giebt man nun hierin dem \(k\) nach einander die Werthe \(0\), \(1\), \(2\), \(\ldots\) \(e-1\) und bildet das Product, so erhält man
\[(\varphi(y))^{p}=(y\Sic{118}-f)^{e} \Mo{p};\]
woraus folgt, daß \(\varphi(y)\) für \(y\equiv f\) den Factor \(p\) hat, aber für keinen andern Werth des \(y\); oder daß die Congruenz \(\varphi(y)\equiv 0 \Mo{p}\) stets eine reelle Wurzel hat, nemlich \(y=f=\frac{p-1}{e}\).

Wir kehren nun zur Untersuchung des allgemeinen Primfactors \(q\) zurück, für welchen \(q=g^{r}\Sic{119} \Mo{p}\) ist. Vermöge der Congruenz \((y-\eta_k)^{q}\equiv y-\eta_{k+r}\) verwandelt sich die Congruenz \((A.)\) in folgende:
\[(y-\eta_k)(y-1-\eta_k)(y-2-\eta_k)\ldots(y-q+1-\eta_k)\equiv\eta_k-\eta_{k+r} \Mo{q}.\tag{B.}\]
Es sind die beiden Fälle besonders zu betrachten: erstens wo \(r\) durch \(e\) theilbar ist, und zweitens, wo dies nicht der Fall ist. Ist \(r\) durch \(e\) theilbar, so ist \(\eta_k=\eta_{k+r}\), also
\[(y-\eta_k)(y-1-\eta_k)(y-2-\eta_k)\ldots(y-q+1-\eta_k)\equiv 0 \Mo{q}.\]
Setzt man nun nach einander \(k=0\), \(1\), \(2\), \(\ldots\) \(e-1\) und bildet das Product aller dieser Congruenzen, so erhält man
\[\varphi(y)\varphi(y-1)\varphi(y-2)\ldots\varphi(y-q+1)\equiv 0 \Mo{q^{e}}.\]
Es müssen also immer \(e\) dieser Factoren durch \(q\) theilbar sein, oder auch einige derselben den Factor \(q\) mehreremal enthalten, wenn \(q\equiv g^{r} \Mo{p}\), und \(r\) durch \(e\) theilbar ist, daß\Sic{120} heißt, wenn \(q\) ein \(e\)ter Potenzrest der Primzahl \(q\)\Sic{121} ist. Hieraus erhält man folgenden Lehrsatz:

„Jede Primzahl, welche ein \(e\)ter Potenzrest von \(p\) ist, ist ein Divisor der Form \(\varphi(y)\); oder auch so: die Congruenz \(\varphi(y)\equiv 0 \Mo{q}\) hat, wenn der Modul \(q\) eine Primzahl und zugleich \(e\)ter Potenzrest von \(p\) ist, immer \(e\) reelle Wurzeln, welche in besondern Fällen auch zum Theil einander gleich werden können.”

\noindent Der besondere Fall, wo die Perioden eingliedrig, also die imaginären Wurzeln der Gleichung \(x^{p}=1\) selbst sind, giebt das bekannte Resultat, daß die Congruenz \(x^{p-1}+x^{p-2}+x^{p-3}+\ldots+x+1\equiv 0 \Mo{q}\) stets \(p-1\) reelle Wurzeln \NFolio{K23}{110}hat, wenn die Primzahl \(q\) ein \(p-1\)ter Potenzrest von \(p\) ist, d. h. wenn \(q=2mp+1\) ist.

Nachdem gezeigt worden, daß alle diejenigen Primzahlen, welche \(e\)te Potenzreste von \(p\) sind, Divisoren der Form \(\varphi(y)\) sind, ist zweitens zu untersuchen, ob diese Form, außer diesen genannten und dem Divisor \(p\), noch andere Divisoren haben kann, oder nicht. Es sei also wieder \(q\equiv g^{r} \Mo{p}\), aber \(r\) nicht durch \(e\) theilbar. In diesem Falle giebt die Congruenz \((B.)\), wenn nach einander \(k=0\), \(1\), \(2\), \(\ldots\) \(e-1\) gesetzt und das Product gebildet wird:
\[\varphi(y)\varphi(y-1)\varphi(y-2)\ldots\varphi(y-q+1)\equiv P \Mo{q},\]
wo
\[P=(\eta-\eta_r)(\eta_1-\eta_{r+1})(\eta_2-\eta_{r+2})\ldots(\eta_{e-1}-\eta_{r+e-1}) \text{ ist.}\]

\(P\), als symmetrische Function aller Perioden, ist eine ganze Zahl. Für bestimmte \(p\) und \(e\) kann diese Zahl, auch wenn man alle verschiedenen Werthe des \(r\) zuläßt, nur eine endliche, bestimmte und verhältnißmäßig sehr geringe Anzahl verschiedener Primfactoren enthalten, und da \(\varphi(y)\) keine andern Primfactoren der genannten Art enthalten kann, als diejenigen, welche auch in \(P\) vorkommen, so folgt, daß \(\varphi(y)\) nur ausnahmsweise eine stets begrenzte Anzahl solcher Primfactoren enthalten kann, welche nicht \(e\)te Potenzreste von \(p\) sind. Um näher zu untersuchen, in welchen Fällen dergleichen ausnahmsweise Primfactoren des \(P\), und somit auch des \(\varphi(y)\), Statt haben können, gebrauchen wir die Congruenz
\[(\eta_k-\eta_{r+k})^{q}\equiv\eta_{k+r}-\eta_{k+2r} \Mo{q},\]
deren Richtigkeit nach den oben aufgestellten Principien in die Augen fällt. Werden beide Seiten dieser Congruenz zu wiederholten Malen zur \(q\)ten Potenz erhoben, so erhält man die allgemeinere Congruenz
\[(\eta_k-\eta_{r+k})^{q^{h}}\equiv\eta_{hr+k}-\eta_{(h+1)r+k} \Mo{q}.\tag{C.}\]
Macht man hierin nacheinander \(h=0\), \(1\), \(2\), \(\ldots\) \(e-1\) und bildet das Product, so erhält man
\[(\eta_k-\eta_{r+k})^{1+q+q^{2}+\ldots+q^{e-1}}\equiv(\eta_k-\eta_{r+k})(\eta_{r+k}-\eta_{2r+k})\ldots(\eta_{(e-1)r+k}-\eta_{er+k}) \Mo{q}.\]
Wenn nun \(r\) keinen gemeinschaftlichen Factor mit \(e\) hat, so sind die Indices der Perioden \(k\), \(r+k\), \(2r+k\), \(\ldots\) \((e-1)r+k\), in anderer Ordnung genommen, den Indices \(0\), \(1\), \(2\), \(\ldots\) \(e-1\) congruent, für den Modul \(e\); das Product rechterhand ist also kein anderes als das Product \(P\), und da \(P\) nach der Voraussetzung durch \(q\) theilbar sein soll, so hat man
\[(\eta_k-\eta_{r+k})^{1+q+q^{2}+\ldots+q^{e-1}}\equiv 0 \Mo{q}.\] \NFolio{K23}{111}Wenn nun zur Potenz \(q-1\) erhoben wird, so ist
\[(\eta_k-\eta_{r+k})^{q^{e}-1}\equiv 0 \Mo{q},\]
und, wenn mit \(\eta_k-\eta_{r+k}\) multiplicirt wird,
\[(\eta_k-\eta_{k+r})^{q^{e}}\equiv 0 \Mo{q},\]
woraus nach der Congruenz \((C.)\) folgt:
\[\eta_k-\eta_{r+k}\equiv 0 \Mo{q};\]
welches unmöglich ist. Das Product \(P\) hat also keinen Primfactor \(q\) von der Art, daß \(q\equiv g^{r} \Mo{p}\), wo \(r\) keinen gemeinschaftlichen Factor mit \(e\) hat. Für den Fall also, wo \(e\) Primzahl ist, hat man folgenden Lehrsatz:

„Die Form \(\varphi(y)\) hat, wenn der Grad derselben \(e\) eine Primzahl ist, außer dem Divisor \(p\) nur solche Divisoren, welche \(e\)te Potenzreste von \(p\) sind.”

\noindent Für den Fall aber, wo der Grad der Form \(\varphi(y)\) keine Primzahl ist, kann man das gefundene Resultat folgendermaaßen aussprechen.

„Die Form \(\varphi(y)\) hat außer dem Divisor \(p\) im allgemeinen nur solche Primzahlen zu Divisoren, welche \(e\)te Potenzreste von \(p\) sind; außerdem aber kann sie auch eine endliche bestimmte Anzahl anderer Divisoren haben, welche, wenn \(e\) die von Eins verschiedenen Divisoren \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) enthält, \(\alpha\)te oder \(\beta\)te oder \(\gamma\)te Potenzreste von \(p\) sein müssen.”

Man kann die Bedingungen, unter welchen \(\varphi(y)\) solche besondere Divisoren enthält, die nicht \(e\)te Potenzreste sind, noch etwas genauer angeben. Wenn nemlich \(r\) und \(e\) den größten gemeinschaftlichen Factor \(\alpha\) enthalten, und \(r=r'\alpha\), \(e=e'\alpha\) ist, so setze man in der Congruenz \((C.)\) nach einander \(h=0\), \(1\), \(2\), \(\ldots\) \(e'-1\) und bilde das Product der so erhaltenen Congruenzen:
\[\Sic{122}\eta_k-\eta_{r+k})^{1+q+q^{2}+\ldots+q^{e'-1}}\equiv(\eta_k-\eta_{r+k})(\eta_{r+k}-{}_{2r+k}\Sic{123})\ldots(\eta_{(e'-1)r+k}-\eta_{e'r+k}).\]
Giebt man hierin wieder dem \(k\) die Werthe \(0\), \(1\), \(2\), \(\ldots\) \(\alpha-1\) und bildet das Product, so wird dieses Product auf der rechten Seite gleich \(P\); wovon man sich sogleich überzeugt, wenn man bemerkt, daß die Zahlen von der Form \(hr+k\) für \(h=0\), \(1\), \(2\), \(\ldots\) \(e'-1\) und \(k=0\), \(1\), \(2\), \(\ldots\) \(\alpha-1\), wenn \(r=r'\alpha\) und \(e=e\Sic{124}\alpha\), für den Modul \(e\) alle Reste \(0\), \(1\), \(2\), \(3\), \(\ldots\) \(e-1\) geben. Man hat also, da \(P\) durch \(q\) theilbar sein soll,
\[\{(\eta-\eta_r)(\eta_1-\eta_{r+1})\ldots(\eta_{\alpha-1}-\eta_{\alpha+r-1})\}^{1+q+q^{2}+\ldots+q^{e'-1}}\equiv 0 \Mo{q}.\]
Erhebt man wieder zur Potenz \(q-1\) und multiplicirt mit \((\eta-\eta_r)(\eta_1-\eta_{r+1})\ldots(\eta_{\alpha-1}-\eta_{\alpha+r-1})\), so folgt hieraus
\[\{(\eta-\eta_r)(\eta_1-\eta_{r+1})\ldots(\eta_{\alpha+1}\Sic{125}-\eta_{\alpha+r-1})\}^{q^{e'}}\equiv 0 \Mo{q},\] \NFolio{K23}{112}welches vermöge der Congruenz \((C.)\) folgende einfachere Form annimmt:
\[(\eta-\eta_r)(\eta_1-\eta_{r+1})\ldots(\eta_{\alpha-1}-\eta_{\alpha+r-1})\equiv 0 \Mo{q}.\]
Es müssen also schon die ersten \(\alpha\) Factoren des Products \(P\) den Factor \(q\) enthalten, damit \(P\) oder \(\varphi(y)\) denselben enthalten könne. Man könnte durch diese einschränkende Bedingung auf die Vermuthung kommen, daß diese ausnahmsweisen Factoren, welche nicht \(e\)te Potenzreste sind, auch wenn \(e\) eine zusammengesetzte Zahl ist, überhaupt gar nicht vorkommen dürften: daß dieses indeß nicht der Fall ist, vielmehr wirklich dergleichen Factoren Statt haben, kann man an folgendem einfachen Beispiele sehen. Nimmt man \(p=109\), \(e=6\), so erhält man nach bekannten Methoden:
\[\varphi(y)=y^{6}+y^{5}-45y^{4}-10y^{3}+135y^{2}+9y-27,\]
woraus sich leicht für \(y=0\), \(1\), \(2\), \(3\), \(4\), \(5\) folgende Werthe des \(\varphi(y)\) berechnen lassen: \(\varphi(0)=-3^{3}\); \(\varphi(1)=2^{6}\); \(\varphi(2)=-173\); \(\varphi(3)=-2^{6}\cdot 3^{3}\); \(\varphi(4)=-4871\); \(\varphi(5)=-2^{6}\cdot 113\). Die hierin vorkommenden Divisoren \(2\) und \(3\) sind keine \(6\)ten Potenzreste von \(109\); dieselben sind also solche ausnahmsweise Divisoren; und es ist \(2\) ein cubischer Rest und \(3\) quadratischer Rest von \(109\); welches sehr wohl mit dem oben gefundenen Lehrsatze stimmt. Übrigens sind \(2\) und \(3\) im gegenwärtigen Falle die einzigen Primfactoren von \(\varphi(y)\), welche nicht sechste Potenzreste sind.

Wir zeigen nun noch von zwei wichtigen speciellen Fällen, daß für sie dergleichen Factoren, welche nicht \(e\)te Potenzreste von \(p\) sind, niemals Statt haben können: nemlich für den Fall, wo die Perioden eingliedrig, und wo sie zweigliedrig sind. Ist \(e=p-1\) und \(f=1\), so ist \(\eta=x\), \(\eta_1=x^{g}\), \(\eta_2=x^{g^{2}}\) etc.; es ist also
\[P=(x-x^{g})(x^{g}-x^{g^{2}})\ldots(x^{g^{p-2}}-x^{g^{p-1}}),\]
und wenn man von dem ersten Factor \(x\), vom zweiten \(x^{g}\), vom dritten \(x^{g^{2}}\) etc., heraushebt, so wird
\[P=(1-x^{g-1})(1-x^{g(g-1)})\ldots(1-x^{g^{p-2}(g-1)}),\]
und da
\[(z-x^{m})(z-x^{mg})\ldots(z-x^{m\cdot g^{p-2}})=z^{p-1}+z^{p-2}+\ldots\Sic{126} z+1\]
ist, so hat man, wenn \(z=1\) und \(m=g-1\) genommen wird,
\[P=p.\]
Da nun \(P\) keinen andern Factor enthält als \(p\), so folgt hieraus der bekannte Lehrsatz: daß die Form \(y^{p-1}+y^{p-2}+\ldots+y+1\) außer dem Divisor \NFolio{K23}{113}\(p\) nur solche Divisoren enthalten kann, welche \(p-1\)te Potenzreste von \(p\) sind, deren lineäre Form also \(q=2mp+1\) ist.

Wenn ferner die Perioden zweigliedrig sind, also \(e=\frac{1}{2}(p-1)\), \(f=2\) ist, so ist \(\eta=x+x^{-1}\), \(\eta_1=x^{g}+x^{-g}\), \(\eta_2=x^{g^{2}}+x^{-g^{2}}\) etc., und es wird für diesen Fall bekanntlich
\[\varphi(y)=y^{e}+y^{e-1}-\frac{e-1}{1}y^{e-2}-\frac{e-2}{1}y^{e-3}+\frac{(e-2)(e-3)}{1\cdot 2}y^{e-4}+\frac{(e-3)(e-4)}{1\cdot 2}y^{e-5}-\ldots\]
Ferner ist
\[\eta_k-\eta_{r+k}=x^{g^{k}}+x^{-g^{k}}-x^{g^{r+k}}-x^{-g^{r+k}},\]
welcher Ausdruck folgendermaaßen in Factoren zerfällt:
\[\eta_k-\eta_{r+k}=x^{g^{k}}(1-x^{(g^{r}-1)g^{k}})(1-x^{-(g^{r}+1)g^{k}}).\]
Giebt man nun dem \(k\) die Werthe \(0\), \(1\), \(2\), \(\ldots\) \(p-2\) und bildet das Product, so erhält man leicht
\[P^{2}=p^{2}, \text{ also } P=\pm p.\]
In diesem Falle hat also \(P\) ebenfalls keinen andern Divisor als \(p\), woraus folgt, daß die Form
\[\varphi(y)=y^{e}+y^{e-1}-\frac{e-1}{1}y^{e-2}-\frac{e-2}{1}y^{e-3}+\ldots\]
außer dem Divisor \(p\) nur solche Divisoren hat, welche \(\frac{1}{2}(p-1)\)te Potenzreste von \(p\) sind, also von der Form \(2mp\pm 1\).

\ShortRule
Dieselbe Methode, welche in dem Vorhergehenden für die Form \(\varphi(y)\) angewendet wurde, giebt fast ganz in derselben Weise die Primfactoren einer weit allgemeineren, sehr merkwürdigen Form vom \(e\)ten Grade mit \(e\) unbestimmten Zahlen. Wenn man nemlich folgende zusammengehörige lineäre Functionen der Perioden:
\[\begin{array}{llllll} F(\eta)&=z\eta&+z_1\eta_1&+z_2\eta_2&+\ldots&+z_{e-1}\eta_{e-1},\\ F(\eta_1)&=z\eta_1&+z_1\eta_2&+z_2\eta_3&+\ldots&+z_{e-1}\eta,\\ \hdotsfor{6}\\ F(\eta_{e-1})&=z\eta_{e-1}&+z_1\eta&+z_2\eta_1&+\ldots&+z_{e-1}\eta_{e-2} \end{array}\]
mit einander multiplicirt, so wird das Product derselben
\[\Psi=F(\eta)F(\eta_1)F(\eta_2)\ldots F(\eta_{e-1})\]
eine homogene Form vom \(e\)ten Grade der \(e\) unbestimmten Zahlen \(z\), \(z_1\), \(z_2\), \(\ldots\) \(z_{e-1}\), mit ganzzahligen Coëfficienten; welche Form, wie wir sogleich zeigen \NFolio{K23}{114}werden, in Beziehung auf ihre Divisoren ganz mit der oben untersuchten specielleren Form \(\varphi(y)\) übereinstimmt. Wir beweisen zunächst folgenden Lehrsatz:

„Jede Primzahl \(q\), welche ein \(e\)ter Potenzrest von \(p\) ist, so wie auch \(p\) selbst, ist ein Divisor der Form \(\Psi\).”

Untersuchen wir zuerst den Divisor \(p\), so haben wir, nach denselben Principien, welche oben angewendet wurden,
\[F(\eta_k)^{p}\equiv(z+z_1+z_2+\ldots+z_{e-1})f. \Mon{p},\]
also, wenn die unbestimmten Zahlen \(z\), \(z_1\), \(z_2\), \(\ldots\) \(z_{e-1}\) so bestimmt werden, daß ihre Summe durch \(p\) theilbar ist, so wird \(F(\eta_k)^{p}\equiv 0 \Mo{p}\), und wenn man \(k=0\), \(1\), \(2\), \(\ldots\) \(e-1\) setzt und diese Congruenzen mit einander multiplicirt, so erhält man \(\Psi^{p}\equiv 0 \Mo{p}\), also auch \(\Psi\equiv 0 \Mo{p}\); \(p\) ist also ein Divisor der Form \(\Psi\).

Um weiter zu beweisen, daß auch jede Primzahl \(q\), welche ein \(e\)ter Potenzrest von \(p\) ist, immer Divisor von \(\Psi\) sei, setze ich die zweite Periode \(\eta\)\Sic{127} als ganze rationale Function der ersten Periode \(\eta\) dargestellt; welches bekanntlich immer möglich ist. Es sei also \(\eta_1=\Theta(\eta)\), so ist \(\eta_2=\Theta\Theta(\eta)\), \(\eta_3=\Theta\Theta\Theta(\eta)\) etc. Statt \(\eta\) aber werde eine unbestimmte Größe \(y\) genommen und folgender Ausdruck gebildet:
\[F(y)\cdot F(\Theta y)\cdot F(\Theta\Theta y)\ldots F(\Theta^{(e-1)}y)-\Psi,\]
welcher eine ganze rationale Function von \(y\) sein wird. Derselbe verschwindet offenbar, wenn \(y=\eta\) oder \(y=\eta_1\) oder \(y=\eta_2\) etc. genommen wird, und muß deshalb den Factor \((y-\eta)(y-\eta_1)(y-\eta_2)\ldots(y-\eta_{e-1})\) enthalten, welchen wir oben durch \(\varphi(y)\) bezeichnet haben. Es ist demnach
\[F(y)F(\Theta y)(F\Sic{128}\Theta\Theta y)\ldots F(\Theta^{(e-1)}y)-\Psi=\varphi(y)\cdot\Phi,\]
wo auch \(\Phi\) eine ganze rationale Function von \(y\) bedeutet. Wird nun für \(y\) irgend eine Wurzel der Congruenz \(\varphi(y)=0\Sic{129} \Mo{q}\) genommen (welche, wenn \(q\) ein \(e\)ter Potenzrest von \(p\) ist, immer \(e\) reale Wurzeln hat, wie wir oben gezeigt haben), so hat man:
\[F(y)F(\Theta y)F(\Theta\Theta y)\ldots F(\Theta^{(e-1)}y)\equiv\Psi \Mo{q}.\]
Wenn also irgend ein Factor dieses Productes durch \(q\) theilbar wird, so wird allemal auch \(\Psi\) durch \(q\) theilbar. Es lassen sich daher die unbestimmten Zahlen \(z\), \(z_1\), \(z_2\), \(\ldots\) \(z_{e-1}\) immer so bestimmen, daß die Form \(\Psi\) den Divisor \(q\) erhält, und die Bestimmung derselben ist einfach die, daß, wenn man in
\[F(\eta)=z\eta+z_1\eta_1+z_2\eta_2+\ldots+z_{e-1}\eta_{e-1}\]
für \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{e-1}\) nicht mehr die Wurzeln der Gleichung \(\varphi(g\Sic{130})=0\), \NFolio{K23}{115}sondern die Wurzeln der Congruenz \(\varphi(y)\equiv 0 \Mo{q}\), aber in der gehörigen Ordnung genommen, substituirt hat, \(F(\eta)\equiv 0 \Mo{q}\) werden muß.

Die Primfactoren, welche \(e\)te Potenzreste von \(p\) sind, machen auch hier die hauptsächlichsten Divisoren der Form \(\Psi\) aus, und außer diesen haben gewisse andere nur ausnahmsweise Statt, deren Bedingungen wir jetzt näher untersuchen wollen. Es sei \(q\) eine Primzahl, von der Art, daß \(q\equiv g^{r} \Mo{p}\) und \(r\) nicht durch \(e\) theilbar ist, so ist
\[F(\eta)^{q}\equiv F(\eta_r) \Mo{q}.\]
Erhebt man dies nun zu wiederholten Malen zur Potenz \(q\), so erhält man
\[F(\eta)^{q^{h}}\equiv F(\eta_{hr}) \Mo{q}.\]
Setzt man nach einander \(h=0\), \(1\), \(2\), \(3\), \(\ldots\) \(e-1\) und multiplicirt die so erhaltenen Congruenzen in einander, so wird
\[F(\eta)^{1+q+q^{2}+\ldots+q^{e-1}}\equiv F(\eta)F(\eta_r)F(\eta_{2r})\ldots F(\eta_{(e-1)r}) \Mo{q}.\]
Wenn nun \(r\) und \(e\) keinen gemeinschaftlichen Factor haben, so sind die Indices \(0\), \(r\), \(2r\), \(3r\), \(\ldots\) \((e-1)r\) den Indices \(0\), \(1\), \(2\), \(\ldots\) \(e-1\), in anderer Ordnung genommen, congruent für den Modul \(e\), also ist das Product rechterhand gleich \(\Psi\). Soll nun \(\Psi\) den Divisor \(q\) enthalten, so folgt, daß
\[F(\eta)^{1+q+q^{2}+\ldots+q^{e-1}}\equiv 0 \Mo{q}\]
sein muß, woraus, ebenso wie oben, \(F(\eta)\equiv 0 \Mo{q}\) folgt. Damit aber \(F(\eta)\) durch \(q\) theilbar sei, müssen alle einzelnen Coëfficienten der Perioden, also die Unbestimmten \(z\), \(z_1\), \(z_2\), \(\ldots\) \(z_{e-1}\), durch \(q\) theilbar sein. Hieraus erhalten wir folgenden Lehrsatz:

„Wenn die unbestimmten Zahlen der Form \(\Psi\) nicht alle einen gemeinschaftlichen Factor haben, so enthält diese Form außer dem Divisor \(p\) nur solche Primfactoren, welche \(e\)te Potenzreste von \(p\) sind; oder: wenn \(e\) die von Eins verschiedenen Divisoren \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) enthält, so kann die Form auch solche Primfactoren enthalten, welche \(\alpha\)te oder \(\beta\)te oder \(\gamma\)te \(\ldots\) Potenzreste von \(p\) sind.”

\noindent Daraus geht auch folgender Zusatz hervor:

„Wenn die unbestimmten Zahlen der Form \(\Psi\) nicht alle einen gemeinschaftlichen Factor enthalten, und der Grad \(e\) dieser Form ist eine Primzahl, so enthält dieselbe außer dem Divisor \(p\) nur solche Divisoren, welche \(e\)te Potenzreste von \(p\) sind.”

Ist \(e\) nicht eine Primzahl, sondern \(\alpha\) ein Divisor von \(e\), so sei \(q\equiv g^{r} \Mo{p}\) und \(\alpha\) der größte gemeinschaftliche Factor von \(r\) und \(e\), so daß \(r\equiv r'\Sic{131}\alpha\) und \NFolio{K23}{116}\(e=e'\alpha\). In diesem Falle hat man, vermöge der Congruenz
\[F(\eta_k^{q^{h}})\Sic{132}\equiv F(\eta_{rh+k}) \Mo{q},\]
wenn nach einander \(h=0\), \(1\), \(2\), \(\ldots\) \(e'-1\) gesetzt wird und sodann für jeden einzelnen dieser Werthe des \(h\) die Zahl \(k\) die Werthe \(0\), \(1\), \(2\), \(\ldots\) \(\alpha-1\) bekommt,
\[\{F(\eta)F(\eta_1)F(\eta_2)\ldots F(\eta_{\alpha-1})\}^{1+q+q^{2}+\ldots+q^{e'-1}}\equiv\Psi \Mo{q};\]
denn das Product rechter Hand wird offenbar gleich \(\Psi\), weil \(hr+k\) für die angegebenen Werthe des \(h\) und \(k\) allen den Zahlen \(0\), \(1\), \(2\), \(\ldots\) \(e-1\) congruent wird, für den Modul \(e\). Soll nun \(\Psi\) den Factor \(q\) haben, so folgt, daß
\[\{F(\eta)F(\eta_1)\ldots F(\eta_{\alpha-1})\}^{1+q+q^{2}+\ldots+q^{e'-1}}\equiv 0 \Mo{q}\]
sein muß, woraus man leicht folgert, daß auch
\[F(\eta)F(\eta_1)F(\eta_2)\ldots F(\eta_{\alpha-1})\equiv 0 \Mo{q}\]
sein muß. Damit also \(\Psi\) einen Primfactor \(q\) habe, welcher nicht \(e\)ter Potenzrest, sondern nur \(\alpha\)ter Potenzrest von \(p\) ist, wo \(\alpha\) ein Divisor von \(e\), muß allemal schon das Product der ersten \(\alpha\) Factoren des \(\Psi\) diesen Factor \(q\) enthalten.

\selectlanguage{german}\frenchspacing
\UnitStart{6}{PAPER 6}{6. Zur Theorie der complexen Zahlen (1847)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 35 (1847), no.~15, pp.~319--326}
\PaperTitle{Zur Theorie der complexen Zahlen.}
\NFolio{K21}{319}\Center{(Von dem Herrn Prof. \Name{Kummer} in Breslau.)}
\Center{(Auszug aus den Berichten der Königl. Akad. der Wiss. zu Berlin vom März 1845\Sic{133}.)}
\noindent Es ist mir gelungen, die Theorie derjenigen complexen Zahlen, welche aus höheren Wurzeln der Einheit gebildet sind und welche bekanntlich in der Kreistheilung, in der Lehre von den Potenzresten und den Formen höherer Grade eine wichtige Rolle spielen, zu vervollständigen und zu vereinfachen; und zwar durch Einführung einer eigenthümlichen Art imaginärer Divisoren, welche ich \emph{ideale complexe Zahlen} nenne; worüber eine kurze Mittheilung zu machen ich mir erlaube.

Wenn \(\alpha\) eine imaginäre Wurzel der Gleichung \(\alpha^{\lambda}=1\), \(\lambda\) eine Primzahl ist und \(a\), \(a_1\), \(a_2\), etc. ganze Zahlen sind, so ist \(f(\alpha)=a+a_1\alpha+a_2\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\) eine complexe ganze Zahl. Eine solche complexe Zahl kann entweder in Factoren derselben Art zerlegt werden; oder auch nicht. Im ersten Fall ist sie eine zusammengesetzte Zahl: im andern Fall ist sie bisher eine complexe Primzahl genannt worden. Ich habe nun aber bemerkt, daß, wenn auch \(f(\alpha)\) auf keine Weise in complexe Factoren zerlegt werden kann, sie deshalb noch nicht die wahre Natur einer complexen Primzahl hat, weil sie schon gewöhnlich der ersten und wichtigsten Eigenschaft der Primzahlen ermangelt: nämlich, daß das Product zweier Primzahlen durch keine von ihnen verschiedene Primzahl theilbar ist. Es haben vielmehr solche Zahlen \(f(\alpha)\), wenn gleich sie nicht in complexe Factoren zerlegbar sind, dennoch die Natur der zusammengesetzten Zahlen; die Factoren aber sind alsdann nicht wirkliche, sondern \emph{ideale complexe Zahlen}. Der Einführung solcher idealen complexen Zahlen liegt derselbe einfache Gedanke zu Grunde, wie der Einführung der imaginären Formeln in die Algebra und Analysis; namentlich bei der Zerfällung der ganzen rationalen Functionen in ihre einfachsten Factoren, die linearen. Ferner ist es auch dasselbe Bedürfniß, durch welches genöthigt, \Name{Gauß} bei den Untersuchungen über die biquadratischen Reste (weil hier alle Primfactoren von der Form \(4m+1\) die Natur zusammengesetzter Zahlen zeigen) die complexen Zahlen von der Form \(a+b\sqrt{-1}\) zuerst einführte.

\NFolio{K21}{320}Um nun zu einer festen Definition der wahren (gewöhnlich idealen) Primfactoren der complexen Zahlen zu gelangen, war es nöthig, die unter allen Umständen bleibenden Eigenschaften der Primfactoren complexer Zahlen zu ermitteln, welche von der Zufälligkeit, ob die wirkliche Zerlegung Statt habe, oder nicht, ganz unabhängig wären: ungefähr eben so, wie man, wenn in der Geometrie von der gemeinschaftlichen Sehne zweier Kreise gesprochen wird, auch dann, wenn die Kreise sich nicht schneiden, eine wirkliche Definition dieser idealen gemeinschaftlichen Sehne sucht, welche für alle Lagen der Kreise paßt. Dergleichen bleibende Eigenschaften der complexen Zahlen, welche geschickt sind, als Definitionen der idealen Primfactoren benutzt zu werden, giebt es mehrere, welche im Grunde immer auf dasselbe Resultat führen und von denen ich eine als die einfachste und allgemeinste gewählt habe.

Ist \(p\) eine Primzahl von der Form \(m\lambda+1\), so läßt sie sich in vielen Fällen als Product von folgenden \(\lambda-1\) complexen Factoren darstellen: \(p=f(\alpha).f(\alpha^{2}).f(\alpha^{3})\ldots f(\alpha^{\lambda-1})\); wo aber eine Zerlegung in wirkliche complexe Primfactoren nicht möglich ist: dann sollen die idealen Primfactoren eintreten, um dieselbe zu leisten. Ist \(f(\alpha)\) eine wirkliche complexe Zahl und ein Primfactor von \(p\), so hat sie die Eigenschaft, daß, wenn statt der Wurzel der Gleichung \(\alpha^{\lambda}=1\) eine bestimmte Congruenzwurzel von \(\xi^{\lambda}\equiv 1, \mo{p}\), substituirt wird, \(f(\xi)\equiv 0, \mo{p}\), ist. Also auch, wenn in einer complexen Zahl \(\Phi(\alpha)\) der Primfactor \(f(\alpha)\) enthalten ist, wird \(\Phi(\xi)\equiv 0, \mo{p}\); und umgekehrt: wenn \(\Phi(\xi)\equiv 0, \mo{p}\), und \(p\) in \(\lambda-1\) complexe Primfactoren zerlegbar ist, enthält \(\Phi(\alpha)\) den Primfactor \(f(\alpha)\). Die Eigenschaft \(\Phi(\xi)\equiv 0, \mo{p}\) ist nun eine solche, welche für sich selbst von der Zerlegbarkeit der Zahl \(p\) in \(\lambda-1\) Primfactoren gar nicht abhangt; sie kann demnach als Definition benutzt werden, indem bestimmt wird, daß die complexe Zahl \(\Phi(\alpha)\) den idealen Primfactor von \(p\) enthält, welcher zu \(\alpha=\xi\) gehört, wenn \(\Phi(\xi)\equiv 0, \mo{p}\), ist. Jeder der \(\lambda-1\) complexen Primfactoren von \(p\) wird so durch eine Congruenzbedingung ersetzt. Dies reicht hin, um zu zeigen, daß die complexen Primfactoren, sie seien wirklich, oder nur ideal vorhanden, den complexen Zahlen denselben bestimmten Character ertheilen. In der hier gegebenen Weise aber gebrauchen wir die Congruenzbedingungen nicht als Definitionen der idealen Primfactoren, weil diese nicht hinreichend sein würden, mehrere gleiche, in einer complexen Zahl vorkommende ideale Primfactoren vorzustellen, und weil sie, zu beschränkt, nur ideale Primfactoren der realen Primzahlen von der Form \(m\lambda-1\Sic{134}\) geben würden.

\NFolio{K21}{321}Jeder Primfactor einer complexen Zahl ist immer zugleich auch Primfactor irgend einer realen Primzahl \(q\), und die Beschaffenheit der idealen Primfactoren ist besonders von dem Exponenten abhängig, zu welchem \(q\) gehört, für den Modul \(\lambda\). Derselbe sei \(f\), so daß \(q^{f}\equiv 1, \mo{\lambda}\), und \(\lambda-1=e\cdot f\). Eine solche Primzahl \(q\) läßt sich niemals in mehr als \(e\) complexe Primfactoren zerlegen, welche, wenn diese Zerlegung wirklich ausführbar ist, sich als lineare Functionen der \(e\) Perioden von je \(f\) Gliedern darstellen. Diese Perioden der Wurzeln der Gleichung \(\alpha^{\lambda}=1\) bezeichne ich durch \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{e-1}\); und zwar in der Ordnung, daß jede in die folgende übergeht, wenn \(\alpha\) in \(\alpha^{\gamma}\) verwandelt wird, wo \(\gamma\) eine primitive Wurzel von \(\lambda\) ist. Bekanntlich sind die Perioden die \(e\) Wurzeln einer Gleichung vom \(e\)ten Grade; und diese, als Congruenz betrachtet, für den Modul \(q\), hat immer \(e\) reale Congruenzwurzeln, welche ich durch \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\) bezeichne und in einer entsprechenden Reihenfolge nehme, wie die Perioden, für welche, außer der Congruenz vom \(e\)ten Grade, noch andere leicht zu findende Congruenzen gebraucht werden. Wird nun die aus Perioden gebildete complexe Zahl \(c'\eta+c_1'\eta_1+c_2'\eta_2+\ldots+c_{e-1}'\eta_{e-1}\) kurz durch \(\Phi(\eta)\) bezeichnet, so giebt es unter den Primzahlen \(q\), welche zum Exponenten \(f\) gehören, immer solche, die sich auf die Form
\[q=\Phi(\eta)\Phi(\eta_1)\Phi(\eta_2)\ldots\Phi(\eta_{e-1})\]
bringen lassen, in welcher auch die \(e\) Factoren niemals eine weitere Zerlegung gestatten. Setzt man statt der Perioden ihre entsprechenden Congruenzwurzeln, wobei sich eine Periode beliebig festsetzen läßt, welche einer bestimmten Congruenzwurzel entsprechen soll, so wird immer einer der \(e\) Primfactoren congruent Null, für den Modul \(q\). Enthält nun irgend eine complexe Zahl \(f(\alpha)\) den Primfactor \(\Phi(\eta)\), so wird sie die Eigenschaft haben, für \(\eta=u_k\), \(\eta_1=u_{k+1}\), \(\eta_2=u_{k+2}\), etc. congruent Null zu werden, für den Modul \(q\). Diese Eigenschaft nun (welche eigentlich \(f\) besondere Congruenzbedingungen in sich schließt, deren Entwicklung zu weit führen würde) ist eine bleibende; auch für diejenigen Primzahlen \(q\), welche eine Zerlegung in die \(e\) wirklichen complexen Primfactoren nicht gestatten. Sie könnte daher als Definition der complexen Primfactoren benutzt werden, würde aber den Mangel haben, daß sie die in einer complexen Zahl vorhandenen gleichen idealen Primfactoren nicht ausdrückte.

Die von mir gewählte Definition der idealen complexen Primfactoren, welche im Wesentlichen zwar mit der hier angedeuteten übereinstimmt, aber einfacher und allgemeiner ist, beruht darauf, daß sich, wie ich besonders beweise, immer eine aus Perioden gebildete complexe Zahl \(\psi(\eta)\) finden läßt, \NFolio{K21}{322}von der Art, daß \(\psi(\eta)\psi(\eta_1)\psi(\eta_2)\ldots\psi(\eta_{e-1})\) (welches eine ganze Zahl ist) durch \(q\) theilbar sei, aber nicht durch \(q^{2}\). Diese complexe Zahl \(\psi(\eta)\) hat alsdann immer die obige Eigenschaft, daß sie congruent Null wird, modulo \(q\), wenn statt der Perioden die entsprechenden Congruenzwurzeln gesetzt werden, also \(\psi(\eta)\equiv 0, \mo{q}\), für \(\eta=u\), \(\eta_1=u_1\), \(\eta_2=u_2\), etc. Ich setze nun \(\psi(\eta_1)\psi(\eta_2)\ldots\psi(\eta_{e-1})=\Psi(\eta)\) und definire die idealen Primzahlen folgendermaaßen:

Wenn \(f(\alpha)\) die Eigenschaft hat, daß das Product \(f(\alpha).\Psi(\eta_r)\) durch \(q\) theilbar ist, so soll dies so ausgedrückt werden: Es enthält \(f(\alpha)\) den idealen Primfactor von \(q\), welcher zu \(u=\eta_r\) gehört. Ferner, wenn \(f(\alpha)\) die Eigenschaft hat, daß \(f(\alpha)(\Psi(\eta_r))^{\mu}\) durch \(q^{\mu}\) theilbar ist, aber \(f(\alpha)(\Psi(\eta_r))^{\mu+1}\) nicht theilbar durch \(q^{\mu+1}\), so soll dies heißen: Es enthält \(f(\alpha)\) den zu \(u=\eta_r\) gehörigen idealen Primfactor von \(q\) genau \(\mu\) mal.

Es würde hier zu weit führen, wenn ich den Zusammenhang und die Übereinstimmung dieser Definition mit den oben angedeuteten, welche durch Congruenzbedingungen gegeben werden, entwickeln wollte; ich bemerke nur, daß die Bedingung: \(f(\alpha)\Psi(\eta_r)\) sei durch \(q\) theilbar, \(f\) verschiedenen Congruenzbedingungen vollkommen gleichbedeutend ist, und daß die Bedingung: \(f(\alpha)(\Psi(\eta_r))^{\mu}\) sei durch \(q^{\mu}\) theilbar, sich allemal durch \(\mu.f\) Congruenzbedingungen vollständig ersetzen läßt. Die ganze von mir bereits fertig ausgearbeitete Theorie der idealen complexen Zahlen, deren Hauptsätze ich hier mittheilen will, ist eine Rechtfertigung sowohl der gegebenen Definition, als auch der gewählten Benennung. Diese Hauptsätze sind folgende:

Das Product zweier oder mehrerer complexen Zahlen hat genau dieselben idealen Primfactoren, wie die Factoren zusammengenommen.

Wenn eine complexe Zahl (welche als Product von Factoren auftritt) alle \(e\) Primfactoren von \(q\) enthält, so ist sie auch durch \(q\) selbst theilbar; enthält sie aber irgend einen dieser idealen Primfactoren nicht, so ist sie nicht durch \(q\) theilbar.

Wenn eine complexe Zahl (in Form eines Products) alle \(e\) idealen Primfactoren von \(q\) enthält, und zwar jeden wenigstens \(\mu\) mal, so ist sie durch \(q^{\mu}\) theilbar.

Wenn \(f(\alpha)\) genau \(m\) ideale Primfactoren von \(q\) enthält, sie mögen verschieden, oder zum Theil, oder sämmtlich gleich sein, so enthält die Norm \(Nf(\alpha)=f(\alpha)f(\alpha^{2})\ldots f(\alpha^{\lambda-1})\) genau den Factor \(q^{mf}\).

\NFolio{K21}{323}Jede complexe Zahl enthält nur eine endliche, bestimmte Anzahl idealer Primfatoren\Sic{135}.

Zwei complexe Zahlen, welche genau dieselben idealen Primfactoren enthalten, unterscheiden sich nur durch eine complexe Einheit, welche als Factor hinzutreten kann.

Eine complexe Zahl ist durch eine andere theilbar, wenn alle idealen Primfactoren des Divisors auch in dem Dividendus enthalten sind; und der Quotient enthält genau den Überschuß der idealen Primfactoren des Dividendus über die des Divisors.

Aus diesen Sätzen geht hervor, daß die Rechnung mit complexen Zahlen durch Einführung der idealen Primfactoren ganz dieselbe geworden ist, wie die Rechnung mit den ganzen Zahlen und den ganzzahligen realen Primfactoren derselben. Es erledigt sich somit die Klage, welche ich in dem Breslauer Programm zur Jubelfeier der Universität Königsberg S. \Go{or-f-K20-18}{18} aussprach: \emph{Maxime dolendum videtur, quod haec numerorum realium virtus, ut in factores primos dissolvi possint, qui pro eodem numero semper iidem sint, non eadem est numerorum complexorum, quae si esset tota haec doctrina, quae magnis adhuc difficultatibus laborat, facile absolvi et ad finem perduci posset. etc.} Auch sieht man, daß die idealen Primfactoren die innere Natur der complexen Zahlen aufschließen, sie gleichsam durchsichtig machen und das innere crystallinische Gefüge derselben zeigen. Ist nämlich eine complexe Zahl nur unter der Form \(a+a_1\alpha+a_2\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\) gegeben, so läßt sich vorläufig wenig über dieselbe aussagen, bis man durch die idealen Primfactoren derselben (welche hier immer durch directe Methoden vollständig gefunden werden können) ihre einfachsten qualitativen Bestimmungen gefunden hat, welche als Grundlagen aller ferneren zahlentheoretischen Untersuchungen dienen.

Die idealen Factoren der complexen Zahlen treten, wie gezeigt, als Factoren von wirklichen complexen Zahlen auf: es müssen deshalb ideale Factoren, mit andern passenden multiplicirt, immer wirkliche complexe Zahlen zu Producten geben. Diese Frage nun, über die Zusammensetzung der idealen Factoren zu wirklichen complexen Zahlen, ist, wie ich an den bereits von mir gefundenen Resultaten zeigen werde, von großem Interesse, weil sie mit den wichtigsten Abschnitten der Zahlentheorie in innigem Zusammenhange steht. Die beiden wichtigsten Resultate über diese Frage sind folgende:

\NFolio{K21}{324}Es giebt immer eine endliche, bestimmte Anzahl idealer complexer Multiplicatoren, welche nöthig und hinreichend sind, um alle möglichen idealen complexen Zahlen zu wirklichen zu machen\Fn{Ein Beweis dieses wichtigen Satzes, wenn gleich in weit geringerer Allgemeinheit und in ganz anderer Form, findet sich in der Dissertation: \emph{De unitatibus complexis} von \Name{L. Kronecker}, Berlin 1845.}.

Jede \emph{ideale} complexe Zahl hat die Eigenschaft, daß eine bestimmte ganze Potenz derselben zu einer \emph{wirklichen} complexen Zahl wird.

Ich gehe in einige nähere Entwickelungen dieser beiden Sätze ein. Zwei ideale complexe Zahlen, welche, mit einer und derselben idealen Zahl multiplicirt, beide zu wirklichen complexen Zahlen machen\Sic{136}, nenne ich \emph{äquivalent} oder derselben Classe angehörig, weil diese Untersuchung über die wirklichen und die idealen complexen Zahlen vollständig identisch ist mit der Classification gewisser zusammengehöriger Formen vom \(\lambda-1\)ten Grade mit \(\lambda-1\) Variabeln, über welche \Name{Dirichlet} die Hauptresultate gefunden, aber noch nicht veröffentlicht hat, so daß ich nicht genau weiß, ob sein Princip der Classification mit diesem, aus der Theorie der complexen Zahlen sich ergebenden genau übereinstimmt. Als besonderer Fall ist die Theorie der Formen vom zweiten Grade mit zwei Variabeln, jedoch nur wenn die Determinante eine Primzahl \(\lambda\) ist, mit in diesen Untersuchungen begriffen, und es stimmt hier unsere Classification mit der \Name{Gauß}ischen, aber nicht mit der von \Name{Legendre} überein. Auch wirft dieselbe ein helleres Licht auf die \Name{Gauß}ische Classification der Formen vom zweiten Grade, und auf den wahren Grund der Unterscheidung von \emph{Aequivalentia propria et impropria}, welche, wie nicht zu läugnen, so, wie sie in den \emph{Disquisitiones arihmeticae\Sic{137}} auftritt, immer einen Schein des Unpassenden behält. Wenn nämlich dort zwei Formen, wie \(ax^{2}+2bxy+cy^{2}\) und \(ax^{2}-2bxy+cy^{2}\), oder \(ax^{2}+2bxy+cy^{2}\) und \(cx^{2}+2bxy+ay^{2}\), als verschiedenen Classen angehörend betrachtet werden, während in Wahrheit ein wesentlicher Unterschied derselben nicht aufzufinden ist, und wenn andererseits die \Name{Gauß}ische Classification dennoch als die der Natur der Sache am meisten entsprechende anerkannt werden muß: so wird man genöthigt, die sich wirklich nur ganz äußerlich von einander unterscheidenden Formen, wie \(ax^{2}+2bxy+cy^{2}\) und \(ax^{2}-2bxy+cy^{2}\), bloß als die Repräsentanten zweier andern, aber wesentlich verschiedenen Begriffe der Zahlentheorie aufzufassen. Diese aber sind in Wahrheit nichts anderes als zwei verschiedene ideale Factoren, welche einer und derselben Zahl angehören. Die ganze Theorie der \NFolio{K21}{325}Formen vom zweiten Grade, mit zwei Variabeln, kann nämlich als Theorie der complexen Zahlen von der Form \(x+y\sqrt{D}\) aufgefaßt werden, und führt dann nothwendig zu idealen complexen Zahlen derselben Art. Diese classificiren sich aber eben so nach den idealen Multiplicatoren, welche nöthig und hinreichend sind, um sie zu wirklichen complexen Zahlen von der Form \(x+y\sqrt{D}\) zu machen. Mit der \Name{Gauß}ischen Classification übereinstimmend, erschließen diese so den wahren Grund derselben.

Die allgemeine Untersuchung über die idealen complexen Zahlen hat die größte Analogie mit dem bei \Name{Gauß} sehr schwierig behandelten Abschnitte: \emph{De compositione formarum}, und die Hauptresultate, welche \Name{Gauß} für die quadratischen Formen pag. 337 sqq. bewiesen hat, finden auch für die Zusammensetzung der allgemeinen idealen complexen Zahlen Statt. Es gehört hier zu jeder Classe idealer Zahlen eine andere Classe, welche, mit dieser multiplicirt, wirkliche complexe Zahlen hervorbringt (die wirklichen complexen Zahlen bilden hier das Analogon der \emph{Classis principalis}). Es sind hier auch Classen, welche, mit sich selbst multiplicirt, wirkliche complexe Zahlen (die \emph{Classis principalis}) geben, also \emph{ancipites}; namentlich ist die \emph{Classis principalis} selbst stets eine \emph{Classis anceps}. Nimmt man eine ideale complexe Zahl \(f(\alpha)\) und erhebt sie zu Potenzen, so gelangt man, nach dem zweiten der obigen Sätze, immer zu einer Potenz, welche eine wirkliche complexe Zahl ist; wenn \(h\) die kleinste Zahl ist, für welche \((f(\alpha))^{h}\) eine wirkliche complexe Zahl ist, so gehören \(f(\alpha)\), \((f(\alpha))^{2}\), \((f(\alpha))^{3}\), \(\ldots\) \(f(\alpha)^{h}\) alle verschiedenen Classen an. Es kann nun geschehen, daß diese, namentlich bei passender Wahl des \(f(\alpha)\), alle vorhandenen Classen erschöpfen: ist es nicht der Fall, so wird leicht bewiesen, daß die Anzahl aller Classen wenigstens immer ein Vielfaches von \(h\) ist. Ich bin vorläufig noch nicht tiefer in dieses Gebiet der Theorie der complexen Zahlen eingedrungen; namentlich habe ich eine Untersuchung der wahren Anzahl der Classen noch nicht unternommen, weil, wie ich durch mündliche Mittheilungen erfahren habe, \Name{Dirichlet}, nach ähnlichen Principien, wie in seinen berühmten Abhandlungen über die quadratischen Formen, diese Anzahl bereits gefunden hat. Ich bemerke nur noch dies Eine über den Character der idealen complexen Zahlen, daß sie, nach dem zweiten der obigen Sätze, als bestimmte Wurzeln aus wirklichen complexen Zahlen überall angesehen und dargestellt werden können, oder daß sie immer die Form \(\sqrt[h]{(\Phi(\alpha))}\) annehmen, wo \(\Phi(\alpha)\) eine wirkliche complexe Zahl ist, und \(h\) eine ganze Zahl.

\NFolio{K21}{326}Aus den verschiedenen Anwendungen, welche ich von dieser Theorie der complexen Zahlen schon gemacht habe, hebe ich nur die Anwendung auf die Kreistheilung hervor; als Vervollständigung Dessen, was ich in dem erwähnten Programm bereits mittheilte. Setzt man
\[(\alpha,x)=x+\alpha x^{g}+\alpha^{2}x^{g^{2}}+\ldots+\alpha^{p-2}x^{g^{p-2}},\]
wo \(\alpha^{\lambda}=1\), \(x^{p}=1\), \(p=m\lambda+1\), und \(g\) eine primitive Wurzel der Primzahl \(p\) ist, so ist bekanntlich \((\alpha,x)^{\lambda}\) eine von \(x\) unabhängige, aus den Wurzeln der Gleichung \(\alpha^{\lambda}=1\) gebildete complexe Zahl. Für diese habe ich in dem erwähnten Programm, unter der Voraussetzung, daß \(p\) sich in \(\lambda-1\) wirkliche complexe Primfactoren zerlegen läßt, deren einer \(f(\alpha)\) sei, folgenden Ausdruck gefunden:
\[(\alpha,x)^{\lambda}=\pm\alpha^{h}f(\alpha)^{m_1}.f(\alpha^{2})^{m_2}.f(\alpha^{3})^{m_3}\ldots f(\alpha^{\lambda-1})^{m_{\lambda-1}},\]
in welchem die Potenz-Exponenten \(m_1\), \(m_2\), \(m_3\), etc. so bestimmt sind, daß allgemein \(m_k\) positiv kleiner als \(\lambda\) und \(k.m_k\equiv 1, \mo{\lambda}\) ist. Genau derselbe einfache Ausdruck gilt nun, wie sich leicht beweisen läßt, ganz allgemein, auch wenn \(f(\alpha)\), der Primfactor von \(p\), nicht ein wirklicher, sondern nur ein idealer ist. Um aber in letzterem Falle den Ausdruck des \((\alpha,x)^{\lambda}\) in Form einer wirklichen complexen Zahl zu haben, darf man nur das ideale \(f(\alpha)\) als Wurzel aus einer wirklichen complexen Zahl darstellen, oder eine der (wenn auch indirecten) Methoden anwenden, welche dazu dienen, eine wirkliche complexe Zahl herzustellen, deren ideale Primfactoren gegeben sind.

\selectlanguage{german}\frenchspacing
\UnitStart{7}{PAPER 7}{7. Zerlegung in Primfactoren (1847)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 35 (1847), no.~16, pp.~327--367}
\PaperTitle{Über die Zerlegung der aus Wurzeln der Einheit gebildeten complexen Zahlen in ihre Primfactoren.}
\NFolio{K27}{327}\Center{(Von Herrn Dr. \Name{E. E. Kummer}, Professor in Breslau.)}
\noindent In dem vorstehenden Aufsatze, welchen ich als Einleitung zu dem hier folgenden anzusehen bitte, habe ich vor einiger Zeit die Resultate meiner Untersuchungen über die Zerlegung der complexen Zahlen niedergelegt. Die Entwickelung und Begründung derselben soll nun der Gegenstand der gegenwärtigen Abhandlung sein.

\Head{\SecMark{7-s1}{§ 1}§. 1.}
Es sei \(\lambda\) eine Primzahl und \(\alpha\) eine imaginäre Wurzel der Gleichung \(\alpha^{\lambda}=1\), so ist die allgemeinste Form der complexen Zahlen, welche wir hier untersuchen:
\[\varphi(\alpha)=a_1\alpha+a_2\alpha^{2}+a_3\alpha^{3}+\ldots+a_{\lambda-1}\alpha^{\lambda-1};\]
in welchem Ausdruck die Coëfficienten \(a_1\), \(a_2\), \(a_3\), etc. \emph{ganze} Zahlen sind. In besonderen Fällen können alle diejenigen Coëfficienten der complexen Zahl, welche mit den zu denselben Perioden gehörenden Wurzeln der Einheit multiplicirt sind, einander gleich werden; so daß die complexe Zahl zu einer linearen Function der Perioden wird. Die Untersuchung dieser besondern Art complexer Zahlen, welche andrerseits, da die Perioden auch eingliedrig sein können, die allgemeine complexe Zahl als besondern Fall in sich schließt, bildet die Grundlage für die Auffindung der Primfactoren aller aus den Wurzeln der Einheit geformten complexen Zahlen; weshalb wir zunächst nur von diesen zu handeln haben.

Besteht die Zahl \(\lambda-1\) aus den beiden Factoren \(e\) und \(f\), so daß \(\lambda-1=e\cdot f\), und bezeichnet \(\gamma\) eine primitive Wurzel von \(\lambda\), so kann man die imaginären Wurzeln der Gleichung \(\alpha^{\lambda}=1\) folgendermaßen in \(e\) Perioden von je \(f\) Gliedern zusammenordnen:
\[\begin{array}{llllll} \eta&=\alpha&+\alpha^{\gamma^{e}}&+\alpha^{\gamma^{2e}}&+\ldots&+\alpha^{\gamma^{(f-1)e}},\\ \eta_1&=\alpha^{\gamma}&+\alpha^{\gamma^{e+1}}&+\alpha^{\gamma^{2e+1}}&+\ldots&+\alpha^{\gamma^{(f-1)e+1}},\\ \eta_2&=\alpha^{\gamma^{2}}&+\alpha^{\gamma^{e+2}}&+\alpha^{\gamma^{2e+2}}&+\ldots&+\alpha^{\gamma^{(f-1)e+2}},\\ \hdotsfor{6}\\ \eta_{e-1}&=\alpha^{\gamma^{e-1}}&+\alpha^{\gamma^{2e-1}}&+\alpha^{\gamma^{3e-1}}&+\ldots&+\alpha^{\gamma^{fe-1}}. \end{array}\]

\NFolio{K27}{328}Das Product zweier Perioden läßt sich bekanntlich als lineare Function der ähnlichen Perioden mit ganzzahligen Coëfficienten darstellen; deshalb sei
\[\EqKey{or-eq-173-1}\eta.\eta_k=\overset{k}{\mu}f+\overset{k}{m}\eta+\overset{k}{m}_{1}\eta_1+\overset{k}{m}_{2}\eta_2+\ldots+\overset{k}{m}_{e-1}\eta_{e-1},\tag{1.}\]
woraus auch die scheinbar allgemeinere Gleichung folgt:
\[\EqKey{or-eq-173-2}\eta_r\eta_{r+k}=\overset{k}{\mu}f+\overset{k}{m}\eta_r+\overset{k}{m}_{1}\eta_{r+1}+\overset{k}{m}_{2}\eta_{r+2}+\ldots+\overset{k}{m}_{e-1}\eta_{r+e-1}.\tag{2.}\]
Der Coëfficient \(\overset{k}{\mu}\) ist immer gleich Null, außer wenn \(f\) gerade und \(k=0\), oder \(f\) ungerade und zugleich \(k=\frac{1}{2}e\) ist; in welchen beiden Fällen \(\overset{k}{\mu}=1\) ist. Die übrigen Coëfficienten \(\overset{k}{m}_{h}\) haben sehr einfache Beziehungen zu einander, welche wir kurz entwickeln wollen. Multiplicirt man zwei Perioden von \(f\) Gliedern mit einander, so ist die Anzahl aller Glieder des entwickelten Products gleich \(ff\); deshalb muß, wenn in der Gleichung \Go{or-eq-173-1}{(1.)} die Perioden als Summen von je \(f\) Wurzeln aufgefaßt werden, die Summe aller Coëfficienten gleich \(ff\), also
\[ff=\overset{k}{\mu}f+\overset{k}{m}f+\overset{k}{m}_{1}f+\overset{k}{m}_{2}f+\ldots+\overset{k}{m}_{e-1}f,\]
mithin
\[\EqKey{or-eq-173-3}f=\overset{k}{\mu}+\overset{k}{m}+\overset{k}{m}_{1}+\overset{k}{m}_{2}+\ldots+\overset{k}{m}_{e-1}\tag{3.}\]
sein. Setzt man ferner in der Gleichung \Go{or-eq-173-2}{(2.)} nach einander \(r=0\), \(1\), \(2\), \(\ldots\) \(e-1\) und nimmt die Summe, so erhält man
\[\sum\limits_{0}^{e-1}{}_{r}\eta_r\eta_{r+k}=ef\overset{k}{\mu}-\overset{k}{m}-\overset{k}{m}_{1}-\overset{k}{m}_{2}-\ldots-\overset{k}{m}_{e-1};\]
also, vermöge \Go{or-eq-173-1}{(1}\Sic{138}.), und weil \(ef=\lambda-1\) ist:
\[\EqKey{or-eq-173-4}\sum\limits_{0}^{e-1}{}_{r}\eta_r\eta_{r+k}=\overset{k}{\mu}\lambda-f.\tag{4.}\]
Berücksichtigt man noch den oben angegebenen Werth von \(\overset{k}{\mu}\), so zeigt sich, daß diese Summe immer gleich \(-f\) ist; mit Ausnahme der beiden Fälle: erstens, wo \(f\) gerade und \(k=0\), und zweitens, wo \(f\) ungerade und \(k=\frac{1}{2}e\) ist; in welchen Fällen diese Summe gleich \(\lambda-f\) ist.

Verwandelt man ferner in der Gleichung \Go{or-eq-173-2}{(2.)} \(k\) in \(e-k\), so wird
\[\eta_r\eta_{r-k}=\overset{e-k}{\mu}f+\overset{e-k}{m}\eta_r+\overset{e-k}{m}_{1}\eta_{r+1}+\overset{e-k}{m}_{2}\eta_{r+2}+\ldots+\overset{e-k}{m}_{e-1}\eta_{r+e-1}.\]
Setzt man aber in derselben Gleichung \Go{or-eq-173-2}{(2.)} \(r-k\) statt \(r\), so ist
\[\eta_r\eta_{r-k}=\overset{k}{\mu}f+\overset{k}{m}\eta_{r-k}+\overset{k}{m}_{1}\eta_{r-k+1}+\overset{k}{m}_{2}\eta_{r-k+2}+\ldots+\overset{k}{m}_{e-1}\eta_{r-k+e-1}.\] \NFolio{K27}{329}Durch Vergleichung dieser beiden Ausdrücke erhält man allgemein
\[\overset{k}{m}_{h}=\overset{e-k}{m}_{h-k}.\tag{5.}\]
Multiplicirt man endlich die Gleichung \Go{or-eq-173-2}{(2.)} mit \(\eta_{h+r}\) und nimmt die Summe für \(r=0\), \(1\), \(2\), \(\ldots\) \(e-1\), so erhält man vermittels der Formel \Go{or-eq-173-4}{(4.)}:
\[\begin{aligned} &\sum\limits_{0}^{e-1}{}_{r}\eta_r\eta_{k+r}\eta_{h+r}=-ff+\lambda\overset{k}{m}_{h}, \text{ wenn } f \text{ gerade ist und }\\ &\sum\limits_{0}^{e-1}{}_{r}\eta_r\eta_{k+r}\eta_{h+r}=-ff+\lambda\overset{k}{m}_{h+\frac{1}{2}e}, \text{ wenn } f \text{ ungerade ist;} \end{aligned}\]
und weil sich in den Summen zur Linken \(h\) und \(k\) vertauschen lassen, so folgt
\[\left\{\begin{aligned} \overset{k}{m}_{h}&=\overset{h}{m}_{k}, \text{ wenn } f \text{ gerade und }\\ \overset{k}{m}_{h+\frac{1}{2}e}&=\overset{h}{m}_{k+\frac{1}{2}e}, \text{ wenn } f \text{ ungerade ist.} \end{aligned}\right.\tag{6.}\]

Die Gleichung \Go{or-eq-173-1}{(1.)}, welche die Grundlage jeder Rechnung mit den Perioden ist, drückt eigentlich ein System von \(e\) verschiedenen Gleichungen für \(k=0\), \(1\), \(2\), \(\ldots\) \(e-1\) aus. Diese zusammen reichen auch gerade hin, um aus ihnen die \(e\) Perioden selbst zu finden. Eliminirt man nämlich alle Perioden, außer der ersten \(\eta\), so erhält man für \(\eta\) eine Gleichung vom \(e\)ten Grade; und zwar genau jene bekannte Gleichung, deren Wurzeln alle \(e\) Perioden sind. Läßt man ferner irgend eine der \(e\) Gleichungen, welche in \Go{or-eq-173-1}{(1.)} enthalten sind, weg, und betrachtet die erste Periode \(\eta\) als bekannt, die übrigen \(e-1\) Perioden als unbekannt, so erhält man ein System von \(e-1\) Gleichungen mit \(e-1\) Unbekannten; und zwar ein lineares System, aus welchem sich \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{e-1}\) alle rational durch \(\eta\) ausdrücken lassen. Man erhält so die Ausdrücke der Perioden als rationale Functionen der ersten (d. h. einer beliebigen andern); welche Ausdrücke \Name{Gauß} auf andere Weise herleitet.

Wir fassen jetzt das System der in \Go{or-eq-173-1}{(1.)} enthaltenen Gleichungen als ein System von Congruenzen auf, für den Modul \(q\); wo \(q\) eine Primzahl sein soll, welche der Bedingung \(q^{f}\equiv 1 \mo{\lambda}\) genügt. Anstatt der Perioden \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{e-1}\) setzen wir die unbestimmten ganzen Zahlen \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\). Dies giebt folgendes System von Congruenzen:
\[\EqKey{or-eq-176-7}uu_k\equiv\overset{k}{\mu}f+\overset{k}{m}u+\overset{k}{m}_{1}u_1+\overset{k}{m}_{2}u_2+\ldots+\overset{k}{m}_{e-1}u_{e-1}, \mo{q},\tag{7.}\]
für \(k=0\), \(1\), \(2\), \(\ldots\) \(e-1\). Es giebt nun immer \(e\) wirkliche ganze Zahlen \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\), welche diesem Systeme von Congruenzen genugthun: denn eliminirt man auch hier alle Unbekannten, die erste \(u\) ausgenommen, \NFolio{K27}{330}so erhält man eine Congruenz vom \(e\)ten Grade für \(u\), welche mit der Gleichung für \(\eta\), welche alle Perioden zu Wurzeln hat, genau übereinstimmt.

Diese Gleichung sei
\[y^{e}+A_1y^{e-1}+A_2y^{e-2}+\ldots+A_e=Y=0:\tag{8.}\]
so hat die Congruenz \(Y\equiv 0 \mo{q}\) (wie ich in der Abhandlung über die Divisoren gewisser Formen der Zahlen, welche aus der Theorie der Kreistheilung entstehen, in diesem Journal Bd. 30. S. \Go{or-f-K23-107}{107} bewiesen habe) immer \(e\) reale Wurzeln; falls nämlich, wie vorausgesetzt worden, \(q\) eine Primzahl von der Art ist, daß \(q^{f}\equiv 1, \mo{\lambda}\). Wenn nun \(u\) aus der Congruenz \(Y\equiv 0, \mo{q}\), bestimmt ist, so werden \(u_1\), \(u_2\), \(u_3\), \(\ldots\) \(u_{e-1}\) mittels der in \Go{or-eq-176-7}{(7.)} enthaltenen Gleichungen nur noch linear bestimmt; eine Unmöglichkeit kann demnach nirgends eintreten, da überdies der Modul eine Primzahl ist. Man würde auch mit der einzigen Congruenz \(Y\equiv 0 \mo{q}\) ausreichen, um alle Zahlen \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\) zu bestimmen, weil sie alle auf gleiche Weise Wurzeln dieser Congruenz sind; aber man würde so nicht finden können, in welcher Ordnung die Wurzeln dieser Congruenz zu nehmen sind, damit sie auch den in \Go{or-eq-176-7}{(7.)} enthaltenen Congruenzen genügen.

Da man jede beliebige der \(e\) Congruenzwurzeln von \(Y\equiv 0 \mo{q}\) als erste ansehen kann (wonach sich dann nur die Reihenfolge der übrigen zu richten hat, welche cyklisch immer dieselbe bleibt), so folgt, daß die den Congruenzen, welche in \Go{or-eq-176-7}{(7.)} enthalten sind, genügenden Zahlen \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\), ebenso auch der scheinbar allgemeineren, der Gleichung \Go{or-eq-173-2}{(2.)} entsprechenden Congruenz
\[u_ru_{r+k}\equiv\overset{k}{\mu}f+\overset{k}{m}u_r+\overset{k+1}{m}_{1}\Sic{139}u_{r+1}+\overset{k}{m}_{2}u_{r+2}+\ldots+\overset{k}{m}_{e-1}u_{r-1}, \mo{q},\tag{9.}\]
genügen; für alle Werthe der Zahlen \(r\) und \(k\). Jeder der \(e\) Perioden \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{e-1}\) entspricht also eine der Congruenzwurzeln \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\), in der Art, daß, wenn man statt der Perioden in den Gleichungen \Go{or-eq-173-2}{(2.)} ihre analogen Congruenzwurzeln setzt, diese Gleichungen zu richtigen Congruenzen für den Modul \(q\) werden.

\Head{\SecMark{7-s2}{§ 2}§. 2.}
Die Congruenzwurzeln \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\) befolgen, wie wir im vorigen Paragraphen gezeigt haben, in ihrer Multiplication, genau dieselben Gesetze wie die Perioden; und da ohnedies die Addition und Subtraction für die Congruenzwurzeln dieselbe ist wie für die Perioden, so folgt der wichtige Satz: \emph{Daß zu jeder Gleichung, unter den Perioden, welche nur Additionen, \NFolio{K27}{331}Subtractionen und Multiplicationen derselben enthalten, stets eine entsprechende Congruenz sein muß, welche man dadurch erhält, daß man nur anstatt der Perioden ihre entsprechenden Congruenzwurzeln setzt.} Es gehören ferner zu einer einzigen solchen rationalen Gleichung immer noch \(e-1\) conjugirte, welche aus ihr durch Vertauschung der Perioden, mit Beibehaltung der cyklischen Ordnung derselben, gebildet werden, oder, was dasselbe ist, durch gleiche Vergrößerung aller Indices der Perioden; wobei von den Indices, welche größer als \(e-1\) werden, \(e\), oder Vielfache von \(e\), abzuziehen sind. Daß nämlich eine solche Veränderung jeder rationalen Gleichung, unter den Perioden, die man auch nur als eine Änderung der Wurzel \(\alpha\) der Gleichung \(\frac{\alpha^{\lambda}-1}{\alpha-1}=0\) ansehen kann, stets gestattet ist, folgt sehr leicht aus der Irreductibilität dieser Gleichung. Ebenso gehören auch eigentlich zu einer solchen Gleichung unter den Perioden nicht nur eine, sondern stets \(e\) Congruenzen, weil man die Congruenzwurzeln, mit Beibehaltung ihrer cyklischen Ordnung, auf \(e\) verschiedene Arten den Perioden zuordnen kann.

Hiernach folgt z. B. aus der Gleichung \(\eta+\eta_1+\eta_2+\ldots+\eta_{e-1}=-1\) die Congruenz
\[u+u_1+u_2+\ldots+u_{e-1}\equiv-1 \mo{q};\tag{1.}\]
ferner aus der Gleichung \Go{or-eq-173-4}{(4.)} \Go{or-7-s1}{§. 1}. die Congruenz
\[\EqKey{or-eq-181-2}\sum\limits_{0}^{e-1}{}_{r}u_ru_{r+k}\equiv-f \mo{q};\tag{2.}\]
mit Ausnahme der beiden Fälle: erstens, wo \(f\) gerade und \(k=0\), und zweitens, wo \(f\) ungerade und \(k=\frac{1}{2}e\) ist; in welchen Fällen diese Summe congruent \(\lambda-f\) ist.

Bezeichnet ferner \(F(\eta)\) irgend eine ganze rationale Function der Perioden \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{e-1}\) mit ganzzahligen Coëfficienten, welche irgend wie als Product von Factoren, oder als Summe solcher Producte erscheinen mag: so kann man dieselbe bekanntlich immer auf die Form
\[\EqKey{or-eq-182-3}F(\eta)=a\eta+a_1\eta_1+a_2\eta_2+\ldots+a_{e-1}\eta_{e-1}\tag{3.}\]
bringen. Setzt man nun statt der Perioden die Congruenzwurzeln, und zwar so, daß \(u_r\) statt \(\eta\), \(u_{r+1}\) statt \(\eta_1\), \(u_{r+2}\) statt \(\eta_2\), u. s. w. gesetzt wird, in welchem Falle wir die ganze Zahl, in welche \(F(\eta)\) übergeht, durch \(F(u_r)\) bezeichnen, so ist
\[F(u_r)\equiv au_r+a_1u_{r+1}+a_2u_{r+2}+\ldots+a_{e-1}u_{r-1} \mo{q},\tag{4.}\]
für jeden beliebigen Werth von \(r\). Enthält \(F(\eta)\) den realen Factor \(q\), so \NFolio{K27}{332}müssen, nachdem diese complexe Zahl auf die einfache Grundform \Go{or-eq-182-3}{(3.)} gebracht ist, alle Coëfficienten \(a\), \(a_1\), \(a_2\), \(\ldots\) \(a_{e-1}\) einzeln durch \(q\) theilbar sein; und in diesem Falle muß deshalb auch \(F(u_r)\equiv 0 \mo{q}\) sein, für jeden Werth von \(r\). Stellt man sich ferner nicht nur die complexe Zahl \(F(\eta)\), sondern auch alle ihre conjugirten, welche durch cyklische Veränderung der Perioden entstehen, auf die einfache Grundform gebracht vor, so erhält man
\[\EqKey{or-eq-182-5}\left\{\begin{array}{llllll} F(\eta)&=a\eta&+a_1\eta_1&+a_2\eta_2&+\ldots&+a_{e-1}\eta_{e-1},\\ F(\eta_1)&=a\eta_1&+a_1\eta_2&+a_2\eta_3&+\ldots&+a_{e-1}\eta,\\ F(\eta_2)&=a\eta_2&+a_1\eta_3&+a_2\eta_4&+\ldots&+a_{e-1}\eta_1,\\ \hdotsfor{6}\\ F(\eta_{e-1})&=a\eta_{e-1}&+a_1\eta&+a_2\eta_1&+\ldots&+a_{e-1}\eta_{e-2}. \end{array}\right.\tag{5.}\]
Multiplicirt man diese Gleichungen der Reihe nach mit \(\eta_k\), \(\eta_{k+1}\), \(\eta_{k+2}\), \(\ldots\) u. s. w. und addirt, so erhält man, vermöge der Gleichung (\Go{or-eq-173-4}{4.} \Go{or-7-s1}{§. 1}.), wenn \(f\) \emph{gerade} ist:
\[\begin{gathered} \eta_kF(\eta)+\eta_{k+1}F(\eta_1)+\eta_{k+2}F(\eta_2)+\ldots+\eta_{k-1}F(\eta_{e-1})\\ =a_k\lambda-(a+a_1+\ldots+a_{e-1})f; \end{gathered}\tag{6.}\]
und da die Addition aller Gleichungen \Go{or-eq-182-5}{(5.)}
\[F(\eta)+F(\eta_1)+F(\eta_2)+\ldots+F(\eta_{e-1})=-(a+a_1+\ldots+a_{e-1})\tag{7.}\]
giebt, so erhält man:
\[(\eta_k-f)F(\eta)+(\eta_{k+1}-f)F(\eta_1)+\ldots+(\eta_{k-1}-f)F(\eta_{e-1})=a_k.\lambda.\tag{8.}\]
Wenn \(f\) \emph{ungerade} ist, modificirt sich dieses Resultat nur insofern, daß anstatt \(a_k.\lambda\) alsdann \(a_{k+\frac{1}{2}e}.\lambda\) herauskommt. Setzt man nun statt der Perioden die Congruenzwurzeln, so ergiebt sich
\[(u_k-f)F(u)+(u_{k+1}-f)F(u_1)+\ldots+(u_{k-1}-f)F(u_{e-1})\equiv a_k.\lambda, \mo{q},\]
oder congruent \(a_{k+\frac{1}{2}e}.\lambda\), wenn \(f\) \emph{ungerade} ist. Wenn nun \(F(u_r)\equiv 0 \mo{q}\) ist, für jeden Werth von \(r\), so folgt aus dieser Congruenz, daß sämmtliche Coëfficienten \(a\), \(a_1\), \(a_2\), \(\ldots\) \(a_{e-1}\) durch \(q\) theilbar sind, daß also auch die complexe Zahl \(F(\eta)\) den realen Factor \(q\) hat. Es sind demnach folgende zwei Sätze bewiesen worden, von welchen einer der umgekehrte des andern ist:

\emph{Wenn eine ganze rationale Function der Perioden mit ganzzahligen Coëfficienten durch den realen Factor \(q\) theilbar ist, so sind auch alle diejenigen ganzen Zahlen durch \(q\) theilbar, welche entstehen, wenn man statt der Perioden ihre entsprechenden Congruenzwurzeln für den Modul \(q\) setzt;} \NFolio{K27}{333}und umgekehrt:

\emph{Wenn alle die \(e\) ganzen Zahlen, welche aus einer ganzen rationalen Function der Perioden entstehen, indem statt der Perioden die Congruenzwurzeln für den Modul \(q\) gesetzt werden, durch \(q\) theilbar sind, so ist diese Function der Perioden selbst durch \(q\) theilbar.}

Ist \(\varphi(\eta)\) irgend eine aus den Perioden gebildete complexe Zahl, so nennen wir das Product aller conjugirten complexen Zahlen, welches immer eine ganze Zahl ist, \emph{die Norm} der complexen Zahl \(\varphi(\eta)\) und bezeichnen dasselbe durch
\[N\varphi(\eta) = \varphi(\eta)\varphi(\eta_1)\varphi(\eta_2)\ldots\varphi(\eta_{e-1}).\]
Wendet man nun die sieben\Sic{140} gefundenen Sätze auf diese Norm an, so ergiebt sich, \emph{daß: Wenn die Norm \(N\varphi(\eta)\) durch \(q\) theilbar ist, stets auch eine der ganzen Zahlen \(\varphi(u)\), \(\varphi(u_1)\), \(\varphi(u_2)\), \(\ldots\) \(\varphi(u_{e-1})\) durch \(q\) theilbar sein muß; und umgekehrt, daß, wenn eine dieser Zahlen durch \(q\) theilbar ist, auch die Norm durch \(q\) theilbar sein muß.}

\Head{\SecMark{7-s3}{§ 3}§. 3.}
Für die Untersuchung der Primfactoren jeder gegebenen complexen Zahl ist es noch sehr wichtig, zu beweisen, daß es stets solche complexe, aus Perioden gebildete Zahlen giebt, deren Norm durch \(q\) theilbar ist, aber nicht durch \(q^2\); und zugleich zu zeigen, wie diese complexen Zahlen gefunden werden können. Im allgemeinen wird es schon unter den complexen Zahlen \(u-\eta\), \(u_1-\eta\), \(u_2-\eta\), \(\ldots\) \(u_{e-1}-\eta\), deren Normen alle durch \(q\) theilbar sind, einige geben, welche die verlangte Eigenschaft haben; ja es ist leicht zu beweisen, daß immer wenigstens eine dieser complexen Zahlen genügt, sobald es unter den Congruenzwurzeln \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\) nur noch eine giebt, welche keiner andern gleich ist. Da dies aber wirklich, namentlich für sehr kleine Werthe von \(q\) und große Werthe von \(e\), nicht immer der Fall ist, so wenden wir, um diese verlangten complexen Zahlen zu finden, folgende Methode an, welche stets sicher zum Ziele führt.

Wir suchen zunächst eine complexe Zahl \(\varphi(\eta)\) von der Art, daß das Product \(\varphi(\eta_r)\varphi(\eta_s)\) durch \(q\) theilbar sei, sobald \(r\) und \(s\) \emph{verschieden} sind; aber nicht durch \(q\) theilbar, sobald \(r\) und \(s\) einander \emph{gleich} sind. Eine solche Zahl ist immer die folgende:
\[\varphi(\eta) = f+u\eta+u_1\eta_1+u_2\eta_2+\ldots+u_{e-1}\eta_{e-1}. \tag{1.}\]

\NFolio{K27}{334}Es ist nämlich
\[\varphi(u_r) \equiv f+uu_r+u_1u_{r+1}+u_2u_{r+2}+\ldots+u_{e-1}u_{r-1}, \mo{q},\]
also, vermöge der Congruenz (\Go{or-eq-181-2}{2.} \Go{or-7-s2}{§. 2}.),
\[\varphi(u_r) \equiv 0, \mo{q},\]
mit Ausnahme der beiden Fälle: erstens, wo \(f\) \emph{gerade} und \(r=0\), und zweitens, wo \(f\) \emph{ungerade} und \(r=\frac{1}{2}e\) ist; in welchen Fällen \(\varphi(u_r)\equiv\lambda\) ist. Eben so ist \(\varphi(u_s)\equiv 0\), oder \(\equiv\lambda\), unter denselben Bedingungen. Demnach ist das Product
\[\EqKey{or-eq-189-2}\varphi(u_r)\varphi(u_s) \equiv 0, \mo{q}, \tag{2.}\]
für jeden Werth von \(r\) und \(s\); mit Ausnahme der beiden Fälle: erstens, wo \(r=s=0\) und \(f\) \emph{gerade}, und zweitens, wo \(r=s=\frac{1}{2}e\) und \(f\) \emph{ungerade} ist. Läßt man nun die Congruenzwurzeln alle möglichen Werthe durchlaufen, mit Beibehaltung der cyklischen Ordnung, so enthält diese eine Congruenz \Go{or-eq-189-2}{(2.)} eigentlich \(e\) Congruenzen, aus welchen mittels des zweiten Lehrsatzes im vorigen Paragraphen sogleich folgt, daß
\[\varphi(\eta_r)\varphi(\eta_s) \equiv 0, \mo{q},\]
ist; mit alleiniger Ausnahme des Falles \(r=s\); wie es verlangt wurde.

Ich untersuche nun weiter von der complexen Zahl \(\lambda-\varphi(\eta)=\psi(\eta)\) die Norm
\[N\psi(\eta) = (\lambda-\varphi(\eta))(\lambda-\varphi(\eta_1))(\lambda-\varphi(\eta_2))\ldots(\lambda-\varphi(\eta_{e-1})).\]

Entwickelt man das Product rechts, und läßt dabei alle durch \(q\) theilbaren Theile weg, so erhält man mittels der Congruenz \(\varphi(\eta_r)\varphi(\eta_s)\equiv 0, \mo{q}\), folgende Congruenz:
\[N\psi(\eta) = \lambda^{e}\Sic{141}-\lambda^{e-1}(\varphi(\eta)+\varphi(\eta_1)+\varphi(\eta_2)+\ldots+\varphi(\eta_{e-1})), \mo{q},\]
und da
\[\varphi(\eta)+\varphi(\eta_1)+\varphi(\eta_2)+\ldots+\varphi(\eta_{e-1}) \equiv \lambda, \mo{q},\]
ist, so ist
\[N\psi(\eta) \equiv 0, \mo{q}.\]

Eben so soll jetzt die Theilbarkeit durch \(q\) der complexen Zahl
\[\begin{aligned} \Psi(\eta) &= \psi(\eta_1)\psi(\eta_2)\ldots\psi(\eta_{e-1}) \text{ oder }\\ \Psi(\eta) &= (\lambda-\varphi(\eta_1))(\lambda-\varphi(\eta_2))\ldots(\lambda-\varphi(\eta_{e-1})) \end{aligned}\]
untersucht werden, welche, mit Ausnahme des ersten Factors, alle Factoren der Norm von \(\psi(\eta)\) enthält. Durch Entwicklung und Vernachläßigung aller durch \(q\) theilbaren Theile erhält man hier:
\[\Psi(\eta) \equiv \lambda^{e-1}-\lambda^{e-2}(\varphi(\eta_1)+\varphi(\eta_2)+\ldots+\varphi(\eta_{e-1})), \mo{q},\] \NFolio{K27}{335}und da
\[\varphi(\eta_1)+\varphi(\eta_2)+\ldots+\varphi(\eta_{e-1}) \equiv \lambda-\varphi(\eta)\]
ist, so ist
\[\Psi(\eta) \equiv \lambda^{e-1}-\lambda^{e-2}(\lambda-\varphi(\eta)) \equiv \lambda^{e-2}\varphi(\eta), \mo{q};\]
also ist \(\Psi(\eta)\) nicht durch \(q\) theilbar. Ich behaupte nun, daß immer \(\psi(\eta)\), oder doch \(\psi(\eta)+q\), eine der verlangten complexen Zahlen ist, deren Norm den Factor \(q\) einmal enthält, aber nicht mehrmals. Um dies zu beweisen, entwickle ich \(N(\psi(\eta)+q)\) nach dem Modul \(q^2\), was
\[N(\psi(\eta)+q) \equiv N\psi(\eta)+q(\Psi(\eta)+\Psi(\eta_1)+\ldots+\Psi(\eta_{e-1})), \mo{q^2},\]
giebt. Wenn also wirklich \(\psi(\eta)\) nicht eine der verlangten Zahlen, sondern, außer durch \(q\), auch durch \(q^2\) theilbar ist, so ist
\[N(\psi(\eta)+q) \equiv q(\Psi(\eta)+\Psi(\eta_1)+\ldots+\Psi(\eta_{e-1})), \mo{q^2}.\]
Multiplicirt man mit \(\Psi(\eta)\) und beachtet, daß \(\Psi(\eta)\Psi(\eta_r)\) immer den Factor \(q\) enthält, außer wenn \(r=0\), so erhält man
\[\Psi(\eta)N(\psi(\eta)+q) \equiv q(\Psi(\eta))^2, \mo{q^2};\]
und da \((\Psi(\eta))^2\) nicht mit \(q\) aufgeht, so folgt, daß \(N(\psi(\eta)+q)\) nicht durch \(q^2\) theilbar ist. Es giebt also stets complexe Zahlen, deren Normen einen bestimmten realen Primfactor \(q\) \emph{nur einmal} enthalten.

\Head{\SecMark{7-s4}{§ 4}§. 4.}
Wir wenden uns jetzt zu den allgemeineren complexen Zahlen, welche nicht aus den Perioden, sondern irgend wie aus den Wurzeln der Gleichung \(\alpha^{\lambda}=1\) gebildet sind und welche also auf die Form
\[f(\alpha) = a_1\alpha+a_2\alpha^2+a_3\alpha^3+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\]
gebracht werden können. Jede complexe Zahl ist ein Factor irgend einer realen ganzen Zahl; namentlich ist sie stets ein Factor der Norm: deshalb ist auch jeder Primfactor einer complexen Zahl zugleich Primfactor einer realen ganzen Zahl; und zwar immer Primfactor der Norm. Aus diesem Grunde haben wir zunächst die Bedingungen zu suchen, unter welchen die Norm einer complexen Zahl einen gegebenen realen Primfactor \(q\) enthält. Alle nicht durch \(\lambda\) theilbaren Zahlen können nun bekanntlich nach den verschiedenen Exponenten eingetheilt werden, zu welchen sie gehören, für den Modul \(\lambda\) (S. \Name{Gauß} Disquisitiones arithm. §. 52.); und diese Eintheilung begründet auch die wesentlich verschiedenen Charactere der Divisoren der Norm.

Es sei demnach \(q\) eine Primzahl, welche zum Exponenten von\Sic{142} \(f\) (einem Divisor von \(\lambda-1\)) gehört, so daß \(q^f\equiv 1, \mo{\lambda}\), aber so, daß keine niederere \NFolio{K27}{336}Potenz von \(q\) der Eins congruent sei: so ist (Vergl. die Abhandlung über die Divisoren etc. in diesem Journal Bd. XXX. S. \Go{or-f-K23-115}{115})
\[(f(\alpha))^{q} \equiv f(\alpha^{q}), \mo{q}: \tag{1.}\]
also, wenn man wiederholt zur \(q\)ten Potenz erhebt:
\[(f(\alpha))^{q^h} \equiv f(\alpha^{q^h}), \mo{q}, \tag{2.}\]
und folglich, wenn \(h=0\), \(1\), \(2\), \(\ldots\) \(f-1\) gesetzt und multiplicirt wird:
\[(f(\alpha))^{1+q+q^2+\cdots+q^{f-1}} \equiv f(\alpha)f(\alpha^{q})f(\alpha^{q^2})\ldots f(\alpha^{p^{f-1}}\Sic{143}), \mo{q}. \tag{3.}\]

Setzt man nun \(\alpha^{\gamma^m}\) statt \(\alpha\), und für \(q\), wo es als Exponent des \(\alpha\) vorkommt, seinen congruenten Werth, als Potenz einer primitiven Wurzel \(\gamma\), welche, da \(q^f\equiv 1, \mo{\lambda}\) eine \(e^{\text{te}}\) Potenz, also \(p\Sic{144}\equiv\gamma^{re}, \mo{\lambda}\), sein muß: so erhält man
\[(f(\alpha^{\gamma^m}))^{1+q+q^2+\cdots+q^{f-1}} \equiv f(\alpha^{\gamma^m})f(\alpha^{\gamma^{re+m}})f(\alpha^{\gamma^{2re+m}})\ldots f(\alpha^{\gamma^{(f-1)re+m}}), \mo{q}. \tag{4.}\]
Es hat \(r\) keinen gemeinschaftlichen Factor mit \(f\), weil \(q\) nach der Voraussetzung so zum Exponenten \(f\) gehört, daß \(q^f\), aber keine niedrigere Potenz von \(q\), der Eins congruent wird für den Modul \(\lambda\). Giebt man also dem \(m\) nach einander \(e\) Werthe, welche alle nach dem Modul \(e\) incongruent sind, so erhält man durch Multiplication dieser Congruenzen rechts das Product aller conjugirten complexen Zahlen, d. h. die Norm der complexen Zahl \(f(\alpha)\), folglich
\[(\prod f(\alpha^{\gamma^m}))^{1+q+q^2+\cdots+q^{f-1}} \equiv Nf(\alpha), \mo{q}; \tag{5.}\]
wo das Productzeichen \(\prod\) sich auf die \(e\) verschiedenen Werthe des \(m\) bezieht, welche nur der einen Bedingung unterworfen sind, daß sie alle incongruent sein müssen, für den Modul \(e\). Wenn nun die Norm \(Nf(\alpha)\) durch \(q\) theilbar ist, so ist auch
\[(\prod f(\alpha^{g^m}\Sic{145}))^{1+q+q^2+\cdots+q^{f-1}} \equiv 0, \mo{q};\]
woraus nothwendig folgt:
\[\prod f(\alpha^{g^m}\Sic{146}) \equiv 0, \mo{q}. \tag{6.}\]
Wir haben also folgenden Satz:

\emph{Wenn \(Nf(\alpha)\) durch \(q\) theilbar ist, wo \(q\) eine zum Exponenten \(f\) gehörende Primzahl bezeichnet, so müssen von den \(\lambda-1\) conjugirten complexen Zahlen \(f(\alpha)\), \(f(\alpha^{g}\Sic{147})\), \(f(\alpha^{g^2}\Sic{148})\), etc. je \(e\), deren Wurzeln nur verschiedenen von den \(e\) Perioden, zu je \(f\) Gliedern, angehören, immer ein Product geben, welches durch \(q\) theilbar ist.}

\noindent Außerdem folgt noch als Zusatz:

\emph{Wenn die Norm \(Nf(\alpha)\) durch den zum Exponenten \(f\) gehörenden} \NFolio{K27}{337}\emph{Primfactor \(q\) theilbar ist, so muß sie immer \(f\) mal den Factor \(q\) enthalten, oder durch \(q^f\) theilbar sein.}

Um nun weiter die Congruenzbedingungen zu finden, welchen die Coëfficienten der complexen Zahl \(f(\alpha)\) genügen müssen, damit die Norm derselben durch \(q\) theilbar sei, werden wir dieser complexen Zahl eine Form geben, in welcher statt der einfachen Wurzeln \(\alpha\), \(\alpha^2\), \(\alpha^3\), etc., insoweit es möglich ist, die Perioden von je \(f\) Gliedern auftreten. Nach \Name{Gauß} Disqu. arithm. §. 348, sind alle Wurzeln, welche in einer Periode von \(f\) Gliedern vorkommen, zugleich Wurzeln einer Gleichung vom \(f\)ten Grade von der Form
\[\alpha^{f}+P_1\alpha^{f-1}+P_2\alpha^{f-2}+\ldots+P_f = 0,\]
deren Coëfficienten ganze und ganzzahlige Functionen der Perioden von je \(f\) Gliedern sind. Mittels dieser Gleichung kann man aus dem Ausdrucke
\[f(\alpha) = a_1\alpha+a_2\alpha^2+a_3\alpha^3+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\]
alle Potenzen des \(\alpha\), von \(\alpha^{\lambda-1}\) bis zu \(\alpha^{f}\) hinab, eliminiren, und erhält dadurch einen Ausdruck von folgender Form:
\[f(\alpha) = \varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^2\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta), \tag{7.}\]
wo \(\varphi(\eta)\), \(\varphi_1(\eta)\), \(\varphi_2(\eta)\), etc. aus den Perioden von je \(f\) Gliedern gebildete complexe ganze Zahlen sind. Es läßt sich auch eine bestimmte complexe Zahl \(f(\alpha)\) nur auf eine einzige Weise auf diese Form bringen.

Der gefundene Satz über die Theilbarkeit der Norm durch den Primfactor \(q\) läßt sich nun folgendermaßen ausdrücken:

Wenn \(Nf(\alpha)\) durch den zum Exponenten \(f\) gehörenden Primfactor \(q\) theilbar ist, so muß das Product der \(e\) Factoren
\[\left\{\begin{aligned} &(cf(\alpha)+c_1f(\alpha^{\gamma^{e}})+c_2f(\alpha^{\gamma^{2e}})+\ldots+c_{f-1}f(\alpha^{\gamma^{(f-1)e}})),\\ &(\overset{1}{c}f(\alpha^{\gamma})+\overset{1}{c}_1f(\alpha^{\gamma^{e+1}})+\overset{1}{c}_2f(\alpha^{\gamma^{2e+1}})+\ldots+\overset{1}{c}_{f-1}f(\alpha^{\gamma^{(f-1)e+1}})),\\ \hdotsfor{2}\\ &(\overset{e-1}{c}f(\alpha^{\gamma^{e-1}})+\overset{e-1}{c}_1f(\alpha^{\gamma^{2e-1}})+\overset{e-1}{c}_2f(\alpha^{\gamma^{3e-1}})+\ldots+\overset{e-1}{c}_{f-1}f(\alpha^{\gamma^{fe-1}})) \end{aligned}\right. \tag{8.}\]
stets durch \(q\) theilbar sein, für alle beliebigen Werthe der durch \(c\) bezeichneten \(\lambda-1\) Coëfficienten: denn alle einzelnen Theile dieses entwickelten Products sind dem obigen Satze zufolge durch \(q\) theilbar; ganz abgesehen von den Coëfficienten. Setzen wir nun für \(f(\alpha)\) den gefundenen Ausdruck:
\[f(\alpha) = \varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^2\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{e-1}\Sic{149}(\eta)\]
und der Kürze wegen
\NFolio{K27}{338}\[\EqKey{or-eq-202-9}\left\{\begin{array}{rrrrrl} \overset{k}{c}+ & \overset{k}{c}_1+ & \overset{k}{c}_2+ & \ldots+ & \overset{k}{c}_{f-1} & = \overset{k}{C},\\ \alpha\overset{k}{c}+ & \alpha^{\gamma^{e}}\overset{k}{c}_1+ & \alpha^{\gamma^{2e}}\overset{k}{c}_2+ & \ldots+ & \alpha^{\gamma^{(f-1)e}}\overset{k}{c}_{f-1} & = \overset{k}{C}_1,\\ \alpha^2\overset{k}{c}+ & \alpha^{2\gamma^{e}}\overset{k}{c}_1+ & \alpha^{2\gamma^{2e}}\overset{k}{c}_2+ & \ldots+ & \alpha^{2\gamma^{(f-1)e}}\overset{k}{c}_{f-1} & = \overset{k}{C}_2,\\ \hdotsfor{6}\\ \alpha^{f-1}\overset{k}{c}+ & \alpha^{(f-1)\gamma^{e}}\overset{k}{c}_1+ & \alpha^{(f-1)\gamma^{2e}}\overset{k}{c}_2+ & \ldots+ & \alpha^{(f-1)\gamma^{(f-1)e}}\overset{k}{c}_{f-1} & = \overset{k}{C}_{f-1}, \end{array}\right. \tag{9.}\]
so verwandelt sich dieses Product in folgendes:
\[\EqKey{or-eq-202-10}\left\{\begin{aligned} &(C\varphi(\eta)+C_1\varphi_1(\eta)+C_2\varphi_2(\eta)+\ldots+C_{f-1}\varphi_{f-1}(\eta))\\ \times&(\overset{1}{C}\varphi(\eta_1)+\overset{1}{C}_1\varphi_1(\eta_1)+\overset{1}{C}_2\varphi_2(\eta_1)+\ldots+\overset{1}{C}_{f-1}\varphi_{f-1}(\eta_1))\\ \hdotsfor{2}\\ \times&(\overset{e-1}{C}\varphi(\eta_{e-1})+\overset{e-1}{C}_1\varphi_1(\eta_{e-1})+\overset{e-1}{C}_1\Sic{150}\varphi_2(\eta_{e-1})+\ldots+\overset{e-1}{C}_{f-1}\varphi_{f-1}\varphi_{f-1}\Sic{151}(\eta_{e-1})); \end{aligned}\right. \tag{10.}\]
welches also ebenfalls durch \(q\) theilbar sein muß, und zwar für alle beliebigen Werthe der \(\lambda-1\) Größen \(C\): denn da die mit \(c\) bezeichneten Größen völlig beliebig waren, so folgt vermöge der Gleichungen \Go{or-eq-202-9}{(9.)} das Gleiche für die Coëfficienten \(C\). Nimmt man diese Coëfficienten unabhängig von \(\alpha\) an, und setzt allgemein \(\overset{k}{C}_h=C_h\), so geht das Product \Go{or-eq-202-10}{(10.)} in die Norm der nur aus Perioden gebildeten complexen Zahl
\[C\varphi(\eta)+C_1\varphi_1(\eta)+C_2\varphi_2(\eta)+\ldots+C_{f-1}\varphi_{(f-1)}\Sic{152}(\eta)\]
über; und damit dieselbe den Factor \(q\) habe, muß nach (\Go{or-7-s2}{§. 2}.), wenn statt der Perioden die zugehörigen Congruenzwurzeln gesetzt werden,
\[C\varphi(u_r)+C_1\varphi_1(u_r)+C_2\varphi_2(u_r)+\ldots+C_{f-1}\varphi_{f-1}(u_r) \equiv 0, \mo{q}, \tag{11.}\]
sein, für irgend einen Werth von \(r\). Diese Congruenz aber kann, da die Coëfficienten noch völlig beliebig sind, nicht bestehen, ohne daß die einzelnen Glieder der Null congruent sind, also nicht ohne daß
\[\varphi(u_r) \equiv 0, \quad \varphi_1(u_r) \equiv 0, \quad \varphi_2(u_r) \equiv 0, \quad \ldots \quad \varphi_{f-1}(u_r) \equiv 0, \mo{q},\]
ist. Umgekehrt: wenn diese \(f\) Congruenzen erfüllt werden, so ist auch
\[f(\alpha)f(\alpha^{\gamma})f(\alpha^{\gamma^2})\ldots f(\alpha^{\gamma^{e-1}}) \equiv 0, \mo{q},\]
also \(Nf(\alpha)\) durch \(q^f\) theilbar. Diese Resultate lassen sich durch folgenden Satz aussprechen:

\emph{Wenn \(Nf(\alpha)\) durch die Primzahl \(q\) theilbar ist, welche zum Exponenten \(f\) gehört, für den Modul \(\lambda\): so müssen die \(f\) Congruenzbedingungen}
\[\varphi(u_r) \equiv 0, \quad \varphi_1(u_r) \equiv 0, \quad \varphi_2(u_r) \equiv 0, \quad \ldots \quad \varphi_{f-1}(u_r) \equiv 0, \mo{q},\] \NFolio{K27}{339}\emph{erfüllt werden, für irgend einen Werth von \(r\); welche Congruenzen man dadurch erhält, daß man \(f(\alpha)\) auf die Form}
\[f(\alpha) = \varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^2\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta)\]
\emph{bringt und statt der Perioden in \(\varphi(\eta)\), \(\varphi(\eta_1)\), \(\varphi(\eta_2)\)\Sic{153}, \(\ldots\) die entsprechenden Congruenzwurzeln setzt. Umgekehrt: wenn die \(f\) Congruenzbedingungen erfüllt werden, so ist auch \(Nf(\alpha)\) durch \(q\), (also auch durch \(q^f\)) theilbar.}

Es giebt noch eine andere, aber weniger brauchbare Art, die Bedingung auszudrücken, daß \(Nf(\alpha)\) durch \(q\) theilbar sein soll. Bildet man nämlich das Product
\[f(\alpha)f(\alpha^{\gamma^{e}})f(\alpha^{\gamma^{2e}})\ldots f(\alpha^{\gamma^{(f-1)e}}) = F(\eta),\]
welches, als symmetrische Function der in einer Periode enthaltenen Wurzeln, eine Function der Perioden von je \(f\) Gliedern ist, so erhält man
\[Nf(\alpha) = F(\eta)F(\eta_1)F(\eta_2)\ldots F(\eta_{e-1}).\]
Damit nun \(Nf(\alpha)\) durch \(q\) theilbar sei, ist es nothwendig und hinreichend, daß \(F(u_r)\equiv 0, \mo{q}\), sei, für irgend einen Werth von \(r\). Es ist bemerkenswerth, daß hier nur eine einzige Congruenzbedingung gefunden wurde, und zwar, in Beziehung auf die Coëfficienten von \(f(\alpha)\), vom \(f\)ten Grade, während sich oben \(f\) Congruenzbedingungen vom ersten Grade für die Theilbarkeit der Norm \(Nf(\alpha)\) durch die Primzahl \(q\) ergaben; und da beide in gleicher Weise hinreichend und nothwendig sind, so ist zu schließen, daß die eine Congruenz vom \(f\)ten Grade \(F(u_r)\equiv 0, \mo{q}\), genau Dasselbe ausdrückt, wie die \(f\) linearen Congruenzen \(\varphi(u_r)\equiv 0\), \(\varphi_1(u_r)\equiv 0\), \(\ldots\) \(\varphi_{f-1}(u_r)\equiv 0, \mo{q}\), oder daß jene eine Congruenz nicht erfüllt werden kann, ohne daß diese \(f\) Congruenzen zugleich erfüllt werden.

\Head{\SecMark{7-s5}{§ 5}§. 5.}
Wenn für eine complexe Zahl \(f(\alpha)\), welche auf die Form
\[f(\alpha) = \varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^2\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta)\]
gebracht ist, die \(f\) Congruenzbedingungen
\[\varphi(u_r) \equiv 0, \quad \varphi_1(u_r) \equiv 0, \quad \varphi_2(u_r) \equiv 0, \quad \ldots \quad +\varphi_{f-1}\Sic{154}(u_r) \equiv 0, \mo{q},\]
erfüllt werden, so wollen wir dies künftig kurz so ausdrücken: es sei \(f(\alpha)\equiv 0, \mo{q}\), für \(\eta=u_r\). Durch Festsetzung einer einzigen Congruenzwurzel, welche einer Periode entsprechen soll, ist, da die cyklische Ordnung bei beiden stets unverändert bleibt, zugleich für jede Periode die entsprechende Congruenzwurzel \NFolio{K27}{340}bestimmt; oder in der einen Bestimmung für \(\eta=u_r\) liegen zugleich die folgenden: \(\eta_1=u_{r+1}\), \(\eta_2=u_{r+2}\), etc.; auch \(\eta_{e-r}=u\).

Hiernach ist leicht einzusehen, daß, wenn \(f(\alpha)\) als ein Product von Factoren auftritt, und einer derselben hat die Eigenschaft, congruent Null zu werden für \(\eta=u_r\): daß dann auch das entwickelte Product dieselbe Eigenschaft haben muß. Ist nämlich
\[f(\alpha)g(\alpha) = h(\alpha) \tag{1.}\]
und \(f(\alpha)\equiv 0, \mo{q}\), für \(\eta=u_r\) und man bringt \(f(\alpha)\) auf die Form
\[f(\alpha) = \varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^2\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta),\]
so sind alle Glieder des Products \(f(\alpha)g(\alpha)\) mit einer der complexen Zahlen \(\varphi(\eta)\), \(\varphi_1(\eta)\), \(\varphi_2(\eta)\), etc. multiplicirt; sie werden also alle durch \(q\) theilbar, für \(\eta=u_r\). Um aber den umgekehrten Satz zu beweisen, nämlich, daß, wenn \(h(\alpha)\equiv 0, \mo{q}\), für \(\eta=u_r\), und \(g(\alpha)\) nicht congruent Null ist, für \(\eta=u_r\), nothwendig \(f(\alpha)\equiv 0, \mo{q}\), für \(\eta=u_r\) sein muß, setze ich
\[\begin{aligned} f(\alpha)f(\alpha^{\gamma^{e}})f(\alpha^{\gamma^{2e}})\ldots f(\alpha^{\gamma^{(f-1)e}}) &= F(\eta),\\ g(\alpha)g(\alpha^{\gamma^{e}})g(\alpha^{\gamma^{2e}})\ldots g(\alpha^{\gamma^{(f-1)e}}) &= G(\eta),\\ h(\alpha)h(\alpha^{\gamma^{e}})h(\alpha^{\gamma^{2e}})\ldots h(\alpha^{\gamma^{(f-1)e}}) &= H(\eta). \end{aligned}\]
Dann erhält man aus der Gleichung \(f(\alpha)g(\alpha)=h(\alpha)\):
\[\EqKey{or-eq-207-2}F(\eta)G(\eta) = H(\eta). \tag{2.}\]
Wenn nun \(h(\alpha)\equiv 0, \mo{q}\), für \(\eta=u_r\) ist, so ist auch \(H(\eta)\equiv 0, \mo{q}\), für \(\eta=u_r\), oder (wie wir dies bisher immer kurz bezeichneten) \(H(u_r)\equiv 0, \mo{q}\): also muß, wenn in \Go{or-eq-207-2}{(2.)} \(u_r\) statt \(\eta\) gesetzt wird, auch eine der beiden ganzen Zahlen \(F(u_r)\) oder \(G(u_r)\) durch \(q\) theilbar sein; und wenn nach der Voraussetzung \(g(\alpha)\) nicht \(\equiv 0, \mo{q}\), für \(\eta=u_r\) ist, so ist auch \(G(u_r)\) nicht congruent Null, also \(F(u_r)\equiv 0, \mo{q}\). Die Bedingung \(F(u_r)\equiv 0, \mo{q}\), ist aber, wie zu Ende des vorigen Paragraphen gezeigt wurde, identisch mit der Bedingung \(\varphi(u_r)\equiv 0\), \(\varphi_1(u_r)\equiv 0\), \(\varphi_2(u_r)\equiv 0\), \(\ldots\) \(\varphi_{f-1}(u_r)\equiv 0, \mo{q}\), also auch identisch mit der Bedingung \(f(\alpha)\equiv 0, \mo{q}\), für \(\eta=u_r\).

Da nun bewiesen ist, daß die Bedingung \(f(\alpha)\equiv 0, \mo{q}\), für \(\eta=u_r\) stets dieselbe bleibt, es mag \(f(\alpha)\) in entwickelter Form auftreten, oder in Form eines Products aus zweien, und folglich auch aus mehreren complexen Zahlen: so folgt von selbst der Satz:

\emph{Wenn eine aus Factoren bestehende complexe Zahl durch \(q\) theilbar ist, so müssen für alle Werthe \(\eta=u\), \(\eta=u_1\), \(\eta=u_2\), \(\ldots\) \(\eta=u_{e-1}\) irgend einige ihrer Factoren congruent Null werden, \(\mo{q}\).} \NFolio{K27}{341}und umgekehrt:

\emph{Wenn für jeden der Werthe \(\eta=u\), \(\eta=u_1\), \(\eta=u_2\), \(\ldots\) \(\eta=u_{e-1}\) irgend einer der Factoren einer complexen Zahl congruent Null wird, \(\mo{q}\): so enthält dieselbe den realen Factor \(q\).}

Die \(f\) Congruenzbedingungen, welche wir in dem Ausdrucke \(f(\alpha)\equiv 0, \mo{q}\), für \(\eta=u_r\) zusammenfassen, lassen sich noch auf eine andere Weise sehr einfach ausdrücken. Ist nämlich \(\psi(\eta)\) eine complexe Zahl von der Art, wie wir sie in (\Go{or-7-s3}{§. 3}.) fanden, nemlich, daß die Norm derselben oder das Product \(\psi(\eta)\psi(\eta_1)\psi(\eta_2)\ldots\psi(\eta_{e-1})\) durch \(q\) theilbar sei, nicht aber durch \(q^2\): so muß, wie oben gezeigt, \(\psi(u_r)\equiv 0, \mo{q}\), sein, für irgend einen bestimmten Werth von \(r\). Wird nun, wie in (\Go{or-7-s3}{§. 3}.),
\[\Psi(\eta) = \psi(\eta_1)\psi(\eta_2)\ldots\psi(\eta_{e-1})\]
gesetzt, so behaupte ich, \emph{daß die Bedingung} \(f(\alpha)\equiv 0, \mo{q}\), für \(u=\eta_r\Sic{155}\) \emph{identisch ist mit der Bedingung} \(f(\alpha)\Psi(\eta)\equiv 0, \mo{q}\). Es ist nämlich \(\Psi(\eta)\), weil es die \(e-1\) Factoren \(\psi(\eta_1)\), \(\psi(\eta_2)\), \(\ldots\) \(\psi(\eta_{e-1})\) enthält, für alle Werthe \(\eta=u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\), mit Ausnahme des Werths \(\eta=u_r\), durch \(q\) theilbar: wenn also \(f(\alpha)\equiv 0, \mo{q}\) ist, für \(\eta=u_r\), so ist das Product \(f(\alpha)\Psi(\eta)\) für alle Werthe \(\eta=u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\), ohne Ausnahme, congruent Null, \(\mo{q}\), und enthält also den realen Factor \(q\). Wenn ferner, umgekehrt, \(f(\alpha)\Psi(\eta)\) durch \(q\) theilbar ist, so müssen die beiden Factoren zusammen für alle Werthe \(\eta=u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\) durch \(q\) theilbar sein, und da \(\Psi(\eta)\) für \(\eta=u_r\) nicht durch \(q\) theilbar ist, so muß nothwendig der andere Factor \(f(\alpha)=0\Sic{156}, \mo{q}\), für \(\eta=u_r\) es sein.

\Head{\SecMark{7-s6}{§ 6}§. 6.}
Die Coëfficienten einer complexen Zahl von der Form
\[\varphi(\eta) = a\eta+a_1\eta_1+a_2\eta_2+\ldots+a_{e-1}\eta_{e-1}\]
lassen sich, wie in (\Go{or-7-s2}{§. 2}.) gezeigt, auf unendlich viele verschiedene Arten so bestimmen, daß die Norm \(N\varphi(\eta)\) durch die zum Exponenten \(f\) gehörende Primzahl \(q\) theilbar, also ein Vielfaches von \(q\) wird. In vielen Fällen, aber nicht immer, gelingt es sogar, complexe Zahlen zu finden, deren Norm die reale Primzahl \(q\) selbst ist, so daß \(q=\varphi(\eta)\varphi(\eta_1)\varphi(\eta_2)\ldots\varphi(\eta_{e-1})\); die complexe Zahl \(\varphi(\eta)\) muß alsdann, wenn statt der Perioden die entsprechenden Congruenzwurzeln gesetzt werden, durch \(q\) theilbar werden, so daß \(\varphi(u_r)\equiv 0, \mo{q}\), ist, für irgend einen bestimmten Werth von \(r\). Wenn nun die Norm von \(\varphi(\eta)\) gleich \(q\) ist, so ist \(\varphi(\eta)\) ein nicht weiter in Factoren zerlegbarer \NFolio{K27}{342}Primfactor der realen Zahl \(q\). Wäre nämlich \(\varphi(\eta)\) in zwei complexe Factoren zerlegbar, so daß \(\varphi(\eta)=f(\alpha)\Sic{157}\) wäre, so müßte zunächst, weil \(\varphi(\eta)\equiv 0, \mo{q}\), für \(\eta=u_r\) ist, auch einer der beiden Factoren, zu welchen ich \(f(\alpha)\) nehme, congruent Null sein, \(\mo{q}\), für \(\eta=u_r\). Aus \(\varphi(\eta)=f(\alpha)g(\alpha)\) folgt aber weiter, wenn man \(\alpha\) in \(\alpha^{\gamma}\), \(\alpha^{\gamma^2}\), \(\ldots\) \(\alpha^{\gamma^{e-1}}\) verwandelt und die Gleichungen multiplicirt:
\[\begin{gathered} \varphi(\eta)\varphi(\eta_1)\varphi(\eta_2)\ldots\varphi(\eta_{e-1})\\ = f(\alpha)f(\alpha^{\gamma})f(\alpha^{\gamma^2})\ldots f(\alpha^{\gamma^{e-1}})g(\alpha)g(\alpha^{\gamma})g(\alpha^{\gamma^2})\ldots g(\alpha^{\gamma^{e-1}}). \end{gathered}\]
Da nun \(f(\alpha)\equiv 0\), für \(\eta=u_r\) ist, so ist das Product \(f(\alpha)f(\alpha^{\gamma})f(\alpha^{\gamma^2})\ldots f(\alpha^{\gamma^{e-1}})\) durch \(q\) theilbar, also gleich \(qF(\alpha)\); und da \(\varphi(\eta)\varphi(\eta_1)\varphi(\eta_2)\ldots\varphi(\eta_{e-1})=q\) ist, so erhält man, nach Weglassung des gemeinschaftlichen Factors \(q\):
\[1 = F(\alpha)g(\alpha)g(\alpha^{\gamma})g(\alpha^{\gamma^2})\ldots g(\alpha^{\gamma^{e-1}}):\]
es müssen also alle Factoren rechts nur complexe Einheiten und mithin muß namentlich \(g(\alpha)\) eine complexe Einheit sein. Wenn man demnach die Zahl \(\varphi(\eta)\), deren Norm die Primzahl \(q\) ist, auf irgend eine Weise in zwei Factoren zerlegt, so ist einer derselben stets nur eine complexe Einheit, und \(\varphi(\eta)\) ist also wirklich eine complexe \emph{Primzahl}. Wenn nun irgend eine complexe Zahl \(f(\alpha)\) diesen Primfactor \(\varphi(\eta)\) der realen Primzahl \(q\) als Factor enthält, so daß \(f(\alpha)=\varphi(\eta)g(\alpha)\) ist, so muß \(f(\alpha)\equiv 0, \mo{q}\), für \(\eta=u_r\) sein, weil \(\varphi(u_r)\equiv 0, \mo{q}\), ist. Eine Umkehrung dieses Satzes läßt sich nicht ohne Weiteres aufstellen; denn in vielen Fällen existirt ein solcher Primfactor von \(q\) nicht, während die Congruenzbedingung \(f(\alpha)\equiv 0, \mo{q}\), für \(\eta=u_r\) wirklich erfüllt wird. Diese Congruenzbedingung aber, als die bleibende und jener Zufälligkeit, ob \(q\) sich als Product von \(e\) conjugirten complexen Zahlen darstellen lasse, nicht unterworfene Eigenschaft einer complexen Zahl, soll nun als Definition der complexen Primfactoren benutzt werden, welche selbst sodann entweder als wirkliche complexe Zahlen für sich darstellbar sein können, oder auch nicht; in welchem letzteren Falle sie \emph{ideale} Primfactoren genannt werden sollen. Anstatt der Congruenzbedingung selbst aber werden wir den Ausdruck derselben am Ende des vorigen Paragraphen wählen, weil dieser sich am leichtesten auch auf den Fall ausdehnen läßt, wo einer und derselbe Primfactor mehrmals in einer complexen Zahl enthalten ist.

Die allgemeine Definition der realen oder idealen Primfactoren einer gegebenen complexen Zahl ist also folgende:

\emph{Es sei \(\psi(\eta)\) eine aus den \(e\) Perioden von je \(f\) Gliedern gebildete complexe Zahl, von der Art, daß die Norm \(\psi(\eta)\psi(\eta_1)\psi(\eta_2)\ldots\psi(\eta_{e-1})\)} \NFolio{K27}{343}\emph{durch die zum Exponenten \(f\) gehörende reale Primzahl \(q\) theilbar ist, nicht aber durch \(q^2\), so wie, daß \(\psi(u)\equiv 0, \mo{q}\): dann setze man}
\[\Psi(\eta) = \psi(\eta_1)\psi(\eta_2)\ldots\psi(\eta_{e-1}).\]
\emph{Wenn nun irgend eine complexe Zahl \(f(\alpha)\) die Eigenschaft hat, daß das Product \(f(\alpha)\Psi(\eta_r)\) durch \(q\) theilbar ist, so soll dies so ausgedrückt werden: es enthalte \(f(\alpha)\) den zu \(\eta_r=u\) gehörenden Primfactor von \(q\). Wenn ferner \(f(\alpha)\) die Eigenschaft hat, daß \(f(\alpha)(\Psi(\eta_r))^{\mu}\) durch \(q^{\mu}\) theilbar ist, aber \(f(\alpha)(\Psi(\eta_r))^{\mu+1}\) nicht theilbar durch \(q^{\mu+1}\), so soll dies heißen: es enthalte \(f(\alpha)\) den zu \(\eta_r=u\) gehörenden Primfactor von \(q\) genau \(\mu\) mal.}

Die Zweckmäßigkeit dieser Definition kann sich erst aus der auf dieselbe gegründeten Theorie ergeben; in welcher wir zeigen werden, daß man mit den Eigenschaften der complexen Zahlen, welche wir so eben als Primfactoren derselben definirten, und welche in vielen Fällen auch \emph{wirkliche} Primfactoren derselben geben, genau eben so rechnen kann, wie mit den ganzzahligen Primfactoren der zusammengesetzten ganzen Zahlen. Zunächst aber ist hier noch nachzuweisen, daß diese Primfactoren von den \emph{besondern} Eigenschaften der zu ihrer Auffindung zu benutzenden complexen Zahl \(\Psi(\eta)\) ganz unabhängig sind, oder daß man immer genau dieselben Primfactoren erhält, auch wenn man statt der complexen Zahl \(\Psi(\eta)\) eine andere Zahl von denselben oben angegebenen \emph{allgemeinen} Eigenschaften anwendet.

Es sei also \(\Psi'\Sic{158}(\eta)\) eine andere complexe Zahl, von der Art, daß \(\Psi'(\eta)\Psi'(\eta_1)\Psi'(\eta_2)\ldots\Psi'(\eta_{e-1})\Sic{159}\) durch \(q\), aber nicht durch \(q^2\) theilbar ist, und \(\Psi'\Sic{160}(u)\equiv 0, \mo{q}\); auch sei \(\Psi'(\eta)=\psi(\eta_1)\psi(\eta_2)\ldots\psi(\eta_{e-1})\Sic{161}\): so wird behauptet, daß, wenn \(f(\alpha)(\Psi(\eta_r))^{\mu}\) durch \(q^{\mu}\) theilbar ist, nicht aber \(f(\alpha)(\Psi(\eta_r))^{\mu+1}\) durch \(q^{\mu+1}\), auch \(f(\alpha)(\Psi'(\eta_r))^{\mu}\) durch \(q^{\mu}\) theilbar sein muß, aber \(f(\alpha)(\Psi'(\eta_r))^{\mu+1}\) nicht theilbar durch \(q^{\mu+1}\). Der Voraussetzung zufolge hat man
\[f(\alpha)(\Psi(\eta_r))^{\mu} = q^{\mu}Q(\alpha),\]
und \(Q(\alpha)\Psi(\eta_r)\) ist nicht theilbar durch \(q\), oder, was Dasselbe ist: \(Q(\alpha)\) ist nicht congruent Null, \(\mo{q}\), für \(\eta_r=u\). Multiplicirt man nun mit \((\psi(\eta_r))^{\mu}(\Psi'(\eta_r))^{\mu}\), so ergiebt sich
\[f(\alpha)(\psi(\eta_r))^{\mu}(\Psi(\eta_r))^{\mu}(\Psi'(\eta_r))^{\mu} = q^{\mu}Q(\alpha)(\psi(\eta_r))^{\mu}(\Psi'(\eta_r))^{\mu}.\]
Nun ist \(\psi(\eta_r)\Psi(\eta_r)\), die Norm von \(\psi(\eta)\), gleich \(qP\); wo \(P\) eine nicht durch \(q\) theilbare ganze Zahl ist; ferner ist \(\psi(\eta_r)\Psi'(\eta_r)=qR(\eta_r)\), d. h. eine durch \(q\) theilbare complexe Zahl. Setzt man diese Ausdrücke in die Gleichung, und \NFolio{K27}{344}läßt den gemeinschaftlichen Factor \(q^{\mu}\) weg, so erhält man
\[f(\alpha)\Sic{162}\Psi'(\eta_r))^{\mu}P^{\mu} = q^{\mu}Q(\alpha)(R(\eta_r))^{\mu};\]
und da \(P\) nicht durch \(q\) theilbar ist, so folgt, daß \(f(\alpha)(\Psi\Sic{163}(\eta_r))^{\mu}\) durch \(q^{\mu}\) theilbar sein muß. Multiplicirt man nun noch einmal mit \(\Psi'(\eta_r)\), so erhält man
\[f(\alpha)(\Psi'(\eta_r))^{\mu+1}P^{\mu} = q^{\mu}Q(\alpha)(R(\eta_r))^{\mu}\Psi'(\eta_r).\]
Es ist aber \(Q(\alpha)(R(\eta_r))^{\mu}\Psi'(\eta_r)\) nicht theilbar durch \(q\), weil keiner der drei Factoren für \(\eta_r=u\) mit \(q\) aufgeht: also ist auch \(f(\alpha)(\Psi'(\eta_r))^{\mu+1}\) nicht theilbar durch \(q^{\mu+1}\). Es ist daher in der That Dasselbe, ob man die complexe Zahl \(\Psi'\Sic{164}(\eta)\), oder \(\Psi'(\eta)\), zur Untersuchung des in \(f(\alpha)\) enthaltenen Primfactors anwendet.

Da wir die Bedingung, daß \(f(\alpha)\) den zu \(\eta_r=u\) gehörenden Primfactor von \(q\) einmal enthalte, durch \(f\) Congruenzen ausgedrückt haben, welchen die Coëfficienten der complexen Zahl \(f(\alpha)\) genügen müssen, so wollen wir hier auch zeigen, wie die Bedingung, daß \(f(\alpha)\) einen solchen Primfactor mehreremale enthalte, durch Congruenzen auszudrücken sei. Bringt man \(f(\alpha)\) wieder auf die Form
\[f(\alpha) = \varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^2\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta),\]
so ergiebt sich
\[f(\alpha)\Psi(\eta_r) = \varphi(\eta)\Psi(\eta_r)+\alpha\varphi_1(\eta)\Psi(\eta_r)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta)\Psi(\eta_r).\]
Wenn nun \(f(\alpha)\) den zu \(\eta_r=u\) gehörenden Primfactor der zum Exponenten \(f\) gehörenden realen Primzahl \(q\) einmal enthält, so daß \(f(\alpha)\Psi(\eta_r)\) durch \(q\) theilbar ist, so müssen, wie (\Go{or-7-s4}{§. 4}.) zeigt, \(\varphi(\eta)\), \(\varphi_1(\eta)\), \(\ldots\) \(\varphi_{f-1}(\eta)\) alle denselben idealen Primfactor enthalten: also müssen auch \(\varphi(\eta)\Psi(\eta_r)\), \(\varphi_1(\eta)\Psi(\eta_r)\), \(\ldots\) \(\varphi_{f-1}(\eta)\Psi(\eta_r)\) alle durch \(q\) theilbar sein. Setzt man demnach
\[\varphi(\eta)\Psi(\eta_r) = q\varphi'(\eta), \quad \varphi_1(\eta)\Psi(\eta_r) = q\varphi_1'(\eta), \quad \ldots \quad \varphi_{f-1}(\eta)\Psi(\eta_r) = q\varphi_{f-1}'(\eta),\]
so erhält man
\[f(\alpha)\Psi(\eta_r) = q[\varphi'(\eta)+\alpha\varphi_1'(\eta)+\alpha^2\varphi_2'(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}'(\eta)].\]
Wenn nun \(f(\alpha)\) den zu \(\eta_r=u\) gehörenden Primfactor von \(q\) zweimal enthält, so ist \(f(\alpha)(\Psi(\eta_r))^2\) durch \(q^2\) theilbar; multiplicirt man daher noch einmal mit \(\Psi(\eta_r)\), so müssen wieder \(\varphi'(\eta)\Psi(\eta_r)\), \(\varphi_1'(\eta)\Psi(\eta_r)\), \(\ldots\) \(\varphi_{f-1}'(\eta)\Psi(\eta_r)\) alle einzeln durch \(q\) theilbar sein, folglich \(\varphi(\eta)(\Psi(\eta_r))^2\), \(\varphi_1(\eta)(\Psi(\eta_r))^2\), \(\ldots\) \(\varphi_{f-1}(\eta)(\Psi(\eta_r))^2\) alle theilbar durch \(q^2\). So fortfahrend, zeigt sich, daß, wenn \(f(\alpha)(\Psi(\eta_r))^{\mu}\) durch \(q^{\mu}\) theilbar ist, allemal auch \(\varphi(\eta)(\Psi(\eta_r))^{\mu}\), \(\varphi_1(\eta)(\Psi(\eta_r))^{\mu}\), \(\ldots\) \(\varphi_{f-1}(\eta)(\Psi(\eta_r))^{\mu}\) einzeln durch \(q^{\mu}\) theilbar sein müssen; oder, was Dasselbe ist: wenn \(f(\alpha)\) den \NFolio{K27}{345}zu \(\eta_r=u\) gehörenden Primfactor von \(q\) \(\mu\)mal enthält, so müssen die complexen, aus den Perioden gebildeten Zahlen \(\varphi(\eta)\), \(\varphi_1(\eta)\), \(\varphi_2(\eta)\), \(\ldots\) \(\varphi_{f-1}(\eta)\) den nämlichen Primfactor jede \(\mu\)mal enthalten. Entwickelt man nun das Product \(\varphi_k(\eta)(\Psi(\eta_r))^{\mu}\) in linearer Form, so daß
\[\varphi_k(\eta)(\Psi(\eta_r))^{\mu} = C\eta+C_1\eta_1+C_2\eta_2+\ldots+C_{e-1}\eta_{e-1},\]
so folgt sehr leicht, daß
\[\begin{gathered} \varphi_k(\eta)(\Psi(\eta_r))^{\mu}+\varphi_k(\eta_1)(\Psi(\eta_{r+1}))^{\mu}+\ldots+\varphi_k(\eta_{e-1})(\Psi(\eta_{r+e-1}))^{\mu}\\ = -(C+C_1+C_2+\ldots+C_{e-1}) \end{gathered}\]
ist. Multiplicirt man noch einmal mit \((\Psi(\eta_r))^{\mu}\) und erwägt, daß \(\Psi(\eta_r)\Psi(\eta_s)\) immer durch \(q\) theilbar ist, den einen Fall \(r=s\) ausgenommen, so erhält man
\[\varphi_k(\eta)(\Psi(\eta_r))^{2\mu} \equiv -(C+C_1+C_2+\ldots+C_{e-1})(\Psi(\eta_r))^{\mu}, \mo{q^{\mu}}.\]

Hieraus folgt, daß die Bedingung: \(\varphi(\eta_r)\Sic{165}(\Psi(\eta_r))^{\mu}\) sei durch \(q^{\mu}\) theilbar, identisch ist mit der Bedingung \(C+C_1+C_2+\ldots+C_{e-1}\equiv 0, \mo{q^{\mu}}\). Also die Bedingung, daß \(f(\alpha)\) den zu \(\eta_r=u\) gehörenden (idealen) Primfactor von \(q\) \(\mu\)mal enthalte, wird durch \(f\) Congruenzen für den Modul \(q^{n}\Sic{166}\) ausgedrückt, welche unter den Coëfficienten der complexen Zahl \(f(\alpha)\) Statt finden müssen. Wir bemerken noch ausdrücklich, daß diese Congruenzen in Beziehung auf die Coëfficienten von \(f(\alpha)\) nur vom ersten Grade sind; denn \(\varphi_k(\eta)\) enthält dieselben nur linear, und \((\Psi(\eta_r))^{\mu}\) enthält sie gar nicht; also enthalten auch \(C\), \(C_1\), \(C_2\), \(\ldots\) \(C_{e-1}\) die Coëfficienten nur in linearer Weise.

\Head{\SecMark{7-s7}{§ 7}§. 7.}
Wir haben nun dieselben einfachen Sätze, welche für die Rechnnng\Sic{167} mit den realen ganzen Primfactoren der ganzen Zahlen gelten, für die in dem vorigen Paragraphen definirten idealen oder wirklichen Primfactoren der complexen Zahlen aufzustellen und zu beweisen. Es werde zunächst folgender Satz bewiesen:

\emph{Das entwickelte Product zweier oder mehrerer complexen Zahlen hat genau dieselben Primfactoren wie die Factoren des Products zusammengenommen.}

Es seien \(f(\alpha)\) und \(g(\alpha)\) zwei complexe Factoren, \(h(\alpha)\) das entwickelte Product derselben, so daß \(f(\alpha)g(\alpha)=h(\alpha)\). Es enthalte \(f(\alpha)\) den zu \(\eta_r=u\) gehörenden Primfactor von \(q\) genau \(\mu\)mal, \(g(\alpha)\) denselben Factor genau \(\nu\)mal: so wird behauptet, daß \(h(\alpha)\) denselben genau \(\mu+\nu\)mal enthält. Nach der Voraussetzung ist \(f(\alpha)(\Psi(\eta_r))^{\mu}=q^{\mu}Q(\alpha)\) und \(g(\alpha)(\Psi(\eta_r))^{\nu}=q_{\nu}\Sic{168}R(\alpha)\), und \NFolio{K27}{346}weder \(Q(\alpha)\Psi(\eta_r)\) noch \(R(\alpha)\Psi(\eta_r)\) ist durch \(q\) theilbar, weil sonst \(f(\alpha)\) oder \(g(\alpha)\) den zu \(\eta_r=u\) gehörenden Primfactor von \(q\), \(\mu+1\) mal oder \(\nu+1\) mal enthalten würden; gegen die Voraussetzung. Hieraus folgt \(f(\alpha)g(\alpha)(\Psi(\eta_r))^{\mu+\nu}=q^{\mu+\nu}Q(\alpha)R(\alpha)\), also auch \(h(\alpha)(\Psi(\eta_r))^{\mu+\nu}=q^{\mu+\nu}Q(\alpha)R(\alpha)\). Multiplicirt man noch einmal mit \(\Psi(\eta_r)\), so ist \(h(\alpha)(\Psi(\eta_r)^{\mu+\nu+1}\Sic{169}\) auch durch keine höhere Potenz als durch \(q^{\mu+\nu}\) theilbar; denn \(Q(\alpha)R(\alpha)\Psi(\eta_r)\) ist nicht durch \(q\) theilbar, weil für \(\eta_r=u\) keiner der drei Factoren dieses Products der Null congruent wird. Was nun hier von einem beliebigen idealen Primfactor bewiesen ist, gilt offenbar für alle; und da man ferner auch jeden der Factoren des Products wieder in Factoren zerfället sich vorstellen kann, so ist klar, daß der aufgestellte Satz auch eben so für jedes Product beliebig vieler Factoren gilt.

Daß eine complexe Zahl, welche als Product mehrerer Factoren auftritt, durch \(q\) theilbar ist, wenn sie alle \(e\) ideale Primfactoren von \(q\) enthält, und nicht durch \(q\) theilbar, wenn sie irgend einen dieser Primfactoren nicht enthält, ist schon oben in (\Go{or-7-s5}{§. 5}.) gezeigt worden; nur ist daselbst noch nicht der Ausdruck \emph{idealer Primfactor}, sondern statt dessen die ihm gleichbedeutende Congruenzbedingung gebraucht worden. Wir erweitern hier den Satz wie folgt:

\emph{Wenn eine complexe Zahl \(f(\alpha)\) alle idealen Primfactoren von \(q\) enthält, und zwar denjenigen, welcher am wenigsten oft darin vorkommt, \(\mu\) mal, so ist die Zahl durch \(q^{\mu}\) theilbar.}

Nach der Voraussetzung hat man folgende Congruenzen:
\[f(\alpha)(\Psi(\eta))^{\mu} \equiv 0, \quad f(\alpha)(\Psi(\eta_1)^{\mu}\Sic{170} \equiv 0, \quad \ldots \quad f(\alpha)(\Psi(\eta_{e-1})^{\mu}\Sic{171} \equiv 0, \mo{q^{\mu}}:\]
also ist auch die Summe.
\[f(\alpha)[(\Psi(\eta))^{\mu}+(\Psi(\eta_1))^{\mu}+\ldots+(\Psi(\eta_{e-1}))^{\mu}] \equiv 0, \mo{q^{\mu}}.\]
Der Ausdruck in den Klammern ist aber eine reale ganze Zahl, welche nicht durch \(q\) theilbar ist, weil sie sogar, wie leicht zu zeigen, keinen einzigen idealen Primfactor von \(q\) enthält: also muß \(f(\alpha)\) durch \(q^{\mu}\) theilbar sein; wie es behauptet wurde.

\emph{Wenn die complexe Zahl \(f(\alpha)\) genau \(m\) ideale Primfactoren der realen, zum Exponenten \(f\) gehörenden Primzahl \(q\) enthält, sie mögen verschieden, oder zum Theil, oder alle dieselben sein: so enthält die Norm \(Nf(\alpha)\) den Factor \(q^{mf}\); aber keine höhere Potenz von \(q\).}

Die conjugirten complexen Zahlen \(f(\alpha)\), \(f(\alpha^{\gamma})\), \(f(\alpha^{\gamma^2})\), \(\ldots\) \(f(\alpha^{\gamma^{\lambda-2}})\) enthalten alle gleich viele, und zwar jede genau \(m\) ideale Primfactoren von \(q\). \NFolio{K27}{347}Ändert man nämlich nur die Benennungen der Primfactoren in \(f(\alpha^{\gamma^{h}})\), jeden um eine Stufe, so erhält man die in \(f(\alpha^{\gamma^{h+1}})\) enthaltenen Primfactoren. Das Product aller dieser \(\lambda-1\) conjugirten Factoren, welches gleich \(Nf(\alpha)\) ist, muß also genau \((\lambda-1)m\), das heißt \(e.f.m\) ideale Primfactoren von \(q\) enthalten. Ferner ist leicht zu sehen, daß in diesem Producte alle \(e\) verschiedenen Primfactoren von \(q\) gleichvielmal vorkommen, weil sonst \(Nf(\alpha)\) gar nicht einmal eine ganze Zahl sein könnte. Es muß also jeder dieser Primfactoren genau \(mf\)mal vorkommen, und folglich muß \(Nf(\alpha)\) genau durch \(q^{fm}\) theilbar sein.

Hieraus folgt von selbst der wichtige Satz:

\emph{Jede gegebene complexe Zahl enthält nur eine endliche bestimmte Anzahl (idealer) Primfactoren.}

Umgekehrt aber ist, wenn die idealen Primfactoren einer complexen Zahl bekannt sind, zu untersuchen, ob dieselben nur einer einzigen bestimmten, oder auch verschiedenen complexen Zahlen angehören können. Sind \(f(\alpha)\) und \(\varphi(\alpha)\) zwei complexe Zahlen, welche genau dieselben (idealen) Primfactoren enthalten, so ist zunächst aus dem so eben bewiesenen Satze klar, daß die Normen derselben gleich sein müssen, also daß \(Nf(\alpha)=N\varphi(\alpha)\) sein muß. Es mag nun \(f(\alpha)\) sowohl, als \(\varphi(\alpha)\), \(m\) Primfactoren der zum Exponenten \(f\) gehörenden Primzahl \(q\) enthalten, \(m'\) Primfactoren der zum Exponenten \(f'\) gehörenden Primzahl \(q\Sic{172}\), \(m''\) Primfactoren der zum Exponenten \(f''\) gehörenden Primzahl \(q''\), etc., so ist:
\[Nf(\alpha) = N\varphi(\alpha) = q^{mf}.q'^{m'f'}.q''^{m''f''}\ldots\]
Da \(f(\alpha)\) dieselben (idealen) Primfactoren enthält wie \(\varphi(\alpha)\), so muß auch \(f(\alpha)\varphi(\alpha^{g})\varphi(\alpha^{g^2})\ldots\varphi(\alpha^{g^{\lambda-2}})\Sic{173}\) genau dieselben enthalten wie \(N\varphi(\alpha)\): also muß es alle (idealen) Primfactoren von \(q\) enthalten, jeden \(mf\)mal, alle Primfactoren von \(q'\), jeden \(m'f'\)mal, alle Primfactoren von \(q''\), jeden \(m''f''\) mal u. s. w.; mithin muß, nach einem oben bewiesenen Satze, \(f(\alpha)\varphi(\alpha^{g})\varphi(\alpha^{g^2})\ldots\varphi(\alpha^{g^{\lambda-2}})\Sic{174}\) durch \(q^{mf}\) und eben so durch \(q'^{m'f'}\), durch \(q''^{m''f''}\) u. s. w. theilbar sein, folglich auch durch das Product davon, das heißt durch \(N\varphi(\alpha)\). Es ist demnach
\[\frac{f(\alpha)\varphi(\alpha^{g})\varphi(\alpha)^{g^2})\ldots\varphi(\alpha^{g^{\lambda-2}})}{N\varphi(\alpha)}\Sic{175} = \frac{f(\alpha)}{\varphi(\alpha)} = E(\alpha);\]
wo \(E(\alpha)\) eine ganze complexe Zahl bedeutet. Hieraus folgt weiter
\[f(\alpha) = \varphi(\alpha)E(\alpha) \text{ und } Nf(\alpha) = N\varphi(\alpha).NE(\alpha),\]
und da \(N\varphi(\alpha)=Nf(\alpha)\) ist, so folgt
\[NE(\alpha) = 1;\] \NFolio{K27}{348}also ist \(E(\alpha)\) eine complexe Einheit und wir haben folgenden Satz:

\emph{Zwei complexe Zahlen, welche genau dieselben (idealen) Primfactoren haben, unterscheiden sich nur durch eine complexe Einheit, welche als Factor hinzutreten kann.}

Es möge jetzt ein Divisor \(\varphi(\alpha)\) genau dieselben (idealen) Primfactoren haben, welche wir so eben für diese complexe Zahl annahmen; ein Dividendus \(f(\alpha)\) aber möge nicht nur dieselben Factoren haben, sondern außer diesen noch andere, oder auch die nemlichen mehrmals: dann läßt sich leicht zeigen, daß \(f(\alpha)\) durch \(\varphi(\alpha)\) theilbar, d. h. daß der Quotient eine complexe \emph{ganze} Zahl ist. Bringt man nämlich den Quotienten wieder auf die Form
\[\frac{f(\alpha)}{\varphi(\alpha)} = \frac{f(\alpha)\varphi(\alpha^{g})\varphi(\alpha^{g^2})\ldots\varphi(\alpha^{g^{\lambda-2}})}{N\varphi(\alpha)}\Sic{176},\]
so hat der Zähler \(f(\alpha)\varphi(\alpha^{g})\varphi(\alpha^{g^2})\ldots\varphi(\alpha^{g^{\lambda-2}})\Sic{177}\) alle (idealen) Primfactoren, welche der Nenner \(N\varphi(\alpha)\) enthält; denn \(f(\alpha)\) enthält der Voraussetzung nach alle Primfactoren von \(\varphi(\alpha)\). Dieser Zähler enthält also alle Primfactoren von \(q\), und zwar jeden \(m\Sic{178}\)mal; weshalb er denn durch \(q^{mf}\) theilbar sein muß. Ferner enthält er alle Primfactoren von \(q'\), und zwar jeden \(m'\Sic{179}\)mal, weshalb er durch \(q'^{m'f'}\) theilbar sein muß, u. s. w. Der Zähler enthält also die ganze Zahl \(q^{mf}q'^{m'f'}q''^{m''f''}\ldots\) als Factor, welche gleich \(N\varphi(\alpha)\) ist: folglich ist
\[\frac{f(\alpha)}{\varphi(\alpha)} = Q(\alpha),\]
und \(Q(\alpha)\) ist eine complexe ganze Zahl. Hieraus folgt weiter \(f(\alpha)=\varphi(\alpha)Q(\alpha)\); und da das Product die idealen Primfactoren der beiden Factoren zusammen enthält, so folgt, daß \(Q(\alpha)\) genau alle diejenigen Primfactoren enthalten muß, welche den Überschuß der Primfactoren des Dividendus \(f(\alpha)\) über die des Divisors \(\varphi(\alpha)\) ausmachen. Wir erhalten also folgenden Satz:

\emph{Eine complexe Zahl ist durch eine andere theilbar, wenn alle (idealen) Primfactoren des Divisors auch im Dividendus enthalten sind, und der Quotient enthält genau den Überschuß der (idealen) Primfactoren des Dividendus über die des Divisors.}

Außer den hier behandelten Primfactoren derjenigen Primzahlen, welche zu Divisoren von \(\lambda-1\) für den Modul \(\lambda\) gehören, müssen noch die Primfactoren von \(\lambda\) selbst, besonders erwähnt werden. Da
\[(x-\alpha)(x-\alpha^2)\ldots(x-\alpha^{\lambda-1}) = x^{\lambda-1}+x^{\lambda-2}+\ldots+x+1\]
ist, so erhält man, wenn man \(x=1\) setzt:
\[(1-\alpha)(1-\alpha^2)(1-\alpha^3)\ldots(1-\alpha^{\lambda-1}) = \lambda.\] \NFolio{K27}{349}Es sind demnach \(1-\alpha\), \(1-\alpha^2\), etc. Factoren von \(\lambda\), und zwar Primfactoren, weil, wenn \(1-\alpha=f(\alpha)\varphi(\alpha)\) gesetzt wird, auch \(Nf(\alpha)\cdot N\varphi(\alpha)=\lambda\) sein muß; woraus folgt, daß einer der beiden ganzzahligen Factoren \(Nf(\alpha)\) oder \(N\varphi(\alpha)\) gleich Eins, also daß eine der beiden complexen Zahlen \(f(\alpha)\) oder \(\varphi(\alpha)\) eine complexe Einheit sein muß. Diese Primfactoren von \(\lambda\) haben das Eigenthümliche, daß sie, wenn man die Einheiten abrechnet, mit welchen sie multiplicirt vorkommen, einander gleich sind; denn es ist \(1-\alpha^{n}=(1-\alpha)(1+\alpha+\alpha^2+\ldots+\alpha^{n-1})\), und \(1+\alpha+\alpha^2+\ldots+\alpha^{n-1}\) ist eine complexe Einheit. Es ist also hier niemals die Frage, welche Primfactoren von \(\lambda\) in einer complexen Zahl enthalten sind, sondern nur, wie viele derselben es sind. Ist \(f(\alpha)\) irgend eine complexe Zahl, so hat man offenbar
\[(f(\alpha))^{\lambda} = f\Sic{180}(1), \mo{\lambda}.\]
Wenn nun \(f(\alpha)\) einen Primfactor von \(\lambda\) enthält, so ist \((f(\alpha))^{\lambda}\), weil es deren \(\lambda\) hat, durch \(\lambda\) theilbar; mithin muß auch \(f(1)\), d. h. die Summe aller Coëfficienten von \(f(\alpha)\), durch \(\lambda\) theilbar sein. Wenn aber diese Bedingung erfüllt ist, so kann man durch mehrmalige Addition oder Subtraction der Gleichung \(1+\alpha+\alpha^2+\ldots+\alpha^{\lambda-1}=0\) diese Summe der Coëfficienten gleich Null machen; und alsdann ist die complexe Zahl offenbar durch \(1-\alpha\) theilbar; sogar wenn \(\alpha\) eine belibige\Sic{181} veränderliche Größe bezeichnet. Will man daher wissen, wie viele Primfactoren von \(\lambda\) eine complexe Zahl enthalte, so hat man nur zu untersuchen, wie viele mal nach einander sie sich durch \(1-\alpha\) dividiren lasse.

\Head{\SecMark{7-s8}{§ 8}§. 8.}
Nachdem in dem vohergehenden\Sic{182} Paragraphen die einfachen Rechnungsregeln für die Primfactoren der complexen Zahlen gefunden worden, (welche stets dieselben sind, es mögen die Primfactoren für sich als complexe Zahlen darstellbar sein, oder nur ideale) wollen wir jetzt noch über die Wirklichkeit oder Idealität der durch ihre Primfactoren gegebenen complexen Zahlen einige Untersuchungen anstellen, bei welchen alles hauptsächlich nur auf die eine Hauptfrage ankommen wird: \emph{Welche ideale Primfactoren setzen sich zu wirklichen complexen Zahlen zusammen; und welche nicht?}

Das Product aller conjugirten idealen Primfactoren einer gegebenen realen Primzahl \(q\) ist stets eine wirkliche complexe Zahl, und zwar die Zahl \(q\) selbst, welche auch noch eine complexe Einheit zum Factor haben kann. Die Zahl \(q\) enthält nämlich wirklich nach unserer Definition alle conjugirten Primfactoren von \(q\), deren Anzahl gleich \(e\) ist, wenn \(q\) zum Exponenten \(f\) gehört, \(\mo{\lambda}\), und \(ef=\lambda-1\) ist.

\NFolio{K27}{350}Ist ferner \(I(\alpha)\) irgend eine (ideale) complexe Zahl, welche beliebige gegebene Primfactoren enthält, so ist immer die Norm
\[NI(\alpha) = I(\alpha).I(\alpha^{\gamma}).I(\alpha^{\gamma^2})\ldots I(\alpha^{\gamma^{\lambda-1}}\Sic{183})\]
eine \emph{wirkliche} Zahl, und zwar: Wenn \(I(\alpha)\) den zu \(u=\eta_r\) gehörenden Primfactor von \(q\), welcher zum Exponenten \(f\) gehört, \(\mu\)mal enthält, ferner den zu \(u'=\eta_{r'}'\) gehörenden Primfactor von \(q'\), welcher zum Exponenten \(f'\) gehört \(\mu'\)mal, u. s. w., so ist
\[NI(\alpha) = q^{\mu f}q'^{\mu'f'}\ldots;\]
denn in der That enthält \(q^{\mu f}q'^{\mu'f'}\ldots\) alle in \(I(\alpha)I(\alpha^{\gamma})I(\alpha^{\gamma^2})\ldots I(\alpha^{\gamma^{\lambda-1}}\Sic{184})\) vorkommenden Primfactoren, jeden genau eben so oft, als er in diesem Producte vorkommt; und außer diesen keinen. Dies ist aber auch die einzige allgemeine Art der Zusammensetzung idealer complexer Zahlen zu wirklichen, welche sich von selbst darbietet.

Wenn irgend eine ideale complexe Zahl \(I(\alpha)\) gegeben ist, so läßt sich die Aufgabe, andere ideale Zahlen zu finden, welche, mit \(I(\alpha)\) multiplicirt, \emph{wirkliche} complexe Zahlen geben, stets auf unendlich viele verschiedene Arten lösen. Diese Aufgabe kann nämlich auch so ausgedrückt werden: Wirkliche complexe Zahlen zu finden, welche gegebene (ideale) Primfactoren haben, und welche außer diesen gegebenen noch irgend andere enthalten dürfen. Die Lösung beruht aber nur darauf, einer gewissen Anzahl Congruenzen vom ersten Grade genugzuthun, welche für die Coëfficienten einer wirklichen complexen Zahl Statt haben müssen, und welche sich niemals widersprechen, sondern stets eine unendliche Anzahl verschiedener Lösungen zulassen. Es giebt deshalb auch immer eine unendliche Menge idealer Zahlen, welche, mit einer gegebenen idealen Zahl multiplicirt, eine wirkliche complexe Zahl erzeugen. Wählt man nun unter allen diesen immer nur diejenigen, deren Normen möglichst klein sind, so findet man das sehr bemerkenswerthe Resultat: \emph{Daß stets eine endliche bestimmte Zahl idealer Multiplicatoren hinreicht, um alle idealen complexen Zahlen zu wirklichen zu machen.} Wir wollen jetzt den Beweis dieses ersten Hauptsatzes geben.

Die ideale complexe Zahl \(I(\alpha)\) enthalte wieder, wie oben, den zu \(u=\eta_r\) gehörenden Primfactor der zum Exponenten \(f\) gehörenden Primzahl \(q\), und zwar \(\mu\)mal; ferner den zu \(u'=\eta_{r'}'\) gehörenden Primfactor der zum Exponenten \(f'\) gehörenden Primzahl \(q'\), \(\mu'\)mal u. s. w. und es sei
\[F(\alpha) = a_1\alpha+a_2\alpha^2+a_3\alpha^3+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\] \NFolio{K27}{351}eine wirkliche complexe Zahl, welche alle Primfactoren von \(I(\alpha)\), also auch den idealen Factor \(I(\alpha)\) selbst enthalten soll. Es sind nun, damit \(F(\alpha)\) den zu \(u=\eta_r\) gehörenden Primfactor von \(q\) \(\mu\)mal enthalte, \(f\) Congruenzen für den Modul \(q^{\mu}\) zu erfüllen. Dieselben seien
\[\Phi = 0, \quad \Phi_1 = 0, \quad \Phi_2 = 0, \quad \ldots \quad \Phi_{f-1} = 0\Sic{185}, \mo{q^{\mu}}.\]
Ferner sind, damit \(F(\alpha)\) den zu \(u'=\eta_{r'}'\) gehörenden Primfactor von \(q'\), \(\mu'\)mal enthalte, weiter \(f'\) Congruenzen für den Modul \(q'^{\mu'}\) zu erfüllen; sie seien
\[\Phi' = 0, \quad \Phi_1' = 0, \quad \Phi_2' = 0\Sic{186}, \quad \ldots \quad \Phi_{f-1}'\Sic{187} = 0\Sic{188}, \mo{q'^{\mu'}};\]
und so fort. Alle diese Congruenzen sind auch, wie gezeigt, in Beziehung auf die zu bestimmenden Coëfficienten \(a_1\), \(a_2\), \(a_3\), \(\ldots\) \(a_{\lambda-1}\) nur linear.

Wir geben nun allen den \(\lambda-1\) Coëfficienten der complexen Zahl \(F(\alpha)\) alle die Werthe \(0\), \(1\), \(2\), \(3\), \(\ldots\) \(k-1\), so daß im Ganzen \(k^{\lambda-1}\) Werthcombinationen Statt finden, welche eben so viele verschiedene complexe Zahlen geben. Für diese verschiedenen Werthcombinationen kann jede der Größen \(\Phi\), \(\Phi_1\), \(\Phi_2\), \(\ldots\) \(\Phi_{f-1}\) nur \(q^{\mu}\) verschiedene Reste lassen, für den Modul \(q^{\mu}\); eben so jede der \(f'\) Größen \(\Phi'\), \(\Phi_1'\), \(\Phi_2'\), \(\ldots\) \(\Phi_{f'-1}'\), nur \(q'^{\mu'}\) verschiedene Reste, für den Modul \(q'^{\mu'}\) etc. Die Anzahl aller verschiedenen Restcombinationen, welche überhaupt Statt haben können, ist also \(q^{\mu f}q'^{\mu'f'}\ldots\) Nimmt man nun \(k\) so groß an, daß \(k^{\lambda-1}>q^{\mu f}q'^{\mu'f'}\ldots\), also die Anzahl der Werthcombinationen der Coëfficienten größer ist als die Anzahl aller Restcombinationen der durch \(\Phi\) bezeichneten Größen, so müssen immer gewisse Restcombinationen sich wiederholen. Es mögen für die bestimmten Werthe \(a_1=m_1\), \(a_2=m_2\), \(a_3=m_3\), \(\ldots\) \(a_{\lambda-1}=m_{\lambda-1}\) die Größen \(\Phi\), \(\Phi_1\), \(\ldots\) \(\Phi_{f-1}\), modulo \(q^{\mu}\), \(\Phi'\), \(\Phi_1\Sic{189}\), \(\ldots\) \(\Phi_{f'-1}'\), modulo \(q'^{\mu'}\), etc. alle einzeln dieselben Reste geben, wie für die Werthe \(a_1=n_1\), \(a_2=n_2\), \(a_3=n_3\), \(\ldots\) \(a_{\lambda-1}=n_{\lambda-1}\): so folgt, daß die Größen \(a_1\), \(a_2\), \(a_3\), \(\ldots\) \(a_{\lambda-1}\), weil sie in allen diesen Ausdrücken nur linear vorkommen, alle congruent Null werden müssen, für \(a_1=m_1-n_1\), \(a_2=m_2-n_2\), \(a_3=m_3-n_3\), \(\ldots\) \(a_{\lambda-1}=m_{\lambda-1}-n_{\lambda-1}\). Alle Congruenzen also, welche nöthig und hinreichend sind, damit \(F(\alpha)\) die verlangten idealen Primfactoren habe, lassen sich immer befriedigen, wenn man den Coëfficienten nur positive oder negative Werthe giebt, welche, abgesehen vom Vorzeichen, nicht größer sind als \(k-1\); wo \(k\) nur durch die Bedingung \(k^{\lambda-1}>q^{\mu f}q'^{\mu'f'}\ldots\) bestimmt wird.

Da wir nun eine gewisse Grenze der Größe gefunden haben, welche die Coëfficienten der complexen Zahl \(F(\alpha)\) nicht zu überschreiten brauchen, \NFolio{K27}{352}um den Bedingungen der Aufgabe zu genügen, so wollen wir jetzt sehen, wie groß höchstens die Norm einer solchen complexen Zahl werden könne.

Multiplicirt man die beiden reciproken complexen Zahlen \(F(\alpha)\) und \(F(\alpha^{-1})\) mit einander, verwandelt sodann \(\alpha\) in \(\alpha^2\), \(\alpha^3\), \(\ldots\) \(\alpha^{\frac{1}{2}(\lambda-1)}\) und addirt, so erhält man sehr leicht folgende Gleichung:
\[\begin{aligned} &F(\alpha)F(\alpha^{-1})+F(\alpha^2)F(\alpha^{-2})+F(\alpha^3)F(\alpha^{-3})+\ldots+F(\alpha^{\frac{1}{2}(\lambda-1)})F(\alpha^{\frac{1}{2}(\lambda+1)}\Sic{190}\\ &= \frac{1}{2}\lambda(a_1^2+a_2^2+a_3^2+\ldots+a_{\lambda-1}^2)-\frac{1}{2}(a_1+a_2+a_3+\ldots+a_{\lambda-1})^2. \end{aligned}\]
Sind nun die Coëfficienten \(a_1\), \(a_2\), \(\ldots\) \(a_{\lambda-1}\) alle, absolut genommen, nicht größer als \(k-1\), so folgt hieraus:
\[F(\alpha)F(\alpha^{-1})+F(\alpha^2)F(\alpha^{-2})+\ldots+F(\alpha^{\frac{1}{2}(\lambda-1)})F(\alpha^{\frac{1}{2}(\lambda+1)}) \leqq \frac{1}{2}\lambda(\lambda-1)(k-1)^2.\]
Aus dem möglich-größten Werthe, welchen die Summe aller dieser stets positiven Größen haben kann, läßt sich aber sehr leicht auf den möglich-größten Werth des Products derselben, welches die Norm \(NF(\alpha)\) ist, schließen. Ein solches Product positiver Größen, deren Summe gegeben ist, erhält nämlich seinen möglich-größten Werth, wenn die einzelnen Factoren desselben alle einander gleich angenommen werden: im gegenwärtigen Falle also, wenn jeder der Factoren gleich dem \(\frac{1}{2}(\lambda-1)\)ten Theile der möglich-größten Summe aller gleichen genommen wird; also gleich \(\lambda(k-1)^2\). Hierdurch wird das möglich-größte Product aller gleich \(\lambda^{\frac{1}{2}(\lambda-1)}(k-1)^{\lambda-1}\). Man erhält also
\[NF(\alpha) \leqq \lambda^{\frac{1}{2}(\lambda-1)}(k-1)^{\lambda-1}.\]
Nehmen wir nun die Zahl \(k\) so an, daß, wie es oben verlangt wurde, \(k^{\lambda-1}>q^{\mu f}\cdot q'^{\mu'f'}\ldots\), aber \((k-1)^{\lambda-1}<q^{\mu f}\cdot q'^{\mu'f'}\ldots\) ist, so ergiebt sich
\[NF(\alpha) < \lambda^{\frac{1}{2}(\lambda-1)}\cdot q^{\mu f}\cdot q'^{\mu'f'}\ldots\]
Die wirkliche complexe Zahl \(F(\alpha)\) enthält nach der Voraussetzung den idealen Factor \(I(\alpha)\). Setzt man daher \(F(\alpha)=M(\alpha)\cdot I(\alpha)\), so ist \(NF(\alpha)=NM(\alpha)\cdot NI(\alpha)\), und da \(NI(\alpha)=q^{\mu f}\cdot q'^{\mu'f'}\ldots\), so ist
\[NM(\alpha) < \lambda^{\frac{1}{2}(\lambda-1)}.\]
Die Multiplicatoren also, welche beliebige ideale complexe Zahlen zu wirklichen machen, lassen sich immer so annehmen, daß die Normen derselben kleiner sind als die bestimmte Zahl \(\lambda^{\frac{1}{2}(\lambda-1)}\); und da die Anzahl solcher idealer Zahlen nur endlich und begrenzt sein kann, so erhalten wir den Beweis folgenden Satzes:

\emph{Es giebt immer eine endliche bestimmte Anzahl idealer complexer Multiplicatoren, welche nöthig und hinreichend sind, um alle idealen complexen Zahlen zu wirklichen zu machen.}

\NFolio{K27}{353}\Head{\SecMark{7-s9}{§ 9}§. 9.}
Auf den im vorigen Paragraph bewiesenen Hauptsatz gründen wir nun eine Classification der idealen complexen Zahlen, indem wir festsetzen:

\emph{Alle diejenigen (idealen) complexen Zahlen, welche durch Multiplication mit einer und derselben (idealen) Zahl zu wirklichen complexen Zahlen werden, sollen \Sp{äquivalent} heißen und zusammen eine \Sp{Classe} ausmachen.}

Eine \emph{wirkliche} complexe Zahl, mit einer \emph{idealen} multiplicirt, kann immer nur ein \emph{ideales}, aber niemals ein wirkliches Product geben. Dies ist eine unmittelbare Folge des in (\Go{or-7-s7}{§. 7}.) bewiesenen Satzes, welchem zufolge eine wirkliche complexe Zahl durch eine andere wirkliche theilbar ist, wenn alle idealen Primfactoren des Divisors auch im Dividendus enthalten sind und der Quotient alsdann wieder eine wirkliche complexe Zahl ist. Wenn nämlich eine wirkliche Zahl, mit einer idealen multiplicirt, eine wirkliche Zahl zum Product gäbe, so müßte auch eine wirkliche Zahl, durch eine andere wirkliche dividirt, welche keine andern idealen Primfactoren hat als diese, eine ideale Zahl zum Quotienten geben; was dem angeführten Satze widerspricht.

Es seien nun \(f(\alpha)\) und \(\varphi(\alpha)\) zwei \emph{äquivalente} ideale Zahlen; und zwar sollen beide, mit derselben idealen Zahl \(M(\alpha)\) multiplicirt, zu wirklichen werden. Es werde ferner auch \(f(\alpha)\), mit \(\psi(\alpha)\) multiplicirt, zu einer wirklichen Zahl: so behaupte ich, daß auch \(\varphi(\alpha)\), mit \(\psi(\alpha)\) multiplicirt, eine wirkliche Zahl geben muß. Da nämlich \(I\Sic{191}(\alpha)\cdot M(\alpha)\) wirklich ist, so folgt, daß auch \(f(\alpha^2)f(\alpha^3)\ldots f(\alpha^{\lambda-1})\cdot M(\alpha^2)\cdot M(\alpha^3)\ldots M(\alpha^{\lambda-1})\) wirklich sein muß. Wird dies mit der wirklichen Zahl \(\varphi(\alpha)M(\alpha)\) multiplicirt, so folgt ferner, daß \(\varphi(\alpha)f(\alpha^2)f(\alpha^3)\ldots f(\alpha^{\lambda-1})\cdot NM(\alpha)\) eine wirkliche Zahl sein muß; und da der Factor \(NM(\alpha)\) wirklich ist, so muß auch der andere Factor \(\varphi(\alpha)f(\alpha^2)f(\alpha^3)\ldots f(\alpha^{\lambda-1})\) wirklich sein. Multiplicirt man endlich noch mit der wirklichen Zahl \(f(\alpha)\psi(\alpha)\) und erwägt, daß \(Nf(\alpha)\) wirklich ist, so folgt, daß \(\varphi(\alpha)\psi(\alpha)\) ebenfalls wirklich sein muß; wie behauptet; also:

\emph{Wenn zwei ideale complexe Zahlen \Sp{äquivalent} sind, so macht jeder Multiplicator, durch welchen die eine zu einer wirklichen Zahl wird, auch die andere zu einer wirklichen Zahl.}

\noindent Aus diesem Satze folgt unmittelbar auch der folgende:

\emph{Wenn zwei ideale Zahlen einer und derselben dritten Zahl \Sp{äquivalent} sind, so sind sie auch unter einander \Sp{äquivalent}.} \NFolio{K27}{354}Es müssen nämlich nach dem vorigen Satze diese Zahlen alle drei einen und denselben Multiplicator haben, welcher sie zu wirklichen complexen Zahlen macht.

Durch diese Sätze erlangt der Begriff der \emph{Äquivalenz} idealer complexer Zahlen erst seine wahre Vollkommenheit; indem sich zeigt, daß die Äquivalenz eine von der zufälligen Wahl der Multiplicatoren unabhängige Beziehung der idealen Zahlen zu einander ist, und daß auch die Classification nach der Äquivalenz und die endliche Anzahl der verschiedenen Classen nur eine einzige bestimmte ist, für jeden Werth von \(\lambda\).

In die Classification der idealen complexen Zahlen begreifen wir auch die wirklichen mit ein. Der Ausdruck \emph{ideale complexe Zahl} hat nämlich zwei verschiedene Bedeutungen: eine weitere und eine engere; in der weiteren Bedeutung des Idealen ist das Wirkliche nur ein besonderer Fall desselben; in der engeren ist das Wirkliche der Gegensatz des Idealen: es verhält sich hier das Ideale und Wirkliche, wie das Imaginäre und Reale. Die wirklichen complexen Zahlen müssen unter einander alle als äquivalent betrachtet werden; sie machen also eine Classe für sich aus, welche wir als die erste Classe ansehen und \emph{Hauptclasse} nennen. Für die Anordnung der übrigen Classen lassen sich nicht eher bestimmte Regeln geben, als bis von der Zusammensetzung der verschiedenen Classen äquivalenter Zahlen gehandelt worden ist; über welche wir Folgendes erwähnen:

\emph{Äquivalente Zahlen, mit äquivalenten multiplicirt, geben stets äquivalente Producte.}

Es seien nämlich \(f(\alpha)\) und \(f_1(\alpha)\) zwei äquivalente Zahlen; ein Multiplicator, welcher beide zu wirklichen macht, sei \(m(\alpha)\); es seien ferner \(\varphi(\alpha)\) und \(\varphi_1(\alpha)\) zwei andere äquivalente Zahlen, und \(M(\alpha)\) der Multiplicator, welcher beide zu wirklichen macht: so ist offenbar \(m(\alpha)M(\alpha)\) ein Multiplicator, der sowohl das Product \(f(\alpha)\cdot\varphi(\alpha)\), als auch das Product \(f_1(\alpha)\cdot\varphi_1(\alpha)\) zu einer wirklichen complexen Zahl macht; mithin sind \(f(\alpha)\cdot\varphi(\alpha)\) und \(f_1(\alpha)\cdot\varphi_1(\alpha)\) äquivalent. Dieser Satz läßt sich auch folgendermaaßen ausdrücken:

\emph{Wenn man irgend zwei ideale Zahlen mit einander multiplicirt, so ist die Classe, welcher das Product angehört, durch die Classen, welchen die Factoren angehören, vollständig bestimmt.}

Multiplicirt man irgend eine ideale Zahl mit einer Zahl aus jeder Classe, so erhält man so viele Producte, als Classen vorhanden sind, und es kann keines derselben irgend einem andern äquivalent sein; oder jedes dieser Producte gehört einer andern Classe an. Unter diesen muß es also auch immer \NFolio{K27}{355}ein Product geben, und zwar \emph{nur} eins, welches wirklich ist oder der Hauptclasse angehört; also:

\emph{Zu jeder Classe idealer Zahlen gehört eine bestimmte Zahl\Sic{192}, welche, mit ihr zusammengesetzt, die Hauptclasse giebt.}

Es giebt hier auch noch solche Classen, welche, mit sich selbst zusammengesetzt, die Hauptclasse geben (classes ancipites); namentlich ist die Hauptclasse selbst stets eine solche. Außer dieser existiren aber für besondere Werthe von \(\lambda\) auch noch andere mit dieser Eigenschaft.

Erhebt man irgend eine ideale Zahl \(f(\alpha)\) zu Potenzen, so ist klar, daß die Reihe idealer Zahlen
\[f(\alpha), \quad f(\alpha)^2, \quad f(\alpha)^3, \quad f(\alpha)^4, \quad \text{etc.}\]
äquivalente Zahlen enthalten muß; denn die Anzahl nicht äquivalenter Zahlen ist eine endliche. Es seien nun \(f(\alpha)^r\) und \(f(\alpha)^s\) äquivalent, und \(m(\alpha)\) sei ein Multiplicator, welcher beide zu wirklichen Zahlen macht, so ist \(f(\alpha)^r\cdot m(\alpha)\) wirklich, und auch \(f(\alpha)^s\cdot m(\alpha)\) ist wirklich. Ist nun \(s>r\), so kann man demselben die Form \(f(\alpha)^{s-r}\cdot f(\alpha)^r\cdot m(\alpha)\) geben, und da \(f(\alpha)^r m(\alpha)\) wirklich ist, so muß auch der andere Factor \(f(\alpha)^{s-r}\) wirklich sein. Wir erhalten hieraus folgenden wichtigen Satz:

\emph{Jede ideale complexe Zahl hat die Eigenschaft, daß gewisse ganze Potenzen derselben wirkliche complexe Zahlen sind. Alle idealen complexen Zahlen lassen sich daher als Wurzeln aus wirklichen complexen Zahlen darstellen}

Es sei nun die \(h\)te Potenz der idealen Zahl \(f(\alpha)\) die niedrigste, für welche \(f(\alpha)^h\) zu einer wirklichen complexen Zahl wird, so müssen alle die Zahlen
\[1, \quad f(\alpha), \quad f(\alpha)^2, \quad f(\alpha)^3, \quad \ldots \quad f(\alpha)^{h-1}\]
verschiedenen Classen angehören; denn wäre \(f(\alpha)^r\) äquivalent \(f(\alpha)^s\), wo \(s>r\) ist, und \(s\) und \(r\) beide kleiner sind als \(h\), so würde wie oben folgen, daß \(f(\alpha)^{s-r}\) eine wirkliche Zahl sei; gegen die Voraussetzung, da \(s-r<h\) ist. Diese \(h\) complexen Zahlen können nun entweder alle vorhandenen Classen grade erschöpfen, in welchem Fall die Anzahl aller Classen gleich \(h\) ist, oder es können noch andere, nicht äquivalente ideale Zahlen vorhanden sein. Es sei \(\varphi(\alpha)\) eine solche ideale Zahl, welche mit keiner der obigen äquivalent ist, so behaupte ich, daß auch die idealen Zahlen
\[\varphi(\alpha), \quad \varphi(\alpha)f(\alpha), \quad \varphi(\alpha)f(\alpha)^2, \quad \ldots \quad \varphi(\alpha)f(\alpha)^{h-1}\] \NFolio{K27}{356}alle, sowohl unter sich, als auch mit den obigen, nicht äquivalent sind. Wäre nämlich \(\varphi(\alpha)f(\alpha)^r\) äquivalent \(\varphi(\alpha)f(\alpha)^s\), wo \(r\) und \(s\) beide kleiner als \(h\) sind, so würde auch \(f(\alpha)^r\) äquivalent \(f(\alpha)^s\) sein; was unmöglich ist; und wäre \(\varphi(\alpha)f(\alpha)^r\) äquivalent \(f(\alpha)^s\), so würde durch Multiplication mit \(f(\alpha)^{h-r}\) folgen, daß \(\varphi(\alpha)\) äquivalent \(f(\alpha)^{s+h-r}\) oder äquivalent \(f(\alpha)^{s-r}\) sei; welches ebenfalls der über \(\varphi(\alpha)\) gemachten Voraussetzung zuwider ist. Es kann nun geschehen, daß diese idealen Zahlen, zusammen mit den vorigen, alle nicht äquivalenten Zahlen erschöpfen; in welchem Falle die Anzahl aller Classen gleich \(2h\) sein würde: es kann aber auch sein, daß es außer diesen noch andere nicht äquivalente Zahlen giebt. In diesem letztern Falle beweiset man eben so, daß eine mit den obigen nicht äquivalente Zahl \(\psi(\alpha)\) stets die ganze Gruppe
\[\psi(\alpha), \quad \psi(\alpha)f(\alpha), \quad \psi(\alpha)f(\alpha)^2, \quad \ldots \quad \psi(\alpha)f(\alpha)^{h-1}\]
nach sich zieht; welche Zahlen sowohl unter sich, als mit den obigen, nicht äquivalent sind. Sämmtliche nicht äquivalente ideale Zahlen ordnen sich so immer in Gruppen von je \(h\) Zahlen; woraus folgt, daß die vollständige Anzahl derselben immer ein Vielfaches von \(h\) sein muß. Wir sprechen dies Resultat folgendermaaßen aus:

\emph{Die vollständige Anzahl aller Classen ist immer ein Vielfaches des niedrigsten Exponenten derjenigen Potenz, zu welcher eine ideale Zahl erhoben werden muß, um zu einer wirklichen zu werden.}

Wenn es nun wirklich eine \emph{ideale} Zahl \(f(\alpha)\) giebt, von der Art, daß \(f(\alpha)^h\), aber keine niedrigere Potenz von \(f(\alpha)\), eine \emph{wirkliche} complexe Zahl ist, und daß \(1\), \(f(\alpha)\), \(f(\alpha)^2\), \(f(\alpha)^3\), \(\ldots\) \(f(\alpha)^{h-1}\) alle nicht äquivalenten idealen Zahlen erschöpfen, so erhält man eine passende Anordnung aller Classen, wenn man die wirklichen zur ersten Classe, die Classe, welche \(f(\alpha)\) enthält, zur zweiten, die \(f(\alpha)^2\) enthaltende zur dritten nimmt u. s. w. Es kann alsdann die Classe, welcher das Product zweier oder mehrerer Factoren angehört, aus den Classen, welchen die Factoren angehören, unmittelbar bestimmt werden, weil alsdann offenbar die Summe der um Eins verminderten Classenzahlen aller Factoren der um Eins verminderten Classenzahl des Products, für den Modul \(h\), congruent ist. Wenn aber eine solche ideale Zahl \(f(\alpha)\) nicht existirt, deren Potenzen alle Classen nicht äquivalenter Zahlen erschöpfen, so kann man nach diesem Principe die Classen nur in Gruppen theilen und die den einzelnen Gruppen angehörenden Classen ordnen; für die Ordnung der Gruppen unter einander ist aber dann ein anderes Princip nöthig.

\NFolio{K27}{357}\Head{\SecMark{7-s10}{§ 10}§. 10.}
Wir haben schon oben bemerkt, daß die idealen Primfactoren stets Primfactoren ganzer realer Primzahlen sind, und daß die Natur derselben vorzüglich von den Exponenten (Divisoren von \(\lambda-1\)) abhangt, zu welchen diese realen Primzahlen für den Modul \(\lambda\) gehören. Unter allen diesen sind die idealen Primfactoren der zum Exponenten \emph{Eins} gehörenden realen Primzahlen, d. h. der Primzahlen von der Form \(2m\lambda+1\), als die einfachsten zu betrachten, welche vor den übrigen sich auszeichnen und darum besondere Beachtung verdienen. Von den nur aus solchen idealen Primfactoren zusammengesetzten idealen Zahlen wollen wir nun zeigen, daß sie auch allein alle oben angegebenen Classen idealer Zahlen erschöpfen, und daß die übrigen idealen Zahlen, welche noch andere, zu höhern Exponenten gehörige Primfactoren enthalten, für sich keine neuen Classen geben, sondern nur jenen sich einordnen \Fn{Statt: Idealer Primfactor einer realen, zum Exponenten \(f\) gehörigen Primzahl, werden wir hier und im Folgenden kürzer: \emph{Zum Exponenten \(f\) gehöriger idealer Primfactor} schreiben.}. Wir beweisen zu diesem Zwecke zunächst folgenden Satz:

\emph{Jeder ideale Primfactor, der zu einem Exponenten gehört, welcher größer als Eins ist, ist einer idealen Zahl äquivalent, deren ideale Primfactoren alle zu niedrigeren Exponenten gehören.}

Um diesen Satz zu beweisen, gehen wir von der Gleichung aus, deren Wurzeln alle die in einer und derselben Periode von \(f\) Gliedern enthaltenen Wurzeln der Gleichung \(\alpha^{\lambda}=1\) sind, und von welcher schon oben (\Go{or-7-s4}{§. 4}.) Gebrauch gemacht wurde, nemlich von der Gleichung
\[\EqKey{or-eq-270-1}\alpha^{f}+P_1(\eta)\alpha^{f-1}+P_2(\eta)\alpha^{f-2}+\ldots+P_f(\eta) = 0, \tag{1.}\]
in welcher die Coëfficienten \(P_1(\eta)\), \(P_2(\eta)\), etc. aus den Perioden von je \(f\) Gliedern gebildete ganze complexe Zahlen sind. Es seien ferner \(P_1(u)\), \(P_2(u)\), \(P_3(u)\), etc. diejenigen ganzen Zahlen, welche man erhält, wenn man in jenen statt der Perioden \(\eta\), \(\eta_1\), \(\eta_2\), etc. die entsprechenden Congruenzwurzeln \(u\), \(u_1\), \(u_2\), etc. für den Modul \(q\) setzt, der zum Exponenten \(f\) gehört. Setzt man jetzt
\[\EqKey{or-eq-270-2}F(\alpha) = \alpha^{f}+P_1(u)\alpha^{f-1}+P_2(u)\alpha^{f-2}+\ldots+P_{f-1}(u)\alpha+P_f(u)+q, \tag{2.}\]
so erhält man, wenn die Gleichung \Go{or-eq-270-1}{(1.)} subtrahirt wird, und wenn man erwägt, daß \(P_f(\eta)=\pm 1\), also \(P_f(u)=P_f(\eta)\) ist:
\[\EqKey{or-eq-270-3}\begin{aligned} F(\alpha) = (P_1(u)-P_1(\eta))\alpha^{f-1}+(P_2(u)-P_2(\eta))\alpha^{f-2}+\ldots&\\ \ldots+(P_{f-1}(u)-P_{f-1}(\eta))\alpha+q.& \end{aligned} \tag{3.}\]

\NFolio{K27}{358}Diese complexe Zahl \(F(\alpha)\) hat nun, \emph{Erstens}, keinen idealen Primfactor, welcher zu einem höhern Exponenten gehörte, als zum Exponenten \(f\). Wenn nämlich \(f'\) ein größerer Divisor von \(\lambda-1\) ist, als \(f\), so muß man nach (\Go{or-7-s4}{§. 4}.), um zu sehen ob eine wirkliche complexe Zahl einen zum Exponenten \(f'\) gehörenden idealen Primfactor haben könne, oder, was Dasselbe ist, ob die Norm derselben durch eine zum Exponenten \(f'\) gehörende reale Primzahl theilbar sein könne, aus der zu untersuchenden Zahl mit Hülfe der Gleichung, deren Wurzeln die sämmtlichen, eine Periode von \(f\Sic{193}\) Gliedern bildenden Wurzeln sind, alle Potenzen von \(\alpha\), welche höher sind als \(\alpha^{f'-1}\), eliminiren; worauf dann alle Glieder einzeln diesen idealen Factor haben müssen. Im gegenwärtigen Falle enthält \(F(\alpha)\) an sich schon keine höhern Potenzen von \(\alpha\): es hat also bereits die verlangte Form, welche im Allgemeinen durch Elimination der höhern Potenzen von \(\alpha\) hervorzubringen ist. Es müßten demnach in dem Ausdrucke von \(F(\alpha)\), welchen die Gleichung \Go{or-eq-270-2}{(2.)} giebt, wenn \(F(\alpha)\) einen zum Exponenten \(f'\) gehörenden idealen Primfactor haben sollte, alle Coëfficienten der einzelnen Glieder, also auch der erste Coëfficient \emph{Eins}, denselben enthalten; was nicht möglich ist.

\emph{Zweitens} hat \(F(\alpha)\) auch keinen idealen Primfactor einer andern, zum Exponenten \(f\) gehörenden Primzahl, als der Primzahl \(q\); denn es müßte nach (\Go{or-7-s4}{§. 4}.) jeder solcher Primfactor auch ein gemeinschaftlicher Factor aller Glieder der complexen Zahl \(F(\alpha)\) in der Form \Go{or-eq-270-3}{(3.)} sein, also namentlich auch ein idealer Primfactor des letzten Gliedes \(q\).

\emph{Drittens} enthält \(F(\alpha)\) auch nur einen einzigen idealen Primfactor von \(q\), nämlich den zu \(u=\eta\) gehörenden Factor, und diesen nur einmal. Daß es den genannten idealen Primfactor wirklich enthält, ist klar, weil \(F(\alpha)\equiv 0, \mo{q}\), ist, für \(u=\eta\); und wenn es den Factor mehrmals enthielte, so müßten in der Form \Go{or-eq-270-3}{(3.)} alle einzelnen Glieder, also auch das letzte Glied \(q\), denselben mehrmals enthalten; welches nicht der Fall ist. Bildet man ferner folgende complexe Zahlen:
\[\begin{aligned} F(\alpha) &= \alpha^{f}+P_1(u)\alpha^{f-1}+P_2(u)\alpha^{f-2}+\ldots+P_f(u)+q,\\ F_1(\alpha) &= \alpha^{f}+P_1(u_1)\alpha^{f-1}+P_2(u_1)\alpha^{f-2}+\ldots+P_f(u_1)+q,\\ F_2(u\Sic{194}) &= \alpha^{f}+P_1(u_2)\alpha^{f-1}+P_2(u_2)\alpha^{f-2}+\ldots+P_f(u_2)+q,\\ \hdotsfor{2}\\ F_{e-1}(\alpha) &= \alpha^{f}+P_1(u_{e-1})\alpha^{f-1}+P_2(u_{e-1})\alpha^{f-2}+\ldots+P_f(u_{e-1})+q, \end{aligned}\]
so enthält \(F(\alpha)\) den zu \(u_1\Sic{195}=\eta\) gehörenden idealen Primfactor von \(q\), \(F_1(\alpha)\) den zu \(u_1=\eta\) gehörenden, \(F_2(\alpha)\) den zu \(u_2=\eta\) gehörenden Factor u. s. w.; \NFolio{K27}{359}das Product aller dieser complexen Zahlen ist also, weil es alle idealen Primfactoren von \(q\) enthält, durch \(q\) theilbar. Enthielte nun aber \(F(\alpha)\) außer dem zu \(u=\eta\) gehörenden Primfactor noch einen andern, welcher zu \(u_r=\eta\) gehören möge, so müßte das Product dieser complexen Zahlen, auch mit Ausschluß der Zahl \(F_r(\alpha)\), durch \(q\) theilbar sein, weil es auch schon ohne \(F_r(\alpha)\) alle idealen Primfactoren von \(q\) enthielte. Dieses Product würde folgende Form haben:
\[\alpha^{(e-1)f}+C_1\alpha^{(e-1)f-1}+C_2\alpha^{(e-1)f-2}+\ldots+C_{(e-1)f};\]
wo \(C_1\), \(C_2\), etc. ganze Zahlen sind. Es müßten also wieder alle einzelnen Glieder, folglich auch das erste, dessen Coëfficient Eins ist, durch \(q\) theilbar sein; was nicht der Fall ist.

Wir schließen hieraus, daß es immer wirkliche complexe Zahlen giebt, die nur einen einzigen, zum Exponenten \(f\) gehörenden idealen Primfactor enthalten, deren übrige Primfactoren aber alle zu niedrigeren Exponenten gehören. Daß der Fall \(f=1\) eine Ausnahme macht, ist klar. Bezeichnet man nun den einen, zum Exponenten \(f\) gehörenden idealen Primfactor, welcher in \(F(\alpha)\) enthalten ist, durch \(f(\alpha)\), und das Product aller übrigen, welche nur zu niedrigeren Exponenten gehören, durch \(\varphi(\alpha)\), so daß \(F(\alpha)=f(\alpha)\cdot\varphi(\alpha)\) eine wirkliche complexe Zahl ist: so folgt, daß \(f(\alpha)\) äquivalent ist mit \(\varphi(\alpha^2)\varphi(\alpha^3)\ldots\varphi(\alpha^{\lambda-1})\); denn beide, mit \(\varphi(\alpha)\) multiplicirt, geben \emph{wirkliche} Zahlen. Hiermit ist auch der obige Satz vollständig bewiesen.

Aus dem so eben bewiesenen Satze folgt von selbst der allgemeine Satz:

\emph{Jede beliebige ideale Zahl ist einer andern äquivalent, deren ideale Primfactoren alle nur zum Exponenten \Sp{Eins} gehören.}

\noindent Wenn nämlich in \(\varphi(\alpha)\), und folglich auch in \(\varphi(\alpha^2)\varphi(\alpha^3)\ldots\varphi(\alpha^{\lambda-1})\), noch Primfactoren vorhanden sind, die nicht zum Exponenten Eins gehören, so kann man sie immer durch äquivalente ideale Zahlen ersetzen, deren Primfactoren zu immer niedrigeren Exponenten gehören; und so fortfahrend gelangt man nothwendig dahin, daß alle Primfactoren der äquivalenten Zahl nur zum Exponenten \emph{Eins} gehören. Wenn ferner alle beliebigen Primfactoren solchen idealen Zahlen äquivalent sind, so folgt das Nemliche für alle beliebigen zusammengesetzten idealen Zahlen von selbst.

\Sp{Anmerkung.} Ich kann nicht umhin, hier, wo ich die allgemeine Theorie der Zerlegung der complexen Zahlen, wenn auch unvollendet, verlasse, um in den folgenden Paragraphen noch einige Anwendungen zu geben, auf die große Analogie aufmerksam zu machen, welche diese Theorie mit der \emph{Chemie} \NFolio{K27}{360}hat. Der chemischen Verbindung entspricht für die complexen Zahlen die Multiplication; den Elementen, oder eigentlich den Atomgewichten derselben, entsprechen die Primfactoren; und die chemischen Formeln für die Zerlegung der Körper sind genau dieselben, wie die Formeln für die Zerlegung der Zahlen. Auch selbst die idealen Zahlen unserer Theorie finden sich in der Chemie, vielleicht nur allzuoft, als hypothetische Radicale, welche bisher noch nicht dargestellt worden sind, die aber, so wie die idealen Zahlen, in den Zusammensetzungen ihre Wirklichkeit haben. Das Fluor, für sich bisher nicht darstellbar und noch den Elementen zugezählt, kann als Analogon eines idealen Primfactors gelten. Die Idealität in der Chemie verhält sich aber darin wesentlich anders, als die der complexen Zahlen, daß chemische ideale Stoffe, mit wirklichen verbunden, auch wirkliche Stoffe produciren; was bei den idealen Zahlen nicht der Fall ist. In der Chemie hat man ferner zur Prüfung der in einem unbekannten aufgelöseten Körper enthaltenen Stoffe die Reagentien, welche Niederschläge geben, aus denen die Anwesenheit der verschiedenen Stoffe sich erkennen läßt. Ganz Dasselbe findet für die complexen Zahlen Statt; denn es sind die oben mit \(\Psi\) bezeichneten complexen Zahlen ebenso die Reagentien für die idealen Primfactoren, und die reale Primzahl \(q\), welche nach der Multiplication mit einer solchen als Factor aus dem Producte heraustritt, ist genau Dasselbe, wie der unlösliche Niederschlag, der nach Anwendung des Reagens zu Boden fällt. Auch der Begriff der Äquivalenz ist in der Chemie fast derselbe, wie in der Theorie der complexen Zahlen. So wie nämlich dort zwei Gewichtsmengen verschiedener Stoffe äquivalent heißen, wenn sie sich gegenseitig vertreten können, entweder zum Zwecke des Neutralisirens, oder um Isomorphie hervorzubringen: so sind zwei ideale Zahlen äquivalent, wenn sie für den Zweck, eine andere ideale Zahl zu einer wirklichen zu machen, sich gegenseitig vertreten können. --- Diese hier angedeuteten Analogieen sind nicht etwa als bloße Spiele des Witzes zu betrachten, sondern haben ihren guten Grund darin, daß die Chemie, so wie der hier behandelte Theil der Zahlentheorie, beide denselben Grundbegriff, nämlich den der \emph{Zusammensetzung}, wenn gleich innerhalb verschiedener Sphären des Seins, zu ihrem Principe haben; woraus folgt, daß auch die diesem verwandten, mit ihm nothwendig gegebenen Begriffe sich in beiden auf ähnliche Weise finden müssen. Die Chemie der natürlichen Stoffe und die hier behandelte Chemie der complexen Zahlen sind beide als Verwirklichungen des Begriffs der Zusammensetzung und der davon abhängigen Begriffs-Sphäre anzusehen: jene \NFolio{K27}{361}als eine physische, mit den Zufälligkeiten der äußern Existenz verbundene und deshalb reichere, diese als eine mathematische, in ihrer innern Nothwendigkeit vollkommen reine, aber dafür auch ärmere, als jene.

\Head{\SecMark{7-s11}{§ 11}§. 11.}
Die hauptsächlichsten Schwierigkeiten der Lehre von der Kreistheilung liegen bekanntlich in gewissen complexen, in derselben auftretenden Zahlen. Es bleibt von der rein theoretischen Seite eine genauere Einsicht in die Natur dieser complexen Zahlen, von der practischen Seite eine leichtere Methode für die Bildung derselben noch zu wünschen. Diese beiden Mängel dürften nun mittels der hier gegebenen Theorie der complexen Zahlen vollständig gehoben werden können.

Ist \(p\) eine Primzahl von der Form \(p=\mu\lambda+1\), \(g\) eine primitive Wurzel von \(p\), \(\alpha\) eine imaginäre Wurzel der Gleichung \(\alpha^{\lambda}=1\), und \(x\) eine imaginäre Wurzel der Gleichung \(x^p=1\), so beruht die hauptsächlichste Aufgabe der Kreistheilung in der Bildung der \(\lambda\)ten Potenz des Ausdrucks
\[(\alpha, x) = x+\alpha x^{g}+\alpha^2x^{g^2}+\ldots+\alpha^{p-2}x^{g^{p-2}},\]
welche Potenz, von \(x\) unabhängig, eine aus den Wurzeln \(\alpha\), \(\alpha^2\), \(\alpha^3\), etc. gebildete complexe Zahl ist. Diese complexe Zahl setzt \Name{Jacobi} (S. Monatsberichte der Berliner Akademie vom Jahre 1837, wieder abgedruckt in diesem Journal Bd. XXX. S. 166) als Product aus complexen, ebenfalls von \(x\) unabhängigen Zahlen zusammen, welche durch die Gleichung
\[\psi_k(\alpha) = \frac{(\alpha, x)(\alpha^{k}, x)}{(\alpha^{k+1}, x)}\]
bestimmt sind. Es ist nämlich
\[(\alpha, x)^{\lambda} = p\psi_1(\alpha)\psi_2(\alpha)\psi_3(\alpha)\ldots\psi_{\lambda-2}(\alpha).\]
Nun weiset auch \Name{Jacobi} a. a. O. nach, daß, wenn \(r\) eine primitive Wurzel der Gleichung \(r^{p-1}=1\), und \(g\) dieselbe primitive Wurzel der Congruenz \(g^{p-1}\equiv 1\) ist, welche auch schon in \((\alpha, x)\) vorkommt, und wenn in dem von \(x\) unabhängigen Ausdrucke
\[\psi(r) = \frac{(r^{-m}, x)(r^{-n}, x)}{(r^{-m-n}, x)}\]
anstatt der primitiven Wurzel \(r\), die primitive Congruenzwurzel \(g\) gesetzt wird, daß dann
\[\psi(g) \equiv 0, \mo{p},\]
ist, sobald \(m+n>p-1\), aber \(m\) und \(n\) für sich kleiner als \(p-1\) und positiv \NFolio{K27}{362}sind. Setzt man nun
\[\begin{gathered} r^{-m}\Sic{196} = \alpha, \quad g^{p-1-m}\Sic{197} \equiv u, \mo{p},\\ n \equiv km, \mo{p-1}, \quad m \equiv h\mu, \mo{p-1}, \end{gathered}\]
so ergiebt sich
\[\psi(r) = \psi_k(\alpha^{h}), \text{ also auch } \psi(\alpha\Sic{198}) \equiv \psi_k(u^{h}).\]
Es ist demnach \(\psi_k(u^{h})\equiv 0, \mo{p}\), für \(m+n>p-1\); welche Bedingung sich nach den festgesetzten Werthen von \(m\) und \(n\) darauf vereinfacht, daß die positiven Reste von \(hk\) und von \(h\), für den Modul \(\lambda\), zusammen größer sein müssen als \(\lambda\).

Dieses \Name{Jacobi}sche Resultat giebt unmittelbar die idealen Primfactoren der complexen Zahl \(\psi_k(\alpha)\). In unsere Ausdrucksweise übersetzt, heißt es: \emph{Es enthält \(\psi_k(\alpha)\) den zu \(\alpha=u^{h}\) gehörenden idealen Primfactor von \(p\), wenn \(h\) und der positive Rest von \(hk, \mo{\lambda}\), zusammen größer sind als \(\lambda\).} Die Anzahl der Werthe von \(h\), welche dieser Bedingung genügen, ist offenbar gleich \(\frac{1}{2}(\lambda-1)\); denn von je zwei Werthen von \(h\), deren Summe gleich \(\lambda\) ist, genügt immer einer, und zwar \emph{nur} einer von beiden. Es sind also dadurch \(\frac{1}{2}(\lambda-1)\) Primfactoren der complexen Zahl \(\psi_k(\alpha)\) gegeben, und außer diesen können keine andern vorhanden sein; denn \(\psi_k(\alpha^{-1})\) muß genau eben so viele Primfactoren enthalten als \(\psi_k(\alpha)\), und da \(\psi_k(\alpha)\psi_k(\alpha^{-1})=p\), \(p\) aber nur \(\lambda-1\) (ideale) Primfactoren enthält, so muß \(\psi_k(\alpha)\) genau \(\frac{1}{2}(\lambda-1)\) Primfactoren enthalten, welche die oben gefundenen sind. Bezeichnet \(f(\alpha)\) einen idealen Primfactor von \(p\), und zwar den zu \(\alpha=u\) gehörenden; bedeutet ferner \(m^{h}\Sic{199}\) diejenige positive Zahl, welche kleiner als \(\lambda\) ist und der Congruenz \(hm_h\equiv 1, \mo{\lambda}\), genügt, so ist
\[\psi_k(\alpha) = \pm\alpha^{r}\prod f(\alpha^{m_h});\]
wo das Productzeichen \(\prod\) sich auf alle diejenigen \(\frac{1}{2}(\lambda-1)\) Werthe von \(h\) bezieht, für welche \(h\) und der positive Rest von \(hk, \mo{\lambda}\), zusammen größer sind als \(\lambda\). Nach dem vorletzten Satze in (\Go{or-7-s7}{§. 7}.) muß diesem Producte, welches nur durch seinen idealen Primfactor\Sic{200} bestimmt ist, irgend eine complexe Einheit \(E(\alpha)\) als Factor beigegeben werden; diese muß aber vermöge der Gleichung \(\psi_k(\alpha)\psi_k(\alpha^{-1})=p\) so beschaffen sein, daß \(E(\alpha)E(\alpha^{-1})=1\) ist; und dieser Gleichung genügt keine andere Einheit, und überhaupt keine andere complexe Zahl als \(\pm\alpha^{r}\), weshalb wir diese Einheit als Factor des Products hinzugefügt haben.

Mit den gefundenen Primfactoren von \(\psi_k(\alpha)\) sind nun diejenigen der Potenz \((\alpha, x)^{\lambda}\) zugleich mit gegeben. Der bestimmte, zu \(\alpha=u^{h}\) gehörige ideale \NFolio{K27}{363}Primfactor von \(p\) kommt nämlich in dem Producte \(\psi_1(\alpha)\psi_2(\alpha)\psi_3(\alpha)\ldots\psi_{\lambda-2}(\alpha)\) gerade so viele mal vor, als es Zahlen \(k\) giebt, für welche der positive Rest von \(kh\), wenn \(h\) hinzu addirt wird, größer wird als \(\lambda\), also für welche der positive Rest von \(kh, \mo{\lambda}\), größer ist als \(\lambda-h\). Nun hat für \(k=1\), \(2\), \(3\), \(\ldots\) \(\lambda-2\) das Product \(hk\) alle Reste \(1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\), mit Ausnahme von \(\lambda-h\); die Anzahl derer, die größer sind als \(\lambda-h\), ist also \(h-1\); folglich kommt der zu \(\alpha=u^{h}\) gehörende ideale Primfactor von \(p\), welcher nach der obigen Bezeichnung \(f(\alpha^{m_h})\) ist, in diesem Producte \(h-1\) mal vor. Man erhält folglich
\[\psi_1(\alpha)\psi_2(\alpha)\ldots\psi_{\lambda-2}(\alpha) = \pm\alpha^{s}f(\alpha^{m_2})^1\cdot f(\alpha^{m_3})^2\cdot f(\alpha^{m_4})^3\ldots f(\alpha^{m_{\lambda-1}})^{\lambda-2},\]
und wenn mit \(p=f(\alpha)\cdot f(\alpha^2)\cdot f(\alpha^3)\ldots f(\alpha^{\lambda-1})\), oder, was Dasselbe ist, mit \(p=f(\alpha^{m_1})\cdot f(\alpha^{m_2})\cdot f(\alpha^{m_3})\ldots f(\alpha^{m_{\lambda-1}})\) multiplicirt wird:
\[(\alpha, x)^{\lambda} = \pm\alpha^{s}f(\alpha^{m_1})^1\cdot f(\alpha^{m_2})^2\cdot f(\alpha^{m_3})^3\ldots f(\alpha^{m_{\lambda-1}})^{\lambda-1};\]
welches nach einer andern Anordnung der Factoren auch so dargestellt werden kann:
\[(\alpha, x)^{\lambda} = \pm\alpha^{s}f(\alpha)^{m_1}\cdot f(\alpha^2)^{m_2}\cdot f\Sic{201}(\alpha^{\lambda-1})^{m_{\lambda-1}}.\]
(Man vergleiche das Breslauer Programm zur Jubelfeier der Universität Königsberg, in welchem ich diese Darstellung des \((\alpha, x)^{\lambda}\) zuerst aufgestellt und nach einer andern einfachen Methode bewiesen habe; für den Fall, daß \(f(\alpha)\) ein wirklicher (nicht idealer) complexer Primfactor von \(p\) ist.)

Zur Bestimmung des allein noch unbestimmt gebliebenen Factors \(\pm\alpha^{s}\) erwäge man, daß \((\alpha,\penalty300  x)^{\lambda}\equiv(1,\penalty300  x^{\lambda})\equiv -1,\penalty300  \mo{\lambda}\), ist; es muß also dieser Factor so genommen werden, daß auch die andere Seite dieser Gleichung congruent \(-1\) werde, für den Modul \(\lambda\) \Fn{Ich verdanke diese Bemerkung einer Privat-Mittheilung des Hrn. Dr. \Name{Eisenstein}. Anm. d. Verf.}.

Für die Erkenntniß der innern Natur dieser complexen Zahlen der Kreistheilung lassen die gegebenen Zerlegungen in die Primfactoren nichts zu wünschen übrig. Was ferner die wirkliche Berechnung derselben für bestimmte Werthe des \(p\) und \(\lambda\) betrifft, so reduciren sie die ganze Aufgabe auf den einen Punct: einen complexen Primfactor von \(p\) zu finden, welcher immer, entweder als wirkliche complexe Zahl, oder doch als Wurzel aus einer solchen dargestellt werden kann. Im ersten Fall läßt sich ein solcher Primfactor durch indirecte Methoden, welche ich in dem erwähnten Programm entwickelt \NFolio{K27}{364}habe, stets sehr leicht finden; ist er ideal, so muß man zunächst ermitteln, zu welcher Potenz er erhoben werden muß, um zu einem wirklichen Factor zu werden. Diese Potenz läßt sich alsdann durch dieselben Methoden finden, und die entsprechende Wurzel daraus giebt den gesuchten idealen Factor. In diesem letzten Falle giebt es übrigens noch andere Mittel zur wirklichen Berechnung von \((\alpha, x)^{\lambda}\); welche ich jedoch hier übergehe. Hätte man eine vollständige Tafel aller complexen Primfactoren der realen Primzahlen (z. B. bis \(p=997\), als so weit der „Canon arithmeticus“ von \Name{Jacobi} reicht), nicht bloß für den Fall, daß \(\lambda\) eine Primzahl ist, sondern auch wenn es eine Potenz einer Primzahl ist: so hätte man für den ganzen Bereich dieser Tafel auch die Lösung aller Kreistheilungen, ohne alle weitere Rechnung. Einen Anfang für eine solche Tafel der complexen Primfactoren habe ich in dem erwähnten Programme gegeben.

\Head{\SecMark{7-s12}{§ 12}§. 12.}
Das Product idealer Primfactoren, durch welches wir die in der Kreistheilung vorkommenden, mit \(\psi_k(\alpha)\) bezeichneten complexen Zahlen ausgedrückt haben, nämlich
\[\pm\alpha^{r}\prod f(\alpha^{m_h}) = \psi_k(\alpha),\]
wo \(h\) diejenigen \(\frac{1}{2}(\lambda-1)\) Werthe hat, welche der Bedingung genügen, daß der kleinste positive Rest von \(kh, \mo{\lambda}\), um \(h\) vermehrt, größer als \(\lambda\) ist, und wo \(m_h\) eine der Congruenz \(hm_h\Sic{202}, \mo{\lambda}\), genügende Zahl bedeutet, hat die merkwürdige Eigenschaft, immer eine \emph{wirkliche} complexe Zahl zu geben; nicht bloß, wenn, wie im vorigen Paragraph, \(f(\alpha)\) ein idealer Primfactor der Primzahl \(p\) von der Form \(\mu\lambda+1\) ist, sondern auch wenn \(f(\alpha)\) irgend eine beliebige ideale complexe Zahl ist. Ist nämlich \(f(\alpha)\) irgend eine beliebige ideale Zahl, so ist sie nach (\Go{or-7-s10}{§. 10}.) stets solchen idealen Zahlen äquivalent, deren ideale Primfactoren nur zum Exponenten \emph{Eins} gehören. Was also in Beziehung auf die Wirklichkeit des obigen Products von einer solchen idealen Zahl gilt, das gilt auch von jeder beliebigen. Ist aber \(f(\alpha)\) ein Product aus idealen Primfactoren, welche alle zum Exponenten \emph{Eins} gehören, d. h. welche nur ideale Primfactoren realer Primzahlen von der Form \(\mu\lambda+1\) sind, so zerfällt das obige Product in ein Product ähnlicher Producte, welche alle einzeln, dem vorigen Paragraphen zufolge, wirkliche complexe Zahlen sind. Es ist demnach in der That \(\prod f(\alpha^{m_h})\) stets eine wirkliche complexe Zahl, wenn \(f(\alpha)\) irgend eine beliebige ideale Zahl bedeutet. Dasselbe gilt nun auch \NFolio{K27}{365}von dem Producte
\[f(\alpha^{m_1})^1\cdot f(\alpha^{m_2})^2\cdot f(\alpha^{m_3})^3\ldots f(\alpha^{m_{\lambda-1}})^{\lambda-1} = P(\alpha);\]
denn dieses ist, wie im vorigen Paragraph gezeigt, nur aus den obigen Producten zusammengesetzt.

Es soll nun für \(f(\alpha)\) eine aus Perioden von je \(f\) Gliedern gebildete ideale Zahl genommen werden, d. h. eine solche, welche, durch \(\varphi(\eta)\) bezeichnet, der Bedingung genügt, daß
\[\varphi(\eta)\varphi(\eta_1)\varphi(\eta_2)\ldots\varphi(\eta_{e-1}) = N\varphi(\eta) = M\]
gleich einer realen ganzen Zahl sei. Nach (\Go{or-7-s7}{§. 7}.) gestattet auch jede Zahl \(M\), welche die Eigenschaft hat, daß alle ihre Divisoren, zur \(f^{\text{ten}}\) Potenz erhoben, congruent \emph{Eins} sind, für den Modul \(\lambda\), eine solche ideale Zerlegung in complexe Factoren. Es sei ferner \(\gamma\) eine primitive Wurzel der Congruenz \(\gamma^{\lambda-1}\equiv 1, \mo{\lambda}\), ferner allgemein \(\gamma_r\) der kleinste positive Rest, welchen \(\gamma^r\) läßt, für den Modul \(\lambda\), und dann
\[\begin{aligned} 1+\gamma_e+\gamma_{2e}+\ldots+\gamma_{(f-1)e} &= \lambda s_0,\\ \gamma_1+\gamma_{e+1}+\gamma_{2e+1}+\ldots+\gamma_{(f-1)e+1} &= \lambda s_1,\\ \gamma_2+\gamma_{e+2}+\gamma_{2e+2}+\ldots+\gamma_{(f-1)e+2} &= \lambda s_2,\\ \hdotsfor{2}\\ \gamma_{e-1}+\gamma_{2e-1}+\gamma_{3e-1}+\ldots+\gamma_{fe-1} &= \lambda s_{e-1}: \end{aligned}\]
so sind \(s_0\), \(s_1\), \(s_2\), \(\ldots\) \(s_{e-1}\) ganze Zahlen, weil diese Summen bekanntlich alle durch \(\lambda\) theilbar sind. Schreibt man nun das Product \(P(\alpha)\) in der Form
\[P(\alpha) = f(\alpha)^1\cdot f(\alpha^{\gamma^{-1}})^{\gamma_1}\cdot f(\alpha^{\gamma^{-2}})^{\gamma_2}\ldots f(\alpha^{\gamma^{2-\lambda}})^{\gamma_{\lambda-2}},\]
so erhält man, wenn \(\varphi(\eta)\) statt \(f(\alpha)\) gesetzt wird,
\[P(\alpha) = \varphi(\eta)^{\lambda s_0}\cdot\varphi(\eta_{-1})^{\lambda s_1}\cdot\varphi(\eta_{-2})^{\lambda s_2}\ldots\varphi(\eta_1)^{\lambda s_{e-1}}. \tag{1.}\]
Es ist aber, wie sich leicht zeigen läßt, im gegenwärtigen Fall nicht nur \(P(\alpha)\) eine wirkliche complexe Zahl, sondern auch die \(\lambda^{\text{te}}\) Wurzel daraus; denn es ist allgemein
\[\frac{P(\alpha)P(\alpha^{k})}{P(\alpha^{k+1})} = (\psi_k(\alpha))^{\lambda};\]
und wenn \(k+1\) einer der Zahlen \(\gamma_e\), \(\gamma_{2e}\), \(\ldots\) \(\gamma_{(f-1)e}\) gleich angenommen wird, so ist \(P(\alpha)=P(\alpha^{k+1})\) für \(f(\alpha)=\varphi(\eta)\), also auch
\[P(\alpha^{k}) = (\psi_k(\alpha))^{\lambda},\]
d. h. \(P(\alpha^{k})\), und folglich auch \(P(\alpha)\) selbst die \(\lambda^{\text{te}}\) Potenz einer \emph{wirklichen} \NFolio{K27}{366}complexen Zahl. Deshalb ist denn auch
\[\varphi(\eta)^{s_0}\cdot\varphi(\eta_{-1})^{s_1}\cdot\varphi(\eta_{-2})^{s_2}\ldots\varphi(\eta_1)^{s_{e-1}}\]
eine \emph{wirkliche} complexe Zahl. Es sei nun \(s_r\) die kleinste der Zahlen \(s_0\), \(s_1\), \(s_2\), \(\ldots\) \(s_{e-1}\), so ist diese wirkliche complexe Zahl noch durch die wirkliche Zahl \([\varphi(\eta)\varphi(\eta_{-1})\varphi(\eta_{-2})\ldots\varphi(\eta_1)]^{s_r}\) theilbar, und es ist
\[\varphi(\eta)^{s_0-s_r}\cdot\varphi(\eta_{-1})^{s_1-s_r}\cdot\varphi(\eta_{-2})^{s_2-s_r}\ldots\varphi(\eta_1)^{s_{e-1}-s_r} = \Phi(\eta) \tag{2.}\]
gleich einer \emph{wirklichen} complexen Zahl. Dieses Resultat ist in dem Fall, wo \(f\) (die Anzahl der in einer Periode enthaltenen Wurzeln) eine \emph{gerade} Zahl ist, nichtssagend: denn alsdann sind die Zahlen \(s_0\), \(s_1\), \(s_2\), \(\ldots\) \(s_{e-1}\) alle einander gleich, und man erhält nichts weiter, als daß \emph{Eins} eine wirkliche Zahl ist. Wenn aber \(f\) ungerade ist, so sind die Zahlen \(s_0\), \(s_1\), \(s_2\), \(\ldots\) \(s_{e-1}\) nicht alle gleich, sondern es ist nur \(s_0+s_{\frac{1}{2}e}=s_1+s_{\frac{1}{2}e+1}=s_2+s_{\frac{1}{2}e+2}=\ldots=f\). Multiplicirt man also \(\Phi(\eta)\) mit der reciproken complexen Zahl, welche \(\Phi(\eta_{\frac{1}{2}e})\) ist, so erhält man
\[\EqKey{or-eq-288-3}\Phi(\eta)\cdot\Phi(\eta_{\frac{1}{2}e}) = M^{f-2s_r}. \tag{3.}\]

Dies ist das analoge Resultat zu dem von \Name{Jacobi} gefundenen \(\psi_k(\alpha)\cdot\psi_k(\alpha^{-1})=p\). Der merkwürdigste specielle Fall ist unstreitig der, wenn \(e=2\), \(f=\frac{1}{2}(\lambda-1)\) und, da \(f\) ungerade sein muß, \(\lambda\) von der Form \(4n+3\) ist. Hier kommen nur die beiden Perioden \(\eta\) und \(\eta_1\) vor, deren Werthe bekanntlich \(\frac{1}{2}(-1\pm\sqrt{-\lambda})\) sind; ferner ist \(\Phi(\eta)=x+y\eta\), \(\Phi(\eta_{\frac{1}{2}e})=x+y\eta_1\) und \((x+y\eta)(x+y\eta_1)=x^2-xy+\frac{1}{4}(\lambda+1)y^2\); auch ist hier \(\lambda s_0\) gleich der Summe der quadratischen Reste, und \(\lambda s_1\) gleich der Summe der quadratischen Nichtreste. Bezeichnet man diese Summen durch \(\sum a\) und \(\sum b\), so erhält man
\[M^{\frac{1}{\lambda}(\sum b-\sum a)} = x^2-xy+\frac{1}{4}(\lambda+1)y^2; \tag{4.}\]
das heißt: die Potenz mit dem Exponenten \(\frac{1}{\lambda}(\sum b-\sum a)\) von einer jeden Zahl, welche überhaupt durch quadratische Formen der Determinante \(-\lambda\) dargestellt werden kann, ist stets durch die Hauptform \(x^2-xy+\frac{1}{4}(\lambda-1\Sic{203})y^2\) darstellbar. Dasselbe kann auch so ausgedrückt werden: Jede Classe quadratischer Formen der Determinante \(-\lambda\), wenn sie \(\frac{1}{\lambda}(\sum b-\sum a)\) mal mit sich selbst zusammengesetzt wird, giebt die Hauptclasse. Es ist dies dasselbe Resultat, aus welchem, zusammengehalten mit dem Satze §. 305. der Disqu. arithm. von Gauß, \Name{Jacobi} zuerst vermuthet hat, daß die Zahl \(\frac{1}{\lambda}(\sum b-\sum a)\) gleich der Anzahl der nicht äquivalenten Classen der quadratischen Formen der Determinante \(-\lambda\) sein dürfte. \NFolio{K27}{367}(S. dieses Journal Bd. IX. S. 189.) Die allgemeinere Formel \Go{or-eq-288-3}{(3.)} giebt zu ähnlichen Vermuthungen über einen Zusammenhang der Zahlen \(s_0\), \(s_1\), \(s_2\), \(\ldots\) \(s_{e-1}\), namentlich der Zahl \(f-2s_r\) mit der Anzahl der nicht äquivalenten complexen Zahlen für jeden Werth von \(\lambda\) Anlaß.

Die Wirklichkeit des Products \(P(\alpha)\) für alle beliebigen idealen Zahlen \(f(\alpha)\) gewährt noch ein Mittel, zu finden, welche Potenz einer idealen Zahl zu einer wirklichen wird. Giebt man nämlich in dem Ausdrucke von \(P(\alpha)\) dem \(\alpha\) die Werthe \(\alpha\), \(\alpha^2\), \(\alpha^3\), \(\ldots\) \(\alpha^{\lambda-1}\), so erhält man \(\lambda-1\) Gleichungen, in welchen man \(f(\alpha)\), \(f(\alpha^2)\), etc. als Unbekannte betrachten kann; und aus diesen Gleichungen, welche für die Logarithmen dieser unbekannten Factoren nur linear sind, kann man, weil sie nicht ganz unabhängig von einander sind, zwar nicht \(f(\alpha)\) selbst finden, aber man kann stets den Quotienten \(\frac{f(\alpha)}{f(\alpha^{-1})}\), oder vielmehr eine bestimmte Potenz desselben finden, welche, durch \(P(\alpha)\), \(P(\alpha^2)\), etc. ausgedrückt, eine wirkliche complexe Zahl ist. Ist nun \(\varphi(\alpha)\) eine ideale complexe Zahl, von der Art, daß sie der Bedingung: \(\varphi(\alpha)\Sic{204}\) äquivalent \(f(\alpha^{-1})\varphi(\alpha)\), genügt, für irgend eine Bestimmung der idealen Zahl \(f(\alpha)\): so kann man durch Auflösung eines Systems linearer Gleichungen, oder vielmehr nur durch Ausrechnung der Determinante dieses Systems, stets eine Zahl \(n\) finden, welche der Bedingung genügt, daß \((\varphi(\alpha))^n\) eine wirkliche complexe Zahl sei. Die wirkliche Ausrechnung hat folgende bestimmte Werthe des \(n\) gegeben: \(n=1\) für \(\lambda=5\), \(7\), \(11\), \(13\), \(17\) und \(19\), \(n=3\) für \(\lambda=23\), \(n=2\) für \(\lambda=29\), \(n=9\) für \(\lambda=31\), \(n=37\) für \(\lambda=37\), \(n=11\) für \(\lambda=41\), \(n=211\) für \(\lambda=43\), \(n=5.139\) für \(\lambda=47\).

Die vollständige Bestimmung derjenigen Potenzen idealer Zahlen, welche zu wirklichen werden, so wie auch die Bestimmung der Anzahl nicht äquivalenter idealer Zahlen, erfordert aber noch wesentlich andere Principien, als in der gegenwärtigen Abhandlung enthalten sind. Wir verfolgen diese wichtige Frage auch schon deshalb jetzt nicht weiter, weil, wie bereits erwähnt, die Veröffentlichung einer Arbeit von \Name{Dirichlet} nahe bevorsteht, in welcher er dieselbe Frage für einen sehr nahe verwandten Gegenstand vollständig gelöset hat.

Breslau, im September 1846.

\selectlanguage{german}\frenchspacing
\UnitStart{8}{PAPER 8}{8. Vierecke mit rationalen Seiten (1848)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 37 (1848), no.~1, pp.~1--20}
\PaperTitle{Über die Vierecke, deren Seiten und Diagonalen rational sind.}
\NFolio{K30}{1}\Center{(Von Herrn Dr. E. E. Kummer, Professor in Breslau.)}
\noindent Die Aufgabe: Vierecke zu bilden, deren Seiten und Diagonalen sich durch rationale Zahlen ausdrücken lassen, findet sich schon in den Werken der Inder, namentlich des \Name{Brahmegupta} behandelt, welcher nach \Name{Colebrooke's} Annahme etwa sechs hundert Jahre nach Christi Geburt gelebt hat. Die hierher gehörenden Sätze des Indischen Mathematikers haben ein sehr mysteriöses Ansehen, so daß ihr wahrer Sinn nur schwer zu erkennen ist, welchen jedoch \Name{Chasles} in der 12ten Note zu seiner Geschichte der Geometrie glücklich enträthselt hat. Es finden sich daselbst auch über den ganzen Abschnitt von den ebenen Figuren viele sehr schätzenswerthe Aufklärungen; die \emph{Methode} indessen, von welcher \Name{Brahmegupta} Gebrauch gemacht hat, um zu den erwähnten Sätzen über das Viereck zu gelangen, scheint dieser geistvolle Geometer nicht genau erkannt zu haben. Wir wollen hier eine kurze Auseinandersetzung derselben geben.

In dem vierten Abschnitte von \Name{Colebrooke's} „Algebra with Arithmetic and Mensuration, translated from the Sanscrit of \Name{Brahmegupta} and \Name{Bhascara}“, mit der Überschrift „Plane figure. Triangle and quadrilateral.“, welcher in achtzehn Sätzen §. 21. bis §. 38. vom Dreieck und vom Viereck handelt, enthalten die ersten zwölf Sätze nur Regeln zur Berechnung der Stücke dieser Figuren; nämlich der Seiten, des Inhalts, der Perpendikel, der von diesen gebildeten Abschnitte auf der Grundlinie, der Diagonalen und ihrer Theile, und des Radius des umschriebenen Kreises.

Diese Sätze gelten zum Theil in der Allgemeinheit, in welcher sie ausgesprochen sind, zum Theil aber nur unter gewissen, im Texte nicht angegebenen Bedingungen. Namentlich ist, damit sie richtig seien, bei den Vierecken stets die Bedingung hinzuzufügen, daß sich dieselben einem Kreise einschreiben lassen; bei einigen auch noch die Bedingung, daß die Diagonalen auf einander senkrecht stehen. Auf diese folgen sodann die sechs Sätze §. 33. bis §. 38., welche mehr arithmetischer Natur sind, da sie von der Bildung von \NFolio{K30}{2}Dreiecken und Vierecken handeln, deren Stücke sich durch rationale oder ganze Zahlen ausdrücken lassen. Mit diesen Sätzen haben wir es also hier hauptsächlich zu thun; weshalb wir dieselben, so wie sie in der englischen Übersetzung lauten, wörtlich hersetzen.

33. The sum of the squares of two unalike quantities are the sides of an isosceles triangle; twice the product of the same two quantities is the perpendicular, and twice the difference of their squares is the base.

34. The square of an assumed quantity being twice set down and divided by two other assumed quantities and the quotients being severally added to the quantity first put, the moieties of the sums are the sides of a scalene triangle: from the same quotients the two assumed quantities being subtracted, the sum of the moieties of the differences is the base.

35. The square of the side assumed at pleasure, being divided and then lessened by an assumed quantity, the half of the remainder is the upright of an oblong tetragon; and this, added to the same assumed quantity, is the diagonal.

36. Let the diagonals of an oblong be the flanks of a tetragon, having two equal sides. The square of the side of the oblong, being divided by an assumed quantity, and then lessened by it, and divided by two, the quotient increased by the upright of the oblong, is the base, and lessened by it, is the summit.

37. The three equal sides of a tetragon, that has three sides equal, are the squares of the diagonal (of te\Sic{205} oblong). The fourth is found by subtracting the square of the upright from thrice the square of the (oblong's) side. If it be greatest, it is the base; if least, it is the summit.

38. The uprights and sides of two rectangular triangles, reciprocally multiplied by the diagonals, are four dissimmilar\Sic{206} sides of a trapezium. The greatest is the base; the least is the summit, and the two others are the flanks.

Wir übertragen diese Sätze zunächst in die gewöhnliche mathematische Ausdrucksweise; wobei wir zugleich alles im Texte Weggelassene, was nothwendig zur Sache gehört, vervollständigen.

33. Setzt man jede der beiden gleichen Seiten eines gleichschenkligen Dreiecks gleich \(a^2+b^2\), und die Grundlinie gleich \(2(a^2-b^2)\), wo \(a\) und \(b\) beliebige rationale Zahlen sind, so ist auch die Höhe und der Inhalt dieses Dreiecks rational.

\NFolio{K30}{3}34. Wenn die drei Seiten eines schiefwinkligen Dreiecks folgende Werthe haben: \(\frac{1}{2}\left(\frac{a^2}{b}+b\right)\), \(\frac{1}{2}\left(\frac{a^2}{c}+c\right)\) und \(\frac{1}{2}\left(\frac{a^2}{b}-c\Sic{207}\right)+\frac{1}{2}\left(\frac{a^2}{c}-c\right)\), wo \(a\), \(b\) und \(c\) beliebige rationale Zahlen sind, so sind die Höhen und der Inhalt desselben ebenfalls rational.

35. Wenn eine Seite eines Rechtecks gleich \(a\), die andere gleich \(\frac{1}{2}\left(\frac{a^2}{b}-b\right)\) genommen wird, wo \(a\) und \(b\) rationale Zahlen sind, so ist auch die Diagonal dieses Rechtecks rational.

36. Nimmt man von den zwei parallelen Seiten eines Paralleltrapezes die eine gleich \(\frac{1}{2}\left(\frac{a^2}{b}-b\right)+\frac{1}{2}\left(\frac{a^2}{c}-c\right)\), die andere gleich \(\frac{1}{2}\left(\frac{a^2}{b}-b\right)-\frac{1}{2}\left(\frac{a^2}{c}-c\right)\), und jede der beiden andern einander gleichen, nicht parallelen Seiten gleich \(\frac{1}{2}\left(\frac{a^2}{c}+c\right)\): so erhält man, wenn \(a\), \(b\), \(c\) rational sind, ein Paralleltrapez, dessen Seiten, Höhe, Diagonalen und Inhalt rational sind.

37. Ein Paralleltrapez mit drei gleichen Seiten, dessen Seiten, Höhe, Inhalt und beide (einander gleiche) Diagonalen rational sind, erhält man, wenn jede der drei gleichen Seiten gleich \((a^2+b^2)^2\) und die vierte Seite gleich \(3(a^2-b^2)^2-4a^2b^2\) angenommen wird; wo \(a\) und \(b\) rationale Größen bezeichnen.

38. Wenn die vier Seiten eines Vierecks, welches sich einem Kreise einschreiben läßt, die Werthe \((a^2+b^2)(c^2-d^2)\), \((a^2-b^2)(c^2+d^2)\), \(2cd(a^2+b^2)\) und \(2ab(c^2+d^2)\) haben, wo \(a\), \(b\), \(c\) und \(d\) beliebige rationale Zahlen bezeichnen, so sind auch die beiden Diagonalen, die Abschnitte derselben, so wie der Inhalt des Vierecks, und der Durchmesser des umschriebenen Kreises rational.

Alle diese Sätze lassen sich auf die einfachste Weise durch bloße Zusammensetzung rechtwinkliger pythagoräischer Dreiecke finden, deren Bildung, auf der Lösung der arithmetischen Aufgabe beruhend: zwei Quadratzahlen zu finden, deren Summe wieder eine Quadratzahl ist, den Indern vollständig bekannt war. Wir wollen nun von den einzelnen Sätzen zeigen, wie sie alle fast unmittelbar aus dieser Quelle fließen.

Zur Bildung des gleichschenkligen Dreiecks mit rationalen Seiten und Inhalt, welche im Satze 33. gelehrt wird, werden nur zwei congruente pythagoräische rechtwinklige Dreiecke so an einander gesetzt, daß zwei an einanderliegende gleiche Katheten die Höhe, die beiden andern die Grundlinie bilden.

\NFolio{K30}{4}Die Bildung des schiefwinkligen Dreiecks mit rationalen Seiten und Inhalt, im Satze 34., geschieht durch die Zusammensetzung zweier verschiedener pythagoräischer rechtwinkliger Dreiecke, wenn in beiden eine Kathete gleich gemacht worden ist.

Das Rechteck im Satze 35. entsteht durch Verdoppelung eines pythagoräischen Dreiecks.

Das Paralleltrapez mit zwei einander gleichen, nicht parallelen Seiten wird gebildet, wenn man zunächst die beiden congruenten pythagoräischen Dreiecke \(BED\) und \(BGD\) (Taf. I. \Go{or-fig-1}{Fig. 1}.) zu einem Rechtecke \(EBGD\) zusammensetzt, dessen Seiten und Diagonalen rational sind. Setzt man darauf ein zweites pythagoräisches Dreieck \(BEA\), dessen Kathete einer Rechtecksseite gleich gemacht ist, an das Rechteck an, und schneidet auf der andern Seite das diesem congruente Dreieck \(CGD\) von dem Rechtecke ab, so erhält man das Paralleltrapez \(ABCD\) mit rationalen Seiten, Diagonalen, Höhe und Inhalt. Ist \(BE=a\), \(DE=\frac{1}{2}\left(\frac{a^2}{b}-b\right)\), so wird \(BD=AC=\frac{1}{2}\left(\frac{a^2}{b}+b\right)\); nimmt man ferner \(AE=GC=\frac{1}{2}\left(\frac{a^2}{c}-c\right)\), so wird \(AB=CD=\frac{1}{2}\left(\frac{a^2}{c}+c\right)\), also \(AD=\left(\frac{a^2}{b}\Sic{208}-b\right)+\frac{1}{2}\left(\frac{a^2}{c}-c\right)\) und \(BC=\frac{1}{2}\left(\frac{a^2}{b}-b\right)-\frac{1}{2}\left(\frac{a^2}{c}-c\right)\); wie der Satz es vorschreibt.

Das in dem folgenden Satze 37. construirte Paralleltrapez mit drei gleichen Seiten erhält man auf folgende Weise. Man setzt zunächst die beiden congruenten rechtwinkligen pythagoräischen Dreiecke \(AEB\) und \(AED\) (\Go{or-fig-2}{Fig. 2}.) zu einem gleichschenkligen Dreiecke \(ABD\) zusammen, dessen Seiten und Höhen rational sind. Es wird also dadurch auch die Höhe \(BF\) rational, und eben so werden es die beiden Abschnitte \(AF\) und \(FD\) der Grundlinie \(AD\). Verbindet man nun das dem Dreiecke \(BFD\) congruente Dreieck \(BGD\) mit diesem zu einem Rechtecke \(BFDG\) und schneidet davon das Dreieck \(CGD\) ab, welches mit \(AFB\) congruent ist, so hat man das verlangte Paralleltrapez \(ABCD\). Ist \(AE=2ab\), \(BE=DE=a^2-b^2\), so ist \(BA=AD=DC=a^2+b^2\); ferner ist in dem Dreiecke \(ABD\): \(AE.BD=BF.AD\), also \(BF=\frac{AE.BD}{AD}=\frac{4ab(a^2-b^2)}{a^2+b^2}\). Hieraus folgt nach den\Sic{209} pythagoräischen Lehrsatze \(DF=\frac{2(a^2-b^2)^2}{a^2+b^2}\), also \(AF=CG=a^2+b^2-\frac{2(a^2-b^2)^2}{a^2+b^2}\) und hieraus \(DF-AF=\frac{4(a^2-b^2)^2}{a^2+b^2}-a^2-b^2=BC\) oder \(BC=\frac{3(a^2-b^2)^2-4a^2b^2}{a^2+b^2}\). Multiplicirt man noch alle diese Stücke mit \(a^2+b^2\), so hat man die im Satze angegebene Regel.

\FigLine{1}{}
\FigLine{2}{}
\NFolio{K30}{5}Der nun folgende letzte Satz 38. ist der merkwürdigste der sechs Sätze des \Name{Brahmegupta}, weil er ein etwas allgemeineres Viereck zu bilden lehrt, dessen Stücke rational sind. Setzt man zunächst (\Go{or-fig-3}{Fig. 3}.) die beiden rechtwinkligen pythagoräischen Dreiecke \(AEB\) und \(CEB\) mit der in beiden gleich gemachten Kathete \(BE\) an einander, sodann an \(CE\) das Dreieck \(CED\), welches dem Dreieck \(AEB\) durch passende Vervielfältigung und Theilung seiner drei Seiten auf die Weise ähnlich gemacht ist, daß die der \(BE\) entsprechenden\Sic{210} Kathete gleich \(CE\) ist, und setzt eben so das Dreieck \(AED\), welches dem Dreiecke \(BEC\) auf die Weise ähnlich gemacht ist, daß die der Kathete \(BE\) entsprechende Kathete desselben gleich \(AE\) ist, an \(AE\) an: so ist auch die Kathete \(DE\) in diesen beiden neuen Dreiecken dieselbe, und man erhält das verlangte Viereck \(ABCD\). Der Punct \(D\) kann auch einfach so bestimmt werden, daß man um das Dreieck \(ABC\) einen Kreis beschreibt und die Höhe des Dreiecks \(AE\Sic{211}\) verlängert, bis sie die Peripherie des Kreises in \(D\) schneidet. Nimmt man die beiden rechtwinkligen pythagoräischen Dreiecke, deren Seiten \(2ab\), \(a^2-b^2\), \(a^2+b^2\) und \(2cd\), \(c^2-d^2\), \(c^2+d^2\) sind, und mnltiplicirt\Sic{212}, um zwei Katheten in beiden gleich zu machen, die drei Seiten des ersten mit \(2cd\), die des zweiten mit \(2ab\), so erhält man, nachdem dieselben zu dem Dreiecke \(ABC\) zusammengesetzt worden sind: \(AE=2cd(a^2-b^2)\), \(BE=4abcd\), \(CE=2ab(c^2-d^2)\), \(AB=2cd(a^2+b^2)\), \(BC=2ab(c^2+d^2)\); ferner wird wegen der Ähnlichkeit der gegenüberliegenden Dreiecke, \(DE=(a^2-b^2)(c^2-d^2)\), \(CD=(a^2+b^2)(c^2-d^2)\), \(DA=(a^2-b^2)(c^2+d^2)\); wie es im Satze verlangt worden ist.

\FigLine{3}{}
Die sämmtlichen Sätze des \Name{Brahmegupta} von der Bildung von Dreiecken und Vierecken mit rationalen Stücken beruhen also hauptsächlich nur auf der Bildung rechtwinkliger Dreiecke mit rationalen Seiten. Die dazu nöthigen geometrischen Kenntnisse beschränken sich, wie man sieht, auf den pythagoräischen Lehrsatz; wozu allenfalls noch der Satz gerechnet werden kann, daß die vier Abschnitte, in welche zwei Sehnen eines Kreises sich gegenseitig theilen, in gleicher Proportion stehen. Aber selbst mit diesen beschränkten Mitteln hätte \Name{Brahmegupta} weit mehr leisten können, da sie nicht nur zur Bildung der besonderen Vierecke des Satzes 38., in welchen die Diagonalen auf einander senkrecht stehen, sondern sogar zur allgemeinsten Lösung der Aufgabe über das dem Kreise einschreibbare Viereck mit rationalen Stücken vollständig ausreichen. Diese allgemeinste Lösung wird nämlich folgendermaaßen gefunden.

\NFolio{K30}{6}Man nehme drei rechtwinklige Dreiecke mit rationalen Seiten, und lege sie, nachdem man eine Kathete in allen gleich gemacht hat, mit dieser Kathete so an- und auf einander, daß die andern Katheten in einer geraden Linie liegen. Durch Zusammensetzung der drei Dreiecke \(BFA\), \(BFE\) und \(BFC\) (\Go{or-fig-4}{Fig. 4}.) erhält man dann die beiden an einander passenden schiefwinkligen Dreiecke \(BEA\) und \(BEC\), welche zusammen das Dreieck \(ABC\) bilden. Um dieses Dreieck \(ABC\) ziehe man einen Kreis, verlängere \(BE\) bis an die Peripherie desselben nach \(D\), ziehe \(DA\) und \(DC\): so ist \(ABCD\) das verlangte Viereck, dessen Seiten, Diagonalen, Abschnitte der Diagonalen, Radius des umschriebenen Kreises und Inhalt rational sind. Nimmt man für die Seiten der zum Grunde gelegten drei pythagoräischen Dreiecke folgende: \emph{Erstlich}, \(2ab\), \(a^{2}-b^{2}\), \(a^{2}+b^{2}\); \emph{Zweitens}, \(2cd\), \(c^{2}-d^{2}\), \(c^{2}+d^{2}\); \emph{Drittens}, \(2ef\), \(e^{2}-f^{2}\), \(e^{2}+f^{2}\), so erhält man leicht folgende Ausdrücke für die vier Seiten des Vierecks:
\[\begin{aligned} AB &= (a^{2}+b^{2})(e^{2}+f^{2})cd, \\ BC &= ab(c^{2}+d^{2})(e^{2}+f^{2}), \\ CD &= (a^{2}+b^{2})(ef(c^{2}-d^{2})-cd(e^{2}-f^{2})), \\ DA &= (c^{2}+d^{2})(ef(a^{2}-b^{2})-a\Sic{213}b(e^{2}-f^{2})). \end{aligned}\]
Diese Ausdrücke geben, wie sich später zeigen wird, ganz allgemein alle dem Kreise einschreibbaren Vierecke mit rationalen Seiten, Diagonalen und Inhalt. \Name{Brahmegupta} ist bis zu dieser vollständigen Auflösung der von ihm behandelten Aufgabe nicht vorgedrungen, obgleich sie, wie wir sahen, durch dieselben einfachen Mittel als jene beschränkteren möglich war.

\FigLine{4}{ {\sffamily\footnotesize\color{Sea}[The plate does not have the line \textbf{DC}.]}}
Die hier gegebene vollständige Darlegung der sechs Sätze des \Name{Brahmegupta} widerstreitet in einem Hauptpuncte der Ansicht, welche \Name{Chasles} über dieselben und über den ganzen Abschnitt, welchem sie angehören, aufgestellt hat. \Name{Chasles} sieht nämlich die vorhergehenden zwölf Sätze 21. bis 32. als Vorarbeiten an, welche hauptsächlich nur dazu dienen sollen, diese sechs arithmetischen Sätze, und namentlich den letzten derselben, vorzubereiten, und er meint, daß alle diese vorhergehenden Sätze bei der Lösung der Aufgabe über das Viereck mit rationalen Stücken ihre Anwendung finden, so daß keiner derselben dieser Aufgabe fremd, oder für sie überflüssig sei; welches, wie wir zeigten, nicht der Fall ist. Eine genaue Entwickelung der übrigen rein geometrischen Sätze dieses Abschnitts würde uns zu weit von unserem Ziele entfernen; dieselbe würde die zu hohen Erwartungen, welche \Name{Chasles} von verloren gegangenen geometrischen Methoden der Inder hegt, gar sehr herabstimmen, und einen neuen Beleg für die Behauptung von \Name{Colebrooke} liefern, \NFolio{K30}{7}daß sich die Geometrie der Inder in der damaligen Zeit nur auf einer sehr niedern Stufe der Ausbildung befunden habe, während die arithmetischen Kenntnisse derselben viel bedeutender waren. Die geometrische Methode der Inder zur Zeit \Name{Brahmegupta's} scheint nemlich nach den vorliegenden Proben hauptsächlich nur in einer sehr unwissenschaftlichen Art von Induction bestanden zu haben, durch welche sie ihre Sätze fanden, die ihnen sodann als Regeln galten und eines Beweises nicht mehr bedürftig schienen. Sie bildeten sich ihre Figuren, namentlich Dreiecke und Vierecke, so, daß die einzelnen Stücke derselben durch Zahlen, und zwar immer wo möglich durch rationale oder ganze Zahlen ausgedrückt wurden; aus diesen Zahlen hauptsächlich abstrahirten sie ihre allgemeinen Regeln für die Berechnung der Stücke; und wenn dieselben in mehreren vorliegenden Fällen galten, so schrieben sie ihnen ohne Bedenken allgemeine Gültigkeit zu. Hieraus glaube ich, ist es zu erklären, daß \Name{Brahmegupta} viele, nur unter besondern Bedingungen geltende Sätze so giebt, als wären sie allgemein gültig. Daß namentlieh\Sic{214} viele der Sätze über das Viereck nur unter der Bedingung gelten, daß die Diagonalen auf einander senkrecht stehen, hat seinen Grund wohl darin, daß \Name{Brahmegupta} hauptsächlich nur Vierecke dieser Art zu bilden verstand, und daß er deshalb hauptsächlich nur von solchen seine Regeln abstrahirte. Diese weggelassenen nothwendigen Bedingungen, welche, wie \Name{Chasles} annimmt, immer hinzugedacht, wenn gleich nicht ausgesprochen wurden, sind nach meiner Ansicht, wenigstens großentheils, aus wirklicher Unkenntniß weggelassen; wofür sich als äußerer Beweisgrund auch die Ansicht des indischen Mathematikers \Name{Bhascara} anführen läßt, welcher fast sechs hundert Jahre nach \Name{Brahmegupta} lebte und, wenn auch kein großer Geist, doch ein Kenner der ältern Mathematiker seines Vaterlandes war; dieser tadelt \Name{Brahmegupta} gerade wegen jener Vernachlässigungen, welche das Viereck betreffen, indem er sagt: „Yet though indeterminate diagonals have been sought as determinate by \Name{Brahmegupta} and others,” und nennt an einer andern Stelle Den, welcher dieses thut, einen dummen Teufel (blundering devil).

\ShortRule
Wir wollen nun unsere eigene Auflösung der allgemeineren Aufgabe entwickeln: Vierecke zu finden, deren Seiten und Diagonalen rational sind; indem wir zunächst beweisen, daß in jedem solchen Vierecke auch die Abschnitte rational sein müssen, in welche die beiden Diagonalen sich gegenseitig \NFolio{K30}{8}theilen. Ist \(ABCD\) (\Go{or-fig-5}{Fig. 5}.) das Viereck, dessen Seiten \(AB\), \(BC\), \(CD\), \(DA\), so wie die beiden Diagonalen \(AC\), \(BD\) rational sind, und man nennt die Winkel \(BAC=u\), \(DAC=v\), \(AEB=w\), so sind die drei Cosinus \(\cos u\), \(\cos v\) und \(\cos(u+v)\) rationale Zahlen; denn diese drei Winkel \(u\), \(v\), \(u+v\) sind Winkel in Dreiecken, deren drei Seiten rational sind, und der Cosinus des Winkels eines Dreiecks ist eine rationale Function der drei Seiten desselben. Hieraus folgt nun nach der Formel \(\cos(u+v)=\cos u\cos v-\sin u\sin v\), daß das Product \(\sin u\sin v\) rational ist. Da ferner \(\sin v^{2}=1-\cos v^{2}\) rational ist, so folgt durch Division mit \(\sin v^{2}\), daß auch \(\frac{\sin u}{\sin v}\) rational ist. Nun geben die Dreiecke \(AEB\) und \(AED\) die Gleichungen: \(BE\sin w=AB\sin u\) und \(DE\sin w=DA\sin v\), also \(\frac{BE}{DE}=\frac{AB\sin u}{AD\sin v}\); woraus folgt, daß \(\frac{BE}{DE}\) rational sein muß. Addirt man zu diesem Quotienten \emph{Eins}, so ist auch \(\frac{BE+DE}{DE}\) rational, d. h. \(\frac{BD}{DE}\) rational, und, weil auch die Diagonal \(BD\) rational ist, so folgt, daß \(DE\) rational ist; also auch \(BE\). Derselbe Beweis gilt eben so für die beiden Abschnitte \(AE\) und \(CE\) der andern Diagonal \(AE\Sic{215}\). Wir erhalten daher folgenden

\FigLine{5}{}
\Sp{Lehrsatz}. \emph{In jedem Vierecke, welches rationale Seiten und Diagonalen hat, sind auch die vier Abschnitte rational, in welche die Diagonalen sich gegenseitig theilen.}

Das gesuchte Viereck ist also immer aus vier Dreiecken mit rationalen Seiten zusammengesetzt, in deren jedem ein Winkel, als Winkel, den die beiden Diagonalen bilden, bestimmt ist. Deshalb lösen wir denn jetzt die einfachere Aufgabe: Dreiecke mit rationalen Seiten zu bilden, welche einen gegebenen Winkel \(w\) haben. Dieser Winkel \(w\) ist, damit die Aufgabe überhaupt lösbar sei, stets so anzunehmen, daß der Cosinus desselben eine rationale Zahl ist. Es sei demnach in dem Dreiecke \(AEB\) (\Go{or-fig-5}{Fig. 5}.) \(\cos w=\frac{m}{n}\), \(AE=\alpha\), \(BE=\beta\) und \(AB=a\), so ist
\[a^{2}=\alpha^{2}+\beta^{2}-\frac{2m}{n}\alpha\beta. \tag*{1.}\]

Nimmt man an, daß die drei Seiten \(\alpha\), \(\beta\) und \(a\) \emph{ganze} Zahlen sein sollen, ohne einen, allen dreien gemeinschaftlichen Factor (welches eben so allgemein ist, als die Annahme rationaler Zahlen) und daß der Bruch \(\frac{m}{n}\) in \NFolio{K30}{9}den kleinsten Zahlen ausgedrückt ist, so muß \(2\alpha\beta\) durch \(n\) theilbar sein, und es sind nun die beiden Fälle zu unterscheiden, wo \(n\) \emph{ungerade} und wo \(n\) \emph{gerade} ist. Man untersuche zunächst den ersten dieser Fälle: \(n\) \emph{ungerade}. Für diesen ist \(\alpha\cdot\beta\) durch \(n\) theilbar; \(\alpha\) und \(\beta\) müssen also jedes irgend einen der zwei Factoren des \(n\) enthalten. Setzt man demnach \(n=r\cdot s\), so ist \(\alpha=r\cdot\alpha'\), \(\beta=s\cdot\beta'\) zu setzen, und folglich
\[\EqKey{or-eq-324-2}a^{2}=r^{2}\alpha'^{2}+s^{2}\beta'^{2}-2m\alpha'\beta'. \tag*{2.}\]
\(\alpha'\) und \(\beta'\) haben nun keinen gemeinschaftlichen Factor, weil sonst \(\alpha\), \(\beta\), und auch \(a\), denselben haben müßten; gegen die Voraussetzung: also ist auch wenigstens eine der Zahlen \(\alpha'\) und \(\beta'\) ungerade, z. B. \(\beta'\). Wird mit \(r^{2}\) multiplicirt, so kann man der Gleichung \Go{or-eq-324-2}{(2.)} auch folgende Form geben:
\[r^{2}a^{2}=(r^{2}\alpha'-m\beta')^{2}+(n^{2}-m^{2})\beta'^{2}, \tag*{3.}\]
oder auch die Form:
\[(ra+r^{2}\alpha'-m\beta')(ra-r^{2}\alpha'+m\beta')=(n^{2}-m^{2})\beta'^{2}. \tag*{4.}\]
Die beiden Factoren \(ra+r^{2}\alpha'-m\beta'\) und \(ra-r^{2}\alpha'+m\beta'\) haben nun keinen gemeinschaftlichen Primfactor mit \(\beta'\), weil sonst auch ihre Summe und ihre Differenz, nämlich \(2ra\) und \(2(r^{2}\alpha'-m\beta')\), also auch \(r^{2}\alpha'\) und folglich auch \(a^{2}\), oder \(a\), denselben Primfactor haben müßten. Zerfället man daher \(n^{2}-m^{2}\) in irgend zwei Factoren \(p\) und \(q\), so daß \(n^{2}-m^{2}=pq\) ist, so muß
\[\left\{\begin{aligned} ra+r^{2}\alpha'-m\beta' &= py^{2}, \\ ra-r^{2}\alpha'+m\beta' &= qz^{2} \text{ und } \\ \beta' &= yz \end{aligned}\right. \tag*{5.}\]
sein. Aus diesen drei Gleichungen folgt
\[\frac{2r^{2}\alpha'}{\beta}\Sic{216}=\frac{py}{z}+2m-\frac{qz}{y}, \tag*{6.}\]
und da \(\alpha=r\alpha'\), \(\beta=s\beta'\), \(rs=n\), also \(\frac{2r^{2}\alpha'}{\beta'}=\frac{2n\alpha}{\beta}\) ist:
\[\EqKey{or-eq-324-7}\frac{2n\alpha}{\beta}=\frac{py}{z}+2m-\frac{qz}{y}. \tag*{7.}\]
Setzt man nun \(\frac{py}{z}=n\xi\), wo \(\xi\) eine beliebige rationale (gebrochene) Zahl bedeutet, so wird \(\frac{qz}{y}=\frac{pq}{n\xi}=\frac{n^{2}-m^{2}}{n\xi}\), also, wenn endlich noch \(\frac{m}{n}=c\) gesetzt wird,
\[\frac{2\alpha}{\beta}=\xi+2c-\frac{(1-c^{2})}{\xi} \text{ oder }\]
\[\frac{\alpha}{\beta}=\frac{(\xi+c)^{2}-1}{2\xi}=\frac{(\xi+c+1)(\xi+c-1)}{2\xi}. \tag*{7\(a\).}\] \NFolio{K30}{10}Diese Gleichung \Go{or-eq-324-7}{(7.)} ist nicht allein nothwendig, sondern auch hinreichend für die Construction des verlangten Dreiecks; denn vermöge derselben ist
\[\EqKey{or-eq-324-8}a=\sqrt{(\alpha^{2}+\beta^{2}-2c\alpha\beta)}=\frac{\beta(\xi^{2}+1-c^{2})}{2\xi}. \tag*{8.}\]

Wir haben jetzt eigentlich noch den zweiten Fall, wo \(n\) \emph{gerade} ist, eben so zu behandeln: da er aber nach derselben Methode genau zu denselben Resultaten (7. und 8.) führt, so wollen wir ihn nicht besonders herschreiben. Der Satz, welchen wir erlangt haben, ist folgender:

\Sp{Lehrsatz}. \emph{Wenn in einem Dreiecke, dessen Seiten rational sein sollen, ein Winkel so gegeben ist, daß der Cosinus desselben rational und gleich \(c\) ist, so muß das Verhältniß der beiden, den Winkel einschließenden Seiten sich durch den Ausdruck \(\frac{(\xi+c)^{2}-1}{2\xi}\) darstellen lassen, in welchem \(\xi\) irgend eine rationale Zahl bedeutet; und umgekehrt: wenn das Verhältniß dieser beiden rationalen Seiten sich in dieser Form darstellen läßt, so ist auch die dritte Seite rational.}

Um diesen Satz auf das \emph{Viereck} anzuwenden, bezeichne man die Theile, in welche die Diagonalen sich gegenseitig theilen, und welche, wie oben gezeigt, rational sein müssen, durch \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), so daß (in \Go{or-fig-5}{Fig. 5}.) \(AE=\alpha\), \(BE=\beta\), \(CE=\gamma\), \(DE=\delta\) ist, und construire das Viereck mit diesen vier Stücken und dem Winkel, den die beiden Diagonalen bilden und dessen Cosinus rational und gleich \(c\) ist. Da es ferner nur auf die Verhältnisse dieser vier Abschnitte der Diagonalen ankommt, nicht auf die absoluten Längen, so kann man eine dieser Größen willkürlich annehmen, oder auch, am einfachsten, sie der Einheit gleich setzen. Wird demnach \(\beta=1\) gesetzt, so erhält man dafür, daß außer den Stücken \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) auch die vier Seiten des Vierecks \(ABCD\) rational werden, folgende nothwendige und hinreichende Bedingungen:
\[\EqKey{or-eq-327-9}\left\{\begin{aligned} \alpha &= \frac{(\xi+c)^{2}-1}{2\xi}, & \gamma &= \frac{(\eta-c)^{2}-1}{2\eta}, \\ \frac{\delta}{\alpha} &= \frac{(x-c)^{2}-1}{2x}, & \frac{\delta}{\gamma} &= \frac{(y+c)^{2}-1}{2y}. \end{aligned}\right. \tag*{9.}\]

Da die drei Größen \(\alpha\), \(\gamma\), \(\delta\) diesen vier Gleichungen genügen müssen, so folgt, daß die fünf rationalen Zahlen \(\xi\), \(\eta\), \(x\), \(y\) und \(c\) nicht ganz beliebig sind, sondern folgender, aus der Elimination des \(\alpha\), \(\gamma\) und \(\delta\) hervorgehenden Gleichung genügen müssen:
\[\EqKey{or-eq-328-10}\left(\frac{(\eta-c)^{2}-1}{2\eta}\right)\left(\frac{(y+c)^{2}-1}{2y}\right)=\left(\frac{(\xi+c)^{2}-1}{2\xi}\right)\left(\frac{(x-c)^{2}-1}{2x}\right). \tag*{10.}\]

\NFolio{K30}{11}Umgekehrt giebt aber auch jede rationale Bestimmung dieser fünf Größen, welche der Gleichung \Go{or-eq-328-10}{(10.)} genügt, und von welchen Größen \(c\), als Cosinus eines realen Winkels, kleiner als Eins sein muß, eine passende Bestimmung der drei Größen \(\alpha\), \(\gamma\), \(\delta\), für welche auch die Seiten des Vierecks rational werden: denn wenn noch der Kürze wegen \(1-c^{2}\) durch \(k^{2}\) bezeichnet wird, so daß \(k\) den Sinus des Winkels der beiden Diagonalen bezeichnet, der zwar nicht nothwendig \emph{selbst}, aber dessen \emph{Quadrat} stets rational ist, so erhält man nach der Gleichung \Go{or-eq-324-8}{(8.)} folgende Ausdrücke der vier Seiten:
\[\left\{\begin{aligned} AB &= \frac{\xi^{2}+k^{2}}{2\xi}, & BC &= \frac{\eta^{2}+k^{2}}{2\eta}, \\ CD &= \left(\frac{(\eta-c)^{2}-1}{2\eta}\right)\left(\frac{y^{2}+k^{2}}{2y}\right), & DA &= \left(\frac{(\xi+c)^{2}-1}{2\xi}\right)\left(\frac{x^{2}+k^{2}}{2x}\right). \end{aligned}\right. \tag*{11.}\]

Die vollständige Auflösung der Aufgabe, alle die Vierecke zu finden, deren vier Seiten und beide Diagonalen rational sind, liegt demnach allein in der Auflösung der Gleichung \Go{or-eq-328-10}{(10.)} durch rationale Zahlen. Will man außerdem die zweite Bedingung hinzufügen, daß auch der \emph{Inhalt} des Vierecks rational sein soll, so macht dies keine besondern Schwierigkeiten; denn dieser Inhalt hat, aus den Inhalten der vier Dreiecke zusammengesetzt, folgenden Ausdruck: \(\frac{1}{2}(\alpha\beta+\beta\gamma+\gamma\delta+\delta\alpha)\sin w\); die einzige nothwendige und hinreichende Bedingung, damit auch dieser rational werde, ist also nur die, daß außer \(\cos w=c\) auch noch \(\sin w=k\) rational sei; und diese Bedingung wird auf die allgemeinste Art dadurch befriedigt, daß man dem \(c\) die Form \(c=\frac{r^{2}-1}{r^{2}+1}\) giebt; wodurch \(k=\frac{2r}{r^{2}+1}\) wird. Von den fünf Größen, welche die Gleichung \Go{or-eq-328-10}{(10.)} enthält, betrachte man nun die drei \(\xi\), \(\eta\) und \(c\) als willkürlich anzunehmende rationale Zahlen, und nur \(x\) und \(y\) als die beiden Unbekannten, welche, wenn jene gegeben sind, allemal so bestimmt werden sollen, daß sie rational sind und der Gleichung \Go{or-eq-328-10}{(10.)} genügen. Diese Gleichung ist in Beziehung auf jede der Unbekannten vom zweiten Grade und kann, wenn für die Ausdrücke \(\frac{(\xi+c)^{2}-1}{2\xi}\) und \(\frac{(\eta-c)^{2}-1}{2\eta}\) der Kürze wegen die Zeichen \(\alpha\) und \(\gamma\) beibehalten werden, folgendermaaßen dargestellt werden:
\[\gamma\cdot\left(\frac{(y+c)^{2}-1}{2y}\right)=\alpha\cdot\left(\frac{(x-c)^{2}-1}{2x}\right), \tag*{12.}\]
oder, nach den Unbekannten geordnet, durch:
\[\EqKey{or-eq-330-13}\left\{\begin{aligned} \gamma xy^{2}-(a\Sic{217}x^{2}-2c(\alpha+\gamma)x-\alpha k^{2})y-k^{2}\gamma x &= 0 \text{ und } \\ \alpha yx^{2}-(\gamma y^{2}+2c(\alpha+\gamma)x\Sic{218}-\gamma k^{2})x-k^{2}\alpha y &= 0. \end{aligned}\right. \tag*{13.}\] \NFolio{K30}{12}Löset man diese Gleichung in Beziehung auf \(y\) auf, so erhält man:
\[y=\frac{\alpha x^{2}-2c(\alpha+\gamma)x-\alpha k^{2}\pm\sqrt{[(\alpha x^{2}-2c(\alpha+\gamma)x-\alpha k^{2})^{2}+4k^{2}\gamma^{2}x^{2}]}}{2\gamma x}. \tag*{14.}\]
Die ganze Aufgabe reducirt sich also jetzt darauf, die rationalen Werthe von \(x\) zu finden, für welche auch die Wurzel
\[\sqrt{[(\alpha x^{2}-2c(\alpha+\gamma)x-\alpha k^{2})^{2}+4k^{2}\gamma^{2}x^{2}]}\]
rational wird. Diese Aufgabe ist bekanntlich schon von \Name{Euler} mehrmals behandelt worden; und zwar zuletzt in einer Abhandlung vom Jahre 1780, welche erst im Jahre 1830 in dem elften Bande der „Mémoires de l'Académie de St. Petersbourg” erschienen ist. Auch hat \Name{Jacobi} in der Abhandlung „De usu theoriae integralium ellipticorum et Abelianorum in analysi Diophantea,” im dreizehnten Bande dieses Journals S. 353, die Aufgabe mit Hülfe der elliptischen Functionen gelöset, und dabei bemerkt, daß diese Methode mit der \Name{Euler}schen im Wesentlichen übereinstimmt. Es muß, damit nach den genannten Methoden die Lösung der Aufgabe überhaupt gelinge, immer eine bestimmte Anzahl, und wenigstens \emph{eine} der Fundamental-Auflösungen bekannt sein; aus welchen dann eine unendliche Anzahl neuer hergeleitet wird: die Fundamental-Auflösungen aber direct zu finden und durch die aus ihnen herzuleitenden alle möglichen Auflösungen zu erschöpfen, ist ein noch ungelösetes Problem, welches bedeutenden Schwierigkeiten unterworfen zu sein scheint. Wir müssen darum hier darauf verzichten, die vollkommen allgemeinen Ausdrücke für die Stücke des Vierecks mit rationalen Seiten und Diagonalen in entwickelter Form, d. h. so darzustellen, daß die nöthige Bedingungsgleichung \Go{or-eq-328-10}{(10.)} von selbst erfüllt wird, sind indessen durch die \Name{Euler}'sche Methode in den Stand gesetzt, eine unendliche Anzahl solcher Ausdrücke zu liefern, welche sehr allgemein sind, da sie die drei willkürlichen rationalen Zahlen \(\xi\), \(\eta\) und \(c\) enthalten; denn jeder rationale Werth von \(x\), welcher die obige Wurzelgröße rational macht, giebt eine solche Formel.

Die einfachsten rationalen Werthe von \(x\), welche der Gleichung \Go{or-eq-328-10}{(10.)} so genügen, daß auch \(y\) rational wird, und welche sich von selbst darbieten und also hier als Fundamental-Auflösungen benutzt werden sollen, sind \(x=0\), \(x=1+c\) und \(x=\eta\). Diesen entsprechen nämlich die Werthe \(y=0\), \(y=1-c\) und \(y=\xi\). Der erste dieser Werthe \(x=0\) und \(y=0\) giebt für sich kein wirkliches Viereck, sondern nur ein solches, dessen eine Winkelspitze im Unendlichen liegt. Ebenso giebt \(x=1+c\), \(y=1-c\) nur ein Viereck, von welchem zwei Winkelspitzen ineinanderfallen: welches also ein \emph{Dreieck} ist. \NFolio{K30}{13}Der Werth \(x=\eta\), \(y=\xi\) aber giebt ein \emph{wirkliches Viereck}, und zwar das dem Kreise eingeschriebene. Für diese Werthe \(x=\eta\) und \(y=\xi\) erhält man nämlich aus (9. und 11.) folgende Ausdrücke:
\[\alpha=\frac{(\xi+c)^{2}-1}{2\xi}, \quad \beta=1, \quad \gamma=\frac{(\eta-c)^{2}-1}{2\eta}, \quad \delta=\frac{((\xi+c)^{2}-1)((\eta-c)^{2}-1)}{4\xi\eta} \tag*{15.}\]
und
\[\left\{\begin{aligned} AB &= \frac{\xi^{2}+k^{2}}{2\xi}, & BC &= \frac{\eta^{2}+k^{2}}{2\eta}, \\ CD &= \frac{((\eta-c)^{2}-1)(\xi^{2}+k^{2})}{4\xi\eta}, & DA &= \frac{((\xi+c)^{2}-1)(\eta^{2}+k^{2})}{4\xi\eta}. \end{aligned}\right. \tag*{16.}\]

Diese Formeln enthalten auch den allgemeinsten Ausdruck aller einem Kreise einzuschreibenden Vierecke mit rationalen Seiten und Diagonalen; denn da diese der Bedingung \(\alpha\gamma=\beta\delta\) genügen müssen, so folgt, daß kein anderer Werth von \(\delta\) möglich ist. Soll außer den Seiten und Diagonalen auch noch der \emph{Inhalt} rational werden, so ist es, wie oben gezeigt, hinreichend, und nothwendig, das\Sic{219} \(c\) eine rationale Zahl von der Form \(\frac{r^{2}-1}{r^{2}+1}\) sei; wodurch auch \(k\) rational wird. Für einen solchen Werth von \(c\) sind auch die hier gegebenen Formeln für das dem Kreise einzuschreibende Viereck, wie sich leicht erkennen läßt, wesentlich identisch mit den Formeln, welche wir oben durch bloße Zusammensetzung rechtwinkliger pythagoräischer Dreiecke nach der Methode \Name{Brahmegupta's} fanden.

Als numerische Beispiele zu diesen Formeln für das dem Kreise einzuschreibende Viereck wollen wir \(c=\frac{1}{2}\) setzen, also \(w=60^{0}\); ferner \(\xi=2\Sic{220}\), \(\eta=3\): dann ist \(\alpha=\frac{3}{8}\), \(\beta=1\), \(\gamma=\frac{7}{8}\), \(\gamma\Sic{221}=\frac{21}{64}\), oder in ganzen Zahlen: \(\alpha=24\), \(\beta=64\), \(\gamma=56\), \(\delta=21\); die Seiten sind \(AB=56\), \(BC=104\), \(CD=49\), \(DA=39\) und die Diagonalen \(AC=80\), \(BD=85\). Ein anderes Beispiel, auch mit rationalem \emph{Inhalt}, ist \(c=\frac{3}{5}\), \(\xi=\frac{8}{15}\), \(\eta=\frac{4}{5}\Sic{222}\); hiernach werden die Abschnitte der Diagonalen \(\alpha=\frac{4}{15}\), \(\beta=1\), \(\gamma=\frac{7}{15}\), \(\delta=\frac{28}{225}\), oder in ganzen Zahlen: \(\alpha=60\), \(\beta=225\), \(\gamma=105\), \(\delta=28\); ferner die Seiten \(AB=195\), \(BC=300\), \(CD=91\), \(DA=80\) und die Diagonalen \(AC=165\), \(BD=253\) und der Inhalt gleich 16698.

Die \Name{Euler}sche Methode, deren wir uns jetzt bedienen wollen, um aus den drei bekannten Werthen von \(x\) andere abzuleiten, die ebenfalls die obige Wurzel rational machen und also rationale Werthe des \(y\) geben, beruht hauptsächlich darauf, daß der Ausdruck unter dem Wurzelzeichen, welcher nach \(x\) vom vierten Grade ist, auf die Form \(P^{2}+QR\) gebracht wird, wo \NFolio{K30}{14}\(P\), \(Q\) und \(R\) rationale ganze Functionen vom zweiten Grade sind, mit rationalen Coëfficienten. Aus diesen wird sodann die quadratische Gleichung
\[Qz^{2}+2Pz-R=0 \tag*{17.}\]
gebildet, welche auch nach \(x\) quadratisch ist und also ebenfalls auf die Form
\[\EqKey{or-eq-334-18}Sx^{2}+2Tx-U=0 \tag*{18.}\]
sich bringen läßt. Wenn nun für irgend einen Werth von \(x\) die gegebene Wurzel, welche durch \(\sqrt{(P^{2}+QR)}\) dargestellt ist, rational wird, so wird auch \(z\) rational; und zwar erhält es zwei rationale Werthe. Setzt man einen derselben in die Gleichung \Go{or-eq-334-18}{(18.)} in \(S\), \(T\) und \(U\), so giebt dieselbe zwei rationale Werthe von \(x\), deren einer der ursprünglich bekannte, der andere neu ist, und welcher ebenfalls die Wurzel \(\sqrt{(P^{2}+QR)}\) rational macht, weil er einen rationalen Werth von \(z\) giebt. Legt man nun eben so diesen neuen Werth von \(x\) zum Grunde, so findet man auf gleiche Weise wieder einen neuen Werth dazu; und so kann man bis in's Unendliche fortfahren, wenn sich nicht etwa ein Werth, der schon einmal da war, wiederholt; in welchem Fall man nur eine endliche Periode von verschiedenen Werthen erhält.

Die erste für diese Methode nöthige Operation, nämlich eine quadratische Gleichung zu finden, deren Wurzel \(z\) sich durch die rational zu machende Wurzelgröße ausdrücken läßt, und welche auch in Beziehung auf \(x\) selbst vom zweiten Grade ist, wurde in unserem Falle auf eine Weise schon ausgeführt; denn die Gleichung \Go{or-eq-328-10}{(10.)}, welche, einerseits nach \(y\), andrerseits nach \(x\) geordnet, die Formen \Go{or-eq-330-13}{(13.)} annimmt, ist eine Gleichung dieser Art. Grade diese aber leistet nur sehr wenig, denn sie giebt, wie leicht zu sehen, niemals eine unendliche Reihe von Werthen des \(x\), sondern immer nur eine Periode von zweien. Ist nämlich \(x\) irgend ein genügender Werth, welcher auch \(y\) rational macht, so ergiebt sich als zweiter Werth nur \(-\frac{k^{2}}{x}\), und dieser führt wieder auf den Werth von \(x\) zurück. Der Werth \(-\frac{k^{2}}{x}\) giebt aber niemals ein anderes Viereck als \(x\) selbst, weil der Ausdruck von \(\delta\) derselbe bleibt, wenn man \(x\) in \(-\frac{k^{2}}{x}\) verwandelt. Eben so bleibt auch \(\alpha\) ungeändert, wenn \(\xi\) in \(-\frac{k^{2}}{\xi}\), und \(\gamma\), wenn \(\eta\) in \(-\frac{k^{2}}{\eta}\) verwandelt wird; welche Bemerkung zu beachten nöthig ist, um verschiedene Werthe von \(x\) als Werthe zu erkennen, die keine wesentlich verschiedenen Formeln für Vierecke mit rationalen Seiten und Diagonalen geben.

\NFolio{K30}{15}Obschon nun die Gleichungen \Go{or-eq-330-13}{(13.)} selbst, nicht eine unendliche Reihe rationaler Werthe des \(x\) geben, für welche auch \(y\) rational wäre, so reicht doch eine leichte Änderung hin, sie dazu passend zu machen. Setzt man nämlich \(xy=z\), so erhält man:
\[\EqKey{or-eq-336-19}\gamma z^{2}-(\alpha x^{2}-2c(\alpha+\gamma)x-\alpha k^{2})z-k^{2}\gamma x^{2}=0, \tag*{19.}\]
oder, nach Potenzen von \(x\) geordnet:
\[(\alpha z+k^{2}\gamma)x^{2}-2c(\alpha+\gamma)zx-z(\gamma z+k^{2}z\Sic{223})=0. \tag*{20.}\]
Sind nun \(z\) und \(z'\) die beiden Wurzeln der einen, \(x\) und \(x'\) die beiden Wurzeln der andern Gleichung, so ist bekanntlich
\[\EqKey{or-eq-336-21}zz\Sic{224}=-k^{2}x^{2}, \quad z+z'=\frac{\alpha x^{2}-2c(\alpha+\gamma)x-k^{2}\alpha}{\gamma}, \tag*{21.}\]
\[\EqKey{or-eq-336-22}xx'=-\frac{z(\gamma z+k^{2}\alpha)}{\alpha z+k^{2}\gamma}, \quad x+x'=\frac{2c(\alpha+\gamma)z}{\alpha z+k^{2}\gamma}. \tag*{22.}\]
Gehen wir jetzt von dem bekannten Werthe 0 von \(x\) aus, so finden sich für diesen von \(z\) die beiden Werthe \(z=0\) und \(z=-\frac{k^{2}\alpha}{\gamma}\). Der erstere \(z=0\) ist zu verwerfen, weil er nur \(x=0\) zurückgiebt; die beiden Werthe \(z=-\frac{k^{2}\alpha}{\gamma}\) und \(x=0\) aber geben nach der Gleichung \Go{or-eq-336-22}{(22.)}:
\[x'=\frac{2c\alpha}{\alpha-\gamma}; \tag*{23.}\]
welches ein \emph{neuer} Werth des \(x\) ist, der \(z\), und daher auch \(y\), rational macht. Vermittelst einer der Gleichungen \Go{or-eq-336-21}{(21.)} findet man ferner für den zweiten Werth von \(z\), welcher zu diesem Werthe \(x'\) gehört:
\[z'=\frac{4c^{2}\alpha\gamma}{(\alpha-\gamma)^{2}}\]
und hieraus wieder vermittelst einer der beiden Gleichungen \Go{or-eq-336-22}{(22.)} für den zweiten Werth von \(x\), welcher zu diesem Werthe von \(z\) gehört:
\[x''=-\frac{2c\alpha(4c^{2}\gamma^{2}+k^{2}(\alpha-\gamma)^{2})}{(\alpha-\gamma)(4c^{2}\alpha^{2}+k^{2}(\alpha-\gamma)^{2})}. \tag*{24.}\]
Zu diesem gehört wieder, als neuer Werth von \(z\), folgender:
\[z''=-\frac{k^{2}\alpha(4c^{2}\gamma^{2}+k^{2}(\alpha-\gamma)^{2})^{2}}{(4c^{2}\alpha^{2}+k^{2}(\alpha-\gamma)^{2})^{2}}\Sic{225},\]
welcher wieder folgenden neuen Werth des \(x\) giebt:
\[x'''=-\frac{4ck^{2}\alpha(\alpha-\gamma)(4c^{2}\gamma^{2}+k^{2}(\alpha-\gamma)^{2})(2c^{2}(\alpha^{2}+\gamma^{2})+k^{2}(\alpha-\gamma)^{2})}{(4c^{2}\alpha^{2}+k^{2}(\alpha-\gamma)^{2})(4c^{2}\alpha\gamma+k^{2}(\alpha-\gamma)^{2})(4c^{2}\alpha\gamma-k^{2}(\alpha-\gamma)^{2})}; \tag*{25.}\]
und so kann man mit Leichtigkeit die Reihe der Werthe von \(x\), welche jedoch \NFolio{K30}{16}immer complicirter werden, weiter fortsetzen. Die zu ihnen gehörigen Werthe von \(y\) erhält man ohne alle Rechnung durch Vertauschung der Buchstaben, weil die Gleichung \Go{or-eq-328-10}{(10.)} oder \Go{or-eq-330-13}{(13.)} ungeändert bleibt, wenn man \(\xi\) mit \(\eta\), \(c\) mit \(-c\) und \(x\) mit \(y\) vertauscht, wodurch auch \(\alpha\) und \(\gamma\) vertauscht werden. Wir erhalten so die erste Reihe allgemeiner Formeln für Vierecke mit rationalen Seiten und Diagonalen; was sich folgendermaaßen ausdrücken läßt:

\emph{Wenn man in dem Vierecke \(ABCD\) den Winkel der Diagonalen so bestimmt, daß dessen Cosinus eine rationale Zahl \(c\) ist, und die vier Abschnitte \(\alpha\), \(\beta\), \(\gamma\), \(\delta\), in welche die Diagonalen sich gegenseitig theilen, so annimmt, daß}
\[\begin{gathered} \alpha=\frac{(\xi+c)^{2}-1}{2\xi}, \quad \beta=1, \quad \gamma=\frac{(\eta-c)^{2}-1}{2\eta}, \\ \delta=\left(\frac{(\xi+c)^{2}-1}{2\xi}\right)\cdot\left(\frac{(x-c)^{2}-1}{2x}\right) \end{gathered} \tag*{26.}\]
\emph{ist, wo \(\xi\) und \(\eta\) beliebige rationale Zahlen sind, \(x\) aber irgend einen der Werthe}
\[\begin{aligned} x' &= \frac{2c\alpha}{\alpha-\gamma}, \\ x'' &= -\frac{2c\alpha(4c^{2}\gamma^{2}+k^{2}(\alpha-\gamma)^{2})}{(\alpha-\gamma)(4c^{2}\alpha^{2}+k^{2}(\alpha-\gamma)^{2})}, \\ x''' &= -\frac{4ck^{2}\alpha(\alpha-\gamma)(4c^{2}\gamma^{2}+k^{2}(\alpha-\gamma)^{2})(2c^{2}(\alpha^{2}+\gamma^{2})+k^{2}(\alpha-\gamma)^{2})}{(4c^{2}\alpha^{2}+k^{2}(\alpha-\gamma)^{2})(4c^{2}\alpha\gamma+k^{2}(\alpha-\gamma)^{2})(4c^{2}\alpha\gamma-k^{2}(\alpha-\gamma)^{2})} \\ & \text{etc.} \quad \text{etc.} \end{aligned}\]
\emph{erhält: so sind, außer den beiden Diagonalen, auch alle vier Seiten des Vierecks rational. Die Ausdrücke für die vier Seiten sind:}
\[\left\{\begin{aligned} AB &= \frac{\xi^{2}+k^{2}}{2\xi}; & BC &= \frac{\eta^{2}+k^{2}}{2\eta}; \\ CD &= \left(\frac{(\eta+c)^{2}-1}{2\eta}\Sic{226}\right)\cdot\left(\frac{y^{2}+k^{2}}{2y}\right); & DA &= \left(\frac{(\xi+c)^{2}-1}{2\xi}\right)\cdot\left(\frac{x^{2}+k^{2}}{2x}\right); \end{aligned}\right. \tag*{27.}\]
\emph{wo \(y\), dem jedesmaligen Werthe des \(x\) entsprechend, einen der folgenden Werthe hat:}
\[\begin{aligned} y' &= \frac{2c\gamma}{\alpha-\gamma}, \\ y'' &= -\frac{2c\gamma(4c^{2}\alpha^{2}+k^{2}(\alpha-\gamma)^{2})}{(\alpha-\gamma)(4c^{2}\gamma^{2}+k^{2}(\alpha-\gamma)^{2})}, \\ y''' &= -\frac{4ck^{2}\gamma(\alpha-\gamma)(4c^{2}\alpha^{2}+k^{2}(\alpha-\gamma)^{2})(2c^{2}(\alpha^{2}+\gamma^{2})+k^{2}(\alpha-\gamma)^{2})}{(4c^{2}\gamma^{2}+k^{2}(\alpha-\gamma)^{2})(4c^{2}\alpha\gamma+k^{2}(\alpha-\gamma)^{2})(4c^{2}\alpha\gamma-k^{2}(\alpha-\gamma)^{2})} \\ & \text{etc.} \quad \text{etc.} \end{aligned}\]

\NFolio{K30}{17}Als Zahlenbeispiel sei \(c=\frac{1}{2}\), also \(w=60^{0}\), \(\xi=\frac{3}{2}\), \(\eta=3\). Dann ist \(\alpha=1\), \(\beta=1\), \(\gamma=\frac{7}{8}\); ferner \(x'=8\), also \(\delta=\frac{221}{64}\), oder in ganzen Zahlen, \(\alpha=64\), \(\beta=64\), \(\gamma=56\), \(\delta=221\); ferner \(AB=64\), \(BC=104\), \(CD=199\), \(DA=259\) und die Diagonalen sind: \(AC=120\), \(BD=285\). Ein anderes Beispiel sei \(c=\frac{4}{5}\), \(\xi=1\), \(\eta=3\); was \(\alpha=\frac{28}{25}\), \(\beta=1\), \(\gamma=\frac{16}{25}\), also \(x'=\frac{56}{15}\) und \(\delta=\frac{1711}{1500}\) giebt, oder in ganzen Zahlen: \(\alpha=1680\), \(\beta=1500\), \(\gamma=960\), \(\delta=1711\); ferner sind die Seiten \(AB=1020\), \(BC=2340\), \(CD=1105\) \(DA=3217\), die Diagonalen \(AC=2640\), \(BD=3211\), und der Inhalt ist gleich 2543112.

Sucht man weiter eine neue Reihe von passenden Werthen von \(x\), so bietet sich zunächst der Werth \(x=1+c\) als Fundamentalwerth dar, von welchem sich ausgehen läßt. Es findet sich aus demselben vermittels der Gleichungen (19. und 20.) wirklich eine neue Reihe Werthe von \(x\), und aus diesen eine Reihe allgemeiner Formeln für die Vierecke. Die durch dieselben ausgedrückten Vierecke aber lassen sich alle aus den so eben gefundenen ableiten, wenn man bloß überall \(-\frac{\alpha\gamma}{\delta}\) statt \(\delta\) setzt. Daß diese Verwandlung an jedem Vierecke, dessen Seiten und Diagonalen rational sind, ausgeführt werden könne, ohne daß Seiten und Diagonalen aufhörten rational zu sein, ist leicht zu zeigen. Beschreibt man nämlich um das Dreieck \(CDA\) (\Go{or-fig-6}{Fig. 6}.) einen Kreis, welcher \(BD\) in \(D'\) trifft, so ist \(ABCD'\) ebenfalls ein Viereck mit rationalen Seiten und Diagonalen, und es ist \(ED'=-\frac{\alpha\gamma}{\delta}\). Da sich die Verwandlung auf alle vier Abschnitte der Diagonalen anwenden läßt, so erhält man aus einem Vierecke mit rationalen Seiten und Diagonalen noch vier andere; und dazu noch zwei, wenn man die Verwandlung an zwei gegenüberliegenden Winkelspitzen ausführt. Alle übrigen Vierecke, welche durch wiederholte Verwandlungen dieser Art entstehen, sind den sechs bezeichneten ähnlich und geben also nichts Neues.

\FigLine{6}{}
Eine doppelt-unendliche Reihe wirklich brauchbarer Werthe von \(x\) geht aus \(x=\eta\) hervor. Dieser Werth von \(x\) giebt nach \Go{or-eq-336-19}{(19.)} für \(z\) die beiden Werthe \(z=\xi\eta\) und \(z=-\frac{k^{2}\eta}{\xi}\). Vermittels einer der Gleichungen \Go{or-eq-336-22}{(22.)} erhält man hieraus folgende zwei Werthe von \(x\):
\[x'=-\frac{\eta(\xi\eta-2c\xi+k^{2})}{\xi\eta+2c\eta+k^{2}} \text{ und } x'=-\frac{k^{2}\eta(\xi-\eta+2c)}{2c\xi\eta+k^{2}\xi-k^{2}\eta}. \tag*{28.}\]
Jeder dieser Werthe zieht eine unendliche Reihe anderer nach sich, welche \NFolio{K30}{18}wir hier nicht weiter ausführen wollen. Da ferner auch von diesen beiden Werthen der eine aus dem andern entsteht, wenn \(-\frac{k^{2}}{\eta}\) statt \(\eta\)\Sic{227} gesetzt wird, so geben beide keine wesentlich von einander verschiedenen Formeln für Vierecke mit rationalen Stücken. Man kann also auch einen dieser Werthe unbeachtet lassen. Der erste giebt nach Gleichung \Go{or-eq-327-9}{(9.)}:
\[\delta=-\frac{\alpha\gamma(\xi\eta+(1+c)^{2})(\xi\eta+(1-c)^{2})}{(\xi\eta-2c\xi+k^{2})(\xi\eta+2c\eta+k^{2})}.\]
Setzt man aber \(-\frac{\alpha\gamma}{\delta}\) statt \(\delta\), welches, wie gezeigt wurde, gestattet ist, so erhält man von \(\delta\) den einfacheren Werth
\[\delta=\frac{(\xi\eta-2c\xi+k^{2})(\xi\eta+2c\eta+k^{2})}{(\xi\eta+(1+c)^{2})(\xi\eta+(1-c)^{2})}.\]
Hieraus ergiebt sich folgender Satz:

\emph{Wenn in dem Vierecke \(ABCD\) der Winkel der Diagonalen so angenommen wird, daß der Cosinus \(c\) desselben rational ist, und man den vier Abschnitten, in welche die Diagonalen sich gegenseitig theilen, die Werthe:}
\[\begin{gathered} \alpha=\frac{(\xi+c)^{2}-1}{2\xi}, \quad \beta=1, \quad \gamma=\frac{(\eta-c)^{2}-1}{2\eta}, \\ \delta=\frac{(\xi\eta-2c\xi+k^{2})(\xi\eta+2c\eta+k^{2})}{(\xi\eta+(1+c)^{2})(\xi\eta+(1-c)^{2})} \end{gathered} \tag*{29.}\]
\emph{giebt, wo \(\xi\) und \(\eta\) beliebige rationale Zahlen sind, so werden außer den Diagonalen auch die Seiten des Vierecks rational und es ist:}
\[\left\{\begin{aligned} AB &= \frac{\xi^{2}+k^{2}}{2\xi}, \quad BC=\frac{\eta^{2}+k^{2}}{2\eta}, \\ CD &= \frac{\eta^{2}(\xi\eta-2c\xi+k^{2})^{2}+k^{2}(\xi\eta+2c\eta+k^{2})^{2}}{2\eta(\xi\eta+(1+c)^{2})(\xi\eta+(1-c)^{2})}, \\ DA &= \frac{\xi^{2}(\xi\eta+2c\eta+k^{2})^{2}+k^{2}(\xi\eta-2c\xi+k^{2})^{2}}{2\xi(\xi\eta+(1+c)^{2})(\xi\eta+(1-c)^{2})}. \end{aligned}\right. \tag*{30.}\]

Zu einem Zahlenbeispiel sei \(c=\frac{1}{2}\), \(w=60^{0}\), \(\xi=\frac{3}{2}\), \(\eta=3\). Dies giebt nach Wegschaffung der Brüche, \(\alpha=456\), \(\beta=456\), \(\gamma=399\), \(\delta=440\); ferner \(AB=456\), \(BC=741\), \(CD=421\), \(DA=776\), und für die Diagonalen \(AC=855\), \(BD=896\). Ein zweites Beispiel \(c=\frac{3}{5}\), \(\xi=\frac{6}{5}\), \(\eta=\frac{12}{5}\) giebt, nach Wegschaffung der Brüche, \(\alpha=4522\), \(\beta=4845\), \(\gamma=2261\), \(\delta=3900\), \(AB=4199\), \(BC=6460\), \(CD=3121\), \(DA=7538\), \(AC=6783\), \(BD=8745\) und den Inhalt gleich 23726934.

\NFolio{K30}{19}Von den unendlich vielen ähnlichen allgemeinen Sätzen wollen wir jetzt nur noch einen entwickeln, und zwar einen solchen, der auch auf den Fall anwendbar ist, wo \(c=0\), d. h. wo die Diagonalen auf einander senkrecht stehen; denn die bisher aufgestellten allgemeinen Sätze für die unregelmäßigen, dem Kreise nicht einschreibbaren Vierecke sind grade für diesen Fall nichtssagend.

Setzt man in der Fundamentalgleichung \Go{or-eq-330-13}{(13.)} \(y=\frac{\alpha}{\gamma}(\eta-x)z+\xi\), so erhält man folgende verwandelte Gleichung:
\[\alpha x(\eta-x)z^{2}+(\alpha k^{2}+2(\xi\gamma+c\alpha+c\gamma)x-\alpha x^{2})z+\frac{\gamma\xi}{\eta}(k^{2}+\eta x)=0, \tag*{31.}\]
welche, nach Potenzen von \(x\) geordnet, auch wie folgt dargestellt werden kann:
\[\EqKey{or-eq-344-32}\alpha z(1+z)x^{2}-[\gamma\xi+2(\xi\gamma+c\alpha+c\gamma)z-\alpha z^{2}\Sic{228}]x-\frac{k^{2}}{\eta}(\gamma\xi+\alpha\eta z)=0. \tag*{32.}\]
Nimmt man nun \(x=\eta\) an, so erhält man für \(z\) den Werth
\[z=-\frac{\xi^{2}(\eta^{2}+k^{2})}{\eta^{2}(\xi^{2}+k^{2})}.\]
Zu diesem giebt die quadratische Gleichung \Go{or-eq-344-32}{(32.)} von \(x\), außer dem Werthe \(\eta\), noch den Werth:
\[x=\frac{2\eta(c\xi\eta+ck^{2}+k^{2}\xi-k^{2}\eta)(\xi^{2}+k^{2})}{((\xi+c)^{2}-1)(\xi-\eta)(\eta^{2}+k^{2})}. \tag*{33.}\]

Mit Übergehung der unendlichen Reihe neuer Werthe, welche wieder aus diesem folgen, erhalten wir hieraus folgende neue, allgemeine Regel:

\emph{Wenn man die vier Abschnitte \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) der Diagonalen eines Vierecks und den Winkel derselben \(w\) so bestimmt, daß}
\[\begin{gathered} \cos w=c, \quad \alpha=\frac{(\xi+c)^{2}-1}{2\xi}, \quad \beta=1, \quad \gamma=\frac{(\eta-c)^{2}-1}{2\eta}, \\ \delta=\left(\frac{(\xi+c)^{2}-1}{2\xi}\right)\cdot\left(\frac{(x-c)^{2}-1}{2x}\right), \end{gathered} \tag*{34.}\]
\emph{wo}
\[x=\frac{2\eta(c\xi\eta+ck^{2}+k^{2}\xi-k^{2}\eta)(\xi^{2}+k^{2})}{((\xi+c^{2})-1)(\xi-\eta)(\eta^{2}+k^{2})}\Sic{229}\]
\emph{ist, \(\xi\), \(\eta\) und \(c\) aber beliebige rationale Zahlen sind, so sind in diesem Viereck, außer den beiden Diagonalen, auch die vier Seiten rational; und zwar sind sie:}
\[\left\{\begin{aligned} AB &= \frac{\xi^{2}+k^{2}}{2\xi}, & BC &= \frac{\eta^{2}+k^{2}}{2\eta}, \\ CD &= \left(\frac{(\eta-c)^{2}-1}{2\eta}\right)\cdot\left(\frac{y^{2}+k^{2}}{2y}\right), & DA &= \left(\frac{(\xi+c)^{2}-1}{2\xi}\right)\cdot\left(\frac{x^{2}+k}{2x}\Sic{230}\right), \end{aligned}\right. \tag*{35.}\] \NFolio{K30}{20}\emph{wo}
\[y=\frac{2\xi(c\xi\eta+ck^{2}+k^{2}\xi-k^{2}\eta)(\eta^{2}+k^{2})}{((\eta-c)^{2}-1)(\xi-\eta)(\xi^{2}+k^{2})}.\]

Als Zahlenbeispiel sei \(w=60^{0}\), \(c=\frac{1}{2}\), \(\xi=-\frac{1}{4}\), \(\eta=3\). Dies giebt, nach Aufhebung der Brüche, \(\alpha=240\), \(\beta=128\), \(\gamma=112\), \(\delta=57\), \(AB=208\), \(BC=208\), \(CD=97\), \(DA=273\), \(AC=352\) und \(BD=185\).

Für den besondern Fall, wo die Diagonalen auf einander senkrecht stehen, also \(c=0\) und \(k=1\) ist, läßt sich der Satz wie folgt ausdrücken:

\emph{Wenn in einem Vierecke, dessen beide Diagonalen auf einander senkrecht stehen, die vier Abschnitte der Diagonalen die Werthe}
\[\left\{\begin{gathered} \alpha=\frac{\xi^{2}-1}{2\xi}, \quad \beta=1, \quad \gamma=\frac{\eta^{2}-1}{2\eta}, \\ \delta=\frac{(\xi\eta+\xi+\eta-1)(\xi\eta+\xi-\eta+1)(\xi\eta-\xi+\eta+1)(-\xi\eta+\xi+\eta+1)}{8\xi\eta(\xi^{2}+1)(\eta^{2}+1)} \end{gathered}\right. \tag*{36.}\]
\emph{haben, wo \(\xi\) und \(\eta\) beliebige rationale Zahlen sind, so sind auch die Seiten des Vierecks rational; und zwar sind ihre Ausdrücke:}
\[\left\{\begin{aligned} AB &= \frac{\xi^{2}+1}{2\xi}, \quad BC=\frac{\eta^{2}+1}{2\eta}, \\ CD &= \frac{4\xi^{2}(\eta^{2}+1)^{2}+(\eta^{2}-1)^{2}(\xi^{2}+1)^{2}}{8\xi\eta(\xi^{2}+1)(\eta^{2}+1)}, \\ DA &= \frac{4\eta^{2}(\xi^{2}+1)^{2}+(\xi^{2}-1)^{2}(\eta^{2}+1)^{2}}{8\xi\eta(\xi^{2}+1)(\eta^{2}+1)}. \end{aligned}\right. \tag*{37.}\]

Als Zahlenbeispiel für diesen Fall, wo \(w=90^{0}\) ist, sei \(\xi=2\), \(\eta=\frac{3}{2}\); dann ist \(\alpha=\frac{3}{4}\), \(\beta=1\), \(\gamma=\frac{5}{12}\), \(\delta=\frac{693}{2080}\), oder in ganzen Zahlen: \(\alpha=4680\), \(\beta=6240\), \(\gamma=2600\), \(\delta=2079\), \(AB=7800\), \(BC=6760\), \(CD=3329\), \(DA=5121\), \(AC=7280\), \(BD=8319\) und der Inhalt \(=30281160\).

Breslau im December 1846.

\selectlanguage{german}\frenchspacing
\UnitStart{9}{PAPER 9}{9. Beweis des Fermatschen Satzes (1847)}
\Source{\emph{Bericht über die zur Bekanntmachung geeigneten Verhandlungen der Königl. Preuß. Akademie der Wissenschaften zu Berlin} (1847), pp.~132--141, 305--319}
\OurTitle{Beweis des Fermatschen Satzes der Unmöglichkeit von \(x^{\lambda}-y^{\lambda}=z^{\lambda}\) für eine unendliche Anzahl von Primzahlen \(\lambda\)}
\NFolio{K24a}{132}Hr. \Name{Lejeune Dirichlet} theilte folgenden Auszug aus einem an ihn gerichteten Briefe des Hrn. \Name{Kummer} in Breslau, Correspondenten der Akademie, mit.

Es ist mir neulich gelungen, den Fermatschen Satz der Unmöglichkeit von \(x^{\lambda}-y^{\lambda}=z^{\lambda}\) für eine unendliche Anzahl von Primzahlen \(\lambda\) zu beweisen, ich weiß nur noch nicht recht, für welche; denn der Beweis gründet sich auf zwei Voraussetzungen über die Primzahl \(\lambda\), zu deren allgemeiner Ergründung eine \NFolio{K24a}{133}genauere Erkenntniß der complexen Einheiten und der Formenanzahlen für die aus \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildeten complexen Zahlen gehört, welche mir jetzt noch nicht zu Gebote steht, Dir aber vielleicht leicht sein wird, weshalb ich mir eben die Freiheit nehme, Dir die Sache mitzutheilen\Fn{Man sehe hierüber die Bemerkung am Ende dieser Mittheilung.}.

Wenn \(\lambda\) eine Primzahl ist, so haben die aus \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildeten complexen Zahlen, wie ich in einer Abhandlung, die jetzt im Crelleschen Journal gedruckt wird, vollkommen streng bewiesen habe, die Eigenschaft, daß eine jede nur auf eine einzige Weise in ein Product von Primfactoren (wirklichen oder idealen) zerlegt werden kann. Hieraus folgt unmittelbar der Satz:

Wenn eine complexe Zahl eine Potenz ist und man kann sie in Factoren zerlegen, welche keinen gemeinschaftlichen Theiler haben, so sind diese Factoren für sich ebenfalls solche Potenzen, welche außerdem nur noch mit complexen Einheiten multiplicirt sein können.

Ich mache nun über die Primzahl \(\lambda\) noch folgende zwei Voraussetzungen:

(\emph{A.}) Es soll \(\lambda\) eine solche Primzahl sein, daß die Anzahl der nicht äquivalenten Formen, welche zu derselben gehören, nicht durch \(\lambda\) selbst theilbar sei, oder nach meiner Anschauungsweise: daß die Anzahl aller nicht äquivalenten idealen complexen Zahlen nicht durch \(\lambda\) theilbar sei, oder noch anders ausgesprochen: daß niemals die \(\lambda^{\text{te}}\) Potenz einer \Sp{idealen} complexen Zahl zu einer \Sp{wirklichen} werde.

\noindent Ferner:

(\emph{B.}) Es soll \(\lambda\) eine solche Primzahl sein, daß jede complexe Einheit, welche für den Modul \(\lambda\) einer realen ganzen Zahl congruent wird, nur eine \(\lambda^{\text{te}}\) Potenz einer anderen Einheit sei, oder: wenn \(\alpha^{\lambda}=1\) ist und \(E(\alpha)\), \(e(\alpha)\) complexe Einheiten bezeichnen, daß die Congruenz \(E(\alpha)\equiv c, \mo{\lambda}\) (\(c\) ganze reale Zahl) nothwendig die Gleichung \(E(\alpha)=(e(\alpha))^{\lambda}\) nach sich zieht. \NFolio{K24a}{134}Der umgekehrte Satz dieses letzteren findet, wie sich von selbst versteht, ganz allgemein Statt. Für die Zahlen 3, 5 und 7 finden die gemachten Voraussetzungen wirklich Statt, wie ich streng bewiesen habe. Es ist auch nach meinen bisherigen Arbeiten in dieser Sache höchst wahrscheinlich, daß sie, wenn nicht für alle Primzahlen, so doch für eine unendliche Anzahl derselben gelten.

Ich beweise zuerst, daß die Gleichung \(x^{\lambda}-y^{\lambda}=z^{\lambda}\) nicht bestehen kann, ohne daß eine der drei Zahlen \(x\), \(y\), \(z\) durch \(\lambda\) theilbar ist. Angenommen, es wäre keine dieser drei Zahlen durch \(\lambda\) theilbar, so würde die Gleichung \(x^{\lambda}-y^{\lambda}=z^{\lambda}\) folgende nach sich ziehen:
\[x-\alpha^{\varkappa}y=E(\alpha^{\varkappa})f(\alpha^{\varkappa})^{\lambda}\]
denn die Factoren von \(x^{\lambda}-y^{\lambda}\), nämlich \(x-y\), \(x-\alpha y\), \(x-\alpha^{2}y\) etc. haben keinen gemeinschaftlichen Theiler. Ich mache aus dieser Gleichung eine Congruenz für den Modul \(\lambda\), wobei ich bemerke, daß \(f(\alpha^{\varkappa})^{\lambda}\) eine \Sp{wirkliche} complexe Zahl ist, also nach der Voraussetzung (\emph{A.}) auch \(f(\alpha^{\varkappa})\) wirklich, und darum \(f(\alpha^{\varkappa})^{\lambda}\equiv c, \mo{\lambda}\), wo \(c\) eine ganze reale Zahl bedeutet. Man erhält so die Congruenz \(x-\alpha^{\varkappa}y\equiv E(\alpha^{\varkappa}).c, \mo{\lambda}\), und wenn \(\varkappa=+1\) und \(\varkappa=-1\) gesetzt wird,
\[x-\alpha y\equiv E(\alpha).c, \quad x-\alpha^{-1}y\equiv E(\alpha^{-1})c, \mo{\lambda}.\]
Es ist aber nach einer bekannten Eigenschaft der Einheiten
\[E(\alpha^{-1})=\alpha^{r}E(\alpha)\]
darum erhält man durch Elimination von \(E(\alpha)\) und \(E(\alpha^{-1})\) die Congruenz
\[x(\alpha^{r}-1)+y(\alpha^{-1}-\alpha^{r+1})\equiv 0, \mo{\lambda}.\]
Da nun nach der Annahme keine der drei Zahlen \(x\), \(y\), \(z\) durch \(\lambda\) theilbar sein soll, so kann diese Congruenz (mit Ausnahme des besonderen Falles wo \(\lambda=3\)) nicht anders befriedigt werden, als wenn \(r=-1\) genommen wird, wodurch man erhält
\[x+y\equiv 0, \mo{\lambda}.\]
Setzt man die ursprüngliche Gleichung in die Form \(x^{\lambda}-z^{\lambda}\equiv y^{\lambda}\Sic{231}\) und behandelt ebenso die Factoren von \(x^{\lambda}-z^{\lambda}\), so erhält man ganz auf dieselbe Weise
\[x+z\equiv 0, \mo{\lambda},\] \NFolio{K24a}{135}und diese beiden Congruenzen, verbunden mit der Gleichung \(x^{\lambda}=z^{\lambda}+y^{\lambda}\), oder mit der aus ihr unmittelbar folgenden Congruenz \(x\equiv z+y, \mo{\lambda}\), geben \(3x\equiv 0\), \(3y\equiv 0\), \(3z\equiv 0, \mo{\lambda}\), welches zeigt, daß die gemachte Annahme eine sich selbst widersprechende ist, daß also eine dieser drei Zahlen wirklich durch \(\lambda\) theilbar sein muß.

Nachdem so dieser Nebenfall abgemacht ist, gehe ich zum Beweise des Hauptfalles über. Anstatt nun hier die Gleichung \(x^{\lambda}-y^{\lambda}=z^{\lambda}\) zu nehmen, in welcher \(z\) durch \(\lambda\) theilbar sein soll, nehme ich die allgemeinere Gleichung
\[\EqKey{or-eq-361-1}u^{\lambda}-v^{\lambda}=E(\alpha)(1-\alpha)^{m\lambda}.w^{\lambda}, \tag{1}\]
in welcher \(u\), \(v\), \(w\) \Sp{complexe} Zahlen sind, ohne gemeinschaftlichen Factor, und \(E(\alpha)\) eine complexe Einheit. Ich unterwerfe jedoch die beiden complexen Zahlen \(u\) und \(v\) der einschränkenden Bedingung, daß sie folgende Form haben sollen:
\[\EqKey{or-eq-361-2}u=c+(1-\alpha)^{(m-1)\lambda+1}.\varphi, \quad v=c+(1-\alpha)^{(m-1)\lambda+1}.\psi, \tag{2}\]
wo \(c\) eine reale ganze Zahl ist, \(\varphi\) und \(\psi\) beliebige complexe Zahlen. Außerdem setze ich noch fest, \Sp{daß \(m>1\) sein soll}.

Die Factoren des \(u^{\lambda}-v^{\lambda}\), nämlich \(u-v\), \(u-\alpha v\), \(u-\alpha^{2}v\), etc. haben nun alle den gemeinschaftlichen Factor \(1-\alpha\), für welchen auch \(1-\alpha^{2}\), \(1-\alpha^{3}\), etc. genommen werden kann, außer diesem aber haben sie keinen, weil sonst \(u\) und \(v\) denselben haben müßten. Nach Absonderung der Factoren \(1-\alpha\) müssen diese also selbst \(\lambda^{\text{te}}\) Potenzen sein, mit irgend welchen Einheiten multiplicirt. Es ist darum
\[\EqKey{or-eq-362-3}u-v=e(\alpha)(1-\alpha)^{(m-1)\lambda+1}.w_{\prime}^{\lambda} \tag{3}\]
\[\EqKey{or-eq-362-4}u-\alpha^{r}v=e_{r}(\alpha)(1-\alpha^{r})t_{r}^{\lambda}, \tag{4}\]
wo \(e(\alpha)\), \(e_{r}(\alpha)\) Einheiten sind, \(w_{\prime}\), \(t_{r}\) complexe Zahlen, ohne einen gemeinschaftlichen Factor, und zwar \Sp{wirkliche} nach der Voraussetzung (\emph{A}). Werden für \(u\) und \(v\) ihre Werthe aus \Go{or-eq-361-2}{(2)} entnommen und in \Go{or-eq-362-4}{(4)} substituirt, so erhält man
\[\EqKey{or-eq-362-5}c+(1-\alpha)^{(m-1)\lambda}.\left(\frac{1-\alpha}{1-\alpha^{r}}\right)(\varphi-\alpha^{r}\psi)=e_{r}(\alpha)t_{r}^{\lambda}. \tag{5}\]
Ich mache hieraus eine Congruenz \(\mo{\lambda}\), und bemerke, daß \((1-\alpha)^{\lambda-1}\), also um so mehr \((1-\alpha)^{(m-1)\lambda}\) (da \(m>1\) ist), durch \(\lambda\) theilbar ist. Es wird daher
\[c\equiv e_{r}(\alpha)t_{r}^{\lambda}, \mo{\lambda},\] \NFolio{K24a}{136}und weil die \(\lambda^{\text{te}}\) Potenz der wirklichen complexen Zahl \(t_{r}\) einer realen ganzen Zahl \(b\) congruent ist, so ist
\[c\equiv e_{r}(\alpha).b, \mo{\lambda},\]
also \(e_{r}(\alpha)\) selbst ist einer realen ganzen Zahl congruent für den Modul \(\lambda\), darum muß nach der Voraussetzung (\emph{B}) \(e_{r}(\alpha)\) sich als \(\lambda^{\text{te}}\) Potenz einer anderen Einheit darstellen lassen, und es wird
\[e_{r}(\alpha)t_{r}^{\lambda}=u_{\prime}^{\lambda}.\]
Hiernach nimmt die Gleichung \Go{or-eq-362-4}{(4)} folgende Gestalt an:
\[\EqKey{or-eq-362-6}u-\alpha^{r}v=(1-\alpha^{r})u_{\prime}^{\lambda}, \tag{6}\]
und wenn für \(r\) ein anderer Werth \(s\) gesetzt wird, ist ebenso
\[\EqKey{or-eq-362-7}u-\alpha^{s}v=(1-\alpha^{s})v_{\prime}^{\lambda}. \tag{7}\]
Aus \Go{or-eq-362-6}{(6)} und \Go{or-eq-362-7}{(7)} hat man
\[u_{\prime}^{\lambda}-v_{\prime}^{\lambda}=\frac{u-\alpha^{r}v}{1-\alpha^{r}}-\frac{u-\alpha^{s}v}{1-\alpha^{s}}=\frac{(\alpha^{r}-\alpha^{s})(u-v)}{(1-\alpha^{r})(1-\alpha^{s})},\]
also, wenn für \(u-v\) sein Werth aus \Go{or-eq-362-3}{(3)} gesetzt wird:
\[u_{\prime}^{\lambda}-v_{\prime}^{\lambda}=\frac{e(\alpha)(\alpha^{r}-\alpha^{s})(1-\alpha)}{(1-\alpha^{r})(1-\alpha^{s})}(1-\alpha)^{(m-1)\lambda}.w_{\prime}^{\lambda},\]
und wenn \(\frac{e(\alpha)(\alpha^{r}-\alpha^{s})(1-\alpha)}{(1-\alpha^{r})(1-\alpha^{s})}\), welches wieder eine Einheit ist, durch \(E_{\prime}(\alpha)\) bezeichnet wird, so ist:
\[\EqKey{or-eq-362-8}u_{\prime}^{\lambda}-v_{\prime}^{\lambda}=E_{\prime}(\alpha)(1-\alpha)^{(m-1)\lambda}.w_{\prime}^{\lambda}. \tag{8}\]
Dieß ist eine Gleichung derselben Form als die Gleichung \Go{or-eq-361-1}{(1)}, nur mit dem Unterschiede, daß \(m\) um eine Einheit kleiner ist. Damit nun dieselbe Schlußfolge ebenso wieder für diese Gleichung Statt habe, und diese ebenso eine neue Gleichung derselben Form gewähre, müssen wir nur noch beweisen, daß auch für sie die beiden Bedingungen
\[u_{\prime}=c_{\prime}+(1-\alpha)^{(m-2)\lambda+1}.\varphi_{\prime}, \quad v_{\prime}=c_{\prime}+(1-\alpha)^{(m-2)\lambda+1}.\psi_{\prime},\]
welche den Bedingungen \Go{or-eq-361-2}{(2)} entsprechen, mit erfüllt sind. Zu diesem Zwecke nehme ich die Gleichung \Go{or-eq-362-5}{(5)}, in welcher \(e_{r}(\alpha)t_{r}^{\lambda}=u_{\prime}^{\lambda}\) zu setzen ist, und verwandle sie in eine Congruenz für den Modul \((1-\alpha)^{(m-1)\lambda}\), so wird:
\[\EqKey{or-eq-362-9}c\equiv u_{\prime}^{\lambda}, \mo{(1-\alpha)^{(m-1)\lambda}}. \tag{9}\] \NFolio{K24a}{137}Ich setze nun \(u_{\prime}\) in die Form \(u_{\prime}=a+(1-\alpha)\theta\) (wo \(a\) real und \(\theta\) complex ist), welche jede complexe Zahl annehmen kann, hierdurch wird nach dem binomischen Lehrsatze:
\[u_{\prime}^{\lambda}=a^{\lambda}+\lambda(1-\alpha)a^{\lambda-1}\theta+\lambda\left(\frac{\lambda-1}{2}\right)(1-\alpha)^{2}a^{\lambda-2}\theta^{2}+\ldots+(1-\alpha)^{\lambda}\theta^{\lambda},\]
und wenn man bedenkt, daß die Binomial-Coefficienten den Factor \(\lambda\) enthalten, welcher selbst durch \((1-\alpha)^{\lambda-1}\) theilbar ist, so hat man sogleich
\[u_{\prime}^{\lambda}\equiv a^{\lambda}, \mo{(1-\alpha)^{\lambda}}. \tag{10}\]
Diese Congruenz verbunden mit \Go{or-eq-362-9}{(9)} giebt
\[c\equiv a^{\lambda}, \mo{(1-\alpha)^{\lambda}},\]
oder was dasselbe ist:
\[c\equiv a^{\lambda}, \mo{\lambda(1-\alpha)}, \text{ oder } \frac{c-a^{\lambda}}{\lambda}\equiv 0. \mo{(1-\alpha)}.\]
Die reale ganze Zahl kann aber nicht durch \(1-\alpha\) theilbar sein ohne durch \(\lambda\) theilbar zu sein, darum ist \(\frac{c-a^{\lambda}}{\lambda}\) durch \(\lambda\) theilbar, oder
\[c\equiv a^{\lambda}, \mo{\lambda^{2}}.\]
Wenn nun \(c\) die Eigenschaft hat, einer \(\lambda^{\text{ten}}\) Potenz congruent zu sein für den Modul \(\lambda^{2}\), so ist es auch, wenn eine beliebig hohe Potenz von \(\lambda\), z. B. \(\lambda^{\mu}\), als Modul genommen wird, einer \(\lambda^{\text{ten}}\) Potenz congruent, darum hat man \(c\equiv c_{\prime}^{\lambda} \mo{\lambda^{\mu}}\), für jeden Werth des \(\mu\), also auch
\[c\equiv c_{\prime}^{\lambda}, \mo{(1-\alpha)^{(m-1)\lambda}}.\]
Die Congruenz \Go{or-eq-362-9}{(9)} verwandelt sich daher in folgende
\[u_{\prime}^{\lambda}-c_{\prime}^{\lambda}\equiv 0, \mo{(1-\alpha)^{(m-1)\lambda}}.\]
Von den Factoren des \(u_{\prime}^{\lambda}-c_{\prime}^{\lambda}\) (nämlich \(u_{\prime}-c_{\prime}\), \(\alpha u_{\prime}-c_{\prime}\), \(\alpha^{2}u_{\prime}-c_{\prime}\) etc.) muß nun wieder jeder den Factor \(1-\alpha\) einmal enthalten, einer aber muß ihn \((m-1)\lambda-\lambda+1\) mal enthalten, und weil \(u_{\prime}\) insofern unbestimmt ist, daß man dafür auch \(\alpha^{\varkappa}u_{\prime}\) setzen kann, so kann man als diesen Factor offenbar den ersten \(u_{\prime}-c_{\prime}\) wählen. Man hat also \(u_{\prime}-c_{\prime}\equiv 0 \mo{(1-\alpha)^{(m-2)\lambda+1}}\), oder
\[u_{\prime}=c_{\prime}+(1-\alpha)^{(m-2)\lambda+1}.\varphi_{\prime}. \tag{11}\]
Dasselbe gilt nun offenbar auch für \(v_{\prime}\), so daß ebenso
\[v_{\prime}=c_{\prime}+(1-\alpha)^{(m-2)\lambda+1}.\psi_{\prime}. \tag{12}\] \NFolio{K24a}{138}Es bleiben also auch diese beiden Bedingungen für die neue Gleichung \Go{or-eq-362-8}{(8)} erfüllt. Man kann darum ebenso aus dieser wieder eine neue Gleichung derselben Form, mit den entsprechenden beiden Bedingungen ableiten und so fort, bis man endlich, weil bei jeder solchen Operation \(m\) um eine Einheit abnimmt, dahin gelangt, daß \(m=1\) ist, wo diese Operation nicht weiter fortgesetzt werden kann. Es bleibt also folgende Gleichung übrig, auf deren Erfüllung die Gleichung \Go{or-eq-361-1}{(1)} immer beruht:
\[\EqKey{or-eq-362-13}u^{\lambda}-v^{\lambda}=E(\alpha)(1-\alpha)^{\lambda}.w^{\lambda}. \tag{13}\]
Die Unmöglichkeit dieser Gleichung läßt sich aber sehr einfach dadurch darthun, daß gezeigt wird: \Sp{daß die Form \(u^{\lambda}-v^{\lambda}\), wenn sie überhaupt den Factor \(1-\alpha\) enthält, denselben immer wenigstens \(\lambda+1\) mal enthalten muß}. Ich beweise dieß auf folgende Weise: Zunächst muß jeder der \(\lambda\) Factoren \(u-v\), \(u-\alpha v\), \(u-\alpha^{2}v\)\Sic{232} den Factor \(1-\alpha\) überhaupt enthalten, also namentlich auch \(u-v\). Entwickelt man nun die complexen Zahlen \(u\) und \(v\) nach Potenzen von \(1-\alpha\), wobei nur die ersten beiden Glieder in Betracht kommen, so erhält man
\[u=a+b(1-\alpha)+(1-\alpha)^{2}\varphi, \quad v=a+c(1-\alpha)+(1-\alpha)^{2}\psi,\]
ferner wird \(\alpha^{r}=(1-(1-\alpha))^{r}=1-r(1-\alpha)+(1-\alpha)^{2}.f\), also
\[u-\alpha^{r}v=(b-c+ar)(1-\alpha)+(1-\alpha)^{2}F\]
für alle Werthe \(r=0, 1, 2\ldots\lambda-1\). Für \Sp{einen} dieser Werthe ist aber offenbar auch \(b-c+ar\equiv 0 \mo{\lambda}\), also \(b-c+ar\) durch \(1-\alpha\) theilbar, also \(u-\alpha^{r}v\) durch \((1-\alpha)^{2}\) theilbar. Da nun die übrigen \(\lambda-1\) Factoren jeder einmal den Factor \(1-\alpha\) enthalten, so folgt, daß \(u^{\lambda}-v^{\lambda}\) diesen Factor stets wenigstens \(\lambda+1\) mal enthält, oder daß es durch \((1-\alpha)^{\lambda+1}\) theilbar sein muß. Die Gleichung \Go{or-eq-362-13}{(13)} (in welcher \(w\) keinen Factor \(1-\alpha\) enthält) ist also unmöglich und darum ist auch die Gleichung \Go{or-eq-361-1}{(1)} mit ihren beiden Bedingungen \Go{or-eq-361-2}{(2)} unmöglich zu befriedigen.

Die Gleichung \(x^{\lambda}-y^{\lambda}=z^{\lambda}\), wo \(z\) durch \(\lambda\) theilbar, ist in der Gleichung \Go{or-eq-361-1}{(1)} enthalten, auch finden für dieselbe die beiden Bedingungen \Go{or-eq-361-2}{(2)} mit Statt, darum ist die Gleichung \(x^{\lambda}-y^{\lambda}=z^{\lambda}\) überhaupt unmöglich für alle die Primzahlen \(\lambda\), welche den oben aufgestellten Voraussetzungen (\emph{A.}) und (\emph{B.}) genügen.

\NFolio{K24a}{139}Der Fermatsche Satz ist zwar mehr ein Curiosum als ein Hauptpunkt der Wissenschaft, dessen ungeachtet halte ich diese meine Beweisart für bemerkenswerth, da sich dieselbe von den bisher gebrauchten Methoden darin wesentlich unterscheidet, daß hier nur eine endliche Reihe von Gleichungen abgeleitet wird, welche damit schließt, daß die letzte derselben wegen einer einfachen Congruenz-Bedingung unmöglich ist. Die beiden Voraussetzungen (\emph{A}) und (\emph{B}) aber scheinen mir viel wissenswerther zu sein, als der Fermatsche Satz selbst, und wenn ich mich nicht sehr täusche, oder vielmehr, wenn die Formenanzahl der complexen Zahlen in ihrem Zusammenhange mit den complexen Einheiten die Analogie der quadratischen Formen befolgt, so bilden diese beiden Voraussetzungen wesentlich nur eine, oder es ist stets eine mit der andern zugleich erfüllt. Sollte sich dies bestätigen, so würde also der hier gegebene Beweis des Fermatschen Satzes nur die eine Voraussetzung (\emph{A.}) zu seiner Richtigkeit nöthig haben. Ich neige mich zu der Ansicht hin, daß es wirklich solche Primzahlen \(\lambda\) giebt, deren Formenanzahl durch \(\lambda\) theilbar ist, und ich habe Gründe zu der Vermuthung, daß z. B. die Zahl \(\lambda=37\) zu denselben gehört. Jedenfalls wäre die Ergründung der beiden Voraussetzungen (\emph{A}) und (\emph{B}) und ihres etwaigen Zusammenhanges als Vervollständigung meines Beweises für mich von großem Werth, weshalb ich diese Untersuchung Deiner Aufmerksamkeit dringend empfehle.

Breslau, 11. April 1847.

\ShortRule
Bemerkung von Hrn. \Name{Lejeune Dirichlet} zu vorstehender Mittheilung:

Was die zweite der beiden Voraussetzungen betrifft, welche dem scharfsinnigen Beweise des Hrn. \Name{Kummer} zu Grunde liegen, so läßt sich deren Richtigkeit für jeden besondern Werth von \(\lambda\) mit Hülfe der allgemeinen Theorie der complexen Einheiten prüfen, über welche im Märzbericht von 1846 einige Andeutungen gegeben worden sind und welche in einem der nächsten Hefte des Crelleschen Journals bekannt gemacht werden wird. Nach der erwähnten Theorie läßt sich nämlich für jedes \(\lambda\) der allgemeine Ausdruck aller aus \(\lambda^{\text{ten}}\) Wurzeln der Einheit zusammengesetzten complexen Einheiten aufstellen, und die Bildung \NFolio{K24b}{140}dieses Ausdrucks bietet keine andere Schwierigkeit dar, als die einer mit wachsendem \(\lambda\) rasch an Complication zunehmenden numerischen Rechnung. Ist dieser Ausdruck, der \(\frac{\lambda-3}{2}\) zu unbestimmten Potenzen erhobene Fundamentaleinheiten enthält, bekannt, so läßt sich ohne große Mühe bald entscheiden, ob die in der Voraussetzung (\emph{B}) ausgesprochene Bedingung erfüllt ist, d. h. ob der Ausdruck nur dann nach dem Modul \(\lambda\) einer reellen Zahl congruent werden kann, wenn alle Exponenten durch \(\lambda\) aufgehen.

Die Voraussetzung (\emph{A}) bezieht sich auf eine Theorie, welche mit der der quadratischen Formen die größte Analogie hat. Wie nämlich nicht jede Zahl \(m\), für welche die Congruenz \(\xi^{2}\equiv D \Mod{m}\) möglich ist, immer in der Form \(x^{2}-Dy^{2}\) enthalten ist, sondern im Allgemeinen eine beschränkte Anzahl wesentlich verschiedener quadratischer Formen existirt, durch welche sämmtliche Zahlen \(m\) dargestellt werden können, so finden ähnliche Beziehungen zwischen höheren Congruenzen und ihnen entsprechenden höheren Formen Statt. Betrachtet man z. B. die Congruenz \(\frac{\xi^{\lambda}-1}{\xi-1}\equiv 0 \Mod{m}\), hinsichtlich welcher schon \Name{Euler} die Moduln \(m\), für welche sie möglich ist, vollständig bestimmt hat, so sind auch diese Zahlen \(m\) nicht immer von der Form \(\varphi(\alpha)\varphi(\alpha^{2})\ldots\varphi(\alpha^{\lambda-1})\), wo \(\varphi(\alpha)=x_{0}+\alpha x_{1}+\alpha^{2}x_{2}+\ldots+\alpha^{\lambda-2}x_{\lambda-2}\), und \(x_{0}\), \(x_{1}\ldots x_{\lambda-2}\) unbestimmte ganze Zahlen bezeichnen, aber es existiren immer Formen in endlicher Anzahl, welche wie die vorige in lineare Factoren zerlegt werden können, und mit dieser vereinigt alle Zahlen \(m\) ausdrücken, für welche die Eulersche Congruenz auflösbar ist. Nachdem die Darstellbarkeit aller Einheiten durch \(\frac{\lambda-3}{2}\) Fundamentaleinheiten erkannt worden war, was hier das Analogon von der allgemeinen Lösung der Fermatschen Gleichung \(x^{2}-Dy^{2}=1\) ist, lag der Versuch nahe, die Analogie zwischen den quadratischen und diesen höheren Formen weiter zu verfolgen und namentlich die Anzahl der letztern durch ähnliche Mittel zu bestimmen, durch welche dieselbe Frage in der Theorie der quadratischen Formen früher erledigt worden war. Diese Untersuchung, auf welche sich Hr. \Name{Kummer} im Eingange seiner Mittheilung bezieht, ist denn auch vor etwa drei Jahren mit Hülfe eines neuen Princips, dessen es bei der Ermittelung der \NFolio{K24b}{141}Formenzahl für den \(2\)ten Grad nicht bedurft hatte, glücklich zu Ende und zu einem Resultate geführt worden, welches durch seine Form merkwürdig scheint und so einfach ist, als man es bei einer Frage, die Formen aller Grade umfaßt, nur immer erwarten konnte. Der von mir für die Anzahl der Formen \(\lambda-1^{\text{ten}}\) Grades gefundene Ausdruck, welcher, wie die Analogie mit den quadratischen Formen vorhersehen ließ, die oben erwähnten \(\frac{\lambda-3}{2}\) Fundamentaleinheiten enthält, giebt, sobald diese bekannt sind, das Mittel, durch eine ziemlich einfache numerische Rechnung die Voraussetzung (\emph{A}) zu prüfen. Ob es aber möglich sein werde, aus der Art, wie die Fundamentaleinheiten in den Ausdruck für die Formenzahl eingehn, etwas Allgemeines über den Zusammenhang der beiden Voraussetzungen abzuleiten und die von Hrn. \Name{Kummer} am Ende seines Briefes ausgesprochene Vermuthung zu prüfen, daß die erste Voraussetzung die zweite immer involvire, darüber wage ich für jetzt nicht zu entscheiden. Eine solche Entscheidung wird nur das Ergebniß einer sorgfältigen aus dem eben besprochenen Gesichtspunkt vorzunehmenden Discussion des Ausdrucks für die Formenzahl sein können.

\NFolio{K24c}{305}\Center{14. October. Gesammtsitzung der Akademie.}
Hierauf legte Hr. \Name{Lejeune Dirichlet} folgende von Hrn. \Name{Kummer}, Correspondenten der Akademie, eingegangene Mittheilung vor.

Mein Beweis des \Name{Fermatschen} Satzes, welchen Hr. \Name{Lejeune Dirichlet} der Königlichen Akademie der Wissenschaften mitgetheilt hat, gründet sich auf zwei Voraussetzungen, von denen ich damals noch nicht allgemein entscheiden konnte, für welche Primzahlen sie gelten und für welche nicht. Es fehlte mir hierzu namentlich noch der Ausdruck für die Anzahl der nichtäquivalenten Klassen aller idealen complexen Zahlen, oder ihrer zugehörigen Formen, über welche Hr. \Name{Dirichlet} schon längst eine Abhandlung versprochen hat. Nachdem ich nun seither auf das Erscheinen derselben gewartet hatte, habe ich es unternommen, mit Hülfe einiger von \Name{Dirichlet} mündlich erhaltenen Andeutungen, den verlangten Ausdruck selbst herzuleiten, und es ist mir nicht nur gelungen denselben zu finden, \NFolio{K24c}{306}sondern auch die beiden Voraussetzungen meines Beweises des Fermatschen Satzes aus ihm vollständig zu ergründen. Den Ausdruck für die Anzahl der nicht äquivalenten Klassen idealer complexer Zahlen stelle ich hier nur als Ausgangspunkt auf, und verweise für den Beweis desselben auf die zu erwartende Abhandlung von \Name{Dirichlet}, welchem diese Untersuchung als unbestrittenes Eigenthum angehört; für die daraus zu ziehenden Folgerungen zur Vervollständigung meines Beweises des Fermatschen Satzes aber werde ich mir erlauben die nöthigen Entwickelungen der Akademie der Wissenschaften in der Kürze mitzutheilen.

Es sei \(\lambda\) eine ungerade Primzahl, \(\alpha\) eine imaginäre Wurzel der Gleichung \(\alpha^{\lambda}=1\), \(\beta\) eine primitive Wurzel der Gleichung \(\beta^{\lambda-1}=1\), und \(g\) eine primitive Wurzel der Congruenz \(g^{\lambda-1}\equiv 1, \mo{\lambda}\); die kleinsten positiven Reste, welche \(g\), \(g^{2}\), \(g^{3}\) etc. für den Modul \(\lambda\) lassen, sollen durch \(g_{1}\), \(g_{2}\), \(g_{3}\) etc. bezeichnet werden, auch soll der Kürze wegen \(\frac{\lambda-1}{2}=\mu\) gesetzt werden. Ferner sei
\[\varepsilon_{1}(\alpha), \varepsilon_{2}(\alpha)\ldots\varepsilon_{\mu-1}(\alpha)\]
ein System von Fundamental-Einheiten für die aus \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildeten complexen Zahlen, und \(\Delta\) die Determinente\Sic{233} der Größen:
\[\begin{array}{llll} l\varepsilon_{1}(\alpha), & l\varepsilon_{2}(\alpha), & \ldots & l\varepsilon_{\mu-1}(\alpha) \\ l\varepsilon_{1}(\alpha^{g}), & l\varepsilon_{2}(\alpha^{g}), & \ldots & l\varepsilon_{\mu-1}(\alpha^{g}) \\ \vdots & & & \vdots \\ l\varepsilon_{1}(\alpha^{g^{\mu-2}}), & l\varepsilon_{2}(\alpha^{g^{\mu-2}}), & \ldots & l\varepsilon_{\mu-1}(\alpha^{g^{\mu-2}}). \end{array}\]
Ferner sei
\[e(\alpha)=\sqrt{\frac{(1-\alpha^{g})(1-\alpha^{-g})}{(1-\alpha)(1-\alpha^{-1})}},\]
welches eine ganze complexe Einheit ist, und sei \(D\) die Determinante der Größen:
\[\begin{array}{llll} le(\alpha), & le(\alpha^{g}) & \ldots & le(\alpha^{g^{\mu-2}}) \\ le(\alpha^{g}), & le(\alpha^{g^{2}}) & \ldots & le(\alpha^{g^{\mu-1}}) \\ \vdots & & & \vdots \\ le(\alpha^{g^{\mu-2}}), & le(\alpha^{g^{\mu-1}}) & \ldots & le(\alpha^{g^{2\mu-4}}). \end{array}\] \NFolio{K24c}{307}Ferner sei
\[\varphi(\beta)=1+g_{1}\beta+g_{2}\beta^{2}+g_{3}\beta^{3}+\ldots+g_{\lambda-2}\beta^{\lambda-2}\]
und
\[P=\varphi(\beta).\varphi(\beta^{3})\varphi(\beta^{5})\ldots\varphi(\beta^{\lambda-2}).\]
Endlich bezeichne noch \(H\) die Anzahl der nichtäquivalenten Klassen aller idealen complexen Zahlen: so ist
\[H=\frac{P}{(2\lambda)^{\mu-1}}.\frac{D}{\Delta}\]
und es ist sowohl \(\frac{P}{(2\lambda)^{\mu-1}}\), als auch \(\frac{D}{\Delta}\) jedes für sich gleich einer ganzen Zahl.\Fn{Ich habe nicht allein diese Klassenzahl, sondern auch die entsprechenden für alle nicht aus den einfachen Wurzeln der Gleichung \(\alpha^{\lambda}=1\), sondern aus den Perioden derselben gebildeten complexen Zahlen vollständig gefunden, und daraus bewiesen, daß der Factor \(\frac{D}{\Delta}\) für sich genau die Anzahl der nicht äquivalenten Klassen aller aus den zweigliedrigen Perioden \(\alpha+\alpha^{-1}\), \(\alpha^{2}+\alpha^{-2}\) etc. gebildeten complexen Zahlen ausdrückt, also auch stets eine ganze Zahl ist.}

Da nun die erste der beiden Voraussetzungen, auf welche ich meinen Beweis des Fermatschen Satzes gegründet habe, die war, \Sp{daß die Anzahl der nichtäquivalenten Klassen aller idealen complexen Zahlen}, d. i. \(H\), \Sp{nicht durch \(\lambda\) theilbar sein soll}, so werde ich die beiden Factoren, aus welchen \(H\) besteht besonders untersuchen, indem ich mit dem ersten \(\frac{P}{(2\lambda)^{\mu-1}}\) anfange. Aus
\[\varphi(\beta)=1+g_{1}\beta+g_{2}\beta^{2}+\ldots+g_{\lambda-2}\beta^{\lambda-2}\]
folgt
\[\begin{aligned} (g\beta-1)\varphi(\beta)= & gg_{\lambda-2}-1+(gg_{\lambda-1}-g_{1})\beta+(gg_{1}-g_{2})\beta^{2} \\ & +g\Sic{234}g_{\lambda-3}-g_{\lambda-2})\beta^{\lambda-2} \end{aligned}\]
und es sind nun, wie klar ist, die Coefficienten aller einzelnen Glieder durch \(\lambda\) theilbar, setzt man also
\[gg_{k-1}-g_{k}=\lambda b_{k}\] \NFolio{K24c}{308}und
\[b_{0}+b_{1}\beta+b_{2}\beta^{2}+\ldots+b_{\lambda-2}\beta^{\lambda-2}=\psi(\beta),\]
so hat man
\[(g\beta-1)\varphi(\beta)=\lambda\psi(\beta),\]
also auch
\[(g^{\mu}+1)P=\lambda^{\mu}\psi(\beta)\psi(\beta^{3})\psi(\beta^{5})\ldots\psi(\beta^{\lambda-2}).\]
\(g^{\mu}+1\), da \(\mu=\frac{\lambda-1}{2}\), ist bekanntlich durch \(\lambda\) theilbar, man kann also setzen \(g^{\mu}+1=\lambda G\) und hat sodann
\[\frac{GP}{\lambda^{\mu-1}}=\psi(\beta)\psi(\beta^{3})\psi(\beta^{5})\ldots\psi(\beta^{\lambda-2})\]
auch kann man immer die primitive Wurzel \(g\) so wählen, daß \(g^{\mu}+1\) nicht durch \(\lambda^{2}\) theilbar ist, daß also \(G\) nicht weiter durch \(\lambda\) theilbar ist. Es kann also \(\frac{P}{(2\lambda)^{\mu-1}}\) nur dann durch \(\lambda\) theilbar sein, wenn \(\psi(\beta)\psi(\beta^{3})\ldots\psi(\beta^{\lambda-2})\) durch \(\lambda\) theilbar ist, und umgekehrt. Nun ist aber offenbar, wenn man anstatt der primitiven Gleichungswurzel \(\beta\) der Gleichung \(\beta^{\lambda-1}=1\), die primitive Congruenzwurzel \(g\) der Congruenz \(g^{\lambda-1}\equiv 1, \mo{\lambda}\), setzt
\[\psi(\beta)\psi(\beta^{3})\ldots\psi(\beta^{\lambda-2})\equiv\psi(g)\psi(g^{3})\ldots\psi(g^{\lambda-2}) \mo{\lambda}.\]
also die Bedingung, \(\frac{P}{(2\lambda)^{\mu-1}}\) theilbar durch \(\lambda\), ist identisch mit der, daß einer der Factoren des Productes \(\psi(g).\psi(g^{3})\ldots\psi(g^{\lambda-2})\) durch \(\lambda\) theilbar ist, also
\[b_{0}+b_{1}g^{2n-1}+b_{2}g^{2(2n-1)}+\ldots+b_{\lambda-2}g^{(\lambda-2)(2n-1)}\equiv 0, \mo{\lambda}.\]
für irgend einen der Werthe \(n=1,\penalty300  2,\penalty300  3,\penalty300  \ldots\mu\), welche Congruenz, wenn sie durch \(g^{2n-1}\) dividirt wird, und wenn die Exponenten des \(g\) zum Theil zu Indices gemacht werden, auch so geschrieben werden kann.
\[b_{0}g_{\lambda-2}^{2n-1}+b_{1}+b_{2}g_{1}^{2n-1}+b_{3}g_{2}^{2n-1}+\ldots+b_{\lambda-2}g_{\lambda-3}^{2n-1}\equiv 0, \mo{\lambda}.\]
Aus der Definition der Coefficienten \(\lambda b_{k}=gg_{k-1}-g_{k}\) folgt nun aber unmittelbar, daß erstens \(b_{k}=0\) ist, für alle Werthe des \(g_{k-1}\), welche zwischen \(0\) und \(\frac{\lambda}{g}\) liegen, ferner \(b_{k}=1\), für alle \NFolio{K24c}{309}Werthe des \(g_{k-1}\), welche zwischen \(\frac{\lambda}{g}\) und \(\frac{2\lambda}{g}\) liegen, oder allgemein \(b_{k}=s\), für alle Werthe des \(g_{k-1}\), welche zwischen \(\frac{s\lambda}{g}\) und \(\frac{(s+1)\lambda}{g}\) liegen. Bezeichnet nnn\Sic{235} \(t_{s}\) die größte in \(\frac{s\lambda}{g}\) enthaltene ganze Zahl, so kann man, diejenigen Glieder zusammenfassend, für welche die Coefficienten \(b_{k}\) gleiche Werthe haben, die obige Congruenz folgendermaßen darstellen:
\[\begin{aligned} & +1((t_{1}+1)^{2n-1}+(t_{1}+2)^{2n-1}+\ldots+t_{2}^{2n-1}) \\ & +2((t_{2}+1)^{2n-1}+(t_{2}+2)^{2n-1}+\ldots+t_{3}^{2n-1}) \\ & \vdots \\ & +(g-1)((t_{g-1}+1)^{2n-1}+(t_{g-1}+2)^{2n-1}+\ldots \\ & +(\lambda-1)^{2n-1})\equiv 0, \mo{\lambda}. \end{aligned}\]

Ich mache jetzt von folgender bekannten ganzen rationalen Function Gebrauch:
\[X(x)=\frac{x^{2n}}{\Pi_{2n}}-\frac{x^{2n-1}}{2\Pi_{2n-1}\Pi_{1}}+\frac{B_{1}x^{2n-2}}{\Pi_{2n-2}\Pi_{2}}-\ldots\Sic{236}\frac{(-1)^{n}B_{n-1}x^{2}}{\Pi_{2}\Pi_{2n-2}}\]
in welcher \(B_{1}\), \(B_{2}\ldots B_{n-1}\) die Bernouillischen Zahlen sind und \(\Pi r=1.2.3\ldots r\). Diese Function \(X(x)\) stellt, wenn \(x\) eine ganze Zahl ist, die Summe der Reihe \(1^{2n-1}+2^{2n-1}+3^{2n-1}+\ldots+(x-1)^{2n-1}\) dar, dividirt durch \(\Pi_{2n-1}\), darum läßt sich vermittelst derselben die obige Congruenz folgendermaßen darstellen:
\[X(t_{1}+1)+X(t_{2}+1)+\ldots+X(t_{g-1}+1)\equiv 0, \mo{\lambda}.\]
Da \(t_{s}\) die in \(\frac{s\lambda}{g}\) enthaltene größte ganze Zahl ist, so kann man setzen
\[t_{s}=\frac{s\lambda-r_{s}}{g}\]
wo \(r_{s}\) positiv und kleiner als \(g\) ist. Hierdnrch\Sic{237} erhält man
\[\begin{gathered} X\left(\frac{\lambda-r_{1}+g}{g}\right)+X\left(\frac{2\lambda-r_{2}+g}{g}\right) \\ +\ldots+X\left(\frac{(g-1)\lambda-r_{g-1}+g}{g}\right)\equiv 0. \end{gathered}\] \NFolio{K24c}{310}Läßt man jetzt die Vielfachen von \(\lambda\) weg, und bemerkt, daß \(r_{1}\), \(r_{2}\), \(\ldots\) \(r_{g-1}\), wenn auch in anderer Ordnung, mit den Zahlen \(1\), \(2\), \(3\), \(\ldots\) \(g-1\) zusammenfallen, so hat man
\[X\left(\frac{1}{g}\right)+X\left(\frac{2}{g}\right)+\ldots+X\left(\frac{g-1}{g}\right)\equiv 0, \mo{\lambda},\]
welche Congruenz zwar Brüche enthält, die aber, weil der Modul \(\lambda\) in keinem der Nenner vorkommt, sogleich auf ganze Zahlen gebracht werden können und darum nicht stören. Die Function \(X(x)\) hat unter anderen merkwürdigen Eigenschaften auch die, daß sie sich in folgende unendliche Reihe entwickeln läßt:
\[\begin{gathered} X(x)=\frac{(-1)^{n}B_{n}}{\Pi_{2n}}-\frac{(-1)^{n}.2}{(2\pi)^{2n}}\left(\frac{\cos 2x\pi}{1^{2n}}+\frac{\cos 4x\pi}{2^{2n}}\right. \\ \left.+\frac{\cos 6x\pi}{3^{2n}}+\ldots\right) \end{gathered}\]
gültig in den Grenzen \(x=0\) bis \(x=1\). Setzt man in diesem Ausdrucke nach einander \(x=0\), \(\frac{1}{g}\), \(\frac{2}{g}\), \(\ldots\) \(\frac{g-1}{g}\) und addirt, wobei zu bemerhen\Sic{238} ist, daß \(X(0)=0\), so wird im allgemeinen
\[1+\cos\frac{2k\pi}{g}+\cos\frac{4k\pi}{g}+\ldots+\cos\frac{2(g-1)k\pi}{g}=0,\]
nur wenn \(k\) ein Vielfaches von \(g\) ist, wird diese Summe nicht gleich Null, sondern gleich \(g\), darum wird
\[\begin{gathered} X\left(\frac{1}{g}\right)+X\left(\frac{2}{g}\right)+\ldots+X\left(\frac{g-1}{g}\right)=\frac{(-1)^{n}gB_{n}}{\Pi_{2n}} \\ -\frac{(-1)^{n}2g}{(2\pi)^{n}}\Sic{239}\left(\frac{1}{g^{2n}}+\frac{1}{(2g)^{2n}}+\frac{1}{(3g)^{2n}}+\ldots\text{in inf.}\right) \end{gathered}\]
es ist aber bekanntlich
\[1+\frac{1}{2^{2n}}+\frac{1}{3^{2n}}+\ldots\text{in inf.}=\frac{(2\pi)^{2n}B_{n}}{2\Pi_{2n}},\]
darum wird
\NFolio{K24c}{311}\[\begin{gathered} X\left(\frac{1}{g}\right)+X\left(\frac{2}{g}\right)+\ldots+X\left(\frac{g-1}{g}\right)=\frac{(-1)^{n}gB_{n}}{\Pi_{2n}} \\ -\frac{(-1)^{n}gB_{n}}{g^{2n}\Pi_{2n}} \end{gathered}\]
also
\[X\left(\frac{1}{g}\right)+X\left(\frac{2}{g}\right)+\ldots+X\left(\frac{g-1}{g}\right)=\frac{(-1)^{n}(g^{2n}-1)B_{n}}{g^{2n-1}\Pi_{2n}}.\]
Die Congruenz also, von deren Erfüllung oder Nichterfüllung es abhängt, ob der erste Factor der Klassenanzahl, nämlich \(\frac{P}{(2\lambda)^{\mu-1}}\), durch \(\lambda\) theilbar ist, oder nicht, hat nun folgende Gestalt angenommen:
\[\frac{(g^{2n}-1)B_{n}}{g^{2n-1}\Pi_{2n}}\equiv 0, \mo{\lambda}.\]
Der Nenner, als nicht durch \(\lambda\) theilbar, kann sogleich wegfallen, außerdem ist aber auch \(g^{2n}-1\) nicht dusch\Sic{240} \(\lambda\) theilbar für die Werthe \(n=1,\penalty300  2,\penalty300  3,\penalty300  \ldots\mu-1\), für diese also geht die Bedingungs-Congruenz einfach in
\[B_{n}\equiv 0, \mo{\lambda},\]
über. Was den Fall \(n=\mu\) betrifft, so enthält für diesen \(g^{2n}-1\) den Factor \(\lambda\), und zwar nur einmal, weil \(g^{\mu}+1\) ihn nur einmal enthält, aber dafür hat auch \(B_{\mu}\) den Factor \(2\mu+1=\lambda\) im Nenner, wie aus den bekannten Bildungsgesetzen der Bernouillischen Zahlen hervorgeht. Nach Weghebung dieses Factors aus dem Zähler und Nenner sieht man, daß für den Fall \(n=\mu\) die obige Bedingungs-Congruenz niemals erfüllt ist. Wir haben also als Resultat folgenden Satz:

Der erste Factor \(\frac{P}{(2\lambda)^{\mu-1}}\) der Klassenanzahl \(H\) ist theilbar durch \(\lambda\), wenn \(\lambda\) eine solche Primzahl ist, welche als Factor des Zählers einer der ersten \(\frac{\lambda-3}{2}\) Bernouillischen Zahlen vorkommt, für alle übrigen Primzahlen \(\lambda\) ist dieser Factor nicht durch \(\lambda\) theilbar.

Es ist nun für den zweiten Factor der Klassenzahl, nämlich \(\frac{D}{\Delta}\), die Untersuchnng\Sic{241} zu führen, unter welchen Bedingungen \NFolio{K24c}{312}derselbe durch \(\lambda\) theilbar ist, und unter welchen nicht. Hierzu ist glücklicherweise die Kenntniß der in jedem besonderen Falle nur mit äußerster Mühe zu ermittelnden, in \(\Delta\) enthaltenen, Fundamental-Einheiten nicht nöthig, sondern nur die Definition derselben. Hat man ein System von \(\mu-1\) \Sp{unabhängigen} Einheiten, welche aber im allgemeinen nicht die Fundamental-Einheiten selbst sind, so erhält man aus ihnen alle Einheiten, indem man diese zu Potenzen erhebt, deren Exponenten auch rationale Brüche sein können, und mit einander multiplicirt. Ein solches System unabhängiger Einheiten ist aber das obige
\[e(\alpha), e(\alpha^{g})\ldots e(\alpha^{g^{\mu-2}}).\]
Setzt man nun
\[\begin{aligned} \varepsilon_{1}(\alpha) &= e(\alpha)^{r_{1}^{1}}.e(\alpha^{g})^{r_{2}^{1}}\ldots e(\alpha^{g^{\mu-2}})^{r_{\mu-1}^{1}} \\ \varepsilon_{2}(\alpha) &= e(\alpha)^{r_{1}^{2}}.e(\alpha^{g})^{r_{2}^{2}}\ldots e(\alpha^{g^{\mu-2}})^{r_{\mu-1}^{2}} \\ \vdots & \\ \varepsilon_{\mu-1}(\alpha) &= e(\alpha)^{r_{1}^{\mu-1}}.e(\alpha^{g})^{r_{2}^{\mu-1}}\ldots e(\alpha^{g^{\mu-2}})^{r_{\mu-1}^{\mu-1}}, \end{aligned}\]
wo die mit zwei Indices versehenen gebrochenen Potenzexponenten \(r_{h}^{k}\) so zu nehmen sind, daß \(\varepsilon_{1}(\alpha)\), \(\varepsilon_{2}(\alpha)\ldots\varepsilon_{\mu-1}(\alpha)\) wirklich zn\Sic{242} \Sp{ganzen} complexen Einheiten werden, so sind diese Einheiten Fundamental-Einheiten, wenn die Determinante der gebrochenen Exponenten, nämlich \(\sum\pm r_{1}^{1}r_{2}^{2}\ldots r_{\mu-1}^{\mu-1}\), den möglichst kleinsten Werth hat, aber nicht gleich Null ist. Es mögen nun wirklich die Exponenten \(r_{h}^{k}\) dieser Bedingung gemäß bestimmt werden, so daß \(\varepsilon_{1}(\alpha)\), \(\varepsilon_{2}(\alpha)\ldots\varepsilon_{\mu-1}(\alpha)\) wirkliche Fundamental-Einheiten sind, so hat man, wenn die Logarithmen genommen werden,
\[l\varepsilon_{k}(\alpha)=r_{1}^{k}le(\alpha)+r_{2}^{k}le(\alpha^{g})+\ldots+r_{\mu-1}^{k}le(\alpha^{g^{\mu-2}})\]
und es ist nun nach einem bekannten Satze über Determinanten
\[\Delta=D.\sum\pm r_{1}^{1}r_{2}^{2}\ldots r_{\mu-1}^{\mu-1}\] \NFolio{K24c}{313}also
\[\frac{D}{\Delta}=\frac{1}{\sum\pm r_{1}^{1}r_{2}^{2}\ldots r_{\mu-1}^{\mu-1}}\]
Bringt man nun die rationalen Brüche \(r_{1}^{k}\), \(r_{2}^{k}\), \(\ldots\) \(r_{\mu\mu 1}^{k}\Sic{243}\), welche als Exponenten in einer Fundamental-Einheit \(\varepsilon_{k}(\alpha)\) vorkommen, unter einer\Sic{244} gemeinschaftlichen, und zwar den möglichst kleinsten Nenner, welcher \(n_{k}\) sei, so kann man allgemein setzen
\[r_{h}^{k}=\frac{m_{h}^{k}}{n_{k}}\]
wo \(m_{h}^{k}\) und \(n_{k}\) ganze Zahlen sind, von der Art, daß \(n_{k}\) nicht mit allen Zahlen \(m_{1}^{k}\), \(m_{2}^{k}\ldots m_{\mu-1}^{k}\) einen gemeinschaftlichen Factor habe. Hierdurch wird
\[\frac{D}{\Delta}=\frac{n_{1}n_{2}\ldots n_{\mu-1}}{\sum\pm m_{1}^{1}m_{2}^{2}\ldots m_{\mu-1}^{\mu-1}}.\]
Es kann also \(\frac{D}{\Delta}\) den Factor \(\lambda\) nur dann enthalten, wenn eine der Zahlen \(n_{1}\), \(n_{2}\ldots n_{\mu-1}\) durch \(\lambda\) theilbar ist, also nur dann, wenn eine Gleichung von folgender Form Statt hat:
\[\varepsilon(\alpha)^{n}=e(\alpha)^{m_{1}}.e(\alpha^{g})^{m_{2}}\ldots e(\alpha^{g^{\mu-1}}\Sic{245})^{m_{\mu-1}}\]
in welcher \(n\) durch \(\lambda\) theilbar ist, aber \(m_{1}\), \(m_{2}\), \(\ldots\) \(m_{\mu-1}\) nicht alle durch \(\lambda\) theilbar sind. Nun ist aber jede \(\lambda^{\text{te}}\) Potenz einer ganzen complexen Zahl immer einer realen ganzen Zahl congruent, für den Modul \(\lambda\), also auch \(\varepsilon^{n}(\alpha)\equiv c, \mo{\lambda}\), wo \(c\) eine reale ganze Zahl bedeutet, also es muß sein
\[e(\alpha)^{m_{1}}.e(\alpha^{g})^{m_{2}}\ldots e(\alpha^{g^{\mu-2}})^{m_{\mu-1}}\equiv c, \mo{\lambda},\]
wenn \(\frac{D}{\Delta}\) den Factor \(\lambda\) enthalten soll, wo \(m_{1}\), \(m_{2}\ldots m_{\mu-1}\) nicht alle durch \(\lambda\) theilbar sind. Um nun die Bedingung zu erforschen unter welcher eine solche Congruenz Statt haben kann, mache ich daraus die Gleichung
\NFolio{K24c}{314}\[e(\alpha)^{m_{1}}.e(\alpha^{g})^{m_{2}}\ldots e(\alpha^{g^{\mu-2}})^{m_{\mu-1}}=c+\lambda\varphi(\alpha),\]
welche nach bekannten Principien die für jeden Werth der Variabeln \(x\) geltende Gleichung nach sich zieht:
\[\begin{gathered} e(x)^{m_{1}}.e(x^{g})^{m_{2}}\ldots e(x^{g^{\mu-2}})^{m_{\mu-1}}=c+\lambda\varphi(x) \\ +(1+x+x^{2}+\ldots+x^{\lambda-1})\psi(x). \end{gathered}\]
Ich nehme auf beiden Seiten die Differenzialquotienten der Logarithmen, wobei \(\frac{de(x)}{dx}\) durch \(e'(x)\) bezeichnet wird, multiplicire mit \(x\), und gebe sodann dem \(x\) seinen besonderen Werth \(x=\alpha\) zurück, so wird
\[\begin{gathered} m_{1}\frac{\alpha e'(\alpha)}{e(\alpha)}+m_{2}g\frac{\alpha^{g}e'(\alpha^{g})}{e(\alpha^{g})}+\ldots+m_{\mu-1}g^{\mu-2}\frac{\alpha^{g^{\mu-2}}e'(\alpha^{g^{\mu-2}})}{e(\alpha^{g^{\mu-2}})} \\ =\frac{\lambda\alpha\varphi'(\alpha)+(\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1})\psi(\alpha)}{c+\lambda\varphi(\alpha)}. \end{gathered}\]
Diese Gleichung enthält nur complexe Einheiten in den Nennern, also wesentlich nur ganze complexe Zahlen. Ich verwandle dieselbe wieder in eine Congruenz für den Modul \(\lambda\), indem ich die Vielfachen von \(\lambda\) weglasse. Dabei setze ich die complexe Zahl \(\psi(\alpha)\) in die Form \(a+(1-\alpha)f(\alpha)\), wo \(a\) eine reale ganze Zahl ist, und bemerke, daß \((1-\alpha)(\alpha+2\alpha^{2}+\ldots+(\lambda-1)\alpha^{\lambda-1})=-\Sic{246}\) ist. Endlich bestimme ich noch die ganze Zahl \(M\) so, daß \(2cM\equiv a, \mo{\lambda}\), ist und setze der Kürze wegen \(\frac{2\alpha e'(\alpha)}{e(\alpha)}=F(\alpha)\), so ist
\[\begin{gathered} m_{1}F(\alpha)+m_{2}gF(\alpha^{g})+\ldots+m_{\mu-1}g^{\mu-2}F(\alpha^{g^{\mu-2}}) \\ \equiv M(\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1}). \end{gathered}\]
Ich entwickele jetzt die complexe ganze Zahl
\[F(\alpha)=\frac{2\alpha e'(\alpha)}{e(\alpha)}=\frac{1+\alpha}{1-\alpha}-\frac{g(1+\alpha^{g})}{1-\alpha^{g}}.\] \NFolio{K24c}{315}Aus
\[(1-\alpha)(\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1})=-\lambda\]
folgt
\[\frac{1}{1-\alpha}=\frac{-(\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1})}{\lambda}\]
und wenn mit \(1+\alpha\) multiplicirt wird:
\[\frac{1+\alpha}{1-\alpha}=\frac{-(\lambda+2\alpha+4\alpha^{2}+6\alpha^{3}+\ldots+2(\lambda-1)\alpha^{\lambda-1})}{\lambda},\]
welches anders geordnet auch so dargestellt werden kann:
\[\frac{1+\alpha}{1-\alpha}=\frac{-(\lambda+2\alpha+2g_{1}\alpha^{g}+2g_{2}\alpha^{g^{2}}+\ldots+2g_{\lambda-2}\alpha^{g^{\lambda-1}})}{\lambda}\Sic{247}\]
Wird noch \(\alpha\) in \(\alpha^{g}\) verwandelt und mit \(g\) multiplicirt, so ist auch
\[\frac{g(1+\alpha^{g})}{1-a^{g}}\Sic{248}=\frac{-(g\lambda+2gg_{\lambda-2}\alpha+2g\alpha^{g}+\ldots+2gg_{\lambda-3}\alpha^{g^{\lambda-2}})}{\lambda}\]
und wenn diese Gleichung von der vorhergehenden subtrahirt wird, so hat man
\[\begin{gathered} F(\alpha)=g-1+\frac{2(gg_{\lambda-2}-1)}{\lambda}\alpha+\frac{2(g-g_{1})}{\lambda}\alpha^{g} \\ +\ldots+\frac{2(gg_{\lambda-3}-g_{\lambda-2})}{\lambda}\alpha^{g^{\lambda-2}} \end{gathered}\]
Dieselben Coefficienten sind aber schon in dem ersten Theile unserer Untersuchung vorgekommen; werden daher auch dieselben Zeichen für sie angewendet, so ist
\[F(\alpha)=g-1+2b_{0}\alpha+2b_{1}\alpha^{g}+2b_{2}\alpha^{g^{2}}+\ldots+2b_{\lambda-2}\alpha^{g^{\lambda-2}}\]
wo \(b_{0}\), \(b_{1}\), \(b_{2}\), \(\ldots\) \(b_{\lambda-2}\) dieselben Coefficienten sind, welche schon oben bei dem ersten Theile der Untersuchung vorgekommen sind, und welche durch die Gleichung \(\lambda b_{k}=gg_{k-1}-g_{k}\) bestimmt sind. Wird noch \(2b_{k}+1-g=c_{k}\) gesetzt und bemerkt, daß
\[c_{k+\mu}=-c_{k}\] \NFolio{K24c}{316}ist, so nimmt die Entwickelung des \(F(\alpha)\) folgende Form an:
\[F(\alpha)=c(\alpha-\alpha^{-1})+c_{1}(\alpha^{g}-\alpha^{-g})+\ldots+c_{\mu-1}(\alpha^{g^{\mu-1}}-\alpha^{-g^{\mu-1}}).\]
Wird nun diese Entwickelung in der gefundenen Congruenz substituirt, so erhält man aus der Vergleichung der Coefficienten der einzelnen Glieder folgende \(\mu\) Congruenzen
\[\begin{aligned} m_{1}c-m_{2}gc_{\mu-1}-m_{3}g^{2}c_{\mu-2}-\ldots-m_{\mu-1}g^{\mu-2}c_{2} &\equiv M. \\ m_{1}c_{1}+m_{2}gc-m_{3}g^{2}c_{\mu-1}-\ldots-m_{\mu-1}g^{\mu-2}c_{3} &\equiv gM \\ \vdots \quad \vdots & \\ m_{1}c_{\mu-1}+m_{2}gc_{\mu-2}+m_{3}g^{2}c_{\mu-3}+\ldots+m_{\mu-1}g^{\mu-2}c_{1} &\equiv g^{\mu-1}M. \end{aligned}\]
Um \(M\) zu eliminiren multiplicire ich diese Congruenzen der Reihe nach mit \(1\), \(g^{2n-1}\), \(g^{2(2n-1)}\), \(\ldots\) \(g^{(\mu-1)(2n-1)}\) und addire, so wird \(1+g^{2n}+g^{4n}+\ldots+g^{2(\mu-1)n}\equiv 0 \mo{\lambda}\), für jeden der Werthe \(n=1,\penalty300  2,\penalty300  3,\penalty300  \ldots\mu-1\), die rechte Seite der Congruenz verschwindet also, die linke aber zerfällt von selbst in das Product zweier Factoren, und es wird
\[\begin{gathered} (m_{1}+m_{2}g^{2n}+m_{3}g^{4n}+\ldots+m_{\mu-1}g^{2(\mu-2)n})(c+c_{1}g^{2n-1} \\ +c_{2}g^{2(2n-1)}+\ldots+c_{\mu-1}g^{(\mu-1)(2n-1)})\equiv 0 \end{gathered}\]
als die Bedingung, welche für alle Werthe \(n=1, 2, \ldots\mu-1\) erfüllt sein muß, damit \(\frac{D}{\Delta}\) den Factor \(\lambda\) enthalten könne. Wenn nun der Factor \(c+c_{1}g^{2n-1}+\ldots+c_{\mu-1}g^{(\mu-1)(2n-1)}\) für keinen dieser Werthe des \(n\) durch \(\lambda\) theilbar ist, so muß der andere Factor für alle diese Werthe congruent Null sein, es muß also folgendes System von Congruenzen Statt haben:
\[\begin{aligned} m_{1}+m_{2}g^{2}+m_{3}g^{4}+\ldots+m_{\mu-1}g^{2(\mu-2)} &\equiv 0 \\ m_{1}+m_{2}g^{4}+m_{3}g^{8}+\ldots+m_{\mu-1}g^{4(\mu-2)} &\equiv 0 \\ \vdots \quad \vdots & \\ m_{1}+m_{2}g^{2(\mu-1)}+m_{3}g^{4(\mu-1)}+\ldots+m_{\mu-1}g^{(\mu-2)(\mu-1)}\Sic{249} &\equiv 0. \end{aligned}\]
Die Determinante dieses Systems linearer Congruenzen ist \Sp{nicht} congruent Null, denn sie ist bekanntlich gleich \((1-g^{2})(1-g^{4})\ldots(1-g^{2(\mu-2)})\), darum müssen alle Größen \(m_{1}\), \(m_{2}\), \(\ldots\) \(m_{\mu-1}\) einzeln congruent Null sein, welches gegen die Voraussetzung ist. Es muß also nothwendig der andere Factor der Congruenz für irgend einen der Werthe \(n=1,\penalty300  2,\penalty300  3,\penalty300  \ldots\mu-1\) congruent Null sein, wenn \(\frac{D}{\Delta}\) durch \(\lambda\) theilbar sein soll, also
\NFolio{K24c}{317}\[c+c_{1}g^{2n-1}+c_{2}g^{2(2n-1)}+\ldots+c_{\mu-1}g^{(\mu-1)(2n-1)}\equiv 0 \mo{\lambda}.\]
Vermöge der Gleichung \(c_{k+\mu}=-c_{k}\) und der Congruenz \(g^{\mu}\equiv -1, \mo{\lambda}\), kann man auch die Anzahl der Glieder verdoppeln, so daß
\[c+c_{1}g^{2n-1}+c_{2}g^{2(2n-1)}+\ldots+c_{\lambda-2}g^{(\lambda-2)(2n-1)}\equiv 0\]
als die Congruenz genommen werden kann, welche nothwendig erfüllt werden muß, wenn \(\frac{D}{\Delta}\) durch \(\lambda\) theilbar sein soll. Wird zu dieser die Congruenz
\[(g-1)(1+g^{2n-1}+g^{2(2n-1)}+\ldots+g^{(\lambda-2)(2n-1)})\equiv 0\]
hinzu addirt und für \(c_{k}+g-1\) das Zeichen \(2b_{k}\) zurückgesetzt, so hat man endlich
\[b_{0}+b_{1}g^{2n-1}+b_{2}g^{2(2n-1)}+\ldots+b_{\lambda-2}g^{(\lambda-2)(2n-1)}\equiv 0\]
und dieß ist die schon oben vollständig untersuchte Congruenz, welche, wie gezeigt worden ist, nur dann Statt hat, wenn \(\lambda\) eine Primzahl ist, welche als Factor des Zählers einer der ersten \(\frac{\lambda-3}{2}\) Bernouillischen Zahlen vorkommt. \Sp{Es kann also der zweite Factor \(\frac{D}{\Delta}\) der Formenzahl \(H\) nur dann durch \(\lambda\) theilbar sein, wenn auch der erste \(\frac{P}{(2\lambda)^{\mu-1}}\) durch \(\lambda\) theilbar ist.} Wir fassen nun das gefundene Resultat in folgenden Lehrsatz zusammen:

Die Anzahl aller nicht äquivalenten Klassen der ans\Sic{250} \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildeten idealen complexen Zahlen ist durch \(\lambda\) theilbar, wenn \(\lambda\) in dem Zähler einer der ersten \(\frac{\lambda-3}{2}\) Bernouillischen Zahlen als Factor vorkommt; dagegen für alle anderen Primzahlen \(\lambda\) ist diese Klassenanzahl nicht durch \(\lambda\) theilbar.

Es ist somit die erste der beiden Voraussetzungen, auf welchen mein Beweis des Fermatschen Satzes beruht, vollständig ergründet, und ich wende mich nun zu der zweiten Voraussetzung, nämlich \Sp{daß keine Einheit einer realen ganzen} \NFolio{K24c}{318}\Sp{Zahl congruent sein soll, für den Modul \(\lambda\), ohne eine \(\lambda^{\text{te}}\) Potenz einer anderen Einheit zu sein.}

Es sei
\[E(\alpha)=\pm\alpha^{k}e(\alpha)^{\frac{m_{1}}{n}}.e(\alpha^{g})^{\frac{m_{2}}{n}}\ldots e(\alpha^{g^{\mu-2}})^{\frac{m_{\mu-1}}{n}},\]
welche Form alle möglichen Einheiten umfaßt. Die Bedingung \(E(\alpha)\equiv c, \mo{\lambda}\), giebt zunächst \(E(\alpha^{-1})\equiv c\), also auch \(E(\alpha^{-1})\equiv E(\alpha)\), woraus \(\alpha^{-k}\equiv\alpha^{k}\) folgt: es muß darum zunächst \(k=0\) sein, und wenn zur \(n^{\text{ten}}\) Potenz erhoben wird, hat man:
\[E(\alpha)^{n}=\pm e(\alpha)^{m_{1}}e(\alpha^{g})^{m_{2}}\ldots e(\alpha^{g^{\mu-2}})^{m_{\mu-1}}\]
und weil \(E(\alpha)\equiv c\) ist:
\[c^{n}\equiv\pm e(\alpha)^{m_{1}}.e(\alpha^{g})^{m_{2}}\ldots e(\alpha^{g^{\mu-2}})^{m_{\mu-1}}, \mo{\lambda}.\]
Wenn nun \(\lambda\) eine Primzahl ist, welche in den Zählern der ersten \(\frac{\lambda-3}{2}\) Bernouillischen Zahlen als Factor nicht vorkommt, so kann, wie wir oben bewiesen haben, eine solche Congruenz nicht bestehen, ohne daß \(m_{1}\), \(m_{2}\ldots m_{\mu-1}\) alle durch \(\lambda\) theilbar sind. In diesem Falle ist darum \(E^{n}(\alpha)\) gleich einer \(\lambda^{\text{ten}}\) Potenz einer Einheit, und \(n\) nicht theilbar durch \(\lambda\), weil der Nenner \(n\) nicht mit allen Zählern \(m_{1}\), \(m_{2}\), \(\ldots\) \(m_{\mu-1}\) einen gemeinschaftlichen Factor haben soll. Wenn aber \(E^{n}(\alpha)\) gleich einer \(\lambda^{\text{ten}}\) Potenz ist, und \(n\) nicht durch \(\lambda\) theilbar, so wird leicht geschlossen, daß auch \(E(\alpha)\) eine \(\lambda^{\text{te}}\) Potenz sein muß. Bestimmt man nämlich die beiden Zahlen \(s\) und \(t\) so, daß \(ns-\lambda t=1\), und erhebt \(E^{n}(\alpha)\) zur \(s^{\text{ten}}\) Potenz, so ist auch \(E^{ns}(\alpha)=E^{1+\lambda t}(\alpha)=E(\alpha).E^{\lambda t}(\alpha)\) gleich einer \(\lambda^{\text{ten}}\) Potenz einer Einheit, also auch \(E(\alpha)\) eine \(\lambda^{\text{te}}\) Potenz einer Einheit. Hiermit ist folgender Lehrsatz bewiesen:

Wenn \(\lambda\) eine Primzahl ist, welche in den Zählern der ersten \(\frac{\lambda-3}{2}\) Bernouillischen Zahlen als Factor nicht vorkommt, so ist jede ans\Sic{251} \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildete \NFolio{K24c}{319}complexe Einheit, welche einer realen ganzen Zahl congruent ist, für den Modul \(\lambda\), eine \(\lambda^{\text{te}}\) Potenz einer anderen complexen Einheit.

Es ist also wirklich meine früher ausgesprochene Vermuthung vollkommen begründet, daß die zweite Voraussetzung für meinen Beweis des Fermatschen Lehrsatzes, nämlich die über die Einheiten mit der ersten über die Klassenanzahl allemal zugleich mit erfüllt ist. Auch bestätigt sich meine Vermuthung wegen der Primzahl 37, für welche die beiden Voraussetzungen wirklich nicht gelten, weil sie in der \(16^{\text{ten}}\) Bernouillischen Zahl als Factor des Zählers vorkommt. Übrigens ist 37 auch die kleinste von allen Primzahlen für welche diese Voraussetzungen nicht gelten, für \(\lambda=3,\penalty300  5,\penalty300  7,\penalty300  11,\penalty300  13,\penalty300  17,\penalty300  19,\penalty300  23,\penalty300  29,\penalty300  31,\penalty300  41,\penalty300  43\), etc. gelten dieselben, und man kann leicht aus den bekannten Werthen der Bernouillischen Zahlen, welche bis zur \(31^{\text{ten}}\) berechnet sind, alle Primzahlen bis \(\lambda=61\) prüfen, ob sie den Voraussetzungen genügen oder nicht. Der Fermatsche Satz, insoweit er bisher streng bewiesen ist heißt nun:

Die Gleichung \(x^{\lambda}-y^{\lambda}=z^{\lambda}\), in welcher \(\lambda\) eine ungerade Primzahl ist, die in keiner der ersten \(\frac{\lambda-3}{2}\) Bernouillischen Zahlen als Factor des Zählers vorkommt, ist in ganzen Zahlen unlösbar.

Über meinen Beweis dieses Satzes, wie er im Aprilhefte der Monatsberichte steht, bemerke ich hier noch, daß ich denselben noch etwas vereinfacht habe, und daß er sich mit Leichtigkeit auch auf den allgemeineren Fall ausdehnen läßt, wo \(x\), \(y\), \(z\) nicht nur reale sondern auch complexe, aus \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildete Zahlen sind.

Breslau d 16 Sept 1847

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{10}{PAPER 10}{10. Lettre à M. Liouville (1847)}
\Source{\emph{Journal de mathématiques pures et appliquées} 12 (1847), p.~136}
\PaperTitle{EXTRAIT D'UNE LETTRE DE M. KUMMER A M. LIOUVILLE.}
\NFolio{K28}{136}\Right{« Breslau, le 28 avril 1847.}
« \(\ldots\) Engagé par mon ami M. Lejeune-Dirichlet, je prends la liberté de vous envoyer quelques exemplaires d'une Dissertation que j'ai écrite, il y a trois ans, à l'occasion du jubilé séculaire de l'Université de Kœnigsberg, et d'une autre Dissertation d'un de mes amis et disciples, M. Kronecker, jeune géomètre distingué. Dans ces Mémoires, que je vous prie d'accepter en signe de ma profonde estime, vous trouverez des développements sur quelques points de la théorie des nombres complexes composés des racines de l'unité, c'est-à-dire de l'équation \(r^{n}=1\), qui ont été récemment le sujet de quelques discussions au sein de votre illustre Académie, à l'occasion de l'essai d'une Démonstration du théorème de Fermat, proposé par M. Lamé. Quant à la proposition élémentaire pour ces nombres complexes, \emph{qu'un nombre complexe composé ne peut être décomposé en facteurs premiers que d'une seule manière}, que vous regrettez très-justement dans cette démonstration défectueuse en outre en quelques autres points, je puis vous assurer \emph{qu'elle n'a pas lieu généralement} tant qu'il s'agit de nombres complexes de la forme \(\alpha_0+\alpha_1 r+\alpha_2 r^{2}+\ldots+\alpha_{n-1}r^{n-1}\), mais qu'on peut la sauver en introduisant un nouveau genre de nombres complexes que j'ai appelé \emph{nombre complexe idéal}. Les résultats de mes recherches sur cette matière ont été communiqués à l'Académie de Berlin et imprimés dans les Comptes rendus (mars 1846); un Mémoire sur le même sujet paraîtra bientôt dans le Journal de M. Crelle. Les applications de cette théorie à la démonstration du théorème de Fermat m'ont occupé depuis longtemps, et j'ai réussi à faire dépendre l'impossibilité de l'équation \(x^{n}-y^{n}=z^{n}\) de deux propriétés du nombre premier \(n\), en sorte qu'il ne reste plus qu'à rechercher si elles appartiennent à tous les nombres premiers. Dans le cas où ces résultats vous paraîtraient dignes de quelque attention, vous les trouverez exposés dans le Compte rendu de l'Académie de Berlin de ce mois. »

\Name{Note de M. Liouville.} --- Le Mémoire de M. Kummer, dont il est d'abord question dans cette Lettre, et qui porte la date de 1844, est écrit en latin, sous ce titre: \emph{De numeris complexis qui radicibus unitatis et numeris integris realibus constant}. Celui de M. Kronecker, qui y fait suite et qui est intitulé: \emph{De unitatibus complexis}, traite spécialement des diviseurs complexes du nombre 1; il a paru en 1845, et l'auteur annonce qu'il reprendra la question avec plus de détails dans le Journal de M. Crelle. Le Mémoire de M. Kummer offrant beaucoup d'intérêt et ne paraissant pas avoir été jusqu'ici connu en France, nous le donnerons en entier dans un prochain cahier, à la suite d'un travail de M. Lamé, sur le même sujet, qui est imprimé depuis quelque temps déjà. On devra consulter, en outre, le Journal de M. Crelle, les Comptes rendus de l'Académie de Berlin, et enfin ceux de notre Académie des Sciences qui contiennent des recherches étendues de M. Cauchy. Nous n'avons pas à examiner ici en quoi les auteurs que nous citons s'accordent ou diffèrent, ni quels sont les droits de chacun à l'antériorité de telle ou telle découverte. C'est au temps à fixer la valeur de leurs travaux et à mettre toute chose à sa place.

\selectlanguage{german}\frenchspacing
\UnitStart{11}{PAPER 11}{11. Anzahl der Classen (1850)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 40 (1850), no.~6, pp.~93--116}
\PaperTitle{Bestimmung der Anzahl nicht äquivalenter Classen für die aus \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildeten complexen Zahlen und die idealen Factoren derselben.}
\NFolio{K34}{93}\Center{(Von Herrn \Name{E. E. Kummer}, Professor in Breslau.)}
Die gegenwärtige Untersuchung über die Anzahl der Classen der aus \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildeten complexen Zahlen und der idealen Factoren derselben wird sich genau an meine früher über diese Art der complexen Zahlen veröffentlichten Arbeiten anschließen, namentlich an die Abhandlung No. 16. im 35ten Bande dieses Journals, in welcher ich die idealen complexen Zahlen zuerst eingeführt und genau definirt, auch den Begriff der Äquivalenz für dieselben bestimmt, sie hiernach in Classen getheilt und bewiesen habe, daß für jede Primzahl \(\lambda\) nur eine endliche bestimmte Anzahl nicht äquivalenter Classen existirt. Die genaue Bestimmung dieser Classen-Anzahl aber habe ich daselbst nicht versucht, weil mir bekannt war, daß \Name{Lejeune-Dirichlet} diese Arbeit, wenn gleich nicht für die idealen complexen Zahlen, so doch für eine bestimmte Art von homogenen Formen \(\lambda-1^{\text{ten}}\) Grades mit \(\lambda-1\) unbestimmten Zahlen, welche (nur in der Anschauungsweise von diesen verschieden) wesentlich mit ihnen übereinstimmen, schon seit einiger Zeit ausgeführt hatte. Als ich mich nun aber mit der Anwendung der Theorie der complexen Zahlen auf den allgemeinen Beweis des \Name{Fermat}'schen Satzes, daß die Gleichung \(x^{n}+y^{n}=z^{n}\), wenn \(n>2\), durch ganze Zahlen nicht aufzulösen ist, beschäftigte, war mir die Bestimmung dieser Anzahl der Classen nicht äquivalenter idealer complexer Zahlen dazu unentbehrlich und ich entschloß mich, die Arbeit, welche bei Zugrundelegung der von \Name{Dirichlet} für die Bestimmung der zu einer gegebenen Determinante gehörenden Classen nicht äquivalenter quadratischer Formen gefundenen Principien, auf dem Standpuncte, zu welchem ich die Theorie der complexen idealen Zahlen in der Abhandlung No. 16. 35ten Bandes dieses Journals bereits gebracht hatte, keine principiellen Schwierigkeiten mehr bot, selbst auszuführen. Das Resultat, insoweit ich es zur Ergründung des oben angegebenen \Name{Fermat}'schen Satzes brauchte, habe ich \NFolio{K34}{94}in den Monatsberichten der Berliner Akademie vom September 1847 veröffentlicht, aber erst jetzt, nachdem ich von \Name{Dirichlet}, dem die Priorität hier zugehört, selbst aufgefordert worden bin, will ich in der gegenwärtigen Abhandlung auch die Methode auseinandersetzen, welche mich zu diesem Resultate geführt hat. Hierauf werde ich sodann in einer zweiten Abhandlung, als weitere Vorarbeit für meinen Beweis jenes \Name{Fermat}'schen Satzes, die besondere Untersuchung über die Theilbarkeit dieser Classenzahl durch \(\lambda\) und über gewisse complexe Einheiten, welche ich in den Monatsberichten der Berliner Akademie vom September 1847 kurz entwickelt habe, in etwas veränderter Fassung reproduciren, und endlich, eben so in einer dritten Abhandlung, den auf diese sich stützenden Beweis des \Name{Fermat}'schen Satzes, dessen Grundzüge ich zuerst in einem Briefe an \Name{Lejeune-Dirichlet} mitgetheilt habe, welcher in dem Aprilhefte der Monatsberichte der Berliner Akademie des Jahres 1847 abgedruckt ist.

\ShortRule
Es bezeichne \(q_d\) eine für den Modul \(\lambda\) zum Exponenten \(d\), einem Divisor von \(\lambda-1\), gehörende Primzahl; welche also der Bedingung genügt, daß \(q_d^{d}\equiv 1 \mo{\lambda}\), daß aber keine niedrigere Potenz von \(q_d\) als die \(d^{\text{te}}\) der Einheit congruent sei, für den Modul \(\lambda\). Die Primzahl \(q_d\) hat unter dieser Voraussetzung allemal genau \(\frac{\lambda-1}{d}=\delta\) complexe Primfactoren, welche wirklich, oder ideal sein können; wie es in der Abhandlung No. 16. 35ten Bandes dieses Journals gezeigt worden ist. Eben so sei \(q_{d'}'\) eine für den Modul \(\lambda\) zum Exponenten \(d'\) gehörende Primzahl, welche darum \(\frac{\lambda-1}{d'}=\delta'\) (ideale) complexe Primfactoren enthält, u. s. w. Es stelle ferner \(F(\alpha)\), wo \(\alpha^{\lambda}=1\) ist, irgend eine beliebige ideale oder wirkliche complexe Zahl vor, so hat die Norm derselben \(NF(\alpha)\) stets die Form \(\lambda^{n}.q_{d}^{md}.q_{d'}'^{m'd'}.q_{d''}''^{m''d''}\ldots\), in welcher \(q\), \(q'\), \(q''\), \(\ldots\) \(d\), \(d'\), \(d''\), \(\ldots\) die angegebenen Bedeutungen haben und \(n\), \(m\), \(m'\), \(m''\), \(\ldots\) beliebige, nicht negative ganze Zahlen sind.

Es sei nun
\[R=\sum\frac{s-1}{(NF(\alpha))^{s}}, \tag*{1.}\]
wo das Summenzeichen \(\sum\) sich auf alle \emph{verschiedene} complexe, ideale und wirkliche Zahlen \(F(\alpha)\) bezieht, und wo als verschieden diejenigen gelten, welche verschiedene Primfactoren enthalten, nicht aber diejenigen, welche, \NFolio{K34}{95}dieselben idealen Primfactoren enthaltend, nur mit verschiedenen complexen Einheiten multiplicirt sind. Die unbestimmte Zahl \(s\) wird größer als Eins angenommen und später der Grenzwerth der Reihe \(R\) für \(s=1\) untersucht werden. Alle einzelnen Glieder der Reihe \(R\) sind nun von der Form
\[\frac{s-1}{\left(\lambda^{n}.q_{d}^{md}.q_{d'}'^{m'd'}.q_{d''}''^{m''d''}\ldots\right)^{s}} \tag*{2.}\]
und es ist zunächst die Frage zu erörtern: wievielmal ein bestimmtes solches Glied in der Reihe \(R\) vorkomme, d. i., wieviele verschiedene ideale oder wirkliche complexe Zahlen \(F(\alpha)\) es gebe, deren Norm gleich \(\lambda^{n}.q_{d}^{md}.q_{d'}'^{m'd'}\ldots\) ist. Dies geschieht sehr einfach auf folgende Weise. Erstens: da die Norm den Factor \(q_{d}^{md}\) enthält, so muß die complexe Zahl \(F(\alpha)\) von den \(\delta\) idealen Factoren des \(q_d\) genau \(m\) enthalten, welche entweder verschieden, oder zum Theil, oder alle gleich sein können. Von vorhandenen \(\delta\) Elementen lassen sich aber \(m\), wenn Wiederholungen gestattet sind, auf
\[\frac{\delta(\delta+1)(\delta+2)\ldots(\delta+m-1)}{1.2.3\ldots m}\]
verschiedene Arten nehmen. Auf eben so viele verschiedene Arten kann also der Factor der Norm \(q_{d}^{md}\) entstehen. Eben so ergiebt sich, daß der Factor der Norm \(q_{d'}'^{m'd'}\) auf
\[\frac{\delta'(\delta'+1)\ldots(\delta'+m'-1)}{1.2\ldots m'}\]
verschiedene Arten entstehen kann u. s. f. Der besondere Factor der Norm \(\lambda^{n}\) aber kann nur auf eine einzige Weise entstehen, nämlich, wenn \(F(\alpha)\) von den complexen Primfactoren des \(\lambda\), welche alle einander gleich sind und durch \(1-\alpha\) dargestellt werden, genau \(n\) enthält. Hieraus folgt, wenn
\[NF(\alpha)=\lambda^{n}.q_{d}^{md}.q_{d'}'^{m'd'}.q_{d''}''^{m''d''}\ldots \tag*{3.}\]
ist, daß es genau
\[\frac{\delta(\delta+1)\ldots(\delta+m-1)}{1.2\ldots m}.\frac{\delta'(\delta'+1)\ldots(\delta'+m'-1)}{1.2\ldots m'}.\frac{\delta''(\delta''+1)\ldots(\delta''+m''-1)}{1.2\ldots m''}\ldots\]
verschiedene complexe Zahlen \(F(\alpha)\) giebt, welche diese bestimmte Norm haben. Es läßt sich also die Reihe \(R\) jetzt in folgende Form setzen:
\[R=(s-1)\sum\frac{\frac{\delta(\delta+1)\ldots(\delta+m-1)}{1.2\ldots m}.\frac{\delta'(\delta'+1)\ldots(\delta'+m'-1)}{1.2\ldots m'}\ldots}{\lambda^{ns}.q_{d}^{mds}.q_{d'}'^{m'd's}\ldots}, \tag*{4.}\]
wo das Summenzeichen sich auf alle verschiedenen Primzahlen \(q\), \(q'\), \(\ldots\), \NFolio{K34}{96}mit deren jeder auch \(d\) und \(\delta\), \(d'\) und \(\delta'\) u. s. w. gegeben ist, und auf alle nicht negativen ganzzahligen Werthe von \(n\), \(m\), \(m'\) u. s. w. bezieht. Dieser Reihe sieht man auf den ersten Blick an, daß sie das Product folgender Binomialreihen ist:
\[\begin{aligned} &1+\frac{1}{\lambda^{s}}+\frac{1}{\lambda^{2s}}+\frac{1}{\lambda^{3s}}+\ldots\\ &1+\frac{\delta}{1}\cdot\frac{1}{q_{d}^{ds}}+\frac{\delta(\delta+1)}{1.2}\cdot\frac{1}{q_{d}^{2ds}}+\ldots\\ &1+\frac{\delta'}{1}\cdot\frac{1}{q_{d'}^{d's}}\Sic{252}+\frac{\delta'(\delta'+1)}{1.2}\cdot\frac{1}{q_{d'}'^{2d's}}+\ldots\\ &\text{u. s. w.} \end{aligned}\]
Summirt man diese einzelnen Binomialreihen, so erhält man \(R\) folgendermaßen in Form eines Products dargestellt:
\[\EqKey{or-eq-393-5}R=\frac{s-1}{1-\frac{1}{\lambda^{s}}}\cdot\prod\left(\frac{1}{1-\frac{1}{q_{d}^{ds}}}\right)^{\delta}\cdot\prod\left(\frac{1}{1-\frac{1}{q_{d'}'^{d's}}}\right)^{\delta'}\cdots; \tag*{5.}\]
wo das erste Productzeichen sich auf alle verschiedenen Primzahlen \(q_d\) bezieht, welche zum Exponenten \(d\) gehören, für den Modul \(\lambda\); das zweite auf alle zum Exponenten \(d'\) gehörenden Primzahlen \(q_{d'}'\) u. s. f., und wo genau so viele besondere Producte vorkommen, als \(\lambda-1\) verschiedene Divisoren hat, nämlich \(d\), \(d'\), u. s. w. Es sei nun \(\beta\) eine primitive Wurzel der Gleichung \(\beta^{\lambda-1}=1\) und \(r\) irgend eine Zahl, welche mit \(\lambda-1\) den größten gemeinschaftlichen Theiler \(\delta\) hat, so ist:
\[\left(1-\frac{1}{q_{d}^{ds}}\right)^{\delta}=\left(1-\frac{1}{q_{d}^{s}}\right)\left(1-\frac{\beta^{r}}{q_{d}^{s}}\right)\left(1-\frac{\beta^{2r}}{q_{d}^{s}}\right)\cdots\left(1-\frac{\beta^{(\lambda-2)r}}{q_{d}^{s}}\right),\]
also
\[\EqKey{or-eq-393-6}\prod\left(\frac{1}{1-\frac{1}{q_{d}^{ds}}}\right)^{\delta}=\prod\prod\limits_{0}^{\lambda-2}{}_{k}\left(\frac{1}{1-\frac{\beta^{kr}}{q_{d}^{s}}}\right). \tag*{6.}\]

Ich gebe nun dem \(r\) den Werth \(\operatorname{Ind.} q_d \Mod{\lambda}\), da \(\operatorname{Ind.} (q_d)\) und \(\lambda-1\) den größten gemeinschaftlichen Factor \(\delta\) haben; wie es sein soll. Daß dies wirklich der Fall ist, wird kurz so gezeigt: Setzt man \(q_d\equiv g^{h}, \mo{\lambda}\), wo \(g\) eine primitive Wurzel von \(\lambda\) bedeutet, so ist \(d.h\) durch \(\lambda-1\) theilbar; aber kein niedrigeres Vielfache von \(h\), als das \(d\)fache, ist durch \(\lambda-1\) theilbar, und da \(\lambda-1=d.\delta\) ist, so haben \(h=\operatorname{Ind.} q_d\) und \(\lambda-1\) den gemeinschaftlichen \NFolio{K34}{97}Factor \(\delta\); aber keinen größeren. Werden nun der in Gleichung \Go{or-eq-393-6}{(6.)} gefundene Ausdruck, in welchem \(r=\operatorname{Ind.} q_d, \mo{\lambda}\), ist, und eben so die entsprechenden Ausdrücke für die andern Producte in der Gleichung \Go{or-eq-393-5}{(5.)} substituirt, so nimmt dieselbe, wie leicht zu sehen ist, folgende einfache Gestalt an:
\[R=\frac{s-1}{1-\frac{1}{\lambda^{s}}}\prod\limits_{0}^{\lambda-2}{}_{k}\prod\frac{1}{1-\frac{\beta^{k\operatorname{Ind.} q}}{q^{s}}}, \tag*{7.}\]
wo die Primzahlen \(q\) nicht weiter nach den Exponenten zu unterscheiden sind, zu denen sie gehören, für den Modul \(\lambda\), und das zweite Productzeichen \(\prod\) sich auf alle Primzahlen \(q\) ohne Unterschied bezieht, mit alleiniger Ausnahme der Primzahl \(\lambda\); denn alle zu den einzelnen Exponenten \(d\), \(d'\), \(d''\) u. s. w. gehörenden Primzahlen \(q_d\), \(q_{d'}'\), \(q_{d''}''\) u. s. w. machen zusammengenommen alle Primzahlen außer \(\lambda\) aus. Macht man jetzt von der Reihen-Entwicklung
\[\frac{1}{1-\frac{\beta^{k\operatorname{Ind.} q}}{q^{s}}}=1+\frac{\beta^{k\operatorname{Ind.} q}}{q^{s}}+\frac{\beta^{2k\operatorname{Ind.} q}}{q^{2s}}+\frac{\beta^{3k\operatorname{Ind.} q}}{q^{3s}}+\ldots\]
Gebrauch und stellt sich alle die unendlich vielen, den verschiedenen Werthen des \(q\) entsprechenden, in dieser Form enthaltenen Reihen mit einander multiplicirt vor, wobei man von den bekannten Formeln \(\operatorname{Ind.} q+\operatorname{Ind.} q'\equiv\operatorname{Ind.} qq', \mo{\lambda-1}\), und \(n.\operatorname{Ind.} q\equiv\operatorname{Ind.} q^{n}, \mo{\lambda-1}\), Gebrauch macht, so übersieht man sehr leicht, daß
\[\prod\frac{1}{1-\frac{\beta^{k\operatorname{Ind.} q}}{q^{s}}}=\sum\frac{\beta^{k\operatorname{Ind.} n}}{n^{s}}\]
ist; wo das Summenzeichen \(\sum\) sich auf alle ganzzahligen positiven Werthe des \(n\) bezieht; mit Ausschluß der durch \(\lambda\) theilbaren. Demnach hat man
\[\EqKey{or-eq-394-8}R=\frac{s-1}{1-\frac{1}{\lambda^{s}}}\sum\frac{1}{n^{s}}\cdot\sum\frac{\beta^{\operatorname{Ind.} n}}{n^{s}}\cdot\sum\frac{\beta^{2\operatorname{Ind.} n}}{n^{s}}\cdots\sum\frac{\beta^{(\lambda-2)\operatorname{Ind.} n}}{n^{s}}. \tag*{8.}\]
Läßt man nun das \(s\) abnehmend sich der Grenze Eins unendlich nähern, so erhält man bekanntlich
\[(s-1)\sum\frac{1}{n^{s}}=\frac{\lambda-1}{\lambda},\quad\text{für } s=1,\]
und die übrigen in dem Ausdrucke \Go{or-eq-394-8}{(8.)} enthaltenen unendlichen Reihen sind \NFolio{K34}{98}bekanntlich für \(s=1\) convergent und haben endliche bestimmte Werthe. Deshalb wird
\[\EqKey{or-eq-394-9}R=\sum\frac{\beta^{\operatorname{Ind.} n}}{n}\cdot\sum\frac{\beta^{2\operatorname{Ind.} n}}{n}\cdots\sum\frac{\beta^{(\lambda-2)\operatorname{Ind.} n}}{n},\quad\text{für } s=1. \tag*{9.}\]

Die einzelnen unendlichen Reihen, welche als Factoren dieses Products auftreten, lassen sich durch endliche Ausdrücke summiren, und da diese Summen, welche wesentlich verschieden sind, je nachdem \(k\) ungerade oder gerade ist, von \Name{Dirichlet} in der Abhandlung über die arithmetische Reihe gefunden worden sind, so beschränken wir uns hier darauf, nur die Resultate mitzutheilen, welche wir in folgende Form setzen:
\[\sum\frac{\beta^{-(2r-1)\operatorname{Ind.} n}}{n}=\frac{\pi\sqrt{-1}}{\lambda(\beta^{2r-1},\alpha)}\left(1+g_1\beta^{2r-1}+g_2\beta^{2(2r-1)}+\ldots+g_{\lambda-2}\beta^{(\lambda-2)(2r-1)}\right),\]
wo \(g_1\), \(g_2\), \(g_3\), \(\ldots\) \(g_{\lambda-2}\) die kleinsten positiven Reste bezeichnen, welche die Potenzen einer primitiven Wurzel \(g\), \(g^{2}\), \(g^{3}\), \(\ldots\) \(g^{\lambda-2}\) geben, für den Modul \(\lambda\), und wo \((\beta^{2r-1},\alpha)\) den in der Kreistheilung bekannten Ausdruck
\[(\beta^{2r-1},\alpha)=\alpha+\beta^{2r-1}.\alpha^{g}+\beta^{2(2r-1)}.\alpha^{g^{2}}+\ldots+\beta^{(\lambda-2)(2r-1)}.\alpha^{g^{\lambda-2}}\]
bezeichnet. Ferner
\[\sum\frac{\beta^{-2r\operatorname{Ind.} n}}{n}=\frac{2\left(l.e(\alpha)+\beta^{2r}l.e(\alpha^{g})+\beta^{4r}l.e(\alpha^{g^{2}})+\ldots+\beta^{(\lambda-3)r}l.e(\alpha^{g^{\frac{1}{2}(\lambda-3)}})\right)}{(1-\beta^{-2r})(\beta^{2r},\alpha)},\]
wo \(e(\alpha)\) eine bestimmte complexe Einheit bezeichnet, nämlich
\[e(\alpha)=\sqrt{\left(\frac{(1-\alpha^{g})(1-\alpha^{-g})}{(1-\alpha)(1-\alpha^{-1})}\right)}\]
und
\[(\beta^{2r},\alpha)=\alpha+\beta^{2r}.\alpha^{g}+\beta^{4r}.\alpha^{g^{2}}+\ldots+\beta^{(\lambda-2)2r}.\alpha^{g^{\lambda-2}}.\]

Substituirt man nun diese Summen in dem Ausdrucke \Go{or-eq-394-9}{(9.)} der Reihe \(R\), wobei man der Kürze wegen das Product
\[\prod\limits_{1}^{\frac{1}{2}(\lambda-1)}{}_{r}\left(1+g_1.\beta^{2r-1}+g_2.\beta^{2(2r-1)}+\ldots+g_{\lambda-2}.\beta^{(\lambda-2)(2r-1)}\right)=P\]
und das Product
\[\prod\limits_{1}^{\frac{1}{2}(\lambda-3)}{}_{r}\left(le(\alpha)+\beta^{2r}.le(\alpha^{g})+\ldots+\beta^{(\lambda-3)r}.le(\alpha^{g^{\frac{1}{2}(\lambda-3)}})\right)=Q\]
setzt und bemerkt, daß \((\beta^{k},\alpha)(\beta^{-k},\alpha)=\pm\lambda\), \((-1,\alpha)=\pm\sqrt{\pm\lambda}\) und
\[(1-\beta^{-2})(1-\beta^{-4})\ldots(1-\beta^{-(\lambda-3)})=\frac{1}{2}(\lambda-1),\]
so hat man
\[R=\frac{\pm\pi^{\frac{1}{2}(\lambda-1)}.2^{\frac{1}{2}(\lambda-1)}.P.Q}{(\lambda-1).\lambda^{\lambda-\frac{3}{2}}},\quad\text{für } s=1. \tag*{10.}\] \NFolio{K34}{99}Das Product \(Q\) läßt noch eine Vereinfachung zu. Nennt man nämlich \(D\) die Determinante des Systems folgender \(\left(\frac{\lambda-3}{2}\right)^{2}\) Größen:
\[\begin{array}{llll} le(\alpha), & le(\alpha^{g}), & \ldots & le(\alpha^{g^{\frac{1}{2}(\lambda-5)}}),\\ le(\alpha^{g}), & le(\alpha^{g^{2}}), & \ldots & le(\alpha^{g^{\frac{1}{2}(\lambda-3)}}),\\ \hdotsfor{4}\\ le(\alpha^{g^{\frac{1}{2}(\lambda-5)}}), & le(\alpha^{g^{\frac{1}{2}(\lambda-3)}}), & \ldots & le(\alpha^{g^{\frac{1}{2}(\lambda-5)}}\Sic{253}), \end{array}\]
so zeigt sich sehr leicht, daß \(Q=\frac{1}{2}(\lambda-1).D\) ist, daß also \(R\) für \(s=1\) auch so dargestellt werden kann:
\[\EqKey{or-eq-396-11}R=\frac{\pm\pi^{\frac{1}{2}(\lambda-1)}2^{\frac{1}{2}(\lambda-3)}.P.D}{\lambda^{\lambda-\frac{3}{2}}},\quad\text{für } s=1. \tag*{11.}\]

Wir wenden uns jetzt zu dem zweiten Theile unserer Untersuchung, nämlich zu der Summation derselben Reihe \(R\) nach einem andern Principe.

Stellt man sich in der Reihe
\[R=\sum\frac{s-1}{(NF(\alpha))^{s}},\]
wo \(F(\alpha)\) alle idealen und wirklichen complexen Zahlen umfaßt, diese alle in die nicht äquivalenten Classen abgetheilt vor, so daß die erste Classe, welche alle \emph{wirklichen} complexen Zahlen enthält, durch \(f(\alpha)\), die zweite durch \(f_1(\alpha)\), die dritte durch \(f_2(\alpha)\) u. s. w. bezeichnet wird, so hat man, wenn die Anzahl aller nicht äquivalenten Classen, mit deren Auffindung sich diese ganze Abhandlung beschäftigt, durch \(H\) bezeichnet wird:
\[\EqKey{or-eq-398-12}R=\sum\frac{s-1}{(Nf(\alpha))^{s}}+\sum\frac{s-1}{(Nf_1(\alpha))^{s}}+\ldots+\sum\frac{s-1}{(Nf_{H-1}(\alpha))^{s}}. \tag*{12.}\]
Es ist nun für jede einzelne dieser Summen die Grenze zu suchen, welche sie für \(s=1\) erreicht. Dieser Grenzwerth wird aber, wie wir später beweisen werden, für alle verschiedene Classen, d. h. für alle diese verschiedenen Summen, genau derselbe, und soll darum nur für die erste Summe, welche die erste Classe der complexen Zahlen, also alle \emph{wirklichen} complexen Zahlen umfaßt, hier vollständig bestimmt werden.

Alle wirklichen complexen Zahlen sind in der Form
\[f(\alpha)=x\alpha+x_1\alpha^{g}+x_2\alpha^{g^{2}}+\ldots+x_{\lambda-2}\alpha^{g^{\lambda-2}} \tag*{13.}\]
enthalten, in welcher \(x\), \(x_1\), \(x_2\), \(\ldots\) \(x_{\lambda-2}\) beliebige ganze Zahlen sind. Da aber, vermöge der Einheiten, mit welchen sie multiplicirt vorkommen, jede derselben auf unendlich viele verschiedene Arten durch diese Form dargestellt \NFolio{K34}{100}wird, so suchen wir zunächst die Bedingungen, welchen \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\) unterworfen werden müssen, damit jede complexe Zahl nur ein einzigesmal durch diese Form dargestellt werde. Zu diesem Zwecke gebrauchen wir ein System von Fundamental-Einheiten, durch deren Potenz-Erhebung und Multiplication mit einander, wenn noch die einfache Einheit \(\pm\alpha^{m}\) als Factor hinzugefügt wird, alle complexen Einheiten erzeugt werden. Diejenigen unserer geehrten Leser, welche mit der Theorie der complexen Einheiten noch nicht vertraut sein sollten, bitten wir, hierüber einen Aufsatz von \Name{Dirichlet} in den Monats-Berichten der Berliner Akademie, vom März des Jahres 1846, nachzusehen. Es sei \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\), \(\ldots\) \(\varepsilon_{\mu-1}(\alpha)\) ein solches System von Fundamental-Einheiten, und es sei hier, wie auch in dem Folgenden, \(\mu\) ein abgekürztes Zeichen für \(\frac{1}{2}(\lambda-1)\), so umfaßt die Form
\[\EqKey{or-eq-399-14}\pm\alpha^{m}.\varepsilon_1(\alpha)^{m_1}.\varepsilon_2(\alpha)^{m_2}\ldots\varepsilon_{\mu-1}(\alpha)^{m_{\mu-1}}.\varphi(\alpha)=f(\alpha) \tag*{14.}\]
alle möglichen Darstellungen einer und derselben complexen Zahl \(f(\alpha)\), wenn den Potenz-Exponenten \(m\), \(m_1\), \(m_2\), \(\ldots\) \(m_{\mu-1}\) alle möglichen ganzzahligen Werthe gegeben werden. Wir abstrahiren jetzt von dem Factor \(\pm\alpha^{m}\), welcher für sich bewirkt, daß jede complexe Zahl auf \(2\lambda\) verschiedene Arten dargestellt wird, und bemerken, daß \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\), \(\ldots\) \(\varepsilon_{\mu-1}(\alpha)\) lauter reale Größen sind, welche auch immer positiv angenommen werden können und sollen: \(f(\alpha)\) aber und \(\varphi(\alpha)\) können imaginair sein. Wenn nun nur die realen Theile dieser complexen Zahlen in Betracht gezogen werden, welche gleich \(\sqrt{(f(\alpha)f(\alpha^{-1}))}\) und \(\sqrt{(\varphi(\alpha)\varphi(\alpha^{-1}))}\) sind, so giebt die Gleichung \Go{or-eq-399-14}{(14.)}, nachdem von dem Factor \(\pm\alpha^{m}\) abstrahirt worden, wenn auf beiden Seiten die natürlichen Logarithmen genommen werden:
\[m_1l\varepsilon_1(\alpha)+m_2l\varepsilon_2(\alpha)+\ldots+m_{\mu-1}l\varepsilon_{\mu-1}(\alpha)+\frac{1}{2}l(r\varphi\alpha\varphi\alpha^{-1})=\frac{1}{2}l(rf\alpha f\alpha^{-1}),\]
wo \(r\) eine ganz beliebige Größe ist, die wir hier hinzugefügt haben, um sie später zweckmäßig zu benutzen. Verwandelt man noch \(\alpha\) in \(\alpha^{g}\), \(\alpha^{g^{2}}\), \(\ldots\) \(\alpha^{g^{\mu-2}}\), so erhält man folgendes System von Gleichungen:
\[\left\{\begin{aligned} &m_3\Sic{254}l\varepsilon_1(\alpha)+m_2l\varepsilon_2(\alpha)+\ldots+m_{\mu-1}l\varepsilon_{\mu-1}(\alpha)+\frac{1}{2}l(r\varphi\alpha\varphi\alpha^{-1})\\ &\quad=\frac{1}{2}l(rf\alpha f\alpha^{-1}),\\ &m_1l\varepsilon_1(\alpha^{g})+m_2l\varepsilon_2(\alpha^{g})+\ldots+m_{\mu-1}l\varepsilon_{\mu-1}(\alpha^{g})+\frac{1}{2}l(r\varphi\alpha^{g}\varphi\alpha^{-g})\\ &\quad=\frac{1}{2}l(rf\alpha^{g}f\alpha^{-g}),\\ \hdotsfor{2}\\ &m_1l\varepsilon_1(\alpha^{g^{\mu-2}})+m_2l\varepsilon_2(\alpha^{g^{\mu-2}})+\ldots+m_{\mu-1}l\varepsilon_{\mu-1}(\alpha^{g^{\mu-2}})+\frac{1}{2}l(r\varphi\alpha^{g^{\mu-2}}\varphi\alpha^{-g^{\mu-2}})\\ &\quad=\frac{1}{2}l(rf\alpha^{g^{\mu-2}}f\alpha^{-g^{\mu-2}}). \end{aligned}\right. \tag*{15.}\] \NFolio{K34}{101}Die Auflösung dieser Gleichungen, in welchen \(m_1\), \(m_2\), \(\ldots\) \(m_{\mu-1}\) als Unbekannte angesehen werden sollen, möge ergeben:
\[\EqKey{or-eq-399-16}\begin{aligned} m_k=&\frac{A_k^{1}l(rf\alpha f\alpha^{-1})+A_k^{2}l(rf\alpha^{g}f\alpha^{-g})+\ldots+A_k^{\mu-1}l(rf\alpha^{g^{\mu-2}}f\alpha^{-g^{\mu-2}})}{2\Delta}\\ &-\frac{A_k^{1}l(r\varphi\alpha\varphi\alpha^{-1})+A_k^{2}l(r\varphi\alpha^{g}\varphi\alpha^{-g})+\ldots+A_k^{\mu-1}l(r\varphi\alpha^{g^{\mu-2}}\varphi\alpha^{-g^{\mu-2}})}{2\Delta}, \end{aligned} \tag*{16.}\]
für \(k=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\). Unterwirft man jetzt die Größen \(f\alpha.f\alpha^{-1}\), \(f\alpha^{g}.f\alpha^{-g}\), \(\ldots\) \(f\alpha^{g^{\mu-2}}.f\alpha^{-g^{\mu-2}}\), oder die in ihnen enthaltenen Coëfficienten \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\) den \(\mu-1\) Bedingungen, daß die Ausdrücke
\[\EqKey{or-eq-399-17}z_k=\frac{A_k^{1}l(rf\alpha f\alpha^{-1})+A_k^{2}l(rf\alpha^{g}f\alpha^{-g})+\ldots+A_k^{\mu-1}l(rf\alpha^{g^{\mu-2}}f\alpha^{-g^{\mu-2}})}{2\Delta} \tag*{17.}\]
für \(k=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\) alle in den Grenzen \(0\) und \(1\) liegen sollen, so giebt es, wie leicht zu sehen, für jede gegebene complexe Zahl \(\varphi(\alpha)\) nur ein einziges System von ganzzahligen Werthen der \(m_1\), \(m_2\), \(\ldots\) \(m_{\mu-1}\), welche diesen Bedingungen und zugleich den in \Go{or-eq-399-16}{(16.)} enthaltenen Gleichungen genügen: also die Einheit, mit welcher eine complexe Zahl behaftet ist, wenn sie diesen \(\mu-1\) Bedingungen genügen soll, ist, mit alleiniger Ausnahme des Factors \(\pm\alpha^{m}\), vollständig bestimmt, und da dieser für sich genau \(2\lambda\) verschiedene Werthe hat, so schließen wir, wenn die Bedingungen, daß \(z_1\), \(z_2\), \(\ldots\) \(z_{\mu-1}\) alle in den Grenzen \(0\) und \(1\) liegen, erfüllt sind, daß jede gegebene complexe Zahl \(f(\alpha)\) genau \(2\lambda\) verschiedene Darstellungen durch die Form
\[f(\alpha)=x\alpha+x_1\alpha^{g}+\ldots+x_{\lambda-2}\alpha^{g^{\lambda-2}}\]
zuläßt. Kehrt man nun das System von Gleichungen, welches in der Form \Go{or-eq-399-17}{(17.)} enthalten ist, wieder um, so lassen sich die \(\mu-1\) Bedingungen auch so darstellen:
\[\EqKey{or-eq-399-18}\left\{\begin{aligned} l\varepsilon_1(\alpha)z_1+l\varepsilon_2(\alpha)z_2+\ldots+l\varepsilon_{\mu-1}(\alpha)z_{\mu-1}&=\frac{1}{2}l(rf\alpha f\alpha^{-1})\\ l\varepsilon_1(\alpha^{g})z_1+l\varepsilon_2(\alpha^{g})z_2+\ldots+l\varepsilon_{\mu-1}(\alpha^{g})z_{\mu-1}&=\frac{1}{2}l(rf\alpha^{g}f\alpha^{-g})\\ \hdotsfor{2}\\ l\varepsilon_1(\alpha^{g^{\mu-2}})z_1+l\varepsilon_2(\alpha^{g^{\mu-2}})z_2+\ldots+l\varepsilon_{\mu-1}(\alpha^{g^{\mu-2}})z_{\mu-1}&=\frac{1}{2}l(rf\alpha^{g^{\mu-2}}f\alpha^{-g^{\mu-2}}), \end{aligned}\right. \tag*{18.}\]
und wenn man den Größen \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\) in der complexen Zahl \(f(\alpha)=x\alpha+x_1\alpha^{g}+\ldots+x_{\lambda-2}\alpha^{g^{\lambda-2}}\) alle ganzzahligen Werthe von \(-\infty\) bis \(+\infty\) giebt, welche mit diesen Bedingungen verträglich sind, so erhält man alle verschiedenen \emph{wirklichen} complexen Zahlen, jede genau \(2\lambda\) mal.

\NFolio{K34}{102}Der Grenzwerth der Summe
\[\sum\frac{s-1}{(Nfa)^{s}}\Sic{255},\quad\text{für } s=1,\]
ist nun nach den Principien, welche \Name{Dirichlet} in seiner berühmten Abhandlung über die arithmetische Reihe entwickelt hat, gleich der Anzahl der Glieder dieser Reihe, für welche \(Nf(\alpha)<T\) ist, dividirt durch \(T\), für \(T=\infty\). Die Anzahl aller Glieder, welche \(Nf(\alpha)<T\) geben, ist aber gleich dem \(2\lambda\)ten Theile der Anzahl aller Werth-Systeme der \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\), für welche die obigen \(\mu-1\) Bedingungen gelten, verbunden mit der Bedingung \(Nf(\alpha)<T\). Wird jetzt statt der Größen \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\) überall \(\frac{x}{t}\), \(\frac{x_1}{t}\), \(\ldots\) \(\frac{x_{\lambda-2}}{t}\) gesetzt, so geht \(f(\alpha)\) in \(\frac{f(\alpha)}{t}\) und \(Nf(\alpha)\) in \(\frac{Nf(\alpha)}{t^{\lambda-1}}\) über; und macht man in den \(\mu-1\) Bedingungsgleichungen bei \Go{or-eq-399-18}{(18.)} \(r=t^{2}\), so werden dieselben bei dieser Veränderung:
\[\EqKey{or-eq-400-19}\left\{\begin{aligned} l\varepsilon_1(\alpha)z_1+l\varepsilon_2(\alpha)z_2+\ldots+l\varepsilon_{\mu-1}(\alpha)z_{\mu-1}&=\frac{1}{2}l(f\alpha f\alpha^{-1})\\ l\varepsilon_1(\alpha^{g})z_1+l\varepsilon_2(\alpha^{g})z_2+\ldots+l\varepsilon_{\mu-1}(\alpha^{g})z_{\mu-1}&=\frac{1}{2}l(f\alpha^{g}f\alpha^{-g})\\ \hdotsfor{2}\\ l\varepsilon_1(\alpha^{g^{\mu-2}})z_1+l\varepsilon_2(\alpha^{g^{\mu-2}})z_2+\ldots+l\varepsilon_{\mu-1}(\alpha^{g^{\mu-2}})z_{\mu-1}&=\frac{1}{2}l(f\alpha^{g^{\mu-2}}f\alpha^{-g^{\mu-2}}); \end{aligned}\right. \tag*{19.}\]
wo \(z_1\), \(z_2\), \(\ldots\) \(z_{\mu-1}\) sämmtlich in den Grenzen \(0\) und \(1\) liegende Größen sind. Die neuen Größen \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\) haben aber nun nicht mehr alle ganzzahligen Werthe, sondern alle um die Differenz \(t\) abnehmenden oder zunehmenden Werthe von \(-\infty\) bis \(+\infty\), welche mit diesen Bedingungen bei \Go{or-eq-400-19}{(19.)} verträglich sind. Setzt man nun \(T=\frac{1}{t^{\lambda-1}}\), so wird die obige Bedingung \(Nf(\alpha)<T\), für die neuen Werthe der \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\) zu \(Nf(\alpha)<1\). Endlich wird \(t\) unendlich klein genommen, wodurch \(T\) unendlich groß wird, und die Größen \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\) zu continuirlich veränderlichen Größen werden. Die Anzahl der Werthe, welche \(x\) annehmen kann, wird gleich \(\frac{1}{t}\int dx\); eben so die Anzahl der Werthe, welche \(x_1\) annimmt, gleich \(\frac{1}{t}\int dx_1\), u. s. w.; wo die Integrale in den Grenzen zu nehmen sind, welche die obigen Bedingungen angeben. Die Anzahl aller Werthsysteme wird also
\[\frac{1}{t^{\lambda-1}}\int^{(\lambda-1)}dx\,dx_1\ldots dx_{\lambda-2}\]
und dieselbe durch \(T=\frac{1}{t^{\lambda-1}}\) dividirt, giebt
\[\int^{(\lambda-1)}dx\,dx_1\ldots dx_{\lambda-2},\] \NFolio{K34}{103}Dieses \(\lambda-1\)fache Integral, dividirt durch \(2\lambda\), drückt also, nach den oben angeführten Principien von \Name{Dirichlet}, die Summe der Reihe \(\sum\frac{s-1}{(Nfa)^{s}}\Sic{256}\) aus, für \(s=1\), oder es ist:
\[\EqKey{or-eq-400-20}\sum\frac{s-1}{(Nf\alpha)^{s}}=\frac{1}{2\lambda}\int^{(\lambda-1)}dx\,dx_1\ldots dx_{\lambda-2},\quad\text{für } s=1; \tag*{20.}\]
wo \(f(\alpha)\) alle verschiedenen \emph{wirklichen} complexen Zahlen umfaßt und das \(\lambda-1\)fache Integral in Beziehung auf seine \(\lambda-1\) Variabeln in denjenigen zwischen \(-\infty\) und \(+\infty\) liegenden Grenzen zu nehmen ist, welche den Bedingungen \Go{or-eq-400-19}{(19.)} und außerdem der Bedingung \(Nf(a\Sic{257})<1\) genügen.

Um dieses Integral zu finden, führe ich statt der \(\lambda-1\) Variabeln \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\) die neuen Variabeln \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{\lambda-2}\) ein, welche ich durch folgende Gleichungen bestimme:
\[\left\{\begin{aligned} f(\alpha)&=u+u_{\mu}i&\quad f(\alpha^{-1})&=u-u_{\mu}i\\ f(\alpha^{g})&=u_1+u_{\mu+1}i&\quad f(\alpha^{-g})&=u_1-u_{\mu+1}i\\ \hdotsfor{4}\\ f(\alpha^{g^{\mu-1}})&=u_{\mu-1}+u_{2\mu-1}i&\quad f(\alpha^{-g^{\mu-1}})&=u_{\mu-1}-u_{2\mu-1}i, \end{aligned}\right. \tag*{21.}\]
wo der Kürze wegen \(\sqrt{-1}\) durch \(i\) bezeichnet ist. Hiernach ist allgemein
\[\begin{aligned} u_k&=\frac{f(\alpha^{g^{k}})+f(\alpha^{-g^{k}})}{2},\quad\text{für } k=0,1,2,\ldots\mu-1,\\ u_k&=\frac{f(\alpha^{g^{k}})-f(\alpha^{-g^{k}})}{2i},\quad\text{für } k=\mu,\mu+1,\ldots 2\mu-1,\\ \frac{\partial u_k}{\partial x_h}&=\frac{\alpha^{g^{k+h}}+\alpha^{-g^{k+h}}}{2},\quad\text{für } k=0,1,2,\ldots\mu-1,\\ \frac{\partial u_k}{\partial x_h}&=\frac{\alpha^{g^{k+h}}-\alpha^{-g^{k+h}}}{2i},\quad\text{für } k=\mu,\mu+1,\ldots 2\mu-1. \end{aligned}\]
Die Transformation des \(\lambda-1\)fachen Integrals, bei welcher die Variabeln \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\) in die neuen Variabeln \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{2\mu-1}\) verwandelt werden sollen, wird nun bekanntlich durch die Functional-Determinante
\[\sum\pm\frac{\partial u}{\partial x}\cdot\frac{\partial u_1}{\partial x_1}\cdot\frac{\partial u_2}{\partial x_2}\ldots\frac{\partial u_{\lambda-2}}{\partial x_{\lambda-2}} \tag*{22.}\]
bestimmt, deren Bildung darum zunächst auszuführen ist. Zu diesem Zwecke bilde ich den Ausdruck
\[\EqKey{or-eq-401-23}c_k^{h}=\frac{\partial u_k}{\partial x}+\beta^{h}\frac{\partial u_k}{\partial x_1}+\beta^{2h}\frac{\partial u_k}{\partial x_2}+\ldots+\beta^{(\lambda-2)h}\frac{\partial u_k}{\partial x_{\lambda-2}}; \tag*{23.}\]
und suche die Determinante der Größen \(c_k^{h}\), nämlich
\[\sum\pm c_0^{0}c_1^{1}c_2^{2}c_3^{3}\ldots c_{\lambda-2}^{\lambda-2},\] \NFolio{K34}{104}welche, nach einem bekannten Satze über Determinanten, gleich ist dem Producte der gesuchten Functional-Determinante der Größen \(\frac{\partial u_k}{\partial x_h}\) in die Determinante der Größen \(\beta^{kh}\). Diese letztere Determinante ist aber bekanntlich gleich dem Producte aller Differenzen je zweier der Größen \(1\), \(\beta\), \(\beta^{2}\), \(\ldots\) \(\beta^{\lambda-1}\Sic{258}\), dessen Werth nach der Formel
\[(1-\beta)(1-\beta^{2})(1-\beta^{3})\ldots(1-\beta^{\lambda-2})=\lambda-1\]
gleich \((\lambda-1)^{\mu}\) gefunden wird. Man hat daher
\[\EqKey{or-eq-401-24}\sum\pm c_0^{0}c_1^{1}c_2^{2}\ldots c_{\lambda-2}^{\lambda-2}=(\lambda-1)^{\mu}\sum\pm\frac{\partial u}{\partial x}\frac{\partial u_1}{\partial x_1}\cdots\frac{\partial u_{\lambda-2}}{\partial x_{\lambda-2}}. \tag*{24.}\]
Setzt man nun, um \(c_k^{h}\) zu finden, in dem Ausdrucke \Go{or-eq-401-23}{(23.)} für die partiellen Differentialquotienten \(\frac{\partial u_k}{\partial x}\), \(\frac{\partial u_k}{\partial x_1}\), u. s. w. ihre Werthe, so erhält man
\[\begin{aligned} c_k^{h}=&\frac{\alpha^{g^{k}}+\alpha^{-g^{k}}}{2}+\beta^{h}\left(\frac{\alpha^{g^{k+1}}+\alpha^{-g^{k+1}}}{2}\right)+\ldots+\beta^{(\lambda-2)h}\left(\frac{\alpha^{g^{k-1}}+\alpha^{-g^{k-1}}}{2}\right),\\ &\text{wenn } k=0,1,2,\ldots\mu-1;\text{ dagegen }\\ c_k^{h}=&\frac{\alpha^{g^{k}}-\alpha^{-g^{k}}}{2i}+\beta^{h}\left(\frac{\alpha^{g^{k+1}}-\alpha^{-g^{k+1}}}{2i}\right)+\ldots+\beta^{(\lambda-2)h}\left(\frac{\alpha^{g^{k-1}}-\alpha^{-g^{k-1}}}{2i}\right),\\ &\text{wenn } k=\mu,\mu+1,\ldots 2\mu-1\text{ ist}; \end{aligned}\]
und diese Werthe lassen sich wieder durch Anwendung des bekannten Ausdrucks der Kreistheilung
\[(\beta,\alpha)=\alpha+\beta\alpha^{g}+\beta^{2}\alpha^{g^{2}}+\ldots+\beta^{\lambda-2}\alpha^{g^{\lambda-2}}\]
in folgender Form darstellen:
\[\begin{aligned} c_k^{h}&=\frac{(\beta^{h},\alpha^{g^{k}})+(\beta^{h},\alpha^{-g^{k}})}{2},\quad\text{wenn } k=0,1,2,\ldots\mu-1\text{ und }\\ c_k^{h}&=\frac{(\beta^{h},\alpha^{g^{k}})-(\beta^{h},\alpha^{-g^{k}})}{2i},\quad\text{wenn } k=\mu,\mu+1,\ldots 2\mu-1; \end{aligned}\]
und da
\[(\beta^{h},\alpha^{g^{k}})=\beta^{-kh}(\beta^{h},\alpha);\quad(\beta^{h},\alpha^{-g^{k}})=(-1)^{h}\beta^{-kh}(\beta^{h},\alpha)\]
ist, so nehmen diese Ausdrücke folgende einfache Gestalt an:
\[\EqKey{or-eq-401-25}\left\{\begin{aligned} c_k^{h}&=\left(\frac{1+(-1)^{h}}{2}\right)\beta^{-kh}(\beta^{h},\alpha),\quad\text{für } k=0,1,2,\ldots\mu-1,\\ c_k^{h}&=\left(\frac{1-(-1)^{h}}{2i}\right)\beta^{-kh}(\beta^{h},\alpha),\quad\text{für } k=\mu,\mu+1,\ldots 2\mu-1. \end{aligned}\right. \tag*{25.}\]
Die Größen \(c_k^{h}\) haben, wie man hieraus sieht, die Eigenschaft, daß sie gleich Null werden: erstens wenn \(h\) ungerade ist und \(k\) einen der Werthe \(0\), \(1\), \NFolio{K34}{105}\(2\), \(\ldots\) \(\mu-1\) hat; zweitens wenn \(h\) gerade ist und \(k\) einen der Werthe \(\mu\), \(\mu+1\), \(\ldots\) \(2\mu-1\) hat. Vermöge dieser beiden Eigenschaften zerfällt die Determinante der Größen \(c_k^{h}\) in ein Product zweier Determinanten und man hat
\[\EqKey{or-eq-401-26}\sum\pm c_0^{0}c_1^{1}c_2^{2}\ldots c_{\lambda-2}^{\lambda-2}=\sum\pm c_0^{0}c_1^{2}c_2^{4}\ldots c_{\mu-1}^{2\mu-1}\Sic{259}.\sum\pm c_{\mu}^{1}c_{\mu+1}^{3}c_{\mu+2}^{5}\ldots c_{2\mu-1}^{2\mu-1}. \tag*{26.}\]

Diese beiden Determinanten lassen sich nun mittels der gefundenen Ausdrücke der Größen \(c_k^{h}\) sehr leicht finden. Aus den Gleichungen \Go{or-eq-401-25}{(25.)} folgt nämlich
\[\begin{aligned} c_k^{2h}&=\beta^{-2hk}(\beta^{2h},\alpha),&\quad&\text{wenn } k=0,1,2,\ldots\mu-1,\\ c_k^{2h+1}&=-i\beta^{-(2h+1)k}(\beta^{2h+1},\alpha),&\quad&\text{wenn } k=\mu,\mu+1,\ldots 2\mu-1, \end{aligned}\]
und da \((\beta^{2h},\alpha)\) und \(-i(\beta^{2h+1},\alpha)\) den untern Index \(k\) nicht enthalten, so haben alle Glieder der ersten dieser beiden Determinanten den gemeinschaftlichen Factor \((1,\penalty300 \alpha)(\beta^{2},\penalty300 \alpha)(\beta^{4},\penalty300 \alpha)\ldots(\beta^{\lambda-3},\penalty300 \alpha)\), und der andere Factor ist die Determinante der Größen \(\beta^{-2hk}\); eben so haben alle Glieder der zweiten dieser Determinanten den gemeinschaftlichen Factor \((\beta,\penalty300 \alpha),\penalty300 (\beta^{3},\penalty300 \alpha)\ldots(\beta^{\lambda-2},\penalty300 \alpha).i^{\mu}\), und als der andere Factor bleibt die Determinante der Größen \(\beta^{-(2h+1)k}\). Die beiden Determinanten der Größen \(\beta^{-2hk}\) und \(\beta^{-(2h+1)k}\), deren eine gleich dem Producte der Differenzen je zweier der Größen \(1\), \(\beta^{-2}\), \(\beta^{-4}\), \(\ldots\) \(\beta^{-(\lambda-3)}\), die andere gleich dem Producte\Sic{260} je zweier der Größen \(\beta^{-1}\), \(\beta^{-3}\), \(\beta^{-5}\), \(\ldots\) \(\beta^{-(\lambda-2)}\) ist, sind, wie leicht zu zeigen, einander gleich, und zwar ist jede gleich \(\mu^{\frac{1}{2}\mu}\); also hat man
\[\begin{aligned} \sum\pm c_0^{0}c_1^{2}c_2^{4}\ldots c_{\mu-1}^{\lambda-3}&=\mu^{\frac{1}{2}\mu}(1,\alpha)(\beta^{2},\alpha)(\beta^{4},\alpha)\ldots(\beta^{\lambda-3},\alpha),\\ \sum\pm c_{\mu}^{1}c_{\mu+1}^{3}c_{\mu+2}^{5}\ldots c_{2\mu-1}^{\lambda-2}&=\mu^{\frac{1}{2}\mu}(\beta,\alpha)(\beta^{3},\alpha)\ldots(\beta^{\lambda-2},\alpha).i^{\mu}, \end{aligned}\]
mithin vermöge der Gleichung \Go{or-eq-401-26}{(26.)},
\[\sum\pm c_0^{0}c_1^{1}c_2^{2}\ldots c_{\lambda-2}^{\lambda-2}=\mu^{\mu}(1,\alpha)(\beta,\alpha)(\beta^{2},\alpha)\ldots(\beta^{\lambda-2},\alpha)\Sic{261},\]
und da
\[(1,\alpha)=-1,\quad(\beta^{k},\alpha)(\beta^{-k},\alpha)=\pm\lambda,\quad(\beta^{\mu},\alpha)=(-1,\alpha)=\pm\sqrt{\pm\lambda}\]
ist, so ergiebt sich, je zwei solcher Factoren zusammenfassend:
\[\sum\pm c_0^{0}c_1^{1}c_2^{2}\ldots c_{\lambda-2}^{\lambda-2}=\pm\mu^{\mu}\lambda^{\mu-1}.\sqrt{\pm\lambda}.i^{\mu}.\]
Das Vorzeichen unter der Wurzel \(\sqrt{\pm\lambda}\) ist bekanntlich so zu nehmen, daß es \(+\) ist, wenn \(\lambda\) von der Form \(4n+1\), also \(\frac{1}{2}(\lambda-1)=\mu\) eine grade Zahl ist, aber \(-\), wenn \(\lambda\) von der Form \(4n+3\), also \(\frac{1}{2}(\lambda-1)=\mu\) eine ungerade Zahl ist. Im ersteren Falle wird \(i^{\mu}=\pm 1\), im zweiten Falle \(i^{\mu}=\pm i\), also ist
\[\sum\pm c_0^{0}c_1^{1}c_2^{2}\ldots c_{\lambda-2}^{\lambda-2}=\pm\mu^{\mu}\lambda^{\mu-\frac{1}{2}};\] \NFolio{K34}{106}mithin endlich, vermöge Gleichung \Go{or-eq-401-24}{(24.)}, weil \(\lambda-1=2\mu\) ist:
\[\sum\pm\frac{\partial u}{\partial x}\cdot\frac{\partial u_1}{\partial x_1}\cdot\frac{\partial u_2}{\partial x_2}\ldots\frac{\partial u_{\lambda-2}}{\partial x_{\lambda-2}}=\frac{\lambda^{\mu-\frac{1}{2}}}{2^{\mu}}.\]
Hiernach verwandelt sich das \(\lambda-1\)fache Integral der Gleichung \Go{or-eq-400-20}{(20.)}, dessen Variabeln \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\) sind, durch Division mit dieser Functional-Determinante in ein anderes, dessen Variabeln \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{\lambda-2}\) sind, und man erhält
\[\EqKey{or-eq-402-27}\sum\frac{s-1}{(Nf(\alpha))^{s}}=\frac{2^{\mu-1}}{\lambda^{\mu+\frac{1}{2}}}\int^{(\lambda-1)}du\,du_1\,du_2\ldots du_{\lambda-2}\quad(\text{für } s=1). \tag*{27.}\]

Ich unterwerfe nun dieses Integral wieder einer neuen Transformation, indem ich statt der Variabeln \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{\lambda-2}\) die neuen \(v\), \(v_1\), \(v_2\), \(\ldots\) \(v_{\mu-1}\), \(w\), \(w_1\), \(w_2\), \(\ldots\) \(w_{\mu-1}\) einführe, welche mittels der Gleichungen
\[u_k=e^{v_k}.\cos w_k,\quad u_{k+\mu}=e^{v_k}.\sin w_k\]
bestimmt sind, wo \(k\) die Werthe \(0\), \(1\), \(2\), \(\ldots\) \(\mu-1\), hat. Es läßt sich hier die Functional-Determinante, welche die partiellen Differentialquotienten der Variabeln \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{\lambda-2}\) in Beziehung auf die neu einzuführenden Variabeln \(v\), \(v_1\), \(\ldots\) \(v_{\mu-1}\), \(w\), \(w_1\), \(\ldots\) \(w_{\mu-1}\) genommen enthält, leichter finden, als die umgekehrte, weshalb wir diese zur Transformation des Integrals benutzen wollen. Mittels der Ausdrücke
\[\begin{aligned} \frac{\partial u_k}{\partial v_k}&=+e^{v_k}\cos w_k,&\quad\frac{\partial u_{k+\mu}}{\partial v_k}&=+e^{v_k}\sin w_k,\\ \frac{\partial u_k}{\partial w_k}&=-e^{v_k}\sin w_k,&\quad\frac{\partial u_{k+\mu}}{\partial w_k}&=+e^{v_k}\cos w_k, \end{aligned}\]
welche für alle Werthe \(k=0\), \(1\), \(2\), \(\ldots\) \(\mu-1\) gelten, und da allgemein \(\frac{\partial u_k}{\partial v_h}\), so wie \(\frac{\partial u_k}{\partial w_h}\), mit Ansnahme\Sic{262} der beiden Fälle \(h=k\) und \(h+\mu=k\), gleich Null sind, kann man, nach bekannten Sätzen, den Werth dieser Functional-Determinante leicht finden, weshalb wir uns mit der Herleitung derselben nicht aufhalten, sondern nur das Resultat geben, welches
\[\sum\pm\frac{\partial u}{\partial v}\frac{\partial u_1}{\partial v_1}\ldots\frac{\partial u_{\mu}}{\partial w}\frac{\partial u_{\mu+1}}{\partial w_1}\ldots\frac{\partial u_{2\mu-1}}{\partial w_{\mu-1}}=e^{2v}.e^{2v_1}\ldots e^{2v_{\mu-1}}\text{ ist.}\]
Wird nun mittels dieser Functional-Determinante das Integral der Gleichung \Go{or-eq-402-27}{(27.)} transformirt, so erhält man
\[\sum\frac{s-1}{(Nf\alpha)^{s}}=\frac{2^{\mu-1}}{\lambda^{\mu+\frac{1}{2}}}\int^{(\lambda-1)}e^{2v}.e^{2v_1}\ldots e^{2v_{\mu-1}}dv\,dv_1\ldots dv_{\mu-1}dw\,dw_1\ldots dw_{\mu-1}, \tag*{28.}\]
für \(s=1\). Die einschränkenden Bedingungen, welche die Grenzen der \NFolio{K34}{107}Integrationen für die ursprünglichen Variabeln \(x\), \(x_1\), \(x_2\), \(\ldots\) \(x_{\lambda-2}\) bestimmen, nämlich die in den Gleichungen \Go{or-eq-400-19}{(19.)} enthaltenen, verbunden mit der Bedingung \(Nf(\alpha)<1\), werden nun, weil allgemein \(f(\alpha^{g^{k}}).f(\alpha^{-g^{k}})=e^{2v_k}\) ist, für die neuen Variabeln folgendermaßen dargestellt:
\[\EqKey{or-eq-403-29}\left\{\begin{aligned} l\varepsilon_1(\alpha)z_1+l\varepsilon_2(\alpha)z_2+\ldots+l\varepsilon_{\mu-1}(\alpha)z_{\mu-1}&=v\\ l\varepsilon_1(\alpha^{g})z_1+l\varepsilon_2(\alpha^{g})z_2+\ldots+l\varepsilon_{\mu-1}(\alpha^{g})z_{\mu-1}&=v_1\\ \hdotsfor{2}\\ l\varepsilon\Sic{263}(\alpha^{g^{\mu-2}})z_1+l\varepsilon_2(\alpha^{g^{\mu-2}})z_2+\ldots+l\varepsilon_{\mu-1}(\alpha^{g^{\mu-2}})z_{\mu-1}&=v_{\mu-2}, \end{aligned}\right. \tag*{29.}\]
wo \(z_1\), \(z_2\), \(\ldots\) \(z_{\mu-1}\) beliebige, zwischen \(0\) und \(1\) liegende Größen sind und
\[e^{2v}.e^{2v_1}.e^{2v_2}\ldots e^{2v_{\mu-1}}<1\text{ ist.}\]
Diese Bedingungen enthalten die Größen \(w\), \(w_1\), \(w_2\), \(\ldots\) \(w_{\mu-1}\) gar nicht, und da
\[\operatorname{tang} w_k=\frac{u_{\mu+k}}{u_k} \tag*{30.}\]
ist und dieser Bruch wegen der Werthe der \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-1}\Sic{264}\), welche nur, \(\mu\) Bedingungsgleichungen unterworfen, von \(-\infty\) bis \(+\infty\) variiren können, selbst von \(-\infty\) bis \(+\infty\) variirt, und nach den Ausdrücken von \(u_k\) und \(u_{k+\mu}\), welche ebenfalls sowohl positiv als negativ sein können, auch \(\sin w_k\) und \(\cos w_k\) sowohl positive als negative Werthe annehmen müssen: so folgt, daß \(w_k\) in den Grenzen \(-\frac{1}{2}\pi\) bis \(+\frac{3}{2}\pi\) zu nehmen ist. Führt man nun alle Integrationen in Beziehung auf die Variabeln \(w\), \(w_1\), \(\ldots\) \(w_{\mu-1}\) in diesen Grenzen aus, so erhält man
\[\sum\frac{s-1}{(Nf\alpha)^{s}}=\frac{2^{2\mu-1}.\pi^{\mu}}{\lambda^{\mu+\frac{1}{2}}}\int^{(\mu)}e^{2v}e^{2v_1}\ldots e^{2v_{\mu-1}}dv\,dv_1\ldots da_{\mu-1}\Sic{265}. \tag*{31.}\]

Ich führe nun zunächst weiter die Integration in Bezug auf die bestimmte Variable \(v_{\mu-1}\) aus. Da \(\int e^{2v_{\mu-1}}dv_{\mu-1}=\frac{1}{2}e^{2v_{\mu-1}}\) ist, und da \(e^{2v}.e^{2v_1}\ldots e^{2v_{\mu-1}}\) in den Grenzen \(0\) und \(1\) liegen muß, also \(v_{\mu-1}\) in den Grenzen \(e^{2v_{\mu-1}}=0\) bis \(e^{2v_{\mu-1}}=e^{-2v}.e^{-2v_1}\ldots e^{-2v_{\mu-2}}\) zu nehmen ist, so wird
\[\sum\frac{s-1}{(Nf\alpha)^{s}}=\frac{2^{2\mu-2}.\pi^{\mu}}{\lambda^{\mu+\frac{1}{2}}}\int^{(\mu-1)}dv\,dv_1\ldots dv_{\mu-2}. \tag*{32.}\]

Endlich werden noch statt der Variabeln \(v\), \(v_1\), \(\ldots\) \(v_{\mu-2}\) die Variabeln \(z_1\), \(z_2\), \(\ldots\) \(z_{\mu-1}\) eingeführt, welche durch die Gleichungen \Go{or-eq-403-29}{(29.)} bestimmt und für welche alle Integrationen in den Grenzen \(0\) und \(1\) auszuführen sind. Hierzu braucht man die Determinante dieses Systems lineärer Gleichungen \Go{or-eq-403-29}{(29.)}, welche ich durch \(\Delta\) bezeichne, durch deren Anwendung \NFolio{K34}{108}man sogleich
\[\sum\frac{s-1}{(Nf\alpha)^{s}}=\frac{2^{2\mu-2}\pi^{\mu}\Delta}{\lambda^{\mu+\frac{1}{2}}}\int^{(\mu-1)}dz_1\,dz_2\ldots dz_{\mu-1}\]
erhält; und da alle Integrationen in Bezug auf \(z_1\), \(z_2\), \(\ldots\) \(z_{\mu-1}\) in den Grenzen \(0\) und \(1\) auszuführen sind, so hat dieses \(\mu-1\)fache Integral selbst den Werth \(1\) und es ist
\[\sum\frac{s-1}{(Nf\alpha)^{s}}=\frac{2^{2\mu-2}.\pi^{\mu}.\Delta}{\lambda^{\mu+\frac{1}{2}}},\quad\text{für } s=1. \tag*{33.}\]

Es ist nun weiter zu zeigen, daß auch die übrigen Glieder des Ausdrucks \Go{or-eq-398-12}{(12.)} alle denselben Werth haben, wie dieses erste, für \(s=1\); d. h. daß allgemein
\[\sum\frac{s-1}{(Nf_k(\alpha))^{s}}=\sum\frac{s-1}{(Nf(\alpha))^{s}},\quad\text{für } s=1\]
ist, wo \(f_k(\alpha)\) alle idealen complexen Zahlen einer bestimmten Classe bezeichnet. Diese Zahlen \(f_k(\alpha)\), da sie äquivalent sind, haben alle einen und denselben idealen Multiplicator \(\varphi(\alpha)\), mit welchem multiplicirt sie zu \emph{wirklichen} complexen Zahlen werden, und es ist, wenn \(\varphi(\alpha)f_k(\alpha)=F_k(\alpha)\) gesetzt wird:
\[\EqKey{or-eq-406-34}\sum\frac{s-1}{(Nf_k(\alpha))^{s}}=N\varphi(\alpha)\sum\frac{s-1}{(NF_k(\alpha))^{s}},\quad\text{für } s=1; \tag*{34.}\]
wo \(F_k(\alpha)\) alle wirklichen complexen Zahlen bedeutet, welche den bestimmten idealen Factor \(\varphi(\alpha)\) haben. Die Untersuchung des Werths der Summe
\[\sum\frac{s-1}{(NF_k(\alpha))^{s}},\quad\text{für } s=1,\]
ist der obigen Untersuchung der entsprechenden Summe für die complexen Zahlen \(f(\alpha)\) vollkommen gleich; nur daß hier noch gewisse einschränkende Bedingungen hinzutreten, welche die Coëfficienten der wirklichen complexen Zahl \(F_k(\alpha)\) erfüllen müssen, damit \(F_k(\alpha)\) den idealen complexen Factor \(\varphi(\alpha)\) enthalte. Die Bedingung, daß eine wirkliche complexe Zahl einen gegebenen idealen Factor enthalte, wird aber, wie wir in der Abhandlung 16. Band 35. dieses Journals gezeigt haben, immer durch eine Anzahl Congruenz-Bedingungen ausgedrückt, welche die Coëfficienten der wirklichen complexen Zahl erfüllen müssen und welche durch die idealen Primfactoren dieses idealen Factors vollkommen bestimmt sind. Es möge nun \(\varphi(\alpha)\), in seine idealen Primfactoren zerlegt, einen bestimmten der Primfactoren der zum Exponenten \(d\) gehörenden realen Primzahl \(q_d\) genau \(m\) mal enthalten, ferner einen bestimmten der Primfactoren der zum Exponenten \(d'\) gehörenden Primzahl \(q_{d'}'\) genau \(m'\) mal, u. s. w., so wird, wie wir in der oft erwähnten \NFolio{K34}{109}Abhandlung gezeigt haben, die Bedingung, daß \(F_k(\alpha)\) den ersten dieser Primfactoren \(m\) mal enthalte, genau durch \(d\) Congruenzen für den Modul \(q_d^{m}\) ausgedrückt, welche in Beziehung auf die Coëfficienten der wirklichen complexen Zahl \(F_k(\alpha)=x\alpha+x_1\alpha^{g}+x_2\alpha^{g^{2}}+\ldots+x_{\lambda-2}\alpha^{g^{\lambda-2}}\) lineär sind. Eben so wird die Bedingung, daß \(F_k(\alpha)\) den andern Primfactor \(m'\) mal enthalte, durch \(d'\) solche Congruenzen für den Modul \(q_{d'}'^{m'}\) ausgedrückt; u. s. w. Eine einzige lineäre Congruenz unter den Größen \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\) für den Modul \(q_d^{m}\) macht aber, daß von allen den Werth-Systemen dieser Größen, welche den übrigen Bedingungen genügen, nur der \(q_d^{m}\)te Theil zu nehmen ist, und \(d\) solche Congruenz-Bedingungen zusammen machen demgemäß, daß nur der \(q_d^{md}\)te Theil gelten kann. Eben so bewirken die \(d'\) lineären Congruenzen, \(\mo{q_{d'}'^{m'}}\), daß von den Werthsystemen der \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\) nur der \(q_{d'}^{m'd'}\Sic{266}\)te Theil zu nehmen ist, u. s. w. Der Werth der Summe \(\sum\frac{s-1}{(NF_k(\alpha))^{s}}\) ist also genau gleich dem \(q_{d}^{md}.q_{d'}'^{m'd'}\ldots\) ten Theile der Summe \(\sum\frac{s-1}{(Nf\alpha)^{s}}\), für \(s=1\), wenn \(F_k(\alpha)\) alle wirklichen complexen Zahlen bedeutet, welche den idealen Factor \(\varphi(\alpha)\) enthalten, und \(f(\alpha)\) alle wirklichen complexen Zahlen ohne Ausnahme. Die Gleichung \Go{or-eq-406-34}{(34.)} geht daher in
\[\sum\frac{s-1}{(Nf_k(\alpha))^{s}}=\frac{N\varphi(\alpha)}{q_{d}^{md}.q_{d'}'^{m'd'}\ldots}\sum\frac{s-1}{(Nf(\alpha))^{s}},\quad\text{für } s=1, \tag*{35.}\]
über, und da vermöge der idealen Primfactoren, welche \(\varphi(\alpha)\) nach der Voraussetzung enthält, \(N\varphi(\alpha)=q_{d}^{md}.q_{d'}'^{m'd'}\ldots\) ist, so hat man endlich
\[\sum\frac{s-1}{(Nf_k(\alpha))^{s}}=\sum\frac{s-1}{(Nf(\alpha))^{s}};\quad\text{für } s=1; \tag*{36.}\]
was zu beweisen war.

Da wir nun den Werth des ersten Gliedes der Gleichung \Go{or-eq-398-12}{(12.)} gefunden und bewiesen haben, daß alle diese Glieder, deren Anzahl gleich \(H\), der Anzahl aller nicht äquivalenten Classen ist, einander gleich sind, so haben wir folgenden zweiten Ausdruck des Werths der Reihe \(R\), für \(s=1\):
\[R=\frac{2^{2\mu-2}.\pi^{\mu}.\Delta.H}{\lambda^{\mu+\frac{1}{2}}},\quad\text{für } s=1; \tag*{37.}\]
und da der erste Ausdruck derselben Reihe nach der Gleichung \Go{or-eq-396-11}{(11.)}
\NFolio{K34}{110}\[R=\pm\frac{\pi^{\frac{1}{2}(\lambda-1)}.2^{\frac{1}{2}(\lambda-3)}.P.D}{\lambda^{\lambda-\frac{3}{2}}}\quad\text{für } s=1\]
war, so haben wir endlich, durch Gleichsetzung beider Ausdrücke:
\[\frac{2^{2\mu-2}.\pi^{\mu}.\Delta.H}{\lambda^{\mu+\frac{1}{2}}}=\frac{\pi^{\frac{1}{2}(\lambda-1)}.2^{\frac{1}{2}(\lambda-3)}.P.D}{\lambda^{\lambda-\frac{3}{2}}},\]
also, nach gehöriger Reduction, da \(\mu=\frac{1}{2}(\lambda-1)\) ist, für den gesuchten Ausdruck der Anzahl aller nichtäquivalenten Classen der aus \(\lambda\)ten Wurzeln der Einheit gebildeten idealen complexen Zahlen:
\[\EqKey{or-eq-407-38}H=\frac{P.D}{(2\lambda)^{\mu-1}.\Delta}. \tag*{38.}\]

Der bessern Übersicht wegen wiederhole ich hier noch einmal die Bedeutung der einzelnen in dieser Formel vorkommenden Zeichen. Es ist \(\mu=\frac{1}{2}(\lambda-1)\); ferner ist
\[P=\varphi(\beta)\varphi(\beta^{3})\varphi(\beta^{5})\ldots\varphi(\beta^{2\mu-1}),\]
wenn
\[\varphi(\beta)=1+g_1\beta+g_2\beta^{2}+g_3\beta^{3}+\ldots+g_{\lambda-2}\beta^{\lambda-2},\]
\(g_1\), \(g_2\), \(g_3\), \(\ldots\) \(g_{\lambda-2}\) die kleinsten positiven Reste sind, welche die Potenzen \(g\), \(g^{2}\), \(g^{3}\), \(\ldots\) \(g^{\lambda-2}\) einer primitiven Wurzel der Primzahl \(\lambda\) für den Modul \(\lambda\) geben, und \(\beta\) eine primitive Wurzel der Gleichung \(\beta^{\lambda-1}=1\) ist. Ferner ist \(D\) die Determinante des Systems folgender Größen:
\[\begin{array}{llll} le(\alpha), & le(\alpha^{g}), & \ldots & le(\alpha^{g^{\mu-2}}),\\ le(\alpha^{g}), & le(\alpha^{g^{2}}), & \ldots & le(\alpha^{g^{\mu-1}}),\\ \hdotsfor{4}\\ le(\alpha^{g^{\mu-2}}), & le(\alpha^{g^{\mu-1}}), & \ldots & le(\alpha^{g^{2\mu-4}}). \end{array}\]
Sodann ist
\[e(\alpha)=\sqrt{\left(\frac{(1-\alpha^{g})(1-\alpha^{-g})}{(1-\alpha)(1-\alpha^{-1})}\right)}\]
und \(\Delta\) die Determinante des Systems
\[\begin{array}{llll} l\varepsilon_1(\alpha), & l\varepsilon_2(\alpha), & \ldots & l\varepsilon_{\mu-1}(\alpha),\\ l\varepsilon_1(\alpha^{g}), & l\varepsilon_2(\alpha^{g}), & \ldots & l\varepsilon_{\mu-1}(\alpha^{g}),\\ \hdotsfor{4}\\ l\varepsilon_1(\alpha^{g^{\mu-2}}), & l\varepsilon_2(\alpha^{g^{\mu-2}}), & \ldots & l\varepsilon_{\mu-1}(\alpha^{g^{\mu-2}}), \end{array}\]
wo \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\), \(\ldots\) \(\varepsilon_{\mu-1}(a\Sic{267})\) ein System von Fundamental-Einheiten sind.

\ShortRule
\NFolio{K34}{111}Da eine vollständige Theorie der aus \(\lambda\)ten Wurzeln der Einheit gebildeten complexen Zahlen zugleich mit die Theorie der aus den Perioden dieser Wurzeln gebildeten complexen Zahlen umfassen muß und in vielen Stücken sich sogar auf diese stützt, so habe ich nicht versäumt, auch die Ausdrücke für die Anzahl der nichtäquivalenten Classen dieser aus Perioden gebildeten idealen complexen Zahlen vollständig auszuarbeiten. Die anzuwendenden Principien, so wie die Ausführung derselben im Einzelnen, sind aber mit den hier entwickelten so übereinstimmend, daß ich die Entwicklung dieser Ausdrücke hier übergehe und mich darauf beschränke, nur die Resultate den Lesern mitzutheilen.

Ordnet man die \(\lambda\)ten Wurzeln der Einheit \(\alpha\), \(\alpha^{g}\), \(\alpha^{g^{2}}\), \(\ldots\) \(\alpha^{g^{\lambda-2}}\) nach den \Name{Gaußischen} Perioden, und zwar in \(e\) Perioden von je \(f\) Gliedern, wo \(e.f=\lambda-1\) ist, bildet die aus diesen Perioden zusammengesetzten complexen Zahlen und theilt dieselben und ihre sämmtlichen idealen Factoren in alle nichtäquivalenten Classen ein, welche für dieselben bestehen und deren Anzahl gleich \(H\) sei: so müssen in dem Ausdrucke des \(H\) die beiden Fälle unterschieden werden, wo \(f\) \emph{gerade} und wo \(f\) \emph{ungerade} ist, und man erhält dann folgende Resultate.

\emph{Erstens}, wenn \(f\) \emph{gerade} ist, d. h. wenn die Perioden aus einer \emph{geraden} Anzahl von Wurzeln der Gleichung \(\alpha^{\lambda}=1\) bestehen, ist
\[\EqKey{or-eq-412-39}H=\frac{D}{\Delta}; \tag*{39.}\]
wo \(D\) die Determinante folgender \((e-1)^{2}\) Größen:
\[\begin{array}{llll} lE(\alpha), & lE(\alpha^{g}), & \ldots & lE(\alpha^{g^{e-2}}),\\ lE(\alpha^{g}), & lE(\alpha^{g^{2}}) & \ldots & lE(\alpha^{g^{e-1}}),\\ \hdotsfor{4}\\ lE(\alpha^{g^{e-2}}), & lE(\alpha^{g^{e-1}}), & \ldots & lE(\alpha^{g^{2e-4}}) \end{array}\]
und
\[E(\alpha)=\sqrt{\left(\frac{(1-\alpha^{g})(1-\alpha^{g^{e+1}})\ldots(1-\alpha^{g^{(f-1)e+1}})}{(1-\alpha)(1-\alpha^{g^{e}})\ldots(1-\alpha^{g^{(f-1)e}})}\right)}\]
ist; welches eine aus den \(e\) Perioden von je \(f\) Gliedern gebildete complexe Einheit und wo \(\Delta\) die Determinante folgender \((e-1)^{2}\) Größen ist:
\NFolio{K34}{112}\[\begin{array}{llll} l\varepsilon_1(\alpha), & l\varepsilon_2(\alpha), & \ldots & l\varepsilon_{e-1}(\alpha),\\ l\varepsilon_1(\alpha^{g}), & l\varepsilon_2(\alpha^{g}), & \ldots & l\varepsilon_{e-1}(\alpha^{g}),\\ \hdotsfor{4}\\ l\varepsilon_1(\alpha^{g^{e-2}}), & l\varepsilon_2(\alpha^{g^{e-2}}), & \ldots & l\varepsilon_{e-1}(\alpha^{g^{e-2}}). \end{array}\]
\(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\), \(\ldots\) \(\varepsilon_{e-1}(\alpha)\) ist ein System von Fundamental-Einheiten, welche aus den \(e\) Perioden von je \(f\) Gliedern gebildet sind.

\emph{Zweitens}, wenn \(f\) \emph{ungerade} ist, d. h. wenn die Perioden aus einer \emph{ungeraden} Anzahl von Wurzeln der Gleichung \(\alpha^{\lambda}=1\) bestehen, so ist
\[H=\frac{P.D}{2^{\frac{1}{2}e-1}\Delta}, \tag*{40.}\]
wo \(D\) die Determinante folgender \(\frac{1}{2}(e-1)^{2}\Sic{268}\) Größen:
\[\begin{array}{llll} lE(\alpha), & lE(\alpha^{g}), & \ldots & lE(\alpha^{g^{\frac{1}{2}e-2}}),\\ lE(\alpha^{g}), & lE(\alpha^{g^{2}}), & \ldots & lE(\alpha^{g^{\frac{1}{2}e-1}}),\\ \hdotsfor{4}\\ lE(\alpha^{g^{\frac{1}{2}e-2}}), & lE(\alpha^{g^{\frac{1}{2}e-1}}), & \ldots & lE(\alpha^{g^{e-4}}) \end{array}\]
und
\[E(\alpha)=\sqrt{\left(\frac{(1-\alpha^{g})(1-\alpha^{g^{\frac{1}{2}e+1}})\ldots(1-\alpha^{g^{(2f-1)\frac{1}{2}e+1}})}{(1-\alpha)(1-\alpha^{g^{\frac{1}{2}e}})\ldots(1-\alpha^{g^{(2f-1)\frac{1}{2}e}}}\right)}\Sic{269}\]
ist; welches eine aus \(\frac{1}{2}e\) Perioden von je \(2f\) Gliedern gebildete complexe Einheit ist. Ferner ist \(\Delta\) die Determinante folgender \((\frac{1}{2}e-1)^{2}\) Größen:
\[\begin{array}{llll} l\varepsilon_1(\alpha), & l\varepsilon_2(\alpha), & \ldots & l\varepsilon_{\frac{1}{2}e-1}(\alpha)\\ l\varepsilon_1(\alpha^{g}), & l\varepsilon_2(\alpha^{g}), & \ldots & l\varepsilon_{\frac{1}{2}e-1}(\alpha^{g})\\ \hdotsfor{4}\\ l\varepsilon_1(\alpha^{g^{\frac{1}{2}e-2}}), & l\varepsilon_2(\alpha^{g^{\frac{1}{2}e-2}}), & \ldots & l\varepsilon_{\frac{1}{2}e-1}(\alpha^{g^{\frac{1}{2}e-2}}) \end{array}\]
und \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\), \(\ldots\) \(\varepsilon_{\frac{1}{2}e-1}(\alpha)\) ist ein System von Fundamental-Einheiten, welche aus den \(\frac{1}{2}e\) Perioden von je \(2f\) Gliedern gebildet sind, wobei endlich \(P\) folgendes Product bezeichnet:
\[\begin{aligned} P&=\varphi(\beta)\varphi\Sic{270}\beta^{3})\varphi(\beta^{5})\ldots\varphi(\beta^{e-1})\\ \varphi(\beta)&=A+A_1\beta+A_2\beta^{2}+\ldots+A_{e-1}\beta^{e-1}\\ A&=\frac{1}{\lambda}(1+g_{e}+g_{2e}+\ldots+A_{(f-1)e}\Sic{271})\\ A_1&=\frac{1}{\lambda}(g_1+g_{e+1}+g_{2e+1}+\ldots+g_{(f-1)e+1})\\ \hdotsfor{2}\\ A_{e-1}&=\frac{1}{\lambda}(g_{e-1}+g_{2e-1}+g_{3e-1}+\ldots+g_{fe-1}). \end{aligned}\] \NFolio{K34}{113}\(g_1\), \(g_2\), \(\ldots\) \(g_{\lambda-2}\) bezeichnen, wie oben, die kleinsten positiven Reste, welche die Potenzen einer primitiven Wurzel \(g\), \(g^{2}\), \(g^{3}\), \(\ldots\) \(g^{\lambda-2}\) für den Modul \(\lambda\) geben, und \(\beta\) ist eine primitive Wurzel der Gleichung \(\beta^{e}=1\).

Ich füge noch einige Bemerkungen über die angegebenen Resultate hinzu. Die Anzahl \(H\) der nichtäquivalenten Classen aller aus den einfachen Wurzeln \(\alpha\), \(\alpha^{g}\), \(\ldots\) \(\alpha^{g^{\lambda-2}}\) gebildeten complexen Zahlen und der idealen Factoren derselben, welche in der Formel \Go{or-eq-407-38}{(38.)} gegeben ist, besteht aus zwei wesentlich verschiedenen Factoren, nämlich dem Factor \(\frac{P}{(2\lambda)^{\mu-1}}\) und dem Factor \(\frac{D}{\Delta}\); welche beide für sich ganze Zahlen sind. Für den Factor \(\frac{D}{\Delta}\) folgt dies unmittelbar aus der Gleichung \Go{or-eq-412-39}{(39.)}, welche zeigt, daß dasselbe \(\frac{D}{\Delta}\) für sich die Anzahl aller nichtäquivalenten Classen für die aus den zweigliedrigen Perioden zu bildenden idealen complexen Zahlen darstellt, also nothwendig eine ganze Zahl ist. Um in Beziehung auf den andern Factor des \(H\) in der Formel \Go{or-eq-407-38}{(38.)} Dasselbe zu zeigen, verwandele ich die Factoren von der Form \(\varphi(\beta^{2n-1})\), aus denen \(P\) zusammengesetzt ist, nämlich
\[\varphi(\beta^{2n-1})=1+g_1\beta^{2n-1}+g_2\beta^{2(2n-1)}+\ldots+g_{\lambda-2}\beta^{(\lambda-2)(2n-1)}\]
mit Hülfe der Gleichung \(\beta^{\mu}=-1\) und \(g_{k+\mu}=\lambda-g_k\) in die Form
\[\begin{aligned} \varphi(\beta^{2n-1})=&2-\lambda+(2g_1-\lambda)\beta^{2n-1}+(2g_2-\lambda)\beta^{2(2n-1)}+\ldots\\ &+(2g_{\mu-1}-\lambda)\beta^{(\mu-1)(2n-1)}, \end{aligned}\]
in welchem Ausdrucke alle Coëfficienten der einzelnen Glieder ungerade Zahlen sind. Es kommt nun darauf an, wie viel mal \(\mu\) den Factor \(2\) enthält. Setzt man deshalb \(\mu=2^{r}.\nu\), wo \(\nu\) ungerade ist und \(r\) auch gleich Null sein kann, und addirt zu dem Ausdrucke des \(\varphi(\beta^{2n-1})\) die Gleichung
\[1-\beta^{2^{r}(2n-1)}+\beta^{2.2^{r}(2n-1)}-\ldots+\beta^{(\nu-1)2^{r}(2n-1)}=0,\]
so wie dieselbe Gleichung, multiplicirt mit \(\beta^{2n-1}\), \(\beta^{2(2n-1)}\), \(\ldots\) \(\beta^{(2^{r}-1)(2n-1)}\), welche für jeden Werth des \(n\) Statt hat, mit alleiniger Ausnahme des Falles \(2n-1=\nu\): so werden alle Coëfficienten in \(\varphi(\beta^{2n-1})\) zu graden Zahlen; also ist \(\varphi(\beta^{2n-1})\), mit Ausnahme des Falles \(2n-1=\nu\), immer durch \(2\) theilbar, und das Product \(P\), welches aus \(\mu\) solchen Factoren besteht, ist theilbar durch \(2^{\mu-1}\). Um weiter zu zeigen, daß \(P\) auch durch \(\lambda^{\mu-1}\) theilbar ist, multiplicire ich \(\varphi(\beta^{2n-1})\) \NFolio{K34}{114}mit \(g\beta^{2n-1}-1\), wo \(g\) eine primitive Wurzel und deshalb \(g^{\lambda-1}-1\) durch \(\lambda\) und \(g^{\mu}+1\) durch \(\lambda\) theilbar ist. Ich wähle auch, was immer angeht, die primitive Wurzel so, daß \(g^{\mu}+1\) den Factor \(\lambda\) nur \emph{einmal} enthält. Es wird alsdann
\[\begin{aligned} (g\beta^{2n-1}\Sic{272})\varphi(\beta^{2n-1})=&gg_{\lambda-2}-1+(gg_{\lambda-1}-g_1)\beta^{2n-1}+(gg_1-g_2)\beta^{2(2n-1)}+\ldots\\ &+(gg_{\lambda-3}-g_{\lambda-2})\beta^{(\lambda-2)(2n-1)}, \end{aligned}\]
und es sind nun alle Coëfficienten dieses Ausdrucks durch \(\lambda\) theilbar; wie aus der Congruenz \(g_k\equiv g^{k}, \mo{\lambda}\), sogleich erhellt. Setzt man nun in dem durch \(\lambda\) theilbaren Ausdrucke \((g\beta^{2n-1}\Sic{273})\varphi(\beta^{2n-1})\) nach einander \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu\) und bildet das Product, so erhält man \((g^{\mu}+1)P\) theilbar durch \(\lambda^{\mu}\), und da \(g^{\mu}+1\) den Factor \(\lambda\) nur einmal enthält, so muß \(P\) den Factor \(\lambda^{\mu-1}\) enthalten. Da wir nun bewiesen haben, daß \(P\) durch \(2^{\mu-1}\) und auch durch \(\lambda^{\mu-1}\) theilbar ist, so ist wirklich \(\frac{P}{(2\lambda)^{\mu-1}}\) eine ganze Zahl; wie behauptet wurde.

In Beziehung auf die Classenzahl der aus Perioden zu bildenden idealen complexen Zahlen tritt ein wesentlicher Unterschied auf, zwischen denen, bei welchen die Perioden eine ungerade oder eine gerade Anzahl von Gliedern enthalten. Wenn nämlich die Perioden eine ungerade Anzahl von Gliedern enthalten, so besteht immer die Classen-Anzahl aus zwei solchen verschiedenen ganzzahligen Factoren, während in den Ausdrücken für die Classenzahl bei den aus Perioden von gerader Gliederzahl gebildeten idealen complexen Zahlen nur der eine dieser beiden Factoren auftritt.

Für den Fall, wo es nur zwei Perioden giebt, deren jede aus \(\frac{1}{2}(\lambda-1)\) Gliedern besteht, geben die Formeln (39. und 40.) die Anzahl der Classen für die quadratischen Formen, deren Determinante eine Primzahl gleich \(\lambda\) ist, und zwar die eine für die positive Determinante \(\lambda\), die andere für dieselbe negative Determinante.

Eine sehr merkwürdige einfache Beziehung, in welcher die Classenzahlen der aus Perioden gebildeten idealen complexen Zahlen zur Classenzahl der aus den einfachen Wurzeln der Gleichung \(\alpha^{\lambda}=1\) gebildeten steht, ist die, daß jene immer aliquote genaue Theile von dieser sind, da, wo sie ihr nicht völlig gleich sind. Diese Eigenschaft würde sich aus den gefundenen Ausdrücken für die Classen-Anzahl allgemein nur sehr schwer entwickeln lassen: \NFolio{K34}{115}sie kann aber mit Leichtigkeit unmittelbar aus der Definition der Äquivalenz der idealen complexen Zahlen hergeleitet werden; wobei man nur den einen Satz braucht, daß die Classen-Anzahl stets eine endliche, bestimmte ist. Es mögen \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{e-1}\) \(e\) Perioden von je \(f\) Gliedern sein, wo \(ef=\lambda-1\) ist und ferner \(\varphi(\eta)\), \(\varphi_1(\eta)\), \(\varphi_2(\eta)\), \(\ldots\) \(\varphi_{h-1}(\eta)\) die \(h\) nichtäquivalenten Classen der aus diesen Perioden gebildeten idealen complexen Zahlen repräsentiren, und zwar so, daß \(\varphi(\eta)\) eine beliebige solche complexe Zahl der ersten Classe, \(\varphi_1(\eta)\) eine beliebige der zweiten Classe u. s. w. darstellt. Da nun die aus den Perioden gebildeten idealen complexen Zahlen alle in den aus den einfachen Wurzeln der Gleichung \(\alpha^{\lambda}=1\) gebildeten mit einbegriffen sind, so müssen die durch \(\varphi(\eta)\), \(\varphi_1(\eta)\), \(\ldots\) \(\varphi_{h-1}(\eta)\) repräsentirten Classen alle in den verschiedenen Classen dieser allgemeineren complexen Zahlen vorkommen, deren Anzahl gleich \(H\) sei. Es kann nun erstens der Fall eintreten, daß außer den \(h\) Classen, welche die aus Perioden gebildeten complexen idealen Zahlen geben, für die aus den einfachen Wurzeln der Gleichung \(\alpha^{\lambda}=1\) gebildeten gar keine andern Classen Statt haben, daß also \(h=H\) ist. Wenn dies aber nicht der Fall ist, so sei \(f(\alpha)\) eine ideale complexe Zahl, welche nicht in den \(h\) Classen vorkommt, in welchen \(\varphi(\eta)\), \(\varphi_1(\eta)\), \(\ldots\) \(\varphi_{h-1}(\eta)\) vorkommen: dann gehören, wie leicht zu zeigen ist, \(f(\alpha)\varphi(\eta)\), \(f(\alpha)\varphi_1(\eta)\), \(f(\alpha)\varphi_2(\eta)\), \(\ldots\) \(f(\alpha)\varphi_{h-1}(\eta)\) nur solchen Classen an, welche weder unter sich, noch mit den Classen, denen \(\varphi(\eta)\), \(\varphi_1(\eta)\), \(\varphi_2(\eta)\), \(\ldots\) \(\varphi_{h-1}(\eta)\) angehören, äquivalent sind. Wäre nämlich zunächst \(f(\alpha)\varphi_r(\eta)\) äquivalent \(f(\alpha)\varphi_s(\eta)\), so multiplicire ich beide mit demselben Multiplicator \(F(\alpha)\), welcher bewirkt, daß \(F(\alpha)f(\alpha)\) eine \emph{wirkliche} complexe Zahl ist; woraus dann folgen würde, daß \(\varphi_r(\eta)\) äquivalent \(\varphi_s(\eta)\) sein müßte; gegen die Voraussetzung. Wäre ferner \(f(\alpha)\varphi_r(\eta)\) äquivalent \(\varphi_s(\eta)\), so multiplicire ich beide mit einem solchen Multiplicator \(\Phi_r(\eta)\), welcher \(\Phi_r(\eta)\varphi_r(\eta)\) zu einer wirklichen complexen Zahl macht; woraus folgen würde, daß \(f(\alpha)\) äquivalent \(\Phi_r(\eta)\varphi_r\Sic{274}(\eta)\) sei, welches ebenfalls gegen die Voraussetzung ist, weil \(f(\alpha)\), wenn es einer aus den Perioden gebildeten idealen complexen Zahl äquivalent wäre, schon in den ersten \(h\) Classen, welche durch \(\varphi(\eta)\), \(\varphi_1(\eta)\), \(\ldots\) \(\varphi_{h-1}(\eta)\) repräsentirt sind, enthalten sein müßte. Eine einzige, nicht in diesen \(h\) Classen enthaltene complexe ideale Zahl macht also, daß eine neue Gruppe von \(h\) Classen hinzukommt. Eben so macht eine einzige nicht in diesen \(2h\) Classen enthaltene ideale complexe Zahl, daß eine ganze dritte Gruppe von \(h\) Classen, die weder unter sich, noch mit den vorigen äquivalent sind, hinzukommt: daß also \(3h\) Classen existiren; und so geht dies \NFolio{K34}{116}weiter, bis wirklich alle \(H\) Classen erschöpft sind, welche sich, wie hieraus zu ersehen ist, nur durch ein genaues Vielfaches von \(h\) erschöpfen lassen. Es ist also immer \(H\) ein Vielfaches von \(h\), oder \(h\) ein genau aliquoter Theil von \(H\); was zu beweisen war. Eben so wird bewiesen, daß wenn \(f'\) ein Vielfaches von \(f\) ist, und zugleich ein Theiler von \(\lambda-1\), die Classen-Anzahl der aus Perioden von je \(f'\) Gliedern gebildeten idealen complexen Zahlen immer ein genau aliquoter Theil von der Classen-Anzahl für diejenigen ist, welche aus Perioden von je \(f\) Gliedern gebildet sind.

Breslau, den 16ten Juni 1849.

\selectlanguage{german}\frenchspacing
\UnitStart{12}{PAPER 12}{12. Classen-Anzahl und Einheiten (1850)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 40 (1850), no.~7, pp.~117--129}
\PaperTitle{Zwei besondere Untersuchungen über die Classen-Anzahl und über die Einheiten der aus \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildeten complexen Zahlen.}
\NFolio{K35}{117}\Center{(Von Herrn Dr. \Name{E. E. Kummer}, Professor zu Breslau.)}
Nachdem ich in der vorhergehenden Abhandlung die Classen-Anzahl für die aus \(\lambda\)ten Wurzeln der Einheit gebildeten complexen Zahlen angegeben habe, will ich jetzt zunächst folgende Frage vollständig beantworten:

Für welche Werthe der Primzahl \(\lambda\) ist die Classen-Anzahl der aus \(\lambda\)ten Wurzeln der Einheit gebildeten complexen idealen Zahlen durch \(\lambda\) theilbar; und für welche nicht?

Nach der Gleichung \Go{or-eq-407-38}{(38.)} in der vorhergehenden Abhandlung ist diese Classen-Anzahl:
\[H=\frac{P}{(2\lambda)^{\mu-1}}\cdot\frac{D}{\Delta}, \tag*{1.}\]
wo die beiden Factoren, aus welchen sie zusammengesetzt ist, nämlich \(\frac{P}{(2\lambda)^{\mu-1}}\) und \(\frac{D}{\Delta}\), für sich ganze Zahlen sind; es wird also die Untersuchung, ob \(H\) durch \(\lambda\) theilbar sei, oder nicht, für diese beiden Factoren besonders zu führen sein. Ich mache den Anfang mit dem Factor \(\frac{P}{(2\lambda)^{\mu-1}}\), in welchem
\[\begin{aligned} G\Sic{275}&=\varphi(\beta)\varphi(\beta^{3})\varphi(\beta^{5})\ldots\varphi(\beta^{\lambda-2}),\\ \varphi(\beta)&=1+g_1\beta+g_2\beta^{2}+g_3\beta^{3}+\ldots+g_{\lambda-2}\beta^{\lambda-2}\text{ ist.} \end{aligned}\]
Ich multiplicire \(\varphi(\beta)\) mit \(g\beta-1\), so wird
\[\begin{aligned} (g\beta-1)\varphi(\beta)=&gg_{\lambda-2}-1+(gg_{\lambda-1}-g_1)\beta+(gg_1-g_2)\beta^{2}+\ldots\\ &+(gg_{\lambda-3}-g_{\lambda-2})\beta^{\lambda-2}, \end{aligned}\]
und es sind nun, wie schon in der vorhergehenden Abhandlung gezeigt, die Coëfficienten aller einzelnen Glieder durch \(\lambda\) theilbar. Setzt man also
\[gg_{k-1}-g_k=\lambda b_k\]
und
\[b_0+b_1\beta+b_2\beta^{2}+\ldots+b_{\lambda-2}\beta^{\lambda-2}=\psi(\beta),\] \NFolio{K35}{118}so erhält man
\[(g\beta-1)\varphi(\beta)=\lambda\psi(\beta),\]
und hieraus, wenn \(\beta\) in \(\beta^{3}\), \(\beta^{5}\), \(\ldots\) \(\beta^{\lambda-2}\) verwandelt und das Product gebildet wird, bei welchem
\[(g\beta-1)(g\beta^{3}-1)(g\beta^{5}-1)\ldots(g\beta^{\lambda-2}-1)=g^{\mu}+1\]
ist:
\[(g^{\mu}+1)P=\lambda^{\mu}\psi(\beta)\psi(\beta^{3})\psi(\beta^{5})\ldots\psi(\beta^{\lambda-2}).\]

Es ist \(g^{\mu}+1\) (da \(g\) eine primitive Wurzel des \(\lambda\) und \(\mu=\frac{1}{2}(\lambda-1)\) ist) bekanntlich durch \(\lambda\) theilbar; man kann also \(g^{\mu}+1=\lambda G\) setzen, wo \(G\) eine ganze Zahl ist. Man weiß auch, daß nur in besondern Fällen, für einzelne Werthe der primitiven Wurzel \(g\), der Ausdruck \(g^{\mu}+1\) den Factor \(\lambda\) zweimal, oder wohl gar mehrmal enthalten kann: wählt man aber, was immer möglich ist, die primitive Wurzel \(g\) so, daß dies nicht der Fall ist, so ist \(G\) nicht durch \(\lambda\) theilbar. Man erhält also
\[2^{\mu-1}g\Sic{276}\cdot\frac{P}{(2\lambda)^{\mu-1}}=\psi(\beta)\psi(\beta^{3})\psi(\beta^{5})\ldots\psi(\beta^{\lambda-2}). \tag*{2.}\]
Es kann demnach \(\frac{P}{(2\lambda)^{\mu-1}}\) nur dann durch \(\lambda\) theilbar sein, wenn das Product \(\psi(\beta)\psi(\beta^{3})\ldots\psi(\beta^{\lambda-2})\) durch \(\lambda\) theilbar ist; und umgekehrt, wenn dieses Product durch \(\lambda\) theilbar ist, so ist auch wirklich dieser erste Factor der Classen-Anzahl \(H\) durch \(\lambda\) theilbar. Nun ist aber offenbar, wenn man statt der primitiven Wurzel \(\beta\) der Gleichung \(\beta^{\lambda-1}=1\) die primitive Congruenzwurzel \(g\) der Congruenz \(g^{\lambda-1}\equiv 1, \mo{\lambda}\), setzt:
\[\psi(\beta)\psi(\beta^{3})\ldots\psi(\beta^{\lambda-2})\equiv\psi(g)\psi(g^{3})\ldots\psi(g^{\lambda-2}), \mo{\lambda};\]
also wenn irgend einer der ganzzahligen Factoren des Products \(\psi(g)\psi(g^{3})\ldots\psi(g^{\lambda-2})\) durch \(\lambda\) theilbar ist, so muß auch \(\frac{P}{(2\lambda)^{\mu-1}}\) durch \(\lambda\) theilbar sein; und umgekekrt\Sic{277}, wenn keine der ganzzahligen Größen \(\psi(g)\), \(\psi(g^{3})\), \(\ldots\) \(\psi(g^{\lambda-2})\) durch \(\lambda\) theilbar ist, so ist auch \(\frac{P}{(2\lambda)^{\mu-1}}\) nicht durch \(\lambda\) theilbar. Es hangt also für diesen ersten Factor der Classen-Anzahl \(H\) Alles davon ab, ob die Congruenz
\[b_0+b_1g^{2n-1}+b_2g^{2(2n-1)}+\ldots+b_{\lambda-2}g^{(\lambda-2)(2n-1)}\equiv 0, \mo{\lambda}, \tag*{3.}\]
für irgend einen der Werthe \(n=1\), \(2\), \(\ldots\) \(\mu\) erfüllt wird; oder für keinen derselben. Dividirt man die Congruenz durch \(g^{2n-1}\), und verwandelt mit Hülfe der Congruenz \(g^{k}\equiv g_k, \mo{\lambda}\), die Exponenten \(1\), \(2\), \(3\), \(\ldots\) \(\lambda-2\) in Indices, \NFolio{K35}{119}so wird aus dieser Congruenz folgende gleichbedeutende:
\[b_0g_{\lambda-2}^{2n-1}+b_1+b_2g_1^{2n-1}+b_3g_2^{2n-1}+\ldots+b_{\lambda-2}g_{\lambda-3}^{2n-1}\equiv 0, \mo{\lambda}.\]
Aus der Definition der Coëfficienten \(b_k\), nämlich
\[\lambda b_k=gg_{k-1}-g_k,\]
folgt nun aber unmittelbar, daß erstens \(b_k=0\) ist, für alle Werthe des \(g_{k-1}\), welche zwischen \(0\) und \(\frac{\lambda}{g}\) liegen; ferner \(b_k=1\) für alle Werthe des \(g_{k-1}\), welche zwischen \(\frac{\lambda}{g}\) und \(\frac{2\lambda}{g}\) liegen, oder allgemein \(b_k=s\) für alle Werthe des \(g_{k-1}\), welche zwischen \(\frac{s\lambda}{g}\) und \(\frac{(s+1)\lambda}{g}\) liegen. Bezeichnet man durch \(t_s\) die größte in \(\frac{s\lambda}{g}\) enthaltene ganze Zahl, so läßt sich, diejenigen Glieder zusammenfassend, für welche die Coëfficienten \(b_k\) gleiche Werthe haben, die obige Congruenz folgendermaßen darstellen:
\[\left\{\begin{aligned} &+1\left((t_1+1)^{2n-1}+(t_1+2)^{2n-1}+\ldots+t_2^{2n-1}\right)\\ &+2\left((t_2+1)^{2n-1}+(t_2+2)^{2n-1}+\ldots+t_3^{2n-1}\right)\\ \hdotsfor{2}\\ &+(g-1)\left((t_{g-1}+1)^{2n-1}+(t_{g-1}+2)^{2n-1}+\ldots+(\lambda-1)^{2n-1}\right)\equiv 0, \mo{\lambda}; \end{aligned}\right. \tag*{4.}\]
welches wieder leicht auf folgende Form gebracht wird:
\[\left\{\begin{aligned} &(t_1+1)^{2n-1}+(t_1+2)^{2n-1}+\ldots+(\lambda-1)^{2n-1}\\ &+(t_2+1)^{2n-1}+(t_2+2)^{2n-1}+\ldots+(\lambda-1)^{2n-1}\\ \hdotsfor{2}\\ &+(t_{g-1}+1)^{2n-1}+(t_{g-1}+2)^{2n-1}+\ldots+(\lambda-1)^{2n-1}\equiv 0, \mo{\lambda}. \end{aligned}\right. \tag*{5.}\]
Subtrahirt man endlich von jeder einzelnen Zeile dieser Congruenz die Congruenz
\[1^{2n-1}+2^{2n-1}+3^{2n-1}+\ldots+(\lambda-1)^{2n-2}\Sic{278}\equiv 0, \mo{\lambda},\]
und verändert alle Vorzeichen, so ergiebt sich
\[\EqKey{or-eq-423-6}\left\{\begin{aligned} &1^{2n-1}+2^{2n-1}+3^{2n-1}+\ldots+t_1^{2n-1}\\ &+1^{2n-1}+2^{2n-1}+3^{2n-1}+\ldots+t_2^{2n-1}\\ \hdotsfor{2}\\ &+1^{2n-1}+2^{2n-1}+3^{2n-1}+\ldots+t_{g-1}^{2n-1}\equiv 0, \mo{\lambda}. \end{aligned}\right. \tag*{6.}\]

Ich mache jetzt von folgender bekannten ganzen rationalen Function Gebrauch:
\[X(x)=\frac{x^{2n}}{\Pi 2n}-\frac{x^{2n-1}}{2\Pi 2n-1.\Pi 1}+\frac{B_1x^{2n-2}}{\Pi 2n-2.\Pi 2}-\ldots\frac{(-1)^{n}B_{n-1}x^{2}}{\Pi 2.\Pi 2n-2}; \tag*{7.}\] \NFolio{K35}{120}in welcher \(B_1\), \(B_2\), \(\ldots\) \(B_{n-1}\) die \Name{Bernoulli'schen} Zahlen sind und \(\Pi r=1.2.3\ldots r\) ist. Diese Function \(X(x)\) drückt, wenn \(x\) eine ganze Zahl ist, die Summe der Reihe \(1^{2n-1}+2^{2n-1}+3^{2n-1}+\ldots+(x-1)^{2n-1}\) aus, dividirt durch \(\Pi(2n-1)\); also läßt sich mittels derselben die Congruenz \Go{or-eq-423-6}{(6.)} folgendermaßen darstellen:
\[\EqKey{or-eq-424-8}X(t_1+1)+X(t_2+1)+\ldots+X(t_{g-1}+1)\equiv 0, \mo{\lambda}. \tag*{8.}\]
Da nun \(t_s\) die in \(\frac{s\lambda}{g}\) enthaltene größte ganze Zahl ist, so kann man
\[t_s=\frac{s\lambda-r_s}{g}\]
setzen, wo \(r_s\) positiv und kleiner als \(g\) ist. Hierdurch erhält man aus der Congruenz \Go{or-eq-424-8}{(8.)} folgende gleichbedeutende:
\[\EqKey{or-eq-424-9}X\left(\frac{\lambda-r_1+g}{g}\right)+X\left(\frac{2\lambda-r_2+g}{g}\right)+\ldots+X\left(\frac{(g-1)\lambda-r_{g-1}+g}{g}\right)\equiv 0, \mo{\lambda}. \tag*{9.}\]
Die Zahlen \(r_1\), \(r_2\), \(\ldots\) \(r_{g-1}\) fallen, wenn auch in anderer Ordnung, mit den Zahlen \(1\), \(2\), \(3\), \(\ldots\) \(g-1\) zusammen; denn sie liegen alle zwischen \(0\) und \(g\) und sind alle verschieden von einander, weil, wenn \(r_k=r_h\) wäre, auch \(t_k\equiv t_h, \mo{\lambda}\), sein müßte; was unmöglich ist, da \(t_k\) und \(t_h\) beide kleiner als \(\lambda\) sind. Läßt man nun aus der Congruenz \Go{or-eq-424-9}{(9.)} die Vielfachen des Modul \(\lambda\) weg und setzt statt der Zahlen \(r_1\), \(r_2\), \(\ldots\) \(r_{g-1}\) die Zahlen \(1\), \(2\), \(3\), \(\ldots\) \(g-1\), so geht diese Congruenz in folgende einfachere über:
\[\EqKey{or-eq-424-10}X\left(\frac{1}{g}\right)+X\left(\frac{2}{g}\right)+\ldots+X\left(\frac{g-1}{g}\right)\equiv 0, \mo{\lambda}; \tag*{10.}\]
welche Congruenz zwar Brüche enthält, die aber, da der Modul \(\lambda\) in keinem der Nenner vorkommt, sogleich auf ganze Zahlen gebracht werden können, und also nicht stören.

Die Function \(X(x)\) hat unter andern merkwürdigen Eigenschaften auch die, daß sie sich in folgende unendliche Reihe entwickeln läßt:
\[X(x)=\frac{(-1)^{n}B_n}{\Pi 2n}-\frac{(-1)^{n}2}{(2\pi)^{2n}}\left(\frac{\cos 2x\pi}{1^{2n}}+\frac{\cos 4x\pi}{2^{2n}}+\frac{\cos 6x\pi}{3^{2n}}+\ldots\right), \tag*{11.}\]
gültig in den Grenzen \(x=0\) bis \(x=1\). Setzt man in diesem Ausdrucke nach einander \(x=0\), \(\frac{1}{g}\), \(\frac{2}{g}\), \(\ldots\) \(\frac{g-1}{g}\) und addirt (wobei zu bemerken ist, daß \(X(0)=0\) ist, und daß im allgemeinen auch die Summe
\[1+\cos\frac{2k\pi}{g}+\cos\frac{4k\pi}{g}+\ldots+\cos\frac{2(g-1)k\pi}{g}\]
gleich Null und im Falle, daß \(k\) ein Vielfaches von \(g\) ist, gleich \(g\) wird): so \NFolio{K35}{121}erhält man
\[\begin{aligned} &X\left(\frac{1}{g}\right)+X\left(\frac{2}{g}\right)+\ldots+X\left(\frac{g-1}{g}\right)\\ &=\frac{(-1)^{n}gB_n}{\Pi 2n}-\frac{(-1)^{n}2g}{(2\pi)^{2n}}\left(\frac{1}{g^{2n}}+\frac{1}{(2g)^{2n}}+\frac{1}{(3g)^{2n}}+\ldots\text{ in inf.}\right). \end{aligned}\]
Es ist aber bekanntlich
\[1+\frac{1}{2^{2n}}+\frac{1}{3^{2n}}+\ldots\text{ in inf.}=\frac{(2\pi)^{2n}B_n}{2\Pi 2n},\]
also wird
\[X\left(\frac{1}{g}\right)+X\left(\frac{2}{g}\right)+\ldots+X\left(\frac{g-1}{g}\right)=\frac{(-1)^{n}gB_n}{\Pi 2n}-\frac{(-1)^{n}gB_n}{g^{2n}\Pi 2n},\]
und endlich
\[\EqKey{or-eq-425-12}X\left(\frac{1}{g}\right)+X\left(\frac{2}{g}\right)+\ldots+X\left(\frac{g-1}{g}\right)=\frac{(-1)^{n}(g^{2n}-1)B_n}{g^{2n-1}\Pi 2n}. \tag*{12.}\]

Die Congruenz also, von deren Erfüllung oder Nichterfüllung es abhangt, ob der erste Factor der Classen-Anzahl, nämlich \(\frac{P}{(2\lambda)^{\mu-1}}\), durch \(\lambda\) theilbar ist, oder nicht, hat nun folgende Gestalt angenommen:
\[\EqKey{or-eq-426-13}\frac{(g^{2n}-1)B_n}{g^{2n-1}\Pi 2n}\equiv 0, \mo{\lambda}. \tag*{13.}\]
Der Nenner, als nicht durch den Modul \(\lambda\) theilbar, kann sogleich wegfallen; außerdem ist aber auch \(g^{2n}-1\) nicht durch \(\lambda\) theilbar, für die Werthe \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\); für diese also geht die Bedingungs-Congruenz einfach in
\[\EqKey{or-eq-426-14}B_n\equiv 0, \mo{\lambda} \tag*{14.}\]
über. Der Fall \(n=\mu\) erfordert eine besondere Betrachtung, weil für denselben die Congruenz \Go{or-eq-426-13}{(13.)} die Form \(\frac{0}{0}\) annimmt, wegen des in \(2^{2\mu}\Sic{279}-1\) und ebenfalls im Nenner der \(\mu\)ten \Name{Bernoulli}'schen Zahl \(B_{\mu}\) enthaltenen Factors \(\lambda\). Für diesen Fall drücke ich die \(\mu\)te \Name{Bernoulli}'sche Zahl durch die niedrigeren aus, nach der bekannten Formel:
\[B_{\mu}=\frac{\Pi 2\mu B_{\mu-1}}{2^{2}\Pi 3\Pi 2\mu-2}-\frac{\Pi 2\mu B_{\mu-2}}{2^{4}\Pi 5\Pi 2\mu-4}+\ldots+\frac{(-1)^{\mu}}{2^{2\mu}(2\mu+1)}+\frac{(-1)^{\mu+1}}{2^{2\mu}}.\]
In dieser Formel enthält nur das einzige, vorletzte Glied den Factor \(2\mu+1=\lambda\) im Nenner; alle übrigen Glieder sind Brüche, in deren Nenner \(\lambda\) als Factor nicht vorkommt. Stellt man sich dieselben alle in einem einzigen Bruche \(\frac{M}{N}\) zusammengefaßt vor, wo \(N\) nicht durch \(\lambda\) theilbar ist, so erhält man
\[B_{\mu}=\frac{(-1)^{\mu}}{2^{2\mu}\lambda}+\frac{M}{N}.\] \NFolio{K35}{122}Setzt man weiter \(g^{2\mu}-1=\lambda K\), wo \(k\Sic{280}\) nicht weiter durch \(\lambda\) theilbar ist, weil wir schon oben uns vorgesetzt haben, \(g\) immer so zu wählen, daß \(g^{\mu}+1\), und also auch \(g^{2\mu}-1\), den Factor \(\lambda\) nur ein einzigesmal enthalte: so giebt die Gleichung \Go{or-eq-425-12}{(12.)} für den Fall \(n=\mu\):
\[X\left(\frac{1}{g}\right)+X\left(\frac{2}{g}\right)+\ldots+X\left(\frac{g-1}{g}\right)=\frac{(-1)^{\mu}K}{g^{2\mu-1}\Pi 2\mu}\left(\frac{(-1)^{\mu}}{2^{2\mu}}+\frac{\lambda M}{N}\right).\]
Die Congruenz-Bedingung \Go{or-eq-424-10}{(10.)} giebt also in diesem Falle
\[\frac{K}{2^{2\mu}g^{2\mu-1}\Pi 2\mu}\equiv 0, \mo{\lambda};\]
und da nun \(k\Sic{281}\) nicht durch \(\lambda\) theilbar ist, so findet diese Congruenz nicht Statt. Die obige Congruenzbedingung wird also in dem Falle \(n=\mu\) niemals erfüllt und es hangt Alles nur davon ab, ob die Congruenz \Go{or-eq-426-14}{(14.)}, nämlich \(B_n\equiv 0, \mo{\lambda}\), für irgend einen der Werthe \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\) Statt hat, oder nicht.

Wir haben demnach als Resultat folgenden Satz:

Der erste Factor \(\frac{P}{(2\lambda)^{\mu-1}}\) der Classen-Anzahl \(H\) ist theilbar durch \(\lambda\), wenn \(\lambda\) eine solche Primzahl ist, welche als Factor des Zählers einer der ersten \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli}'schen Zahlen vorkommt: für alle übrigen Primzahlen \(\lambda\) ist dieser Factor nicht durch \(\lambda\) theilbar.

Es ist jetzt ferner für den zweiten Factor der Classen-Anzahl \(H\), nämlich \(\frac{D}{\Delta}\), zu untersuchen, unter welchen Bedingungen derselbe durch \(\lambda\) theilbar sei, und unter welchen nicht. Hierzu ist glücklicherweise die Kenntniß der in jedem besonderen Falle nur mit äußerster Mühe zu ermittelnden, in \(\Delta\) enthaltenen Fundamental-Einheiten nicht nöthig, sondern nur die Definition derselben. Hat man ein System von \(\mu-1\) \emph{unabhängigen} Einheiten, welche aber im allgemeinen nicht die Fundamental-Einheiten selbst sind, so erhält man aus ihnen alle Einheiten, indem man dieselben zu Potenzen erhebt, deren Exponenten auch rationale Brüche sein können und solche mit einander multiplicirt. Ein solches System unabhängiger Einheiten ist aber das System
\[e(\alpha), e(\alpha^{g}), e(\alpha^{g^{2}})\ldots e(\alpha^{g^{\mu-2}}),\]
welches in \(D\) enthalten ist. Setzt man also
\[\left\{\begin{aligned} \varepsilon_1(\alpha)&=e(\alpha)^{r_1^{1}}.e(\alpha^{g})^{r_2^{1}}\ldots e(\alpha^{g^{\mu-2}})^{r_{\mu-1}^{1}}\\ \varepsilon_2(\alpha)&=e(\alpha)^{r_1^{2}}.e(\alpha^{g})^{r_2^{2}}\ldots e(\alpha^{g^{\mu-2}})^{r_{\mu-1}^{2}}\\ \hdotsfor{2}\\ \varepsilon_{\mu-1}(\alpha)&=e(\alpha)^{r_1^{\mu-1}}.e(\alpha^{g})^{r_2^{\mu-1}}\ldots e(\alpha^{g^{\mu-2}})^{r_{\mu-1}^{\mu-1}}, \end{aligned}\right. \tag*{15.}\] \NFolio{K35}{123}wo die gebrochenen Potenz-Exponenten \(r_h^{k}\) mit zwei Indices so zu nehmen sind, daß \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\), \(\ldots\) \(\varepsilon_{\mu-1}(\alpha)\) wirklich zu ganzen complexen Einheiten werden: so sind diese Einheiten Fundamental-Einheiten, wenn die Determinante der gebrochenen Exponenten, nämlich \(\sum\pm r_1^{1}r_2^{2}\ldots r_{\mu-1}^{\mu-1}\), den möglich-kleinsten Werth hat, aber nicht gleich Null ist. Es mögen nun wirklich die Exponenten \(r_h^{k}\) dieser Bedingung gemäß bestimmt sein, so daß \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\), \(\ldots\) \(\varepsilon_{\mu-1}(\alpha)\) wirkliche Fundamental-Einheiten sind, so hat man, wenn die Logarithmen genommen werden:
\[l\varepsilon_k(\alpha)=r_1^{k}le(\alpha)+r_2^{k}le(\alpha^{g})+\ldots+r_{\mu-1}^{k}le(\alpha^{g^{\mu-2}}). \tag*{16.}\]
Da nun \(\Delta\) die Determinante der Größen \(l\varepsilon_1(\alpha)\), \(l\varepsilon_2(\alpha)\), \(\ldots\) \(l\varepsilon_{\mu-1}(\alpha)\) und derer, welche durch Verwandlung des \(\alpha\) in \(\alpha^{g}\), \(\alpha^{g^{2}}\), \(\ldots\) \(\alpha^{g^{\mu-2}}\) aus denselben entstehen, bezeichnet, und eben so \(D\) die Determinante der Größen \(le(\alpha)\), \(le(\alpha^{g})\), \(\ldots\) \(le(\alpha^{g^{\mu-2}})\) und derer, welche aus diesen entstehen, indem man \(\alpha\) in \(\alpha^{g}\), \(\alpha^{g^{2}}\), \(\ldots\) \(\alpha^{g^{\mu-2}}\) verwandelt: so hat man nach einem bekannten Satze über Determinanten:
\[\Delta=D.\sum\pm r_1^{1}r_2^{2}\ldots r_{\mu-1}^{\mu-1};\]
also
\[\frac{D}{\Delta}=\frac{1}{\sum\pm r_1^{1}r_2^{2}\ldots r_{\mu-1}^{\mu-1}}. \tag*{17.}\]
Bringt man nun diejenigen rationalen Brüche \(r_1^{k}\), \(r_2^{k}\), \(\ldots\) \(r_{\mu-1}^{k}\), welche als Exponenten in einer und derselben Fundamental-Einheit \(\varepsilon_k(\alpha)\) vorkommen, unter einen gemeinschaftlichen, und zwar den möglich-kleinsten Nenner, welcher \(n_k\) sein mag: so kann man allgemein
\[r_h^{k}=\frac{m_h^{k}}{n_k}\]
setzen, wo \(m_h^{k}\) und \(n_k\) ganze Zahlen sind, von der Art, daß \(n_k\) nicht mit allen \(m_1^{k}\), \(m_2^{k}\), \(\ldots\) \(m_{\mu-1}^{k}\) einen gemeinschaftlichen Factor hat. Hierdurch wird
\[\frac{D}{\Delta}=\frac{n_1n_2\ldots n_{\mu-1}}{\sum\pm m_1^{1}m_2^{2}\ldots m_{\mu-1}^{\mu-1}}. \tag*{18.}\]
Es kann also \(\frac{D}{\Delta}\) den Factor \(\lambda\) nur dann enthalten, wenn eine der ganzen Zahlen \(n_1\), \(n_2\), \(\ldots\) \(n_{\mu-1}\) durch \(\lambda\) theilbar ist, also nur dann, wenn eine Gleichung von folgender Form Statt hat:
\[\varepsilon(\alpha)^{n}=e(\alpha)^{m_1}.e(\alpha^{g})^{m_2}\ldots e(\alpha^{g^{\mu-2}})^{m_{\mu-1}}, \tag*{19.}\] \NFolio{K35}{124}in welcher \(n\) durch \(\lambda\) theilbar ist, aber \(m_1\), \(m_2\), \(\ldots\) \(m_{\mu-1}\) nicht alle durch \(\lambda\) theilbar sind. Nun ist aber jede \(\lambda\)te Potenz einer ganzen complexen Zahl immer einer realen ganzen Zahl congruent, für den Modul \(\lambda\), also auch \(\varepsilon(\alpha)^{n}\equiv c, \mo{\lambda}\), wo \(c\) eine reale ganze Zahl bedeutet: also muß
\[\EqKey{or-eq-429-20}e(\alpha)^{m_1}.e(\alpha^{g})^{m_2}\ldots e(\alpha^{g^{\mu-2}})^{m_{\mu-1}}\equiv c, \mo{\lambda}, \tag*{20.}\]
sein, wenn \(\frac{D}{\Delta}\) den Factor \(\lambda\) enthalten soll, und wo \(m_1\), \(m_2\), \(\ldots\) \(m_{\mu-1}\) nicht alle durch \(\lambda\) theilbar sind. Um nun die Bedingung zu erforschen, unter welcher eine solche Congruenz Statt haben kann, mache ich daraus die Gleichung
\[e(\alpha)^{m_1}.e(\alpha^{g})^{m_2}\ldots e(\alpha^{g^{\mu-2}})^{m_{\mu-1}}=c+\lambda\varphi(\alpha), \tag*{21.}\]
in welcher \(\varphi(\alpha)\) eine ganze complexe Zahl bedeutet. Eine solche Gleichung unter ganzen complexen Zahlen, welche für jeden Werth des \(\alpha\) gilt, der der Gleichung \(1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0\) genügt, zieht nach bekannten Principien immer eine für jeden beliebigen Werth das\Sic{282} \(x\) geltende nach sich, wenn man \(\alpha\) in \(x\) verwandelt und ein Glied von der Form \((1+x+x^{2}+\ldots+x^{\lambda-1})\psi(x)\) hinzufügt. Demgemäß erhält man hier die für jeden beliebigen Werth der Variabeln \(x\) geltende Gleichung
\[\begin{aligned} &e(x)^{m_1}.e(x^{g})^{m_2}\ldots e(\alpha^{g^{\mu-2}}\Sic{283})^{m_{\mu-1}}\\ &=c+\lambda\varphi(x)+(1+x+x^{2}+\ldots+x^{\lambda-1})\psi(x). \end{aligned} \tag*{22.}\]
Ich nehme jetzt auf beiden Seiten die Differentialquotienten der Logarithmen, wobei \(\frac{de(x)}{dx}\) durch \(e'(x)\) bezeichnet wird, multiplicire mit \(x\) und gebe sodann dem \(x\) seinen besonderen Werth \(x=\alpha\) zurück: so wird
\[\begin{aligned} &m_1\frac{\alpha e'(\alpha)}{e(\alpha)}+m_2g\frac{\alpha^{g}e'(\alpha^{g})}{e(\alpha^{g})}+\ldots+m_{\mu-1}g^{\mu-2}\frac{\alpha^{g^{\mu-2}}e'(\alpha^{g^{\mu-2}})}{e(\alpha^{g^{\mu-2}})}\\ &=\frac{\lambda\alpha\varphi'(\alpha)+(\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1})\psi(\alpha)}{c+\lambda\varphi(\alpha)}. \end{aligned} \tag*{23.}\]
Diese Gleichung enthält nur complexe Einheiten in den Nennern; also wesentlich nur ganze complexe Zahlen. Ich verwandele sie wieder in eine Congruenz für den Modul \(\lambda\), indem ich die Vielfachen von \(\lambda\) weglasse; dabei bringe ich die complexe Zahl \(\psi(\alpha)\) auf die Form \(a+(1-\alpha)f(\alpha)\), wo \(a\) eine reale ganze Zahl ist, und bemerke, daß
\[(1-\alpha)(\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1})=-\lambda,\]
also
\[(\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1})\psi(\alpha)\equiv(\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1})a\] \NFolio{K35}{125}für den Modul \(\lambda\) ist. Endlich bestimme ich noch die ganze Zahl \(M\) so, daß \(2cM\equiv a, \mo{\lambda}\), und setze der Kürze wegen
\[\frac{2\alpha e'(\alpha)}{e(\alpha)}=F(\alpha):\]
so ist
\[\EqKey{or-eq-429-24}\begin{aligned} &m_1F(\alpha)+m_2gF(\alpha^{g})+\ldots+m_{\mu-1}g^{\mu-2}F(\alpha^{g^{\mu-2}})\\ &\equiv M(\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1}) \end{aligned} \tag*{24.}\]
für den Modul \(\lambda\). Ich entwickele jetzt die complexe ganze Zahl \(F(\alpha)\). Es ist
\[e(x)=\sqrt{\left(\frac{(1-x^{g})(1-x^{-g})}{(1-x)(1-x^{-1})}\right.}\Sic{284},\]
also
\[\frac{e'(x)}{e(x)}=\frac{x^{-1}(1+x)}{2(1-x)}-\frac{gx^{-1}(1+x^{g})}{2(1-x^{g})},\]
und daher
\[F(\alpha)=\frac{2\alpha e'(\alpha)}{e(\alpha)}=\frac{1+\alpha}{1-\alpha}-\frac{g(1+\alpha^{g})}{1-\alpha^{g}}.\]
Aus der schon oben benutzten Gleichung
\[(1-\alpha)(\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1})=-\lambda\]
folgt nun
\[\frac{1}{1-\alpha}=\frac{-(\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1})}{\lambda},\]
und wenn mit \(1+\alpha\) multiplicirt wird,
\[\frac{1+\alpha}{1-\alpha}=\frac{-(\lambda+2\alpha+4\alpha^{2}+6\alpha^{3}+\ldots+2(\lambda-1)\alpha^{\lambda-1})}{\lambda};\]
welches, wenn man statt der Zahlen \(1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\) in den Coëfficienten die mit diesen, wenn auch in anderer Ordnung zusammenfallenden \(1\), \(g\), \(g_2\), \(\ldots\) \(g_{\lambda-2}\), und in den Exponenten statt ihrer die Potenzen \(1\), \(g\), \(g^{2}\), \(\ldots\) \(g^{\lambda-2}\) setzt, auch so dargestellt werden kann:
\[\frac{1+\alpha}{1-\alpha}=\frac{-(\lambda+2\alpha+2g_1\alpha^{g}+2g_2\alpha^{g^{2}}+\ldots+2g_{\lambda-2}\alpha^{g^{\lambda-2}})}{\lambda}.\]
Wird noch \(\alpha\) in \(\alpha^{g}\) verwandelt und mit \(g\) multiplicirt, so ist auch
\[\frac{g(1+\alpha^{g})}{1-\alpha^{g}}=\frac{-(g\lambda+2g\alpha^{g}+2gg_1\alpha^{g^{2}}+\ldots+2gg_{\lambda-2}\alpha^{g^{\lambda-1}})}{\lambda}.\]
Wird diese Gleichung von der vorhergehenden subtrahirt, so erhält man
\[F(\alpha)=g-1+\frac{2(gg_{\lambda-2}-1)}{\lambda}\alpha+\frac{2(g-g_1)}{\lambda}\alpha^{g}+\ldots+\frac{2(gg_{\lambda-3}-g_{\lambda-2})}{\lambda}\alpha^{g^{\lambda-2}}.\]
Dieselben Coëfficienten sind aber schon in dem ersten Theile unserer Untersuchung \NFolio{K35}{126}vorgekommen, wo wir sie durch \(b_0\), \(b_1\), \(b_2\), \(\ldots\) \(b_{\lambda-2}\) bezeichneten. Werden demnach dieselben Zeichen auch hier angewendet, indem allgemein
\[gg_{k-1}-g_k=\lambda b_k\]
gesetzt wird, so ist
\[F(\alpha)=g-1+2b_0\alpha+2b_1\alpha^{g}+2b_2\alpha^{g^{2}}+\ldots+2b_{\lambda-2}\alpha^{g^{\lambda-2}}. \tag*{25.}\]
Setzt man noch
\[2b_k+1-g=c_k\]
und bemerkt, daß \(c_{k+\mu}=-c_k\), weil \(b_{k+\mu}+b_k=g-1\) ist, so nimmt die Entwicklung des \(F(\alpha)\) folgende Form an:
\[F(\alpha)=c(\alpha-\alpha^{-1})+c_1(\alpha^{g}-\alpha^{-g})+\ldots+c_{\mu-1}(\alpha^{g^{\mu-1}}-\alpha^{-g^{\mu-1}}). \tag*{26.}\]
Werden nun diese Entwicklung und die daraus hervorgehenden von \(F(\alpha^{g})\), \(F(\alpha^{g^{2}})\), \(\ldots\) \(F(\alpha^{g^{\mu-2}})\) in der Congruenz \Go{or-eq-429-24}{(24.)} substituirt, so erhält man aus der Vergleichung der Coëfficienten der einzelnen Glieder folgende \(\mu\) Congruenzen:
\[\left\{\begin{aligned} m_1c-m_2gc_{\mu-1}-m_3g^{2}c_{\mu-2}-\ldots-m_{\mu-1}g^{\mu-2}c_2&\equiv M\\ m_1c_1+m_2gc-m_3g^{2}c_{\mu-1}-\ldots-m_{\mu-1}g^{\mu-2}c_3&\equiv gM\\ \hdotsfor{2}\\ m_1c_{\mu-1}+m_2gc_{\mu-2}+m_3g^{2}c_{\mu-3}+\ldots+m_{\mu-1}g^{\mu-2}c_1&\equiv g^{\mu-1}M. \end{aligned}\right. \tag*{27.}\]
Um \(M\) zu eliminiren, multiplicire ich diese Congruenzen der Reihe nach mit \(1\), \(g^{2n-1}\), \(g^{2(2n-1)}\), \(\ldots\) \(g^{(\mu-1)(2n-1)}\) und addire, so ergiebt sich rechterhand
\[1+g^{2n}+g^{4n}+\ldots+g^{2(\mu-1)n}\equiv 0, \mo{\lambda},\]
für jeden der Werthe \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\). Die Seite rechts dieser Congruenz verschwindet also für alle jene Werthe des \(n\): die links aber zerfällt von selbst in das Product zweier Factoren und es wird
\[\EqKey{or-eq-429-28}\begin{aligned} &(m_1+m_2g^{2n}+m_3g^{4n}+\ldots+m_{\mu-1}g^{2(\mu-2)n})\\ &\times(c+c_1g^{2n-1}+c_2g^{2(2n-1)}+\ldots+c_{\mu-1}g^{(\mu-1)(2n-1)})\equiv 0; \end{aligned} \tag*{28.}\]
welches die Bedingung ist, die für alle Werthe \(n=1\), \(2\), \(2\Sic{285}\), \(\ldots\) \(\mu-1\) erfüllt werden muß, damit \(\frac{D}{\Delta}\) den Factor \(\lambda\) enthalten könne. Wenn nun der Factor \(c+c_1g^{2n-1}+c_2g^{2(2n-1)}+\ldots+c_{\mu-1}g^{(\mu-1)(2n-1)}\) für keinen der Werthe von \(n\) durch \(\lambda\) theilbar ist, so muß der andere Factor für alle Werthe congruent Null sein. Es muß also folgendes System von Congruenzen Statt haben:
\[\left\{\begin{aligned} m_1+m_2g^{2}+m_3g^{4}+\ldots+m_{\mu-1}g^{2(\mu-2)}&\equiv 0\\ m_1+m_2g^{4}+m_3g^{8}+\ldots+m_{\mu-1}g^{4(\mu-2)}&\equiv 0\\ \hdotsfor{2}\\ m_1+m_2g^{2(\mu-1)}+m_3g^{4(\mu-1)}+\ldots+m_{\mu-1}g^{(\mu-2)(2\mu-2)}&\equiv 0 \end{aligned}\right\} \mo{\lambda}. \tag*{29.}\] \NFolio{K35}{127}Die Determinante dieses Systems lineärer Congruenzen ist nicht congruent Null, denn sie ist bekanntlich aus lauter Factoren von der Form \(g^{2k}-g^{2h}\) zusammengesetzt, in denen \(h\) und \(k\) kleiner als \(\mu-1\) und von einander verschieden sind: mithin ist keine dieser Congruenzen mit den übrigen identisch, oder schon in denselben enthalten. Diese Congruenzen sind also nicht anders zu erfüllen, als wenn alle die Größen \(m_1\), \(m_2\), \(\ldots\) \(m_{\mu-1}\) einzeln congruent Null sind, für den Modul \(\lambda\); welches gegen die Voraussetzung ist. Es muß also nothwendig der andere Factor der Congruenz \Go{or-eq-429-28}{(28.)} für irgend einen der Werthe \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\) congruent Null sein, wenn \(\frac{D}{\Delta}\) durch \(\lambda\) theilbar sein soll, mithin muß man
\[c+c_1g^{2n-1}+c_2g^{2(2n-1)}+\ldots+c_{\mu-1}g^{(\mu-1)(2n-1)}\equiv 0, \mo{\lambda}, \tag*{30.}\]
haben. Vermöge der Gleichung \(c_{k+\mu}=-c_k\) und der Congruenz \(g^{k+\mu}\equiv-g^{k}, \mo{\lambda}\), kann man auch die Anzahl der Glieder verdoppeln, so daß
\[c+c_1g^{2n-1}+c_2g^{2(2n-1)}+\ldots+c_{\lambda-2}g^{(\lambda-2)(2n-1)}\equiv 0\]
als die Congruenz genommen werden kann, welche nothwendig erfüllt werden muß, wenn \(\frac{D}{\Delta}\) durch \(\lambda\) theilbar sein soll. Wird zu dieser die Congruenz
\[(g-1)(1+g^{2n-1}+g^{2(2n-1)}+\ldots+g^{(\lambda-2)(2n-1)})\equiv 0\]
addirt und für \(c_k+g-1\) wieder das Zeichen \(2b_k\) gesetzt und durch \(2\) dividirt, so erhält man endlich die Congruenz in der Form
\[b_0+b_1g^{2n-1}+b_2g^{2(2n-1)}+\ldots+b^{(\lambda-2)(2n-1)}\Sic{286}\equiv 0, \mo{\lambda}. \tag*{31.}\]
Dies ist aber die schon oben vollständig untersuchte Congruenz, welche, wie gezeigt wurde, nur dann Statt hat, wenn \(\lambda\) eine derjenigen Primzahlen ist, die als Factor des Zählers in einer der ersten \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli}schen Zahlen vorkommen. Das Resultat dieses zweiten Theils unserer Untersuchung ist also folgendes:

Der zweite Factor \(\frac{D}{\Delta}\) der Classen-Anzahl \(H\) kann nur dann durch \(\lambda\) theilbar sein, wenn auch der erste Factor \(\frac{P}{(2\lambda)^{\mu-1}}\) durch \(\lambda\) theilbar ist.

\noindent Der umgekehrte Satz von diesem ist nicht mitbewiesen und findet, wie ich vermuthe, auch gar nicht Statt. Fassen wir nun das Resultat mit dem vorigen zusammen, so haben wir folgenden Lehrsatz:

Die Anzahl aller nichtäquivalenten Classen der aus \(\lambda\)ten Wurzeln der Einheit gebildeten idealen complexen Zahlen ist durch \(\lambda\) theilbar, wenn \(\lambda\) eine solche Primzahl ist, welche als Factor im Zähler einer der ersten \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli}schen Zahlen vorkommt; dagegen für alle andern Primzahlen \(\lambda\) ist diese Classen-Anzahl nicht durch \(\lambda\) theilbar.

\ShortRule
\NFolio{K35}{128}Die zweite Untersuchung, welche ich hier durchführen will, soll die Frage erörtern:

Unter welchen Bedingungen kann eine complexe Einheit einer realen ganzen Zahl congruent sein, für den Modul \(\lambda\), ohne eine \(\lambda\)te Potenz einer andern complexen Einheit zu sein?

Es sei die zu untersuchende Einheit
\[E(\alpha)=\pm\alpha^{k}e(\alpha)^{\frac{m_1}{n}}.e(\alpha^{g})^{\frac{m_2}{n}}\ldots e(\alpha^{g^{\mu-2}})^{\frac{m_{\mu-1}}{n}};\]
welche Form alle möglichen Einheiten umfaßt. Die Bedingung \(E(\alpha)\equiv c, \mo{\lambda}\), wo \(c\) eine reale ganze Zahl ist, giebt auch \(E(\alpha^{-1})\equiv c\), also auch \(E(\alpha)\equiv E(\alpha^{-1})\); woraus \(\alpha^{k}=\alpha^{-k}\) folgt. Es muß demnach \(\alpha^{k}=1\) sein, und wenn zur \(n\)ten Potenz erhoben wird, so ergiebt sich, da \(E(\alpha)\equiv c\) ist:
\[c^{n}\equiv\pm e(\alpha)^{m_1}.e(\alpha^{g})^{m_2}\ldots e(\alpha^{g^{\mu-2}})^{m_{\mu-1}}, \mo{\lambda}.\]
Diese Congruenz ist aber mit der obigen, bereits vollständig untersuchten Congruenz \Go{or-eq-429-20}{(20.)} vollkommen identisch, und wir wissen, daß wenn \(\lambda\) eine Primzahl ist, welche in den Zählern der ersten \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli}schen Zahlen als Factor nicht vorkommt, eine solche Congruenz nicht bestehen kann, ohne daß \(m_1\), \(m_2\), \(\ldots\) \(m_{\mu-1}\) alle durch \(\lambda\) theilbar sind. In diesem Falle ist also \(E(\alpha)^{n}\) gleich einer \(\lambda\)ten Potenz einer Einheit, und \(n\) ist nicht theilbar durch \(\lambda\), indem der Nenner \(n\) nicht mit allen Zählern \(m_1\), \(m_2\), \(\ldots\) \(m_{\mu-1}\) einen gemeinschaftlichen Factor haben soll. Wenn aber \(E(\alpha)^{n}\) gleich einer \(\lambda\)ten Potenz und \(n\) nicht durch \(\lambda\) theilbar sein soll, so folgt leicht, daß auch \(E(\alpha)\) eine \(\lambda\)te Potenz sein muß. Bestimmt man nämlich die beiden Zahlen \(s\) und \(t\) so, daß \(ns-\lambda t=1\) ist und erhebt \(E(\alpha)^{n}\) zur \(s\)ten Potenz, so ist auch \(E(\alpha)^{ns}=E(\alpha)^{\lambda t+1}=E(\alpha)^{\lambda t}.E(\alpha)\) gleich einer \(\lambda\)ten Potenz einer Einheit. Es ist also folgender Lehrsatz bewiesen:

Wenn \(\lambda\) eine Primzahl ist, welche in keiner der ersten \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli}schen Zahlen als Factor des Zählers vorkommt, so ist jede aus \(\lambda\)ten Wurzeln der Einheit gebildete complexe Einheit, welche einer realen ganzen Zahl congruent ist, für den Modul \(\lambda\), eine \(\lambda\)te Potenz einer andern complexen Einheit.

\noindent Hiermit ist die aufgestellte Frage genügend beantwortet; denn, zu untersuchen, in wie weit auch die Umkehrung dieses Satzes richtig sei, liegt außer unserem Zwecke.

\NFolio{K35}{129}Aus diesen Untersuchungen geht hervor, daß die aus \(\lambda\)ten Wurzeln der Einheit gebildeten complexen Zahlen in ihren tiefer liegenden Eigenschaften nicht unwesentliche Unterschiede haben, je nachdem \(\lambda\) eine Primzahl ist, welche in dem Zähler einer der ersten \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli}schen Zahlen als Factor vorkommt, oder nicht; welche Unterschiede ich auch noch bei andern Untersuchungen über diese complexen Zahlen wahrzunehmen Gelegenheit gehabt habe. Aus den bekannten Zahlenwerthen der ersten \Name{Bernoulli}schen Zahlen habe ich alle Primzahlen bis \(\lambda=43\) in dieser Beziehung geprüft, und gefunden, daß unter denselben nur eine ist, welche im Zähler der ersten \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli}schen Zahlen als Factor vorkommt, nämlich \(\lambda=37\), da \(37\) ein Factor des Zählers der 16ten \Name{Bernoulli}schen Zahl ist, während die Primzahlen \(\lambda=3\), \(5\), \(7\), \(11\), \(13\), \(17\), \(19\), \(23\), \(29\), \(31\), \(41\), \(43\) diese Eigenschaft nicht haben. Überhaupt scheint in der Reihe aller Primzahlen jene besondere Art ziemlich sparsam vertheilt zu sein, so daß dieselbe füglich nur als Ausnahme zu behandeln sein möchte.

Breslau, den 18ten Juni 1849.

\selectlanguage{german}\frenchspacing
\UnitStart{13}{PAPER 13}{13. Allgemeiner Beweis des Fermatschen Satzes (1850)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 40 (1850), no.~8, pp.~130--138}
\PaperTitle{Allgemeiner Beweis des Fermatschen Satzes, daß die Gleichung \(x^{\lambda}+y^{\lambda}=z^{\lambda}\) durch ganze Zahlen unlösbar ist, für alle diejenigen Potenz-Exponenten \(\lambda\), welche ungerade Primzahlen sind und in den Zählern der ersten \(\frac{1}{2}(\lambda-3)\) Bernoullischen Zahlen als Factoren nicht vorkommen.}
\NFolio{K36}{130}\Center{(Von Herrn \Name{E. E. Kummer}, Professor in Breslau.)}
In den vorhergehenden Abhandlungen haben wir die Theorie der complexen Zahlen bis zu dem Puncte geführt, daß mit Hülfe derselben der Beweis dieses Fermatschen Satzes, wenn gleich noch nicht vollkommen allgemein, so doch für alle diejenigen Potenzen, deren Exponenten die in der Überschrift bezeichnete Bedingung erfüllen, leicht und sicher geführt werden kann. Da es hierbei wenig Unterschied macht, ob man \(x\), \(y\), \(z\) nur als reale ganze Zahlen, oder, allgemeiner, als complexe, aus \(\lambda\)ten Wurzeln der Einheit gebildete Zahlen annimmt, so wollen wir den Beweis sogleich für complexe Zahlen geben. Die zu untersuchende Gleichung sei demnach
\[\EqKey{or-eq-442-1}u^{\lambda}+v^{\lambda}+w^{\lambda}=0; \tag*{1.}\]
wo \(u\), \(v\) und \(w\) wirkliche complexe Zahlen bezeichnen. Ferner sei \(\lambda\) eine Primzahl, welche in keiner der ersten \(\frac{1}{2}(\lambda-3)\) Bernoullischen Zahlen als Factor des Zählers vorkommt. Unter dieser Voraussetzung haben die hier vorkommenden complexen Zahlen nach den in der vorhergehenden Abhandlung bewiesenen Sätzen, erstens, die Eigenschaft, daß die Anzahl aller nichtäquivalenten Classen nicht durch \(\lambda\) theilbar ist; woraus wir sogleich die für den folgenden Beweis bemerkenswerthe Folgerung ziehen, daß hier niemals eine \(\lambda\)te Potenz einer \emph{idealen} complexen Zahl zu einer wirklichen werden kann, oder daß, wenn eine \(\lambda\)te Potenz einer complexen Zahl gleich einer \emph{wirklichen} ist, diese complexe Zahl selbst eine wirkliche sein muß (Man sehe die Abhandlung No. 16. Band 35. S. \Go{or-f-K27-356}{356} dieses Journals). Zweitens ist bei dieser Voraussetzung, nach dem letzten Satze der vorhergehenden Abhandlung, jede complexe Einheit, welche für den Modul \(\lambda\) einer realen ganzen Zahl congruent \NFolio{K36}{131}wird, stets eine \(\lambda\)te Potenz einer andern Einheit. Daß die complexen Zahlen \(u\), \(v\) und \(w\) so angenommen werden, daß sie nicht alle drei einen gemeinschaftlichen Factor haben und daß darum auch nicht zwei derselben einen gemeinschaftlichen Factor haben dürfen, versteht sich von selbst.

Der Beweis der Unmöglichkeit der Gleichung \Go{or-eq-442-1}{(1.)} zerfällt nun in zwei Theile, deren erster den Fall betrifft, wo von den drei complexen Zahlen \(u\), \(v\) und \(w\) keine den Factor \(1-\alpha\) hat, der zweite aber den Fall, wo eine derselben durch \(1-\alpha\) theilbar ist.

Es sei erstens in der Gleichung
\[u^{\lambda}+v^{\lambda}+w^{\lambda}=0\]
keine der complexen Zahlen \(u\), \(v\), \(w\) durch \(1-\alpha\) theilbar. Da in der gegebenen Gleichung nur die \(\lambda\)ten Potenzen von \(u\), \(v\), \(w\) vorkommen, so kann man diese complexen Zahlen mit beliebigen \(\lambda\)ten Wurzeln der Einheit multipliciren; man kann also \(\alpha^{h}u\) statt \(u\) setzen, wo \(h\) eine beliebige ganze Zahl ist, welche sich, wie leicht zu zeigen, immer so bestimmen läßt, daß \(\alpha^{h}u\) die Form \(a+(1-\alpha)^{2}P\) erhält; wo \(a\) eine reale ganze Zahl und \(P\) eine complexe ganze Zahl ist. Dieselbe Form kann auch dem \(v\) und \(w\) gegeben werden. Es sollen deshalb hier überall für \(u\), \(v\) und \(w\) folgende Formen angenommen werden:
\[\EqKey{or-eq-444-2}\left\{\begin{aligned} u&=a+(1-\alpha)^{2}P\\ v&=b+(1-\alpha)^{2}Q\\ w&=c+(1-\alpha)^{2}R. \end{aligned}\right. \tag*{2.}\]
Die realen ganzen Zahlen \(a\), \(b\), \(c\) sind wegen der Voraussetzung, daß \(u\), \(v\), \(w\) nicht durch \(1-\alpha\) theilbar sein sollen, nicht durch \(\lambda\) theilbar. Ich zerlege nun die Form \(u^{\lambda}+v^{\lambda}\) in ihre Factoren und erhalte so aus der Gleichung \(u^{\lambda}+v^{\lambda}+w^{\lambda}=0\) folgende:
\[\EqKey{or-eq-444-3}(u+v)(u+\alpha v)(u+\alpha^{2}v)\ldots(u+\alpha^{\lambda-1}v)=-w^{\lambda}. \tag*{3.}\]
Diese \(\lambda\) Factoren haben keinen gemeinschaftlichen Theiler: denn hätten \(u+\alpha^{r}v\) und \(u+\alpha^{s}v\) einen solchen, so müßten auch \((\alpha^{r}-\alpha^{s})u\) und \((\alpha^{r}-\alpha^{s})v\) denselben Theiler haben, und da \(u\) und \(v\) relative Primzahlen sind, so könnte nur \(\alpha^{r}-\alpha^{s}\) der gemeinschaftliche Theiler sein. Es ist aber \(\alpha^{r}-\alpha^{s}\) gleich \(1-\alpha\), multiplicirt mit einer complexen Einheit, und dieses kann nicht Theiler eines jener \(\lambda\) Factoren sein, weil sonst, gegen die Annahme, auch \(w^{\lambda}\) und folglich auch \(w\) durch \(1-\alpha\) theilbar sein müßte. Da nun alle diese Factoren auf der Seite links der Gleichung \Go{or-eq-444-3}{(3.)} relative Primzahlen sind und ihr \NFolio{K36}{132}Product gleich einer \(\lambda\)ten Potenz ist, so müssen sie alle einzeln gleich \(\lambda\)ten Potenzen gewisser idealen complexen Zahlen sein, multiplicirt mit irgend welchen complexen Einheiten. Es folgt dies unmittelbar, eben so wie für gewöhnliche ganze Zahlen, aus dem in der Abhandlung No. 16. Band. 35. pag. \Go{or-f-K27-348}{348} bewiesenen Satze, daß, abgesehen von den Einheiten, welche als Factoren zutreten können, jede complexe Zahl sich nur auf eine einzige bestimmte Weise als Product ihrer idealen Primfactoren darstellen läßt. Man erhält daher allgemein für alle Werthe \(r=0,\penalty300  1,\penalty300  2,\penalty300  \ldots \lambda-1\):
\[\EqKey{or-eq-444-4}u+\alpha^{r}v=\alpha^{\varrho}E_{r}(\alpha).t_{r}^{\lambda}; \tag*{4.}\]
wo \(t_{r}\) eine complexe Zahl ist, Factor von \(w\), und \(\alpha^{\varrho}E_{r}(\alpha)\) eine Einheit, von der Art, daß \(E_{r}(\alpha)=E_{r}(\alpha^{-1})\) ist. In zwei Factoren, \(\alpha^{\varrho}\) und \(E_{r}(\alpha)\), deren einer nur eine \(\lambda\)te Wurzel der Einheit ist, der andere die Eigenschaft hat, bei der Verwandlung des \(\alpha\) in \(\alpha^{-1}\) ungeändert zu bleiben, läßt sich nämlich, wie bekannt, jede beliebige complexe Einheit zerlegen. Da nach Gleichung \Go{or-eq-444-4}{(4.)} \(t_{r}^{\lambda}\) gleich einer wirklichen complexen Zahl ist, so schließen wir sogleich, nach Dem, was oben gezeigt, daß auch \(t_{r}\) selbst eine wirkliche complexe Zahl sein muß; und da jede \(\lambda\)te Potenz einer wirklichen complexen Zahl bekanntlich einer realen ganzen Zahl congruent ist, für den Modul \(\lambda\), so setze ich \(t_{r}^{\lambda}\equiv m, \mo{\lambda}\); wo \(m\) eine reale ganze Zahl ist. Die Gleichung \Go{or-eq-444-4}{(4.)} geht dadurch in die Congruenz
\[u+\alpha^{r}v\equiv \alpha^{\varrho}.E_{r}(\alpha)m, \mo{\lambda}, \tag*{5.}\]
über. Wird nun \(\alpha\) in \(\alpha^{-1}\) verwandelt, wodurch \(u\) in \(u'\), \(v\) in \(v'\), \(w\) in \(w'\) übergehen mag, so ist
\[u'+\alpha^{-r}v'\equiv \alpha^{-\varrho}E_{r}(\alpha)m, \mo{\lambda}; \tag*{6.}\]
aus welchen beiden Congruenzen durch Elimination des \(m\)
\[\EqKey{or-eq-444-7}\alpha^{-\varrho}(u+\alpha^{r}v)\equiv \alpha^{\varrho}(u'+\alpha^{-r}v'), \mo{\lambda}, \tag*{7.}\]
folgt. Nimmt man statt des Moduls \(\lambda\) den Modul \((1-\alpha)^{2}\), welcher ein Divisor von \(\lambda\) ist, und bemerkt, daß nach den Gleichungen \Go{or-eq-444-2}{(2.)} \(u\equiv a\), \(v\equiv b\), \(u'\equiv a\), \(v'\equiv b\), für den Modul \((1-\alpha)^{2}\) ist, so erhält man
\[\alpha^{-\varrho}(a+\alpha^{r}b)\equiv \alpha^{\varrho}(a+\alpha^{-r}b), \mo{(1-\alpha)^{2}}, \tag*{8.}\]
und da allgemein \(\alpha^{h}\equiv 1-h(1-\alpha), \mo{(1-\alpha)^{2}}\), ist, so geht diese Congruenz in die folgende über:
\[2(a+b)\varrho\equiv 2br, \mo{(1-\alpha)}.\]
Da nun reale ganze Zahlen, welche durch \(1-\alpha\) theilbar sind, auch durch \(\lambda\) \NFolio{K36}{133}theilbar sein müssen, so ist
\[\EqKey{or-eq-444-9}(a+b)\varrho\equiv br, \mo{\lambda}. \tag*{9.}\]
Nennt man nun \(k\) diejenige ganze Zahl, welche der Congruenz
\[\EqKey{or-eq-444-10}(a+b)k\equiv b, \mo{\lambda}, \tag*{10.}\]
genügt, so ist \(k\) von \(r\) unabhängig und \(\varrho\equiv k.r\), also giebt die Congruenz \Go{or-eq-444-7}{(7.)}
\[\EqKey{or-eq-444-11}\alpha^{-kr}(u+\alpha^{r}v)\equiv \alpha^{+kr}(u'+\alpha^{-r}v'), \mo{\lambda}. \tag*{11.}\]
Für den besondern Fall \(r=0\) hat man, da \(a+b\) nicht \(\equiv 0, \mo{\lambda}\), sein kann, aus der Congruenz \Go{or-eq-444-9}{(9.)}: \(\varrho\equiv 0, \mo{\lambda}\), also
\[u+v\equiv u'+v', \mo{\lambda}, \tag*{12.}\]
und da \(u\), \(v\), \(w\) in der gegebenen Gleichung \(u^{\lambda}+v^{\lambda}+w^{\lambda}=0\) beliebig vertauscht werden können, so ist auch
\[\left\{\begin{aligned} u+w&\equiv u'+w'\\ v+w&\equiv v'+w' \end{aligned}\right\} \mo{\lambda}, \tag*{13.}\]
und aus diesen Congruenzen folgen die drei einfacheren:
\[\left\{\begin{aligned} u&\equiv u'\\ v&\equiv v'\\ w&\equiv w' \end{aligned}\right\} \mo{\lambda}. \tag*{14.}\]
Hiernach verwandelt sich die für jeden beliebigen Werth von \(r\) geltende Congruenz \Go{or-eq-444-11}{(11.)} in folgende:
\[\alpha^{-kr}(u+\alpha^{r}v)\equiv \alpha^{kr}(u+\alpha^{-r}v), \mo{\lambda}, \tag*{15.}\]
oder in
\[u(\alpha^{kr}-\alpha^{-kr})+v(\alpha^{(k-1)r}-\alpha^{-(k-1)r})\equiv 0, \mo{\lambda}.\]
Ich setze \(r=1\) und \(r=2\), und erhalte dadurch:
\[\left\{\begin{aligned} u(\alpha^{k}-\alpha^{-k})+v(\alpha^{(k-1)}-\alpha^{-(k-1)})&\equiv 0,\\ u(\alpha^{2k}-\alpha^{-2k})+v(\alpha^{2(k-1)}-\alpha^{-2(k-1)})&\equiv 0, \end{aligned}\right\} \mo{\lambda}, \tag*{16.}\]
und wenn die erste dieser beiden Congruenzen mit \(\alpha^{k}+\alpha^{-k}\) multiplicirt und die zweite davon abgezogen wird, so ist nach Weghebung des gemeinschaftlichen Factors \(v\), welcher nicht durch \(1-\alpha\) theilbar, also zu \(\lambda\) relative Primzahl ist,
\[(\alpha^{k}+\alpha^{-k})(\alpha^{(k-1)}-\alpha^{-(k-1)})+(\alpha^{2(k-1)}\Sic{287}-\alpha^{-2(k-1)})\equiv 0, \mo{\lambda},\]
also
\[(\alpha^{k-1}-\alpha^{-(k-1)})(\alpha^{k}+\alpha^{-k}-\alpha^{k-1}-\alpha^{-(k-1)})\equiv 0, \mo{\lambda},\]
folglich
\[\EqKey{or-eq-444-17}(\alpha^{k-1}-\alpha^{-(k-1)})(\alpha^{-k}-\alpha^{k-1})(1-\alpha)\equiv 0, \mo{\lambda}. \tag*{17.}\]

\NFolio{K36}{134}Wenn nun keiner dieser drei Factoren für sich gleich Null ist, so enthält das Product derselben den Factor \(1-\alpha\) dreimal: es müßte denselben aber ebensovielmal enthalten als \(\lambda\), also \(\lambda-1\)mal, damit die Congruenz wirklich Statt habe. Mit Ausschluß des einzigen Falles \(\lambda=3\) kann also diese Congruenz \Go{or-eq-444-17}{(17.)} nicht Statt finden, wenn nicht
\[\left\{\begin{aligned} &\text{entweder }& \alpha^{k-1}-\alpha^{-(k-1)}&=0,\\ &\text{oder }& \alpha^{-k}-\alpha^{k-1}&=0 \end{aligned}\right. \tag*{18.}\]
ist. Es muß also entweder \(k\equiv 1\), oder \(2k\equiv 1, \mo{\lambda}\), sein. Der erste Fall \(k\equiv 1\) würde aber der Congruenz \Go{or-eq-444-10}{(10.)} zufolge \(a\equiv 0, \mo{\lambda}\), geben, und kann deshalb nicht Statt haben. Der zweite Fall \(2k\equiv 1\) giebt der Congruenz \Go{or-eq-444-10}{(10.)} zufolge \(a\equiv b, \mo{\lambda}\), woraus durch bloße Vertauschung der Buchstaben folgt, daß auch \(a\equiv c\) und \(b\equiv c, \mo{\lambda}\), sein muß. Aus der Gleichung \(u^{\lambda}+v^{\lambda}+w^{\lambda}=0\) folgt aber, nach den bei \Go{or-eq-444-2}{(2.)} angenommenen Ausdrücken von \(u\), \(v\) und \(w\), daß auch \(a^{\lambda}+b^{\lambda}+c^{\lambda}\equiv 0, \mo{\lambda}\), sein muß, also auch \(a+b+c\equiv 0, \mo{\lambda}\), und da \(a\), \(b\) und \(c\) congruent sind, endlich \(3a\equiv 0, \mo{\lambda}\), welches, mit Ausnahme des schon oben ausgeschlossenen Falles \(\lambda=3\), ebenfalls unmöglich ist, weil nach der Voraussetzung \(u\) den Factor \(1-\alpha\) nicht enthalten und also auch \(a\) nicht durch \(\lambda\) theilbar sein darf. Hiermit ist nun der erste Theil des Beweises vollständig gegeben, indem gezeigt worden ist, daß die Gleichung \(u^{\lambda}+v^{\lambda}+w^{\lambda}=0\), wenn keine der complexen Zahlen \(u\), \(v\) und \(w\) den Factor \(1-\alpha\) enthält, immer eine unmögliche Congruenz für den Modul \(\lambda\) nach sich zieht; mit Ausnahme des Falles \(\lambda=3\), welchen wir hier nicht besonders betrachten wollen.

Es sei zweitens in der Gleichung \(u^{\lambda}+v^{\lambda}+w^{\lambda}=0\) eine der drei Zahlen \(u\), \(v\), \(w\) durch \(1-\alpha\) theilbar; zu welcher \(w\) genommen werden soll. Dieselbe kann den Factor \(1-\alpha\) auch mehrmals enthalten. Setzt man daher \((1-\alpha)^{m}w\) statt \(w\), so daß nun \(w\) den Factor \(1-\alpha\) nicht weiter enthält, so ist die zu untersuchende Gleichung:
\[u^{\lambda}+v^{\lambda}+(1-\alpha)^{m\lambda}.w^{\lambda}=0.\]
Statt dieser aber setze ich die etwas allgemeinere
\[\EqKey{or-eq-446-19}u^{\lambda}+v^{\lambda}=E(\alpha)(1-\alpha)^{m\lambda}.w^{\lambda}, \tag*{19.}\]
in welcher \(E(\alpha)\) eine beliebige complexe Einheit bezeichnet. Durch Zerlegung des Ausdrucks \(u^{\lambda}+v^{\lambda}\) in Factoren erhält man
\[\EqKey{or-eq-446-20}(u+v)(u+\alpha v)(u+\alpha^{2}v)\ldots(u+\alpha^{\lambda-1}v)=E(\alpha)(1-\alpha)^{m\lambda}.w^{\lambda}. \tag*{20.}\] \NFolio{K36}{135}Die \(\lambda\) Factoren \(u+v\), \(u+\alpha v\), u. s. w. haben hier alle den gemeinschaftlichen größten Factor \(1-\alpha\); außer diesem haben je zwei derselben keinen gemeinschaftlichen Theiler. Nimmt man nämlich für \(u\) und \(v\) wieder, wie oben, die Formen \(u=a+(1-\alpha)^{2}P\) und \(v=b+(1-\alpha)^{2}Q\) an, so erhält man
\[\EqKey{or-eq-446-21}u+\alpha^{r}v=a\Sic{288}+b-rb(1-\alpha), \mo{(1-\alpha)^{2}}; \tag*{21.}\]
es muß aber \(u+\alpha^{r}v\) wenigstens für einen Werth von \(r\) durch \(1-\alpha\) theilbar sein, weil das Product aller dieser Factoren durch \((1-\alpha)^{m\lambda}\) theilbar ist: also muß \(a+b\) durch \(1-\alpha\), folglich auch durch \(\lambda\) theilbar sein, und die Congruenz \Go{or-eq-446-21}{(21.)} verwandelt sich in
\[u+\alpha^{r}v\equiv rb(1-\alpha), \mo{(1-\alpha)^{2}}; \tag*{22.}\]
woraus zunächst folgt, daß für jeden Werth von \(r\), \(u+\alpha^{r}v\) den Factor \(1-\alpha\) enthalten muß, statt dessen auch der Factor \(1-\alpha^{r}\) genommen werden kann, welcher sich von diesem nur durch eine complexe Einheit unterscheidet, die als Factor hinzutritt: ferner, daß \(u+\alpha^{r}v\) diesen Factor \(1-\alpha^{r}\) oder \(1-\alpha\) nur einmal enthalten kann, mit Ausnahme des Falles \(r=0\). Die Größe \(u+v\) aber enthält wirklich den Factor \(1-\alpha\) mehrmals, und zwar vermöge der Gleichung \Go{or-eq-446-20}{(20.)} genau \(m\lambda-\lambda+1\)mal, indem die übrigen \(\lambda-1\) Factoren ihn jeder einmal enthalten und das Product aller \(m\lambda\)mal. Setzt man nun
\[u+v=(1-\alpha)^{m\lambda-\lambda+1}.\varphi \tag*{23.}\]
und
\[u+\alpha^{r}v=(1-\alpha^{r})\varphi_{r}, \tag*{24.}\]
so geht die Gleichung \Go{or-eq-446-20}{(20.)} in folgende über:
\[\varphi.\varphi_{1}.\varphi_{2}\ldots\varphi_{\lambda-1}=E(\alpha)w^{\lambda} \tag*{25.}\]
und es müssen nun die Factoren \(\varphi\), \(\varphi_{1}\), \(\varphi_{2}\), \(\ldots\) \(\varphi_{\lambda-1}\), welche unter sich alle relative Primzahlen sind und deren Product gleich einer mit einer Einheit multiplicirten \(\lambda\)ten Potenz ist, alle einzeln ebenfalls solche mit Einheiten multiplicirte \(\lambda\)te Potenzen sein. Demnach kann man setzen:
\[\varphi=e(\alpha)w_{1}^{\lambda} \text{ und } \varphi_{r}=e_{r}(\alpha)t_{r}^{\lambda},\]
woraus
\[u+v=e(\alpha)(1-\alpha)^{m\lambda-\lambda+1}.w_{1}^{\lambda} \tag*{26.}\]
und
\[u+\alpha^{r}v=e_{r}(\alpha)(1-\alpha^{r})t_{r}^{\lambda} \tag*{27.}\]
für alle Werthe \(r=1,\penalty300  2,\penalty300  3,\penalty300  \ldots \lambda-1\) folgt. Die complexen Zahlen \(w_{1}\) und \(t_{r}\) sind hier ebenfalls nur wirkliche complexe Zahlen, weil die \(\lambda\)ten Potenzen \NFolio{K36}{136}derselben wirkliche complexe Zahlen sind. Giebt man dem \(r\) einen andern Werth \(s\), so erhält man ebenfalls
\[u+\alpha^{s}v=e_{s}(\alpha)(1-\alpha^{s}).t_{s}^{\lambda}, \tag*{28.}\]
und wenn man aus diesen drei Gleichungen \(u\) und \(v\) eliminirt, so erhält man
\[e_{r}(\alpha)t_{r}^{\lambda}-e_{s}(\alpha)t_{s}^{\lambda}=\frac{e(\alpha^{r}-\alpha^{s})(1-\alpha)}{(1-\alpha^{r})(1-\alpha^{s})}\Sic{289}(1-\alpha)^{(m-1)\lambda}.w_{1}^{\lambda}. \tag*{29.}\]
Dividirt man durch \(e_{r}(\alpha)\) und setzt
\[\begin{gathered} \frac{-e_{s}(\alpha)}{e_{r}(\alpha)}=\varepsilon(\alpha) \text{ und }\\ \frac{e(\alpha)(\alpha^{r}-\alpha^{s})(1-\alpha)}{e_{r}(\alpha)(1-\alpha^{r})(1-\alpha^{s})}=E_{1}(\alpha), \end{gathered}\]
wo \(\varepsilon(\alpha)\) und \(E_{1}(\alpha)\) ebenfalls nur complexe Einheiten sind, so ergiebt sich
\[\EqKey{or-eq-446-30}t_{r}^{\lambda}+\varepsilon(\alpha)t_{s}^{\lambda}=E_{1}(\alpha)(1-\alpha)^{(m-1)\lambda}.w_{1}^{\lambda}. \tag*{30.}\]

Ist nun \(m>1\), so ist bekanntlich \((1-\alpha)^{(m-1)\lambda}\equiv 0, \mo{\lambda}\). Ferner, da \(t_{r}\) und \(t_{s}\) wirkliche complexe Zahlen sind, so müssen die \(\lambda\)ten Potenzen derselben realen ganzen Zahlen congruent sein für den Modul \(\lambda\), also muß \(t_{r}^{\lambda}\equiv c\) und \(t_{s}^{\lambda}\equiv k, \mo{\lambda}\), sein. Die Gleichung \Go{or-eq-446-30}{(30.)} giebt daher folgende Congruenz:
\[c+\varepsilon(\alpha)k\equiv 0, \mo{\lambda},\]
aus welcher folgt, daß die Einheit \(\varepsilon(\alpha)\) einer realen ganzen Zahl congruent ist, für den Modul \(\lambda\), daß also \(\varepsilon(\alpha)\) eine \(\lambda\)te Potenz einer andern Einheit sein muß, mithin \(\varepsilon(\alpha)=\varepsilon_{1}(\alpha)^{\lambda}\). Setzt man nun \(\varepsilon_{1}(\alpha)t_{s}=v_{1}\) und statt \(t_{r}\) das Zeichen \(u_{1}\), so geht die Gleichung \Go{or-eq-446-30}{(30.)} in folgende über:
\[\EqKey{or-eq-447-31}u_{1}^{\lambda}+v_{1}^{\lambda}=E_{1}(\alpha)(1-\alpha)^{(m-1)\lambda}.w_{1}^{\lambda}. \tag*{31.}\]
Diese Gleichung ist aber der Form nach der Gleichung \Go{or-eq-446-19}{(19.)}, aus welcher sie abgeleitet ist, vollkommen gleich und unterscheidet sich von ihr nur dadurch, daß \(m\) um eine Einheit kleiner ist. Wendet man also auf die Gleichung \Go{or-eq-447-31}{(31.)} dieselbe Methode an, so erhält man aus ihr wieder eine Gleichung von derselben Form, in welcher \(m\) um zwei Einheiten kleiner ist, als in der Gleichung \Go{or-eq-446-19}{(19.)} u. s. w. Durch Wiederholung dieses Verfahrens gelangt man stets zu einer Gleichung von derselben Form wie \Go{or-eq-446-19}{(19.)}, in welcher \(m=1\) ist: auf diese aber ist sodann die Methode, welche, wie wir oben ausdrücklich bemerkt haben, \(m>1\) voraussetzt, nicht weiter anwendbar. Man erhält also eine Gleichung von der Form
\[\EqKey{or-eq-447-32}u^{\lambda}+v^{\lambda}=E(\alpha).(1-\alpha)^{\lambda}.w^{\lambda}. \tag*{32.}\] \NFolio{K36}{137}Die Unmöglichkeit dieser Gleichung läßt sich einfach dadurch beweisen, daß gezeigt wird: die Form \(u^{\lambda}+v^{\lambda}\), wenn sie überhaupt den Factor \(1-\alpha\) enthält, müsse denselben wenigstens \(\lambda+1\)mal enthalten. Um dies zu beweisen, setze ich für \(u\) und \(v\) wieder wie oben die Formen
\[u=a+(1-\alpha)^{2}P, \quad v=b+(1-\alpha)^{2}Q,\]
so ergiebt sich wieder
\[\EqKey{or-eq-447-33}u+\alpha^{r}v\equiv a+b-rb(1-\alpha), \mo{(1-\alpha)^{2}}. \tag*{33.}\]
Da nun \(u^{\lambda}+v^{\lambda}\) durch \(1-\alpha\) theilbar ist und deshalb auch wenigstens einer der Factoren dieses Ausdrucks, welche alle die Form \(u+\alpha^{r}v\) haben, durch \(1-\alpha\) theilbar sein muß, so folgt, daß \(a+b\) durch \(1-\alpha\) und deshalb auch durch \(\lambda\) theilbar ist. Die Congruenz \Go{or-eq-447-33}{(33.)} geht demnach, eben so wie oben, in folgende über:
\[u+\alpha^{r}v\equiv rb(1-\alpha), \mo{(1-\alpha)^{2}}. \tag*{34.}\]
Für \(r=0\) ist insbesondere
\[u+v\equiv 0, \mo{(1-\alpha)^{2}}. \tag*{35.}\]
Es sind also alle die Factoren der Form
\[u^{\lambda}+v^{\lambda}=(u+v)(u+\alpha v)(u+\alpha^{2}v)\ldots(u+\alpha^{\lambda-1}v)\]
durch \(1-\alpha\) theilbar; der Factor \(u+v\) aber ist durch \((1-\alpha)^{2}\) theilbar. Die Anzahl aller in \(u^{\lambda}+v^{\lambda}\) enthaltenen Factoren \(1-\alpha\) ist demnach mindestens gleich \(\lambda+1\); was zu beweisen war. Die Gleichung \Go{or-eq-447-32}{(32.)}, in welcher \(w\) nicht durch \(1-\alpha\) theilbar ist, enthält also den Widerspruch in sich, daß die Seite derselben links durch \((1-\alpha)^{\lambda+1}\) theilbar ist, die rechts aber nicht. Diese Gleichung ist also eine unmögliche, und darum ist auch die Gleichung \Go{or-eq-446-19}{(19.)}, aus welcher sie abgeleitet wurde, unmöglich: d. h. eine solche, welche durch complexe ganze Zahlen auf keine Weise erfüllt werden kann.

Die Gleichung \(u^{\lambda}+v^{\lambda}+w^{\lambda}=0\) ist also in beiden Fällen unmöglich, sowohl wenn keine der complexen Zahlen \(u\), \(v\), \(w\) durch \(1-\alpha\) theilbar ist, als auch wenn eine derselben durch \(1-\alpha\) theilbar angenommen wird. Der \Name{Fermat}sche Satz ist demnach nicht nur für reale ganze Zahlen, sondern sogar für complexe, aus \(\lambda\)ten Wurzeln der Einheit gebildete ganze Zahlen bewiesen, für alle diejenigen Potenzen, deren Exponenten \(\lambda\) Primzahlen sind und welche die Bedingung erfüllen, daß sie in keiner der ersten \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli}schen \NFolio{K36}{138}Zahlen als Factoren des Zählers vorkommen. Da \(\lambda=5,\penalty300  7,\penalty300  11,\penalty300  13,\penalty300  17,\penalty300  19,\penalty300  23,\penalty300  29,\penalty300  31,\penalty300  41,\penalty300  43\) diese Bedingung erfüllen, so ist namentlich für alle diese der \Name{Fermat}sche Satz bewiesen. Für \(\lambda=37\) aber, wird die angegebene Bedingung nicht erfüllt: also ist auch der \Name{Fermat}sche Satz für 37te Potenzen nicht bewiesen. Meine gegenwärtigen Kenntnisse der Theorie der complexen Zahlen haben mir auch noch nicht die Mittel gewährt, für \(\lambda=37\) und für die übrigen Primzahlen, welche der angegebenen Bedingung nicht genügen, die Nicht-Auflösbarkeit oder Auflösbarkeit der \Name{Fermat}schen Gleichung zu ergründen.

Breslau, den 19ten Juni 1849.

\selectlanguage{german}\frenchspacing
\UnitStart{14}{PAPER 14}{14. Allgemeine Reciprocitätsgesetze (1850)}
\Source{\emph{Bericht über die zur Bekanntmachung geeigneten Verhandlungen der Königl. Preuß. Akademie der Wissenschaften zu Berlin} (1850), pp.~154--165}
\OurTitle{Allgemeine Reciprocitätsgesetze für beliebig hohe Potenzreste}
\NFolio{K33}{154}Hr. \Name{Dirichlet} trug den Inhalt des folgenden, von Herrn \Name{Kummer} in Breslau, Correspondenten der Klasse, eingesandten Aufsatzes vor:

Bei meinen Untersuchungen über die Theorie der complexen Zahlen und den Anwendungen derselben auf den Beweis des \NFolio{K33}{155}Fermatschen Lehrsatzes, welchen ich der Akademie der Wissenschaften vor drei Jahren mitzutheilen die Ehre gehabt habe, ist es mir gelungen die allgemeinen Reciprocitätsgesetze für beliebig hohe Potenzreste zu entdecken, welche nach dem gegenwärtigen Stande der Zahlentheorie als die Hauptaufgabe und die Spitze dieser Wissenschaft anzusehen sind. Durch besondere mit Hülfe des \emph{Canon arithmeticus} angelegte Tabellen habe ich sodann die Richtigkeit der gefundenen Gesetze für fünfte, siebente und drei und zwanzigste Potenzreste, für ziemlich ausgedehnte Grenzen der complexen Primzahlen, nachgewiesen. Ich unterließ damals die öffentliche Bekanntmachung der von mir gefundenen Gesetze, weil ich von der Auffindung eines allgemeinen Beweises derselben nicht weit entfernt zu sein glaubte und theilte sie nur an Hrn. \Name{Lejeune-Dirichlet}, in einem Schreiben vom 20. Januar 1848, und durch diesen an Hrn. \Name{Jacobi} mit, zugleich mit den berechneten Tafeln, welche ihre Richtigkeit nachwiesen, so weit dieß eine ziemlich umfangreiche Induction vermag. Meine Hoffnung die vollständigen Beweise zu finden, ist seitdem nicht erfüllt worden, theils wegen anderweitiger Beschäftigungen, welche mich von diesen Studien abgezogen haben, vorzüglich aber wohl wegen der in der Sache liegenden Schwierigkeiten, welche zu überwinden ich nicht vermocht habe. Da aber die Kenntniß dieser Gesetze einen nicht unbedeutenden Schritt zur Auffindung eines Beweises derselben zu bilden scheint, so habe ich mich entschlossen, im Interesse der Wissenschaft durch Mittheilung an Eine Hohe Akademie der Wissenschaften sie zu einem Gemeingute aller Mathematiker zu machen, welche an der Fortbildung der Zahlentheorie arbeiten. Außer dem Reciprocitätsgesetze für zwei beliebige complexe Primzahlen habe ich auch die Gesetze über den Charakter der complexen Einheiten, so wie auch der Zahl, welche der Exponent derjenigen Potenz ist, in Beziehung auf welche der Charakter betrachtet wird, und der complexen Primfaktoren dieser Zahl durch allgemeine Methoden nicht allein gefunden, sondern auch in vollkommener Strenge hergeleitet. Diese die Ergänzungsfälle des Reciprocitätsgesetzes ergründenden Methoden, mit den Hauptresultaten, werde ich mir ebenfalls erlauben in der Kürze darzustellen.

\NFolio{K33}{156}Ich betrachte in dem Folgenden die Potenzreste nur in Beziehung auf solche Potenzen, deren Exponenten ungrade Primzahlen sind. Es bezeichne daher \(\lambda\) eine ungrade Primzahl und \(\alpha\) eine \(\lambda^{\text{te}}\) Wurzel der Einheit, d. h. eine imaginäre Wurzel der Gleichung \(\alpha^{\lambda}=1\). Die Reciprocitätsgesetze für die \(\lambda^{\text{ten}}\) Potenzreste und Nichtreste werden am einfachsten für die aus \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildeten complexen Primzahlen dargestellt, welche zum Theil wirklich zum Theil aber ideal sind. Das dem Legendreschen Zeichen für quadratische Reste analog gebildete Zeichen:
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\equiv \varphi(\alpha)^{\frac{Nf(\alpha)-1}{\lambda}}\equiv \alpha^{\varkappa}, \Mo{f(\alpha)},\]
in welchem \(Nf(\alpha)\) die Norm von \(f(\alpha)\) bedeutet, hat aber nur dann einen bestimmten Sinn, wenn \(\varphi(\alpha)\) eine wirkliche complexe Zahl ist, \(f(\alpha)\) aber, welches hier nur als Modul und in \(Nf(\alpha)\) vorkommt, kann ebensogut eine ideale als wirkliche Primzahl sein. Damit nun dieses Zeichen, auch wenn \(\varphi(\alpha)\) ideal ist, eine bestimmte Bedeutung habe, erhebe ich \(\varphi(\alpha)\) zu derjenigen Potenz, welche diese ideale Zahl zu einer wirklichen macht, dieß sei die \(h^{\text{te}}\) Potenz, und ich definire, es soll sein:
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\equiv \alpha^{\varkappa}, \Mo{f(\alpha)},\]
wenn \((\varphi(\alpha)^{h})^{\frac{Nf(\alpha)-1}{\lambda}}\equiv \alpha^{\overset{\prime}{\varkappa}}, \Mo{f(\alpha)}\), und \(\overset{\prime}{\varkappa}\equiv h\varkappa, \Mo{\lambda}\).

\noindent Diese Zurückführung des Charakters der idealen Zahl \(\varphi(\alpha)\) auf den der wirklichen Zahl \(\varphi(\alpha)^{h}\) setzt nothwendig voraus, daß \(h\) nicht durch \(\lambda\) theilbar ist, denn wenn dieß der Fall wäre, so würde \(\varkappa\) aus der Congruenz \(\overset{\prime}{\varkappa}\equiv h\varkappa, \Mo{\lambda}\), sich nicht bestimmen lassen. Demgemäß werde ich hier das Reciprocitätsgesetz nur für diejenigen \(\lambda^{\text{ten}}\) Potenzreste aufstellen, für welche \(\lambda\) die Eigenschaft hat, daß keine \(\lambda^{\text{te}}\) Potenz einer aus \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildeten complexen idealen Zahl zu einer wirklichen wird. Diese Bedingung fällt, wie ich in meinem Beweise des Fermatschen Satzes im Octoberhefte des Jahrganges 1847 der Monatsberichte gezeigt habe, mit der zusammen, daß die Anzahl aller nicht äquivalenten Klassen der aus \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildeten idealen complexen Zahlen nicht durch \(\lambda\) theilbar sei, und ist, wie ich ebendaselbst gezeigt habe, identisch mit \NFolio{K33}{157}der Bedingung, daß \(\lambda\) \Sp{als Faktor einer der ersten \(\frac{\lambda-3}{2}\) Bernouillischen Zahlen nicht vorkomme}. Ich schließe also hier bei der Aufstellung des Reciprocitätsgesetzes genau dieselben Ausnahms-Zahlen \(\lambda\) aus, auf welche auch mein Beweis des Fermatschen Lehrsatzes sich nicht erstreckt.

Die hauptsächlichste Schwierigkeit für die Auffindung des allgemeinen Reciprocitätsgesetzes lag nun darin, daß die einzelnen complexen Primzahlen, vermöge der Einheiten, mit welchen sie behaftet sind, in unendlich vielen verschiedenen Formen sich darstellen lassen und daß für diese verschiedenen Formen auch die Charaktere derselben in Beziehung auf \(\lambda^{\text{te}}\) Potenzen sich ändern. Es war also hier diejenige \Sp{primäre} Form der complexen Zahlen zu suchen, für welche das Reciprocitätsgesetz seinen einfachsten Ausdruck gewinnt. Bei diesem Geschäfte leitete mich der einfache Gedanke, daß diejenigen complexen Zahlen, welche nicht willkürlich gemacht, sondern in ganz bestimmten Formen entstanden wären, namentlich die complexen Zahlen, welche die Kreistheilung erzeugt, dieser bevorzugten primären Form theilhaftig sein möchten. In diesem Sinne nahm ich mir die complexe Zahl \(\psi(\alpha)\), nach \Name{Jacobi's} Bezeichnung, als Muster und erweiterte die Grundeigenschaft derselben, nach welcher sie mit ihrer reciproken multiplicirt einer ganzen Zahl gleich wird, dahin, daß die complexe Zahl \(\varphi(\alpha)\) in ihrer primären Form die Eigenschaft haben sollte, mit ihrer reciproken \(\varphi(\alpha^{-1})\) multiplicirt, einer gewöhnlichen ganzen Zahl \Sp{congruent} zu sein, für den Modul \(\lambda\), daß also, wenn \(c\) eine reale ganze Zahl bedeutet,
\[\varphi(\alpha)\varphi(\alpha^{-1})\equiv c, \Mo{\lambda}.\]
In der That kann man jede gegebene complexe wirkliche Zahl durch Multiplication mit Einheiten so zubereiten, daß sie dieser Bedingung genügt, ausgenommen in dem schon oben ausgeschlossenen Falle, wo \(\lambda\) eine der Ausnahmszahlen ist, welche als Faktor einer der ersten \(\frac{\lambda-3}{2}\) Bernouillischen Zahlen vorkommt. Der Beweis dieser Behauptung läßt sich nach der pag. \Go{or-f-K24c-314}{314} Jahrgang 1847 der Monatsberichte von mir gebrauchten Methode leicht führen und gewährt zugleich ein einfaches, leicht ausführbares Verfahren, in jedem besonderen Falle die passenden Einheiten zu finden, mit welchen eine gegebene wirkliche complexe Zahl \NFolio{K33}{158}multiplicirt werden muß, um der Bedingung \(\varphi(\alpha)\varphi(\alpha^{-1})\equiv c, \Mo{\lambda}\), zu genügen.

Diese Bedingung reicht aber zur Bestimmung der primären complexen Zahl noch nicht aus, denn es kann eine und dieselbe complexe Zahl auf verschiedene Weisen in die dieser Bedingung genügende Form gebracht werden, und zwar so, daß diese verschiedenen Formen auch verschiedene Charaktere derselben in Beziehung auf \(\lambda^{\text{te}}\) Potenzreste ergeben. Ich nehme darum noch eine zweite Eigenthümlichkeit der complexen Zahlen der Kreistheilung \(\psi(\alpha)\) zur allgemeinen Bestimmung der primären Form hinzu, nämlich die Eigenschaft der Coëfficienten von
\[\psi(\alpha)=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1},\]
nach welcher
\[1a_{1}+2a_{2}+3a_{3}+\ldots+(\lambda-1)a_{\lambda-1}\equiv 0, \Mo{\lambda},\]
welche auch so ausgedrückt werden kann, daß \(\psi(\alpha)\) einer realen ganzen Zahl congruent ist für den Modul \((1-\alpha)^{2}\). Als die zweite Bedingung, welcher jede complexe Zahl genügen soll, um eine primäre zu sein, nehme ich darum diese: \(\varphi(\alpha)\equiv b, \Mo{(1-\alpha)^{2}}\). In die dieser Bedingung genügende Form läßt sich jede gegebene complexe Zahl durch Multiplikation mit einer passenden Potenz von \(\alpha\), also durch Multiplikation mit einer der einfachen Einheiten bringen.

Als vollständige Definition der primären Form der complexen Zahlen, welche aus \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildet sind, wo \(\lambda\) eine ungrade Primzahl ist, welche als Faktor einer der \(\frac{\lambda-3}{2}\) ersten Bernouillischen Zahlen nicht vorkommt, nehme ich also die folgende:

Eine wirkliche complexe Zahl \(\varphi(\alpha)\) soll eine primäre heißen, wenn sie den beiden Bedingungen genügt,
\[\begin{aligned} \text{daß }&\varphi(\alpha)\varphi(\alpha^{-1})\equiv c, \Mo{\lambda},\\ \text{und }&\varphi(\alpha)\equiv b, \Mo{(1-\alpha)^{2}}, \end{aligned}\]
wo \(b\) und \(c\) reale ganze Zahlen bedeuten.

\noindent Nach dieser Definition kann zwar ebenfalls noch jede gegebene complexe Zahl auf unendlich viele verschiedene Weisen in die primäre Form gebracht werden, aber in allen diesen primären Formen hat sie wirklich nur einen bestimmten Charakter in Beziehung \NFolio{K33}{159}auf \(\lambda^{\text{te}}\) Potenzreste. Die verschiedenen Formen der primären complexen Zahl unterscheiden sich nämlich nur dadurch von einander, daß eine \(\lambda^{\text{te}}\) Potenz einer beliebigen Einheit als Faktor hinzutreten kann, welches in Beziehung auf \(\lambda^{\text{te}}\) Potenzreste keinen Unterschied macht. Der Beweis dieser Behauptung folgt sehr leicht aus dem pag. \Go{or-f-K24c-318}{318} der Monatsberichte von 1847 von mir bewiesenen Satze: Wenn \(\lambda\) eine Primzahl ist, welche in den Zählern der ersten \(\frac{\lambda-3}{2}\) Bernouillischen Zahlen als Faktor nicht vorkommt, so ist jede aus \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildete complexe Einheit, welche einer realen ganzen Zahl congruent ist, für den Modul \(\lambda\), eine \(\lambda^{\text{te}}\) Potenz einer anderen complexen Einheit.

Wenn nun der Sinn des Zeichens \(\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\) für wirkliche oder ideale complexe Primzahlen \(\varphi(\alpha)\) und \(f(\alpha)\) so fixirt wird wie er oben angegeben worden ist, und wenn die so eben aufgestellte Definition der primären complexen Zahl zu Grunde gelegt wird, so läßt sich das allgemeine Reciprocitätsgesetz in Beziehung auf diejenigen \(\lambda^{\text{ten}}\) Potenzreste, für welche \(\lambda\) nicht eine von den in den ersten \(\frac{\lambda-3}{2}\) Bernouillischen Zahlen als Faktor vorkommenden Ausnahms-Zahlen ist, wie ich dasselbe gefunden und durch Induction innerhalb ziemlich ausgedehnter Grenzen als richtig nachgewiesen habe, ganz einfach durch die Gleichung
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)\]
darstellen, wenn nämlich die complexen Primzahlen \(\varphi(\alpha)\) und \(f(\alpha)\) in der primären Form genommen werden, oder im Falle daß diese ideal sind, wenn die zu wirklichen complexen Zahlen werdenden Potenzen derselben in der primären Form genommen werden.

Für \(\lambda=3\) hat \Name{Jacobi} dieses Reciprocitätsgesetz durch die Kreistheilung vollständig bewiesen. Für höhere Werthe des \(\lambda\) giebt die Kreistheilung immer eine brauchbare, aber nicht für sich allein ausreichende Reciprocitäts-Gleichung, welche ich bei meinem zur Prüfung des eben ausgesprochenen Gesetzes angestellten Inductions-Verfahren mit benutzt habe. Ich habe so durch berechnete Tafeln nachgewiesen, daß dieses Reciprocitätsgesetz für fünfte Potenzreste für je zwei aller derjenigen complexen \NFolio{K33}{160}Primzahlen gültig ist, welche Primfactoren der realen ganzen Zahlen bis 200 sind. Für die siebenten Potenzreste habe ich die Gültigkeit desselben Gesetzes nachgewiesen für je zwei aller complexen Primfactoren der realen ganzen Primzahlen von der Form \(7n+1\), welche nicht größer als 200 sind. Dagegen habe ich mich von der Richtigkeit desselben für die Primfactoren, welche realen ganzen Primzahlen der Formen \(7n+1\Sic{290}\) und \(7n+3\), \(7n+5\) und \(7n+2\), \(7n+4\) angehören, nur so weit überzeugt, als die Kreistheilungsgleichung reicht, weil da, wo die complexen Zahlen nicht mehr realen ganzen Zahlen congruent sind, der \emph{Canon arithmeticus} nicht mehr mit Erfolg anzuwenden ist und die Rechnungen zu zeitraubend werden. Als Beispiel für höhere Potenzen habe ich \(\lambda=23\) gewählt, weil für diesen Werth zuerst die wirklichen complexen Primzahlen nicht mehr ausreichen und darum ideale Primzahlen anzuwenden sind. Meine Induction erstreckt sich hier auf 44 complexe Primzahlen, nämlich auf die 22 idealen Primfactoren der realen ganzen Primzahl 47, deren dritte Potenzen zu wirklichen complexen Zahlen werden, und auf die 22 wirklichen complexen Primfactoren der realen Primzahl 599. Bei allen möglichen 946 Verbindungen dieser 44 complexen Primzahlen habe ich das obige Reciprocitätsgesetz bestätigt gefunden.

Durch alle diese Resultate meiner Induction glaube ich zu der vorläufigen Annahme berechtigt zu sein, daß das von mir gefundene und aufgestellte Gesetz richtig ist, und daß für alle diejenigen Potenzen, auf welche es sich bezieht, es von jetzt an sich nicht weiter um die Auffindung, sondern nur noch um den Beweis des Reciprocitätsgesetzes handelt. Außerdem gehören zur Theorie der \(\lambda^{\text{ten}}\) Potenzreste wesentlich noch diejenigen Sätze, welche sich auf den Charakter beziehen, den die Zahl \(\lambda\) selbst, so wie ihre Primfactoren von der Form \(1-\alpha^{r}\) und ausserdem die complexen Einheiten haben. Diese Ergänzungssätze habe ich nicht allein gefunden, sondern auch vollständig ergründet und bewiesen, und ich werde mir erlauben, dieselben in der Kürze hier zu entwickeln.

Es sei \(p\) eine reale Primzahl von der Form \(\nu\lambda+1\), \(\lambda\) eine ungrade Primzahl, \(g\) primitive Wurzel der Congruenz \(g^{p-1}\equiv 1, \Mo{p}\), \(\gamma\) primitive Wurzel der Congruenz \(\gamma^{\lambda-1}\equiv 1, \Mo{\lambda}\), \NFolio{K33}{161}\(x\) eine imaginäre Wurzel der Gleichung \(x^{p}=1\), \(\alpha\) eine imaginäre Wurzel der Gleichung \(\alpha^{\lambda}=1\). Ferner seien \(\eta\), \(\eta_{1}\), \(\eta_{2}\), \(\ldots\) \(\eta_{\lambda-1}\) die \(\lambda\) Perioden, welche aus je \(\nu\) Wurzeln der Gleichung \(x^{p}=1\) gebildet sind, wo \(\nu=\frac{p-1}{\lambda}\), so daß
\[\begin{aligned} \eta&=x+x^{g^{\lambda}}+\ldots+x^{g^{p-1-\lambda}}\\ \eta_{1}&=x^{g}+x^{g^{\lambda+1}}+\ldots+x^{g^{p-\lambda}}\\ \vdots&\qquad\qquad\qquad\qquad\vdots\\ \eta_{\lambda-1}&=x^{g^{\lambda-1}}+x^{g^{2\lambda-1}}+\ldots+x^{g^{p-2}} \end{aligned}\]
Außerdem sei \(f(\alpha)\) ein complexer Primfactor von \(p\) und \(\operatorname{Ind.} y\) der Index von \(y\) für die primitive Wurzel \(g\) und für den Modul \(p\), wenn \(y\) real ist, aber für den Modul \(f(\alpha)\), wenn \(y\) eine complexe Zahl ist. Das Product zweier Perioden läßt sich bekanntlich als lineäre Function aller Perioden so darstellen, daß
\[\begin{aligned} \eta^{2}&=\nu+m\eta+m_{1}\eta_{1}+\ldots+m_{\lambda-1}\eta_{\lambda-1}\\ \eta\eta_{\varkappa}&=\overset{\varkappa}{m}\eta+\overset{\varkappa}{m}_{1}\eta_{1}+\ldots+\overset{\varkappa}{m}_{\lambda-1}\eta_{\lambda-1} \end{aligned}\]
wo allgemein \(\overset{\varkappa}{m}_{h}\) der Anzahl der Werthe des \(r\) aus der Reihe \(r=0,\penalty300  1,\penalty300  2,\penalty300  \ldots \nu-1\) gleich ist, welche der Congruenz
\[g^{r\lambda+\varkappa}+1\equiv g^{h}, \Mo{p},\]
genügen, oder, was dasselbe ist, der Congruenz
\[\operatorname{Ind.}(g^{r\lambda+\varkappa}+1)\equiv h\]
für den Modul \(p-1\), also auch für den Modul \(\lambda\). Aus dieser allgemeinen Bestimmung der Zahlen \(\overset{\varkappa}{m}_{h}\) erkennt man sogleich die Richtigkeit folgender Congruenz:
\[\begin{aligned} &\operatorname{Ind.}(g^{\varkappa}+1)+\operatorname{Ind.}(g^{\varkappa+\lambda}+1)+\ldots\Sic{291}\operatorname{Ind.}(g^{\varkappa+(\nu-1)\lambda}+1)\\ &\equiv 1\overset{\varkappa}{m}_{1}+2\overset{\varkappa}{m}_{2}+3\overset{\varkappa}{m}_{3}+\ldots+(\lambda-1)\overset{\varkappa}{m}_{\lambda-1}, \Mo{\lambda}. \end{aligned}\]
Nun ist aber, wie leicht zu zeigen, die Congruenz
\[z^{\nu}-1\equiv(z-1)(z-g^{\lambda})(z-g^{2\lambda})\ldots(z-g^{(\nu-1)\lambda}), \Mo{p},\]
für alle beliebigen ganzzahligen Werthe des \(z\) erfüllt; setzt man daher in derselben \(z\equiv -g^{p-1-\varkappa}, \Mo{p}\), und multiplicirt auf beiden Seiten mit \(g^{\nu\varkappa}\), so wird
\[1-g^{\nu\varkappa}\equiv(1+g^{\varkappa})(1+g^{\varkappa+\lambda})\ldots(1+g^{\varkappa+(\nu-1)\lambda}), \Mo{p},\] \NFolio{K33}{162}also auch
\[\begin{aligned} \operatorname{Ind}(1-g^{\nu\varkappa})\equiv{}&\operatorname{Ind.}(1+g^{\varkappa})+\operatorname{Ind.}(1+g^{\varkappa+\lambda})\\ &+\ldots+\operatorname{Ind.}(1+g^{\varkappa+(\nu-1)\lambda}) \end{aligned}\]
für den Modul \(\lambda\), also nach der obigen Gleichung
\[\operatorname{Ind.}(1-g^{\nu\varkappa})\equiv 1\overset{\varkappa}{m}_{1}+2\overset{\varkappa}{m}_{2}+\ldots+(\lambda-1)\overset{\varkappa}{m}_{\lambda-1}, \Mo{\lambda}.\]
Wenn nun \(f(\alpha)\) ein complexer Primfactor des \(p\) ist und zwar derjenige der \(\lambda-1\) conjugirten, welcher congruent Null wird für den Modul \(p\), wenn \(g^{\nu}\) statt \(\alpha\) gesetzt wird: so kann anstatt \(\operatorname{Ind.}(1-g^{\nu\varkappa})\) gesetzt werden \(\operatorname{Ind.}(1-\alpha^{\varkappa})\), wo aber jetzt das Zeichen Ind. nicht mehr den Index in Beziehung auf \(p\), sondern in Beziehung auf den Modul \(f(\alpha)\) bedeutet. Es ist daher
\[\operatorname{Ind.}(1-\alpha^{\varkappa})\equiv 1\overset{\varkappa}{m}_{1}+2\overset{\varkappa}{m}_{2}+\ldots+(\lambda-1)\overset{\varkappa}{m}_{\lambda-1}, \Mo{\lambda}.\]
Diese Congruenz giebt den Charakter eines Primfactors \(1-\alpha^{\varkappa}\) der Zahl \(\lambda\) in Beziehung auf \(\lambda^{\text{te}}\) Potenzreste, ausgedrückt durch die Zahlen \(\overset{\varkappa}{m}_{h}\), welche als bekannte anzusehen sind, da die Kreistheilung dieselben vollständig und auch so einfach bestimmt, als nur überhaupt die Zahlen der Kreistheilung sich bestimmen lassen.

Setzt man in diesem Ausdrucke des \(\operatorname{Ind.}(1-\alpha^{\varkappa})\) nach einander \(\varkappa=1,\penalty300  2,\penalty300  3,\penalty300  \ldots \lambda-1\), und addirt, indem man von der bekannten Formel
\[m_{h}+\overset{1}{m}_{h}+\overset{2}{m}_{h}+\ldots+\overset{\lambda-1}{m}_{h}=\nu\]
Gebrauch macht, so erhält man den Charakter der Zahl \(\lambda\) selbst, durch folgende Congruenz ausgedrückt:
\[\operatorname{Ind.}(\lambda)\equiv-(m_{1}+2m_{2}+3m_{3}+\ldots+(\lambda-1)m_{\lambda-1}), \Mo{\lambda}.\]

Nimmt man endlich die Einheit
\[\sqrt[2]{\frac{(1-\alpha^{\gamma})(1-\alpha^{-\gamma})}{(1-\alpha)(1-\alpha^{-1})}}=\frac{\alpha^{\frac{1-\gamma}{2}}(1-\alpha^{\gamma})}{1-\alpha}=e(\alpha),\]
welche ich gewöhnlich mit dem Namen Kreistheilungs-Einheit der complexen Zahlen zu benennen pflege, so erhält man aus dem Ausdrucke des \(\operatorname{Ind.}(1-\alpha^{\varkappa})\) sogleich
\[\begin{aligned} \operatorname{Ind.} e(\alpha^{\varkappa})\equiv\frac{\varkappa(1-\gamma)(p-1)}{2\lambda}&+1\overset{\varkappa\gamma}{m}_{1}+2\overset{\varkappa\gamma}{m}_{2}+\ldots+(\lambda-1)\overset{\varkappa\gamma}{m}_{\lambda-1}\\ &-1\overset{\varkappa}{m}_{1}-2\overset{\varkappa}{m}_{2}-\ldots-(\lambda-1)\overset{\varkappa}{m}_{\lambda-1} \end{aligned}\]
für den Modul \(\lambda\). \NFolio{K33}{163}Ein System conjugirter Kreistheilungs-Einheiten ist ein unabhängiges System, welches die Eigenschaft hat, daß überhaupt jede Einheit sich als ein Product von Potenzen der Kreistheilungs-Einheiten darstellen läßt, und zwar so, daß die Potenzexponenten nur ganze Zahlen oder rationale Brüche sind. Diese Brüche aber können, wie ich in der mehrmals erwähnten Abhandlung bewiesen habe, in ihren Nennern den Faktor \(\lambda\) nur dann enthalten, wenn die Klassenanzahl der idealen complexen Zahlen durch \(\lambda\) theilbar ist, also nur dann, wenn \(\lambda\) in einer der ersten \(\frac{\lambda-3}{2}\) Bernouillischen Zahlen als Faktor vorkommt. Schließt man diesen Fall auch hier aus, so sind mit \(\operatorname{Ind.} e(\alpha^{\varkappa})\) zugleich die Indices aller complexen Einheiten bekannt, denn wenn \(E(\alpha)\) eine beliebige Einheit ist, so kann man sie stets in die Form setzen
\[E(\alpha)=e(\alpha)^{n}.e(\alpha^{\gamma})^{n_{1}}.e\left(\alpha^{\gamma^{2}}\right)^{n_{2}}\ldots e\left(\alpha^{\gamma^{\frac{\lambda-3}{2}}}\right)^{n_{\frac{\lambda-3}{2}}},\]
man hat daher
\[\operatorname{Ind.} E(\alpha)\equiv n\operatorname{Ind.} e(\alpha)+n_{1}\operatorname{Ind.} e(\alpha^{\gamma})+\ldots+n_{\frac{\lambda-3}{2}}\operatorname{Ind.} e\left(\alpha^{\gamma^{\frac{\lambda-3}{2}}}\right)\]
für den Modul \(\lambda\), wo man die rationalen Brüche \(n\), \(n_{1}\), \(n_{2}\), \(\ldots\) \(n_{\frac{\lambda-3}{2}}\), in deren Nennern \(\lambda\) nicht enthalten ist, durch die ganzen Zahlen ersetzen kann, denen sie congruent sind.

Die Zahlen \(\overset{\varkappa}{m}_{h}\), durch welche hier die Indices von \(1-\alpha^{\varkappa}\), \(\lambda\) und der Einheiten ausgedrückt sind, lassen sich auf mannigfache Weisen auf andere in der Lehre von der Kreistheilung vorkommende Zahlen reduciren, namentlich auch auf die Coëfficienten der Jacobischen complexen Zahlen \(\psi\), welche wir schon oben erwähnt haben. Nimmt man nämlich
\[F(\alpha,x)=x+\alpha x^{g}+\alpha^{2}x^{g^{2}}+\ldots+\alpha^{p-2}x^{g^{p-2}},\]
und
\[\frac{F(\alpha,x)F(\alpha^{r},x)}{F(\alpha^{r+1},x)}=\psi_{r}(\alpha)=\overset{r}{a}+\overset{r}{a}_{1}\alpha+\overset{r}{a}_{2}\alpha^{2}+\ldots+\overset{r}{a}_{\lambda-1}\alpha^{\lambda-1},\]
so ist allgemein
\[\overset{\varkappa}{m}_{h}=\frac{1}{\lambda}\left(\sum\limits_{1}^{\lambda-2}{}_{s}\overset{s}{a}_{h+s\varkappa}-\frac{(\lambda-1)(\lambda-3)}{2}\Sic{292}+1\right)\]
für die besonderen Fälle \(h=\varkappa\) und \(\varkappa=0\) aber ist
\NFolio{K33}{164}\[\begin{aligned} \overset{h}{m}_{h}&=\frac{1}{\lambda}\left(\sum\limits_{1}^{\lambda-2}{}_{s}\overset{s}{a}_{h(1+s)}-\frac{(\lambda-1)(\lambda-3)}{2}\Sic{293}\right),\\ \overset{0}{m}_{h}&=\frac{1}{\lambda}\left(\sum\limits_{1}^{\lambda-2}{}_{s}\overset{s}{a}_{h}-\frac{(\lambda-1)(\lambda-3)}{2}\Sic{294}\right). \end{aligned}\]
Ich will diese und ähnliche Verwandlungen, welche man mit den gefundenen Ausdrücken von \(\operatorname{Ind.}(1-\alpha^{\varkappa})\), \(\operatorname{Ind.}(\lambda)\) und \(\operatorname{Ind.} e(\alpha^{\varkappa})\) vornehmen kann, hier nicht ausführlich entwickeln, sondern nur die merkwürdigsten Resultate mittheilen, welche man auf diese Weise für die Indices der Kreistheilungs-Einheiten erhält. Diese stellen sich am einfachsten dar für die auch in anderen Beziehungen sehr bemerkenswerthe zusammengesetzte Kreistheilungs-Einheit
\[E_{n}(\alpha)=e(\alpha).e(\alpha^{\gamma})^{\gamma^{-2n}}.e(\alpha^{\gamma^{2}})^{\gamma^{-4n}}\ldots e\left(\alpha^{\gamma^{\frac{\lambda-3}{2}}}\right)^{\gamma^{-(\lambda-3)n}}\]
von welcher man, wenn man will, sogleich auch wieder zur einfachen Einheit \(e(\alpha)\) übergehen kann, vermittelst der Formel:
\[\begin{aligned} \operatorname{Ind.} e\left(\alpha^{\gamma^{h}}\right)\equiv-2\Big(&\gamma^{2h}\operatorname{Ind.} E_{1}(\alpha)+\gamma^{4h}\operatorname{Ind.} E_{2}(\alpha)+\ldots\\ &\ldots+\gamma^{(\lambda-3)h}\operatorname{Ind.} E_{\frac{\lambda-3}{2}}(\alpha)\Big) \end{aligned}\]
Der Index dieser Einheit \(E_{n}(\alpha)\) wird durch folgende sehr merkwürdige Congruenz bestimmt:
\[\operatorname{Ind.} E_{n}(\alpha)\equiv\frac{(\gamma^{2n}-1)d_{0}^{\lambda-2n}l\psi_{r}(e^{v})}{2(1+r^{\lambda-2n}-(1+r)^{\lambda-2n})dv^{\lambda-2n}},\]
wo \(l\psi_{r}(e^{v})\) den natürlichen Logarithmen der complexen Kreistheilungszahl \(\psi_{r}(\alpha)\) bedeutet, in welcher anstatt \(\alpha\) die variable Exponentialgröße \(e^{v}\) zu setzen und nach der \(\lambda-2n\) maligen Differenziation \(v=0\) zu nehmen ist.

Noch einfacher wird der analoge Ausdruck des \(\operatorname{Ind.} E_{n}(\alpha)\) durch
\[F(\alpha,x)=x+\alpha x^{g}+\alpha^{2}x^{g^{2}}+\ldots+\alpha^{p-2}x^{g^{p-2}}\]
worin ebenfalls \(\alpha\) in \(e^{v}\) zu verwandeln ist, nämlich
\[\operatorname{Ind.} E_{n}(\alpha)\equiv\frac{\gamma^{2n}-1}{2}.\frac{d_{0}^{\lambda-2n}lF(e^{v},x)}{dv^{\lambda-2n}}\]
Die \(p^{\text{te}}\) Wurzel der Einheit \(x\) verschwindet aus diesem Ausdrucke nach Ausführung der Differenziation, wenn \(v=0\) gesetzt wird, von selbst.

\NFolio{K33}{165}Endlich füge ich noch einen Ausdruck hinzu, welcher den \(\operatorname{Ind.} E_{n}(\alpha)\) giebt, ausgedrückt durch die Coëfficienten der complexen Primzahl \(f(\alpha)\), in Beziehung auf welche als den Modul das Zeichen Ind. zu nehmen ist, oder wenn \(f(\alpha)\) ideal ist, durch die Coëfficienten derjenigen Potenz dieser idealen Zahl, welche eine wirkliche complexe Zahl ist. Diese Potenz sei die \(h^{\text{te}}\), so daß
\[f(\alpha)^{h}=b+b_{1}\alpha+b_{2}\alpha^{2}+\ldots+b_{\lambda-1}\alpha^{\lambda-1}\]
eine wirkliche complexe Zahl ist, welche überdieß so gewählt werden soll, daß
\[b_{1}+2b_{2}+3b_{3}+\ldots+(\lambda-1)b_{\lambda-1}\equiv 1\Sic{295} \Mo{\lambda}.\]
Man hat so den folgenden Ausdruck:
\[\operatorname{Ind.} E_{n}(\alpha)\equiv\frac{(-1)^{n}B_{n}(\gamma^{2n}-1)}{4nh}.\frac{d^{\lambda-2n}l\left(f(e^{v})^{h}\right)}{dv^{\lambda-2n}}\Sic{296},\]
wo \(B_{n}\) die \(n^{\text{te}}\) Bernouillische Zahl bezeichnet. Bringt man ausserdem \(f(\alpha)^{h}\) in die primäre Form, wie dieselbe oben vollständig definirt worden ist, so erhält man \(\operatorname{Ind.} E_{n}(\alpha)\) durch die Coëfficienten von \(f(\alpha)^{h}\) unmittelbar ausgedrückt durch die Congruenz
\[\operatorname{Ind.} E_{n}(\alpha)\equiv\frac{(-1)^{n}B_{n}(\gamma^{2n}-1)\sum\limits_{0}^{\lambda-1}{}_{s}\sum\limits_{0}^{\lambda-1}s^{\lambda-2n-1}(s+t)b_{s}b_{s+t}}{4nh(b+b_{1}+b_{2}+\ldots+b_{\lambda-1})^{2}}\Sic{297}\Sic{298}\]
Ich habe für die Herleitung dieser und ähnlicher Ausdrücke der Indices der Einheiten noch eine andere von der hier kurz entwickelten wesentlich verschiedene Methode gefunden, welche ich aber, zugleich mit einigen für den allgemeinen Beweis des oben aufgestellten Reciprocitätsgesetzes nicht unwichtigen Vorarbeiten, ein andermal zu veröffentlichen gedenke.

Breslau, d. 14. Mai 1850.

\Right{\Name{Kummer}.}
\selectlanguage{german}\frenchspacing
\UnitStart{15}{PAPER 15}{15. Rationale Entwickelungscoëfficienten (1851)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 41 (1851), no.~23, pp.~368--372}
\PaperTitle{Über eine allgemeine Eigenschaft der rationalen Entwickelungscoëfficienten einer bestimmten Gattung analytischer Functionen.}
\NFolio{K38}{368}\Center{(Von Herrn Dr. \Name{E. F\Sic{299}. Kummer}, Professor in Breslau.)}
Als ich vor einiger Zeit eine bestimmte Aufgabe der Zahlentheorie nach zwei verschiedenen Methoden lösete, erhielt ich als Resultat der Vergleichung beider Auflösungen eine bisher unbekannte Eigenschaft der \emph{Bernoullischen Zahlen}, welche durch folgende Congruenz ausgedrückt wird:
\[\frac{B_{\nu}}{\nu}\equiv(-1)^{\frac{1}{2}(\lambda-1)}\frac{B_{\nu+\frac{1}{2}(\lambda-1)}}{\nu+\frac{1}{2}(\lambda-1)}, \Mo{\lambda};\]
wo \(B_{\nu}\) die \(\nu\)te \Name{Bernoulli}sche Zahl, \(\lambda\) eine beliebige ungerade Primzahl und \(\nu\) eine beliebige, nur der einen Bedingung unterworfene ganze Zahl ist, daß sie nicht ein Vielfaches von \(\frac{1}{2}(\lambda-1)\) sei. Als ich jetzt einen directen Beweis dieses Satzes suchte, fand ich, daß diese Eigenschaft der \Name{Bernoulli}schen Zahlen nur ein besonderer Fall von allgemeinen Eigenschaften der rationalen Entwickelungs-Coëfficienten einer sehr ausgebreiteten Gattung analytischer Functionen ist. Das von mir gefundene allgemeine Resultat läßt sich folgendermaaßen in Form eines Lehrsatzes aussprechen:

\Sp{Lehrsatz}. Wenn \(\varphi(x)\) eine Function von \(x\) ist, welche in eine nach aufsteigenden ganzen Potenzen der Größe \(z=e^{rx}-e^{sx}\) geordnete Reihe sich so entwickeln läßt, daß die Coëfficienten dieser Entwickelung rationale Zahlen sind, in deren Nennern die Primzahl \(\lambda\) als Factor nicht vorkommt, und wobei \(r\) und \(s\) rationale Zahlen sind, deren Nenner ebenfalls den Primfactor \(\lambda\) nicht enthalten: wenn ferner dieselbe Function \(\varphi(x)\), nach Potenzen von \(x\) entwickelt, folgende Reihe giebt:
\[\varphi(x)=A+\frac{A_{1}x}{1}+\frac{A_{2}x^{2}}{1.2}+\frac{A_{3}x^{3}}{1.2.3}+\cdots,\]
so findet unter den Coëfficienten dieser Entwickelung folgende Congruenz Statt:
\NFolio{K38}{369}\[A_{m}-\frac{n}{1}A_{m+\lambda-1}+\frac{n(n-1)}{1.2}A_{m+2\lambda-2}-\cdots(-1)^{n}A_{m+n\lambda-n}\equiv 0,\]
für den Modul \(\lambda^{n}\). Die Zahlen \(m\) und \(n\) sind beliebige ganze Zahlen und nur der einen Bedingung unterworfen, daß \(m\geqq n\) ist. Die besonderen Fälle für \(n=1, 2, 3\) sind:
\[\begin{aligned} &A_{m}-A_{m+\lambda-1}\equiv 0, \Mo{\lambda}, \text{ wenn } m\geqq 1,\\ &A_{m}-2A_{m+\lambda-1}+A_{m+2\lambda-2}\equiv 0, \Mo{\lambda^{2}}, \text{ wenn } m\geqq 2,\\ &A_{m}-3A_{m+\lambda-1}+3A_{m+2\lambda-2}-A_{m+3\lambda-3}\equiv 0, \Mo{\lambda^{3}}, \text{ wenn } m\geqq 3,\\ &\text{ u. s. w. } \end{aligned}\]

\Sp{Beweis}. Nach der Voraussetzung des Lehrsatzes ist
\[\varphi(x)=a+a_{1}(e^{rx}-e^{sx})+a_{2}(e^{rx}-e^{sx})^{2}+a_{3}(e^{rx}-e^{sx})^{3}+\cdots,\]
oder, wenn man das Summenzeichen \(\sum\) anwendet,
\[\varphi(x)=\sum a_{k}(e^{rx}-e^{sx})^{k},\]
wo \(a_{k}\), \(r\) und \(s\) rationale Zahlen sind, deren Nenner den Factor \(\lambda\) nicht enthalten. Wird nun \((e^{rx}-e^{sx})^{k}\) nach dem binomischen Lehrsatze entwickelt, wobei der \(h\)te Binomial-Coëfficient der \(k\)ten Potenz einfach durch \((k)_{h}\) bezeichnet werden möge, so ist
\[(e^{rx}-e^{sx})^{k}=\sum(-1)^{h}(k)_{h}e^{(r(k-h)+sh)x},\]
also
\[\varphi(x)=\sum\sum(-1)^{h}(k)_{h}a_{k}e^{(r(k-h)+sh)x}.\]

Wird der \(m\)te Differentialquotient dieses Ausdrucks des \(\varphi(x)\) genommen, für den Werth \(x=0\), welcher nach dem \Name{Maclaurin}schen Satze gleich dem Entwickelungs-Coëfficienten \(A_{m}\) ist, so ergiebt sich
\[A_{m}=\sum\sum(-1)^{h}(k)_{h}a_{k}(r(k-h)+sh)^{m}.\]

Wenn man nun \(m\) in \(m+\lambda-1\), \(m+2\lambda-2\), \(\ldots\) \(m+n\lambda-n\) verwandelt, so erhält man mittels dieser Ausdrücke der Coëfficienten \(A_{m}\), \(A_{m+\lambda-1}\), \(A_{m+2\lambda-2}\) etc. die Gleichung
\[\begin{gathered} A_{m}-\frac{n}{1}A_{m+\lambda-1}+\frac{n(n-1)}{1.2}A_{m+2\lambda-1}\Sic{300}-\cdots(-1)^{n}A_{m+n\lambda-n}=\\ \sum\sum(-1)^{h}(k)_{h}a_{k}(r(k-h)+sh)^{m}(1-(r(k-h)+sh)^{\lambda-1})^{n}. \end{gathered}\]

Der Ausdruck \(1-(r(k-h)+sh)^{\lambda-1}\) ist nach dem \Name{Fermat}schen Satze durch \(\lambda\) theilbar; mit alleiniger Ausnahme des Falles, wo \(r(k-h)+sh\) durch \(\lambda\) theilbar ist. Hieraus folgt, daß, wenn \(m\geqq n\) angenommen wird, immer der eine oder der andere der beiden Factoren des Products
\[(r(k-h)+sh)^{m}(1-(r(k-h)+sh)^{\lambda-1})\Sic{301}\] \NFolio{K38}{370}durch \(\lambda^{n}\) theilbar ist, daß also
\[A_{m}-\frac{n}{1}A_{m+\lambda-1}+\frac{n(n-1)}{1.2}A_{m+2\lambda-2}-\cdots(-1)^{n}A_{m+n\lambda-n}\equiv 0, \Mo{\lambda^{n}},\]
ist. W. z. b. w.

Um den gefundenen und bewiesenen allgemeinen Satz zunächst auf die \Name{Bernoulli}schen Zahlen anzuwenden, mache ich von der bekannten Reihen-Entwickelung
\[\frac{1}{e^{x}-1}=\frac{1}{x}-\frac{1}{2}+\frac{B_{1}x}{1.2}-\frac{B_{2}x^{3}}{1.2.3.4}+\frac{B_{3}x^{5}}{1.2.3.4.5.6}-\cdots\]
Gebrauch, in welcher \(B_{1}\), \(B_{2}\) \(B_{3}\), \(\ldots\) die \Name{Bernoulli}schen Zahlen bedeuten. Ich setze \(\gamma x\) statt \(x\), multiplicire mit \(\gamma\) und ziehe die unveränderte Gleichung von dieser neuen ab, so ergiebt sich
\[\frac{\gamma}{e^{\gamma x}-1}-\frac{1}{e^{x}-1}=-\frac{1}{2}(\gamma-1)+\frac{B_{1}(\gamma^{2}-1)x}{1.2}-\frac{B_{2}(\gamma^{4}-1)x^{3}}{1.2.3.4}+\cdots\]

Wird nun
\[\frac{\gamma}{e^{\gamma x}-1}-\frac{1}{e^{x}-1}=\varphi(x) \text{ und } e^{x}-1=z\]
gesetzt, so erhält man
\[\varphi(x)=\frac{\gamma}{(1+z)^{\gamma}-1}-\frac{1}{z},\]
welches, wie leicht zu sehen, in eine nach positiven ganzen Potenzen von \(z=e^{x}-1\) geordnete Reihe sich entwickeln läßt, und zwar so, daß die Coëfficienten rational sind und nur Potenzen von \(\gamma\), also, wenn \(\gamma\) nicht durch \(\lambda\) theilbar ist, keinen Factor \(\lambda\) in ihren Nennern enthalten. Die Function \(\varphi(x)\) ist also eine solche, wie der Lehrsatz sie verlangt; und zwar, wenn in demselben \(r=1\) und \(s=0\) angenommen wird.

Ferner ist für den vorliegenden Fall
\[\begin{gathered} A_{2}=0, \quad A_{4}=0, \quad A_{6}=0 \text{ etc.},\\ A_{1}=+\frac{1}{2}(B_{1}(\gamma^{2}-1)), \quad A_{3}=-\frac{1}{4}(B_{2}(\gamma^{4}-1)), \quad A_{5}=+\frac{1}{6}(B_{3}(\gamma^{6}-1)) \text{ etc.}, \end{gathered}\]
also allgemein
\[A_{2\nu}=0, \quad A_{2\nu-1}=-\frac{(-1)^{\nu}B_{\nu}(\gamma^{2\nu}-1)}{2\nu}.\]
Die erste der specielleren Congruenzen des Lehrsatzes, nämlich \(A_{m}-A_{m+\lambda-1}\equiv 0, \Mo{\lambda}\), giebt daher, wenn \(m=2\nu-1\) angenommen wird:
\[-\frac{(-1)^{\nu}B_{\nu}(\gamma^{2\nu}-1)}{2\nu}\equiv-\frac{(-1)^{\nu+\frac{1}{2}(\lambda-1)}B_{\nu+\frac{1}{2}(\lambda-1)}(\gamma^{2\nu+\lambda-1}-1)}{2\nu+\lambda-1}, \Mo{\lambda}.\]

\NFolio{K38}{371}Da nach dem \Name{Fermat}schen Satze \(\gamma^{2\nu+\lambda-1}-1\equiv\gamma^{2\nu}-1, \Mo{\lambda}\) ist, so kann \(\gamma^{2\nu}-1\) als gemeinschaftlicher Factor weggehoben werden, sobald diese Größe nicht durch \(\lambda\) theilbar ist. Man wähle nun die bisher unbestimmt gelassene Zahl \(\gamma\) so, daß sie eine primitive Wurzel der Primzahl \(\lambda\) ist, daß also \(\gamma^{2\nu}-1\) nur dann durch \(\lambda\) theilbar ist, wenn \(\nu\) ein Vielfaches von \(\frac{1}{2}(\lambda-1)\) ist, welche Werthe des \(\nu\) ich ausschließe. Alsdann kann \(\gamma^{2\nu}-1\) als gemeinschaftlicher Factor der Congruenz hinweggehoben werden und die gefundene Congruenz geht in folgende über:
\[\frac{B_{\nu}}{\nu}\equiv(-1)^{\frac{1}{2}(\lambda-1)}\frac{B_{\nu+\frac{1}{2}(\lambda-1)}}{\nu+\frac{1}{2}(\lambda-1)}, \Mo{\lambda},\]
die für alle ganzzahligen positiven Werthe des \(\nu\) gültig ist; mit Ausschluß derer, welche Vielfache von \(\frac{1}{2}(\lambda-1)\) sind. Eben so giebt die Congruenz \(A_{m}-2A_{m+\lambda-1}+A_{m+2\lambda-2}\equiv 0, \Mo{\lambda^{2}}\), für den vorliegenden Fall:
\[\begin{gathered} -\frac{(-1)^{\nu}B_{\nu}(\gamma^{2\nu}-1)}{2\nu}+\frac{2(-1)^{\nu+\frac{1}{2}(\lambda-1)}B_{\nu+\frac{1}{2}(\lambda-1)}(\gamma^{2\nu+\lambda-1}-1)}{2\nu+\lambda-1}\\ -\frac{(-1)^{\nu}B_{\nu+\lambda-1}(\gamma^{2\nu+2\lambda-2}-1)}{2\nu+2\lambda-2}\equiv 0, \end{gathered}\]
für den Modul \(\lambda^{2}\); was mittels des \Name{Fermat}schen Satzes und mit Hülfe der vorhergehenden Congruenz sich auf folgende einfachere Gestalt bringen läßt:
\[\frac{B_{\nu}}{\nu}-\frac{(-1)^{\frac{1}{2}(\lambda-1)}2B_{\nu+\frac{1}{2}(\lambda-1)}}{\nu+\frac{1}{2}(\lambda-1)}+\frac{B_{\nu+\lambda-1}}{\nu+\lambda-1}\equiv 0, \Mo{\lambda^{2}}.\]
Die Zahl \(\nu\) muß in dieser Congruenz, außer daß sie nicht ein Vielfaches von \(\frac{1}{2}(\lambda-1)\) sein darf, auch größer als 1 sein; wie aus der Bedingung \(m\geqq 2\), also \(2\nu-1\geqq 2\) hervorgeht. Die Congruenz \(A_{m}-3A_{m+\lambda-1}+3A_{m+2\lambda-2}-A_{m+3\lambda-3}\equiv 0, \Mo{\lambda^{3}}\), giebt auf gleiche Weise
\[\frac{B_{\nu}}{\nu}-\frac{(-1)^{\frac{1}{2}(\lambda-1)}3B_{\nu+\frac{1}{2}(\lambda-1)}}{\nu+\frac{1}{2}(\lambda-1)}+\frac{3B_{\nu+\lambda-1}}{\nu+\lambda-1}-\frac{(-1)^{\frac{1}{2}(\lambda-1)}B_{\nu+\frac{3}{2}(\lambda-1)}}{\nu+\frac{3}{2}(\lambda-1)}\equiv 0, \Mo{\lambda^{3}},\]
wo \(\nu\) größer als 1 sein muß und nicht ein Vielfaches von \(\frac{1}{2}(\lambda-1)\) sein darf. Auf diese Weise fortfahrend erhält man weiter die entsprechenden Congruenzen für die \Name{Bernoulli}schen Zahlen für die Moduln \(\lambda^{4}\), \(\lambda^{5}\) u. s. w.; und allgemein
\[\frac{B_{\nu}}{\nu}-(-1)^{\mu}\frac{n}{1}\frac{B_{\nu+\mu}}{\nu+\mu}+\frac{n(n-1)}{1.2}\frac{B_{\nu+2\mu}}{\nu+2\nu}\Sic{302}-(-1)^{\mu}\frac{n(n-1)(n-2)}{1.2.3}\frac{B_{\nu+3\mu}}{\nu+3\mu}+\cdots\equiv 0\]
für den Modul \(\lambda^{n}\), wo \(\nu\geqq\frac{1}{2}(n+1)\) sein muß und kein Vielfaches von \(\frac{1}{2}(\lambda-1)\) sein darf, und wo der Kürze wegen \(\frac{1}{2}(\lambda-1)\) durch den Buchstaben \(\mu\) bezeichnet ist.

\NFolio{K38}{372}Zu einem zweiten Beispiel der Anwendung des allgemeinen Lehrsatzes nehme ich die Coëfficienten der Secantenreihe
\[\sec(v)=1+\frac{C_{1}v^{2}}{1.2}+\frac{C_{2}v^{4}}{1.2.3.4}+\frac{C_{3}v^{6}}{1.2.3.4.5.6}+\cdots,\]
wo \(C_{1}=1\), \(C_{2}=5\), \(C_{3}=61\), \(C_{4}=1385\) u. s. w. ist. Setzt man \(v=x\sqrt{-1}\), so erhält man
\[\frac{2}{e^{x}+e^{-x}}=1-\frac{C_{1}x^{2}}{1.2}+\frac{C_{2}x^{4}}{1.2.3.4}-\frac{C_{3}x^{6}}{1.2.3.4.5.6}+\cdots\]
Nimmt man nun
\[\varphi(x)=\frac{2}{e^{x}+e^{-x}}\]
und setzt \(e^{\frac{1}{2}x}-e^{-\frac{1}{2}x}=z\), so wird \(e^{x}+e^{-x}=z^{2}+2\), also
\[\varphi(x)=\frac{1}{1+\frac{1}{2}z^{2}}.\]

Hieraus ist klar, daß sich \(\varphi(x)\) in eine nach Potenzen von \(z=e^{\frac{1}{2}x}-e^{-\frac{1}{2}x}\) geordnete Reihe entwickeln läßt, deren rationale Coëfficienten in ihren Nennern nur Potenzen der Zahl 2, also keinen Factor \(\lambda\) enthalten. Nimmt man daher in dem allgemeinen Satze \(r=\frac{1}{2}\), \(s=-\frac{1}{2}\), so findet sich, daß \(\varphi(x)\) eine Function von \(x\) ist, von der Form, wie der Lehrsatz sie verlangt. Außerdem ergiebt sich durch Vergleichung des vorliegenden Falles mit dem allgemeinen Satze:
\[A_{2\nu-1}=0 \text{ und } A_{2\nu}=(-1)^{\nu}C_{\nu}.\]
Die daselbst gefundenen Congruenzen geben also für die Secanten-Coëfficienten
\[\begin{aligned} &C_{\nu}-(-1)^{\frac{1}{2}(\lambda-1)}C_{\nu+\frac{1}{2}(\lambda-1)}\equiv 0, \Mo{\lambda}, \text{ wenn } \nu\geqq 1,\\ &C_{\nu}-(-1)^{\frac{1}{2}(\lambda-1)}2C_{\nu+\frac{1}{2}(\lambda-1)}+C_{\nu+\lambda-1}\equiv 0, \Mo{\lambda^{2}}, \text{ wenn } \nu\geqq 0\Sic{303},\\ &C_{\nu}-(-1)^{\frac{1}{2}(\lambda-1)}3C_{\nu+\frac{1}{2}(\lambda-1)}+3C_{\nu+\lambda-1}-(-1)^{\frac{1}{2}(\lambda-1)}C_{\nu+\frac{3}{2}(\lambda-1)}\equiv 0, \Mo{\lambda^{3}},\\ &\text{ wenn } \nu\geqq 2 \end{aligned}\]
und allgemein
\[\begin{aligned} &C_{\nu}-(-1)^{\mu}\frac{n}{1}C_{\nu+\mu}+\frac{n(n-1)}{1.2}C_{\nu+2\mu}-(-1)^{\mu}\frac{n(n-1)(n-2)}{1.2.3}C_{\nu+3\mu}+\cdots\\ &\cdots\pm C_{\nu+n\mu}=0\Sic{304}, \end{aligned}\]
für den Modul \(\lambda^{n}\), wenn \(\nu\geqq\frac{1}{2}n\) ist, und wo der Kürze wegen \(\frac{1}{2}(\lambda-1)\) durch den Buchstaben \(\mu\) bezeichnet ist.

Breslau, den 30ten Juli 1850.

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{16}{PAPER 16}{16. Théorie des nombres complexes (1851)}
\Source{\emph{Journal de mathématiques pures et appliquées} 16 (1851), pp.~377--498}
\PaperTitle{MÉMOIRE Sur la théorie des nombres complexes composés de racines de l'unité et de nombres entiers;}
\NFolio{K39}{377}\Center{\Name{Par} M. E.-E. KUMMER,}
\Center{Professeur de Mathématiques à l'Université de Breslau, en Silésie.}
Dans l'état actuel de la science, on entend généralement par nombre complexe une fonction entière, à coefficients entiers, des racines irrationnelles d'une ou de plusieurs équations algébriques dont les coefficients sont également des nombres entiers. Le produit de tous les nombres complexes qu'on déduit d'un d'entre eux en changeant les racines des équations qu'il contient, étant une fonction symétrique de ces racines, sera toujours délivré de toute irrationnalité. Ce produit, qu'on appelle la \emph{norme} du nombre complexe, sera donc un nombre entier; et, par conséquent, tout nombre complexe sera facteur irrationnel d'un nombre entier. De même, si l'on prend les coefficients du nombre complexe pour des indéterminés, la norme représentera une forme homogène d'un certain degré, du genre de celles qui sont décomposables en facteurs linéaires. La théorie des nombres complexes revient, au fond, à la théorie de ces formes, et, à cet égard, elle fait partie d'une des plus belles branches de l'Arithmétique supérieure. C'est sous ce point de vue que M. Lejeune-Dirichlet a fait des recherches très-générales sur les formes de degrés quelconques qui dépendent des normes des nombres complexes. Il a jeté les fondements de cette théorie en découvrant les propriétés générales de ces formes; mais, malheureusement, il n'en a publié jusqu'à présent que quelques-uns des résultats principaux, en ne donnant que des notions générales sur les principes nouveaux dont il s'est servi pour y parvenir. D'un autre côté, la théorie des nombres complexes peut être considérée \NFolio{K39}{378}comme la théorie de la décomposition des nombres en facteurs irrationnels, et c'est sous ce point de vue qu'elle a un grand intérêt, aussi bien en elle-même que pour les applications nombreuses et importantes qu'on en a faites dans plusieurs questions relatives à l'Arithmétique et à l'Algèbre supérieure.

Je ne traiterai, dans ce Mémoire, que les nombres complexes dont les irrationnalités sont les racines imaginaires de l'unité ou de l'équation binôme
\[\alpha^{\lambda}=1,\]
genre spécial de nombres complexes, mais duquel l'importance pour la théorie générale est comparable à celle qu'il faut attribuer à la solution de l'équation binôme pour les équations algébriques les plus générales. La théorie de ces nombres complexes a été depuis longtemps le sujet de mes recherches, que j'ai publiées dans les \emph{Comptes rendus de l'Académie de Berlin} et dans le Journal de M. Crelle \Fn{Rappelons aussi les premiers essais, déjà très-intéressants, que M. Kummer avait consignés dans un Mémoire imprimé d'abord à Breslau, en 1844, et inséré depuis au tome XII du présent Journal. (J. \Name{Liouville}.)}. En reprenant ici cette matière, j'ai en vue de compléter et de réunir la substance principale de ces divers Mémoires pour en former un Traité entier et continu qui puisse servir de base sûre à des recherches ultérieures dans cette partie de la théorie des nombres. J'ajouterai aussi deux applications des nombres complexes, dont l'une se rapporte à la théorie de la division du cercle, l'autre à la démonstration du dernier théorème de Fermat.

\Head{\SecMark{16-sI}{§ I. Définitions et théorèmes préliminaires}§ I.\NL Définitions et théorèmes préliminaires.}
Les nombres complexes dont nous nous occuperons dans ce Mémoire sont des fonctions rationnelles et entières, à coefficients entiers, d'une racine imaginaire de l'équation
\[\alpha^{\lambda}=1,\]
\(\lambda\) étant un nombre premier impair. A l'aide de l'équation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0,\] \NFolio{K39}{379}qui contient toutes les racines imaginaires de l'équation \(\alpha^{\lambda}=1\), un nombre complexe \(f(\alpha)\) est toujours réductible à la forme
\[f(\alpha)=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-2}\alpha^{\lambda-2},\]
\(a\), \(a_{1}\), \(a_{2}\), \(\ldots\), \(a_{\lambda-2}\) étant des nombres entiers. On démontre aisément que cette réduction ne pourrait être effectuée que d'une seule manière; car, si l'on avait
\[f(\alpha)=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-2}\alpha^{\lambda-2}\]
et
\[f(\alpha)=b+b_{1}\alpha+b_{2}\alpha^{2}+\ldots+b_{\lambda-2}\alpha^{\lambda-2},\]
on en conclurait
\[a-b+(a_{1}-b_{1})\alpha+(a_{2}-b_{2})\alpha^{2}+\ldots+(a_{\lambda-2}-b_{\lambda-2})\alpha^{\lambda-2}=0,\]
équation qui ne peut pas subsister à cause de l'irréductibilité de l'équation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0.\]

En prenant pour \(\alpha\) successivement toutes les racines différentes, que nous représenterons comme puissances de l'une d'elles par \(\alpha\), \(\alpha^{2}\), \(\alpha^{3}\), \(\ldots\), \(\alpha^{\lambda-1}\), on obtient les \(\lambda-1\) nombres complexes
\[f(\alpha), \quad f(\alpha^{2}), \quad f(\alpha^{3}), \ldots, \quad f(\alpha^{\lambda-1}),\]
que nous appellerons \emph{nombres complexes conjugués}. Deux nombres conjugués, tels que \(f(\alpha^{n})\) et \(f(\alpha^{-n})\), dont les racines sont réciproques, seront appelés \emph{nombres complexes réciproques}.

Le produit de tous les nombres conjugués
\[f(\alpha), \quad f(\alpha^{2}), \quad f(\alpha^{3}), \ldots, \quad f(\alpha^{\lambda-1}),\]
étant une fonction symétrique de toutes les racines de l'équation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0,\]
se réduit à un nombre rationnel et entier qui, suivant M. Lejeune-Dirichlet, sera appelé la \emph{norme} du nombre complexe \(f(\alpha)\), et qui sera \NFolio{K39}{380}désigné par la lettre \(N\), en sorte qu'on ait
\[N f(\alpha)=f(\alpha).f(\alpha^{2}).f(\alpha^{3})\ldots f(\alpha^{\lambda-1}).\]
Il suit immédiatement de la définition:

1°. Que les nombres conjugués ont tous la même norme
\[N f(\alpha^{k})=N f(\alpha);\]

2°. Que la norme du produit de deux ou de plusieurs nombres complexes est égale au produit des normes des facteurs
\[N[f(\alpha).\varphi(\alpha)]=N f(\alpha).N\varphi(\alpha).\]

La norme du nombre complexe
\[f(\alpha)=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-2}\alpha^{\lambda-2}\]
est une fonction homogène du degré \(\lambda-1\) des \(\lambda-1\) nombres indéterminés \(a\), \(a_{1}\), \(a_{2}\), \(\ldots\), \(a_{\lambda-2}\). Donc la théorie des nombres complexes est, au fond, la même que la théorie de ces formes, et, pour cette raison, elle donne lieu à des questions semblables à celles qu'on connaît de la théorie des formes quadratiques. Le développement effectif de la norme comme forme du degré \(\lambda-1\) étant très-pénible, nous pourrons nous en dispenser en la représentant toujours comme produit de facteurs conjugués; d'ailleurs la discussion de ces formes nous paraît moins simple que celle des nombres complexes eux-mêmes, qui en sont les facteurs, les éléments, pour ainsi dire, et dont l'analogie avec les nombres entiers est frappante, comme on le verra dans la suite.

L'addition et la soustraction des nombres complexes n'offrent aucune difficulté, car les deux nombres complexes
\[f(\alpha)=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-2}\alpha^{\lambda-2}\]
et
\[\varphi(\alpha)=b+b_{1}\alpha+b_{2}\alpha^{2}+\ldots+b_{\lambda-2}\alpha^{\lambda-2},\]
donnent immédiatement la somme et la différence
\[\begin{aligned} f(\alpha)\pm\varphi(\alpha)=a\pm b&+(a_{1}\pm b_{1})\alpha+(a_{2}\pm b_{2})\alpha^{2}+\ldots\\ &+(a_{\lambda-2}\pm b_{\lambda-2})\alpha^{\lambda-2}. \end{aligned}\]

\NFolio{K39}{381}Le résultat de la multiplication des nombres \(f(\alpha)\) et \(\varphi(\alpha)\) sera toujours un nombre \(\psi(\alpha)\) de la forme
\[\psi(\alpha)=c+c_{1}\alpha+c_{2}\alpha^{2}+\ldots+c_{\lambda-1}\alpha^{\lambda-1},\]
qui, au moyen de l'équation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0,\]
se réduira à
\[\begin{aligned} \psi(\alpha)=c-c_{\lambda-1}&+(c_{1}-c_{\lambda-1})\alpha+(c_{2}-c_{\lambda-1})\alpha^{2}+\ldots\\ &+(c_{\lambda-2}-c_{\lambda-1})\alpha^{\lambda-2}, \end{aligned}\]
et l'on aura
\[\begin{aligned} c&=ab+a_{\lambda-2}b_{1}+a_{\lambda-3}b_{2}\Sic{305}+\ldots+a_{2}b_{\lambda-2},\\ c_{1}&=a_{1}b+ab_{1}+a_{\lambda-2}b_{2}\Sic{306}+\ldots+a_{3}b_{\lambda-2},\\ c_{2}&=a_{2}b+a_{1}b_{1}+ab_{2}+\ldots+a_{4}b_{\lambda-2},\\ \hdotsfor{2}\\ c_{\lambda-1}&=a_{\lambda-2}b_{1}+a_{\lambda-3}b_{2}+\ldots+a_{1}b_{\lambda-2}. \end{aligned}\]

L'addition de ces équations donne
\[\begin{gathered} c+c_{1}+c_{2}+\ldots+c_{\lambda-1}\\ =(a+a_{1}+a_{2}+\ldots+a_{\lambda-2})(b+b_{1}+b_{2}+\ldots+b_{\lambda-2}), \end{gathered}\]
et la somme des coefficients du produit \(\psi(\alpha)\) dans sa forme réduite, étant égale à
\[c+c_{1}+c_{2}+\ldots+c_{\lambda-1}-\lambda c_{\lambda-1},\]
on en conclut ce théorème:

\emph{La somme des coefficients du produit de deux nombres complexes est congrue au produit des sommes des coefficients des facteurs pour le module \(\lambda\).}

Il est clair que ce théorème subsiste également pour un nombre quelconque de facteurs. En l'appliquant aux facteurs conjugués dont se compose la norme du nombre
\[f(\alpha)=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-2}\alpha^{\lambda-2},\]
pour lesquels les sommes des coefficients sont toutes égales, on aura
\[N f(\alpha)\equiv(a+a_{1}+a_{2}+\ldots+a_{\lambda-2})^{\lambda-1} \Mod{\lambda}.\]

\NFolio{K39}{382}On en conclut:

\emph{Pour que la norme d'un nombre complexe soit divisible par \(\lambda\), il faut et il suffit que la somme des coefficients de ce nombre soit divisible par \(\lambda\).}

Mais si cette somme n'est pas divisible par \(\lambda\), on a, en vertu du théorème de Fermat,
\[(a+a_{1}+a_{2}+\ldots+a_{\lambda-2})^{\lambda-1}\equiv 1 \Mod{\lambda},\]
et, par conséquent,
\[N f(\alpha)\equiv 1 \Mod{\lambda}.\]

Il suit de là cet autre théorème:

\emph{La norme de tout nombre complexe dont la somme des coefficients n'est pas divisible par \(\lambda\), est de la forme linéaire \(m\lambda+1\).}

La division des nombres complexes se réduit immédiatement au cas où le diviseur est un nombre entier non complexe. En effet, \(\varphi(\alpha)\) étant le dividende et \(f(\alpha)\) le diviseur, on les multipliera tous les deux par \(f(\alpha^{2}).f(\alpha^{3})\ldots f(\alpha^{\lambda-1})\) et l'on aura le diviseur \(N f(\alpha)\), qui sera entier. Pour que \(\varphi(\alpha)\) soit divisible par \(f(\alpha)\), il faut que le quotient soit égal à un nombre entier complexe \(\psi(\alpha)\). L'équation
\[\frac{\varphi(\alpha)}{f(\alpha)}=\psi(\alpha)\]
donne
\[\frac{\varphi(\alpha)f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1})}{N f(\alpha)}=\psi(\alpha),\]
d'où l'on conclut que, dans le produit
\[\varphi(\alpha).f(\alpha^{2}).f(\alpha^{3})\ldots f(\alpha^{\lambda-1}),\]
développé et réduit à la forme
\[c+c_{1}\alpha+c_{2}\alpha^{2}+\ldots+c_{\lambda-2}\alpha^{\lambda-2},\]
tous les coefficients \(c\), \(c_{1}\), \(c_{2}\), \(\ldots\), \(c_{\lambda-2}\) doivent être divisibles par \(N f(\alpha)\), et cette condition étant remplie, on aura effectivement \(\varphi(\alpha)\) divisible par \(f(\alpha)\).

\NFolio{K39}{383}\Head{\SecMark{16-sII}{§ II. Théorie des unités complexes}§ II.\NL Théorie des unités complexes.}
Les nombres complexes dont la norme est égale à l'unité sont appelés \emph{unités complexes}. Ces unités, toujours infinies en nombre, excepté le seul cas de \(\lambda=3\), jouent un rôle principal dans toutes les questions sur les nombres complexes, et c'est pour cette raison que la discussion des unités doit être mise à la tête de cette théorie.

D'abord, il est visible que
\[\pm 1, \quad \pm\alpha, \quad \pm\alpha^{2}, \ldots, \quad \pm\alpha^{\lambda-1}\]
satisfont à la définition des unités; nous les appellerons des \emph{unités simples}. De plus, il est aisé de voir que le nombre complexe
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{r-1}=\frac{1-\alpha^{r}}{1-\alpha},\]
\(r\) désignant un nombre entier quelconque, non divisible par \(\lambda\), a pour norme la fraction
\[\frac{(1-\alpha^{r})(1-\alpha^{2r})(1-\alpha^{3r})\ldots[1-\alpha^{(\lambda-1)r}]}{(1-\alpha)(1-\alpha^{2})(1-\alpha^{3})\ldots(1-\alpha^{\lambda-1})}\]
qui se réduit à l'unité. Donc \(\frac{1-\alpha^{r}}{1-\alpha}\) sera aussi une unité complexe, et, puisqu'une puissance entière quelconque et le produit de plusieurs unités sont toujours une unité, il est clair que
\[\pm\alpha^{k}\left(\frac{1-\alpha^{r}}{1-\alpha}\right)^{m}\left(\frac{1-\alpha^{s}}{1-\alpha}\right)^{n}\left(\frac{1-\alpha^{t}}{1-\alpha}\right)^{p}\ldots\]
sera une unité pour toutes les valeurs entières des exposants \(m\), \(n\), \(p\), etc. On a ainsi, en général, une infinité d'unités différentes. Mais ce qui constitue dans cette théorie la question la plus importante et en même temps la plus délicate, c'est la représentation de \emph{toutes} les unités sous la forme la plus simple.

\NFolio{K39}{384}Nous allons aborder cette question par la démonstration du théorème:

\emph{Chaque unité complexe, divisée par sa réciproque, donne pour quotient une unité simple.}

C'est-à-dire \(E(\alpha)\) étant une unité quelconque, on a toujours
\[\frac{E(\alpha)}{E(\alpha^{-1})}=\pm\alpha^{k}.\]
D'abord il est visible que ce quotient est un entier complexe. Nous pourrons donc poser
\[\frac{E(\alpha)}{E(\alpha^{-1})}=\varphi(\alpha)=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1},\]
et nous aurons
\[\varphi(\alpha)\varphi(\alpha^{-1})=1.\]

En effectuant la multiplication, on trouve
\[\begin{aligned} \varphi(\alpha)\varphi(\alpha^{-1})&=A+A_{1}\alpha+A_{2}\alpha^{2}+\ldots+A_{\lambda-1}\alpha^{\lambda-1},\\ A&=a^{2}+a_{1}^{2}+a_{2}^{2}+\ldots+a_{\lambda-1}^{2},\\ A_{1}&=aa_{1}+a_{1}a_{2}+a_{2}a_{3}+\ldots+a_{\lambda-1}a,\\ A_{2}&=aa_{2}+a_{1}a_{3}+a_{2}a_{4}+\ldots+a_{\lambda-1}a_{1},\\ \hdotsfor{2}\\ A_{\lambda-1}&=aa_{\lambda-1}+a_{1}a+a_{2}a_{1}+\ldots+a_{\lambda-1}a_{\lambda-2}, \end{aligned}\]
et, en prenant la somme de ces coefficients,
\[A+A_{1}+A_{2}+\ldots+A_{\lambda-1}=(a+a_{1}+a_{2}+\ldots+a_{\lambda-1})^{2}.\]
De l'équation
\[\varphi(\alpha)\varphi(\alpha^{-1})=A+A_{1}\alpha+A_{2}\alpha^{2}+\ldots+A_{\lambda-1}\alpha^{\lambda-1}=1\]
il suit aussi
\[A_{1}=A_{2}=A_{3}=\ldots=A_{\lambda-1} \text{ et } A=A_{1}+1,\]
et de là
\[1+\lambda A_{1}=(a+a_{1}+a_{2}+\ldots+a_{\lambda-1})^{2}\] \NFolio{K39}{385}ou
\[\pm 1\equiv a+a_{1}+a_{2}+\ldots+a_{\lambda-1} \Mod{\lambda};\]
et, puisque le nombre complexe \(\varphi(\alpha)\) ne change pas de valeur quand on augmente ou diminue tous ses coefficients d'une même quantité, il est évident qu'on peut prendre
\[a+a_{1}+a_{2}+\ldots+a_{\lambda-1}=\pm 1,\]
et de là on a
\[\begin{gathered} A_{1}=0, \quad A_{2}=0, \quad A_{3}=0, \ldots, \quad A_{\lambda-1}=0,\\ A=a^{2}+a_{1}^{2}+a_{2}^{2}+\ldots+a_{\lambda-1}^{2}=1. \end{gathered}\]
Mais la somme des carrés des nombres entiers \(a\), \(a_{1}\), \(a_{2}\), \(\ldots\), \(a_{\lambda-1}\) ne pourra jamais être égale à l'unité, à moins qu'un quelconque d'entre eux ne soit égal à l'unité et tous les autres égaux à zéro. On a donc effectivement
\[\frac{E(\alpha)}{E(\alpha^{-1})}=\varphi(\alpha)=\pm\alpha^{k}.\]

On conclut facilement de ce théorème, que toutes les unités complexes peuvent être décomposées en deux facteurs, dont l'un soit une unité simple \(\alpha^{h}\), et l'autre une fonction des périodes à deux termes \(\alpha+\alpha^{-1}\), \(\alpha^{2}+\alpha^{-2}\), \(\alpha^{3}+\alpha^{-3}\), etc., de sorte qu'on a toujours
\[E(\alpha)=\alpha^{h}[c+c_{1}(\alpha+\alpha^{-1})+c_{2}(\alpha^{2}+\alpha^{-2})+\ldots+c_{\mu}(\alpha^{\mu}+\alpha^{-\mu})],\]
où nous avons fait, pour abréger,
\[\frac{\lambda-1}{2}=\mu.\]

Ainsi, pour le cas de \(\lambda=3\), on a
\[E(\alpha)=\alpha^{h}[c+c_{1}(\alpha+\alpha^{-1})],\]
et, en réduisant au moyen de l'équation \(1+\alpha+\alpha^{2}=0\),
\[E(\alpha)=\alpha^{h}(c-c_{1}),\]
d'où
\[c-c_{1}=\pm 1;\] \NFolio{K39}{386}donc, dans ce cas, il n'y a pas d'autres unités que
\[\pm 1, \quad \pm\alpha, \quad \pm\alpha^{2}.\]

Pour le cas de \(\lambda=5\), on a
\[E(\alpha)=\alpha^{h}[c+c_{1}(\alpha+\alpha^{-1})+c_{2}(\alpha^{2}+\alpha^{-2})],\]
et, en réduisant et mettant pour abréger \(c-c_{2}=t\), \(c_{1}-c_{2}=u\),
\[E(\alpha)=\alpha^{h}[t+(\alpha+\alpha^{4})u],\]
et de là
\[E(\alpha)E(\alpha^{2})=\alpha^{3h}(t^{2}-tu-u^{2}).\]
On en conclut que la forme quadratique \(t^{2}-tu-u^{2}\) doit être égale à l'unité, et connaissant la solution générale de l'équation
\[t^{2}-tu-u^{2}=1,\]
on en tire toutes les valeurs des unités complexes pour le cas de \(\lambda=5\), lesquelles peuvent être représentées sous la forme simple
\[E(\alpha)=\pm\alpha^{h}(\alpha+\alpha^{4})^{m},\]
\(m\) étant un entier quelconque positif ou négatif.

L'exemple donné pour \(\lambda=5\) suffit pour faire voir ce qu'il faut chercher pour une valeur quelconque du nombre premier \(\lambda\). Mais, en allant plus loin, on est bientôt arrêté par de grandes difficultés qu'on ne pourra guère surmonter qu'à l'aide de principes nouveaux. Ces principes, dont nous ferons usage dans la théorie des unités complexes, sont dus à M. Lejeune-Dirichlet qui les a signalés dans une Note insérée dans les \emph{Comptes rendus de l'Académie de Berlin} du 30 mars de l'année 1846. Nous reproduirons aussi plusieurs des beaux résultats trouvés par M. Kronecker, et publiés en 1845 dans un Mémoire sur les unités complexes.

Prenons un système de \(\frac{\lambda-3}{2}\) unités complexes
\[c_{1}(\alpha), \quad c_{2}(\alpha), \quad c_{3}(\alpha), \ldots, \quad c_{\mu-1}(\alpha),\]
où
\[\mu=\frac{\lambda-1}{2},\] \NFolio{K39}{387}qui soient toutes dégagées du facteur \(\pm\alpha^{h}\), en sorte qu'elles ne contiennent que les périodes à deux termes \(\alpha+\alpha^{-1}\), \(\alpha^{2}+\alpha^{-2}\), etc. Ces unités seront évidemment des quantités réelles que nous prendrons toujours comme positives. Cela posé, nous en composons la forme
\[c_{1}(\alpha)^{m_{1}}.c_{2}(\alpha)^{m_{2}}.c_{3}(\alpha)^{m_{3}}\ldots c_{\mu-1}(\alpha)^{m_{\mu-1}},\]
où les exposants \(m_{1}\), \(m_{2}\), \(m_{3}\), etc., sont entiers.

Si cette forme a la propriété que, pour des valeurs différentes des exposants entiers \(m_{1}\), \(m_{2}\), \(m_{3}\), etc., elle ne donne que des unités réellement différentes, ou, ce qui est au fond la même chose, qu'elle ne donne jamais l'unité ordinaire 1 tant que ces exposants ne sont pas tous égaux à zéro, le système des unités
\[c_{1}(\alpha), \quad c_{2}(\alpha), \quad c_{3}(\alpha), \ldots, \quad c_{\mu-1}(\alpha),\]
selon M. Dirichlet, est appelé \emph{un système indépendant}.

La condition du système indépendant que nous venons d'énoncer revient à ce que le déterminant \(D\) des quantités logarithmiques
\[\begin{array}{llll} l c_{1}(\alpha), & l c_{2}(\alpha), & l c_{3}(\alpha), \ldots, & l c_{\mu-1}(\alpha),\\ l c_{1}(\alpha^{\gamma}), & l c_{2}(\alpha^{\gamma}), & l c_{3}(\alpha^{\gamma}), \ldots, & l c_{\mu-1}(\alpha^{\gamma}),\\ l c_{1}(\alpha^{\gamma^{2}}), & l c_{2}(\alpha^{\gamma^{2}}), & l c_{3}(\alpha^{\gamma^{2}}), \ldots, & l c_{\mu-1}(\alpha^{\gamma^{2}}),\\ \hdotsfor{4}\\ l c_{1}\left(\alpha^{\gamma^{\mu-2}}\right), & l c_{2}\left(\alpha^{\gamma^{\mu-2}}\right), & l c_{3}\left(\alpha^{\gamma^{\mu-2}}\right), \ldots, & l c_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}\right), \end{array}\]
ne soit pas égal à zéro. (La lettre \(\gamma\) désigne ici, comme dans les formules suivantes, une racine primitive de la congruence \(\gamma^{\lambda-1}\equiv 1 \Mod{\lambda}\), et l'on fait toujours \(\mu=\frac{\lambda-1}{2}\)).

Pour le prouver, posons
\[c_{1}(\alpha)^{m_{1}}c_{2}(\alpha)^{m_{2}}\ldots c_{\mu-1}(\alpha)^{m_{\mu-1}}=c_{1}(\alpha)^{n_{1}}c_{2}(\alpha)^{n_{3}}\Sic{307}\ldots c_{\mu-1}(\alpha)^{n_{\mu-1}};\] \NFolio{K39}{388}en divisant par le second membre de cette équation, et faisant
\[m_{1}-n_{1}=x_{1}, \quad m_{2}-n_{2}=x_{2}, \ldots,\]
on aurait
\[c_{1}(\alpha)^{x_{1}}c_{2}(\alpha)^{x_{2}}\ldots c_{\mu-1}(\alpha)^{x_{\mu-1}}=1,\]
et, en changeant la racine \(\alpha\) en \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), \(\ldots\), \(\alpha^{\gamma^{\mu-1}}\), on aurait de même
\[\begin{gathered} c_{1}(\alpha^{\gamma})^{x_{1}}.c_{2}(\alpha^{\gamma})^{x_{2}}\ldots c_{\mu-1}(\alpha^{\gamma})^{x_{\mu-1}}=1,\\ c_{1}(\alpha^{\gamma^{2}})^{x_{1}}.c_{2}(\alpha^{\gamma^{2}})^{x_{2}}\ldots c_{\mu-1}(\alpha^{\gamma^{2}})^{x_{\mu-1}}=1,\\ \hdotsfor{1}\\ c_{1}\left(\alpha^{\gamma^{\mu-1}}\right)^{x_{1}}.c_{2}\left(\alpha^{\gamma^{\mu-1}}\right)^{x_{2}}\ldots c_{\mu-1}\left(\alpha^{\gamma^{\mu-1}}\right)^{x_{\mu-1}}=1, \end{gathered}\]
et, en prenant les logarithmes,
\[\begin{gathered} x_{1}l c_{1}(\alpha)+x_{2}l c_{2}(\alpha)+\ldots+x_{\mu-1}l c_{\mu-1}(\alpha)=0,\\ x_{1}l c_{1}(\alpha^{\gamma})+x_{2}l c_{2}(\alpha^{\gamma})+\ldots+x_{\mu-1}l c_{\mu-1}(\alpha^{\gamma})=0,\\ \hdotsfor{1}\\ x_{1}l c_{1}\left(\alpha^{\gamma^{\mu-1}}\right)+x_{2}l c_{2}\left(\alpha^{\gamma^{\mu-1}}\right)+\ldots+x_{\mu-1}l c_{\mu-1}\left(\alpha^{\gamma^{\mu-1}}\right)=0. \end{gathered}\]
En ajoutant ces équations et observant qu'on a
\[c_{k}(\alpha).c_{k}\left(\alpha^{\gamma}\right).c_{k}\left(\alpha^{\gamma^{2}}\right)\ldots c_{k}\left(\alpha^{\gamma^{\mu-1}}\right)=1,\]
et de là
\[l c_{k}(\alpha)+l c_{k}\left(\alpha^{\gamma}\right)+l c_{k}\left(\alpha^{\gamma^{2}}\right)+\ldots+l c_{k}\left(\alpha^{\gamma^{\mu-1}}\right)=0,\]
on obtient le résultat identique
\[0=0.\]
On voit par là qu'une de ces \(\mu\) équations, par exemple la dernière, peut être rejetée comme déjà contenue dans les autres; on n'aura donc que \(\mu-1\) équations différentes à un même nombre d'inconnues \(x_{1}\), \(x_{2}\), \(\ldots\), \(x_{\mu-1}\). On sait que, si le déterminant de ce système n'est pas égal à zéro, on n'a que la seule solution
\[x_{1}=0, \quad x_{2}=0, \ldots, \quad x_{\mu-1}=0,\] \NFolio{K39}{389}ce qui donne
\[m_{1}=n_{1}, \quad m_{2}=n_{2}, \ldots, \quad m_{\mu-1}=n_{\mu-1};\]
mais on sait aussi que le système a une infinité de solutions différentes si le déterminant est égal à zéro. Donc le système des unités
\[c_{1}(\alpha), \quad c_{2}(\alpha), \ldots, \quad c_{\mu-1}(\alpha)\]
sera un système indépendant si le déterminant \(D\) n'est pas égal à zéro, et il ne sera jamais un système indépendant si \(D=0\).

C'est un point principal de la théorie générale des unités complexes de prouver qu'il est effectivement des systèmes indépendants de \(\mu-1\) unités. Pour ce but, nous proposons le système de \(\mu-1\) unités conjuguées
\[c(\alpha), \quad c\left(\alpha^{\gamma}\right), \quad c\left(\alpha^{\gamma^{2}}\right), \ldots, \quad c\left(\alpha^{\gamma^{\mu-2}}\right),\]
dans lequel \(c(\alpha)\) signifie l'unité spéciale
\[c(\alpha)=\sqrt{\frac{(1-\alpha^{\gamma})(1-\alpha^{-\gamma})}{(1-\alpha)(1-\alpha^{-1})}}=\pm\frac{\alpha^{\frac{(\lambda-1)(\gamma-1)}{2}}(1-\alpha^{\gamma})}{1-\alpha}.\]
D'après le système exposé ci-dessus, ce système sera indépendant si le déterminant \(D\) des quantités
\[\begin{array}{llll} l c(\alpha), & l c\left(\alpha^{\gamma}\right), & l c\left(\alpha^{\gamma^{2}}\right), \ldots, & l c\left(\alpha^{\gamma^{\mu-2}}\right),\\ l c\left(\alpha^{\gamma}\right), & l c\left(\alpha^{\gamma^{2}}\right), & l c\left(\alpha^{\gamma^{3}}\right), \ldots, & l c\left(\alpha^{\gamma^{\mu-1}}\right),\\ \hdotsfor{4}\\ l c\left(\alpha^{\gamma^{\mu-2}}\right), & l c\left(\alpha^{\gamma^{\mu-1}}\right), & l c\left(\alpha^{\gamma^{\mu}}\right), \ldots, & l c\left(\alpha^{\gamma^{\mu-4}}\right), \end{array}\]
n'est pas égal à zéro. Nous tirerons ce déterminant de la résolution effective du système des équations linéaires
\[\begin{gathered} x l c(\alpha)+x_{1}l c\left(\alpha^{\gamma}\right)+\ldots+x_{\mu-2}l c\left(\alpha^{\gamma^{\mu-2}}\right)=A,\\ x l c\left(\alpha^{\gamma}\right)+x_{1}l c\left(\alpha^{\gamma^{2}}\right)+\ldots+x_{\mu-2}l c\left(\alpha^{\gamma^{\mu-1}}\right)=A_{1},\\ \hdotsfor{1}\\ x l c\left(\alpha^{\gamma^{\mu-2}}\right)+x_{1}l c\left(\alpha^{\gamma}\Sic{308}\right)+\ldots+x_{\mu-2}l c\left(\alpha^{\gamma^{\mu-4}}\right)=A_{\mu-2}. \end{gathered}\] \NFolio{K39}{390}En les ajoutant et faisant
\[A+A_{1}+\ldots+A_{\mu-2}=-A_{\mu-1},\]
au moyen de l'équation
\[l c(\alpha)+l c\left(\alpha^{\gamma}\right)+l c\left(\alpha^{\gamma^{2}}\right)+\ldots+l c\left(\alpha^{\gamma^{\mu-1}}\right)=0,\]
on en déduit encore l'équation suivante qu'on peut regarder comme complémentaire,
\[x l c\left(\alpha^{\gamma^{\mu-1}}\right)+x_{1}l c(\alpha)+\ldots+x_{\mu-2}l c\left(\alpha^{\gamma^{\mu-3}}\right)=A_{\mu-1}.\]
En multipliant ces équations par 1, \(\beta^{2k}\), \(\beta^{4k}\), \(\ldots\), \(\beta^{2(\mu-1)k}\) respectivement, \(\beta\) étant une racine primitive de l'équation
\[\beta^{\lambda-1}=1,\]
et ajoutant, on reconnaît facilement que le premier membre de cette somme se décompose en deux facteurs, et il en résulte
\[\begin{gathered} (x+\beta^{-2k}x_{1}+\beta^{-4k}x_{2}+\ldots+\beta^{-2(\mu-2)k}x_{\mu-2})\\ \times\left[l c(\alpha)+\beta^{2k}l c\left(\alpha^{\gamma}\right)+\beta^{4k}l c\left(\alpha^{\gamma^{2}}\right)+\ldots+\beta^{2(\mu-1)k}l c\left(\alpha^{\gamma^{\mu-1}}\right)\right]\\ =A+\beta^{2k}A_{1}+\beta^{4k}A_{2}+\ldots+\beta^{2(\mu-1)k}A_{\mu-1}; \end{gathered}\]
de là, en posant, pour abréger,
\[\begin{aligned} l c(\alpha)+\beta^{2k}l c\left(\alpha^{\gamma}\right)&+\beta^{4k}l c\left(\alpha^{\gamma^{2}}\right)+\ldots\\ &+\beta^{2(\mu-1)k}l c\left(\alpha^{\gamma^{\mu-1}}\right)=L(\beta^{2k}) \end{aligned}\]
et
\[A+\beta^{2k}A_{1}+\beta^{4k}A_{2}+\ldots+\beta^{2(\mu-1)k}A_{\mu-1}=\psi(\beta^{2k}),\]
on a
\[x+\beta^{-2k}x_{1}+\beta^{-4k}x_{2}+\ldots+\beta^{-2(\mu-2)k}x_{\mu-2}=\frac{\psi(\beta^{2k})}{L(\beta^{2k})},\]
et de là, en multipliant par \(\beta^{2kh}-\beta^{-2k}\), prenant
\[k=1, 2, 3, \ldots, \mu-1,\]
et ajoutant, on trouve la solution complète du système proposé des \NFolio{K39}{391}équations linéaires
\[\begin{aligned} \mu x_{h}=\frac{(\beta^{-2h}-\beta^{2})\psi(\beta^{2})}{L(\beta^{2})}\Sic{309}&+\frac{(\beta^{4h}-\beta^{-4})\psi(\beta^{4})}{L(\beta^{4})}+\ldots\\ &+\frac{[\beta^{2(\mu-1)h}-\beta^{-2(\mu-1)}]\psi[\beta^{2(\mu-1)}]}{L[\beta^{2(\mu-1)}]}. \end{aligned}\]
On en conclut que le dénominateur commun de toutes les inconnues \(x\), \(x_{1}\), \(\ldots\), \(x_{\mu-2}\) est donné par le produit
\[L(\beta^{2}).L(\beta^{4})\ldots L(\beta^{2\mu-2}),\]
lequel, dégagé du facteur étranger \(\mu\), donne le déterminant cherché
\[D=\frac{L(\beta^{2}).L(\beta^{4}).L(\beta^{6})\ldots L(\beta^{2\mu-2})}{\mu}.\]
Ainsi la démonstration de l'indépendance du système proposé des unités conjuguées
\[c(\alpha), \quad c\left(\alpha^{\gamma}\right), \ldots, \quad c\left(\alpha^{\gamma^{\mu-2}}\right)\]
est réduite à prouver que l'expression
\[L(\beta^{2k})=l c(\alpha)+\beta^{2k}l c\left(\alpha^{\gamma}\right)+\beta^{4k}l c\left(\alpha^{\gamma^{2}}\right)+\ldots+\beta^{2(\mu-1)}\Sic{310}l c\left(\alpha^{\gamma^{\mu-1}}\right)\]
n'est égale à zéro pour aucune des valeurs
\[k=1, 2, 3, \ldots, \mu-1.\]
Pour cela, nous renvoyons le lecteur au célèbre Mémoire de M. Lejeune-Dirichlet, inséré dans les \emph{Actes de l'Académie de Berlin} de l'année 1837, dans lequel il a démontré le premier que toute série arithmétique dont le premier membre et la différence sont sans facteur commun, contient une infinité de nombres premiers \Fn{Une traduction française de ce Mémoire, par M. Terquem, a paru au tome IV du présent Journal. (J. \Name{Liouville}.)}. La méthode ingénieuse de ce grand géomètre repose de même sur cette proposition dont il a donné une démonstration rigoureuse à l'endroit cité. Il est donc prouvé que le système des \(\mu-1\) unités conjuguées
\[c(\alpha), \quad c\left(\alpha^{\gamma}\right), \quad c\left(\alpha^{\gamma^{2}}\right), \ldots, \quad c\left(\alpha^{\gamma^{\mu-2}}\right)\] \NFolio{K39}{392}est un système indépendant, et, par conséquent, toutes les propriétés générales des systèmes indépendants que nous allons expliquer, conviendront toujours à ce système remarquable.

Revenons au système général des \(\mu-1\) unités
\[c_{1}(\alpha), \quad c_{2}(\alpha), \quad c_{3}(\alpha), \ldots, \quad c_{\mu-1}(\alpha),\]
et supposons toujours qu'il soit indépendant, c'est-à-dire que le déterminant \(D\) des logarithmes de ces unités et de leurs conjuguées ne soit pas égal à zéro. Alors nous savons que toutes les unités contenues dans la forme
\[c_{1}(\alpha)^{m_{1}}.c_{2}(\alpha)^{m_{2}}.c_{3}(\alpha)^{m_{3}}\ldots c_{\mu-1}(\alpha)^{m_{\mu-1}}\]
sont différentes entre elles; mais, en général, pour toutes les valeurs entières positives et négatives des nombres \(m_{1}\), \(m_{2}\), \(\ldots\), \(m_{\mu-1}\), cette forme, multipliée par l'unité simple \(\pm\alpha^{h}\), ne contient pas toutes les unités possibles. Pour remédier à ce défaut, nous ferons abstraction de la restriction que les exposants doivent être des nombres entiers, et nous essayerons d'exprimer toutes les unités, dégagées des unités simples \(\pm\alpha^{k}\), par la forme
\[E(\alpha)=c_{1}(\alpha)^{x_{1}}.c_{2}(\alpha)^{x_{2}}.c_{3}(\alpha)^{x_{3}}\ldots c_{\mu-1}(\alpha)^{x_{\mu-1}},\]
dans laquelle \(x_{1}\), \(x_{2}\), \(x_{3}\), \(\ldots\), \(x_{\mu-1}\) désignent des quantités numériques quelconques. En prenant les logarithmes des deux membres de l'équation proposée et changeant \(\alpha\) en \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), \(\ldots\), \(\alpha^{\gamma^{\mu-1}}\), on obtient ce système d'équations linéaires
\[\begin{gathered} x_{1}l c_{1}(\alpha)+x_{2}l c_{2}(\alpha)+\ldots+x_{\mu-1}l c_{\mu-1}(\alpha)=l E(\alpha),\\ x_{1}l c_{1}\left(\alpha^{\gamma}\right)+x_{2}l c_{2}\left(\alpha^{\gamma}\right)+\ldots+x_{\mu-1}l c_{\mu-1}\left(\alpha^{\gamma}\right)=l E\left(\alpha^{\gamma}\right),\\ \hdotsfor{1}\\ x_{1}l c_{1}\left(\alpha^{\gamma^{\mu-1}}\right)+x_{2}l c_{2}\left(\alpha^{\gamma^{\mu-1}}\right)+\ldots+x_{\mu-1}l c_{\mu-1}\left(\alpha^{\gamma^{\mu-1}}\right)=l E\left(\alpha^{\gamma^{\mu-1}}\right), \end{gathered}\]
dont l'une, par exemple la dernière, peut être rejetée parce qu'elle est déjà contenue dans les autres. La résolution de ces équations linéaires, dont le déterminant par l'hypothèse n'est pas égal à zéro, \NFolio{K39}{393}donne toujours des valeurs finies et déterminées des inconnues \(x_1\), \(x_2\), \(\ldots\), \(x_{\mu-1}\) qui sont indépendantes de la racine \(\alpha\), parce que ce système reste le même quand on y change \(\alpha\) en \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), etc. Donc:

\emph{Toutes les unités complexes sans exception peuvent être représentées comme produits des puissances de \(\mu-1\) unités indépendantes, jointes aux unités simples \(\pm\alpha^{h}\), en admettant des exposants numériques quelconques de ces puissances.}

Si, dans l'expression
\[E(\alpha)=c_1(\alpha)^{x_1}.c_2(\alpha)^{x_2}.c_3(\alpha)^{x_3}\ldots c_{\mu-1}(\alpha)^{x_{\mu-1}},\]
on sépare les plus grands entiers contenus dans les exposants, et qu'on pose
\[x_1=m_1+\delta_1, \quad x_2=m_2+\delta_2,\ldots, \quad x_{\mu-1}=m_{\mu-1}+\delta_{\mu-1},\]
où \(\delta_1\), \(\delta_2\), \(\ldots\), \(\delta_{\mu-1}\) sont renfermés entre les limites 0 et 1, on a
\[E(\alpha)=c_1(\alpha)^{m_1}.c_2(\alpha)^{m_2}\ldots c_{\mu-1}(\alpha)^{m_{\mu-1}}.c_1(\alpha)^{\delta_1}.c_2(\alpha)^{\delta_2}\ldots c_{\mu-1}(\alpha)^{\delta_{\mu-1}}.\]
Le second facteur \(c_1(\alpha)^{\delta_1}.c_2(\alpha)^{\delta_2}\ldots c_{\mu-1}(\alpha)^{\delta_{\mu-1}}\), que nous désignons, pour abréger, par \(F(\alpha)\), doit être une unité entière complexe aussi bien que \(E(\alpha)\). Soit donc
\[F(\alpha)=a(\alpha+\alpha^{-1})+a_1\left(\alpha^{\gamma}+\alpha^{-\gamma}\right)+\ldots+a_{\mu-1}\left(\alpha^{\gamma^{\mu-1}}+\alpha^{-\gamma^{\mu-1}}\right),\]
et de là
\[\begin{aligned} F\left(\alpha^{\gamma}\right)&=a\left(\alpha^{\gamma}+\alpha^{-\gamma}\right)+a_1\left(\alpha^{\gamma^{2}}+\alpha^{-\gamma^{2}}\right)+\ldots+a_{\mu-1}(\alpha+a^{-1}\Sic{311}), \\ F\left(\alpha^{\gamma^{2}}\right)&=a\left(\alpha^{\gamma^{2}}+\alpha^{-\gamma^{2}}\right)+a_1\left(\alpha^{\gamma^{3}}+\alpha^{-\gamma^{3}}\right)+\ldots+a_{\mu-1}\left(\alpha^{\gamma}+\alpha^{-\gamma}\right), \\ \hdotsfor{2} \\ F\left(\alpha^{\gamma^{\mu-1}}\right)&=a\left(\alpha^{\gamma^{\mu-1}}+\alpha^{-\gamma^{\mu-1}}\right)+a_1(\alpha+\alpha^{-1})+\ldots+a_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}+\alpha^{-\gamma^{\mu-2}}\right). \end{aligned}\]
En résolvant ce système d'équations par rapport aux coefficients \(a\), \NFolio{K39}{394}\(a_1\), \(a_2\), \(\ldots\), \(a_{\mu-1}\), on trouve facilement
\[\begin{aligned} -\lambda a&=(2-\alpha-\alpha^{-1})F(\alpha)+\left(2-\alpha^{\gamma}-\alpha^{-\gamma}\right)F\left(\alpha^{\gamma}\right)+\ldots \\ &\quad +\left(2-\alpha^{\gamma^{\mu-1}}-\alpha^{-\gamma^{\mu-1}}\right)F\left(\alpha^{\gamma^{\mu-1}}\right), \\ -\lambda a_1&=\left(2-\alpha^{\gamma}-\alpha^{-\gamma}\right)F(\alpha)+\left(2-\alpha^{\gamma^{2}}-\alpha^{-\gamma^{2}}\right)F\left(\alpha^{\gamma}\right)+\ldots \\ &\quad +(2-\alpha-\alpha^{-1})F\left(\alpha^{\gamma^{\mu-1}}\right), \\ \hdotsfor{2} \\ -\lambda a_{\mu-1}&=\left(2-\alpha^{\gamma^{\mu-1}}-\alpha^{-\gamma^{\mu-1}}\right)F(\alpha)+(2-\alpha-\alpha^{-1})F\left(\alpha^{\gamma}\right)+\ldots \\ &\quad +\left(2-\alpha^{\gamma^{\mu-2}}-\alpha^{-\gamma^{\mu-2}}\right)F\left(\alpha^{\gamma^{\mu-1}}\right) \end{aligned}\]
Les quantités \(2-\alpha-\alpha^{-1}\), \(2-\alpha^{\gamma}-\alpha^{-\gamma}\), etc., sont toutes positives et contenues entre les limites 0 et 4, car on a
\[\alpha+\alpha^{-1}=2\cos\frac{2k\pi}{\lambda}\]
et
\[2-\alpha-\alpha^{-1}=\left(2\sin\frac{k\pi}{\lambda}\right)^{2}.\]
En considérant que les exposants \(\delta_1\), \(\delta_2\), \(\ldots\), \(\delta_{\mu-1}\) sont renfermés entre les limites 0 et 1, on voit aussi que, pour chaque système donné d'unités indépendantes, les quantités \(F(\alpha)\), \(F\left(\alpha^{\gamma}\right)\), etc., ne peuvent surpasser certaines limites qu'on peut fixer en chaque cas particulier. Il suit de là que les coefficients \(a\), \(a_1\), \(a_2\), \(\ldots\), \(a_{\mu-1}\) sont tous négatifs et qu'ils sont contenus entre des limites fixes; et, en considérant encore que ces coefficients sont des nombres entiers, on conclut qu'il n'y a qu'un nombre fini et limité de valeurs convenables de ces coefficients, et, par conséquent, qu'il n'y a qu'un nombre fini d'unités, telles que \(F(\alpha)\).

Le résultat trouvé peut être énoncé comme il suit:

\emph{\(c_1(\alpha)\), \(c_2(\alpha)\), \(\ldots\), \(c_{\mu-1}(\alpha)\) étant \(\mu-1\) unités indépendantes et \(m_1\), \(m_2\), \(m_3\), \(\ldots\), \(m_{\mu-1}\) tous les nombres entiers positifs et négatifs, il y a toujours \NFolio{K39}{395}un nombre fini d'unités qui, multipliées par les unités contenues dans la forme}
\[\pm\alpha^{h}c_1(\alpha)^{m_1}.c_2(\alpha)^{m_2}\ldots c_{\mu-1}(\alpha)^{m_{\mu-1}},\]
\emph{produisent toutes les unités possibles.}

Revenons à présent à la forme
\[E(\alpha)=c_1(\alpha)^{x_1}.c_2(\alpha)^{x_2}.c_3(\alpha)^{x_3}\ldots c_{\mu-1}(\alpha)^{x_{\mu-1}},\]
et supposons que les exposants \(x_1\), \(x_2\), \(\ldots\), \(x_{\mu-1}\) soient déterminés de manière à rendre \(E(\alpha)\) une unité entière complexe. Élevons à une puissance entière indéterminée \(n\), et séparons les plus grands entiers de
\[nx_1=m_1+\delta_1, \quad nx_2=m_2+\delta_2,\ldots, \quad nx_{\mu-1}=m_{\mu-1}+\delta_{\mu-1},\]
de manière que \(\delta_1\), \(\delta_2\), \(\ldots\), \(\delta_{\mu-1}\) soient tous entre les limites 0 et 1; nous aurons ainsi
\[E(\alpha)^{n}=c_1(\alpha)^{m_1}.c_2(\alpha)^{m_2}.c_{\mu-1}\Sic{312}(\alpha)^{m_{\mu-1}}.c_1(\alpha)^{\delta_1}.c_2(\alpha)^{\delta_2}\ldots c_{\mu-1}(\alpha)^{\delta_{\mu-1}}.\]
Maintenant, en donnant à l'exposant \(n\) les valeurs 1, 2, 3, 4, \(\ldots\), et ainsi de suite, les nombres entiers \(m_1\), \(m_2\), \(\ldots\), \(m_{\mu-1}\) et les fractions \(\delta_1\), \(\delta_2\), \(\ldots\), \(\delta_{\mu-1}\) changeront de valeur. Mais, parce qu'il est démontré que la forme
\[c_1(\alpha)^{\delta_1}.c_2(\alpha)^{\delta_2}\ldots c_{\mu-1}(\alpha)^{\delta_{\mu-1}},\]
\(\delta_1\), \(\delta_2\), \(\ldots\), \(\delta_{\mu-1}\) étant toujours entre 0 et 1, ne peut contenir qu'un nombre fini d'unités différentes, il s'ensuit que ce second facteur se reproduira nécessairement et qu'il restera le même pour une certaine suite de valeurs de l'exposant \(n\). Soient \(n\) et \(n'\) deux exposants auxquels appartient le même second facteur, et soient \(m_1'\), \(m_2'\), \(\ldots\), \(m_{\mu-1}'\) des exposants entiers dans l'expression de \(E(\alpha)^{n'}\), on aura
\[\begin{aligned} E(\alpha)^{n}&=c_1(\alpha)^{m_1}.c_2(\alpha)^{m_2}\ldots c_{\mu-1}(\alpha)^{m_{\mu-1}}.c_1(\alpha)^{\delta_1}.c_2(\alpha)^{\delta_2}\ldots c_{\;-1}\Sic{313}(\alpha)^{\delta_{\mu-1}}, \\ E(\alpha)^{n'}&=c_1(\alpha)^{m_1'}.c_2(\alpha)^{m_2'}\ldots c_{\mu-1}(\alpha)^{m_{\mu-1}'}.c_1(\alpha)^{\delta_1}.c_2(\alpha)^{\delta_2}\ldots c_{\mu-1}(\alpha)^{\delta_{\mu-1}} \end{aligned}\] \NFolio{K39}{396}et, en divisant,
\[E(\alpha)^{n-n'}=c_1(\alpha)^{m_1-m_1'}.c_2(\alpha)^{m_2-m_2'}\ldots c_{\mu-1}(\alpha)^{m_{\mu-1}-m_{\mu-1}'}.\]

Nous en concluons le théorème suivant:

\emph{Il y a toujours une certaine puissance entière de toute unité complexe telle, que cette puissance de l'unité complexe puisse être exprimée par le produit de puissances entières d'un système donné de \(\mu-1\) unités indépendantes.}

Le même résultat peut aussi s'énoncer comme il suit:

\emph{La forme}
\[\pm\alpha^{h}c_1(\alpha)^{x_1}.c_2(\alpha)^{x_2}.c_3(\alpha)^{x_3}\ldots c_{\mu-1}(\alpha)^{x_{\mu-1}}\]
\emph{ne contient des unités entières complexes que pour des valeurs rationnelles des exposants \(x_1\), \(x_2\), \(\ldots\), \(x_{\mu-1}\) dont les dénominateurs ne surpassent pas une certaine limite fixe, mais pour de telles valeurs elle représente toutes les unités possibles.}

Ainsi, par exemple, le système des unités
\[c(\alpha), \quad c\left(\alpha^{\gamma}\right), \quad \left(c^{\gamma^{2}}\right)\Sic{314},\ldots, \quad c\left(\alpha^{\gamma^{\mu-1}}\Sic{315}\right),\]
où
\[c(\alpha)=\sqrt{\frac{(1-\alpha^{\gamma})(1-\alpha^{-\gamma})}{(1-\alpha)(1-\alpha^{-1})}},\]
que nous avons démontré être indépendant, suffit pour représenter toutes les unités complexes. Mais, comme cette représentation a l'inconvénient qu'elle exige, en général, des puissances fractionnaires ou des radicaux, et qu'elle ne donne des unités rationnelles et entières que pour des systèmes de valeurs de ces exposants fractionnaires qu'on ne saurait assigner à priori, nous allons en déduire un autre système d'unités indépendantes tel, que le produit de ses puissances \emph{entières} contienne toutes les unités possibles.

Prenons un système de \(\mu-1\) unités indépendantes
\[\varepsilon_1(\alpha), \quad \varepsilon_2(\alpha), \quad \varepsilon_3(\alpha),\ldots, \quad \varepsilon_{\mu-1}(\alpha).\] \NFolio{K39}{397}D'après le théorème que nous venons de démontrer, certaines puissances entières de ces unités pourront être exprimées comme puissances entières des unités
\[c(\alpha), \quad c\left(\alpha^{\gamma}\right), \quad c\left(\alpha^{\gamma^{2}}\right),\ldots, \quad c\left(\alpha^{\gamma^{\mu-1}}\Sic{316}\right);\]
nous pouvons donc poser
\[\begin{aligned} \varepsilon_1(\alpha)^{n_1}&=c(\alpha)^{r_1^1}.c\left(\alpha^{\gamma}\right)^{r_2^1}\ldots c\left(\alpha^{\gamma^{\mu-2}}\right)^{r_{\mu-1}^1}, \\ \varepsilon_2(\alpha)^{n_2}&=c(\alpha)^{r_1^2}.c\left(\alpha^{\gamma}\right)^{r_2^2}\ldots c\left(\alpha^{\gamma^{\mu-2}}\right)^{r_{\mu-1}^2}, \\ \hdotsfor{2} \\ \varepsilon_{\mu-1}(\alpha)^{n_{\mu-1}}&=c(\alpha)^{r_1^{\mu-1}}.c\left(\alpha^{\gamma}\right)^{r_2^{\mu-1}}\ldots c\left(\alpha^{\gamma^{\mu-2}}\right)^{r_{\mu-1}^{\mu-1}}, \end{aligned}\]
les exposants \(n_1\), \(n_2\), \(\ldots\), \(n_{\mu-1}\) étant des nombres entiers qui ne surpassent pas des limites finies et déterminées, et les exposants \(r_1^1\), \(r_2^1\), etc., étant également des nombres entiers. En prenant les logarithmes de ces équations, on a
\[\begin{aligned} n_1l\varepsilon_1(\alpha)&=r_1^1lc(\alpha)+r_2^1lc\left(\alpha^{\gamma}\right)+\ldots+r_{\mu-1}^1lc\left(\alpha^{\gamma^{\mu-2}}\right), \\ n_2l\varepsilon_2(\alpha)&=r_1^2lc(\alpha)+r_2^2lc\left(\alpha^{\gamma}\right)+\ldots+r_{\mu-1}^2lc\left(\alpha^{\gamma^{\mu-2}}\right), \\ \hdotsfor{2} \\ n_{\mu-1}l\varepsilon_{\mu-1}(\alpha)&=r_1^{\mu-1}lc(\alpha)+r_2^{\mu-1}lc\left(\alpha^{\gamma}\right)+\ldots+r_{\mu-1}^{\mu-1}lc\left(\alpha^{\gamma^{\mu-2}}\right). \end{aligned}\]
Désignons par la lettre \(\Delta\) le déterminant des quantités
\[\begin{array}{lll} l\varepsilon_1(\alpha), & l\varepsilon_2(\alpha),\ldots, & l\varepsilon_{\mu-1}(\alpha), \\ l\varepsilon_1\left(\alpha^{\gamma}\right), & l\varepsilon_2\left(\alpha^{\gamma}\right),\ldots, & l\varepsilon_{\mu-1}\left(\alpha^{\gamma}\right), \\ \hdotsfor{3} \\ l\varepsilon_1\left(\alpha^{\gamma^{\mu-2}}\right), & l\varepsilon_2\left(\alpha^{\gamma^{\mu-2}}\right),\ldots, & l\varepsilon_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}\right). \end{array}\] \NFolio{K39}{398}Soit de même \(D\) le déterminant des quantités
\[\begin{array}{lll} lc(\alpha), & lc\left(\alpha^{\gamma}\right),\ldots, & lc\left(\alpha^{\gamma^{\mu-2}}\right), \\ lc\left(\alpha^{\gamma}\right), & lc\left(\alpha^{\gamma^{2}}\right),\ldots, & lc\left(\alpha^{\gamma^{\mu-1}}\right), \\ \hdotsfor{3} \\ lc\left(\alpha^{\gamma^{\mu-2}}\right), & lc\left(\alpha^{\gamma^{\mu-1}}\right),\ldots, & lc\left(\alpha^{\gamma^{\mu-4}}\right), \end{array}\]
et \(R\) le déterminant du système des nombres
\[\begin{array}{lll} r_1^1, & r_2^1,\ldots, & r_{\mu-1}^1, \\ r_1^2, & r_2^2,\ldots, & r_{\mu-1}^2, \\ \hdotsfor{3} \\ r_1^{\mu-1}, & r_2^{\mu-1},\ldots, & r_{\mu-1}^{\mu-1}. \end{array}\]
En examinant les expressions des quantités \(l\varepsilon_1(\alpha)\), \(l\varepsilon_2(\alpha)\), etc., et celles qu'on en tire par le changement de la racine \(\alpha\) en \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), etc., on reconnaît facilement que le déterminant \(\Delta\) se compose des deux déterminants \(D\) et \(R\); en effet, on a
\[\Delta=\frac{R.D}{n_1.n_2\ldots n_{\mu-1}}.\]
En excluant tous les systèmes de valeurs des entiers \(r_k^h\), qui donneraient
\[R=0,\]
et, par conséquent aussi,
\[\Delta=0,\]
la plus petite valeur de \(R\), qui est un nombre entier, sera
\[R=1.\]
De plus, nous savons que le déterminant \(D\) a une valeur finie et déterminée différente de zéro, et que les nombres \(n_1\), \(n_2\), \(\ldots\), \(n_{\mu-1}\) ne surpassent pas une limite fixe; nous en concluons qu'il y aura toujours une valeur \emph{minimum} finie et déterminée de \(\Delta\), c'est-à-dire \NFolio{K39}{399}que, parmi les systèmes en nombres infinis de \(\mu-1\) unités indépendantes, il n'y en aura jamais aucun dont le déterminant \(\Delta\) soit inférieur à une certaine limite finie.

Nous appelons \emph{système fondamental} tout système indépendant de \(\mu-1\) unités pour lequel le déterminant \(\Delta\) a cette valeur du \emph{minimum} dont nous venons de prouver l'existence. Supposons aussi que les unités
\[\varepsilon_1(\alpha), \quad \varepsilon_2(\alpha),\ldots, \quad \varepsilon_{\mu-1}(\alpha)\]
représentent un tel système fondamental dont le déterminant \(\Delta\) ait la valeur la moindre possible. Cela posé, nous allons démontrer que la forme
\[\pm\alpha^{h}\varepsilon_1(\alpha)^{m_1}.\varepsilon_2(\alpha)^{m_2}.\varepsilon_3(\alpha)^{m_3}\ldots\varepsilon_{\mu-1}(\alpha)^{m_{\mu-1}},\]
pour des valeurs \emph{entières} des exposants \(m_1\), \(m_2\), \(m_3\), \(\ldots\), \(m_{\mu-1}\), donne toutes les unités sans exception. En effet, imaginons qu'il y ait une unité non comprise dans cette forme, nous savons qu'elle pourrait toujours être représentée par la forme
\[\pm\alpha^{h}\varepsilon_1(\alpha)^{x_1}.\varepsilon_2(\alpha)^{x_2}.\varepsilon_3(\alpha)^{x_3}\ldots\varepsilon_{\mu-1}(\alpha)^{x_{\mu-1}},\]
pour des valeurs fractionnaires de \(x_1\), \(x_2\), \(\ldots\), \(x_{\mu-1}\); séparant donc les plus grands entiers contenus dans ces exposants, et faisant comme ci-dessus,
\[x_1=m_1+\delta_1, \quad x_2=m_2+\delta_2,\ldots, \quad x_{\mu-1}=m_{\mu-1}+\delta_{\mu-1},\]
où \(m_1\), \(m_2\), \(\ldots\), \(m_{\mu-1}\) sont entiers et \(\delta_1\), \(\delta_2\), \(\ldots\), \(\delta_{\mu-1}\) contenus entre 0 et 1, cette unité complexe prendrait la forme
\[\pm\alpha^{h}\varepsilon_1(\alpha)^{m_1}.\varepsilon_2(\alpha)^{m_2}\ldots\varepsilon_{\mu-1}(\alpha)^{m_{\mu-1}}.\varepsilon_1(\alpha)^{\delta_1}.\varepsilon_2(\alpha)^{\delta_2}\ldots\varepsilon_{\mu-1}(\alpha)^{\delta_{\mu-1}},\]
et de là il suivrait que
\[\varepsilon_1(\alpha)^{\delta_1}.\varepsilon_2(\alpha)^{\delta_2}\ldots\varepsilon_{\mu-1}(\alpha)^{\delta_{\mu-1}}=E(\alpha)\]
serait encore une unité entière complexe. Les quantités \(\delta_1\), \(\delta_2\), \(\ldots\), \(\delta_{\mu-1}\) qui sont moindres que l'unité ne pourraient pas toutes être égales à zéro; supposons donc que \(\delta_1\) soit différent de zéro et prenons le \NFolio{K39}{400}nouveau système de \(\mu-1\) unités
\[E(\alpha), \quad \varepsilon_2(\alpha), \quad \varepsilon_3(\alpha),\ldots, \quad \varepsilon_{\mu-1}(\alpha).\]
Le déterminant des logarithmes de ce système, que nous désignerons par \(\Delta'\),
\[\begin{array}{llll} lE(\alpha), & l\varepsilon_2(\alpha), & l\varepsilon_3(\alpha),\ldots, & l\varepsilon_{\mu-1}(\alpha), \\ lE\left(\alpha^{\gamma}\right), & l\varepsilon_2\left(\alpha^{\gamma}\right), & l\varepsilon_3\left(\alpha^{\gamma}\right),\ldots, & l\varepsilon_{\mu-1}\left(\alpha^{\gamma}\right), \\ \hdotsfor{4} \\ lE\left(\alpha^{\gamma^{\mu-2}}\right), & l\varepsilon_2\left(\alpha^{\gamma^{\mu-2}}\right), & l\varepsilon_3\left(\alpha^{\gamma^{\mu-2}}\right),\ldots, & l\varepsilon_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}\right), \end{array}\]
se réduit immédiatement au déterminant \(\Delta\); car, au moyen de l'équation
\[lE(\alpha)=\delta_1l\varepsilon_1(\alpha)+\delta_2l\varepsilon_2(\alpha)+\ldots+\delta_{\mu-1}l\varepsilon_{\mu-1}(\alpha),\]
et de celles qu'on en déduit en changeant \(\alpha\) en \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), \(\ldots\), \(\alpha^{\gamma^{\mu-1}}\), on trouve
\[\Delta'=\delta_1\Delta.\]
Mais, \(\delta_1\) étant moindre que 1 et différent de zéro, on en conclut qu'il y aurait un système de \(\mu-1\) unités indépendantes à qui appartiendrait un déterminant \(\Delta'\) moindre que \(\Delta\), c'est-à-dire moindre que le plus petit de tous, ce qui serait absurde. Nous avons donc ce théorème important:

\emph{Il existe toujours des systèmes de \(\mu-1\) unités fondamentales telles, qu'en les élevant à des puissances entières, multipliant et joignant le facteur \(\pm\alpha^{h}\), on produit toutes les unités possibles, et qu'en prenant des combinaisons différentes des exposants on ne produira que des unités vraiment différentes.}

Le calcul effectif de systèmes d'unités fondamentales étant toujours très-pénible, nous ne nous arrêterons pas à expliquer les méthodes propres à ce but; mais nous terminerons cet abrégé des propriétés principales des unités complexes en démontrant qu'il y a toujours une infinité de systèmes différents d'unités fondamentales, et en faisant voir le rapport qui existe entre eux.

\NFolio{K39}{401}Pour cela, nous prenons les \(\mu-1\) unités
\[E_1(\alpha), \quad E_2(\alpha), \quad E_3(\alpha),\ldots, \quad E_{\mu-1}(\alpha),\]
qui s'expriment par les unités fondamentales
\[\varepsilon_1(\alpha), \quad \varepsilon_2(\alpha),\ldots, \quad \varepsilon_{\mu-1}(\alpha),\]
comme il suit:
\[\begin{aligned} E_1(\alpha)&=\varepsilon_1(\alpha)^{r_1^1}.\varepsilon_2(\alpha)^{r_2^1}\ldots\varepsilon_{\mu-1}(\alpha)^{r_{\mu-1}^1}, \\ E_2(\alpha)&=\varepsilon_1(\alpha)^{r_1^2}.\varepsilon_2(\alpha)^{r_2^2}\ldots\varepsilon_{\mu-1}(\alpha)^{r_{\mu-1}^2}, \\ \hdotsfor{2} \\ E_{\mu-1}(\alpha)&=\varepsilon_1(\alpha)^{r_1^{\mu-1}}.\varepsilon_2(\alpha)^{r_2^{\mu-1}}\ldots\varepsilon_{\mu-1}(\alpha)^{r_{\mu-1}^{\mu-1}}, \end{aligned}\]
où tous les exposants \(r_k^h\) sont entiers. En prenant les logarithmes, on a
\[\begin{aligned} lE_1(\alpha)&=r_1^1l\varepsilon_1(\alpha)+r_2^1l\varepsilon_2(\alpha)+\ldots+r_{\mu-1}^1l\varepsilon_{\mu-1}(\alpha), \\ lE_2(\alpha)&=r_1^2l\varepsilon_1(\alpha)+r_2^2l\varepsilon_2(\alpha)+\ldots+r_{\mu-1}^2l\varepsilon_{\mu-1}(\alpha), \\ \hdotsfor{2} \\ lE_{\mu-1}(\alpha)&=r_1^{\mu-1}l\varepsilon_1(\alpha)+r_2^{\mu-1}l\varepsilon_2(\alpha)+\ldots+r_{\mu-1}^{\mu-1}l\varepsilon_{\mu-1}(\alpha). \end{aligned}\]
Donc, en désignant, comme ci-dessus, par \(R\) le déterminant des entiers \(r_1^1\), \(r_2^1\), etc., par \(\Delta\) le déterminant du système des unités fondamentales
\[\varepsilon_1(\alpha), \quad \varepsilon_2(\alpha),\ldots, \quad \varepsilon_{\mu-1}(\alpha),\]
et, de plus, par \(\Delta_1\) le déterminant analogue des logarithmes du système \(E_1(\alpha)\), \(E_2(\alpha)\), etc., on aura, par la même raison que ci-dessus,
\[\Delta_1=R\Delta.\]
Ainsi, toutes les fois que le déterminant \(R\) est égal à l'unité, on aura
\[\Delta_1=\Delta,\]
et, par conséquent, le système des unités
\[E_1(\alpha), \quad E_2(\alpha),\ldots, \quad E_{\mu-1}(\alpha)\] \NFolio{K39}{402}sera un système fondamental. Ainsi, d'un seul système fondamental on déduira l'infinité de tous les autres sans exception.

En observant que le déterminant \(R\) est un nombre entier, on voit aussi que le quotient qu'on obtient en divisant le déterminant d'un système indépendant quelconque par le déterminant du système fondamental est un nombre entier.

\Head{\SecMark{16-sIII}{§ III. Des périodes des racines de l’équation 1+α+α\string^2+…+α\string^λ-1=0 et de leur correspondance avec les racines de congruences analogues}§ III.\NL Des périodes des racines de l'équation \(1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0\) et de leur correspondance avec les racines de congruences analogues.}
Après avoir traité le cas où la norme d'un nombre complexe est égale à l'unité, nous passons à la discussion générale des nombres complexes dont les normes sont des entiers quelconques. Mais pour aborder la question dans toute la généralité qu'elle exige, nous ne nous bornerons pas au cas où les nombres complexes sont composés des simples racines de l'équation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0,\]
mais nous admettrons aussi qu'ils contiennent les périodes de ces racines. Au premier aspect, les nombres complexes composés des périodes paraissent être moins généraux que ceux qui contiennent les simples racines; mais, en considérant que les périodes qui ne consistent qu'en un seul terme sont les simples racines, on voit que la discussion des nombres complexes composés des périodes embrassera tous les nombres complexes, tels que nous les avons proposés au commencement.

Nous commençons par exposer les principes du calcul des périodes dont nous ferons usage dans la suite de ce Mémoire. Soient \(e\) et \(f\) deux facteurs du nombre \(\lambda-1\), en sorte qu'on ait
\[\lambda-1=e.f;\]
soit, comme ci-dessus, \(\gamma\) une racine primitive de la congruence
\[\gamma^{\lambda-1}\equiv 1 \Mod{\lambda}.\] \NFolio{K39}{403}Cela posé, les racines imaginaires de l'équation
\[\alpha^{\lambda}=1\]
pourront être rangées en \(e\) périodes à \(f\) termes, comme il suit:
\[\begin{aligned} \eta&=\alpha+\alpha^{\gamma^{e}}+\alpha^{\gamma^{2e}}+\ldots+\alpha^{\gamma^{(f-1)e}}, \\ \eta_1&=\alpha^{\gamma}+\alpha^{\gamma^{e+1}}+\alpha^{\gamma^{2e+1}}+\ldots+\alpha^{\gamma^{(f-1)e+1}}, \\ \eta_2&=\alpha^{\gamma^{2}}+\alpha^{\gamma^{e+2}}+\alpha^{\gamma^{2e+2}}+\ldots+\alpha^{\gamma^{(f-1)e+2}}, \\ \hdotsfor{2} \\ \eta_{e-1}&=\alpha^{\gamma^{e-1}}+\alpha^{\gamma^{2e-1}}+\alpha^{\gamma^{3e-1}}+\ldots+\alpha^{\gamma^{fe-1}}. \end{aligned}\]
Ces périodes forment un cycle tel, qu'en continuant la série
\[\eta, \quad \eta_1, \quad \eta_2,\Sic{317} \quad \eta_{e-1},\]
on aura
\[\eta_e=\eta, \quad \eta_{e+1}=\eta_1,\]
et généralement
\[\eta_{ke+h}=\eta_h.\]
Le changement de \(\alpha\) en \(\alpha^{\gamma^{k}}\) ne changera pas l'ordre cyclique des périodes, car au lieu de la suite
\[\eta, \quad \eta_1, \quad \eta_2,\ldots, \quad \eta_{e-1},\]
on aura respectivement
\[\eta_k, \quad \eta_{k+1}, \quad \eta_{k+2},\ldots, \quad \eta_{k-1}.\]

La somme de toutes les périodes étant la même que la somme de toutes les racines de l'équation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0\]
est égale à l'unité négative
\[\eta+\eta_1+\eta_2+\ldots+\eta_{e-1}=-1.\]

Le produit de deux périodes est toujours une fonction linéaire de toutes les périodes du même rang. En exécutant la multiplication des \NFolio{K39}{404}deux périodes \(\eta\) et \(\eta_k\), on trouve
\[\eta\eta_k=n^{k}f+m^{k}\eta+m_1^{k}\eta_1+m_2^{k}\eta_2+\ldots+m_{e-1}^{k}\eta_{e-1}.\]
En changeant les périodes \(\eta\) en \(\eta_r\), \(\eta_1\) en \(\eta_{r+1}\), \(\eta_2\) en \(\eta_{r+2}\), etc., on a aussi
\[\eta_r\eta_{r+k}=n^{k}f+m^{k}\eta_r+m_1^{k}\eta_{r+1}+m_2^{k}\eta_{r+2}+\ldots+m_{e-1}^{k}\eta_{r-1},\]
et, en faisant
\[k=0, 1, 2,\ldots, e-1,\]
on a le système d'équations
\[\EqKey{or-eq-543-A}\left\{\begin{aligned} \eta^{2}&=nf+m\eta+m_1\eta_1+m_2\eta_2+\ldots+m_{e-1}\eta_{e-1}, \\ \eta\eta_1&=n^{1}f+m^{1}\eta+m_1^{1}\eta_1+m_2^{1}\eta_2+\ldots+m_{e-1}^{1}\eta_{e-1}, \\ \eta\eta_2&=n^{2}f+m^{2}\eta+m_1^{2}\eta_1+m_2^{2}\eta_2+\ldots+m_{e-1}^{2}\eta_{e-1}, \\ \hdotsfor{2} \\ \eta\eta_{e-1}&=n^{e-1}f+m^{e-1}\eta+m_1^{e-1}\eta_1+m_2^{e-1}\eta_2+\ldots+m_{e-1}^{e-1}\eta_{e-1}. \end{aligned}\right. \tag{A}\]
Dans ces équations fondamentales pour le calcul des périodes, les coefficients \(n^{k}\) sont toujours égaux à zéro, excepté: 1° pour \(f\) pair et \(k=0\); 2° pour \(f\) impair et \(k=\frac{1}{2}e\); on a pour ces deux cas \(n^{k}=1\). Les autres coefficients \(m_h^{k}\) sont des nombres entiers, tels que \(m_h^{k}\) sera égal au nombre des valeurs positives et moindres que \(f\) (zéro y compris) de \(x\) et \(y\) qui satisfont à la conguence\Sic{318}
\[\gamma^{k+xe}+1\equiv\gamma^{h+ye} \Mod{\lambda}.\]
En regardant les simples racines \(\alpha\), \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), etc., dont chaque période contient un nombre \(f\), on voit que le produit de deux périodes en contiendra \(f^{2}\), et de là il est aisé de conclure qu'on aura toujours
\[n^{k}+m^{k}+m_1^{k}+m_2^{k}+\ldots+m_{e-1}^{k}=f.\]
Si, dans la formule qui donne le produit des deux périodes \(\eta_r\), \(\eta_{r+k}\), on fait successivement
\[r=0, 1, 2,\ldots, e-1.\] \NFolio{K39}{405}et qu'on ajoute, on trouve
\[\begin{aligned} &\eta\eta_k+\eta_1\eta_{k+1}+\eta_2\eta_{k+2}+\ldots+\eta_{e-1}\eta_{k-1} \\ &=n^{k}ef-m^{k}-m_1^{k}-m_2^{k}-\ldots-m_{e-1}^{k}, \end{aligned}\]
et de là
\[\eta\eta_k+\eta_1\eta_{k+1}+\eta_2\eta_{k+2}+\ldots+\eta_{e-1}\eta_{k-1}=n^{k}\lambda-f.\]
Donc, d'après la valeur donnée de \(n^{k}\), cette somme est égale à \(-f\), excepté les cas: 1° \(f\) pair et \(k=0\); 2° \(f\) impair et \(k=\frac{1}{2}e\), où cette somme est égale à \(\lambda-f\).

En multipliant l'expression donnée du produit de deux périodes \(\eta_r\), \(\eta_{r+k}\) par \(\eta_{r+h}\), prenant ensuite
\[r=0, 1, 2,\ldots, e-1,\]
ajoutant et réduisant à l'aide des formules données ci-dessus, on trouve
\[\begin{aligned} &\eta\eta_k\eta_h+\eta_1\eta_{k+1}\eta_{h+1}+\eta_2\eta_{k+2}\eta_{h+2}+\ldots+\eta_{e-1}\eta_{k-1}\eta_{h-1} \\ &=-f^{2}+\lambda m_h^{k}, \end{aligned}\]
si \(f\) est un nombre pair;
\[\begin{aligned} &\eta\eta_k\eta_h+\eta_1\eta_{k+1}\eta_{h+1}+\eta_2\eta_{k+2}\eta_{h+2}+\ldots+\eta_{e-1}\eta_{k-1}\eta_{h-1} \\ &=-f^{2}+\lambda m_{h+\frac{1}{2}e}^{k}, \end{aligned}\]
si \(f\) est un nombre impair.

Parce que, dans ces formules, les lettres \(k\) et \(h\) peuvent être échangées entre elles, on en tire cette propriété remarquable des coefficients du système des équations \Go{or-eq-543-A}{(A)},
\[m_h^{k}=m_k^{h},\]
si \(f\) est pair;
\[m_{h+\frac{1}{2}e}^{k}=m_{k+\frac{1}{2}e}^{h},\]
si \(f\) est impair.

Une autre relation du même genre provient de l'expression du produit \(\eta_r\eta_{r+k}\), en y changeant \(k\) en \(e-k\) et \(r\) en \(r+k\), et comparant avec l'expression primitive, on trouve
\[m_h^{k}=m_{h-k}^{e-k}.\]

\NFolio{K39}{406}Dans le système des équations \Go{or-eq-543-A}{(A)} on peut considérer comme inconnues les \(e\) périodes, et ces équations suffiront toujours pour les trouver complétement. En effet, l'élimination des périodes
\[\eta_1, \quad \eta_2, \quad \eta_3,\ldots, \quad \eta_{e-1}\]
donnera une équation du degré \(e\) à coefficients entiers pour déterminer la première période \(\eta\), et puisque, évidemment, toute période peut être regardée comme première, cette équation aura nécessairement comme racines toutes les \(e\) périodes
\[\eta, \quad \eta_1, \quad \eta_2,\ldots, \quad \eta_{e-1}.\]
On aura ainsi l'équation
\[y^{e}-A_1y^{e-1}+A_2y^{e-2}-A_3y^{e-3}+\ldots\pm A_e=0,\]
dont les racines sont toutes les \(e\) périodes et dont les coefficients \(A_1\), \(A_2\), \(\ldots\), \(A_e\) sont des nombres entiers. De plus, si dans le système \Go{or-eq-543-A}{(A)} on prend la première période \(\eta\) comme connue et les autres comme inconnues, toutes ces équations ne sont que linéaires par rapport aux inconnues \(\eta_1\), \(\eta_2\), \(\ldots\), \(\eta_{e-1}\); et de là, en résolvant ces équations, après avoir rejeté une quelconque d'entre elles comme snperflue\Sic{319}, on trouvera les périodes \(\eta_1\), \(\eta_2\), \(\ldots\), \(\eta_{e-1}\) exprimées rationnellement par la première \(\eta\). Le résultat de la résolution des équations \Go{or-eq-543-A}{(A)} pourra toujours être réduit à la forme
\[D\eta_k=B+B_1\eta+B_2\eta^{2}+B_3\eta^{3}+\ldots+B_{e-1}\eta^{e-1},\]
où \(B\), \(B_1\), \(B_2\), \(\ldots\), \(B_{e-1}\) et \(D\) sont entiers.

Nous ajoutons encore le théorème important, que toute fonction rationnelle et entière des périodes peut être représentée comme fonction \emph{linéaire} de ces périodes. En effet, au moyen des équations \Go{or-eq-543-A}{(A)} on a le produit de deux périodes quelconques exprimé comme fonction linéaire de toutes les périodes; il suit de là qu'en répétant cette réduction, on parviendra à réduire à la forme linéaire les produits de plusieurs périodes, et, par conséquent aussi, toute fonction entière et rationnelle des périodes. De plus, il est aisé de démontrer qu'une telle fonction ne peut être ramenée à la forme
\[a\eta+a_1\eta_1+a_2\eta_2+\ldots+a_{e-1}\eta_{e-1}\] \NFolio{K39}{407}que d'une seule manière; car, si l'on avait aussi
\[b\eta+b_1\eta_1+b_2\eta_2+\ldots+b_{e-1}\eta_{e-1}\]
égal à la même fonction rationnelle, il s'ensuivrait
\[a\eta+a_1\eta_1+\ldots+a_{e-1}\eta_{e-1}=b\eta+b_1\eta_1+\ldots+b_{e-1}\eta_{e-1},\]
et de là
\[(a-b)\eta+(a_1-b_1)\eta_1+\ldots+(a_{e-1}-b_{e-1})\eta_{e-1}=0,\]
en exprimant les périodes par les racines de l'équation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0,\]
et divisant par \(\alpha\), on aurait une équation à coefficients entiers du degré \(\lambda-2\) dont la racine serait \(\alpha\), ce qu'on sait être impossible.

Une propriété très-importante de toutes les équations rationnelles entre les périodes
\[\eta, \quad \eta_1, \quad \eta_2,\ldots, \quad \eta_{e-1},\]
c'est de donner toujours des solutions réelles lorsqu'on les envisage comme congruences pour une certaine classe de modules, en sorte qu'à chaque période corresponde un certain nombre entier. Cette correspondance intime entre les périodes comme racines des équations proposées et les racines des congruences analogues nous servira de base pour la recherche des facteurs, et surtout des facteurs premiers des nombres complexes; c'est pour cette raison que nous en donnerons ici les développements nécessaires.

D'abord nous expliquerons une amplification de la définition des congruences dont nous ferons usage dans la suite de ce Mémoire, qui consiste en ce que nous y admettons aussi les périodes
\[\eta, \quad \eta_1, \quad \eta_2,\ldots, \quad \eta_{e-1}.\]
Le sens de telles congruences est fixé comme il suit:

\emph{Deux fonctions rationnelles et entières des périodes à coefficients entiers sont censées congrues par rapport à un module entier donné si, dans leur différence réduite à la forme linéaire}
\[a\eta+a_1\eta_1+\ldots+a_{e-1}\eta_{e-1},\]
\emph{tous les coefficients \(a\), \(a_1\), \(a_2\), \(\ldots\), \(a_{e-1}\) sont divisibles par le module.}

\NFolio{K39}{408}Une congruence contenant les périodes à \(f\) termes équivaut donc toujours à \(e\) congruences pour des nombres entiers, qui sont complétement déterminées parce qu'une fonction rationnelle et entière des périodes n'est réductible à cette forme linéaire que d'une seule manière. Selon cette définition, on pourra opérer sur les congruences qui contiennent les périodes de la même manière que sur les congruences ordinaires.

Cela posé, nous partons de la proposition connue que, dans le produit développé de \(q\) facteurs,
\[z(z-1)(z-2)\ldots(z-q+1)=z^{q}-b_1z^{q-1}+b_2z^{q-2}-\ldots+b_{q-1}z,\]
où \(q\) est un nombre premier, tous les coefficients \(b_1\), \(b_2\), \(b_3\), \(\ldots\), \(b_{q-2}\) sont divisibles par \(q\), excepté le dernier \(b_{q-1}\) qui donne le reste \(-1\). En posant donc
\[z=y-\eta_k,\]
où \(y\) est un nombre entier, et négligeant les termes divisibles par le module \(q\), on aura la congruence
\[\begin{aligned} &(y-\eta_k)(y-1-\eta_k)(y-2-\eta_k)\ldots(y-q+1-\eta_k) \\ &\quad \equiv(y-\eta_k)^{q}-(y-\eta_k) \Mod{q}. \end{aligned}\]
Observons aussi que, dans le développement de la puissance du binôme \((y-\eta_k)^{q}\), \(q\) étant un nombre premier, tous les termes sont divisibles par \(q\), excepté le premier et le dernier, d'où
\[(y-\eta_k)^{q}\equiv y^{q}-\eta_k^{q} \Mod{q}.\]
De même, en élevant le polynôme
\[\eta_k=\alpha^{\gamma^{k}}+\alpha^{\gamma^{k+e}}+\alpha^{\gamma^{k+2e}}+\ldots+\alpha^{\gamma^{k+(f-1)e}}\]
à la puissance \(q\), et rejetant tous les termes divisibles par \(q\), on aura
\[\eta_k^{q}\equiv\alpha^{\gamma q^{k}}+\alpha^{\gamma q^{k+e}}+\alpha^{\gamma q^{k+2e}}+\ldots+\alpha^{\gamma q^{k+(f-1)e}}\Sic{320} \Mod{q};\]
et de là, en posant \(q\equiv\gamma^{r} \Mod{\lambda}\),
\[\eta_k^{q}\equiv\eta_{k+r} \Mod{q}.\] \NFolio{K39}{409}Enfin on a, en vertu du théorème de Fermat,
\[y^{q}\equiv y \Mod{q},\]
d'où
\[\begin{aligned} &(y-\eta_e\Sic{321})(y-1-\eta_k)(y-2-\eta_k)\ldots(y-q+1-\eta_k) \\ &\quad \equiv\eta_k-\eta_{k+r} \Mod{q}. \end{aligned}\]
Supposons maintenant que \(r\) soit un multiple de \(e\), en sorte qu'on ait
\[q\equiv\gamma^{re} \Mod{\lambda},\]
ou, ce qui revient au même,
\[q^{f}\equiv 1 \Mod{\lambda};\]
alors, le second membre de la congruence se réduisant à zéro, on a
\[(y-\eta_k)(y-1-\eta_k)(y-2-\eta_k)\ldots(y-q+1-\eta_k)\equiv 0 \Mod{q}.\]
En multipliant les \(e\) congruences contenues dans celle-ci pour les valeurs de
\[k=0, 1, 2,\ldots, e-1,\]
et en désignant, pour abréger, par \(\varphi(y)\) le produit
\[(y-\eta)(y-\eta_1)(y-\eta_2)\ldots(y-\eta_{e-1}),\]
on aura cette congruence pour le module \(q^{e}\),
\[\varphi(y)\varphi(y-1)\varphi(y-2)\ldots\varphi(y-q+1)\equiv 0 \Mod{q^{e}}.\]
On en conclut aisément que la congruence
\[\varphi(y)\equiv 0 \Mod{q}\]
aura toujours \(e\) racines réelles; en observant encore que le produit désigné par \(\varphi(y)\) est exactement le premier membre de l'équation
\[y^{e}-A_1y^{e-1}+A_2y^{e-2}-\ldots\pm A_e=0,\]
dont les racines sont les \(e\) périodes, on aura ce résultat:

\emph{L'équation du degré \(e\), dont les racines sont les périodes à \(f\) termes, prise pour congruence par rapport à un module \(q\), nombre premier, qui} \NFolio{K39}{410}\emph{satisfait à la condition}
\[q^{f}\equiv 1 \Mod{\lambda},\]
\emph{a toujours \(e\) racines réelles.}

Cela étant, nous établissons ce système de congruences parfaitement analogues au système des équations \Go{or-eq-543-A}{(A)}:
\[\EqKey{or-eq-555-B}\left\{\begin{aligned} uu&\equiv nf+mu+m_1u_1+\ldots+m_{e-1}u_{e-1} \\ uu_1&\equiv n^{1}f+m^{1}u+m_1^{1}u_1+\ldots+m_{e-1}^{1}u_{e-1} \\ uu_2&\equiv n^{2}f+m^{2}u+m_1^{2}u_1+\ldots+m_{e-1}^{2}u_{e-1} \\ \hdotsfor{2} \\ uu_{e-1}&\equiv n^{e-1}f+m^{e-1}u+m_1^{e-1}u\Sic{322}+\ldots+m_{e-1}^{e-1}u_{e-1} \end{aligned}\right\} \Mod{q}, \tag{B}\]
où le module \(q\) soit un nombre premier, tel qu'on ait
\[q^{f}\equiv 1 \Mod{\lambda}.\]
L'élimination des \(e-1\) des inconnus
\[u, \quad u_1, \quad u_2,\ldots, \quad u_{e-1}\]
donne nécessairement une congruence du degré \(e\) qui sera parfaitement conforme à l'équation dont les \(e\) racines sont les périodes, savoir,
\[y^{e}-A_1y^{e-1}+A_2y^{e-2}-\ldots\pm A_e\equiv 0 \Mod{q},\]
et, puisque cette congruence a toutes ses racines réelles, on en tirera les valeurs réelles des inconnus
\[u, \quad u_1, \quad u_2,\ldots, \quad u_{e-1}.\]
Ainsi, le système des congruences \Go{or-eq-555-B}{(B)} est toujours résoluble par des nombres entiers réels. Observons aussi que, pour le premier des inconnus \(u\), on peut choisir une quelconque des racines de cette congruence; mais celle-ci une fois déterminée, on ne pourra plus choisir arbitrairement la seconde, la troisième et les autres, puisque l'ordre de ces racines dépend des congruences \Go{or-eq-555-B}{(B)}.

La conformité des équations \Go{or-eq-543-A}{(A)} avec les congruences \Go{or-eq-555-B}{(B)} nous conduit à la conclusion, que toutes les réductions et transformations \NFolio{K39}{411}des fonctions entières des périodes qu'on peut effectuer au moyen des équations \Go{or-eq-543-A}{(A)}, seront absolument les mêmes pour les nombres entiers qu'on obtient en remplaçant les périodes
\[\eta, \quad \eta_1, \quad \eta_2,\ldots, \quad \eta_{e-1}\]
par les nombres
\[u, \quad u_1, \quad u_2,\ldots, \quad u_{e-1},\]
et, puisque toutes les équations rationnelles et entières entre les périodes se réduisent à des identités simples, il en sera toujours de même des congruences analogues. Nous avons donc le théorème suivant:

\emph{Toute équation qui ne contient que des fonctions rationnelles et entières des périodes donne immédiatement une congruence quand on y remplace les périodes par les nombres entiers correspondants qui satisfont aux congruences} \Go{or-eq-555-B}{(B)}.

Par exemple, des équations données ci-dessus on tire les congruences
\[u+u_1+u_2+\ldots+u_{e+1}\Sic{323}\equiv -1 \Mod{q},\]
et
\[uu_k+u_1u_{k+1}+u_2u_{k+2}+\ldots+u_{e-1}u_{k-1}\equiv -f, \Mod{q},\]
excepté les cas où \(f\) est pair et \(k=0\), ou bien pour \(f\) impair et \(k=\frac{1}{2}e\), où cette somme est congrue à \(\lambda-f\).

\Head{\SecMark{16-sIV}{§ IV. Des facteurs premiers de la norme d’un nombre complexe quelconque}§ IV.\NL Des facteurs premiers de la norme d'un nombre complexe quelconque.}
Une fonction rationnelle et entière des périodes à coefficients entiers, c'est-à-dire un nombre complexe contenant les périodes, peut être considéré comme fonction d'une seule période, par exemple de la première \(\eta\), et, pour cette raison, nous la désignerons simplement par \(F(\eta)\). De même, le nombre entier qui en résulte si l'on remplace les périodes
\[\eta, \quad \eta_1, \quad \eta_2,\ldots, \quad \eta_{e-1}\]
par les racines de congruences analogues
\[u, \quad u_1, \quad u_2,\ldots, \quad u_{e-1},\] \NFolio{K39}{412}sera désigné par \(F(u)\), ou, si l'on prend les périodes
\[\eta, \quad \eta_1, \quad \eta_2,\ldots, \quad \eta_{e-1}\]
respectivement correspondantes aux racines des congruences
\[u_r, \quad u_{r+1}, \quad u_{r+2},\ldots, \quad u_{r-1},\]
le nombre entier correspondant à \(F(\eta)\) sera désigné par \(F(u_r)\).

Pour qu'un nombre complexe \(F(\eta)\), contenant les périodes seules, soit divisible par un entier non complexe \(q\), il est nécessaire et il suffit que, dans la forme linéaire de ce nombre
\[F(\eta)=a\eta+a_1\eta_1+a_2\eta_2+\ldots+a_{e-1}\eta_{e-1},\]
tous les coefficients \(a\), \(a_1\), \(a_2\), \(\ldots\), \(a_{e-1}\) aient le facteur commun \(q\). Mais cette méthode de trouver les facteurs entiers non complexes des nombres complexes n'est pas bien applicable au cas d'un nombre complexe donné comme produit de plusieurs facteurs dont la multiplication effective serait très-pénible. Pour ce but, nous ferous\Sic{324} usage de ce théorème:

\emph{Si une fonction entière rationnelle des périodes à coefficients entiers est divisible par le facteur premier non complexe \(q\), qui satisfait à la congruence}
\[q^{f}\equiv 1 \Mod{\lambda},\]
\emph{tous les nombres entiers qu'on déduit de ce nombre complexe en remplaçant les périodes par des racines de congruences analogues, seront divisibles par \(q\). Réciproquement, si tous ces \(e\) nombres entiers sont divisibles par \(q\), la fonction des périodes dont ils dérivent le sera aussi.}

Au moyen des signes adoptés, ce théorème s'exprime de la manière suivante:

\emph{Si l'on a}
\[F(\eta)\equiv 0 \Mod{q},\]
\emph{où \(q\) satisfait à la congruence}
\[q^{f}\equiv 1 \Mod{\lambda},\]
\emph{il s'ensuit}
\[F(u)\equiv 0, \quad F(u_1)\equiv 0, \quad F(u_2)\equiv 0,\ldots, \quad F(u_{e-1})\equiv 0 \Mod{q};\] \NFolio{K39}{413}\emph{et, réciproquement, si}
\[F(u)\equiv 0, \quad F(u_1)\equiv 0,\ldots, \quad F(u_{e-1})\equiv 0 \Mod{q},\]
\emph{il s'ensuit}
\[F(\eta)\equiv 0 \Mod{q}.\]

En effet, supposons \(F(\eta)\) réduit à la forme linéaire
\[F(\eta)=a\eta+a_1\eta_1+a_2\eta_2+\ldots+a_{e-1}\eta_{e-1}\]
en changeant le terme initial des périodes, nous aurons en même temps
\[\begin{aligned} F(\eta_1)&=a\eta_1+a_1\eta_2+a_2\eta_3+\ldots+a_{e-1}\eta, \\ F(\eta_2)&=a\eta_2+a_1\eta_3+a_2\eta_4+\ldots+a_{e-1}\eta_1, \\ \hdotsfor{2} \\ F(\eta_{e-1})&=a\eta_{e-1}+a_1\eta+a_2\eta_1+\ldots+a_{e-1}\eta_{e-2}. \end{aligned}\]
La résolution de ces \(e\) équations, linéaires par rapport aux coefficients, donne sans difficulté
\[\lambda a_k=(\eta_k-f)F(\eta)+(\eta_{k+1}-f)F(\eta_1)+\ldots+(\eta_{k-1}-f)F(\eta_{e-1}),\]
si \(f\) est pair, et
\[\lambda a_{k+\frac{e}{2}}=(\eta_k-f)F(\eta)+(\eta_{k+1}-f)F(\eta_1)+\ldots+(\eta_{k-1}-f)F(\eta_{e-1}),\]
si \(f\) est impair.

Maintenant, si l'on remplace les périodes par les racines des congruences, on a
\[F(u_r)\equiv au_r+a_1u_{r+1}+a_2u_{r+2}+\ldots+a_{e-1}u_{r-1} \Mod{q},\]
et puisque, \(F(\eta)\) étant divisible par \(q\), il en sera de même des coefficients \(a\), \(a_1\), \(a_2\), \(\ldots\), \(a_{e-1}\), on en conclut que le nombre \(F(u_r)\) sera divisible par \(q\) pour toutes les valeurs
\[r=0, 1, 2,\ldots, e-1.\]
De même, on a
\[\begin{aligned} \lambda a_k&\equiv(u_k-f)F(u)+(u_{k+1}-f)F(u_1)+\ldots \\ &\quad +(u_{k-1}-f)F(u_{e-1}) \Mod{\lambda}\Sic{325}, \end{aligned}\] \NFolio{K39}{414}si \(f\) est pair, et la même expression est congrue à \(\lambda a_{k+\frac{e}{2}}\) si \(f\) est impair; donc, si l'on a
\[F(u)\equiv 0, \quad F(u_1)\equiv 0,\ldots, \quad F(u_{e-1})\equiv 0 \Mod{q},\]
on aura aussi
\[a_k\equiv 0 \quad (\text{mod }q),\]
pour toutes les valeurs de
\[k=0, 1, 2,\ldots, e-1,\]
et, par conséquent,
\[F(\eta)\equiv 0 \Mod{q},\]
ce qu'il fallait démontrer.

La norme d'un nombre complexe \(F(\eta)\) qui ne contient pas les simples racines \(\alpha\), \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), etc., mais seulement les périodes à \(f\) termes de ces racines, prise par rapport aux périodes, sera le produit des \(e\) facteurs
\[F(\eta), \quad F(\eta_1), \quad F(\eta_2),\ldots, \quad F(\eta_{e-1}),\]
qui est toujours un nombre entier. La norme du même nombre \(F(\eta)\), prise par rapport aux diverses valeurs de la racine \(\alpha\), contenue dans les périodes, sera composée de \(\lambda-1=e.f\) facteurs, dont \(f\) à \(f\) seront égaux; elle sera donc la \(f^{\text{ième}}\) puissance de la norme, prise par rapport aux périodes. Nous ne craignons point d'embarras en désignant la norme, prise par rapport aux périodes, par la lettre \(N\), de même que la norme, prise par rapport aux racines de l'équation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0.\]
Donc, en mettant
\[NF(\eta)=F(\eta).F(\eta_1).F(\eta_2)\ldots F(\eta_{e-1}),\]
et en substituant aux périodes les racines des congruences, nous avons
\[NF(\eta)\equiv F(u).F(u_1).F(u_2)\ldots F(u_{e-1}) \Mod{q}.\]
Cette congruence donne immédiatement le théorème suivant:

\emph{Si la norme d'un nombre complexe \(F(\eta)\), composé des périodes} \NFolio{K39}{415}\emph{seules, est divisible par \(q\), un des nombres}
\[F(u), \quad F(u_1), \quad F(u_2),\ldots, \quad F(u_{e-1})\]
\emph{sera de même divisible par \(q\); et réciproquement, si l'un de ces nombres est divisible par \(q\), \(q\) sera nécessairement facteur de la norme.}

Nous allons maintenant discuter les conditions nécessaires pour que la norme d'un nombre complexe quelconque, composé des racines de l'équation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0,\]
ait un facteur premier donné. Quant au nombre \(\lambda\), nous avons trouvé cette condition dans le § \(\text{I}^{\text{er}}\) de ce Mémoire, savoir, que la somme des coefficients d'un nombre complexe doit être divisible par \(\lambda\) pour que la norme ait le facteur \(\lambda\), et réciproquement. Tous les autres nombres premiers peuvent être rangés selon les exposants auxquels ils appartiennent pour le module \(\lambda\) (\emph{voyez} M. Gauss, \emph{Disquisitiones arithmeticæ}, § LII), et cette classification convient parfaitement aux divers diviseurs de la norme dont les caractères sont intimement liés aux plus petits exposants de ses puissances qui sont congrues à l'unité pour le module \(\lambda\). Nous supposons donc, comme ci-dessus, que \(q\) soit un nombre premier tel que
\[q^{f}\equiv 1 \Mod{\lambda};\]
mais, désormais, nous ajoutons la condition que \(q\) appartienne à l'exposant \(f\), en sorte qu'aucune puissance de \(q\) inférieure à la \(f^{\text{ième}}\) ne soit congrue à l'unité. La puissance d'une racine primitive \(\gamma\), congrue à un nombre \(q\) qui appartient à l'exposant \(f\), sera
\[q\equiv\gamma^{re} \Mod{\lambda},\]
où \(r\) n'a aucun facteur commun avec \(f\); car, si l'on prend
\[q\equiv\gamma^{k},\]
la condition
\[q^{f}\equiv 1\]
donne
\[\gamma^{kf}\equiv 1;\]
il suit de là
\[kf\equiv 0 \Mod{\lambda-1},\] \NFolio{K39}{416}et puisque
\[\lambda-1=ef,\]
on a
\[k\equiv 0 \Mod{e},\]
ou
\[k=re\]
et
\[q\equiv\gamma^{re} \Mod{\lambda}.\]
On voit aussi qu'à cause de la condition que \(q\) \emph{appartienne} à l'exposant \(f\), le nombre \(r\) doit être premier à \(f\); car, si \(r\) et \(f\) avaient un facteur commun \(n\), on pourrait poser
\[r=nr' \text{ et } f=nf',\]
on aurait ainsi
\[q^{f'}\equiv\gamma^{nr'ef'}\equiv\gamma^{r'(\lambda-1)}\equiv 1 \Mod{\lambda},\]
et la puissance \(q^{f'}\), inférieure à \(q^{f}\), serait congrue à l'unité, ce qui est contre l'hypothèse.

Cela posé, nous élevons le nombre complexe
\[f(\alpha)=a+a_1\alpha+a_2\alpha^{2}+a_3\alpha^{3}+\ldots+a_{\lambda-2}\alpha^{\lambda-2}\]
à la puissance \(q\). En rejetant tous les termes divisibles par \(q\), nous aurons
\[f(\alpha)^{q}\equiv a^{q}+a_1^{q}\alpha^{q}+a_2^{q}\alpha^{2q}+\ldots+a_{\lambda-2}^{q}\alpha^{(\lambda-2)q} \Mod{q}.\]
Donc, en observant que
\[a_k^{q}\equiv a_k \Mod{q},\]
on a la congruence
\[f(\alpha)^{q}\equiv f(\alpha^{q}) \Mod{q},\]
et, en répétant la même opération, on a plus généralement
\[f(\alpha)^{q^{h}}\equiv f(\alpha^{q^{h}}) \Mod{q}.\]
Mettant à présent
\[h=0, 1, 2,\ldots, f-1,\]
et multipliant toutes ces congruences, on a
\[f(\alpha)^{1+q+q^{2}+\ldots+q^{f-1}}\equiv f(\alpha)f(\alpha^{q})f(\alpha^{q^{2}})\ldots f(\alpha^{q^{f-1}}) \Mod{q},\] \NFolio{K39}{417}et, en prenant
\[q\equiv\gamma^{re} \Mod{\lambda},\]
et changeant \(\alpha\) en \(\alpha^{\gamma^{m}}\), cette congruence devient
\[f\left(\alpha^{\gamma^{m}}\right)^{1+q+q^{2}+\ldots+q^{f-1}}\equiv f\left(\alpha^{\gamma^{m}}\right).f\left(\alpha^{\gamma^{m+re}}\right).f\left(\alpha^{\gamma^{m+2re}}\right)\ldots f\left(\alpha^{\gamma^{m+(f-1)re}}\right).\]
Prenons maintenant, pour \(m\), \(e\) valeurs incongrues par rapport au module \(e\), et multiplions ces \(e\) congruences; nous aurons
\[\left[\prod f\left(\alpha^{\gamma^{m}}\right)\right]^{1+q+q^{2}+\ldots+q^{f-1}}\equiv Nf(\alpha) \Mod{q},\]
où le signe du produit \(\prod\) s'étend à toutes les valeurs du nombre \(m\) qui sont incongrues par rapport au module \(e\). D'où, en supposant \(Nf(\alpha)\) divisible par \(q\),
\[\left[\prod f\left(\alpha^{\gamma^{m}}\right)\right]^{1+q+q^{2}+\ldots+q^{f-1}}\equiv 0 \Mod{q}.\]
En élevant à la puissance \(q-1\), multipliant par \(\prod f\left(\alpha^{\gamma^{m}}\right)\) et observant que, pour tout nombre complexe, l'on a
\[\varphi(\alpha)^{q^{f}}\equiv\varphi(\alpha) \Mod{q},\]
on obtient enfin
\[\prod f\left(\alpha^{\gamma^{m}}\right)\equiv 0 \Mod{q},\]
et de là le théorème suivant:

\emph{Si la norme d'un nombre complexe \(f(\alpha)\) est divisible par \(q\) (nombre premier qui appartient à l'exposant \(f\)), il faut que le produit de \(e\) à \(e\) des \(\lambda-1\) nombres conjugués représentés par \(f\left(\alpha^{\gamma^{m}}\right)\), pour lesquels \(m\) n'ait que des valeurs incongrues par rapport au module \(e\), soit divisible par \(q\).}

De ce théorème il suit aussi, comme corollaire:

\emph{Si la norme d'un nombre complexe \(f(\alpha)\) est divisible par un nombre premier \(q\) qui appartient à l'exposant \(f\), il faut qu'elle contienne ce facteur \(f\) fois, de manière qu'elle soit toujours divisible par \(q^{f}\).}

Cherchons maintenant les conditions qui doivent avoir lieu entre \NFolio{K39}{418}les coefficients du nombre complexe \(f(\alpha)\) pour que sa norme soit divisible par \(q\). On sait que toutes les \(f\) racines de l'équation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0,\]
qui sont contenues dans une seule période à \(f\) termes, sont en même temps les racines d'une équation du degré \(f\) de la forme
\[\alpha^{f}+P_1\alpha^{f-1}+P_2\alpha^{f-2}+\ldots+P_f=0,\]
dont les coefficients \(P_1\), \(P_2\), etc., sont des fonctions entières et rationnelles des périodes
\[\eta, \quad \eta_1, \quad \eta_2,\ldots, \quad \eta_{e-1}.\]
Au moyen de cette équation, on pourra éliminer toutes les puissances de \(\alpha\) supérieures à \(\alpha^{f-1}\) de l'expression du nombre complexe
\[f(\alpha)=a+a_1\alpha+a_2\alpha^{2}+a_3\alpha^{3}+\ldots+a_{\lambda-2}\alpha^{\lambda-2};\]
donc on aura cette forme
\[f(\alpha)=\varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^{2}\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta),\]
où
\[\varphi(\eta), \quad \varphi_1(\eta), \quad \varphi_2(\eta),\ldots, \quad \varphi_{f-1}(\eta)\]
désignent des nombres entiers complexes contenant les périodes seules. On voit aussi qu'un nombre complexe donné n'aura jamais deux représentations différentes par cette forme.

Cela posé, nous considérons le produit des \(e\) facteurs:
\[\begin{aligned} &\left[cf(\alpha)+c_1f\left(\alpha^{\gamma^{e}}\right)+c_2f\left(\alpha^{\gamma^{2e}}\right)+\ldots+c_{f-1}f\left(\alpha^{\gamma^{(f-1)e}}\right)\right] \\ \times&\left[cf\left(\alpha^{\gamma}\right)+c_1f\left(\alpha^{\gamma^{e+1}}\right)+c_2f\left(\alpha^{\gamma^{2e+1}}\right)+\ldots+c_{f-1}f\left(\alpha^{\gamma^{(f-1)e+1}}\right)\right] \\ \hdotsfor{2} \\ \times&\left[cf\left(\alpha^{\gamma^{e-1}}\right)+c_1f\left(\alpha^{\gamma^{2e-1}}\right)+c_2f\left(\alpha^{\gamma^{3e-1}}\right)+\ldots+c_{f-1}f\left(\alpha^{\gamma^{fe-1}}\right)\right]. \end{aligned}\]
En effectuant la multiplication on voit que tous les termes contiendront un de ces produits \(\prod f\left(\alpha^{\gamma^{m}}\right)\) où \(m\) a \(e\) valeurs incongrues par rapport au module \(e\); donc, en vertu du théorème que nous venons de démontrer, le produit proposé sera divisible par \(q\) en même temps \NFolio{K39}{419}que \(Nf(\alpha)\), quelles que soient les quantités
\[c, \quad c_1, \quad c_2,\ldots, \quad c_{f-1}.\]
Prenons pour \(f(\alpha)\) la forme
\[f(\alpha)=\varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^{2}\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta),\]
et pour \(f\left(\alpha^{\gamma}\right)\), \(f\left(\alpha^{\gamma^{2}}\right)\), etc., les expressions qu'on déduit de celle-ci en changeant \(\alpha\) en \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), etc. Posons de plus
\[\begin{aligned} c+c_1+c_2+\ldots+c_{f-1}&=C, \\ \alpha c+\alpha^{\gamma^{e}}c_1+\alpha^{\gamma^{2e}}c_2+\ldots+\alpha^{\gamma^{(f-1)e}}c_{f-1}&=C_1, \\ \alpha^{2}c+\alpha^{2\gamma^{e}}c_2\Sic{326}+\alpha^{2\gamma^{2e}}c_2+\ldots+\alpha^{2\gamma^{(f-1)e}}c_{f-1}&=C_2, \\ \hdotsfor{2} \\ \alpha^{f-1}c+\alpha^{(f-1)\gamma^{e}}c_1+\alpha^{(f-1)\gamma^{2e}}c_2+\ldots+\alpha^{(f-1)\gamma^{(f-1)e}}c_{f-1}&=C_{f-1}, \end{aligned}\]
nous aurons cette transformation du produit proposé,
\[\begin{aligned} &[C\varphi(\eta)+C_1\varphi_1(\eta)+C_2\varphi_2(\eta)+\ldots+C_{f-1}\varphi_{f-1}(\eta)] \\ \times&[C\varphi(\eta_1)+C_1\varphi_1(\eta_1)+C_2\varphi_2(\eta_1)+\ldots+C_{f-1}\varphi_{f-1}(\eta_1)] \\ \hdotsfor{2} \\ \times&[C\varphi(\eta_{e-1})+C_1\varphi_1(\eta_{e-1})+C_2\varphi_2(\eta_{e-1})+\ldots+C_{f-1}\varphi_{f-1}(\eta_{e-1})], \end{aligned}\]
qui sera divisible par \(q\) en même temps que \(Nf(\alpha)\) pour toutes les valeurs des quantités
\[C, \quad C_1, \quad C_2,\ldots, \quad C_{f-1},\]
qui sont tout à fait arbitraires aussi bien que
\[c, \quad c_1, \quad c_2,\ldots, \quad c_{f-1}.\]
Ce produit étant une norme prise par rapport aux périodes, pour qu'il soit divisible par \(q\) il faut et il suffit qu'on ait
\[C\varphi(u_r)+C_1\varphi_1(u_r)+C_2\varphi_2(u_r)+\ldots+C_{f-1}\varphi_{f-1}(u_r)\equiv 0 \Mod{q}\] \NFolio{K39}{420}pour quelqu'une des valeurs de
\[r=0, 1, 2,\ldots, e-1,\]
et parce que les coefficients
\[C, \quad C_1, \quad C_2,\ldots, \quad C_{f-1}\]
sont arbitraires, il faut qu'on ait séparément les \(f\) congruences
\[\varphi(u_r)\equiv 0, \quad \varphi_1(u_r)\equiv 0,\ldots, \quad \varphi_{f-1}(u_r)\equiv 0 \Mod{q}.\]
On a donc ce théorème:

\emph{Si la norme d'un nombre complexe \(f(\alpha)\) est divisible par un nombre premier \(q\), qui appartient à l'exposant \(f\) pour le module \(\lambda\), il faut que les \(f\) congruences}
\[\varphi(u_r)\equiv 0, \quad \varphi_1(u_r)\equiv 0, \quad \varphi_2(u_r)\equiv 0,\ldots, \quad \varphi_{f-1}(u_r)\equiv 0 \Mod{q},\]
\emph{qu'on obtient en mettant le nombre \(f(\alpha)\) sous la forme}
\[f(\alpha)=\varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^{2}\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta),\]
\emph{et remplaçant les \(e\) périodes à \(f\) termes par les racines de congruences correspondantes, aient lieu pour une certaine valeur de \(r\). Réciproquement, si ces \(f\) congruences ont lieu, la norme de \(f(\alpha)\) sera divisible par \(q\).}

On peut aussi déterminer la condition pour que la norme d'un nombre complexe \(f(\alpha)\) soit divisible par \(q\), en faisant
\[f(\alpha).f\left(\alpha^{\gamma^{e}}\right).f\left(\alpha^{\gamma^{2e}}\right)\ldots f\left(\alpha^{\gamma^{(f-1)e}}\right)=F(\eta).\]
Ce produit étant une fonction symétrique de toutes les racines contenues dans l'une des périodes ne sera qu'une fonction des périodes, à cause de quoi nous l'avons désigné par \(F(\eta)\). Il suit de là
\[Nf(\alpha)=F(\eta).F(\eta_1).F(\eta_2)\ldots F(\eta_{e-1}),\]
et, par conséquent, la condition nécessaire et suffisante pour que \(Nf(\alpha)\) soit divisible par \(q\) revient simplement à ce que \(F(u_r)\) soit divisible par \(q\) pour une certaine valeur de \(r\). Ainsi, la même condition \NFolio{K39}{421}pour laquelle nous avons trouvé les \(f\) congruences
\[\varphi(u_r)\equiv 0, \quad \varphi_1(u_r)\equiv 0, \quad \text{etc.},\]
linéaires par rapport aux coefficients du nombre complexe \(f(\alpha)\), est exprimée par la seule congruence du degré \(f\),
\[F(u_r)\equiv 0 \Mod{q}.\]

Si pour un nombre complexe quelconque
\[f(\alpha)=\varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^{2}\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta),\]
les \(f\) congruences
\[\varphi(u_r)\equiv 0, \quad \varphi_1(u_r)\equiv 0,\ldots, \quad \varphi_{f-1}(u_r)\equiv 0 \Mod{q}\]
ont lieu, nous dirons simplement que ce nombre complexe \(f(\alpha)\) est congru à zéro, par rapport au module \(q\), pour
\[\eta=u_r, \quad \eta_1=u_{r+1}, \quad \eta_2=u_{r+2},\ldots, \quad \eta_{e-1}=u_{r-1},\]
où il suffira aussi d'écrire seulement la condition
\[\eta=u_r\]
qui entraîne les autres.

Cela posé, il est évident qu'un des facteurs d'un produit de deux ou de plusieurs nombres complexes étant congru à zéro pour \(\eta=u_r\), il en sera de même du produit développé; mais le théorème réciproque exige une démonstration particulière. Soit donc
\[f(\alpha).\varphi(\alpha)=\chi(\alpha),\]
et, par hypothèse,
\[\chi(\alpha)\equiv 0 \Mod{q} \text{ pour } \eta=u_r;\]
nous prouverons que l'un des deux facteurs \(f(\alpha)\) ou \(\varphi(\alpha)\) doit être aussi congru à zéro pour \(\eta=u_r\). En effet, en posant
\[\begin{aligned} f(\alpha).f\left(\alpha^{\gamma^{e}}\right).f\left(\alpha^{\gamma^{2e}}\right)\ldots f\left(\alpha^{\gamma^{(f-1)e}}\right)&=F(\eta), \\ \varphi(\alpha).\varphi\left(\alpha^{\gamma^{e}}\right).\varphi\left(\alpha^{\gamma^{2e}}\right)\ldots\varphi\left(\alpha^{\gamma^{(f-1)e}}\right)&=\Phi(\eta), \\ \chi(\alpha).\chi\left(\alpha^{\gamma^{e}}\right).\chi\left(\alpha^{\gamma^{2e}}\right)\ldots\chi\left(\alpha^{\gamma^{(f-1)e}}\right)&=X(\eta), \end{aligned}\] \NFolio{K39}{422}on aura
\[F(\eta)\Phi(\eta)=X(\eta),\]
et, puisque par l'hypothèse \(\chi(\alpha)\) est congru à zéro pour \(\eta=u_r\), on aura aussi
\[X(u_r)\equiv 0 \Mod{q}.\]
Il suit de là que l'un des nombres \(F(u_r)\) ou \(\Phi(u_r)\) doit de même être congru à zéro, et, en remplaçant la congruence
\[F(u_r)\equiv 0 \Mod{q}\]
par les \(f\) congruences équivalentes, qu'on est convenu d'exprimer par
\[f(\alpha)\equiv 0 \Mod{q} \text{ pour } \eta=u_r,\]
on en conclut ce théorème:

\emph{La condition}
\[f(\alpha)\equiv 0 \Mod{q}\]
\emph{pour \(\eta=u_r\) est toujours la même pour un nombre complexe, soit qu'il consiste de facteurs, soit qu'il ait la forme développée.}

De là découle aussi cet autre théorème, qu'on peut regarder comme une généralisation du premier théorème de ce paragraphe, parce qu'il donne, pour les nombres complexes quelconques \(f(\alpha)\), la même condition que cet autre pour les nombres complexes des périodes:

\emph{Pour qu'un nombre complexe quelconque, représenté comme produit de plusieurs facteurs, soit divisible par \(q\), il faut et il suffit que, pour toutes les substitutions}
\[\eta=u_r\Sic{327}, \quad \eta=u_1, \quad \eta=u_2,\ldots, \quad \eta=u_{e-1},\]
\emph{un de ses facteurs soit congru à zéro pour le module \(q\).}

Nous terminerons cette discussion des facteurs premiers de la norme d'un nombre complexe quelconque, en montrant encore une autre manière très-simple et très-utile d'exprimer les \(f\) congruences contenues dans l'énoncé
\[f(\alpha)\equiv 0 \Mod{q} \text{ pour } \eta=u_r.\] \NFolio{K39}{423}Pour cela, nous avons besoin d'un nombre complexe contenant les périodes seules dont la norme, prise par rapport aux périodes, soit divisible par \(q\) sans être divisible par \(q^{2}\). De tels nombres existent toujours, et à l'ordinaire ils s'offrent d'eux-mêmes; par exemple, parmi les simples nombres
\[u-\eta, \quad u_1-\eta, \quad u_2-\eta,\ldots, \quad u_{e-1}-\eta,\]
dont les normes sont toutes divisibles par \(q\), il y en aura presque toujours plusieurs qui satisferont à la condition requise; mais dans certains cas il se pourrait que les normes de tous ces nombres fussent aussi divisibles par \(q^{2}\). Alors on fera usage du nombre complexe
\[\psi(\eta)=\lambda-f-u\eta-u_1\eta_1-u_2\eta_2-\ldots-u_{e-1}\eta_{e-1}.\]
En remplaçant les périodes par les racines des congruences, on a toujours
\[\psi(u_r)\equiv\lambda \Mod{q},\]
à l'exception des deux cas: 1° de \(f\) pair et \(r=0\), où l'on a
\[\psi(u)\equiv 0;\]
2° de \(f\) impair et \(r=\frac{1}{2}e\), où l'on a
\[\psi\left(u_{\frac{e}{2}}\right)\equiv 0.\]
De là, en appliquant le premier et le second théorème de ce paragraphe, on conclut que \(N\psi(\eta)\) est toujours divisible par \(q\), mais que le produit
\[\Psi(\eta)=\psi(\eta_1).\psi(\eta_2).\psi(\eta_3)\ldots\psi(\eta_{e-1})\]
n'est pas divisible par \(q\). Observons aussi que le produit \(\Psi(\eta_r)\Psi(\eta_s)\), tant que \(r\) et \(s\) ne sont pas égaux, contient toujours tous les facteurs de la norme \(N\psi(\eta)\), et que, par conséquent, il est divisible par \(q\). Cela étant, développons la norme de \(\psi(\eta)+q\), en rejetant tous les termes divisibles par \(q^{2}\), ce qui donne
\[\begin{aligned} &N[\psi(\eta)+q] \\ &\equiv N\psi(\eta)+q[\Psi(\eta)+\Psi(\eta_1)+\ldots+\Psi(\eta_{e-1})] \Mod{q^{2}}; \end{aligned}\] \NFolio{K39}{424}multipliant encore par \(\Psi(\eta)\) et rejetant les termes divisibles par \(q^{2}\), nous aurons
\[\Psi(\eta)N[\psi(\eta)+q]\equiv\Psi(\eta)N\psi(\eta)+q[\Psi(\eta)]^{2} \Mod{q^{2}}.\]
Maintenant, si \(N\psi(\eta)\) n'est pas divisible par \(q^{2}\), mais seulement par \(q\), \(\psi(\eta)\) est un nombre complexe tel qu'on le désire. Mais s'il arrivait que \(N\psi(\eta)\) contînt le facteur \(q^{2}\), on aurait
\[\Psi(\eta)N[\psi(\eta)+q]\equiv q[\Psi(\eta)]^{2} \Mod{q^{2}}:\]
on voit que la norme du nombre complexe \(\psi(\eta)+q\) ne pourrait être divisible par \(q^{2}\). Ainsi, l'un des deux nombres complexes \(\psi(\eta)\) ou \(\psi(\eta)+q\) satisfait toujours à la condition exigée.

Soit donc \(\psi(\eta)\) un nombre complexe, tel qu'on ait
\[N\psi(\eta)\equiv 0 \Mod{q},\]
sans que
\[N\psi(\eta)\equiv 0 \Mod{q^{2}};\]
soit aussi
\[\psi(u)\equiv 0 \Mod{q},\]
et posons, pour abréger,
\[\psi(\eta_1).\psi(\eta_2).\psi(\eta_3)\ldots\psi(\eta_{e-1})=\Psi(\eta),\]
je dis que \emph{les \(f\) congruences comprises dans l'énoncé}
\[f(\alpha)\equiv 0 \Mod{q}\]
\emph{pour \(\eta=u_r\) sont équivalentes à la congruence}
\[f(\alpha)\Psi(\eta_{e-r})\equiv 0 \Mod{q}.\]
En effet, d'après les principes établis dans le \Go{or-16-sIII}{§ III}, on conclut de l'expression de \(\Psi(\eta)\),
\[\Psi(u_r)\equiv\psi(u_{r+1}).\psi(u_{r+2})\ldots\psi(u_{r-1}) \Mod{q};\]
et puisqu'on a
\[\psi(u)\equiv 0 \Mod{q},\]
on voit qu'on aura toujours
\[\Psi(u_r)\equiv 0,\]
excepté le seul cas \(r=0\). Or nous savons que, pour avoir
\[f(\alpha)\Psi(\eta_{e-r})\equiv 0 \Mod{q},\] \NFolio{K39}{425}il faut et il suffit qu'on ait pour chacune des suppositions
\[\eta=u, \quad \eta=u_1, \quad \eta=u_2,\ldots, \quad \eta=u_{e-1},\]
ou
\[f(\alpha)\equiv 0 \Mod{q},\]
ou
\[\Psi(\eta_{e-r})\equiv 0 \Mod{q};\]
et puisque, pour \(\eta=u_r\), le second facteur, qui devient \(\Psi(u)\), n'est pas congru à zéro, il s'ensuit nécessairement
\[f(\alpha)\equiv 0\]
pour \(\eta=u_r\). Réciproquement, si l'on a
\[f(\alpha)\equiv 0 \Mod{q}\]
pour \(\eta=u_r\), le produit \(f(\alpha)\Psi(\eta_{e-r})\) est divisible par \(q\), parce que pour \(\eta=u_r\) le premier facteur \(f(\alpha)\), et pour toutes les autres substitutions
\[\eta=u, \quad \eta=u_1,\ldots, \quad \eta=u_{r-1}, \quad \eta=u_{r+1},\ldots, \quad \eta=n_{e-1}\Sic{328},\]
le second facteur \(\Psi(\eta_{e-r})\) est congru à zéro.

\Head{\SecMark{16-sV}{§ V. Définition et propriétés générales des facteurs idéaux d’un nombre complexe}§ V.\NL Définition et propriétés générales des facteurs idéaux d'un nombre complexe.}
Au moyen des résultats trouvés dans le paragraphe précédent, nous serons en état d'assigner tous les nombres complexes dont les normes ont un facteur premier donné; voyons maintenant si, parmi tous ces nombres complexes, il y en a un ou plusieurs dont les normes soient \emph{égales} à ce nombre premier même. D'abord nous savons que quand la norme d'un nombre complexe \(f(\alpha)\), prise par rapport aux racines \(\alpha\), est divisible par le nombre premier \(q\) qui appartient à l'exposant \(f\), elle ne peut pas être égale à \(q\), à moins qu'on n'ait
\[f=1,\]
c'est-à-dire à moins que \(q\), appartenant à l'exposant 1, n'ait la forme \NFolio{K39}{426}linéaire
\[q=m\lambda+1.\]
Cela tient à ce que toute norme est de la forme linéaire \(m\lambda+1\) ou à ce que toute norme divisible par \(q\) doit avoir le facteur \(q^{f}\). Mais parmi les nombres complexes contenant les périodes à \(f\) termes, il pourra y en avoir dont les normes prises par rapport aux périodes soient égales au nombre premier \(q\). Donc, il se pourra qu'un nombre premier \(q\), appartenant à l'exposant \(f\), soit décomposable en \(e\) facteurs conjugués contenant les périodes à \(f\) termes, en sorte qu'on ait
\[\varphi(\eta).\varphi(\eta_1).\varphi(\eta_2)\ldots\varphi(\eta_{e-1})=N\varphi(\eta)=q,\]
et en particulier, pour le cas de \(f=1\), il se pourra qu'un nombre premier \(p\) de la forme \(m\lambda+1\) soit égal à la norme d'un nombre complexe \(f(\alpha)\), en sorte qu'on ait
\[f(\alpha).f(\alpha^{2}).f(\alpha^{3})\ldots f(\alpha^{\lambda-1})=Nf(\alpha)=p.\]
Mais il s'en faut de beaucoup que chaque nombre premier appartenant à l'exposant \(f\) soit décomposable en \(e\) facteurs premiers complexes. On distinguera plutôt deux classes de tous les nombres premiers, les uns qui peuvent être représentés comme normes, ainsi que nous venons de l'expliquer, les autres qui n'admettent pas une telle décomposition en facteurs conjugués.

En supposant toujours \(q\) premier et appartenant à l'exposant \(f\), sans exclure le cas de \(f=1\), nous aurons pour un nombre \(q\) de la première classe,
\[\varphi(\;)\Sic{329}.\varphi(\eta_1).\varphi(\eta_2)\ldots\varphi(\eta_{e-1})=N\varphi(\eta)=q.\]
Le nombre complexe \(\varphi(\eta)\), dont la norme est un nombre premier, n'admet aucune décomposition ultérieure en deux facteurs, sans que l'un de ces facteurs soit une unité complexe. En effet, si l'on avait
\[\varphi(\eta)=F(\alpha).G(\alpha),\]
en prenant la norme par rapport aux racines \(\alpha\), on aurait
\[N\varphi(\eta)=q^{f}=NF(\alpha).NG(\alpha),\] \NFolio{K39}{427}et puisque l'une de ces deux normes, par exemple \(NF(\alpha)\) divisible par \(q\), doit être divisible par \(q^{f}\), on aura nécessairement
\[NF(\alpha)=q^{f},\quad\text{ d'où }\quad NG(\alpha)=1,\]
ou bien \(G(\alpha)\) sera une unité complexe. Pour cette raison, tout nombre complexe \(\varphi(\eta)\), dont la norme est un nombre premier, sera appelé \emph{nombre premier complexe}. Ainsi, tout nombre premier non complexe \(q\) de notre première classe se compose de \(e\) facteurs \emph{premiers complexes}.

Pour distinguer les facteurs premiers du nombre \(q\), nous ferons usage des nombres
\[u,\quad u_{1},\quad u_{2},\ldots,\quad u_{e-1}\]
correspondants aux périodes. En les substituant, on aura pour une certaine valeur de \(r\),
\[\varphi(u_{r})\equiv 0 \Mod{q},\]
condition nécessaire pour que la norme de \(\varphi(\eta)\) soit divisible par \(q\); on voit par là que, pour tous les divers facteurs premiers de \(q\), on a
\[\begin{aligned}\varphi(\eta)&\equiv 0\quad\text{ pour }\quad \eta=u_{r},\\ \varphi(\eta_{1})&\equiv 0\quad\text{ pour }\quad \eta=u_{r-1},\\ \varphi(\eta_{2})&\equiv 0\quad\text{ pour }\quad \eta=u_{r-2},\end{aligned}\]
et généralement
\[\varphi(\eta_{k})\equiv 0\quad\text{ pour }\quad \eta=u_{r-k}.\]
Nous distinguerons donc les \(e\) facteurs premiers conjugués du nombre \(q\) selon les racines de congruences qui doivent être choisies comme correspondantes aux périodes pour que chacun de ces facteurs premiers complexes soit congru à zéro pour le module \(q\).

Lorsqu'on multiplie un nombre premier complexe \(\varphi(\eta)\), pour lequel on a
\[\varphi(\eta)\equiv 0 \Mod{q}\quad\text{ pour }\quad \eta=u_{r},\]
par un nombre complexe quelconque \(f(\alpha)\), le produit développé
\[\varphi(\eta)f(\alpha)=F(\alpha)\]
satisfera toujours à
\[F(\alpha)\equiv 0\quad\text{ pour }\quad \eta=u_{r}.\] \NFolio{K39}{428}Réciproquement, si un nombre complexe \(f\Sic{330}(\alpha)\) satisfait à
\[F(\alpha)\equiv 0 \Mod{q} \text{ pour } \eta=u_r,\]
je dis qu'il contiendra nécessairement le facteur premier \(\varphi(\eta)\). En effet, le nombre \(\varphi(\eta_r)\), dont la norme est égale à \(q\) et qui est congru à zéro pour \(\eta=u\), est un de ces nombres complexes que nous avons désignés par \(\psi(\eta)\) dans le paragraphe précédent, à l'aide desquels la condition
\[F(\alpha)\equiv 0 \Mod{q} \text{ pour } \eta=u_r\]
s'exprime par la simple congruence
\[F(\alpha)\Psi(\eta_{e-r})\equiv 0 \Mod{q}.\]
Prenant donc
\[\varphi(\eta_r)=\psi(\eta)\]
et
\[\Psi(\eta)=\varphi(\eta_{r+1}).\varphi(\eta_{r+2})\ldots\varphi(\eta_{r-1}),\]
et, par conséquent,
\[\Psi(\eta_{e-r})=\varphi(\eta_1).\varphi(\eta_2).\varphi(\eta_3)\ldots\varphi(\eta_{e-1}),\]
de l'hypothèse
\[F(\alpha)\equiv 0 \Mod{q} \text{ pour } \eta=u_r,\]
on conclut
\[F(\alpha).\varphi(\eta_1).\varphi(\eta_2)\ldots\varphi(\eta_{e-1})\equiv 0 \Mod{q};\]
on pourra donc poser
\[F(\alpha).\varphi(\eta_1).\varphi(\eta_2)\ldots\varphi(\eta_{e-1})=qf(\alpha);\]
enfin, en multipliant par \(\varphi(\eta)\) et divisant par
\[\varphi(\eta).\varphi(\eta_1).\varphi(\eta_2)\ldots\varphi(\eta_{e-1})=q,\]
on aura
\[F(\alpha)=\varphi(\eta)f(\alpha).\]
Donc, \(F(\alpha)\) a effectivement le facteur \(\varphi(\eta)\). Nous voyons par là que la condition
\[F(\alpha)\equiv 0 \Mod{q} \text{ pour } \eta=u_r\]
définit complétement un facteur premier complexe \(\varphi(\eta)\), contenu dans le nombre \(F(\alpha)\) toutes les fois que le nombre premier \(\varphi(\eta)\) existe \NFolio{K39}{429}réellement, c'est-à-dire que \(q\) est décomposable en \(e\) facteurs premiers conjugués.

Supposons à présent que \(q\) soit un nombre premier qui n'admet pas de décomposition en \(e\) facteurs conjugués, ou qui ne saurait être représenté comme norme d'un nombre complexe contenant les périodes à \(f\) termes. Alors on ne pourra plus isoler un facteur premier d'un nombre complexe \(f(\alpha)\) satisfaisant à la condition
\[f(\alpha)\equiv 0 \Mod{q} \text{ pour } \eta=u_r,\]
mais nous dirons néanmoins que ce nombre complexe contient un facteur premier complexe du nombre \(q\), que nous appellerons \emph{facteur premier idéal} du nombre premier \(q\); et puisque nous avons vu que les \(e\) facteurs premiers du nombre \(q\), s'ils existent effectivement, sont distingués en ce que chacun d'entre eux devient congru à zéro pour une certaine substitution des racines de congruences au lieu des périodes, nous désignerons ce facteur premier idéal de \(q\) comme \emph{appartenant à la substitution \(\eta=u_r\)}. Un tel facteur idéal, qui ne subsiste pas par soi-même, mais qui a une existence effective dans la combinaison avec les autres facteurs du nombre complexe, dans lequel il est contenu, sera donc défini complétement comme il suit:

\emph{Si un nombre complexe \(f(\alpha)\) satisfait à la condition}
\[f(\alpha)\equiv 0 \Mod{q} \text{ \emph{pour} } \eta=u_r,\]
\emph{nous dirons qu'il contient le facteur premier idéal du nombre premier \(q\) qui appartient à la substitution \(\eta=u_r\).}

Quoiqu'il n'y ait rien d'obscur dans la définition, nous allons expliquer rapidement pourquoi nous avons désigné cette condition de congruence de \(f(\alpha)\) par le nom de \emph{facteur idéal} de ce nombre complexe, tout en observant que les développements seuls de la théorie pourront justifier une telle innovation. A cause de l'analogie frappante qui règne entre les facteurs premiers idéaux et les facteurs complexes ordinaires, la dénomination servira à simplifier extrêmement les énoncés des théorèmes. Mais cela ne constitue pas l'avantage principal de la théorie nouvelle; nous croyons surtout que les facteurs \NFolio{K39}{430}idéaux rendent visible, pour ainsi dire, la constitution intérieure des nombres, en sorte que leurs propriétés essentielles soient mises dans leur jour. Un nombre complexe satisfaisant à plusieurs des conditions que nous regardons comme facteurs idéaux de ce nombre, quoiqu'il ne soit pas décomposable en facteurs complexes, se comporte tout à fait comme un nombre composé, et c'est pour cela que nous le considérons en quelque sorte comme un produit de facteurs. L'Algèbre, l'Arithmétique et la Géométrie offrent des analogies nombreuses à notre théorie. On décompose, par exemple, les fonctions rationnelles et entières d'une seule variable en facteurs linéaires, quoique ces facteurs isolés n'existent qu'en des cas particuliers; c'est pour ce but qu'on a créé les quantités imaginaires. En Géométrie, on parle d'une droite passant par les points d'intersection de deux cercles, quand même les points d'intersection n'existent pas. Dans cet exemple, la propriété permanente que les tangentes menées d'un point quelconque de cette ligne aux deux cercles, sont égales entre elles, est l'analogie de la propriété permanente du nombre complexe
\[f(\alpha)\equiv 0 \Mod{q} \text{ pour } \eta=u_r,\]
et la propriété accidentelle de cette ligne, de passer par les points d'intersection des deux cercles, est de même analogue à la propriété accidentelle du nombre complexe \(f(\alpha)\), d'avoir un facteur premier existant \(\varphi(\eta)\). Enfin, l'idée de considérer des facteurs idéaux des nombres complexes est, au fond, la même que celle qui a procréé les nombres complexes eux-mêmes. En effet, on sait que M. Gauss, en observant que, dans la recherche des lois de réciprocité entre les résidus biquadratiques, les nombres premiers de la forme \(4n+1\) se comportaient comme nombres composés, les a décomposés en facteurs imaginaires de la forme \(a+b\sqrt{-1}\), et qu'il a jeté par là les fondements de la théorie générale des nombres complexes.

Nous avons fixé le sens d'un facteur premier idéal d'un nombre complexe \(f(\alpha)\) par la condition
\[f(\alpha)\equiv 0 \Mod{q} \text{ pour } \eta=u_r,\]
qui en elle-même n'est qu'une manière concise d'exprimer que les \(f\) \NFolio{K39}{431}congruences
\[\varphi(u_r)\equiv 0, \quad \varphi_1(u_r)\equiv 0, \quad \varphi_2(u_r)\equiv 0,\ldots, \quad \varphi_{f-1}(u_r)\equiv 0 \Mod{q}\]
ont lieu en même temps, congruences qu'on obtient en mettant le nombre \(f(\alpha)\) sous la forme
\[f(\alpha)=\varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^{2}\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta),\]
et remplaçant les périodes par les racines des congruences correspondantes. Nous savons aussi que ces \(f\) congruences sont comprises dans cette seule,
\[f(\alpha)\Psi(\eta_{e-r})\equiv 0 \Mod{q},\]
où \(\Psi(\eta)\) désigne le produit de \(e-1\) facteurs
\[\Psi(\eta)=\psi(\eta_1).\psi(\eta_2)\ldots\psi(\eta_{e-1}),\]
\(\psi(\eta)\) étant un nombre complexe qui donne
\[\psi(u)\equiv 0 \quad (\text{mod }q),\]
et dont la norme, divisible par \(q\), ne soit pas divisible par \(q^{2}\). Nous pouvons donc énoncer la définition des facteurs premiers idéaux comme il suit:

\emph{Si le nombre complexe \(f(\alpha)\) satisfait à la congruence}
\[f(\alpha)\Psi(\eta_{e-r})\equiv 0 \Mod{q},\]
\emph{où \(\Psi(\eta)\) désigne le produit des \(e-1\) facteurs}
\[\Psi(\eta)=\psi(\eta_1).\psi(\eta_2)\ldots\psi(\eta_{e-1}),\]
\emph{et \(\psi(\eta)\) un nombre complexe tel qu'on ait}
\[\psi(u)\equiv 0 \Mod{q},\]
\emph{et dont la norme, divisible par \(q\), ne soit pas divisible par \(q^{2}\), nous dirons que \(f(\alpha)\) contient le facteur premier idéal du nombre \(q\), qui appartient à la substitution \(\eta=u_r\).}

Pour introduire la multiplicité d'un facteur premier idéal, nous généralisons la définition précédente comme il suit:

\emph{Le nombre complexe \(f(\alpha)\) est censé contenir exactement \(n\) fois} \NFolio{K39}{432}\emph{le facteur premier idéal du nombre \(q\), qui appartient à la substitution \(\eta=u_r\), lorsqu'il satisfait à la congruence}
\[f(\alpha)[\Psi(\eta_{e-r})]^{n}\equiv 0 \Mod{q^{n}},\]
\emph{sans que la congruence}
\[f(\alpha)[\Psi(\eta_{e-r})]^{n+1}\equiv 0 \Mod{q^{n+1}}\]
\emph{ait lieu.}

Nous remarquons aussi que la notion du nombre ou facteur complexe idéal sera employée aussi bien dans le sens plus large où les nombres complexes \emph{existants}, comme cas particuliers, sont compris parmi les nombres complexes \emph{idéaux}, que dans le sens plus étroit où les nombres \emph{idéaux} signifient le contraire des nombres complexes \emph{existants}, de même que, dans l'Algèbre, le mot \emph{imaginaire} est employé dans ce double sens.

La condition qu'un nombre complexe contienne un facteur premier idéal multiple s'exprime encore par des congruences linéaires par rapport aux coefficients de ce nombre complexe. En mettant \(f(\alpha)\) sous la forme
\[f(\alpha)=\varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^{2}\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta),\]
et supposant que \(f(\alpha)\) contient \(n\) fois le facteur premier idéal de \(q\), appartenant à la substitution \(\eta=u_r\), on aura
\[[\Psi(\eta_{e-r})]^{n}[\varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^{2}\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta)]\equiv 0\]
pour le module \(q^{n}\). On en conclut aisément que les \(f\) congruences contenues dans la formule
\[[\Psi(\eta_{e-r})]^{n}\varphi_k(\eta)\equiv 0 \Mod{q^{n}},\]
doivent avoir lieu séparément pour
\[k=0, 1, 2,\ldots, f-1.\]
En réduisant à la forme linéaire, on aura
\[[\Psi(\eta_{e-r})]^{n}\varphi_k(\eta)=C\eta+C_1\eta_1+C_2\eta_2+\ldots+C_{e-1}\eta_{e-1},\]
ce qui donne
\[\begin{aligned} &(\Psi\eta_{e-r})^{n}\varphi_k(\eta)+(\Psi\eta_{e-r}\Sic{331})^{n}\varphi_k(\eta_1)+\ldots+(\Psi\eta_{e-r-1})^{n}\varphi_k(\eta_{e-1}) \\ &\quad =-(C+C_1+C_2+\ldots+C_{e-1}). \end{aligned}\] \NFolio{K39}{433}Multipliant encore par \([\Psi(\eta_{e-r})]^{n}\), et observant que le produit \(\Psi(\eta_r)\Psi(\eta_s)\) est toujours divisible par \(q\), excepté le seul cas de \(r=s\), on aura la congruence
\[(\Psi\eta_{e-r})^{2n}\varphi_k(\eta)\equiv -(C+C_1+C_2+\ldots+C_{e-1})(\Psi\eta_{e-r})^{n} \Mod{q^{n}}.\]
Il suit de là que la condition
\[(\Psi\eta_{e-r})^{n}\varphi_k(\eta)\equiv 0 \Mod{q^{n}}\]
est équivalente à la congruence
\[C+C_1+C_2+\ldots+C_{e-1}\equiv 0 \Mod{q^{n}},\]
qui est linéaire par rapport aux coefficients de \(f(\alpha)\). Ainsi, la condition qu'un nombre complexe contienne \(n\) fois un facteur premier de \(q\) est exprimée par \(f\) congruences linéaires par rapport aux coefficients du nombre \(f(\alpha)\) pour le module \(q^{n}\).

Nous allons maintenant démontrer les théorèmes élémentaires pour le calcul des facteurs idéaux, qui seront entièrement les mêmes que pour les facteurs existants. Pour cela, nous proposons d'abord ce théorème:

\emph{Le produit de deux ou de plusieurs nombres complexes a précisément les mêmes facteurs premiers idéaux ou existants que les facteurs pris ensemble.}

Soient \(f(\alpha)\) et \(g(\alpha)\) deux nombres complexes et \(h(\alpha)\) leur produit, en sorte qu'on ait
\[f(\alpha).g(\alpha)=h(\alpha);\]
si le facteur premier idéal de \(q\), qui appartient à la substitution \(\eta=u_r\), est contenu précisément \(n\) fois dans \(f(\alpha)\) et \(\nu\) fois dans \(g(\alpha)\), je dis qu'il sera contenu \(n+\nu\) fois précisément dans \(h(\alpha)\). D'après l'hypothèse, on a
\[f(\alpha)[\Psi(\eta_{e-r})]^{n}=q^{n}F(\alpha)\]
et
\[g(\alpha)[\Psi(\eta_{e-r})]^{\nu}=q^{\nu}G(\alpha),\]
où \(F(\alpha)\) et \(G(\alpha)\) ne sont pas congrus à zéro pour \(\eta=u_r\), puisqu'on \NFolio{K39}{434}aurait alors
\[f(\alpha)[\Psi(\eta_{e-r})]^{n+1}\equiv 0 \Mod{q^{n+1}}\]
et
\[g(\alpha)[\Psi(\eta_{e-r})]^{\nu+1}\equiv 0 \Mod{q^{\nu+1}}.\]
De ces deux équations il suit
\[f(\alpha).g(\alpha)[\Psi(\eta_{e-r})]^{n+\nu}=h(\alpha)[\Psi(\eta_{e-r})]^{n+\nu}=q^{n+\nu}F(\alpha).G(\alpha).\]
En mulipliant\Sic{332} de nouveau par \(\Psi(\eta_{e-r})\), on a aussi
\[h(\alpha)[\Psi(\eta_{e-r})]^{n+\nu+1}=q^{n+\nu}F(\alpha).G(\alpha).\Psi(\eta_{e-r}),\]
et puisqu'aucun des trois facteurs du produit \(F(\alpha).G(\alpha).\Psi(\eta_{e-r})\) n'est congru à zéro pour \(\eta=u_r\), ce produit n'est pas divisible par \(q\). On a donc
\[h(\alpha)[\Psi(\eta_{e-r})]^{n+\nu}\equiv 0 \Mod{q^{n+\nu}},\]
sans avoir
\[h(\alpha)[\Psi(\eta_{e-r})]^{n+\nu+1}\equiv 0 \Mod{q^{n+\nu+1}},\]
c'est-à-dire le produit \(h(\alpha)\) contient le facteur premier idéal de \(q\), qui appartient à la substitution \(\eta=u_r\), \(n+\nu\) fois précisément. Ce résultat donne sans peine la démonstration du théorème proposé, car tout ce que nous avons démontré pour le facteur premier idéal de \(q\), qui appartient à la substitution \(\eta=u_r\), subsiste de même pour tous les facteurs premiers idéaux, et puisqu'on peut regarder les deux facteurs eux-mêmes comme composés de facteurs, et ainsi de suite, on voit qu'il subsiste également pour un produit d'un nombre quelconque de facteurs.

En faisant usage de la dénomination nouvelle de facteurs premiers idéaux, le théorème du paragraphe précédent, relatif à la condition qu'un nombre complexe \(f(\alpha)\) soit divisible par \(q\), pourra être énoncé comme il suit:

\emph{Pour qu'un nombre complexe quelconque, représenté comme produit} \NFolio{K39}{435}\emph{de plusieurs facteurs, soit divisible par \(q\), il faut et il suffit qu'il contienne tous les \(e\) facteurs premiers idéaux du nombre \(q\)}\Fn{Remarquons ici qu'au moyen de ce théorème on pourra reconnaître le motif de l'emploi des multiplicateurs désignés par \(\Psi(\eta)\), qui consistent des \(e-1\) facteurs \[\psi(\eta_1).\psi(\eta_2)\ldots\psi(\eta_{e-1}).\] En effet, la condition \[\psi(u)\equiv 0 \Mod{q}\] fait voir que \(\psi(\eta)\) contient le facteur premier idéal de \(q\), qui appartient à la substitution \(\eta=u\), et la condition que \(N\psi(\eta)\) ne soit pas divisible par \(q^{2}\) exclut tous les autres facteurs premiers idéaux du nombre premier \(q\) qui pourraient troubler le résultat. Il s'ensuit que \(\Psi(\eta_{e-r})\) contient tous les facteurs idéaux de \(q\), à l'exception d'un seul, qui appartient à la substitution \(\eta=u_r\). En multipliant donc par \(\Psi(\eta_{e-r})\) un nombre donné \(f(\alpha)\), contenant le facteur idéal de \(q\), qui appartient à la substitution \(\eta=u_r\), on aura un produit divisible par \(q\), parce qu'il contient tous les facteurs idéaux de \(q\); mais si le nombre \(f(\alpha)\) ne contient pas ce facteur idéal, le produit ne sera jamais divisible par \(q\), puisqu'un des facteurs idéaux du nombre \(q\) n'y est pas contenu.}.

En supposant que dans le nombre \(f(\alpha)\) chacun des facteurs premiers idéaux de \(q\) soit contenu \(n\) fois au moins, on aura les congruences
\[\left.\begin{aligned} &f(\alpha)[\Psi(\eta)]^{n}\equiv 0,\\ &f(\alpha)[\Psi(\eta_1)]^{n}\equiv 0,\ldots,\\ &f(\alpha)[\Psi(\eta_{e-r}\Sic{333})]^{n}\equiv 0, \end{aligned}\right\} \Mod{q^{n}},\]
et, en ajoutant ces congruences,
\[f(\alpha)[\Psi(\eta)]^{n}+[\Psi(\eta_1)]^{n}+\ldots+[\Psi(\eta_{e-1})]^{n}\Sic{334}\equiv 0 \Mod{q^{n}}.\]
Le second facteur de ce produit, comme fonction symétrique de toutes les périodes, sera un nombre entier non complexe; de plus, il n'est pas divisible par \(q\), puisqu'aucun des facteurs idéaux de \(q\) n'y est contenu; il faut donc que le premier facteur soit divisible par \(q^{n}\), ce qui donne cette généralisation du théorème précédent:

\emph{Un nombre complexe, contenant tous les facteurs premiers idéaux de \(q\), chacun \(n\) fois au moins, est divisible par \(q^{n}\).}

Supposons maintenant que \(f(\alpha)\) contienne \(n\) facteurs premiers idéaux de \(q\), soit tous différents ou non, alors chacun des nombres \NFolio{K39}{436}conjugués
\[f(\alpha),\quad f\left(\alpha^{\gamma}\right),\quad f\left(\alpha^{\gamma^{2}}\right),\ldots,\quad f\left(\alpha^{\gamma^{\lambda-2}}\right)\]
contiendra de même \(n\) facteurs idéaux de \(q\), et le produit de ces \(\lambda-1\) nombres conjugués, c'est-à-dire la norme \(N f(\alpha)\), en contiendra \((\lambda-1)n\). De plus, il est aisé de voir que tous ces facteurs idéaux dans la norme \(N f(\alpha)\) se trouveront en nombre égal; donc chacun d'entre eux s'y trouvera \(\frac{n(\lambda-1)}{e}\) fois, ce qui est \(nf\) fois précisément. Donc, au moyen de la proposition précédente, on a le théorème très-important:

\emph{Si le nombre complexe \(f(\alpha)\) contient \(n\) facteurs premiers idéaux du nombre \(q\) (appartenant à l'exposant \(f\)), soit que tous ces facteurs soient différents ou non, la norme \(N f(\alpha)\) contiendra toujours le facteur \(q^{nf}\), mais elle ne contiendra jamais une puissance plus élevée de \(q\).}

Le nombre premier \(\lambda\), le seul qui n'est pas contenu dans les nombres désignés par \(q\), se décompose en \(\lambda-1\) facteurs premiers conjugués de la manière suivante:
\[(1-\alpha)(1-\alpha^{2})(1-\alpha^{3})\ldots(1-\alpha^{\lambda-1})=N(1-\alpha)=\lambda.\]
Pour s'assurer que \(1-\alpha^{k}\) est un nombre premier, on fera
\[1-\alpha^{k}=f(\alpha).\varphi(\alpha);\]
d'où, en prenant les normes, on aura
\[\lambda=N f(\alpha).N\varphi(\alpha).\]
On en conclut que l'un des deux facteurs \(N f(\alpha)\) et \(N\varphi(\alpha)\) sera nécessairement égal à \(\lambda\), l'autre égal à l'unité; donc, \(1-\alpha^{k}\) ne pouvant être décomposé en deux facteurs, sans que l'un d'eux soit une unité complexe, satisfait à la condition d'un nombre premier complexe. Les facteurs premiers de \(\lambda\) sont distingués des facteurs premiers complexes de tous les autres nombres premiers, parce qu'étant dégagés des unités complexes, ils sont tous égaux entre eux. En effet, on a
\[1-\alpha^{k}=(1-\alpha).(1+\alpha+\alpha^{2}+\ldots+\alpha^{k-1}),\] \NFolio{K39}{437}et \(1+\alpha+\alpha^{2}+\ldots+\alpha^{k-1}\) n'est qu'une unité complexe. Pour cette raison, il ne s'agira jamais de rechercher \emph{quels} facteurs de \(\lambda\), mais seulement \emph{combien} de ces facteurs sont contenus dans un nombre complexe donné, et, pour cela, on n'aura qu'à chercher combien de fois la norme du nombre donné contient le facteur \(\lambda\); car le nombre des facteurs premiers \(1-\alpha\), contenus dans un nombre complexe, est évidemment le même que le nombre des facteurs \(\lambda\) contenus dans sa norme.

Du théorème précédent, et de ce que nous avons remarqué des facteurs premiers du nombre \(\lambda\), on conclut:

\emph{La norme d'un nombre complexe \(f(\alpha)\) est toujours de la forme}
\[N f(\alpha)=\lambda^{n}q^{mf}.q'^{m'f'}.q''^{m''f''}\ldots,\]
\emph{où \(q\), \(q'\), \(q''\), etc., sont des nombres premiers appartenant respectivement aux exposants \(f\), \(f'\), \(f''\), etc., et \(n\), \(m\), \(m'\), \(m''\), etc., sont des entiers positifs ou zéro.}

En observant que la norme \(N f(\alpha)\) ne contient qu'un nombre fini de facteurs premiers \(\lambda\), \(q\), \(q'\), \(q''\ldots\), on voit que le nombre \(f(\alpha)\) lui-même ne peut contenir qu'un nombre fini de facteurs premiers idéaux, qui seront aussi parfaitement déterminés par les définitions établies ci-dessus. Il en résulte ce théorème important:

\emph{Tout nombre complexe donné ne contient qu'un nombre fini de facteurs premiers idéaux parfaitement déterminés.}

C'est surtout ce théorème qui justifie la notion des facteurs premiers idéaux, en montrant l'identité des règles du calcul des facteurs idéaux et des facteurs premiers de l'Arithmétique élémentaire, où le théorème analogue: Que tout nombre composé ne peut être décomposé en facteurs premiers que d'une seule manière, joue le même rôle principal.

Le théorème réciproque pourra s'énoncer comme il suit:

\emph{Deux nombres complexes, contenant les mêmes facteurs premiers idéaux, ne diffèrent que par des unités complexes, par lesquelles ils peuvent être multipliés.}

En effet, supposons que \(f(\alpha)\) et \(\varphi(\alpha)\) aient les mêmes facteurs premiers \NFolio{K39}{438}idéaux, et soit
\[N f(\alpha)=N\varphi(\alpha)=\lambda^{n}.q^{mf}.q'^{n'f'}\Sic{335}\ldots;\]
alors le produit
\[f(\alpha).\varphi\left(\alpha^{\gamma}\right).\varphi\left(\alpha^{\gamma^{2}}\right)\ldots\varphi\left(\alpha^{\gamma^{\lambda-2}}\right)\]
contiendra nécessairement tous les facteurs premiers idéaux de \(N\varphi(\alpha)\): il contiendra \(n(\lambda-1)\) fois le facteur premier \(1-\alpha\), et, par conséquent, il sera divisible par \(\lambda^{n}\); il contiendra aussi tous les facteurs premiers idéaux de \(q\) chacun \(mf\) fois, tous les facteurs premiers idéaux de \(q'\), chacun \(m'f'\) fois, et ainsi de suite. Mais puisqu'un nombre complexe, contenant tous les facteurs premiers de \(q\), \(n\) fois chacun, est divisible par \(q^{n}\), il s'ensuit que le produit
\[f(\alpha).\varphi\left(\alpha^{\gamma}\right).\varphi\left(\alpha^{\gamma^{2}}\right)\ldots\varphi\left(\alpha^{\gamma^{\lambda-2}}\right)\]
est divisible par \(q^{mf}\), \(q'^{m'f'}\), etc., il sera donc divisible par \(N\varphi(\alpha)\). De là nous avons
\[\frac{f(\alpha).\varphi\left(\alpha^{\gamma}\right).\varphi\left(\alpha^{\gamma^{2}}\right)\ldots\varphi\left(\alpha^{\gamma^{\lambda-2}}\right)}{N\varphi(\alpha)}=\frac{f(\alpha)}{\varphi(\alpha)}=E(\alpha),\]
\(E(\alpha)\) étant un entier complexe, et il s'ensuit
\[f(\alpha)=\varphi(\alpha)E(\alpha)\text{ et }N f(\alpha)=N\varphi(\alpha)N E(\alpha);\]
d'où
\[N E(\alpha)=1.\quad\text{\emph{C. Q. F. D.}}\]

\emph{Pour qu'un nombre complexe \(f(\alpha)\) soit divisible par \(\varphi(\alpha)\), il faut et il suffit que tous les facteurs premiers idéaux du diviseur \(\varphi(\alpha)\) soient contenus dans le dividende \(f(\alpha)\).}

D'abord il est clair que \(f(\alpha)\) ne sera jamais divisible par \(\varphi(\alpha)\), à moins qu'il ne contienne tous les facteurs premiers idéaux de \(\varphi(\alpha)\); car, si l'on a
\[\frac{f(\alpha)}{\varphi(\alpha)}=Q(\alpha),\]
\(Q(\alpha)\) étant un entier, il s'ensuit
\[f(\alpha)=Q(\alpha).\varphi(\alpha),\] \NFolio{K39}{439}et, puisque le produit développé \(f(\alpha)\) a tous les facteurs premiers idéaux des facteurs \(Q(\alpha)\) et \(\varphi(\alpha)\), pris ensemble, il faut que \(f(\alpha)\) contienne tous les facteurs idéaux de \(\varphi(\alpha)\). Pour démontrer que cette condition est suffisante, nous observons que, par la même raison que dans la démonstration du théorème précédent, on aura
\[f(\alpha)\varphi\left(\alpha^{\gamma}\right).\varphi\left(\alpha^{\gamma^{2}}\right)\ldots\varphi\left(\alpha^{\gamma^{\lambda-2}}\right)\]
divisible par \(N\varphi(\alpha)\); d'où
\[\frac{f(\alpha).\varphi\left(\alpha^{\gamma}\right).\varphi\left(\alpha^{\gamma^{2}}\right)\ldots\varphi\left(\alpha^{\gamma^{\lambda-2}}\right)}{N\varphi(\alpha)}=\frac{f(\alpha)}{\varphi(\alpha)}=Q(\alpha),\]
\(Q(\alpha)\) étant un entier.

Pour les applications que nous ferons dans la suite, nous ajoutons encore ce théorème, qui découle immédiatement du théorème principal:

\emph{Lorsqu'une puissance d'un nombre complexe est décomposée en plusieurs facteurs premiers entre eux, ces facteurs seront séparément des puissances semblables, multipliées par des unités complexes.}

\Head{\SecMark{16-sVI}{§ VI. De la composition des nombres complexes idéaux}§ VI.\NL De la composition des nombres complexes idéaux.}
Puisque les nombres complexes idéaux, comme facteurs des nombres complexes, jouent le même rôle que les facteurs existants, nous les désignerons désormais de la même manière que ceux-ci, par \(f(\alpha)\), \(\varphi(\alpha)\), etc., en sorte que \(f(\alpha)\) par exemple, sera un nombre complexe, satisfaisant à un certain nombre déterminé de conditions caractéristiques pour les facteurs premiers idéaux, abstraction faite de l'existence du nombre \(f(\alpha)\).

Cela posé, la norme d'un nombre complexe idéal sera toujours un nombre complexe existant; car, en supposant que \(f(\alpha)\) contient \(m\) facteurs idéaux du nombre \(q\), appartenant à l'exposant \(f\), différents ou non, de même \(m'\) facteurs idéaux du nombre \(q'\), appartenant à l'exposant \(f'\), etc., la norme \(N f(\alpha)\) contenant tous les facteurs idéaux \NFolio{K39}{440}de \(q\), \(mf\) fois chacun, sera divisible par \(q^{mf}\), de même elle sera divisible par \(q'^{m'f'}\), etc., et, puisque la norme ne contient pas d'autres facteurs idéaux, elle sera égale à \(q^{mf}.q'^{m'f'}\ldots\), à une unité près.

Le problème de trouver un nombre complexe existant \(F(\alpha)\), qui eût le facteur idéal \(f(\alpha)\), aura toujours une infinité de solutions différentes, c'est-à-dire il y a toujours une infinité de nombres idéaux qui, multipliés par le nombre idéal déterminé \(f(\alpha)\), produisent des nombres complexes existants. En choisissant ces multiplicateurs idéaux de manière que la norme du produit soit aussi petite que possible, on parviendra au résultat remarquable, qu'un nombre fini et déterminé de multiplicateurs idéaux suffit à rendre existante l'infinité de tous les nombres idéaux.

Soient, comme ci-dessus, \(q\) un nombre premier appartenant à l'exposant \(f\), \(q'\) un nombre premier appartenant à l'exposant \(f'\), etc., soit \(f(\alpha)\) un nombre complexe idéal qui contienne \(m\) fois le facteur premier idéal de \(q\), appartenant à la substitution \(\eta=u_r\), de plus \(m'\) fois le facteur premier idéal de \(q'\), appartenant à la substitution \(\eta'=u^{r'}\Sic{336}\), etc., soit enfin
\[F(\alpha)=x_1\alpha+x_2\alpha^{2}+x_3\alpha^{3}+\ldots+x_{\lambda-1}\alpha^{\lambda-1}\]
un nombre complexe existant, qui contienne tous les facteurs premiers idéaux de \(f(\alpha)\), c'est-à-dire le nombre idéal \(f(\alpha)\) lui-même. La condition que \(F(\alpha)\) contienne \(m\) fois le facteur premier de \(q\), appartenant à la substitution \(\eta=u_r\), est exprimée par une congruence de la forme
\[[\Psi(\eta_{e-r})]^{m}F(\alpha)\equiv 0 \Mod{q^{m}},\]
équivalente à \(f\) congruences linéaires par rapport aux coefficients de \(F(\alpha)\), pour le même module \(q^{m}\). Soient donc
\[\Phi\equiv 0,\quad\Phi_1\equiv 0,\ldots,\quad\Phi_{f-1}\equiv 0 \Mod{q^{m}},\]
ces \(f\) congruences linéaires. Soient de même
\[\Phi'\equiv 0,\quad\Phi_1'\equiv 0,\ldots,\quad\Phi_{f'-1}'\equiv 0 \Mod{q'^{m'}},\]
les \(f'\) congruences nécessaires et suffisantes, pour que \(F(\alpha)\) contienne \NFolio{K39}{441}\(m'\) fois le facteur premier de \(q'\), appartenant à la substitution \(\eta'=u_{r'}'\), et ainsi de suite. Cela posé, si l'on donne aux \(\lambda-1\) coefficients \(x_1\), \(x_2\), \(x_3\), \(\ldots\), \(x_{\lambda-1}\), toutes les valeurs \(0\), \(1\), \(2\), \(\ldots\), \(k-1\), en sorte qu'on ait \(k_{\lambda-1}\Sic{337}\) combinaisons diverses de valeurs de ces coefficients, on voit que chacune des \(f\) quantités \(\Phi\), \(\Phi_1\), \(\ldots\), \(\Phi_{f-1}\) ne pourra donner que \(q^{m}\) restes différents par rapport au module \(q^{m}\); de même chacune des \(f'\) quantités \(\Phi'\), \(\Phi_1'\), \(\ldots\), \(\Phi_{f'-1}'\), ne donnera que \(q'^{m'}\) restes différents, pour le module \(q'^{m'}\), etc. Le nombre de toutes les combinaisons différentes des restes des \(f+f'+\ldots\) quantités désignées par \(\Phi\), sera donc égal à \(q^{mf}.q'^{m'f'}\ldots\). Maintenant si l'on prend le nombre \(k\) assez grand pour que le nombre des combinaisons de tous les restes possibles soit inférieur au nombre des combinaisons des valeurs des coefficients, c'est-à-dire \(q^{mf}.q'^{m'f'}\ldots<k^{\lambda-1}\), on voit que toutes les combinaisons différentes des valeurs des coefficients ne pourront pas appartenir à des combinaisons différentes des restes, mais que ces combinaisons des restes se reproduiront nécessairement. Soit donc
\[x_1=a_1,\quad x_2=a_2,\quad x_3=a_3,\ldots,\quad x_{\lambda-1}=a_{\lambda-1},\]
une combinaison de valeurs des coefficients, pour lesquelles toutes les quantités désignées par \(\Phi\) donnent les mêmes restes que pour la combinaison
\[x_1=b_1,\quad x_2=b_2,\quad x_3=b_3,\ldots,\quad x_{\lambda-1}=b_{\lambda-1};\]
par la soustraction des résultats de ces deux substitutions, les restes égaux se détruisent, et puisque les quantités désignées par \(\Phi\) sont linéaires par rapport aux coefficients \(x_1\), \(x_2\), \(x_3\), \(\ldots\), \(x_{\lambda-1}\), on voit que la combinaison des valeurs
\[x_1=a_1-b_1,\quad x_2=a_2-b_2,\quad x_3=a_3-b_3,\ldots,\quad x_{\lambda-1}=a_{\lambda-1}-b_{\lambda-1},\]
satisfera à toutes les congruences nécessaires pour que \(F(\alpha)\) contienne le facteur idéal \(f(\alpha)\). Ainsi, parmi les nombres complexes dont les coefficients entiers positifs ou négatifs ne surpassent pas la valeur \(k-1\), où \(k\) satisfait à la condition \(k^{\lambda-1}>N f(\alpha)\), il y en aura toujours qui contiennent le facteur idéal \(f(\alpha)\).

\NFolio{K39}{442}En développant le produit des deux nombres réciproques \(F(\alpha)\) et \(F(\alpha^{-1})\), puis changeant \(\alpha\) en \(\alpha^{2}\), \(\alpha^{3}\), \(\ldots\), \(\alpha^{\frac{\lambda-1}{2}}\), et ajoutant, on obtient
\[\begin{aligned} &F(\alpha).F(\alpha^{-1})+F(\alpha^{2}).F(\alpha^{-2})+\ldots+F\left(\alpha^{\frac{\lambda-1}{2}}\right).F\left(\alpha^{-\frac{\lambda-1}{2}}\right)\\ &=\frac{1}{2}\lambda(x_1^{2}+x_2^{2}+x_3^{2}+\ldots+x_{\lambda-1}^{2})-\frac{1}{2}(x_1+x_2+x_3+\ldots+x_{\lambda-1})^{2}; \end{aligned}\]
et puisque les coefficients \(x_1\), \(x_2\), \(x_3\), \(\ldots\), \(x_{\lambda-1}\), abstraction faite des signes, ne sont pas supérieurs à \(k-1\), on en déduit facilement l'inégalité
\[\begin{aligned} &F(\alpha).F(\alpha^{-1})+F(\alpha^{2}).F(\alpha^{-2})+\ldots\\ &+F\left(\alpha^{\frac{\lambda-1}{2}}\right).F\left(\alpha^{-\frac{\lambda-1}{2}}\right)\leqq\frac{1}{2}\lambda(\lambda-1).(k-1)^{2}, \end{aligned}\]
et en faisant usage de la proposition connue, que le produit de \(n\) quantités positives est plus petit que la \(n^{\text{ième}}\) puissance de la moyenne arithmétique de ces quantités, on en conclut sans difficulté
\[N F(\alpha)\leqq\lambda^{\frac{\lambda-1}{2}}(k-1)^{\lambda-1}.\]
Le nombre \(k\), qui doit satisfaire à la condition \(k^{\lambda-1}>N f(\alpha)\) pourra toujours être pris de manière à rendre \((k-1)^{\lambda-1}<N f(\alpha)\); par cette supposition on a
\[N F(\alpha)<\lambda^{\frac{\lambda-1}{2}}N f(\alpha).\]
En représentant actuellement le nombre complexe \(F(\alpha)\) comme produit des deux facteurs idéaux \(\varphi(\alpha)\) et \(f(\alpha)\), on aura
\[F(\alpha)=\varphi(\alpha).f(\alpha),\]
d'où
\[N F(\alpha)=N\varphi(\alpha).N f(\alpha),\]
et, au moyen de l'inégalité trouvée, il vient
\[N\varphi(\alpha)<\lambda^{\frac{\lambda-1}{2}}.\] \NFolio{K39}{443}Ainsi, les multiplicateurs idéaux, qui, composés avec tous les nombres complexes idéaux, donnent des nombres complexes existants, peuvent toujours être choisis tels, que leurs normes soient plus petites que \(\lambda^{\frac{\lambda-1}{2}}\); et puisque le nombre des facteurs idéaux dont les normes ne surpassent pas cette limite fixe est limité, nous avons ce théorème:

\emph{Il y a toujours un nombre fini de multiplicateurs idéaux, qui, composés avec les nombres idéaux, en nombre infini, les rendent tous nombres complexes existants.}

Les multiplicateurs qui rendent existants les nombres complexes idéaux, avec lesquels ils sont composés, donnent lieu à la classification des nombres complexes idéaux, que nous établissons par cette définition:

\emph{Tous les nombres complexes idéaux qui donnent des produits existants lorsqu'on les multiplie par un même nombre idéal, seront appelés} \Name{nombres idéaux équivalents}, \emph{et ils seront attribués à une même} \Name{classe} \emph{des nombres complexes idéaux.}

Nous comprenons dans cette classification les nombres existants eux-mêmes, qui constituent une de ces classes que nous appellerons \emph{la classe principale.}

D'abord nous observons qu'un nombre idéal, multiplié par un nombre existant, ne donnera jamais un produit existant, puisqu'alors le quotient de deux nombres existants serait un nombre idéal.

Soient à présent \(f(\alpha)\) et \(\varphi(\alpha)\) deux nombres idéaux équivalents, \(\psi(\alpha)\) le multiplicateur qui les rend existants, soit aussi \(\chi(\alpha)\) un multiplicateur de \(f(\alpha)\), tel que \(\chi(\alpha).f(\alpha)\) soit un nombre existant; je dis que \(\chi(\alpha).\varphi(\alpha)\) sera de même un nombre existant. En effet, puisque \(\psi(\alpha).f(\alpha)\) est un nombre existant, il en sera de même du produit
\[\psi(\alpha^{2}).\psi(\alpha^{3})\ldots\psi(\alpha^{\lambda-1}).f(\alpha^{2}).f(\alpha^{3})\ldots f(\alpha^{\lambda-1}).\]
Multipliant donc par les deux nombres existants \(\psi(\alpha).\varphi(\alpha)\) et \(\chi(\alpha).f(\alpha)\), on aura le nombre existant
\[\varphi(\alpha).\chi(\alpha).N\psi(\alpha).N f(\alpha),\] \NFolio{K39}{444}et, en supprimant le facteur existant \(N\psi(\alpha).N f(\alpha)\), on voit que \(\varphi(\alpha).\chi(\alpha)\) est un nombre existant. Nous en concluons:

\emph{Les classes des nombres équivalents sont toujours les mêmes, pour tous les multiplicateurs qu'on pourra choisir.}

Soit présentement \(f(\alpha)\) équivalent à \(\psi(\alpha)\), et de même \(\varphi(\alpha)\) équivalent à \(\psi(\alpha)\), je dis que \(f(\alpha)\) sera équivalent à \(\varphi(\alpha)\). En effet, tout multiplicateur de \(\psi(\alpha)\), qui donne un produit existant, sera de même multiplicateur de \(f(\alpha)\) et de \(\varphi(\alpha)\). Donc:

\emph{Deux nombres idéaux, équivalents à un même troisième nombre idéal, sont équivalents entre eux.}

En rapprochant ces résultats du premier théorème de ce paragraphe, on conclut:

\emph{Les classes diverses dans lesquelles tous les nombres idéaux se distribuent, sont en nombre fini et complétement déterminées, en sorte qu'un certain nombre idéal n'appartient qu'à une seule classe.}

Soient \(f(\alpha)\) et \(f_1(\alpha)\) deux nombres idéaux équivalents, \(\psi(\alpha)\) le multiplicateur qui les rend existants; soient de même \(\varphi(\alpha)\) et \(\varphi_1(\alpha)\) deux nombres équivalents, et \(\chi(\alpha)\) leur multiplicateur; \(\psi(\alpha).\chi(\alpha)\) sera évidemment un multiplicateur qui rend existant le produit \(f(\alpha).\varphi(\alpha)\), de même que le produit \(f_1(\alpha).\varphi_1(\alpha)\). Ces produits seront donc équivalents. De là ce théorème:

\emph{Des nombres équivalents, multipliés par des nombres équivalents, donnent toujours des produits équivalents.}

Il suit de là que, lorsqu'on multiplie les nombres idéaux d'une certaine classe avec les nombres idéaux d'une autre classe, tous ces produits appartiendront à une même classe déterminée. Ainsi:

\emph{La classe du produit de deux nombres idéaux est complétement déterminée par les classes des facteurs.}

Lorsqu'on multiplie un nombre idéal donné par un des nombres de chaque classe, on aura autant de produits qu'on a de classes, et l'on s'assure aisément que tous ces produits appartiennent à des classes \NFolio{K39}{445}différentes. Parmi ces produits, il y en aura nécessairement un, et il n'y en aura qu'un, qui appartient à la classe principale. Donc:

\emph{Il correspond à chaque classe une certaine classe, en sorte que ces deux classes composées produisent la classe principale, c'est-à-dire que le produit de deux nombres quelconques de ces deux classes est un nombre complexe existant.}

Les classes qui produisent la classe principale, lorsqu'elles sont composées avec elles-mêmes, seront appelées \emph{classes ambiguës.} La classe principale est toujours une classe ambiguë; d'autres classes ambiguës n'existent que pour des valeurs particulières du nombre \(\lambda\).

Considérons maintenant les diverses puissances entières d'un nombre idéal \(f(\alpha)\). Dans la série
\[f(\alpha),\quad f(\alpha)^{2},\quad f(\alpha)^{3},\quad f(\alpha)^{4},\ldots,\]
il y aura nécessairement des nombres idéaux équivalents, car le nombre de ceux qui appartiennent à des classes diverses est fini, aussi bien que le nombre des classes mêmes.

Soient donc \(f(\alpha)^{r}\) et \(f(\alpha)^{s}\) deux nombres idéaux équivalents de cette série où \(s>r\); soit aussi \(\Psi(\alpha)\) un multiplicateur qui rend \(f(\alpha)^{r}\Psi(\alpha)\) et \(f(\alpha)^{s}\Psi(\alpha)\) nombres existants; le quotient de ces deux nombres, ou bien \(f(\alpha)^{s-r}\), sera de même un nombre existant. Nous avons donc ce théorème important:

\emph{Tout nombre complexe idéal, élevé à une certaine puissance entière, donne un nombre complexe existant.}

Ou bien:

\emph{Tout nombre complexe idéal peut être représenté comme une certaine racine d'un nombre complexe existant.}

Si l'exposant \(h\) est le plus petit pour lequel \(f(\alpha)^{h}\) est un nombre existant, les nombres de la série de \(h\) termes
\[1, f(\alpha),\quad f(\alpha)^{2},\quad f(\alpha)^{3},\ldots,\quad f(\alpha)^{h-1}\]
appartiendront à des classes diverses; car, si l'on avait \(f(\alpha)^{r}\) équivalent à \(f(\alpha)^{s}\), \(r\) et \(s\) étant positifs et moindres que \(h\), on en conclurait, comme ci-dessus, que \(f(\alpha)^{s-r}\) serait existant. Il y aurait donc un exposant \NFolio{K39}{446}\(s-r\), moindre que \(h\), pour lequel la puissance du nombre idéal \(f(\alpha)\) serait un nombre existant, ce qui est contre l'hypothèse. Il se peut maintenant que les \(h\) classes, représentées par les nombres idéaux de la série proposée de \(h\) termes, embrassent toutes les classes des nombres idéaux; alors le nombre de toutes les classes diverses sera égal à \(h\). Si cela n'a pas lieu, on choisira arbitrairement un nombre idéal \(\varphi(\alpha)\), non équivalent aux \(h\) nombres idéaux proposés, et l'on en formera ce second groupe de \(h\) nombres idéaux
\[\varphi(\alpha), \varphi(\alpha).f(\alpha), \varphi(\alpha).f(\alpha)^{2},\ldots, \varphi(\alpha).f(\alpha)^{h-1}.\]
Les \(h\) termes de ce groupe ne sont pas équivalents, ni entre eux, ni aux termes du premier groupe. En effet, si l'on avait \(\varphi(\alpha).f(\alpha)^{r}\) équivalent à \(\varphi(\alpha).f(\alpha)^{s}\), \(r\) et \(s\) étant moindres que \(h\), il s'ensuivrait \(f(\alpha)^{r}\) équivalent à \(f(\alpha)^{s}\), contre l'hypothèse, et, si l'on avait \(\varphi(\alpha).f(\alpha)^{r}\) équivalent à \(f(\alpha)^{s}\), en multipliant par \(f(\alpha)^{h-r}\), on aurait aussi \(\varphi(\alpha).f(\alpha)^{h}\) équivalent à \(f(\alpha)^{h-r+s}\), ou bien \(\varphi(\alpha)\) équivalent à \(f(\alpha)^{s-r}\), ce qui est aussi contre l'hypothèse. Maintenant, il se pourra que les \(2h\) classes de nombres idéaux, représentées par le premier et le second groupe, embrassent toutes les classes des nombres idéaux. Dans ce cas, le nombre des classes sera égal à \(2h\). Mais si cela n'a pas lieu, on prendra arbitrairement un nombre idéal \(\psi(\alpha)\), qui ne soit pas équivalent à aucun nombre de ces deux groupes, et l'on en composera ce troisième groupe de \(h\) termes,
\[\psi(\alpha),\quad\psi(\alpha).f(\alpha),\quad\psi(\alpha).f(\alpha)^{2},\ldots,\quad\psi(\alpha).f(\alpha)^{h-1}.\]
On démontre aisément que ces nombres idéaux ne sont pas équivalents ni entre eux ni aux termes du premier et du second groupe, et l'on en conclut, si ces trois groupes embrassent toutes les classes, que le nombre des classes sera égal à \(3h\). Si cela n'a pas lieu, on pourra continuer de la même manière, et l'on voit clairement qu'on parviendra ainsi à ranger toutes les classes des nombres idéaux en groupes de \(h\) termes. De là ce théorème:

\emph{Le nombre total de toutes les classes des nombres idéaux est un multiple du plus petit exposant de la puissance d'un nombre idéal quelconque qui devient un nombre complexe existant.}

\NFolio{K39}{447}Toutes les autres puissances du nombre idéal \(f(\alpha)\), qui donnent des nombres complexes existants, seront nécessairement contenues dans la forme \(f(\alpha)^{mh}\), d'où l'on conclut ce corollaire:

\emph{Si une puissance d'un nombre complexe idéal donne un nombre complexe existant, il faut que l'exposant de cette puissance ait un facteur commun avec le nombre des classes de tous les nombres complexes idéaux.}

Il se présente ici la question délicate, si le nombre idéal \(f(\alpha)\) pourra toujours être choisi tel, que les nombres idéaux d'un seul groupe
\[1,\quad f(\alpha),\quad f(\alpha)^{2},\quad f(\alpha)^{3},\ldots,\quad f(\alpha)^{h-1}\]
embrassent toutes les classes des nombres idéaux. Il nous paraît que cela n'a pas lieu dans tous les cas, mais qu'il y a effectivement des nombres premiers \(\lambda\) pour lesquels les puissances d'un seul nombre idéal ne pourront jamais représenter toutes les classes des nombres complexes idéaux. En laissant cela aux recherches plus approfondies des géomètres, nous remarquons que la question analogue pour la composition des formes quadratiques a été traitée par M. Gauss dans la cinquième section, n° 306, des \emph{Disquisitiones Arithmeticæ.}

\emph{Remarque.} Qu'il me soit permis de signaler ici en peu de mots l'analogie de cette théorie de la composition des nombres idéaux avec les principes fondamentaux de la chimie. La composition des nombres complexes peut être envisagée comme l'analogue de la combinaison chimique; les facteurs premiers correspondent aux éléments, ou plutôt aux équivalents de ces éléments. Les nombres complexes idéaux sont comparables aux radicaux hypothétiques qui n'existent pas par eux-mêmes, mais seulement dans les combinaisons; le fluor, en particulier, comme élément qu'on ne sait pas représenter isolément, peut être comparé à un facteur premier idéal. La notion de l'équivalence des nombres idéaux est, au fond, la même que celle de l'équivalence chimique; car, ainsi que des quantités pondérales équivalentes des matières naturelles peuvent être substituées les unes aux autres pour rendre des sels neutres ou des corps isomorphes, de même les nombres idéaux, remplacés par les facteurs équivalents, ne produisent que des nombres idéaux de la même classe. En comparant les méthodes de \NFolio{K39}{448}l'analyse chimique à celles de la décomposition des nombres complexes, on trouve encore des analogies surprenantes. Car, de même que les réactifs chimiques, joints à un corps en dissolution, donnent des précipités au moyen desquels on reconnaît les éléments contenus dans le corps proposé, de même les nombres que nous avons désignés par \(\Psi(\eta)\) comme réactifs des nombres complexes, font connaître les facteurs premiers contenus dans les nombres complexes en mettant en évidence un facteur premier \(q\) analogue au précipité chimique. Toutes ces analogies qu'on pourra poursuivre et augmenter à volonté, ne proviennent pas d'un jeu d'esprit oisif, mais elles sont bien fondées en ce que les mêmes idées fondamentales de la composition et décomposition des éléments règnent aussi bien dans la chimie des matières naturelles que dans celle des nombres complexes.

\Head{\SecMark{16-sVII}{§ VII. Application à la théorie de la division du cercle}§ VII.\NL Application à la théorie de la division du cercle.}
On sait que toutes les difficultés de la théorie de la division du cercle, c'est-à-dire de la solution algébrique de l'équation binôme \(x^{p}=1\), se réduisent à la recherche de certains nombres complexes du genre de ceux qui ont été discutés dans ce qui précède. Sous le point de vue théorique, on désire la connaissance approfondie de la constitution intérieure de ces nombres complexes, et pour la pratique, il reste encore à réduire le calcul de ces nombres à la solution d'un seul problème élémentaire et général. C'est ce que nous compléterons au moyen de notre théorie des nombres complexes.

Soient \(p\) un nombre premier de la forme \(m\lambda+1\), \(g\) une racine primitive de la congruence \(g^{p-1}\equiv 1 \Mod{p}\), \(x\) une racine imaginaire de l'équation \(x^{p}=1\), et soient, comme ci-dessus, \(\alpha\) une racine imaginaire de l'équation \(\alpha^{\lambda}=1\), \(\lambda\) un nombre premier. Cela posé, la partie la plus difficile du problème de la résolution algébrique de l'équation \(x^{p}=1\) tient à la recherche de la puissance \(\lambda^{\text{ième}}\) de l'expression résolvante proposée par Lagrange,
\[x+\alpha x^{g}+\alpha^{2}x^{g^{2}}+\alpha^{3}x^{g^{3}}+\ldots+\alpha^{p-2}x^{g^{p-2}},\] \NFolio{K39}{449}que nous désignons simplement par \((\alpha, x)\). Cette puissance, indépendante de \(x\), n'est qu'un nombre complexe composé des racines \(\alpha\), \(\alpha^{2}\), \(\alpha^{3}\), \(\ldots\), \(\alpha^{\lambda-1}\). En faisant usage de l'expression
\[\frac{(\alpha, x)(\alpha^{k}, x)}{(\alpha^{k+1}, x)}=\psi_k(\alpha),\]
qui est de même indépendante de \(x\), et en observant que
\[(\alpha, x).(\alpha^{-1}, x)=p,\]
on aura
\[(\alpha, x)^{\lambda}=p\psi_1(\alpha).\psi_2(\alpha).\psi_2\Sic{338}(\alpha)\ldots\psi_{\lambda-2}(\alpha);\]
d'où l'on voit que tout se réduit à trouver les nombres complexes désignés par \(\psi_k(\alpha)\), pour
\[k=1, 2, 3,\ldots, \lambda-2.\]
Nous déterminerons ces nombres complexes en définissant les facteurs premiers idéaux qu'ils contiennent, ce qui se fera au moyen de quelques résultats trouvés en même temps par M. Cauchy et par M. Jacobi, et publiés dans les \emph{Mémoires de l'Académie des Sciences de Paris,} de l'année 1840, et dans les \emph{Comptes rendus mensuels de l'Académie de Berlin,} de l'année 1837. Ces deux grands géomètres ont trouvé qu'en désignant par \(r\) une racine primitive de l'équation \(r^{p-1}=1\), et faisant
\[\begin{gathered} x+rx^{g}+r^{2}x^{g^{2}}+\ldots+r^{p-2}x^{g^{p-2}}=(r, x),\\ \frac{(r^{-m}, x).(r^{-n}, x)}{(r^{-m-n}, x)}=\psi(r), \end{gathered}\]
la substitution de la racine primitive \(g\) de la congruence
\[g^{p-1}\equiv 1 \Mod{p},\]
au lieu de la racine \(r\) de l'équation \(r^{p-1}=1\), donne
\[\psi(g)\equiv -\frac{\Pi(m+n)}{\Pi(m)\Pi(n)} \Mod{p},\]
\(\Pi(n)\) désignant le produit \(1.2.3\ldots n\), d'où il suit
\[\psi(g)\equiv 0 \Mod{p},\text{ si }m<p-1,\quad n<p-1,\quad m+n>p-1.\] \NFolio{K39}{450}Pour en faire l'application au nombre complexe \(\psi_k(\alpha)\), nous ferons
\[m=\frac{h(p-1)}{\lambda},\quad n=\frac{i(p-1)}{\lambda},\quad r^{-\frac{p-1}{\lambda}}=\alpha,\]
ce qui donne
\[\psi(r)=\frac{(\alpha^{h}, x).(\alpha^{i}, x)}{(\alpha^{h+i}, x)};\]
de là, en faisant \(i\equiv hk \Mod{\lambda}\),
\[\psi(r)=\frac{(\alpha^{h}, x).(\alpha^{hk}, x)}{(\alpha^{h(k+1)}, x)}=\psi_k(\alpha^{h}).\]
Substituant enfin la racine primitive \(g\) au lieu de \(r\), et faisant, pour abréger,
\[g^{\frac{p-1}{\lambda}}\equiv u \Mod{p},\]
nous aurons
\[\psi_k(u^{-h})\equiv 0 \Mod{p}\text{ si }h<\lambda,\quad i<\lambda,\quad h+i>\lambda.\]
En considérant les racines \(\alpha\), \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), \(\ldots\), \(\alpha^{\gamma^{\lambda-2}}\) comme périodes monômes, on aura les racines des congruences correspondantes \(u\), \(u^{\gamma}\), \(u^{\gamma^{2}}\), \(\ldots\), \(u^{\gamma^{\lambda-2}}\); donc le résultat trouvé pourra s'énoncer comme il suit:

\emph{Si la somme du nombre \(h\), positif et moindre que \(\lambda\), et du plus petit reste positif de \(hk \Mod{\lambda}\), est plus grande que \(\lambda\), le nombre complexe \(\psi_k(\alpha)\) contient le facteur premier idéal de \(p\), qui appartient à la substitution \(\alpha=u^{-h}\).}

Le nombre des valeurs de \(h\), qui satisfont à cette condition, est égal à \(\frac{\lambda-1}{2}\); car on voit, sans difficulté, que de deux valeurs de \(h\), dont la somme est égale à \(\lambda\), l'une satisfait toujours, mais qu'elles ne satisfont jamais toutes deux en même temps. Le théorème trouvé fait donc connaître \(\frac{\lambda-1}{2}\) facteurs premiers idéaux contenus dans le nombre complexe \(\psi_k(\alpha)\), et l'on s'assure facilement qu'il n'y a pas d'autres facteurs premiers dans \(\psi_k(\alpha)\). En effet, par l'équation connue
\[\psi_k(\alpha).\psi_k(\alpha^{-1})=p,\]
on voit que \(\psi_k(\alpha)\) et \(\psi_k(\alpha^{-1})\), pris ensemble, contiennent tous les \(\lambda-1\) \NFolio{K39}{451}facteurs premiers de \(p\), et, puisque \(\psi_k(\alpha^{-1})\) contient nécessairement autant de facteurs premiers que \(\psi_k(\alpha)\), ce nombre complexe contiendra exactement les \(\frac{\lambda-1}{2}\) facteurs premiers définis dans le théorème.

En désignant par \(f(\alpha)\) le facteur premier (idéal) de \(p\), appartenant à la substitution \(\alpha=u\), et par \(\left|\frac{k}{h}\right|\) la racine positive, moindre que \(\lambda\), de la congruence \(hx\equiv k \Mod{\lambda}\), nous aurons
\[\psi_k(\alpha)=E(\alpha)\prod f(\alpha^{-h}),\]
où le signe du produit \(\prod\) s'étend sur toutes les valeurs de \(h\), moindres que \(\lambda\), qui satisfont à la condition \(\left|\frac{1}{h}\right|+\left|\frac{k}{h}\right|>\lambda\). L'unité complexe \(E(\alpha)\), qu'il faut toujours ajouter au produit de tous les facteurs premiers d'un nombre complexe donné, se réduit, dans ce cas, à l'unité simple \(\pm\alpha^{r}\); car, moyennant la formule
\[\psi_k(\alpha)\psi_k(\alpha^{-1})=p,\]
on a
\[E(\alpha)E(\alpha^{-1})=1,\]
équation qui n'est jamais satisfaite que par les unités simples de la forme \(\pm\alpha^{r}\). L'expression de \(\psi_k(\alpha)\) devient donc
\[\psi_k(\alpha)=\pm\alpha^{r}\prod f(\alpha^{-h}),\]
pour toutes les valeurs positives de \(h<\lambda\), qui satisfont à la condition \(\left|\frac{1}{h}\right|+\left|\frac{k}{h}\right|>\lambda\). Pour déterminer complétement le signe et l'exposant \(r\) de l'unité simple \(\pm\alpha^{r}\), on fera usage de la propriété connue de ces nombres complexes que
\[\psi_k(\alpha)\equiv -1\quad [\text{mod. }(1-\alpha)^{2}].\]
Des facteurs premiers trouvés de \(\psi_k(\alpha)\), on déduit ceux de la puissance
\[(\alpha, x)^{\lambda}=p\psi_1(\alpha).\psi_2(\alpha).\psi_3(\alpha)\ldots\psi_{\lambda-2}(\alpha).\]
Le facteur premier idéal déterminé \(f(\alpha^{-h})\) se trouvera dans le produit \NFolio{K39}{452}\(\psi_1(\alpha).\psi_2(\alpha).\psi_3(\alpha)\ldots\psi_{\lambda-2}(\alpha)\) autant de fois précisément qu'il y a de nombres \(k\), pour lesquels on a
\[\left|\frac{1}{h}\right|+\left|\frac{k}{h}\right|>\lambda,\]
et, puisque \(\left|\frac{k}{h}\right|\), pour \(k=1,\penalty300  2,\penalty300  3,\penalty300 \ldots,\penalty300  \lambda-2\), a évidemment toutes les valeurs \(\left|\frac{k}{h}\right|=1,\penalty300  2,\penalty300  3,\penalty300 \ldots,\penalty300  \lambda-1\), excepté la seule \(\left|\frac{\lambda-1}{h}\right|=\lambda-\left|\frac{1}{h}\right|\), le nombre des valeurs de \(k\), qui donnent
\[\left|\frac{1}{h}\right|+\left|\frac{k}{k}\Sic{339}\right|>\lambda,\text{ ou }\left|\frac{k}{h}\right|>\lambda-\left|\frac{1}{h}\right|,\]
c'est-à-dire le nombre des facteurs \(f(\alpha^{-h})\) contenus dans le produit \(\psi_1(\alpha).\psi_2(\alpha)\ldots\psi_{\lambda-2}(\alpha)\), sera égal à \(\left|\frac{1}{h}\right|-1\). En y ajoutant un facteur \(f(\alpha^{-h})\), contenu dans \(p\), on voit que le facteur premier \(f(\alpha^{-h})\) est contenu \(\left|\frac{1}{h}\right|\) fois précisément dans la puissance \((\alpha, x)^{\lambda}\). Ainsi, en prenant
\[h=1, 2, 3,\ldots, \lambda-1,\]
on a l'expression
\[(\alpha, x)^{\lambda}=\pm\alpha^{s}f(\alpha^{-1})^{\left|\frac{1}{1}\right|}.f(\alpha^{-2})^{\left|\frac{1}{2}\right|}.f(\alpha^{-3})^{\left|\frac{1}{3}\right|}\ldots f[\alpha^{-(\lambda-1)}]^{\left|\frac{1}{\lambda-1}\right|},\]
ou, ce qui est la même chose,
\[(\alpha, x)^{\lambda}=\pm\alpha^{s}f(\alpha)^{\left|\frac{1}{\lambda-1}\right|}.f(\alpha^{2})^{\left|\frac{1}{\lambda-2}\right|}.f(\alpha^{3})^{\left|\frac{1}{\lambda-3}\right|}\ldots f(\alpha^{\lambda-1})^{\left|\frac{1}{1}\right|}.\]
Ici l'unité simple \(\pm\alpha^{s}\) sera, en chaque cas, déterminée complétement par la condition connue
\[(\alpha, x)^{\lambda}\equiv -1 \Mod{\lambda}.\]

La décomposition en facteurs premiers donne en même temps la connaissance parfaite des nombres complexes qui se présentent dans la théorie de la division du cercle, et le moyen le plus simple pour les calculer; car on voit que tout se réduit au seul problème de trouver \NFolio{K39}{453}un facteur premier complexe du nombre \(p\), qui pourra être représenté comme nombre complexe entier, s'il existe par soi-même, ou comme racine d'un certain degré d'un nombre complexe existant, s'il est idéal. La recherche de ces facteurs premiers se fait assez facilement au moyen de méthodes indirectes qui s'offrent d'elles-mêmes. Il ne serait pas trop pénible, et il serait très-utile, pour cette théorie, de construire une Table de tous les facteurs premiers existants et idéaux des nombres premiers du premier millier, laquelle donnerait tous les nombres nécessaires pour la résolution algébrique de l'équation \(x^{p}=1\), pour tous les nombres premiers \(p\) contenus dans les mêmes limites. Une partie de cette Table a été donnée dans la dissertation \emph{de numeris complexis,} etc., publiée en 1834\Sic{340}, et réimprimée dans ce Journal en 1837\Sic{341}.

Pour faire mieux apprécier l'usage des formules données dans ce paragraphe, nous rappelons la méthode ingénieuse dont M. Gauss s'est servi pour trouver l'équation du troisième degré, dont les racines sont les trois périodes à \(\frac{p-1}{3}\) termes (voir \emph{Disq. Arithm.,} sect. VII, n° 358), qui revient à ce que le nombre \(4p\) doit être mis sous la forme du second degré
\[4p=M^{2}+27N^{2}.\]
Notre méthode donne la même réduction pour le problème général, où il s'agit de \(\lambda\) périodes à \(\frac{p-1}{\lambda}\) termes; car le problème de trouver un facteur premier complexe d'un nombre premier \(p\) est essentiellement le même que de représenter le nombre \(p\) comme une certaine forme du degré \(\lambda-1\) et du même nombre d'indéterminés; on voit aussi que les coefficients du nombre premier complexe, ou, ce qui revient au même, les valeurs des indéterminés de la forme du degré \(\lambda-1\), jouent le même rôle dans le problème général, que les deux nombres \(M\) et \(N\) de la forme
\[4p=M^{2}+27N^{2},\]
pour le cas de \(\lambda=3\).

\NFolio{K39}{454}\Head{\SecMark{16-sVIII}{§ VIII. Recherche du nombre des classes diverses des nombres complexes idéaux}§ VIII.\NL Recherche du nombre des classes diverses des nombres complexes idéaux.}
Les principes nouveaux dont M. Lejeune-Dirichlet s'est servi dans la recherche du nombre des formes quadratiques qui répondent à un déterminant donné, joints aux résultats exposés dans ce qui précède, suffiront pour achever la recherche analogue du nombre des classes des nombres complexes idéaux. Pour en faire l'application, nous considérons la série infinie
\[R=\sum\frac{s-1}{[N F(\alpha)]^{s}},\]
où le signe sommatoire \(\sum\) doit être pris par rapport à tous les nombres complexes différents, existants ou idéaux, et où l'on compte pour différents deux nombres complexes qui ne sont pas composés des mêmes facteurs premiers idéaux. Pour que la série proposée soit convergente, le nombre \(s\) est supposé positif et plus grand que l'unité, mais on le fera décroître ci-après jusqu'à la limite \(1\).

La norme d'un nombre complexe, existant ou idéal, étant toujours de la forme
\[N F(\alpha)=\lambda^{n}.q^{mf}.q'^{m'f'}.q''^{m''f''}\ldots,\]
où \(q\), \(q'\), \(q''\), \(\ldots\), sont des nombres premiers qui appartiennent respectivement aux exposants \(f\), \(f'\), \(f''\), \(\ldots\), nous pourrons introduire cette expression dans la série \(R\); mais puisque la même norme convient toujours à plusieurs nombres complexes différents, nous rechercherons d'abord combien de nombres complexes donneront la même norme, c'est-à-dire combien de fois le terme
\[\frac{s-1}{(\lambda^{n}.q^{mf}.q'^{m'f'}.q''^{m''f''}\ldots)^{s}}\]
se trouvera dans la série \(R\). On conclut du facteur \(q^{mf}\) contenu dans la norme, que le nombre complexe \(F(\alpha)\) contiendra nécessairement \(m\) facteurs premiers de \(q\), différents ou non, et parce qu'il y a \(\frac{\lambda-1}{f}=e\) \NFolio{K39}{455}facteurs premiers de \(q\), on voit qu'en prenant toutes les combinaisons \(m\) à \(m\) des \(e\) facteurs premiers idéaux, sans exclure les facteurs premiers égaux, on aura toutes les manières de produire le facteur \(q^{mf}\) de la norme. Cela se fera, comme on sait, de
\[\frac{e(e+1).(e+2)\ldots(e+m-1)}{1.2.3\ldots m}\]
manières différentes. De même le facteur de la norme \(q'^{m'f'}\) pourra être produit de
\[\frac{e'(e'+1).(e'+2)\ldots(e'+m'-1)}{1.2.3\ldots m'}\]
manières différentes, si
\[e'=\frac{\lambda-1}{f'},\]
et ainsi de suite. Observons encore que le facteur \(\lambda^{n}\) ne sera produit que d'une seule manière, savoir par le facteur \((1-\alpha)^{n}\), qui doit être contenu dans \(F(\alpha)\). En combinant ces résultats particuliers, on voit que le terme
\[\frac{s-1}{[N F(\alpha)]^{s}}=\frac{s-1}{(\lambda^{n}.q^{mf}.q'^{m'f'}.q''^{m''f''}\ldots)^{s}},\]
pour des valeurs déterminées des nombres premiers \(q\), \(q'\), \(q''\), \(\ldots\) et des nombres \(n\), \(m\), \(m'\), \(m''\), \(\ldots\), sera contenu
\[\frac{e(e+1)\ldots(e+m-1)}{1.2\ldots m}.\frac{e'(e'+1)\ldots(e'+m'-1)}{1.2\ldots m'}.\frac{e''(e''+1)\ldots(e''+m''-1)}{1.2\ldots m''}\ldots\]
fois précisément dans la série \(R\). Donc cette série pourra être représentée de cette manière,
\[R=(s-1)\sum\frac{\frac{e(e+1)\ldots(e+m-1)}{1.2\ldots m}.\frac{e'(e'+1)\ldots(e'+m'-1)}{1.2\ldots m'}\ldots}{\lambda^{ns}.q^{mfs}.q'^{m'f's}\ldots},\]
où le signe sommatoire est pris par rapport à toutes les valeurs entières positives, zéro y compris, des nombres \(n\), \(m\), \(m'\), \(m''\ldots\). Toutes ces sommations s'effectuent sans difficulté au moyen des séries binômiales \NFolio{K39}{456}\[\begin{array}{l} 1+\frac{1}{\lambda^{s}}+\frac{1}{\lambda^{2s}}+\frac{1}{\lambda^{3s}}+\ldots=\frac{1}{1-\frac{1}{\lambda^{s}}},\\ 1+\frac{e}{1}\frac{1}{q^{fs}}+\frac{e(e+1)}{1.2}\cdot\frac{1}{q^{2fs}}+\ldots=\left(\frac{1}{1-\frac{1}{q^{fs}}}\right)^{e},\\ 1+\frac{e'}{1}\frac{1}{q'^{f's}}+\frac{e'(e'+1)}{1.2}\cdot\frac{1}{q'^{2f's}}+\ldots=\left(\frac{1}{1-\frac{1}{q'^{f's}}}\right)^{e'},\\ \hdotsfor{1} \end{array}\]
On aura donc la série \(R\) exprimée comme produit d'un nombre infini de facteurs
\[R=\frac{s-1}{1-\frac{1}{\lambda^{s}}}\left(\frac{1}{1-\frac{1}{q^{fs}}}\right)^{e}\cdot\left(\frac{1}{1-\frac{1}{q'^{f's}}}\right)^{e'}\ldots.\]
En séparant les nombres premiers \(q\), suivant les exposants auxquels ils appartiennent, on aura autant de produits infinis qu'il y a de diviseurs différents de \(\lambda-1\). Le produit total donnera
\[R=\frac{s-1}{1-\frac{1}{\lambda^{s}}}\prod\left(\frac{1}{1-\frac{1}{q^{fs}}}\right)^{e}\cdot\prod\left(\frac{1}{1-\frac{1}{q'^{f's}}}\right)^{e'}\ldots,\]
où le premier signe du produit \(\prod\) se rapporte à tous les nombres premiers \(q\), qui appartiennent à l'exposant \(f\), le second à ceux qui appartiennent à l'exposant \(f'\), et ainsi de suite.

Soient à présent \(\beta\) une racine primitive de l'équation \(\beta^{\lambda-1}=1\), \(r\) un nombre entier, tel que le plus grand diviseur commun de \(r\) et \(\lambda-1\) est égal à \(e\); on aura évidemment
\[1-\frac{1}{q^{fs}}=\left(1-\frac{1}{q^{s}}\right)\cdot\left(1-\frac{\beta^{r}}{q^{s}}\right)\cdot\left(1-\frac{\beta^{2r}}{q^{s}}\right)\ldots\left(1-\frac{\beta^{(f-1)r}}{q^{s}}\right).\]
En élevant à la puissance \(-e\), et observant qu'on a généralement
\[\beta^{kr}=\beta^{(k+f)r}=\beta^{(k+2f)r},\ldots,\] \NFolio{K39}{457}on conclut de là que
\[\left(\frac{1}{1-\frac{1}{q^{fs}}}\right)^{e}=\left(\frac{1}{1-\frac{1}{q^{s}}}\right)\cdot\left(\frac{1}{1-\frac{\beta^{r}}{q^{s}}}\right)\cdot\left(\frac{1}{1-\frac{\beta^{2r}}{q^{s}}}\right)\cdots\left(\frac{1}{1-\frac{\beta^{(\lambda-2)r}}{q^{s}}}\right).\]
Le nombre \(r\), dont le plus grand diviseur commun avec \(\lambda-1\) doit être égal à \(e\), pourra toujours être pris égal à l'indice de \(q\); car, en posant
\[r\equiv\operatorname{ind} q\quad [\text{mod. }(\lambda-1)],\]
on a
\[q\equiv\gamma^{r} \Mod{\lambda},\]
et puisque \(q\) appartient à l'exposant \(f\), on aura
\[q^{f}\equiv\gamma^{rf}\equiv 1,\]
d'où l'on conclut que \(r=\operatorname{ind} q\) sera un multiple de \(e\); mais s'il y avait un facteur plus grand de \(r=\operatorname{ind} q\) et \(\lambda-1\), \(f\) ne serait pas le plus petit exposant pour lequel on a \(q^{f}\equiv 1 \Mod{\lambda}\). La substitution de la valeur convenable \(r=\operatorname{ind} q\) donne
\[\left(\frac{1}{1-\frac{1}{q^{fs}}}\right)^{e}=\left(\frac{1}{1-\frac{1}{q^{s}}}\right)\cdot\left(\frac{1}{1-\frac{\beta^{\operatorname{ind} q}}{q^{s}}}\right)\cdot\left(\frac{1}{1-\frac{\beta^{2\operatorname{ind} q}}{q^{s}}}\right)\cdots\left(\frac{1}{1-\frac{\beta^{(\lambda-2)\operatorname{ind} q}}{q^{s}}}\right).\]
Les nombres \(f\) et \(e\) n'étant plus contenus dans cette expression, on voit que le même résultat subsiste non-seulement pour les nombres premiers \(q\), qui appartiennent à l'exposant \(f\), mais aussi pour tous les autres \(q'\), \(q''\), etc., qui appartiennent aux exposants \(f'\), \(f''\), etc. Donc, si l'on fait subir les mêmes transformations à tous les autres facteurs du produit trouvé, on aura cette nouvelle expression de \(R\),
\[R=\frac{s-1}{1-\frac{1}{\lambda^{s}}}\prod\left(\frac{1}{1-\frac{1}{q^{s}}}\right).\prod\left(\frac{1}{1-\frac{\beta^{\operatorname{ind} q}}{q^{s}}}\right).\prod\left(\frac{1}{1-\frac{\beta^{2\operatorname{ind} q}}{q^{s}}}\right)\ldots\prod\left(\frac{1}{1-\frac{\beta^{(\lambda-2)\operatorname{ind} q}}{q^{s}}}\right),\]
où tous les \(\lambda-1\) signes des produits s'étendent sur tous les nombres premiers, excepté le seul \(\lambda\).

Les produits infinis de cette formule sont connus par le célèbre Mémoire de M. Lejeune-Dirichlet sur la Progression arithmétique, lu à \NFolio{K39}{458}l'Académie de Berlin le 27 juillet 1837. Nous ne nous arrêterons pas à développer ici leur transformation en séries infinies très-simples, et la sommation de ces séries, pour le cas de \(s=1\), qu'on trouve dans le premier et dans le quatrième paragraphe du Mémoire cité. En se servant d'une méthode élégante due à Euler, M. Dirichlet a trouvé
\[\prod\frac{1}{1-\frac{\beta^{k\operatorname{ind} q}}{q^{s}}}=\sum\frac{\beta^{k\operatorname{ind} n}}{n^{s}},\]
où le signe sommatoire s'étend à tous les nombres entiers positifs \(n\), non divisibles par \(\lambda\). La substitution des séries au lieu des produits donne
\[R=\frac{s-1}{1-\frac{1}{\lambda^{s}}}\sum\frac{1}{n^{s}}\cdot\sum\frac{\beta^{\operatorname{ind} n}}{n^{s}}\cdot\sum\frac{\beta^{2\operatorname{ind} n}}{n^{s}}\cdots\sum\frac{\beta^{(\lambda-2)\operatorname{ind} n}}{n^{s}}.\]
Maintenant, si l'on fait converger indéfiniment \(s\) vers la limite \(s=1\), on aura, d'après un théorème de M. Dirichlet,
\[(s-1)\sum\frac{1}{n^{s}}=1-\frac{1}{\lambda}\text{ pour }s=1,\]
et puisque les autres séries contenues dans l'expression de \(R\) ne cessent pas d'être convergentes pour \(s=1\), on a
\[R=\sum\frac{\beta^{\operatorname{ind} n}}{n}\cdot\sum\frac{\beta^{2\operatorname{ind} n}}{n}\cdots\sum\frac{\beta^{(\lambda-2)\operatorname{ind} n}}{n}\text{ pour }s=1.\]
Les sommes finies de ces séries, trouvées par M. Dirichlet au § IV du Mémoire cité, peuvent être représentées de la manière suivante:

1°. Si \(k\) est impair,
\[\sum\frac{\beta^{-k\operatorname{ind} n}}{n}=\frac{\pi\sqrt{-1}}{\lambda(\beta^{k}, \alpha)}\left[1+\gamma_1\beta^{k}+\gamma_2+\beta^{2k}\Sic{342}+\gamma_3\beta^{3k}\Sic{343}\ldots+\gamma_{\lambda-2}\beta^{(\lambda-2)k}\right],\]
où \(\gamma_1\), \(\gamma_2\), \(\gamma_3\), \(\ldots\), \(\gamma_{\lambda-2}\) désignent les plus petits restes positifs des puissances correspondantes de la racine primitive \(\gamma\), \(\gamma^{2}\), \(\gamma^{3}\), \(\ldots\), \(\gamma^{\lambda-2}\), pour le module \(\lambda\), et \((\beta^{k}, \alpha)\) l'expression connue de la division du cercle
\[(\beta^{k}, \alpha)=\alpha+\beta^{k}\alpha^{\gamma}+\beta^{2k}\alpha^{\gamma^{2}}+\beta^{3k}\alpha^{\gamma^{3}}+\ldots+\beta^{(\lambda-2)k}\alpha^{\gamma^{(\lambda-2)}};\]

\NFolio{K39}{459}2°. Si \(k\) est pair,
\[\sum\frac{\beta^{-k\operatorname{ind} n}}{n}=\frac{2\left[l e(\alpha)+\beta^{k}l e(\alpha^{\gamma})+\beta^{2k}l e(\alpha^{\gamma^{2}})+\ldots+\beta^{(\mu-1)k}l e\left(\alpha^{\gamma^{\mu-1}}\right)\right]}{(1-\beta^{-k}).(\beta^{k}, \alpha)},\]
où l'on a mis, pour abréger,
\[\mu=\frac{\lambda-1}{2},\]
et où \(e(\alpha)\) désigne l'unité complexe
\[e(\alpha)=\sqrt{\frac{(1-\alpha^{\gamma}).(1-\alpha^{-\gamma})}{(1-\alpha).(1-\alpha^{-1})}}=\pm\frac{\alpha^{\mu(\gamma-1)}(1-\alpha^{\gamma})}{1-\alpha},\]
la même qui nous a donné un système indépendant d'unités dans le deuxième paragraphe de ce Mémoire.

Substituons ces sommes dans l'expression trouvée de \(R\), en faisant, pour abréger,
\[\begin{gathered} 1+\gamma_1\beta+\gamma_2\beta^{2}+\gamma_3\beta^{3}+\ldots+\gamma_{\lambda-2}\beta^{\lambda-2}=\varphi(\beta),\\ \varphi(\beta).\varphi(\beta^{3}).\varphi(\beta^{5})\ldots\varphi(\beta^{\lambda-2})=P, \end{gathered}\]
et comme ci-dessus, dans le \Go{or-16-sII}{§ II},
\[l e(\alpha)+\beta^{2}l e(\alpha\Sic{344})+\beta^{4}l e(\alpha^{\gamma^{2}})+\ldots+\beta^{2\mu-2}l e\left(\alpha^{\gamma^{\mu-1}}\right)=L(\beta^{2}),\]
nous aurons
\[R=\frac{2^{\mu-1}\pi^{\mu}(-1)^{\frac{\mu}{2}}P L(\beta^{2}).L(\beta^{4}).L(\beta^{6})\ldots L(\beta^{2\mu-2})}{\lambda^{\mu}(\beta, \alpha).(\beta^{2}, \alpha)\ldots(\beta^{\lambda-2}, \alpha).(1-\beta^{-2}).(1-\beta^{-4})\ldots(1-\beta^{-(2\mu-2)})}.\]
Or nous avons trouvé, dans le \Go{or-16-sII}{§ II}, qu'en désignant par \(D\) le déterminant des quantités
\[\begin{array}{l} l e(\alpha),\quad l e\left(\alpha^{\gamma}\right),\ldots,\quad l e\left(\alpha^{\gamma^{\mu-2}}\right),\\ l e\left(\alpha^{\gamma}\right),\quad l e\left(\alpha^{\gamma^{2}}\right),\ldots,\quad l e\left(\alpha^{\gamma^{\mu-1}}\right),\\ \hdotsfor{1}\\ l e\left(\alpha^{\gamma^{\mu-2}}\right),\quad l e\left(\alpha^{\gamma^{\mu-1}}\right),\ldots,\quad l e\left(\alpha^{\gamma^{\mu-4}}\right), \end{array}\] \NFolio{K39}{460}on a
\[L(\beta^{2}).L(\beta^{4}).L(\beta^{6})\ldots L(\beta^{2-\mu-2}\Sic{345})=\mu D;\]
de plus, les équations
\[(\beta^{k}, \alpha).(\beta^{-k}, \alpha)=\pm\lambda\text{ et }(\beta^{\mu}, \alpha)=(-1, \alpha)=\pm\sqrt{(-1)^{\mu\lambda}}\Sic{346}\]
donnent
\[(\beta, \alpha).(\beta^{2}, \alpha)\ldots(\beta^{\lambda-2}, \alpha)=\pm\lambda^{\mu+\frac{1}{2}}\Sic{347}\sqrt{(-1)^{\mu}},\]
et l'on a
\[(1-\beta^{-2}).(1-\beta^{-4})\ldots(1-\beta^{2-\mu-2}\Sic{348})=\mu:\]
donc on aura enfin l'expression simplifiée
\[R=\frac{2^{\mu-1}\pi^{\mu}P D}{\lambda^{2\mu-\frac{1}{2}}}\text{ pour }s=1.\]

Après avoir trouvé cette somme de la série \(R\), pour le cas limite \(s=1\), nous venons à la seconde partie de notre recherche, dont le but sera de trouver une nouvelle expression de la même série \(R\), afin que la comparaison de ces deux résultats nous donne le nombre cherché des classes des nombres idéaux.

Dans la série proposée
\[R=\sum\frac{s-1}{[N F(\alpha)]^{s}},\]
où \(F(\alpha)\) représente tous les nombres complexes différents, existants et idéaux, nous séparons les termes suivant les classes diverses auxquelles appartiennent les nombres complexes \(F(\alpha)\). En désignant par \(f(\alpha)\) tous les nombres de la première classe, c'est-à-dire les nombres complexes existants, par \(f_1(\alpha)\) les nombres idéaux de la deuxième classe, par \(f_2(\alpha)\) ceux de la troisième classe, et ainsi de suite; et en nommant \(H\) le nombre de toutes les classes diverses, nous avons
\[R=\sum\frac{s-1}{[N f(\alpha)]^{s}}+\sum\frac{s-1}{[N f_1(\alpha)]^{s}}+\ldots+\sum\frac{s-1}{[N f_{H-1}(\alpha)]^{s}}:\]
il s'agira donc de trouver les sommes de ces \(H\) séries particulières, pour le cas limite \(s=1\). Nous démontrerons ci-après que toutes ces sommes, prises par rapport aux diverses classes des nombres idéaux, \NFolio{K39}{461}sont égales entre elles; c'est pour cette raison que nous nous bornerons ici à trouver seulement la première somme, qui ne contient que les nombres complexes existants.

Tous les nombres complexes existants sont contenus dans la forme
\[f(\alpha)=x\alpha+x_1\alpha^{\gamma}+x_2\alpha^{\gamma^{2}}+\ldots+x_{\lambda-2}\alpha^{\gamma^{\lambda-2}},\]
dans laquelle les coefficients
\[x,\quad x_1,\quad x_2,\ldots,\quad x_{\lambda-2}\]
représentent tous les nombres entiers; mais pour toutes ces valeurs différentes des coefficients, on n'obtiendra pas des nombres complexes différents, car on sait qu'au moyen des unités complexes, le même nombre complexe peut être représenté, par la forme proposée, d'une infinité de manières différentes. Il s'agira donc d'abord de trouver les conditions auxquelles les coefficients
\[x,\quad x_1,\quad x_2,\ldots,\quad x_{\lambda-2}\]
doivent être assujettis, pour que \(f(\alpha)\) ne soit qu'une seule fois contenu dans cette forme. A cet effet, j'observe que \(f'(\alpha)\) étant une expression déterminée du nombre complexe dont il s'agit, on aura toutes les autres expressions du même nombre, en multipliant celui-ci par une unité quelconque; et puisque toutes les unités sont contenues dans la forme
\[\varepsilon(\alpha)=\pm\alpha^{n}\varepsilon_1(\alpha)^{m_1}\varepsilon_2(\alpha)^{m_2}\ldots\varepsilon_{\mu-1}(\alpha)^{m_{\mu-1}},\]
où \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\), \(\ldots\), \(\varepsilon_{\mu-1}(\alpha)\) sont \(\mu-1\) unités fondamentales, la forme
\[f(\alpha)=\pm\alpha^{n}\varepsilon_1(\alpha)^{m_1}.\varepsilon_2(\alpha)^{m_2}\ldots\varepsilon_{\mu-1}(\alpha)^{m_{\mu-1}}f'(\alpha),\]
pour toutes les valeurs entières des exposants \(n\), \(m_1\), \(m_2\), \(\ldots\), \(m_{\mu-1}\), contiendra toutes les expressions possibles du même nombre complexe. Lorsqu'on y change \(\alpha\) en \(\alpha^{-1}\), on obtient, en multipliant,
\[f(\alpha).f(\alpha^{-1})=\varepsilon_1(\alpha)^{2m_1}.\varepsilon_2(\alpha)^{2m_2}\ldots\varepsilon_{\mu-1}(\alpha)^{2m_{\mu-1}}f'(\alpha).f'(\alpha^{-1}).\]
En passant aux logarithmes, et changeant \(\alpha\) en \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), \(\ldots\), \(\alpha^{\gamma^{\mu-2}}\), \NFolio{K39}{462}on a ce système d'équations,
\[\begin{array}{l} \frac{1}{2}l[rf(\alpha).f(\alpha^{-1})]=m_1 l\varepsilon_1(\alpha)+m_2 l\varepsilon_2(\alpha)\Sic{349}\\ \quad+m_{\mu-1}l\varepsilon_{\mu-1}(\alpha)+\frac{1}{2}l[rf'(\alpha).f'(\alpha^{-1})],\\ \frac{1}{2}l[rf(\alpha^{\gamma}).f(\alpha^{-\gamma})]=m_1 l\varepsilon_1(\alpha^{\gamma})+m_2 l\varepsilon_2(\alpha^{\gamma})+\ldots\\ \quad+m_{\mu-1}l\varepsilon_{\mu-1}(\alpha^{\gamma})+\frac{1}{2}l[rf'(\alpha^{\gamma}).f'(\alpha^{-\gamma})],\\ \hdotsfor{1}\\ \frac{1}{2}l\left[rf\left(\alpha^{\gamma^{\mu-2}}\right).f\left(\alpha^{-\gamma^{\mu-2}}\right)\right]=m_1 l\varepsilon_1\left(\alpha^{\gamma^{\mu-2}}\right)+m_2 l\varepsilon_2\left(\alpha^{\gamma^{\mu-2}}\right)+\ldots\\ \quad+m_{\mu-1}l\varepsilon^{\mu-1}\Sic{350}\left(\alpha^{\gamma^{\mu-2}}\right)+\frac{1}{2}l\left[rf'\left(\alpha^{\gamma^{\mu-2}}\right).f'\left(\alpha^{-\gamma^{\mu-2}}\right)\right], \end{array}\]
où le nombre \(r\) est tout à fait arbitraire.

Mettons à présent
\[\begin{array}{l} \frac{1}{2}l[rf'(\alpha).f'(\alpha^{-1})]=y_1 l\varepsilon_1(\alpha)+y_2 l\varepsilon_2(\alpha)+\ldots+y_{\mu-1}l\varepsilon_{\mu-1}(\alpha),\\ \frac{1}{2}l[rf'(\alpha^{\gamma}).f'(\alpha^{-\gamma})]=y_1 l\varepsilon_1(\alpha^{\gamma})+y_2 l\varepsilon_2(\alpha^{\gamma})+\ldots+y_{\mu-1}l\varepsilon_{\mu-1}(\alpha^{\gamma}),\\ \hdotsfor{1}\\ \frac{1}{2}l\left[rf'\left(\alpha^{\gamma^{\mu-2}}\right).f'\left(\alpha^{\gamma^{\mu-2}}\Sic{351}\right)\right]=y_1 l\varepsilon_1\left(\alpha^{\gamma^{\mu-2}}\right)+y_2 l\varepsilon_2\left(\alpha^{\gamma^{\mu-2}}\right)+\ldots\\ \quad+y_{\mu-1}l\varepsilon_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}\right); \end{array}\]
les inconnues \(y_1\), \(y_2\), \(\ldots\), \(y_{\mu-1}\) de ce système d'équations linéaires auront toujours des valeurs finies et déterminées, parce que le déterminant du système, ou bien le déterminant \(\Delta\) du \Go{or-16-sII}{§ II} de ce Mémoire, n'est pas égal à zéro. Ce système d'équations, ajouté au précédent, donne aussi
\[\begin{array}{l} \frac{1}{2}l[rf(\alpha).f(\alpha^{-1})]=(m_1+y_1)l\varepsilon_1(\alpha)+(m_2+y_2)l\varepsilon_2(\alpha)\Sic{352}\\ \quad+(m_{\mu-1}+y_{\mu-1})l\varepsilon_{\mu-1}(\alpha),\\ \frac{1}{2}l[rf(\alpha^{\gamma}).f(\alpha^{-\gamma})]=(m_1+y_1)l\varepsilon_1(\alpha^{\gamma})+(m_2+y_2)l\varepsilon_2(\alpha^{\gamma})\Sic{353}\\ \quad+(m_{\mu-1}+y_{\mu-1})l\varepsilon_{\mu-1}(\alpha^{\gamma}),\\ \hdotsfor{1}\\ \frac{1}{2}l\left[rf\left(\alpha^{\gamma^{\mu-2}}\right).f\left(\alpha^{-\gamma^{\mu-2}}\right)\right]=(m_1+y_1)l\varepsilon_1\left(\alpha^{\gamma^{\mu-2}}\right)\\ \quad+(m_2+y_2)l\varepsilon_2\left(\alpha^{\gamma^{\mu-2}}\right)+\ldots+(m_{\mu-1}+y_{\mu-1})l\varepsilon_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}\right). \end{array}\] \NFolio{K39}{463}On voit par là que les expressions de
\[\frac{1}{2}l[rf'(\alpha).f'(\alpha^{-1})]\text{ et }\frac{1}{2}l r\Sic{354}[rf(\alpha).f(\alpha^{-1})],\]
et celles qu'on en déduit par le changement de \(\alpha\) en \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), \(\ldots\), \(\alpha^{\gamma^{\mu-2}}\), ne diffèrent qu'en ce que les quantités \(y_1\), \(y_2\), \(\ldots\), \(y_{\mu-1}\) sont augmentées des nombres entiers positifs ou négatifs \(m_1\), \(m_2\), \(\ldots\), \(m_{\mu-1}\). On pourra donc toujours choisir convenablement les nombres entiers \(m_1\), \(m_2\), \(\ldots\), \(m_{\mu-1}\), de manière que les quantités \(m_1+y_1\), \(m_2+y_2\), \(\ldots\), \(m_{\mu-1}+y_{\mu-1}\) soient toutes contenues entre les limites \(0\) et \(1\), et par cette condition, les nombres entiers \(m_1\), \(m_2\), \(\ldots\), \(m_{\mu-1}\) seront parfaitement déterminés. Mettant donc, pour abréger,
\[m_1+y_1=z_1,\quad m_2+y_2=z_2,\ldots, m_{\mu-1}+y_{\mu-1}=z_{\mu-1},\]
nous concluons que parmi tous les nombres complexes contenus dans la forme
\[f(\alpha)=\varepsilon_1(\alpha)^{m_1}.\varepsilon_2(\alpha)^{m_2}\ldots\varepsilon_{\mu-1}(\alpha)^{m_{\mu-1}}f'(\alpha),\]
il y aura toujours un, et il n'y aura jamais qu'un seul qui satisfait aux conditions
\[\begin{array}{l} \frac{1}{2}l[rf(\alpha)f(\alpha^{-1})]=z_1 l\varepsilon_1(\alpha)+z_2 l\varepsilon_2(\alpha)+\ldots+z_{\mu-1}l\varepsilon_{\mu-1}(\alpha),\\ \frac{1}{2}l\left[rf\left(\alpha^{\gamma}\right)f\left(\alpha^{-\gamma}\right)\right]=z_1 l\varepsilon_1\left(\alpha^{\gamma}\right)+z_2 l\varepsilon_2\left(\alpha^{\gamma}\right)+\ldots+z_{\mu-1}l\varepsilon_{\mu-1}\left(\alpha^{\gamma}\right),\\ \hdotsfor{1}\\ \frac{1}{2}l\left[rf\left(\alpha^{\gamma^{\mu-2}}\right)f\left(\alpha^{-\gamma^{\mu-2}}\right)\right]=z_1 l\varepsilon_1\left(\alpha^{\gamma^{\mu-2}}\right)+z_2 l\varepsilon_2\left(\alpha^{\gamma^{\mu-2}}\right)+\ldots\\ \quad+z_{\mu-1}l\varepsilon_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}\right), \end{array}\]
\(z_1\), \(z_2\), \(\ldots\), \(z^{\mu-1}\Sic{355}\) désignant des quantités contenues entre les limites \(0\) et \(1\). A cause du facteur \(\pm\alpha^{n}\), qu'il faut encore ajouter pour avoir toutes les expressions de \(f(\alpha)\), facteur qui donne lieu à \(2\lambda\) valeurs différentes, il y aura toujours \(2\lambda\) représentations du nombre \(f(\alpha)\), pour lesquelles les conditions posées seront satisfaites. Il serait facile d'ajouter une nouvelle condition des coefficients, en vertu de laquelle le nombre \(f(\alpha)\) n'aurait qu'une seule représentation; mais il suffira de savoir que le nombre des représentations de \(f(\alpha)\) est exactement égal à \(2\lambda\).

\NFolio{K39}{464}D'après les principes établis par M. Lejeune-Dirichlet dans ses recherches sur diverses applications de l'analyse infinitésimale à la théorie des nombres, on obtient la valeur de la somme
\[\sum\frac{s-1}{[N f(\alpha)]^{s}},\text{ pour }s=1,\]
égale au quotient du nombre des termes de cette série, pour lesquels \(N f(\alpha)\) est inférieur à \(T\), divisé par \(T\), lorsqu'on y fait croître la quantité \(T\) à l'infini. Nous obtiendrons le nombre des termes pour lesquels on a \(N f(\alpha)<T\), en recherchant combien il y a de systèmes de valeurs des coefficients \(x\), \(x_1\), \(\ldots\), \(x_{\lambda-2}\), compatibles aux \(\mu-1\) conditions posées jointes à la condition \(N f(\alpha)<T\), et puis divisant ce nombre par \(2\lambda\). Pour cela, nous changeons les quantités \(x\), \(x_1\), \(\ldots\), \(x_{\lambda-2}\) en \(\frac{x}{t}\), \(\frac{x_1}{t}\), \(\ldots\), \(\frac{x_{\lambda-2}}{t}\); d'où \(f(\alpha)\) se change en \(\frac{f(\alpha)}{t}\), \(N f(\alpha)\) en \(\frac{N f(\alpha)}{t^{\lambda-1}}\); alors les nouvelles quantités \(x\), \(x_1\), \(\ldots\), \(x_{\lambda-1}\Sic{356}\) n'obtiendront plus toutes les valeurs entières compatibles aux conditions posées, mais les valeurs d'une série arithmétique doublement infinie, dont la différence est égale à \(t\). Les \(\mu-1\) conditions pour les nouvelles quantités \(x\), \(x_1\), \(\ldots\), \(x_{\lambda-2}\) ne sont altérées qu'en ce que, au lieu de \(r\) on aura \(\frac{r}{t^{2}}\), et puisque \(r\) est tout à fait arbitraire, on prendra \(r=t^{2}\), ce qui revient à faire \(r=1\) dans les conditions données ci-dessus. De plus, en prenant \(T=\frac{1}{t^{\lambda-1}}\), au lieu de \(N f(\alpha)<T\), on a pour les nouveaux coefficients du nombre \(f(\alpha)\) la condition \(N f(\alpha)<1\). Maintenant, si l'on prend \(t\) infiniment petit, les quantités \(x\), \(x_1\), \(\ldots\), \(x_{\lambda-2}\) seront des variables continues, le nombre des valeurs de \(x\) pourra être représenté sous la forme \(\frac{1}{t}\int dx\), le nombre des valeurs de \(x_1\) sous la forme \(\frac{1}{t}\int dx_1\), etc.; donc le nombre de toutes les combinaisons des valeurs de \(x\), \(x_1\), \(\ldots\), \(x_{\lambda-1}\Sic{357}\) sera donné par l'intégrale multiple
\[\frac{1}{t^{\lambda-1}}\int^{(\lambda-1)}dx.dx_1.dx_2\ldots dx_{\lambda-2},\] \NFolio{K39}{465}ce qui donne, en divisant par \(T=\frac{1}{t^{\lambda-1}}\),
\[\int^{(\lambda-1)}dx.dx_1.dx_2\ldots dx_{\lambda-2}.\]
Nous en concluons que la valeur de la somme proposée, pour le cas de \(s=1\), est donnée par la formule
\[\sum\frac{s-1}{[N f(\alpha)]^{s}}=\frac{1}{2\lambda}\int^{(\lambda-1)}dx.dx_1.dx_2\ldots dx_{\lambda-2},\]
où les intégrations s'étendent sur toutes les valeurs des variables \(x\), \(x_1\), \(\ldots\), \(x_{\lambda-2}\) entre les limites \(-\infty\) et \(+\infty\), qui satisfont à la condition \(N f(\alpha)>1\Sic{358}\) et aux équations
\[\begin{array}{l} \frac{1}{2}l[rf(\alpha).f(\alpha^{-1})]=z_1 l\varepsilon_1(\alpha)+z_2 l\varepsilon_2(\alpha)+\ldots+z_{\mu-1}l\varepsilon_{\mu-1}(\alpha),\\ \frac{1}{2}l\left[rf\left(\alpha^{\gamma}\right).f\left(\alpha^{-\gamma}\right)\right]=z_1 l\varepsilon_1\left(\alpha^{\gamma}\right)+z_2 l\varepsilon_2\left(\alpha^{\gamma}\right)+\ldots+z_{\mu-1}l\varepsilon_{\mu-1}\left(\alpha^{\gamma}\right),\\ \hdotsfor{1}\\ \frac{1}{2}l\left[rf\left(\alpha^{\gamma^{\mu-2}}\right).f\left(\alpha^{-\gamma^{\mu-2}}\right)\right]=z_1 l\varepsilon_1\left(\alpha^{\gamma^{\mu-2}}\right)+z_2 l\varepsilon_2\left(\alpha^{\gamma^{\mu-2}}\right)+\ldots\\ \quad+z_{\mu-1}l\varepsilon_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}\right), \end{array}\]
où les quantités \(z_1\), \(z_2\), \(\ldots\), \(z_{\mu-1}\) sont contenues entre les limites \(0\) et \(1\).

Pour déterminer la valeur de l'intégrale
\[\int^{(\lambda-1)}dx.dx_1.dx_2\ldots dx_{\lambda-2}=I,\]
nous y appliquerons quelques transformations successives, qui seront effectuées d'après les règles connues pour la transformation des intégrales multiples.

D'abord nous introduirons les nouvelles variables \(y\), \(y_1\), \(y_2\), \(\ldots\), \(y_{\lambda-2}\), liées aux variables \(x\), \(x_1\), \(x_2\), \(\ldots\), \(x_{\lambda-2}\) par les équations
\[y=f(\alpha),\quad y_1=f\left(\alpha^{\gamma}\right),\quad y_2=f\left(\alpha^{\gamma^{2}}\right),\ldots,\quad y_{\lambda-2}=f\left(\alpha^{\gamma^{\lambda-2}}\right).\] \NFolio{K39}{466}Les différentielles partielles des nouvelles variables, prises par rapport aux variables \(x\), \(x_1\), \(\ldots\), \(x^{\lambda-2}\Sic{359}\), sont données par la formule
\[\frac{dy_k}{dx_h}=\alpha^{\gamma^{k+h}},\]
d'où il suit que le déterminant
\[\sum\left(\pm\frac{dy}{dx}\cdot\frac{dy_1}{dx_1}\cdots\frac{dy_{\lambda-2}}{dx_{\lambda-2}}\right)\]
sera le déterminant des quantités
\[\begin{array}{llll} \alpha, & \alpha\gamma\Sic{360}, & \alpha^{\gamma^{2}},\ldots, & \alpha^{\gamma^{\lambda-2}},\\ \alpha^{\gamma}, & \alpha^{\gamma^{2}}, & \alpha^{\gamma^{3}},\ldots, & \alpha,\\ \hdotsfor{4}\\ \alpha^{\gamma^{\lambda-2}}, & \alpha, & \alpha^{\gamma},\ldots, & \alpha^{\gamma^{\lambda-3}}, \end{array}\]
qu'on sait être égal au produit des différences de toutes ces quantités prises deux à deux,
\[\begin{array}{r} \left(\alpha-\alpha^{\gamma}\right).\left(\alpha-\alpha^{\gamma^{2}}\right)\ldots\left(\alpha-\alpha^{\gamma^{\lambda-2}}\right),\\ \left(\alpha^{\gamma}-\alpha^{\gamma^{2}}\right)\ldots\left(\alpha^{\gamma}-\alpha^{\gamma^{\lambda-2}}\right),\\ \hdotsfor{1}\\ \left(\alpha^{\gamma^{\lambda-3}}-\alpha^{\gamma^{\lambda-2}}\right). \end{array}\]
Ce produit, qui contient \(\frac{(\lambda-1)(\lambda-2)}{2}\) facteurs premiers de \(\lambda\), est égal à la puissance \(\lambda^{\frac{\lambda-2}{2}}\), d'où résulte
\[\sum\left(\pm\frac{dy}{dx}\cdot\frac{dy_1}{dx_1}\cdots\frac{dy_{\lambda-2}}{dx_{\lambda-2}}=\lambda^{\frac{\lambda-2}{2}}\right)\Sic{361};\]
et puisqu'on obtient l'intégrale multiple transformée en divisant par ce déterminant, on aura la première transformée
\[I=\frac{1}{\lambda^{\frac{\lambda-2}{2}}}\int^{(\lambda-1)}dy dy_1\ldots dy_{\lambda-2}.\] \NFolio{K39}{467}Transformons de nouveau par les substitutions
\[\begin{array}{r} l y=\upsilon+\omega\sqrt{-1}, l y_1=\upsilon_1+\omega_1\sqrt{-1},\ldots, l y_{\mu-1}=\upsilon_{\mu-1}+\omega_{\mu-1}\sqrt{-1},\\ l y_{\mu}=\upsilon-\omega\sqrt{-1},\quad l y_{\mu+1}=\upsilon_1-\omega_1\sqrt{-1},\ldots,\\ l y_{2\mu+1}\Sic{362}=\upsilon_{\mu-1}-\omega_{\mu-1}\sqrt{-1}, \end{array}\]
nous aurons en général
\[\frac{dy_k}{y_k}=d\upsilon_k+\sqrt{-1}d\omega_k,\quad\frac{dy_{k+\mu}}{y_{k+\mu}}=d\upsilon_k-\sqrt{-1}d\omega_k.\]
Alors au lieu de \(dy_k dy_{k+\mu}\) dans l'intégrale multiple, il faudra substituer l'expression
\[\left(\frac{dy_k}{d\upsilon_k}\cdot\frac{dy_{k+\mu}}{d\omega_k}-\frac{dy_k}{d\omega_k}\cdot\frac{dy_{k+\mu}}{d\upsilon_k}\right)d\upsilon_k d\omega_k,\]
qui se réduit à
\[-2\sqrt{-1}e^{2\upsilon_k}d\upsilon_k.d\omega_k,\]
et l'on aura l'intégrale transformée
\[I=\frac{2^{\mu}}{\lambda^{\frac{\lambda-2}{2}}}\int^{(\lambda-1)}e^{2\upsilon}.e^{2\upsilon_1}\ldots e^{2\upsilon_{\mu-1}}d\upsilon d\upsilon_1\ldots d\upsilon_{\mu-1}d\omega d\omega_1\ldots d\omega_{\mu-1}.\]
Ayant posé
\[f\left(\alpha^{\gamma^{k}}\right)=y_k=e^{\upsilon_k+\omega_k\sqrt{-1}},\quad f\left(\alpha^{-\gamma^{k}}\right)=y_{k+\mu}=e^{\upsilon_k-\omega_k\sqrt{-1}},\]
nous avons
\[f\left(\alpha^{\gamma^{k}}\right).f\left(\alpha^{-\gamma^{k}}\right)=e^{2\upsilon_k},\quad\upsilon_k=\frac{1}{2}l\left[f\left(\alpha^{\gamma^{k}}\right).f\left(\alpha^{-\gamma^{k}}\right)\right];\]
les limites des nouvelles variables seront donc déterminées par les équations
\[\begin{array}{l} \upsilon=z_1 l\varepsilon_1(\alpha)+z_2 l\varepsilon_2(\alpha)+\ldots+z_{\mu-1}l\varepsilon_{\mu-1}(\alpha),\\ \upsilon_1=z_1 l\varepsilon_1\left(\alpha^{\gamma}\right)+z_2 l\varepsilon_2\left(\alpha^{\gamma}\right)+\ldots+z_{\mu-1}l\varepsilon_{\mu-1}\left(\alpha^{\gamma}\right),\\ \hdotsfor{1}\\ \upsilon_{\mu-2}=z_1 l\varepsilon_1\left(\alpha^{\gamma^{\mu-2}}\right)+z_2 l\varepsilon_2\left(\alpha^{\gamma^{\mu-2}}\right)+\ldots+z_{\mu-1}l\varepsilon_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}\right), \end{array}\] \NFolio{K39}{468}où \(z_1\), \(z_2\), \(\ldots\), \(z_{\mu-1}\) sont contenus entre les limites \(0\) et \(1\). La condition \(N f(\alpha)<1\) donne, en outre,
\[e^{2\upsilon}.e^{2\upsilon_1}\ldots e^{2\upsilon_{\mu-1}}\]
entre les limites \(0\) et \(1\).

Les \(\mu\) variables \(\omega\), \(\omega_1\), \(\ldots\), \(\omega_{\mu-1}\), qui ne sont pas limitées par ces conditions, sont données comme fonctions des variables primitives \(x\), \(x_1\), \(\ldots\), \(x_{\lambda-2}\) par l'équation
\[\operatorname{tang}(\omega_k)=\frac{f\left(\alpha^{\gamma^{k}}\right)-f\left(\alpha^{-\gamma^{k}}\right)}{\sqrt{-1}\left[f\left(\alpha^{\gamma^{k}}\right)+f\left(\alpha^{-\gamma^{k}}\right)\right]},\]
expression où les quantités imaginaires disparaissent d'elles-mêmes; et, puisque les quantités \(x\), \(x_1\), \(\ldots\), \(x_{\lambda-2}\) peuvent varier entre les limites \(-\infty\) et \(+\infty\), on voit que la même chose aura lieu pour \(\operatorname{tang}(\omega_k)\): et, en considérant encore que \(\sin\omega_k\) et \(\cos\omega_k\) peuvent avoir toutes les valeurs entre les limites \(-1\) et \(+1\), on conclut que les limites des variables \(\omega\), \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_{\mu-1}\) seront \(-\frac{\pi}{2}\) et \(+\frac{3\pi}{2}\), ou tout autre intervalle de \(2\pi\). En effectuant les intégrations par rapport à ces variables, entre les limites \(-\frac{\pi}{2}\) et \(+\frac{3\pi}{2}\), on a
\[I=\frac{2^{2\mu}\pi^{\mu}}{\lambda^{\frac{\lambda-2}{2}}}\int^{(\mu)}e^{2\upsilon}.e^{2\upsilon_1}\ldots e^{2\upsilon_{\mu-1}}d\upsilon.d\upsilon_1\ldots d\upsilon_{\mu-1}.\]
Intégrons à présent par rapport à la variable \(\upsilon_{\mu-1}\), nous aurons
\[\int e^{2\upsilon_{\mu-1}}d\upsilon_{\mu-1}=\frac{1}{2}e^{2\upsilon_{\mu-1}},\]
les limites de cette intégration étant données par la condition \(e^{2\upsilon}.e^{2\upsilon_1}\ldots e^{2\upsilon_{\mu-1}}\begin{smallmatrix}>0\\<1\end{smallmatrix}\), et celles de \(e^{2\upsilon_{\mu-1}}\) étant \(0\) et \(e^{-2\upsilon}.e^{-2\upsilon_1}\ldots e^{2\upsilon_{\mu-2}}\Sic{363}\). L'intégration entre ces limites donne le résultat très-simple
\[\frac{2^{2\mu-2}\pi^{\mu}}{\lambda^{\frac{\lambda-2}{2}}}\Sic{364}\int^{(\mu-1)}d\upsilon.d\upsilon_1\ldots d\upsilon_{\mu-2}.\]

Il nous reste encore à effectuer la dernière transformation de cette \NFolio{K39}{469}intégrale, qui consiste dans la substitution des variables \(z_1\), \(z_2\), \(\ldots\), \(z_{\mu-1}\), données par les équations
\[\begin{array}{rl} \upsilon&=z_1 l\varepsilon_1(\alpha)+z_2 l\varepsilon_2(\alpha)+\ldots+z_{\mu-1} l\varepsilon_{\mu-1}(\alpha), \\ \upsilon_2\Sic{365}&=z_1 l\varepsilon_1\left(\alpha^{\gamma}\right)+z_2 l\varepsilon_2\left(\alpha^{\gamma}\right)+\ldots+z_{\mu-1} l\varepsilon_{\mu-1}\left(\alpha^{\gamma}\right), \\ \hdotsfor{2} \\ \upsilon_{\mu-2}&=z_1 l\varepsilon_1\left(\alpha^{\gamma^{\mu-2}}\right)+z_2 l\varepsilon_2\left(\alpha^{\gamma^{\mu-2}}\right)+\ldots+z_{\mu-1} l\varepsilon_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}\right), \end{array}\]
au lieu des variables \(\upsilon\), \(\upsilon_1\), \(\ldots\), \(\upsilon_{\mu-2}\). En désignant, comme ci-dessus, par \(\Delta\) le déterminant de ce système d'équations linéaires, nous avons tout de suite l'intégrale transformée, et, parce que toutes les intégrations par rapport aux variables \(z_1\), \(z_2\), \(\ldots\), \(z_{\mu-1}\), doivent être prises entre les limites \(0\) et \(1\), la nouvelle intégrale est évidemment égale à l'unité. Donc la valeur cherchée de l'intégrale \(I\) devient
\[I=\frac{2^{2\mu-1}\pi^{\mu}\Delta}{\lambda^{\frac{\lambda-2}{2}}}.\]
De là résulte cette expression de la somme proposée
\[\sum\frac{s-1}{[N f(\alpha)]^{s}}=\frac{2^{2\mu-2}\pi^{\mu}\Delta}{\lambda^{\frac{\lambda}{2}}}, \text{ pour } s=1.\]

Nous allons maintenant démontrer que toutes les autres sommes partielles de l'expression
\[\sum\frac{s-1}{[N F(\alpha)]^{s}}=\sum\frac{s-1}{[N f(\alpha)]^{s}}+\sum\frac{s-1}{[N f_1(\alpha)]^{s}}+\ldots\Sic{366}\sum\frac{s-1}{[N f_{H-1}(\alpha)]^{s}}\]
ont les mêmes valeurs que la première, que nous venons de trouver. Pour cela, soit \(\varphi(\alpha)\) un multiplicateur idéal qui, joint aux nombres idéaux de la classe \(f_k(\alpha)\), les rend tous existants, et posons
\[\varphi(\alpha) f_k(\alpha)=F_k(\alpha);\]
nous aurons
\[\sum\frac{s-1}{[N f_k(\alpha)]^{s}}=N\varphi(\alpha)\sum\frac{s-1}{[N F_k(\alpha)]^{s}}, \text{ pour } s=1,\] \NFolio{K39}{470}où \(F_k(\alpha)\) désigne tous les nombres complexes existants qui ont le facteur idéal \(\varphi(\alpha)\). La recherche de la valeur de la somme
\[\sum\frac{s-1}{[N F_k(\alpha)]^{s}}, \text{ pour } s=1,\]
se fera de la même manière que celle de la somme trouvée ci-dessus, avec la seule différence qu'il y aura quelques conditions de plus pour les coefficients des nombres \(F_k(\alpha)\), pour exprimer que \(F_k(\alpha)\) doit contenir le facteur idéal \(\varphi(\alpha)\). Supposons que \(\varphi(\alpha)\) contient un certain facteur premier idéal de \(q\), \(m\) fois, de plus un facteur premier idéal de \(q'\), \(m'\) fois, etc., où \(q\), \(q'\), etc., appartiennent respectivement aux exposants \(f\), \(f'\), etc.; la condition que \(F_k(\alpha)\) soit divisible par \(\varphi(\alpha)\) sera exprimée par \(f\) congruences linéaires pour les coefficients de \(F_k(\alpha)\) par rapport au module \(q^{m}\), de plus par \(f'\) congruences linéaires pour le module \(q'^{m'}\), etc. Or il est clair qu'étant donné \(f\) congruences linéaires par rapport aux coefficients du nombre \(F_k(\alpha)\), pour le module \(q^{m}\), le nombre de tous les systèmes des valeurs convenables de ces coefficients se réduira à la \(q^{mf\text{ième}}\) partie; de même, les \(f'\) congruences pour le module \(q'^{m'}\) réduiront ce nombre de valeurs à la \(q'^{m'f'\text{ième}}\) partie, et ainsi de suite. On en conclut que la valeur de la somme proposée sera égale à la \(q^{mf}.q'^{m'f'}\ldots^{\text{ième}}\) partie de la valeur de la somme trouvée ci-dessus, et, puisque le produit \(q^{mf}.q'^{m'f'}\ldots\) est égal à la norme \(N\varphi(\alpha)\), on aura
\[\sum\frac{s-1}{[N F_k(\alpha)]^{s}}=\frac{1}{N\varphi(\alpha)}\sum\frac{s-1}{[N f(\alpha)]^{s}}, \text{ pour } s=1;\]
enfin cette équation, jointe à la précédente, donne
\[\sum\frac{s-1}{[N f_k(\alpha)]^{s}}=\sum\frac{s-1}{[N f(\alpha)]^{s}}, \text{ pour } s=1,\]
ce qu'il fallait démontrer.

Le nombre des sommes partielles qui donnent la somme totale \(R\) étant égal à \(H\), nous avons
\[R=H\sum\frac{s-1}{[N f(\alpha)]^{s}}, \text{ pour } s=1;\]
d'où, en substituant la valeur trouvée de cette somme, nous avons la \NFolio{K39}{471}nouvelle expression
\[R=\frac{2^{2\mu-2}\pi^{\mu}\Delta H}{\lambda^{\frac{\lambda}{2}}};\]
ce qui, comparé à la valeur de la même série \(R\), trouvée dans la première partie de cette recherche,
\[R=\frac{2^{\mu-1}\pi^{\mu}P.D}{\lambda^{2\mu-\frac{1}{2}}},\]
donne l'expression cherchée du nombre des classes des nombres complexes idéaux
\[H=\frac{P.D}{(2\lambda)^{\mu-1}.\Delta}.\]
Je répète que dans cette formule la lettre \(P\) désigne le produit
\[P=\varphi(\beta).\varphi(\beta^{3}).\varphi(\beta^{5})\ldots\varphi(\beta^{\lambda-2}),\]
où \(\beta\) est une racine primitive de l'équation \(\beta^{\lambda-1}=1\), et où
\[\varphi(\beta)=1+\gamma_1\beta+\gamma_2\beta^{2}+\gamma_3\beta^{3}+\ldots+\gamma_{\lambda-2}\beta^{\lambda-2},\]
\(\gamma_1\), \(\gamma_2\), \(\gamma_3\), \(\ldots\), \(\gamma_{\lambda-2}\) étant les plus petits restes positifs des puissances \(\gamma\), \(\gamma^{2}\), \(\gamma^{3}\), \(\ldots\), \(\gamma^{\lambda-2}\) d'une racine primitive \(\gamma\) pour le module \(\lambda\). La lettre \(\mu\) n'est qu'un signe abrégé de \(\frac{\lambda-1}{2}\). \(D\) désigne le déterminant des quantités
\[\begin{array}{lll} l e(\alpha), & l e\left(\alpha^{\gamma}\right),\ldots, & l e\left(\alpha^{\gamma^{\mu-2}}\right), \\ l e\left(\alpha^{\gamma}\right), & l e\left(\alpha^{\gamma^{2}}\right),\ldots, & l e\left(\alpha^{\gamma^{\mu-1}}\right), \\ \hdotsfor{3} \\ l e\left(\alpha^{\gamma^{\mu-2}}\right), & l e\left(\alpha^{\gamma^{\mu-1}}\right),\ldots, & l e\left(\alpha^{\gamma^{\mu-4}}\right), \end{array}\]
où
\[e(\alpha)=\sqrt{\frac{(1-\alpha^{\gamma}).(1-\alpha^{-\gamma})}{(1-\alpha)(1-\alpha^{-1})}}=\pm\frac{\alpha^{\mu(\gamma-1)}(1-\alpha^{\gamma})}{1-\alpha}.\] \NFolio{K39}{472}\(\Delta\) désigne le déterminant des quantités
\[\begin{array}{lll} l\varepsilon_1(\alpha), & l\varepsilon_2(\alpha),\ldots, & l\varepsilon_{\mu-1}(\alpha), \\ l\varepsilon_1(\alpha^{\gamma}), & l\varepsilon\Sic{367}(\alpha^{\gamma}),\ldots, & l\varepsilon_{\mu-1}(\alpha^{\gamma}), \\ \hdotsfor{3} \\ l\varepsilon_1\left(\alpha^{\gamma^{\mu-2}}\right), & l\varepsilon_2\left(\alpha^{\gamma^{\mu-2}}\right),\ldots, & l\varepsilon_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}\right), \end{array}\]
où \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\), \(\ldots\), \(\varepsilon_{\mu-1}(\alpha)\) représentent un système de \(\mu-1\) unités fondamentales.

Nous terminerons ce paragraphe en faisant quelques remarques sur la formule trouvée pour le nombre \(H\) des classes des nombres complexes idéaux. D'abord nous observons que le nombre \(H\) consiste de deux facteurs entiers bien distincts, le premier égal à \(\frac{P}{(2\lambda)^{\mu-1}}\), le second égal à \(\frac{D}{\Delta}\). On démontre aisément que le premier de ces facteurs est un nombre entier, en faisant voir que le produit \(P\) contient \((\mu-1)\) fois le facteur \(2\), et autant de fois le facteur \(\lambda\); pour le second facteur, cela découle immédiatement de l'observation faite à la fin du \Go{or-16-sII}{§ II} de ce Mémoire. Pour le cas de \(\lambda=5\), nous avons trouvé que l'unité \(e(\alpha)\) est une unité fondamentale, d'où il suit \(D=\Delta\); donc on a
\[\frac{D}{\Delta}=1, \text{ pour } \lambda=5.\]
Pour le cas de \(\lambda=7\), on trouve sans difficulté que \(e(\alpha)\) et \(e(\alpha^{\gamma})\) sont encore deux unités fondamentales; donc on a de même
\[D=\Delta \text{ et } \frac{D}{\Delta}=1, \text{ pour } \lambda=7.\]
Mais si \(\lambda\) est plus grand, le calcul effectif de ce second facteur est très-pénible, parce qu'il exige qu'on recherche d'abord un système d'unités fondamentales. Le calcul du premier facteur \(\frac{P}{(2\lambda)^{\mu-1}}\), que nous désignerons simplement comme fonction de \(\lambda\) par \(P'(\lambda)\), n'offre pas cette difficulté; je l'ai calculé pour toutes les valeurs du nombre premier \(\lambda\) \NFolio{K39}{473}de la première centaine. Voici les résultats de ce calcul:
\[\begin{array}{ll} P'(3)=1, & P'(43)=211, \\ P'(5)=1, & P'(47)=695=5.139, \\ P'(7)=1, & P'(53)=4889, \\ P'(11)=1, & P'(59)=41241=3.59.233, \\ P'(13)=1, & P'(61)=76301=41.1861, \\ P'(17)=1, & P'(67)=853513=67.12739, \\ P'(19)=1, & P'(71)=5472271=7.7.29.3851, \\ P'(23)=3, & P'(73)=11957417=89.134353, \\ P'(29)=8, & P'(79)=60087849=5.53.377911, \\ P'(31)=9, & P'(83)=838216959=3.279405653, \\ P'(37)=37, & P'(89)=13379363737=113.118401449, \\ P'(41)=121, & P'(97)=411322823001\Sic{368}=3457.118982593. \end{array}\]

On voit que ces nombres vont en croissant avec une rapidité extraordinaire. La loi asymptotique des valeurs de ce premier facteur du nombre des classes \(H\) est exprimée par la formule
\[P'(\lambda)=\frac{P}{(2\lambda)^{\mu-1}}=\frac{\lambda^{\frac{\lambda+3}{4}}}{2^{\frac{\lambda-3}{2}}.\pi^{\frac{\lambda-1}{2}}},\]
dont je me réserve la démonstration et les développements ultérieurs à une autre occasion.

\Head{\SecMark{16-sIX}{§ IX. Deux recherches spéciales concernant le nombre des classes des nombres complexes idéaux et les unités complexes}§ IX.\NL Deux recherches spéciales concernant le nombre des classes des nombres complexes idéaux et les unités complexes.}
En examinant les valeurs du premier facteur du nombre \(H\), données dans le paragraphe précédent, on voit que, pour les trois nombres premiers de la première centaine
\[\lambda=37, \quad \lambda=59 \text{ et } \lambda=67,\] \NFolio{K39}{474}le nombre \(H\) est divisible par \(\lambda\). Pour de telles valeurs de \(\lambda\), les nombres complexes sont doués de quelques propriétés singulières, de manière que ces valeurs de \(\lambda\) se présentent dans plusieurs recherches générales comme cas d'exception qui exigent des méthodes particulières. C'est pour cette raison que nous nous proposons ici le problème \emph{de trouver tous les nombres premiers \(\lambda\) pour lesquels le nombre \(H\) des classes des nombres complexes idéaux est divisible par \(\lambda\).}

Nous commençons par discuter le premier facteur \(\frac{P}{(2\lambda)^{\mu-1}}\) du nombre
\[H=\frac{P}{(2\lambda)^{\mu-1}}\cdot\frac{D}{\Delta},\]
où nous avons posé
\[\begin{aligned} P&=\varphi(\beta).\varphi(\beta^{3}).\varphi(\beta^{5})\ldots\varphi(\beta^{\lambda-2}), \\ \varphi(\beta)&=1+\gamma_1\beta+\gamma_2\beta^{2}+\gamma_3\beta^{3}+\ldots+\gamma_{\lambda-2}\beta^{\lambda-2}. \end{aligned}\]
En multipliant par \(\gamma\beta-1\), on a la formule
\[\begin{aligned} (\gamma\beta-1)\varphi(\beta)=(\gamma\gamma_{\lambda-2}-1)&+(\gamma-\gamma_1)\beta+(\gamma\gamma_1-\gamma_2)\beta^{2}+\ldots \\ &+(\gamma\gamma_{\lambda-3}-\gamma_{\lambda-2})\beta^{\lambda-2}, \end{aligned}\]
dans laquelle tous les coefficients sont divisibles par \(\lambda\); car, en substituant
\[\gamma_{k-1}\equiv\gamma^{k-1} \text{ et } \gamma_k\equiv\gamma^{k} \Mod{\lambda},\]
on a
\[\gamma\gamma_{k-1}-\gamma_k\equiv\gamma\gamma^{k-1}-\gamma^{k}\equiv 0 \Mod{\lambda}.\]
Donc, en posant
\[\gamma\gamma_{k-1}-\gamma_k=\lambda b_k\]
et
\[b_0+b_1\beta+b_2\beta^{2}+\ldots+b_{\lambda-2}\beta^{\lambda-2}=\psi(\beta),\]
l'équation précédente donne
\[(\gamma\beta-1)\varphi(\beta)=\lambda\psi(\beta).\]
En changeant \(\beta\) en \(\beta^{3}\), \(\beta^{5}\), \(\ldots\), \(\beta^{\lambda-2}\) et multipliant, on trouve
\[(\gamma\beta-1).(\gamma\beta^{3}-1)\ldots(\gamma\beta^{\lambda-2}-1)P=\lambda^{\mu}\psi(\beta).\psi(\beta^{3})\ldots\psi(\beta^{\lambda-2}),\] \NFolio{K39}{475}et, comme on a
\[(\gamma\beta-1).(\gamma\beta^{3}-1).(\gamma\beta^{5}-1)\ldots(\gamma\beta^{\lambda-2}-1)=\gamma^{\mu}+1,\]
cette équation devient
\[(\gamma^{\mu}+1)P=\lambda^{\mu}\psi(\beta).\psi(\beta^{3})\ldots\psi(\beta^{\lambda-2}).\]
Le nombre \(\gamma^{\mu}+1\), \(\gamma\) étant une racine primitive et \(\mu=\frac{\lambda-1}{2}\), est toujours divisible par \(\lambda\), on pourra donc poser \(\gamma^{\mu}+1=\lambda G\), où \(G\) est un entier; on pourra aussi toujours choisir la racine primitive \(\gamma\), telle que \(\gamma^{\mu}+1\) ne soit pas divisible par \(\lambda^{2}\), c'est-à-dire que \(G\) ne soit pas divisible par \(\lambda\). Cela étant, on aura
\[2^{\mu-1}G\cdot\frac{P}{(2\lambda)^{\mu-1}}=\psi(\beta).\psi(\beta^{3})\ldots\psi(\beta^{\lambda-2}),\]
et, puisqu'en substituant la racine primitive \(\gamma\) de la congruence
\[\gamma^{\lambda-1}\equiv 1 \Mod{\lambda}\]
à la racine de l'équation
\[\beta^{\lambda-1}=1,\]
on a évidemment
\[\psi(\beta).\psi(\beta^{3})\ldots\psi(\beta^{\lambda-2})\equiv\psi(\gamma).\psi(\gamma^{3})\ldots\psi(\gamma^{\lambda-2}) \Mod{\lambda},\]
cette équation donne la congruence
\[2^{\mu-1}G\cdot\frac{P}{(2\lambda)^{\mu-1}}\equiv\psi(\gamma).\psi(\gamma^{3})\ldots\psi(\gamma^{\lambda-2}) \Mod{\lambda}.\]
Il suit de là que le premier facteur \(\frac{P}{(2\lambda)^{\mu-1}}\) du nombre des classes \(H\) sera ou ne sera pas divisible par \(\lambda\), selon que parmi les facteurs du produit \(\psi(\gamma).\psi(\gamma^{3})\ldots\psi(\gamma^{\lambda-2})\) il y en a un ou il n'y en a aucun divisible par \(\lambda\). Ainsi tout se réduit à examiner si la congruence
\[\begin{aligned} \psi(\gamma^{2n-1})=b_0+b_1\gamma^{2n-1}&+b_2\gamma^{2(2n-1)}+\ldots \\ &+b_{\lambda-2}\gamma^{(\lambda-2)(2n-1)}\equiv 0 \Mod{\lambda} \end{aligned}\]
est ou n'est pas remplie pour une quelconque des valeurs de \(n=1\), \(2\), \(3\), \(\ldots\), \(\mu\).

\NFolio{K39}{476}En divisant par \(\gamma^{2n-1}\), puis changeant les exposants \(1\), \(2\), \(3\), \(\ldots\), \(\lambda-1\) en indice, au moyen de la congruence \(\gamma^{k}\equiv\gamma_k \Mod{\lambda}\), on aura la congruence équivalente
\[b_0\gamma_{\lambda-2}^{2n-1}+b_1+b_2\gamma_1^{2n-1}+b_3\gamma_2^{2n-1}+\ldots+b_{\lambda-2}\gamma_{\lambda-3}^{3n-1}\Sic{369}\equiv 0 \Mod{\lambda}.\]
Or il suit de la définition même des coefficients \(\lambda b_k=\gamma\gamma_{k-1}-\gamma_k\) qu'on a \(b_k=0\), pour toutes les valeurs de \(\gamma_{k-1}\) comprises entre les limites \(0\) et \(\frac{\lambda}{\gamma}\), \(b_k=1\) pour toutes les valeurs de \(\gamma_{k-1}\) comprises entre les limites \(\frac{\lambda}{\gamma}\) et \(\frac{2\lambda}{\gamma}\), et généralement \(b_k=s\) pour toutes les valeurs comprises entre les limites \(\frac{s\lambda}{\gamma}\) et \(\frac{(s+1)\lambda}{\gamma}\). Donc, en comprenant tous les termes de cette congruence, pour lesquels les coefficients \(b_k\) ont la même valeur, et en désignant généralement par \(t_s\) le plus grand entier contenu dans \(\frac{s\lambda}{\gamma}\), on pourra la mettre sous cette forme,
\[\begin{array}{l} 1[(t_1+1)^{2n-1}+(t_1+2)^{2n-1}+\ldots+t_2^{2n-1}], \\ +2[(t_2+1)^{2n-1}+(t_2+2)^{2n-1}+\ldots+t_3^{2n-1}], \\ \hdotsfor{1} \\ +(\gamma-1)[(t_{\gamma-1}+1)^{2n-1}+(t_{\gamma-1}+2)^{2n-1}+\ldots \\ +(\lambda-1)^{2n-1}]\equiv 0 \Mod{\lambda}. \end{array}\]

Nous nous servirons ici de la fonction rationnelle et entière de la variable \(x\),
\[\chi(x)=\frac{x^{2n}}{\Pi_{2n}}-\frac{x^{2n-1}}{2\Pi_{2n-1}}+\frac{B_1 x^{2n}}{\Pi_{2n-2}\Pi_2}\Sic{370}-\frac{B_2 x^{2n-2}}{\Pi_{2n-4}\Pi_4}\Sic{371}+\ldots+\frac{(-1)^{n}B_{n-1}x^{2}}{\Pi_2\Pi_{2n-2}},\]
dans laquelle \(B_1\), \(B_2\), \(\ldots\), \(B_{n-1}\) désignent les nombres bernoulliens, et \(\Pi_r\) le produit \(1.2.3\ldots r\). Dans le cas où \(x\) est un nombre entier positif, la fonction \(\chi(x)\) exprime la série des puissances \((2n-1)^{\text{ièmes}}\) des nombres naturels, car on a la formule connue
\[1^{2n-1}+2^{2n-1}+3^{2n-1}+\ldots+(x-1)^{2n-1}=\Pi_{2n-1}\chi(x).\] \NFolio{K39}{477}Au moyen de cette formule, la congruence proposée se représente de la manière suivante:
\[\begin{array}{l} \chi(t_2+1)-\chi(t_1+1) \\ +2[\chi(t_3+1)-\chi(t_2+1)]+3[\chi(t_4+1)-\chi(t_3+1)]+\ldots \\ +(\gamma-1)[\chi(\lambda)-\chi(t_{\gamma-1}+1)]\equiv 0 \Mod{\lambda}, \end{array}\]
ou, plus simplement,
\[\chi(t_1+1)+\chi(t_2+1)+\chi(t_3+1)+\ldots+\chi(t_{\gamma-1}+1)\equiv 0 \Mod{\lambda}.\]
Le nombre \(t_s\) étant le plus grand entier contenu dans la fraction \(\frac{s\lambda}{\gamma}\), pourra être mis sous la forme
\[t_s=\frac{s\lambda-r_s}{\gamma},\]
où \(r_s\) sera un nombre positif, moindre que \(\gamma\), et la congruence proposée prendra la forme
\[\begin{aligned} \chi\left(\frac{\lambda-r_1+\gamma}{\gamma}\right)&+\chi\left(\frac{2\lambda-r_2+\gamma}{\gamma}\right)+\ldots \\ &+\chi\left(\frac{(\gamma-1)\lambda-r_{\gamma-1}+\gamma}{\gamma}\right)\equiv 0 \Mod{\lambda}; \end{aligned}\]
d'où, en négligeant les multiples du module \(\lambda\), on aura la congruence simplifiée
\[\chi\left(\frac{\gamma-r_1}{\gamma}\right)+\chi\left(\frac{\gamma-r_2}{\gamma}\right)+\ldots+\chi\left(\frac{\gamma-r_{\gamma-1}}{\gamma}\right)\equiv 0 \Mod{\lambda},\]
dans laquelle on pourra faire disparaître les fractions en multipliant par les dénominateurs, dont aucun ne contient le facteur \(\lambda\). Les nombres \(r_1\), \(r_2\), \(\ldots\), \(r_{\gamma-1}\) coïncident avec les nombres \(1\), \(2\), \(3\), \(\ldots\), \(\gamma-1\), pris dans un ordre convenable; car on sait qu'ils sont tous positifs, moindres que \(\gamma\), et l'on démontre aisément qu'ils sont tous différents entre eux. Donc, en mettant \(1\), \(2\), \(\ldots\), \(\gamma-1\), au lieu de \(r_1\), \(r_2\), \(\ldots\), \(r_{\gamma-1}\), on obtient la congruence
\[\chi\left(\frac{1}{\gamma}\right)+\chi\left(\frac{2}{\gamma}\right)+\chi\left(\frac{3}{\gamma}\right)+\ldots+\chi\left(\frac{\gamma-1}{\gamma}\right)\equiv 0 \Mod{\lambda}.\]

Pour obtenir l'expression la plus simple de cette congruence, nous \NFolio{K39}{478}développerons ici une formule nouvelle, contenant une propriété curieuse de la fonction \(\chi(x)\). Pour cela, nous partons du développement en série, ordonnée suivant les cosinus des multiples de \(2x\pi\),
\[\chi(x)=\frac{(-1)^{n}B_n}{\Pi_{2n}}-\frac{(-1)^{n}2}{(2\pi)^{2n}}\left(\frac{\cos 2x\pi}{1^{2n}}+\frac{\cos 4x\pi}{2^{2n}}+\frac{\cos 6x\pi}{3^{2n}}+\ldots\right),\]
dans lequel \(x\) doit être pris entre les limites \(0\) et \(1\). En prenant successivement \(x=0\), \(\frac{1}{\gamma}\), \(\frac{2}{\gamma}\), \(\ldots\), \(\frac{\gamma-1}{\gamma}\), et ajoutant ces équations, en observant que la série
\[1+\cos\frac{2k\pi}{\gamma}+\cos\frac{4k\pi}{\gamma}+\ldots+\cos\frac{2(\gamma-1)k\pi}{\gamma}\]
est égale à \(\gamma\), si \(k\) est un multiple de \(\gamma\), et qu'elle est égale à zéro dans tous les autres cas, on obtient
\[\begin{aligned} &\chi\left(\frac{1}{\gamma}\right)-\chi\Sic{372}\left(\frac{2}{\gamma}\right)+\chi\left(\frac{3}{\gamma}\right)+\ldots+\chi\left(\frac{\gamma-1}{\gamma}\right) \\ &=\frac{(-1)^{n}\gamma B_n}{\Pi_{2n}}-\frac{(-1)^{n}2\gamma}{(2\pi)^{2n}}\left[\frac{1}{\gamma^{2n}}+\frac{1}{(2\gamma)^{2n}}+\frac{1}{(3\gamma)^{2n}}+\ldots\right], \end{aligned}\]
et puisqu'on a
\[1+\frac{1}{2^{2n}}+\frac{1}{3^{2n}}+\ldots=\frac{(2\pi)^{2n}B_n}{2\Pi_{2n}},\]
l'équation précédente se réduit à
\[\chi\left(\frac{1}{\gamma}\right)+\chi\left(\frac{2}{\gamma}\right)+\ldots+\chi\left(\frac{\gamma-1}{\gamma}\right)=\frac{(-1)^{n}(\gamma^{2n}-1)B_n}{\gamma^{2n-1}\Pi_{2n}}.\]

A cause de cette propriété de la fonction \(\chi(x)\), la congruence de laquelle dépend la divisibilité par \(\lambda\) du premier facteur du nombre des classes \(H\), prend la forme
\[\frac{(\gamma^{2n}-1)B_n}{\gamma^{2n-1}\Pi_{2n}}\equiv 0 \Mod{\lambda}.\]

Le dénominateur \(\gamma^{2n-1}\Pi_{2n}\) peut être rejeté, parce qu'il ne contient pas le facteur \(\lambda\); de même, le facteur \(\gamma^{2n}-1\), qui n'est pas divisible par \(\lambda\) pour les valeurs de \(n=1\), \(2\), \(3\), \(\ldots\), \(\mu-1\), pourra être négligé dans tous ces cas, en sorte qu'on a simplement
\[B_n\equiv 0 \Mod{\lambda}.\] \NFolio{K39}{479}Le cas de \(n=\mu\), où \(\gamma^{2\mu}-1\) est divisible par \(\lambda\), en sorte que \(B_\mu\) contient le facteur \(\lambda\) en dénominateur, exige une discussion particulière. D'après une formule connue, le nombre bernoullien \(B_\mu\) s'exprime au moyen des nombres bernoulliens précédents, de la manière suivante:
\[B_\mu=\frac{\Pi_{2\mu}B_{\mu-1}}{2^{2}\Pi_3\Pi_{2\mu-2}}-\frac{\Pi_{2\mu}B_{\mu-2}}{2^{4}\Pi_5\Pi_{2\mu-4}}+\ldots+\frac{(-1)^{\mu}}{2^{2\mu}(2\mu+1)}+\frac{(-1)^{\mu+1}}{2^{2\mu}},\]
où l'avant-dernier terme est le seul qui contienne le facteur \(2\mu+1=\lambda\) en dénominateur. On aura donc
\[B_\mu=\frac{(-1)^{\mu}}{2^{2\mu}.\lambda}+\frac{M}{N},\]
où \(N\) n'est pas divisible par \(\lambda\), et en multipliant par
\[\gamma^{2\mu}-1=(\gamma^{\mu}-1)(\gamma^{\mu}+1)=(\gamma^{\mu}-1)\lambda G,\]
on obtient l'équation
\[\chi\left(\frac{1}{\gamma}\right)+\chi\left(\frac{2}{\gamma}\right)\cdots\Sic{373}\chi\left(\frac{\gamma-1}{\gamma}\right)=\frac{(-1)^{\mu}G(\gamma^{\mu}-1)}{\gamma^{2\mu-1}\Pi_{2\mu}}\left[\frac{(-1)^{\mu}}{2^{2\mu}}+\frac{\lambda M}{N}\right].\]
La congruence de condition, posée ci-dessus, devient donc, dans le cas de \(n=\mu\),
\[\frac{G(\gamma^{\mu}-1)}{2^{2\mu}\gamma^{2\mu-1}\Pi_{2\mu}}\equiv 0 \Mod{\lambda};\]
d'où, en ayant égard à l'hypothèse que \(G\) n'est pas divisible par \(\lambda\), on voit qu'elle n'est satisfaite pour aucune valeur du nombre premier \(\lambda\). Ainsi la divisibilité par \(\lambda\) du premier facteur du nombre \(H\) dépend de ce que la congruence \(B_n\equiv 0 \Mod{\lambda}\) ait lieu pour une quelconque des valeurs de \(n=1\), \(2\), \(3\), \(\ldots\), \(\mu-1\). Le résultat trouvé donne le théorème:

\emph{La condition nécessaire et suffisante pour que le premier facteur \(\frac{P}{(2\lambda)^{\mu-1}}\) du nombre des classes \(H\) soit divisible par \(\lambda\), consiste en ce qu'un quelconque des \(\frac{\lambda-3}{2}\) premiers nombres bernoulliens soit divisible par \(\lambda\).}

\NFolio{K39}{480}Passons à la discussion du second facteur \(\frac{D}{\Delta}\) du nombre \(H\). En vertu d'un théorème démontré dans le \Go{or-16-sII}{§ II} de ce Mémoire, une certaine puissance de toute unité complexe s'exprime comme produit de puissances entières du système indépendant \(e(\alpha)\), \(e\left(\alpha^{\gamma}\right)\), \(\ldots\), \(e\left(\alpha^{\gamma^{\mu-2}}\right)\); nous pouvons donc poser, comme à l'endroit cité,
\[\begin{array}{l} \varepsilon_1(\alpha)^{n_1}=e\left(\alpha^{\gamma}\right)^{r_1'}\Sic{374}.e\left(\alpha^{\gamma}\right)^{r_2'}\ldots e\left(\alpha^{\gamma^{\mu-2}}\right)^{r_{\mu-1}'}, \\ \varepsilon_2(\alpha)^{n_2}=e(\alpha)^{r_1^{2}}.e\left(\alpha^{\gamma}\right)^{r_2^{2}}\ldots e\left(\alpha^{\gamma^{\mu-2}}\right)^{r_{\mu-1}^{2}}, \\ \hdotsfor{1} \\ \varepsilon_{\mu-1}(\alpha)^{n_{\mu-1}}=e(\alpha)^{r_1^{\mu-1}}.e\left(\alpha^{\gamma}\right)^{r_2^{\mu-1}}\ldots e\left(\alpha^{\gamma^{\mu-2}}\right)^{r_{\mu-1}^{\mu-1}}, \end{array}\]
en supposant que \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\), \(\ldots\), \(\varepsilon_{\mu-1}(\alpha)\) désignent un système d'unités fondamentales, et que l'exposant \(n_h\) n'ait aucun facteur commun avec tous les exposants \(r_1^{h}\), \(r_2^{h}\), \(\ldots\), \(r_{\mu-1}^{h}\). Nous obtiendrons de là, comme dans le \Go{or-16-sII}{§ II},
\[\frac{D}{\Delta}=\frac{n_1.n_2\ldots n_{\mu-1}}{R},\]
d'où il suit que \(\frac{D}{\Delta}\) ne pourra être divisible par \(\lambda\), à moins qu'un des nombres \(n_1\), \(n_2\), \(\ldots\), \(n_{\mu-1}\) ne soit divisible par \(\lambda\), c'est-à-dire qu'on ait une équation de la forme
\[\varepsilon(\alpha)^{n}=e(\alpha)^{r_1}.e\left(\alpha^{\gamma}\right)^{r_2}\ldots e\left(\alpha^{\gamma^{\mu-2}}\right)^{r_{\mu-1}},\]
dans laquelle \(n\) soit divisible par \(\lambda\), sans que les exposants \(r_1\), \(r_2\), \(\ldots\), \(r_{\mu-1}\) soient tous divisibles par \(\lambda\).

Or, on démontre aisément que la \(\lambda^{\text{ième}}\) puissance de tout nombre complexe existant est congrue à un nombre entier non complexe pour le module \(\lambda\). En effet, en élevant à la \(\lambda^{\text{ième}}\) puissance le polynôme
\[f(\alpha)=a+a_1\alpha+a_2\alpha^{2}+\ldots+a_{\lambda-2}\alpha_{\lambda-2}\Sic{375},\]
et négligeant tous les termes divisibles par \(\lambda\), il ne restera que les \(\lambda^{\text{ièmes}}\) \NFolio{K39}{481}puissances des termes du polynôme, et l'on aura généralement
\[\begin{aligned} f(\alpha)^{\lambda}&\equiv a^{\lambda}+a_1^{\lambda}+a_2^{\lambda}+\ldots+a_{\lambda-2}^{\lambda} \\ &\equiv a+a_1+a_2+\ldots+a_{\lambda-2} \Mod{\lambda}. \end{aligned}\]
La puissance \(\varepsilon(\alpha)^{n}\), \(n\) étant divisible par \(\lambda\), sera donc congrue à un nombre entier non complexe \(c\). En le substituant dans l'équation précédente, on aura une condition nécessaire pour que le facteur \(\frac{D}{\Delta}\) soit divisible par \(\lambda\), exprimée par la congruence
\[e(\alpha)^{r_1}.e(\alpha^{\gamma})^{r_2}\ldots e\left(\alpha^{\gamma^{\mu-2}}\right)^{r_{\mu-1}}\equiv c \Mod{\lambda},\]
laquelle doit avoir lieu pour des valeurs entières des exposants \(r_1\), \(r_2\), \(\ldots\), \(r_{\mu-1}\), qui ne sont pas tous divisibles par \(\lambda\).

La recherche des valeurs du nombre premier \(\lambda\) pour lesquelles cette congruence puisse avoir lieu se fait au moyen d'une méthode générale, dont le point principal consiste en ce que, dans une équation contenant des nombres complexes, on introduit une variable continue \(x\), au lieu de la racine \(\alpha\). Étant donnée une équation
\[f(\alpha)=\varphi(\alpha) \text{ ou } f(\alpha)-\varphi(\alpha)=0,\]
qui aura lieu pour toutes les valeurs de \(\alpha\) qui satisfont à l'équation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0,\]
la fonction rationnelle et entière de la variable \(x\), \(f(x)-\varphi(x)\) sera égale à zéro pour toutes les valeurs de \(x=\alpha\), \(x=\alpha^{2}\), \(\ldots\), \(x=\alpha^{\lambda-1}\), d'où l'on conclut qu'elle sera divisible par
\[(x-\alpha).(x-\alpha^{2})\ldots(x-\alpha^{\lambda-1})=1+x+x^{2}+\ldots+x^{\lambda-1};\]
on pourra donc poser
\[f(x)-\varphi(x)=(1+x+x^{2}+\ldots+x^{\lambda-1})\psi(x),\]
ou
\[f(x)=\varphi(x)+(1+x+x^{2}+\ldots+x^{\lambda-1})\psi(x),\]
\(\psi(x)\) étant une fonction rationnelle et entière de la variable \(x\).

\NFolio{K39}{482}Pour faire l'application à la congruence proposée, nous la réduirons d'abord à l'équation
\[e(\alpha)^{r_1}.e(\alpha^{\gamma})^{r_2}\ldots e\left(\alpha^{\gamma^{\mu-2}}\right)^{r_{\mu-1}}\equiv c\Sic{376}+\lambda\varphi(\alpha),\]
dans laquelle \(\varphi(\alpha)\) désigne un nombre entier complexe. En substituant la variable \(x\) au lieu de la racine \(\alpha\), on aura
\[\begin{aligned} &e(x)^{r_1}.e(x^{\gamma})^{r_2}\ldots e\left(x^{\gamma^{\mu-2}}\right)^{r_{\mu-1}} \\ &\equiv c\Sic{377}+\lambda\varphi(x)+(1+x+x^{2}+\ldots+x^{\lambda-1})\psi(x). \end{aligned}\]
Si maintenant on prend les différentielles des logarithmes des deux membres de cette équation, et qu'après avoir multiplié par \(x\), on restitue la valeur particulière \(x=\alpha\), on en tire l'équation
\[\begin{aligned} &r_1\frac{\alpha e'(\alpha)}{e(\alpha)}+r_2\gamma\frac{\alpha^{\gamma}e'(\alpha^{\gamma})}{e(\alpha)}\Sic{378}+\ldots+r_{\mu-1}\gamma^{\mu-2}\frac{\alpha^{\gamma^{\mu-2}}e'\left(\alpha^{\gamma^{\mu-2}}\right)}{e\left(\alpha^{\gamma^{\mu-2}}\right)} \\ &=\frac{\lambda\alpha\varphi'(\alpha)+[\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1}]\psi(\alpha)}{c+\lambda\varphi(\alpha)}, \end{aligned}\]
où, suivant la notation de Lagrange, \(e'(x)\) et \(\varphi'(x)\) désignent les premières dérivées de \(e(x)\) et \(\varphi(x)\). De là, en rejetant les multiples de \(\lambda\), et faisant, pour abréger,
\[\frac{2e'(\alpha)}{e(\alpha)}\Sic{379}=F(\alpha),\]
on aura la congruence
\[\begin{aligned} &r_1F(\alpha)+r_2\gamma F(\alpha^{\gamma})+\ldots+r_{\mu-1}\gamma^{\mu-2}F\left(\alpha^{\gamma^{\mu-2}}\right) \\ &\equiv\frac{2}{c}[\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1}]\psi(\alpha) \Mod{\lambda}. \end{aligned}\]
En mettant le nombre complexe \(\psi(\alpha)\) sous la forme
\[\psi(\alpha)=a+(1-\alpha)\psi_1(\alpha),\]
où \(a\) est un entier non complexe, et observant qu'on a
\[(1-\alpha)[\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1}]=-\lambda,\]
puis faisant enfin
\[M\equiv\frac{2a}{c} \Mod{\lambda},\] \NFolio{K39}{483}on aura
\[\begin{aligned} &r_1F(\alpha)+r_2\gamma F(\alpha^{\gamma})+\ldots+r_{\mu-1}\gamma^{\mu-2}F\left(\alpha^{\gamma^{\mu-2}}\right) \\ &\equiv M[\alpha+2\alpha^{2}+\ldots+(\lambda-1)\alpha^{\lambda-1}]. \end{aligned}\]

Développons actuellement le nombre entier complexe \(F(\alpha)\). En prenant la différentielle logarithmique de l'expression
\[e(x)=\sqrt{\frac{(1-x^{\gamma})(1-x^{-\gamma})}{(1-x)(1-x^{-1})}},\]
on obtient
\[\frac{2xe'(x)}{e(x)}=\frac{1+x}{1-x}-\frac{\gamma(1+x^{\gamma})}{1-x^{\gamma}};\]
d'où, en restituant la valeur particulière \(x=\alpha\),
\[F(\alpha)=\frac{1+\alpha}{1-\alpha}-\frac{\gamma(1+\alpha^{\gamma})}{1-\alpha^{\gamma}}.\]
Le développement ultérieur se fait au moyen de l'équation
\[(1-\alpha)[\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1}]=-\lambda,\]
de laquelle on tire
\[\frac{1}{1-\alpha}=-\frac{[\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1}]}{\lambda},\]
et en multipliant par \(1+\alpha\),
\[\frac{1+\alpha}{1-\alpha}=-\frac{[\lambda+2\alpha+4\alpha^{2}+6\alpha^{3}+\ldots+2(\lambda-1)\alpha^{\lambda-1}]}{\lambda}.\]
Lorsqu'on y remplace les coefficients \(1\), \(2\), \(3\), \(\ldots\), \(\lambda-1\) par les nombres \(1\), \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_{\lambda-2}\), qui, abstraction faite de l'ordre, sont absolument les mêmes, et qu'en même temps, au lieu des exposants correspondants, on met \(1\), \(\gamma\), \(\gamma^{2}\), \(\ldots\), \(\gamma^{\lambda-2}\), cette équation prend la forme
\[\frac{1+\alpha}{1-\alpha}=-\frac{\left(\lambda+2\alpha+2\gamma_1\alpha^{\gamma}+2\gamma_2\alpha^{\gamma^{2}}+\ldots+2\gamma_{\lambda-2}\alpha^{\gamma^{\lambda-2}}\right)}{\lambda}.\] \NFolio{K39}{484}Si l'on change \(\alpha\) en \(\alpha^{\gamma}\), et qu'on multiplie par \(\gamma\), on aura aussi
\[\frac{\gamma(1-\alpha^{\gamma})}{1-\alpha^{\gamma}}\Sic{380}=-\frac{\left(\gamma+2\gamma\gamma_{\lambda-2}\alpha+2\gamma\alpha^{\gamma}+2\gamma\gamma_1\alpha^{\gamma^{2}}+\ldots+2\gamma\gamma_{\lambda-3}\alpha^{\gamma^{\lambda-2}}\right)}{\lambda}\Sic{381};\]
enfin, en soustrayant cette équation de la précédente, on obtient le développement
\[\begin{aligned} F(\alpha)=\gamma-1+\frac{2(\gamma\gamma_{\lambda-2}-1)}{\lambda}\alpha&+\frac{2(\gamma-\gamma_1)}{\lambda}\alpha^{\gamma}+\ldots \\ &+\frac{2(\gamma\gamma_{\lambda-3}-\gamma_{\lambda-2})}{\lambda}\alpha^{\gamma^{\lambda-2}}, \end{aligned}\]
dans lequel les coefficients sont les mêmes que ceux que nous avons désignés par \(b_k\), dans la première partie de cette recherche. En adoptant les mêmes signes, nous avons
\[F(\alpha)=\gamma-1+2b_0\alpha+2b_1\alpha^{\gamma}+2b_3\Sic{382}\alpha^{\gamma^{2}}+\ldots+2b_{\lambda-2}\alpha^{\gamma^{\lambda-2}}.\]

Substituons le développement trouvé de \(F(\alpha)\), de même que ceux de \(F(\alpha^{\gamma})\), \(F(\alpha^{\gamma^{2}})\), etc., qu'on en déduit par le changement de \(\alpha\) en \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), etc., dans la congruence proposée, dont le second membre pourra être mis dans la forme
\[M\left(\alpha+\gamma\alpha^{\gamma}+\gamma^{2}\alpha^{2\gamma^{2}}\Sic{383}+\ldots+\gamma^{\lambda-2}\alpha^{\gamma^{\lambda-2}}\right).\]
Comparons séparément les coefficients des termes multipliés par \(\alpha\), \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), \(\ldots\), \(\alpha^{\gamma^{\lambda-2}}\), et nous aurons ce système de congruences:
\[\left.\begin{array}{l} r_1b_0+\gamma r_2b_{\lambda-2}+\gamma^{2}r_3b_{\lambda-3}+\ldots+\gamma^{\mu-2}r_{\mu-1}b_{\lambda-\mu+1}-R\equiv M \\ r_1b_1+\gamma r_2b_0+\gamma^{2}r_3b_{\lambda-2}+\ldots+\gamma^{\mu-2}r_{\mu-1}b_{\lambda-\mu+2}-R\equiv\gamma M \\ r_1b_2+\gamma r_2b_1+\gamma^{2}r_3b_0+\ldots+\gamma^{\mu-2}r_{\mu-1}b_{\lambda-\mu+3}-R\equiv\gamma^{2}M \\ \hdotsfor{1} \\ r_1b_{\lambda-2}+\gamma r_2b_{\lambda-2}\Sic{384}+\gamma^{2}r_3b_{\lambda-4}+\ldots+\gamma^{\mu-2}r_{\mu-1}b_{\lambda-\mu}-R\equiv\gamma^{\lambda-2}M \end{array}\right\} \Mod{\lambda},\]
où nous avons fait, pour abréger,
\[r_1+\gamma r_2+\gamma^{2}r_3+\ldots+\gamma^{\mu-2}r_{\mu-1}=R.\]

\NFolio{K39}{485}Ces congruences, multipliées respectivement par \(1\), \(\gamma^{2n-1}\), \(\gamma^{2(2n-1)}\), \(\ldots\), \(\gamma^{(\lambda-2)(2n-1)}\), et ajoutées, donnent une somme qu'on décompose aisément en deux facteurs
\[\left(\begin{aligned} &r_1+\gamma^{2n}r_2+\gamma^{4n}r_3+\ldots \\ &+\gamma^{2(\mu-2)n}r_{\mu-1} \end{aligned}\right).\left(\begin{aligned} &b_0+b_1\gamma^{2n-1}+b_2\gamma^{2(2n-1)}+\ldots \\ &+b_{\lambda-2}\gamma^{(\lambda-2)(2n-1)} \end{aligned}\right)\equiv 0,\]
pour le module \(\lambda\) et pour les valeurs de \(n=1\), \(2\), \(3\), \(\ldots\), \(\mu-1\). Il suit de cette congruence, que dans les cas où le second facteur
\[b_0+b_1\gamma^{2n-1}+b_2\gamma^{2(2n-1)}+\ldots+b_{\lambda-2}\gamma^{(\lambda-2)(2n-1)}\]
n'est divisible par \(\lambda\) pour aucune des valeurs de \(n=1\), \(2\), \(3\), \(\ldots\), \(\mu-1\), le premier facteur sera nécessairement congru à zéro pour toutes ces valeurs de \(n\). Dans ce cas, on aura le système des congruences:
\[\left.\begin{array}{l} r_1+\gamma^{2}r_2+\gamma^{4}r_3+\ldots+\gamma^{2(\mu-2)}r_{\mu-1}\equiv 0, \\ r_1+\gamma^{4}r_2+\gamma^{8}r_3+\ldots+\gamma^{4(\mu-2)}r_{\mu-1}\equiv 0, \\ \hdotsfor{1} \\ r_1+\gamma^{2(\mu-1)}r_2+\gamma^{4(\mu-1)}r_3+\ldots+\gamma^{(\mu-2)(\mu-1)}\Sic{385}r_{\mu-1}\equiv 0, \end{array}\right\} \Mod{\lambda}.\]
Le déterminant de ce système de congruences linéaires n'est pas congru à zéro, car on sait qu'il est composé de facteurs de la forme \(\gamma^{2k}-\gamma^{2h}\), où \(k\) et \(h\) sont différents entre eux et moindres que \(\mu-1\). Par cette raison, il n'y a pas d'autres valeurs des inconnues de ce système, que
\[r_1\equiv 0, \quad r_2\equiv 0, \quad r_3\equiv 0,\ldots, \quad r_{\mu-1}\equiv 0 \Mod{\lambda},\]
et puisque ces exposants ne doivent pas être tous divisibles par \(\lambda\), on en conclut que, dans le cas où
\[b_0+b_1\gamma^{2n-1}+b_2\gamma^{2(2n-1)}+\ldots+b_{\lambda-2}\gamma^{(\lambda-2)(2n-1)}\]
n'est divisible par \(\lambda\) pour aucune des valeurs \(n=1\), \(2\), \(3\), \(\ldots\), \(\mu-1\), le second facteur \(\frac{D}{\Delta}\) du nombre des classes \(H\) ne sera pas divisible par \(\lambda\). La condition
\[b_0+b_1\gamma^{2n-1}+b_2\gamma^{2(2n-1)}+\ldots+b_{\lambda-2}\gamma^{(\lambda-2)(2n-1)}\equiv 0 \Mod{\lambda},\] \NFolio{K39}{486}nécessaire pour que le facteur \(\frac{D}{\Delta}\) soit divisible par \(\lambda\), étant la même que nous avons trouvée comme condition nécessaire et suffisante pour que le premier facteur \(\frac{P}{(2\lambda)^{\mu-1}}\) soit divisible par \(\lambda\), on voit que le second facteur du nombre des classes \(H\) ne sera jamais divisible par \(\lambda\), à moins que le premier facteur ne le soit en même temps. Nous voilà donc arrivés au résultat suivant:

\emph{Pour que le nombre \(H\) des classes diverses des nombres complexes idéaux soit divisible par \(\lambda\), il faut et il suffit que le nombre premier \(\lambda\) soit facteur du numérateur d'un quelconque des \(\frac{\lambda-3}{2}\) premiers nombres bernoulliens.}

Nous passons au second problème de ce paragraphe, qui consiste dans la recherche des valeurs du nombre premier \(\lambda\) pour lesquelles une unité complexe puisse être congrue à un nombre entier non complexe, sans être une puissance du degré \(\lambda\).

Soit \(E(\alpha)\) une unité complexe qui satisfasse à la condition
\[E(\alpha)\equiv c \Mod{\lambda},\]
où \(c\) est un entier non complexe. Cette unité, exprimée par le système des unités indépendantes
\[e(\alpha), \quad e\left(\alpha^{\gamma}\right),\ldots, \quad e\left(\alpha^{\gamma^{\mu-2}}\right),\]
prendra la forme
\[E(\alpha)=\pm\alpha^{k}e(\alpha)^{\frac{r_1}{n}}.e\left(\alpha^{\gamma}\right)^{\frac{r_2}{n}}\ldots e\left(\alpha^{\gamma^{\mu-2}}\right)^{\frac{r_{\mu-1}}{n}},\]
où les exposants rationnels \(\frac{r_1}{n}\), \(\frac{r_2}{n}\), \(\ldots\), \(\frac{r_{\mu-1}}{n}\) sont réduits au même dénominateur le plus petit possible, en sorte qu'il n'y ait pas de facteur commun de tous les numérateurs avec le dénominateur \(n\). En changeant \(\alpha\) en \(\alpha^{-1}\) dans la congruence posée, on a aussi
\[E(\alpha^{-1})\equiv c \Mod{\lambda},\]
d'où
\[E(\alpha)\equiv E(\alpha^{-1}) \Mod{\lambda},\] \NFolio{K39}{487}et, par conséquent,
\[\alpha^{k}=\alpha^{-k}, \quad \alpha^{k}=1, \quad k\equiv 0 \Mod{\lambda}.\]
En substituant cette valeur de \(\alpha^{k}=1\), élevant à la puissance \(n\) et prenant \(E(\alpha)\equiv c\), on aura
\[\pm c^{n}\equiv e(\alpha)^{r_1}.e\left(\alpha^{\gamma}\right)^{r_2}\ldots e\left(\alpha^{\gamma^{\mu-2}}\right)^{r_{\mu-1}} \Mod{\lambda}.\]
Voilà la même congruence que nous avons discutée dans la recherche précédente. Nous y avons trouvé qu'à l'exception des cas où \(\lambda\) se trouve comme facteur du numérateur d'un des \(\frac{\lambda-3}{2}\) premiers nombres bernoulliens, cette congruence exige nécessairement que tous les exposants soient divisibles par \(\lambda\). Alors \(E(\alpha)^{n}\) sera égal à une puissance du degré \(\lambda\); on pourra donc poser
\[E(\alpha)^{n}=F(\alpha)^{\lambda},\]
et comme tous les nombres \(r_1\), \(r_2\), \(\ldots\), \(r_{\mu-1}\) n'ont aucun facteur commun avec \(n\), cet exposant \(n\) ne sera pas divisible par \(\lambda\). Par cette raison, on pourra toujours trouver deux nombres entiers \(s\) et \(t\), tels qu'on ait
\[ns-\lambda t=1 \text{ ou } ns=\lambda t+1,\]
et, en élevant l'équation précédente à la puissance \(s\), on aura
\[E(\alpha)^{ns}=E(\alpha)^{\lambda t+1}=F(\alpha)^{\lambda s},\]
d'où, en divisant par \(E(\alpha)^{\lambda t}\),
\[E(\alpha)=\left[\frac{F(\alpha)^{s}}{E(\alpha)^{t}}\right]^{\lambda}.\]
Ainsi \(E(\alpha)\) est une \(\lambda^{\text{ième}}\) puissance, et nous avons le théorème:

\emph{Si le nombre premier \(\lambda\) n'est contenu dans aucun des \(\frac{\lambda-3}{2}\) premiers nombres bernoulliens comme facteur du numérateur, toute unité complexe, congrue à un nombre\Sic{386} complexe pour le module \(\lambda\), sera une \(\lambda^{\text{ième}}\) puissance d'une autre unité complexe.}

\NFolio{K39}{488}\Head{\SecMark{16-sX}{§ X. Application à la démonstration du dernier théorème de Fermat}§ X.\NL Application à la démonstration du dernier théorème de Fermat.}
Dans tout ce qui précède, la théorie des nombres complexes est avancée à un point où la démonstration du fameux théorème de Fermat se fait avec facilité pour toutes les puissances dont les exposants satisfont à la condition qui se trouve dans les théorèmes du paragraphe précédent: que le nombre \(\lambda\) ne soit pas contenu comme facteur dans un des premiers \(\frac{\lambda-3}{2}\) nombres bernoulliens. Comme la démonstration pour les nombres complexes est aussi facile que pour les nombres entiers non complexes, nous supposerons que, dans l'équation
\[u^{\lambda}+v^{\lambda}+w^{\lambda}=0,\]
\(u\), \(v\), \(w\) soient des nombres complexes existants de la forme
\[a+a_1\alpha+a_2\alpha^{2}+\ldots+a_{\lambda-2}\alpha^{\lambda-2},\]
sans aucun facteur commun deux à deux. Nous supposerons aussi que \(\lambda\) soit un nombre premier qui ne se trouve pas comme facteur du numérateur d'un des \(\frac{\lambda-3}{2}\) premiers nombres bernoulliens.

Cela posé, nous savons qu'en vertu d'un théorème du paragraphe précédent, le nombre \(H\) des classes des nombres complexes idéaux n'est pas divisible par \(\lambda\). De plus, nous avons trouvé dans le \Go{or-16-sVI}{§ VI}, qu'en supposant \(f(\alpha)\) idéal, \(f(\alpha)^{\lambda}\) ne pourra être existant à moins que \(\lambda\) et \(H\) n'aient un facteur commun différent de l'unité, ce qui n'a pas lieu. Donc, si \(\lambda\) est un nombre tel que nous l'avons supposé, \emph{la \(\lambda^{\text{ième}}\) puissance d'un nombre complexe idéal ne sera pas égale à un nombre complexe existant, et de ce que \(f(\alpha)^{\lambda}\) est un nombre complexe existant, il suivra nécessairement que \(f(\alpha)\) est un nombre existant.}

Rappelons encore expressément le théorème démontré à la fin du paragraphe précédent, que pour les valeurs de \(\lambda\), que nous considérons ici, \emph{chaque unité complexe qui est congrue à un nombre non complexe pour le module \(\lambda\) est égale à une \(\lambda^{\text{ième}}\) puissance d'une autre unité.}

\NFolio{K39}{489}La démonstration de l'impossibilité de l'équation proposée consistera en deux parties distinctes, dont la première traitera le cas où aucun des trois nombres \(u\), \(v\), \(w\) n'est divisible par \(1-\alpha\), l'autre le cas où un de ces nombres aura le facteur \(1-\alpha\).

Soit donc proposée en premier lieu l'équation
\[u^{\lambda}+v^{\lambda}+w^{\lambda}=0,\]
dans laquelle aucun des trois nombres complexes \(u\), \(v\), \(w\) ne soit divisible par \(1-\alpha\). Observons d'abord que les nombres \(u\), \(v\), \(w\) pourront être multipliés par des unités simples de la forme \(\alpha^{k}\) sans que l'équation proposée change de forme. En posant donc \(\alpha^{k}u\) au lieu de \(u\), on pourra toujours déterminer le nombre \(k\) tel, que \(\alpha^{k}u\) prenne la forme
\[a+(1-\alpha)^{2}P,\]
dans laquelle \(a\) est un entier non complexe et \(P\) un entier complexe. En effet, le nombre complexe \(u\), ordonné suivant les puissances\Sic{387} \(1-\alpha\), prendra la forme
\[u=A+A_1(1-\alpha)+A_2(1-\alpha)^{2}+\ldots+A_{\lambda-2}\alpha^{\lambda-2}\Sic{388};\]
de même, en prenant
\[\alpha=1-(1-\alpha),\]
on aura
\[\alpha^{k}=1-k(1-\alpha)+\frac{k(k-1)}{1.2}(1-\alpha)^{2}-\ldots,\]
d'où, en multipliant et comprenant dans un seul tous les termes multipliés par \((1-\alpha)^{2}\),
\[\alpha^{k}u=A+(A_1-Ak)(1-\alpha)+(1-\alpha)^{2}P.\]
Enfin, en prenant le nombre \(k\) tel qu'on ait
\[Ak\equiv A_1 \Mod{\lambda},\]
ce qui est toujours possible, puisque \(A\) n'est pas divisible par \(\lambda\), on voit que \(\alpha^{k}u\) prend la forme proposée. En opérant de même sur les \NFolio{K39}{490}nombres \(v\) et \(w\), on pourra mettre
\[\begin{aligned} u&=a+(1-\alpha)^{2}P, \\ v&=b+(1-\alpha)^{2}Q, \\ w&=c+(1-\alpha)^{2}R, \end{aligned}\]
où les nombres \(a\), \(b\), \(c\) ne sont pas divisibles par \(\lambda\), à cause de la supposition que \(u\), \(v\), \(w\) ne sont pas divisibles par \(1-\alpha\).

Maintenant, en décomposant la forme \(u^{\lambda}+v^{\lambda}\), on obtient l'équation
\[(u+v).(u+\alpha v).(u+\alpha^{2}v)\ldots(u+\alpha^{\lambda-1}v)=-w^{\lambda},\]
et je dis que deux quelconques de ces facteurs sont premiers entre eux. En effet, si \(u+\alpha^{r}v\) et \(u+\alpha^{s}v\) avaient un facteur commun, il est clair que \((\alpha^{r}-\alpha^{s})u\) et \((\alpha^{r}-\alpha^{s})v\) auraient le même facteur commun, et comme \(u\) et \(v\) sont premiers entre eux et \(\alpha^{r}-\alpha^{s}\), ou, ce qui est au fond le même, \(1-\alpha\) ne peut diviser un de ces facteurs sans diviser également le nombre \(w\), on voit que ces facteurs sont premiers entre eux.

Cela étant, mettons à profit le théorème démontré à la fin du \Go{or-16-sV}{§ V}, que lorsqu'une puissance d'un nombre complexe est décomposée en facteurs premiers entre eux, ces facteurs doivent être séparément des puissances semblables multipliées par des unités complexes. Nous en concluons qu'on doit avoir généralement pour toutes les valeurs de \(r=0\), \(1\), \(2\), \(\ldots\), \(\lambda-1\),
\[u+\alpha^{r}v=\alpha^{\varrho}E_r(\alpha)t_r^{\lambda},\]
\(t_r\) étant un nombre complexe, facteur de \(w\), et \(\alpha^{\varrho}E_r(\alpha)\) une unité complexe quelconque, dans laquelle \(E_r(\alpha)\) soit égal à \(E_r(\alpha^{-1})\). On se rappellera que toute unité complexe consiste de deux facteurs tels que nous venons de les établir. Dans cette équation, \(t_r^{\lambda}\) est donné comme nombre complexe existant; d'où nous concluons que \(t_r\) sera aussi un nombre existant; la \(\lambda^{\text{ième}}\) puissance \(t_r^{\lambda}\) sera donc congrue à un nombre entier non complexe pour le module \(\lambda\), et l'on aura la congruence
\[u+\alpha^{r}v\equiv\alpha^{\varrho}E_r(\alpha).m \Mod{\lambda}.\] \NFolio{K39}{491}En désignant par \(u'\), \(v'\), \(w'\) les nombres complexes réciproques de \(u\), \(v\), \(w\), qu'on en déduit en changeant \(\alpha\) en \(\alpha^{-1}\), on aura de même
\[u'+\alpha^{-r}v'\equiv\alpha^{-\varrho}E_r(\alpha).m \Mod{\lambda};\]
d'où, en éliminant \(E_r(\alpha).m\),
\[\alpha^{-\varrho}(u+\alpha^{r}v)\equiv\alpha^{\varrho}(u'+\alpha^{-r}v') \Mod{\lambda}.\]
Cette congruence, prise par rapport au module \((1-\alpha)^{2}\), diviseur du module \(\lambda\), donne
\[\alpha^{-\varrho}(a+\alpha^{r}b)\equiv\alpha^{\varrho}(a+\alpha^{-r}b) [\mo{(1-\alpha)^{2}}],\]
car on a, en vertu des expressions de \(u\), \(v\), \(w\) données ci-dessus,
\[u\equiv a, \quad v\equiv b, \quad u'\equiv a, \quad v'\equiv b [\mo{(1-\alpha)^{2}}];\]
et, comme on a généralement
\[\alpha^{h}\equiv 1-h(1-\alpha) [\mo{(1-\alpha)^{2}}],\]
cette congruence donne
\[(\alpha\Sic{389}+b)\varrho\equiv br [\mo{(1-\alpha)}].\]
Or on sait qu'un nombre entier non complexe divisible par \(1-\alpha\) sera toujours divisible par \(\lambda\); d'où il suit que deux entiers non complexes congrus pour le module \(1-\alpha\) seront aussi congrus pour le module \(\lambda\). On aura donc
\[(a+b)\varrho\equiv br \Mod{\lambda},\]
ce qui fait voir que \(a+b\) n'est pas divisible par \(\lambda\). En déterminant le nombre \(k\) par la congruence
\[(a+b)k\equiv b \Mod{\lambda},\]
on aura
\[\varrho\equiv kr \Mod{\lambda},\]
et, en substituant cette valeur de \(\varrho\) dans la congruence plus générale, donnée ci-dessus, on obtient la congruence
\[\alpha^{-kr}(u+\alpha^{r}v)\equiv\alpha^{kr}(u'+\alpha^{-r}v') \Mod{\lambda},\]
qui subsiste pour toutes les valeurs de \(r=0\), \(1\), \(2\), \(\ldots\), \(\lambda-1\). Lorsqu'on \NFolio{K39}{492}y prend \(r=0\), on trouve
\[u+v\equiv u'+v' \Mod{\lambda},\]
et, puisque les lettres \(u\), \(v\), \(w\), et en même temps les lettres \(u'\), \(v'\), \(w'\) peuvent être échangées entre elles, on aura aussi
\[\left.\begin{aligned} u+w&\equiv u'+w' \\ v+w&\equiv v'+w' \end{aligned}\right\} \Mod{\lambda};\]
enfin, de ces trois congruences, on déduit les congruences plus simples
\[\left.\begin{aligned} u&\equiv u' \\ v&\equiv v' \\ w&\equiv w' \end{aligned}\right\} \Mod{\lambda}.\]
En substituant ces valeurs congrues de \(u\), \(v\), \(w\), au lieu de \(u'\), \(v'\), \(w'\), on aura
\[\alpha^{-kr}(u+\alpha^{r}v)\equiv\alpha^{kr}(u+\alpha^{-r}v) \Mod{\lambda},\]
ou, ce qui est le même
\[(\alpha^{-kr}-\alpha^{kr})u+[\alpha^{-(k-1)r}-\alpha^{(k-r)r}\Sic{390}]v\equiv 0 \Mod{\lambda}.\]
Maintenant, si l'on prend les deux valeurs déterminées \(r=1\) et \(r=2\), on aura
\[\left.\begin{aligned} (\alpha^{-k}-\alpha^{k})u+[\alpha^{-(k-1)}-\alpha^{k-1}]v&\equiv 0 \\ (\alpha^{-2k}-\alpha^{2k})u+[\alpha^{-2(k-1)}-\alpha^{2(k-1)}]v&\equiv 0 \end{aligned}\right\} \Mod{\lambda};\]
d'où, en multipliant la première par \(\alpha^{-k}+\alpha^{k}\), soustrayant la seconde et divisant par \(v\), qui est premier par rapport au module, on obtient la congruence
\[(\alpha^{-k}+\alpha^{k})[\alpha^{-k(-1)}\Sic{391}-\alpha^{k-1}]-[\alpha^{-2(k-1)}-\alpha^{2(k-1)}]\equiv 0 \Mod{\lambda},\]
qu'on peut mettre sous la forme
\[(\alpha^{k-1}-\alpha^{-k+1})(\alpha^{-k}-\alpha^{k-1})(\alpha-1)\equiv 0 \Mod{\lambda}.\]
Maintenant, si aucun de ces trois facteurs n'est égal à zéro, leur produit contient le facteur \(1-\alpha\) trois fois; mais, pour être divisible par \(\lambda\), il fallait qu'il contînt ce facteur \((\lambda-1)\) fois. Donc, excepté le \NFolio{K39}{493}seul cas \(\lambda=3\), que nous excluons de notre discussion, cette congruence ne peut subsister, à moins que des deux facteurs \(\alpha^{k-1}-\alpha^{-k+1}\) et \(\alpha^{-k}-\alpha^{k-1}\), l'un ou l'autre soit égal à zéro, ce qui revient à
\[k\equiv 1 \text{ ou } 2k\equiv 1 \Mod{\lambda}.\]
Le premier de ces deux cas ne peut avoir lieu; car, d'après la congruence \((a+b)k\equiv b\), il s'ensuivrait
\[a\equiv 0 \Mod{\lambda},\]
ce qui est contre l'hypothèse. Le second cas \(2k\equiv 1\) donne, en vertu de la même congruence,
\[a\equiv b \Mod{\lambda},\]
comme conséquence nécessaire de l'équation
\[u^{\lambda}+v^{\lambda}+w^{\lambda}=0,\]
en supposant qu'aucun des trois nombres \(u\), \(v\), \(w\) ne soit divisible par \(1-\alpha\). En échangeant les nombres \(u\), \(v\), \(w\), ce qui change les nombres \(a\), \(b\), \(c\) en même temps, on obtient
\[a\equiv c \text{ et } b\equiv c \Mod{\lambda}.\]
Or, en développant la \(\lambda^{\text{ième}}\) puissance du binôme
\[u=a+(1-\alpha)^{2}P,\]
et en négligeant tous les termes divisibles par \(\lambda\), on obtient
\[u^{\lambda}\equiv a^{\lambda}\equiv a \Mod{\lambda}.\]
De la même manière, on aura aussi
\[\left.\begin{aligned} v^{\lambda}&\equiv b^{\lambda}\equiv b \\ w^{\lambda}&\equiv c^{\lambda}\equiv c \end{aligned}\right\} \Mod{\lambda};\]
et, en ajoutant,
\[u^{\lambda}+v^{\lambda}+w^{\lambda}\equiv a+b+c \Mod{\lambda}.\]
Il faut donc qu'on ait
\[a+b+c\equiv 0 \Mod{\lambda};\]
et, comme ces trois nombres \(a\), \(b\), \(c\) sont congrus entre eux, on aura \NFolio{K39}{494}enfin les congruences
\[3a\equiv 0, \quad 3b\equiv 0, \quad 3c\equiv 0 \Mod{\lambda},\]
qui ne peuvent subsister que dans le seul cas \(\lambda=3\).

Donc l'équation proposée
\[u^{\lambda}+v^{\lambda}+w^{\lambda}=0\]
ne peut être satisfaite par des nombres complexes \(u\), \(v\), \(w\) dont aucun n'a le facteur \(1-\alpha\).

Passons maintenant à la seconde partie de notre démonstration, dans laquelle nous supposons qu'un des trois nombres \(u\), \(v\), \(w\) soit divisible par \(1-\alpha\). Soit \(w\) ce nombre divisible par \(1-\alpha\), qui pourra contenir ce facteur plusieurs fois, et mettons \((1-\alpha)^{m}w\) au lieu de \(w\), en sorte que l'équation proposée soit
\[u^{\lambda}+v^{\lambda}+(1-\alpha)^{m\lambda}w^{\lambda}=0.\]
Mais nous préférons discuter l'équation plus générale
\[u^{\lambda}+v^{\lambda}=E(\alpha)(1-\alpha)^{m\lambda}w^{\lambda},\]
dans laquelle les nombres complexes \(u\), \(v\), \(w\), premiers entre eux, ne sont pas divisibles par \(1-\alpha\), et où \(E(\alpha)\) désigne une unité complexe quelconque.

En décomposant l'expression \(u^{\lambda}+v^{\lambda}\), on a
\[(u+v).(u+\alpha v).(u+\alpha^{2}v)\ldots(u+\alpha^{\lambda-1}v)=E(\alpha)(1-\alpha)^{m\lambda}w^{\lambda}.\]
Ici les facteurs de ce produit ont tous le facteur commun \(1-\alpha\); car, en faisant, comme ci-dessus,
\[\begin{aligned} u&=a+(1-\alpha)^{2}P, \\ v&=b+(1-\alpha)^{2}Q, \end{aligned}\]
on aura
\[u+\alpha^{r}v\equiv a+b-rb(1-\alpha) [\mo{(1-\alpha)^{2}}]:\]
et comme le facteur \(u+\alpha^{r}v\) doit être divisible par \(1-\alpha\), pour une certaine valeur de \(r\) du moins, on voit que \(a+b\) doit être divisible \NFolio{K39}{495}par \(1-\alpha\), et conséquemment par \(\lambda\). Cette congruence devient donc
\[u+\alpha^{r}v\equiv-rb(1-\alpha) [\mo{(1-\alpha)^{2}}];\]
d'où l'on voit que tous ces facteurs ont le facteur commun \(1-\alpha\), et qu'ils ne le contiennent qu'une seule fois, excepté le cas de \(r=0\), où l'on a
\[u+v\equiv 0 [\mo{(1-\alpha)^{2}}].\]
Cela étant, il suit immédiatement de l'équation précédente, que \(u+v\) contient \((m\lambda-\lambda+1)\) fois précisément le facteur \((1-\alpha)\); on pourra donc poser
\[u+v=(1-\alpha)^{m\lambda-\lambda+1}.\varphi\]
et
\[u+\alpha^{r}v=(1-\alpha^{r})\varphi_r,\]
et, en substituant ces expressions dans l'équation où \(u^{\lambda}+v^{\lambda}\) est décomposé en \(\lambda\) facteurs, on aura
\[\varphi.\varphi_1.\varphi_2\ldots\varphi_{\lambda-1}=E(\alpha)w^{\lambda}.\]

Les nombres complexes \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\), \(\varphi_{\lambda-1}\) sont premiers entre eux; car tout facteur commun de \(\varphi_r\) et \(\varphi_s\), ou de \(u+\alpha^{r}v\) et \(u+\alpha^{s}v\), diviserait également les nombres \((\alpha^{r}-\alpha^{s})u\) et \((\alpha^{r}-\alpha^{s})v\), dont le plus grand diviseur commun est \(1-\alpha\). De là on conclut, par la même raison que dans la première partie de notre démonstration, que les facteurs \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\), \(\varphi_{\lambda-1}\), premiers entre eux, dont le produit est égal à une \(\lambda^{\text{ième}}\) puissance multipliée par une unité, seront séparément des puissances du degré \(\lambda\) multipliées par des unités. Donc on peut poser
\[\begin{aligned} \varphi&=e_0(\alpha)w_1^{\lambda}, \\ \varphi_r&=e_r(\alpha)t_r^{\lambda}, \end{aligned}\]
ce qui donne
\[\begin{aligned} u+v&=e_0(\alpha)(1-\alpha)^{m\lambda-\lambda+1}.w_1^{\lambda}, \\ u+\alpha^{k}\Sic{392}v&=e_r(\alpha)(1-\alpha^{r})t_r^{\lambda}, \end{aligned}\] \NFolio{K39}{496}pour toutes les valeurs de \(r=1\), \(2\), \(3\), \(\ldots\), \((\lambda-1)\). En changeant la valeur de \(r\) en \(s\), on aura aussi
\[u+\alpha^{s}v=e_s(\alpha)(1-\alpha^{s})t_s^{\lambda},\]
et, en éliminant \(u\) et \(v\) de ces trois équations, on trouve
\[t_r^{\lambda}-\frac{e_s(\alpha)}{e_r(\alpha)}t_s^{\lambda}=\frac{e_0(\alpha)(\alpha^{r}-\alpha^{s})(1-\alpha)}{e_r(\alpha)(1-\alpha^{r})(1-\alpha^{s})}(1-\alpha)^{(m-1)\lambda}.w_1^{\lambda};\]
lorsqu'on y fait, pour abréger,
\[\begin{aligned} \frac{e_s(\alpha)}{e_r(\alpha)}&=-\varepsilon(\alpha), \\ \frac{e_0(\alpha)(\alpha^{r}-\alpha^{s})(1-\alpha)}{e_r(\alpha)(1-\alpha^{r})(1-\alpha^{s})}&=E_1(\alpha), \end{aligned}\]
où \(\varepsilon(\alpha)\) et \(E_1(\alpha)\) sont aussi unités complexes, on aura
\[t_r^{\lambda}+\varepsilon(\alpha)t_s^{\lambda}=E_1(\alpha)(1-\alpha^{s}\Sic{393})^{(m-1)\lambda}w_1^{\lambda}.\]
Les nombres complexes \(t_r\), \(t_s\) et \(w_1\), dont les \(\lambda^{\text{ièmes}}\) puissances sont données comme nombres complexes existants, doivent être nombres existants eux-mêmes; les \(\lambda^{\text{ièmes}}\) puissances de ces nombres existants seront donc congrues à des entiers non complexes pour le module \(\lambda\), et l'on aura
\[t_r^{\lambda}\equiv k, \quad t_s^{\lambda}\equiv k' \Mod{\lambda},\]
et, comme la puissance \((1-\alpha)^{(m-1)\lambda}\) est divisible par \(\lambda\), si le nombre entier \(m\) est plus grand que l'unité, cette équation donne la congruence
\[k+\varepsilon(\alpha)k'\equiv 0 \Mod{\lambda}.\]
En déterminant le nombre \(c\) par la congruence
\[k+ck'\equiv 0 \Mod{\lambda},\]
on aura
\[\varepsilon(\alpha)\equiv c \Mod{\lambda},\]
et l'unité \(\varepsilon(\alpha)\), congrue à un nombre entier non complexe pour le module \(\lambda\), doit être égale à une \(\lambda^{\text{ième}}\) puissance d'une autre unité. Donc, \NFolio{K39}{497}en posant
\[\varepsilon(\alpha)=\varepsilon_1(\alpha)^{\lambda}, \quad \varepsilon_1(\alpha)t_s=v_1 \text{ et } t_r=u_1,\]
l'équation précédente devient
\[u_1^{\lambda}+v_1^{\lambda}=E_1(\alpha)(1-\alpha)^{(m-1)\lambda}w_1\Sic{394}.\]

Voilà une équation qui ne diffère de l'équation proposée, dont elle dérive, qu'en ce que le nombre \(m\) est diminué d'une unité. En appliquant la même méthode à la nouvelle équation, on obtiendra une équation entièrement semblable, dans laquelle le nombre \(m\) sera diminué de deux unités; et, en continuant cette réduction, on parviendra nécessairement à une équation semblable, dans laquelle \(m\) est réduit à la valeur \(m=1\). La même méthode de réduction, dans laquelle \(m\) était supposé plus grand que l'unité, n'est plus applicable à l'équation
\[u^{\lambda}+v^{\lambda}=E(\alpha)(1-\alpha)^{\lambda}w^{\lambda},\]
mais il est facile de démontrer que cette équation ne peut jamais avoir lieu. Pour cela, il suffit de démontrer que \emph{la forme \(u^{\lambda}+v^{\lambda}\), étant divisible par \(1-\alpha\), doit nécessairement contenir ce facteur \((\lambda+1)\) fois au moins.}

En effet, en prenant, comme ci-dessus,
\[u=a+(1-\alpha)^{2}P, \quad v=b+(1-\alpha)^{2}Q,\]
on aura
\[u+\alpha^{r}v\equiv a+b-rb(1-\alpha) [\mo{(1-\alpha)^{2}}],\]
et comme, pour une certaine valeur de \(r\), le facteur \(u+\alpha^{r}v\) de la forme \(v^{\lambda}\Sic{395}+v^{\lambda}\) doit être divisible par \(1-\alpha\), on aura nécessairement \(a+b\) divisible par \(1-\alpha\), et conséquemment divisible par \(\lambda\), ce qui donne
\[u+\alpha^{r}v\equiv-rb(1-\alpha) [\mo{(1-\alpha)^{2}}],\]
et, pour le cas \(r=0\),
\[u+v\equiv 0 [\mo{(1-\alpha)^{2}}].\]
On voit donc que tous les facteurs du produit
\[u^{\lambda}+v^{\lambda}=(u+v).(u+\alpha v).(u+\alpha^{2}v)\ldots(u+\alpha^{\lambda-1}v)\] \NFolio{K39}{498}sont divisibles par \(1-\alpha\), et que le premier facteur \(u+v\) est divisible par \((1-\alpha)^{2}\). Ainsi le nombre des facteurs \(1-\alpha\) contenus dans la forme \(u^{\lambda}+v^{\lambda}\) sera égal à \(\lambda+1\) au moins.

Il suit de là que l'équation
\[u^{\lambda}+v^{\lambda}=E(\alpha).(1-\alpha)^{\lambda}w^{\lambda},\]
dans laquelle la forme \(u^{\lambda}+v^{\lambda}\), divisible par \((1-\alpha)^{\lambda}\), n'est pas divisible par \((1-\alpha)^{\lambda+1}\), ne pourra jamais subsister, et nous en concluons que l'équation
\[u^{\lambda}+v^{\lambda}=E(\alpha).(1-\alpha)^{m\lambda}.w^{\lambda}\]
dont elle dérive est aussi impossible.

Le théorème de Fermat, en tant qu'il est rigoureusement démontré dans ce qui précède, pourra donc s'énoncer comme il suit:

\emph{Si \(\lambda\) est un nombre premier, qui n'est contenu dans aucun des \(\frac{\lambda-3}{2}\) premiers nombres bernoulliens comme facteur du numérateur, l'équation}
\[u^{\lambda}+v^{\lambda}+w^{\lambda}=0\]
\emph{ne peut avoir lieu, ni pour des valeurs entières non complexes des nombres \(u\), \(v\), \(w\), ni pour des valeurs complexes de ces nombres formées avec les racines de l'équation \(\alpha^{\lambda}=1\).}

D'après les valeurs calculées du premier facteur du nombre des classes \(H\), que nous avons données à la fin du \Go{or-16-sVIII}{§ VIII} de ce Mémoire, dans la première centaine, il n'y a que les trois nombres premiers \(\lambda=37\), \(\lambda=59\) et \(\lambda=67\), qui sont exceptés de notre démonstration, parce qu'ils se trouvent respectivement comme facteurs du seizième, du vingt-deuxième et du vingt-neuvième nombre bernoullien. Pour de telles puissances qui se présentent comme cas exceptionnels de notre démonstration, il reste encore à démontrer que le théorème de Fermat a lieu en vérité, ou à trouver les solutions de l'équation
\[u^{\lambda}+v^{\lambda}+w^{\lambda}=0.\]

\selectlanguage{german}\frenchspacing
\UnitStart{17}{PAPER 17}{17. Ergänzungssätze (1852)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 44 (1852), no.~10, pp.~93--146}
\PaperTitle{Über die Ergänzungssätze zu den allgemeinen Reciprocitätsgesetzen.}
\NFolio{K40}{93}\Center{(Von Herrn \Name{E. E. Kummer}, Professor an der Universität zu Breslau.)}
Das Reciprocitätsgesetz für die quadratischen Reste erstreckt sich bekanntlich nicht auf die Primzahl \(2\), für welche ein besonderer Satz lehrt, ob sie quadratischer Rest einer gegebenen Primzahl sei, oder Nichtrest. Eben so ist von dem Reciprocitätsgesetze für die cubischen Reste die Primzahl \(3\) ausgenommen; nebst den beiden complexen Primfactoren derselben \(1-\alpha\), \(1-\alpha^{2}\), wo \(\alpha\) eine dritte Wurzel der Einheit bezeichnet. Für die höheren Potenzreste, welche hier nur für den Fall in Betracht kommen sollen, wo der Potenz-Exponent \(\lambda\) eine \emph{Primzahl} ist, sind ebenfalls, außer dem allgemeinen Reciprocitätsgesetze, Ergänzungssätze nöthig, welche entscheiden, ob der Potenz-Exponent \(\lambda\) und die aus \(\lambda\)ten Wurzeln der Einheit gebildeten Primfactoren desselben, \(1-\alpha\), \(1-\alpha^{2}\), \(\ldots\) \(1-\alpha^{\lambda-1}\), für eine gegebene complexe Primzahl \(\lambda\)te Potenzreste sind, oder zu welcher Classe der Nichtreste sie gehören. Auch kommen für diese höheren Potenzreste noch die complexen Einheiten hinzu, für welche die Untersuchung noch besonders anzustellen ist. Die Aufgabe, deren vollständige Lösung ich in dem Folgenden geben werde, besteht also darin, die Werthe der auf \(\lambda\)te Potenzreste sich beziehenden Symbole
\[\left(\frac{\lambda}{f(\alpha)}\right), \quad \left(\frac{1-\alpha^{k}}{f(\alpha)}\right) \text{ und } \left(\frac{\varepsilon(\alpha)}{f(\alpha)}\right)\]
zu finden, wo \(\alpha\) eine \(\lambda\)te Wurzel der Einheit, \(\varepsilon(\alpha)\) eine beliebige complexe Einheit und \(f(\alpha)\) eine complexe Primzahl bedeutet; welche eine wirkliche oder eine ideale sein kann. Die Bedeutung des Symbols \(\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\) ist durch die Congruenz
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\equiv\varphi(\alpha)^{\frac{N f(\alpha)-1}{\lambda}}\equiv\alpha^{i}, \Mo{f(\alpha)},\]
definirt, in welcher \(N f(\alpha)\) die \emph{Norm} von \(f(\alpha)\) bedeutet. Für den Fall, daß \(\varphi(\alpha)\) \emph{ideal} ist, welcher jedoch vorläufig, da \(\varphi(\alpha)\) nur einen der drei Werthe \(\lambda\), \(1-\alpha^{k}\) oder \(\varepsilon(\alpha)\) haben soll, nicht in Betracht kommt, wird diese Definition \NFolio{K40}{94}dahin erweitert, daß man statt \(\varphi(\alpha)\) diejenige Potenz von \(\varphi(\alpha)\) nimmt, welche zu einer wirklichen complexen Zahl wird, wenn die \(H\)te Potenz es ist. So hat das Symbol \(\left(\frac{\varphi(\alpha)^{H}}{f(\alpha)}\right)\) nach der obigen Definition einen ganz bestimmten Sinn, und es ist sodann \(\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\) nach der Gleichung
\[\left(\frac{\varphi(\alpha)^{H}}{f(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)^{H}\]
zu definiren; welche immer einen bestimmten Werth dafür giebt, wenn \(H\) nicht durch \(\lambda\) theilbar ist. Für diesen Fall aber, welcher, wie ich anderweit gezeigt habe, nur dann vorkommen kann, wenn \(\lambda\) eine von den Ausnahmszahlen ist, für welche eine der ersten \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli}schen Zahlen in ihrem Zähler \(\lambda\) selbst als Factor enthält, ist die gegebene Definition unzureichend. Der Exponent derjenigen Potenz von \(\alpha\), welcher \(\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\) gleich ist, heißt der \emph{Index} von \(\varphi(\alpha)\) für den \(\Mo{f(\alpha)}\) und soll in dem Folgenden durch \(\operatorname{Ind.}\varphi(\alpha)\) bezeichnet werden, so daß die vorliegende Aufgabe auch so ausgedrückt werden kann: Die Werthe von
\[\operatorname{Ind.}\lambda, \quad \operatorname{Ind.}(1-\alpha^{k}) \text{ und } \operatorname{Ind.}\varepsilon(\alpha)\]
zu finden, für den \(\Mo{f(\alpha)}\).

Es werden hierbei zwei Fälle zu unterscheiden und besonders zu behandeln sein; nämlich \emph{erstens} der Fall, wo \(f(\alpha)\) eine complexe Primzahl ist, deren Norm \(N f(\alpha)=p\) eine Primzahl von der Form \(\nu\lambda+1=p\) ist, in welchem Falle ich \(f(\alpha)\) eine zum Exponenten \emph{Eins} gehörende \emph{complexe} Primzahl nenne; und \emph{zweitens} der Fall, wo \(f(\alpha)\) eine zu einem beliebigen andern Exponenten gehörende complexe Primzahl ist, d. h., wo \(N f(\alpha)=q^{t}\) und \(q\) eine für den Modul \(\lambda\) zum Exponenten \(t\) gehörende \emph{nichtcomplexe} Primzahl ist. In dem ersten Falle, für welchen ich eine einfache Methode und die Hauptresultate im vorigen Jahre der Königlichen Akademie der Wissenschaften zu Berlin mitgetheilt habe (M. s. die Monatsberichte vom Mai 1850), ist die Lehre von der \emph{Kreistheilung} allein ausreichend, um die vorliegende Aufgabe zu lösen; in dem zweiten Falle aber ist noch eine, auch in anderer Beziehung nicht unwichtige Erweiterung oder Verallgemeinerung der Theorie der Kreistheilung nöthig; welche in dem Folgenden ebenfalls entwickelt werden soll. Endlich gedenke ich hier auch noch eine Anwendung der gefundenen Resultate anf\Sic{396} das \emph{allgemeine} Reciprocitätsgesetz zu geben, bestehend in der Lösung der Aufgabe: Wenn das Reciprocitätsgesetz zwischen zwei complexen \NFolio{K40}{95}Primzahlen gegeben ist, für besondere Bedingungen, welche die Einheiten bestimmen, die als Factoren dieser complexen Zahlen vorhanden sein können: daraus das Reciprocitätsgesetz für dieselben complexen Primfactoren zu finden, welche jenen Bedingungen nicht weiter unterliegen.

\Head{\SecMark{17-s1}{§ 1. Entwickelung der Indices von λ, 1-α\string^k und ε(α) für den Fall, daß der Modul, auf welchen sich die Indices beziehen, ein zum Exponenten Eins gehörender complexer Primfactor ist}§. 1.\NL Entwickelung der Indices von \(\lambda\), \(1-\alpha^{k}\) und \(\varepsilon(\alpha)\) für den Fall, daß der Modul, auf welchen sich die Indices beziehen, ein zum Exponenten Eins gehörender complexer Primfactor ist.}
Es sei \(f(\alpha)\) ein complexer, idealer oder wirklicher Primfactor der realen Primzahl \(p\), von der Form \(\nu\lambda+1\); \(\lambda\) sei eine \emph{ungerade} Primzahl; \(g\) eine primitive Wurzel der Congruenz \(g^{p-1}\equiv 1, \Mo{p}\); \(\gamma\) eine primitive Wurzel der Congruenz \(\gamma^{\lambda-1}\equiv 1, \Mo{\lambda}\); \(x\) eine imaginäre Wurzel der Gleichung \(x^{p}=1\), und \(\alpha\) eine imaginäre Wurzel der Gleichung \(\alpha^{\lambda}=1\). Ferner seien \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{\lambda-1}\) die \(\lambda\) Perioden, welche aus je \(\nu=\frac{p-1}{\lambda}\) Wurzeln der Gleichung \(x^{p}=1\) gebildet werden können, so daß
\[\begin{aligned} \eta&=x+x^{g^{\lambda}}+x^{g^{2\lambda}}+\cdots+x^{g^{(\nu-1)\lambda}}, \\ \eta_1&=x^{g}+x^{g^{\lambda+1}}+x^{g^{2\lambda+1}}+\cdots+x^{g^{(\nu-1)\lambda+1}} \text{ ist,} \\ &\text{u. s. w.} \end{aligned}\]

Die Producte je zweier Perioden lassen sich bekanntlich immer als lineäre Functionen aller ähnlichen Perioden darstellen. Diese Ausdrücke nehmen in dem gegenwärtigen Falle, wo \(\lambda\) \emph{ungrade} ist, folgende Gestalt an:
\[\begin{array}{rl} \eta^{2}&=\nu+m\eta+m_1\eta_1+m_2\eta_2+\cdots+m_{\lambda-1}\eta_{\lambda-1}, \\ \eta\eta_1&=\overset{1}{m}\eta+\overset{1}{m}_{1}\eta_1+\overset{1}{m}_{2}\eta_2+\cdots+\overset{1}{m}_{\lambda-1}\eta_{\lambda-1}, \\ \eta\eta_2&=\overset{2}{m}\eta+\overset{2}{m}_{1}\eta_1+\overset{2}{m}_{2}\eta_2+\cdots+\overset{2}{m}_{\lambda-1}\eta_{\lambda-1}, \\ \hdotsfor{2} \\ \eta\eta_{\lambda-1}&=\overset{\lambda-1}{m}\eta+\overset{\lambda-1}{m}_{1}\eta_1+\overset{\lambda-1}{m}_{2}\eta_2+\cdots+\overset{\lambda-1}{m}_{\lambda-1}\eta_{\lambda-1}, \end{array}\]
in welchen allgemein der Coëfficient \(\overset{k}{m}_{h}\) gleich ist der Anzahl der Werth-Verbindungen des \(r\) und \(s\), aus den Zahlen \(r=0\), \(1\), \(2\), \(\ldots\) \(r\Sic{397}-1\) und \(s=0\), \(1\), \(2\), \(\ldots\) \(s\Sic{398}-1\), welche der Congruenz
\[g^{k+r\lambda}+1\equiv g^{h+s\lambda}, \Mo{p},\]
genügen, oder, was Dasselbe ist, gleich der Anzahl der Werthe des \(r\) aus \NFolio{K40}{96}der Reihe \(r=0\), \(1\), \(2\), \(\ldots\) \(r\Sic{399}-1\), welche der Congruenz
\[\operatorname{Ind.}(g^{k+r\lambda}+1)\equiv h, \Mo{\lambda},\]
genügen, wenn das Zeichen des Index (Ind.) sich auf die Primzahl \(p\) und deren primitive Wurzel \(g\) bezieht. Ich stelle hier, wegen des in dem Folgenden davon zu machenden Gebrauchs, die Haupt-Eigenschaften dieser Zahlen \(\overset{k}{m}_{h}\), welche ich in der Abhandlung über die Zerlegung der aus Wurzeln der Einheit gebildeten complexen Zahlen in ihre Primfactoren (Bd. 35, S. \Go{or-f-K27-327}{327} dieses Journals) hergeleitet habe, für den vorliegenden Fall, wo \(\lambda\), die Anzahl der Perioden, \emph{ungerade} ist, noch einmal zusammen, nämlich:
\[\begin{array}{c} \overset{k+r\lambda}{m}_{h}=\overset{k}{m}_{h}, \quad \overset{k}{m}_{h+s\lambda}=\overset{k}{m}_{h}, \\ \overset{k}{m}_{h}=\overset{h}{m}_{k}, \quad \overset{k}{m}_{h}=\overset{\lambda-k}{m}_{h-k}, \\ \overset{k}{m}+\overset{k}{m}_{1}+\overset{k}{m}_{2}+\cdots+\overset{k}{m}_{\lambda-1}=\nu; \end{array}\]
aber für \(k=0\),
\[m+m_1+m_2+\cdots+m_{\lambda-1}=\nu-1.\]

Betrachtet man nun die Summe
\[\sum\operatorname{Ind.}(g^{k+r\lambda}+1)\]
für alle Werthe \(0\), \(1\), \(2\), \(\ldots\) \(r\Sic{400}-1\) des \(r\), so finden sich in derselben \(\overset{k}{m}_{0}\) Glieder, welche congruent Null werden für den Modul \(\lambda\); ferner giebt es \(\overset{k}{m}_{1}\) Glieder, welche congruent \(1\) werden, \(\overset{k}{m}_{2}\) Glieder, welche congruent \(2\) werden u. s. w.; woraus
\[\sum\operatorname{Ind.}(g^{k+r\lambda}+1)\equiv 1\overset{k}{m}_{1}+2\overset{k}{m}_{2}+3\overset{k}{m}_{3}+\cdots+(\lambda-1)\overset{k}{m}_{\lambda-1}, \Mo{\lambda},\]
folgt. Nun wird aber, wie leicht zu zeigen, für \(\nu=\frac{p-1}{\lambda}\) die Congruenz
\[z^{\nu}-1\equiv(z-1)(z-g^{\lambda})(z-g^{2\lambda})\ldots(z-g^{(\nu-1)\lambda}), \Mo{p},\]
für alle beliebigen Werthe des \(z\) identisch erfüllt. Setzt man daher in derselben \(z\equiv-g^{p-1-k}, \Mo{p}\), und multiplicirt auf beiden Seiten mit \(g^{\nu k}\), so wird
\[1-g^{\nu k}\equiv(g^{k}+1)(g^{k+\lambda}+1)(g^{k+2\lambda}+1)\ldots(g^{k+(\nu-1)\lambda}+1), \Mo{p},\]
also, wenn auf beiden Seiten die Indices genommen werden:
\[\operatorname{Ind.}(1-g^{\nu k})\equiv\sum\operatorname{Ind.}(g^{k+r\lambda}+1), \Mo{\lambda},\]
und diese Congruenz, mit der obigen Congruenz verglichen, giebt:
\[\operatorname{Ind.}(1-g^{\nu k})\equiv 1\overset{k}{m}_{1}+2\overset{k}{m}_{2}+3\overset{k}{m}_{3}+\cdots+(\lambda-1)\overset{k}{m}_{\lambda-1}, \Mo{\lambda}.\]

Ist nun \(f(\alpha)\) ein complexer Primfactor des \(p\), und zwar der zu \(\alpha=g^{\nu}\) gehörige, so ist \(g^{\nu}\equiv\alpha, \Mo{f(\alpha)}\). Ferner ist nach der oben gegebenen \NFolio{K40}{97}Definition des Zeichens Ind., welches sich auf den \(\Mo{f(\alpha)}\) bezieht,
\[\varphi(\alpha)^{\frac{N f(\alpha)-1}{\lambda}}\equiv\alpha^{\operatorname{Ind.}\varphi(\alpha)}, \Mo{f(\alpha)},\]
oder weil \(N f(\alpha)=p\), \(\frac{p-1}{\lambda}=\nu\) und \(\alpha\equiv g^{\nu}, \Mo{f(\alpha)}\), ist:
\[\varphi(g^{\nu})^{\nu}\equiv g^{\nu\operatorname{Ind.}\varphi(\alpha)},\]
für den Modul \(f(\alpha)\) und, da diese Congruenz nur nichtcomplexe Zahlen enthält, auch für den \(\Mo{p}\). Hieraus folgt, wenn \(\varphi(\alpha)=1-\alpha^{k}\) gesetzt wird:
\[\nu\operatorname{Ind.}(1-g^{\nu k})\equiv\nu\operatorname{Ind.}(1-\alpha^{k}), \Mo{p-1},\]
also, wenn man durch \(\nu\) dividirt,
\[\operatorname{Ind.}(1-g^{\nu k})\equiv\operatorname{Ind.}(1-\alpha^{k}), \Mo{\lambda}.\]
Demnach hat man auch
\[\operatorname{Ind.}(1-\alpha^{k})\equiv 1\overset{k}{m}_{1}+2\overset{k}{m}_{2}+3\overset{k}{m}_{3}+\cdots+(\lambda-1)\overset{k}{m}_{\lambda-1}, \Mo{\lambda};\]
welche Congruenz eine sehr einfache Lösung einer der obigen Aufgaben darstellt. Aus diesem Ausdrucke läßt sich sehr leicht der entsprechende Ausdruck des \(\operatorname{Ind.}(\lambda)\) ableiten, indem man nach einander \(k=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\) setzt; wobei zu beachten ist, daß
\[(1-\alpha)(1-\alpha^{2})(1-\alpha^{3})\ldots(1-\alpha^{\lambda-1})=\lambda\]
und
\[m_h+\overset{1}{m}_{h}+\overset{2}{m}_{h}+\cdots+\overset{\lambda-1}{m}_{h}=\nu.\]
So erhält man
\[\operatorname{Ind.}(\lambda)\equiv-(m_1+2m_2+3m_3+\cdots+(\lambda-1)m_{\lambda-1}), \Mo{\lambda}.\]
Endlich ergeben sich aus derselben Quelle auch die Indices der complexen Einheiten. Nimmt man nämlich die Einheit
\[e(\alpha)=\sqrt[2]{\left(\frac{(1-\alpha^{\gamma})(1-\alpha^{-\gamma})}{(1-\alpha)(1-\alpha^{-1})}\right.}\Sic{401}=\pm\frac{\alpha^{\frac{1}{2}(1-\gamma)}(1-\alpha^{\gamma})}{1-\alpha},\]
welche ich \emph{Kreistheilungs-Einheit} nenne, so hat man
\[\operatorname{Ind.}e(\alpha^{k})\equiv\frac{1}{2}k(1-\gamma)\operatorname{Ind.}\alpha+\operatorname{Ind.}(1-\alpha^{k\gamma})-\operatorname{Ind.}(1-\alpha^{k}), \Mo{\lambda},\]
also
\[\begin{aligned} \operatorname{Ind.}e(\alpha^{k})\equiv\frac{1}{2}k(1-\gamma)\nu&+1\overset{k\gamma}{m}_{1}+2\overset{k\gamma}{m}_{2}+3\overset{k\gamma}{m}_{3}+\cdots+(\lambda-1)\overset{k\gamma}{m}_{\lambda-1} \\ &-1\overset{k}{m}_{1}-2\overset{k}{m}_{2}-3\overset{k}{m}_{3}-\cdots-(\lambda-)\Sic{402}\overset{k}{m}_{\lambda-1}, \end{aligned} \Mo{\lambda}.\]

Ein System conjugirter Kreistheilungs-Einheiten ist ein unabhängiges System von Einheiten, welches die Eigenschaft hat, daß überhaupt jede Einheit ohne Ausnahme sich als ein Product von Potenzen der conjugirten Kreistheilungs-Einheiten darstellen läßt, und zwar so, daß die Potenz-Exponenten \NFolio{K40}{98}nur rationale Brüche sind; d. h., wenn \(\varepsilon(\alpha)\) eine beliebige complexe Einheit ist, so hat man immer
\[\varepsilon(\alpha)=\pm\alpha^{k}e(\alpha)^{n}.e(\alpha^{\gamma})^{n_1}.e(\alpha^{\gamma^{2}})^{n_2}\ldots e(\alpha^{\gamma^{\mu-1}})^{n_{\mu-1}},\]
wo zur Abkürzung \(\frac{1}{2}(\lambda-1)=\mu\) gesetzt ist, und wo \(n\), \(n_1\), \(n_2\), \(\ldots\) \(n_{\mu-1}\) rationale Brüche sind. Man erhält daher auch den Index jeder beliebigen Einheit \(\varepsilon(\alpha)\) durch die Indices der Kreistheilungs-Einheiten ausgedrückt, nämlich:
\[\operatorname{Ind.}\varepsilon(\alpha)\equiv k\nu+n\operatorname{Ind.}e(\alpha)+n_1\operatorname{Ind.}e(\alpha^{\gamma})+\cdots+n_{\mu-1}\operatorname{Ind.}e(\alpha^{\gamma^{\mu-1}}), \Mo{\lambda}.\]

In den Nennern der rationalen Brüche \(n\), \(n_1\), \(\ldots\) \(n_{\mu-1}\) kann, wie ich in der Abhandlung (Bd. 40. S. \Go{or-f-K35-117}{117} dieses Journals) gezeigt habe, der Factor \(\lambda\) nur dann vorkommen, wenn die Classen-Anzahl aller idealen complexen Zahlen durch \(\lambda\) theilbar ist, also nur dann, wenn \(\lambda\) in einer der ersten \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli}schen Zahlen als Factor des Zählers auftritt. Schließt man diese Ausnahmszahlen \(\lambda\) auch hier aus, so sind mit den Indices der Kreistheilungs-Einheiten \(e(\alpha^{k})\) zugleich auch die Indices aller möglichen Einheiten gegeben; denn man kann alle in dem Ausdrucke des \(\operatorname{Ind.}\varepsilon(\alpha)\) vorkommenden Brüche \(n\), \(n_1\), \(\ldots\) \(n_{\mu-1}\) durch die ganzen Zahlen ersetzen, denen sie congruent sind für den Modul \(\lambda\).

Hiermit ist also die erste Lösung der Aufgabe, die Indices der Zahlen \(1-\alpha^{k}\) und \(\lambda\), und der complexen Einheiten zu finden, in sehr einfacher Weise gegeben; für den Fall, daß die complexe Primzahl, auf welche die Indices sich beziehen, eine solche ist, die für den Modul \(\lambda\) zum Exponenten \emph{Eins} gehört. Die Zahlen \(\overset{k}{m}_{h}\), mittels welcher die Lösung dieser Aufgabe gegeben ist, lassen sich auf mannichfache Weise auf andere in der Lehre von der Kreistheilung vorkommende Zahlen reduciren, namentlich auf die Coëfficienten der complexen Zahlen \(\psi_r(\alpha)\), welche, wenn man
\[F(\alpha, x)=x+\alpha x^{g}+\alpha^{2}x^{g^{2}}+\cdots+\alpha^{p-2}x^{g^{p-2}}\]
setzt, durch die Gleichung
\[\frac{F(\alpha, x)F(\alpha^{r}, x)}{F(\alpha^{r+1}, x)}=\psi_r(\alpha)=\overset{r}{a}+\overset{r}{a}_{1}\alpha+\overset{r}{a}_{2}\alpha^{2}+\cdots+\overset{r}{a}_{\lambda-1}\alpha^{\lambda-1}\]
bestimmt werden. Durch dieselben können die Zahlen \(\overset{k}{m}_{h}\) in folgender Art ausgedrückt werden:
\[\lambda\overset{k}{m}_{h}=\sum\limits^{\lambda-2}\Sic{403}{}_{r}\overset{r}{a}_{h+kr}-(\lambda-3)\nu+1;\]
wo in den besondern Fällen \(h=k\), \(h=0\) oder \(k=0\) die \emph{Eins} auf der rechten Seite wegfallen muß. Da ferner, wie ich in früheren Abhandlungen \NFolio{K40}{99}gezeigt habe, alle in der Kreistheilung vorkommenden Zahlen durch die Coëfficienten eines complexen Primfactors von \(p\) sich ausdrücken lassen, so wird man auch die Indices von \(\lambda\), \(1-\alpha^{k}\) und \(\varepsilon(\alpha)\) durch die Coëfficienten von \(f(\alpha)\) selbst ausdrücken können. Ich will jedoch nicht alle diese Umformungen der gefundenen Formeln hier wirklich ausführen. Für \(\operatorname{Ind.}\lambda\) und \(\operatorname{Ind.}(1-\alpha^{k})\) sind auch die gefundenen Ausdrücke so einfach uud\Sic{404} elegant, daß sie vollständig genügen können; für die Indices der Einheiten dagegen giebt es noch einige merkwürdige und einfache Ausdrücke, welche ich entwickeln will, weil sie auch für andere Untersuchungen wichtig sind. Sie gestalten sich am einfachsten für die zusammengesetzte Kreistheilungs-Einheit
\[E_n(\alpha)=e(\alpha)e(\alpha^{\gamma})^{\gamma^{-2n}}.e(\alpha^{\gamma^{2}})^{\gamma^{-4n}}\ldots e\left(\alpha^{\gamma^{\mu-1}}\right)^{\gamma^{-2(\mu-1)n}},\]
welche überhaupt in mehrfacher Beziehung vor den übrigen Einheiten bevorzugt ist. Für diese Einheit hat man
\[\operatorname{Ind.}E_n(\alpha)\equiv\operatorname{Ind.}e(\alpha)+\gamma^{-2n}\operatorname{Ind.}e(\alpha^{\gamma})+\cdots+\gamma^{-2(\mu-1)n}\operatorname{Ind.}e(\alpha^{\gamma^{\mu-1}}), \Mo{\lambda},\]
und man kann umgekehrt \(\operatorname{Ind.}e\left(\alpha^{\gamma^{h}}\right)\) mittels der aus jener leicht abzuleitenden Formel
\[\begin{aligned} \operatorname{Ind.}e(\alpha^{\gamma^{h}})\equiv-2(\gamma^{2h}\operatorname{Ind.}E_1(\alpha)&+\gamma^{4h}\operatorname{Ind.}E_2(\alpha)+\cdots \\ &\cdots+\gamma^{2(\mu-1)h}\operatorname{Ind.}E_{\mu-1}(\alpha)), \Mo{\lambda}, \end{aligned}\]
durch die Indices von \(E_1(\alpha)\), \(E_2(\alpha)\), \(\ldots\) \(E_{\mu-1}(\alpha)\) ausdrücken.

Substituirt man in diesem Ausdrucke des \(\operatorname{Ind.}E_n(\alpha)\) für \(e(\alpha)\), für \(e(\alpha^{\gamma})\) u. s. w. ihre Werthe nach dem oben gegebenen Ausdrucke dieser Kreistheilungs-Einheiten, so erhält man nach einigen leichten Reductionen:
\[2\operatorname{Ind.}E_n(\alpha)\equiv(\gamma^{2n}\Sic{405})(\operatorname{Ind.}(1-\alpha)+\gamma^{-2n}\operatorname{Ind.}(1-\alpha^{\gamma})+\cdots+\gamma^{-(\lambda-2)2n}\operatorname{Ind.}(1-\alpha^{\gamma^{\lambda-2}})),\]
und wenn \(\gamma^{h}\equiv k, \Mo{\lambda}\), gesetzt wird, was \(\gamma^{-2hn}\equiv k^{\lambda-1-2n}\) giebt, so erhält man, mit Anwendung des Summenzeichens:
\[2\operatorname{Ind.}E_n(\alpha)\equiv(\gamma^{2n}-1)\sum k^{\lambda-2n-1}\operatorname{Ind.}(1-\alpha^{k}),\]
für \(k=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\); wozu, wenn \(\lambda-2n-1\), wie hier angenommen werden soll, \emph{positiv} ist, auch der Werth \(k=0\) hinzugethan werden kann. Da nun oben
\[\operatorname{Ind.}(1-\alpha^{k})\equiv 1\overset{k}{m}_{1}+2\overset{k}{m}_{2}+\cdots+(\lambda-1)\overset{k}{m}_{\lambda-1}\equiv\sum\limits_{0}^{\lambda-1}{}_{h}h\overset{k}{m}_{h}\]
gefunden wurde, so hat man
\[2\operatorname{Ind.}E_n(\alpha)\equiv(\gamma^{2n}-1)\sum\limits_{0}^{\lambda-1}{}_{k}\sum\limits_{0}^{\lambda-1}{}_{h}hk^{\lambda-2n-1}\overset{k}{m}_{h}.\]

\NFolio{K40}{100}In diesen Ausdruck sollen nun statt der Zahlen \(\overset{k}{m}_{h}\) die \emph{Perioden} \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{\lambda-1}\) eingeführt werden. Dies geschieht mit Hülfe der Gleichung
\[\eta\eta_k=\overset{k}{m}\eta+\overset{k}{m}_{1}\eta_1+\overset{k}{m}_{2}\eta_2+\cdots+\overset{k}{m}_{\lambda-1}\eta_{\lambda-1}=\sum\limits_{0}^{\lambda-1}{}_{h}\overset{k}{m}_{h}\eta_h,\]
aus welcher
\[\eta_i\eta_{i+k}=\sum\limits^{\lambda-1}\Sic{406}{}_{h}\overset{k}{m}_{h}\eta_{i+h}\]
folgt. Multiplicirt man mit \(i\) und nimmt die Summe für \(i=0\), \(1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\), so ergiebt sich
\[\sum\limits_{0}^{\lambda-1}{}_{i}i\eta_i\eta_{i+k}=\sum\limits_{0}^{\lambda-1}{}_{i}\sum\limits_{0}^{\lambda-1}{}_{h}i\overset{k}{m}_{h}\eta_{i+h},\]
oder, was Dasselbe ist,
\[\sum\limits_{0}^{\lambda-1}{}_{i}i\eta_i\eta_{i+k}=\sum\limits_{0}^{\lambda-1}{}_{i}\sum\limits_{0}^{\lambda-1}{}_{h}(i+h)\overset{k}{m}_{h}\eta_{i+h}-\sum\limits_{0}^{\lambda-1}{}_{i}\sum\limits_{0}^{\lambda-1}{}_{h}h\overset{k}{m}_{h}\eta_{i+h}\]
und, da \(\sum\nolimits_{i}\eta_{i+h}=-1\), \(\sum\limits_{0}^{\lambda-1}{}_{i}(i+h)\eta_{i+h}\equiv\sum\limits_{0}^{\lambda-1}{}_{i}i\eta_i, \Mo{\lambda}\), und \(\sum\limits_{0}^{\lambda-1}{}_{h}\overset{k}{m}_{h}=\nu\) ist, so erhält man
\[\sum\limits_{0}^{\lambda-1}{}_{i}i\eta_i\eta_{i+k}\equiv\nu\sum\limits_{0}^{\lambda-1}{}_{i}i\eta_i+\sum\limits_{0}^{\lambda-1}{}_{h}h\overset{k}{m}_{h}, \Mo{\lambda}.\]
Multiplicirt man jetzt mit \(k^{\lambda-2n-1}\), nimmt die Summe für \(k=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\), und beachtet, daß \(\sum k^{\lambda-2n-1}\equiv 0, \Mo{\lambda}\) ist, für \(k=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\), so erhält man
\[\sum\limits_{0}^{\lambda-1}{}_{k}\sum\limits_{0}^{\lambda-1}{}_{i}ik^{\lambda-2n-1}.\eta_i\eta_{i+k}\equiv\sum\limits_{0}^{\lambda-1}{}_{k}\sum\limits_{0}^{\lambda-1}{}_{h}hk^{\lambda-2n-1}.\overset{k}{m}_{h}, \Mo{\lambda}.\]
Der Ausdruck des zweiten \(\operatorname{Ind.}E_n(\alpha)\)\Sic{407} verwandelt sich demnach in den folgenden:
\[2\operatorname{Ind.}E_n(\alpha)\equiv(\gamma^{2n}-1)\sum\limits_{0}^{\lambda-1}{}_{k}\sum\limits_{0}^{\lambda-1}{}_{i}ik^{\lambda-2n-1}\eta_i\eta_{i+k}, \Mo{\lambda}.\]

Anstatt dem \(k\) in dieser Doppelsumme die Werthe \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\) zu geben, kann man ihm auch die Werthe \(-i\), \(-i+1\), \(-i+2\), \(\ldots\) \(-i+\lambda-1\) zutheilen, ohne daß in Beziehung auf den Modul \(\lambda\) diese Summe ihren Werth ändert. Setzt man also \(k-i\) statt \(i\Sic{408}\), so erhält man
\[2\operatorname{Ind.}E_n(\alpha)\equiv(\gamma^{2n}-1)\sum\limits_{0}^{\lambda-1}{}_{k}\sum\limits_{0}^{\lambda-1}{}_{i}i(k-i)^{\lambda-2n-1}.\eta_i\eta_k.\]
Wird jetzt \((k-i)^{\lambda-2n-1}=(i-k)^{\lambda-2n-1}\) nach dem binomischen Lehrsatze entwickelt, so trennen sich in den einzelnen Gliedern die in Beziehung auf \(i\) zu nehmenden Summen von den in Beziehung auf \(k\) zu nehmenden, und wenn \NFolio{K40}{101}der Kürze wegen
\[\sum\limits_{0}^{\lambda-1}{}_{k}k^{r}\eta_k=\sum\limits_{0}^{\lambda-2}\Sic{409}{}_{i}i^{r}\eta_i=D_r\]
gesetzt und für einen Augenblick \(\lambda-2n-1\) einfach durch \(m\) bezeichnet wird, so erhält man
\[2\operatorname{Ind.}E_n(\alpha)\equiv(\gamma^{2n}-1)\left(D_{m+1}D_0-\frac{m}{1}D_mD_1+\frac{m(m-1)}{1.2}D_{m-1}D_2-\cdots\right).\]

Um die durch \(D_0\), \(D_1\), \(D_2\), \(\ldots\) bezeichneten Größen noch auf andere Weise zu bestimmen, gebe ich dem Ausdruck der Kreistheilung
\[F(\alpha, x)=x+\alpha x^{g}+\alpha^{2}x^{g^{2}}+\cdots+\alpha^{p-2}x^{g^{p-2}}\]
die Form
\[F(\alpha, x)=\eta+\alpha\eta_1+\alpha^{2}\eta_2+\cdots+\alpha^{\lambda-1}\eta_{\lambda-1}\]
und verwandle \(\alpha\) in \(\varepsilon^{v}\Sic{410}\), wo \(v\) eine \emph{continuirliche Variable} bedeutet. Hiernach wird
\[\frac{d_0^{r}F(e^{v}, x)}{dv^{r}}\equiv 1^{r}\eta_2\Sic{411}+2^{r}\eta_2+3^{r}\eta_3+\cdots+(\lambda-1)^{r}\eta_{\lambda-1}\equiv D_r;\]
wo die dem Zeichen des Differentials \(d\) zugefügte Null bedeutet, daß nach der Differentiation \(v=0\) zu setzen ist. Verwandelt man \(v\) in \(-v\), so erhält man eben so:
\[\frac{d_0^{r}F(e^{-v}, x)}{dv^{r}}\equiv(-1)^{r}D^{r}\Sic{412}.\]

Aus diesen Werthen der Größen \(D_r\), als Differentialquotienten, folgt nach einem bekannten Satze der Differentialrechnung über die Differentiation eines Products zweier Factoren:
\[D_{m+1}D_0-\frac{m}{1}D_mD_1+\frac{m(m-1)}{1.2}D_{m-1}D_2-\cdots=\frac{d_0^{m}\left(\frac{dF(e^{v}, x)}{dv}\cdot F(e^{-v}, x)\right)}{dv^{m}}.\]
Aus der bekannten Gleichung der Kreistheilung
\[F(\alpha, x)F(\alpha^{-1}, x)=p\]
erhält man aber nach bekannten Principien die für jeden Werth der Variabeln \(v\) geltende Gleichung
\[F(e^{v}, x)F(e^{-v}, x)=p+V.W,\]
in welcher \(V=1+e^{v}+e^{2v}+\cdots+e^{(\lambda-1)v}\) und \(W\) irgend eine ganze rationale Function von \(e^{v}\) ist, deren Coëfficienten ganze, die Wurzel \(x\) enthaltende complexe Zahlen sind; folglich ist auch
\[F(e^{-v}, x)=\frac{p}{F(e^{v}, x)}+\frac{VW}{F(c^{v}, x)}\Sic{413}\] \NFolio{K40}{102}und
\[\frac{dF(e^{v}, x)}{dv}F(e^{-v}, x)=\frac{dlF(e^{v}, x)}{dx}\Sic{414}(p+VW).\]

Differentiirt man diesen Ausdruck \(m\)mal nach einander und setzt \(v=0\), indem man bemerkt, daß für \(v=0\), \(V\) und alle Differentialquotienten davon, bis zum \(\lambda-2\)ten einschließlich, durch \(\lambda\) theilbar sind, da \(1^{r}+2^{r}+3^{r}+\cdots+(\lambda-1)^{r}\equiv 0, \Mo{\lambda}\), für \(r=1\), \(2\), \(3\), \(\ldots\) \(\lambda-2\) ist, und indem man ferner bemerkt, daß \(p\equiv 1, \Mo{\lambda}\) ist, so erhält man:
\[\frac{d_0^{m}\left(\frac{dF(e^{v}, x)}{dx}F(e^{-v}, x)\right)}{dv^{m}}\Sic{415}\equiv\frac{d_0^{m+1}lF(e^{v}, x)}{dv^{m+1}}, \Mo{\lambda},\]
also
\[D_{m+1}D_0-\frac{m}{1}D_mD_1+\frac{m(m-1)}{1.2}D_{m-1}D_2-\cdots\equiv\frac{d_0^{m+1}lF(e^{v}, x)}{dv^{m+1}}, \Mo{\lambda}.\]
Macht man von diesem einfachen Ausdrucke Gebrauch, und setzt zugleich für \(m\) wieder seinen Werth \(\lambda-2n-1\), so erhält man folgenden merkwürdigen Ausdruck des Index von \(E_n(\alpha)\):
\[\operatorname{Ind.}E_n(\alpha)\equiv\frac{1}{2}(\gamma^{2n}-1)\frac{d_0^{\lambda-2n}lF(e^{v}, x)}{dv^{\lambda-2n}}, \Mo{\lambda}.\]

Die in diesem Ausdrucke vorkommende Wurzel \(x\) ist in demselben nur scheinbar enthalten, weil sie, wenn nach Ausführung der Differentiation \(v=0\) gesetzt wird, und alle Glieder, die den Factor \(\lambda\) haben, weggelassen werden, von selbst mit herausfällt.

Aus dieser Darstellung des \(\operatorname{Ind.}E_n(\alpha)\) läßt sich sehr leicht eine andere, ebenfalls sehr bemerkenswerthe Darstellung desselben erlangen, in welcher der von \(\alpha\) und \(x\) abhängige Ausdruck \(F(\alpha, x)\) durch die nur von \(\alpha\) allein abhängige, oben definirte complexe Zahl \(\psi_r(\alpha)\) ersetzt wird. Aus der Gleichung
\[F(\alpha, x)F(\alpha^{r}, x)=\psi_r(\alpha)F(\alpha^{r+1}, x)\]
folgt nämlich, wenn \(\alpha\) in \(e^{v}\) verwandelt wird, nach denselben Principien wie oben, die für jeden beliebigen Werth der Variabel \(v\) geltende Gleichung
\[F(e^{v}, x)F(e^{rv}, x)=\psi_r(e^{v})F(e^{(r+1)v}, x)+V.W.\]
Und vermöge der Eigenschaft des \(V=1+e^{v}+e^{2v}+\cdots+e^{(\lambda-1)v}\), daß \(V\) selbst, so wie seine Differentialquotienten, bis zum \((\lambda-2)\)ten einschließlich, für den Werth \(v=0\) congruent Null sind, nach dem Modul \(\lambda\), erhält man aus dieser Gleichung
\[\frac{d_0^{\lambda-2n}lF(e^{v}, x)}{dv^{\lambda-2n}}+\frac{d_0^{\lambda-2n}lF(e^{rv}, x)}{dv^{\lambda-2n}}\equiv\frac{d_0^{\lambda-2n}lF(e^{(r+1)v}, x)}{dv^{\lambda-2n}}+\frac{d_0^{\lambda-2n}l\psi_r(e^{v})}{dv^{\lambda-2n}},\] \NFolio{K40}{103}oder, vereinfacht:
\[(1+r^{\lambda-2n}-(r+1)^{\lambda-2n})\frac{d_0^{\lambda-2n} l F(e^{v}, x)}{dv^{\lambda-2n}}\equiv\frac{d_0^{\lambda-2n} l\psi_r(e^{v})}{dv^{\lambda-2n}}, \Mo{\lambda}.\]
Durch diese Congruenz verwandelt sich der obige Ausdruck des \(\operatorname{Ind.} E_n(\alpha)\) in folgenden:
\[\operatorname{Ind.} E_n(\alpha)\equiv\frac{\gamma^{2n}-1}{2(1+r^{\lambda-2n}-(r+1)^{\lambda-2n})}\cdot\frac{d_0^{\lambda-2n} l\psi_r(\alpha)}{dv^{\lambda-2n}}\Sic{416}, \Mo{\lambda}.\]

Endlich leite ich hieraus noch einen andern Ausdruck des \(\operatorname{Ind.} E_n(\alpha)\) ab, welcher deshalb der wichtigste von allen zu sein scheint, weil er diesen Index der Einheit \(E_n(\alpha)\) durch die complexe Primzahl \(f(\alpha)\) selbst ausdrückt, in Beziehung auf welche das Zeichen Ind. zu nehmen ist. Hierzu wird die Zerfällung der complexen Zahl \(\psi_r(\alpha)\) in ihre complexen idealen oder wirklichen Primfactoren gebraucht, welche ich im (35ten Bande dieses Journals, S. \Go{or-f-K27-362}{362}) gegeben habe und welche sich in folgender Art darstellen läßt:
\[\psi_r(\alpha)=\pm\alpha^{k}\prod f(\alpha^{\gamma^{h}});\]
wo das Productenzeichen \(\prod\) sich auf alle diejenigen Werthe des \(h\) erstreckt, welche nicht negativ, aber kleiner als \(\lambda-1\) sind, und dabei der Bedingung genügen, daß
\[\gamma_{\mu-h}+\gamma_{\mu-h+\operatorname{Ind.} r}\Sic{417}>\lambda\]
ist; wo das Zeichen \(\gamma_k\) den kleinsten positiven Werth von \(\gamma^{k}\) für den Modul \(\lambda\), \(\operatorname{Ind.} r\) den Index des \(r\) für die primitive Wurzel \(\gamma\) und den Modul \(\lambda\) bezeichnet und \(\mu=\frac{1}{2}(\lambda-1)\) ist. Um die in diesem Producte enthaltenen Primfactoren, welche im Allgemeinen ideal sein werden, zu wirklichen complexen Zahlen zu machen, erhebe ich beide Seiten dieser Gleichung zur \(H\)ten Potenz und nehme \(H\) so an, daß \(f(\alpha)^{H}\) eine wirkliche complexe Zahl ist. Diese complexe Zahl soll auch durch Multiplication mit einer passenden einfachen Einheit \(\alpha^{m}\) so zubereitet angenommen werden, daß sie für den Modul \((1-\alpha)^{2}\) einer nicht complexen ganzen Zahl congruent ist. Alsdann fällt in dem obigen Ausdrucke des \(\psi_r(\alpha)\) die einfache Einheit \(\alpha^{k}\) weg, und man hat
\[\psi_r(\alpha)^{H}=\pm\prod f(\alpha^{\gamma^{h}})^{H}.\]
Diese Gleichung wird wieder, wie oben, in folgende, für alle beliebigen Werthe der Variabel \(v\) geltende Gleichung verwandelt:
\[\psi_r(e^{v})^{H}=\prod\Sic{418} f(e^{v\gamma^{h}})^{H}+V.W,\]
und giebt alsdann in derselben Weise:
\[H\cdot\frac{d_0^{\lambda-2n} l\psi_r(e^{v})}{dv^{\lambda-2n}}=\sum\nolimits_{h}\frac{d_0^{\lambda-2n} l(f(e^{v\gamma^{h}})^{H})}{dv^{\lambda-2n}},\] \NFolio{K40}{104}oder vereinfacht:,
\[H\cdot\frac{d_0^{\lambda-2n} l\psi_r(e^{v})}{dv^{\lambda-2n}}=\frac{d_0^{\lambda-2n} l(f(e^{v})^{H})}{dv^{\lambda-2n}}\sum\nolimits_{h}\gamma^{(\lambda-2n)h}.\]

Es ist nun die Summe \(\sum\nolimits_{h}\gamma^{(\lambda-2n)h}\) zu suchen, in welcher dem \(h\) alle diejenigen Werthe von \(h=0\) bis \(h=\lambda-2\) zu geben sind, welche der Bedingung genügen, daß \(\gamma_{\mu-h}+\gamma_{\mu-h+\operatorname{Ind.} r}>\lambda\) ist. Zu diesem Zwecke bemerke ich, daß, wie leicht zu beweisen, der Ausdruck
\[\frac{1}{\lambda}(\gamma_{\mu-i}+\gamma_{\mu-i+\operatorname{Ind.} r}-\gamma_{\mu-i+\operatorname{Ind.}(r+1)})\]
in allen den Fällen, wo \(i\) einen der mit \(h\) bezeichneten Werthe hat, für welche \(\gamma_{\mu-1}+\gamma_{\mu-1+\operatorname{Ind.} r}\Sic{419}>\lambda\) ist, gleich \emph{Eins} ist; während derselbe für alle andern Werthe des \(i\) gleich Null ist. Hieraus folgt
\[\sum\nolimits_{h}\gamma^{(\lambda-2n)h}=\sum\nolimits_{i}\frac{1}{\lambda}(\gamma_{\mu-i}+\gamma_{\mu-i+\operatorname{Ind.} r}-\gamma_{\mu-i+\operatorname{Ind.}(r+1)})\gamma^{(\lambda-2n)i};\]
wo dem \(h\) nur die oben angegebenen Werthe, aber dem \(i\) alle Werthe \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\) zu geben sind. Um bequeme Congruenzen für den Modul \(\lambda^{2}\) anwenden zu können, welches wegen des als Divisor hier vorkommenden \(\lambda\) nöthig ist, setze ich \(\gamma^{\lambda(\lambda-2n)i}\) statt \(\gamma^{(\lambda-2n)i}\); was in Beziehung auf den Modul \(\lambda\) keinen Unterschied macht. Ich bezeichne ferner die zu suchende Summe \(\sum\nolimits_{h}\gamma^{(\lambda-2n)h}\) mit dem Buchstaben \(T\), multiplicire mit \(\lambda\), und erhalte so folgende Congruenz für den Modul \(\lambda^{2}\):
\[\lambda T\equiv\sum(\gamma_{\mu-i}+\gamma_{\mu-i+\operatorname{Ind.} r}-\gamma_{\mu-i+\operatorname{Ind.}(r+1)})\gamma^{\lambda(\lambda-2n)i}, \Mo{\lambda^{2}},\]
oder
\[\lambda T\equiv\sum\gamma_{\mu-i}\gamma^{\lambda(\lambda-2n)i}+\sum\gamma_{\mu+i+\operatorname{Ind.} r}\Sic{420}\gamma^{\lambda(\lambda-2n)i}-\sum\gamma_{\mu-i+\operatorname{Ind.}(r+1)}\gamma^{\lambda(\lambda-2n)i}.\]

Ich betrachte nun zuerst nur die zweite dieser drei Summen, nämlich die Summe
\[\sum\limits_{0}^{\lambda-2}{}_{i}\gamma_{\mu-i+\operatorname{Ind.} r}\gamma^{\lambda(\lambda-2n)i},\]
aus welcher die erste hervorgeht, wenn \(r=1\) gesetzt, und die dritte, wenn \(r\) in \(r+1\) verwandelt wird. Ich verwandle \(i\) in \(i+\mu+\operatorname{Ind.} r\) und bemerke, daß nach dieser Verwandlung dem \(i\) in der Summe immer noch dieselben Werthe \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\) zukommen; was daraus folgt, daß in Beziehung auf den Modul \(\lambda^{2}\) die Glieder dieser Summe einen Cyclus bilden. Diese Summe ist daher für den Modul \(\lambda^{2}\) der folgenden congruent:
\[\sum\limits_{0}^{\lambda-2}{}_{i}\gamma_{-i}\gamma^{\lambda(k-2n)(i+\mu+\operatorname{Ind.} r)}\Sic{421},\]
und da \(\gamma^{\lambda(\lambda-2n)\mu}\equiv-1\), \(\gamma^{\lambda(\lambda-2n)\operatorname{Ind.} r}\equiv r^{\lambda(\lambda-2n)}\) für den Modul \(\lambda^{2}\) ist, so wird \NFolio{K40}{105}dieselbe in folgende Form gebracht:
\[-r^{\lambda(\lambda-2n)}\sum\limits_{0}^{\lambda-2}{}_{i}\gamma_{-i}\gamma^{\lambda(\lambda-2n)i}.\]
Macht man von diesem Werthe Gebrauch, und von den entsprechenden, welche man erhält, wenn \(r=1\) und \(r+1\) statt \(r\) gesetzt wird, so erhält man folgenden Ausdruck der Summe \(T\):
\[\lambda T\equiv-(1+r^{\lambda(\lambda-2n)}-(r+1)^{\lambda(\lambda-2n)})\sum\limits_{0}^{\lambda-2}{}_{i}\gamma_{-i}\gamma^{\lambda(\lambda-2n)i}, \Mo{\lambda^{2}}.\]

Man setze jetzt \(\gamma_{-i}=k\), so wird \(\gamma^{-i}\equiv k\) und \(\gamma^{i}\equiv k^{\lambda-2}\), für den Modul \(\lambda\); woraus \(\gamma^{i\lambda}\equiv k^{\lambda(\lambda-2)}, \Mo{\lambda^{2}}\), also
\[\sum\limits_{0}^{\lambda-2}{}_{i}\gamma_{-i}\gamma^{\lambda(\lambda-2n)i}\equiv\sum\limits_{0}^{\lambda-1}{}_{k}k^{\lambda(\lambda-2n)(\lambda-2)+1}, \Mo{\lambda^{2}}\]
folgt, oder, vereinfacht, mit Hülfe der Congruenz \(k^{\lambda(\lambda-1)}\equiv 1, \Mo{\lambda^{2}}\):
\[\sum\limits_{0}^{\lambda-2}{}_{i}\gamma_{-i}\gamma^{\lambda(\lambda-2n)i}\equiv\sum\limits_{0}^{\lambda-1}{}_{k}k^{\lambda(2n-1)+1}, \Mo{\lambda^{2}}.\]

Nun folgt aber aus den bekannten Summen-Ausdrücken der Potenzen der natürlichen Zahlen, daß
\[\sum\limits_{0}^{\lambda-1}k^{\lambda(2n-1)+1}\equiv(-1)^{m-1}B_m\lambda, \Mo{\lambda^{2}}\]
ist; wo \(B_m\) die \(m\)te \Name{Bernoulli}sche Zahl bezeichnet und wo der Kürze wegen auf einen Augenblick für \(\frac{1}{2}(\lambda(2n-1)+1)\) das einfache Zeichen \(m\) gesetzt ist. Demnach ist
\[\lambda T=(-1\Sic{422})^{m}(1+r^{\lambda(\lambda-2n)}-(r+1)^{\lambda(\lambda-2n)})B_m\lambda, \Mo{\lambda^{2}}.\]
Und wenn durch \(\lambda\) dividirt wird und für \(r^{\lambda(\lambda-2n)}\) und \((r+1)^{\lambda(\lambda-2n)}\) die nach dem Modul \(\lambda\) congruenten einfacheren Potenzen \(r^{\lambda-2n}\) und \((r+1)^{\lambda-2n}\) gesetzt werden, so ist
\[T\equiv(-1)^{m}(1+r^{\lambda-2n}-(r+1)^{\lambda-2n})B_m, \Mo{\lambda}.\]

Die hierin vorkommende \Name{Bernoulli}sche Zahl \(B_m\) kann noch durch Reduction auf eine möglichst niedrige \Name{Bernoulli}sche Zahl vereinfacht werden; mittels der von mir in einer kleinen Abhandlung (Bd. 41, S. \Go{or-f-K38-371}{371} dieses Journals) bewiesenen Eigenschaft der \Name{Bernoulli}schen Zahlen, daß
\[\frac{B_n}{n}\equiv\frac{(-1)^{\mu}B_{n+\mu}}{n+\mu}, \Mo{\lambda}\]
ist, für \(\mu=\frac{1}{2}(\lambda-1)\) und für alle Werthe des \(n\), welche nicht Vielfache von \(\mu\) sind. Diese Congruenz giebt unmittelbar die allgemeinere:
\[\frac{B_n}{n}\equiv\frac{(-1)^{s\mu}B_{n+s\mu}}{n+s\mu}, \Mo{\lambda},\] \NFolio{K40}{106}welche für alle ganzzahligen Werthe von \(s\) gültig ist. Setzt man in dieser \(s=2n-1\), so erhält man für \(m=\frac{1}{2}(\lambda(2n-1)+1)\):
\[B_m\equiv(-1)^{\mu}\frac{B_n}{2n}, \Mo{\lambda}.\]

Wird dieser einfachere Werth des \(B_m\) angewendet und erwogen, daß \((-1)^{m+\mu}=(-1)^{n}\) ist, so erhält man
\[T\equiv(-1)^{n}(1+r^{\lambda-2n}-(r+1)^{\lambda-2n})\frac{B_n}{2n}, \Mo{\lambda},\]
und demnach
\[H\frac{d_0^{\lambda-2n} l\psi_r(e^{v})}{dv^{\lambda-2n}}\equiv(-1)^{n}(1+r^{\lambda-2n}-(r+1)^{\lambda-2n})\frac{B_n}{2n}\frac{d_0^{\lambda-2n} l(f(e^{v})^{H})}{dv^{\lambda-2n}}, \Mo{\lambda}.\]
Vermöge dieser Congruenz verwandelt sich der zuletzt gegebene Ausdruck des \(\operatorname{Ind.} E_n(\alpha)\) in folgenden:
\[\operatorname{Ind.} E_n(\alpha)\equiv(-1)^{n}(\gamma^{2n}-1)\frac{B_n}{4nH}\frac{d_0^{\lambda-2n} l(f(e^{v})^{H})}{dv^{\lambda-2n}}, \Mo{\lambda}.\]

Dieser Ausdruck, in welchem die Zahlen der Kreistheilung nicht weiter vorkommen, welcher vielmehr den Index der Einheit \(E_n(\alpha)\) durch die complexe Primzahl \(f(\alpha)\) selbst darstellt, in Beziehung auf welche das Zeichen Index zu nehmen ist, wird in dem Falle, wo \(H\) ein Vielfaches von \(\lambda\) ist, nichtssagend. Es sind also auch bei der Anwendung dieser Formel diejenigen Ausnahmewerthe des \(\lambda\) auszuschließen, für welche \(\lambda\) ein Factor des Zählers einer der ersten \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli}schen Zahlen ist. Für den Fall, daß \(f(\alpha)\) eine wirkliche complexe Primzahl ist, hat man einfach \(H=1\) zu setzen. Man kann aber auch für den Fall, daß \(f(\alpha)\) eine ideale complexe Primzahl ist, den Ausdruck des \(\operatorname{Ind.} E_n(\alpha)\) einfach durch
\[\operatorname{Ind.} E_n(\alpha)\equiv(-1)^{n}(\gamma^{2n}-1)\frac{B_n}{4n}\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}, \Mo{\lambda}\]
darstellen, wenn man ein für allemal festsetzt, daß für \(f(\alpha)\), falls es ideal ist, sein Ausdruck als \(H\)te Wurzel aus der wirklichen complexen Zahl \(f(\alpha)^{H}\) genommen werden soll.

\Head{\SecMark{17-s2}{§ 2. Eine Erweiterung der Theorie der Kreistheilung}§. 2.\NL Eine Erweiterung der Theorie der Kreistheilung.}
Nachdem in dem vorhergehenden Paragraphen die Indices von \(\lambda\), \(1-\alpha^{k}\) und \(e(\alpha)\) oder \(E_n(\alpha)\) gefunden worden sind, für welche der Modul \(f(\alpha)\) ein Primfactor einer nichtcomplexen ganzen Primzahl \(p\) von der Form \(\nu\lambda+1\) ist, muß noch dieselbe Aufgabe für den allgemeinern Fall gelöset werden, daß \NFolio{K40}{107}der Modul \(f(\alpha)\) eine zu irgend einem Exponenten \(t\) (Divisor von \(\lambda-1\)) gehörende complexe Primzahl ist. Die Lösung dieser Aufgabe erfordert als Vorarbeit eine Erweiterung der Theorie der \emph{Kreistheilung}, welche ich hier kurz entwickeln will.

Es sei also \(f(\alpha)\) ein idealer complexer Primfactor der nichtcomplexen Primzahl \(q\), welche zum Exponenten \(t\) (einem Divisor von \(\lambda-1\)) gehört, für den Modul \(\lambda\), so daß \(q^{t}\equiv 1, \Mo{\lambda}\), daß aber keine niedrigere Potenz von \(q\) der Einheit congruent ist, für den Modul \(\lambda\). Wird eine solche complexe Primzahl \(f(\alpha)\) zum Modul genommen, so ist ein vollständiges Resten-System dieses Moduls in der Form
\[a+a_1\alpha+a_2\alpha^{2}+\cdots+a_{t-1}\alpha^{t-1}\]
enthalten, in welcher alle die Zahlen \(a\), \(a_1\), \(a_2\), \(\ldots\) \(a_{t-1}\) alle ganzzahligen Werthe von \(0\) bis \(q-1\) einschließlich erhalten können. Die Anzahl aller verschiedenen Reste ist also gleich \(q^{t}\); nämlich gleich der Anzahl aller Verbindungen der \(q\) Zahlen \(a\) mit den \(q\) Zahlen \(a_1\), mit den \(q\) Zahlen \(a_2\), u. s. w. Die Richtigkeit dieser Behauptung ergiebt sich daraus, daß, \emph{erstens}, jeder wirklichen complexen Zahl \(F(\alpha)\) die Form
\[F(\alpha)=\varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^{2}\varphi_2(\eta)+\cdots+\alpha^{t-1}\varphi_{t-1}(\eta)\]
gegeben werden kann, wo \(\varphi(\eta)\), \(\varphi_1(\eta)\), u. s. w. complexe Zahlen sind, welche nur die aus je \(t\) Gliedern bestehenden Perioden der Wurzeln \(\alpha\), \(\alpha^{2}\), \(\ldots\) \(\alpha^{\lambda-1}\) enthalten (M. s. meine Abhandlung Bd. 35. S. \Go{or-f-K27-337}{337} dieses Journals); \emph{zweitens} daraus, daß in Beziehung auf einen solchen Modul \(f(\alpha)\) diese Perioden, und also auch die complexen Zahlen \(\varphi(\eta)\), \(\varphi_1(\eta)\), u. s. w., stets nichtcomplexen ganzen Zahlen congruent sind; und endlich, \emph{drittens}, daraus, daß eine complexe Zahl von der Form
\[(a-b)+(a_1-b_1)\alpha+(a_2-b_2)\alpha^{2}+\cdots+(a_{t-1}-b_{t-1})\alpha^{t-1}\]
nicht durch \(f(\alpha)\) theilbar sein kann, ohne daß zugleich \(a\equiv b\), \(a_1\equiv b_1\), \(a_2\equiv b_2\), \(\ldots\) \(a_{t-1}\equiv b_{t-1}\) ist, für den Modul \(q\).

Es giebt ferner für den Modul \(f(\alpha)\) stets primitive Wurzeln \(g(\alpha)\), in der Art, daß die verschiedenen Potenzen einer solchen primitiven Wurzel
\[\Sic{423}g(\alpha), g(\alpha)^{2}, g(\alpha)^{3}, \ldots g(\alpha)^{q^{t}-2}, \tag{1.}\]
alle verschiedenen Reste für den Modul \(f(\alpha)\), mit alleiniger Ausnahme des Restes \(0\), vollständig erschöpfen. Der Beweis dieser Behauptung kann eben so leicht und nach derselben Methode gegeben werden, nach welcher man in den Elementen der Zahlentheorie die Existenz der primitiven Wurzeln für die gewöhnlichen Primzahlen beweiset; weshalb ich denselben übergehe.

\NFolio{K40}{108}Wenn \(F(\alpha)\) eine beliebige, jedoch nicht durch den Modul \(f(\alpha)\) theilbare complexe Zahl bezeichnet, so ist
\[F(\alpha)^{q^{t}-1}\equiv 1, \Mo{f(\alpha)}.\]
Wenn ferner \(g(\alpha)\) eine primitive Wurzel ist, so hat man
\[g(\alpha)^{\frac{1}{2}(q^{t}-1)}\equiv-1,\quad g(\alpha)^{\frac{q^{t}-1}{\lambda}}\equiv\alpha^{k}, \Mo{f(\alpha)};\]
wo \(k\) niemals congruent Null ist, für den Modul \(\lambda\). Es kann auch die primitive Wurzel \(g(\alpha)\), welche in dem Folgenden einfach durch \(g\) bezeichnet werden soll, immer so angenommen werden, daß \(k=1\) ist und daß man also
\[g^{\frac{q^{t}-1}{\lambda}}\equiv\alpha, \Mo{f(\alpha)}\]
hat. Wir wollen ein für allemal festsetzen, daß die primitive Wurzel \(g\) \emph{immer} dieser Bedingung gemäß angenommen werden soll. Die Beweise der in diesen Congruenzen enthaltenen Sätze, welche nach den in der Theorie der complexen Zahlen gebräuchlichen Methoden leicht sind, glaube ich ebenfalls hier übergehen zu können. Zu bemerken ist noch, daß die primitive Wurzel \(g\) niemals eine nichtcomplexe Zahl sein kann, außer in dem Falle \(t=1\), für welchen die primitiven Wurzeln des Modul \(f(\alpha)\) genau dieselben sind, wie die primitiven Wurzeln der gewöhnlichen Primzahl \(p=N f(\alpha)\).

Ist \(g^{i}\equiv\varphi(\alpha), \Mo{f(\alpha)}\), so soll \(i\) hier ebenfalls der Index von \(\varphi(\alpha)\) für den \(\Mo{f(\alpha)}\) heißen und durch \(\operatorname{Ind.}\varphi(\alpha)\) bezeichnet werden. Es gelten dann für die Indices ebenfalls die Gleichungen
\[\begin{aligned}\operatorname{Ind.}\varphi(\alpha)+\operatorname{Ind.} F(\alpha)&\equiv\operatorname{Ind.}(\varphi(\alpha)F(\alpha)), \Mo{q^{t}-1}\text{ und }\\ n\operatorname{Ind.}\varphi(\alpha)&\equiv\operatorname{Ind.}(\varphi(\alpha)^{n}), \Mo{q^{t}-1}.\end{aligned}\]

Nachdem Dieses vorbereitet ist, gehe ich zu dem Hauptgegenstande dieses Paragraphen über, nämlich zu der Erweiterung der Theorie der \emph{Kreistheilung}; und zwar knüpfe ich dieselbe an die complexe Zahl \(\psi_r(\alpha)\) der Kreistheilung an, welche schon oben definirt wurde und für welche die Lehre von der Kreistheilung folgende sechs Ausdrücke giebt:
\[\begin{aligned}\psi_r(\alpha)&=\sum\alpha^{h-(r+1)\operatorname{Ind.}(g^{h}+1)},\\ \psi_r(\alpha)&=\sum\alpha^{h+r\operatorname{Ind.}(g^{h}+1)},\\ \psi_r(\alpha)&=\sum\alpha^{rh-(r+1)\operatorname{Ind.}(g^{h}+1)},\\ \psi_r(\alpha)&=\sum\alpha^{-(r+1)h+r\operatorname{Ind.}(g^{h}+1)},\\ \psi_r(\alpha)&=\sum\alpha^{rh+\operatorname{Ind.}(g^{h}+1)},\\ \psi_r(\alpha)&=\sum\alpha^{-(r+1)h+\operatorname{Ind.}(g^{h}+1)};\end{aligned}\] \NFolio{K40}{109}wo die Summenzeichen sich auf die Werthe \(h=0\), \(1\), \(2\), \(\ldots\) \(p-2\) erstrecken, mit Ausschluß des Werths \(h=\frac{1}{2}(p-1)\), für welchen \(g^{h}+1\equiv 0, \Mo{p}\), sein würde.

Die hier auszuführende Erweiterung der Theorie der Kreistheilung soll nun darin bestehen, daß in diesen Ausdrücken des \(\psi_r(\alpha)\) die primitive Wurzel \(g\) der Primzahl \(p\) als primitive Wurzel für den complexen Modul \(f(\alpha)\) aufgefaßt und demgemäß auch das Zeichen Ind. auf denselben Modul \(f(\alpha)\) bezogen werden soll. Die Summen werden dann in Beziehung auf die Werthe \(h=0\), \(1\), \(2\), \(3\), \(\ldots\) \(q^{t}-2\) zu nehmen sein, mit Ausschluß des Werths \(h=\frac{1}{2}(q^{t}-1)\), für welchen \(g^{h}+1\equiv 0, \Mo{f(\alpha)}\) sein und folglich \(\operatorname{Ind.}(g^{h}+1)\) keinen Sinn haben würde. Die complexen Zahlen \(\psi_r(\alpha)\), in diesem neuen Sinne genommen, sollen zur Unterscheidung von denen der Kreistheilung durch \(\Psi_r(\alpha)\) bezeichnet werden. Die obigen sechs verschiedenen Ausdrücke von \(\psi_r(\alpha)\) stimmen auch bei dieser neuen Auffassung der Zeichen \(g\) und Ind. ganz miteinander überein; in der Art, daß sie alle nur verschiedene Ausdrücke einer und derselben complexen Zahl sind. Es wird also hinreichen, nur einen dieser Ausdrücke zu untersuchen, zu welchem ich den letzten wähle. Ich setze also
\[\Psi_r(\alpha)=\sum\alpha^{-(r+1)h+\operatorname{Ind.}(g^{h}+1)};\]
wo das Summenzeichen sich auf die Werthe \(h=0\), \(1\), \(2\), \(3\), \(\ldots\) \(q^{t}-2\) erstreckt; mit Ausschluß von \(h=\frac{1}{2}(q^{t}-1)\), und wo \(g\) eine primitive Wurzel für den Modul \(f(\alpha)\) bedeutet, auch das Zeichen Ind. sich auf denselben Modul und dieselbe primitive Wurzel bezieht. Der Modul \(f(\alpha)\) selbst ist ein complexer idealer Primfactor der zum Exponenten \(t\) gehörenden gewöhnlichen Primzahl \(q\).

Aus dieser Definition der complexen Zahl \(\Psi_r(\alpha)\) folgt zunächst unmittelbar
\[\Psi_{r+\lambda}(\alpha)=\Psi_r(\alpha),\quad\Psi_{v}\Sic{424}(\alpha)=-1,\quad\Psi_{\lambda-1}(\alpha)=-1.\]
Setzt man ferner \(\alpha^{q}\) statt \(\alpha\), so erhält man
\[\Psi_r(\alpha^{q})=\sum\alpha^{-(r+1)qh+q\operatorname{Ind.}(g^{h}+1)}.\]
Es ist aber \((g^{h}+1)^{q}\equiv g^{hq}+1\), für den Modul \(q\), und also auch für den Modul \(f(\alpha)\), welcher ein Factor von \(q\) ist; demnach ist auch \(q\operatorname{Ind.}(g^{h}+1)\equiv\operatorname{Ind.}(g^{qh}+1), \Mo{(q^{t}-1)}\). Setzt man Dieses in den obigen Ausdruck des \(\Psi_r(\alpha^{q})\) und \(k\equiv qh, \Mo{(q^{t}-1)}\), so entsprechen den Werthen \(h=0\), \(1\), \(2\), \(\ldots\) \(q^{t}-2\), mit Ausschluß von \(h=\frac{1}{2}(q^{t}-1)\), genau die Werthe \(k=0\), \(1\), \(2\), \(3\), \(\ldots\) \(q^{t}-2\), mit Ausschluß von \(k=\frac{1}{2}(q^{t}-1)\), wenn auch in anderer Ordnung genommen, \NFolio{K40}{110}und darum ist
\[\Psi_r(\alpha^{q})=\sum\alpha^{-(r+1)k+\operatorname{Ind.}(g^{k}+1)},\]
also
\[\Psi_r(\alpha^{q})=\Psi_r(\alpha);\]
aus welcher Gleichung auch sogleich die allgemeinere
\[\Psi_r(\alpha^{q^{h}})=\Psi_r(\alpha)\]
für jeden beliebigen Werth des \(h\) folgt. Man sieht hieraus, daß die complexe Zahl \(\Psi_r(\alpha)\) nicht die einzelnen Wurzeln \(\alpha\), \(\alpha^{2}\), \(\alpha^{3}\), \(\ldots\) \(\alpha^{\lambda-1}\) in sich enthält, sondern nur die \emph{Perioden} derselben, welche je \(t\) Glieder umfassen. Dies ist die \emph{erste wesentliche Grund-Eigenschaft} der complexen Zahl \(\Psi_r(\alpha)\).

Multiplicirt man die beiden reciproken complexen Zahlen \(\Psi_r(\alpha)\) und \(\Psi_r(\alpha^{-1})\) miteinander, so wird das Product derselben durch die Doppelsumme
\[\Psi_r(\alpha)\Psi_r(\alpha^{-1})=\sum\sum\alpha^{-(r+1)(h-k)+\operatorname{Ind.}(g^{h}+1)-\operatorname{Ind.}(g^{k}+1)}\]
ausgedrückt, für \(h=0\), \(1\), \(2\), \(3\), \(\ldots\) \(q^{t}-2\), \(k=0\), \(1\), \(2\), \(\ldots\) \(q^{t}-2\); mit Ausschluß von \(h=\frac{1}{2}(q^{t}-1)\) und \(k=\frac{1}{2}(q^{t}-1)\). Ich scheide aus dieser Doppelsumme zunächst alle die Werth-Verbindungen von \(h\) und \(k\) aus, für welche \(h=k\) ist. Ihrer finden offenbar \(q^{t}-2\) Statt, und es wird für dieselben die Potenz des \(\alpha\) unter dem doppelten Summenzeichen nur gleich \emph{Eins}. Man hat also
\[\Psi_r(\alpha)\Psi_r(\alpha^{-1})=q^{t}-2+\sum\sum\alpha^{-(r+1)(h-k)+\operatorname{Ind.}(g^{h}+1)-\operatorname{Ind.}(g^{k}+1)}\]
für alle ganzzahligen Werthe des \(h\) und \(k\) von \(0\) bis \(q^{t}-2\) einschließlich; mit Ausschluß der Werthe \(\frac{1}{2}(q^{t}-1)\) und der Werth-Verbindungen, für welche \(h=k\) ist. Man transformire nun diese Doppelsumme, indem man
\[g^{k-h}\equiv g^{k'},\quad\frac{g^{k}+1}{g^{h}+1}\equiv g^{h'}, \Mo{f(\alpha)},\]
setzt, so erhält man
\[\Psi_r(\alpha)\Psi_r(\alpha^{-1})=q^{l}\Sic{425}-2+\sum\sum\alpha^{(r+1)k'-h'}.\]

Die Summenzeichen beziehen sich hier auf die verschiedenen Werthe des \(k'\) und \(h'\), und es sind denselben alle Werthe von \(1\) bis \(q^{t}-2\) einschließlich zu geben; mit Ausschluß derjenigen Werth-Verbindungen, für welche \(h'=k'\) ist. Vermöge der Congruenzen, welche die neuen Unbestimmten \(k'\) und \(h'\) durch die alten \(k\) und \(h\) ausdrücken, entspricht nämlich jeder einzelnen Verbindung der Werthe von \(h\) und \(k\) eine, und nur eine Werth-Verbindung der angegebenen Werthe von \(h'\) und \(k'\); und eben so, umgekehrt: jeder beliebigen Werth-Verbindung des \(h'\) und \(k'\) entspricht unter den angegebenen Bedingungen eine, und nicht mehr als eine der Werth-Verbindungen des \(h\) und \(k\). Ich \NFolio{K40}{111}nehme jetzt mit dieser Doppelsumme noch die kleine Änderung vor, daß ich sie mit auf diejenigen Werth-Verbindungen erstrecke, welche \(h'=k'\) geben. Dies wird ohne Beeinträchtigung der Richtigkeit der obigen Gleichung geschehen können, wenn die Summe aller, der Werth-Verbindung \(h'=k'\) entsprechenden Glieder, nämlich \(\sum\alpha^{rk'}\), in Abzug gebracht wird. Es ist demnach
\[\Psi_r(\alpha)\Psi_r(\alpha^{-1})=q^{t}-2-\sum\alpha^{rk'}+\sum\sum\alpha^{(r+1)k'-h'},\]
für \(h'=1\), \(2\), \(3\), \(\ldots\) \(q^{t}-2\), \(k'=1\), \(2\), \(3\), \(\ldots\) \(q^{t}-2\). Die Werthe des \(h'\) und \(k'\) sind nun gänzlich unabhängig von einander, und man kann die Summation in Beziehung auf beide einzeln ausführen.

Summirt man zuerst in Beziehung auf \(h'\), so erhält man
\[\sum\alpha^{-h'}=\alpha^{-1}+\alpha^{-2}+\alpha^{-3}+\cdots+\alpha^{-(q^{t}-2)}=-1,\]
also
\[\Psi_r(\alpha)\Psi_r(\alpha^{-1})=q^{t}-2-\sum\alpha^{rk'}-\sum\alpha^{(r+1)k'}.\]
Schließt man die beiden besonderen Fälle aus, wo \(r\equiv 0\), oder \(r+1\equiv 0, \Mo{\lambda}\), so ist wieder jede dieser beiden Summen gleich \(-1\), und man hat als Endresultat:
\[\Psi_r(\alpha)\Psi_r(\alpha^{-1})=q^{t};\]
welches die \emph{zweite Grund-Eigenschaft} der complexen Zahl \(\Psi_r(\alpha)\) ist, deren Analogie mit der entsprechenden Eigenschaft der complexen Zahlen der Kreistheilung \(\psi_r(\alpha)\) auf der Hand liegt.

In den beiden besondern Fällen, \(r\equiv 0\) oder \(r+1\equiv 0, \Mo{\lambda}\) wird allemal eine der beiden Summen \(\sum\alpha^{k'r}\) oder \(\sum\alpha^{(r+1)k'}\), weil sie alsdann aus lauter \emph{Einsen} besteht, gleich \(q^{t}-2\), die andere aber gleich \(-1\). Man erhält demnach
\[\Psi_0(\alpha)\Psi_0(\alpha^{-1})=1,\quad\Psi_{-1}(\alpha)\Psi_{-1}(\alpha^{-1})=1;\]
welches mit den oben angegebenen, aus der Definition unmittelbar folgenden Werthen von \(\Psi_0(\alpha)=-1\) und \(\Psi_{-1}(\alpha)=-1\) übereinstimmt, aber nichts Neues lehrt.

Nach der \emph{ersten} Grund-Eigenschaft der hier behandelten complexen Zahlen ist:
\[\Psi_r(\alpha^{q^{h}})=\Psi_r(\alpha).\]
Wenn nun \(t\) eine \emph{gerade} Zahl ist, so ist, weil \(q\) zum Exponenten \(t\) gehört, \(q^{t}\equiv 1\) und \(q^{\frac{1}{2}t}\equiv-1, \Mo{\lambda}\). Es ergiebt sich daher, wenn \(h=\frac{1}{2}t\) gesetzt wird:
\[\Psi_r(\alpha^{-1})=\Psi_r(\alpha);\] \NFolio{K40}{112}woraus, vermöge der \emph{zweiten} Grund-Eigenschaft dieser complexen Zahlen,
\[\Psi_r(\alpha)=q^{\frac{1}{2}t}\]
folgt. Für den Fall, daß \(t\) eine \emph{gerade} Zahl ist, ist also die Zahl \(\Psi_r(\alpha)\) in Wahrheit nicht eine complexe Zahl, sondern einer Potenz der gewöhnlichen Primzahl \(q\) gleich. Das Haupt-Interesse der gegenwärtigen Untersuchung liegt demnach nur in dem Falle, wo \(t\) \emph{ungerade} ist, in welchem \(\Psi_r(\alpha)\) nicht nur scheinbar, sondern auch \emph{wirklich} eine complexe Zahl ist.

Zur vollständigen Erkenntniß der complexen Zahlen \(\Psi_r(\alpha)\), namentlich für den Fall wo \(t\) \emph{ungerade} ist, gehört noch die Zerlegung derselben in ihre complexen, idealen oder wirklichen Primfactoren, welche, weil nach der \emph{zweiten} Grund-Eigenschaft derselben das Product zweier reciproker Zahlen einer Potenz von \(q\) gleich ist, nur die idealen Primfactoren des \(q\) sein können; also nur die Primfactoren \(f(\alpha)\), \(f(\alpha^{\gamma})\), \(f(\alpha^{\gamma^{2}})\), \(\ldots\) u. s. w. Von diesen sind bekanntlich, da \(q\) zum Exponenten \(t\) gehört, je \(t\) einander gleich, so daß nur \(\frac{\lambda-t}{t}\Sic{426}\) wesentlich verschiedene Primfactoren vorhanden sind; als welche, wenn \(\frac{\lambda-1}{t}=\tau\) gesetzt wird (welche Bedeutung der Buchstabe \(\tau\) in dem Folgenden überall beibehalten soll), die Primfactoren
\[f(\alpha), f(\alpha^{\gamma}), f(\alpha^{\gamma^{2}}), \ldots f(\alpha^{\gamma^{\tau-1}})\]
genommen werden können. Man hat daher
\[\Psi_r(\alpha)=E(\alpha)f(\alpha)^{m}.f(\alpha^{\gamma})^{m_1}\ldots f(\alpha^{\gamma^{\tau-1}})^{m_{\tau-1}},\]
wo \(E(\alpha)\) eine \emph{Einheit} ist und \(m\), \(m_1\), \(\ldots\) \(m_{\tau-1}\) die noch zu bestimmenden Exponenten sind, welche angeben, wievielmal jeder der verschiedenen Primfactoren des \(q\) in \(\Psi_r(\alpha)\) enthalten ist.

Mittels der zweiten Grund-Eigenschaft der complexen Zahl \(\Psi_r(\alpha)\) kann nun sogleich die eine Hälfte dieser Exponenten durch die andere Hälfte ausgedrückt werden. Wenn nämlich, wie hier vorausgesetzt wird, \(t\) eine \emph{ungerade} Zahl ist, so ist \(\tau\) eine \emph{gerade} Zahl, weil \(\lambda-1=t\tau\) ist. Verwandelt man \(\alpha\) in \(\alpha^{-1}\) und erwägt, daß \(f(\alpha^{\gamma^{h}})=f(\alpha^{\gamma^{h+\tau}})=f(\alpha^{\gamma^{h+2\tau}})\) u. s. w. ist, so erhält man
\[\Psi_r(\alpha^{-1})=E(\alpha^{-1}).f(\alpha)^{m_{\frac{1}{2}\tau}}.f(\alpha^{\gamma})^{m_{\frac{1}{2}\tau+1}}\ldots f(\alpha^{\gamma^{\tau-1}})^{m_{\frac{1}{2}\tau-1}}.\]
Multiplicirt man diesen Ausdruck mit dem vorigen, so erhält man, vermöge der Gleichung \(\Psi_r(\alpha)\Psi_r(\alpha^{-1})=q^{t}\), für die Exponenten \(m\), \(m_1\), \(m_2\), \(\ldots\) \(m_{\tau-1}\) folgende Gleichungen:
\[m+m_{\frac{1}{2}\tau}=t, m_1+m_{\frac{1}{2}\tau+1}=t, \ldots m_{\frac{1}{2}\tau-1}+m_{\tau-1}=t.\] \NFolio{K40}{113}Also ist die Summe je zweier dieser Exponenten, deren Stellenzeiger um \(\frac{1}{2}\tau\) unterschieden sind, immer gleich \(t\).

Die vollständige Bestimmung dieser Exponenten ist etwas mühsam, führt aber, wie sich zeigen wird, zu einem ziemlich einfachen und sehr eleganten Resultate. Es müssen dazu Congruenzen angewendet werden, deren Modul eine Potenz der complexen Primzahl \(f(\alpha)\) ist, und es kommt dabei hauptsächlich darauf an, die Wurzel \(\alpha\) durch eine Potenz der primitiven Wurzel \(g\) zu ersetzen, welcher sie in Beziehung auf den Modul \(f(\alpha)^{n}\) congruent ist. Dies geschieht auf folgende Weise. Wenn der Kürze wegen \(\nu=\frac{q^{t}-1}{\lambda}\) gesetzt wird (welche Bedeutung der Buchstabe \(\nu\) hier überall beibehalten soll), so ist, wie oben gezeigt worden:
\[g^{\nu}\equiv\alpha, \Mo{f(\alpha)},\]
oder, wenn man diese Congruenz als Gleichung schreibt:
\[g^{\nu}=\alpha+wf(\alpha).\]
Erhebt man dies zur Potenz \(q\), so ist
\[g^{\nu q}=\alpha^{q}+q\alpha^{q-1}wf(\alpha)+\frac{q(q-1)}{1.2}\alpha^{q-2}w^{2}f(\alpha)^{2}+\cdots\]
und, da \(q\) den Primfactor \(f(\alpha)\) einmal enthält:
\[g^{\nu q}\equiv\alpha^{q}, \Mo{f(\alpha)^{2}}.\]
Auf dieselbe Weise weiter schließend, findet man, daß allgemein für jeden Werth des \(k\) die Congruenz
\[g^{\nu q^{k}}\equiv\alpha^{q^{k}}, \Mo{f(\alpha)^{k+1}},\]
Statt hat; und wenn für \(k\) ein Vielfaches von \(t\) genommen wird, da \(q^{nt}\equiv 1, \Mo{\lambda}\) ist, so ergiebt sich
\[g^{\nu q^{nt}}\equiv\alpha, \Mo{f(\alpha)^{nt+1}};\]
wo \(n\) eine beliebige positive ganze Zahl ist.

Nachdem Dieses vorbereitet worden, verwandle ich in dem ursprünglichen Ausdrucke, durch welchen \(\Psi_r(\alpha)\) definirt wurde, \(\alpha\) in \(\alpha^{\gamma^{-i}}\). Dann ist
\[\Psi_r(\alpha^{\gamma^{-i}})=\sum\alpha^{-(r+1)\gamma^{-i}h+\gamma^{-i}\operatorname{Ind.}(g^{h}+1)}.\]
Man setze ferner \(r+1\equiv\gamma^{\varrho}, \Mo{\lambda}\), so wird \((r+1)\gamma^{-i}\equiv\gamma^{\varrho-i}\), und wenn wieder \(\gamma_k\) den kleinsten positiven Rest von \(\gamma^{k}\) für den Modul \(\lambda\) bezeichnet, so ist \((r+1)\gamma^{-i}\equiv\gamma_{\varrho-i}\), \(\gamma^{-i}\equiv\gamma_{-i}, \Mo{\lambda}\). Endlich setze man noch \(\operatorname{Ind.}(g^{hq^{nt}}+1)\) statt \(\operatorname{Ind.}(g^{h}+1)\); welches demselben vollkommen gleichbedeutend ist, indem \(g^{q^{nt}}\equiv g\) ist, für den Modul \(f(\alpha)\). Dann erhält man
\[\Psi_r(\alpha^{\gamma^{-i}})=\sum\alpha^{-\gamma_{\varrho-i}h+\gamma_{-i}\operatorname{Ind.}(g^{hq^{nt}}+1)}.\]

\NFolio{K40}{114}Wird nun die Congruenz \(g^{\nu q^{nt}}\equiv\alpha, \Mo{f(\alpha)^{nt+1}}\) angewendet, so verwandelt sich diese Gleichung in folgende Congruenz:
\[\Psi_r(\alpha^{\gamma^{-i}})\equiv\sum g^{-\gamma_{\varrho-i}\nu q^{nt}h}.g^{\gamma_{-i}\nu q^{nt}\operatorname{Ind.}(g^{hq^{nt}}+1)}, \Mo{f(\alpha)^{nt+1}}.\]
Es ist aber
\[g^{\operatorname{Ind.}(g^{hq^{nt}}+1)}\equiv g^{hq^{nt}}+1, \Mo{f(\alpha)},\]
woraus
\[g^{q^{nt}\operatorname{Ind.}(g^{hq^{nt}}+1)}\equiv(g^{hq^{nt}}+1)^{q^{nt}}, \Mo{f(\alpha)^{nt+1}}.\]
folgt, also
\[\Psi_r(\alpha^{\gamma^{-i}})\equiv\sum g^{-\gamma_{\varrho-i}\nu q^{nt}h}(g^{hq^{nt}}+1)^{\gamma_{-i}\nu q^{nt}}, \Mo{f(\alpha)^{nt+1}}.\]
Das Summenzeichen erstreckt sich auf die Werthe \(0\), \(1\), \(2\), \(\ldots\) \(q^{t}-2\) von \(h\) und es ist hier nicht weiter nöthig, den Werth \(h=\frac{1}{2}(q^{t}-1)\) auszuschließen, weil für denselben der Ausdruck unter dem Summenzeichen congruent Null ist, für den \(\Mo{f(\alpha)^{nt+1}}\).

Nun ist die unter dem Summenzeichen stehende Potenz des Binoms \(g^{hq^{nt}}+1\) nach dem binomischen Lehrsatze zu entwickeln. Wird dabei durch \(\Pi(m)\) das Product der Zahlen \(1.2.3.4\ldots m\) bezeichnet, so erhält man die daraus hervorgehende Doppelsumme in folgender Form:
\[\Psi_1\Sic{427}(\alpha^{\gamma^{-i}})\equiv\sum\sum\frac{\Pi(\gamma_{-i}\nu q^{nt})}{\Pi(k)\Pi(\gamma_{-i}\nu q^{nt}-k)}g^{(-\gamma_{\varrho-i}\nu+k)hq^{nt}}, \Mo{f(\alpha)^{nt+1}},\]
für \(h=0\), \(1\), \(2\), \(3\), \(\ldots\) \(q^{t}-2\) und \(k=0\), \(1\), \(2\), \(3\), \(\ldots\) \(\gamma_{-i}\nu q^{nt}\). Setzt man für einen Augenblick \(-\gamma_{\varrho-i}\nu q^{nt}\Sic{428}+k=l\) und führt die Summation in Beziehung auf \(h\) aus, so ist allgemein
\[\sum g^{lhq^{nt}}=\frac{1-g^{l(q^{t}-1)q^{nt}}}{1-g^{lq^{nt}}},\]
also immer congruent Null für den Modul \(f(\alpha)^{nt+1}\); mit Ausnahme der Fälle, wo \(l\) ein Vielfaches von \(q^{t}-1\) ist. Es sei also
\[l=-\gamma_{\varrho-i}\nu q^{nt}\Sic{429}+k=s(q^{t}-1)=s\lambda\nu,\]
so ist
\[\Psi_r(\alpha^{\gamma^{-i}})\equiv\sum\frac{(q^{t}-1)\Pi(\gamma_{-i}\nu q^{nt})}{\Pi(\gamma_{\varrho-i}\nu+s\lambda\nu)\Pi(\gamma_{-i}\nu q^{nt}-\gamma_{\varrho-i}\nu-s\lambda\nu)}, \Mo{f(\alpha)^{\lambda n+1}}\Sic{430};\]
wo sich das Summenzeichen auf alle ganzzahligen Werthe von \(s\) bezieht, für welche weder \(\gamma_{\varrho-i}\nu+s\lambda\nu\), noch \(\gamma_{-i}\nu q^{nt}-\gamma_{\varrho-i}\nu-s\lambda\nu\) negativ wird. Wird endlich noch \(s=\frac{\gamma_{\varrho-i}(q^{nt}-1)}{\lambda}-z\) gesetzt und außerdem \(\alpha\) in \(\alpha^{\gamma^{i}}\) verwandelt, so ergiebt sich
\[\Psi_r(\alpha)\equiv\sum\frac{(q^{t}-1)\Pi(\gamma_{-i}\nu q^{nt})}{\Pi(\gamma_{\varrho-i}\nu q^{nt}-\lambda\nu z)\Pi((\gamma_{-i}-\gamma_{\varrho-i})\nu q^{nt}+\lambda\nu z)}\] \NFolio{K40}{115}für den Modul \(f(\alpha^{\gamma^{i}})^{n\lambda+1}\Sic{431}\); wo das Summenzeichen auf alle ganzzahligen Werthe des \(z\) sich bezieht, für welche weder \(\gamma_{\varrho-i}q^{nt}-\lambda z\), noch \((\gamma_{-i}-\gamma_{\varrho-i})q^{nt}+\lambda z\) negativ wird.

Durch diese Congruenz, in welcher \(n\) beliebig groß angenommen werden kann, wird die Untersuchung, wievielmal \(\Psi_r(\alpha)\) den complexen Primfactor \(f(\alpha^{\gamma^{i}})\) enthält, darauf zurückgeführt, zu untersuchen, wievielmal diese Summe, welcher \(\Psi_r(\alpha)\) congruent und welche eine nichtcomplexe Zahl ist, den Factor \(q\) enthält; denn es ist klar, daß, wenn \(n\) hinreichend groß angenommen wird, die Summe den Factor \(q\) genau ebensovielmal enthalten muß, als \(\Psi_r(\alpha)\) den Factor \(f(\alpha^{\gamma^{i}})\) enthält, welcher ein Primfactor von \(q\) und dessen \((n\lambda\Sic{432}+1)\)te Potenz der Modul dieser Congruenz ist.

Zu diesem Zwecke werde ich zunächst beweisen, daß, unter der Voraussetzung, \(\gamma_{-i}-\gamma_{\varrho-i}\) sei positiv, dasjenige Glied dieser Summe, welches dem Werthe \(z=0\) entspricht, von allen die niedrigste Potenz von \(q\) als Factor enthält; in der Art, daß jedes beliebige andere Glied als dieses, eine höhere Potenz von \(q\) als Factor enthalten muß. Demgemäß wird die Untersuchung, wievielmal die ganze Summe den Factor \(q\) enthält, darauf reducirt sein, zu untersuchen, wievielmal das eine dem Werthe \(z=0\) entsprechende Glied der Summe den Factor \(q\) enthält.

Ich bediene mich hier des folgenden, wenn nicht bekannten, so doch leicht zu beweisenden Satzes:

\Sp{Lehrsatz}: Wenn \(q\) eine Primzahl ist und die Zahl \(A\) auf die Form
\[A=a+a_1q+a_2q_2\Sic{433}+\cdots+a_{k-1}q^{k-1}\]
gebracht wird, in der Art, daß die Zahlen \(a\), \(a_1\), \(a_2\), \(\ldots\) \(a_{k-1}\) nicht negativ und alle kleiner als \(q\) sind (welches nichts anderes ist, als die Zahl \(A\) nach \(q\)theiligem Zahlensysteme geschrieben), so ist die Anzahl der in dem Producte
\[1.2.3.4\ldots A=\Pi(A)\]
enthaltenen Factoren \(q\) gleich
\[\frac{A-(a+a_1+a_2+\cdots+a_{k-1})}{q-1}.\]

Mittels dieses Satzes läßt sich nun folgendermaaßen untersuchen, wievielmal der Factor \(q\) in dem Binomialcoëfficienten \(\frac{\Pi(A+B)}{\Pi(A)\Pi(B)}\) enthalten ist. Man giebt beiden Zahlen \(A\) und \(B\) diese Form, nämlich
\NFolio{K40}{116}\[\begin{aligned}A&=a+a_1q+a_2q^{2}+\cdots+a_{k-1}q^{k-1}\text{ und }\\ B&=b+b_1q+b_2q^{2}+\cdots+b_{k-1}q^{k-1},\end{aligned}\]
so daß die Zahlen \(a\), \(\alpha_1\Sic{434}\), \(a_2\), \(\ldots\) \(a_{k-1}\), \(b\), \(b_1\), \(b_2\), \(\ldots\) \(b_{k-1}\) alle kleiner als \(q\) und nicht negativ sind, und bildet folgende Reihe von Gleichungen:
\[\begin{array}{rcl}a+b&=&\varepsilon q+c,\\ \varepsilon+a_1+b_1&=&\varepsilon_1q+c_1,\\ \varepsilon_1+a_2+b_2&=&\varepsilon_2q+c_2,\\ \hdotsfor{3}\\ \varepsilon_{k-2}+a_{k-1}+b_{k-1}&=&\varepsilon_{k-1}q+c_{k-1},\end{array}\]
in welchen die Zahlen \(c\), \(c_1\), \(c_2\), \(\ldots\) \(c_{k-1}\) derselben Bedingung unterworfen sein sollen, daß sie nicht negativ und kleiner als \(q\) sind, und in welchen demgemäß die Zahlen \(\varepsilon\), \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\) \(\varepsilon_{k-1}\) nur die Werthe \emph{Null} oder \emph{Eins} erhalten können. Addirt man alle diese Gleichungen, nachdem die erste mit \(1\), die zweite mit \(q\), die dritte mit \(q^{2}\), u. s. w. multiplicirt worden, so erhält man
\[A+B=c+c_1q+c_2q^{2}+\cdots+c_{k-1}q^{k-1}+\varepsilon_{k-1}q^{k}.\]

Nennt man \(N\) die Anzahl, wievielmal der Factor \(q\) in dem Binomialcoëfficienten \(\frac{\Pi(A+B)}{\Pi(A)\Pi(B)}\) enthalten ist, so ergiebt sich nach dem obigen Satze:
\[\begin{aligned}N=\frac{A+B-(c+c_1+\cdots+c_{k-1}+\varepsilon_{k-1})}{q-1}&-\frac{(A-(a+a_1+\cdots+a_{k-1}))}{q-1}\\ &-\frac{(B-(b+b_1+\cdots+b_{k-1}))}{q-1},\end{aligned}\]
oder, vereinfacht,
\[N=\frac{a+a_1+\cdots+a_{k-1}+b+b_1+\cdots+b_{k-1}-c-c_1-\cdots-c_{k-1}}{q-1}\Sic{435},\]
und da durch Addition des aufgestellten Systems von Gleichungen
\[\begin{gathered}a+a_1+\cdots+a_{k-1}+b+b_1+\cdots+b_{k-1}-c-c_1-\cdots-c_{k-1}\Sic{436}\\ =(q-1)(\varepsilon+\varepsilon_1+\varepsilon_2+\cdots+\varepsilon_{k-1})\end{gathered}\]
ist, so erhält man
\[N=\varepsilon+\varepsilon_1+\varepsilon_2+\cdots+\varepsilon_{k-1}.\]

Um die Anwendung auf die vorliegende Summe zu machen, welche dem \(\Psi_r(\alpha)\) congruent ist und deren einzelne Glieder Binomialcoëfficienten sind, setze man
\[\begin{gathered}A=\gamma_{\varrho-i}\nu q^{nt}-\lambda\nu z,\quad B=(\gamma_{-i}-\gamma_{\varrho-i})\nu q^{nt}+\lambda\nu z,\\ A+B=\gamma_{-i}\nu q^{nt},\end{gathered}\]
so wird
\[\gamma_{-i}\nu q^{nt}=c+c_1q+c_2q^{2}+\cdots+c_{k-1}q^{k-1}+\varepsilon_{k-1}q^{k},\] \NFolio{K40}{117}woraus zu sehen, daß die Zahlen \(c\), \(c_1\), \(c_2\), \(\ldots\), bis \(c_{nt-1}\) einschließlich, gleich \emph{Null} sein müssen. Ist nun außerdem auch \(a=a_1=a_2=\ldots=a_{nt-1}=0\) und \(b=b_1=b_2=\ldots=b_{nt-1}=0\), so folgt aus dem die Zahlen \(a\), \(b\), \(c\) und \(\varepsilon\) verbindenden Systeme von Gleichungen, daß auch die Zahlen \(\varepsilon\), \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\) \(\varepsilon_{nt-1}\) gleich \emph{Null} sind. Auch werden durch diese Bestimmungen die Werthe der übrigen Zahlen \(\varepsilon_{nt}\), \(\varepsilon_{nt+1}\), \(\ldots\) \(\varepsilon_{k-1}\) im Allgemeinen gar nicht verändert, und nur in dem ganz besondern Falle, wo in der Gleichung
\[\varepsilon_{nt-1}+a_{nt}+b_{nt}=\varepsilon_{nt}q+c_{nt}\]
\(a_{nt}+b_{nt}=q-1\) wäre, würde \(\varepsilon_{nt}\) von \(\varepsilon_{nt-1}\) abhängig sein, indem, wenn \(\varepsilon_{nt-1}\) nicht gleich \emph{Null}, sondern gleich \emph{Eins} wäre, auch \(\varepsilon_{nt}\) den Werth \emph{Eins} statt \emph{Null} erhalten würde. Durch andere als die angenommenen Bestimmungen der Werthe \(\varepsilon\), \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\) \(\varepsilon_{nt-1}\) können also die Werthe der folgenden Zahlen in einem besondern Falle zwar \emph{erhöht}, niemals aber \emph{erniedrigt} werden. Für diejenigen Glieder der zu untersuchenden Summe von Binomialcoëfficienten, für welche die Bedingungen \(a=a_1=a_2=\cdots=a_{nt-1}=0\) und \(b=b_1=b_2=\cdots=b_{nt-1}=0\) erfüllt werden, muß demnach nothwendig die Totalsumme aller \(\varepsilon\), nämlich \(\varepsilon+\varepsilon_1+\cdots+\varepsilon_{k-1}\), kleiner sein als für alle andern; d. h. die Anzahl der in solchen Gliedern enthaltenen Factoren \(q\) muß nothwendig kleiner sein, als die Anzahl der in einem der andern Glieder dieser Summe enthaltenen Factoren \(q\).

Vermöge der Bedingungen \(a=a_1=\cdots=a_{nt-1}=0\) und \(b=b_1=\cdots=b_{nt-1}=0\) ist
\[\begin{aligned}\gamma_{\varrho-i}\nu q^{nt}-\lambda\nu z&=q^{nt}(a_{nt}+a_{nt+1}q+\cdots+a_{k-1}q^{k-nt-1})\text{ und }\\ (\gamma\Sic{437}-\gamma_{\varrho-i})\nu q^{nt}+\lambda\nu z&=q^{nt}(b_{nt}+b_{nt+1}q+\cdots+b_{k-1}q^{k-nt-1});\end{aligned}\]
woraus folgt, daß \(z\) durch \(q^{nt}\) theilbar sein muß. Setzt man daher \(z=q^{nt}z'\), und beachtet, daß \(\gamma_{\varrho-i}<\lambda\) und nach der obigen Voraussetzung auch \(\gamma_{-i}-\gamma_{\varrho-1}\Sic{438}\) positiv und \(<\lambda\) ist, so zeigt sich aus den Bedingungen, daß \(\gamma_{\varrho-i}q^{nt}-\lambda z\) und \((\gamma_{-i}-\gamma_{\varrho-i})q^{nt}+\lambda z\) nicht negativ werden dürfen, daß \(z'=0\), also auch \(z=0\) der einzige Werth von \(z\) ist, welcher diesen Bedingungen genügt. Da ferner jeder andere Theil der zu untersuchenden Summe den Factor \(q\) öfter enthält, als der dem Werthe \(z=0\) angehörende, so folgt, daß die ganze Summe den Factor \(q\) genau eben so oft enthalten muß, als dieser eine Theil derselben, und daß also endlich die complexe Zahl \(\Psi_r(\alpha)\) den complexen Factor \(f(\alpha^{\gamma^{i}})\) genau eben so vielemal enthält, als der Binomialcoëfficient \NFolio{K40}{118}\[\frac{\Pi(\gamma_{-i}\nu q^{nt})}{\Pi(\gamma_{\varrho-i}\nu q^{nt})\Pi(\gamma_{-i}-\gamma_{\varrho-i})\nu q^{nt}}\Sic{439}\]
den Factor \(q\).

Um diese Anzahl mittels des obigen Satzes zu finden, bringe ich die Zahl \(\gamma_h\nu\), in welcher \(\nu=\frac{q^{t}-1}{\lambda}\) ist, auf die Form
\[\gamma_h\nu=d+d_1q+d_2q^{2}+\cdots+d_{t-1}q^{t-1};\]
wo \(d\), \(d_1\), \(\ldots\) \(d_{t-1}\) alle kleiner als \(q\) und nicht negativ sind. Alsdann ist die Anzahl der in dem Producte \(\Pi(\gamma_h\nu q^{nt})\) enthaltenen Factoren \(q\) gleich
\[\frac{\gamma_h\nu q^{nt}-(d+d_1+d_2+\cdots+d_{t-1})}{q-1}.\]
Multiplicirt man den Ausdruck des \(\gamma_h\nu\) mit \(\lambda\), so erhält man
\[\gamma_hq^{t}=\gamma_h+\lambda d+\lambda d_1q+\lambda d_2q^{2}+\cdots+\lambda d_{t-1}q^{t-1}.\]

Hieraus folgt zunächst, daß \(\gamma_h+\lambda d\) durch \(q\) theilbar ist. Setzt man also \(\gamma_h+\lambda d=\delta q\), so folgt weiter, daß auch \(\delta+\lambda d_1\) durch \(q\) theilbar sein muß u. s. w. Man erhält also folgende Reihe von Gleichungen:
\[\begin{array}{rcl}\gamma_h+\lambda d&=&\delta q,\\ \delta+\lambda d_1&=&\delta_1q,\\ \delta_1+\lambda d_2&=&\delta_2q,\\ \hdotsfor{3}\\ \delta_{t-2}+\lambda d_{t-1}&=&\delta_{t-1}q;\end{array}\]
in welchen die Zahlen \(\delta\), \(\delta_1\), \(\delta_2\), \(\ldots\) \(\delta_{t-1}\) alle kleiner als \(\lambda\) und positiv sein müssen. Macht man aus diesen Gleichungen Congruenzen für den Modul \(\lambda\), und ersetzt \(q\) durch eine Potenz der primitiven Wurzel \(\gamma\) (welche, weil \(q\) zum Exponenten \(t\) gehört und \(\tau=\frac{\lambda-1}{t}\) ist, nothwendig \(q\equiv\gamma^{m\tau}\) sein muß, wo \(m\) eine relative Primzahl zu \(t\) ist): so erhält man
\[\gamma^{h}\equiv\delta\gamma^{m\tau},\quad\delta\equiv\delta_1\gamma^{m\tau}, \ldots \delta_{t-2}\equiv\delta_{t-1}\gamma^{m\tau},\]
also
\[\delta\equiv\gamma^{h+m\tau}\Sic{440}, \delta_1\equiv\gamma^{h-2m\tau}, \ldots \delta_{t-1}\equiv\gamma^{h},\]
und da alle diese Zahlen positiv und kleiner als \(\lambda\) sind:
\[\delta=\gamma_{h-m\tau}, \delta_1=\gamma_{h-2m\tau}, \ldots \delta_{t-1}=\gamma_h.\]
Addirt man alle die Gleichungen, durch welche die Zahlen \(d\), \(d_1\), \(\ldots\) \(d_{t-1}\) mittels der Zahlen \(\delta\), \(\delta_1\), \(\ldots\) \(\delta_{t-1}\) bestimmt werden, und setzt für die letzteren ihre gefundenen Werthe, so erhält man
\[\lambda(d+d_1+\cdots+d_{t-1})=(q-1)(\gamma_{h-m\tau}+\gamma_{h-2m\tau}+\cdots+\gamma_h).\]

\NFolio{K40}{119}Die Reihe der eine Periode bildenden Reste
\[\gamma_{h-m\tau}+\gamma_{h-2m\tau}+\gamma_{h-3m\tau}+\cdots+\gamma_{h-t\tau}\Sic{441}\]
ist, weil \(m\) relative Primzahl zu \(t\) ist, wenn man von der bestimmten Ordnung der Glieder absieht, dieselbe wie
\[\gamma_h+\gamma_{h+\tau}+\gamma_{h+2\tau}+\cdots+\gamma_{h+(t-1)\tau}.\]
Diese ist, wie man weiß, immer durch \(\lambda\) theilbar, außer für \(t=1\), weshalb sie durch \(\lambda S_h\) bezeichnet werden soll, so daß
\[\lambda S_h=\gamma_h+\gamma_{h+\tau}+\gamma_{h+2\tau}+\cdots+\gamma_{h+(t-1)\tau}\]
ist. Demzufolge giebt die vorige Gleichung:
\[d+d_1+d_2+\cdots+d_{t-1}=(q-1)S_h\]
und man erhält die Anzahl der in dem Producte \(\Pi(\gamma_h\nu q^{nt})\) enthaltenen Factoren \(q\) durch die Zahl
\[\frac{\gamma_h\nu q^{nt}}{q-1}-S_h\]
ausgedrückt. Setzt man nun \(\gamma_{-i}-\gamma_{\varrho-i}\), welches nach der Voraussetzung positiv und nothwendig kleiner als \(\lambda\) ist, gleich \(\gamma_\sigma\), und nimmt sodann nach einander \(h=-i\), \(h=\varrho-i\) und \(h=\sigma\), so erhält man für die Anzahl der in dem Binomialcoëfficienten
\[\frac{\Pi(\gamma_{-i}\nu q^{nt})}{\Pi(\gamma_{\varrho-i}\nu q^{nt}\Pi(\gamma_{-i}-\gamma_{\varrho-i})\nu q^{nt}}\Sic{442}\]
enthaltenen Factoren \(q\):
\[S_{\varrho-i}+S_\sigma-S_{-i}.\]

Genau eben so vielemal enthält also, nach Dem was oben bewiesen wurde, die complexe Zahl \(\Psi_r(\alpha)\) den complexen Primfactor \(f(\alpha^{\gamma^{i}})\); das heißt: in dem Ausdrucke
\[\Psi_r(\alpha)=E(\alpha)f(\alpha)^{m}f(\alpha^{\gamma})^{m_1}\ldots f(\alpha^{\gamma^{\tau-1}})^{m_{\tau-1}}\]
werden diejenigen Exponenten \(m_i\), für welche \(\gamma_{-i}-\gamma_{\varrho-i}\) eine positive Zahl ist, durch die Gleichung
\[m_i=S_{\varrho-i}+S_\sigma-S_{-i}\]
bestimmt.

Aus der Gleichung \(\gamma_{-i}-\gamma_{\varrho-i}=\gamma_\sigma\) folgt die Congruenz \(\gamma^{-i}-\gamma^{\varrho-i}\equiv\gamma^{\sigma}\) oder \(1-\gamma^{\varrho}\equiv\gamma^{\sigma+i}, \Mo{\lambda}\), und da \(\gamma^{\varrho}\equiv r+1\) ist, so folgt weiter \(-r\equiv\gamma^{\sigma+i}\) oder \(r\equiv\gamma^{\sigma+i-\mu}\). Es ist also \(\sigma+i-\mu\equiv\operatorname{Ind.}\Sic{443} r\) oder \(\sigma\equiv\mu-i+\operatorname{Ind.} r, \Mo{\lambda-1}\), wenn das Zeichen Ind., wie oben, sich auf den \(\Mo{\lambda}\) und dessen primitive Wurzel \(\gamma\) bezieht; und da eben so \(\varrho\equiv\operatorname{Ind.}(r+1)\) ist, so ist
\[m_i=S_{-i+\operatorname{Ind.}(r+1)}+S_{-i+\mu+\operatorname{Ind.} r}-S_{-i}.\]

\NFolio{K40}{120}Die mit \(S_h\) bezeichneten Zahlen haben aber, wie bekannt, die Eigenschaft, daß \(S_{h+\mu}=t-S_h\) ist. Also kann dem Ausdruck des \(m_i\) auch eine der folgenden beiden Formen gegeben werden:
\[m_i=t-S_{-i}-S_{-i+\operatorname{Ind.} r}+S_{-i+\operatorname{Ind.}(r+1)},\]
oder
\[m_i=S_{\mu-i}+S_{\mu-i+\operatorname{Ind.} r}-S_{\mu-i+\operatorname{Ind.}(r+1)}.\]

Es ist jetzt auch nicht schwer zu zeigen, daß die Bestimmung der Exponenten \(m_i\), welche bis jetzt nur für diejenigen Werthe des \(i\) bewiesen wurde, für welche \(\gamma_{-i}-\gamma_{\varrho-i}\) positiv ist, ebensowohl für alle andern Werthe von \(i\) gültig bleibt.

Aus der Gleichung \(\gamma_{\mu+h}=\lambda-\gamma_h\) folgt, daß
\[\gamma_{-i}-\gamma_{\varrho-i}=-(\gamma_{-i-\mu}-\gamma_{\varrho-i-\mu}).\]
Wenn also \(i\) einen Werth hat, welcher der Bedingung, daß \(\gamma_{-i}-\gamma_{\varrho-i}\) positiv sein soll, nicht genügt, so genügt dagegen allemal der Werth \(i+\mu\) dieser Bedingung. Ferner kann das oben gefundene Resultat, nach welchem \(m_i+m_{\frac{1}{2}\tau}\Sic{444}=t\), weil \(m_i=m_{i+\tau}=m_{i+2\tau}\) u. s. w. und \(t.\frac{1}{2}\tau=\mu=\frac{1}{2}(\lambda-1)\) ist, auch so dargestellt werden, daß \(m_i+m_{i+\mu}=t\) ist. Es sei nun \(i\) eine Zahl, welche der obigen Bedingung nicht genügt, so ist dagegen \(\mu+i\) eine solche Zahl, für welche der gefundene Ausdruck für \(m_{i+\mu}\) richtig ist. Setzt man diesen aber in die Gleichung \(m_i=t-m_{i+\mu}\), so findet man, vermöge der Gleichung \(S_{h+\mu}=t-S_h\), für \(m_i\) wieder denselben Ausdruck; welcher also für alle Werthe des \(i\) richtig ist

Die Zerlegung der complexen Zahl \(\Psi_r(\alpha)\) in ihre complexen Primfactoren, welche nur die complexen Primfactoren des \(q\) sind, wird demnach durch folgende Formel ausgedrückt:
\[\Psi_r(\alpha)=E(\alpha)f(\alpha)^{m}f(\alpha^{\gamma})^{m_1}f(\alpha^{\gamma^{2}})^{m_2}\ldots f(\alpha^{\gamma^{\tau-1}})^{m_{\tau-1}},\]
in welcher \(E(\alpha)\) eine complexe Einheit, \(f(\alpha)\) ein complexer idealer Primfactor der für den Modul \(\lambda\) zum Exponenten \(t\) gehörenden Primzahl \(q\) ist; ferner \(\tau=\frac{\lambda-1}{t}\) und
\[\begin{aligned}m_i&=S_{\mu-i}+S_{\mu-i+\operatorname{Ind.} r}-S_{\mu-i+\operatorname{Ind.}(r+1)}\text{ und }\\ \lambda S_h&=\gamma_h+\gamma_{h+\tau}+\gamma_{h+2\tau}+\cdots+\gamma_{h+(t-1)\tau}.\end{aligned}\]

Die complexe Einheit \(E(\alpha)\), welche in diesem Ausdrucke als Factor vorkommt, ist nothwendig unbestimmt, so lange über den complexen Primfactor \(f(\alpha)\), welcher im Allgemeinen ideal sein wird, keine nähere Bestimmung gemacht ist. Stellt man sich aber diesen Ausdruck zur \(H\)ten Potenz erhoben \NFolio{K40}{121}vor, wo \(H\) der Exponent derjenigen Potenz sein soll, für welche \(f(\alpha)^{H}\) zu einer wirklichen complexen Zahl wird, so kann man dieselbe immer so darstellen, daß sie nicht die einzelnen Wurzeln \(\alpha\), \(\alpha^{2}\), \(\ldots\) \(\alpha^{\lambda-1}\), sondern nur die Perioden derselben enthält; nämlich die \(\tau\) Perioden von je \(t\) Gliedern. Es muß alsdann, weil, wie oben bewiesen wurde, \(\Psi_r(\alpha)\) auch nur diese Perioden enthält, die Einheit \(E(\alpha)\) ebenfalls nur aus diesen Perioden zusammengesetzt sein. Aus der Gleichung \(\Psi_r(\alpha)\Psi_r(\alpha^{-1})=q^{t}\) folgt ferner, daß \(E\alpha)\Sic{445}E(\alpha^{-1})=1\) sein muß; woraus nach einer bekannten Eigenschaft aller Einheiten folgt, daß \(E(\alpha)\) nur gleich \(\pm\alpha^{k}\) sein kann; und da \(E(\alpha)\) eine solche einzelne Wurzel \(\alpha^{k}\) nicht enthalten kann, so folgt endlich, daß \(E(\alpha)=\pm 1\) ist; nämlich, wenn \(f(\alpha)^{H}\) als eine, nur die Perioden enthaltende wirkliche complexe Zahl dargestellt angenommen wird. Diese Zerlegung der complexen Zahl \(\Psi_r(\alpha)\) soll als die \emph{dritte Grund-Eigenschaft} derselben bezeichnet werden.

Schließlich bemerke ich noch, daß dieser Ausdruck der complexen Zahl \(\Psi_r(\alpha)\) durch ihre Primfactoren für den Fall \(t=1\) den entsprechenden Ausdruck der Kreistheilungszahl \(\psi_r(\alpha)\) giebt, welchen ich in dem vorhergehenden Paragraphen dieser Abhandlung angewendet und zuerst in dem Programm der Universität \emph{Breslau} zur Jubelfeier der Universität \emph{Königsberg} im Jahre 1844 und später in diesem Journale (Band. 35, S. \Go{or-f-K27-362}{362}) gegeben habe. An demselben Orte (S. \Go{or-f-K27-364}{364}) wird man auch schon eine Anwendung der complexen Zahl \(\Psi_r(\alpha)\) finden, von welcher ich damals nur die Zerlegung in die Primfactoren kannte, und wußte, daß sie eine wirkliche complexe Zahl sei, für welche aber der in der gegenwärtigen Untersuchung zum Grunde gelegte, der complexen Kreistheilungszahl \(\psi_r(\alpha)\) vollständig entsprechende Ausdruck
\[\Psi_r(\alpha)=\sum\alpha^{-(r+1)h+\operatorname{Ind.}(g^{h}+1)}\]
mir damals noch unbekannt war.

\Head{\SecMark{17-s3}{§ 3. Entwickelung der Indices der complexen Einheiten und der Zahlen λ und 1-α\string^k, für welche der Modul eine zu einem beliebigen Exponenten gehörende complexe Primzahl ist}§. 3.\NL Entwickelung der Indices der complexen Einheiten und der Zahlen \(\lambda\) und \(1-\alpha^{k}\), für welche der Modul eine zu einem beliebigen Exponenten gehörende complexe Primzahl ist.}
Mittels der in dem vorigen Paragraphen entwickelten Eigenschaften der complexen Zahl \(\Psi_r(\alpha)\) können nun die Indices der complexen Einheiten, so wie der Zahlen \(\lambda\) und \(1-\alpha^{k}\), auch für den Fall gefunden werden, wo der Modul \(f(\alpha)\), auf welchen sich die Indices beziehen, ein \emph{complexer} \NFolio{K40}{122}\emph{idealer Primfactor} einer zum Exponenten \(t\) gehörenden \emph{nichtcomplexen} Primzahl \(q\) ist. Die Ausdrücke derselben sind den in dem ersten Paragraphen für den speciellen Fall \(t=1\) gefundenen, namentlich den beiden letzten derselben, vollständig entsprechend. Ich untersuche also sogleich den \((\lambda-2n)\)ten Differentialquotienten des Logarithmen der complexen Zahl \(\Psi_r(\alpha)\), in welcher die Wurzel \(\alpha\) durch die variable Exponentialgröße \(e^{v}\) zu ersetzen ist, für den Werth \(v=0\).

Es sei demnach
\[\Psi_r(e^{v})=\sum e^{v(-(r+1)h+\operatorname{Ind.}(g^{h}+1))}\]
für \(h=0\), \(1\), \(2\), \(\ldots\) \(q^{t}=2\Sic{446}\), mit Ausschluß von \(h=\frac{1}{2}(q^{t}-1)\). Dann ist zunächst
\[\frac{d^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}=\frac{d^{\lambda-2n-1}\Big(\frac{d\Psi_r(e^{v})}{dv}\Big)\cdot\frac{1}{\Psi_r(e^{v})}\Big)}{dv^{\lambda-2n-1}}\Sic{447},\]
und wenn man zur Abkürzung für einen Augenblick \(\lambda-2n-1=m\) und \(\frac{1}{\Psi_r(e^{v})}=U\) setzt, so folgt hieraus nach den Regeln der Differentiation eines Products zweier Factoren:
\[\frac{d^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}=\frac{d^{m+1}\Psi_r(e^{v})}{dv^{m+1}}U+\frac{m}{1}\frac{d^{m}\Psi_r(e^{v})}{dv^{m}}\frac{dU}{dv}+\cdots\]
Macht man jetzt Gebrauch von der \emph{zweiten} Grund-Eigenschaft der complexen Zahl \(\Psi_r(\alpha)\), nach welcher \(\Psi_r(\alpha)\Psi_r(\alpha^{-1})=q^{t}\) ist, so erhält man folgende, für jeden beliebigen Werth der Variabel \(v\) geltende Gleichung:
\[\Psi_r(e^{v})\Psi_r(e^{-v})=q^{t}+V.W;\]
wo \(V=1+e^{v}+e^{2v}+\cdots\Sic{448} e^{(\lambda-1)v}\) und \(W\) eine ganze rationale Function von \(e^{v}\) ist. Hieraus folgt
\[\Psi_r(e^{-v})=\frac{q^{t}+VW}{\Psi_r(e^{v})}=(q^{t}+VW)U,\]
und wenn man den \(i\)ten Differentialquotienten nimmt,
\[\frac{d^{i}\Psi_r(e^{-v})}{dv^{i}}=\frac{d^{i}U}{dv^{i}}(q^{t}+VW)+\frac{i}{1}\frac{d^{i-1}U}{dv^{i-1}}\frac{d(VW)}{dv}+\cdots\]

Setzt man nun \(v=0\) und macht aus dieser Gleichung eine Congruenz für den Modul \(\lambda\), so verschwinden \(V\) und alle Differentialquotienten des \(V\), bis zum \((\lambda-2)\)ten einschließlich, weil sie durch \(\lambda\) theilbar sind; und wenn man noch beachtet, daß \(q^{t}\equiv 1, \Mo{\lambda}\) ist, so erhält man
\[\frac{d_0^{i}\Psi_r(e^{-v})}{dv^{i}}\equiv\frac{d_0^{i}U}{dv^{i}}, \Mo{\lambda},\] \NFolio{K40}{123}für alle Werthe \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\) von \(i\), oder, was Dasselbe ist:
\[\frac{d_0^{i}U}{dv^{i}}\equiv(-1)^{i}\frac{d_0^{i}\Psi_r(e^{v})}{dv^{i}}\equiv(-1)^{i}\mathrm{D}_i, \Mo{\lambda};\]
wenn der Kürze wegen der \(i\)te Differentialquotient von \(\Psi_r(e^{v})\) für \(v=0\) durch \(\mathrm{D}i\Sic{449}\) bezeichnet wird. Der obige Ausdruck des \((\lambda-2n)\)ten Differentialquotienten von \(l\Psi_r(e^{v})\) nimmt daher für \(v=0\) folgende Gestalt an:
\[\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\equiv\mathrm{D}_{m+1}\mathrm{D}_0-\frac{m}{1}\mathrm{D}_m\mathrm{D}_1+\frac{m(m-1)}{1.2}\mathrm{D}_{m-1}\mathrm{D}_2-\cdots, \Mo{\lambda}.\]

Durch Differentiation des oben gegebenen Ausdrucks für \(\Psi_r(e^{v})\) erhält man nun für \(v=0\):
\[\mathrm{D}^{i}\Sic{450}=\sum(-(r+1)h+\operatorname{Ind.}(g^{h}+1))^{i}\]
für \(h=0\), \(1\), \(2\), \(\ldots\) \(q^{t}-2\), mit Ausschluß von \(h=\frac{1}{2}(q^{t}-1)\). Setzt man, um abzukürzen, für einen Augenblick
\[-(r+1)h+\operatorname{Ind.}(g^{h}+1)=C_h\text{ und }-(r+1)k+\operatorname{Ind.}(g^{k}+1)=C_k,\]
so ergiebt sich
\[\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\equiv\sum\sum\left(C_h^{m+1}C_k^{0}-\frac{m}{1}C_h^{m}C_k+\frac{m(m-1)}{1.2}C_h^{m-1}C_k^{2}-\cdots\right);\]
wo die Doppelsumme auf alle ganzzahligen Werthe des \(h\) und \(k\), von \(0\) bis \(q^{t}-2\), sich erstreckt; mit Ausschluß des Werths \(h=\frac{1}{2}(q^{t}-1)\) und \(k=\frac{1}{2}(q^{t}-1)\). Summirt man nun die Binomialreihe unter den beiden Summenzeichen, so erhält man
\[\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\equiv\sum\sum C_h(C_h-C_k)^{m},\]
und wenn für \(C_h\) und \(C_k\) und für \(m\) wieder ihre Werthe gesetzt werden:
\[\begin{aligned}\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\equiv{}&\sum\sum(-(r+1)h+\operatorname{Ind.}(g^{h}+1))\\ &\times(-(r+1)(h-k)+\operatorname{Ind.}(g^{h}+1)+\operatorname{Ind.}\Sic{451}(g^{k}+1))^{\lambda-2n-1},\end{aligned}\]
für \(h=0\), \(1\), \(2\), \(\ldots\) \(q^{t}-2\) und \(k=0\), \(1\), \(2\), \(\ldots\) \(q^{t}-2\), mit Ausschluß von \(h=\frac{1}{2}(q^{t}-1)\), \(k=\frac{1}{2}(q^{t}-1)\).

Man transformire nun diese Doppelsumme, in welcher alle Glieder, die gleichen Werthen von \(h\) und \(k\) angehören, als congruent Null, von selbst wegfallen, durch dieselbe Substitution, welche oben im zweiten Paragraphen zur Transformation einer ähnlichen Doppelsumme angewendet worden ist, nämlich:
\[g^{k-h}\equiv g^{k'},\quad\frac{g^{k}+1}{g^{h}+1}\equiv g^{h'}, \Mo{f(\alpha)},\]
so erhält man diesen \((\lambda-2n)\)ten Differentialquotienten durch die Doppelsumme
\[\sum\sum(-(r+1)\operatorname{Ind.}(g^{h'}-1)+\operatorname{Ind.}(g^{k'}-1)+r\operatorname{Ind.}(g^{k'}-g^{h'}))((r+1)k'-h\Sic{452})^{\lambda-2n-1}\] \NFolio{K40}{124}ausgedrückt, wo \(h'\) und \(k'\) alle Werthe \(1\), \(2\), \(3\), \(\ldots\) \(q^{t}-2\) bekommen müssen, die Werthverbindung \(h'=k'\) aber ausgeschlossen ist. Man zerlege diese Doppelsumme in folgende drei Theile:
\[\begin{aligned}-(r+1)\sum\sum\operatorname{Ind.}(g^{h'}-1)&((r+1)k'-h')^{\lambda-2n-1},\\ \sum\sum\operatorname{Ind.}(g^{k'}-1)&((r+1)k'-h')^{\lambda-2n-1},\\ r\sum\sum\operatorname{Ind.}(g^{k'}-g^{h'})&((r+1)k'-h')^{\lambda-2n-1},\end{aligned}\]
und suche die Werthe dieser drei Theile einzeln; mit dem ersten Theile anfangend. Um in demselben die Werthverbindung \(k'=h'\) nicht ferner ausschließen zu müssen, füge man den dieser Werthverbindung entsprechenden Theil mit entgegengesetztem Vorzeichen hinzu. Der erste Theil ist
\[+r^{\lambda-2n-1}(r+1)\sum h'^{\lambda-2n-1}\operatorname{Ind.}(g^{h'}-1)-(r+1)\sum\sum\operatorname{Ind.}(g^{h'}-1)((r+1)k'-h')^{\lambda-2n-1};\]
wo jetzt den \(k'\) und \(h'\) alle Werthe von \(1\) bis \(q^{t}-2\) einschließlich, ohne Ausnahme, zu geben sind. Ich führe nun die Summation in Beziehung auf \(k'\) aus, indem zu bemerken ist, daß \(q^{t}-1\equiv 0, \Mo{\lambda}\) und daß die Summe \(\sum k'^{i}\) ebenfalls congruent Null ist, für jeden der Werthe \(1\), \(2\), \(3\), \(\ldots\) \(\lambda-2\) von \(i\). Dies giebt zunächst
\[\sum((r+1)k'-h')^{\lambda-2n-1}\equiv(q^{t}-2)h'^{\lambda-2n-1}\equiv-h'^{\lambda-2n-1}.\]
Der erste Theil ist vermöge Dessen dem folgenden Ausdrucke congruent:
\[(r+1)(1+r^{\lambda-2n-1})\sum h'^{\lambda-2n-1}\operatorname{Ind.}(g^{h'}-1).\]

Genau auf dieselbe Weise findet man den zweiten Theil congruent
\[-(r^{\lambda-2n-1}+(r+1)^{\lambda-2n-1})\sum h'^{\lambda-2n-1}\operatorname{Ind.}(g^{h'}-1).\]

Um auch den dritten Theil auf eine ähnliche einfache Summe zu reduciren, dehne man die Werthe von \(h'\) und \(k'\) auch auf den Werth \(h'=0\) und \(k'=0\) aus; welches ohne Weiteres geschehen kann, wenn man die diesen Werthen entsprechenden Glieder
\[r\sum k'^{\lambda-2n-1}\operatorname{Ind.}(g^{k'}-1)\text{ und }r(r+1)^{\lambda-2n-1}\sum h'^{\lambda-2n-1}\operatorname{Ind.}(g^{h'}-1)\]
subtrahirt.

Ich verwandle nun diese Doppelsumme, in welcher jetzt \(h'\) und \(k'\) alle Werthe von \(0\) bis \(q^{t}-2\) einschließlich haben (jedoch mit Ausschluß der Werthverbindung \(h'=k'\)), indem ich \(h'+k'\) statt \(h'\) setze; wodurch sie folgende Form annimmt:
\[r\sum\sum(\operatorname{Ind.}(g^{h'}-1)+k')(rk'-h')^{\lambda-2n-1},\]
für \(k'=0\), \(1\), \(2\), \(3\), \(\ldots\) \(q^{t}-2\) und \(h'=1\), \(2\), \(3\), \(\ldots\) \(q^{t}-2\). Die Summation in Beziehung auf \(k'\) läßt sich wieder ohne Schwierigkeit ausführen und giebt das Resultat, daß die Doppelsumme einfach congruent Null ist, für den Modul \(\lambda\). Der dritte Theil ist den beiden einfachen Summen, welche zu subtrahiren \NFolio{K40}{125}waren, deshalb congruent, damit die Werthe von \(h'\) und \(k'\) auch auf \(h'=0\) und \(k'=0\) ausgedehnt werden konnten. Diese zusammengefaßt, geben den dritten Theil congruent
\[-r(1+(r+1)^{\lambda-2n-1})\sum h'^{\lambda-2n-1}\operatorname{Ind.}(g^{h'}-1).\]
Faßt man alle drei Theile wieder in einen zusammen, so erhält man nach einigen leichten Reductionen:
\[\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}=(1\Sic{453}+r^{\lambda-2n}-(r+1)^{\lambda-2n})\sum h'^{\lambda-2n-1}\operatorname{Ind.}(g^{h'}-1),\]
für \(h'=1\), \(2\), \(3\), \(\ldots\) \(q^{t}-2\).

Die hierin enthaltene einfache Summe kann nun auf folgende Weise leicht als Index der complexen Einheit \(E_n(\alpha)\) dargestellt werden. Zuerst werden alle Glieder, für welche \(h'\) durch \(\lambda\) theilbar ist, als congruent Null, weggelassen, und dann wird \(h'=i+\lambda k\) gesetzt und es werden dem \(i\) die Werthe \(1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\), dem \(k\) die Werthe \(0\), \(1\), \(2\), \(\ldots\) \(\nu-1\) gegeben (wo \(\nu=\frac{q^{t}-1}{\lambda}\) ist). Dann ist
\[\sum h'^{\lambda-2n-1}\operatorname{Ind.}(g^{h'}-1)\equiv\sum\sum i^{\lambda-2n-1}\operatorname{Ind.}(g^{i+k\lambda}-1),\]
für \(i=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\), \(k=0\), \(1\), \(2\), \(\ldots\) \(\nu-1\). Nun ist aber, wie leicht zu beweisen,
\[(g^{i}-1)(g^{i+\lambda}-1)(g^{i+2\lambda}-1)\ldots(g^{i+(\nu-1)\lambda}-1)\equiv 1-g^{\nu i}, \Mo{f(\alpha)},\]
also auch
\[\sum\operatorname{Ind.}(g^{i+k\lambda}-1)\equiv\operatorname{Ind.}(1-g^{\nu i})\equiv\operatorname{Ind.}(1-\alpha^{i}), \Mo{\lambda},\]
indem \(g^{\nu}\equiv\alpha, \Mo{f(\alpha)}\), ist. Die Ausführung der Summation in Beziehung auf \(k\) giebt daher
\[\sum h'^{\lambda-2n-1}\operatorname{Ind.}(g^{h'}-1)=\sum\Sic{454} i^{\lambda-2n-1}\operatorname{Ind.}(1-\alpha^{i}),\]
für \(i=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\). Setzt man \(i\gamma\) statt \(i\), multiplicirt mit \(\gamma^{2n}\) und subtrahirt von der so erhaltenen Congruenz die unveränderte, so erhält man
\[(\gamma^{2n}-1)\sum h'^{\lambda-2n-1}\operatorname{Ind.}(g^{h'}-1)\equiv\sum i^{\lambda-2n-1}\operatorname{Ind.}\left(\frac{1-\alpha^{\nu i}}{1-\alpha^{i}}\Sic{455}\right), \Mo{\lambda}.\]
Verwandelt man endlich \(i\) in \(\gamma^{h}\), so zeigt sich sogleich, daß die Summe rechts in dieser Congruenz dem doppelten Index der Einheit
\[E_n(\alpha)=e(\alpha).e(\alpha^{\gamma})^{\gamma^{-2n}}.e(\alpha^{\gamma^{2}})^{\gamma^{-4n}}\ldots e(\alpha^{\gamma^{\mu-1}})^{\gamma^{-2(\mu-1)n}}\]
congruent, also
\[(\gamma^{-2n}\Sic{456}-1)\sum h'^{\lambda-2n-1}\operatorname{Ind.}(g^{h'}-1)\equiv 2\operatorname{Ind.} E_n(\alpha)\]
ist. Dadurch hat man nun folgenden Ausdruck für den Index dieser Einheit:
\[\operatorname{Ind.} E_n(\alpha)\equiv\frac{(\gamma^{2n}-1)}{2(1+r^{\lambda-2n}-(r+1)^{\lambda-2n})}\cdot\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}, \Mo{\lambda}.\]

\NFolio{K40}{126}Diese Formel, welche der entsprechenden, im ersten Paragraphen für den besondern Fall \(t=1\) bewiesenen ganz gleich ist, giebt die Indices der Einheiten \(E_1(\alpha)\), \(E_2(\alpha)\), u. s. w.; also auch die Indices aller Einheiten, welche durch diese sich darstellen lassen. Es ist aber hier nicht nöthig, die Indices aller dieser Einheiten \(E_1(\alpha)\), \(E_2(\alpha)\), \(\ldots\) \(E_{\mu-1}(\alpha)\) nach der Formel besonders zu berechnen, denn es läßt sich leicht ein- für allemal zeigen, daß für alle Werthe von \(n\), für welche \(\lambda-2n\) nicht durch \(t\) theilbar ist, der Index \(\operatorname{Ind.} E_n(\alpha)\) nur congruent Null ist. Es kann Dies auf folgende Weise aus dem gefundenen Ausdrucke des \(\operatorname{Ind.} E_n(\alpha)\) selbst abgeleitet werden. Da, vermöge der ersten Grund-Eigenschaft der complexen Zahl \(\Psi_r(\alpha)\), dieselbe nur die \(\tau\) Perioden von je \(t\) Gliedern, nicht aber die Wurzeln \(\alpha\), \(\alpha^{2}\), \(\ldots\) \(\alpha^{\lambda-1}\) einzeln enthält, so ist
\[\Psi_r(\alpha)=\Psi_r(\alpha^{\gamma^{\tau}}),\]
woraus nach den schon mehrmals angewendeten Principien
\[\Psi_r(e^{v})=\Psi_r(e^{v\gamma^{\tau}})+V.W\]
und weiter
\[\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\equiv\frac{d_0^{\lambda-2n} l\Psi_r(e^{v\gamma^{\tau}})}{dv^{\lambda-2n}},\]
oder
\[\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\equiv\gamma^{(\lambda-2n)\tau}\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\]
folgt. Es muß also nothwendig, entweder
\[\gamma^{(\lambda-2n)\tau}-1\equiv 0,\text{ oder }\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\equiv 0\]
sein, für den \(\Mo{\lambda}\). In dem letztern Falle ist aber \(\operatorname{Ind.} E_n(\alpha)\equiv 0, \Mo{\lambda}\), und nur wenn \(\gamma^{(\lambda-2n)\tau}\equiv 1, \Mo{\lambda}\), ist, kann \(\operatorname{Ind.} E_n(\alpha)\) einen von Null verschiedenen Werth haben; also nur dann, wenn \((\lambda-2n)\tau\) ein Vielfaches von \(\lambda-1=t\tau\) oder, was Dasselbe ist, wenn \(\lambda-2n\) ein Vielfaches von \(t\) ist; wie behauptet wurde. Dasselbe läßt sich übrigens auch ohne Hülfe der allgemeinen Formel für \(\operatorname{Ind.} E_n(\alpha)\) auf elementare Art leicht beweisen.

Aus dem gefundenen Ausdruck des \(\operatorname{Ind.} E_n(\alpha)\) wird nun ein anderer, welcher nicht die complexe Zahl \(\Psi_r(\alpha)\), sondern den Primfactor \(f(\alpha)\) selbst enthält, mittels der dritten Grund-Eigenschaft der \(\Psi_r(\alpha)\), welche ihre Zerlegung in die Primfactoren giebt, auf folgende Weise hergeleitet. Wenn der im Allgemeinen ideale Primfactor \(f(\alpha)\) als \(H\)te Wurzel aus der Potenz \(f(\alpha)^{H}\) dargestellt und \(H\) so angenommen wird, daß \(f(\alpha)^{H}\) eine wirkliche complexe Zahl ist, so kann, wie schon oben bemerkt, diese wirkliche complexe Zahl \(f(\alpha)^{H}\) \NFolio{K40}{127}immer so angenommen werden, daß sie nur die \(\tau\) Perioden von je \(t\) Gliedern enthält. Bei dieser Annahme hat man
\[\begin{gathered}\Psi_r(\alpha)=\pm f(\alpha)^{m}f(\alpha^{\gamma})^{m_1}f(\alpha^{\gamma^{2}})^{m_2}\ldots f(\alpha^{\gamma^{\tau-1}})^{m_{\tau-1}}\text{ und }\\ m_i=S_{\mu-i}+S_{\mu-i+\operatorname{Ind.} r}\Sic{457}-S_{\mu-i+\operatorname{Ind.}(r+1)}.\end{gathered}\]
Daraus folgt sogleich
\[\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\equiv m\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}+m_1\frac{d_0^{\lambda-2n} l f(e^{\gamma v})}{dv^{\lambda-2n}}+\cdots+m_{\tau-1}\frac{d_0^{\lambda-2n} l f(e^{\gamma^{\tau-1}v})}{dv^{\lambda-2n}},\]
oder, vereinfacht:
\[\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\equiv(m+\gamma^{\lambda-2n}m_1+\gamma^{2(\lambda-2n)}m_2+\cdots+\gamma^{(\tau-1)(\lambda-2n)}m_{\tau-1})\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}.\]

Es ist nun die rechts in dieser Congruenz vorkommende Summe zu suchen, welche durch den Buchstaben \(R\) bezeichnet werden soll, so daß
\[R=m+\gamma^{\lambda-2n}m_1+\gamma^{2(\lambda-2n)}m_2+\cdots+\gamma^{(\tau-1)(\lambda-2n)}m_{\tau-1}\]
ist. Es wird auch hinreichen, diesen Werth von \(R\) nur für diejenigen Werthe von \(n\) zu suchen, für welche \(\lambda-2n\) ein Vielfaches von \(t\) ist; denn wenn dies nicht der Fall ist, so giebt die Congruenz, nach Dem was oben gezeigt, nur identisch \(0\equiv 0, \Mo{\lambda}\). Wird mehrerer Einfachheit wegen das Summenzeichen angewendet und für \(m_i\) sein Werth gesetzt, so ist
\[R=\sum\gamma^{i(\lambda-2n)}(S_{\mu-i}+S_{\mu-i+\operatorname{ind.} r}-S_{\mu-i+\operatorname{ind.}(r+1)})\]
für \(i=0\), \(1\), \(2\), \(\ldots\) \(\tau-1\). Nun sollen hierin für die drei Größen \(S_{\mu-i}\), \(S_{\mu-i+\operatorname{ind.} r}\) und \(S_{\mu-i+\operatorname{Ind.}(r+1)}\Sic{458}\) ihre Werthe nach der Formel
\[S_h=\frac{1}{\lambda}(\gamma_h+\gamma_{h+\tau}+\gamma_{h+2\tau}+\cdots+\gamma_{h+(t-1)\tau})=\frac{1}{\lambda}\sum\gamma_{h+k\tau}\]
gesetzt werden. Alsdann sind, wegen des als Nenner vorkommenden \(\lambda\), wieder Congruenzen für den Modul \(\lambda^{2}\) zur Bestimmung von \(R\) nöthig, und deshalb soll \(\gamma^{i\lambda(\lambda-2n)}\) statt \(\gamma^{i(\lambda-2n)}\) genommen werden, welches demselben für den \(\Mo{\lambda}\) congruent ist. Wird sodann mit \(\lambda\) multiplicirt, so erhält man folgende Congruenz:
\[\lambda R\equiv\sum\sum\gamma^{i\lambda(\lambda-2n)}(\gamma_{\mu-i+k\tau}+\gamma_{\mu-i+k\tau+\operatorname{ind.} r}-\gamma_{\mu-i+k\tau+\operatorname{ind.}(r+1)}),\]
für den \(\Mo{\lambda^{2}}\), wo die beiden Summenzeichen auf die Werthe \(i=0\), \(1\), \(2\), \(\ldots\) \(\tau-1\) und \(k=0\), \(1\), \(2\), \(\ldots\) \(t-1\) zu beziehen sind. Setzt man \(i+k\tau\) statt \(i\) und beachtet, daß bei dieser Veränderung \(\gamma^{i\lambda(\lambda-2n)}\) in Beziehung auf den \(\Mo{\lambda^{2}}\) unverändert bleibt, weil \(\lambda-2n\) nach der Voraussetzung durch \(t\) theilbar und \(t\tau=\lambda-1\) ist, so verwandelt sich die Doppelsumme in die einfache:
\[\lambda R\equiv\sum\gamma^{i\lambda(\lambda-2n)}(\gamma_{\mu-i}+\gamma_{\mu-i+\operatorname{ind.} r}-\gamma_{\mu-i+\operatorname{ind.}(r+1)}), \Mo{\lambda^{2}},\]
für \(i=0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\).

\NFolio{K40}{128}Vergleicht man nun dieses Resultat mit dem in der ähnlichen Untersuchung im ersten Paragraphen dieser Abhandlung gefundenen Ausdrucke der dort mit \(T\) bezeichneten Summe, so findet sich \(\lambda R\equiv\lambda T, \Mo{\lambda^{2}}\), also \(R\equiv T, \Mo{\lambda}\). Macht man demnach von dem oben gefundenen Werthe von \(T\) Gebrauch, so erhält man
\[R\equiv(-1)^{n}(1+r^{\lambda-2n}-(r+1)^{\lambda-2n})\frac{B_n}{2n}, \Mo{\lambda},\]
also
\[\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\equiv(-1)^{n}(1+r^{\lambda-2n}-(r+1)^{\lambda-2n})\frac{B_n}{2n}\cdot\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}.\]
Der gefundene Ausdruck des \(\operatorname{Ind.} E_n(\alpha)\) giebt demnach folgenden neuen Ausdruck des Index dieser Einheit:
\[\operatorname{Ind.} E_n(\alpha)\equiv\frac{(-1)^{n}(\gamma^{2n}-1)B^{n}}{4n}\Sic{459}\cdot\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}, \Mo{\lambda}.\]

Die Vergleichung dieses Ausdrucks mit dem entsprechenden, für den besondern Fall \(t=1\) im ersten Paragraphen gefundenen, zeigt, daß er genau derselbe ist, wie jener, daß also in allen Fällen, ohne Unterschied, d. h. für alle complexen idealen Primfactoren \(f(\alpha)\) als Moduln, derselbe Ausdruck gilt.

Es bleibt noch übrig, auch für die zu einem beliebigen Exponenten \(t\) gehörigen Primfactoren \(f(\alpha)\), als Moduln, den Index von \(\lambda\) und die Indices der Primfactoren des \(\lambda\) von der Form \(1-\alpha^{k}\) zu suchen. Zunächst läßt sich leicht zeigen, daß \(\operatorname{Ind.}(\lambda)\) allemal congruent Null ist, wenn \(t\) nicht gleich Eins ist; also für alle Moduln, mit Ausnahme der in dem ersten Paragraphen behandelten. Für diese Moduln ist nämlich nicht bloß \(\operatorname{Ind.}(\lambda)\), sondern überhaupt der Index jeder nichtcomplexen ganzen Zahl congruent Null. Denn aus der Congruenz
\[c^{\frac{q^{t}-1}{\lambda}}\equiv\alpha^{\operatorname{Ind.} c}, \Mo{f(\alpha)},\]
in welcher \(c\) eine beliebige (jedoch nicht durch \(f(\alpha)\) theilbare) nichtcomplexe Zahl bedeutet, folgt, wenn \(\alpha\) in \(\alpha^{\gamma^{\tau}}\) verwandelt wird, weil \(f(\alpha)=f(\alpha^{\gamma^{\tau}})\) ist:
\[c^{\frac{q^{t}-1}{\lambda}}\equiv\alpha^{\gamma^{\tau}\operatorname{Ind.} c}, \Mo{f(\alpha)},\]
also \(\alpha^{\operatorname{Ind.} c}\equiv\alpha^{\gamma^{\tau}\operatorname{Ind.} c}, \Mo{f(\alpha)}\), mithin auch \(\operatorname{Ind.} c\equiv\gamma^{\tau}\operatorname{Ind.} c, \Mo{\lambda}\), und \(\operatorname{Ind.}(c)\equiv 0, \Mo{\lambda}\); mit Ausnahme des einzigen Falles, wo \(\gamma^{\tau}\equiv 1\), also \(\tau=\lambda-1\) und \(t=1\) ist.

Um auch \(\operatorname{Ind.}(1-\alpha^{k})\) für die in diesem Paragraphen behandelte\Sic{460} Moduln \NFolio{K40}{129}zu finden, nehme man
\[\lambda=(1-\alpha)(1-\alpha^{\gamma})(1-\alpha^{\gamma^{2}})\ldots(1-\alpha^{\gamma^{\lambda-2}})\]
an, und gebe dieser Gleichung die Form
\[\lambda=(1-\alpha)^{\lambda-1}\left(\frac{1-\alpha^{\gamma}}{1-\alpha}\right)\left(\frac{1-\alpha^{\gamma^{2}}}{1-\alpha}\right)\cdots\left(\frac{1-\alpha^{\gamma^{\lambda-2}}}{1-\alpha}\right).\]
Man drücke die Einheiten, welche hierin vorkommen, alle durch die Kreistheilungs-Einheiten \(e(\alpha)\), \(e(\alpha^{\gamma})\), u. s. w, aus, so erhält man
\[\lambda=(1-\alpha)^{\lambda-1}\alpha^{-\mu}.e(\alpha)^{\lambda-1}.e(\alpha^{\gamma})^{\lambda-2}.e(\alpha^{\gamma^{2}})^{\lambda-3}\ldots e(\alpha^{\gamma^{\lambda-2}})^{1},\]
und wenn \(\alpha\) in \(\alpha^{k}\) verwandelt wird:
\[\lambda=(1-\alpha^{k})^{\lambda-1}\alpha^{-\mu k}.e(\alpha^{k})^{\lambda-1}.e(\alpha^{k\gamma})^{\lambda-2}.e(\alpha^{k\gamma^{2}})^{\lambda-3}\ldots e(\alpha^{k\gamma^{\lambda-2}})^{1}.\]
Man nehme nun auf beiden Seiten die Indices für den Modul \(f(\alpha)\), so ergiebt sich, weil \(\operatorname{Ind.}(\lambda)\equiv 0\) ist:
\[0\equiv-\operatorname{Ind.}(1-\alpha^{k})-\mu k\nu-\operatorname{Ind.} e(\alpha^{k})-2\operatorname{Ind.} e(\alpha^{k\gamma})-\cdots-(\lambda-1)\operatorname{Ind.} e(\alpha^{k\gamma^{\lambda-2}}),\]
wo \(\lambda\nu=q^{t}-1\), oder, mit Anwendung des Summenzeichens,
\[\operatorname{Ind.}(1-\alpha^{k})\equiv-\mu k\nu-\sum h\operatorname{Ind.} e(\alpha^{k\gamma^{h-1}})\]
für \(h=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\) ist. Man drücke ferner \(\operatorname{Ind.} e(\alpha^{k\gamma^{h-1}})\) durch die Indices der Einheiten \(E_1(\alpha)\), \(E_2(\alpha)\), \(\ldots\) \(E_{\mu-1}(\alpha)\) mittels der Formel
\[\operatorname{Ind.} e(\alpha^{\gamma^{h-1}})\equiv-2\sum\gamma^{2n(h-1)}\operatorname{Ind.} E_n(\alpha)\]
aus, für \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\), so wird
\[\operatorname{Ind.}(1-\alpha^{k})\equiv-\mu k\nu+2\sum\sum h\gamma^{2n(h-1)}\operatorname{Ind.} E_n(\alpha^{k}),\]
für \(h=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\) und \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\). Die Summation in Beziehung auf \(h\) wird nach der leicht zu beweisenden Formel
\[\sum h\gamma^{2n(h-1)}\equiv\frac{1}{1-\gamma^{2n}}\]
ausgeführt und giebt
\[\operatorname{Ind.}(1-\alpha^{k})\equiv-\mu k\nu+2\sum\frac{\operatorname{Ind.} E_n(\alpha^{k})}{1-\gamma^{2n}},\]
für \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\). Endlich kann man noch von der Eigenschaft der Einheit \(E_n(\alpha)\) Gebrauch machen, nach welcher
\[\operatorname{Ind.} E_n(\alpha^{k})\equiv k^{2n}\operatorname{Ind.} E_n(\alpha), \Mo{\lambda}\]
ist. Vermöge derselben erhält man
\[\operatorname{Ind.}(1-\alpha^{k})\equiv-\mu k\nu+2\sum\frac{k^{2n}\operatorname{Ind.} E_n(\alpha)}{1-\gamma^{2n}}, \Mo{\lambda},\]
für \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\). Dieser Ausdruck, welcher darauf sich stützt, daß \(\operatorname{Ind.}(\lambda)\equiv 0\) ist, gilt aber nicht für den Fall \(t=1\), für welchen die in dem \NFolio{K40}{130}ersten Paragraphen gegebenen Ausdrücke von \(\operatorname{Ind.}(\lambda)\) und \(\operatorname{Ind.}(1-\alpha^{k})\) zu nehmen sind. Es könnten auch für \(\operatorname{Ind.} E_n(\alpha)\) die gefundenen Ausdrücke hier eingesetzt werden; da aber dadurch keine besonders eleganten Formeln entstehen, so mag es hinreichen, den \(\operatorname{Ind.}(1-\alpha^{k})\) durch die oben gefundenen Indices der Einheiten \(E_1(\alpha)\), \(E_2(\alpha)\), \(\ldots\) \(E_{\mu-1}(\alpha)\) ausgedrückt zu haben.

\Head{\SecMark{17-s4}{§ 4. Über die Anwendung logarithmischer Ausdrücke der complexen Zahlen auf Congruenzen, deren Modul λ oder eine Potenz von λ ist}§. 4.\NL Über die Anwendung logarithmischer Ausdrücke der complexen Zahlen auf Congruenzen, deren Modul \(\lambda\) oder eine Potenz von \(\lambda\) ist.}
Die Anwendung der in dem vorhergehenden Paragraphen gefundenen Resultate auf die allgemeinen Reciprocitätsgesetze, welche ich in dem Folgenden zu geben gedenke, erfordert, daß ich zunächst eine allgemeine Methode mittheile, nach welcher Congruenzen für den Modul \(\lambda\), oder eine Potenz von \(\lambda\), namentlich wenn sie Producte mehrerer complexen Zahlen und Potenzen derselben enthalten, auf die einfachste Weise eben so behandelt werden können, wie in der Analysis dergleichen Ausdrücke mit Hülfe der Logarithmen. Eine Andeutung einer solchen Methode, welche ich in der Form, wie ich sie hier entwickeln werde, schon seit mehreren Jahren vielfach angewendet, aber bisher noch nicht veröffentlicht habe, findet sich in einer Abhandlung des Herrn \Name{Eisenstein} (im 39ten Bande dieses Journals S. 351), auf welche Abhandlung ich in dem Folgenden noch einmal zurückkommen werde.

Ich stelle für den \emph{Logarithmen} einer complexen Zahl, in Beziehung auf den Modul \(\lambda^{n+1}\) genommen, folgende Definition auf:

Wenn \(\varphi(\alpha)\) eine complexe Zahl ist, welche den Factor \(1-\alpha\) nicht enthält, so daß auch \(\varphi(1)\) nicht \(\equiv 0, \Mo{\lambda}\) ist, so soll unter dem Ausdrucke
\[l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)\text{ für den Modul }\lambda^{n+1}\]
die endliche Anzahl von Gliedern der Reihe
\[\frac{\varphi(\alpha)-\varphi(1)}{\varphi(1)}-\frac{1}{2}\left(\frac{\varphi(\alpha)-\varphi(1)}{\varphi(1)}\right)^{2}+\frac{1}{3}\left(\frac{\varphi(\alpha)-\varphi(1)}{\varphi(1)}\right)^{3}-\cdots\]
verstanden werden, welche nicht congruent Null sind für den Modul \(\lambda^{n+1}\).

Daß die Glieder dieser Reihe, von einem bestimmten an, wirklich alle congruent Null werden, für den Modul \(\lambda^{n+1}\), erhellet daraus, daß \(\varphi(\alpha)-\varphi(1)\) den Factor \(1-\alpha\) enthält, und daß \((1-\alpha)^{\lambda-1}\) durch \(\lambda\) theilbar ist. Wenn nämlich in dem allgemeinen Gliede der Reihe
\[\pm\frac{1}{k}\left(\frac{\varphi(\alpha)-\varphi(1)}{\varphi(1)}\right)^{k}\] \NFolio{K40}{131}\(k\) nicht durch \(\lambda\) theilbar ist, so ist Dasselbe allemal congruent Null für den Modul \(\lambda^{n+1}\), sobald \(k>(\lambda-1)(n+1)\) ist. Wenn aber \(k\) den Factor \(\lambda\) enthält, und man setzt \(k=c\lambda^{a}\), wo \(c\) nicht weiter durch \(\lambda\) theilbar sein soll, so müssen noch die \(a\) Factoren \(\lambda\) des Nenners durch \((\lambda-1)a\) Factoren \(1-\alpha\) des Zählers compensirt werden. Wenn daher \(k>(\lambda-1)(n+a+1)\) angenommen wird, so sind alle Glieder congruent Null für den Modul \(\lambda^{n+1}\). In Beziehung auf diesen Modul bricht also diese Reihe nothwendig ab. Die Logarithmen der complexen Zahlen für den Modul \(\lambda^{n+1}\) sind demnach nur endliche Ausdrücke, d. h. sie sind selbst nur gewöhnliche complexe Zahlen. Auch geht aus der Definition hervor, daß \(l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)\) für den Modul \(\lambda^{n+1}\) nur einen einzigen bestimmten Werth hat, wenn nämlich außer \(\varphi(\alpha)\) auch \(\varphi(1)\) nur einen bestimmten Werth hat. Aus den bekannten Eigenschaften der Reihe, durch welche \(l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)\) dargestellt wird, erhält man ferner sogleich für die Grund-Eigenschaften dieser Ausdrücke:
\[\begin{aligned}l\left(\frac{f(\alpha)}{f(1)}\right)+l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)&\equiv l\left(\frac{f(\alpha)\varphi(\alpha)}{f(1)\varphi(1)}\right)\\ ml\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)&\equiv l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)^{m}\end{aligned}\ldots \Mo{\lambda^{n+1}}.\]

Es kommt nun darauf an, für \(l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right), \Mo{\lambda^{n+1}}\), den einfachsten Ausdruck zu finden. Zu diesem Ende werde die complexe Zahl \(\varphi(\alpha)-\varphi(1)\), welche durch \(1-\alpha\) theilbar ist, auf folgende Form gebracht:
\[\varphi(\alpha)-\varphi(1)=A_1(1-\alpha)+A_2(1-\alpha)^{2}+\cdots+A_{\lambda-1}\alpha^{\lambda-1}\Sic{461}.\]
Stellt man sich diesen Werth in die obige Reihe gesetzt vor, welche nur so weit fortgeführt anzunehmen ist, als die Glieder nicht von selbst wegfallen, weil sie congruent Null werden, und dann die einzelnen Glieder alle entwickelt, nach Potenzen von \(1-\alpha\), so erhält man eine Reihe von folgender Form:
\[l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)\equiv\frac{C_1(1-\alpha)}{1.\varphi(1)}+\frac{C_2(1-\alpha)^{2}}{2.\varphi(1)^{2}}+\frac{C_3(1-\alpha)^{3}}{3.\varphi(1)^{3}}+\cdots, \Mo{\lambda^{n+1}},\]
welche man ebenfalls nur so weit fortzusetzen braucht, als noch Glieder sich finden, welche nicht congruent Null sind. Wendet man das Summenzeichen an und verwandelt \(\alpha\) in \(\alpha^{\gamma^{h}}\), so erhält man
\[l\left(\frac{\varphi(\alpha^{\gamma^{h}})}{\varphi(1)}\right)\equiv\sum\frac{C_i(1-\alpha^{\gamma^{h}})^{i}}{i\varphi(1)^{i}}, \Mo{\lambda^{n+1}},\]
und wenn man mit \(\gamma^{-hk\lambda^{n}}\) multiplicirt und die Summe für \(h=0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\) \NFolio{K40}{132}nimmt, so ergiebt sich
\[\sum\limits_{0}^{\lambda-2}{}_{h}\gamma^{-hk\lambda^{n}}l\left(\frac{\varphi(\alpha^{\gamma^{h}})}{\varphi(1)}\right)\equiv\sum\limits_{0}^{\lambda-2}{}_{h}\sum\nolimits_{i}\frac{C_i\gamma^{-hk\lambda^{n}}(1-\alpha^{\gamma^{h}})^{i}}{i\varphi(1)^{i}}.\]
Wird nun die \(i\)te Potenz von \(1-\alpha^{\gamma^{h}}\) nach dem binomischen Lehrsatze entwickelt, so erhält man
\[(1-\alpha^{\gamma^{h}})^{i}=\sum\limits_{0}^{i}{}_{s}\frac{(-1)_s\Pi(i)\alpha^{s\gamma^{h}}}{\Pi(s)\Pi(i-s)}\Sic{462},\]
folglich
\[\sum\limits_{0}^{\lambda-2}{}_{h}\frac{\gamma^{-hk\lambda^{n}}(1-\alpha^{\gamma^{h}})^{i}}{i}=\sum\limits_{0}^{\lambda-2}{}_{h}\sum\limits_{0}^{i}{}_{s}\frac{(-1)_s\Pi(i)\gamma^{-hk\lambda^{n}}\alpha^{s\gamma^{h}}}{i\Pi(s)\Pi(i-s)}\Sic{463}.\]

Nun führe ich folgende für die hier zu behandelnden logarithmischen Ausdrücke besonders wichtige complexe Zahl ein:
\[X_k(\alpha)=\alpha+\gamma^{-k\lambda^{n}}\alpha^{\gamma}+\gamma^{-2k\lambda^{n}}\alpha^{\gamma^{2}}+\cdots+\gamma^{-(\lambda-2)k\lambda^{n}}\alpha^{\gamma^{\lambda-2}}.\]
Diese durch \(X_k(\alpha)\) bezeichneten complexen Zahlen haben mehrere besondere Eigenschaften, welche denen des entsprechenden Ausdrucks der Kreistheilung
\[F(\beta, \alpha)=\alpha+\beta\alpha^{\gamma}+\beta^{2}\alpha^{\gamma^{2}}+\cdots+\beta^{\lambda-2}\alpha^{\gamma^{\lambda-2}},\]
wo \(\alpha\) eine Wurzel der Gleichung \(\alpha^{\lambda}=1\) und \(\beta\) eine Wurzel der Gleichung \(\beta^{\lambda-1}=1\) ist, ganz analog sind. Für den gegenwärtigen Zweck aber soll nur von der einen Eigenschaft derselben Gebrauch gemacht werden, nämlich von
\[X_k(\alpha^{m})\equiv m^{k\lambda^{n}}X_k(\alpha), \Mo{\lambda^{n+1}};\]
welche Eigenschaft aus der Definition selbst leicht zu beweisen ist, und als deren specieller Fall, für \(m=1\Sic{464}\), noch der Congruenz
\[X_k(\alpha^{-1})\equiv(-1)^{k}X_k(\alpha), \Mo{\lambda^{n+1}},\]
besonders erwähnt werden mag.

Durch Einführung des Zeichens \(X_k(\alpha)\) wird die obige Gleichung folgendermaßen dargestellt:
\[\sum\limits_{0}^{\lambda-2}{}_{h}\frac{\gamma^{-hk\lambda^{n}}(1-\alpha^{\gamma^{h}})^{i}}{i}=\sum\limits_{0}^{i}{}_{s}\frac{(-1)^{s}\Pi(i)}{i\Pi(s)\Pi(i-s)}X_k(\alpha^{s}).\]
Man zerlege nun die Summe rechter Hand in \(\lambda\) Partialsummen, indem man die Fälle sondert, wo \(s\equiv 0\), \(s\equiv 1\), \(s\equiv 2\), \(\ldots\) \(s\equiv\lambda-1\) ist, für den Modul \(\lambda\). Dabei bezeichne man durch \(P_t\) folgende Summe von Binomialcoëfficienten:
\[P_t=(-1)^{t}\left(\frac{\Pi(i)}{\Pi(t)\Pi(i-t)}-\frac{\Pi(i)}{\Pi(t+\lambda)\Pi(i-t-\lambda)}+\frac{\Pi(i)}{\Pi(t+2\lambda)\Pi(i-t-2\lambda)}-\cdots\right).\]
Alsdann ist
\[\sum\limits_{0}^{\lambda-2}{}_{h}\frac{\gamma^{-hk\lambda^{n}}(1-\alpha^{\gamma^{h}})^{i}}{i}=\frac{1}{i}(P_0X_k(1)+P_1X_k(\alpha)+P_2X_k(\alpha^{2})+\cdots+P_{\lambda-1}X_k(\alpha^{\lambda-1})).\]

\NFolio{K40}{133}Um aus dieser Gleichung eine Congruenz für den Modul \(\lambda^{n+1}\) machen zu können, werde ich zunächst beweisen, daß, auch wenn \(i\) den Factor \(\lambda\) enthält, dennoch \(\frac{P_t}{i}\) denselben niemals im Nenner enthalten kann; oder, daß \(P_t\) diesen Factor \(\lambda\) immer eben so oft enthält als \(i\). Es sei wieder \(i=c\lambda^{\alpha}\Sic{465}\), so sind in allen den Fällen, wo \(t\) nicht \(=0\) ist, alle einzelnen in \(P_t\) enthaltenen Binomialcoëfficienten durch \(\lambda^{\alpha}\Sic{466}\) theilbar; welches mit Hülfe des in (\Go{or-17-s2}{§. 2}) angewendeten Satzes über die Anzahl der in dem Producte \(\Pi(A)\) enthaltenen Primfactoren von einer bestimmten Art, leicht bewiesen werden kann. Um aber für den Fall \(t=0\) zu zeigen, daß \(P_0\) durch \(\lambda^{\alpha}\Sic{467}\) theilbar ist, bemerke ich, daß \(P_0+P_1+P_2+\cdots+P_{\lambda-1}\) gleich der Summe aller Binomialcoëfficienten von der \(i\)ten Potenz mit abwechselnden Vorzeichen, also gleich \((1-1)^{i}=0\) ist. Wenn daher, wie gezeigt worden, \(P_1\), \(P_2\), \(\ldots\) \(P_{\lambda-1}\) alle den Factor \(\lambda^{\alpha}\Sic{468}\) enthalten, so folgt, daß \(P_0\) ebenfalls durch diesen Factor theilbar sein muß. Also \(\frac{P_t}{i}\), aus dessen Nenner jeder Factor \(\lambda\) sich gegen die\Sic{469} Zähler hinweghebt, kann in Beziehung auf den \(\Mo{\lambda^{n+1}}\) als ganze Zahl betrachtet werden. Wendet man nun die Congruenz
\[X_k(\alpha\Sic{470})\equiv m^{k\lambda^{n}}X_k(\alpha), \Mo{\lambda^{n+1}}\]
auf die obige Gleichung an, und beachtet, daß \(X_k(1)\equiv 0, \Mo{\lambda^{n+1}}\) ist, so erhält man
\[\sum\limits_{0}^{\lambda-2}{}_{h}\frac{\gamma^{-hk\lambda^{n}}(1-\alpha^{\gamma^{h}})^{i}}{i}\equiv\frac{1}{i}(1^{k\lambda^{n}}P_1+2^{k\lambda^{n}}P_2+\cdots+(\lambda-1)^{k\lambda^{n}}P_{\lambda-1})X_k(\alpha),\]
für den \(\Mo{\lambda^{n+1}}\); welche Congruenz auch in dem Falle richtig bleibt, wenn \(i\) durch \(\lambda\) theilbar ist.

Man entwickle jetzt die Potenz \((1-e^{v})^{i}\) nach dem binomischen Lehrsatze und nehme den \(k\lambda^{n}\)ten Differentialquotienten für \(v=0\), so ist
\[\frac{d_0^{k\lambda^{n}}(1-e^{v})^{i}}{idv^{k\lambda^{n}}}=\frac{1}{i}\sum\limits_{0}^{i}{}_{s}\frac{(-1)^{s}\Pi(i)s^{k\lambda^{n}}}{\Pi(s)\Pi(i-s)}.\]
Man zerlege ferner diese Summe genau eben so in Partialsummen, wie die obige, indem man von der Congruenz
\[(s+m\lambda)^{k\lambda^{n}}\equiv s^{k\lambda^{n}}, \Mo{\lambda^{n+1}}\]
Gebrauch macht, so wird
\[\frac{d_0^{k\lambda^{n}}(1-e^{v})^{i}}{dv^{k\lambda^{n}}}\Sic{471}\equiv\frac{1}{i}(1^{k\lambda^{n}}P_1+2^{k\lambda^{n}}P_2+\cdots+(\lambda-1^{k\lambda^{n}}\Sic{472}P_{\lambda-1}), \Mo{\lambda^{n+1}},\] \NFolio{K40}{134}also
\[\sum\limits_{0}^{\lambda-2}{}_{h}\frac{\gamma^{-hk\lambda^{n}}(1-\alpha^{\gamma^{h}})^{i}}{i}\equiv\frac{d_0^{k\lambda^{n}}(1-e^{v})^{i}}{dv^{k\lambda^{n}}}\Sic{473}\cdot X_k(\alpha), \Mo{\lambda^{n+1}},\]
und demzufolge auch
\[\sum\limits_{0}^{\lambda-2}{}_{h}\gamma^{-hk\lambda^{n}}l\left(\frac{\varphi(\alpha^{\gamma^{h}})}{\varphi(1)}\right)\equiv\sum\nolimits_{i}\frac{C_id_0^{k\lambda^{n}}(1-e^{v})^{i}}{i\varphi(1)^{i}dv^{k\lambda^{n}}}\cdot X_k(\alpha).\]
Nun ist aber die Summe
\[\sum\frac{C_i(1-e^{v})^{i}}{i\varphi(1)^{i}}\]
nichts anderes, als die nach Potenzen von \(1-e^{v}\) geordnete Entwickelung des Logarithmus von \(\frac{\varphi(e^{v})}{\varphi(1)}\), also
\[\sum\frac{C_i(1-e^{v})^{i}}{i\varphi(1)^{i}}=l\left(\frac{\varphi(e^{v})}{\varphi(1)}\right)=l\varphi(e^{v})-l\varphi(1);\]
folglich ist, wenn hiervon der \(k\lambda^{n}\)te Differentialquotient genommen und \(v=0\) gesetzt wird:
\[\sum\frac{C_id_0^{k\lambda^{n}}(1-e^{v})^{i}}{i\varphi(1)^{i}dv^{k\lambda^{n}}}=\frac{d_0^{k\lambda^{n}} l\varphi(e^{v})}{dv^{k\lambda^{n}}},\]
also
\[\sum\limits_{0}^{\lambda-2}{}_{k}\Sic{474}\gamma^{-hk\lambda^{n}}l\left(\frac{\varphi(\alpha^{\gamma^{h}})}{\varphi(1)}\right)\equiv\frac{d_0^{k\lambda^{n}} l\varphi(e^{v})}{dv^{k\lambda^{n}}}\cdot X_k(\alpha), \Mo{\lambda^{n+1}}.\]
Setzt man endlich \(k=1\), \(2\), \(3\), \(\ldots\) \(\lambda-2\) und bildet die Summe, wobei der Werth \(h=0\) von den übrigen zu trennen ist, so erhält man folgenden Ausdruck des Logarithmen einer complexen Zahl in Beziehung auf den \(\Mo{\lambda^{n+1}}\):
\[\begin{aligned}(\lambda-1)l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)\equiv{}&l\left(\frac{N\varphi(\alpha)}{\varphi(1)^{\lambda-1}}\right)+\frac{d_0^{\lambda^{n}} l\varphi(e^{v})}{dv^{\lambda^{n}}}X_1(\alpha)+\frac{d_0^{2\lambda^{n}} l\varphi(e^{v})}{dv^{2\lambda^{n}}}X_2(\alpha)+\cdots\\ &\cdots+\frac{d_0^{(\lambda-2)\lambda^{n}} l\varphi(e^{v})}{dv^{(\lambda-2)\lambda^{n}}}X_{\lambda-2}(\alpha), \Mo{\lambda^{n+1}}.\end{aligned}\]

Der Fall \(n=0\), als der in den Anwendungen am häufigsten vorkommende, verdient noch eine besondere Berücksichtigung. Für denselben hat man, weil \(N\varphi(\alpha)\equiv 1\) und \(\varphi(1)^{\lambda-1}\equiv 1, \Mo{\lambda}\) ist,
\[\sum\limits_{0}^{\lambda-2}{}_{h}\gamma^{-hk}l\left(\frac{\varphi(\alpha^{\gamma^{h}})}{\varphi(1)}\right)\equiv\frac{d_0^{k} l\varphi(e^{v})}{dv^{k}}\cdot X_k(\alpha),\]
und
\[-l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)\equiv\frac{d_0 l\varphi(e^{v})}{dv}X_1(\alpha)+\frac{d_0^{2} l\varphi(e^{v})}{dv^{2}}X_2(\alpha)+\cdots+\frac{d_0^{\lambda-2} l\varphi(e^{v})}{dv^{\lambda-2}}X_{\lambda-2}(\alpha), \Mo{\lambda},\] \NFolio{K40}{135}und es ist in diesem Falle
\[X_k(\alpha)=\alpha+\gamma^{-k}\alpha^{\gamma}+\gamma^{-2k}\alpha^{\gamma^{2}}+\cdots+\gamma^{-(\lambda-2)k}\alpha^{\gamma^{\lambda-2}};\]
wofür man auch den congruenten Ausdruck
\[X_k(\alpha)\equiv\alpha+2^{\lambda-1-k}\alpha^{2}+3^{\lambda-1-k}\alpha^{3}+\cdots+(\lambda-1)^{\lambda-1-k}\alpha^{\lambda-1}\]
setzen kann.

Um nun diese Logarithmen der complexen Zahlen und die für dieselben gefundenen Entwickelungen, in der Rechnung, da wo es sich um Congruenzen für den \(\Mo{\lambda^{n+1}}\) oder \(\lambda\) handelt, überall mit Sicherheit anwenden zu können, sind noch zwei Sätze nöthig, welche hier aufgestellt und bewiesen werden sollen. Nemlich:

\Sp{Lehrsatz}. Wenn zwei complexe Zahlen congruent sind, für den Modul \(\lambda^{n+1}\), und wenn auch die beiden ganzen Zahlen, welche man erhält, wenn man in denselben \(\alpha=1\) setzt, congruent sind, für denselben Modul: so sind auch die Logarithmen dieser complexen Zahlen für diesen Modul congruent.

Die beiden complexen Zahlen seien \(f(\alpha)\) und \(\varphi(\alpha)\), so ist nach der Voraussetzung \(f(\alpha)\equiv\varphi(\alpha)\) und \(f(1)\equiv\varphi(1), \Mo{\lambda^{n+1}}\). Setzt man der Kürze wegen
\[\frac{f(\alpha)-f(1)}{f(1)}=x,\quad\frac{\varphi(\alpha)-\varphi(1)}{\varphi(1)}=y,\]
so erhält man
\[\begin{aligned}l\left(\frac{f(\alpha)}{f(1)}\right)&\equiv x-\frac{1}{2}x^{2}+\frac{1}{3}x^{3}-\frac{1}{4}x^{4}+\cdots,\\ l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)&\equiv y-\frac{1}{2}y^{2}+\frac{1}{3}y^{3}-\frac{1}{4}y^{4}+\cdots\end{aligned}\]
für den \(\Mo{\lambda^{n+1}}\); welche Reihen von selbst abbrechen, weil, von einem bestimmten Gliede an, alle folgenden congruent Null werden; die man aber auch über diese Grenze hinaus noch fortgesetzt annehmen kann, so weit man will. Aus den beiden Voraussetzungen des Satzes folgt \(x\equiv y, \Mo{\lambda^{n+1}}\); woraus sogleich erhellet, daß auch \(\frac{1}{k}x^{k}\equiv\frac{1}{k}y^{k}, \Mo{\lambda^{n+1}}\) ist, für alle diejenigen Werthe von \(k\), welche nicht Vielfache von \(\lambda\) sind. Um zu zeigen, daß eben Das auch für alle durch \(\lambda\) theilbaren Werthe von \(k\) Statt findet, also allgemein für \(k=c\lambda^{a}\), wo \(c\) nicht weiter durch \(\lambda\) theilbar ist, setze ich \(y=x+\lambda^{n+1}z\). Dann giebt die binomische Entwickelung:
\[y^{c\lambda^{a}}\equiv x^{c\lambda^{a}}+c\lambda^{n+a+1}x^{c\lambda^{a}-1}z+\cdots,\] \NFolio{K40}{136}also
\[y^{c\lambda^{a}}\equiv x^{c\lambda^{a}}, \Mo{\lambda^{n+a+1}},\]
und hieraus folgt
\[\frac{y^{c\lambda^{a}}}{c\lambda^{a}}\equiv\frac{x^{c\lambda^{a}}}{c\lambda^{a}}, \Mo{\lambda^{n+1}}.\]
Da nun alle einzelnen Glieder der einen Entwicklung den entsprechenden der andern Entwicklung congruent sind, so ist nothwendig
\[l\left(\frac{f(\alpha)}{f(1)}\right)\equiv l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right), \Mo{\lambda^{n+1}};\]
was zu beweisen war.

Der zweite, jetzt zu beweisende Satz (die Umkehrung des ersten) ist nur unter Hinzufügung einer neuen Bedingung richtig und lautet so:

\Sp{Lehrsatz}. Wenn die Logarithmen zweier complexen Zahlen, nemlich \(l\left(\frac{f(\alpha)}{f(1)}\right)\) und \(l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)\) congruent sind für den Modul \(\lambda^{n+1}\), und auch \(f(1)\equiv\varphi(1), \Mo{\lambda^{n+1}}\) ist, und wenn überdies die complexen Zahlen \(f(\alpha)\) und \((\varphi\alpha)\Sic{475}\) so beschaffen sind, daß \(f(\alpha)-f(1)\) und \(\varphi(\alpha)-\varphi(1)\) beide durch \((1-\alpha)^{2}\) theilbar sind: so sind die complexen Zahlen \(f(\alpha)\) und \(\varphi(\alpha)\) selbst congruent für den \(\Mo{\lambda^{n+1}}\).

Es sei wieder
\[\frac{f(\alpha)-f(1)}{f(1)}=x,\quad\frac{\varphi(\alpha)-\varphi(1)}{\varphi(1)}=y,\]
und
\[l\left(\frac{f(\alpha)}{f(1)}\right)=u,\quad l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)=v,\]
so ist
\[u\equiv x-\frac{1}{2}x^{2}+\frac{1}{3}x^{3}-\frac{1}{4}x^{4}+\cdots, \Mo{\lambda^{n+1}}.\]

Es läßt sich nun diese Reihe nach den gewöhnlichen Methoden umkehren, so daß \(x\) in eine nach Potenzen von \(u\) geordnete Reihe entwickelt wird. Aus den ersten \(N\) Gliedern der gegebenen Reihe werden so die ersten \(N\) Glieder der umgekehrten Reihe bestimmt, und wenn man \(N\) groß genug annimmt, so daß in beiden Reihen, der gegebenen sowohl, als der umgekehrten, über das \(N\)te Glied hinaus nur noch solche Glieder liegen, welche für den \(\Mo{\lambda^{n+1}}\) congruent Null sind, so hat man den vollständigen Ausdruck des \(x\) durch \(u\) in Beziehung auf den \(\Mo{\lambda^{n+1}}\). Das Resultat der Umkehrung dieser Reihe ist aus der Analysis bekannt. Es ist
\[x\equiv\frac{u}{1}+\frac{u^{2}}{1.2}+\frac{u^{3}}{1.2.3}+\frac{u^{4}}{1.2.3.4}+\cdots\]

Nun ist zu beweisen, daß auch in dieser Reihe die Anzahl der ersten \NFolio{K40}{137}Glieder \(N\) immer so groß angenommen werden kann, daß alle folgenden Glieder congruent Null werden. Zu diesem Zwecke untersuche ich das allgemeine Glied der Reihe, nämlich
\[\frac{u^{k}}{\Pi(k)}.\]

Aus dem im zweiten Paragraphen mitgetheilten Satze über die Anzahl, wievielmal ein bestimmter Primfactor in dem Producte \(\Pi(A)\) enthalten ist, folgt zunächst, daß die Anzahl der in dem Producte \(\Pi(k)\) enthaltenen Factoren \(\lambda\) stets kleiner ist als \(\frac{k}{\lambda-1}\). Ferner enthält, nach der Voraussetzung, \(f(\alpha)-f(1)\), also auch \(x\), den Factor \((1-\alpha)^{2}\); woraus sogleich folgt, daß auch \(u\) den Factor \((1-\alpha)^{2}\) enthalten muß. Der Zähler \(u^{k}\) enthält demnach den Factor \(1-\alpha\) genau \(2k\) mal, und wenn man erwägt, daß ein Factor \(\lambda\) genau \(\lambda-1\) Factoren \(1-a\Sic{476}\) giebt, so weiß man, daß der Nenner \(\Pi(k)\) stets weniger als \(k\) Factoren \(1-\alpha\) enthält. Nach Aufhebung der Factoren \(\lambda\) im Nenner, gegen die im Zähler, bleiben folglich im Zähler mehr als \(k\) Factoren \(1-\alpha\) stehen, und wenn daher \(k>(n+1)(\lambda-1)\) angenommen wird, so enthält \(\frac{u^{k}}{\Pi(k)}\) den Factor \((1-\alpha)^{(\lambda-1)(n+1)}\), d. h. den Factor \(\lambda^{n+1}\). Von einem solchen Gliede an sind demnach alle folgenden \(\equiv 0\). Ohne die Bedingung: \(f(\alpha)-f(1)\) theilbar durch \((1-\alpha)^{2}\), würde aber, wie sich hieraus zeigt, die Reihe nach dem \(\Mo{\lambda^{n+1}}\) keinen endlichen Ausdruck geben.

Ganz auf dieselbe Weise ist nun auch
\[y\equiv\frac{v}{1}+\frac{v^{2}}{1.2}+\frac{v^{3}}{1.2.3}+\frac{v^{4}}{1.2.3.4}+\cdots, \Mo{\lambda^{n+1}}.\]

Nach der Voraussetzung des zu beweisenden Satzes ist aber \(u\equiv v, \Mo{\lambda^{n+1}}\). Schreibt man diese Congruenz, als Gleichung, in die Form \(u=v+\lambda^{n+1}w\), so findet sich durch Entwicklung der Potenz des Binoms:
\[\frac{u^{k}}{\Pi(k)}=\frac{(v+\lambda^{n+1}w)^{k}}{\Pi(k)}=\frac{v^{k}}{\Pi(k)}+\frac{\lambda^{n+1}v^{k-1}w}{\Pi(1)\Pi(k-1)}+\frac{\lambda^{2n+2}v^{k-2}w^{2}}{\Pi(2)\Pi(k-2)}+\cdots\]
Nun heben sich, nach Dem was so eben gezeigt, alle in \(\Pi(k-1)\) enthaltenen Factoren \(\lambda\) gegen die in \(v^{k-1}\) enthaltenen vollständig hinweg; eben so die in \(\Pi(k-2)\) enthaltenen gegen die in \(v^{k-2}\) enthaltenen u. s. w. Für den Modul \(\lambda^{n+1}\) bleibt also von dieser binomischen Entwicklung nur das erste Glied stehen; alle übrigen verschwinden, als Vielfache von \(\lambda^{n+1}\). Folglich ist
\[\frac{u^{k}}{\Pi(k)}\equiv\frac{v^{k}}{\Pi(k)}, \Mo{\lambda^{n+1}}.\]
Da also alle Glieder der Entwicklung von \(x\) einzeln denen der Entwicklung \NFolio{K40}{138}von \(y\) congruent sind, so ist nothwendig \(x\equiv y, \Mo{\lambda^{n+1}}\), d. h.
\[\frac{f(\alpha)-f(1)}{f(1)}\equiv\frac{\varphi(\alpha)-\varphi(1)}{\varphi(1)}, \Mo{\lambda^{n+1}};\]
und da ferner nach der Voraussetzung auch \(f(1)\equiv\varphi(1)\) ist, so ist
\[f(\alpha)\equiv\varphi(\alpha), \Mo{\lambda^{n+1}};\]
was zu beweisen war.

Um den Gebrauch der hier entwickelten Methode an einem Beispiele zu zeigen, wende ich sie zur Lösung folgender in der Theorie der complexen Zahlen sehr wichtigen Aufgabe an.

\Sp{Aufgabe}. Eine gegebene \emph{complexe} Zahl durch Multiplication mit Einheiten in eine solche Form zu bringen, daß sie, mit ihrer reciproken multiplicirt, ein Product giebt, welches einer \emph{nichtcomplexen} ganzen Zahl congruent ist, für den \(\Mo{\lambda}\).

Die Aufgabe ist, wie sich ergeben wird, immer lösbar, außer wenn \(\lambda\) eine von den Ausnahmezahlen ist, d. h. wenn \(\lambda\) in einer der ersten \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli}schen Zahlen als Factor des Zählers vorkommt. Ich wende zur Lösung der Aufgabe wieder die Einheiten von der Form
\[E_n(\alpha)=e(\alpha).e(\alpha^{\gamma})^{\gamma^{-2n}}.e(\alpha^{\gamma^{2}})^{\gamma^{-4n}}\ldots e(\alpha^{\gamma^{\mu-1}})^{\gamma^{-2(\mu-1)n}}\]
an; nemlich diejenigen, für welche die Indices sich am einfachsten darstellten.

Durch Anwendung der Logarithmen erhält man
\[l\left(\frac{E_n(\alpha)}{E(1)}\Sic{477}\right)\equiv l\left(\frac{e(\alpha)}{e(1)}\right)+\gamma^{-2n}l\left(\frac{e(\alpha^{\gamma})}{e(1)}\right)+\cdots\Sic{478} \gamma^{-2(\mu-1)n}l\left(\frac{e(\alpha^{\gamma^{\mu-1}})}{e(1)}\right),\]
oder, durch Anwendung des Summenzeichens:
\[l\left(\frac{E_n(\alpha)}{F_n(1)}\Sic{479}\right)\equiv\sum\limits_{0}^{\mu-1}{}_{h}\gamma^{-2hn}l\left(\frac{e(\alpha^{\gamma^{h}})}{e(1)}\right), \Mo{\lambda}.\]
Giebt man dem \(h\) weiter die Werthe \(h=\mu\), \(\mu+1\), \(\mu+2\), \(\ldots\) \(\lambda-2\), so kehren dieselben Glieder wieder, für den \(\Mo{\lambda}\). Wenn daher die Summe für alle Werthe \(h=0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\) genommen wird, so verdoppelt sie sich und man erhält
\[2l\left(\frac{E_n(\alpha)}{F_n(1)}\Sic{480}\right)\equiv\sum\gamma^{-2hn}l\left(\frac{e(\alpha^{\gamma^{h}})}{e(1)}\right), \Mo{\lambda}.\]
Setzt man nun in der einen der für den \(\Mo{\lambda}\) in diesem Paragraphen gegebenen allgemeinen Formeln \(\varphi(\alpha)=e(\alpha)\), so ergiebt sich
\[2l\left(\frac{E_n(\alpha)}{E_n(1)}\right)\equiv\frac{d_0^{2n} l e(e^{v})}{dv^{2n}}X_{2n}(\alpha), \Mo{\lambda}.\] \NFolio{K40}{139}Nun ist
\[e(\alpha)=\pm\frac{\alpha^{\frac{1}{2}(1-\gamma)}(1-\alpha^{\gamma})}{1-\alpha},\]
also
\[e(e^{v})=\pm\frac{e^{\frac{1}{2}v(1-\gamma)}1-e^{\gamma v})}{1-e^{v}}\Sic{481}=\pm\frac{e^{\frac{1}{2}\gamma v}-e^{-\frac{1}{2}\gamma v}}{e^{\frac{1}{2}v}-e^{-\frac{1}{2}v}}.\]

Die nach Potenzen von \(v\) geordnete Reihen-Entwicklung des Logarithmen dieser Größe ist bekanntlich
\[l e(e^{v})=l\gamma+\frac{(\gamma^{2}-1)B_1v^{2}}{1.2.2}-\frac{(\gamma^{4}-1)B_2v^{4}}{1.2.3.4.4}+\cdots,\]
wo \(B_1\), \(B_2\), u. s. w. die \Name{Bernoulli}schen Zahlen sind. Hieraus erhält man unmittelbar den \(2n\)ten Differentialquotienten für den Werth \(v=0\), nämlich
\[\frac{d_0^{2n} l e(e^{v})}{dv^{2n}}=(-1)^{n+1}\frac{(\gamma^{2n}-1)B_n}{2n},\]
also
\[l\left(\frac{E_n(\alpha)}{E_n(1)}\right)\equiv(-1)^{n+1}\frac{(\gamma^{2n}-1)B_n}{4n}X_{2n}(\alpha), \Mon{\lambda}.\]

Es sei nun \(F(\alpha)\) eine beliebige, nicht durch \(1-\alpha\) theilbare complexe Zahl, welche auch so angenommen werden soll, daß \(F(\alpha)-F(1)\) durch \((1-\alpha)^{2}\) theilbar ist, in welche Form sich jede solche complexe Zahl durch Multiplication mit einer passenden einfachen Einheit \(\alpha^{k}\) bringen läßt: so hat man für den Logarithmen derselben folgende Entwicklung:
\[-l\left(\frac{F(\alpha)}{F(1)}\right)\equiv\frac{d_0 l F(e^{v})}{dv}X_1(\alpha)+\frac{d_0^{2} l F(e^{v})}{dv^{2}}X_2(\alpha)\cdots\Sic{482}\frac{d_0^{\lambda-2} l F(e^{v})}{dv^{\lambda-2}}X_{\lambda-2}(\alpha), \Mo{\lambda}.\]

Nun möge die Zahl \(M_n\) durch folgende Congruenz bestimmt werden:
\[\frac{(-1)^{n+1}(\gamma^{2n}-1)B_n}{4n}M_n\equiv\frac{d_0^{2n} l F(e^{v})}{dv^{2n}}, \Mo{\lambda}.\]
Der Werth von \(M_n\) wird durch diese Congruenz immer vollständig bestimmt sein, wenn nicht etwa der Coëfficient des \(M_n\) in derselben durch \(\lambda\) theilbar ist. Hat \(n\) nur einen der Werthe \(1\), \(2\), \(3\), \(\ldots\) \(\mu-1\), so ist \(\gamma^{2n}-1\) niemals durch \(\lambda\) theilbar. Es kommt also nur darauf an, daß die \Name{Bernoulli}sche Zahl \(B_n\) für einen der Werthe \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\) nicht durch \(\lambda\) theilbar sei. Ich setze deshalb voraus, daß \(\lambda\) nicht eine von diesen Ausnahmezahlen sei, welche auch schon bei mehreren der vorhergehenden Untersuchungen ausgeschlossen werden mußten, und für welche im Allgemeinen die vorliegende Aufgabe immer unlösbar ist. Verbindet man die für \(M_n\) aufgestellte Congruenz mit dem gefundenen Ausdrucke des Logarithmus der Einheit \(E_n(\alpha)\), so erhält \NFolio{K40}{140}man
\[M_nl\left(\frac{E_n(\alpha)}{E_n(1)}\right)\equiv\frac{d_0^{2n} l F(e^{v})}{dv^{2n}}\cdot X_{2n}(\alpha), \Mo{\lambda},\]
und wenn man in der Entwicklung des \(-l\left(\frac{F(\alpha)}{F(1)}\right)\) alle Glieder mit geradem Stellenzeiger durch die für \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\) in dieser Congruenz gegebenen Ausdrücke ersetzt, so ergiebt sich:
\[\begin{aligned}-l\left(\frac{F(\alpha)}{F(1)}\right)\equiv{}&M_1l\left(\frac{E_1(\alpha)}{E_1(1)}\right)+M_2l\left(\frac{E_2(\alpha)}{E_2(1)}\right)+\cdots+M_{\mu-1}l\left(\frac{E_{\mu-1}(\alpha)}{E_{\mu-1}(1)}\right)\\ &+\frac{d_0 l F(e^{v})}{dv}X_1(\alpha)+\frac{d_0^{3} l F(e^{v})}{dv^{3}}X_3(\alpha)+\cdots+\frac{d_0^{\lambda-2} l F(e^{v})}{dv^{\lambda-2}}X_{\lambda-2}(\alpha).\end{aligned}\]

Es sei nun
\[F(\alpha).E_1(\alpha)^{M_1}.E_2(\alpha)^{M_2}\ldots E_{\mu-1}(\alpha)^{M_{\mu-1}}=F_1(\alpha),\]
so ist vermöge dieser Congruenz:
\[-l\left(\frac{F_1(\alpha)}{F_1(1)}\right)\equiv\frac{d_0 l F(e^{v})}{dv}X_1(\alpha)+\frac{d_0^{3} l F(e^{v})}{dv^{3}}X_3(\alpha)\Sic{483}\cdots+\frac{d_0^{\lambda-2} l F(e^{v})}{dv^{\lambda-3}}\Sic{484}X_{\lambda-2}(\alpha),\]
für den \(\Mo{\lambda}\). Verwandelt man \(\alpha\) in \(\alpha^{-1}\), so wird für alle ungeraden Werthe von \(k\):
\[X_k(\alpha^{-1})\equiv-X_k(\alpha).\]
Durch diese Änderung wird also lediglich das Vorzeichen von \(l\left(\frac{F_1(\alpha)}{F_1(1)}\right)\) umgekehrt, und man erhält
\[l\left(\frac{F_1(\alpha)}{F_1(1)}\right)\equiv-l\left(\frac{F_1(\alpha^{-1})}{F_1(1)}\right)\text{ oder }l\left(\frac{F_1(\alpha)F_1(\alpha^{-1})}{F_1(1)F_1(1)}\right)\equiv 0,\]
und hieraus folgt endlich
\[F_1(\alpha)F_1(\alpha^{-1})\equiv F\Sic{485}(1)^{2}, \Mo{\lambda}.\]
Die complexe Zahl
\[F_1(\alpha)=F(\alpha).E_1(\alpha)^{M_1}.E_2(\alpha)^{M_2}\ldots E_{\mu-1}(\alpha)^{M_{\mu-1}},\]
in welcher die Exponenten der Einheiten durch die Congruenz
\[\frac{(-1)^{n+1}(\gamma^{2n}-1)B_n}{4n}M_n\equiv\frac{d_0^{2n} l F(e^{v})}{dv^{2n}}, \Mo{\lambda}\]
bestimmt sind, ist also eine solche, welche der vorgelegten Aufgabe genügt.

Ich füge noch die Bemerkung hinzu, daß in der logarithmischen Entwicklung einer beliebigen complexen Zahl
\[-l\left(\frac{F(\alpha)}{F(1)}\right)\equiv\frac{d_0 l F(e^{v})}{dv}X_1(\alpha)+\frac{d_0^{2} l F(e^{v})}{dv^{2}}X_2(\alpha)+\cdots+\frac{d_0^{\lambda-2} l F(e^{v})}{dv^{\lambda-2}}X_{\lambda-2}(\alpha), \Mo{\lambda}\]
die Glieder von ungeraden Stellenzeigern von den complexen Einheiten in der \NFolio{K40}{141}complexen Zahl \(F(\alpha)\) ganz unabhängig sind, d. h., daß sie ungeändert bleiben, wenn man \(F(\alpha)\) in \(F(\alpha).\varepsilon(\alpha)\) verwandelt, wo \(\varepsilon(\alpha)\) eine beliebige Einheit bezeichnet. Nur das erste Glied ist von der einfachen Einheit \(\alpha^{k}\) abhängig, mit welcher \(F(\alpha)\) multiplicirt sein kann; es ist congruent Null, wenn \(F(\alpha)\) der Bedingung genügt, daß \(F(\alpha)-F(1)\) durch \((1-\alpha)^{2}\) theilbar ist:

\Head{\SecMark{17-s5}{§ 5. Lösung einer Aufgabe, betreffend die allgemeinen Reciprocitätsgesetze}§. 5.\NL Lösung einer Aufgabe, betreffend die allgemeinen Reciprocitätsgesetze.}
In den Monatsberichten der Königlichen Akademie der Wissenschaften zu Berlin vom Mai 1851\Sic{486} habe ich zuerst das allgemeine Reciprocitätsgesetz für complexe Primzahlen veröffentlicht, welches ich bereits einige Jahre früher gefunden und in einem Schreiben vom 20ten Januar 1848 Herrn \Name{Lejeune-Dirichlet} und durch diesen \Name{Jacobi} mitgetheilt hatte. Dieses Gesetz, welches ich durch gewisse, so zu sagen metaphysische Schlüsse fand und nachher durch ziemlich umfangreich berechnete Tabellen verificirte, stützt sich auf die am Schlusse des vorhergehenden Paragraphen gelösete Aufgabe: eine \emph{complexe} Zahl durch Multiplication mit passenden Einheiten auf eine solche Form zu bringen, daß sie, mit ihrer reciproken multiplicirt, ein Product giebt, welches, für den \(\Mo{\lambda}\), einer \emph{nichtcomplexen} ganzen Zahl congruent ist. Wenn eine complexe Zahl durch Multiplication mit Einheiten in dieser Art zubereitet ist, und sie außerdem auch der Bedingung genügt, daß sie für den \(\Mo{(1-\alpha)^{\lambda}}\Sic{487}\) einer nichtcomplexen ganzen Zahl congruent ist, so nenne ich die complexe Zahl eine \emph{primäre}, oder eine complexe Zahl in der \emph{primären Form}. Die primäre Form der complexen Zahl \(\varphi(\alpha)\) wird also durch folgende zwei Congruenzen definirt:
\[\begin{aligned}\varphi(\alpha)\varphi(\alpha^{-1})&\equiv\varphi(1)^{2}, \Mo{\lambda},\\ \varphi(\alpha)&\equiv\varphi(1), \Mo{(1-\alpha)^{2}},\end{aligned}\]
und es kann jede gegebene (nicht durch \(1-\alpha\) theilbare) complexe Zahl durch Multiplication mit passenden Einheiten auf diese primäre Form gebracht werden, wenn \(\lambda\) nicht eine von den Ausnahmezahlen ist, welche in einer der ersten \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli}schen Zahlen als Factoren enthalten sind. Das von mir gefundene allgemeine Reciprocitätsgesetz, auf diese Definition der primären Form der complexen Zahlen sich stützend, lautet nun einfach folgendermaaßen:

Wenn die beiden complexen Primzahlen \(f_1(\alpha)\) und \(\varphi_1(\alpha)\) in der primären Form genommen werden, oder, falls sie ideal sind, wenn die zu \emph{wirklichen} complexen Zahlen werdenden Potenzen derselben in der primären \NFolio{K40}{142}Form genommen werden: so ist
\[\left(\frac{f_1(\alpha)}{\varphi_1(\alpha)}\right)=\left(\frac{\varphi_1(\alpha)}{f_1(\alpha)}\right).\]

Sowohl wegen der am Anfange dieser Abhandlung gegebenen Definition des Symbols \(\left(\frac{f_1(\alpha)}{\varphi_1(\alpha)}\right)\), als auch wegen der Forderung, daß \(f_1(\alpha)\) und \(\varphi_1(\alpha)\) complexe Zahlen von der primären Form sein sollen, erstreckt sich dieses Gesetz nicht auf die Ausnahmefälle, wo \(\lambda\) ein Factor einer der ersten \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli}schen Zahlen ist.

Einen strengen und allgemeinen Beweis des Gesetzes habe ich bisher noch nicht gefunden, da die neuen Hülfsmittel, welche ich zu diesem Zwecke aufgesucht habe und welche ich ein anderesmal zu veröffentlichen gedenke, nur für den Beweis einiger besondern, bisher noch nirgend bewiesenen Fälle ausgereicht haben, (z. B. für den Fall, daß \(f_1(\alpha)\) und \(\varphi_1(\alpha)\) conjugirte complexe Zahlen sind, oder \(\varphi_1(\alpha)=f_1(\alpha^{k})\) ist). Wenn gleich daher die allgemeine Gültigkeit dieses einfachen Reciprocitätsgesetzes noch problematisch ist, bis ein strenger Beweis davon gefunden sein wird, so ist doch so viel klar, daß die von mir definirte \emph{primäre} Form der complexen Zahlen, für welche wenigstens in vielen Fällen die Reciprocitätsgesetze sich am einfachsten darstellen, für dieselben eine besondere Bedeutung hat. Es wird deshalb nicht uninteressant sein, eine Vergleichung des Reciprocitätsgesetzes für die \emph{primären complexen} Primzahlen mit dem Reciprocitätsgesetze für diejenigen \emph{complexen} Primzahlen aufzustellen, welche den Bedingungen primärer Zahlen nicht unterworfen sind. Um sogleich vollkommen präcis auszusprechen, um was es sich hier handeln soll, fasse ich es in die folgende

\Sp{Aufgabe}. Wenn das Reciprocitätsgesetz für zwei complexe Primzahlen, für die primäre Form derselben als gegeben angenommen wird: daraus das Reciprocitätsgesetz für die complexen Primzahlen abzuleiten, welche der Bedingung, primär zu sein, nicht unterliegen.

Es seien \(f(\alpha)\) und \(\varphi(\alpha)\) zwei beliebige complexe Primzahlen, von welchen ich der Einfachheit wegen nur das Eine voraussetze, daß sie durch Multiplication mit einer passenden Potenz der einfachen Einheit \(\alpha\) so zubebereitet\Sic{488} sind, daß sie den Bedingungen
\[f(\alpha)\equiv f(1)\text{ und }\varphi(\alpha)\equiv\varphi(1), \Mo{(1-\alpha)^{2}}\]
genügen. Es seien ferner \(f_1(\alpha)\) und \(\varphi_1(\alpha)\) dieselben complexen Primzahlen in der \emph{primären} Form, also gereinigt von den in den Zahlen \(f(\alpha)\) und \(\varphi(\alpha)\) \NFolio{K40}{143}beliebig vorkommenden complexen Einheiten, so hat man, wie im vorigen Paragraphen gezeigt worden:
\[f(\alpha) E_1(\alpha)^{M_1} . E_2(\alpha)^{M_2} \ldots E_{\mu-1}(\alpha)^{M_{\mu-1}} = f_1(\alpha),\]
wo die Exponenten \(M_1\), \(M_2\), \(\ldots\) \(M_{\mu-1}\) durch die Congruenz
\[\frac{(-1)^{n+1}(\gamma^{2n}-1)B_n}{4n} M_n \equiv \frac{d_0^{2n} l f(e^{v})}{dv^{2n}}, \Mo{\lambda}\]
bestimmt sind. Eben so hat man auch
\[\varphi(\alpha) E_1(\alpha)^{N_1} . E_2(\alpha)^{N_2} \ldots E_{\mu-1}(\alpha)^{N_{\mu-1}} = \varphi_1(\alpha),\]
wo die Exponenten \(N_1\), \(N_2\), \(\ldots\) \(N_{\mu-1}\) durch die Congruenz
\[\frac{(-1)^{n+1}(\gamma^{2n}-1)B_n}{4n} N_n \equiv \frac{d_0^{2n} l \varphi(e^{v})}{dv^{2n}}, \Mo{\lambda}\]
bestimmt werden. Es soll nun das Zeichen des Index Ind. auf den Mod. \(f(\alpha)\), oder, was Dasselbe ist \(f_1(\alpha)\), und das Zeichen ind. auf den Mod. \(\varphi(\alpha)\) oder \(\varphi_1(\alpha)\) sich beziehen, so daß, wenn \(F(\alpha)\) eine beliebige complexe Zahl bezeichnet:
\[\begin{aligned} F(\alpha)^{\frac{N f(\alpha)-1}{\lambda}} &\equiv \alpha^{\operatorname{Ind.} F(\alpha)}, \Mo{f(\alpha)},\\ F(\alpha)^{\frac{N \varphi(\alpha)-1}{\lambda}} &\equiv \alpha^{\operatorname{ind.} F(\alpha)}, \Mo{\varphi(\alpha)} \text{ ist.} \end{aligned}\]

Nimmt man nun auf beiden Seiten der Gleichung, welche \(f_1(\alpha)\) durch \(f(\alpha)\) ausdrückt, die Indices in Beziehung auf den Modul \(\varphi(\alpha)\), so erhält man
\[\operatorname{ind.} f(\alpha) + M_1 \operatorname{ind.} E_1(\alpha) + M_2 \operatorname{ind.} E_2(\alpha) + \cdots + M_{\mu-1} \operatorname{ind.} E_{\mu-1}(\alpha) \equiv \operatorname{ind.} f_1(\alpha)\]
für den Mod. \(\lambda\). Eben so, wenn man auf beiden Seiten der Gleichung, welche \(\varphi_1(\alpha)\) durch \(\varphi(\alpha)\) ausdrückt, die Indices in Beziehung auf den Mod. \(f(\alpha)\) nimmt:
\[\operatorname{Ind.} \varphi(\alpha) + N_1 \operatorname{Ind.} E_1(\alpha) + N_2 \operatorname{Ind.} E_2(\alpha) + \cdots + N_{\mu-1} \operatorname{Ind.} E_{\mu-1}(\alpha) \equiv \operatorname{Ind.} \varphi_1(\alpha).\]

Ich wende jetzt die in dem ersten und dritten Paragraphen der gegenwärtigen Abhandlung gefundenen Ausdrücke der Indices der Einheiten \(E_n(\alpha)\) an; und zwar diejenigen, welche nur die complexe Primzahl selbst enthalten, auf die der Index sich bezieht, welche auch in allen Fällen, es mag der Modul eine zum Exponenten Eins oder zu einem andern Exponenten gehörende complexe Primzahl sein, dieselben sind, nämlich:
\[\begin{aligned} \operatorname{Ind.} E_n(\alpha) &\equiv \frac{(-1)^{n}(\gamma^{2n}-1)B_n}{4n} \cdot \frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}},\\ \operatorname{ind.} E_n(\alpha) &\equiv \frac{(-1)^{n}(\gamma^{2n}-1)B_n}{4n} \cdot \frac{d_0^{\lambda-2n} l \varphi(e^{v})}{dv^{\lambda-2n}}, \end{aligned} \ldots \Mo{\lambda}.\]
Diese Ausdrücke, verbunden mit den Congruenzen, welche \(M_n\) und \(N_n\) bestimmen, \NFolio{K40}{144}geben
\[\begin{aligned} M_n \operatorname{ind.} E_n(\alpha) &\equiv -\frac{d_0^{2n} l f(e^{v})}{dv^{2n}} \cdot \frac{d_0^{\lambda-2n} l \varphi(e^{v})}{dv^{\lambda-2n}},\\ N_n \operatorname{Ind.} E_n(\alpha) &\equiv -\frac{d_0^{2n} l \varphi(e^{v})}{dv^{2n}} \cdot \frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}, \end{aligned} \ldots \Mo{\lambda}.\]
Vermöge dieser Ausdrücke verwandeln sich die obigen Congruenzen in folgende:
\[\begin{aligned} \operatorname{ind.} f(\alpha) &\equiv \operatorname{ind.} f_1(\alpha) + \sum\limits_{1}^{\mu-1}{}_{n} \frac{d_0^{2n} l f(e^{v})}{dv^{2n}} \cdot \frac{d_0^{\lambda-2n} l \varphi(e^{v})}{dv^{\lambda-2n}},\\ \operatorname{Ind.} \varphi(\alpha) &\equiv \operatorname{Ind.} \varphi_1(\alpha) + \sum\limits_{1}^{\mu-1}{}_{n} \frac{d_0^{2n} l \varphi(e^{v})}{dv^{2n}} \cdot \frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}, \end{aligned} \ldots \Mo{\lambda}.\]
Nimmt man die Glieder der in der zweiten dieser Congruenzen vorkommenden Summe in umgekehrter Ordnung, so läßt sich dieselbe auch folgendermaaßen darstellen:
\[\operatorname{Ind.} \varphi(\alpha) \equiv \operatorname{Ind.} \varphi_1(\alpha) + \sum\limits_{1}^{\mu-1}{}_{n} \frac{d_0^{2n+1} l f(e^{v})}{dv^{2n+1}} \cdot \frac{d_0^{\lambda-2n-1} l \varphi(e^{v})}{dv^{\lambda-2n-1}}.\]
Subtrahirt man dieselbe von der ersten, so erhält man
\[\operatorname{ind.} f(\alpha) - \operatorname{Ind.} \varphi(\alpha) \equiv \operatorname{ind.} f_1(\alpha) - \operatorname{Ind.} \varphi_1(\alpha) + \sum,\]
wo der einfache Buchstabe \(\sum\) als abgekürztes Zeichen für die Reihe
\[\sum = \sum\limits_{2}^{\lambda-2}{}_{h} (-1)^{h} \frac{d_0^{h} l f(e^{v})}{dv^{h}} \cdot \frac{d_0^{\lambda-h} l \varphi(e^{v})}{dv^{\lambda-1}}\Sic{489}\]
gesetzt ist.

Diese Congruenz enthält die vollständige Lösung der gestellten Aufgabe. Wendet man die dem \Name{Legendre}schen Zeichen für die quadratischen Reste analogen Zeichen für die höheren Potenzreste an, welche mit den Zeichen ind. und Ind. so zusammenhangen, daß
\[\left(\frac{F(\alpha)}{\varphi(\alpha)}\right) = \alpha^{\operatorname{ind.} F(\alpha)}, \quad \left(\frac{F(\alpha)}{f(\alpha)}\right) = \alpha^{\operatorname{Ind.} F(\alpha)},\]
so nimmt das gefundene Resultat folgende Form an:
\[\frac{\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)}{\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)} = \frac{\left(\frac{f_1(\alpha)}{\varphi_1(\alpha)}\right)}{\left(\frac{\varphi_1(\alpha)}{f_1(\alpha)}\right)} \cdot \alpha^{\sum}.\]
Der Ausdruck des \(\sum\), welcher entwickelt folgendermaaßen geschrieben wird:
\[\begin{aligned} \sum = \frac{d_0^{2} l f(e^{v})}{dv^{2}} \cdot \frac{d_0^{\lambda-2} l \varphi(e^{v})}{dv^{\lambda-2}} - \frac{d_0^{3} l f(e^{v})}{dv^{3}} \cdot \frac{d_0^{\lambda-3} l \varphi(e^{v})}{dv^{\lambda-3}} + \cdots\\ \cdots - \frac{d_0^{\lambda-2} l f(e^{v})}{dv^{\lambda-2}} \cdot \frac{d_0^{2} l \varphi(e^{v})}{dv^{2}}, \end{aligned}\] \NFolio{K40}{145}enthält, da die complexen Zahlen \(f(\alpha)\) und \(\varphi(\alpha)\) als gegeben betrachtet werden, nur gegebene Größen, und wenn nun auch das Reciprocitätsgesetz für die primären complexen Zahlen \(f_1(\alpha)\) und \(\varphi_1(\alpha)\) als gegeben angenommen wird, d. h., wenn das Verhältniß \(\left(\frac{f_1(\alpha)}{\varphi_1(\alpha)}\right) : \left(\frac{\varphi_1(\alpha)}{f_1(\alpha)}\right)\) bekannt ist: so ist vermöge dieser Gleichung auch das Reciprocitäts-Verhältniß \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right) : \left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\) der complexen Primzahlen \(f(\alpha)\) und \(\varphi(\alpha)\) gegeben.

Angenommen, daß das von mir gefundene, oben aufgestellte Reciprocitätsgesetz, nach welchem
\[\left(\frac{f_1(\alpha)}{\varphi_1(\alpha)}\right) = \left(\frac{\varphi_1(\alpha)}{f_1(\alpha)}\right)\]
sein soll, richtig sei, so hat man für die nichtprimären complexen Primzahlen \(f(\alpha)\) und \(\varphi(\alpha)\), welche nur der einen Bedingung genügen müssen, daß \(f(\alpha)-f(1)\equiv 0\) und \(\varphi(\alpha)-\varphi(1)\equiv 0\) ist, nach dem Mod. \((1-\alpha)^{2}\), das Reciprocitätsgesetz:
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right) = \left(\frac{\varphi(\alpha)}{f(\alpha)}\right) \cdot \alpha^{\sum}.\]
Mit dem Reciprocitätsgesetze für die \emph{primären complexen} Primzahlen ist also zugleich auch das Reciprocitätsgesetz für beliebige \emph{nichtprimäre complexe} Primzahlen gegeben.

In der schon oben erwähnten Abhandlung (im 39ten Bande S. 351 dieses Journals) hat Herr \Name{Eisenstein} eine, zwar auf einer unbewiesenen Voraussetzung beruhende, jedoch sehr sinnreiche Methode entwickelt, um diejenige Potenz von \(\alpha\) zu finden, welche dem Verhältnisse \(\left(\frac{A}{B}\right) : \left(\frac{B}{A}\right)\) gleich ist, wenn \(A\) und \(B\) complexe Zahlen sind. Der Ausdruck dieser mit dem Namen \emph{Umkehrungsfactor} bezeichneten Potenz von \(\alpha\), welchen er daselbst giebt, würde, wie es mir scheint, gehörig entwickelt und vereinfacht, sich auf dieselbe Form bringen lassen, wie der in der hier gegebenen Reciprocitätsgleichung enthaltene Ausdruck des Umkehrungsfactors \(\alpha^{\sum}\), in welchem \(\sum\) durch die Differentialquotienten der Logarithmen der complexen Zahlen \(f(\alpha)\) und \(\varphi(\alpha)\), für \(\alpha = e^{v}\), gegeben ist. Wenn wirklich, wie ich vermuthe, dieses Resultat der erwähnten Abhandlung mit dem hier aufgestellten übereinstimmt, so hätte Herr \Name{Eisenstein} aus denselben\Sic{490} auch das von mir gefundene einfache Reciprocitätsgesetz für die primären complexen Primzahlen finden können; denn dieses \NFolio{K40}{146}ist eben so eine Folge von jenem, als jenes eine Folge von diesem ist. Dies ist ihm aber nicht gelungen, obgleich er wirklich (S. 361) den Versuch macht, nach seiner Methode ein Reciprocitätsgesetz von der einfachsten Form \(\left(\frac{A}{B}\right) = \left(\frac{B}{A}\right)\) durch passende Bestimmung der Einheiten in complexen Zahlen \(A\) und \(B\) zu erlangen; denn die Bedingungen, welche er dafür aufstellt, lassen sich, wie leicht zu zeigen, im Allgemeinen nicht erfüllen.

Breslau, den 30ten November 1851.

\ShortRule
\Center{Berichtigungen.}
\noindent S. \Go{or-f-K40-103}{103} Z. 17 v. u. bis S. \Go{or-f-K40-104}{104} Z. 1 v. u. und S. \Go{or-f-K40-119}{119} Z. 4 v. u. bis S. \Go{or-f-K40-120}{120} Z. 6 v. u. l. ind. st. Ind.

\noindent S. \Go{or-f-K40-123}{123} Z. 9 v. o. l. \(D_i\) st. \(D^i\)

\selectlanguage{german}\frenchspacing
\UnitStart{18}{PAPER 18}{18. Irregularität von Determinanten (1853)}
\Source{\emph{Bericht über die zur Bekanntmachung geeigneten Verhandlungen der Königl. Preuß. Akademie der Wissenschaften zu Berlin} (1853), pp.~194--200}
\OurTitle{Über die Irregularität von Determinanten}
\NFolio{K40a}{194}Hr. \Name{Lejeune Dirichlet} theilte folgenden Auszug aus einem von Hrn. \Name{Kummer} in Breslau, Correspondenten der Akademie an ihn gerichteten Briefe mit.

Ich habe neulich im Verlaufe meiner zahlentheoretischen Untersuchungen den Schlüssel zu der sehr mysteriösen Irregularität der Determinanten gefunden, von welcher Gauß für die quadratischen Formen in den \emph{disqu. arith.} pag. 529 etc. einige Andeutungen giebt, und über welche er sich so ausdrückt: \emph{Hoc argumentum, quod ad arithmeticae sublimioris mysteria maxime recondita pertinere, disquisitionibusque difficillimis locum relinquere videtur, paucis tantum observationibus hic illustrare possumus.} Da ich glaube, daß dieses Problem auch für Dich von besonderem Interesse sein wird, so will ich Dir darüber eine kurze Mittheilung machen, deren Aufnahme in den Monatsbericht, wenn die Akademie dieselbe dazu für geeignet halten sollte, mir sehr erwünscht sein würde. Ich lege meiner Untersuchung nicht die quadratischen Formen zu Grunde, sondern die Normformen, oder nach meiner Anschauungsweise der Sache die verschiedenen Klassen idealer complexer Zahlen, welche aus \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildet sind. Die Primzahl \(\lambda\) hat hier die Rolle der Determinante, und sie ist eine regelmäßige Determinante, wenn es eine ideale Zahl giebt, durch deren verschiedene Potenzen alle Klassen idealer Zahlen repräsentirt werden, eine unregelmäßige aber, wenn es eine solche ideale Zahl nicht giebt. Ich bezeichne eine \NFolio{K40a}{195}ideale Zahl \(f(\alpha)\), deren \(d^{\text{te}}\) Potenz \(f(\alpha)^{d}\), aber keine niedere Potenz, eine wirkliche complexe Zahl ist, als eine zum Exponenten \(d\) gehörende. Den größten aller Exponenten, zu welchem ideale Zahlen gehören, bezeichne ich mit \(h\), die Anzahl aller Klassen mit \(H\), und nenne nach Gauß den Quotienten \(\frac{H}{h}\), welcher stets eine ganze Zahl ist, den Exponenten der Irregularität.

Es lassen sich nun zunächst aus dem Begriffe der Äquivalenz selbst, auf elementare Weise, folgende Sätze ohne Schwierigkeit beweisen:

1) Wenn es eine ideale Zahl giebt, die zum Exponenten \(d\) gehört, und eine andere, die zum Exponenten \(d'\) gehört, und wenn \(t\) die kleinste durch \(d\) und \(d'\) zugleich theilbare Zahl ist, so giebt es stets ideale Zahlen, welche zum Exponenten \(t\) gehören.

\noindent Hieraus folgten\Sic{491} unmittelbar folgende Sätze:

2) Der größte aller Exponenten \(h\), zu welchem ideale Zahlen gehören, ist ein Vielfaches eines jeden Exponenten, zu welchem ideale Zahlen gehören.

3) Der Exponent der Irregularität \(\frac{H}{h}\) enthält keine anderen Primfactoren in sich, als solche, welche auch in \(h\) enthalten sind.

4) Nur wenn die Klassenanzahl \(H\) irgend welche Primfactoren mehrmals enthält, kann die Determinante \(\lambda\) eine irreguläre sein, und nur die in \(H\) mehrfach enthaltenen Primfactoren können Primfactoren des Exponenten der Irregularität sein.

\noindent Diese Sätze, welche auch Gauß für die quadratischen Formen gegeben hat, gelten ganz allgemein für alle Systeme nichtäquivalenter idealer Zahlen, welche man nur bilden kann, auch wenn die complexen Zahlen nicht aus den Wurzeln der Gleichung \(\alpha^{\lambda} = 1\), sondern aus den Wurzeln irgend einer anderen algebraischen Gleichung gebildet werden. Um nun aber für die aus \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildeten complexen Zahlen diesen Gegenstand tiefer zu ergründen, mache ich von dem gefundenen Ausdrucke der Klassenanzahl für dieselben Gebrauch, \NFolio{K40a}{196}nämlich
\[H = \frac{P}{(2\lambda)^{\mu-1}} \cdot \frac{D}{\Delta},\]
wo \(\mu = \frac{\lambda-1}{2}\), \(P = \varphi(\beta)\varphi(\beta^{3})\varphi(\beta^{5}) \ldots \varphi(\beta^{\lambda-2})\),
\[\varphi(\beta) = 1 + \gamma_1\beta + \gamma_2\beta^{2} + \gamma_3\beta^{3} + \ldots + \gamma_{\lambda-2}\beta^{\lambda-2};\]
wo \(\beta\) eine primitive Wurzel der Gleichung \(\beta^{\lambda-1} = 1\), \(\gamma\) eine primitive Wurzel der Congruenz \(\gamma^{\lambda-1} \equiv 1, \Mo{\lambda}\), und \(\gamma_{\varkappa}\) der kleinste positive Rest ist, welchen \(\gamma^{\varkappa}\) giebt, für den Modul \(\lambda\), ferner \(D\) die Determinante des Systems der Logarithmen der Kreistheilungs-Einheiten, \(\Delta\) die entsprechende Determinante für das System der Fundamental-Einheiten. Die beiden Factoren, aus welchen die Klassenzahl \(H\) besteht, sind, wie ich schon früher bemerkt habe, für sich ganze Zahlen, und haben auch einzeln jeder seine besondere Bedeutung als Klassenzahlen. Es ist nämlich der zweite Factor \(\frac{D}{\Delta}\) für sich gleich der Anzahl der Klassen, der aus den zweigliedrigen Perioden \(\alpha+\alpha^{-1}\), \(\alpha^{2}-\alpha^{-2}\Sic{492}\) etc. gebildeten idealen Zahlen, oder was dasselbe ist, derjenigen, deren reciproke (durch Verwandlung des \(\alpha\) in \(\alpha^{-1}\) entstehende) stets in derselben Klasse enthalten sind. Es ist ferner der erste Factor \(\frac{P}{(2\lambda)^{\mu-1}}\) für sich gleich der Anzahl derjenigen Klassen der idealen Zahlen, welche, mit ihren reciproken idealen Zahlen multiplicirt, wirkliche complexe Zahlen geben. Auf diese Klassenzahl, welche der erste Factor \(\frac{P}{(2\lambda)^{\mu-1}}\) repräsentirt, will ich hier meine Untersuchung beschränken.

Sei \(p\) eine Primzahl von der Form \(\nu\lambda+1\), \(x\) eine primitive Wurzel der Gleichung \(x^{p} = 1\), \(f(\alpha)\) ein idealer Primfactor des \(p\), \(g\) eine primitive Wurzel des \(p\) und
\[F(\alpha, x) = x + \alpha x^{g} + \alpha^{2} x^{g^{2}} + \ldots + \alpha^{p-2} x^{g^{p-2}},\]
so ist, wie ich früher bewiesen habe,
\[F(\alpha^{-1}, x)^{\lambda} = \pm f(\alpha) . f(\alpha^{\gamma})^{\gamma-1} . f(\alpha^{\gamma^{2}})^{\gamma-2}\Sic{493} \ldots f(\alpha^{\gamma^{\lambda-2}})^{\gamma_1};\]
also wenn die Logarithmen genommen werden, und \(\alpha\) in \(\alpha^{\gamma^{\varkappa}}\) verwandelt wird, so hat man, bei Anwendung des Summenzeichens \(\sum\),
\NFolio{K40a}{197}\[\lambda l F(\alpha^{-\gamma^{\varkappa}}, x) = \sum\limits_{0}^{\lambda-2}{}_{h} \gamma_{-h} l f(\alpha^{\gamma^{\varkappa+h}}).\]
Multiplicirt man diese Gleichung mit \(\beta^{(2m+1)\varkappa}\) und nimmt die Summe für \(\varkappa = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots \lambda-2\), so hat man
\[\lambda \sum\limits_{0}^{\lambda-2}{}_{\varkappa} \beta^{(2m+1)\varkappa} l F(a^{-\gamma^{\varkappa}}\Sic{494}, x) = \sum\limits_{0}^{\lambda-2}{}_{\varkappa} \sum\limits_{0}^{\lambda-2}{}_{h} \gamma_{-h} \beta^{(2m+1)\varkappa} l f(\alpha^{\gamma^{\varkappa+h}}).\]
Nimmt man auf der rechten Seite \(\varkappa-h\) statt \(\varkappa\), so zerfällt diese Doppelsumme in das Produkt zweier einfacher Summen, und man erhält
\[\lambda \sum\limits_{0}^{\lambda-2}{}_{\varkappa} \beta^{(2m+1)\varkappa} l F(\alpha^{-\gamma^{\varkappa}}, x) = \sum\limits_{0}^{\lambda-2}{}_{h} \gamma_{-h} \beta^{-(2m+1)h} . \sum\limits_{0}^{\lambda-2}{}_{\varkappa} \beta^{(2m+1)\varkappa} l f(\alpha^{\gamma^{\varkappa}}).\]

Es ist nun aber \(\sum\limits_{0}^{\lambda-2}{}_{h} \gamma_{-h} \beta^{-(2m+1)h}\) genau dieselbe Größe, welche in dem Ausdrucke des \(\frac{P}{(2\lambda)^{\mu-1}}\) vorkommt, und oben durch \(\varphi(\beta^{2m+1})\) bezeichnet worden ist, wird daher dieselbe Bezeichnung hier eingeführt, und durch \(\varphi(\beta^{2m+1})\) dividirt, so wird
\[\frac{\lambda \sum\limits_{0}^{\lambda-2}{}_{\varkappa} \beta^{(2m+1)\varkappa} l F(\alpha^{-\gamma^{\varkappa}}, x)}{\varphi(\beta^{2m+1})} = \sum\limits_{0}^{\lambda-2}{}_{\varkappa} \beta^{(2m+1)\varkappa} l f(\alpha^{\gamma^{\varkappa}}).\]
Nimmt man endlich auf beiden Seiten die Summe in Beziehung auf \(m = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots \mu-1\), so erhält man
\[\sum\limits_{0}^{\mu-1}{}_{m} \frac{\lambda}{\varphi(\beta^{2m+1})} . \sum\limits_{0}^{\lambda+2}\Sic{495}{}_{\varkappa} \beta^{(2m+1)\varkappa} l F(\alpha^{-\gamma^{\varkappa}}, x) = \mu l \left(\frac{f(\alpha)}{f(\alpha^{-1})}\right).\]
Ich mache jetzt Gebrauch von der \Sp{kleinsten-nichtcomplexen\Sic{496} ganzen Zahl, in welcher die complexen Zahlen \(\varphi(\beta)\), \(\varphi(\beta^{3})\), \(\varphi(\beta^{5}) \ldots \varphi(\beta^{\lambda-2})\) alle ohne Rest auf}gehen; dieselbe ist, wie leicht zu erkennen, stets ein Vielfaches von 2 und auch von \(\lambda\), und soll darum durch \(2\lambda Q\) bezeichnet werden. Vermöge der Eigenschaft der Zahl \(2\lambda Q\), daß sie durch jede complexe Zahl von der Form \(\varphi(\beta^{2m+1})\) ohne Rest theilbar ist, lassen sich alle Brüche von der Form \(\frac{\lambda}{\varphi(\beta^{2m+1})}\) in Brüche verwandeln, deren Nenner gleich \(2Q\) ist, und deren Zähler ganze complexe (\(\beta\) enthaltende) Zahlen sind. Denkt man sich, nach dem allen auf der linken Seite \NFolio{K40a}{198}der obigen Gleichung vorkommenden Brüchen der gemeinschaftliche Nenner \(2Q\) gegeben ist, die Summation in Beziehung auf \(m\) ausgeführt, so verschwindet \(\beta\) nothwendig aus dieser Gleichung, und man erhält eine Gleichung von der Form
\[\frac{\sum\limits_{0}^{\lambda-2}{}_{\varkappa} A_{\varkappa} l F(\alpha^{-\gamma^{\varkappa}}, x)}{2Q} = \mu l \left(\frac{f(\alpha)}{f(\alpha^{-1})}\right).\]
in welcher die Coëfficienten \(A_{\varkappa}\) ganze Zahlen sind. Multiplicirt man nun mit \(2Q\), und geht von den Logarithmen zu den Zahlen zurück, so erhält man
\[{\prod}_{\varkappa} F(\alpha^{-\gamma^{\varkappa}}\Sic{497})^{A_{\varkappa}} = \left(\frac{f(\alpha)}{f(\alpha^{-1})}\right)^{(\lambda-1)Q}.\]
Aus dem Producte auf der linken Seite dieser Gleichung verschwindet die Wurzel \(x\) nothwendig von selbst, dasselbe ist \Sp{eine wirkliche complexe Zahl, welche nur \(\alpha\) enthält.} Andererseits ist \(\frac{f(\alpha)}{f(\alpha^{-1})}\) eine ideale complexe Zahl, welche mit ihrer reciproken multiplicirt wirklich wird, und sie ist auch der Repräsentant aller derartigen idealen complexen Zahlen, obgleich sie sich nur auf ideale Primfactoren von der Form \(p = \nu\lambda+1\) bezieht, denn nach einem von mir in Crelle's Journal Bd. 35. pag. \Go{or-f-K27-357}{357} bewiesenen Satze bewirken die idealen Primfactoren der anderen lineären Formen angehörenden Primzahlen keine besonderen Klassen idealer Zahlen. Also:

Die \((\lambda-1)Q^{\text{te}}\) Potenz jeder idealen Zahl der Art, welche hier in Rede steht, ist eine wirkliche complexe Zahl.

\noindent Der Factor \(\lambda-1\) in diesem Exponenten fällt von selbst überall da weg, wo die Klassenzahl \(\frac{P}{(2\lambda)^{\mu-1}}\) zu \(\lambda-1\) relative Primzahl ist, in jedem Falle aber kann man statt desselben nur den größten gemeinschaftlichen Factor der Klassenzahl mit \(\lambda-1\) nehmen. Nennt man diesen \(c\), so ist, wie man hieraus erkennt, jede Determinante \(\lambda\) eine irreguläre, für welche \(cQ\) kleiner ist als die Klassenzahl. Die Anzahl aller Klassen idealer Zahlen ist, abgesehen von dem Divisor \((2\lambda)^{\mu-1}\) gleich dem \Sp{Producte} aller complexen Zahlen \(\varphi(\beta)\), \(\varphi(\beta^{3}) \ldots \varphi(\beta^{\lambda-2})\); \NFolio{K40a}{199}derjenige Exponent aber, welcher hinreicht, um alle idealen Zahlen zu wirklichen zu machen, enthält außer dem \(c\) nur \Sp{diejenige ganze Zahl, in welcher dieselben complexen Zahlen alle ohne Rest aufgehen}, und weil im allgemeinen die kleinste Zahl, in welcher eine Anzahl gegebener Zahlen ohne Rest theilbar sind\Sic{498}, kleiner ist, als das Produkt aller dieser Zahlen, so sieht man hieraus, daß die Irregularität der Determinanten, für die hier in Rede stehenden complexen Zahlen, die Regel bilden muß, und daß dagegen die regulären Determinanten nur die Ausnahmen bilden. Wenn dies auch für eine gewisse Anzahl kleiner Determinanten, welche als Beispiele berechnet werden können, sich nicht zu bestätigen scheint, so folgt doch aus dem, was ich hier bewiesen habe, unwiderleglich, daß die Irregularität für größere Determinanten immer häufiger werden muß, eine Bemerkung, welche auch Gauß für die Determinanten quadratischer Formen von negativer Determinante an seinen sehr weit fortgesetzten Tafeln berechneter Klassenanzahlen auf dem Wege der Induction gemacht hat.

Für die Primzahlen \(\lambda\) innerhalb des ersten Hundert habe ich nicht ohne große Mühe die Klassenzahlen berechnet und in Liouvilles Journal veröffentlicht. Unter diesen sind nur die Determinanten 29, 31, 41 und 71, welche irregulär sein können, da ihre Klassenanzahlen mehrfache Factoren enthalten. Diese habe ich nach der hier gegebenen Methode geprüft und habe nach derselben streng bewiesen, daß die Determinante 29, deren Klassenzahl gleich 8 ist, eine irreguläre Determinante ist, mit dem Exponenten der Irregularität 4, so daß schon das Quadrat jeder aus \(29^{\text{ten}}\) Wurzeln der Einheit gebildeten idealen complexen Zahl zu einer wirklichen wird. Die Determinante 31 dagegen, deren Klassenanzahl gleich 9 ist, ist eine reguläre, oder es giebt immer für dieselbe ideale Zahlen, deren neunte Potenz, aber keine niedere wirklich ist. Die Determinante 41, deren Klassenzahl gleich 121, ist eine irreguläre, und der Exponent der Irregularität ist gleich 11. Endlich die Determinante 71, für welche die Klassenzahl gleich \(7.7.79241\) ist, (nicht \(7.7.29.3851\), wie wegen eines Versehens in Liouvilles Journal \NFolio{K40a}{200}sich findet) ist ohnerachtet des in dieser zweimal enthaltenen Factors 7 eine reguläre.

\selectlanguage{german}\frenchspacing
\UnitStart{19}{PAPER 19}{19. Ausdrücke aus complexen Einheiten (1855)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 50 (1855), no.~13, pp.~212--232}
\PaperTitle{Über eine besondere Art, aus complexen Einheiten gebildeter Ausdrücke.}
\NFolio{K42}{212}\Center{(Von Herrn Dr. \emph{F. F.\Sic{499} Kummer}, Professor an der Universität zu Breslau.)}
\Head{\SecMark{19-sI}{I}I.}
In einer Abhandlung im (44ten Bande S. \Go{or-f-K40-106}{106}) dieses Journals, über die Ergänzungssätze des allgemeinen Reciprocitätsgesetzes für Potenzreste, habe ich eine Verallgemeinerung der Theorie der \emph{Kreistheilung} gegeben, welche sich an die bekannten, von \Name{Jacobi} durch \(\psi(\alpha)\) bezeichneten complexen Zahlen der Kreistheilung anschließt, und welche zur Lösung des in der genannten Abhandlung behandelten Problems grade ausreicht. Eine wesentlich andere Verallgemeinerung der Theorie der Kreistheilung, welche ich vor längerer Zeit zu dem Zwecke ersann, sie als Mittel zu einem Beweise der allgemeinen Reciprocitätsgesetze zu benutzen, schließt sich an die bekannte \emph{Lagrangesche Resolvente der Kreistheilung} an; und wenn gleich sie den Erwartungen in Betreff der Reciprocitätsgesetze nicht vollständig entsprach, ist sie doch an sich bemerkenswerth, und verbreitet über manche schwierigen Puncte der allgemeinen Theorie der complexen Zahlen ein unerwartetes Licht; weshalb ich dieselbe in dem Folgenden kurz entwickeln will.

Die der \emph{Lagrangeschen Resolvente der Kreistheilung} analogen, aus complexen Einheiten gebildeten Ausdrücke, welche hier behandelt werden sollen, sind in folgender Form enthalten:
\[1 + \varepsilon(x) + \varepsilon(x)\varepsilon(x^{g}) + \varepsilon(x)\varepsilon(x^{g})\varepsilon(x^{g^{2}}) + \cdots + \varepsilon(x)\varepsilon(x^{g}) \ldots \varepsilon\left(x^{g^{p-3}}\right),\]
in welcher \(p\) eine \emph{Primzahl}, \(x\) eine \emph{imaginäre} Wurzel der Gleichung \(x^{p} = 1\), \(g\) eine \emph{primitive} Wurzel der Congruenz \(g^{p-1} \equiv 1, \Mo{p}\), und \(\varepsilon(x)\) eine \emph{complexe Einheit} bezeichnet, deren \emph{Norm}, in Beziehung auf die verschiedenen Werthe von \(x\) genommen, gleich \emph{Eins} sei. Damit die Untersuchung sogleich die nöthige Allgemeinheit bekomme, soll hier nicht vorausgesetzt werden, daß die in der complexen Einheit \(\varepsilon(x)\) enthaltenen Coëfficienten \emph{ganze} Zahlen sind; sie sollen vielmehr vorläufig ganz unbestimmt gelassen werden, \NFolio{K42}{213}können also auch selbst wieder irrational sein, jedoch immer nur so, daß
\[N\varepsilon(x) = \varepsilon(x)\varepsilon(x^{g})\varepsilon(x^{g^{2}}) \ldots \varepsilon\left(x^{g^{p-2}}\right) = 1\]
und \(\varepsilon(x)\) eine rationale Function in Beziehung auf \(x\) allein ist.

Da der oben aufgestellte Ausdruck durch die zu Grunde gelegte Einheit \(\varepsilon(x)\) vollständig bestimmt ist, soll er als Function dieser Einheit angesehen und durch \(P\varepsilon(x)\) bezeichnet werden, so daß
\[P\varepsilon(x) = 1 + \varepsilon(x) + \varepsilon(x)\varepsilon(x^{g}) + \cdots + \varepsilon(x)\varepsilon(x^{g}) \ldots \varepsilon\left(x^{g^{p-3}}\right)\]
ist. Die \(p-1\) Glieder, aus welchen dieser Ausdruck besteht, bilden eine vollständige Periode; denn wenn man sich dieselben nach dem herrschenden Gesetze weiter fortgesetzt vorstellt, so wird vermöge der Bedingung
\[N\varepsilon(x) = 1\]
das \(p^{\text{te}}\) Glied dem ersten gleich, das \(p+1^{\text{te}}\) Glied dem zweiten u. s. f. Hieraus folgt, daß wenn man in diesem Ausdrucke \(x\) in \(x^{g}\) verwandelt und sodann mit \(\varepsilon(x)\) multiplicirt, derselbe ganz ungeändert bleibt, da auf diese Weise nur das erste Glied in das zweite, das zweite in das dritte und so weiter, und das letzte in das erste übergeht. Man hat daher, als erste Grund-Eigenschaft dieser Ausdrücke:
\[\EqKey{or-eq-872-1}\varepsilon(x)P\varepsilon(x^{g}) = P\varepsilon(x); \tag{1.}\]
was, verallgemeinert, sogleich die folgende giebt:
\[\EqKey{or-eq-872-2}\varepsilon(x)\varepsilon(x^{g}) \ldots \varepsilon\left(x^{g^{h-1}}\right) P\varepsilon\left(x^{g^{h}}\right) = P\varepsilon(x). \tag{2.}\]

Bei der Verwandlung des \(x\) in \(x^{g^{h}}\) ändert sich also dieser Ausdruck nur in so weit, daß eine bestimmte complexe Einheit als Factor hinzutritt. Die Ausdrücke
\[P\varepsilon(x), P\varepsilon(x^{g}), P\varepsilon(x^{g^{2}}), \ldots P\varepsilon\left(x^{g^{p-2}}\right)\]
sind, wenn man von den dieselben begleitenden Einheiten absieht, alle als gleich zu erachten.

Setzt man in der Gleichung \Go{or-eq-872-2}{(2.)} nach einander \(h = 1, 2, 3 \ldots p-1\), und multiplicirt die so entstehenden Gleichungen mit einander, so ergiebt sich:
\[\varepsilon(x)^{p-1} . \varepsilon(x^{g})^{p-2} . \varepsilon(x^{g^{2}})^{p-3} \ldots \varepsilon\left(x^{g^{p-2}}\right)^{1} . NP\varepsilon(x) = (P\varepsilon(x))^{p-1}, \tag{3.}\]
woraus sogleich
\[NP\varepsilon(x) = \varepsilon(x^{g})^{1} \varepsilon(x^{g^{2}})^{2} \ldots \varepsilon\left(x^{g^{p-2}}\right)^{p-2} (P\varepsilon(x))^{p-1} \tag{4.}\]
folgt.

\NFolio{K42}{214}Es sei jetzt \(e(x)\) eine zweite, ganz beliebige complexe Einheit, so hat man für dieselbe ebenfalls:
\[e(x)Pe(x^{g}) = Pe(x),\]
und wenn diese Gleichung mit der entsprechenden \Go{or-eq-872-1}{(1.)} multiplicirt wird:
\[\varepsilon(x)e(x)P\varepsilon(x^{g})Pe(x^{g}) = P\varepsilon(x)Pe(x).\]
Da ferner das Product der beiden Einheiten \(\varepsilon(x)e(x)\) selbst wieder eine Einheit ist, so hat man für diese gleichfalls:
\[\varepsilon(x)e(x)P(\varepsilon(x^{g})e(x^{g})) = P(\varepsilon(x)e(x)),\]
und wenn die vorige Gleichung durch diese dividirt wird:
\[\frac{P\varepsilon(x^{g})Pe(x^{g})}{P(\varepsilon(x^{g})e(x^{g}))} = \frac{P\varepsilon(x)Pe(x)}{P(\varepsilon(x)e(x))}.\]
Auf dieselbe Weise wird aus der Gleichung \Go{or-eq-872-2}{(2.)} bewiesen, daß auch allgemein
\[\frac{P\varepsilon(x^{g^{h}})Pe(x^{g^{h}})}{P(\varepsilon(x^{g^{h}})e(x^{g^{h}}))} = \frac{P\varepsilon(x)Pe(x)}{P(\varepsilon(x)e(x))} \text{ ist.}\]

Der auf beiden Seiten dieser Gleichung vorkommende Ausdruck bleibt, wie hieraus zu sehen, vollständig ungeändert, wenn statt \(x\) irgend eine andere imaginäre Wurzel der Gleichung \(x^{p} = 1\) gesetzt wird; woraus unmittelbar folgt, daß derselbe die Wurzel \(x\) in Wahrheit gar nicht enthält, sondern nur die in den Coëfficienten der Einheiten \(\varepsilon(x)\) und \(e(x)\) vorkommenden Größen. Man hat daher
\[\frac{P\varepsilon(x)Pe(x)}{P(\varepsilon(x)e(x))} = A,\]
oder
\[\EqKey{or-eq-876-5}P\varepsilon(x)Pe(x) = AP(\varepsilon(x)e(x)); \tag{5.}\]
wo \(A\) eine Größe ist, welche die Wurzel \(x\) \emph{nicht} enthält. Dies ist die \emph{zweite} allgemeine Grund-Eigenschaft dieser Ausdrücke.

Besonders zu bemerken ist noch das specielle Resultat, welches sich findet, wenn man \(e(x) = \frac{1}{\varepsilon(x)}\) annimmt, nämlich:
\[P\varepsilon(x) . P\left(\frac{1}{\varepsilon(x)}\right) = B, \tag{6.}\]
wo \(B\) eine von \(x\) unabhängige Größe ist.

Es ist zu bemerken, daß für gewisse, zu Grunde gelegte Einheiten \(\varepsilon(x)\) und \(e(x)\) die Ausdrücke \(P\varepsilon(x)\) und \(Pe(x)\) gleich Null werden können, \NFolio{K42}{215}und auch wirklich gleich Null werden; in welchen Fällen die aufgestellten Grund-Eigenschaften derselben zwar nicht unrichtig, aber nichtssagend werden. Diese ungünstigen Fälle lassen sich aber nunmehr durch geringe, an den Einheiten \(\varepsilon(x)\) oder \(e(x)\) anzubringende Änderungen leicht vermeiden.

An den gefundenen Grund-Eigenschaften der Ausdrücke \(P\varepsilon(x)\) erkennt man sogleich ihre Analogie mit dem \Name{Lagrange}schen Ausdrucke der Kreistheilung
\[F(\alpha, x) = x + \alpha x^{g} + \alpha^{2}x^{g^{2}} + \cdots + \alpha^{p-2}x^{g^{p-2}},\]
in welchem \(\alpha\) irgend eine Wurzel der Gleichung \(\alpha^{p-1} = 1\) bezeichnet. Die bekannten Eigenschaften desselben, nämlich
\[\begin{gathered} \alpha^{h}F(\alpha, x^{g^{h}}) = F(\alpha, x), \quad \frac{F(\alpha, x)F(\alpha^{r}, x)}{F(\alpha^{r+1}, x)} = \Psi_r(\alpha),\\ F(\alpha, x)F(\alpha^{-1}, x) = \pm p \end{gathered}\]
sind offenbar den durch die Gleichungen (2, 5 und 6.) ausgedrückten allgemeinen Eigenschaften der Ausdrücke \(P\varepsilon(x)\) vollständig analog. Der Grund der Übereinstimmung in den Fundamental-Eigenschaften liegt einfach darin, daß die \Name{Lagrange}sche Resolvente der Kreistheilungsgleichung \(F(\alpha, x)\) in der That nur ein specieller Fall des allgemeineren Ausdrucks \(Pe\Sic{500}(x)\) ist. Setzt man nämlich die Einheit \(\varepsilon(x) = \alpha x^{g-1}\), deren Norm, in Beziehung auf \(x\) genommen, gleich \(\alpha^{p-1}\), also gleich \emph{Eins} ist, so hat man:
\[xP(\alpha x^{g-1}) = x + \alpha x^{g} + \alpha^{2}x^{g^{2}} + \cdots + \alpha^{p-2}x^{g^{p-2}} = F(\alpha, x).\]

\Head{\SecMark{19-sII}{II}II.}
Für den Zweck des gegenwärtigen Aufsatzes sollen nun den zu Grunde gelegten Einheiten etwas speciellere Bestimmungen gegeben werden; indem festgesetzt wird, daß die Coëfficienten derselben \emph{complexe}, aus den Wurzeln der Gleichung \(\alpha^{\lambda} = 1\) gebildete \emph{ganze} Zahlen sein sollen, wo \(\lambda\) eine \emph{Primzahl} ist, und zwar ein Factor von \(p-1\), so daß die Primzahl \(p\) von der Form \(p = \nu\lambda+1\) ist. Ich bezeichne demgemäß jetzt die zu Grunde zu legenden complexen Einheiten durch \(\varepsilon(\alpha, x)\) und \(e(\alpha, x)\) und wiederhole, um Mißverständnissen vorzubeugen, noch einmal, daß dieselben \emph{ganze rationale} Functionen der beiden Wurzeln \(\alpha\) und \(x\) mit ganzzahligen Coëfficienten sein sollen, und daß die in Beziehung auf \(x\) allein genommenen Normen dieser Einheiten gleich \emph{Eins} sein müssen.

\NFolio{K42}{216}Der Ausdruck \(P\varepsilon(\alpha, x)\), welcher als eine, die beiden verschiedenen Wurzeln der Einheit \(\alpha\) und \(x\) enthaltende complexe ganze Zahl mit ganzzahligen Coëfficienten betrachtet werden kann, soll nun in seine idealen oder wirklichen Primfactoren zerlegt werden. Für diese allgemeinere Art der complexen Zahlen, und überhaupt für die aus den \(n^{\text{ten}}\) Wurzeln der Einheit (wo \(n\) eine zusammengesetzte Zahl ist) gebildeten complexen Zahlen existiren, eben so wie für die, für welche \(n = \lambda\), gleich einer Primzahl ist (deren Theorie ich vollständig ausgearbeitet und veröffentlicht habe), bestimmte ideale Primfactoren, und für diese auch eben so die Hauptsätze: daß jede gegebene complexe Zahl nur eine endliche Anzahl unveränderlich bestimmter idealer Primfactoren enthält: daß zwei complexe Zahlen, welche genau dieselben idealen Primfactoren enthalten, sich nur durch eine Einheit unterscheiden, welche als Factor hinzutreten kann und: daß eine bestimmte Potenz jeder idealen Zahl einer wirklichen complexen Zahl gleich ist. Außer diesen allgemeinen Sätzen ist für die gegenwärtige Untersuchung nur noch die nähere Kenntniß der idealen Primfactoren der Zahl \(p\) selbst, für die aus \(p^{\text{ten}}\) und \(\lambda^{\text{ten}}\) Wurzeln der Einheit zugleich gebildeten complexen Zahlen nöthig.

Wenn \(p\), wie vorausgesetzt, eine Primzahl von der Form \(p = r\Sic{501}\lambda+1\) ist, so ist bekanntlich für die complexen Zahlen, welche die Wurzel \(x\) allein enthalten, \(1-x\) der einzige Primfactor von \(p\). Ferner giebt es für die complexen Zahlen, welche nur \(\alpha\) allein, aber nicht \(x\) enthalten, \(\lambda-1\) verschiedene ideale Primfactoren von \(p\), welche durch
\[f(\alpha), f(\alpha^{\gamma}), f(\alpha^{\gamma^{2}}), \ldots f(\alpha^{\gamma^{\lambda-2}})\]
bezeichnet werden sollen; wo \(\gamma\) eine \emph{primitive Wurzel} der Congruenz \(\gamma^{\lambda-1} \equiv 1, \Mo{\lambda}\) ist. Wird nun ein idealer Primfactor von \(p\) für die complexen Zahlen, welche \(\alpha\) und \(x\) zugleich enthalten, durch \(f(\alpha, x)\) bezeichnet, so hat man:
\[\begin{aligned} f(\alpha, x)f(\alpha, x^{g})f(\alpha, x^{g^{2}}) \ldots f(\alpha, x^{g^{p-2}}) &= E(\alpha)f(\alpha),\\ f(\alpha, x)f(\alpha^{\gamma}, x)f(\alpha^{\gamma^{2}}, x) \ldots f(\alpha^{\gamma^{\lambda-2}}, x) &= E(x)(1-x). \end{aligned}\]

Die nur durch die verschiedenen Werthe des \(x\) sich unterscheidenden Primfactoren \(f(\alpha, x)\), \(f(\alpha, x^{g})\), \(f(\alpha, x^{g^{2}})\), u. s. w. sind alle als gleich zu erachten; eben so wie die Factoren \(1-x\), \(1-x^{g}\), \(1-x^{g^{2}}\), u. s. w., abgesehen von den Einheiten, einander gleich sind. Es sind daher in \(p\) nur \(\lambda-1\) wirklich von einander verschiedene ideale Primfactoren von der Form \(f(\alpha^{\gamma^{i}}, x^{g^{h}})\) \NFolio{K42}{217}vorhanden, nämlich:
\[f(\alpha, x), f(\alpha^{\gamma}, x), f(\alpha^{\gamma^{2}}, x), \ldots f(\alpha^{\gamma^{\lambda-2}}, x).\]
Diesemnach ist auch
\[f(\alpha, x)^{p-1} = E(\alpha, x)f(\alpha),\]
wo \(E(\alpha, x)\) eine Einheit bezeichnet.

Um zu finden, ob eine gegebene complexe Zahl \(\varphi(\alpha, x)\) einen bestimmten der \(\lambda-1\) verschiedenen idealen Primfactoren von \(p\), z. B. den idealen Primfactor \(f(\alpha^{\gamma^{h}}, x)\) enthält, oder nicht, hat man nur zu untersuchen, ob dieselbe complexe Zahl, wenn in ihr \emph{Eins} statt \(x\) gesetzt wird, den Primfactor \(f(\alpha^{\gamma^{h}})\) enthält. Wenn nämlich \(\varphi(\alpha, 1)\) den Primfactor \(f(\alpha^{\gamma^{h}})\) enthält, so enthält auch \(\varphi(\alpha, x)\) den idealen Primfactor \(f(\alpha^{\gamma^{h}}, x)\), und wenn \(\varphi(\alpha, 1)\) den Primfactor \(f(\alpha^{\gamma^{h}})\) nicht enthält, so enthält auch \(\varphi(\alpha, x)\) nicht den Primfactor \(f(\alpha^{\gamma^{h}}, x)\).

Diese allgemeinen und besondern Sätze über die idealen Primfactoren der die beiden Wurzeln der Einheit \(\alpha\) und \(x\) zugleich enthaltenden complexen Zahlen lassen sich nach denselben Principien beweisen, welche ich für die, nur die Wurzel \(\alpha\) allein enthaltenden complexen Zahlen im (35ten Bande S. \Go{or-f-K27-327}{327} sqq.) dieses Journals vollständig entwickelt habe. Aus diesem Grunde glaube ich die Ausführung der Beweise der hier angeführten Hülfssätze jetzt ersparen zu dürfen, und werde die Sätze sogleich auf die Zerlegung der complexen Zahl \(P\varepsilon(\alpha, x)\) anwenden.

Zufolge der ersten Grund-Eigenschaft der obigen Ausdrücke hat man:
\[\varepsilon(\alpha, x)P\varepsilon(\alpha, x^{g}) = P\varepsilon(\alpha, x).\]
Nimmt man auf beiden Seiten die \emph{Norm} in Beziehung auf \(\alpha\) allein, d. h. das Product für alle Werthe \(\alpha\), \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), \(\ldots\) \(\alpha^{\gamma^{\lambda-2}}\), so hat man, wenn diese partielle Norm durch \(N_{\alpha}\) bezeichnet wird:
\[N_{\alpha}\varepsilon(\alpha, x) . N_{\alpha}P\varepsilon(\alpha, x^{g}) = N_{\alpha}P\varepsilon(\alpha, x),\]
und wenn
\[N_{\alpha}\varepsilon(\alpha, x) = E(x), \quad N_{\alpha}P\varepsilon(\alpha, x) = F(x)\]
gesetzt wird, so ist
\[E(x)F(x^{g}) = F(x).\]

Einer solchen Gleichung für complexe Zahlen, welche nur \(x\) allein enthalten, und keine andere Irrationalität, kann aber nach der bekannten Theorie \NFolio{K42}{218}dieser complexen Zahlen keine andere Zahl \(F(x)\) genügen, als eine solche von der Form
\[F(x) = C . E(x)(1-x)^{r},\]
in welcher \(C\) eine nicht complexe ganze Zahl, \(E(x)\) eine complexe Einheit und \(r\) eine ganze Zahl ist. Es ergiebt sich also hiernach:
\[N_{\alpha}P\varepsilon(\alpha, x) = C . E(x)(1-x)^{r}.\]

Hieraus folgt, daß die complexe Zahl \(P\varepsilon(\alpha, x)\) selbst, nur Factoren von einer der folgenden drei Arten enthalten kann: nämlich \emph{erstens} solche, deren Normen, in Beziehung auf \(\alpha\) allein genommen, ganze, nicht complexe Zahlen sind, welche also kein \(x\) enthalten und nur von der Form \(\varphi(\alpha)\) sein können; \emph{zweitens} solche, deren Normen, in Beziehung auf \(\alpha\) genommen, Einheiten sind, welche also selbst nur Einheiten von der Form \(E(\alpha, x)\) sein können; endlich \emph{drittens} solche, deren in Beziehung auf \(\alpha\) genommene Normen gleich \(1-x\) oder gleich einer Potenz von \(1-x\) sind, also nur die idealen Primfactoren von \(1-x\), oder, was Dasselbe ist, von \(p\), nämlich:
\[f(\alpha, x), f(\alpha^{\gamma}, x), f(\alpha^{\gamma^{2}}, x), \ldots f(\alpha^{\gamma^{\lambda-2}}, x).\]
Dem Ausdrucke \(P\varepsilon(\alpha, x)\) kann also immer folgende Form gegeben werden:
\[P\varepsilon(\alpha, x) = \varphi(\alpha)E(\alpha, x)f(\alpha, x)^{m} . f(\alpha^{\gamma}, x)^{m_1} . f(\alpha^{\gamma^{2}}, x)^{m_2} \ldots f(\alpha^{\gamma^{\lambda-2}}, x)^{m_{\lambda-2}}.\]

Für die Bestimmung der Exponenten \(m\), \(m_1\), \(m_2\), \(\ldots\) \(m_{\lambda-2}\), welche jetzt allgemein ausgeführt werden soll, ist wesentlich zu bemerken, daß alle Vielfachen von \(p-1\), welche etwa in denselben enthalten sein sollten, gänzlich vernachlässigt werden können; weil nämlich, nach der Eigenschaft der idealen complexen Primfactoren von \(p\),
\[f(\alpha^{\gamma^{h}}, x)^{p-1} = f(\alpha^{\gamma}\Sic{502})E(\alpha^{\gamma^{h}}, x)\]
die \((p-1)^{\text{te}}\) Potenz eines solchen Primfactors einer nur \(\alpha\) allein enthaltenden complexen Zahl, multiplicirt mit einer Einheit, gleich ist; so daß man diese immer mit dem Factor \(\varphi(\alpha)\) und der Einheit \(E(\alpha, x)\) verbunden annehmen kann. Mit Rücksicht hierauf werden die Exponenten \(m\), \(m_1\), \(\ldots\) \(m_{\lambda-2}\) am leichtesten dadurch bestimmt, daß man den Ausdruck
\[P\left(\frac{1-x^{g^{r}}}{1-x}\varepsilon(\alpha, x)\right)\]
in Betracht zieht, und untersucht, unter welcher Bedingung derselbe einen der idealen Primfactoren von \(p\), z. B. \(f(\alpha^{\gamma^{h}}, x)\) nicht enthält. Die hierzu nothwendige \NFolio{K42}{219}und hinreichende Bedingung ist, nach Dem was oben bemerkt worden, die, daß dieser Ausdruck, für \(x = 1\), nämlich
\[1 + g^{r}\varepsilon(\alpha, 1) + g^{2r}\varepsilon(\alpha, 1)^{2} + \cdots + g^{(p-2)r}\varepsilon(\alpha, 1)^{p-2}\]
den Factor \(f\left(\alpha^{\gamma^{h}}\right)\) nicht enthalte. Jede, nur die eine Wurzel der Einheit \(\alpha\) enthaltende complexe Zahl ist aber bekanntlich nach dem Modul \(f\left(\alpha^{\gamma^{h}}\right)\), welcher ein idealer Primfactor von \(p\) ist, einer nichtcomplexen ganzen Zahl congruent, welche sich wiederum als Potenz der primitiven Wurzel \(g\) darstellen läßt, wenn sie nicht congruent Null ist. Setzt man daher
\[\varepsilon(\alpha, 1) \equiv g^{s}, \Mo{f\left(\alpha^{\gamma^{h}}\right)},\]
so geht die obige Bedingung in folgende über:
\[1 + g^{r+s} + g^{2r+2s} + \cdots + g^{(p-2)(r+s)} \text{ nicht } \equiv 0,\]
für den Modul \(f\left(\alpha^{\gamma^{h}}\right)\), also auch für den Modul \(p\); aus welcher dann unmittelbar folgt, daß
\[r+s \equiv 0, \Mo{p-1},\]
sein muß. Nun hat man aber vermöge der Grund-Eigenschaft:
\[A \cdot P\left(\frac{1-x^{g^{r}}}{1-x}\varepsilon(\alpha, x)\right) = P\left(\frac{1-x^{g^{r}}}{1-x}\right) . P\varepsilon(\alpha, x);\]
wo \(A\) von der Wurzel der Einheit \(x\) unabhängig ist. Ferner ist aus der Definition der mit \(P\varepsilon(x)\) bezeichneten Ausdrücke selbst, leicht zu zeigen, daß
\[P\left(\frac{1-x^{g^{r}}}{1-x}\right) = \frac{C}{(1-x)(1-x^{g}) \ldots (1-x^{g^{r-1}})} = \frac{CE(x)}{(1-x)^{r}}\]
ist, wo \(C\) eine ganze Zahl und \(E(x)\) eine Einheit ist. Der ideale Primfactor \(f(\alpha^{\gamma^{h}}, x)\) von \(p\) ist also in \(P\left(\frac{1-x^{g^{r}}}{1-x}\right)\) genau \((p-1-r)\) mal enthalten, und da derselbe nach der oben angesetzten Form in \(P\varepsilon(\alpha, x)\) genau \(m_h\) mal enthalten ist, so folgt, daß
\[P\left(\frac{1-x^{g^{r}}}{1-x}\varepsilon(\alpha, x)\right)\]
diesen idealen Primfactor \((p-1-r+m_h)\)mal enthält; wobei \(p-1\), oder jedes beliebige Vielfache von \(p-1\), hinzugefügt, oder auch weggelassen werden kann. Die Bedingung, daß dieser Ausdruck den idealen Primfactor \(f(\alpha^{\gamma^{h}}, x)\) nicht enthalte, ist also:
\[m_h - r \equiv 0, \Mo{p-1},\] \NFolio{K42}{220}und weil oben, für dieselbe Bedingung,
\[r+s \equiv 0, \Mo{p-1}\]
gefunden wurde, so ergiebt sich:
\[s \equiv -m_h, \Mo{p-1},\]
also auch:
\[\varepsilon(\alpha, 1) \equiv g^{-m_h}, \Mo{f(\alpha^{\gamma^{h}})};\]
welche Congruenz die gesuchte Bestimmung der Exponenten \(m\), \(m_1\), \(\ldots\) \(m_{\lambda-2}\) enthält.

Um dieselbe in ihrer einfachsten Form darzustellen, verwandle ich \(\alpha\) in \(\alpha^{\gamma^{-h}}\). Dies giebt
\[\varepsilon(\alpha^{\gamma^{-h}}, 1) \equiv g^{-m_h}, \Mo{f(\alpha)}.\]
Ferner bezeichne ich allgemein durch \(\operatorname{Ind.} \varphi(\alpha)\) den Index der complexen Zahl \(\varphi(\alpha)\), für den Modul \(f(\alpha)\) und für die primitive Wurzel \(g\); dann ist
\[\EqKey{or-eq-891-7}m_h \equiv -\operatorname{Ind.} \varepsilon(\alpha^{\gamma^{-h}}, 1), \Mo{p-1}, \tag{7.}\]
die gesuchte Bestimmung der Exponenten in dem Ausdrucke
\[P\varepsilon(\alpha, x) = \varphi(\alpha)E(\alpha, x) . f(\alpha, x)^{m} . f(\alpha^{\gamma}, x)^{m_1} . f(\alpha^{\gamma^{2}}, x)^{m_2} \ldots f(\alpha^{\gamma^{\lambda-2}}, x)^{m_{\lambda-2}}. \tag{8.}\]

In dieser allgemeinen Formel ist unter andern auch die Zerlegung der \Name{Lagrange}schen Resolvente der Kreistheilung, welche oben mit \(F(\alpha, x)\) bezeichnet wurde, in ihre idealen Primfactoren enthalten, und es werden für dieselbe, wenn man die Gleichung \(F(\alpha, x)F(\alpha^{-1}, x) = p\) zu Hülfe nimmt, die Exponenten \(m\), \(m_1\), \(\ldots\) \(m_{\lambda-2}\) nicht nur durch Congruenzen für den Modul \(p-1\), sondern vollständig bestimmt. Man erhält nämlich, wenn man \(\varepsilon(\alpha, x) = \alpha^{-1}x^{g-1}\) annimmt:
\[F(\alpha^{-1}, x) = E(\alpha, x)f(\alpha, x)^{\nu} . f(\alpha^{\gamma}, x)^{\nu\gamma_{-1}} f(\alpha^{\gamma^{2}}, x)^{\nu\gamma_{-2}} \ldots f(\alpha^{\gamma^{\lambda-2}}, x)^{\nu\gamma_{-(\lambda-2)}},\]
wo \(E(\alpha, x)\) eine Einheit und \(\gamma_{-h}\) die kleinste positive Zahl bezeichnet, welche der Potenz \(\gamma^{-h}\) congruent ist, für den Modul \(\lambda\), \(\nu = \frac{p-1}{\lambda}\); und dieser Ausdruck stimmt vollständig mit demjenigen überein, welchen ich früher für die \(\lambda^{\text{te}}\) Potenz dieser \Name{Lagrange}schen Resolvente gegeben habe.

Für die Anwendung, welche hier von der Zerlegung des Ausdrucks \(P\varepsilon(\alpha, x)\) in seine idealen Primfactoren gemacht werden soll, nehme man noch eine besondere Einheit für \(\varepsilon(\alpha, x)\) an, welche nicht sowohl die Wurzeln \(x\), \(x^{g}\), u. s. w. selbst, sondern nur die \(\lambda\) Perioden derselben, von je \(\nu\) Gliedern, \NFolio{K42}{221}enthält. Wird eine beliebige von diesen Perioden durch \(\eta_r\) bezeichnet, so daß
\[\eta_r = x^{g^{r}} + x^{g^{\lambda+r}} + x^{g^{2\lambda+r}} + \cdots + x^{g^{(\nu-1)\lambda+r}}\]
ist, so ist
\[(1-\alpha x)(1-\alpha x^{g^{\lambda}})(1-\alpha x^{g^{2\lambda}}) \ldots (1-\alpha x^{g^{(\nu-1)\lambda}}) = e(\alpha, \eta)\]
eine Einheit, welche nur die Perioden \(\eta\), \(\eta_1\), \(\ldots\) \(\eta_{\lambda-1}\) enthält, und deren in Beziehung auf diese Perioden allein genommene Norm gleich \emph{Eins} ist. Aus dieser setze man nun die folgende zusammen:
\[E_n(\alpha, \eta) = e(\alpha, \eta)e(\alpha^{\gamma}, \eta)^{\gamma^{-2n}} e(\alpha^{\gamma^{2}}, \eta)^{\gamma^{-4n}} \ldots e(\alpha^{\gamma^{\lambda-2}}, \eta)^{\gamma^{-2(\lambda-2)n}},\]
und bilde den Ausdruck
\[PE_n(\alpha, \eta) = \varphi(\alpha)E(\alpha, x)f(\alpha, x)^{m} f(\alpha^{\gamma}, x)^{m_1} \ldots f(\alpha^{\gamma^{\lambda-2}}, x)^{m_{\lambda-2}}.\]

Um allgemein den Exponenten \(m_h\) zu bestimmen, muß man in der Einheit \(E_n(\alpha^{\gamma^{-h}}, \eta)\) dem \(x\) den Werth \emph{Eins} geben, wodurch dieselbe in
\[\left(1-\alpha^{\gamma^{-h}}\right)^{\nu} \left(1-\alpha^{\gamma^{1-h}}\right)^{\nu\gamma^{-2n}} \left(1-\alpha^{\gamma^{2-h}}\right)^{\nu\gamma^{-4n}} \ldots \left(1-\alpha^{\gamma^{\lambda-2-h}}\right)^{\nu\gamma^{-2(\lambda-2)n}}\]
übergeht. Hieraus folgt sogleich, nach der Congruenz \Go{or-eq-891-7}{(7.)}:
\[m_h \equiv -\nu \sum\limits_{0}^{\lambda-2}{}_{i} \gamma^{-2ni} \operatorname{Ind.}(1-\alpha^{\gamma^{i-h}}), \Mo{p-1},\]
und wenn in dieser Summe \(i\) in \(i+h\) verwandelt wird:
\[m_h \equiv -\nu\gamma^{-2nh} \sum\limits_{0}^{\lambda-2}{}_{i} \gamma^{-2ni} \operatorname{Ind.}(1-\alpha^{\gamma^{i}}), \Mo{p-1}.\]
Wird nun der Kürze wegen
\[\sum\limits_{0}^{\lambda-2}{}_{i} \gamma^{-2ni} \operatorname{Ind.}(1-\alpha^{\gamma^{i}}) \equiv -s, \Mo{\lambda},\]
gesetzt, so ist
\[m_h \equiv \nu s\gamma^{-2nh},\]
und diesemnach:
\[PE_n(\alpha, \eta) = \varphi(\alpha)E(\alpha, x)\{f(\alpha, x)f(\alpha^{\gamma}, x)^{\gamma^{-2n}} \ldots f(\alpha^{\gamma^{\lambda-2}}, x)^{\gamma^{-2(\lambda-2)n}}\}^{\nu s}.\]

Die Seite rechts in dieser Gleichung läßt sich ebenfalls leicht als Function der \(\lambda\) Perioden \(\eta\), \(\eta_1\), \(\ldots\) \(\eta_{\lambda-1}\) darstellen. Setzt man nämlich
\[f(\alpha, x)f(\alpha, x^{g^{\lambda}})f(\alpha, x^{g^{2\lambda}}) \ldots f(\alpha, x^{g^{(\nu-1)\lambda}}) = f(\alpha, \eta),\]
so ist, weil, abgesehen von den Einheiten, \(f(\alpha, x)\), \(f(\alpha, x^{g^{\lambda}})\) u. s. w. einander gleich sind, eben so auch
\[f(\alpha, \eta)^{\lambda} = f(\alpha) \text{ und } f(\alpha, \eta) = f(\alpha, x)^{\nu},\] \NFolio{K42}{222}und wenn man von diesen Ausdrücken Gebrauch macht, so erhält man
\[\EqKey{or-eq-895-9}PE_n(\alpha, \eta) = \varphi(\alpha)E(\alpha, \eta)\{f(\alpha, \eta)f(\alpha^{\gamma}, \eta)^{\gamma^{-2n}} \ldots f(\alpha^{\gamma^{\lambda-2}}, \eta)^{\gamma^{-2(\lambda-2)n}}\}^{s}. \tag{9.}\]

Nimmt man auf beiden Seiten die \emph{Norm} in Beziehung auf die \(\lambda\) Perioden, und erwägt, daß \(Nf(\alpha, \eta) = f(\alpha)\) ist, so hat man:
\[NPE_n(\alpha, \eta) = \varphi(\alpha)^{\lambda}E(\alpha)\{f(\alpha)f(\alpha^{\gamma})^{\gamma^{-2n}} \ldots f(\alpha^{\gamma^{\lambda-2}})^{\gamma^{-2(\lambda-2)n}}\}^{s}. \tag{10.}\]

Damit dieser Ausdruck für die in dem Folgenden davon zu machende Anwendung noch besser zubereitet werde, wende man eine, nur die Perioden \(\eta\), \(\eta_1\), \(\ldots\) \(\eta_{\lambda-1}\) enthaltende, von \(\alpha\) ganz unabhängige Einheit an, nämlich:
\[\frac{(1-x^{g})(1-x^{g^{\lambda+1}})(1-x^{g^{2\lambda+1}}) \ldots (1-x^{g^{(\nu-1)\lambda+1}})}{(1-x)(1-x^{g^{\lambda}})(1-x^{g^{2\lambda}}) \ldots (1-x^{g^{(\nu-1)\lambda+1}})}\Sic{503} = e(\eta),\]
Für diese Einheit findet sich nach den oben gegebenen allgemeinen Regeln sehr leicht:
\[P(e(\eta)^{s}) = C . E(\eta)\{f(\alpha, \eta)f(\alpha^{\gamma}, \eta)f(\alpha^{\gamma^{2}}, \eta) \ldots f(\alpha^{\gamma^{\lambda-2}}, \eta)\}^{-s},\]
und wenn man diesen Ausdruck mit dem obigen \Go{or-eq-895-9}{(9.)} multiplicirt, so erhält man, unter Anwendung der Grund-Eigenschaft \Go{or-eq-876-5}{(5.)}, folgendes Resultat:
\[\begin{gathered} P(e(\eta)^{s}E_n(\alpha, \eta))\\ = \varphi(\alpha)E(\alpha, \eta)\{f(\alpha^{\gamma}, \eta)^{\gamma^{-2n}-1} . f(\alpha^{\gamma^{2}}, \eta)^{\gamma^{-4n}-1} \ldots f(\alpha^{\gamma^{\lambda-2}}, \eta)^{\gamma^{-2(\lambda-2)n}-1}\}^{s}. \end{gathered} \tag{11.}\]
Nimmt man endlich noch die Norm in Beziehung auf die Perioden \(\eta\), \(\eta_1\), \(\ldots\) \(\eta_{\lambda-1}\), so ergiebt sich auch
\[\EqKey{or-eq-897-12}\begin{gathered} NP(e(\eta)^{s}E_n(\alpha, \eta))\\ = \varphi(\alpha)^{\lambda}E(\alpha)\{f(\alpha^{\gamma})^{\gamma^{-2n}-1} f(\alpha^{\gamma^{2}})^{\gamma^{-4n}-1} \ldots f(\alpha^{\gamma^{\lambda-2}})^{\gamma^{-2(\lambda-2)n}-1}\}^{s}, \end{gathered} \tag{12.}\]
wo
\[s \equiv -\sum\limits_{0}^{\lambda-2}{}_{i} \gamma^{-2ni} \operatorname{Ind}(1-\alpha^{\gamma^{i}}), \Mo{\lambda} \text{ ist.}\]

Die Größe \(s\) ist aus meiner Abhandlung über die Ergänzungssätze zu den allgemeinen Reciprocitätsgesetzen (Band 44. dieses Journals) näher bekannt. Sie läßt sich, wie daselbst (S. \Go{or-f-K40-99}{99}) gezeigt, in folgende Form schreiben:
\[s \equiv \frac{-2\operatorname{Ind} E_n(\alpha)}{\gamma^{2n}-1}, \tag{13.}\]
wo \(E_n(\alpha)\) die zusammengesetzte Kreistheilungs-Einheit bezeichnet, deren Index in der genannten Abhandlung gefunden wird, nämlich die Einheit
\[E_n(\alpha) = e(\alpha)e(\alpha^{\gamma})^{\gamma^{-2n}} e(\alpha^{\gamma^{2}})^{\gamma^{-4n}} \ldots e(\alpha^{\gamma^{\mu-1}})^{-2(\mu-1)n}\Sic{504},\] \NFolio{K42}{223}für
\[\mu = \frac{1}{2}(\lambda-1) \text{ und } e(\alpha) = \sqrt{\frac{(1-\alpha^{\gamma})(1-\alpha^{-\gamma})}{(1-\alpha)(1-\alpha^{-1})}}.\]

\Head{\SecMark{19-sIII}{III}III.}
Es sollen jetzt die gefundenen Resultate auf denjenigen Fall der allgemeinen Reciprocitätsgesetze angewendet werden, wo zwei conjugirte complexe Primzahlen mit einander zu vergleichen sind.

Zu diesem Zwecke müssen zunächst die in der Formel \Go{or-eq-897-12}{(12.)} vorkommenden idealen oder wirklichen complexen Primfactoren von \(p\), nämlich \(f(\alpha)\), \(f(\alpha^{\nu})\), \(f(\alpha^{\nu^{2}})\)\Sic{505}, u. s. w., in Betreff der Einheiten mit welchen sie multiplicirt sein können, näher bestimmt werden. Wenn sie ideal sind, so werden sie zunächst zu einer Potenz des Exponenten \(H\) erhoben; was sie zu wirklichen complexen Zahlen macht. Diese wirklichen complexen Zahlen werden sodann durch Multiplication mit passenden Einheiten in die Form gebracht, welche ich als die \emph{primäre} bezeichne, in welcher nämlich die complexe Zahl den beiden Bedingungen genügen muß: \emph{erstens:} daß sie für den Modul \((1-\alpha)^{2}\) einer nicht complexen ganzen Zahl congruent ist; \emph{zweitens:} daß sie, mit ihrer reciproken multiplicirt, ein Product giebt, welches, für den Modul \(\lambda\), einer nicht complexen ganzen Zahl congruent ist. Auf diese primäre Form läßt sich auch, wie ich früher bewiesen habe, jede aus \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildete complexe Zahl bringen, außer wenn \(\lambda\) eine von denjenigen Ausnahmezahlen ist, die in einer der ersten \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli}schen Zahlen als Factoren des Zählers vorkommen (M. s. dieses Journal Bd. 44. S. \Go{or-f-K40-138}{138} u. S. \Go{or-f-K40-141}{141}). Diese Ausnahmezahlen, für welche auch der niedrigste Exponent \(H\) derjenigen Potenz von \(f(\alpha)\), welche \emph{wirklich} wird, durch \(\lambda\) theilbar sein kann, sollen aus diesem Grunde von der gegenwärtigen Untersuchung ausgeschlossen bleiben.

Unter der Voraussetzung, daß die Primfactoren \(f(\alpha)\), \(f(\alpha^{\gamma})\), u. s. w. von \(p\) in der primären Form genommen werden, ist nun, wie leicht zu sehen, die \(H^{\text{te}}\) Potenz des Products
\[f\left(\alpha^{\gamma}\right)^{\gamma^{-2n}-1} . f\left(\alpha^{\gamma^{2}}\right)^{\gamma^{-4n}-1} \ldots f\left(\alpha^{\gamma^{\lambda-2}}\right)^{\gamma^{-2(\lambda-2)n}-1}\]
einer nicht complexen ganzen Zahl \(c\) für den Modul \(\lambda\) congruent. Wenn man daher beide Seiten der Gleichung \Go{or-eq-897-12}{(12.)} zur \(H^{\text{ten}}\) Potenz erhebt, und daraus eine Congruenz für den Modul \(\lambda\) bildet, so erhält man:
\[[NP(e(\eta)^{s}\mathrm{E}_n(\alpha, \eta))]^{H} \equiv cE(\alpha)^{H}, \Mo{\lambda}.\]

\NFolio{K42}{224}Nach den oben in (\Go{or-19-sI}{§. I}.) bewiesenen Grund-Eigenschaften der Ausdrücke \(P\varepsilon(x)\) wird nun die Norm eines solchen Ausdrucks folgendermaßen durch eine Potenz desselben ausgedrückt:
\[NP(e(\eta)^{s}\mathrm{E}_n(\alpha, \eta)) = \sum\limits_{0}^{\lambda-1}{}_{i}\Sic{506} e(\eta_i)^{si}\mathrm{E}_n(\alpha, \eta_i)^{i} . (Pe(\eta)^{s}\mathrm{E}_n(\alpha, \eta))^{\lambda}.\]
Beachtet man, daß in Beziehung auf den Modul \(\lambda\) jede \(\lambda^{\text{te}}\) Potenz einer complexen Zahl, welche \(\alpha\) enthält, einer von \(\alpha\) unabhängigen Zahl congruent ist, so findet sich
\[NP(e(\eta)^{s}\mathrm{E}_n(\alpha, \eta)) \equiv C \sum\limits_{0}^{\lambda-1}{}_{i}\Sic{507} \mathrm{E}_n(\alpha, \eta_i)^{i}, \Mo{\lambda},\]
wo \(C\) eine complexe Zahl ist, welche zwar die Perioden \(\eta\), \(\eta_1\), etc., nicht aber die Wurzel der Einheit \(\alpha\) enthält. Aus dieser Congruenz, verglichen mit der vorhergehenden, folgt
\[cE(\alpha)^{H} \equiv C^{H} \sum\limits_{0}^{\lambda-1}{}_{i}\Sic{508} \mathrm{E}_n(\alpha, \eta_i)^{iH}, \Mo{\lambda}.\]

Hieraus soll nun die bisher unbestimmte Einheit \(E(\alpha)\) näher bestimmt werden. Zu diesem Zwecke nehme ich auf beiden Seiten der Congruenz die \emph{Logarithmen;} und zwar in dem Sinne, in welchem ich die Theorie der logarithmischen Ausdrücke für complexe Zahlen in der mehrmals erwähnten Abhandlung (dieses Journals Bd. 44. S. \Go{or-f-K40-130}{130} etc.) entwickelt habe. Dies giebt, wenn man noch durch \(H\), welches nach der Annahme nicht durch \(\lambda\) theilbar ist, dividirt:
\[l\left(\frac{E(\alpha)}{E(1)}\right) \equiv \sum\limits_{0}^{\lambda-1}{}_{i} i l\left(\frac{E_n(\alpha, \eta_i)}{E_n(1, \eta_i)}\right), \Mo{\lambda},\]
und da
\[\begin{aligned} E_n(\alpha, \eta) &= e(\alpha, \eta)e(\alpha^{\gamma}, \eta)^{\gamma^{-2n}} \ldots e(\alpha^{\gamma^{\lambda-2}}, \eta)^{\gamma^{-2(\lambda-2)n}},\\ e(\alpha, \eta) &= (1-\alpha x)(1-\alpha x^{g^{\lambda}}) \ldots (1-\alpha x^{g^{(\nu-1)\lambda}}) \end{aligned}\]
ist, so verwandelt sich dieser Ausdruck leicht in den folgenden:
\[l\left(\frac{E(\alpha)}{E(1)}\right) \equiv \sum\limits_{0}^{p-2}{}_{i} \sum\limits_{0}^{\lambda-2}{}_{h} i\gamma^{-2nh} l\left(\frac{1-\alpha^{\gamma^{h}}x^{g^{i}}}{1-x^{g^{i}}}\right), \Mo{\lambda}.\]

Ich mache jetzt von der allgemeinen Formel meiner Abhandlung (Bd. 44. S. \Go{or-f-K40-134}{134}) Gebrauch, nämlich von der Formel
\[\sum\limits_{0}^{\lambda-2}\Sic{509} \gamma^{-kh} l\left(\frac{\varphi(\alpha^{\gamma^{h}})}{\varphi(1)}\right) \equiv \frac{d_0^{k} l \varphi(e^{v})}{dv^{k}} X_k(\alpha), \Mo{\lambda},\] \NFolio{K42}{225}in welcher
\[X_k(\alpha) = \alpha + \gamma^{-k}\alpha^{\gamma} + \gamma^{-2k}\alpha^{\gamma^{2}} + \cdots + \gamma^{-(\lambda-2)k}\alpha^{\gamma^{\lambda-2}}\]
ist, und vermöge deren, wenn \(\varphi(\alpha)\) hier gleich \(1-\alpha x^{g^{i}}\) angenommen wird, der gefundene Ausdruck sich in folgenden verwandelt:
\[l\left(\frac{E(\alpha)}{E(1)}\right) \equiv \sum\limits_{0}^{p-2}{}_{i} \frac{i d_0^{2n} l(1-e^{v}x^{g^{i}})}{dv^{2n}} X_{2n}(\alpha), \Mo{\lambda},\]
oder, wenn der Kürze wegen
\[\sum\limits_{0}^{p-2}{}_{i} \frac{i d_0^{2n} l(1-e^{v}x^{g^{i}})}{dv^{2n}} \equiv D_n, \Mo{\lambda}, \tag{14.}\]
gesetzt wird, in
\[l\left(\frac{E(\alpha)}{E(1)}\right) \equiv D_n X_{2n}(\alpha), \Mo{\lambda}.\]

Für die zusammengesetzte Kreistheilungs-Einheit \(E_n(\alpha)\), dieselbe, welche oben in (\Go{or-19-sII}{§. II}.) vollständig definirt wurde, hat man aber nach (S. \Go{or-f-K40-139}{139}.) der erwähnten Abhandlung:
\[l\left(\frac{E_n(\alpha)}{E_n(1)}\right) \equiv \frac{(-1)^{n+1}(\gamma^{2n}-1)B_n}{4n} X_{2n}(\alpha), \Mo{\lambda},\]
wo \(B_n\) die \(n^{\text{te}}\) \Name{Bernoulli}sche Zahl bezeichnet. Also wenn \(M_n\) durch die Congruenz
\[\EqKey{or-eq-906-15}\frac{(-1)^{n+1}(\gamma^{2n}-1)B_n}{4n} \cdot M_n \equiv D_n, \Mo{\lambda}, \tag{15.}\]
bestimmt wird, so ist
\[l\left(\frac{E(\alpha)}{E(1)}\right) \equiv M_n . l\left(\frac{E_n(\alpha)}{E_n(1)}\right);\]
woraus nach der bekannten Theorie dieser logarithmischen Ausdrücke und der Einheiten, ohne Schwierigkeit
\[E(\alpha) = \mathrm{E}_n(\alpha)^{M_n}, \tag{16.}\]
folgt, und wo die gesuchte Bestimmung der Einheit \(E(\alpha)\) in der Gleichung \Go{or-eq-897-12}{(12.)} liegt.

Das besondere Reciprocitätsgesetz, welches hier entwickelt werden soll, liegt nur in der Congruenz \Go{or-eq-906-15}{(15.)}, welche \(M_n\) und \(D_n\) verbindet. Diese Größen lassen sich nämlich beide durch die Indices der complexen Primzahlen \(f(\alpha^{\gamma})\), \(f(\alpha^{\gamma^{2}})\), \(\ldots\) \(f(\alpha^{\gamma^{\lambda-2}})\), in Beziehung auf den Modul \(f(\alpha)\) genommen, ausdrücken, so daß diese Congruenz für die verschiedenen Werthe \(1\), \(2\), \(3\), \(\ldots\) \(\frac{1}{2}(\lambda-3)\) von \(n\), ebensoviele Reciprocitätsgleichungen giebt, aus welchen \NFolio{K42}{226}das einfache Gesetz, wie ich es längst durch Induction gefunden hatte, sich leicht entwickeln läßt. Ich beginne mit der Entwickelung der Größe
\[D_n \equiv \sum\limits_{0}^{p-2}{}_{i} \frac{i d_0^{2n} l(1-e^{v}x^{g^{i}})}{dv^{2n}}, \Mo{\lambda}.\]

Zunächst hat man
\[\frac{dl(1-e^{v}x)}{dv} = \frac{-e^{v}x}{1-e^{v}x};\]
was auf folgende Form gebracht werden kann:
\[\frac{-e^{v}x}{1-e^{v}x} = \frac{x + (1+e^{v})x^{2} + (1+e^{v}+e^{2v})x^{3} + \cdots + (1+e^{v}+\cdots+e^{(p-1)v})x^{p}}{1+e^{v}+e^{2v}+\cdots+e^{(p-1)v}},\]
deren Richtigkeit sogleich durch Multiplication mit dem Nenner \(1-e^{v}x\) ersichtlich wird. Bildet man nun den \((2n-1)^{\text{ten}}\) Differentialquotienten dieses Bruchs, und setzt darin \(v = 0\), so werden alle Differentialquotienten des Nenners \(1+e^{v}+\cdots+e^{(p-1)v}\), vom ersten bis zum \((2n-1)^{\text{ten}}\), congruent \emph{Null}, für den Modul \(\lambda\); dieser Nenner selbst aber wird congruent \emph{Eins}. Die Differentialquotienten dieses Bruchs sind daher für \(v = 0\) nur den Differentialquotienten seines Zählers für \(v = 0\) congruent. Man erhält also:
\[\begin{aligned} \frac{d_0^{2n} l(1-e^{v}x)}{dv^{2n}} \equiv 1^{2n-1}x^{2} &+ (1^{2n-1}+2^{2n-1})x^{3} + \cdots\\ &+ (1^{2n-1}+2^{2n-1}+\cdots+(p-1)^{2n-1})x^{p}, \end{aligned}\]
oder, wenn der Kürze wegen
\[1^{2n-1}+2^{2n-1}+3^{2n-1}+\cdots+(k-1)^{2n-1} = S_{2n-1}(k)\]
gesetzt wird, und wenn man beachtet, daß \(S_{2n-1}(p) \equiv 0\) für den Modul \(\lambda\) ist, so hat man
\[\frac{d_0^{2n} l(1-e^{v}x)}{dv^{2n}} \equiv \sum\limits_{2}^{p-1}{}_{k} S_{2n-1}(k)x^{k}, \Mo{\lambda},\]
und demgemäß:
\[D_n \equiv \sum\limits_{0}^{p-2}{}_{i} \sum\limits_{2}^{p-1}{}_{k} i S_{2n-1}(k)x^{kg^{i}}, \Mo{\lambda}.\]

Setzt man in dem Exponenten von \(x\), \(g^{\operatorname{Ind.} k}\) statt \(k\) und verwandelt \(i\) in \(i-\operatorname{Ind.} k\), wobei man dem veränderten \(i\) wieder genau dieselben Werthe \(i = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots p-2\) lassen kann, so wird
\[D_n \equiv \sum\limits_{0}^{p-2}{}_{i} \sum\limits_{2}^{p-1}{}_{k} (i-\operatorname{Ind.} k)S_{2n-1}(k)x^{g^{i}},\]
und da \(\sum\limits_{2}^{p-1}{}_{k} S_{2n-1}(k) \equiv 0, \Mo{\lambda}\), \(\sum\limits_{0}^{p-2}{}_{i} x^{g^{i}} = -1\) ist, so fällt \(x\) aus dieser Congruenz \NFolio{K42}{227}gänzlich weg, und es wird
\[D_n \equiv \sum\limits_{2}^{p-1}{}_{k} S_{2n-1}(k)\operatorname{Ind.} k, \Mo{\lambda}.\]

Dieser Ausdruck wird zu dem vorliegenden Zwecke weiter auf folgende Weise eingerichtet. Zunächst wird die einfache Summe, indem man \(k+h\lambda\) statt \(k\) setzt, in folgende Doppelsumme verwandelt:
\[D_n \equiv \sum\limits_{1}^{\lambda-1}{}_{k} \sum\limits_{0}^{\nu-1}{}_{h} S_{2n-1}(k)\operatorname{Ind.}(k+h\lambda).\]
Sodann ist
\[\operatorname{Ind.}(k+h\lambda) \equiv \operatorname{Ind.}(k\nu+h\lambda\nu) - \operatorname{Ind.} \nu,\]
und da \(\lambda\nu = p-1\) ist, und da die Vielfachen von \(p\) innerhalb der Indices weggelassen werden können,
\[\operatorname{Ind.}(k+h\lambda) \equiv \operatorname{Ind.}(k\nu-h) - \operatorname{Ind.} \nu,\]
also
\[\sum\limits_{0}^{\nu-1}{}_{h} \operatorname{Ind.}(k+h\lambda) \equiv \operatorname{Ind.}\left(\frac{\Pi k\nu}{\Pi(k-1)\nu}\right) - \nu\operatorname{Ind.} \nu,\]
wenn \(\Pi(r) = 1.2.3 \ldots r\) oder
\[\sum\limits_{0}^{\nu-1}{}_{h} \operatorname{Ind.}(k+h\lambda) \equiv \operatorname{Ind.}\left(\frac{\Pi k\nu}{\Pi(k-1)\nu \Pi\nu}\right) - \nu\operatorname{Ind.} \nu + \operatorname{Ind.} \Pi\nu \text{ ist.}\]
Erwägt man nun, daß \(\sum\limits_{1}^{\lambda-1}{}_{k} S_{2n-1}(k) \equiv 0\) ist, so folgt hieraus:
\[D_n \equiv \sum\limits_{1}^{\lambda-1}{}_{k} S_{2n-1}(k)\operatorname{Ind.}\left(\frac{\Pi k\nu}{\Pi(k-1)\nu \Pi\nu}\right), \Mo{\lambda}.\]

Der in diesem Ausdrucke vorkommende Binomialcoëfficient kann durch eine der von \Name{Jacobi} mit \(\Psi_k(\alpha)\) bezeichneten complexen Kreistheilungszahlen ersetzt werden. Aus der Theorie der Kreistheilung (M. s. eine Notiz von \Name{Jacobi} über die Kreistheilung und ihre Anwendung auf Zahlentheorie in den Monatsberichten der Berliner Akademie vom Jahre 1837, abgedruckt in diesem Journal Bd. 30. S. 166 etc.) hat man nämlich:
\[\begin{gathered} F(\alpha, x) = x + \alpha x^{g} + \alpha^{2}x^{g^{2}} + \cdots + \alpha^{p-2}x^{g^{p-2}},\\ \frac{F(\alpha^{-1}, x)F(\alpha^{-k}, x)}{F(\alpha^{-(k+1)}, x)} = \Psi_k(\alpha^{-1}), \end{gathered}\]
und wenn \(g^{\nu}\) statt \(\alpha\) gesetzt wird:
\[\Psi_{k-1}(g^{-\nu}) \equiv -\frac{\Pi k\nu}{\Pi(k-1)\nu \Pi\nu}, \Mo{p}.\] \NFolio{K42}{228}Wird nun \(f(\alpha)\) als derjenige ideale Primfactor von \(p\) betrachtet, welcher in \(g^{\nu}-\alpha\) enthalten ist, so daß
\[g^{\nu} \equiv \alpha, \Mo{f(\alpha)}\]
ist, so ist
\[\Psi_{k-1}(\alpha^{-1}) \equiv -\frac{\Pi k\nu}{\Pi(k-1)\nu \Pi\nu}, \Mo{f(\alpha)}.\]
Also, wenn das Zeichen Ind. nicht mehr auf den Modul \(p\), sondern nur auf den Modul \(f(\alpha)\), Factor von \(p\), bezogen wird, kann \(D_n\) folgendermaßen dargestellt werden:
\[D_n = \sum\limits_{2}^{\lambda-1}{}_{k}\Sic{510} S_{2n-1}(k)\operatorname{Ind.} \Psi_{k-1}(\alpha^{-1}), \Mo{\lambda}.\]

Es ist noch die complexe Zahl \(\Psi_{k-1}(\alpha^{-1})\) in ihre Primfactoren, welche zugleich Primfactoren von \(p\) sind, zu zerlegen. Aus der von mir angegebenen Zerlegung der \(\lambda^{\text{ten}}\) Potenz des \Name{Lagrange}schen Ausdrucks \(F(\alpha, x)\) der Kreistheilung, welche, wenn allgemein \(\left|\frac{b}{a}\right|\) die kleinste positive Zahl bezeichnet, die der Congruenz \(ax \equiv b, \Mo{\lambda}\), genügt, folgendermaßen dargestellt werden kann:
\[F(\alpha^{-1}, x)^{\lambda} = \pm\alpha^{5}\Sic{511}f(\alpha)^{\left|\frac{1}{1}\right|} . f(\alpha^{2})^{\left|\frac{1}{2}\right|} . f(\alpha^{3})^{\left|\frac{1}{3}\right|} \ldots f(\alpha^{\lambda-2}\Sic{512})^{\left|\frac{1}{\lambda-1}\right|},\]
erhält man sehr leicht:
\[\Psi_{k-1}(\alpha^{-1}) = \pm\prod\limits_{1}^{\lambda-1}{}_{h} f(\alpha^{h})^{\left(\frac{\left|\frac{1}{h}\right|+\left|\frac{k-1}{h}\right|-\left|\frac{k}{h}\right|}{\lambda}\right)}\]
und demnach
\[D_n \equiv \sum\limits_{2}^{\lambda-1}{}_{k} \sum\limits_{1}^{\lambda-1}{}_{h} S_{2n-1}(k)\left(\frac{\left|\frac{1}{h}\right|+\left|\frac{k-1}{h}\right|-\left|\frac{k}{h}\right|}{\lambda}\right)\operatorname{Ind.} f(\alpha^{h}), \Mo{\lambda},\]
wo, wenn \(f\left(\alpha^{\gamma^{h}}\right)\) ideal und \(H\) der kleinste Exponent ist, für welchen \(f\left(\alpha^{\gamma^{h}}\right)^{H}\) \emph{wirklich} wird, die Bedeutung des \(\operatorname{Ind.} f\left(\alpha^{\gamma^{h}}\right)\) als gleich \(\frac{1}{H} \operatorname{Ind.} f\left(\alpha^{\gamma^{h}}\right)^{H}\) anzusehen ist.

Man setze nun statt \(S_{2n-1}(k)\) die in Beziehung auf den Modul \(\lambda\) congruente Reihe \(S_{(2n-1)\lambda}(k)\) und multiplicire mit \(\lambda\), so erhält man
\[\lambda D_n \equiv \sum\limits_{2}^{\lambda-1}{}_{k} \sum\limits_{1}^{\lambda-1}{}_{h} S_{(2n-1)\lambda}(k)\left(\left|\frac{1}{h}\right|+\left|\frac{k-1}{h}\right|-\left|\frac{k}{h}\right|\right)\operatorname{Ind.} f(\alpha^{h}), \Mo{\lambda^{2}}.\]

Nun ist aus den bekannten Formeln für die Potenzsummen der natürlichen Zahlen leicht zu zeigen, daß
\[\sum\limits_{2}^{\lambda-1}{}_{k} S_{(2n-1)\lambda}(k) \equiv -\sum\limits_{1}^{\lambda-1}{}_{k} k^{(2n-1)\lambda+1} \text{ und}\]
\NFolio{K42}{229}\[\begin{gathered} \sum\limits_{2}^{\lambda-1}{}_{k} S_{(2n-1)\lambda}(k)\left(\left|\frac{k-1}{h}\right|-\left|\frac{k}{h}\right|\right) \equiv \sum\limits_{1}^{\lambda-1}{}_{k} k^{(2n-1)\lambda}\left|\frac{k}{h}\right| \equiv h^{(2n-1)\lambda} . \sum\limits_{1}^{\lambda-1}{}_{k} k^{(2n-1)\lambda+1},\\ \sum\limits_{1}^{\lambda-1}{}_{k} k^{(2n-1)\lambda+1} \equiv \frac{(-1)^{n+1}B_n\lambda}{2n} \end{gathered}\]
für den Modul \(\lambda^{2}\) ist. Setzt man diese Werthe hinein, so wird sich der gemeinschaftliche Factor \(\lambda\) hinwegheben, und man erhält so wieder eine Congruenz für den einfachen Modul \(\lambda\). Setzt man alsdann noch für \(h^{(2n-1)\lambda}\) das einfachere \(h^{2n-1}\) zurück, so ergiebt sich endlich:
\[D_n \equiv \frac{(-1)^{n+1}B_n}{2n} \sum\limits_{2}^{\lambda-1}{}_{h} \frac{h^{2n}-1}{h}\operatorname{Ind.} f(\alpha^{h}), \Mo{\lambda}. \tag{17.}\]

Nachdem so der schwierigste Theil der gegenwärtigen Untersuchung vollendet ist, wende ich mich zur Bestimmung der Größe \(M_n\), die aus der oben gefundenen Gleichung \Go{or-eq-897-12}{(12.)}
\[\begin{gathered} NP(e(\eta)^{s}\mathrm{E}_n(\alpha, \eta))\\ = \varphi(\alpha)^{\lambda}E(\alpha)\left\{f\left(\alpha^{\gamma}\right)^{\gamma^{-2n}-1} f\left(\alpha^{\gamma}\Sic{513}\right)^{\gamma^{-4n}-1} \ldots f\left(\alpha^{\gamma^{\lambda-2}}\right)^{\gamma^{-2(\lambda-2)n}-1}\right\}^{s} \end{gathered}\]
entwickelt werden muß, in welcher
\[E(\alpha) = \mathrm{E}_n(\alpha)^{M_n} \text{ und } s \equiv \frac{-2\operatorname{Ind.} \mathrm{E}_n(\alpha)}{\gamma^{2n}-1}, \Mo{\lambda} \text{ ist.}\]

Man erhebe beide Seiten dieser Gleichung zur Potenz \(p\), und mache daraus eine Congruenz für den Modul \(p\). Für diesen Modul wird, wie bekannt, die \(p^{\text{te}}\) Potenz jeder complexen Zahl, welche \(\alpha\) und \(x\), oder auch die Perioden \(\eta\), \(\eta_1\), \(\ldots\) \(\eta_{\lambda-1}\) enthält, einer complexen Zahl congruent, welche nur \(\alpha\) enthält; also wird die \(p\)te Potenz von \(P(e(\eta)^{s}\mathrm{E}_n(\alpha, \eta))\) einer complexen Zahl \(F(\alpha)\) congruent und mithin wird
\[N(Pe(\eta)^{s}\mathrm{E}_n(\alpha, \eta))^{p} \equiv F(\alpha)^{\lambda}, \Mo{p}.\]

Die \(p^{\text{te}}\) Potenz einer nur \(\alpha\) allein enthaltenden complexen Zahl aber ist dieser complexen Zahl selbst congruent, wenn nämlich, wie hier, \(p = \nu\lambda+1\) ist. Die obige Gleichung giebt daher folgende Congruenz:
\[F(\alpha)^{\lambda} \equiv \varphi(\alpha)^{\lambda}\mathrm{E}_n(\alpha)^{M_n}\left\{f\left(\alpha^{\gamma}\right)^{\gamma^{-2n}-1} . f\left(\alpha^{\gamma^{2}}\right)^{\gamma^{-4n}-1} \ldots f\left(\alpha^{\gamma^{\lambda-2}}\right)^{\gamma^{-2(\lambda-2)n}-1}\right\}^{s}\]
für den Modul \(p\), und darum auch für den Modul \(f(\alpha)\), welcher ein Primfactor von \(p\) ist. Nimmt man nun auf beiden Seiten dieser Congruenz die Indices in Beziehung auf den Modul \(f(\alpha)\), und setzt für \(s\) seinen oben gefundenen Werth, so erhält man:
\NFolio{K42}{230}\[0 \equiv M_n\operatorname{Ind.} \mathrm{E}_n(\alpha) - \frac{2\operatorname{Ind.} \mathrm{E}_n(\alpha)}{\gamma^{2n}-1} \cdot \sum\limits_{1}^{\lambda-2}{}_{i} (\gamma^{-2ni}-1)\operatorname{Ind.} f(\alpha^{\gamma^{i}}), \Mo{\lambda}.\]
Unter der Voraussetzung, daß \(\operatorname{Ind.} \mathrm{E}_n(\alpha)\) nicht congruent Null ist, für den Modul \(\lambda\), kann man \(\operatorname{Ind.} \mathrm{E}_n(\alpha)\) aufheben, und man findet dann folgenden Ausdruck von \(M_n\):
\[M_n \equiv \frac{2}{\gamma^{2n}-1} \sum\limits_{1}^{\lambda-2}{}_{i} (\gamma^{-2ni}-1)\operatorname{Ind.} f(\alpha^{\gamma^{i}}), \Mo{\lambda}. \tag{18.}\]

Die gefundenen Ausdrücke von \(D_n\) und \(M_n\) sind nun in die Congruenz
\[\frac{(-1)^{n+1}(\gamma^{2n}-1)B_n}{4n} \cdot M_n \equiv D_n, \Mo{\lambda},\]
zu setzen, wodurch dieselbe, nach Aufhebung der gemeinschaftlichen Factoren, folgende Gestalt annimmt:
\[\sum\limits_{1}^{\lambda-2}{}_{i} (\gamma^{-2ni}-1)\operatorname{Ind.} f(\alpha^{\gamma^{i}}) \equiv \sum\limits_{2}^{\lambda-1}{}_{h} \frac{h^{2n}-1}{1}\Sic{514} \operatorname{Ind.} f(\alpha^{h}).\]
Setzt man \(h \equiv \gamma^{-i}\), so wird
\[\sum\limits_{1}^{\lambda-2}{}_{i} (\gamma^{-2ni}-1)(\operatorname{Ind.} f(\alpha^{\gamma^{i}}) - \gamma^{i}\operatorname{Ind.} f(\alpha^{\gamma^{-i}})) \equiv 0.\]
Multiplicirt man mit \(\gamma^{2nk}\), wo \(k\) jede beliebige der Zahlen \(1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\) bedeuten kann, jedoch mit Ausschluß von \(k = \frac{1}{2}(\lambda-1)\), und nimmt die Summe in Beziehung auf \(n = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots \frac{1}{2}(\lambda-3)\), so wird dieselbe stets congruent Null; mit alleiniger Ausnahme des Falles \(i = k\), für welchen sich
\[\operatorname{Ind.} f(\alpha^{\gamma^{k}}) \equiv \gamma^{k}\operatorname{Ind.} f(\alpha^{\gamma^{-k}}), \Mo{\lambda} \tag{19.}\]
ergiebt.

Diese Congruenz stellt das gesuchte einfache Reciprocitätsgesetz unter je zwei complexen Primfactoren einer und derselben Primzahl \(p\) dar. Dasselbe kann in den Zeichen, welche für \(\lambda^{\text{te}}\) Potenzreste den \Name{Legendre}schen für quadratische nachgebildet sind, folgendermaßen dargestellt werden:
\[\left(\frac{f(\alpha^{\gamma^{k}})}{f(\alpha)}\right) = \left(\frac{f(\alpha)}{f(\alpha^{\gamma^{k}})}\right). \tag{20.}\]
Nach der Definition des \Name{Legendre}schen Zeichens hat man nämlich:
\[\left(\frac{f(\alpha^{\gamma^{k}})}{f(\alpha)}\right) = \alpha^{\operatorname{Ind.} f(\alpha^{\gamma^{k}})},\]
also auch
\[\left(\frac{f(\alpha^{\gamma^{-k}})}{f(\alpha)}\right) = \alpha^{\operatorname{Ind.} f(\alpha^{\gamma^{-k}})},\] \NFolio{K42}{231}und wenn \(\alpha\) in \(\alpha^{\gamma^{k}}\) verwandelt wird:
\[\left(\frac{f(\alpha)}{f(\alpha^{\gamma^{k}})}\right) = \alpha^{\gamma^{k}\operatorname{Ind.} f(\alpha^{\gamma^{-k}})};\]
woraus die Übereinstimmung beider Darstellungen dieses Reciprocitätsgesetzes erhellet.

Da der Fall \(k = \frac{1}{2}(\lambda-1)\) oben ausgeschlossen werden mußte, so sagt dieses Reciprocitätsgesetz über den Index des einen complexen Primfactors \(f(\alpha^{-1})\) nichts aus. Dieser Mangel läßt sich durch diejenige Reciprocitätsgleichung, welche die von mir gefundene Formel der Kreistheilung giebt, leicht ergänzen. Aus dem Ausdrucke
\[F(\alpha^{-1}, x)^{\lambda} = \pm\alpha^{s}f(\alpha)^{1}f(\alpha^{\gamma})^{\gamma_{-1}}f(\alpha^{\gamma^{2}})^{\gamma_{-2}} \ldots f(\alpha^{\gamma^{\lambda-2}})^{\gamma_{-(\lambda-2)}},\]
in welchem für primäre Werthe von \(f(\alpha)\) die Einheit \(\alpha^{s}\) gleich Eins wird, erhält man nämlich, wenn man auf beiden Seiten durch \(p = f(\alpha) . f(\alpha^{\gamma}) \ldots f(\alpha^{\gamma^{\lambda-2}})\) dividirt und die Indices in Beziehung auf den Modul \(f(\alpha)\) nimmt:
\[0 \equiv \sum\limits_{1}^{\lambda-2}{}_{h} (\gamma^{-h}-1)\operatorname{Ind.} f(\alpha^{\gamma^{h}}), \Mo{\lambda}.\]
Fasset man in dieser Summe je zwei vom Anfange und Ende gleich weit entfernte Glieder zusammen, so wird, vermöge des oben bewiesenen Reciprocitätsgesetzes, die Summe derselben congruent Null, und es bleibt nur das mittelste Glied, nämlich \(-2\operatorname{Ind.} f(\alpha^{-1})\) übrig. Man erhält also
\[\operatorname{Ind.} f(\alpha^{-1}) \equiv 0, \Mo{\lambda}, \tag{21.}\]
oder, nach der \Name{Legendre}schen Bezeichnung:
\[\left(\frac{f(\alpha^{-1})}{f(\alpha)}\right) = 1. \tag{22.}\]

Nach ähnlichen Methoden, jedoch nicht ohne Anwendung einiger andern Hülfsmittel, welche ziemlich bedeutende Vorarbeiten erfordern, habe ich auch den Beweis des allgemeinen Reciprocitätsgesetzes für zwei verschiedene nicht congruente complexe Primzahlen gesucht. Dieser allgemeinere Beweis aber leidet, eben so wie der hier gegebene, an dem Mangel, daß er, auch für Potenzreste von einem bestimmten Exponenten \(\lambda\), \emph{nicht alle} complexen Primzahlen umfasset, weil die obige Voraussetzung, daß \(\operatorname{Ind.} \mathrm{E}_n(\alpha)\) für den Modul \(\lambda\) nicht congruent Null sein darf, und zwar für keinen der Werthe \(n = 1,\penalty300  2,\penalty300  3,\penalty300  \ldots \frac{1}{2}(\lambda-3)\), nicht für alle Primzahlen \(f(\alpha)\) erfüllt wird. Für \(\lambda = 5\), also für die \emph{fünften} Potenzreste, giebt es folgende acht Primzahlen \NFolio{K42}{232}unter Tausend, für deren complexe Primfactoren \(\operatorname{Ind.} \mathrm{E}_n(\alpha) \equiv 0, \Mo{5}\) ist nämlich: \(p = 211\), \(281\), \(421\), \(461\), \(521\), \(691\), \(881\) und \(991\), auf welche also auch der vorstehende Beweis des Reciprocitätsgesetzes unter conjugirten Primzahlen sich nicht erstreckt, obgleich, wie die wirkliche Ausrechnung mit Hülfe der Tafeln des Canon arithmeticus von \Name{Jacobi} leicht ergiebt, dasselbe auch für diese vollständig richtig ist. Sollte es mir nicht gelingen, diese Unvollständigkeit der auf die Ausdrücke \(P\varepsilon(\alpha, x)\) gegründeten Beweise der Reciprocitätsgesetze zu entfernen, so würde ich genöthigt sein, den Weg, welchen ich seit mehreren Jahren ausdauernd verfolgt habe, gänzlich zu verlassen und einen andern zu suchen.

Breslau, den 31. August 1854.

\selectlanguage{french}\frenchspacing\NoAutoSpacing
\UnitStart{20}{PAPER 20}{20. Résolvante de Lagrange (1855)}
\Source{\emph{Atti dell'Accademia pontificia de' Nuovi Lincei} 6 (1855), pp.~237--241}
\PaperTitle{Note sur une expression analogue à la résolvante de Lagrange pour l'équation \(z^{p} = 1\)\Fn{Comunicata dal Segretario, nella sessione del 3 giugno 1855.}}
\noindent \NFolio{K41}{237}Soit proposée l'expression
\[(\beta, z) = z + \beta z^{g} + \beta^{2} z^{g^{2}} + \beta^{3} z^{g^{3}} + \ldots + \beta^{p^{a-1}(p-1)-1} z^{g^{p^{a-1}(p-1)-1}},\]
où \(z\) désigne une racine primitive de l'équation \(z^{p^{a}} = 1\), \(p\) un nombre premier impair, \(g\) une racine primitive de la congruence \(g^{p^{a-1}(p-1)} \equiv 1, \mo{p^{a}}\), et \(\beta\) une racine quelconque de l'équation \(\beta^{p^{a-1}(p-1)} = 1\). La racine \(\beta\) peut être composée d'une racine quelconque \(\omega\) de l'équation \(\omega^{p-1} = 1\), et d'une \emph{\(p\)ième} puissance de la racine \(z\); on pourra donc poser: \(\beta = \omega z^{rp}\), \(r\) désignant un nombre entier quelconque. Ainsi l'expression proposée peut être mise sous cette forme
\[(\beta, z) = (\omega z^{rp}, z) = \sum \omega^{h} z^{rph+g^{h}},\]
où la somme indiquée par le signe \(\sum\), s'étend sur les valeurs de \(h = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p^{a-1}(p-1)-1\). Le cas \(a = 1\), dans lequel l'expression proposée donne la résolvante même de Lagrange, étant exclu de cette discussion, posons \(h + p^{a-2}(p-1)i\) au lieu de \(h\), et changeons le\Sic{515} simple somme en une somme double; nous aurons
\[(\omega z^{rp}, z) = \sum\sum \omega^{h} z^{rph+rp^{a-1}(p-1)i+g^{h+p^{a-2}(p-1)i}},\]
pour \(h = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p^{a-2}(p-1)-1\), \(i = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p-1\). Pour effectuer la sommation par rapport à \(i\), on déterminera le nombre \(e'\) par l'équation
\[g^{p-1} = 1 + e'p,\]
d'où, en élevant à la puissance de l'exposant \(p^{a-2}i\), et rejetant les multiples de \(p^{a}\), on aura:
\[g^{p^{a-2}(p-1)i} \equiv 1 + e'p^{a-1}i, \mo{p^{a}},\]
ce qui, substitué dans la double somme, donne
\NFolio{K41}{238}\[(\omega z^{rp}, z) = \sum\sum \omega^{h} z^{rph+g^{h}+(e'g^{h}-r)p^{a-1}i}.\]
Maintenant on voit, que la somme par rapport à \(i\), est toujours égale à zéro, excepté le cas, que \(e'g^{h}-r \equiv 0, \mo{p}\), dans lequel cette somme devient égale à \(p\). On en conclut d'abord:

\emph{Si \(r\) est un multiple de \(p\), l'expression \((\omega z^{rp}, z)\) est égale à zero\Sic{516};} car alors la condition \(e'g^{h} \equiv r, \mo{p}\), ne peut être satisfaite pour aucune valeur de \(h\) puisque, \(g\) étant racine primitive pour le module \(p^{a}\), \(e'\) n'est pas divisible par \(p\).

Soit donc \(r\) un nombre premier à \(p\), soit de plus \(\varrho\) un nombre satisfaisant à la congruence \(e'g^{\varrho} \equiv r, \mo{p}\), toutes les valeurs de \(h\), pour lesquelles la somme, prise par rapport à \(i\), n'est pas égale à zéro, mais égale à \(p\), seront comprises dans la formule \(\varrho + (p-1)k\), et de là cette double somme se réduit à
\[(\omega z^{rp}, z) = p\omega^{\varrho} \sum z^{rp\varrho+rp(p-1)k+g^{\varrho+(p-1)^{k}}}\Sic{517},\]
pour \(k = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p^{a-2}-1\).

Si on fait \(\omega = 1\), on aura comme cas spécial
\[(z^{rp}, z) = p \sum z^{rp\varrho+rp(p-1)k+g^{\varrho+(p-1)^{k}}}\Sic{518};\]
et, en substituant cette somme dans l'expression générale,
\[(\omega z^{rp}, z) = \omega^{\varrho}(z^{rp}, z),\]
ce qui montre, \emph{que la racine \(\omega\) n'entre dans l'expression \((\omega z^{rp}, z)\), que comme simple facteur \(\omega^{\varrho}\), et qu'elle n'y entre nullement si \(\varrho \equiv 0, \mo{p-1}\), c'est à dire si \(r \equiv e', \mo{p}\).}

L'expression trouvée de \((\omega z^{rp}, z)\) est encore susceptible de simplifications ultérieurs\Sic{519}, qu'on obtient en mettant \(k + p^{a-3}i\) au lieu de \(k\), ce qui donne, en supposant \(a > 3\).
\[(\omega z^{rp}, z) = p\omega^{\varrho} \sum\sum z^{rp\varrho+rp(p-1)k+rp^{a-2}(p-1)i+g^{\varrho+(p-1)k+p^{a-3}(p-1)i}},\]
pour \(k = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p^{a-3}-1\), \(i = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p-1\). Ayant déjà posé \(g^{p-1} = 1 + e'p\), on a, en élevant à la puissance de l'exposant \(p^{a-3}i\), et rejetant les multiples de \(p^{a}\),
\NFolio{K41}{239}\[g^{p^{a-3}(p-1)i} \equiv 1 + e'p^{a-2}i - \frac{e'^{2}p^{a-1}i}{2} \mo{p^{a}},\]
ce qui, substitué dans la somme précédente, donne
\[(\omega z^{rp}, z) = p\omega^{\varrho} \sum\sum z^{rp\varrho+rp(p-1)k+rp^{a-2}(p-1)i+g^{r+(p-1)k}\left(1+e'p^{a-2}i-\frac{e'^{2}p^{a-1}i}{2}\right)}\Sic{520}.\]
Ici la somme par rapport aux valeurs de \(i = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p-1\) est aussi égale à zéro, à l'exception des cas où l'on a
\[r(p-1) + g^{\varrho+(p-1)k} \left(e' - \frac{e'^{2}p}{2}\right) \equiv 0, \mo{p^{2}},\]
dans lesquels cette somme est égale à \(p\). Soit donc \(\varrho'\) une valeur de \(\varrho + (p-1)k\), satisfaisante à la condition
\[r(p-1) + g^{\varrho'} \left(e' - \frac{e'^{2}p}{2}\right) \equiv 0, \mo{p^{2}},\]
toutes les autres valeurs convenables de \(\varrho + (p-1)k\), seront comprises dans la forme \(\varrho' + p(p-1)h\), donc l'expression donnée se réduit à
\[(\omega z^{rp}, z) = p^{2}\omega^{\varrho} \sum z^{rp\varrho'+rp^{2}(p-1)h+g^{\varrho'+p(p-1)h}},\]
pour \(h = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p^{a-4}-1\).

Si \(a\) est plus grand que 5, on changera de nouveau cette simple somme en une somme double, en prenant \(h + p^{a-5}i\) au lieu de \(h\), où les sommes sont relatives aux valeurs de \(h = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p^{a-5}-1\), \(i = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p-1\); alors effectuant la sommation par rapport à \(i\), on trouvera
\[(\omega z^{rp}, z) = p^{3}\omega^{\varrho} \sum z^{rp\varrho+rp^{3}(p-1)k+g^{\varrho''+p^{2}(p-1)k}}\Sic{521},\]
pour \(k = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p^{a-6}-1\), où le nombre \(\varrho''\) est déterminé par la congruence
\[r(p-1) + g^{\varrho''} \left(e' - \frac{e'^{2}p}{2} + \frac{e'^{3}p^{2}}{3}\right) \equiv 0, \mo{p^{3}}.\]
La même réduction réitérée indéfiniment, donne le resultat\Sic{522} plus général
\[(\omega z^{rp}, z) = p^{n}\omega^{\varrho} \sum z^{rp\varrho+p^{n}(p-1)k+g^{\varrho+p^{n-1}(p-1)^{k}}}\Sic{523}\Sic{524},\]
où le nombre \(n\) est supposé \(\leqq \frac{a}{2}\), le nombre \(\varrho\) doit satisfaire à la condition \NFolio{K41}{240}\[r(p-1) + g^{\varrho} \left(e' - \frac{e'^{2}p}{2} + \frac{e'^{3}p^{2}}{3} - \ldots \frac{(-1)^{n-1}e'^{n}p^{n-1}}{n}\Sic{525}\right.\Sic{526}, \mo{p^{n}},\]
et la somme s'étend aux valeurs de \(k = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p^{a-2n}-1\).

Il faut maintenant distinguer les deux cas où \(a\) est pair, ou impair. Soit donc 1° \(a\) un nombre pair, on prendra \(n = \frac{a}{2}\), alors, la somme par rapport à \(k\), n'ayant qu'un seul terme, provenant de la valeur \(k = 0\), on aura
\[(\omega z^{rp}, z) = p^{\frac{a}{2}}\omega^{\varrho}z^{rp\varrho+g^{\varrho}},\]
où le nombre \(\varrho\) est déterminé par la congruence
\[r(p-1) + g^{\varrho} \left(e' - \frac{e'^{2}p}{2} + \frac{e'^{3}p^{2}}{3} - \ldots - \frac{(-1)^{\frac{a}{2}}e'^{\frac{a}{2}}p^{\frac{a}{2}-1}}{\frac{a}{2}}\right)\Sic{527}, \mo{p^{\frac{a}{2}}}.\]
Soit 2° \(a\) un nombre impair, on fera \(n = \frac{a-1}{2}\), et on aura
\[(\omega z^{rp}, z) = p^{\frac{a-1}{2}}\omega^{\varrho} \sum z^{rp\varrho+rp^{\frac{a-1}{2}}(p-1)k+g^{\varrho}+p^{\frac{a-3}{2}}(p-1)k}\Sic{528},\]
où la sommation est relative à \(k = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p-1\). Quoique le nombre \(\varrho\) ne doive satisfaire qu'à la condition donnée plus haut, pour \(n = \frac{a-1}{2}\), il convient ici de le borner un peu de plus, de manière qu'il satisfasse à la congruence
\[r(p-1) + g^{\varrho} \left(e' - \frac{e'^{2}p}{2} + \frac{e'^{3}p^{2}}{3} - \ldots \frac{(-1)^{\frac{a-1}{2}}e'^{\frac{a+1}{2}}p^{\frac{a-1}{2}}}{\frac{a+1}{2}}\right)\Sic{529}, \mo{p^{\frac{a+1}{2}}}.\]
Alors si l' on développe la puissance \(g^{p^{\frac{a-3}{2}}(p-1)k}\), et qu'on rejette les multiples de \(p^{a}\), on aura
\[g^{p^{\frac{a+3}{2}}(p-1)k}\Sic{530} \equiv 1 + \frac{e'p^{a-1}k^{2}}{2} + p^{\frac{a-1}{2}}k\left(e' - \frac{e'^{2}p}{2} + \frac{e'^{3}p^{2}}{3} - \ldots \frac{(-1)^{\frac{a-1}{2}}e'^{\frac{a+1}{2}}p^{\frac{a-1}{2}}}{\frac{a+1}{2}}\right),\] \NFolio{K41}{241}pour le module \(p^{a}\), multipliant par \(g^{\varrho}\), et faisant usage de la condition posée pour \(g^{\varrho}\), on en déduit
\[g^{\varrho+p^{\frac{a-3}{2}}(p-1)k} \equiv g^{\varrho} + \frac{rp^{a-1}k^{2}}{2} + r\Sic{531}p^{\frac{a-1}{2}}(p-1)k, \mo{p^{a}},\]
ce qui, substitué dans l'expression trouvée de \((\omega z^{rp}, z)\), donne
\[(\omega z^{rp}, z) = p^{\frac{a-1}{2}}\omega^{\varrho} z^{rp\varrho+g^{\varrho}} \sum z^{\frac{rp^{a-1}k^{2}}{2}}.\]
La somme contenue dans cette formule est généralement connue; pour la représenter sous une forme plus simple, et plus facile à reconnaître, on n'a qu'à poser \(z^{\frac{rp^{a-1}}{2}} = x\), où \(x\) est une racine imaginaire de l'equation\Sic{532} \(x^{p} = 1\), d'où elle devient
\[\sum z^{\frac{rp^{a-1}k^{2}}{2}} = 1 + x^{1} + x^{4} + x^{9} + \ldots + x^{(p-1)^{2}} = \pm(-1)^{\frac{p-1}{4}} . \sqrt{p}.\]
La substitution de cette valeur au lieu de la somme, donne
\[(\omega z^{rp}, z) = \pm(-1)^{\frac{p-1}{4}} . p^{\frac{a}{2}}\omega^{\varrho}z^{rp\varrho+g^{\varrho}}.\]
Ainsi \emph{l'expression proposée \((\omega z^{rp}, z)\), se réduit toujours à la \(a\)}ième \emph{puissance, de la racine quarrée du nombre premier \(p\), multipliée par une certaine puissance, de la racine \(\omega\), et une puissance de la racine \(z\), auxquels\Sic{533}, dans le ca\Sic{534} où \(a\) est impair, et \(p\) un nombre de la forme \(4m+3\), il faut encore ajouter le facteur \(\pm\sqrt{-1}\).}

Observons encore que les résultats trouvés, donnent immédiatement la formule digne de remarque
\[(\omega z^{rp}, z)(\omega^{-1}z^{-rp}, z^{-1}) = p^{a}.\]

\selectlanguage{german}\frenchspacing
\UnitStart{21}{PAPER 21}{21. Perioden und Congruenzwurzeln (1857)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 53 (1857), no.~6, pp.~142--148}
\PaperTitle{Über die den Gaußischen Perioden der Kreistheilung entsprechenden Congruenzwurzeln.}
\NFolio{K46}{142}\Center{(Von Herrn \Name{E. E. Kummer}, Professor in Berlin.)}
Die Theorie der idealen Primfactoren derjenigen complexen Zahlen, welche als einzige Irrationalitäten die Wurzeln der Gleichung \(\alpha^{\lambda} = 1\) enthalten, wo \(\lambda\) eine ungerade Primzahl ist, beruht hauptsächlich darauf, daß allen Perioden, welche aus den Wurzeln der Gleichung
\[\alpha^{\lambda-1} + \alpha^{\lambda-2} + \alpha^{\lambda-3} + \cdots + \alpha^{2} + \alpha + 1 = 0\]
gebildet werden können, gewisse ganze Zahlen entsprechen, welche aus den die Perioden bestimmenden Gleichungen hervorgehen, wenn man dieselben als Congruenzen für bestimmte Moduln betrachtet. Ist \(e\) ein Theiler von \(\lambda-1\), \(e.f = \lambda-1\), und \(\gamma\) eine primitive Wurzel für den Modul \(\lambda\), so giebt der Ausdruck:
\[\eta_k = \alpha^{\gamma^{k}} + \alpha^{\gamma^{k+e}} + \alpha^{\gamma^{k+2e}} + \cdots + \alpha^{\gamma^{k+(f-1)e}}\]
für \(k = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots e-1\), die \(e\) Perioden von je \(f\) Gliedern. Diese sind die Wurzeln einer Gleichung des \(e^{\text{ten}}\) Grades mit ganzzahligen Coefficienten
\[\EqKey{or-eq-932-1}y^{e} + A_1y^{e-1} + A_2y^{e-2} + \cdots + A_e = 0 \tag{1.}\]
und außerdem besteht für dieselben ein System von \(e^{2}\) Gleichungen von der Form
\[\eta_r\eta_{r+k} = \overset{k}{\mu}f + \overset{k}{m}\eta_r + \overset{k}{m}_{1}\eta_{r+1} + \overset{k}{m}_{2}\eta_{r+2} + \cdots + \overset{k}{m}_{e-1}\eta_{r-1} \tag{2.}\]
für \(r = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots e-1\) und \(k = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots e-1\), auf welchen die Rechnung mit den Perioden beruht. Wenn nun \(q\) eine Primzahl ist, deren \(f^{\text{te}}\) Potenz congruent Eins ist, für den Modul \(\lambda\), für welche also
\[q^{f} \equiv 1, \mo{\lambda},\]
so hat die Congruenz:
\[y^{e} + A_1y^{e-1} + A_2y^{e-2} + \cdots + A_e \equiv 0, \mo{q}, \tag{3.}\]
stets die \(e\) realen Congruenzwurzeln
\[y = u, u_1, u_2, \ldots u_{e-1},\]
welche jedoch auch zum Theil einander gleich sein können. Dieses habe ich \NFolio{K46}{143}zuerst in der Abhandlung „Über die Divisoren gewisser Formen u. s. w.“ Bd. 30, pag. \Go{or-f-K23-107}{107} dieses Journals streng bewiesen. In der Abhandlung „Über die Zerlegung der aus Wurzeln der Einheit gebildeten complexen Zahlen in ihre Primfactoren“ Bd. 35, pag. \Go{or-f-K27-327}{327} habe ich sodann gezeigt, daß dieselben Congruenzwurzeln \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\) auch dem Systeme der \(e^{2}\) Congruenzen
\[u_ru_{r+k} \equiv \overset{k}{\mu}f + \overset{k}{m}u_r + \overset{k}{m}_{1}u_{r+1} + \overset{k}{m}_{2}u_{r+2} + \cdots\Sic{535} \overset{k}{m}_{e-1}u_{r-1}, \mo{q}, \tag{4.}\]
für \(x\Sic{536} = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots e-1\), \(k = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots e-1\), genügen, wenn sie in gehöriger, cyklisch vollständig bestimmter Ordnung genommen werden, und daß ganz allgemein jede rationale Gleichung unter den Perioden, als Congruenz für den Modul \(q\) befriedigt wird, wenn anstatt der Perioden die entsprechenden Congruenzwurzeln eingesetzt werden. Dieser wichtige Punct scheint mir noch einer näheren Aufklärung und vollständigeren Begründung zu bedürfen, welche ich hier mit Hülfe einer sehr einfachen, auch für allgemeinere complexe Zahlen anwendbaren Methode, ausführen will.

Ich gehe zu diesem Zwecke wieder von der auch in meinen früheren Untersuchungen benutzten Congruenz aus:
\[x(x-1)(x-2)(x-3) \ldots (x-q+1) \equiv x^{q}-x, \mo{q},\]
welche identisch für jeden Werth des \(x\) erfüllt wird, in der Art, daß wenn das Product auf der einen Seite nach Potenzen von \(x\) entwickelt wird, die Coefficienten der gleichen Potenzen auf beiden Seiten nach dem Modul \(q\) congruent sind. Setzt man in dieser Congruenz \(x = \eta_k\) und bemerkt, daß für jede Primzahl \(q\), welche der Congruenz \(q^{f} \equiv 1, \mo{\lambda}\), genügt, die \(q^{\text{te}}\) Potenz einer jeden Periode von \(f\) Gliedern derselben einfachen Periode congruent ist, nach dem Modul \(q\), daß also
\[\eta_k^{q} \equiv \eta_k, \mo{q},\]
welche, so wie auch die folgenden Congruenzen in denen Perioden vorkommen, in dem Sinne aufzufassen ist, daß wenn man beide Seiten in die lineäre Form \(a\eta + a_1\eta_1 + \cdots + a_{e-1}\eta_{e-1}\) bringt, die Coefficienten der gleichen Perioden auf beiden Seiten einzeln congruent sind nach dem Modul \(q\): so erhält man hieraus die Congruenz:
\[\EqKey{or-eq-933-5}\eta_k(\eta_k-1)(\eta_k-2) \ldots (\eta_k-q+1) \equiv 0, \mo{q}. \tag{5.}\]
Wird nun der Kürze wegen das Product
\[(y-\eta)(y-\eta_1)(y-\eta_2) \ldots (y-\eta_{e-1})\]
oder, was dasselbe ist, die linke Seite der Gleichung \Go{or-eq-932-1}{(1.)} durch \(\varphi(y)\) bezeichnet, \NFolio{K46}{144}so ergiebt diese Congruenz, wenn nach einander \(k = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots e-1\) gesetzt und das Product aller so erhaltenen Congruenzen gebildet wird:
\[\varphi(0) . \varphi(1) . \varphi(2) \ldots \varphi(q-1) \equiv 0, \mo{q^{e}}.\]
Hieraus folgt, daß die Congruenz des \(e^{\text{ten}}\) Grades \(\varphi(y) \equiv 0, \mo{q}\), stets wirkliche Congruenzwurzeln hat. Es sollen nun nur die \emph{von einander verschiedenen} Wurzeln dieser Congruenz in Betracht gezogen werden, deren Anzahl gleich \(h\) sei, und welche durch \(a\), \(a_1\), \(a_2\), \(\ldots\) \(a_{h-1}\) bezeichnet werden sollen. Wenn nun diese \(h\) Zahlen alle diejenigen erschöpfen, welche der Congruenz \(\varphi(y) \equiv 0, \mo{q}\), genügen, so folgt, daß es unter den Zahlen \(0\), \(1\), \(2\), \(3\), \(\ldots\) \(q-1\) außerdem \(q-h\) Zahlen giebt, welche dieser Congruenz nicht genügen, welche durch \(b\), \(b_1\), \(b_2\), \(\ldots\) \(b_{q-h-1}\) bezeichnet werden sollen. Die Zahlen \(a\), \(a_1\), \(\ldots\) \(a_{h-1}\) mit den Zahlen \(b\), \(b_1\), \(\ldots\) \(b_{q-h-1}\) zusammen, erschöpfen so vollständig alle Zahlen \(0\), \(1\), \(2\), \(\ldots\) \(q-1\), deshalb kann die Congruenz \Go{or-eq-933-5}{(5.)} auch folgendermaßen dargestellt werden:
\[(a-\eta_k)(a_1-\eta_k) \ldots (a_{h-1}-\eta_k)(b-\eta_k)(b_1-\eta_k) \ldots (b_{q-h-1}-\eta_k) \equiv 0, \mo{q}.\]
Multiplicirt man diese Congruenz mit dem Producte aller zu \(b-\eta_k\) conjugirten Factoren, ebenso mit dem Producte aller zu \(b_1-\eta_k\) conjugirten Factoren u. s. w., so geht dieselbe über in:
\[(a-\eta_k)(a_1-\eta_k) \ldots (a_{h-1}-\eta_k) . \varphi(b) . \varphi(b_1) \ldots \varphi(b_{q-h-1}) \equiv 0, \mo{q}.\]
Die Factoren \(\varphi(b)\), \(\varphi(b_1)\), \(\ldots\), welche nur ganze Zahlen sind, deren keine durch \(q\) theilbar ist, weil die Zahlen \(b\), \(b_1\), \(\ldots\) \(b_{q-h-1}\) der Congruenz \(\varphi(y) \equiv 0, \mo{q}\), nicht genügen, können nun durch Division weggehoben werden, wodurch diese Congruenz folgende einfachere Gestalt erhält:
\[\EqKey{or-eq-933-6}(a-\eta_k)(a_1-\eta_k)(a_2-\eta_k) \ldots (a_{h-1}-\eta_k) \equiv 0, \mo{q}. \tag{6.}\]

Aus einer gewissen Anzahl der Factoren dieses Products und der mit denselben conjugirten, nämlich aus den Factoren:
\[\begin{array}{lllll} a-\eta, & a_1-\eta, & a_2-\eta, & \ldots & a_{h-1}-\eta,\\ a-\eta_1, & a_1-\eta_1, & a_2-\eta_1, & \ldots & a_{h-1}-\eta_1,\\ \hdotsfor{5}\\ a-\eta_{e-1}, & a_1-\eta_{e-1}, & a_2-\eta_{e-1}, & \ldots & a_{h-1}-\eta_{e-1}, \end{array}\]
deren Anzahl gleich \(h.e\) ist, bilde ich nun ein Product \(\Psi(\eta)\) von der Beschaffenheit, daß es möglichst viele dieser \(h.e\) Factoren enthalte, keinen mehr als einmal, ohne jedoch durch \(q\) theilbar zu sein, daß es aber durch Hinzufügung eines jeden dieser Factoren, der noch nicht darin enthalten ist, durch \NFolio{K46}{145}\(q\) theilbar werde. Um ein solches Product zu bilden nimmt man irgend einen dieser Faktoren und multiplicirt ihn mit einem zweiten, ist dieses Produkt nicht durch \(q\) theilbar, so multiplicirt man mit einem dritten und so fort; erhält man durch Hinzufügung eines neuen Faktors ein durch \(q\) theilbares Produkt, so ist dieser Faktor zu verwerfen und ein anderer der noch vorhandenen Faktoren zu nehmen, welcher dem Produkte hinzuzufügen oder zu verwerfen ist, jenachdem er dasselbe durch \(q\) nicht theilbar oder durch \(q\) theilbar macht. Sind auf diese Weise alle \(h.e\) Faktoren an die Reihe gekommen und entweder dem Produkte hinzugefügt oder verworfen, so ist das gesuchte Product \(\Psi(\eta)\), welches die angegebenen Bedingungen erfüllt, gefunden.

In diesem Produkte \(\Psi(\eta)\) können nun von den \(h\) zusammengehörenden Faktoren, welche dieselbe Periode \(\eta_k\) enthalten, nämlich
\[a-\eta_k,\quad a_1-\eta_k,\quad a_2-\eta_k,\quad \ldots\quad a_{h-1}-\eta_k\]
nicht alle zugleich enthalten sein, weil sonst vermöge der Congruenz \Go{or-eq-933-6}{(6.)} \(\Psi(\eta)\) durch \(q\) theilbar sein würde; es muß also für jede der Perioden \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{e-1}\), oder was dasselbe ist, für jeden Werth des \(k\) wenigstens einen dieser Faktoren geben, welcher nicht in \(\Psi(\eta)\) enthalten ist, welcher daher mit \(\Psi(\eta)\) multiplicirt ein durch \(q\) theilbares Produkt giebt. Wird die in diesem Faktor vorkommende Congruenzwurzel \(a\) durch \(u_k\) bezeichnet, so daß dieser Faktor gleich \(u_k-\eta_k\) ist, so hat man die Congruenz:
\[\EqKey{or-eq-935-7}\left\{\begin{aligned} &\Psi(\eta)(u_k-\eta_k)\equiv 0, \mo{q},\\ &\text{oder}\\ &\Psi(\eta)\eta_k\equiv \Psi(\eta)u_k, \mo{q}, \end{aligned}\right. \tag{7.}\]
welche Congruenz für jeden beliebigen Werth des \(k=0\), \(1\), \(2\), \(\ldots\) \(e-1\) giltig ist, und somit ein System von \(e\) Congruenzen repräsentirt. In dieser Congruenz gehört auch zu jeder bestimmten Periode \(\eta_k\) nur eine einzige Congruenzwurzel \(u_k\); denn wenn derselben auch eine von \(u_k\) verschiedene Zahl \(v_k\) genügte, so würde daraus folgen
\[\Psi(\eta)(u_k-v_k)\equiv 0, \mo{q},\]
welches unmöglich ist.

Bezeichnet nun \(F(\eta)\) irgend eine ganze und ganzzahlige Function der Perioden, welche also nur aus Gliedern von der Form \(c.\eta_r\eta_s\eta_t\ldots\) besteht, wo die Indices der Perioden auch einander gleich sein können, so hat man \NFolio{K46}{146}durch mehrmals wiederholte Anwendung der Congruenz \Go{or-eq-935-7}{(7.)}
\[\Psi(\eta).\eta_r.\eta_s.\eta_t\cdots\equiv \Psi(\eta).u_r.u_s.u_t\ldots \mo{q}\]
und demnach, wenn \(F(u)\) diejenige ganze Zahl bedeutet, welche man aus \(F(\eta)\) erhält, wenn man in dieser anstatt der Perioden \(\eta\), \(\eta_1\), \(\ldots\) \(\eta_{e-1}\) die entsprechenden Congruenzwurzeln \(u\), \(u_1\), \(\ldots\) \(u_{e-1}\) setzt,
\[\EqKey{or-eq-936-8}\Psi(\eta)F(\eta)\equiv \Psi(\eta)F(u), \mo{q}. \tag{8.}\]
Hat man nun irgend eine rationale Gleichung unter den Perioden, welche außer diesen nur ganze Zahlen enthält, so kann man dieselbe immer auf die Form \(F(\eta)=0\) bringen, indem man die etwa darin enthaltenen Brüche durch Multiplication entfernt und alle Glieder auf eine Seite bringt. Aus \(F(\eta)=0\) folgt aber vermöge der Congruenz \Go{or-eq-936-8}{(8.)} die Congruenz \(F(u)\equiv 0, \mo{q}\), und somit hat man den vollständigen Beweis des Satzes, \emph{daß jede rationale Gleichung unter den Perioden, welche außer diesen nur ganze Zahlen enthält, als Congruenz für den Modul \(q\) befriedigt wird, wenn anstatt der Perioden \(\eta\), \(\eta_1\), \(\ldots\) \(\eta_{e-1}\) die ihnen entsprechenden Congruenzwurzeln \(u\), \(u_1\), \(\ldots\) \(u_{e-1}\) gesetzt werden.} Aus dem Systeme der \(e^2\) Fundamentalgleichungen für die Rechnung mit den Perioden, nämlich
\[\eta_r\eta_{r+k}=\overset{k}{\mu}f+\overset{k}{m}\eta_r+\overset{k}{m}_1\eta_{r+1}+\cdots+\overset{k}{m}_{e-1}\eta_{r-1},\]
folgt somit auch das System der \(e^2\) Congruenzen unter den Zahlen \(u\), \(u_1\), \(\ldots\) \(u_{e-1}\):
\[u_ru_{r+k}\equiv \overset{k}{\mu}f+\overset{k}{m}u_r+\overset{k}{m}_1u_{r+1}+\cdots+\overset{k}{m}_{e-1}u_{r-1}, \mo{q}.\]

Die zu \(\Psi(\eta)\) conjugirten complexen Zahlen sind, wie man aus dem angegebenen Bildungsgesetze der Zahl \(\Psi(\eta)\) sogleich erkennt, ebenfalls solche complexe Zahlen, welche denselben Bedingungen genügen. Verwandelt man daher in der Congruenz \Go{or-eq-935-7}{(7.)} die in den Perioden zu Grunde gelegte Wurzel \(\alpha\) in \(\alpha^{\gamma^r}\), wodurch die Indices aller Perioden um \(r\) vermehrt werden, so hat man
\[\EqKey{or-eq-937-9}\Psi(\eta_r)(u_k-\eta_{k+r})\equiv 0, \mo{q}, \tag{9.}\]
oder wenn \(k\) in \(k-r\) verwandelt wird:
\[\Psi(\eta_r)(u_{k-r}-\eta_k)\equiv 0, \mo{q}, \tag{10.}\]
woraus folgt, daß die den Perioden \(\eta\), \(\eta_1\), \(\ldots\) \(\eta_{e-1}\) entsprechenden Congruenzwurzeln \(u\), \(u_1\), \(\ldots\) \(u_{e-1}\), mit Beibehaltung ihrer cyklischen Ordnung, denselben auf \(e\) verschiedene Weisen zugeordnet werden können, nämlich so, daß für \NFolio{K46}{147}jeden Werth des \(k\), der Periode \(\eta_k\) die Congruenzwurzel \(u_{k-r}\) entspricht, wo \(r\) einen jeden der Werthe \(r=0\), \(1\), \(2\), \(\ldots\) \(e-1\) haben kann.

Die nach der oben angegebenen Regel gebildeten complexen Zahlen \(\Psi(\eta)\) können mit dem besten Erfolge als Grundlage für die Theorie der aus den Wurzeln der Gleichung \(\alpha^\lambda=1\) gebildeten complexen Zahlen, namentlich für die Zerlegung derselben in ihre idealen Primfaktoren benutzt werden. Aus diesem Grunde will ich hier noch die wesentlichsten Eigenschaften derselben kurz entwickeln, indem ich erstens zeige, \emph{daß die conjugirten complexen Zahlen \(\Psi(\eta)\), \(\Psi(\eta_1)\), \(\ldots\) \(\Psi(\eta_{e-1})\) alle wirklich von einander verschieden sind,} und zweitens, \emph{daß diese \(e\) conjugirten complexen Zahlen alle diejenigen erschöpfen, welche nach dem gegebenen Bildungsgesetze überhaupt gebildet werden können.}

Gesetzt es wären zwei dieser conjugirten Zahlen einander gleich, z. B. \(\Psi(\eta_s)=\Psi(\eta_t)\), so würde hieraus, wenn die Indices der Perioden um \(s\) vermindert und \(t-s=r\) gesetzt wird, folgen, daß auch
\[\Psi(\eta)=\Psi(\eta_r)\]
sein müßte. Nun ist aber nach den Congruenzen \Go{or-eq-935-7}{(7.)} und \Go{or-eq-937-9}{(9.)}
\[\Psi(\eta)(u_k-\eta_k)\equiv 0 \text{ und } \Psi(\eta_r)(u_k-\eta_{k+r})\equiv 0, \mo{q},\]
also müßte auch sein:
\[\Psi(\eta)(\eta_k-\eta_{k+r})\equiv 0, \mo{q}.\]
Multiplicirt man nun mit \(\alpha^{-\gamma^k}\) und nimmt die Summe für \(k=0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\), so hat man zunächst
\[\begin{aligned} \alpha^{-\gamma^k}\eta_k&=1+\alpha^{\gamma^k(\gamma^e-1)}+\alpha^{\gamma^k(\gamma^{2e}-1)}+\cdots+\alpha^{\gamma^k(\gamma^{(f-1)e}-1)}\\ \alpha^{-\gamma^k}\eta_{k+r}&=\alpha^{\gamma^k(\gamma^r-1)}+\alpha^{\gamma^k(\gamma^{r+e}-1)}+\alpha^{\gamma^k(\gamma^{r+2e}-1)}+\cdots+\alpha^{\gamma^k(\gamma^{r+(f-1)e}-1)} \end{aligned}\]
also
\[\sum\limits_{0}^{\lambda-2}{}_{k}\alpha^{-\gamma^k}\eta_k=\lambda-f \text{ und } \sum\limits_{0}^{\lambda-2}{}_{k}\alpha^{-\gamma^k}\eta_{k+r}=-f,\]
woraus folgen würde
\[\Psi(\eta)\lambda\equiv 0, \mo{q},\]
da dieses aber unmöglich ist, so folgt, daß die conjugirten complexen Zahlen \(\Psi(\eta)\), \(\Psi(\eta_1)\), \(\ldots\) \(\Psi(\eta_{e-1})\) wirklich alle von einander verschieden sind.

\NFolio{K46}{148}Betrachtet man nun irgend welche zwei dieser conjugirten Zahlen, so sieht man, daß dieselben, weil sie wirklich verschieden sind, nicht genau aus denselben Factoren von der Form \(a-\eta\) zusammengesetzt sein können, daß vielmehr die eine irgend welche dieser Factoren enthalten muß, welche die andere nicht enthält, woraus unmittelbar folgt, daß die Producte je zweier alle durch \(q\) theilbar sein müssen.

Die Summe dieser \(e\) conjugirten Zahlen, nämlich
\[\Psi(\eta)+\Psi(\eta_1)+\cdots\Sic{537} \Psi(\eta_{e-1})=M\]
ist als symmetrische Function aller Perioden eine nicht complexe ganze Zahl. Dieselbe ist auch nicht durch \(q\) theilbar, denn weil die Produkte je zweier verschiedener dieser conjugirten Zahlen alle durch \(q\) theilbar sind, so hat man
\[\Psi(\eta).M\equiv \Psi(\eta)^2, \mo{q}.\]
Wäre nun \(M\) durch \(q\) theilbar, so müßte auch \(\Psi(\eta)^2\) und folglich auch \(\Psi(\eta)\) selbst durch \(q\) theilbar sein, welches nicht der Fall ist.

Nimmt man nun an, es ließe sich nach der oben angegebenen Regel aus den Factoren von der Form \(a-\eta\) eine von \(\Psi(\eta)\) und deren conjugirten verschiedene Zahl \(\Phi(\eta)\) bilden, so würde für jedes \(r\) die Congruenz Statt haben
\[\Phi(\eta)\Psi(\eta_r)\equiv 0, \mo{q},\]
denn \(\Phi(\eta)\) müßte nothwendig irgend welche Factoren von der Form \(a-\eta\) enthalten, welche \(\Psi(\eta_r)\) nicht enthält und eben so \(\Psi(\eta_r)\) irgend welche nicht in \(\Phi(\eta)\) enthaltene. Wenn nun nach einander \(r=0\), \(1\), \(2\), \(\ldots\) \(e-1\) genommen wird, so würde die Summation dieser \(e\) Congruenzen ergeben
\[\Phi(\eta)M\equiv 0, \mo{q},\]
und weil \(M\) eine nicht complexe, durch \(q\) nicht theilbare ganze Zahl ist, so müßte sein
\[\Phi(\eta)\equiv 0, \mo{q},\]
welches unmöglich ist. Die \(e\) conjugirten complexen Zahlen
\[\Psi(\eta), \Psi(\eta_1), \ldots \Psi(\eta_{e-1})\]
sind also die einzigen, welche den für diese Art von complexen Zahlen festgesetzten Bestimmungen genügen.

Berlin, den 5. Juni 1856.

\selectlanguage{german}\frenchspacing
\UnitStart{22}{PAPER 22}{22. Ideale Primfaktoren, n zusammengesetzt (1857)}
\Source{\emph{Abhandlungen der Königlichen Akademie der Wissenschaften zu Berlin} 1856 (printed 1857), pp.~1--47}
\PaperTitle{Theorie der idealen Primfaktoren der complexen Zahlen, welche aus den Wurzeln der Gleichung \(\omega^n=1\) gebildet sind, wenn \(n\) eine zusammengesetzte Zahl ist.}
\NFolio{K44}{1}\Center{Von H\(^{\text{rn.}}\) KUMMER.}
\Center{[Gelesen in der Akademie der Wissenschaften am 18. December 1856.]}
\noindent In mehreren früheren Abhandlungen habe ich die Theorie der aus \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildeten complexen Zahlen für den Fall, daß \(\lambda\) eine Primzahl ist, vollständig behandelt und deren Anwendung auf die allgemeinen Reciprocitätsgesetze, auf den letzten Fermat'schen Satz und auf die Theorie der Kreistheilung gezeigt. Seitdem hat die Grundidee dieser Theorie, nämlich die Zerlegung der complexen Zahlen in ihre wahren idealen Primfaktoren auch in der Algebra ihre Anwendung gefunden, da z. B. das von Herrn \Name{Kronecker} gefundene, der Akademie unter dem 14. April d. J. mitgetheilte Resultat: daß die Wurzeln jeder Abel'schen Gleichung mit ganzzahligen Coefficienten nur rationale Funktionen von Wurzeln der Einheit sind, von demselben nur mit Hülfe der idealen Primfaktoren gefunden und bewiesen worden ist. Damit nun die Anwendungen dieser Theorie nicht nur auf die Fälle beschränkt bleiben, wo es sich um Einheitswurzeln handelt, deren Exponent eine Primzahl ist, habe ich dieselbe in dem Folgenden auf die Einheitswurzeln mit beliebig zusammengesetzten Wurzelexponenten ausgedehnt. Die hauptsächlich in den Unterscheidungen vieler einzelnen Fälle bestehenden Weitläufigkeiten, welche die Betrachtung zusammengesetzter Zahlen in der Zahlentheorie gewöhnlich mit sich führt, habe ich durch zweckmäßige Wahl der Methoden überall vermeiden können, und da in dieser allgemeinen Untersuchung die Beweise der Sätze der Natur der Sache nach nur auf die in allen Fällen bleibenden und daher wesentlichen Eigenschaften gegründet werden konnten, so ist es mir gelungen, dieselbe sogar einfacher darzustellen als die früher behandelte speciellere Theorie.

\NFolio{K44}{2}\Head{\SecMark{22-s1}{§ 1}§. 1.}
Die sämmtlichen \Sp{primitiven} Wurzeln der Gleichung
\[\omega^n=1,\]
in welcher \(n\) eine beliebig zusammengesetzte Zahl bedeutet, deren Anzahl bekanntlich gleich der Anzahl aller Zahlen ist, welche kleiner als \(n\) und relative Primzahlen zu \(n\) sind, also nach der von Gauß eingeführten Bezeichnung gleich \(\varphi(n)\), sind die Wurzeln einer bekannten Gleichung des Grades \(\varphi(n)\) mit ganzzahligen Coefficienten, in welcher der Coefficient der höchsten Potenz gleich Eins ist. Hieraus folgt, daß jede ganze complexe Zahl, als ganze und ganzzahlige rationale Funktion einer primitiven Wurzel \(\omega\), in die Form gesetzt werden kann
\[F(\omega)=a+a_1\omega+a_2\omega^2+\ldots+a_{\varphi(n)-1}\omega^{\varphi(n)-1};\]
alle höheren Potenzen des \(\omega\) können nämlich mit Hülfe der Gleichung des Grades \(\varphi(n)\) eliminirt werden. Aus der Irreduktibilität dieser Gleichung, deren Wurzeln die sämmtlichen \Sp{primitiven} Wurzeln der Gleichung \(\omega^n=1\) sind, welche zuerst von Kronecker in Liouville's Journal, Jahrgang 1854 pag. 177 sqq. bewiesen worden ist, folgt ferner unmittelbar, daß eine bestimmte complexe Zahl \(F(\omega)\) sich nur auf eine einzige Weise in die obige Form setzen läßt. Eben so folgt daraus weiter, daß wenn \(F(\omega)\) durch eine nichtcomplexe ganze Zahl \(c\) theilbar sein soll, alle \(\varphi(n)\) Coefficienten derselben, \(a\), \(a_1\), \(a_2\), etc. einzeln durch \(c\) theilbar sein müssen. Die Congruenz \(F(\omega)\equiv 0, \mo{c}\), enthält daher \(\varphi(n)\) Congruenzen unter nichtcomplexen, ganzen Zahlen in sich und ist mit diesen vollkommen gleichbedeutend.

Setzt man in eine complexe Zahl \(F(\omega)\) für \(\omega\) nacheinander alle primitiven Wurzeln der Gleichung \(\omega^n=1\), so erhält man \(\varphi(n)\) zusammengehörige complexe Zahlen, welche \Sp{conjugirte} heißen sollen. Diese conjugirten complexen Zahlen sind also alle von der Form \(F(\omega^k)\), wo \(k\) relative Primzahl zu \(n\) ist; wenn aber \(k\) mit \(n\) einen gemeinschaftlichen Faktor hat, \(\omega^k\) also nicht primitive Wurzel ist, so soll \(F(\omega^k)\) nicht als conjugirte Zahl zu \(F(\omega)\) angesehen werden, in diesem Falle ist auch die obige allgemeine Form für \(F(\omega)\) oder \(F(\omega^k)\) keine bestimmte mehr.

Das Produkt aller \(\varphi(n)\) mit \(F(\omega)\) conjugirten complexen Zahlen, welches als symmetrische Funktion aller primitiven Wurzeln der Gleichung \NFolio{K44}{3}\(\omega^n=1\) nothwendig eine nichtcomplexe ganze Zahl ist, soll die \Sp{Norm} von \(F(\omega)\) heißen und durch \(NF(\omega)\) bezeichnet werden.

Da jede complexe Zahl \(F(\omega)\) ein Faktor ihrer Norm, also Faktor einer nichtcomplexen ganzen Zahl ist, so folgt, daß auch alle complexen Faktoren des \(F(\omega)\) als Faktoren nichtcomplexer ganzer Zahlen angesehen werden können. Aus diesem Grunde werden wir auch die zu untersuchenden idealen Primfaktoren der complexen Zahlen überall als Primfaktoren nichtcomplexer ganzer Zahlen, und weil diese selbst nur aus nichtcomplexen Primzahlen zusammengesetzt sind, als ideale Primfaktoren der nichtcomplexen \Sp{Primzahlen} betrachten. Diese gewöhnlichen Primzahlen sind nun entweder solche, welche nicht in \(n\) enthalten sind, oder sie sind Faktoren des \(n\). Demgemäß werden auch zwei verschiedene Arten idealer Primfaktoren gesondert zu betrachten sein, nämlich erstens die idealen Primfaktoren der nicht in \(n\) enthaltenen gewöhnlichen Primzahlen und zweitens die idealen Primfaktoren der in \(n\) enthaltenen gewöhnlichen Primzahlen. Die idealen Primfaktoren der zweiten Art, welche stets nur einer endlichen beschränkten Anzahl gewöhnlicher Primzahlen angehören, werden hierbei gegen die der ersten Art nur als Ausnahmen anzusehen sein, deren besondere Eigenthümlichkeiten nach der allgemeinen Untersuchung der idealen Primfaktoren der ersten Art und mit Hülfe derselben behandelt werden sollen.

\Head{\SecMark{22-s2}{§ 2}§. 2.}
Es sei \(q\) eine Primzahl, welche nicht in \(n\) enthalten ist, und \(t\) der Exponent, zu welchem \(q\) gehört, für den Modul \(n\), so daß
\[q^t\equiv 1, \mo{n},\]
daß aber kein kleinerer Exponent als \(t\) existire, für welchen diese Congruenz Statt habe. Es sind dann die Potenzen
\[1, q, q^2, q^3 \ldots q^{t-1}\]
in Beziehung auf den Modul \(n\) alle verschieden von einander. Ferner ist nach bekannten Principien
\[F(\omega)^q\equiv F(\omega^q), \mo{q},\]
und allgemein für jeden ganzzahligen Werth von \(h\)
\[F(\omega)^{q^h}\equiv F(\omega^{q^h}), \mo{q},\]
also wenn \(h\) gleich einem Vielfachen von \(t\), \(h=kt\) genommen wird, weil \NFolio{K44}{4}\(q^{kt}\equiv 1, \mo{n}\), ist
\[F(\omega)^{q^{kt}}\equiv F(\omega), \mo{q}.\]
Hieraus folgt: \Sp{Wenn \(F(\omega)\) nicht durch \(q\) theilbar ist, so ist auch keine Potenz von \(F(\omega)\) durch \(q\) theilbar.} Wäre nämlich \(F(\omega)^m\) durch \(q\) theilbar, so müßte jede höhere Potenz ebenfalls durch \(q\) theilbar sein, darum, wenn \(k\) so groß genommen wird, daß \(q^{kt}>m\) ist, so müßte \(F(\omega)^{q^{kt}}\) durch \(q\) theilbar sein, also vermöge der obigen Congruenz auch \(F(\omega)\) theilbar durch \(q\).

Nimmt man nacheinander \(h=0\), \(1\), \(2\), \(\ldots\) \(t-1\) und multiplicirt alle diese Congruenzen mit einander, so erhält man auch
\[F(\omega)^{1+q+q^2+\ldots+q^{t-1}}\equiv F(\omega)F(\omega^q)F(\omega^{q^2})\ldots F(\omega^{q^{t-1}}), \mon{q}.\]

Der aus den Wurzeln der Gleichung \(\omega^n=1\) gebildete Ausdruck
\[\varpi=\omega+\omega^q+\omega^{q^2}+\ldots+\omega^{q^{t-1}}\]
oder allgemeiner
\[\varpi_k=\omega^k+\omega^{kq}+\omega^{kq^2}+\ldots+\omega^{kq^{t-1}}\]
in welchem \(\omega\) eine primitive Wurzel dieser Gleichung bezeichnet und der Index \(k\) alle möglichen ganzzahligen Werthe haben kann, welcher für den allgemeineren Fall, wo \(n\) eine zusammengesetzte Zahl ist, genau dieselbe Rolle spielt, als die Gaußischen Perioden für den besonderen Fall, wo in der Gleichung \(\omega^n=1\) \(n\) eine Primzahl ist, soll nun ebenfalls mit dem Namen \Sp{Periode} bezeichnet werden.

Aus der Definition dieser Perioden ergiebt sich zunächst unmittelbar:
\[\varpi_{k+hn}=\varpi_k,\]
so daß man nur die Perioden
\[\varpi_1, \varpi_2, \varpi_3, \ldots \varpi_n,\]
zu betrachten hat. Diese zerfallen nun ihrer Natur nach in eben so viele Gruppen, als \(n\) Divisoren hat. Ist nämlich \(d\) irgend ein Divisor von \(n\), und bezeichnen \(s\), \(s_1\), \(s_2\), \(\ldots\) alle Zahlen kleiner als \(n\), deren größter gemeinschaftlicher Faktor mit \(n\) gleich \(d\) ist, so bilden die Perioden
\[\varpi_s, \varpi_{s_1}, \varpi_{s_2}, \varpi_{s_3}, \ldots\]
eine besondere Gruppe, welche als die zum Divisor \(d\) gehörende bezeichnet werden soll. Die Perioden einer solchen Gruppe, deren Anzahl, wenn die \NFolio{K44}{5}Gruppe zum Divisor \(d\) gehört, gleich \(\varphi(\frac{n}{d})\) ist, sind nicht alle verschieden von einander, denn man hat offenbar
\[\varpi_s=\varpi_{sq}=\varpi_{sq^2}=\ldots\]
Ist nun \(sq^\tau\) der erste Index dieser Reihe, welcher congruent \(s\) ist, für den Modul \(n\), so ist, weil \(s\) mit \(n\) den größten gemeinschaftlichen Faktor \(d\) hat, \(q^\tau\equiv 1, \mo{\frac{n}{d}}\), und \(\tau\) der kleinste Exponent, welcher dieser Congruenz genügt; also wenn \(q\) zum Exponenten \(\tau\) gehört, für den Modul \(\frac{n}{d}\), so sind je \(\tau\) Perioden der zum Divisor \(d\) gehörenden Gruppe einander gleich, die Anzahl der verschiedenen daher nicht größer als \(\frac{\varphi(\frac{n}{d})}{\tau}\). Es läßt sich auch beweisen, daß diese wirklich immer von einander verschieden sind, außer wenn sie alle gleich Null sind. Dieser Fall, daß alle Perioden einer Gruppe gleich Null werden, tritt allemal dann, aber auch nur dann ein, wenn \(n\) eine nicht aus lauter verschiedenen Primfaktoren zusammengesetzte, sondern irgend welche quadratische Faktoren enthaltende Zahl ist. Wir haben aber für unseren gegenwärtigen Zweck nicht nöthig zu beweisen, daß die oben angegebene reducirte Anzahl der Perioden einer Gruppe, wenn diese nicht alle gleich Null sind, wirklich aus lauter verschiedenen besteht, noch auch zu untersuchen, in welchen Gruppen alle Perioden gleich Null sind; denn die Methode, welche wir gebrauchen werden, so wie auch die durch dieselbe zu erlangenden Resultate setzen nicht voraus, daß die Perioden wirklich verschieden sind und gelten eben so, wenn gewisse Perioden gleich Null werden.

\Sp{Die sämmtlichen Perioden einer Gruppe sind immer die Wurzeln einer Gleichung des so vielten Grades, als die Gruppe Perioden enthält, mit ganzzahligen Coefficienten, in welcher der Coefficient der höchsten Potenz der Unbekannten gleich Eins ist.}

Bildet man nämlich das Produkt
\[(z-\varpi_s)(z-\varpi_{s_1})(z-\varpi_{s_2})\ldots=P(z)\]
für alle Perioden der zum Divisor \(d\) gehörenden Gruppe, wobei man sich auch nur auf diejenigen \(\frac{\varphi(\frac{n}{d})}{\tau}\) Perioden beschränken kann, die sich schon beim Anblick wenigstens als formal verschieden zeigen, so sind die symmetrischen \NFolio{K44}{6}Funktionen der Perioden \(\varpi_s\), \(\varpi_{s_1}\), \(\varpi_{s_2}\) \(\ldots\) zugleich symmetrische Funktionen aller primitiven Wurzeln der Gleichung \(\omega^n=1\), also nur ganze Zahlen. In den Fällen, wo alle Perioden der Gruppe gleich Null sind, wird \(P(z)\) zu einer bloßen Potenz von \(z\).

\Sp{Das Produkt zweier Perioden, sei es daß sie einer und derselben, oder auch verschiedenen Gruppen angehören, läßt sich immer als lineäre Funktion der Perioden darstellen.}

Multiplicirt man nämlich die beiden Perioden
\[\begin{aligned} \varpi_h&=\omega^h+\omega^{hq}+\omega^{hq^2}+\ldots+\omega^{hq^{t-1}}\\ \varpi_k&=\omega^k+\omega^{kq}+\omega^{kq^2}+\ldots+\omega^{kq^{t-1}} \end{aligned}\]
mit einander in der Art, daß jedes Glied des Multiplicators zuerst mit dem in derselben Stelle stehenden des Multiplicandus, sodann mit dem darauf folgenden Gliede, sodann mit dem um zwei Stellen folgenden u. s. w. verbunden wird, so erhält man
\[\varpi_k\varpi_h=\varpi_{k+h}+\varpi_{k+hq}+\varpi_{k+hq^2}+\ldots+\varpi_{k+hq^{t-1}}\]
Diese Gleichung, in welcher \(k\) und \(h\) alle Zahlen \(1\), \(2\), \(3\), \(\ldots\) \(n\) bezeichnen können, repräsentirt ein System von \(n^2\) Gleichungen, auf welchem die Rechnung mit diesen Perioden und mit den dieselben enthaltenden complexen Zahlen beruht. Vermittelst dieses Systems von Gleichungen kann jede beliebige ganze rationale Funktion der Perioden als eine \Sp{lineäre} Funktion derselben dargestellt werden, auch können mit Hülfe desselben die Gleichungen gebildet werden, welche alle Perioden einer Gruppe zu Wurzeln haben.

Eine complexe Zahl, welche nur die Perioden \(\varpi_1\), \(\varpi_2\), \(\varpi_3\) \(\ldots\) \(\varpi_n\) enthält, nicht aber außerdem noch Wurzeln der Gleichung \(\omega^n=1\), welche also immer als lineäre Funktion dieser Perioden dargestellt werden kann, bezeichne ich im allgemeinen kurz durch \(F(\varpi_1)\) anstatt \(F(\varpi_1, \varpi_2, \ldots \varpi_n)\), so daß
\[F(\varpi_1)=a+a_1\varpi_1+a_2\varpi_2\Sic{538}\ldots+a_n\varpi_n,\]
wo die erste Periode \(\varpi_1\) als Repräsentant aller Perioden anzusehen ist. Die conjugirte complexe Zahl, welche aus \(F(\varpi_1)\) entsteht, wenn die primitive Wurzel \(\omega\) in \(\omega^r\) verwandelt wird, soll demgemäß durch \(F(\varpi_r)\) bezeichnet werden, so daß allgemein
\NFolio{K44}{7}\[F(\varpi_r)=a+a_1\varpi_r+a_2\varpi_{2r}+\ldots+a_n\varpi_{nr}\]
ist. Die Anzahl der \Sp{verschiedenen} zu \(F(\varpi_1)\) conjugirten complexen Zahlen ist hier nicht gleich \(\varphi(n)\), sondern nur gleich \(\frac{\varphi(n)}{t}\), weil von den \(\varphi(n)\) complexen Zahlen, welche man aus \(F(\varpi_1)\) erhält, wenn man für \(\omega\) nach einander alle primitiven Wurzeln der Gleichung \(\omega^n=1\) setzt, offenbar je \(t\) einander gleich sind. Ich setze nun
\[\frac{\varphi(n)}{t}=\nu,\]
welche abgekürzte Bezeichnung auch in dem Folgenden überall angewendet werden soll; ferner bezeichne ich durch
\[r_1, r_2, r_3, \ldots r_\nu\]
diejenigen \(\nu\) ganzen Zahlen, welche kleiner als \(n\) sind und relative Primzahlen zu \(n\), und von denen der Quotient zweier niemals einer Potenz von \(q\) congruent ist, für den Modul \(n\): so sind:
\[\omega^{r_1}, \omega^{r_2}, \omega^{r_3}, \ldots \omega^{r_\nu}\]
alle primitiven Wurzeln, welche in der complexen Zahl \(F(\varpi\Sic{539})\) anstatt \(\omega\) substituirt, alle verschiedenen, mit \(F(\varpi_1)\) conjugirten complexen Zahlen geben, nämlich:
\[F\left(\varpi_{r_1}\right), F\left(\varpi_{r_2}\right), F\left(\varpi_{r_3}\right)\ldots F\left(\varpi_{r_\nu}\right).\]

\Head{\SecMark{22-s3}{§ 3}§. 3.}
Es soll nun gezeigt werden, wie den in dem vorigen Paragraphen aufgestellten Perioden immer gewisse ganzzahlige Congruenzwurzeln für den Modul \(q\) entsprechen, in der Art, daß jede rationale Gleichung unter den Perioden, als Congruenz für den Modul \(q\) aufgefaßt, befriedigt wird, wenn anstatt der Perioden diese entsprechenden Congruenzwurzeln gesetzt werden. Zu diesem Zwecke wird zunächst bewiesen, \Sp{daß die Gleichungen höherer Grade, deren Wurzeln die verschiedenen Perioden einer und derselben Gruppe sind, wenn sie als Congruenzen für den Modul \(q\) aufgefaßt werden, stets reale Congruenzwurzeln haben.}

Macht man nämlich Gebrauch von der Congruenz
\[y(y-1)(y-2)\ldots(y-q+1)\equiv y^q-y, \mo{q},\]
welche identisch für jeden beliebigen Werth des \(y\) Statt hat, in der Art, \NFolio{K44}{8}daß wenn das Produkt linker Hand nach Potenzen von \(y\) entwickelt wird, die Coefficienten der gleichen Potenzen von \(y\) auf beiden Seiten einzeln congruent sind, und setzt in derselben \(y=\varpi_i\), wo \(i\) ein ganz beliebiger Index ist, also \(\varpi_i\) eine beliebige Periode bezeichnet, so hat man bekanntlich
\[\varpi_i^q\equiv \varpi_i, \mo{q},\]
und daher
\[\varpi_i(\varpi_i-1)(\varpi_i-2)\ldots(\varpi_i-q+1)\equiv 0, \mo{q}.\]
Setzt man nun für \(i\) nach einander alle Indices einer und derselben Gruppe der Perioden, welche \(s\), \(s_1\), \(s_2\) \(\ldots\) sein mögen, so erhält man, wenn wie im vorigen Paragraphen
\[(z-\varpi_s)(z-\varpi_{s_1})(z-\varpi_{s_2})\ldots=P(z)\]
gesetzt wird, durch Multiplication aller dieser Congruenzen:
\[P(0)P(1)P(2)\ldots P(q-1)\equiv 0, \mo{q^\mu},\]
wo \(\mu\) die Anzahl der Perioden dieser Gruppe bezeichnet. Es müssen also von den ganzen Zahlen \(P(0)\), \(P(1)\), \(P(2)\) \(\ldots\) immer einige, mindestens eine, durch \(q\) theilbar sein, d. h. die Congruenz
\[P(z)\equiv 0, \mo{q},\]
hat immer mindestens eine reale Congruenzwurzel.

Es seien jetzt \(a^i\), \(a_1^i\), \(a_2^i\), \(\ldots\) \(a_{h-1}^i\) alle von einander verschiedenen Wurzeln der Congruenz \(P(z)\equiv 0, \mo{q}\), und \(\varpi_i\) eine Wurzel der Gleichung \(P(z)=0\), dagegen seien \(b^i\), \(b_1^i\), \(b_2^i\) \(\ldots\) \(b_{q-h-1}^i\) alle Nichtwurzeln derselben Congruenz, so daß die Zahlen \(a^i\), \(a_1^i\) \(\ldots\) \(a_{h-1}^i\), \(b^i\), \(b_1^i\) \(\ldots\) \(b_{q-h-1}^i\) mit den Zahlen \(0\), \(1\), \(2\), \(\ldots\) \(q-1\), wenn auch in anderer Ordnung, vollständig übereinstimmen: so kann die Congruenz
\[\varpi_i(\varpi_i-1)(\varpi_i-2)\ldots(\varpi_i-q+1)\equiv 0, \mon{q}\]
folgendermaaßen dargestellt werden:
\[(a^i-\varpi_i)(a_1^i-\varpi_i)\ldots(a_{h-1}^i-\varpi_i)\cdot(b^i-\varpi_i)(b_1^i-\varpi_i)\ldots(b_{q-h-1}^i-\varpi_i)\equiv 0, \mo{q},\]
Da nun \(b^i-\varpi_i\), \(b_1^i-\varpi_i\) u. s. w. Faktoren von \(P(b^i)\), \(P(b_1^i)\) u. s. w. sind, so folgt hieraus
\[(a^i-\varpi_i)(a_1^i-\varpi_i)\ldots(a_{h-1}^i-\varpi_i).P(b^i)P(b_1^i)\ldots P(b_{q-h-1}^i)\equiv 0, \mo{q},\]
und weil \(b^i\), \(b_1^i\) \(\ldots\) \(b_{q-h-1}^i\) Nichtwurzeln der Congruenz \(P(z)\equiv 0, \mo{q}\), sind, so sind \(P(b^i)\), \(P(b_1^i)\) \(\ldots\) \(P(b_{q-h-1}^i)\) durch \(q\) nicht theilbare ganze Zahlen, durch welche diese Congruenz dividirt werden kann. Man hat demnach
\[(a^i-\varpi_i)(a_1^i-\varpi_i)\ldots(a_{h-1}^i-\varpi_i)\equiv 0, \mo{q}.\]

\NFolio{K44}{9}Ich bilde jetzt aus einer gewissen Anzahl von allen verschiedenen unter den \(h.n\) Faktoren, welche entstehen wenn man in
\[a^i-\varpi_i, a_1^i-\varpi_i, \ldots (a_{h-1}^i-\varpi_i)\]
dem \(i\) die Werthe \(1\), \(2\), \(3\), \(\ldots\) \(n\) beilegt, ein Produkt, so beschaffen, daß es möglichst viele verschiedene dieser Faktoren enthalte, ohne jedoch durch \(q\) theilbar zu sein; daß es also durch \(q\) theilbar wird, sobald irgend einer dieser Faktoren, der nicht schon darin enthalten ist, hinzugefügt wird. Bei der Bildung dieses Produkts hat man von den angegebenen \(h.n\) Faktoren zunächst alle diejenigen zu verwerfen, welche etwa für sich selbst congruent Null sein sollten nach dem Modul \(q\), welches offenbar immer der Fall ist, wenn die Periode \(\varpi_i\) der Null gleich ist; ferner hat man von allen denen unter diesen Faktoren, welche wegen der Gleichheit der Perioden \(\varpi_i\) und der Congruenzwurzeln \(a^i\) für verschiedene Werthe des \(i\) einander gleich sind, nur je einen beizubehalten; von den übrig bleibenden Faktoren nimmt man einen beliebigen, multiplicirt diesen mit einem zweiten und wenn das Produkt nicht durch \(q\) theilbar ist, so fügt man einen dritten hinzu u. s. w. Wird durch Hinzufügung eines neuen Faktors das Produkt durch \(q\) theilbar, so wird derselbe verworfen und ein anderer der noch vorhandenen genommen. Sind auf diese Weise alle verschiedene Faktoren an die Reihe gekommen, also entweder dem Produkte zugefügt oder verworfen, so ist das Produkt gefunden, welches die verlangte Eigenschaft hat, daß es nicht durch \(q\) theilbar ist, daß es aber durch Multiplikation mit einem jeden noch nicht darin enthaltenen der obigen Faktoren ein durch \(q\) theilbares Produkt giebt. Sollte der besondere Fall eintreten, daß \Sp{alle} Faktoren, aus welchen dieses Produkt zu bilden ist, für sich durch \(q\) theilbar wären (welcher Fall wirklich eintritt, wenn \(n\) eine Primzahl ist und \(t=n-1\)), so würde dieses Produkt, welches keinen dieser Faktoren enthalten dürfte, einfach gleich Eins zu nehmen sein. Das nach den angegebenen Regeln gebildete Produkt, welches in der ganzen gegenwärtigen Theorie die wichtigste Rolle spielt, bezeichne ich durch \(\Psi(\varpi_1)\).

Ist nun \(\varpi_i\) eine beliebige Periode irgend einer Gruppe, und \(P(z)=0\) die Gleichung, deren Wurzeln alle Perioden dieser Gruppe sind, welcher \(\varpi_i\) angehört, und sind \(a^i\), \(a_1^i\) \(\ldots\) \(a_{h-1}^i\) alle verschiedenen Wurzeln der Congruenz \(P(z)\equiv 0, \mo{q}\), so können die Faktoren
\[a^i-\varpi_i, a_1^i-\varpi_i, \ldots a_{h-1}^i-\varpi_i\] \NFolio{K44}{10}nicht alle zugleich in dem Produkte \(\Psi(\varpi_1)\) enthalten sein, weil sonst vermöge der Congruenz
\[(a^i-\varpi_i)(a_1^i-\varpi_i)\ldots(a_{h-1}^i-\varpi_i)\equiv 0, \mo{q},\]
\(\Psi(\varpi_1)\) durch \(q\) theilbar sein würde. Es muß also wenigstens einen dieser Faktoren geben, der in \(\Psi(\varpi_1)\) nicht enthalten ist, welchen ich durch \(u_i-\varpi_i\) bezeichne, wo \(u_i\) eine der Zahlen \(a^i\), \(a_1^i\) \(\ldots\) \(a_{h-1}^i\), d. h. eine der verschiedenen Wurzeln der Congruenz \(P(z)\equiv 0, \mo{q}\), vorstellt. Durch Multiplikation mit diesem Faktor \(u_i-\varpi_i\) muß nun \(\Psi(\varpi_1)\) durch \(q\) theilbar werden; man hat also
\[\Psi(\varpi_1)(u_i-\varpi_i)\equiv 0, \mo{q},\]
oder
\[\Psi(\varpi_1)\varpi_i\equiv \Psi(\varpi_1)\cdot u_i, \mo{q}.\]
welche Congruenz für jeden beliebigen Werth des Index \(i=1\), \(2\), \(3\) \(\ldots\) \(n\) Statt hat, und darum wesentlich ein System von \(n\) Congruenzen repräsentirt. Aus diesem Systeme von Congruenzen, welches die hauptsächlichste Grundlage der folgenden Untersuchungen bildet, folgt nun zunächst der wichtige Satz:

\Sp{Jede rationale Gleichung unter den Perioden \(\varpi_i\), welche außer diesen nur ganze Zahlen enthält, wird, wenn anstatt der Perioden \(\varpi_i\) die entsprechenden Congruenzwurzeln \(u_i\) gesetzt werden, als Congruenz für den Modul \(q\) befriedigt.}

Denkt man sich nämlich die gegebene Gleichung unter den Perioden von den etwa darin vorkommenden Brüchen befreit und alle Glieder auf eine Seite gebracht, so daß sie die Form \(F(\varpi_1)=0\) annimmt, und multiplicirt mit \(\Psi(\varpi_1)\), so kann man anstatt \(\Psi(\varpi_1)\varpi_i\) überall die für den Modul \(q\) congruenten Ausdrücke \(\Psi(\varpi_1)u_i\) setzen, und erhält so
\[\Psi(\varpi_1)F(\varpi_1)\equiv \Psi(\varpi_1)F(u_1), \mo{q},\]
wo \(F(u_1)\) den ganzzahligen Ausdruck bezeichnet, welchen man aus \(F(\varpi_1)\) durch die Substitution der ganzen Zahlen \(u_i\) anstatt der entsprechenden Congruenzwurzeln\Sic{540} \(\varpi_i\) erhält. Da nun \(F(\varpi_1)=0\) ist und \(\Psi(\varpi_1)\) nicht \(\equiv 0, \text{ mod,\Sic{541} } q\), so muß nothwendig der ganzzahlige Ausdruck \(F(u_1)\equiv 0, \mo{q}\), sein, was zu beweisen war.

Nach diesem Satze erhält man zum Beispiel aus dem Systeme der \(n^2\) Fundamentalgleichungen für die Perioden, nämlich
\[\varpi_k\varpi_h=\varpi_{k+h}+\varpi_{k+hq}+\varpi_{k+hq^2}+\ldots+\varpi_{k+hq^{t-1}}\] \NFolio{K44}{11}für \(k=1\), \(2\), \(3\), \(\ldots\) \(n\), \(h=1\), \(2\), \(3\), \(\ldots\) \(n\), augenblicklich das entsprechende System von \(n^2\) Congruenzen, welchen die Zahlen \(u_1\), \(u_2\), \(u_3\), \(\ldots\) \(u_n\) genügen müssen:
\[u_ku_h\equiv u_{k+h}+u_{k+hq}+u_{k+hq^2}+\ldots+u_{k+hq^{t-1}}, \mo{q},\]
für \(k=1\), \(2\), \(3\), \(\ldots\) \(n\), \(h=1\), \(2\), \(3\), \(\ldots\) \(n\), welches System mit Erfolg zur direkten Berechnung der Congruenzwurzeln \(u_1\), \(u_2\), \(u_3\), \(\ldots\) \(u_n\) benutzt werden kann.

Die Congruenzwurzeln \(u_i\) können immer auf mehrere verschiedene Weisen den Perioden \(\varpi_i\) entsprechend zugeordnet werden. Verwandelt man nämlich in dem Systeme der Congruenzen:
\[\Psi(\varpi_1)\varpi_i\equiv \Psi(\varpi_1)u_i \mo{q},\]
die den Perioden zu Grunde gelegte primitive Wurzel \(\omega\) der Gleichung \(\omega^n=1\) in eine andere, z. B. in \(\omega^r\), wo \(r\) relative Primzahl zu \(n\) ist, so geht dasselbe über in
\[\Psi(\varpi_r)\varpi_{ri}\equiv \Psi(\varpi_r)u_i \mo{q}.\]
Es giebt nun \(\varphi(n)\) verschiedene primitive Wurzeln \(\omega^r\), oder was dasselbe ist, \(\varphi(n)\) verschiedene Werthe des \(r\), für welche \(\omega^r\) eine primitive Wurzel ist, von diesen geben aber, wie oben (\Go{or-22-s2}{§ 2}) gezeigt worden, je \(t\) nur genau dieselben Perioden. Die Anzahl der verschiedenen Congruenzen dieser Art ist also nicht größer als \(\nu=\frac{\varphi(n)}{t}\), und diesen entsprechen eben so viele, nämlich \(\nu\) verschiedene Arten und Weisen, wie die Congruenzwurzeln \(u_i\) den Perioden \(\varpi_{ri}\) zugeordnet und anstatt derselben substituirt werden können, wenn Gleichungen unter den Perioden in Congruenzen unter den Zahlen \(u_i\) verwandelt werden sollen. Die Substitution, nach welcher die Perioden \(\varpi_r\), \(\varpi_{2r}\), \(\varpi_{3r}\), \(\ldots\) \(\varpi_{nr}\) beziehungsweise durch die Zahlen \(u_1\), \(u_2\), \(u_3\), \(\ldots\) \(u_n\) ersetzt werden, bezeichne ich einfach als die Substitution \(\varpi_{ri}=u_i\), indem \(i\) jede der Zahlen \(1\), \(2\), \(3\), \(\ldots\) \(n\) repräsentirt. Genau dieselbe Substitution kann demgemäß auch als Substitution \(\varpi_i=u_{\varrho i}\) bezeichnet werden, wenn \(\varrho\) durch die Congruenz \(r\varrho\equiv 1 \mo{n}\), bestimmt ist; die Identität dieser Substitution mit der anderen fällt sogleich in die Augen, wenn man in dieser \(ir\) statt \(i\) setzt. Bringt man in einer complexen Zahl \(F(\varpi_1)\) die Substitution \(\varpi_{ri}=u_i\) an, oder was dasselbe ist, die Substitution \(\varpi_i=u_{\varrho i}\), so soll die daraus entstehende nicht complexe ganze Zahl künftig durch \(F(u_\varrho)\) bezeichnet werden; dieselbe Substitution in \(F(\varpi_r)\) angebracht wird demnach \(F(u_{\varrho r})\) ergeben.

\NFolio{K44}{12}\Head{\SecMark{22-s4}{§ 4}§. 4.}
Es sollen nun die für den vorliegenden Zweck wesentlichen Eigenschaften der complexen Zahl \(\Psi(\varpi_1)\) aufgezeigt werden, und zwar zunächst die folgende:

\Sp{Die zu \(\Psi(\varpi_1)\) conjugirten complexen Zahlen, deren Anzahl gleich \(\nu\) ist, sind alle wirklich verschieden von einander.}

Wären irgend zwei dieser conjugirten Zahlen einander gleich, z. B.
\[\Psi(\varpi_k)=\Psi(\varpi_h)\]
wo \(k\) und \(h\) irgend zwei verschiedene der oben (\Go{or-22-s2}{§. 2}) genau bestimmten Zahlen \(r_1\), \(r_2\), \(r_3\), \(\ldots\) \(r_\nu\) bedeuten, so würde man durch eine passende Veränderung der primitiven Wurzel \(\omega\) hieraus eine Gleichung
\[\Psi(\varpi_1)=\Psi(\varpi_r)\]
erhalten, in welcher \(r\) relative Primzahl zu \(n\) und keiner Potenz von \(q\) congruent wäre, nach dem Modul \(n\). Da nun aber nach dem Hauptresultate des vorigen Paragraphen
\[\begin{aligned} \Psi(\varpi_1)\varpi_i&\equiv \Psi(\varpi_1)u_i\\ \Psi(\varpi_r)\varpi_{ri}&\equiv \Psi(\varpi_r)u_i \end{aligned} \mo{q},\]
so würde auch
\[\Psi(\varpi_1)\varpi_i\equiv \Psi(\varpi_1)\varpi_{ri}, \mo{q},\]
sein, für alle Werthe des \(i=1\), \(2\), \(3\), \(\ldots\) \(n\). Multiplicirt man diese Congruenz auf beiden Seiten mit \(\omega^{-i}\) und nimmt die Summe für \(i=1\), \(2\), \(3\), \(\ldots\) \(n\), so erhält man hieraus
\[\Psi(\varpi_1)\sum\limits_{1}^{n}{}_{i}\omega^{-i}\varpi_i\equiv \Psi(\varpi_1)\sum\limits_{1}^{n}{}_{i}\omega^{-i}\varpi_{ri}, \mo{q}.\]
Setzt man nun anstatt der Perioden ihre Ausdrücke durch die Wurzel \(\omega\), so hat man
\[\begin{aligned} \omega^{-i}\varpi_i&=1+\omega^{i(q-1)}+\omega^{i(q^2-1)}+\ldots+\omega^{i(q^{t-1}-1)}\\ \omega^{-i}\varpi_{ri}&=\omega^{i(r-1)}+\omega^{i(rq-1)}+\omega^{i(rq^2-1)}+\ldots+\omega^{i(rq^{t-1}-1)} \end{aligned}\]

Nimmt man jetzt die Summen in Beziehung auf \(i=1\), \(2\), \(3\), \(\ldots\) \(n\) und bemerkt, daß \(\sum\limits_{1}^{n}{}_{i}\omega^{mi}\) immer gleich Null ist, mit Ausnahme des einen Falles, wo \(m\) durch \(n\) theilbar, daß aber \(q-1\), \(q^2-1\), \(\ldots\) \(q^{t-1}-1\) und \(r-1\), \(rq-1\), \(rq^2-1\), \(\ldots\) \(rq^{t-1}-1\) nicht durch \(n\) theilbar sind, so hat man
\NFolio{K44}{13}\[\begin{aligned} \sum\limits_{1}^{n}{}_{i}\omega^{-i}\varpi_i&=n,\\ \sum\limits_{1}^{n}{}_{i}\omega^{-i}\varpi_{ri}&=0. \end{aligned}\]
die obige Congruenz giebt daher
\[\Psi(\varpi_1)\cdot n\equiv 0, \mo{q},\]
welches unmöglich ist, weil weder die ganze Zahl \(n\) noch die complexe Zahl \(\Psi(\varpi_1)\) durch \(q\) theilbar ist. Die Annahme, daß zwei der \(\nu\) mit \(\Psi(\varpi_1)\) conjugirten complexen Zahlen einander gleich sein könnten, ist also eine falsche.

\Sp{Das Produkt je zweier verschiedener zu \(\Psi(\varpi_1)\) conjugirter complexer Zahlen ist stets durch \(q\) theilbar.}

Dieser Satz folgt unmittelbar aus der Bildungsweise dieser complexen Zahlen, welche, wie wir oben gezeigt haben, aus Faktoren von der Form \(a_s^i-\varpi_i\) so zusammengesetzt sind, daß keiner derselben mehrmals darin enthalten ist und daß durch das Hinzutreten eines jeden nicht schon in \(\Psi(\varpi_1)\) enthaltenen dieser Faktoren das Produkt durch \(q\) theilbar wird. Sind nun zwei solche complexe Zahlen verschieden von einander, so enthalten sie nicht genau dieselben Faktoren von dieser Form, sondern eine muß gewisse enthalten, welche in der andern nicht vorkommen, darum muß ihr Produkt nothwendig durch \(q\) theilbar sein.

Nach dem Bildungsgesetze, welches wir oben für die durch \(\Psi\) bezeichneten Produkte aufgestellt haben, scheint es, als ob einer und derselben Primzahl \(q\) mehrere wesentlich verschiedene solche Produkte angehören könnten; daß dieß aber in der That nicht der Fall ist, wird folgendermaaßen gegeigt\Sic{542}.

Sei \(\Psi(\varpi_1)\) irgend eines der nach dem im vorigen Paragraphen angegebenen Bildungsgesetze aus den Faktoren von der Form \(a_s^i-\varpi_i\) zu bildenden Produkte, so werden auch die zu \(\Psi(\varpi_1)\) conjugirten complexen Zahlen offenbar solche Produkte sein, welche sich ebenfalls aus diesen Faktoren bilden lassen und den gegebenen Bedingungen genügen. Es sei nun die Summe dieser mit \(\Psi(\varpi_1)\) conjugirten complexen Zahlen gleich \(M\), also
\[M=\Psi(\varpi_{r_1})+\Psi(\varpi_{r_2})+\Psi(\varpi_{r_3})+\ldots+\Psi(\varpi_{r_\nu})\]
so ist \(M\), als symmetrische Funktion dieser Perioden, oder auch als symmetrische Funktion aller primitiven Wurzeln der Gleichung \(\omega^n=1\), eine nichtcomplexe ganze Zahl. Die Zahl \(M\) ist auch nicht durch \(q\) theilbar, denn \NFolio{K44}{14}multiplicirt man dieselbe mit \(\Psi(\varpi_{r_1})\) und beachtet, daß das Produkt je zweier verschiedener conjugirter \(\Psi\) durch \(q\) theilbar ist, so hat man
\[\Psi(\varpi_{r_1})M\equiv \Psi(\varpi_{r_1})^2, \mo{q},\]
und weil \(\Psi(\varpi_{r_1})\) nicht durch \(q\) theilbar ist, so ist auch das Quadrat dieser complexen Zahl nicht durch \(q\) theilbar, also auch \(M\) nicht durch \(q\) theilbar. Wäre nun \(\Psi'(\varpi_1)\) irgend eine von \(\Psi(\varpi_1)\) und von allen conjugirten derselben verschiedene complexe Zahl, welche ebenfalls nach dem angegebenen Bildungsgesetze aus den Faktoren von der Form \(a_s^i-\varpi_i\) zusammengesetzt wäre, so würde \(\Psi'(\varpi_1)\Psi(\varpi_r)\) nothwendig durch \(q\) theilbar sein für alle Werthe des \(r=r_1\), \(r_2\), \(\ldots\) \(r_\nu\). Die Verschiedenheit des \(\Psi'(\varpi_1)\) von \(\Psi(\varpi_r)\) kann nämlich nicht darin liegen, daß eines dieser beiden Produkte irgend einen der Faktoren von der Form \(a_s^i-\varpi_i\) mehrmals enthält als das andere, weil nach der Voraussetzung keiner dieser Faktoren mehr als einmal in einem solchen Produkte vorkommen kann, diese Verschiedenheit müßte daher nur daher kommen, daß eine der beiden complexen Zahlen \(\Psi'(\varpi_1)\) und \(\Psi(\varpi_r)\) irgend einen der Faktoren von der Form \(a_s^i-\varpi_i\) enthält, welcher in der andern nicht vorkommt, woraus folgen würde, daß das Produkt derselben durch \(q\) theilbar sein müßte. Da also alle einzelnen Theile, aus welchen \(M\) besteht, nach Multiplication mit \(\Psi'(\varpi_1)\) durch \(q\) theilbar wären, so würde auch \(\Psi'(\varpi_1)M\) durch \(q\) theilbar sein, welches unmöglich ist, weil weder die nichtcomplexe Zahl \(M\), noch die complexe Zahl \(\Psi'(\varpi_1)\) durch \(q\) theilbar ist. Das gefundene Resultat läßt sich nun folgendermaaßen aussprechen:

\Sp{Die Anzahl aller verschiedenen Produkte, welche nach dem festgesetzten Bildungsgesetze aus den Faktoren von der Form \(a_s^i-\varpi_i\) gebildet werden können ist gleich \(\nu=\frac{\varphi(n)}{t}\) und dieselben sind conjugirte complexe Zahlen. Die complexe Zahl \(\Psi(\varpi_1)\) ist also, abgesehen von der zu Grunde liegenden primitiven Wurzel \(\omega\), eine vollständig bestimmte für jede Primzahl \(q\).}

Eine andere wichtige Eigenschaft der complexen Zahl \(\Psi(\varpi_1)\) erhält man aus der Congruenz
\[\Psi(\varpi_1)\Psi(\varpi_r)\equiv \Psi(\varpi_1)\Psi(u_r), \mo{q},\]
welche aus dem Systeme der Congruenzen
\[\Psi(\varpi_1)\varpi_i\equiv \Psi(\varpi_1)u_i, \mo{q},\] \NFolio{K44}{15}unmittelbar folgt, da nämlich \(\Psi(\varpi_1)\Psi(\varpi_r)\equiv 0, \mo{q}\), sobald \(r\) weder der Eins noch einer Potenz von \(q\) congruent ist, für den Modul \(n\), so giebt obige Congruenz
\[\Psi(\varpi_1)\Psi(u_r)\equiv 0, \mo{q},\]
woraus folgt:
\[\Psi(u_r)\equiv 0, \mo{q},\]
für den Fall \(r=1\) aber, wo \(\Psi(\varpi_1)\cdot\Psi(\varpi_1)\) nicht durch \(q\) theilbar ist, folgt eben so:
\[\Psi(u\Sic{543}) \text{ nicht } \equiv 0, \mo{q}.\]
Diese Resultate geben folgenden Satz:

\Sp{Die complexe Zahl \(\Psi(\varpi_1)\) wird durch die Substitution \(\varpi_{ri}=u_i\), wenn \(r\) für den Modul \(n\) weder der Eins noch einer Potenz von \(q\) congruent ist, immer eine durch \(q\) theilbare, durch die Substitution \(\varpi_i=u_i\) aber eine durch \(q\) nicht theilbare ganze Zahl.}

Aus diesem Satze folgt fast unmittelbar auch der folgende:

\Sp{Wenn für eine nur die Perioden enthaltende complexe Zahl \(F(\varpi_1)\) die Congruenz}
\[\Psi(\varpi_r)F(\varpi_1)\equiv 0, \mo{q},\]
\Sp{Statt hat, so ist}
\[F(u_\varrho)\equiv 0, \mo{q},\]
\Sp{wo \(\varrho\) durch die Congruenz \(r\varrho\equiv 1, \mo{n}\), bestimmt ist, und auch umgekehrt: wenn \(F(u_\varrho)\equiv 0, \mo{q}\), so ist \(\Psi(\varpi_r)F(\varpi_1)\equiv 0 \mo{q}\).}

Durch Anwendung der Substitution \(\varpi_{ri}=u_i\), oder was dasselbe ist, \(\varpi_i=u_{\varrho i}\), hat man nämlich aus der Congruenz, welche die Voraussetzung des Satzes bildet, sogleich \(\Psi(u_1)F(u_\varrho)\equiv 0, \mo{q}\), und weil \(\Psi(u_1)\) nicht durch \(q\) theilbar ist, muß \(F(u_\varrho)\equiv 0, \mo{q}\), sein. Multiplicirt man aber \(F(u_\varrho)\) mit \(\Psi(\varpi_r)\) und ersetzt umgekehrt die Congruenzwurzeln durch die Perioden, nach der Substitution \(\varpi_i=u_{\varrho i}\), so erhält man aus \(F(u_\varrho)\equiv 0, \mo{q}\), sogleich \(\Psi(\varpi_r)F(\varpi_1)\equiv 0 \mo{q}\).

Die Congruenzwurzeln \(u_1\), \(u_2\), \(u_3\) \(\ldots\) \(u_n\), welche den Perioden \(\varpi_1\), \(\varpi_2\), \(\varpi_3\) \(\ldots\) \(\varpi_n\) auf \(\nu\) verschiedene Weisen entsprechen, können, wenn denselben passende Vielfache von \(q\) zugefügt werden, immer so gewählt werden, daß sie, in einer rationalen Gleichung unter den Perioden substituirt, \NFolio{K44}{16}eine Congruenz geben, welche nicht nur für den einfachen Modul \(q\), sondern sogar für eine beliebig hohe Potenz von \(q\) richtig ist. Setzt man nämlich die Congruenz
\[\Psi(\varpi_1)(u_i-\varpi_i)\equiv 0, \mo{q},\]
in die Form einer Gleichung
\[\Psi(\varpi_1)(u_i-\varpi_i)=q.Q(\varpi_1)\]
und addirt auf beiden Seiten \(\Psi(\varpi_1).q.h\), wo \(h\) eine ganze Zahl bezeichnet, und multiplicirt sodann nochmals mit \(\Psi(\varpi_1)\), so erhält man
\[\Psi(\varpi_1)^2(u_i+hq-\varpi_i)=q\Psi(\varpi_1)(Q(\varpi_1)+h\Psi(\varpi_1))\]
und weil
\[\begin{aligned} \Psi(\varpi_1)Q(\varpi_1)&\equiv \Psi(\varpi_1)Q(u_1)\\ \Psi(\varpi_1)\Psi(\varpi_1)&\equiv \Psi(\varpi_1)\Psi(u_1) \end{aligned} \mo{q},\]
so hat man
\[\Psi(\varpi_1)^2(u_i+hq-\varpi_i)\equiv q\Psi(\varpi_1)(Q(u_1)+h\Psi(u_1)) \mo{q^2}.\]
Da nun \(\Psi(u_1)\) nicht durch \(q\) theilbar ist, so giebt es stets einen Werth des \(h\) für welchen die Congruenz
\[Q(u_1)+h\Psi(u_1)\equiv 0, \mo{q},\]
erfüllt ist, für welchen also
\[\Psi(\varpi_1)^2(u_i+hq-\varpi_i)\equiv 0, \mo{q^2},\]
ist, also wenn \(u_i+hq\) durch \(\overset{2}{u}_i\) bezeichnet wird:
\[\Psi(\varpi_1)^2(\overset{2}{u}_i-\varpi_i)\equiv 0, \mo{q^2}.\]
Ganz auf dieselbe Weise kann man hieraus weiter die Congruenz
\[\Psi(\varpi_1)^3(\overset{3}{u}_i-\varpi_i)\equiv 0, \mo{q^3},\]
ableiten, und so fortfahrend findet man allgemein für jeden ganzzahligen Werth des \(m\)
\[\Psi(\varpi_1)^m(\overset{m}{u}_i-\varpi_i)\equiv 0, \mon{q^m},\]
welche auch so dargestellt werden kann:
\[\Psi(\varpi_1)^m\varpi_i\equiv \Psi(\varpi_1)^m\overset{m}{u}_i, \mo{q^m},\]
oder wenn die primitive Wurzel \(\omega\) in \(\omega^r\) verändert wird
\[\Psi(\varpi_r)^m\varpi_{ri}\equiv \Psi(\varpi_r)^m.\overset{m}{u}_i, \mon{q^m}.\]
Aus dieser Congruenz, welche, weil sie für alle Werthe des \(i=1\), \(2\), \(3\), \(\ldots\) \(n\) gültig ist, ein System von \(n\) Congruenzen repräsentirt, folgt nun ganz auf dieselbe Weise, wie oben (\Go{or-22-s3}{§. 3}) für den Fall \(m=1\) gezeigt worden, der allgemeine Satz:

\NFolio{K44}{17}\Sp{Jede rationale Gleichung unter den Perioden \(\varpi_i\), welche außer diesen nur ganze Zahlen enthält, wird, wenn anstatt der Perioden \(\varpi_r\), \(\varpi_{2r}\), \(\varpi_{3r}\) \(\ldots\) \(\varpi_{nr}\) beziehungsweise die ganzen Zahlen \(\overset{m}{u}_1\), \(\overset{m}{u}_2\), \(\overset{m}{u}_3\) \(\ldots\) \(\overset{m}{u}_n\) gesetzt werden, also durch die Substitution \(\varpi_{ri}=\overset{m}{u}_i\), als Congruenz für den Modul \(q^m\) befriedigt.}

Ferner hat man für die Zahlen \(\overset{m}{u}_i\) und den Modul \(q^m\) genau ebenso den Satz:

\Sp{Die Bedingung \(\Psi(\varpi_r)^mF(\varpi^i\Sic{544})\equiv 0, \mo{q^m}\), ist gleichbedeutend mit \(F(\overset{m}{u}_\varrho)\equiv 0, \mo{q^m}\), wo \(r\varrho\equiv 1, \mo{n}\).}

In Betreff derjenigen Perioden \(\varpi_i\), in welchen \(i\) mit \(n\) einen gemeinschaftlichen Faktor hat, welche also eigentlich nicht die \(n^{\text{ten}}\), sondern niedere Wurzeln der Einheit enthalten, ist hier noch zu bemerken, daß es in einzelnen Fällen nöthig ist dieselben besonders zu betrachten, wenn gleich sie, wie in dem Vorhergehenden gezeigt worden ist, genau denselben allgemeinen Regeln unterworfen sind, als die nur die primitiven Wurzeln der Gleichung \(\omega^n=1\) enthaltenden. Wenn in dem Ausdrucke der Periode
\[\varpi_i=\omega^i+\omega^{iq}+\omega^{iq^2}+\ldots+\omega^{iq^{t-1}}\]
\(i\) mit \(n\) den größten gemeinschaftlichen Faktor \(\nu\) hat und \(i=\nu i'\), \(n=\nu n'\) gesetzt wird, wo \(i'\) und \(n'\) relative Primzahlen sind und wenn \(q\) zum Exponenten \(\tau\) gehört in Beziehung auf den Modul \(n'\), so ist \(\tau\) nothwendig ein Divisor von \(t\). Setzt man daher \(t=d\tau\), so werden nur die ersten \(\tau\) Glieder dieser Periode verschieden von einander und dieselben wiederholen sich \(d\)mal, es wird also
\[\varpi_i=d(\omega^i+\omega^{iq}+\omega^{iq^2}+\ldots+\omega^{iq^{\tau-1}})\]
Diesen ganzzahligen Faktor \(d\) kann man nun in den niederen Perioden, sowohl bei der Ermittelung der den Perioden entsprechenden Congruenzwurzeln, als bei der Bildung der mit \(\Psi\) bezeichneten complexen Zahlen überall beibehalten, oder auch weglassen, wodurch in den entwickelten Methoden und Sätzen nichts geändert wird. In dem besonderen Falle aber, wo \(d\) durch die Primzahl \(q\) theilbar ist, ist es unbedingt nöthig, daß dieser ganzzahlige Faktor weggelassen und die Periode nicht als aus \(t\) Gliedern von denen je \(d\) einander gleich sind, sondern nur als aus den \(\tau\) verschiedenen Gliedern bestehend angenommen wird. In diesem Falle, welcher übrigens nur für gewisse \NFolio{K44}{18}besondere und zwar kleine Werthe des \(q\) eintreten kann, würde nämlich die Beibehaltung des ganzzahligen Faktors \(d\) eine Unbestimmtheit herbeiführen, welche wie leicht zu sehen ist daher kommen würde, daß die Congruenzen nach dem Modul \(q\) für die Perioden und die entsprechenden Congruenzwurzeln den Faktor \(q\) selbst enthalten und indem sie so nur \(0\equiv 0, \mo{q}\), ergeben, nichtssagend sein würden. Man kann aber, um einer jeden besonderen Betrachtung dieser speciellen Werthe des \(q\) überhoben zu sein, allgemein die Periode \(\varpi_i\) auch definiren \Sp{als die Summe}
\[\omega^i+\omega^{iq}+\omega^{iq^2}+\omega^{iq^3}+\ldots\]
\Sp{fortgesetzt bis zu demjenigen Gliede ausschließlich, welches dem ersten Gliede gleich wird.} Da der Unterschied dieser Definition von der oben gegebenen lediglich darin besteht, daß der die niederen Perioden behaftende ganzzahlige Faktor überall ausgeschlossen wird, so ist klar, daß wenn man dieselbe an die Stelle der im \Go{or-22-s2}{§. 2}. gegebenen Definition setzt, die Methoden so wie die entwickelten Resultate überall dieselben bleiben.

\Head{\SecMark{22-s5}{§ 5}§. 5.}
Die leitende Grundidee bei der Einführung der idealen Primfaktoren der aus den Wurzeln der Gleichung \(\omega^n=1\) gebildeten complexen Zahlen ist dieselbe, welche ich in meinen früheren Abhandlungen über die speciellere Art complexer Zahlen umständlich auseinandergesetzt habe. Sie liegt im wesentlichen darin, daß, weil die einfachsten wirklichen Faktoren der complexen Zahlen nicht immer die wahre Natur von Primfaktoren haben, nach welcher jede gegebene Zahl eine endliche Anzahl derselben in unveränderlich bestimmter Weise enthalten muß, die Primfaktoren durch gewisse Congruenzbedingungen ersetzt werden, welche alle wesentlichen Eigenschaften wahrhafter Primfaktoren darstellen, und welche in allen den Fällen, wo wirkliche Primfaktoren vorhanden sind, mit diesen vollständig übereinstimmen, so daß diese Congruenzbedingungen als die \Sp{permanenten} Eigenschaften der complexen Zahlen zu betrachten sind, die wirkliche Darstellbarkeit derselben aber, in Form von selbständigen ganzen complexen Faktoren, nur als eine \Sp{accidentelle} Eigenschaft aufzufassen ist. Einer weiteren Ausführung dieser Grundidee glaube ich mich hier enthalten zu dürfen und stelle sogleich die Definition der idealen Primfaktoren der aus den Wurzeln der Gleichung \(\omega^n=1\) gebildeten complexen Zahlen auf.

\NFolio{K44}{19}\Sp{Wenn eine complexe Zahl \(F(\omega)\) die Eigenschaft hat, daß}
\[\Psi(\varpi_r)F(\omega)\equiv 0, \mo{q},\]
\Sp{so soll von dieser Zahl \(F(\omega)\) ausgesagt werden: sie enthält einen idealen Primfaktor des \(q\), und zwar denjenigen, welcher zur Substitution \(\varpi_{ri}=u_i\) gehört. Hat die complexe Zahl \(F(\omega)\) ausserdem die Eigenschaft, daß}
\[\Psi(\varpi_r)^mF(\omega)\equiv 0, \mo{q^m},\]
\Sp{aber}
\[\Psi(\varpi_r)^{m+1}F(\omega) \text{ \Sp{nicht} } \equiv 0, \mo{q^{m+1}},\]
\Sp{so soll von ihr ausgesagt werden, daß sie den idealen Primfaktor des \(q\), welcher zur Substitution \(\varpi_{ri}=u_i\) gehört, genau \(m\) mal enthält.}

Da die Anzahl der verschiedenen complexen Zahlen \(\Psi(\varpi_r)\), für die verschiedenen Werthe des \(r\), und darum auch die Anzahl der verschiedenen Substitutionen \(\varpi_{ri}=u_i\), wie oben gezeigt worden, gleich \(\nu\) ist, so folgt:

\Sp{Die Anzahl der verschiedenen idealen Primfaktoren der nichtcomplexen Primzahl \(q\), welche zum Exponenten \(t\) gehört für den Modul \(n\), ist gleich \(\frac{\varphi(n)}{t}=\nu\).}

Von den hier definirten idealen Primfaktoren des \(q\) ist nun nachzuweisen, daß sie alle wesentlichen Eigenschaften wahrhafter Primfaktoren besitzen, zu welchem Zwecke zunächst folgender Satz bewiesen werden soll:

\Sp{Wenn zwei oder mehrere complexe Zahlen einen idealen Primfaktor des \(q\) nicht enthalten, so enthält das entwickelte Produkt derselben diesen idealen Primfaktor ebenfalls nicht.}

Es seien \(f(\omega)\) und \(f_1(\omega)\) zwei complexe Zahlen, deren keine den zur Substitution \(\varpi_{ri}=u_i\) gehörenden idealen Primfaktor des \(q\) enthalte, so ist nach der Definition
\[\begin{aligned} &\Psi(\varpi_r)f(\omega) \text{ nicht } \equiv 0,\\ &\Psi(\varpi_r)f_1(\omega) \text{ nicht } \equiv 0, \end{aligned} \mo{q}.\]
Weil nun diese beiden complexen Ausdrücke nicht durch \(q\) theilbar sind, so ist auch keine Potenz derselben durch \(q\) theilbar; erhebt man dieselben daher zur Potenz des Exponenten \(1+q+q^2+\ldots+q^{t-1}\) und bemerkt, daß allgemein
\[F(\omega)^{1+q+q+\ldots+q^{t-1}}\Sic{545}\equiv F(\omega)F(\omega^q)F(\omega^{q^2})\ldots F(\omega^{q^{t-1}}), \mo{q}.\] \NFolio{K44}{20}ist, so hat man, wenn der Kürze wegen \(1+q+q^2\Sic{546}\ldots+q^{t-1}=Q\) gesetzt wird:
\[\begin{aligned} &\Psi(\varpi_r)^{Q}.f(\omega)f(\omega^q)f(\omega^{q^2})\ldots f(\omega^{q^{t-1}}) \text{ nicht } \equiv 0.\\ &\Psi(\varpi_r)^{Q}.f_1(\omega)f_1(\omega^q)f_1(\omega^{q^2})\ldots f_1(\omega^{q^{t-1}}) \text{ nicht } \equiv 0. \end{aligned} \mo{q}.\]
Setzt man nun:
\[\begin{aligned} f(\omega)f(\omega^q)f(\omega^{q^2})\ldots f(\omega^{q^{t-1}})&=F(\varpi_1)\\ f_1(\omega)f_1(\omega^q)f_1(\omega^{q^2})\ldots f_1(\omega^{q^{t-1}})&=F_1(\varpi_1), \end{aligned}\]
welche Bezeichnungen als nur die Perioden enthaltende complexe Zahlen ihnen wirklich zukommen, weil sie als symmetrische Funktionen aller in einer Periode vorkommenden Wurzeln \(\omega\), \(\omega^q\), \(\ldots\) \(\omega^{q^{t-1}}\) nur die Perioden, nicht aber ausser diesen die Wurzel \(\omega\) enthalten können, wo die Perioden in dem Sinne aufzufassen sind, welcher denselben am Schlusse des vorigen Paragraphen gegeben worden ist, nämlich befreit von den sie etwa behaftenden ganzzahligen Faktoren: so hat man
\[\begin{aligned} &\Psi(\varpi_r)^{Q}F(\varpi_1) \text{ nicht } \equiv 0,\\ &\Psi(\varpi_r)^{Q}F_1(\varpi_1) \text{ nicht } \equiv 0, \end{aligned} \mo{q}.\]
Hieraus folgt weiter, daß auch die durch die Substitution \(\varpi_{ri}=u_i\) aus \(F(\varpi_1)\) und \(F_1(\varpi_1)\) entstehenden nichtcomplexen ganzen Zahlen \(F(u_\varrho)\) und \(F_1(u_\varrho)\) nicht durch \(q\) theilbar sind, also auch nicht das Produkt derselben \(F(u_\varrho).F_1(u_\varrho)\). Multiplicirt man dieses Produkt noch mit \(\Psi(\varpi_r)\) und substituirt rückwärts die Perioden für die Congruenzwurzeln, nach der Substitution \(\varpi_{ri}=u_i\), so hat man
\[\Psi(\varpi_r)F(\varpi_1)F_1(\varpi_1) \text{ nicht } \equiv 0, \mo{q}.\]
und daher auch
\[\Psi(\varpi_r).f(\omega).f_1(\omega) \text{ nicht } \equiv 0, \mo{q}.\]
weil dieser Ausdruck nur ein Theiler des vorigen ist. Das Produkt der beiden complexen Zahlen \(f(\omega)\) und \(f_1(\omega)\) enthält also den zur Substitution \(\varpi_{ri}=u_i\) gehörenden idealen Primfaktor des \(q\) nicht. Da nun der Satz für ein Produkt von zwei Faktoren bewiesen ist, so folgt unmittelbar, daß er auch für ein Produkt beliebig vieler Faktoren ebenso gelten muß.

Dieser Satz dient nun zum Beweise des folgenden allgemeineren:

\Sp{Das entwickelte Produkt zweier oder mehrerer complexer} \NFolio{K44}{21}\Sp{Zahlen enthält genau dieselben idealen Primfaktoren des \(q\), und jeden genau eben so oft, als die Faktoren zusammengenommen.}

Es enthalte \(f(\omega)\) den zur Substitution \(\varpi_{ri}=u_i\) gehörenden idealen Primfaktor des \(q\) genau \(m\) mal, \(f_1(\omega)\) enthalte denselben genau \(m'\) mal, so ist nach der Definition
\[\begin{aligned} \Psi(\varpi_r)^mf(\omega)&\equiv 0, \mo{q^m}\\ \Psi(\varpi_r)^{m'}f_1(\omega)&\equiv 0, \mo{q^{m'}}; \end{aligned}\]
setzt man demnach
\[\begin{aligned} \Psi(\varpi_r)^mf(\omega)&=q^mP(\omega),\\ \Psi(\varpi_r)^{m'}f_1(\omega)&=q^{m'}P_1(\omega), \end{aligned}\]
so ist
\[\Psi(\varpi_r)^{m+m'}f(\omega)f_1(\omega)=q^{m+m'}P(\omega)P_1(\omega);\]
weil ferner \(f(\omega)\) den zur Substitution \(\varpi_{ri}=u_i\) gehörenden idealen Primfaktor des \(q\) nicht mehr als \(m\) mal, \(f_1(\omega)\) denselben nicht mehr als \(m'\) mal enthält, so folgt, daß \(P(\omega)\) und \(P_1(\omega)\) diesen idealen Primfaktor nicht enthalten, also vermöge des vorhergehenden Satzes, daß das Produkt \(P(\omega)P_1(\omega)\) denselben auch nicht enthält, also \(\Psi(\varpi_r)P(\omega)P_1(\omega)\) nicht \(\equiv 0\) ist \(\mo{q}\). Darum ist
\[\Psi(\varpi_r)^{m+m'}f(\omega)f_1(\omega)\equiv 0, \mo{q^{m+m'}},\]
aber
\[\Psi(\varpi_r)^{m+m'+1}f(\omega)f_1(\omega) \text{ nicht } \equiv 0, \mo{q^{m+m'+1}},\]
d. h. das Produkt \(f(\omega)f_1(\omega)\) enthält diesen idealen Primfaktor genau \(m+m'\) mal. Was nun für diesen einen idealen Primfaktor bewiesen ist, gilt offenbar ebenso für alle idealen Primfaktoren der nicht in der Zahl \(n\) enthaltenen Primzahlen, ebenso versteht sich von selbst, daß der Satz auch für ein Produkt beliebig vieler Faktoren giltig bleibt.

\Sp{Wenn eine complexe Zahl alle verschiedenen idealen Primfaktoren des \(q\) enthält, und zwar jeden mindestens \(m\) mal, so ist sie durch \(q^m\) theilbar. Enthält sie jeden der verschiedenen idealen Primfaktoren des \(q\) genau \(m\) mal, so erschöpft \(q^m\) alle in ihr enthaltenen idealen Primfaktoren des \(q\).}

Die Bedingung, daß \(F(\omega)\) alle idealen Primfaktoren des \(q\) enthält, und zwar jeden mindestens \(m\) mal, wird durch folgende Gleichungen ausgedrückt:
\NFolio{K44}{22}\[\begin{aligned} \Psi(\varpi_{r_1})^mF(\omega)&=q^mP_1(\omega)\\ \Psi(\varpi_{r_2})^mF(\omega)&=q^mP_2(\omega)\\ \vdots\quad&\\ \Psi(\varpi_{r_\nu})^mF(\omega)&=q^mP_\nu(\omega). \end{aligned}\]
Durch Addition aller dieser Gleichungen hat man, wenn der Kürze wegen
\[\Psi(\varpi_{r_1})^m+\Psi(\varpi_{r_2})^m+\ldots+\Psi(\varpi_{r_\nu})^m=M\]
gesetzt wird
\[MF(\omega)=q^m(P_1(\omega)+P_2(\omega)+\ldots+P_\nu(\omega))\]
Nun ist aber \(M\), als symmetrische Funktion aller primitiven Wurzeln der Gleichung \(\omega^n=1\), eine nichtcomplexe ganze Zahl, von der eben so, wie im vorigen §. für den besonderen Fall \(m=1\) geschehen ist, bewiesen werden kann, daß sie nicht durch \(q\) theilbar ist. Es muß daher \(F(\omega)\) durch \(q^m\) theilbar sein. Setzt man also \(F(\omega)=q^mf(\omega)\), so ist:
\[\begin{aligned} \Psi(\varpi_{r_1})^mf(\omega)&=P_1(\omega)\\ \Psi(\varpi_{r_2})^mf(\omega)&=P_2(\omega)\\ \vdots\quad&\\ \Psi(\varpi_{r_\nu})^mf(\omega)&=P_\nu(\omega) \end{aligned}\]
Wenn nun, wie in dem zweiten Theile des zu beweisenden Satzes vorausgesetzt wird, \(F(\omega)\) jeden der idealen Primfaktoren des \(q\) genau \(m\) mal enthält, so ist keine der Zahlen \(P_1(\omega)\), \(P_2(\omega)\) \(\ldots\) \(P_\nu(\omega)\) durch \(q\) theilbar, also \(f(\omega)\) enthält keinen idealen Primfaktor des \(q\). Somit ist auch dieser zweite Theil des Satzes bewiesen.

\Sp{Wenn eine complexe Zahl genau \(m\) ideale Primfaktoren des \(q\) enthält, dieselben mögen verschieden oder auch zum Theil oder alle einander gleich sein, so enthält die Norm derselben den Faktor \(q\) genau \(mt\) mal.}

Es möge \(F(\omega)\) genau \(m\) ideale Primfaktoren des \(q\) enthalten, so enthält die Norm \(NF(\omega)\), welche aus den \(\varphi(n)\) conjugirten complexen Zahlen zusammengesetzt ist, deren genau \(m\varphi(n)\), und es ist leicht zu übersehen, daß jeder der \(\nu\) verschiedenen idealen Primfaktoren des \(q\) in der Norm gleich viel mal enthalten sein muß, also jeder derselben \(\frac{m\varphi(n)}{\nu}\) mal, oder weil \NFolio{K44}{23}\(\nu=\frac{\varphi(n)}{t}\), jeder \(mt\) mal. Die Norm ist daher, vermöge des vorhergehenden Satzes, theilbar durch \(q^{mt}\), aber durch keine höhere Potenz von \(q\).

\Head{\SecMark{22-s6}{§ 6}§. 6.}
Es ist nun auch die besondere Art der idealen Primfaktoren, welche den in der zusammengesetzten Zahl \(n\) enthaltenen Primzahlen angehören, in ähnlicher Weise zu behandeln. Sei \(p\) eine Primzahl, Faktor von \(n\), und zwar \(a\) mal in \(n\) enthalten, so daß \(n=p^an'\) und \(n'\) nicht weiter durch \(p\) theilbar ist, sei ferner \(\omega=z\omega'\), wo \(z\) eine primitive Wurzel der Gleichung \(z^{p^a}=1\), \(\omega'\) eine primitive Wurzel der Gleichung \(\omega'^{n'}=1\) bezeichnet. Die Primzahl \(p\) gehöre zum Exponenten \(\Theta\), für den Modul \(n'\), so daß \(p^\Theta\equiv 1, \mo{n'}\), daß aber keine niedere Potenz als die des Exponenten \(\Theta\) dieser Congruenz genüge. Sei auch
\[\varpi_r'=\omega'^r+\omega'^{rp}\Sic{547}\omega'^{rp^2}+\ldots+\omega'^{rp^{\Theta-1}}\]
ebenso bezeichne \(\Psi(\varpi_1')\) dieselbe complexe Zahl für die Wurzel \(\omega'\) und die Primzahl \(p\), als oben \(\Psi(\varpi_1)\) für die Wurzel \(\omega\) und die Primzahl \(q\), alsdann entsprechen hier ebenfalls den Perioden \(\varpi_i'\) bestimmte Congruenzwurzeln \(u_i'\), in der Art, daß die Congruenz
\[\Psi(\varpi_1')(\varpi_i'-u_i')\equiv 0, \mo{p}.\]
für alle Werthe des \(i=1\), \(2\), \(3\), \(\ldots\) \(n'\) Statt hat.

Nimmt man in einer complexen Zahl \(F(\omega)\) oder \(F(z\omega')\) für \(z\) alle verschiedenen primitiven Wurzeln der Gleichung \(z^{p^a}=1\) und bildet das Produkt dieser verschiedenen complexen Zahlen, so soll dasselbe die in Beziehung auf die Wurzel \(z\) genommene partielle Norm der complexen Zahl \(F(z\omega')\) genannt und durch \(N_zF(z\omega')\) bezeichnet werden. Diese partielle Norm, als symmetrische Funktion aller primitiven Wurzeln der Gleichung \(z^{p^a}=1\), enthält die Wurzel \(z\) selbst nicht weiter in sich, und ist daher eine nur die Wurzel \(\omega'\) enthaltende complexe Zahl. In gleicher Weise wird die in Beziehung auf die Wurzel \(\omega'\) genommene partielle Norm, welche durch \(N_{\omega'}F(z\omega')\) bezeichnet werden soll, das Produkt aller derjenigen complexen Zahlen vorstellen, welche man erhält, indem man für \(\omega'\) alle verschiedenen primitiven Wurzeln der Gleichung \(\omega'^{n'}=1\) setzt, und wird eine nur die Wurzel \(z\) enthaltende complexe Zahl sein. Die vollständige Norm von \NFolio{K44}{24}\(F(z\omega')\) erhält man offenbar, indem man von der in Beziehung auf die Wurzel \(z\) genommenen Norm noch in Beziehung auf die Wurzel \(\omega'\) die Norm nimmt, oder auch umgekehrt, indem man zuerst die partielle Norm in Beziehung auf die Wurzel \(\omega'\) und von dieser die Norm in Beziehung auf \(z\) nimmt, welches folgendermaaßen dargestellt werden kann:
\[NF(z\omega')=N_{\omega'}N_zF(z\omega')=N_zN_{\omega'}F(z\omega').\]

Die Primzahl \(p\) läßt sich immer in wirkliche complexe Faktoren von der Form \(f(z)\) zerlegen, denn man hat bekanntermaaßen:
\[p=\prod\nolimits_{h}(1-z^h),\]
wo das Produkt \(\prod\nolimits_{h}\) über alle ganzzahligen Werthe des \(h\) zu erstrecken ist, welche kleiner als \(p^a\) und relative Primzahlen zu \(p\) sind, so daß dieses Produkt aus \(p^{a-1}(p-1)\) Faktoren besteht.

\noindent Weil ferner
\[1-z^h=(1-z)(1+z+z^2+\ldots+z^{h-1})\]
und \(1+z+z^2+\ldots+z^{h-1}\), wenn \(h\) nicht durch \(p\) theilbar ist, nur eine complexe Einheit darstellt, so hat man ebenfalls
\[p=(1-z)^{p^{a-1}(p-1)}E(z),\]
wo \(E(z)\) eine complexe Einheit bezeichnet.

\Sp{Eine complexe Zahl \(F(\omega')\), welche nur die Wurzel \(\omega'\), nicht aber die Wurzel \(z\) enthält, kann nicht durch \(1-z\) theilbar sein, ohne daß sie auch durch \(p\) theilbar ist.}

Ist nämlich \(F(\omega')\) durch \(1-z\) theilbar, so ist nothwendig die \(p^{a-1}(p-1)\)te Potenz derselben durch \((1-z)^{p^{a-1}(p-1)}\), also auch durch \(p\) theilbar. Da aber oben \Go{or-22-s2}{§. 2}. bewiesen worden, daß eine Potenz einer complexen Zahl der Wurzel \(\omega\) der Gleichung \(\omega^n=1\) durch eine nicht in \(n\) enthaltene Primzahl \(q\) nicht theilbar sein kann, ohne daß diese complexe Zahl selbst durch \(q\) theilbar ist, so folgt für den gegenwärtigen Fall, daß eine Potenz der complexen Zahl \(F(\omega')\) der Wurzel \(\omega'\) der Gleichung \(\omega'^{n'}=1\) durch die nicht in \(n'\) enthaltene Primzahl \(p\) nicht theilbar sein kann, ohne daß \(F(\omega')\) selbst durch \(p\) theilbar ist. Aus \(F(\omega')\equiv 0, \mo{(1-z)}\), folgt daher nothwendigerweise \(F(\omega')\equiv 0, \mo{p}\).

Wenn die complexe Zahl \(F(z\omega')\) durch \(1-z\) theilbar ist, so ist offenbar die in Beziehung auf \(z\) genommene partielle Norm derselben durch \(p\) theilbar, weil \(N_z(1-z)=p\) ist. Die Umkehrung dieses Satzes, nämlich

\NFolio{K44}{25}\Sp{Wenn die in Beziehung auf \(z\) genommene partielle Norm einer complexen Zahl \(F(z\omega')\) durch \(p\) theilbar ist, so ist \(F(z\omega')\) selbst durch \(1-z\) theilbar,}

\noindent wird folgendermaaßen bewiesen. Jede complexe Zahl \(F(z\omega')\) genügt, weil \(z=1-(1-z)\) ist, der Congruenz
\[F(z\omega')\equiv F(\omega'), \mo{(1-z)},\]
und hieraus, wenn auf beiden Seiten die Norm in Beziehung auf \(z\) genommen wird, folgt:
\[N_zF(z\omega')\equiv F(\omega')^{p^{a-1}(p-1)}, \mo{(1-z)},\]
also, weil nach der Voraussetzung des Satzes \(N_zF(z\omega')\) durch \(p\), und darum auch durch \(1-z\) theilbar ist:
\[F(\omega')^{p^{a-1}(p-1)}\equiv 0, \mo{(1-z)},\]
woraus nach der Ausführung im vorigen Satze folgt, daß \(F(\omega')\equiv 0, \mo{p}\), also auch \(\mo{(1-z)}\), und darum endlich \(F(z\omega')\equiv 0, \mo{(1-z)}\).

Da die Primzahl \(p\), abgesehen von einer Einheit, einer Potenz von \(1-z\) gleich ist, so werden sämmtliche ideale Primfaktoren des \(p\) zugleich als ideale Primfaktoren des \(1-z\) angesehen werden können. Dieselben sollen nun folgendermaaßen definirt werden:

\Sp{Wenn \(p\) eine in \(n\) enthaltene Primzahl ist und \(a\), \(n'\), \(z\), \(\omega'\), \(\varpi_r'\), \(u_i'\), \(\Psi(\varpi_1')\) die angegebenen Bedeutungen haben, so soll von einer complexen Zahl \(F(z\omega')\), welche die Eigenschaft hat, daß}
\[\Psi(\varpi_r')F(z\omega')\equiv 0, \mo{(1-z)},\]
\Sp{ausgesagt werden: sie enthält einen idealen Primfaktor des \(p\), und zwar denjenigen, welcher zur Substitution \(\varpi_{ri}'=u_i'\) gehört. Hat die complexe Zahl \(F(z\omega')\) außerdem die Eigenschaft, daß}
\[\Psi(\varpi_r')^kF(z\omega')\equiv 0, \mo{(1-z)^\mu},\]
\Sp{aber}
\[\Psi(\varpi_r')^kF(z\omega') \text{ nicht } \equiv 0, \mo{(1-z)^{\mu+1}},\]
\Sp{wo}
\[kp^{a-1}(p-1)>\mu,\]
\Sp{so soll von dieser complexen Zahl ausgesagt werden, daß sie den zur Substitution \(\varpi_{ri}'=u_i'\) gehörenden idealen Primfaktor des \(p\) genau \(\mu\) mal enthält.}

\NFolio{K44}{26}Die Anzahl aller verschiedenen idealen Primfaktoren des \(p\), für complexe Zahlen der Wurzel \(\omega=z\omega'\) ist hiernach gleich der Anzahl aller verschiedenen Substitutionen von der Form \(\varpi_{ri}'=u_i\Sic{548}\), oder was dasselbe ist gleich der Anzahl aller verschiedenen complexen Zahlen \(\Psi(\varpi'\Sic{549})\); sie ist also nach dem was oben (\Go{or-22-s4}{§. 4}.) für die Anzahl der verschiedenen complexen Zahlen \(\Psi(\varpi_r)\) gezeigt worden ist, hier, wo \(p\) zum Exponenten \(\Theta\) gehört für den Modul \(n'\), gleich \(\frac{\varphi(n')}{\Theta}\).

Die Bedingung, daß die complexe Zahl \(F(z\omega')\) den zur Substitution \(\varpi_{ri}'=u'\Sic{550}\) gehörenden idealen Primfaktor des \(p\) genau \(\mu\) mal enthalte, kann offenbaar\Sic{551} auch folgendermaaßen in Form einer Gleichung dargestellt werden:
\[\Psi(\varpi_r')^kF(z\omega')=(1-z)^\mu\chi(z\omega'),\]
wo \(\chi(z\omega')\) nicht weiter durch \(1-z\) theilbar ist und \(kp^{a-1}(p-1\Sic{552}>\mu\), Nimmt man nun auf beiden Seiten die Norm in Beziehung auf \(z\), so erhält man
\[\Psi(\varpi_r')^{kp^{a-1}(p-1)}N_zF(z\omega')=p^\mu N_z\chi(z\omega'),\]
und weil \(\chi(z\omega')\) nicht durch \(1-z\) theilbar ist, so ist auch \(N_z\chi(z\omega')\) nicht durch \(p\) theilbar. Hieraus folgt der Satz:

\Sp{Die complexe Zahl \(F(z\omega')\) enthält den zur Substitution \(\varpi_{ri}'=u_i'\) gehörenden idealen Primfaktor des \(p\), für complexe Zahlen der Wurzel \(\omega=z\omega'\) genau eben so oft, als \(N_zF(z\omega')\) den zur Substitution \(\varpi_{ri}'=u_i'\) gehörenden idealen Primfaktor des \(p\) für complexe Zahlen der Wurzel \(\omega'\) enthält.}

Weil \(N_zF(z^h\omega')=N_zF(z\omega')\), wenn \(h\) nicht durch \(p\) theilbar ist, so folgt hieraus unmittelbar der Satz:

\Sp{Die in der complexen Zahl \(F(z\omega')\) enthaltenen idealen Primfaktoren des \(p\) bleiben für alle verschiedenen primitiven Wurzeln der Gleichung \(z^{p^a}=1\), welche man für \(z\) nehmen mag, stets dieselben.}

Ferner gilt auch für die idealen Primfaktoren des \(p\) der Satz:

\Sp{Das Produkt zweier oder mehrerer complexer Zahlen der Wurzel \(\omega=z\omega'\) enthält genau dieselben idealen Primfaktoren des \(p\) als alle Faktoren zusammengenommen;}

\noindent hat man nämlich
\[F(z\omega')=f(z\omega').f_1(z\omega').f_2(z\omega')\ldots\] \NFolio{K44}{27}so ist auch
\[N_zF(z\omega')=N_zf(z\omega').N_zf_1(z\omega').N_zf_2(z\omega')\ldots\]
Für die in dieser Gleichung enthaltenen Normen in Beziehung auf \(z\), welche nur \(\omega'\) enthaltende complexe Zahlen sind, gilt aber in Betreff der idealen Primfaktoren der in dem Wurzelexponenten \(n'\) nicht enthaltenen Primzahl \(p\) der in dem vorigen Paragraphen bewiesene Satz: daß die idealen Primfaktoren des Produktes dieselben sind, als die der einzelnen Faktoren zusammengenommen, woraus vermöge des Satzes, welcher zeigt wie die idealen Primfaktoren des \(p\), welche in \(F(z\omega')\) enthalten sind, mit den in \(N_zF(z\omega')\) enthaltenen übereinstimmen, die Richtigkeit des aufgestellten Satzes erhellt.

\Sp{Wenn eine complexe Zahl \(F(z\omega')\) alle verschiedenen idealen Primfaktoren des \(p\) enthält, und zwar jeden mindestens \(\mu\) mal, so ist sie durch \((1-z)^\mu\) theilbar.}

\noindent Nach der Voraussetzung dieses Satzes findet die Congruenz
\[\Psi(\varpi_r')^kF(z\omega')\equiv 0, \mo{(1-z)^\mu},\]
statt, für alle Werthe des \(r\), welche verschiedene conjugirte complexe Zahlen \(\Psi(\varpi_r')\) ergeben. Bezeichnet man nun die Summe der \(k\)ten Potenzen dieser verschiedenen conjugirten complexen Zahlen durch \(M'\), so hat man durch Addition dieser Congruenzen
\[M'F(z\omega')\equiv 0, \mo{(1-z)^\mu}\]
und weil \(M'\) eine nichtcomplexe ganze Zahl ist, welche nicht durch \(p\) und folglich auch nicht durch \(1-z\) theilbar ist, so ist:
\[F(z\omega')\equiv 0, \mo{(1-z)^\mu},\]
wie im Satze behauptet worden. Ich bemerke noch, daß in dem besonderem\Sic{553} Falle, wo \(\mu\) ein Vielfaches von \(p^{a-1}(p-1)\) also \(\mu=cp^{a-1}(p-1)\), \(F(\omega'\Sic{554})\) durch \(p^c\) theilbar ist.

\Sp{Wenn eine complexe Zahl \(F(\omega)\) genau \(\mu\) ideale Primfaktoren des \(p\) enthält, welche verschieden oder auch zum Theil oder alle einander gleich sein können, so enthält die vollständige Norm derselben den Faktor \(p\) genau \(\mu\Theta\) mal.}

\noindent Es ist nämlich
\[NF(\omega)=N_{\omega'}N_zF(z\omega')\]
und wenn \(F(z\omega')\) \(\mu\) ideale Primfaktoren des \(p\) enthält für complexe Zahlen der Wurzel \(\omega=z\omega'\), so enthält \(N_zF(z\omega')\) genau eben so viele ideale Primfaktoren des \(p\) für complexe Zahlen der Wurzel \(\omega'\); darum enthält nach dem entsprechenden \NFolio{K44}{28}Satze des vorhergehenden Paragraphen \(N_{\omega'}N_zF(z\omega')\) den Faktor \(p\) genau \(\mu\Theta\) mal.

\Head{\SecMark{22-s7}{§ 7}§. 7.}
Nachdem nun in den vorhergehenden beiden Paragraphen die Eigenschaften der beiden verschiedenen Arten idealer Primfaktoren, nämlich der allgemeineren, welche den in dem Wurzelexponenten \(n\) nicht enthaltenen mit \(q\) bezeichneten Primzahlen, und der besonderen, welche den in \(n\) enthaltenen, mit \(p\) bezeichneten Primzahlen angehören, für sich behandelt worden sind, sollen jetzt die gefundenen Resultate zusammengefaßt werden.

Wenn die Norm einer complexen Zahl \(F(\omega)\) durch irgend eine der Primzahlen \(q\) oder \(p\), d. h. durch eine in dem Wurzelexponenten \(n\) nicht enthaltene oder durch eine darin enthaltene, theilbar ist, so enthält \(F(\omega)\) nothwendig irgend einen idealen Primfaktor dieser Primzahl; denn die entwickelte ganzzahlige Norm, wenn sie ein Vielfaches von \(q\) oder \(p\) ist, enthält alle idealen Primfaktoren des \(q\) oder \(p\), also die conjugirten complexen Zahlen zu \(F(\omega)\), welche die Norm bilden, müssen ebenfalls irgend welche ideale Primfaktoren des \(q\) oder \(p\) enthalten, nach dem für beide Arten der idealen Primfaktoren geltenden Satze: daß das entwickelte Produkt genau dieselben idealen Primfaktoren enthält als die Faktoren zusammengenommen. Andererseits ist in den vorhergehenden beiden Paragraphen bewiesen worden, daß wenn eine complexe Zahl \(m\) ideale Primfaktoren des \(q\) enthält ihre Norm den Faktor \(q^{mt}\) enthalten muß und ebenso, wenn sie \(\mu\) ideale Primfaktoren des \(p\) enthält, daß ihre Norm den Faktor \(p^{\mu\Theta}\) enthalten muß. Faßt man diese Resultate zusammen und bezeichnet irgend welche andere Primzahlen derselben Art als \(q\) oder \(p\) durch \(q'\), \(q''\) \(\ldots\) \(p'\), \(p''\) \(\ldots\) und die Exponenten zu welchen erstere für den Modul \(n\), letztere für den Modul \(n'\) gehören, beziehungsweise durch \(t'\), \(t''\) \(\ldots\) \(\Theta'\), \(\Theta''\) \(\ldots\) so hat man den Satz:

\Sp{Die Norm einer jeden complexen Zahl \(F(\omega)\) ist eine Zahl von der Form}
\[NF(\omega)=p^{\mu\Theta}.p'^{\mu'\Theta'}\ldots q^{mt}.q'^{m't'}.q''^{m''t''}\ldots\]

Da die Summe der Zahlen \(\mu+\mu'+\ldots+m+m'+m''+\ldots\), welche für jede bestimmte Zahl \(F(\omega)\) nur eine endliche ist, der Anzahl aller in \(F(\omega)\) enthaltenen idealen Primfaktoren gleich ist, und da durch die gegebenen Definitionen selbst unzweideutig bestimmt ist: ob und wie viel mal \NFolio{K44}{29}eine gegebene complexe Zahl einen bestimmten idealen Primfaktor enthält, so hat man den Hauptsatz:

\Sp{Jede gegebene complexe Zahl enthält nur eine endliche Anzahl unveränderlich bestimmter idealer Primfaktoren.}

Wenn umgekehrt nicht die complexe Zahl selbst gegeben ist, sondern nur alle idealen Primfaktoren, welche sie enthält, so ist sie dadurch noch nicht vollständig bestimmt, weil die complexen Einheiten, mit welchen sie multiplicirt sein kann, dabei unbestimmt bleiben. Es seien \(F(\omega)\) und \(F_1(\omega)\) zwei complexe Zahlen, welche beide genau dieselben idealen Primfaktoren enthalten sollen, so ist für dieselben
\[NF(\omega)=NF_1(\omega).\]
Setzt man nun
\[\frac{NF(\omega)}{F(\omega)}=\Phi(\omega),\]
so ist
\[\frac{F_1(\omega)}{F(\omega)}=\frac{F_1(\omega)\Phi(\omega)}{NF(\omega)}.\]
Wenn nun \(F(\omega)\) so wie \(F_1(\omega)\) \(\mu\) ideale Primfaktoren des \(p\), \(\mu'\) ideale Primfaktoren des \(p'\), \(m\) ideale Primfaktoren des \(q\), \(m'\) des \(q'\), u. s. w. enthält, so ist
\[NF(\omega)=NF_1(\omega)=p^{\mu\Theta}.p'^{\mu'\Theta'}\ldots q^{mt}.q'^{m't'}q''^{m''t''}\ldots\]
also
\[\frac{F_1(\omega)}{F(\omega)}=\frac{F_1(\omega)\Phi(\omega)}{p^{\mu\Theta}.p'^{\mu'\Theta'}\ldots q^{mt}.q'^{\mu't'}\ldots}\Sic{555}\]
Da nun \(F_1(\omega)\) genau dieselben idealen Primfaktoren enthält als \(F(\omega)\), so enthält auch \(F_1(\omega)\Phi(\omega)\) genau dieselben als \(F(\omega)\Phi(\omega)=NF(\omega)\). Dieses Produkt enthält daher alle idealen Primfaktoren des \(p\), jeden \(\mu\Sic{556} p^{a-1}(p-1)\) mal und ist darum durch \(p^{\mu\Theta}\) theilbar; es enthält alle idealen Primfaktoren des \(p'\), jeden \(\mu'\Sic{557}p'^{a'-1}(p'-1)\) mal und ist darum durch \(p'^{\mu'\Theta'}\) theilbar; es enthält alle idealen Primfaktoren des \(q\), jeden \(mt\) mal, und ist darum durch \(q^{mt}\) theilbar; es enthält alle idealen Primfaktoren des \(q'\), jeden \(m't'\) mal, und ist darum durch \(q'^{m't'}\) theilbar u. s. w. Das Produkt \(F_1(\omega)\Phi(\omega)\) ist darum durch \(NF(\omega)\) theilbar, folglich
\[\frac{F_1(\omega)}{F(\omega)}=E(\omega)\]
wo \(E(\omega)\) eine ganze complexe Zahl ist, oder
\[F_1(\omega)=E(\omega)F(\omega)\] \NFolio{K44}{30}Nimmt man endlich auf beiden Seiten die Norm, so erhält man vermöge \(NF_1(\omega)=NF(\omega)\)
\[NE(\omega)=1.\]
\(E(\omega)\) ist also nur eine complexe Einheit. Dieß giebt den Satz:

\Sp{Zwei complexe Zahlen, welche genau dieselben idealen Primfaktoren enthalten, unterscheiden sich nur durch complexe Einheiten, mit welchen sie multiplicirt sein können.}

Wenn die complexe Zahl \(F_1(\omega)\) alle idealen Primfaktoren des \(F(\omega)\) enthält, aber außer diesen vielleicht noch andere, so gelten alle Schlüsse für den Beweis des vorhergehenden Satzes bis dahin, daß \(\frac{F_1(\omega)}{F(\omega)}\) einer ganzen complexen Zahl gleich sein muß; da aber in diesem Falle \(NF_1(\omega)\) nicht gleich \(NF(\omega)\) ist, so ist dieser Quotient nicht eine complexe Einheit, sondern er enthält genau alle idealen Primfaktoren, welche \(F_1(\omega)\) mehr enthält als \(F(\omega)\). Man hat also den Satz:

\Sp{Eine complexe Zahl ist durch eine andere theilbar, wenn alle idealen Primfaktoren des Divisors auch im Dividendus enthalten sind. Der Quotient enthält alsdann genau den Überschuss der idealen Primfaktoren des Dividendus über die des Divisors.}

Wenn es eine wirkliche complexe Zahl \(f(\omega)\) giebt, von der Art, daß sie nur einen einzigen idealen Primfaktor und zwar nur einmal enthält, wenn ferner \(F(\omega)\) irgend eine complexe Zahl ist, welche denselben idealen Primfaktor enthält: so ist nach dem soeben bewiesenen Satze \(F(\omega)\) theilbar durch \(f(\omega)\), und wenn der Quotient durch \(Q(\omega)\) bezeichnet wird, so ist
\[F(\omega)=f(\omega).Q(\omega).\]
\(f(\omega)\) ist aber in diesem Falle nicht mehr ein idealer, sondern ein wirklicher complexer Primfaktor. Hieraus folgt:

\Sp{Die durch die gegebenen Definitionen bestimmten idealen Primfaktoren der nichtcomplexen Primzahlen stimmen überall wo es wirkliche complexe Primzahlen giebt mit diesen vollkommen überein.}

Die idealen Primfaktoren, für welche, wie in dem Vorhergehenden gezeigt worden ist, die Rechnungsregeln genau dieselben sind als für gewöhnliche Primzahlen, da das Produkt mehrerer Faktoren genau dieselben enthält \NFolio{K44}{31}als die Faktoren zusammengenommen, und da jede gegebene complexe Zahl eine endliche unveränderlich bestimmte Anzahl solcher idealer Primfaktoren enthält, welche auch in allen Fällen, wo es wirkliche complexe Primfaktoren giebt, mit diesen vollkommen übereinstimmen, besitzen somit alle wesentlichen Eigenschaften wahrhafter Primfaktoren.

\Head{\SecMark{22-s8}{§ 8}§. 8.}
Für die Klassifikation der idealen complexen Zahlen, welche in dem Folgenden gegeben werden soll, ist es von Wichtigkeit die Congruenzbedingungen, durch welche die idealen Primfaktoren bestimmt werden, etwas genauer zu untersuchen. Eine Congruenz unter complexen Zahlen der Wurzel \(\omega\), deren Modul eine nichtcomplexe ganze Zahl ist, ist wie oben (\Go{or-22-s1}{§. 1}.) gezeigt worden mit \(\varphi(n)\) Congruenzen unter nichtcomplexen ganzen Zahlen für denselben Modul gleichbedeutend, welche in besonderen Fällen sich auch auf eine geringere Anzahl reduciren können.

Einen solchen besonderen Fall gewährt die Congruenz
\[\Psi(\varpi_r)^mF(\omega)\equiv 0, \mo{q^m},\]
welche ausdrückt, daß die complexe Zahl \(F(\omega)\) den zur Substitution \(\varpi_{ri}=u_i\) gehörenden idealen Primfaktor des \(q\) \(m\) mal enthält; die Anzahl der nothwendigen Congruenzbedingungen unter den Coefficienten von \(F(\omega)\), welche mit dieser einen für complexe Zahlen gleichbedeutend sind, reducirt sich nämlich immer auf \(t\). Um dieß zu zeigen, betrachte ich die Gleichung, des Grades \(t\), deren Wurzeln die in der Periode \(\varpi_1\) enthaltenen Wurzeln \(\omega\), \(\omega^q\), \(\omega^{q^2}\), \(\ldots\) \(\omega^{q^{t-1}}\) sind, welche ich folgendermaaßen darstelle,
\[\omega^t+P_1\omega^{t-1}+P_2\omega^{t-2}+\ldots+P_t=0.\]
Die Coefficienten dieser Gleichung, \(P_1\), \(P_2\), \(\ldots\) \(P_t\), als symmetrische Funktionen aller in einer Periode enthaltenen Wurzeln können offenbaar\Sic{558} nur Funktionen der Perioden \(\varpi_1\), \(\varpi_2\) \(\ldots\) \(\varpi_n\) sein. Ist nun \(F(\omega)\) irgend eine complexe Zahl, so hat man
\[F(\omega)=a+a_1\omega+a_2\omega^2+\ldots+a_{\varphi(n)-1}\omega^{\varphi(n)-1}\]
und man kann nun vermittelst der Gleichung des Grades \(t\) alle Potenzen von \(\omega\), welche höher sind als die \((t-1)\)te eliminiren und dadurch jede complexe Zahl \(F(\omega)\) in die Form setzen:
\[F(\omega)=\Phi(\varpi_1)+\Phi_1(\varpi_1)\omega+\Phi_2(\varpi_1)\omega^2+\ldots+\Phi_{t-1}(\varpi_1)\omega^{t-1},\] \NFolio{K44}{32}in welcher \(\Phi(\varpi_1)\), \(\Phi_1(\varpi_1)\) \(\ldots\) \(\Phi_{t-1}(\varpi_1)\) nur die Perioden enthalten und in Beziehung auf die Coefficienten \(a\), \(a_1\), \(a_2\) \(\ldots\) der complexen Zahl \(F(\omega)\) lineäre Funktionen sind. Hieraus folgt zunächst, daß wenn
\[\Psi(\varpi_r)^m\Phi_k(\varpi_1)\equiv 0, \mo{q^m},\]
für alle Werthe \(k=0\), \(1\), \(2\), \(\ldots\) \(t-1\), auch
\[\Psi(\varpi_r)^mF(\omega)\equiv 0, \mo{q^m}\]
ist. Um nun zu beweisen, daß auch umgekehrt aus dieser einen Congruenzbedingung nothwendig jene \(t\) Congruenzen folgen, verwandle ich in dem Ausdrucke des \(F(\omega)\) nach einander \(\omega\) in \(\omega^q\), \(\omega^{q^2}\) \(\ldots\) \(\omega^{q^{t-1}}\), wobei die Perioden \(\varpi_1\), \(\varpi_2\) \(\ldots\) \(\varpi_n\) alle ungeändert bleiben. Es entsteht so folgendes System von \(t\) Gleichungen:
\[\begin{aligned} F(\omega)&=\Phi(\varpi_1)+\omega\Phi_1(\varpi_1)+\omega^2\Phi_2(\varpi_1)+\ldots+\omega^{t-1}\Phi_{t-1}(\varpi_1)\\ F(\omega^q)&=\Phi(\varpi_1)+\omega^q\Phi_1(\varpi_1)+\omega^{2q}\Phi_2(\varpi_1)+\ldots+\omega^{(t-1)q}\Phi_{t-1}(\varpi_1)\\ \vdots\quad&\quad\vdots\\ F(\omega^{q^{t-1}})&=\Phi(\varpi_1)+\omega^{q^{t-1}}\Phi_1(\varpi_1)+\omega^{2q^{t-1}}\Phi_2(\varpi_1)+\ldots+\\ &\quad\omega^{(t-1)q^{t-1}}\Phi_{t-1}(\varpi_1). \end{aligned}\]
Betrachtet man \(\Phi(\varpi_1)\), \(\Phi_1(\varpi_1)\) \(\ldots\) \(\Phi_{t-1}(\varpi_1)\) als die Unbekannten dieses Systems und löst dasselbe auf, so erhält man allgemein:
\[D(\omega)\Phi_k(\varpi_1)=\overset{k}{A}F(\omega)+\overset{k}{A}_1F(\omega^q)+\overset{k}{A}_2F(\omega^{q^2})+\ldots+\overset{k}{A}_{t-1}F(\omega^{q^{t-1}}),\]
wo die Determinante \(D(\omega)\) nach bekannten Regeln der Algebra gleich dem Produkte aller Faktoren von der Form \(\omega^{q^r}-\omega^{q^s}\) ist, für \(r=0\), \(1\), \(2\), \(\ldots\) \(t-1\), \(s=0\), \(1\), \(2\), \(\ldots\) \(t-1\), mit Ausschluß der Werthe \(r=s\), und wo \(\overset{k}{A}\), \(\overset{k}{A}_1\) \(\ldots\) \(\overset{k}{A}_{t-1}\) complexe ganze Zahlen der Wurzel \(\omega\) sind. Wenn nun
\[\Psi(\varpi_r)^mF(\omega)\equiv 0, \mo{q^m},\]
so ist auch allgemein
\[\Psi(\varpi_r)^mF(\omega^{q^h})\equiv 0, \mo{q^m},\]
für alle Werthe \(h=0\), \(1\), \(2\), \(\ldots\) \(t-1\), und darum vermöge der gefundenen Gleichung:
\[D(\omega).\Psi(\varpi_r)^m.\Phi_k(\varpi_1)\equiv 0, \mo{q^m},\]
für alle Werthe des \(k=0\), \(1\), \(2\), \(\ldots\) \(t-1\). Multiplicirt man diese Congruenz noch mit allen zu \(D(\omega)\) conjugirten complexen Zahlen so hat man
\NFolio{K44}{33}\[ND(\omega).\Psi(\varpi_r)^m\Phi_k(\varpi_1)\equiv 0, \mo{q^m}.\]
Die Norm \(ND(\omega)\), welche eine nichtcomplexe ganze Zahl ist, enthält, wie leicht zu zeigen ist, niemals den Faktor \(q\); da nämlich \(D(\omega)\) nur aus Faktoren von der Form \(\omega^{q^r}-\omega^{q^s}\) zusammengesetzt ist, so kann \(ND(\omega)\) keine anderen Primfaktoren enthalten als solche, welche in \(n\) vorkommen, also niemals den Primfaktor \(q\). Es kann daher \(ND(\omega)\) aus dieser Congruenz hinweggehoben werden, welche alsdann zeigt, daß wenn
\[\Psi(\varpi_r)^mF(\omega)\equiv 0, \mo{q^m},\]
nothwendig auch
\[\Psi(\varpi_r)^m\Phi_k(\varpi_1)\equiv 0, \mo{q^m},\]
ist, für jeden der Werthe \(k=0\), \(1\), \(2\), \(\ldots\) \(t-1\). Da ferner, wie oben (\Go{or-22-s4}{§. 4}.) gezeigt worden, bei Anwendung der Substitution \(\varpi_{ri}=\overset{m}{u}_i\) diese Congruenzen gleichbedeutend sind mit
\[\Phi_k(\overset{m}{u}_\varrho)\equiv 0, \mo{q^m},\]
für \(k=0\), \(1\), \(2\), \(\ldots\) \(t-1\), wo \(r\varrho\equiv 1, \mo{n}\), so hat man folgenden Satz:

\Sp{Die Bedingung, daß die complexe Zahl \(F(\omega)\) den zur Substitution \(\varpi_{ri}=u_i\) gehörenden idealen Primfaktor des \(q\) \(m\) mal enthalte, oder was dasselbe ist die Congruenz}
\[\Psi(\varpi_r)^mF(\omega)\equiv 0, \mo{q^m},\]
\Sp{ist gleichbedeutend mit den \(t\) Congruenzen}
\[\Phi(\overset{m}{u}_\varrho)\equiv 0, \Phi_1(\overset{m}{u}_\varrho)\equiv 0, \ldots \Phi_{t-1}(\overset{m}{u}_\varrho)\equiv 0, \mo{q^m},\]
\Sp{welche man erhält wenn man \(F(\omega)\) in die Form}
\[F(\omega)=\Phi(\varpi_1)+\omega\Phi_1(\varpi_1)+\omega^2\Phi_2(\varpi_1)+\ldots+\omega^{t-1}\Phi_{t-1}(\varpi_1)\]
\Sp{setzt, und in diesen Coefficienten der einzelnen Potenzen von \(\omega\) die Perioden durch die Congruenzwurzeln \(\overset{m}{u}_i\) ersetzt, welche ihnen für den Modul \(q^m\) entsprechen.}

Es sind also \(t\) Congruenzen, welche in Beziehung auf die Coefficienten einer complexen Zahl \(F(\omega)\) nur lineär sind, für den Modul \(q^m\), nothwendig und hinreichend, damit \(F(\omega)\) einen idealen Primfaktor des \(q\) \(m\) mal enthalte.

In ähnlicher Weise sollen nun auch für die besondere Art der idealen Primfaktoren, welche den in \(n\) enthaltenen Primzahlen angehören die Congruenzbedingungen entwickelt werden.

\NFolio{K44}{34}Ordnet man die complexe Zahl \(F(z\omega')\) nach Potenzen von \(z\) allein, so kann man sie in folgende Form setzen:
\[F(z\omega')=A(\omega')+A_1(\omega')z+A_2(\omega')z^2+\ldots+A_{\varphi-1}(\omega')z^{\varphi-1},\]
wo der Kürze wegen \(\varphi(p^a)=p^{a-1}(p-1)\) einfach durch \(\varphi\) bezeichnet ist, alle höheren Potenzen von \(z\) können nämlich vermittelst der Gleichung
\[z^{p^{a-1}(p-1)}+z^{p^{a-1}(p-2)}+z^{p^{a-1}(p-3)}+\ldots+1=0\]
eliminirt werden. Setzt man ferner \(1-(1-z)\) statt \(z\) und ordnet nach Potenzen von \(1-z\), so erhält man
\[\begin{aligned} F(z\omega')=B(\omega')+B_1(\omega')(1-z)&+B_2(\omega')(1-z)^2+\ldots+\\ &B_{\varphi-1}(\omega')(1-z)^{\varphi-1} \end{aligned}\]

Die Bedingung, daß \(F(z\omega')\) den zur Substitution \(\varpi_{ri}'=u_i'\) gehörenden idealen Primfaktor des \(p\) \(\mu\) mal enthalte, nämlich
\[\Psi(\varpi_r')^kF(z\omega')\equiv 0, \mo{(1-z)^\mu},\]
wo \(k\varphi>\mu\), giebt daher, wenn der Kürze wegen
\[\Psi(\varpi_r')^kB_h(\omega')=C_h\]
gesetzt wird:
\[C+C_1(1-z)+C_2(1-z)^2+\ldots+C_{\varphi-1}(1-z)^{\varphi-1}\Sic{559}, \mo{(1-z)^\mu}.\]
Hieraus folgt zunächst, daß \(C\) durch \(1-z\) theilbar sein muß, welches, weil \(C\) nur die Wurzel \(\omega'\), nicht aber \(z\) enthält, nicht anders geschehen kann, als daß \(C\) durch \(p\) theilbar ist, also den Faktor \(1-z\) \(\varphi\) mal enthält. Hebt man nun aus dieser Congruenz und dem Modul den Faktor \(1-z\) einmal hinweg, so sieht man ferner, daß auch \(C_1\) durch \(1-z\) und also durch \(p\) theilbar sein muß u. s w. Ist nun \(\mu\leqq\varphi\), so müssen, wie auf diese Weise gezeigt wird, die ersten \(\mu\) Coefficienten \(C\), \(C_1\), \(C_2\), \(\ldots\) \(C_{\mu-1}\) durch \(p\) theilbar sein, und wenn dieselben durch \(p\) theilbar sind so ist auch dieser Congruenz genügt. Ist aber \(\mu>\varphi\), so müssen zunächst alle Coefficienten \(C\), \(C_1\), \(\ldots\) \(C_{\varphi-1}\) durch \(p\) theilbar sein, man kann daher diesen gemeinschaftlichen Faktor \(p\), oder was dasselbe ist \((1-z)^\varphi\), aus der Congruenz und dem Modul hinwegheben und erhält so eine Gleichung\Sic{560} derselben Form, für den Modul \((1-z)^{\mu-\varphi}\), auf welche man dieselben Schlüsse von Neuem anwenden kann. Ist in dieser \(\mu\leqq 2\varphi\) so müssen die ersten \(\mu-\varphi\) Coefficienten nochmals durch \(p\) theilbar sein, also \(C\), \(C_1\), \(\ldots\) \(C_{\mu-\varphi-1}\) theilbar durch \(p^2\), und \(C_{\mu-\varphi}\), \(C_{\mu-\varphi+1}\), \(\ldots\) \(C_{\varphi-1}\) theilbar durch \(p\). Fährt man, wenn \(\mu>2\varphi\) ist, in derselben Weise fort zu schließen, so sieht man leicht, daß allgemein wenn \(\mu\) in den Grenzen \(c\varphi\) und \((c+1)\varphi\) \NFolio{K44}{35}liegt, also \(\mu=c\varphi+\mu_1\) ist, wo \(\mu_1<\varphi\), die ersten \(\mu_1\) Coefficienten \(C\), \(C'\Sic{561}\), \(\ldots\) \(C_{\mu_1-1}\), durch \(p^{c+1}\), die übrigen aber \(C_{\mu_1}\), \(C_{\mu_1+1}\) \(\ldots\) \(C_{\varphi-1}\) durch \(p^c\) theilbar sein müssen, damit dieser Congruenz genügt werde. Daß aber umgekehrt, wenn diese Bedingungen erfüllt sind dieser Congruenz wirklich genügt wird, ist von selbst klar, da \(p\) den Faktor \(1-z\) \(\varphi\) mal enthält. Betrachtet man noch, daß die Bedingung \(C_h\equiv 0, \mo{p^k}\) nichts anderes ausdrückt, als daß \(B_h(\omega')\) den zur Substitution \(\varpi'_{ri}=u'_i\) gehörenden idealen Primfaktor des \(p\), für complexe Zahlen der Wurzel \(\omega'\), \(k\) mal enthält, so hat man folgendes Resultat.

\Sp{Die Bedingung, daß die complexe Zahl \(F(z\omega')\) den zur Substitution \(\varpi'_{ri}=u'_i\) gehörenden idealen Primfaktor des \(p\), für complexe Zahlen der Wurzel \(\omega=z\omega'\), \(\mu\) mal enthalte, wo \(\mu=c\varphi+\mu_1\), \(\mu_1<\varphi\), \(\varphi=p^{a-1}(p-1)\), ist gleichbedeutend damit, daß von den complexen Zahlen}
\[B(\omega'), B_1(\omega'), B_2(\omega') \ldots B_{\varphi-1}(\omega'),\]
\Sp{welche man erhält indem man \(F(z\omega')\) in die Form}
\[F(z\omega')=B(\omega')+B_1(\omega')(1-z)+B_2(\omega')(1-z)^2+\ldots+B_{\varphi-1}(\omega')(1-z)^{\varphi-1}\]
\Sp{setzt, die ersten \(\mu_1\) den zur Substitution \(\varpi'_{ri}=u'_i\) gehörenden idealen Primfaktor des \(p\) für complexe Zahlen der Wurzel \(\omega'\), \(c+1\) mal, die übrigen \(\varphi-\mu_1\) aber denselben idealen Primfaktor \(c\) mal enthalten.}

Die Bedingung, daß \(B_h(\omega')\) einen bestimmten idealen Primfaktor des \(p\) \(c+1\) mal oder \(c\) mal enthalte kann aber, wie oben gezeigt worden, da die Primzahl \(p\) in dem Wurzelexponenten \(n'\) der Wurzel \(\omega'\) nicht enthalten ist, und \(p\) zum Exponenten \(\Theta\) gehört, \(\mo{n'}\), durch \(\Theta\) Congruenzen für den Modul \(p^{c+1}\) oder \(p^c\) ausgedrückt werden, welche in Beziehung auf die ganzzahligen Coefficienten der complexen Zahl \(B_h(\omega')\) nur lineär sind. Da nun \(B_h(\omega')\) die Coefficienten der ursprünglich gegebenen complexen Zahl \(F(z\omega')\) nur in lineärer Weise enthält, so schließt man:

\Sp{Die Bedingung, daß die complexe Zahl \(F(z\omega')\) einen bestimmten idealen Primfaktor des \(p\) \(\mu\) mal enthält, wird, wenn \(\mu=c\varphi+\mu_1\) ist und \(\mu_1<\varphi\), \(\varphi=p^{a-1}(p-1)\), durch \(\mu_1\Theta\) lineäre Congruenzen für den Modul \(p^{c+1}\), und durch \((\varphi-\mu_1)\Theta\) lineäre Congruenzen für den Modul \(p^c\), unter den Coefficienten der complexen Zahl \(F(z\omega')\), ausgedrückt.}

\NFolio{K44}{36}\Head{\SecMark{22-s9}{§ 9}§. 9.}
Es sollen nun die idealen Primfaktoren und die aus denselben zusammengesetzten oder zusammenzusetzenden idealen complexen Zahlen auf dieselbe Weise bezeichnet werden als die wirklichen, so daß \(f(\omega)\) oder \(F(\omega)\) in dem Folgenden complexe Zahlen bezeichnen sollen, welche gewisse gegebene ideale Primfaktoren enthalten, abgesehen davon, ob solche complexe Zahlen wirklich existiren oder nicht. Die Aufgabe, eine wirkliche complexe Zahl zu finden, welche gewisse gegebene ideale Primfaktoren enthält, aber nur diese allein, ist nämlich im Allgemeinen nicht lösbar, wenn man aber zuläßt, daß dieselbe außer diesen gegebenen auch andere ideale Primfaktoren enthalten darf, so hat sie stets unendlich viele Lösungen. Dieß kann auch so ausgesprochen werden: es giebt für jede \Sp{ideale} complexe Zahl \(F(\omega)\) eine unendliche Anzahl verschiedener idealer Multiplikatoren \(F_1(\omega)\) von der Art, daß das Produkt \(F(\omega)F_1(\omega)\) eine \Sp{wirkliche} complexe Zahl wird. Wählt man diese idealen Multiplikatoren so aus, daß die Normen derselben, welche stets wirkliche nichtcomplexe Zahlen sind, möglichst klein werden, so findet man, \Sp{daß eine endliche bestimmte Anzahl idealer Multiplikatoren hinreichend ist um alle idealen complexen Zahlen zu wirklichen zu machen.}

Um diesen Hauptpunkt der Theorie der hier behandelten complexen Zahlen zu beweisen, stelle ich die ideale complexe Zahl \(F(\omega)\) als Produkt der in ihr enthaltenen idealen Primfaktoren dar, nämlich
\[F(\omega)=\varphi(\omega)^{\mu}.\varphi'(\omega)^{\mu'}\ldots f(\omega)^{m}.f'(\omega)^{m'}.f''(\omega)^{m''}\ldots\]
wo \(\varphi(\omega)\) ein bestimmter idealer Primfaktor der in \(n\) enthaltenen Primzahl \(p\) ist, welche für den Modul \(n'\) zum Exponenten \(\Theta\) gehört, \(\varphi'(\omega)\) ein idealer Primfaktor, der ebenfalls in \(n\) enthaltenen Primzahl \(p'\), welche zum Exponenten \(\Theta'\) gehört u. s. w., ferner \(f(\omega)\) ein idealer Primfaktor, der nicht in \(n\) enthaltenen, zum Exponenten \(t\) gehörenden Primzahl \(q\), \(f'(\omega)\) Primfaktor von \(q'\), welche zum Exponenten \(t'\) gehört, u. s. w. Ferner sei
\[\Phi(\omega)=x+x_1\omega+x_2\omega^2+\ldots+x_{\varphi(n)-1}\omega^{\varphi(n)-1}\]
eine wirkliche complexe Zahl, welche alle idealen Primfaktoren des \(F(\omega)\) und somit diese ideale complexe Zahl selbst als Faktor enthält, so daß
\[\Phi(\omega)=F(\omega)F_1(\omega),\] \NFolio{K44}{37}wo \(F_1(\omega)\) ebenfalls eine ideale complexe Zahl ist. Die Coefficienten der zu suchenden wirklichen complexen Zahl \(\Phi(\omega)\), sind hier als die zu bestimmenden Unbekannten durch \(x\), \(x_1\), \(x_2\) \(\ldots\) bezeichnet worden. Die Bedingung, daß \(\Phi(\omega)\) den idealen Primfaktor \(\varphi(\omega)\) des \(p\) \(\mu\) mal enthalte, wenn \(\mu=cp^{a-1}(p-1)+\mu_1\), \(\mu_1<p^{a-1}(p-1)\) wird nun, wie im vorhergehenden §. gezeigt worden, durch \(\mu_1\Theta\) Congruenzen \(\mo{p^{c+1}}\) und durch \((p^{a-1}(p-1)-\mu_1)\Theta\) Congruenzen, \(\mo{p^c}\), ausgedrückt, welche in Beziehung auf die Coefficienten \(x\), \(x_1\), \(x_2\) \(\ldots\) der complexen Zahl \(\Phi(\omega)\) nur lineär sind. Von derselben Art sind die Bedingungen dafür, daß der ideale Primfaktor \(\varphi'(\omega)\) \(\mu'\) mal in \(\Phi(\omega)\) enthalten sei, u. s. w. Ferner die Bedingung dafür, daß \(\Phi(\omega)\) den idealen Primfaktor \(f(\omega)\) der nicht in \(n\) enthaltenen Primzahl \(q\) \(m\) mal enthält wird, wie ebenfalls im vorhergehenden §. gezeigt worden, durch \(t\) Congruenzen für den Modul \(q^m\) ausgedrückt, ebenso die Bedingung daß \(\Phi(\omega)\) den idealen Primfaktor \(f'(\omega)\) des \(q'\) \(m'\) mal enthält, durch \(t'\) Congruenzen für den Modul \(q'^{m'}\) u. s. w. Also \(\Phi(\omega)\) wird den ganzen idealen Faktor \(F(\omega)\) enthalten, wenn gewisse
\[\begin{array}{lclclccl} \mu_1\Theta & \text{Congruenzen} & \mo{p^{c+1}} & \text{und} & (p^{a-1}(p-1)-\mu_1)\Theta & \text{Congruenzen} & \text{mod.} & p^c \\ \mu'_1\Theta' & \text{-} & \mo{p'^{c'+1}} & \text{-} & (p'^{a'-1}(p'-1)-\mu'_1)\Theta' & \text{-} & \text{-} & p'^{c'} \end{array}\]
u. s. w. und
\[\begin{array}{lccl} t & \text{Congruenzen} & \text{mod.} & q^m \\ t' & \text{-} & \text{-} & q'^{m'} \\ t'' & \text{-} & \text{-} & q''^{m''} \end{array}\]
u. s. w. erfüllt sind, welche Congruenzen in Beziehung auf die Coefficienten \(x\), \(x_1\), \(x_2\), \(\ldots\) der complexen Zahl \(\Phi(\omega)\) alle nur lineäre sind. Denkt man sich alle diese Congruenzen auf die Form \(X\equiv 0\) gebracht, wo \(X\) eine lineäre Funktion von \(x\), \(x_1\), \(x_2\), \(\ldots\) bezeichnet, so werden, wenn man diesen Coefficienten beliebige ganzzahlige Werthe giebt, diese \(X\) im Allgemeinen nicht congruent Null werden, in Beziehung auf die ihnen zugehörenden Moduln, sondern irgend welche Reste geben, welche kleiner als diese Moduln genommen werden können. Die größtmögliche Anzahl verschiedener Reste, welche eine solche Congruenz geben kann, ist daher nur gleich dem Modul selbst. Das System aller der Congruenzen, welche die Bedingung ausdrücken, daß \(\Phi(\omega)\) den idealen Faktor \(F(\omega)\) enthält, wird demnach höchstens so viele verschiedene Restensysteme geben können, als das Produkt \NFolio{K44}{38}sämmtlicher Moduln Einheiten enthält, also wie aus der Anzahl und den Muduln\Sic{562} dieser Congruenzen leicht zu erkennen, nur
\[p^{\mu\Theta}.p'^{\mu'\Theta'}\ldots q^{mt}.q'^{m't'}q''^{m''t''}\ldots\]
welche Anzahl der Norm der idealen complexen Zahl \(F(\omega)\) gleich ist. Es giebt also nicht mehr verschiedene Restensysteme der Größen \(X\) als \(NF(\omega)\). Giebt man nun jedem der \(\varphi(n)\) Coefficienten \(x\), \(x_1\), \(x_2\), \(\ldots\) alle Werthe \(0\), \(1\), \(2\), \(\ldots\) \(k-1\), so hat man \(k^{\varphi(n)}\) verschiedene Werthcombinationen dieser Coefficienten und jeder derselben gehört ein bestimmtes Restensystem der Größen \(X\) zu. Nimmt man nun \(k\) so groß, daß
\[k^{\varphi(n)}>NF(\omega),\]
so hat man mehr Werthsysteme dieser Coefficienten als Restensysteme der Größen \(X\), es können also diese Restensysteme, welche jenen Werthsystemen zugehören, nicht alle verschieden von einander sein, sondern für irgend welche zwei verschiedene Werthsysteme der Coefficienten \(x\), \(x_1\), \(x_2\), \(\ldots\) müssen alle Größen \(X\) für ihre Moduln dieselben Reste geben. Seien nun
\[x=a, x_1=a_1, x_1\Sic{563}=a_2, \ldots\]
und
\[x=b, x_1=b_1, x_2=b_2, \ldots\]
zwei Werthsysteme der Coefficienten, welche genau dasselbe Restensystem für die Größen \(X\) geben, so ist, weil diese Größen \(X\) nur lineäre Funktionen von \(x\), \(x_1\), \(x_2\), \(\ldots\) sind, das Werthsystem
\[x=a-b, x_1=a_1-b_1, x_2=a_2-b_2 \ldots\]
offenbaar ein solches, für welches alle Reste der \(X\) gleich Null, also alle obigen Congruenzen erfüllt werden. Da die Größen \(a\), \(a_1\), \(a_2\) \(\ldots\) sowohl als \(b\), \(b_1\), \(b_2\), \(\ldots\) alle kleiner als \(k\) und nicht negativ sind, so folgt, daß die Differenzen \(a-b\), \(a_1-b_1\), \(a_2-b_2\), \(\ldots\) abgesehen von ihren Vorzeichen alle kleiner als \(k\) sein müssen. Also wenn \(k\) so groß angenommen wird, daß \(k^{\varphi(n)}>NF(\omega)\), so wird der Bedingung, daß eine wirkliche complexe Zahl \(\Phi(\omega)\) den idealen Faktor \(F(\omega)\) enthält, stets durch solche Werthe der Coefficienten von \(\Phi(\omega)\) genügt, welche abgesehen von den Vorzeichen alle kleiner als \(k\) sind.

Multiplicirt man nun die complexe Zahl
\[\Phi(\omega)=x+x_1\omega+x_2\omega^2+\ldots+x_{\varphi(n)-1}\omega^{\varphi(n)-1}\]
mit ihrer reciproken \(\Phi(\omega^{-1})\) und nimmt die Summe dieser Produkte in Beziehung \NFolio{K44}{39}auf alle Wurzeln der Gleichung \(\omega^n=1\), (nicht in Beziehung auf die primitiven allein,) so erhält man ohne Schwierigkeit
\[\sum\limits_{1}^{n}{}_{h} \Phi(\omega^h)\Phi(\omega^{-h})=n(x^2+x_1^2+x_2^2+\ldots+x_{\varphi(n)-1}^2).\]
Da nun alle Glieder von der Form \(\Phi(\omega^h)\Phi(\omega^{-h})\) nur positiv sein können, so ist klar, daß wenn man die Summe nur auf alle primitiven Wurzeln \(\omega\) erstreckt, diese kleiner sein muß als diejenige, welche sich auf \Sp{alle} Wurzeln der Gleichung \(\omega^n=1\) erstreckt, man hat daher
\[\sum \Phi(\omega)\Phi(\omega^{-1})<n(x^2+x_1^2+x_2^2+\ldots+x_{\varphi(n)-1}^2),\]
wo die Summe \(\sum\) nur auf alle primitiven Wurzeln \(\omega\) zu beziehen ist. Wendet man nun den bekannten Satz an, daß das Produkt von \(m\) positiven Größen immer kleiner ist als die \(m\)te Potenz des arithmetischen Mittels derselben, und bemerkt, daß das Produkt der \(\varphi(n)\) Größen von der Form \(\Phi(\omega)\Phi(\omega^{-1})\) gleich dem Quadrate der Norm \(N\Phi(\omega)\) ist, so hat man
\[(N\Phi(\omega))^2<n^{\varphi(n)}\left(\frac{x^2+x_1^2+x_2^2+\ldots+x_{\varphi(n)-1}^2}{\varphi(n)}\right)\Sic{564}.\]
Nimmt man nun für alle Coefficienten \(x\), \(x_1\), \(x_2\), \(\ldots\) die größten Werthe, welche sie überhaupt haben können, nämlich \(k-1\), und zieht auf beiden Seiten die Quadratwurzel aus, so hat man
\[N\Phi(\omega)<n^{\frac{1}{2}\varphi(n)}.(k-1)^{\varphi(n)}.\]
Die Zahl \(k\) ist nach der Voraussetzung so groß zu wählen, daß
\[k^{\varphi(n)}>NF(\omega),\]
wodurch ihre untere Gränze bestimmt wird; bestimmt man außerdem die obere Gränze dadurch, daß
\[(k-1)^{\varphi(n)}<NF(\omega)\]
sein soll, so ist
\[N\Phi(\omega)<n^{\frac{1}{2}\varphi(n)}.NF(\omega)\]
und weil \(\Phi(\omega)=F(\omega)F_1(\omega)\), also \(N\Phi(\omega)=NF(\omega)NF_1(\omega)\), so ist endlich
\[NF_1(\omega)<n^{\frac{1}{2}\varphi(n)};\]
d. h. die idealen Multiplikatoren, welche mit einer gegebenen idealen complexen Zahl zusammengesetzt, wirkliche complexe Zahlen als Produkte geben, können immer so gewählt werden, daß die Normen derselben kleiner sind als \(n^{\frac{1}{2}\varphi(n)}\). Dieser Bedingung aber kann offenbaar nur eine endliche Anzahl idealer Multiplikatoren genügen; man hat daher den Satz:

\Sp{Alle idealen complexen Zahlen, deren Anzahl unendlich ist, können durch Zusammensetzung mit einer endlichen} \NFolio{K44}{40}\Sp{Anzahl idealer Multiplikatoren zu wirklichen complexen Zahlen gemacht werden.}

\Head{\SecMark{22-s10}{§ 10}§. 10.}
Auf die Multiplikatoren, welche in endlicher Anzahl ausreichen, um alle idealen complexen Zahlen zu wirklichen zu machen, wird nun die Eintheilung der idealen Zahlen in verschiedene Klassen gegründet, nämlich:

\Sp{Alle diejenigen idealen Zahlen, welche mit einem und demselben idealen Multiplikator zusammengesezt\Sic{565} wirkliche complexe Zahlen als Produkte ergeben, sollen \emph{äquivalente} ideale Zahlen genannt und einer und derselben \emph{Klasse} der ideale\Sic{566} Zahlen zugerechnet werden.}

Die wirklichen complexen Zahlen werden in diese Klassifikation mit einbegriffen, in welcher sie eine Klasse für sich ausmachen, welche die \Sp{Hauptklasse} genannt wird.

\Sp{Jeder Multiplikator, welcher eine ideale Zahl zu einer wirklichen macht, macht auch alle dieser äquivalenten idealen Zahlen zu wirklichen. Die Klassifikation der idealen Zahlen ist von der zufälligen Wahl der Multiplikatoren unabhängig.}

\noindent Sind nämlich \(F(\omega)\) und \(G(\omega)\) zwei äquivalente ideale Zahlen, so muß es einen Multiplikator \(M(\omega)\) geben, welcher beide zu wirklichen macht. Es sei nun \(M_1(\omega)\) ein anderer Multiplikator, welcher \(F(\omega)\) zu einer wirklichen complexen Zahl macht, so sind die Produkte \(F(\omega)M(\omega)\), \(G(\omega)M(\omega)\) und \(F(\omega)M\Sic{567}(\omega)\) \Sp{wirkliche} complexe Zahlen. Multiplicirt man nun das zweite und dritte dieser Produkte mit einander und dividirt durch das erste, so erhält man als Quotienten \(G(\omega)M_1(\omega)\) welches also ebenfalls eine \Sp{wirkliche} complexe Zahl ist. Jeder Multiplikator, welcher eine von zwei äquivalenten idealen Zahlen zu einer wirklichen macht, macht also ebenfalls auch die andere zu einer wirklichen.

\Sp{Zwei ideale Zahlen, welche einer und derselben dritten äquivalent sind, sind auch unter sich äquivalent.}

\noindent Denn ein bestimmter idealer Multiplikator, welcher die erste und dritte dieser idealen Zahlen zu wirklichen macht, muß auch die zweite zu einer wirklichen machen, da auch die zweite der dritten äquivalent ist.

\NFolio{K44}{41}\Sp{Äquivalente ideale Zahlen mit äquivalenten zusammengesetzt, geben äquivalente Produkte.}

Sind nämlich \(F(\omega)\) und \(G(\omega)\) zwei äquivalente ideale Zahlen, \(M(\omega)\) ihr gemeinschaftlicher Multiplikator, und auch \(F_1(\omega)\) und \(G_1(\omega)\) äquivalent und \(M_1(\omega)\) ihr gemeinschaftlicher Multiplikator, so ist offenbaar \(M(\omega)M_1(\omega)\) ein Multiplikator, welcher sowohl \(F(\omega)F_1(\omega)\) als auch \(G(\omega)G_1(\omega)\) zu wirklichen complexen Zahlen macht, weshalb diese Produkte äquivalent sind.

Fasst man diese Resultate mit dem zusammen, daß eine endliche Anzahl von Multiplikatoren hinreicht, um alle idealen Zahlen zu wirklichen zu machen, so schließt man:

\Sp{Die Klassen, in welche alle idealen Zahlen sich vertheilen, sind der Zahl nach endlich und vollkommen bestimmt, so daß jede ideale Zahl nur einer bestimmten Klasse angehört.}

Ist \(F(\omega)\) irgend eine ideale Zahl, so können die idealen Zahlen der Reihe
\[F(\omega), F(\omega)^2, F(\omega)^3, F(\omega)^4 \ldots\]
welche man in's Unendliche fortsetzen kann, nicht alle verschiedenen Klassen angehören, weil die Anzahl der Klassen nur eine endliche ist; es müssen also irgend welche verschiedene Glieder dieser Reihe äquivalent sein, d. h. \(F(\omega)^r\) äquivalent \(F(\omega)^s\), für gewisse verschiedene Werthe des \(r\) und \(s\). Ist nun \(M(\omega)\) ein Multiplikator dieser beiden äquivalenten Zahlen, so sind \(F(\omega)^r M(\omega)\) und \(F(\omega)^s M(\omega)\) beide \Sp{wirklich}, und darum ist auch der Quotient derselben, nämlich \(F(\omega)^{r-s}\) eine \Sp{wirkliche} complexe Zahl. Man hat also den wichtigen Satz:

\Sp{Jede ideale Zahl wird durch Erhebung zu einer bestimmten Potenz zu einer wirklichen.}

\noindent Hieraus folgt ferner:

\Sp{Jede ideale Zahl läßt sich als eine Wurzel aus einer wirklichen darstellen.}

Wenn \(h\) der niedrigste Exponent ist, für welchen die Potenz \(F(\omega)^h\) zu einer wirklichen complexen Zahl wird, so gehören die \(h\) Zahlen
\[1, F(\omega), F(\omega)^2, F(\omega)^3, \ldots F(\omega)^{h-1}\]
wie leicht zu übersehen ist alle verschiedenen Klassen an. Diese \(h\) Klassen können nun entweder alle vorhandenen Klassen idealer Zahlen erschöpfen, \NFolio{K44}{42}oder auch nicht. Ist das letztere der Fall, so sei \(G(\omega)\) eine ideale Zahl, welche keiner dieser \(h\) Klassen äquivalent ist, alsdann sind wie leicht zu zeigen auch folgende \(h\) ideale Zahlen
\[G(\omega), G(\omega)F(\omega), G(\omega)F(\omega)^2, \ldots G(\omega)F(\omega)^{h-1}\]
weder unter sich noch den vorigen äquivalent. Wenn diese \(2h\) Klassen nun noch nicht alle vorhandenen erschöpfen und \(H(\omega)\) eine ideale Zahl ist, welche keiner derselben äquivalent ist, so wird ebenso leicht gezeigt, daß folgende \(h\) ideale Zahlen
\[H(\omega), H(\omega)F(\omega), H(\omega)F(\omega)^2 \ldots H(\omega)F(\omega)^{h-1}\]
weder unter sich noch mit irgend einer der vorhergehenden äquivalent sein können. Fährt man so fort bis alle Klassen der idealen Zahlen erschöpft sind, so erkennt man, daß dieselben in Gruppen von je \(h\) Klassen sich ordnen lassen und man hat den Satz:

\Sp{Der Exponent der niedrigsten Potenz einer jeder\Sic{568} idealen Zahl, welche zu einer wirklichen wird, ist immer ein genauer Theil der Anzahl aller Klassen der idealen Zahlen.}

\Head{\SecMark{22-s11}{§ 11}§. 11.}
Die in dem Vorhergehenden gegebene Theorie der Zerlegung der complexen Zahlen in ihre idealen Primfaktoren will ich nun noch auf die complexen Zahlen der Kreistheilung anwenden, weil sie allgemeinere Resultate liefert als meine früheren Arbeiten in diesem Gebiete, welche sich auf den Fall beschränkten, daß der Wurzelexponent der zu Grunde gelegten Wurzel der Einheit eine Primzahl war.

Ist \(x\) eine imaginäre Wurzel der Gleichung \(x^p=1\), \(p\) eine Primzahl, \(g\) eine primitive Wurzel derselben, \(\omega\) eine primitive Wurzel der Gleichung \(\omega^n=1\), \(n\) irgend ein Divisor von \(p-1\) und setzt man
\[(\omega, x)=x+\omega x^{g}+\omega^{2}x^{g^{2}}+\ldots+\omega^{p-2}x^{g^{p-2}}\]
so hat man bekanntlich
\[\begin{gathered} (\omega, x)(\omega^{-1}, x)=\omega^{\frac{p-1}{2}}p \\ \frac{(\omega, x)(\omega^s, x)}{(\omega^{s+1}, x)}=\psi_s(\omega) \end{gathered}\]
wo \(\psi_s(\omega)\) eine nur die Wurzel \(\omega\), nicht aber \(x\) enthaltende ganze complexe Zahl ist, welche folgendermaaßen dargestellt werden kann:
\NFolio{K44}{43}\[\psi_s(\omega)=\sum \omega^{h+s \operatorname{Ind.}(g^h+1)}\]
wo das Summenzeichen auf alle Werthe des \(h=0\), \(1\), \(2\), \(\ldots\) \(p-2\) zu beziehen ist, mit Ausschluss des Werthes \(h=\frac{p-1}{2}\), und das Zeichen \(\operatorname{Ind.}\) den Index andeutet für die primitive Wurzel \(g\) und den Modul \(p\). Ferner ist:
\[\psi_s(\omega)\psi_s(\omega^{-1})=p\]
und
\[(\omega, x)^n=\omega^{\frac{p-1}{2}}p\psi_1(\omega)\psi_2(\omega)\psi_3(\omega)\ldots\psi_{n-2}(\omega).\]

Ich untersuche nun zunächst die idealen Primfaktoren der complexen Zahl \(\psi_s(\omega)\). Diese können, weil \(\psi_s(\omega)\) ein Faktor von \(p\) ist, nur ideale Primfaktoren des \(p\) sein, welches eine nicht in dem Wurzelexponenten \(n\) der Wurzel \(\omega\) enthaltene Primzahl ist. Diese Primzahl \(p\) gehört, weil \(n\) ein Divisor von \(p-1\) ist, zum Exponenten Eins, für den Modul \(n\), so daß in dem vorliegenden Falle \(t=1\) ist. Die Perioden \(\varpi_i\) werden also nur eingliedrig und sind den Wurzeln \(\omega^i\) selbst gleich, die ihnen entsprechenden Congruenzwurzeln \(u_i\) sind nur die Wurzeln der Congruenz \(u^n\equiv 1, \mo{p}\). Wird der Kürze wegen gesetzt \(\frac{p-1}{n}=m\), so ist \(u\equiv g^m\) eine primitive Wurzel dieser Congruenz, und wenn man festsetzt, daß diese der Periode \(\varpi_1\) oder was dasselbe ist der Wurzel \(\omega\) entspreche, so ist klar, daß allgemein die Congruenzwurzel \(g^{mi}\) die der Wurzel \(\omega^i\) entsprechende sein wird. Es sei nun \(f(\omega)\) ein idealer Primfaktor des \(p\), und zwar der zur Substitution \(\omega^i=g^{mi}\), gehörende, so wird der zur Substitution \(\omega^{ri}=g^{mi}\) gehörende, wo \(r\) eine relative Primzahl zu \(n\) sein soll, durch \(f(\omega^r)\) zu bezeichnen sein. Bedeutet \(\varrho\) diejenige Zahl, welche der Congruenz \(r\varrho\equiv 1, \mo{n}\), genügt, so ist die Substitution \(\omega^{ri}=g^{mi}\) gleichbedeutend mit \(\omega^i=g^{m\varrho i}\), und weil \(\omega^i-g^{m\varrho i}\) offenbaar den idealen Primfaktor \(f(\omega^r)\) enthält, so hat man die Congruenz
\[\omega^i\equiv g^{m\varrho i}, \mo{f(\omega^r)},\]
für alle Werthe \(i=1\), \(2\), \(3\), \(\ldots\) \(n\). Substituirt man nun diese Congruenzwurzeln anstatt der Wurzeln \(\omega^i\) in dem oben gegebenen Ausdrucke des \(\psi_s(\omega)\) so hat man:
\[\psi_s(\omega)\equiv\sum\nolimits_{h} g^{m\varrho(h+s \operatorname{Ind.}(g^h+1))}, \mo{f(\omega^r)},\]
und weil
\[g^{\operatorname{Ind.}(g^h+1)}\equiv g^h+1\]
für den Modul \(p\), folglich auch für den Modul \(f(\omega^r)\), so ist
\NFolio{K44}{44}\[\psi_s(\omega)\equiv\sum\nolimits_{h} g^{m\varrho h}(g^h+1)^{m\varrho s}, \mo{f(\omega^r)},\]
für \(h=0\), \(1\), \(2\), \(\ldots\) \(p-2\), wo man nicht weiter nöthig hat den Werth \(h=\frac{p-1}{2}\) auszuschließen, da das demselben zugehörende Glied dieser Summe congruent Null ist. Anstatt des Potenzexponenten \(m\varrho s\) kann nun sein kleinster positiver Rest für den Modul \(p-1\) gesetzt werden, welcher wenn \(\sigma\) den kleinsten positiven Rest von \(\varrho s\), für den Modul \(n\), bezeichnet, gleich \(m\sigma\) ist, so daß man hat
\[\psi_s(\omega)\equiv\sum\limits_{0}^{p-2}{}_{h} g^{m\varrho h}(g^h+1)^{m\sigma}, \mo{f(\omega^r)}.\]
Wird nun die Potenz von \(g^h+1\) nach dem binomischen Lehrsatze entwickelt, so ist
\[(g^h+1)^{m\sigma}=\sum\limits_{0}^{m\sigma}{}_{k} \frac{\Pi(m\sigma)}{\Pi(k)\Pi(m\sigma-k)}g^{hk},\]
wo \(\Pi(k)\) das Produkt \(1.2.3.\ldots k\) bezeichnet. Man hat daher
\[\psi_s(\omega)\equiv\sum\limits_{0}^{m\sigma}{}_{k}\sum\limits_{0}^{p-2}{}_{h} \frac{\Pi(m\sigma)}{\Pi(k)\Pi(m\sigma-k)}g^{(m\varrho+k)h}, \mo{f(\omega^r)}.\]
Summirt man nun in Beziehung auf alle Werthe des \(h\), so wird diese Summe stets congruent Null, für den Modul \(p\), also auch für den Modul \(f(\omega^r)\), mit Ausnahme des einzigen Falles, wo \(m\varrho+k\) ein Vielfaches von \(p-1\) ist. Da aber der höchste Werth des \(k\), nämlich \(m\sigma\), kleiner als \(p-1\) ist, und auch \(m\varrho<p-1\), so kann dieser Fall nur Statt haben, wenn \(m\varrho+k=p-1\) ist. Diese Bedingung kann, da \(k\leqq m\sigma\) und \(p-1=mn\) ist, auch als \(\varrho+\sigma\geqq n\) dargestellt werden. Ist diese Bedindung\Sic{569} \(\varrho+\sigma\geqq n\) nicht erfüllt, so hat man
\[\psi_s(\omega)\equiv 0, \mo{f(\omega^r)}\]
ist sie aber erfüllt, so wird für den Werth \(k=p-1-m\varrho\)
\[\sum\limits_{0}^{p-2}{}_{h} g^{(m\varrho+k)h}\equiv -1, \mo{p},\]
also
\[\psi_s(\omega)\equiv\frac{-\Pi(m\sigma)}{\Pi m(n-\varrho)\Pi m(\varrho+\sigma-n)}, \mo{f(\omega^r)},\]
welcher Binomialcoefficient nicht durch \(p\), also auch nicht durch \(f(\omega^r)\) theilbar ist. In dem Falle, daß \(\varrho+\sigma\geqq n\), ist also
\[\psi_s(\omega) \text{ nicht } \equiv 0, \mo{f(\omega^r)}.\]
Ich bezeichne nun allgemein durch \(\left|\frac{b}{a}\right|\) den kleinsten positiven Werth des \(z\), welcher der Congruenz \(az\equiv b, \mo{n}\), genügt; wodurch die Zahlen \(\varrho\) und \NFolio{K44}{45}\(\sigma\) als \(\varrho=\left|\frac{1}{r}\right|\), \(\sigma=\left|\frac{s}{r}\right|\) dargestellt werden, und die Bedingung \(\varrho+\sigma<n\) als \(\left|\frac{1}{r}\right|+\left|\frac{s}{r}\right|<n\), und bemerke, daß vermöge der Gleichung \(\psi_s(\omega)\psi_s(\omega^{-1})=p\), \(\psi_s(\omega)\) keinen idealen Primfaktor des \(p\) mehrfach enthalten kann. Demnach kann das gefundene Resultat folgendermaaßen ausgesprochen werden:

\Sp{Die complexe Zahl \(\psi_s(\omega)\) enthält alle diejenigen idealen Primfaktoren des \(p\) von der Form \(f(\omega^r)\), für welche \(r\), als relative Primzahl zu \(n\) und \(<n\), der Bedingung}
\[\left|\frac{1}{r}\right|+\left|\frac{s}{r}\right|<n\]
\Sp{genügt, und zwar jeden derselben nur einmal, ausser diesen aber keinen anderen.}

Demgemäß kann man die Zerlegung des \(\psi_s(\omega)\) in seine Primfaktoren auch so darstellen:
\[\psi_s(\omega)=E(\omega)\prod f(\omega^r),\]
wo das durch \(\prod\) angedeutete Produkt auf alle Werthe des \(r\) zu erstrecken ist, welche der Bedingung
\[\left|\frac{1}{r}\right|+\left|\frac{s}{r}\right|<n\]
genügen, und wo \(E(\omega)\) eine complexe Einheit darstellt.

Aus der gefundenen Zerlegung der complexen Zahl \(\psi_s(\omega)\) wird nun auch die Zerlegung von \((\omega, x)^n\) leicht zusammengesetzt, vermittelst der Formel
\[(\omega, x)^n=\omega^{\frac{p-1}{2}}p.\psi_1(\omega)\psi_2(\omega)\psi_3(\omega)\ldots\psi_{n-2}(\omega)\]

Die Anzahl, wie viel mal der ideale Primfaktor \(f(\omega^r)\) in diesem Produkte enthalten ist, ist nach dem Obigen gleich der Anzahl der Werthe des \(s\) aus der Reihe \(s=1\), \(2\), \(3\), \(\ldots\) \(n-2\), für welche \(\left|\frac{1}{r}\right|+\left|\frac{s}{r}\right|<n\) ist, vermehrt um eine Einheit, welche daher kommt, daß der Faktor \(p\) dieses Ausdrucks den idealen Primfaktor \(f(\omega^r)\) einmal enthält. Es ist nun \(\left|\frac{1}{r}\right|+\left|\frac{n-1}{r}\right|=n\), woraus folgt, daß alle Werthe des \(\left|\frac{s}{r}\right|\), welche kleiner sind als \(\left|\frac{n-1}{r}\right|\) der Bedingung \(\left|\frac{1}{r}\right|+\left|\frac{s}{r}\right|<n\) genügen müssen, außer diesen aber keine. Die Anzahl dieser Werthe des \(\left|\frac{s}{r}\right|\) und folglich auch die des \(s\) ist aber gleich \(\left|\frac{n-1}{r}\right|-1\), und wenn diese um eine Einheit vermehrt wird, so hat man \(\left|\frac{n-1}{r}\right|\) \NFolio{K44}{46}gleich der Anzahl wie viel mal der ideale Primfaktor \(f(\omega^r)\) in \((\omega, x)^n\) enthalten ist. Das gefundene Resultat kann nun in folgender Form dargestellt werden:
\[(\omega, x)^n=E(\omega)\prod f(\omega^r)^{\left|\frac{n-1}{r}\right|}\]
wo das Produkt auf alle ganzzahligen Werthe des \(r\) zu erstrecken ist, welche kleiner als \(n\) und relative Primzahlen zu \(n\) sind und \(E(\omega)\) eine complexe Einheit bedeutet.

Verwandelt man \(\omega\) in \(\omega^{-1}\) und setzt \(n-r\) statt \(r\), so kann man dieselbe Formel auch so darstellen:
\[(\omega^{-1}, x)^n=E(\omega^{-1})\prod f(\omega^r)^{\left|\frac{1}{r}\right|}.\]

Es kann hier auch die Aufgabe gestellt werden den Lagrangeschen Ausdruck \((\omega, x)\) selbst, und nicht nur dessen \(n\)te Potenz, welche von \(x\) unabhängig ist, in die idealen Primfaktoren zu zerlegen. Dieser Ausdruck ist nämlich eine complexe Zahl der Wurzel \(x\omega\) der Gleichung \((x\omega)^{pn}=1\) und gehört somit den in der gegenwärtigen Theorie behandelten complexen Zahlen an. Derselbe kann nur ideale Primfaktoren des \(p\) enthalten, weil \((\omega, x)(\omega^{-1}, x)=\omega^{\frac{p-1}{2}}p\) ist, \(p\) ist hier aber eine in dem Wurzelexponenten \(pn\) enthaltene Primzahl, so daß es sich also in diesem nur um die idealen Primfaktoren der besonderen Art handelt, deren Eigenschaften im \Go{or-22-s6}{§. 6}. entwickelt worden sind. Die in Beziehung auf \(x\) allein genommene Norm von \((\omega, x)\) ist, wie aus der Eigenschaft dieses Ausdruks\Sic{570}
\[(\omega, x^{g^h})=\omega^{-h}(\omega, x)\]
folgt, gleich der \((p-1)\)ten Potenz desselben, d. h.
\[N_x(\omega, x)=(\omega, x)^{p-1};\]
die oben gefundene Zerlegung des \((\omega, x)^n\) in seine idealen Primfaktoren giebt daher folgende Zerlegung der Norm
\[N_x(\omega, x)=E(\omega)^m\prod f(\omega^r)^{m\left|\frac{n-1}{r}\right|},\]
wo \(m=\left|\frac{p-1}{n}\right|\Sic{571}\). Wendet man nun auf die complexe Zahl \((\omega, x)\) den Satz an, daß eine solche complexe Zahl die idealen Primfaktoren des \(p\) für complexe Zahlen der Wurzel \(x\omega\) genau eben so oft enthält, als ihre in Beziehung auf \(x\) allein genommene Norm die entsprechenden, derselben Substitution angehörenden idealen Primfaktoren des \(p\) für complexe Zahlen der Wurzel \NFolio{K44}{47}\(\omega\) enthält, und bezeichnet durch \(f(x\omega^r)\) den idealen Primfaktor des \(p\), welcher der Substitution \(\omega^{ri}=g^{mi}\) angehört, welcher also dem idealen Primfaktor \(f(\omega^r)\), für complexe Zahlen der Wurzel \(\omega\) entspricht, so erkennt man aus der Zerlegung von \(N_x(\omega, x)\) unmittelbar, daß \((\omega, x)\) den idealen Primfaktor \(f(x\omega^r)\) genau \(m\left|\frac{n-1}{p}\Sic{572}\right|\) mal enthalten muß, und man hat folgende Zerlegung
\[(\omega, x)=E(x\omega)\prod f(x\omega^r)^{m\left|\frac{n-1}{r}\right|}\]
wo das Produktzeichen ebenfalls auf alle Werthe des \(r\) zu beziehen ist, welche kleiner als \(n\) sind und relative Primzahlen zu \(n\), und \(E(x\omega)\) eine complexe Einheit bezeichnet.

\selectlanguage{german}\frenchspacing
\UnitStart{23}{PAPER 23}{23. Anzeige einer Schrift von Reuschle (1857)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 53 (1857), p.~379}
\OurTitle{Anzeige einer Schrift des Herrn Reuschle in Stuttgart}
\NFolio{K47}{379}Den Mathematikern, welche sich mit zahlentheoretischen Untersuchungen beschäftigen wird es vielleicht erwünscht sein von einer Schrift des Herrn Professor Dr. \Name{Reuschle} in Stuttgart Nachricht zu erhalten, welche derselbe als Programm des dasigen Gymnasiums zu Michaelis 1856 hat erscheinen lassen und von welcher besondere Abdrücke durch die Antiquariats-Buchhandlung von \Name{Liesching} et Comp. in Stuttgart zu beziehen sind. Diese Schrift enthält sehr werthvolle, mit Fleiß und Sachkenntniß berechnete Tafeln zum Gebrauch für Zahlentheorie, nämlich: 1) Die Zerlegung der Zahlen \(10^n-1\) in ihre Primfaktoren für eine gewisse Anzahl von Werthen des \(n\), bis \(n=242\), für welche die Faktoren als wirkliche Primfaktoren constatirt sind. 2) Eine Anzahl ähnlicher Zerlegungen der in der Form \(a^n-1\) enthaltenen Zahlen in ihre Primfactoren, für eine Reihe von Werthen der Zahlen \(a\) und \(n\), für welche die in denselben vorkommenden Primfaktoren als solche haben constatirt werden können. 3) Eine Tafel der Zerlegung der Primzahlen \(p=6n+1\) in die Formen \(p=A^2+3B^2\) und \(4p=C^2+27M^2\), welche für die Theorie der cubischen Reste, so wie für die Kreistheilung wichtige Dienste leistet. Diese Tafel erstreckt sich für beide Formen vollständig bis \(p=5743\), sodann für die Form \(p=A^2+3B^2\) allein weiter bis 13669, und endlich für diejenigen Werthe des \(p\), für welche die Zahl 10 cubischer Rest ist, noch bis \(p=49999\). 4) Eine Tafel der Zerlegung der Primzahlen \(p=4n+1\) in die Form \(a^2+b^2\), zugleich mit der Zerlegung der Primzahlen \(p=8n+1\) in die Form \(c^2+2d^2\) bis \(p=12377\). An diese schließt sich noch die Zerlegung derjenigen Primzahlen \(p=4n+1\), für welche die Zahl 10 quadratischer Rest ist, in die Form \(a^2+b^2\), bis \(p=24917\), zugleich mit der Zerlegung derjenigen Primzahlen, für welche die Zahl 10 biquadratischer Rest ist, in die Form \(p=c^2+2d^2\), bis \(p=24889\). Der Nutzen welchen diese Zerlegungen, namentlich für die Theorie der biquadratischen Reste und auch für die Kreistheilung haben, wird den Kennern dieser Theorieen einleuchten. 5) Folgt noch eine Reihe von Tafeln, in welchen die kleinsten Exponenten berechnet sind, zu denen gegebene Zahlen gehören nach bestimmten Moduln, oder die Bestimmung der kleinsten Zahl \(e\), welche der Congruenz \(a^e\equiv 1, \mo{p}\), genügt. Der erste Theil dieser Tafel umfaßt die sechs Werthe des \(a=2\), \(3\), \(5\), \(6\), \(7\), \(10\), und als Moduln alle Primzahlen bis \(p=997\). Von da an bis \(p=4999\) erstreckt sich diese Tafel nur auf die beiden Grundzahlen \(a=2\) und \(a=10\), und endlich von da an bis zu \(p=14983\) nur auf die eine Grundzahl 10. Diese Tafeln, welche unter andern auch die Frage nach der Anzahl der Ziffern der Periode eines aus einem gewöhnlichen Bruche entstandenen Decimalbruchs beantworten, geben außerdem zu manchen interessanten, so zu sagen statistischen Bemerkungen Veranlassung, welche in der Einleitung zu den Tabellen angestellt sind.

Aus dem angegebenen Inhalte wird man ersehen, daß die ganze Arbeit im Interesse der Wissenschaft und zum wirklichen Nutzen derselben unternommen und ausgeführt ist, wofür auch noch der Antheil Bürgschaft leistet, welchen der verewigte \Name{Jacobi} an der Entstehung derselben gehabt und der Werth, welchen dieser große Mathematiker den berechneten Tafeln beigelegt hat. Herr Professor \Name{Reuschle} ist nämlich wegen dieser Arbeit mit \Name{Jacobi} in schriftlichen und mündlichen Verkehr getreten und die aus zwei Briefen von \Name{Jacobi} und zwei Briefen von Prof. \Name{Reuschle} bestehende Correspondenz über diesen Gegenstand, in welcher mehrere Fragen über Potenzreste erörtert werden, bildet einen interessanten Bestandtheil der Einleitung, welche Herr Professor \Name{Reuschle} seinen Tafeln vorangeschickt hat.

\Right{\Name{Kummer.}}
\selectlanguage{german}\frenchspacing
\UnitStart{24}{PAPER 24}{24. Fermatscher Lehrsatz, Auszug (1857)}
\Source{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} (1857), pp.~275--282}
\OurTitle{Einige Sätze über die aus den Wurzeln der Gleichung \(\alpha^{\lambda}=1\) gebildeten complexen Zahlen, für den Fall, daß die Klassenanzahl durch \(\lambda\) theilbar ist, nebst Anwendung derselben auf einen weiteren Beweis des letzten Fermatschen Lehrsatzes}
\NFolio{K45}{275}\Center{4. Mai. Sitzung der physikalisch-mathematischen Klasse.}
Hr. \Name{Kummer} las: \Sp{Einige Sätze über die aus den Wurzeln der Gleichung \(\alpha^{\lambda}=1\) gebildeten complexen Zahlen, für den Fall, daß die Klassenanzahl durch \(\lambda\) theilbar ist, nebst Anwendung derselben auf einen weiteren Beweis des letzten Fermatschen Lehrsatzes.}

\Head{\SecMark{24-h1093}{Auszug}Auszug.}
Der Beweis des Fermatschen Satzes, daß die Gleichung
\[x^{\lambda}+y^{\lambda}=z^{\lambda}\]
in ganzen Zahlen unlösbar ist, welchen ich zuerst der Königlichen Akademie unter dem 11. April 1847 mitgetheilt und später in Liouville's Journal Bd. 16, pag. \Go{or-f-K39-377}{377} sq. in meinem Mémoire sur la théorie des nombres complexes vollständig ausgeführt habe, erstreckt sich nicht auf diejenigen Werthe der Primzahl \(\lambda\), für welche die Anzahl der nichtäquivalenten Klassen aller idealen complexen Zahlen durch \(\lambda\) theilbar ist, weil für diese besonderen Werthe des \(\lambda\) diejenigen allgemeinen Eigenschaften der complexen Zahlen nicht Statt haben, auf \NFolio{K45}{276}welche er gegründet ist. Ich habe nun versucht durch Erforschung der besonderen Eigenschaften, welche die complexen Zahlen besitzen, wenn die Klassenanzahl durch \(\lambda\) theilbar ist, die Richtigkeit des Fermatschen Satzes auch für diese Werthe des Potenzexponenten \(\lambda\) zu ergründen; da diese Untersuchung jedoch in ihrer ganzen Allgemeinheit große Schwierigkeiten darbietet, welche ich bisher noch nicht vollständig habe überwinden können, so beschränke ich mich hier auf den einfachsten Fall dieser Art und beweise den Fermatschen Satz für eine neue Reihe von Werthen des \(\lambda\), welche durch drei bestimmte Voraussetzungen vollständig charakterisirt wird. Dieser Reihe gehören namentlich auch die drei Zahlen \(\lambda=37\), \(\lambda=59\) und \(\lambda=67\) an, die einzigen innerhalb des ersten Hundert, für welche die Richtigkeit des Fermatschen Satzes bisher noch zweifelhaft war.

Im Allgemeinen können die Zahlen \(\lambda\), für welche der neue Beweis des Fermatschen Satzes gegeben werden soll, als solche bezeichnet werden, für welche die Anzahl der nichtäquivalenten Klassen idealer Zahlen den Faktor \(\lambda\) \Sp{einmal} enthält, für welche also, wenn wie in meinem früheren Beweise der erste und der zweite Faktor der Klassenanzahl gesondert betrachtet werden, nach dem daselbst bewiesenen Satze: daß der zweite Faktor der Klassenanzahl nur dann durch \(\lambda\) theilbar sein kann, wenn der erste Faktor durch \(\lambda\) theilbar ist, dieser erste Faktor durch \(\lambda\) theilbar ist und nur einmal, der zweite Faktor aber durch \(\lambda\) nicht theilbar ist. Es ist alsdann nur \Sp{eine} der ersten \(\frac{\lambda-3}{2}\) Bernoullischen Zahlen durch \(\lambda\) theilbar, welche durch \(B_{\nu}\) bezeichnet werden soll. Ich beweise nun, daß die Frage: ob auch der zweite Faktor der Klassenanzahl durch \(\lambda\) theilbar ist, durch die folgende Einheit
\[E_{\nu}(\alpha)=e(\alpha)e(\alpha^{\gamma})^{\gamma^{-2\nu}}e(\alpha^{\gamma^{2}})^{\gamma^{-4\nu}}\ldots e(\alpha^{\gamma^{\mu-1}})^{\gamma^{-2(\mu-1)\nu}}\]
in welcher \(e(\alpha)\) die bekannte Kreistheilungseinheit, \(\gamma\) eine primitive Wurzel von \(\lambda\), \(\mu=\frac{\lambda-1}{2}\) und \(\nu\) diejenige Zahl ist, für welche die Bernoullische Zahl \(B_{\nu}\equiv 0, \mo{\lambda}\) ist, vollständig erledigt wird, in der Art, daß wenn \(E_{\nu}(\alpha)\) eine \(\lambda^{\text{te}}\) Potenz \NFolio{K45}{277}einer Einheit ist, der zweite Faktor der Klassenanzahl durch \(\lambda\) theilbar sein muß, aber wenn \(E_{\nu}(\alpha)\) nicht eine \(\lambda^{\text{te}}\) Potenz ist, durch \(\lambda\) nicht theilbar sein kann. Wenn nun \(E_{\nu}(\alpha)\) für irgend einen Modul einer \(\lambda^{\text{ten}}\) Potenz nicht congruent ist, so kann es auch selbst nicht eine \(\lambda^{\text{te}}\) Potenz sein; also kann alsdann der zweite Faktor der Klassenanzahl auch nicht durch \(\lambda\) theilbar sein. Die drei Voraussetzungen über die Zahlen \(\lambda\), für welche die folgenden Sätze über die complexen Zahlen und der auf dieselben zu gründende Beweis des Fermatschen Satzes gelten sollen, stelle ich nun in folgender Form auf:

Voraussetzung I. \Sp{Der erste der beiden Faktoren, aus welchen die Klassenanzahl besteht, soll den Faktor \(\lambda\) einmal und nur einmal enthalten.}

Voraussetzung II. \Sp{Es soll irgend einen Modul geben, für welchen die Einheit \(E_{\nu}(\alpha)\) einer \(\lambda^{\text{ten}}\) Potenz nicht congruent ist.}

Voraussetzung III. \Sp{Die \(\nu\lambda^{\text{te}}\) Bernoullische Zahl soll nicht congruent Null sein für den Modul \(\lambda^3\).}

Für diejenigen complexen Zahlen, welche diesen Voraussetzungen entsprechen, werden nun folgende Sätze bewiesen:

Lehrsatz 1. \Sp{Jede Einheit, welche einer nichtcomplexen ganzen Zahl congruent ist nach dem Modul \(\lambda^2\), ist eine \(\lambda^{\text{te}}\) Potenz einer anderen Einheit.}

Lehrsatz 2. \Sp{Wenn \(F(\alpha)\) eine nur die zweigliedrigen Perioden enthaltende complexe Zahl ist, also \(F(\alpha)=F(\alpha^{-1})\) und wenn}
\[\frac{d_0^{2\nu} l F(e^{v})}{dv^{2\nu}}\equiv 0, \mo{\lambda},\]
\Sp{so läßt sich die complexe Zahl \(F(\alpha)\) durch Multiplication mit einer passenden Einheit in die Form bringen, daß sie einer nichtcomplexen Zahl congruent wird nach dem Modul \(\lambda\).}

Lehrsatz 3. \Sp{Jede beliebige Einheit \(E(\alpha)\) hat die Eigenschaft daß}
\[\frac{d_0^{2\nu} l E(e^{v})}{dv^{2\nu}}\equiv 0, \mo{\lambda}.\]

Lehrsatz 4. \Sp{Wenn die \(\lambda^{\text{te}}\) Potenz einer nur die zweigliedrigen Perioden enthaltenden complexen} \NFolio{K45}{278}\Sp{Zahl eine wirkliche complexe Zahl ist, so ist diese complexe Zahl selbst eine wirkliche.}

Lehrsatz 5. \Sp{Eine jede complexe Zahl \(f(\alpha)\), deren \(\lambda^{\text{te}}\) Potenz \(f(\alpha)^{\lambda}=F(\alpha)\) eine wirkliche complexe Zahl ist, ist selbst eine wirkliche complexe Zahl wenn}
\[\frac{d_0^{\lambda-2\nu} l F(e^{v})}{dv^{\lambda-2\nu}}\equiv 0, \mo{\lambda},\]
\Sp{und sie ist eine ideale complexe Zahl, wenn dieser \((\lambda-2\nu)^{\text{te}}\) Differenzialquotient nicht congruent Null ist nach dem Modul \(\lambda\).}

Ich bemerke, daß die Lehrsätze 2, 3, 4 und 5 auch unabhängig von der Voraussetzung III gültig sind, der Lehrsatz 2 sogar unabhängig von den beiden Voraussetzungen II und III. Der Beweis des ersten Lehrsatzes wird durch Anwendung der Methode der logarithmischen Entwickelungen der complexen Zahlen in Beziehung auf den Modul \(\lambda\), oder eine Potenz von \(\lambda\) geleistet, welche ich im \Go{or-17-s4}{§. 4}. meiner Abhandlung über die Ergänzungssätze zu den allgemeinen Reciprocitätsgesetzten\Sic{573} in Crelle's Journal Bd. 44 pag. \Go{or-f-K40-130}{130} sq. vollständig behandelt habe. Aus derselben Quelle fließen auch die Lehrsätze 2 und 3. Der Lehrsatz 4 ist, wie leicht zu sehen, in dem allgemeineren Lehrsatz 5 eigentlich mit enthalten, so daß er als Zusatz aus diesem gefolgert werden kann. Der Beweis dieses letzten Satzes aber liegt ziemlich tief, weil zu demselben außer der genannten Methode der Entwickelung der complexen Zahlen noch die formale Darstellung eines vollständigen Systems aller nichtäquivalenten idealen Zahlen nöthig ist, so wie auch die Ergänzungssätze zu den allgemeinen Reciprocitätsgesetzen, welche sich auf die Einheiten beziehen. Diese letzteren, welche ich in der erwähnten Abhandlung gegeben habe, müssen insofern sie dort nur für diejenigen \(\lambda^{\text{ten}}\) Potenzen giltig entwickelt worden sind, für welche die Klassenanzahl der zugehörigen complexen Zahlen durch \(\lambda\) nicht theilbar ist, so modificirt werden, daß sie für den vorliegenden Fall gelten.

Der Beweis des Fermatschen Satzes für diejenigen Potenzexponenten \(\lambda\), welche den drei aufgestellten Voraussetzungen entsprechen, beginnt nun mit dem Falle, daß in der Gleichung
\NFolio{K45}{279}\[x^{\lambda}+y^{\lambda}=z^{\lambda}\]
keine der drei Zahlen \(x\), \(y\), \(z\) durch \(\lambda\) theilbar ist. Ich zeige, daß wenn überhaupt in diesem Falle die Gleichung durch ganze Zahlen lösbar sein soll, nothwendig die \(\frac{\lambda-3}{2}\)te und auch die \(\frac{\lambda-5}{2}\)te Bernoullische Zahl congruent Null sein muß nach dem Modul \(\lambda\), daß also dieser Fall hier, wo vermöge der Voraussetzung I nur \Sp{eine} der ersten \(\frac{\lambda-3}{2}\) Bernoullischen Zahlen congruent Null ist, nicht Statt haben kann.

Um nun die Unmöglichkeit dieser Fermatschen Gleichung auch für den Fall zu beweisen, wo eine der drei Zahlen \(x\), \(y\), \(z\) durch \(\lambda\) theilbar ist, lege ich die allgemeinere Gleichung
\[\EqKey{or-eq-1107-1}U^{\lambda}+V^{\lambda}=E(\alpha)(2-\alpha-\alpha^{-1})^{m\lambda}W^{\lambda} \tag{1.}\]
zu Grunde, in welcher \(U\), \(V\) und \(W\) complexe Zahlen sein können, jedoch nur solche, welche aus den zweigliedrigen Perioden \(\alpha+\alpha^{-1}\), \(\alpha^{\gamma}+\alpha^{-\gamma}\), \(\ldots\) gebildet sind, welche also unverändert bleiben, wenn \(\alpha\) in \(\alpha^{-1}\) verwandelt wird, in welcher ferner \(E(\alpha)\) eine beliebige complexe Einheit bezeichnet und \((2-\alpha-\alpha^{-1})^{m\lambda}\), worin \(m\) größer als Eins sein soll, die Stelle einer Potenz von \(\lambda\) vertritt. Die Unmöglichkeit dieser Gleichung zieht die der Gleichung
\[x^{\lambda}+y^{\lambda}=\lambda^{k\lambda}z^{\lambda}\]
nach sich, weil diese nur ein specieller Fall von jener ist.

Aus der gegebenen Gleichung \Go{or-eq-1107-1}{(1.)} folgen nach bekannten Principien die beiden Gleichungen
\[\EqKey{or-eq-1108-2}U+\alpha^{r}V=\varepsilon_{r}(\alpha)(1-\alpha^{r})\Theta_{r}(\alpha)^{\lambda}, \tag{2.}\]
\[\EqKey{or-eq-1108-3}U+V=\varepsilon(\alpha)(2-\alpha-\alpha^{-1})^{m\lambda-\mu}T(\alpha)^{\lambda}, \tag{3.}\]
und es wird hier durch Anwendung der Lehrsätze 4 und 5 bewiesen, daß \(\Theta_{r}(\alpha)\) und \(T(\alpha)\), deren \(\lambda^{\text{te}}\) Potenzen wirkliche complexe Zahlen sind, auch selbst wirkliche complexe Zahlen sein müssen. Verwandelt man nun in der Gleichung \Go{or-eq-1108-2}{(2.)} \(\alpha\) in \(\alpha^{-1}\) und eliminirt aus dieser und den beiden unveränderten Gleichungen \Go{or-eq-1108-2}{(2.)} und \Go{or-eq-1108-3}{(3.)} die complexen Zahlen \(U\) und \(V\), so erhält man nach einigen leichten Reductionen:
\NFolio{K45}{280}\[\Theta_{r}(\alpha)^{\lambda}-\Theta_{r}(\alpha^{-1})^{\lambda}=E_{r}(\alpha)(1-\alpha)^{(2m-1)\lambda}T(\alpha)^{\lambda}. \tag{4.}\]
Aus dieser erhält man wieder auf bekannte Weise die Gleichungen:
\[\Theta_{r}(\alpha)-\alpha\Theta_{r}(\alpha^{-1})=\mathfrak{E}_{1}(\alpha)(1-\alpha)P(\alpha)^{\lambda} \tag{5.}\]
\[\Theta_{r}(\alpha)-\Theta_{r}(\alpha^{-1})=\mathfrak{E}(\alpha)(1-\alpha)^{2(m-1)\lambda+1}Q(\alpha)^{\lambda} \tag{6.}\]
und hieraus, weil \(m>1\) ist und darum die \((2(m-1)\lambda+1)^{\text{te}}\) Potenz von \(1-\alpha\) den Faktor \(\lambda\) sogar mehrmals enthält, folgt leicht die Congruenz:
\[\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1})\equiv\mathfrak{E}_{1}(\alpha)\mathfrak{E}_{1}(\alpha^{-1})(P(\alpha)P(\alpha^{-1}))^{\lambda}, \mo{\lambda}.\]

Der Lehrsatz 4 zeigt nun unmittelbar, daß \(P(\alpha)P(\alpha^{-1})\) eine \Sp{wirkliche} complexe Zahl ist und diesem zufolge ergiebt der Lehrsatz 3, daß
\[\frac{d_0^{2\nu} l(\Theta_{r}(e^{v})\Theta_{r}(e^{-v}))}{d_{v}^{2\nu}}\Sic{574}\equiv 0, \mo{\lambda}\]
ist, woraus weiter vermöge des Lehrsatzes 2 folgt, daß \(\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1})\) durch Multiplication mit einer passenden Einheit so verändert werden kann, daß es einer nichtcomplexen Zahl congruent wird für den Modul \(\lambda\).

Nachdem diese für die folgenden Schlüsse wichtige Eigenschaft der complexen Zahl \(\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1})\) festgestellt ist, kehre ich zu den Gleichungen \Go{or-eq-1108-2}{(2.)} und \Go{or-eq-1108-3}{(3.)} zurück, aus welchen, wenn man noch diejenige Gleichung hinzunimmt, welche durch die Verwandlung der beliebigen Zahl \(r\) in eine andere Zahl \(s\), so wie diejenigen Gleichungen, welche durch Verwandlung des \(\alpha\) in \(\alpha^{-1}\) erhalten werden, ohne Schwierigkeit folgende Gleichung erhalten wird:
\[\EqKey{or-eq-1110-7}\begin{gathered} \varepsilon_{r}(\alpha)\varepsilon_{r}(\alpha^{-1})(\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1}))^{\lambda}-\varepsilon_{s}(\alpha)\varepsilon_{s}(\alpha^{-1})(\Theta_{s}(\alpha)\Theta_{s}(\alpha^{-1}))^{\lambda}= \\ \frac{\varepsilon(\alpha)^{2}(2-\alpha-\alpha^{-1})^{(2m-1)\lambda+1}(\alpha^{r}+\alpha^{-r}-\alpha^{s}-\alpha^{s})T(\alpha)^{2\lambda}}{(2-\alpha^{r}-\alpha^{-r})(2-\alpha^{s}-\alpha^{-s})}\Sic{575} \end{gathered} \tag{7.}\]

Es sei nun \(A_{r}(\alpha)\) eine Einheit, welche bewirkt, daß \(A_{r}(\alpha)\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1})\) einer nichtcomplexen Zahl congruent ist nach dem Modul \(\lambda\) und ebenso sei \(A_{s}(\alpha)\) eine Einheit, welche dasselbe für die complexe Zahl \(\Theta_{s}(\alpha)\Theta_{s}(\alpha^{-1})\) bewirkt und es sei
\NFolio{K45}{281}\[\begin{gathered} A_{r}(\alpha)\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1})=T_{r}(\alpha), \\ A_{s}(\alpha)\Theta_{s}(\alpha)\Theta_{s}(\alpha^{-1})=T_{s}(\alpha), \end{gathered}\]
so wird durch Einführung dieser complexen Zahlen \(T_{r}(\alpha)\) und \(T_{s}(\alpha)\) die Gleichung \Go{or-eq-1110-7}{(7.)} leicht in folgende Form verwandelt:
\[\EqKey{or-eq-1111-8}T_{r}(\alpha)^{\lambda}+\mathfrak{E}_{s}(\alpha)T_{s}(\alpha)^{\lambda}=E_{1}(\alpha)(2-\alpha-\alpha^{-1})^{(2m-1)\lambda}T(\alpha)^{2\lambda}. \tag{8.}\]

Weil nun \(T_{r}(\alpha)\) und \(T_{s}(\alpha)\) nichtcomplexen ganzen Zahlen congruent sind für den Modul \(\lambda\), so schließt man leicht, daß die \(\lambda^{\text{ten}}\) Potenzen derselben \(T_{r}(\alpha)^{\lambda}\) und \(T_{s}(\alpha)^{\lambda}\) nichtcomplexen Zahlen congruent sind für den Modul \(\lambda^2\) und da außerdem die rechte Seite der Gleichung \Go{or-eq-1111-8}{(8.)} durch \(\lambda^2\) theilbar ist, daß die Einheit \(\mathfrak{E}_{s}(\alpha)\) einer nichtcomplexen Zahl congruent ist für den Modul \(\lambda^2\). Diese Einheit ist also nach dem Lehrsatze 1 eine \(\lambda^{\text{te}}\) Potenz einer Einheit. Man kann daher setzen
\[\mathfrak{E}_{r}\Sic{576}(\alpha)T_{s}(\alpha)^{\lambda}=V_{1}^{\lambda}\]
und wenn man außerdem setzt
\[T_{r}(\alpha)=U_{1}, T(\alpha)^{2}=W_{1}\]
so hat man endlich
\[U_{1}^{\lambda}+V_{1}^{\lambda}=E_{1}(\alpha)(2-\alpha-\alpha^{-1})^{(2m-1)\lambda}W_{1}^{\lambda} \tag{9.}\]
eine Gleichung genau von derselben Form als die vorgegebene Gleichung \Go{or-eq-1107-1}{(1)}. Es ist klar, daß durch wiederholte Anwendung derselben Methode aus dieser Gleichung eine dritte Gleichung derselben Form erhalten werden muß, aus dieser sodann eine vierte, fünfte und so fort ins Unendliche. Daß eine unendliche Reihe solcher Gleichungen eine unendliche Reihe absoluter ganzer Zahlen ergeben müßte, in welcher von einer endlichen Zahl anfangend jede folgende nothwendig kleiner wäre als die vorhergehende, wird hier durch die Betrachtung der Anzahl aller verschiedener idealer Primfaktoren gezeigt, welche die complexen Zahlen \(W\), \(W_{1}\), \(W_{2}\), \(\ldots\) enthalten, indem bewiesen wird, daß jede folgende complexe Zahl dieser Reihe nothwendig weniger verschiedene ideale Primfaktoren enthalten muß, als die vorhergehende.

Nachdem so die Richtigkeit des letzten Fermatschen Lehrsatzes für alle diejenigen Potenzen bewiesen ist, deren Exponenten den obigen drei Voraussetzungen entsprechen, untersuche ich in dieser Beziehung die drei Zahlen \(\lambda=37\), \(\lambda=59\) \NFolio{K45}{282}und \(\lambda=67\), die einzigen innerhalb des ersten Hundert für welche die Klassenanzahl durch \(\lambda\) theilbar ist und zeige durch genaue specielle Berechnung, deren numerische Resultate ich angebe, daß diese drei Zahlen den obigen drei Voraussetzungen vollständig genügen.

\selectlanguage{german}\frenchspacing
\UnitStart{25}{PAPER 25}{25. Fermatscher Lehrsatz (1858)}
\Source{\emph{Abhandlungen der Königlichen Akademie der Wissenschaften zu Berlin} 1857 (printed 1858), pp.~41--74}
\PaperTitle{Einige Sätze über die aus den Wurzeln der Gleichung \(\alpha^{\lambda}=1\) gebildeten complexen Zahlen, für den Fall daß die Klassenanzahl durch \(\lambda\) theilbar ist, nebst Anwendung derselben auf einen weiteren Beweis des letzten Fermatschen Lehrsatzes.}
\NFolio{K48}{41}\Center{Von H\(^{\text{rn.}}\) KUMMER.}
\Center{[Gelesen in der Akademie der Wissenschaften am 4. Mai 1857].}
\noindent In der Theorie der aus \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildeten complexen Zahlen, wo \(\lambda\) Primzahl ist, sind, wenn man auf die etwas tiefer liegenden Untersuchungen eingeht, die beiden Fälle wesentlich zu unterscheiden, erstens wo die Anzahl der nicht äquivalenten Klassen der idealen Zahlen durch \(\lambda\) nicht theilbar ist, und zweitens wo diese Klassenzahl durch \(\lambda\) theilbar ist, welche beiden Fälle, wie ich früher gezeigt habe sich auch so unterscheiden lassen: erstens wenn keine der ersten \(\frac{\lambda-3}{2}\) Bernoullischen Zahlen durch \(\lambda\) theilbar ist, und zweitens wenn unter diesen ersten \(\frac{\lambda-3}{2}\) Bernoullischen Zahlen durch \(\lambda\) theilbare vorkommen. Der erste Fall ist der einfachere und leichter zu behandelnde, weil für denselben gewisse einfache, wichtige Sätze bestehen, welche allemal dann Ausnahmen erleiden oder ganz verloren gehen, wenn \(\lambda\) eine Primzahl ist, welche dem zweiten Falle angehört. Aus diesem Grunde erstreckt sich auch mein Beweis des Fermatschen Satzes: daß die Summe zweier \(\lambda^{\text{ten}}\) Potenzen nicht einer \(\lambda^{\text{ten}}\) Potenz gleich sein kann, nur auf diejenigen Primzahlen \(\lambda\), welche dem ersten Falle angehören, wo keine der ersten \(\frac{\lambda-3}{2}\) Bernoullischen Zahlen durch \(\lambda\) theilbar ist. Durch eine genauere Erforschung der besonderen Eigenschaften, welche die complexen Zahlen besitzen, wenn \(\lambda\) dem zweiten Falle angehört, habe ich seitdem gesucht die Mittel zu erhalten, um die Richtigkeit dieses Fermatschen Satzes auch für diejenigen Fälle zu ergründen, auf welche der genannte Beweis sich nicht erstreckt, und wenn gleich ich auf diesem Wege einen vollkommenen, alle Fälle erschöpfenden Beweis noch nicht gefunden habe, so ist es mir doch \NFolio{K48}{42}gelungen den Fermatschen Satz auch für eine ganze Reihe solcher Potenzexponenten \(\lambda\) zu beweisen, welche diesem zweiten Falle angehören, in welcher Reihe namentlich auch die drei Zahlen \(\lambda=37\), \(\lambda=59\) und \(\lambda=67\) enthalten sind, die einzigen innerhalb des ersten Hundert, für welche die Richtigkeit dieses Satzes bisher noch zweifelhaft war. Ich werde nun zunächst die zu diesem Behufe nöthigen neuen Sätze aus der Theorie der complexen Zahlen entwickeln und dieselben sodann auf den Fermatschen Lehrsatz anwenden.

\Head{\SecMark{25-s1}{§ 1}§. 1.}
In dem Ausdrucke der Anzahl aller nichtäquivalenten Klassen der aus den Wurzeln der Gleichung \(\alpha^{\lambda}=1\) gebildeten complexen Zahlen, wie ich denselben in Crelle's Journal Bd. 40 pag. \Go{or-f-K34-110}{110} und \Go{or-f-K35-117}{117}, und in Liouville's Journal Bd. 16, pag. \Go{or-f-K39-471}{471} gegeben habe, nämlich
\[H=\frac{P}{(2\lambda)^{\mu-1}}\cdot\frac{D}{\Delta},\]
sind die beiden durch den Punkt geschiedenen Faktoren, welche ich als den ersten und den zweiten Faktor der Klassenzahl bezeichne, für sich ganze Zahlen und haben beide sehr verschiedene Eigenschaften, weshalb es hier, so wie in den meisten die Klassenanzahl betreffenden Untersuchungen nöthig ist diese beiden Faktoren derselben gesondert zu betrachten. Die hier folgende Untersuchung soll nun hauptsächlich nur diejenige Gattung der complexen Zahlen betreffen, für welche die Klassenanzahl durch \(\lambda\) theilbar ist, und auch von diesen nur die einfachste Art, welche durch zwei über dieselben zu machende Voraussetzungen charakterisirt wird, die ich jetzt angeben und näher erörtern will.

Erstens soll in dem Folgenden überall angenommen werden, \Sp{daß der erste der beiden Faktoren der Klassenanzahl den Faktor \(\lambda\) einmal und auch nur einmal enthält.}

Aus dieser Annahme folgt zunächst, daß eine der ersten Bernoullischen Zahlen durch \(\lambda\) theilbar sein muß und auch nur eine; denn der erste Faktor der Klassenanzahl muß, wie aus meiner Untersuchung der Theilbarkeit der Klassenanzahl durch \(\lambda\), (Liouville's Journal Bd. 16, pag. \Go{or-f-K39-473}{473} sq.) unmittelbar folgt, den Faktor \(\lambda\) mindestens so viel mal enthalten, als wie viele der ersten \(\frac{\lambda-3}{2}\) Bernoullischen Zahlen durch \(\lambda\) theilbar sind. Es soll \NFolio{K48}{43}daher die \(\nu^{\text{te}}\) Bernoullische Zahl, welche ich durch \(B_{\nu}\) bezeichne, als die eine durch \(\lambda\) theilbare angenommen werden.

In der erwähnten Untersuchung habe ich ferner gezeigt, daß wenn der zweite Faktor der Klassenanzahl durch \(\lambda\) theilbar sein soll, nothwendig eine Einheit \(\varepsilon(\alpha)\) existiren muß von der Art, daß
\[\varepsilon(\alpha)^{h\lambda}=e(\alpha)^{r_1}\cdot e(\alpha^{\gamma})^{r_2}e(\alpha^{\gamma^2})^{r_3}\ldots e(\alpha^{\gamma^{\mu-2}})^{r_{\mu-1}},\]
wo \(e(\alpha)\) die bekannte Kreistheilungseinheit ist, \(\mu=\frac{\lambda-1}{2}\) und \(\gamma\) eine primitive Wurzel der Primzahl \(\lambda\) (m. s. Liouv. Jour. Bd. 16, pag. \Go{or-f-K39-480}{480}) in welcher Gleichung die Zahlen \(r_1\), \(r_2\), \(\ldots\) \(r_{\mu-1}\) nicht alle durch \(\lambda\) theilbar sein dürfen, aber dem Systeme der Congruenzen
\[r_1+\gamma^{2n}r_2+\gamma^{4n}r_3+\ldots+\gamma^{2(\mu-2)n}r_{\mu-1}\equiv 0, \mo{\lambda},\]
für alle diejenigen Werthe des \(n\) aus der Reihe der Zahlen \(1\), \(2\), \(3\), \(\ldots\) \(\mu-1\) genügen müssen, für welche die \(n^{\text{te}}\) Bernoullische Zahl \(B_n\) durch \(\lambda\) nicht theilbar ist. Im gegenwärtigen Falle also, wo nur die eine Bernoullische Zahl \(B_{\nu}\) durch \(\lambda\) theilbar ist, muß diese Congruenz Statt haben für alle Werthe \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\) mit Ausschluß des Werthes \(n=\nu\), so daß man zur Bestimmung der \(\mu-1\) Zahlen \(r_1\), \(r_2\), \(\ldots\) \(r_{\mu-1}\) nur \(\mu-2\) Congruenzen hat. Setzt man nun
\[r_1+\gamma^{2\nu}r_2+\gamma^{4\nu}r_3+\ldots+\gamma^{2(\mu-2)\nu}r_{\mu-1}\equiv\mu m, \mo{\lambda},\]
nimmt diese Congruenz zu jenen \(\mu-2\) Congruenzen hinzu und löst dieses System von \(\mu=1\Sic{577}\) Congruenzen und eben so vielen Unbekannten auf, welches sehr einfach dadurch geleistet wird, daß man dieselben für \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\) der Reihe nach mit \(\gamma^{-2k}\), \(\gamma^{-4k}\), \(\gamma^{-6k}\) \(\ldots\) \(\gamma^{-2(\mu-1)k}\) multiplicirt und addirt, so findet man
\[r_k\Sic{578}\equiv m\gamma^{-2k\nu}-m\gamma^{2\nu}, \mo{\lambda},\]
oder wenn durch Hinzufügung eines Vielfachen von \(\lambda\) aus dieser Congruenz eine Gleichung gemacht wird:
\[r_k\Sic{579}=m\gamma^{-2k\nu}-m\gamma^{2\nu}+\lambda s_k\Sic{580}.\]
Setzt man die durch diese Gleichung bestimmten Werthe der Exponenten in den obigen Ausdruck des \(\varepsilon(\alpha)^{h\lambda}\) ein, so erhält man vermittelst der Gleichung \(Ne(\alpha)=1\).
\NFolio{K48}{44}\[\varepsilon(\alpha)^{h\lambda}=\left(e(\alpha)e(\alpha^{\gamma})^{\gamma^{-2\nu}}e(\alpha^{\gamma^2})^{\gamma^{-4\nu}}\ldots e(\alpha^{\gamma^{\mu-1}})^{\gamma^{-2(\mu-1)\nu}}\right)^{m}U(\alpha)^{\lambda},\]
wo der Kürze wegen
\[e(\alpha)^{s_1}\cdot e(\alpha^{\gamma})^{s_2}\ldots e(\alpha^{\gamma^{\mu-2}})^{s_{\mu-1}}=U(\alpha)\]
gesetzt ist. Die in den Klammern stehende Einheit ist eine von denjenigen, welche ich in meiner Abhandlung über die Ergänzungssätze zu den allgemeinen Reciprocitätsgesetzen, Crelles Journal Bd. 44, vielfach angewendet habe, ich bezeichne dieselbe daher mit dem dort gewählten Zeichen, indem ich allgemein für jeden Werth das\Sic{581} \(n\) setze
\[E_n(\alpha)=e(\alpha)e(\alpha^{\gamma})^{\gamma^{-2n}}e(\alpha^{\gamma^2})^{\gamma^{-4n}}\ldots e(\alpha^{\gamma^{\mu-1}})^{\gamma^{-2(\mu-1)n}}\]
In der Gleichung
\[\varepsilon(\alpha)^{h\lambda}=E_{\nu}(\alpha)^{m}U(\alpha)^{\lambda}\]
darf \(m\) nicht durch \(\lambda\) theilbar sein, weil sonst alle Exponenten \(r_1\), \(r_2\), \(\ldots\) \(r_{\mu-1}\) durch \(\lambda\) theilbar sein würden, es läßt sich deshalb immer eine Zahl \(c\) bestimmen von der Art daß \(mc\equiv 1, \mo{\lambda}\), ist, oder \(mc=1+d\lambda\). Erhebt man also zur \(c^{\text{ten}}\) Potenz, nimmt \(mc=1+d\lambda\), dividirt durch \(E_{\nu}(\alpha)^{d\lambda}U(\alpha)^{\lambda}\) und setzt der Einfachheit wegen
\[\frac{\varepsilon(\alpha)^{h}}{E_{\nu}(\alpha)^{d}U(\alpha)}=\mathfrak{E}(\alpha)\]
so hat man endlich
\[E_{\nu}(\alpha)=\mathfrak{E}(\alpha)^{\lambda}.\]
Dieses Resultat wird in Form eines Satzes folgendermaßen ausgesprochen:

\Sp{Wenn die Bernoullische Zahl \(B_{\nu}\equiv 0, \mo{\lambda}\), ist, so kann der zweite Faktor \(\frac{\Delta}{D}\Sic{582}\) der Klassenanzahl nur dann durch \(\lambda\) theilbar sein, wenn die Einheit \(E_{\nu}(\alpha)\) eine \(\lambda^{\text{te}}\) Potenz einer Einheit ist.}

Dieser Satz gilt auch umgekehrt, nämlich wenn \(E_{\nu}(\alpha)\) eine \(\lambda^{\text{te}}\) Potenz einer Einheit ist, so ist der zweite Faktor der Klassenanzahl nothwendig durch \(\lambda\) theilbar, wie sich ohne Schwierigkeit zeigen läßt, er wird aber in dem Folgenden nur in so weit Anwendung finden, als er hier bewiesen ist.

Zu der ersten oben aufgestellten allgemeinen Voraussetzung über die complexen Zahlen, welche hier behandelt werden sollen, will ich nun noch eine zweite hinzufügen, welche im wesentlichen darauf hinausläuft, daß \(E_{\nu}(\alpha)\) \NFolio{K48}{45}nicht eine \(\lambda^{\text{te}}\) Potenz und mithin der zweite Faktor der Klassenanzahl nicht durch \(\lambda\) theilbar sein soll, welche ich aber in folgender anderer Form gebe:

\Sp{Es soll zweitens in dem Folgenden überall angenommen werden, daß es irgend eine complexe ideale Zahl giebt, in Beziehung auf welche als Modul die Einheit \(E_{\nu}(\alpha)\) nicht \(\lambda^{\text{ter}}\) Potenzrest, d. h. einer \(\lambda^{\text{ten}}\) Potenz nicht congruent ist.}

Es ist klar, daß diese Voraussetzung die mit in sich begreift, daß \(E_{\nu}(\alpha)\) einer \(\lambda^{\text{ten}}\) Potenz nicht gleich sei und also auch, daß der zweite Faktor der Klassenanzahl durch \(\lambda\) nicht theilbar sei.

\Head{\SecMark{25-s2}{§ 2}§. 2.}
Weil nach der ersten Voraussetzung die \(\nu^{\text{te}}\) Bernoullische Zahl durch \(\lambda\) theilbar ist, so findet einer der Hauptsätze, auf welchen mein früherer Beweis des Fermatschen Satzes beruht, nämlich daß jede Einheit, welche für den Modul \(\lambda\) einer nichtcomplexen Zahl congruent ist, eine \(\lambda^{\text{te}}\) Potenz einer Einheit sein muß, hier nicht mehr Statt. Um nun einen entsprechenden Satz an die Stelle desselben zu setzen untersuche ich für den gegenwärtigen Fall die Einheiten welche in Beziehung auf den Modul \(\lambda^2\) nichtcomplexen ganzen Zahlen congruent sind. Zu diesem Zwecke bediene ich mich der logarithmischen Entwickelungen der complexen Zahlen in Beziehung auf den Modul \(\lambda\), oder eine Potenz von \(\lambda\), deren Theorie ich in der schon oben erwähnten Abhandlung (Crelles Journal Bd. 44, \Go{or-17-s4}{§. 4}.) vollständig entwickelt habe.

Wenn \(E(\alpha)\) irgend eine Einheit ist, so läßt sich eine bestimmte Potenz derselben durch das unabhängige System der conjugirten Kreistheilungseinheiten ausdrücken, und man hat
\[E(\alpha)^{t}=\pm\alpha^{s}e(\alpha)^{m}e(\alpha^{\gamma})^{m_1}e(\alpha^{\gamma^2})^{m_2}\ldots e(\alpha^{\gamma^{\mu-1}})^{m^{\mu-1}}\Sic{583}\]
wo \(s\), \(m\), \(m_1\), \(\ldots\) \(m_{\mu-1}\) und \(t\) ganze Zahlen sind, und letztere als der kleinste Exponent der Potenz zu welcher eine Einheit erhoben werden muß, um durch ganze Potenzen der Kreistheilungseinheiten darstellbar zu sein, nothwendig ein Divisor des zweiten Faktors der Klassenanzahl ist, mithin in der gegenwärtigen Untersuchung nicht theilbar durch \(\lambda\). Wenn nun \(E(\alpha)\equiv c, \mo{\lambda^2}\), sein soll, so muß, wie leicht zu erkennen ist, wenn \(\alpha\) in \(\alpha^{-1}\) verwandelt wird, \(\alpha^{s}=1\) sein, also
\NFolio{K48}{46}\[E(\alpha)^{t}=\pm e(\alpha)^{m}e(\alpha^{\gamma})^{m_1}e(\alpha^{\gamma^2})^{m_2}\ldots e(\alpha^{\gamma^{\mu-1}})^{m_{\mu-1}}\]
Nimmt man nun die Logarithmen in Beziehung auf \(\lambda^2\), so hat man, weil \(E(\alpha)\equiv c, \mo{\lambda^2}\) sein soll:
\[l\left(\frac{E(\alpha)}{E(1)}\right)\equiv 0, \mo{\lambda^2};\]
also
\[ml\left(\frac{e(\alpha)}{e(1)}\right)+m_1 l\left(\frac{e(\alpha^{\nu})}{e(1)}\Sic{584}\right)+\ldots+m_{\mu-1}l\left(\frac{e(\alpha^{\gamma^{\mu-1}})}{e(1)}\right)\equiv 0, \mo{\lambda^2}.\]
Setzt man nun in der allgemeinen Formel für die logarithmischen Entwickelungen, welche ich pag. \Go{or-f-K40-134}{134} der erwähnten Abhandlung in Crelle's Journal Bd. 44 gegeben habe, \(\varphi(\alpha)=e(\alpha^{\gamma^h})\), \(n=1\) und bemerkt, daß wegen der Eigenschaft der Kreistheilungseinheiten, nach welcher \(e(\alpha)=e(\alpha^{-1})\) ist, sämtliche Differenzialquotienten von \(le(e^{v})\) mit ungradem Index, wenn in denselben \(v=0\) gesetzt wird gleich Null werden, so hat man bei Anwendung des Summenzeichens
\[(\lambda-1)l\left(\frac{e(\alpha^{\gamma^h})}{e(1)}\right)\equiv -l(e(1)^{\lambda-1})+\sum\limits_{1}^{\mu-1}{}_{n}\gamma^{2hn\lambda}\frac{d_0^{2n\lambda} l e(e^{v})}{dv^{2n\lambda}}X_{2n}(\alpha), \mo{\lambda^2}.\]
Multiplicirt man nun mit \(m_h\), und nimmt die Summe für \(h=0\), \(1\), \(2\), \(\ldots\) \(\mu-1\), so hat man, wenn der Kürze wegen
\[\sum\limits_{0}^{\mu-1}{}_{h} m_h\gamma^{2hn\lambda}=m+m_1\gamma^{2n\lambda}+m_2\gamma^{4n\lambda}+\ldots+m_{\mu-1}\gamma^{2(\mu-1)n\lambda}=M_n\]
gesetzt wird:
\[0\equiv -M_0 l(e(1)^{\lambda-1})+\sum\limits_{1}^{\mu-1}{}_{n} M_n\frac{d_0^{2n\lambda} l e(e^{v})}{dv^{2n\lambda}}X_{2n}(\alpha), \mo{\lambda^2}.\]
Es müssen nun die Coefficienten aller mit \(X_2(\alpha)\), \(X_4(\alpha)\) \(\ldots\) \(X_{2\mu-2}(\alpha)\) multiplicirten Glieder einzeln congruent Null sein, nach dem Modul \(\lambda^2\), und man hat allgemein für jeden Werth des \(n=1\), \(2\), \(3\) \(\ldots\) \((\mu-1)\):
\[M_n\frac{d_0^{2n\lambda} l e(e^{v})}{dv^{2n\lambda}}\equiv 0, \mo{\lambda^2}.\]
Aus der Entwickelung von \(le(e^{v})\) nach Potenzen der Variabeln \(v\), welche ich Crelles Journal Bd. 44, pag. \Go{or-f-K40-139}{139} gegeben habe, nämlich
\[le(e^{v})=l(\gamma)+\frac{(\gamma^2-1)B_1}{1.2.2.}v^2-\frac{(\gamma^4-1)B_2}{1.2.3.4.4.}v^4+\ldots\]
folgt nun
\NFolio{K48}{47}\[\begin{gathered} \frac{d_0^{2n\lambda} l e(e^{v})}{dv^{2n\lambda}}=\frac{(-1)^{n+1}(\gamma^{2n\lambda}-1)B_{n\lambda}}{2n\lambda}, \\ \frac{d_0^{2n} l e(e^{v})}{dv^{2n}}=\frac{(-1)^{n+1}(\gamma^{2n}-1)B_n}{2n}, \end{gathered}\]
und weil ganz allgemein, für jede wirkliche nicht durch \(1-\alpha\) theilbare complexe Zahl \(\varphi(\alpha)\) die Congruenz
\[\frac{d_0^{k\lambda} l\varphi(e^{v})}{dv^{k\lambda}}\equiv\frac{d_0^{k} l\varphi(e^{v})}{dv^{k}}, \mo{\lambda},\]
Statt hat, welche Congruenz aus der Vergleichung der logarithmischen Entwickelung von \(l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)\) nach dem Modul \(\lambda\) mit der nach dem Modul \(\lambda^2\) unmittelbar folgt, so erkennt man, daß der Differenzialquotient
\[\frac{d_0^{2n\lambda} l e(e^{v})}{dv^{2n\lambda}}\]
nur dann durch \(\lambda\) theilbar sein kann und auch wirklich durch \(\lambda\) theilbar ist, wenn \(B_n\equiv 0, \mo{\lambda}\), ist, also hier nur für den einen Werth \(n=\nu\). Dieser Faktor kann also aus der obigen Congruenz für alle Werthe des \(n\), mit Ausschluß des einen Werthes \(n=\nu\) weggelassen werden, man hat daher
\[M_n\equiv 0, \mo{\lambda^2},\]
für die \(\mu-2\) Werthe des \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\), mit Ausschluß von \(n=\nu\). Für diesen besonderen Werth \(n=\nu\) hat man, weil \(B_{\nu}\equiv 0, \mo{\lambda}\) ist
\[\frac{d_0^{2\nu\lambda} l e(e^{v})}{dv^{2\nu\lambda}}\equiv 0, \mo{\lambda}.\]
Es soll nun angenommen werden, daß dieser \(2\nu\lambda^{\text{te}}\) Differenzialquotient den Faktor \(\lambda\) nicht mehr als einmal enthält, oder was dasselbe ist, daß
\[\frac{B_{\nu\lambda}}{\nu\lambda} \text{ nicht } \equiv 0 \mo{\lambda^2}, \text{ also } B_{\nu\lambda} \text{ nicht } \equiv 0, \mo{\lambda^3}\]
ist, alsdann ist nothwendig \(M_{\nu}\equiv 0, \mo{\lambda}\), man kann daher setzen
\[M_{\nu}\equiv\mu a\lambda, \mo{\lambda^2}.\]
Setzt man außerdem noch
\[M\Sic{585}\equiv\mu b, \mo{\lambda^2};\]
so erhält man, indem man \(M_n\) mit \(\gamma^{-2nk\lambda}\) multiplicirt und die Summe nimmt für \(n=0\), \(1\), \(2\), \(\ldots\) \(\mu-1\)
\[\mu m_k\equiv\mu b+\mu a\lambda\gamma^{-2\nu k\lambda}, \mo{\lambda^2}\] \NFolio{K48}{48}oder wenn der gemeinschaftliche Faktor \(\mu\) weggehoben und die Congruenz als Gleichung geschrieben wird
\[m_k=b+a\lambda\gamma^{-2\nu k\lambda}+s_k\lambda^2.\]
Setzt man endlich diese gefundenen Werthe der Exponenten \(m_k\) in dem Ausdrucke des \(E(\alpha)^{t}\) durch die Kreistheilungseinheiten ein, und bemerkt daß vermöge der Gleichung \(Ne(\alpha)=1\), die Zahl \(b\) gänzlich verschwindet, so hat man
\[E(\alpha)^{t}=\left(e(\alpha)e(\alpha^{\gamma})^{\gamma^{-2\nu\lambda}}e(\alpha^{\gamma^2})^{\gamma^{-4\nu\lambda}}\ldots e(\alpha^{\gamma^{\mu-1}})^{\gamma^{-2(\mu-1)\nu\lambda}}\right)^{a\lambda}\varepsilon(\alpha)^{\lambda^2},\]
wo \(\varepsilon(\alpha)\) eine aus den Kreistheilungseinheiten zusammengesetzte Einheit ist. Es ist also \(E(\alpha)^{t}\) eine \(\lambda^{\text{te}}\) Potenz einer Einheit, oder
\[E(\alpha)^{t}=E_1(\alpha)^{\lambda}.\]
Der Exponent \(t\) ist, wie oben gezeigt worden, nicht theilbar durch \(\lambda\), darum kann man die beiden Zahlen \(c\) und \(d\) so bestimmen, daß \(tc=1+d\lambda\) ist; erhebt man also \(E(\alpha)^{t}\) zur Potenz \(c\), nimmt \(tc=1+d\lambda\), und dividirt durch \(E(\alpha)^{d\lambda}\), so hat man
\[E(\alpha)=\left(\frac{E_1(\alpha)^{c}}{E(\alpha)^{d}}\right)^{\lambda},\]
also \(E(\alpha)\) selbst ist gleich der \(\lambda^{\text{ten}}\) Potenz einer Einheit. Das gefundene Resultat wird nun folgendermaßen als Lehrsatz ausgesprochen:

\Sp{Wenn \(B_{\nu}\equiv 0, \mo{\lambda}\), aber \(B_{\nu\lambda}\) nicht \(\equiv 0, \mo{\lambda^3}\), so ist eine jede Einheit, welche einer nichtcomplexen Zahl congruent ist nach dem Modul \(\lambda^2\), eine \(\lambda^{\text{te}}\) Potenz einer Einheit.}

\Head{\SecMark{25-s3}{§ 3}§. 3.}
Wenn \(F(\alpha)\) eine nicht durch \(1-\alpha\) theilbare wirkliche complexe Zahl ist, welche nur die zweigliedrigen Perioden \(\alpha+\alpha^{-1}\), \(\alpha^{\gamma}+\alpha^{-\gamma}\), etc. enthält, nicht aber die einzelnen Wurzeln \(\alpha\), \(\alpha^{\gamma}\), \(\alpha^{\gamma^2}\) etc., welche also der Bedingung \(F(\alpha)=F(\alpha^{-1})\) genügt, so hat man für den Logarithmus derselben, in Beziehung auf den Modul \(\lambda\) genommen, folgende Entwickelung:
\[-l\left(\frac{F(\alpha)}{F(1)}\right)\equiv\frac{d_0^{2} l F(e^{v})}{dv^{2}}X_2(\alpha)+\frac{d_0^{4} l F(e^{v})}{dv^{4}}X_4(\alpha)+\ldots+\frac{d_0^{\lambda-3} l F(e^{v})}{dv^{\lambda-3}}X_{\lambda-3}(\alpha)\]
nach dem Modul \(\lambda\), denn alle Glieder, welche Differenzialquotienten mit ungraden Indices enthalten würden verschwinden wegen der Eigenschaft der \NFolio{K48}{49}complexen Zahl \(F(\alpha)\), daß \(F(\alpha)=F(\alpha^{-1})\) ist. Wendet man nun die zusammengesetzten Kreistheilungseinheiten \(E_n(\alpha)\) an, für welche man, wie ich in Crelle's Journal Bd. 44, pag. \Go{or-f-K40-139}{139} gezeigt habe, folgende logarithmische Entwickelungen hat:
\[l\left(\frac{E_n(\alpha)}{E_n(1)}\right)\equiv\frac{(-1)^{n+1}(\gamma^{2n}-1)B_n}{4n}X_{2n}(\alpha), \mo{\lambda},\]
und bestimmt die Zahlen \(N_n\) für \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\) mit Ausschluß des Werthes \(n=\nu\) durch die Congruenz
\[\frac{(-1)^{n+1}(\gamma^{2n}-1)B_n}{4n}\cdot N_n\equiv\frac{d_0^{2n} l F(e^{v})}{dv^{2n}}, \mo{\lambda},\]
so hat man
\[N_n l\left(\frac{E_n(\alpha)}{E_n(1)}\right)\equiv\frac{d_0^{2n} l F(e^{v})}{dv^{2n}}\cdot X_{2n}(\alpha), \mo{\lambda}.\]
und da für den besonderen Werth \(n=\nu\)
\[l\left(\frac{E_{\nu}(\alpha)}{E_{\nu}(1)}\right)\equiv 0, \mon{\lambda},\]
ist, und darum auch
\[N_{\nu} l\left(\frac{E_{\nu}(\alpha)}{E_{\nu}(1)}\right)\equiv 0, \mo{\lambda},\]
für jeden beliebigen ganzzahligen Werth des \(N_{\nu}\), so verwandelt sich die Entwickelung des Logarithmus von \(F(\alpha)\) in folgende:
\[\begin{gathered} -l\left(\frac{F(\alpha)}{F(1)}\right)\equiv N_1 l\left(\frac{E_1(\alpha)}{E_1(1)}\right)+N_2 l\left(\frac{E_2(\alpha)}{E_2(1)}\right)+\ldots+N_{\mu-1} l\left(\frac{E_{\mu-1}(\alpha)}{E_{\mu-1}(1)}\right)+ \\ +\frac{d_0^{2\nu} l F(e^{v})}{dv^{2\nu}}X_{2\nu}(\alpha), \mo{\lambda}, \end{gathered}\]
und wenn der Kürze wegen gesetzt wird
\[E_1(\alpha)^{N_1}\cdot E_2(\alpha)^{N_2}\ldots E_{\mu-1}(\alpha)^{N_{\mu-1}}=E(\alpha)\]
so hat man
\[l\left(\frac{E(\alpha)F(\alpha)}{E(1)F(1)}\right)\equiv -\frac{d_0^{2\nu} l F(e^{v})}{dv^{2\nu}}X_{2\nu}(\alpha), \mo{\lambda}.\]
Also wenn die complexe Zahl \(F(\alpha)\) die Eigenschaft hat, daß dieser \(2\nu^{\text{te}}\) Differenzialquotient ihres Logarithmus congruent Null ist, so hat man
\[l\left(\frac{E(\alpha)F(\alpha)}{E(1)F(1)}\right)\equiv 0 \mo{\lambda}.\]
und folglich auch
\NFolio{K48}{50}\[E(\alpha)F(\alpha)\equiv E(1)F(1), \mo{\lambda},\]
unter dieser Bedingung also läßt sich \(F(\alpha)\) durch Multiplication mit einer Einheit so verändern, daß es einer nichtcomplexen Zahl congruent wird nach dem Modul \(\lambda\). Man hat also für die durch die beiden allgemeinen Voraussetzungen charakterisirten complexen Zahlen folgenden Lehrsatz:

\Sp{Wenn \(F(\alpha)\) eine nur die zweigliedrigen Perioden enthaltende complexe Zahl ist, also \(F(\alpha)=F(\alpha^{-1})\), und wenn}
\[\frac{d_0^{2\nu} l F(e^{v})}{dv^{2\nu}}\equiv 0, \mo{\lambda},\]
\Sp{so läßt sich \(F(\alpha)\) durch Multiplication mit einer passenden Einheit in die Form bringen, daß es einer nichtcomplexen Zahl congruent ist für den Modul \(\lambda\).}

Mit diesem Satze hängt eine merkwürdige Eigenschaft aller Einheiten zusammen, welche in dem hier zu gebenden Beweise des Fermatschen Satzes ebenfalls ihre Anwendung finden wird, nämlich \Sp{daß wenn \(E(\alpha)\) eine beliebige Einheit ist der \(2\nu^{\text{te}}\) Differentialquotient des Logarithmus von \(E(e^{v})\), für \(v=0\), der Null congruent ist, nach dem Modul \(\lambda\), für alle diejenigen Werthe des \(\lambda\), welche den beiden Voraussetzungen des \Go{or-25-s1}{§. 1} entsprechen.} Drückt man nämlich, wie im \Go{or-25-s2}{§. 2}, die \(t^{\text{te}}\) Potenz der Einheit \(E(\alpha)\) durch die Kreistheilungs-Einheiten aus, so hat man
\[E(\alpha)^{t}=\pm\alpha^{s}e(\alpha)^{m_1}e(\alpha^{\gamma})^{m_2}e(\alpha^{\gamma^2})^{m_3}\ldots e(\alpha^{\gamma^{\mu-1}})^{m_{\mu-1}}\Sic{586},\]
wo \(t\) durch \(\lambda\) nicht theilbar ist, und hieraus folgt die angegebene Eigenschaft der Einheit \(E(\alpha)\) unmittelbar vermöge der Congruenz
\[\frac{d_0^{2\nu} l e(e^{v})}{dv^{2\nu}}\equiv\frac{(-1)^{\nu+1}(\gamma^{2\nu}-1)B_{\nu}}{2\nu}\equiv 0, \mo{\lambda}.\]

\Head{\SecMark{25-s4}{§ 4}§. 4.}
Für den vorliegenden Zweck ist es noch erforderlich ein Kriterium aufzusuchen, durch welches leicht und unzweifelhaft entschieden werden könne, ob eine complexe Zahl, deren \(\lambda^{\text{te}}\) Potenz wirklich ist, selbst eine \Sp{wirkliche} ist, oder eine \Sp{ideale}. Dieses Kriterium liegt etwas tiefer als die obigen Lehrsätze und erfordert zu seiner vollständigen Begründung einige Sätze, welche aus den bisherigen Arbeiten über die Theorie der complexen Zahlen nicht unmittelbar zu entnehmen sind. Zunächst ist es hierzu nöthig \NFolio{K48}{51}auf die Darstellung eines vollständigen Systems aller nicht äquivalenten Klassen der idealen Zahlen einzugehen. Ich werde mich dabei einer schon früher von mir gebrauchten abgekürzten Ausdrucksweise bedienen, welche in folgender Erklärung gegeben wird: Eine \Sp{ideale} Zahl \(f(\alpha)\), welche zur \(h^{\text{ten}}\) Potenz erhoben werden muß um \Sp{wirklich} zu werden, so daß \(f(\alpha)^{h}\), aber keine niedere Potenz von \(f(\alpha)\) eine wirkliche complexe Zahl ist, soll als eine zum Exponenten \(h\) gehörende ideale Zahl bezeichnet werden.

Es sei nun \(\varphi(\alpha)\) eine zum Exponenten \(h\) gehörende ideale Zahl, so gehören die in der Form
\[\varphi(\alpha)^{m}, \text{ für } m=0, 1, 2 \ldots h-1,\]
enthaltenen \(h\) complexen Zahlen alle verchiedenen\Sic{587} Klassen an; denn wäre \(\varphi(\alpha)^{r}\) äquivalent \(\varphi(\alpha)^{s}\), wo \(r\) und \(s\) zwei verschiedene Zahlen aus der Reihe \(0\), \(1\), \(2\), \(\ldots\) \(h-1\) bezeichnen, so müßte \(\varphi(\alpha)^{r-s}\) wirklich sein, welches weil \(r-s<h\) ist, der Voraussetzung wiederspricht\Sic{588}. Wenn nun diese \(h\) idealen Zahlen nicht sämtliche Klassen idealer Zahlen erschöpfen, so sei \(\varphi_1(\alpha)\) eine ideale Zahl, welche keiner der in der Form \(\varphi(\alpha)^{m}\) enthaltenen äquivalent ist, und es sei \(h_1\) der kleinste Exponent, für welchen \(\varphi_1(\alpha)^{h_1}\) einer in dieser Form enthaltenen Zahl äquivalent wird, so sind alle in der Form
\[\varphi(\alpha)^{m}\varphi_1(\alpha)^{m_1} \text{ für } \left\{\begin{aligned} m&=0, 1, 2, \ldots h-1 \\ m_1&=0, 1, 2, \ldots h_1-1 \end{aligned}\right.\]
enthaltene ideale Zahlen unter einander nicht äquivalent; denn wäre \(\varphi(\alpha)^{r}\varphi_1(\alpha)^{r_1}\) äquivalent \(\varphi(\alpha)^{s}\varphi_1(\alpha)^{s_1}\), so müßte auch \(\varphi(\alpha)^{r-s}\) äquivalent \(\varphi_1(\alpha)^{s_1-r_1}\) und weil, wenn \(s_1\) als die größere der beiden Zahlen \(s_1\) und \(r_1\) angenommen wird, \(s_1-r_1<h_1\) ist, so würde eine niedere Potenz von \(\varphi_1(\alpha)\) als die \(h_1^{\text{te}}\) einer Potenz von \(\varphi(\alpha)\) äquivalent sein, gegen die Voraussetzung. Wenn nun die in dieser Form enthaltenen idealen Zahlen noch nicht alle Klassen erschöpfen, so sei \(\varphi_2(\alpha)\) eine ideale Zahl, welche keiner derselben äquivalent ist, sei auch die \(h_2^{\text{te}}\) Potenz \(\varphi_2(\alpha)^{h_2}\) die niedrigste Potenz von \(\varphi_2(\alpha)\), welche einer der in dieser Form enthaltenen äquivalent wird, so wird ebenso gezeigt, daß alle in der Form
\[\varphi(\alpha)^{m}\varphi_1(\alpha)^{m_1}\varphi_2(\alpha)^{m_2}, \text{ für } \left\{\begin{aligned} m&=0, 1, 2, \ldots h-1 \\ m_1&=0, 1, 2, \ldots h_1-1 \\ m_2&=0, 1, 2, \ldots h_2-1 \end{aligned}\right.\]
enthaltenen idealen Zahlen, deren Anzahl gleich \(hh_1h_2\) ist, nur verschiedenen \NFolio{K48}{52}Klassen angehören. Fährt man auf diese Weise fort, bis alle Klassen idealer Zahlen vollständig erschöpft sind, so hat man das vollständige System aller nicht äquivalenten Klassen der idealen Zahlen in der Form
\[\varphi(\alpha)^{m}\varphi_1(\alpha)^{m_1}\varphi_2(\alpha)^{m_2}\varphi_3(\alpha)^{m_3}\ldots\]
für \(m=0\), \(1\), \(2\), \(\ldots\) \(h-1\), \(m_1=0\), \(1\), \(2\), \(\ldots\) \(h_1-1\), \(m_2=0\), \(1\), \(2\), \(\ldots\) \(h_2-1\) u. s. w. und wenn \(H\) die Klassenanzahl bezeichnet, so ist
\[H=hh_1h_2h_3\ldots\]

Die Zahlen \(h_1\), \(h_2\), \(h_3\) \(\ldots\) sind nothwendig genaue Theile der Exponenten zu welchen die idealen Grundzahlen \(\varphi_1(\alpha)\), \(\varphi_2(\alpha)\), \(\varphi_3(\alpha)\) \(\ldots\) gehören, oder wenn diese Exponenten beziehungsweise durch \(k_1\), \(k_2\), \(k_3\) \(\ldots\) bezeichnet werden, so ist \(h_1\) ein Divisor von \(k_1\), \(h_2\) Divisor von \(k_2\) u. s. w. Um dies allgemein zu beweisen sei \(\varphi_r(\alpha)\) die ideale Grundzahl welche zur Potenz \(h_r\) erhoben werden muß um einer der in der Form \(\varphi(\alpha)^{m}\varphi_1(\alpha)^{m_1}\ldots\varphi_{r-1}(\alpha)^{m_{r-1}}\) enthaltenen idealen Zahlen äquivalent zu werden, und \(k_r\) der Exponent zu welchem die ideale Zahl \(\varphi_r(\alpha)\) gehört. Weil \(\varphi_r(\alpha)^{h_r}\) einer der in der angegebenen Form enthaltenen idealen Zahlen äquivalent ist, so ist klar daß dasselbe mit \(\varphi_r(\alpha)^{ih_r}\) der Fall sein muß, für jeden beliebigen Werth der Zahl \(i\) und weil \(\varphi_r(\alpha)^{k_r}\) eine \Sp{wirkliche} complexe Zahl ist, und folglich auch \(\varphi_r(\alpha)^{jk_r}\) wirklich, daß auch \(\varphi_r(\alpha)^{ih_r-jk_r}\) einer der in der angegebenen Form enthaltenen idealen Zahlen äquivalent sein muß, für alle beliebigen ganzzahligen Werthe von \(i\) und \(j\). Wenn nun \(d_r\) der größte gemeinschaftliche Faktor von \(h_r\) und \(k_r\) ist, so kann man die Zahlen \(i\) und \(j\) so bestimmen daß \(ih_r-jk_r=d_r\) ist, es muß also auch \(\varphi_r(\alpha)^{d_r}\) einer der in der angegebenen Form enthaltenen idealen Zahlen äquivalent sein. Es ist aber die Potenz \(\varphi_r(\alpha)^{h_r}\) die niedrigste für welche dieß Statt hat, also darf \(d_r\) nicht kleiner als \(h_r\) sein, und da \(d_r\) der größte gemeinschaftliche Theiler von \(h_r\) und \(k_r\) ist, so muß \(d_r=h_r\) sein, und \(k_r\) ein Vielfaches von \(h_r\), was zu beweisen war.

Nach den Voraussetzungen des \Go{or-25-s1}{§. 1} enthält die Klassenanzahl \(H\) den Faktor \(\lambda\), es muß also eine der Zahlen \(h\), \(h_1\), \(h_2\) \(\ldots\) durch \(\lambda\) theilbar sein. Hieraus folgt nun, daß auch eine der idealen Grundzahlen \(\varphi(\alpha)\), \(\varphi_1(\alpha)\), \(\varphi_2(\alpha)\) \(\ldots\) zu einem durch \(\lambda\) theilbaren Exponenten gehören muß, denn dieser Exponent ist, wie gezeigt worden, ein Vielfaches des betreffenden \(h\). Es giebt also ideale Zahlen, welche zu einem durch \(\lambda\) theilbaren Exponenten gehören, also auch solche, welche zum Exponenten \(\lambda\) selbst gehören. Man kann nun die \NFolio{K48}{53}erste der Grundzahlen nämlich \(\varphi(\alpha)\) als eine zum Exponenten \(\lambda\) gehörende wählen, so daß \(h=\lambda\) ist. Gesetzt nun es gäbe noch irgend eine zum Exponenten \(\lambda\) gehörende ideale Zahl, welche keiner der in der Form \(\varphi(\alpha)^{m}\) für \(m=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\) enthaltenen idealen Zahlen äquivalent wäre, so könnte man diese als die zweite Grundzahl \(\varphi_1(\alpha)\) wählen, und es müßte alsdann \(h_1=\lambda\) sein. Da aber \(H=hh_1h_2h_3\ldots\) ist und der Voraussetzung gemäß den Faktor \(\lambda\) nur einmal enthält, so kann nicht \(h_1=\lambda\) sein, wenn \(h=\lambda\) ist, und man hat das Resultat, \Sp{daß wenn \(\varphi(\alpha)\) eine der zum Exponenten \(\lambda\) gehörenden idealen Zahlen ist, die \(\lambda\) idealen Zahlen}
\[1, \varphi(\alpha), \varphi(\alpha)^2, \varphi(\alpha)^3 \ldots \varphi(\alpha)^{\lambda-1}\]
\Sp{alle Klassen derjenigen idealen Zahlen erschöpfen, deren \(\lambda^{\text{te}}\) Potenzen wirklich werden.}

\Head{\SecMark{25-s4b}{§ 4}§. 4.}
Ich gehe nun von dem Ausdrucke des Index der Einheit \(E_n(\alpha)\) aus, welchen ich in der Abhandlung über die Ergänzungssätze zu den allgemeinen Reciprocitätsgesetzen, Crelle's Journal Bd. 44 pag. \Go{or-f-K40-103}{103} gegeben habe:
\[\operatorname{Ind.} E_n(\alpha)\equiv\frac{\gamma^{2n}-1}{2(1+r^{\lambda-2n}-(r+1)^{\lambda-2n})}\cdot\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}, \mo{\lambda}, \tag{A}\]
in welchem \(f(\alpha)\) die ideale complexe Primzahl ist, auf die das Zeichen \(\operatorname{Ind.}\) sich bezieht und \(\Psi_r(\alpha)\) die aus der Kreistheilung bekannte complexe Zahl, welche \(\frac{\lambda-1}{2}\) der zu \(f(\alpha)\) conjugirten Primfaktoren enthält, als deren Produkt sie folgendermaaßen dargestellt wird
\[\Psi_r(\alpha)=\pm\alpha^{k}\prod f(\alpha^{\gamma^h}),\]
wo das Produkt für alle diejenigen Werthe des \(h\) aus der Reihe der Zahlen \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\) zu nehmen ist, für welche
\[\gamma_{\mu-h}+\gamma_{\mu-h+\operatorname{ind} r}>\lambda\]
ist, wo \(\gamma_{\varkappa}\) die kleinste positive Zahl bezeichnet, welche congruent \(\gamma^{\varkappa}\) ist nach dem Modul \(\lambda\), \(\mu\) wie hier überall das abgekürzte Zeichen für \(\frac{\lambda-1}{2}\), \(\gamma\) eine primitive Wurzel der Primzahl \(\lambda\), und der Index \(\operatorname{ind.}\) auf den Modul \(\lambda\) zu beziehen ist. Aus dieser Formel habe ich an dem angeführten Orte den Ausdruck
\[\operatorname{Ind.} E_n(\alpha)\equiv\frac{(-1)^{n}(\gamma^{2n}-1)B_n}{4nh}\frac{d_0^{\lambda-2n} l(f(e^{v})^{h})}{dv^{\lambda-2n}}, \mo{\lambda}\]
hergeleitet, unter der Voraussetzung, daß der Exponent \(h\) der Potenz, zu \NFolio{K48}{54}welcher \(f(\alpha)\) erhoben werden muß, um wirklich zu werden, nicht durch \(\lambda\) theilbar ist. Für den vorliegenden Zweck handelt es sich nun aber grade um solche ideale Zahlen, für welche der Exponent zu dem sie gehören durch \(\lambda\) theilbar ist, darum muß hier der entsprechende Ausdruck des \(\operatorname{Ind.} E_n(\alpha)\) nach einer andern Methode aus dem obigen abgeleitet werden.

Zunächst soll anstatt des \((\lambda-2n)^{\text{ten}}\) Differenzialquotienten in der Formel (\(A\)) der \((\lambda-2n)\lambda^{\text{te}}\) Differentialquotient genommen werden welcher jenem congruent ist nach dem Modul \(\lambda\). Ferner wenn die Klassenanzahl \(H=H_1\lambda\) gesetzt wird, wo \(H_1\) nicht weiter durch \(\lambda\) theilbar ist, so ist die \(H_1\lambda^{\text{te}}\) Potenz jeder idealen Zahl eine wirkliche complexe Zahl; setzt man also
\[f(\alpha)^{H_1\lambda}=F(\alpha)\]
so ist \(F(\alpha)\) \Sp{wirklich} und man hat:
\[\Psi_r(\alpha)^{H_1\lambda}=\pm\prod F(\alpha^{\gamma^h})\]
also auch
\[H_1\lambda\frac{d_0^{(\lambda-2n)\lambda} l\Psi_r(e^{v})}{dv^{(\lambda-2n)\lambda}}\equiv\sum\frac{d_0^{(\lambda-2n)\lambda} l F(e^{v\gamma^h})}{dv^{(\lambda-2n)\lambda}}, \mon{\lambda^2},\]
wo die Summe \(\sum\) in Beziehung auf dieselben oben angegebenen Werthe des \(h\) zu nehmen ist, als das Produkt \(\prod\); denn es ist allgemein, für alle nicht durch \(\lambda-1\) theilbaren Werthe des \(m\)
\[\frac{d_0^{m\lambda^r} l\varphi(e^{v})}{dv^{m\lambda^r}}\equiv\frac{d_0^{m\lambda^r} l\varphi_1(e)}{dv^{m\lambda^r}}\Sic{589}, \mo{\lambda^{r+1}},\]
wenn \(\varphi(\alpha)=\varphi_1(\alpha)\), oder auch nur \(\varphi(\alpha)\equiv\varphi_1(\alpha), \mo{\lambda^{r+1}}\), ist. Multiplicirt man nun die Congruenz (\(A\)) mit \(H_1\lambda\) und verwandelt den in derselben enthaltenen Differenzialquotienten des Logarithmen von \(\Psi_r(e^{v})\) auf die hier angegebene Weise, indem man zugleich
\[\frac{d_0^{(\lambda-2n)\lambda} l F(e^{v\gamma^h})}{dv^{(\lambda-2n)\lambda}} \text{ durch } \gamma^{(\lambda-2n)\lambda h}\frac{d_0^{(\lambda-2n)\lambda} l F(e^{v})}{dv^{(\lambda-2n)\lambda}}\]
ersetzt, welches demselben vollkommen gleich ist, so erhält man die Congruenz
\[H_1\lambda \operatorname{Ind} E_n(\alpha)\equiv\frac{\gamma^{2n}-1}{2(1+r^{\lambda-2n}-(r+1)^{\lambda-2n})}\cdot\frac{d_0^{(\lambda-2n)\lambda} l F(e^{v})}{dv^{(\lambda-2n)\lambda}}\cdot\sum\gamma^{(\lambda-2n)\lambda h}\]
für den Modul \(\lambda^2\). Es ist nun die auf der rechten Seite dieser Congruenz stehende Summe zu finden, welche sich auf alle diejenigen Werthe des \(h\) aus \NFolio{K48}{55}der Reihe \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\) erstreckt, für welche \(\gamma^{\mu-h}+\gamma^{\mu-h+\operatorname{ind} r}\Sic{590}>\lambda\) ist. Man erkennt sehr leicht, daß der Ausdruck
\[\frac{1}{\lambda}(\gamma_{\mu-h}+\gamma_{\mu-h+\operatorname{ind} r}-\gamma_{\mu-h+\operatorname{ind}(r+1)})\]
nur die beiden Werthe \(1\) und \(0\) hat und zwar den Werth \(1\), wenn jene Ungleichheitsbedingung erfüllt ist, aber den Werth \(0\), wenn dieselbe nicht erfüllt ist, (cfr. Crelle's Journal Bd. 44, pag. \Go{or-f-K40-104}{104}.) darum hat man
\[\sum\gamma^{(\lambda-2n)\lambda h}=\sum\limits_{0}^{\lambda-2}{}_{h}\frac{1}{\lambda}(\gamma_{\mu-h}+\gamma_{\mu-h+\operatorname{ind} r}-\gamma_{\mu-h+\operatorname{ind}(r+1)})\gamma^{(\lambda-2n)\lambda h}\]
Um diese Summe, welche nun so verwandelt ist, daß sie sich auf alle Werthe \(h=0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\) erstreckt, leichter bestimmen zu können, verwandle ich \(\gamma^{(\lambda-2n)\lambda h}\) in \(\gamma^{(\lambda-2n)\lambda^2 h}\), wodurch in Beziehung auf den Modul \(\lambda^2\) nichts geändert wird, ich multiplicire sodann mit \(\lambda\) und habe so die folgende Congruenz:
\[\begin{gathered} \lambda\sum\gamma^{(\lambda-2n)\lambda h}\equiv\sum\limits_{0}^{\lambda-2}{}_{h}\gamma_{\mu-h}\gamma^{(\lambda-2n)\lambda^2 h}+\sum\limits_{0}^{\lambda-2}{}_{h}\gamma_{\mu-h+\operatorname{ind} r}\gamma^{(\lambda-2n)\lambda^2 h} \\ -\sum\limits_{0}^{\lambda-2}{}_{h}\gamma_{\mu-h+\operatorname{ind}(r+1)}\gamma^{(\lambda-2n)\lambda^2 h}, \mo{\lambda^3}. \end{gathered}\]
Es ist nun hinreichend von den drei Summen auf der rechten Seite dieser Congruenz nur die zweite zu betrachten, weil die erste aus derselben entsteht, wenn \(r=1\) genommen wird, und die dritte, wenn \(r\) in \(r+1\) verwandelt wird. Ich setze in dieser zweiten Summe
\[\gamma_{\mu-h+\operatorname{ind} r}=k\]
so erhält, während \(h\) alle Werthe \(h=0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\) durchläuft, \(k\) alle Werthe \(k=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\); ferner hat man
\[\gamma^{\mu-h+\operatorname{ind} r}\equiv k \text{ also } \gamma^{h}\equiv -\frac{r}{k}, \mo{\lambda}\]
woraus nach bekannten Regeln geschlossen wird.
\[\gamma^{(\lambda-2n)\lambda^2 h}\equiv -\frac{r^{(\lambda-2n)\lambda^2}}{k^{(\lambda-2n)\lambda^2}}, \mon{\lambda^3}\]
und weil \(k^{(\lambda-1)\lambda^2}\equiv 1, \mo{\lambda^3}\),
\[\gamma^{(\lambda-2n)\lambda^2 h}\equiv -r^{(\lambda-2n)\lambda^2}k^{(2n-1)\lambda^2}, \mo{\lambda^3}.\]
Man hat also:
\[\sum\limits_{0}^{\lambda-1}\Sic{591}{}_{h}\gamma_{\mu-h+\operatorname{ind} r}\gamma^{(\lambda-2n)\lambda^2 h}\equiv -r^{(\lambda-2n)\lambda^2}\sum\limits_{1}^{\lambda-1}{}_{k}k^{(2n-1)\lambda^2+1}, \mo{\lambda^3},\] \NFolio{K48}{56}und demnach, wenn man einerseits \(r=1\) setzt und addirt andererseits \(r\) in \(r+1\) verwandelt und subtrahirt, so hat man
\[\lambda\sum\gamma^{(\lambda-2n)\lambda h}\equiv -\left(1+r^{(\lambda-2n)\lambda^2}-(r+1)^{(\lambda-2n)\lambda^2}\right)\sum\limits_{1}^{\lambda-1}{}_{k}k^{(2n-1)\lambda^2+1}, \mo{\lambda^3}.\]
Aus den bekannten Summenausdrücken für die Reihe der Potenzen der natürlichen Zahlen, welche die Bernoullischen Zahlen in den Confficienten\Sic{592} enthalten, hat man nun
\[\sum\limits_{1}^{\lambda-1}{}_{k}k^{(2n-1)\lambda^2+1}\equiv(-1)^{n+1}B_{\frac{(2n-1)\lambda^2+1}{2}}\cdot\lambda, \mo{\lambda^3}\]
Setzt man den gefundenen Werth ein und dividirt durch \(\lambda\), so hat man die Congruenz
\[\sum\gamma^{(\lambda-2n)\lambda}\Sic{593}\equiv(1+r^{(\lambda-2n)\lambda}-(r+1)^{(\lambda-2n)\lambda})(-1)^{n}B_{\frac{(2n-1)\lambda^2+1}{2}}, \mo{\lambda^2}.\]
Setzt man noch der Kürze wegen
\[1+r^{(\lambda-2n)\lambda^2}-(r+1)^{(\lambda-2n)\lambda^2}=R', 1+r^{\lambda-2n}-(r+1)^{\lambda-2n}=R,\]
so verwandelt sich der obige Ausdruck des \(H_1\lambda \operatorname{Ind.} E_n(\alpha)\) in folgenden:
\[H_1\lambda \operatorname{Ind} E_n(\alpha)\equiv\frac{(-1)^{n}(\gamma^{2n}-1)R'}{2R}\cdot B_{\frac{(2n-1)\lambda^2+1}{2}}\cdot\frac{d_0^{(\lambda-2n)\lambda} l F(e^{v})}{dv^{(\lambda-2n)\lambda}}, \mo{\lambda^2}.\]
Die in diesem Ausdrucke vorkommende Bernoullische Zahl läßt sich noch auf eine andere mit kleinerem Stellenzeiger zurückführen, vermittelst der Congruenz
\[\frac{B_m}{m}\equiv\frac{(-1)^{s\mu}B_{m+s\lambda\mu}}{m+s\lambda\mu}, \mo{\lambda^2},\]
welche aus den beiden in meiner Abhandlung über eine allgemeine Eigenschaft der Entwickelungs-Confficienten\Sic{594} einer bestimmten Gattung analytischer Funktionen (Crelles Journal Bd. 41, pag. \Go{or-f-K38-371}{321}\Sic{595}) entwickelten Congruenzen
\[\begin{gathered} \frac{B_m}{m}\equiv(-1)^{\mu}\frac{B_{m+\mu}}{m+\mu} \mo{\lambda} \\ \frac{B_m}{m}-(-1)^{\mu}\frac{2B_{m+\mu}}{m+\mu}+\frac{B_{m+2\mu}}{m+2\mu}\equiv 0 \mo{\lambda^2} \end{gathered}\]
leicht folgt, und für alle Werthe des \(m\), welche größer als \(1\) und durch \(\mu\) nicht theilbar, und für alle positiven Werthe des \(s\) giltig ist. Setzt man nämlich \(m=\frac{(2n-1)\lambda+1}{2}=n\lambda-\mu\) und \(s=2n-1\), so hat man
\[B_{\frac{(2n-1)\lambda^2+1}{2}}\equiv\frac{(-1)^{\mu}B_{n\lambda-\mu}}{2(n\lambda-\mu)}, \mo{\lambda^2}.\] \NFolio{K48}{57}für den besonderen Werth \(n=\nu\), wo \(B_{\nu}\equiv 0 \mo{\lambda}\) und darum auch \(B_{n\lambda-\mu}\equiv 0, \mo{\lambda}\), hat man einfacher
\[B_{\frac{(2\nu-1)\lambda^2+1}{2}}\equiv(-1)^{\mu}B_{\nu\lambda-\mu}, \mo{\lambda^2}.\]
Giebt man nun in dem Ausdrucke des \(H_1\lambda \operatorname{Ind.} E_n(\alpha)\) dem \(n\) den besonderen Werth \(n=\nu\), so kann man, weil die Bernoullische Zahl auf der anderen Seite der Congruenz durch \(\lambda\) theilbar ist, diesen gemeinschaftlichen Faktor hinwegheben und erhält so
\[H_1 \operatorname{Ind} E_{\nu}(\alpha)\equiv\frac{(-1)^{\mu}(\gamma^{2\nu}-1)R'}{2R}\Sic{596}\cdot\frac{B_{\nu\lambda-\mu}}{\lambda}\frac{d_0^{(\lambda-2\nu)\lambda} l F(e^{v})}{dv^{(\lambda-2\nu)\lambda}}, \mo{\lambda},\]
bemerkt man noch daß \(R'\equiv R, \mo{\lambda}\), und
\[\frac{d_0^{(\lambda-2\nu)\lambda} l F(e^{v})}{dv^{(\lambda-2n)\lambda}}\Sic{597}\equiv\frac{d_0^{\lambda-2\nu} l F(e^{v})}{dv^{\lambda-2\nu}}, \mon{\lambda},\]
so hat man endlich
\[\operatorname{Ind} E_{\nu}(\alpha)\equiv\frac{(-1)^{n+\mu}(\gamma^{2\nu}-1)B_{\nu\lambda-\mu}}{2H_1\lambda}\Sic{598}\cdot\frac{d_0^{\lambda-2\nu} l F(e^{v})}{dv^{\lambda-2\nu}}, \text{ mod., } \lambda\]
wo \(F(\alpha)=f(\alpha)^{H_1\lambda}\) ist und \(f(\alpha)\) die complexe Primzahl, auf welche der Index zu beziehen ist.

\Head{\SecMark{25-s5}{§ 5}§. 5.}
Die im vorigen Paragraphen entwickelte Formel für \(\operatorname{Ind} E_{\nu}(\alpha)\) soll nun in so fern verallgemeinert werden, daß die ideale complexe Zahl \(f(\alpha)\), auf welche das Zeichen \(\operatorname{Ind.}\) sich bezieht und von deren \(H_1\lambda^{\text{ter}}\) Potenz \(F(\alpha)\) der Differenzialquotient des Logarithmus zu nehmen ist, nicht mehr eine complexe \Sp{Primzahl} sein muß, sondern daß auch eine \Sp{zusammengesetzte} complexe Zahl an die Stelle derselben treten kann. Die Verallgemeinerung der Bedeutung des Zeichens \(\operatorname{Ind.}\) welche zu diesem Zwecke angenommen werden soll, stimmt mit der von \Name{Jacobi} eingeführten Verallgemeinerung des Legendreschen Zeichens für die quadratischen Reste im Wesentlichen überein. Bei Anwendung des dem Legendreschen \(\left(\frac{p}{q}\right)\) entsprechenden Zeichens für den gegenwärtigen Fall, wo es sich um \(\lambda^{\text{te}}\) Potenzreste handelt, hat man nämlich, wenn \(f(\alpha)\) complexe Primzahl ist und \(\Phi(\alpha)\) eine nicht durch \(f(\alpha)\) theilbare wirkliche complexe Zahl
\[\begin{gathered} \Phi(\alpha)^{\frac{1}{\lambda}(Nf(\alpha)-1)}\equiv\alpha^{i}, \mo{f(\alpha)} \\ \alpha^{i}=\left(\frac{\Phi(\alpha)}{f(\alpha)}\right) \text{ und } i\equiv\operatorname{Ind} \Phi(\alpha), \mo{\lambda}. \end{gathered}\]

\NFolio{K48}{58}Es sei nun \(\varphi(\alpha)\) eine aus den Primfaktoren \(f(\alpha)\), \(f_1(\alpha)\), \(f_2(\alpha)\) \(\ldots\), unter denen auch gleiche vorkommen können, zusammengesetzte complexe Zahl, also \(\varphi(\alpha)=f(\alpha)\), \(f_1(\alpha)\), \(f_2(\alpha)\) \(\ldots\)\Sic{599}, so soll das Legendresche Zeichen für den zusammengesetzten Modul \(\varphi(\alpha)\) definirt werden durch die Gleichung
\[\left(\frac{\Phi(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\Phi(\alpha)}{f(\alpha)}\right)\cdot\left(\frac{\Phi(\alpha)}{f_1(\alpha)}\right)\cdot\left(\frac{\Phi(\alpha)}{f_2(\alpha)}\right)\ldots\]
der Index \(\operatorname{Ind} \Phi(\alpha)\) in Beziehung auf die zusammengesetzte Zahl \(\varphi(\alpha)\) ist demnach einfach als die Summe der in Beziehung auf alle Primfaktoren des \(\varphi(\alpha)\) genommenen Indices aufzufassen.

Verwandelt man nun in der Formel für \(\operatorname{Ind} E_{\nu}(\alpha)\) nach einander \(f(\alpha)\) in \(f_1(\alpha)\), \(f_2(\alpha)\), u. s. w., wo \(f(\alpha)\), \(f_1(\alpha)\), \(f_2(\alpha)\) \(\ldots\) die Primfaktoren von \(\varphi(\alpha)\) sind, und addirt die so erhaltenen Congruenzen, so erhält man auf der einen Seite die Summe der Indices von \(E_{\nu}(\alpha)\), bezogen auf alle einzelnen Primfaktoren von \(\varphi(\alpha)\), also den Index von \(E_{\nu}(\alpha)\), bezogen auf die zusammenmengesetzte\Sic{600} complexe Zahl \(\varphi(\alpha)\). Auf der anderen Seite erhält man anstatt des Logarithmus \(lF(e^{v})\), in welchem \(F(e^{v})=f(e^{v})^{H_1\lambda}\) ist, die Summe der Logarithmen von \(f(e^{v})^{H_1\lambda}\), \(f_1(e^{v})^{H_1\lambda}\), \(f_2(e^{v})^{H_1\lambda}\) \(\ldots\) also den Logarithmus des Produkts derselben, d. i. den Logarithmus von \(\varphi(e^{v})^{H_1\lambda}\). Hieraus folgt, daß die Formel
\[\operatorname{Ind} E_{\nu}(\alpha)\equiv\frac{(-1)^{\nu+\mu}(\gamma^{2\nu}-1)B_{\nu\lambda-\mu}}{2H_1\lambda}\cdot\frac{d_0^{\lambda-2\nu} l F(e^{v})}{dv^{\lambda-2\nu}}, \mo{\lambda},\]
unverändert giltig bleibt, auch wenn \(F(\alpha)=\varphi(\alpha)^{H_1\lambda}\) ist und \(\varphi(\alpha)\) eine zusammengesetzte complexe Zahl, in Beziehung auf welche der Index zu nehmen ist.

Als erste Folgerung, welche aus dieser verallgemeinerten Formel zu ziehen ist, bemerke ich, \Sp{daß wenn die complexe Zahl \(\varphi(\alpha)\) eine wirkliche ist, oder auch nur eine solche ideale Zahl, welche zu einem nicht durch \(\lambda\) theilbaren Exponenten gehört, der betreffende Index der Einheit \(E_{\nu}(\alpha)\) stets congruent Null ist nach dem Modul \(\lambda\)}, oder was dasselbe ist, daß für alle derartigen complexen Zahlen \(\varphi(\alpha)\)
\[\left(\frac{E_{\nu}(\alpha)}{\varphi(\alpha)}\right)=1\]
ist. In der That, wenn \(\varphi(\alpha)^{h}\) \Sp{wirklich} ist und \(h\) ein Divisor von \(H_1\), also nicht durch \(\lambda\) theilbar, und man setzt \(H_1=hh_1\), so ist
\NFolio{K48}{59}\[\varphi(\alpha)^{H_1\lambda}=(\varphi(\alpha)^{h})^{h_1\lambda}\]
also auch
\[lF(e^{v})=h_1\lambda l(\varphi(e^{v})^{h})\]
und darum
\[\frac{d_0^{\lambda-2\nu} l F(e^{v})}{dv^{\lambda-2\nu}}\equiv 0 \text{ und } \operatorname{Ind} E_{\nu}(\alpha)\equiv 0, \mo{\lambda}.\]

Ferner folgt hieraus, \Sp{daß wenn \(\varphi(\alpha)\) und \(\varphi_1(\alpha)\) zwei äquivalente ideale Zahlen sind, die Indices der Einheit \(E_{\nu}(\alpha)\) in Beziehung auf die eine und die andere genommen einander gleich sind,} oder was dasselbe ist, daß wenn \(\varphi(\alpha)\) äquivalent \(\varphi_1(\alpha)\), auch
\[\left(\frac{E_{\nu}(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{E_{\nu}(\alpha)}{\varphi_1(\alpha)}\right)\]
Wenn nämlich \(\varphi(\alpha)\) und \(\varphi_1(\alpha)\) äquivalent sind, so giebt es einen idealen Multiplicator, \(M(\alpha)\), welcher beide zu \Sp{wirklichen} complexen Zahlen macht, so daß \(M(\alpha)\varphi(\alpha)\) und \(M(\alpha)\varphi_1(\alpha)\) wirkliche complexe Zahlen sind. Für diese hat man daher
\[\left(\frac{E_{\nu}(\alpha)}{M(\alpha)\varphi(\alpha)}\right)=1 \text{ und } \left(\frac{E_{\nu}(\alpha)}{M(\alpha)\varphi_1(\alpha)}\right)=1,\]
also nach der Definition dieses Zeichens für zusammengesetzte Moduln auch
\[\left(\frac{E_{\nu}(\alpha)}{M(\alpha)}\right)\left(\frac{E_{\nu}(\alpha)}{\varphi(\alpha)}\right)=1, \quad \left(\frac{E_{\nu}(\alpha)}{M(\alpha)}\right)\left(\frac{E_{\nu}(\alpha)}{\varphi_1(\alpha)}\right)=1,\]
woraus unmittelbar
\[\left(\frac{E_{\nu}(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{E_{\nu}(\alpha)}{\varphi_1(\alpha)}\right)\]
folgt, was zu beweisen war.

\Head{\SecMark{25-s6}{§ 6}§. 6.}
Nach der zweiten allgemeinen Voraussetzung des \Go{or-25-s1}{§. 1}. giebt es irgend einen complexen Modul in Beziehung auf welchen \(E_{\nu}(\alpha)\) nicht \(\lambda^{\text{ter}}\) Potenzrest also auch \(\operatorname{Ind} E_{\nu}(\alpha)\) nicht \(\equiv 0\) ist. Bezeichnet man einen solchen Modul mit \(\chi(\alpha)\), so hat man
\[\left(\frac{E_{\nu}(\alpha)}{\chi(\alpha)}\right)=\alpha^{i}, \text{ wo } i \text{ nicht } \equiv 0, \mo{\lambda}.\]
Nach dem ersten der \Go{or-25-s5}{§. 5} bewiesenen Sätze muß ferner diese ideale complexe Zahl \(\chi(\alpha)\) zu einem durch \(\lambda\) theilbaren Exponenten gehören, nimmt man denselben gleich \(h\lambda\), so ist \(h\) nicht durch \(\lambda\) theilbar, weil \(h\lambda\) nothwendig \NFolio{K48}{60}ein Divisor der Klassenanzahl \(H\) ist, welche nach den Voraussetzungen des \Go{or-25-s1}{§. 1} den Faktor \(\lambda\) nur einmal enthält. Weil die ideale Zahl \(\chi(\alpha)\) zum Exponenten \(h\lambda\) gehört, so gehört \(\chi(\alpha)^{h}\) nothwendig zum Exponenten \(\lambda\), setzt man daher \(\varphi(\alpha)=\chi(\alpha)^{h}\), so hat man
\[\left(\frac{E_{\nu}(\alpha)}{\chi(\alpha)^{h}}\right)=\left(\frac{E_{\nu}(\alpha)}{\varphi(\alpha)}\right)=\alpha^{hi}\]
und
\[\left(\frac{E_{\nu}(\alpha)}{\varphi(\alpha)^{m}}\right)=\alpha^{him}, \operatorname{Ind} E_{\nu}(\alpha)\equiv him, \mo{\lambda},\]
wo der Index in Beziehung auf den Modul \(\varphi(\alpha)^{m}\) zu nehmen ist, und \(m\) alle beliebigen ganzzahligen Werthe haben kann. Wenn nun \(f(\alpha)\) irgend eine complexe Zahl ist, deren \(\lambda^{\text{te}}\) Potenz wirklich ist, so ist sie nach dem im \Go{or-25-s3}{§. 3} bewiesenen Satze einer der \(\lambda\) idealen Zahlen
\[1, \varphi(\alpha), \varphi(\alpha)^{2}, \varphi(\alpha)^{3}, \ldots \varphi(\alpha)^{\lambda-1}\]
äquivalent. Es sei also \(f(\alpha)\) äquivalent \(\varphi(\alpha)^{m}\), so ist nach dem ersten\Sic{601} Satze des \Go{or-25-s5}{§. 5}.
\[\left(\frac{E_{\nu}(\alpha)}{f(\alpha)}\right)=\left(\frac{E_{\nu}(\alpha)}{\varphi(\alpha)^{m}}\right)\]
also auch
\[\left(\frac{E_{\nu}(\alpha)}{f(\alpha)}\right)=\alpha^{him} \text{ oder } \operatorname{Ind} E_{\nu}(\alpha)\equiv him, \mo{\lambda},\]
wo der Index in Beziehung auf den Modul \(f(\alpha)\) zu nehmen ist. Da \(hi\) nicht durch \(\lambda\) theilbar ist, so ist dieser Index von \(E_{\nu}(\alpha)\) nothwendig congruent Null, oder nicht congruent Null, je nachdem \(m\) congruent Null oder nicht congruent Null ist, welche Bedingung, weil \(f(\alpha)\) äquivalent \(\varphi(\alpha)^{m}\), und \(\varphi(\alpha)\) zum Exponenten \(\lambda\) gehört, auch so ausgesprochen werden kann: je nachdem \(f(\alpha)\) eine \Sp{wirkliche} oder eine \Sp{ideale} complexe Zahl ist. Wendet man nun den in \Go{or-25-s5}{§. 5} gegebenen Ausdruck des Index von \(E_{\nu}(\alpha)\) an, welcher für den Fall, wo \(f(\alpha)^{\lambda}=F(\alpha)\) eine wirkliche complexe Zahl ist folgendermaaßen dargestellt werden kann:
\[\operatorname{Ind} E_{\nu}(\alpha)\equiv \frac{(-1)^{\nu+\mu}(\gamma^{2\nu}-1)B_{\nu\lambda-\mu}}{2\lambda}\cdot\frac{d_0^{\lambda-2\nu} l F(e^{v})}{dv^{\lambda-2\nu}}, \mo{\lambda}\]
und bemerkt, daß der erste Faktor auf der rechten Seite, welcher von dem Modul \(f(\alpha)\) ganz unabhängig ist, nicht congruent Null sein kann, \(\mo{\lambda}\), weil sonst \(\operatorname{Ind} E_{\nu}(\alpha)\equiv 0, \mo{\lambda}\), sein würde, für alle beliebigen Moduln, gegen die zweite Voraussetzung des \Go{or-25-s1}{§. 1}: so sieht man, daß \(\operatorname{Ind} E_{\nu}(\alpha)\) congruent Null oder nicht congruent Null ist, \(\mo{\lambda}\), je nachdem der Differenzialquotient \NFolio{K48}{61}\(\frac{d_0^{\lambda-2\nu} l F(e^{v})}{dv^{\lambda-2\nu}}\) congruent Null oder nicht congruent Null ist, nach dem Modul \(\lambda\). Vergleicht man endlich diese nothwendige und hinreichende Bedingung dafür, daß \(\operatorname{Ind} E_{\nu}(\alpha)\equiv 0, \mo{\lambda}\) ist, mit der anderen, so hat man das gesuchte Kriterium, vermittelst dessen man entscheiden kann, ob eine complexe Zahl deren \(\lambda^{\text{te}}\) Potenz wirklich ist, selbst eine wirkliche ist, oder eine ideale. Dieses Kriterium wird folgendermaaßen ausgesprochen:

\Sp{Wenn die \(\lambda^{\text{te}}\) Potenz einer complexen Zahl: \(f(\alpha)^{\lambda}=F(\alpha)\) eine wirkliche complexe Zahl ist, und \(\nu\) diejenige Zahl für welche \(B_{\nu}\equiv 0, \mo{\lambda}\), so ist \(f(\alpha)\) selbst eine wirkliche complexe Zahl, wenn}
\[\frac{d_0^{\lambda-2\nu} l F(e^{v})}{dv^{\lambda-2\nu}}\equiv 0, \mo{\lambda},\]
\Sp{und es ist \(f(\alpha)\) eine ideale complexe Zahl, wenn}
\[\frac{d_0^{\lambda-2\nu} l F(e^{v})}{dv^{\lambda-2\nu}} \text{ \Sp{nicht} } \equiv 0, \mo{\lambda}.\]

In dem besonderen Falle, wo \(f(\alpha)\) und somit auch \(F(\alpha)\) eine nur die zweigliedrigen Perioden \(\alpha+\alpha^{-1}\), \(\alpha^{\gamma}+\alpha^{-\gamma}\), \(\ldots\) enthaltende complexe Zahl ist, wo also \(F(\alpha)=F(\alpha^{-1})\), ist jeder ungrade Differenzialquotient von \(l F(e^{v})\), für \(v=0\), nothwendig congruent Null, also auch der \((\lambda-2\nu)^{\text{te}}\) Differenzialquotient. Man hat daher folgenden Zusatz:

\Sp{Wenn die \(\lambda^{\text{te}}\) Potenz einer nur die zweigliedrigen Perioden \(\alpha+\alpha^{-1}\), \(\alpha^{\gamma}+\alpha^{-\gamma}\), \(\ldots\) enthaltenden complexen Zahl eine wirkliche complexe Zahl ist, so ist diese complexe Zahl selbst nur eine wirkliche.}

\Head{\SecMark{25-s7}{§ 7}§. 7.}
Nachdem nun in dem Vorhergehenden alle die Sätze entwickelt sind, welche bei dem zu gebenden weiteren Beweise des Fermatschen Satzes Anwendung finden werden, gehe ich zu diesem Beweise selbst über und zeige zunächst, daß die Gleichung
\[x^{\lambda}+y^{\lambda}+z^{\lambda}=0\]
wenn \(x\), \(y\), \(z\) nichtcomplexe ganze Zahlen sind, welche von jedem gemeinschaftlichen Faktor befreit sein sollen, auch in dem gegenwärtigen Falle, wo eine der ersten \(\frac{\lambda-3}{2}\) Bernoullischen Zahlen congruent Null für den Modul \(\lambda\) ist, nicht bestehen kann, wenn nicht eine der drei Zahlen \(x\), \(y\), \(z\) durch \(\lambda\) \NFolio{K48}{62}theilbar ist. Es soll also zunächst angenommen werden, daß keine der drei Zahlen \(x\), \(y\), \(z\) durch \(\lambda\) theilbar ist.

Zerlegt man \(x^{\lambda}+y^{\lambda}\) in seine \(\lambda\) Faktoren ersten Grades, so hat man
\[(x+y)(x+\alpha y)(x+\alpha^{2}y)\ldots(x+\alpha^{\lambda-1}y)=-z^{\lambda}\]
Damit dieses Produkt von \(\lambda\) complexen Faktoren, welche wie leicht zu sehen unter sich keine gemeinschaftlichen Faktoren haben können, einer \(\lambda^{\text{ten}}\) Potenz gleich sei, müssen nothwendig alle einzelnen Faktoren für sich \(\lambda^{\text{te}}\) Potenzen complexer Zahlen sein, welche mit complexen Einheiten multiplicirt sein können. Man hat also:
\[x+\alpha y=\varepsilon(\alpha)f(\alpha)^{\lambda},\]
wo \(\varepsilon(\alpha)\) eine Einheit ist und \(f(\alpha)\) eine complexe Zahl, welche auch ideal sein kann, deren \(\lambda^{\text{te}}\) Potenz aber nothwendig wirklich ist. Verwandelt man \(\alpha\) in \(\alpha^{\gamma^{h}}\), so hat man auch
\[x+\alpha^{\gamma^{h}}y=\varepsilon(\alpha^{\gamma^{h}})f(\alpha^{\gamma^{h}})^{\lambda}.\]

Ich gebe nun dem \(h\) alle diejenigen unter den Werthen \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\), für welche
\[\gamma_{\mu-h}+\gamma_{\mu-h+\operatorname{ind} r}>\lambda\]
ist, und bilde das Produkt, entsprechend dem im \Go{or-25-s4b}{§. 4} behandelten Produkte, so ist
\[\prod(x+\alpha^{\gamma^{h}}y)=\prod\varepsilon(\alpha^{\gamma^{h}})\left(\prod f(\alpha^{\gamma^{h}})\right)^{\lambda}.\]
Das Produkt \(\prod f(\alpha^{\gamma^{h}})\), für alle die angegebenen Werthe des \(h\), hat die ausgezeichnete Eigenschaft, daß es stets eine \Sp{wirkliche} complexe Zahl ist, auch wenn die demselben zu Grunde liegende complexe Zahl \(f(\alpha)\) irgend eine ideale ist, m. s. Crelle's Journal Bd. 35, pag. \Go{or-f-K27-364}{364}, und das Produkt der Einheiten \(\prod\varepsilon(\alpha^{\gamma^{h}})\), für dieselben Werthe des \(h\) giebt stets eine der simplen Einheiten \(\pm\alpha^{k}\), weil es, wegen der allgemeinen Eigenschaft aller Einheiten, nach welcher \(\varepsilon(\alpha)=\alpha^{s}\varepsilon(\alpha^{-1})\) ist, und wegen des Umstandes, daß von den beiden Zahlen \(h\) und \(\lambda-h\Sic{602}\) immer eine und nur eine der Bedingung \(\gamma_{\mu-h}+\gamma_{\mu-h+\operatorname{ind} r}>\lambda\) genügt, alle die conjugirten Faktoren
\[\varepsilon(\alpha), \varepsilon(\alpha^{\gamma}), \varepsilon(\alpha^{\gamma^{2}})\ldots\varepsilon(\alpha^{\gamma^{\mu-1}})\]
und zwar jeden nur einmal enthält, welche Faktoren sich zu \(\pm 1\) zusammensetzen. Bezeichnet man daher die \Sp{wirkliche} complexe Zahl \(\prod f(\alpha^{\gamma^{h}})\) durch \(\varphi(\alpha)\), so hat man
\NFolio{K48}{63}\[\prod(x+\alpha^{\gamma^{h}}y)=\pm\alpha^{k}\varphi(\alpha)^{\lambda}\]
Setzt man nun \(e^{v}\) statt \(\alpha\) und nimmt den \((\lambda-2n)^{\text{ten}}\) Differenzialquotienten des Logarithmus für den Werth \(v=0\) so hat man
\[\sum\frac{d_0^{\lambda-2n} l(x+e^{v\gamma^{h}}y)}{dv^{\lambda-2n}}\equiv 0, \mo{\lambda},\]
und folglich
\[\frac{d_0^{\lambda-2n} l(x+e^{v}y)}{dv^{\lambda-2n}}\sum\gamma^{(\lambda-2n)h}\equiv 0, \mo{\lambda},\]
wo die Summe \(\sum\) ebenfalls für alle diejenigen Werthe des \(h\) aus der Reihe der Zahlen \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\) zu nehmen ist, welche der Bedingung \(\gamma_{\mu-h}+\gamma_{\mu-h+\operatorname{ind} r}>\lambda\) genügen, und wo \(n\) einen jeden der Werthe \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\) haben kann. Die Summe \(\sum\gamma^{(\lambda-2n)h}\) erhält man nun unmittelbar aus der oben \Go{or-25-s4b}{§. 4}. gefundenen Summe:
\[\sum\gamma^{(\lambda-2n)\lambda h}\equiv(-1)^{n}\left(1+r^{(\lambda-2n)\lambda}-(r+1)^{(\lambda-2n)\lambda}\right)B_{\frac{(2n-1)\lambda^{2}+1}{2}} \mo{\lambda^{2}}\]
welche für den einfachen Modul \(\lambda\) in
\[\sum\gamma^{(\lambda-2n)h}\equiv(-1)^{n}\left(1+r^{\lambda-2n}-(r+1)^{\lambda-2n}\right)\frac{B_{n}}{2n}, \mo{\lambda}\]
übergeht. Denselben Werth dieser Summe habe ich auch in der Abhandlung über die Ergänzungssätze zu den allgemeinen Reciprocitätsgesetzen in Crelles Journal Bd. 44, pag. \Go{or-f-K40-106}{106} direct hergeleitet. Weil man die beliebige Zahl \(r\) immer so wählen kann, daß \(1+r^{\lambda-2n}-(r+1)^{\lambda-2n}\) nicht congruent Null ist für den Modul \(\lambda\), so kann diese Summe nur in dem einen Falle congruent Null sein, wenn die Bernoullische Zahl \(B_{n}\) congruent Null ist, also nur für den einen Werth \(n=\nu\), für alle anderen Werthe des \(n\) hat man nothwendig
\[\frac{d_0^{\lambda-2n} l(x+e^{v}y)}{dv^{\lambda-2n}}\equiv 0, \mo{\lambda}.\]
Allen in dieser Form für \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\), mit Ausschluß von \(n=\nu\) enthaltenen \(\mu-2\) Congruenzen müssen also die Zahlen \(x\) und \(y\) genügen, wenn \(x^{\lambda}+y^{\lambda}+z^{\lambda}=0\) sein soll, ohne daß eine der Zahlen \(x\), \(y\), \(z\) durch \(\lambda\) theilbar ist, auch ist klar, daß sie ebenfalls den entsprechenden Congruenzen genügen müssen, welche man durch Vertauschung von \(x\), \(y\) und \(z\) aus diesen erhält.

Für den gegenwärtigen Zweck reicht es hin nur die beiden äußersten Werthe des \(n\), nämlich \(n=\mu-1=\frac{\lambda-3}{2}\) und \(n=\mu-2=\frac{\lambda-5}{2}\) in Betracht \NFolio{K48}{64}zu ziehen, welchen die Congruenzen
\[\begin{gathered}\frac{d_0^{3} l(x+e^{v}y)}{dv^{3}}\equiv 0, \mo{\lambda}\\ \frac{d^{5} l(x+e^{v}y)}{dv^{5}}\Sic{603}\equiv 0, \mo{\lambda}\end{gathered}\]
entsprechen, deren erste nur in dem einen Falle, wo \(\nu=\mu-1\), die zweite wenn \(\nu=\mu-2\) ist, nicht nothwendig Statt haben muß. Führt man die angedeuteten Differenziationen aus und setzt \(v=0\), so erhält man
\[\begin{aligned}\frac{d_0^{3} l(x+e^{v}y)}{dv^{3}}&=\frac{xy(x-y)}{(x+y)^{3}}\\ \frac{d_0^{5} l(x+e^{v}y)}{dv^{3}}\Sic{604}&=\frac{xy(x-y)(x^{2}-10xy+y^{2})}{(x+y)^{5}}\end{aligned}\]
Wenn nun \(\nu\) nicht gleich \(\mu-1\) ist, so muß nothwendig \(xy(x-y)\equiv 0\) sein, und weil \(x\) und \(y\) nicht durch \(\lambda\) theilbar sind, \(x\equiv y\) und durch Vertauschung des \(y\) und \(z\) erhält man hieraus auch \(x\equiv z\); da aber aus der Gleichung \(x^{\lambda}+y^{\lambda}+z^{\lambda}=0\) unmittelbar die Congruenz \(x+y+z\equiv 0, \mo{\lambda}\), folgt, so hat man \(3x\equiv 0\), und auch \(3y\equiv 0\), \(3z\equiv 0\), welches mit Ausnahme des hier nicht in Betracht kommenden Falles \(\lambda=3\) unmöglich ist. Es muß also nothwendig \(\nu=\mu-1\) sein d. h. es muß die \(\frac{\lambda-3}{2}^{\text{te}}\) Bernoullische Zahl diejenige sein, welche congruent Null ist, \(\mo{\lambda}\), wenn die Gleichung \(x^{\lambda}+y^{\lambda}+z^{\lambda}=\Sic{605}\) bestehen soll, ohne daß eine der Zahlen \(x\), \(y\), \(z\) durch \(\lambda\) theilbar ist. Diese Bedingung ist im wesentlichen dieselbe, welche \Name{Cauchy} in dem Compte rendu vom J. 1847, \(2^{\text{tes}}\) Semester p. 181 zuerst gefunden und so ausgedrückt hat: daß die Summe der Reihe \(1+2^{\lambda-4}+3^{\lambda-4}+\ldots\left(\frac{\lambda-1}{2}\right)^{\lambda-4}\) nothwendig durch \(\lambda\) theilbar sein muß.

Wenn nun wirklich \(\nu=\mu-1\) ist, welcher Fall möglicherweise eintreten kann, so muß man den \(5^{\text{ten}}\) Differenzialquotienten zu Hülfe nehmen, welcher alsdann nothwendig congruent Null sein muß, weil nicht zugleich \(\nu=\mu-1\) und \(\nu=\mu-2\) sein kann. Dieser giebt
\[(x-y)(x^{2}-10xy+y^{2})\equiv 0\]
und wenn \(y\) mit \(z\) vertauscht wird, auch
\[(x-z)(x^{2}-10xz+z^{2})\equiv 0.\]

Es kann nun erstens nicht \(x\equiv y\) sein, denn vermöge der Congruenz \(x+y+z\equiv 0\) würde hieraus \(z\equiv -2x\) folgen und durch Einsetzung dieses Werthes von \(z\) in die zweite Congruenz würde man \(3.25.x^{3}\equiv 0\) erhalten, \NFolio{K48}{65}welches unmöglich ist, wenn man die beiden hier nicht in Betracht kommenden Fälle \(\lambda=3\) und \(\lambda=5\) ausschließt.

Genau aus demselben Grunde kann auch nicht \(x\equiv z\) sein. Es bleibt also nur der eine Fall übrig wo
\[x^{2}-10xy+y^{2}\equiv 0 \text{ und } x^{2}-10xz+z^{2}\equiv 0.\]
Die zweite dieser Congruenzen giebt, wenn \(z\) vermittelst der Congruenz \(x+y+z\equiv 0\) eliminirt wird
\[12x^{2}+12xy+y^{2}\equiv 0\]
und wenn von dieser die erste Congruenz subtrahirt wird, so hat man \(11x\Sic{606}+22xy\equiv 0\) also \(11x(x+2y)\equiv 0\). Sieht man von dem hier ebenfalls nicht in Betracht kommenden Falle \(\lambda=11\) ab, so muß \(x\equiv -2y\) sein und wenn dieser Werth des \(x\) in \(x^{2}-10xy+y^{2}\equiv 0\) eingesetzt wird, so erhält man \(3.\Sic{607}25.y^{2}\equiv 0\), welches ebenfalls unmöglich ist. Die nothwendigen Bedingungen, damit \(x^{\lambda}+y^{\lambda}+z^{\lambda}=0\) sei, ohne daß eine der Zahlen \(x\), \(y\), \(z\) durch \(\lambda\) theilbar ist, können also, wenn eine einzige der ersten \(\frac{\lambda-3}{2}\) Bernoullischen Zahlen congruent Null für den Modul \(\lambda\) ist, niemals erfüllt werden. Es bleibt daher nur noch der Fall zu erörtern, daß eine der drei Zahlen \(x\), \(y\), \(z\) durch \(\lambda\) theilbar ist.

\Head{\SecMark{25-s8}{§ 8}§. 8.}
Anstatt der Gleichung
\[x^{\lambda}+y^{\lambda}+z^{\lambda}=0,\]
in welcher nun eine der Zahlen \(x\), \(y\), \(z\) durch \(\lambda\) theilbar, also \(z=\lambda^{k}z_{1}\) anzunehmen ist, lege ich der Untersuchung eine allgemeinere Gleichung für complexe Zahlen zu Grunde, nämlich folgende:
\[U^{\lambda}+V^{\lambda}=E(\alpha)(2-\alpha-\alpha^{-1})^{m\lambda}W^{\lambda},\]
in welcher die drei Zahlen \(U\), \(V\), \(W\) wirkliche complexe Zahlen sein sollen, und zwar solche, welche nicht die einfachen Wurzeln der Gleichung \(\alpha^{\lambda}=1\), sondern nur die zweigliedrigen Perioden derselben \(\alpha+\alpha^{-1}\), \(\alpha^{2}+\alpha^{-2}\), u. s. w. enthalten, welche also unverändert bleiben, wenn \(\alpha\) in \(\alpha^{-1}\) verwandelt wird; in welcher ferner \(E(\alpha)\) irgend eine Einheit bezeichnet und \(2-\alpha-\alpha^{-1}=(1-\alpha)(1-\alpha^{-1})\), einer von \(\mu=\frac{\lambda-1}{2}\) gleichen Faktoren des \(\lambda\), an die Stelle von \(\lambda\) getreten ist. Es ist klar, daß die Gleichung \(x^{\lambda}+y^{\lambda}+\lambda^{k\lambda}z_{1}^{\lambda}=0\) als specieller Fall in dieser enthalten ist, nämlich wenn \(U=x\), \(V=y\), \(W=-z_{1}\) und \(m=k\mu\) genommen, und die Einheit \(E(\alpha)\) so gewählt \NFolio{K48}{66}wird, daß
\[E(\alpha)(2-\alpha-\alpha^{-1})^{k\mu\lambda}=\lambda^{k\lambda}\]
ist, welches immer geschehen kann, weil \((2-\alpha-\alpha^{-1})^{\mu}\), abgesehen von einer Einheit, gleich \(\lambda\) ist. Außerdem ist von den drei complexen Zahlen \(U\), \(V\) und \(W\) anzunehmen, daß keine derselben durch \(1-\alpha\), den Primfaktor des \(\lambda\), theilbar ist, und von der Zahl \(m\), daß sie größer als Eins ist. Der Beweis der Unmöglichkeit dieser allgemeineren Gleichung wird daher nothwendig auch für jene speciellere gelten.

Zerlegt man nun \(U^{\lambda}+V^{\lambda}\) in seine Faktoren ersten Grades, so hat man
\[(U+V)(U+\alpha V)(U+\alpha^{2}V)\ldots(U+\alpha^{\lambda-1}V)=E(\alpha)(2-\alpha-\alpha^{-1})^{m\lambda}W^{\lambda}.\]
Die \(\lambda\) Faktoren von der Form \(U+\alpha^{r}V\) haben hier alle den gemeinschaftlichen Faktor \(1-\alpha\); denn da das Produkt derselben diesen Faktor enthält, so muß wenigstens eine der complexen Zahlen \(U+\alpha^{r}V\) denselben enthalten, und aus der identischen Gleichung
\[U+\alpha^{r}V=U+\alpha^{s}V+(\alpha^{r}-\alpha^{s})V\]
ersieht man, daß wenn \(U+\alpha^{r}V\) durch \(1-\alpha\) theilbar ist, auch jede andere Zahl \(U+\alpha^{s}V\) durch \(1-\alpha\) theilbar sein muß. Der Faktor \(1-\alpha\) ist auch \Sp{der größte} gemeinschaftliche Faktor aller dieser complexen Zahlen; denn aus den beiden identischen Gleichungen
\[\begin{aligned}(U+\alpha^{r}V)-(U+\alpha^{s}V)&=(\alpha^{r}-\alpha^{s})V\\ \text{und } \alpha^{r}(U+\alpha^{s}V)-\alpha^{s}(U+\alpha^{r}V)&=(\alpha^{r}-\alpha^{s})U\end{aligned}\]
folgt unmittelbar, daß der größte gemeinschaftliche Faktor von \(U+\alpha^{r}V\) und \(U+\alpha^{s}V\) zugleich auch gemeinschaftlicher Faktor von \((\alpha^{r}-\alpha^{s})V\) und \((\alpha^{r}-\alpha^{s})U\) sein muß, und weil \(U\) und \(V\) keinen gemeinschaftlichen Faktor haben, daß \(\alpha^{r}-\alpha^{s}\), oder was dasselbe ist, \(1-\alpha\) der größte gemeinschaftliche Faktor ist. Ferner folgt leicht, daß nur \Sp{eine} der complexen Zahlen \(U+\alpha^{r}V\) den Faktor \(1-\alpha\) \Sp{mehrmals} enthalten kann, und zwar nur die erste, nämlich \(U+V\), denn setzt man
\[U+\alpha^{r}V\equiv 0, \mo{(1-\alpha)^{2}}\]
so hat man, wenn \(\alpha\) in \(\alpha^{-1}\) verwandelt wird, wobei \(U\) und \(V\) unverändert bleiben und auch der Modul \((1-\alpha^{-1})^{2}\) derselbe ist als \((1-\alpha)^{2}\),
\[U+\alpha^{-r}V\equiv 0, \mo{(1-\alpha)^{2}}\]
welche beide Congruenzen zugleich nur für den einen Werth \(r=0\) bestehen können. Da nun das Produkt aller \(\lambda\) Faktoren von der Form \(U+\alpha^{r}V\) den Faktor \(2-\alpha-\alpha^{-1}\) genau \(m\lambda\) mal, also den Faktor \(1-\alpha\) genau \(2m\lambda\) mal \NFolio{K48}{67}enthält, und außer dem ersten \(U+V\) alle übrigen \(\lambda-1\) Faktoren den Faktor \(1-\alpha\), jeder nur einmal, enthalten, so folgt, daß \(U+V\) den Faktor \(1-\alpha\) genau \((2m\lambda-\lambda+1)\) mal enthalten muß, oder was dasselbe ist, den Faktor \(2-\alpha-\alpha^{-1}\) genau \((m\lambda-\mu)\) mal, wo \(\mu=\frac{\lambda-1}{2}\). Weil nun, abgesehen von den Faktoren \(1-\alpha\) oder \(2-\alpha-\alpha^{-1}\), die \(\lambda\) Faktoren \(U+V\), \(U+\alpha V\), \(U+\alpha^{2}V\), \(\ldots\) relative Primzahlen sind und das Produkt derselben, wenn man auch von der Einheit \(E(\alpha)\) absieht, eine \(\lambda^{\text{te}}\) Potenz ist, so müssen dieselben einzeln \(\lambda^{\text{te}}\) Potenzen sein, multiplicirt mit irgend welchen Einheiten, und man hat, indem man anstatt des in \(U+\alpha^{r}V\) enthaltenen Faktors \(1-\alpha\) den nur durch eine Einheit von ihm verschiedenen Faktor \(1-\alpha^{r}\) nimmt,
\[U+\alpha^{r}V=\varepsilon_{r}(\alpha)(1-\alpha^{r})\Theta_{r}(\alpha)^{\lambda} \tag{\(A\)}\]
für alle Werthe des \(r=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\), und
\[U+V=\varepsilon(\alpha)(2-\alpha-\alpha^{-1})^{m\lambda-\mu}T(\alpha)^{\lambda} \tag{\(B\)}\]
wo \(\varepsilon_{r}(\alpha)\) und \(\varepsilon(\alpha)\) Einheiten sind, \(\Theta_{r}(\alpha)\) eine die einzelnen Wurzeln der Gleichung \(\alpha^{\lambda}=1\) enthaltende complexe Zahl, \(T(\alpha)\) aber, weil es unverändert bleibt, wenn \(\alpha\) in \(\alpha^{-1}\) verwandelt wird, eine nur die zweigliedrigen Perioden dieser Einheitswurzeln enthaltende complexe Zahl ist.

Eliminirt man \(U\) aus den beiden Gleichungen (\(A\)) und (\(B\)) so erhält man folgenden Ausdruck des \(V\).
\[V=-\varepsilon_{r}(\alpha)\Theta_{r}(\alpha)^{\lambda}+\frac{\varepsilon(\alpha)(2-\alpha-\alpha^{-1})^{m\lambda-\mu}T(\alpha)^{\lambda}}{1-\alpha^{r}}\]
Verwandelt man in dieser Gleichung \(\alpha\) in \(e^{v}\), wo \(v\) eine Variable ist, und nimmt den \((\lambda-2\nu)^{\text{ten}}\) Differenzialquotienten des Logarithmen für den Werth \(v=0\), so erhält man
\[\frac{d_0^{\lambda-2\nu} l V(e^{v})}{dv^{\lambda-2\nu}}\equiv\frac{d_0^{\lambda-2\nu} l\varepsilon_{r}(e^{v})}{dv^{\lambda-2\nu}}+\frac{d_0^{\lambda-2\nu} l\left(\Theta_{r}(e^{v})^{\lambda}\right)}{dv^{\lambda-2\nu}}, \mo{\lambda}.\]
Der \((\lambda-2\nu)^{\text{te}}\) Differenzialquotient des \(l V(e^{v})\), für \(v=0\), ist aber da \(\lambda-2\nu\) ungrade ist und \(V(\alpha)=V(\alpha^{-1})\) nothwendig congruent Null für den Modul \(\lambda\); ebenfalls muß dieser Differenzialquotient von \(l\varepsilon_{r}(e^{v})\) congruent Null sein, wegen der allgemeinen Eigenschaft der Einheiten, nach welcher \(\varepsilon^{r}\Sic{608}(\alpha)=\alpha^{k}\varepsilon_{r}(\alpha^{-1})\) ist. Diese Congruenz ergiebt also
\[\frac{d_0^{\lambda-2\nu} l\left(\Theta_{r}(e^{v})^{\lambda}\right)}{dv^{\lambda-2\nu}}\equiv 0, \mo{\lambda},\]
und hieraus folgt nach dem im \Go{or-25-s6}{§. 6} bewiesenen Kriterium, daß die complexe Zahl \(\Theta\Sic{609}(\alpha)\), deren \(\lambda^{\text{te}}\) Potenz wirklich ist, selbst eine \Sp{wirkliche} complexe \NFolio{K48}{68}Zahl ist. Daß auch die complexe Zahl \(T(\alpha)\), welche nur die zweigliedrigen Perioden enthält eine \Sp{wirkliche} complexe Zahl ist, ergiebt sich unmittelbar aus dem Zusatze am Schlusse des \Go{or-25-s6}{§. 6}.

Verwandelt man nun in dem gefundenen Ausdrucke des \(V\), \(\alpha\) in \(\alpha^{-1}\) und bemerkt, daß dabei die Einheit \(\varepsilon(\alpha)\) ungeändert bleiben muß, welches aus der Gleichung (\(B\)) unmittelbar zu erkennen ist, so erhält man aus der Vergleichung dieses veränderten Ausdrucks des \(V\) mit dem unveränderten
\[\varepsilon_{r}(\alpha)\Theta_{r}(\alpha)^{\lambda}-\varepsilon_{r}(\alpha^{-1})\Theta_{r}(\alpha^{-1})^{\lambda}=\frac{\varepsilon(\alpha)(2-\alpha-\alpha^{-1})^{m\lambda-\mu}(1+\alpha^{r})T(\alpha)^{\lambda}}{1-\alpha^{r}}.\]
Weil \(\Theta_{r}(\alpha)\) eine \Sp{wirkliche} complexe Zahl ist, so ist die \(\lambda^{\text{te}}\) Potenz derselben einer nichtcomplexen ganzen Zahl congruent, nach dem Modul \(\lambda\), diese sei \(c\), so ist \(\Theta_{r}(\alpha)^{\lambda}\equiv c\), und ebenso \(\Theta_{r}(\alpha^{-1})^{\lambda}\equiv c\), macht man also aus dieser Gleichung eine Congruenz für den Modul \(\lambda\), so erhält man, wenn der gemeinschaftliche nicht durch \(\lambda\) theilbare Faktor \(c\) weggehoben wird:
\[\varepsilon_{r}(\alpha)-\varepsilon_{r}(\alpha^{-1})\equiv 0, \mo{\lambda},\]
woraus vermöge der allgemeinen Eigenschaft aller Einheiten, nach welcher \(\varepsilon_{r}(\alpha)=\alpha^{k}\varepsilon_{r}(\alpha^{-1})\) ist, unmittelbar folgt
\[\varepsilon_{r}(\alpha)=\varepsilon_{r}(\alpha^{-1}).\]
Dividirt man nun die obige Gleichung durch \(\varepsilon_{r}(\alpha)\), und nimmt \(2-\alpha-\alpha^{-1}=\alpha^{-1}(1-\alpha)^{2}\) so erhält man
\[\Theta_{r}(\alpha)^{\lambda}-\Theta_{r}(\alpha^{-1})^{\lambda}=\varepsilon'(\alpha)(1-\alpha)^{(2m-1)\lambda}T(\alpha)^{\lambda} \tag{\(C\)}\]
wo \(\varepsilon'(\alpha)\) eine Einheit ist. Da \(\Theta_{r}(\alpha)\) in dieser Gleichung, so wie auch in den vorhergehenden nur zur \(\lambda^{\text{ten}}\) Potenz erhoben vorkommt, so ist diese complexe Zahl noch in so fern unbestimmt, als sie mit irgend einer \(\lambda^{\text{ten}}\) Wurzel der Einheit, \(\alpha^{k}\), behaftet angenommen werden kann. Diese Wurzel \(\alpha^{k}\) soll nun so gewählt werden, daß \(\Theta_{r}(\alpha)\) einer nichtcomplexen ganzen Zahl congruent sei für den Modul \((1-\alpha)^{2}\) (m. vgl. Liouvilles Journal Bd. 16, pag. \Go{or-f-K39-489}{489}). Zerlegt man nun die linke Seite dieser Gleichung (\(C\)) in ihre lineären Faktoren von der Form \(\Theta_{r}(\alpha)-\alpha^{t}\Theta_{r}(\alpha^{-1})\), so wird eben so wie oben gezeigt, daß je zwei dieser \(\lambda\) Faktoren den größten gemeinschaftlichen Faktor \(1-\alpha\) haben, daß also \(\lambda-1\) derselben den Faktor \(1-\alpha\) jeder \Sp{einmal} enthalten und nur ein einziger ihn mehrmals enthalten kann. Man erkennt leicht, daß vermöge der Festsetzung daß \(\Theta_{r}(\alpha)\) für den Modul \((1-\alpha)^{2}\) einer nichtcomplexen Zahl congruent sein soll, dieser eine Faktor \(\Theta_{r}(\alpha)-\Theta_{r}(\alpha^{-1})\) ist \NFolio{K48}{69}und daß vermöge der Gleichung (\(C\)) dieser den Faktor \(1-\alpha\) genau \((2m-1)\lambda-\lambda+1=(2m-2)\lambda+1\) mal enthält. Weil nun endlich die \(\lambda\) lineären Faktoren in welche die linke Seite der Gleichung (\(C\)) zerfällt, abgesehen von den Faktoren \(1-\alpha\) relative Primzahlen sind und das Produkt derselben eine \(\lambda^{\text{te}}\) Potenz sein soll, so müssen dieselben einzeln \(\lambda^{\text{ten}}\) Potenzen, mit Einheiten multiplicirt, gleich sein und man hat
\[\Theta_{r}(\alpha)-\alpha^{t}\Theta_{r}(\alpha^{-1})=\varepsilon_{t}''(\alpha)(1-\alpha^{t})P_{t}(\alpha)^{\lambda}\]
für \(t=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\) und
\[\Theta_{r}(\alpha)-\Theta_{r}(\alpha^{-1})=\varepsilon''(\alpha)(1-\alpha)^{(2m-2)\lambda+1}Q(\alpha)^{\lambda}.\]
Eliminirt man \(\Theta_{r}(\alpha^{-1})\) aus diesen beiden Gleichungen und schreibt das Resultat als Congruenz nach dem Modul \((1-\alpha)^{(2m-2)\lambda}\), so hat man
\[\Theta_{r}(\alpha)\equiv\varepsilon_{t}''(\alpha)P_{t}(\alpha)^{\lambda}, \mo{(1-\alpha)^{(2m-2)\lambda}}\]
und wenn \(\alpha\) in \(\alpha^{-1}\) verwandelt wird:
\[\Theta_{r}(\alpha^{-1})\equiv\varepsilon_{r}''\Sic{610}(\alpha^{-1})P_{t}(\alpha^{-1})^{\lambda}, \mo{(1-\alpha)^{(2m-2)\lambda}}\]
also durch Multiplication dieser beiden Congruenzen:
\[\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1})\equiv\varepsilon_{t}''(\alpha)\varepsilon_{t}''(\alpha^{-1})\left(P_{t}(\alpha)P_{t}(\alpha^{-1})\right)^{\lambda}, \mo{(1-\alpha)^{(2m-2)\lambda}}\]
welche Congruenz, weil \(m>1\) ist und darum \((1-\alpha)^{(2m-2)\lambda}\) ein Vielfaches von \(\lambda\), auch in Beziehung auf den einfacheren Modul \(\lambda\) genommen werden kann. Die complexe Zahl \(P_{t}(\alpha)P_{t}(\alpha^{-1})\), deren \(\lambda^{\text{te}}\) Potenz wirklich ist, ist nach dem Zusatze am Schlusse des \Go{or-25-s6}{§. 6} selbst eine \Sp{wirkliche}. Ersetzt man nun die Wurzel \(\alpha\) durch die Variable \(e^{v}\) und nimmt den \(2\nu^{\text{ten}}\) Differenzialquotienten des Logarithmus für den Werth \(v=0\), so ist zunächst, weil \(P_{t}(\alpha)P_{t}(\alpha^{-1})\) wirklich ist:
\[\frac{d_0^{2\nu} l\left(P_{t}(e^{v})P_{t}(e^{-v})\right)^{\lambda}}{dv^{2\nu}}\equiv\lambda\frac{d_0^{2\nu} l\left(P_{t}(e^{v})P_{t}(e^{-v})\right)}{dv^{2\nu}}\equiv 0, \mo{\lambda},\]
und daher
\[\frac{d_0^{2\nu} l\left(\Theta_{r}(e^{v})\Theta_{r}(e^{-v})\right)}{dv^{2\nu}}\equiv\frac{d_0^{2\nu} l\left(\varepsilon_{t}''(e^{v})\varepsilon_{t}''(e^{-v})\right)}{dv^{2\nu}}, \mo{\lambda}\]
und weil nach dem zweiten der im \Go{or-25-s3}{§. 3} bewiesenen beiden Sätze der \(2\nu^{\text{te}}\) Differenzialquotient des Logarithmus einer jeden Einheit, in welcher \(\alpha\) in \(e^{v}\) verwandelt worden, für \(v=0\) der Null congruent ist nach dem Modul \(\lambda\), so hat man
\[\frac{d_0^{2\nu} l\left(\Theta_{r}(e^{v})\Theta_{r}e^{-v})\right)}{dv^{2\nu}}\Sic{611}\equiv 0, \mo{\lambda}\] \NFolio{K48}{70}und hieraus folgt endlich vermöge des ersten der im \Go{or-25-s3}{§. 3} bewiesenen Sätze, \Sp{daß die complexe Zahl \(\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1})\) durch Multiplikation mit einer passenden Einheit einer nichtcomplexen ganzen Zahl congruent gemacht werden kann nach dem Modul \(\lambda\).}

Nachdem nun dieser für den folgenden Beweis wichtige Punkt erledigt ist, wende ich mich zu den beiden Gleichungen (\(A\)) und (\(B\)) zurück. Wird in der Gleichung (\(A\)) \(\alpha\) in \(\alpha^{-1}\) verwandelt und die so erhaltene Gleichung mit der unveränderten multiplicirt, so erhält man:
\[U^{2}+(\alpha^{r}+\alpha^{-r})UV+V^{2}=\varepsilon_{r}(\alpha)\varepsilon_{r}(\alpha^{-1})(2-\alpha^{r}-\alpha^{-r})\left(\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1})\right)^{\lambda}\]
verwandelt man \(r\) in \(s\), so hat man ebenfalls:
\[U^{2}+(\alpha^{s}+\alpha^{-s})UV+V^{2}=\varepsilon_{s}(\alpha)\varepsilon_{s}(\alpha^{-1})(2-\alpha^{s}-\alpha^{-s})\left(\Theta_{s}(\alpha)\Theta_{s}(\alpha^{-1})\right)^{\lambda}\]
und wenn die Gleichung (\(B\)) zum Quadrate erhoben wird:
\[U^{2}+2UV+V^{2}=\varepsilon(\alpha)^{2}(2-\alpha-\alpha^{-1})^{2m\lambda-2\mu}T(\alpha)^{2\lambda}.\]
Eliminirt man nun aus diesen drei Gleichungen die beiden Größen \(U^{2}+U^{2}\Sic{612}\) und \(UV\), so erhält man nach einigen leichten Reductionen
\[\begin{gathered}\varepsilon_{r}(\alpha)\varepsilon_{r}(\alpha^{-1})\left(\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1})\right)^{\lambda}-\varepsilon_{s}(\alpha)\varepsilon_{s}(\alpha^{-1})\left(\Theta_{s}(\alpha)\Theta_{s}(\alpha^{-1})\right)^{\lambda}=\\ \frac{\varepsilon(\alpha)^{2}(2-\alpha-\alpha^{-1})^{2m\lambda-2\mu}(\alpha^{r}+\alpha^{-r}-\alpha^{s}-\alpha^{-s})T(\alpha)^{2\lambda}}{(2-\alpha^{r}-\alpha^{-r})(2-\alpha^{s}-\alpha^{-s})}.\end{gathered}\]
Da nun, wie gezeigt worden ist, \(\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1})\) und folglich auch \(\Theta_{s}(\alpha)\Theta_{s}(\alpha^{-1})\) durch Multiplikation mit passenden Einheiten nichtcomplexen Zahlen congruent gemacht werden können, nach dem Modul \(\lambda\), so seien \(A_{r}(\alpha)\) und \(A_{s}(\alpha)\) diese passenden Einheiten. Man setze ferner der Kürze wegen
\[A_{r}(\alpha)\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1})=T_{r}(\alpha), A_{s}(\alpha)\Theta_{s}(\alpha)\Theta_{s}(\alpha^{-1})=T_{s}(\alpha)\]
und
\[\frac{\varepsilon_{r}(\alpha)\varepsilon_{r}(\alpha^{-1})}{A_{r}(\alpha)^{\lambda}}=\mathfrak{e}_{r}(\alpha), \frac{\varepsilon_{s}(\alpha)\varepsilon_{s}(\alpha^{-1})}{A_{s}(\alpha)^{\lambda}}=\mathfrak{e}_{s}(\alpha)\]
so wird die gefundene Gleichung folgendermaaßen dargestellt
\[\mathfrak{e}_{r}(\alpha)T_{r}(\alpha)^{\lambda}-\mathfrak{e}_{s}(\alpha)T_{s}(\alpha)^{\lambda}=\frac{\varepsilon(\alpha)^{2}(2-\alpha-\alpha^{-1})^{2m\lambda-2\mu}(\alpha^{r}+\alpha^{-r}-\alpha^{s}-\alpha^{-s})T(\alpha)^{2\lambda}}{(2-\alpha^{r}-\alpha^{-r})(2-\alpha^{s}-\alpha^{-s})}\]
Auf der rechten Seite dieser Gleichung enthält das, was mit \(T(\alpha)^{2\lambda}\) multiplicirt ist den Faktor \(2-\alpha-\alpha^{-1}\) genau \((2m\lambda-2\mu-1)\) mal, oder weil \(2\mu-1\Sic{613}=\lambda\) ist, genau \((2m-1)\lambda\) mal, denn \(\alpha^{r}+\alpha^{-r}-\alpha^{s}-\alpha^{-s}\), so wie auch \(2-\alpha^{r}-\alpha^{-r}\) und \(2-\alpha^{s}-\alpha^{-s}\) enthalten diesen Faktor \(2-\alpha-\alpha^{-1}\) jede einmal; außerdem enthält dieser Ausdruck nur noch Einheiten. Dividirt \NFolio{K48}{71}man also durch die Einheit \(\mathfrak{e}_{r}(\alpha)\) so kann man dieselbe Gleichung auch so darstellen:
\[T_{r}(\alpha)^{\lambda}-\frac{\mathfrak{e}_{s}(\alpha)}{\mathfrak{e}_{r}(\alpha)}T_{s}(\alpha)^{\lambda}=E_{1}(\alpha)(2-\alpha-\alpha^{-1})^{(2m-1)\lambda}T(\alpha)^{2\lambda}\]
Macht man aus dieser Gleichung eine Congruenz nach dem Modul \(\lambda^{2}\), so erhält man
\[T_{r}(\alpha)^{\lambda}\equiv\frac{\mathfrak{e}_{s}(\alpha)}{\mathfrak{e}_{r}(\alpha)}T_{s}(\alpha)^{\lambda}, \mo{\lambda^{2}}.\]
Nun ist, wie oben gezeigt worden, \(T_{r}(\alpha)\) einer nichtcomplexen ganzen Zahl congruent für den Modul \(\lambda\), woraus folgt, daß \(T_{r}(\alpha)^{\lambda}\) einer nichtcomplexen Zahl congruent sein muß, für den Modul \(\lambda^{2}\); diese nichtcomplexe Zahl sei \(a\) und die entsprechende, welcher \(T_{s}(\alpha)^{\lambda}\) congruent sein muß nach dem Modul \(\lambda^{2}\) sei \(b\), so hat man
\[a\equiv\frac{\mathfrak{e}_{s}(\alpha)}{\mathfrak{e}_{r}(\alpha)}b, \mo{\lambda^{2}}\]
also die Einheit \(\frac{\mathfrak{e}_{s}(\alpha)}{\mathfrak{e}_{r}(\alpha)}\) ist einer nichtcomplexen Zahl congruent nach dem Modul \(\lambda^{2}\). Wenn nun zu den beiden Voraussetzungen, welche im \Go{or-25-s1}{§. 1} gemacht worden sind, noch als dritte Voraussetzung angenommen wird, \Sp{daß die \(\nu\lambda^{\text{te}}\) Bernoullische Zahl nicht durch \(\lambda^{3}\) theilbar sein soll}, so folgt, vermöge des im \Go{or-25-s2}{§. 2} bewiesenen Satzes, daß diese Einheit nothwendig eine \(\lambda^{\text{te}}\) Potenz einer andern Einheit sein muß, also
\[\frac{\mathfrak{e}_{s}(\alpha)}{\mathfrak{e}_{r}(\alpha)}=\mathfrak{E}(\alpha)^{\lambda}.\]
Setzt man nun
\[T_{r}(\alpha)=U_{1}, -\mathfrak{E}(\alpha)T_{s}(\alpha)=V_{1}, T(\alpha)^{2}=W_{1}\]
so hat man endlich
\[U_{1}^{\lambda}+V_{1}^{\lambda}=E_{1}(\alpha)(2-\alpha-\alpha^{-1})^{(2m-1)\lambda}W_{1}^{\lambda}\]
eine Gleichung genau von derselben Form als die vorgegebene. Die vorgegebene Gleichung zieht nun nicht nur diese eine, sondern mit ihr zugleich eine unendliche Reihe von Gleichungen derselben Form nach sich, weil auf die neu entstandene Gleichung immer wieder dieselbe Methode angewendet werden kann. Daß diese unendliche Reihe von Gleichungen auf einen Widerspruch führt, läßt sich hier minder leicht aus der Vergleichung der Größe der Normen der complexen Zahlen \(U\), \(V\), \(W\) mit den Normen von \(U_{1}\), \(V_{1}\), \(W_{1}\) nachweisen, als durch die Vergleichung der Anzahl aller verschiedenen idealen Primfaktoren, welche die complexe Zahl \(W\) enthält mit der Anzahl \NFolio{K48}{72}aller verschiedenen in \(W_{1}\) enthaltenen Primfaktoren, und zwar einfach durch den Nachweis, daß \(W_{1}\) nothwendig weniger verschiedene ideale Primfaktoren enthalten muß als \(W\). Dies ergiebt sich sehr leicht aus den beiden Gleichungen (\(A\)) und (\(B\)), aus welchen man zunächst
\[W=T(\alpha)\Theta_{1}(\alpha)\Theta_{2}(\alpha)\Theta_{3}(\alpha)\ldots\Theta_{\lambda-1}(\alpha)\]
hat. Weil nun die complexen Zahlen \(T(\alpha)\), \(\Theta_{1}(\alpha)\), \(\Theta_{2}(\alpha)\) \(\ldots\) je zwei relative Primzahlen sind, so folgt daß \(T(\alpha)\) nur in dem einen Falle, alle verschiedenen idealen Primfaktoren des \(W\) enthalten kann, wenn die \(\lambda-1\) complexen Zahlen \(\Theta_{1}(\alpha)\), \(\Theta_{2}(\alpha)\) \(\ldots\) \(\Theta_{\lambda-1}(\alpha)\) alle nur complexe Einheiten sind, oder was dasselbe ist, wenn
\[\frac{U+\alpha^{r}V}{1-\alpha^{r}}\]
eine complexe Einheit ist, für alle Werthe des \(r=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\). Wegen der allgemeinen Eigenschaft aller complexen Einheiten, nach welcher \(E(\alpha)=\alpha^{k}E(\alpha^{-1})\) ist, müßte also sein
\[\frac{U+\alpha^{r}V}{1-\alpha^{r}}=\frac{\alpha^{k}(U+\alpha^{-r}V)}{1-\alpha^{-r}}\]
oder wenn man diese Gleichung vereinfacht:
\[U(1+\alpha^{k+r})+V(\alpha^{k}+\alpha^{r})=0,\]
und weil nach der Gleichung (\(B\)), \(U+V\equiv 0, \mo{\lambda}\) ist, so müßte
\[1+\alpha^{k+r}-(\alpha^{k}+\alpha^{r})\equiv 0, \mo{\lambda}\]
sein, oder
\[(1-\alpha^{k})(1-\alpha^{r})\equiv 0, \mo{\lambda},\]
welches unmöglich ist, wenn man von dem einen Falle \(\lambda=3\) absieht, denn \(k=0\) kann nicht Statt haben, weil sonst \(U+V=0\) sein müßte. Also \(T(\alpha)\) enthält weniger verschiedene ideale Primfaktoren in sich als \(W\), und weil \(W_{1}=T(\alpha)^{2}\) ist, so enthält \(W_{1}\) nur alle verschiedene Primfaktoren des \(T(\alpha)\), also weniger als \(W\), was zu beweisen war. In der unendlichen Reihe von Gleichungen, welche die vorgegebene Gleichung nach sich zieht, müßte also in der Reihe der complexen Zahlen \(W\), \(W_{1}\), \(W_{2}\), \(W_{3}\) und so fort in's unendliche jede folgende eine kleinere Anzahl idealer Primfaktoren enthalten als die vorhergehende, es müßte also, weil die in \(W\) enthaltene Anzahl idealer Primfaktoren eine endliche ist, eine von dieser Zahl anfangende unendliche Reihe absoluter ganzer Zahlen geben, in welcher jede folgende kleiner als die vorhergehende wäre, welches unmöglich ist.

\NFolio{K48}{73}Hiermit ist also die Richtigkeit des Fermatschen Satzes bewiesen für alle diejenigen \(\lambda^{\text{ten}}\) Potenzen, in welchen \(\lambda\) folgenden drei Bedingungen genügt:

1. daß der erste Faktor der Klassenanzahl der aus den \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildeten idealen complexen Zahlen den Faktor \(\lambda\) \Sp{einmal} enthält und mithin \Sp{eine} der ersten \(\frac{\lambda-3}{2}\) Bernoullischen Zahlen (die \(\nu^{\text{te}}\)) congruent Null ist für den Modul \(\lambda\).

2. daß es irgend einen complexen idealen Modul gebe, für welchen die bestimmte Einheit \(E_{\nu}(\alpha)\) einer \(\lambda^{\text{ten}}\) Potenz nicht congruent sei.

3. daß die \(\nu\lambda^{\text{te}}\) Bernoullische Zahl nicht durch \(\lambda^{3}\) theilbar sei.

Es ist nicht schwer, aber namentlich für größere Werthe des \(\lambda\) etwas langwierig, diejenigen Zahlen \(\lambda\), für die irgend welche der ersten \(\frac{\lambda-3}{2}\) Bernoullischen Zahlen durch \(\lambda\) theilbar sind, zu prüfen, ob sie diesen drei Bedingungen genügen. Diese Prüfung habe ich für die drei Zahlen \(\lambda=37\), \(\lambda=59\) und \(\lambda=67\) wirklich ausgeführt, und habe gefunden, daß für dieselben diese drei Bedingungen wirklich erfüllt sind, wodurch die Richtigkeit des Fermatschen Satzes nun für alle Potenzen, deren Exponenten innerhalb des ersten Hunderts liegen, bewiesen ist. Daß diese drei Zahlen die erste Bedingung erfüllen, im ersten Faktor der Klassenanzahl \Sp{einmal} enthalten zu sein, geht unmittelbar aus den von mir früher berechneten Zahlenwerthen dieses ersten Faktors der Klassenanzahl für alle Primzahlen \(\lambda\) innerhalb des ersten Hunderts hervor, welche in Liouville's Journal Bd. 16, pag. \Go{or-f-K39-473}{473} gegeben sind, es handelte sich also nur noch um die Untersuchung der zweiten und der dritten Bedingung. Für \(\lambda=37\), wo die sechzehnte Bernoullische Zahl durch \(37\) theilbar ist, also \(\nu=16\), ist der ideale Primfaktor der Zahl \(149\) ein solcher, für welchen als Modul \(\operatorname{Ind} E_{16}(\alpha)\) nicht congruent Null ist, und zwar ist \(\operatorname{Ind} E_{16}(\alpha)\equiv 24, \mo{37}\), in Beziehung auf denjenigen idealen Primfaktor der Zahl \(149\), welcher zur Substitution \(\alpha=17\) gehört, wenn die in \(E_{16}(\alpha)\) enthaltene primitive Wurzel von \(37\), \(\gamma=2\) gewählt wird. Ferner ist die \(16.37^{\text{te}}\) Bernoullische Zahl nicht congruent Null, sondern congruent \(35.37.37\) nach dem Modul \((37)^{3}\). Für \(\lambda=59\), wo \(\nu=22\), ist in Beziehung auf denjenigen idealen Primfaktor der Primzahl \(709\), welcher zur Substitution \(\alpha=385\) gehört, und für \(\gamma=2\), \(\operatorname{Ind} E_{22}(\alpha)\equiv 50; \mo{59}\), und die \(22.59^{\text{te}}\) Bernoullische Zahl congruent \(41.59.59\) nach dem Modul \((59)^{3}\). Endlich für \(\lambda=67\), wo \(\nu=29\), ist für denjenigen idealen Primfaktor der Primzahl \(269\), \NFolio{K48}{74}welcher zur Substitution \(\alpha=47\) gehört und für \(\gamma=2\), \(\operatorname{Ind} E_{29}(\alpha)\equiv 4 \mo{67}\), und die \(29.67^{\text{te}}\) Bernoullische Zahl ist congruent \(49.67.67\Sic{614}\) nach dem Modul \((67)^{3}\). Die Berechnung der Indices der Einheit \(E_{\nu}(\alpha)\) habe ich mit Hülfe des \emph{Canon arithmeticus} ausgeführt, die Untersuchung der sehr hohen Bernoullischen Zahlen aber durch besondere Kunstgriffe, welche hier näher zu entwickeln zu weitläufig sein würde. Alle diese Rechnungen sind entweder so eingerichtet worden, daß sie die Controlle ihrer Richtigkeit in sich selbst hatten, oder sie sind auf zwei verschiedene Weisen ausgeführt worden, so daß die Richtigkeit derselben verbürgt werden kann.

\selectlanguage{german}\frenchspacing
\UnitStart{26}{PAPER 26}{26. Reciprocitätsgesetze, erste Mittheilung (1859)}
\Source{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1858 (printed 1859), pp.~158--171}
\OurTitle{Über die allgemeinen Reciprocitätsgesetze der Potenzreste}
\NFolio{K50}{158}\Center{18. Februar. Gesammtsitzung der Akademie.}
Hr. \Name{Kummer} las den ersten Theil einer Abhandlung „\Sp{Über die allgemeinen Reciprocitätsgesetze der Potenzreste.}“

In dieser Abhandlung giebt er den ersten strengen Beweis der Reciprocitätsgesetze in der Ausdehnung wie er sie, als durch Induktion gefunden, der Akademie bereits im Mai 1850 mitgetheilt hat, nämlich für die Reste und Nichtreste \(\lambda\)ter Potenzen, wo \(\lambda\) Primzahl und nur der einzigen Bedingung unterworfen ist, daß sie nicht in einer der ersten \(\frac{1}{2}(\lambda-3)\) Bernoullischen Zahlen als Faktor des Zählers enthalten sei. Dieser Beweis beruht der Hauptsache nach auf den Principien des zweiten Gaußischen Beweises des quadratischen Reciprocitätsgesetzes in den \emph{Disquisitiones arithmeticae, sectio quinta}, und kann als eine Verallgemeinerung desselben angesehen werden. So wie nämlich aus der Theorie der quadratischen Formen und zwar aus der Vergleichung der wirklich vorhandenen \emph{Genera} derselben mit denen, welche möglicherweise Statt haben könnten bei Gauß das \emph{theorema fundamentale} gefolgert wird, so werden hier zum Beweise des unter den Resten und Nichtresten der \(\lambda\)ten Potenzen \NFolio{K50}{159}Statt findenden Reciprocitätsgesetzes bestimmte Formen des \(\lambda\)ten Grades mit \(\lambda\) Unbestimmten angewendet, oder vielmehr die solchen Formen entsprechenden wirklichen und idealen complexen Zahlen.

Die Theorie der für diesen Zweck zu benutzenden complexen Zahlen hat die Theorie der aus den Wurzeln der Gleichung \(\alpha^{\lambda}=1\) gebildeten zur Grundlage. Als höhere Irrationalitäten enthalten diese complexen Zahlen außerdem die Wurzeln einer Gleichung des \(\lambda\)ten Grades, deren Coefficienten complexe Zahlen jener niederen Theorie sind, und zwar einer solchen Gleichung, welche sich auf die reine Gleichung des \(\lambda\)ten Grades
\[\EqKey{or-eq-1176-1}w^{\lambda}=D(\alpha) \tag*{1}\]
zurückführen läßt. Die Zahl \(D(\alpha)\), welche als eine \Sp{wirkliche} der Bedingung \(D(\alpha)\equiv 1, \mo{(1-\alpha)}\), genügende complexe Zahl der niederen Theorie angenommen wird, ist die Determinante der höheren Theorie. Aus einer Wurzel \(w\) der Gleichung \Go{or-eq-1176-1}{(1)} wird nun folgender rationale und ganze Ausdruck gebildet
\[z=(1-\alpha)(1+w+w^{2}+\cdots+w^{\lambda-1}) \tag*{2}\]
oder
\[z=\frac{(1-\alpha)\left(1-D(\alpha)\right)}{1-w},\]
welcher selbst eine Wurzel folgender Gleichung des \(\lambda\)ten Grades ist:
\[\EqKey{or-eq-1176-3}z^{\lambda}-\lambda\varrho z^{\lambda-1}+\frac{\lambda(\lambda-1)}{1\cdot 2}\varrho^{2}\left(1-D(\alpha)\right)z^{\lambda-2}-\ldots-\varrho^{\lambda}\left(1-D(\alpha)\right)^{\lambda-1}=0 \tag*{3}\]
wo der Kürze wegen \(1-\alpha\) durch \(\varrho\) bezeichnet ist. Die \(\lambda\) verschiedenen Wurzeln dieser Gleichung sind in folgender Form enthalten:
\[z_{\varkappa}=\frac{\varrho\left(1-D(\alpha)\right)}{1-w\alpha^{\varkappa}} \tag*{4}\]
für \(\varkappa=0\), \(1\), \(2\) \(\ldots\) \((\lambda-1)\). Es wird nun bewiesen, daß jede ganze rationale Funktion der Wurzeln \(z\), \(z_{1}\), \(z_{2}\), \(\ldots\) \(z_{\lambda-1}\) als lineare Funktion dieser Wurzeln sich darstellen läßt und demgemäß wird den aus der Gleichung \Go{or-eq-1176-3}{(3)} hervorgehenden complexen Zahlen, welche kurz als complexe Zahlen in \(z\) bezeichnet werden, folgende Form gegeben:
\NFolio{K50}{160}\[F(z)=C+Az+A_{1}z_{1}+A_{2}z_{2}+\ldots+A_{\lambda-1}z_{\lambda-1} \tag*{5}\]
wo \(C\), \(A\), \(A_{1}\) \(\ldots\) \(A_{\lambda-1}\) als einzige Irrationalität die Einheitswurzel \(\alpha\) enthalten, also complexe Zahlen in \(\alpha\) sind.

Jede ganze complexe Zahl \(F(z)\) läßt sich wie leicht zu sehen auch in folgende Form bringen:
\[F(w)=B+B_{1}w+B_{2}w^{2}+\ldots+B_{\lambda-1}w^{\lambda-1}\]
wo \(B\), \(B_{1}\), \(\ldots\) \(B_{\lambda-1}\) ganze complexe Zahlen in \(\alpha\) sind. Nennt man nun einen Ausdruck \(F(w)\) von dieser Form eine complexe Zahl in \(w\), so ist jede ganze complexe Zahl in \(z\) zugleich eine ganze complexe Zahl in \(w\). Man kann auch umgekehrt jede ganze complexe Zahl in \(w\) als complexe Zahl in \(z\) darstellen, aber im allgemeinen nicht als \Sp{ganze}, sondern nur als gebrochene, weil die Ausdrücke von \(w\), \(w^{2}\) \(\ldots\) \(w^{\lambda-1}\) durch \(z\), \(z_{1}\), \(\ldots\) \(z_{\lambda-1}\) die Zahl \(\lambda\) in den Nennern enthalten. Damit eine ganze complexe Zahl in \(w\) auch eine \Sp{ganze} complexe Zahl in \(z\) sei, muß unter den Coefficienten derselben ein System von \(\lambda-1\) Bedingungs-Congruenzen für die Moduln \(\varrho\), \(\varrho^{2}\), \(\varrho^{3}\) \(\ldots\) \(\varrho^{\lambda-1}\), Statt haben. Die ganzen complexen Zahlen in \(w\) sind daher die allgemeineren, die ganzen complexen Zahlen in \(z\) die specielleren; alle Eigenschaften jener müssen auch diesen zukommen, aber diese haben außerdem gewisse besondere Eigenschaften für sich, und zwar sind es grade diese besonderen Eigenschaften der complexen Zahlen in \(z\), welche für die Ergründung der allgemeinen Reciprocitätsgesetze von der größten Wichtigkeit sind.

Zu denjenigen Eigenschaften, welche die complexen Zahlen in \(z\) mit denen in \(w\) gemein haben, gehören die idealen Primfaktoren, welche für beide Theorien dieselben sind, bei deren Untersuchung daher die Form der complexen Zahlen in \(w\) als die einfachere zu Grunde gelegt wird. Bei der Frage wie die Primzahlen in \(\alpha\) in der Theorie der complexen Zahlen in \(w\) weiter zu zerlegen sind, damit man die wahren Primfaktoren in dieser höheren Theorie erhalte, sind zunächst diejenigen bestimmten Primfaktoren von der Form \(f(\alpha)\), welche in \(\lambda D(\alpha)\) enthalten sind auszusondern und alsdann die übrigen in zwei besondere Arten zu unterscheiden, je nachdem für sie \(D(\alpha)\) ein Nichtrest oder ein Rest einer \(\lambda\)ten Potenz ist. Von den complexen Primzahlen der ersten Art, welche durch \(\psi(\alpha)\) bezeichnet werden, für welche also nach dem Legendre'schen Zeichen, \NFolio{K50}{161}wenn dasselbe auf \(\lambda\)te Potenzreste angewendet wird, \(\left(\frac{D(\alpha)}{\psi(\alpha)}\right)\) nicht \(=1\) ist, wird gezeigt, daß sie auch in der Theorie der complexen Zahlen in \(w\) überall als Primzahlen anzusehen sind. Von den mit \(\varphi(\alpha)\) zu bezeichnenden complexen Primzahlen der zweiten Art, für welche \(\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=1\) ist, wird gezeigt, wie sie in der Theorie der complexen Zahlen in \(w\) in \(\lambda\) ideale Primfaktoren zerlegt werden und wie jeder dieser Primfaktoren zu einer der \(\lambda\) Wurzeln der Congruenz
\[\xi^{\lambda}\equiv D(\alpha), \mo{\varphi(\alpha)}, \tag*{6}\]
gehört, auch werden die in einer gegebenen wirklichen complexen Zahl \(F(w)\) oder \(F(z)\) enthaltenen idealen Primfaktoren durch Congruenzbedingungen überall vollständig bestimmt.

Eine Definition der idealen Primfaktoren der in \(\lambda D(\alpha)\) enthaltenen complexen Primzahlen von der Form \(f(\alpha)\) wird nicht gegeben und zwar nicht allein darum weil sie für den vorliegenden Zweck entbehrlich ist, sondern hauptsächlich auch darum, weil diese complexen Primzahlen von der Form \(f(\alpha)\) in der höheren Theorie der complexen Zahlen in \(w\) oder \(z\) im allgemeinen in wahre ideale Primfaktoren sich gar nicht zerlegen lassen, welche im vollen Sinne diesen Namen verdienen.

In Betreff der Äquivalenz der idealen Zahlen macht sich zuerst die Besonderheit der complexen Zahlen in \(z\) geltend. Wenn nämlich unter idealen complexen Zahlen in dieser höheren Theorie nur solche verstanden werden, welche aus den vollständig definirten idealen Primfaktoren zusammengesetzt sind, deren in Beziehung auf \(w\) oder \(z\) genommene Normen also keine Faktoren des \(\lambda D(\alpha)\) enthalten, und wenn zwei ideale complexe Zahlen der höheren Theorie als äquivalent definirt werden, wenn sie mit einer und derselben dritten zusammengesetzt \Sp{wirkliche} complexe Zahlen als Produkte ergeben: so ist diese Bedingung eine andere wenn diese Produkte der idealen Zahlen wirkliche complexe Zahlen in \(z\) sein müssen, als wenn nur verlangt wird, daß sie wirkliche complexe Zahlen in \(w\) sein sollen. Alle äquivalenten idealen Zahlen in \(z\) sind nothwendig auch äquivalent in \(w\), aber nicht umgekehrt. In der ersteren Theorie sind mehr verschiedene Klassen idealer Zahlen vorhanden, als in der \NFolio{K50}{162}letzteren, denn alle diejenigen wirklichen Zahlen in \(w\), welche in \(z\) sich nicht als ganze, sondern nur als gebrochene, mit dem Nenner \(\lambda\) oder \(\varrho^{\varkappa}\) darstellen lassen, sind in der Theorie der Zahlen in \(z\) nur \Sp{ideal}. Die beiden Theorieen der complexen Zahlen in \(z\) und in \(w\) stehen überhaupt genau in demselben Verhältnisse zu einander, wie in der Gaußischen Theorie der quadratischen Formen der \emph{ordo primitivus} zu einem \emph{ordo derivatus}.

Wenn nun alle äquivalenten idealen Zahlen in \(z\), (welche nur aus den vollständig definirten idealen Primfaktoren bestehen) einer und derselben Klasse, nichtäquivalente aber verschiedenen Klassen zugetheilt werden, so erhält man für eine jede gegebene Determinante \(D(\alpha)\) eine endliche bestimmte Anzahl verschiedener Klassen. Die weitere Eintheilung dieser Klassen in die \emph{Genera} beruht alsdann auf den Charakteren, welche den verschiedenen Klassen der idealen Zahlen, sowohl in Beziehung auf den Modul \(\lambda\), als auch in Beziehung auf alle verschiedenen Primzahlen, welche in der Determinante \(D(\alpha)\) enthalten sind, zukommen. Wenn \(\varphi(z)\) eine ideale complexe Zahl in \(z\) bezeichnet und die Norm derselben, nämlich das Produkt der \(\lambda\) conjugirten zu \(\varphi(z)\), als complexe Zahl in \(\alpha\), durch \(\varphi(\alpha)\) bezeichnet wird, so haben alle äquivalenten idealen Zahlen \(\varphi(z)\), also alle einer und derselben Klasse angehörenden, folgende gemeinsame Charaktere in Beziehung auf den Modul \(\lambda\):
\[\begin{aligned}\frac{d_0^{3} l\varphi(e^{v})}{dv^{3}}&\equiv c_{3}\\ \frac{d_0^{5} l\varphi(e^{v})}{dv^{5}}&\equiv c_{5}\\ \frac{d_0^{\lambda-2} l\varphi(e^{v})}{dv^{\lambda-2}}&\equiv c_{\lambda-2}\\ \frac{1-N\varphi(\alpha)}{\lambda}&\equiv c_{\lambda-1}\end{aligned}\quad \mo{\lambda} \tag*{7}\]
und folgende Charaktere in Beziehung auf alle verschiedenen Primfaktoren der Determinante \(D(\alpha)\), welche durch \(f(\alpha)\), \(f_{1}(\alpha)\), \(\ldots\) bezeichnet werden sollen:
\[\begin{gathered}\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\alpha^{\varkappa}\\ \left(\frac{\varphi(\alpha)}{f_{1}(\alpha)}\right)=\alpha^{\varkappa_{1}}\\ \text{etc.}\end{gathered}\Sic{615}\] \NFolio{K50}{163}nämlich für alle idealen Zahlen derselben Klasse haben \(c_{3}\), \(c_{5}\), \(\ldots\) \(c_{\lambda-2}\), \(c_{\lambda-1}\) und \(\varkappa\), \(\varkappa_{1}\), \(\ldots\) dieselben Werthe nach dem Modul \(\lambda\). Die Charaktere \(c_{3}\), \(c_{5}\), \(\ldots\) \(c_{\lambda-2}\), \(c_{\lambda-1}\) sind von den Einheiten, mit welchen \(\varphi(\alpha)\), als Norm der idealen complexen Zahl \(\varphi(z)\), beliebig behaftet sein kann, vollkommen unabhängig. Diese sind darum an sich feste Charaktere. Die Charaktere \(\varkappa\), \(\varkappa_{1}\), \(\ldots\) aber ändern im allgemeinen ihre Werthe, wenn \(\varphi(\alpha)\) mit anderen Einheiten behaftet gewählt wird; damit diese zu festen Charakteren werden, muß über \(\varphi(\alpha)\) noch eine Festsetzung getroffen werden, und zwar die, daß die Norm der idealen Zahlen \(\varphi(z)\) stets in der \Sp{primären} Form genommen werden soll, welche durch folgende zwei Bedingungen bestimmt ist: erstens, daß \(\varphi(\alpha)\) einer nicht complexen ganzen Zahl congruent sei, nach dem Modul \((1-\alpha)^{2}=\varrho^{2}\), zweitens daß \(\varphi(\alpha)\varphi(\alpha^{-1})\) einer nichtcomplexen ganzen Zahl congruent sei, nach dem Modul \(\lambda\). Zu bemerken ist noch, daß in den Fällen, wo die Norm \(\varphi(\alpha)\) eine in der Theorie der complexen Zahlen in \(\alpha\) \Sp{ideale} Zahl ist, deren \(h\)te Potenz wirklich ist, für \(\varphi(\alpha)\) der Ausdruck \(\sqrt[h]{\varphi(\alpha)^{h}}\) zu nehmen ist; dieser giebt alle Charaktere unzweideutig, sobald \(h\) nicht durch \(\lambda\) theilbar ist, welches nach der Voraussetzung, daß \(\lambda\) in keiner der ersten \(\frac{\lambda-3}{2}\) Bernoullischen Zahlen enthalten ist, nicht Statt hat. Die so dargestellte ideale Zahl \(\varphi(\alpha)\) heißt primär, wenn \(\varphi(\alpha)^{h}\) primär ist.

Die Anzahl der Einzelcharaktere ist gleich \(\frac{\lambda-1}{2}+r\), wenn \(r\) die Anzahl der verschiedenen in \(D(\alpha)\) enthaltenen complexen Primzahlen bezeichnet. Die Anzahl der Gesammt-Charaktere ist demnach gleich der \(\left(\frac{\lambda-1}{2}+r\right)\)ten Potenz von \(\lambda\), und dieses ist zugleich die Anzahl der angebbaren \emph{Genera}, wenn alle Klassen, welche dieselben Charaktere haben, zu einem \emph{Genus} gerechnet werden. Wegen des Umstandes aber, daß gewisse dieser angebbaren \emph{Genera} gar keine Klassen idealer Zahlen enthalten, sind von diesen die \Sp{wirklich vorhandenen} wohl zu unterscheiden. Die Ermittelung der Anzahl der wirklich vorhandenen \emph{Genera}, welche für den zu gebenden Beweis des allgemeinen Reciprocitätsgesetzes nothwendig ist, bildet den schwierigsten \NFolio{K50}{164}Theil der gegenwärtigen Untersuchung. Sie wird ähnlich wie bei Gauß mit Hülfe einer besonderen Art von Klassen der idealen Zahlen geleistet, welche den \emph{Classes ancipites} analog sind und darum mit dem Namen der \Sp{Ambigen} bezeichnet werden.

Eine \Sp{ambige} complexe Zahl in \(z\) wird eine solche genannt, welche ihren conjugirten äquivalent ist, eine ambige Klasse eine solche, welche nur ambige complexe Zahlen enthält. Die Untersuchung dieser Ambigen stützt sich nun hauptsächlich auf folgenden Satz: Jede ideale Ambige ist in einer wirklichen complexen Zahl \(f(z)\) so enthalten, daß \(f(z)\) alle idealen Primfaktoren enthält, aus welchen die Ambige besteht und außer diesen keinen der definirten idealen Primfaktoren weiter, deren Norm aber außer der Norm der Ambigen noch Faktoren von \(\lambda D(\alpha)\) enthalten kann. Die idealen Ambigen werden nun als in diesem Sinne in den wirklichen complexen Zahlen enthalten betrachtet und es wird zunächst gezeigt, daß wenn eine wirkliche complexe Zahl \(f(z)\) eine Ambige enthält, und man stellt \(f(z)\) als complexe Zahl in \(w\) dar, wobei eine Potenz von \(\varrho\) als gemeinschaftlicher Faktor aller Glieder heraustreten kann, so daß
\[f(z)=\varrho^{m}f(w) \tag*{9}\]
ist, die Norm von \(f(w)\) den Faktor \(\varrho\) nicht weiter enthalten kann. Die complexe Zahl \(f(w)\) ist nun eine solche, welche die in \(f(z)\) enthaltene Ambige ebenfalls enthält und welche von den fremdartigen complexen Faktoren \(\varrho\), der Zahl \(\lambda\), vollständig gereinigt ist.

Um die Zahl \(f(w)\), welche die Ambige enthält, weiter auch von den fremdartigen Faktoren des \(D(\alpha)\) zu befreien, muß man diese Determinante in ihre Primfaktoren zerlegen. Sei
\[D(\alpha)=f(\alpha)^{h}\cdot f_{1}(\alpha)^{h_{1}}\cdot f_{2}(\alpha)^{h_{2}}\ldots, \tag*{10}\]
wo \(f(\alpha)\), \(f_{1}(\alpha)\) u. s. w. die in \(D(\alpha)\) enthaltenen verschiedenen Primfaktoren bezeichnen, ferner
\[u^{\lambda}=f(\alpha)^{h}, u_{1}^{\lambda}=f_{1}(\alpha)^{h_{1}}, \text{ etc.} \tag*{11}\]
also
\[w=u\cdot u_{1}\cdot u_{2}\ldots\]
Es wird nun bewiesen, daß wenn \(f(w)\) eine Ambige enthält, diese complexe Zahl in \(w\) sich in folgender Form darstellen lassen muß:
\[f(w)=u^{n}u_{1}^{n_{1}}u_{2}^{n_{2}}\ldots f(u, u_{1}\Sic{616} u_{2}\ldots), \tag*{12}\] \NFolio{K50}{165}wo \(f(u, u_{1}, u_{2}\ldots)\) eine solche complexe Zahl in \(u\), \(u_{1}\), \(u_{2}\) \(\ldots\) ist, welche, wenn man von Faktoren \(\alpha^{\varkappa}\) absieht, die hinzutreten, bei allen Veränderungen dieser \(\lambda\)ten Wurzeln nur \(\lambda\) verschiedene Werthe erhält und deren Norm, nämlich das Produkt dieser \(\lambda\) verschiedenen conjugirten Werthe, keinen Faktor der Determinante \(D(\alpha)\) weiter enthält. Die complexe Zahl \(f(u, u_{1}, u_{2}\ldots)\) ist nun die in \(f(z)\) und in \(f(w)\) enthaltene ideale Ambige selbst, und zwar als wirkliche complexe Zahl in der Theorie der complexen Zahlen in \(u\), \(u_{1}\), \(u_{2}\) \(\ldots\) dargestellt, welche als eine höhere Stufe der complexen Zahlen in \(w\) anzusehen ist. In dem besonderen Falle, wo \(D(\alpha)\) nur \Sp{eine} Primzahl enthält, hat man \(u=w\) und \(u_{1}\), \(u_{2}\) \(\ldots\) kommen gar nicht vor, in diesem Falle also läßt sich jede ideale Ambige in \(z\) als wirkliche complexe Zahl in \(w\) darstellen.

Die Auffindung aller idealen Ambigen in \(z\) hat nun, da sie alle als wirkliche complexe Zahlen in \(u\), \(u_{1}\), \(u_{2}\) \(\ldots\) dargestellt werden können, keine besonderen Schwierigkeiten; die Untersuchung ihrer Äquivalenz aber, und die Aufstellung des vollständigen Systems der nichtäquivalenten Klassen der Ambigen, oder auch nur ihrer Anzahl, ist nicht so leicht durchzuführen. Hierzu gehört nämlich nothwendig die Kenntniß der Hauptsätze über die Einheiten dieser complexen Theorie, welche aus den von Hrn. \Name{Dirichlet} der Akademie im März des Jahres 1846 mitgetheilten Resultaten seiner Untersuchungen über die in der allgemeinen Theorie der zerlegbaren Formen vorkommenden Einheiten geschöpft wird. Mit Hülfe dieser Dirichletschen Sätze wird die genaue Anzahl der ambigen Klassen gleich \(\lambda^{\frac{\lambda-1}{2}+r-1}\) gefunden, also genau gleich dem \(\lambda\)ten Theile der Gesammtcharaktere oder was dasselbe ist, der \Sp{angebbaren} \emph{Genera}.

Nachdem dieser Hauptpunkt festgestellt ist, wird gezeigt, daß wenn die Anzahl der ambigen Klassen in der Theorie der complexen Zahlen in \(z\) durch \(A\) und die Anzahl aller Klassen durch \(H\) bezeichnet wird, das \emph{Genus principale}, nämlich dasjenige, dessen Charaktere alle congruent Null sind, nach dem Modul \(\lambda\), mindestens \(\frac{H}{A}\) Klassen enthalten muß. Da ferner leicht zu zeigen ist, daß alle wirklich vorhandenen \emph{Genera} nothwendig \NFolio{K50}{166}gleich viele Klassen enthalten, also jedes \Sp{mindestens} \(\frac{H}{A}\) Klassen, so folgt, daß die Anzahl der wirklich vorhandenen \emph{Genera} \Sp{höchstens} gleich \(A\) sein kann, also höchstens gleich dem \(\lambda\)ten Theile aller angebbaren \emph{Genera} oder Gesammt-Charaktere.

Das allgemeine Reciprocitätsgesetz kann aus diesem Satze nicht auf so einfache Weise gefolgert werden, als das \emph{theorema fundamentale} für die quadratischen Reste bei Gauß aus dem entsprechenden Satze für die quadratischen Formen abgeleitet wird, namentlich deshalb, weil hier nicht nur die Reste von den Nichtresten, sondern auch \(\lambda-1\) verschiedene Arten von Nichtresten unter einander zu unterscheiden sind. Wegen dieses Umstandes reicht auch der gefundene Satz, daß die Anzahl der wirklichen \emph{Genera} nicht größer ist, als der \(\lambda\)te Theil der möglichen, hier nicht aus, sondern es ist nöthig, daß die Anzahl der wirklichen \emph{Genera} genau gefunden werde, wozu andere Principien erforderlich sind, als welche Gauß zur Ergründung dieser wichtigen Frage für die quadratischen Formen angewendet hat. Es ist hier wieder die Beziehung der complexen Zahlen in \(z\) zu den beiden ihr übergeordneten Stufen der complexen Zahlen in \(w\) und derer in \(u\), \(u_{1}\), \(u_{2}\) \(\ldots\), welche in Verbindung mit dem bereits gefundenen Satze, die genaue Anzahl der wirklich vorhandenen \emph{Genera} ergiebt.

Da der besondere Fall, wo die Determinante \(D(\alpha)\) nur eine Potenz einer einzigen Primzahl ist, multiplicirt mit einer beliebigen Einheit, also
\[D(\alpha)=E(\alpha)f(\alpha)^{h}, \tag*{13}\]
wo der nicht durch \(\lambda\) theilbare Exponent \(h\) so zu wählen ist, daß wenn \(f(\alpha)\) \Sp{ideal} sein sollte, \(f(\alpha)^{h}\) und somit die Determinante \(D(\alpha)\), \Sp{wirklich} wird, zu dem Beweise des allgemeinen Reciprocitätsgesetzes \Sp{fast vollständig} ausreicht, so wird dieser zunächst behandelt. Es besteht in diesem Falle, in welchem nur die beiden Stufen der complexen Zahlen in \(z\) und derer in \(w\) Statt haben, außer den \(\frac{\lambda-1}{2}\) Charakteren, welche mit \(c_{3}\), \(c_{5}\), \(\ldots\) \(c_{\lambda-2}\), \(c_{\lambda-1}\) bezeichnet worden sind, nur ein einziger Charakter von der Form
\NFolio{K50}{167}\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\alpha^{\varkappa},\]
die Anzahl der wirklich vorhandenen \emph{Genera} ist also hier höchstens gleich \(\lambda^{\frac{\lambda-1}{2}}\), und sie wird genau gleich \(\lambda^{\frac{\lambda-1}{2}}\) sein, wenn für jedes beliebige System von Werthen der Charaktere \(c_{3}\), \(c_{5}\), \(\ldots\) \(c_{\lambda-2}\), \(c_{\lambda-1}\) eine ideale complexe Zahl gefunden werden kann welcher dieselben zukommen. Es wird nun untersucht, in wie weit die \Sp{wirklichen} complexen Zahlen in \(w\), welche ideale Zahlen in \(z\) sind, ausreichen um diese \emph{Genera} vollständig auszufüllen; weil aber die Aufgabe eine in \(w\) wirkliche complexe Zahl \(\varphi(w)\) zu finden, deren Norm, \(N\varphi(w)=\varphi(\alpha)\), den ersten \(\frac{\lambda-1}{2}\) Bedingungen, welche als Charaktere von \(\varphi(w)\) bezeichnet sind, nämlich:
\[\begin{aligned}\frac{d^{3} l\varphi(c^{v})}{dv^{3}}\Sic{617}\Sic{618}&\equiv c_{3}\\ \frac{d^{5} l\varphi(e^{v})}{dv^{5}}\Sic{619}&\equiv c_{5}\\ \frac{d_0^{\lambda-2} l\varphi(e^{v})}{dv^{\lambda-2}}&\equiv c_{\lambda-2}\\ \frac{1-N\varphi(\alpha)}{\lambda}&\equiv c_{\lambda-1}\end{aligned} \tag*{14}\]
nach dem Modul \(\lambda\) für alle beliebig gegebenen Werthe der Zahlen \(c_{3}\), \(c_{5}\), \(\ldots\) \(c_{\lambda-1}\) genügt, im allgemeinen unendlich viele Lösungen hat, so wird diese Aufgabe noch weiter so beschränkt, daß auch die Differenzialquotienten der Logarithmen von \(\varphi(\alpha)\)
\[\begin{aligned}\frac{d_0 l\varphi(e^{v})}{dv}&\equiv c_{1}\\ \frac{d_0^{2} l\varphi(e^{v})}{dv^{2}}&\equiv c_{2}\\ \frac{d_0^{4} l\varphi(e^{v})}{dv^{4}}&\equiv c_{4}\\ \frac{d_0^{\lambda-3} l\varphi(e^{v})}{dv^{\lambda-3}}&\equiv c_{\lambda-3}\end{aligned} \tag*{15}\]
gegebene Werthe nach dem Modul \(\lambda\) haben sollen. Als die nothwendige und zugleich auch hinreichende Bedingung der Lösbarkeit dieser Aufgabe ergiebt sich, unter der Voraussetzung \NFolio{K50}{168}daß die Determinante nicht die Eigenschaft hat, für den Modul \((1-\alpha)^{2}\) einer nicht complexen ganzen Zahl congruent zu sein, für die Zahlen \(c_{3}\), \(c_{5}\) \(\ldots\) \(c_{\lambda-1}\) und \(c_{1}\), \(c_{2}\), \(c_{4}\) \(\ldots\) \(c_{\lambda-3}\) folgende lineäre Congruenz:
\[\EqKey{or-eq-1188-16}\begin{aligned}&c_{1}d_{\lambda-1}-c_{2}d_{\lambda-2}+c_{3}d_{\lambda-3}-c_{4}d_{\lambda-4}+\ldots\\ &-c_{\lambda-1}d_{1}\equiv 0, \mo{\lambda},\end{aligned} \tag*{16}\]
in welcher die Coefficienten \(d_{1}\), \(d_{2}\), \(d_{3}\) \(\ldots\) \(d_{\lambda-1}\) folgende durch die Determinante \(D(\alpha)\) allein bestimmte, den Größen \(c_{1}\), \(c_{2}\) \(\ldots\) \(c_{\lambda-1}\) vollständig entsprechende Werthe haben
\[\begin{gathered}d_{n}\equiv\frac{d_0^{n} l D(e^{v})}{dv^{n}} \mo{\lambda},\\ \text{für } n=1, 2, 3, \ldots \lambda-2, \text{ und }\\ d_{\lambda-1}\equiv\frac{1-ND(\alpha)}{\lambda}, \mo{\lambda}.\end{gathered} \tag*{17}\]

Die gemachte Voraussetzung, daß \(D(\alpha)\) nach dem Modul \((1-\alpha)^{2}\) einer nichtcomplexen Zahl nicht congruent sein soll, ist mit der identisch, daß \(d_{1}\) nicht congruent Null sei für den Modul \(\lambda\).

Wenn nun die Charaktere \(c_{3}\), \(c_{5}\), \(\ldots\) \(c_{\lambda-2}\), \(c_{\lambda-1}\) allein gegeben sind, so kann durch passende Wahl der Zahlen \(c_{1}\), \(c_{2}\), \(c_{4}\), \(\ldots\) \(c_{\lambda-3}\) der Bedingungscongruenz \Go{or-eq-1188-16}{(16)} immer genügt werden, mit Ausnahme des einen Falles, wo die Determinante \(D(\alpha)\) so beschaffen ist, daß die \(\frac{\lambda-1}{2}\) Zahlen \(d_{3}\), \(d_{5}\), \(\ldots\) \(d_{\lambda-2}\), \(d_{\lambda-1}\) alle congruent Null sind, in welchem die Charaktere \(c_{3}\), \(c_{5}\), \(\ldots\) \(c_{\lambda-1}\) der Bedingungs-Congruenz
\[c_{3}d_{\lambda-3}+c_{5}d_{\lambda-5}+\ldots-c_{\lambda-1}d_{1}\equiv 0, \mo{\lambda},\]
genügen müssen, also nicht alle möglichen Werthe nach dem Modul \(\lambda\) annehmen können. Die Bedingung, daß die Zahlen \(d_{3}\), \(d_{5}\), \(\ldots\) \(d_{\lambda-1}\) alle congruent Null sind, stimmt, wie aus den in der Abhandlung in Crelle's Journal Bd. 44: \Sp{Über die Ergänzungssätze zu den allgemeinen Reciprocitätsgesetzen} bewiesenen Sätzen hervorgeht, vollkommen mit der überein, daß \(D(\alpha)\) Potenz einer solchen Primzahl \(f(a\Sic{620})\) ist, in Beziehung auf welche alle Einheiten ohne Ausnahme \(\lambda\)te Potenzreste sind. Das gefundene Resultat läßt sich also folgendermaßen aussprechen: Für alle beliebigen Werthe der Charaktere \(c_{3}\), \(c_{5}\), \(\ldots\) \(c_{\lambda-1}\) existiren wirkliche \emph{Genera}, wenn die Determinante \NFolio{K50}{169}\(D(\alpha)\) nicht die Eigenschaft hat, daß für den in ihr enthaltenen Primfaktor alle Einheiten \(\lambda\)te Potenzreste sind. Da die Anzahl dieser \emph{Genera} gleich \(\lambda^{\frac{\lambda-1}{2}}\) ist und, wie gezeigt worden, mehr wirkliche \emph{Genera} nicht Statt haben, so folgt, daß der besondere Charakter \(\varkappa\) in der Gleichung
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\alpha^{\varkappa}\]
durch die Charaktere \(c_{3}\), \(c_{5}\), \(\ldots\) \(c_{\lambda-1}\) vollkommen bestimmt ist.

Es sei nun \(\varphi(\alpha)\) irgend eine complexe Primzahl in \(\alpha\), in Beziehung auf welche die Determinante \(D(\alpha)\) ein \(\lambda\)ter Potenzrest ist, welche also als Norm einer idealen Zahl \(\varphi(z)\) angesehen werden kann, wenn sie, wie oben für die Normen der idealen Zahlen festgesetzt worden ist, \Sp{primär} genommen wird. Es seien auch die besonderen Werthe der Determinante \(D(\alpha)\) ausgeschlossen, welche eine Ausnahme in dem Satze über die Anzahl der wirklich vorhandenen \emph{Genera}, oder vielmehr nur in dem hier gegebenen Beweise desselben begründen würden. Die ideale Zahl \(\varphi(z)\), deren Norm \(\varphi(\alpha)\) ist, habe nun die beliebig bestimmten Charaktere \(c_{3}\), \(c_{5}\), \(\ldots\) \(c_{\lambda-2}\), \(c_{\lambda-1}\), so giebt es, wie gezeigt worden, eine in der Theorie der complexen Zahlen in \(w\) wirkliche Zahl \(F(w)\), welche als ideale Zahl in der Theorie der complexen Zahlen in \(z\) aufgefaßt, genau dieselben Charaktere hat als \(\varphi(z)\), welche also auch den letzten Charakter \(\varkappa\) mit ihr gemein haben muß. Die Norm von \(F(w)\), wie sie als Produkt der \(\lambda\) conjugirten in \(w\) wirklichen complexen Zahlen hervorgeht, ist aber im allgemeinen nicht primär, und muß insofern \(F(w)\), in seiner Eigenschaft als ideale Zahl in \(z\), eine primäre Norm haben muß, mit einer passenden Einheit multiplicirt werden. Man hat nun
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\left(\frac{\varepsilon(\alpha)NF(w)}{f(\alpha)}\right)\]
und da, wie leicht zu zeigen, die Norm einer jeden wirklichen complexen Zahl in \(w\) ein \(\lambda\)ter Potenzrest in Beziehung auf jeden Primfaktor der Determinante ist, so erhält man durch Anwendung der in der Abhandlung über die Ergänzungssätze u. s. w. bewiesenen Sätze:
\NFolio{K50}{170}\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\alpha^{\varkappa}\]
wo
\[h\varkappa\equiv c_{1}d_{\lambda-1}-c_{2}d_{\lambda-2}-c_{4}d_{\lambda-4}-\ldots-c_{\lambda-3}d_{3}.\]
Ferner hat man wegen der Bedingung, daß \(\varphi(z)\) einer der \(\lambda\) idealen Primfaktoren des \(\varphi(\alpha)\) ist,
\[\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=1\]
und wenn nach derselben Methode dieses Legendre'sche Zeichen für das nicht primäre \(D(\alpha)\) durch dasjenige, welches auf den als primär anzunehmenden Primfaktor \(f(\alpha)\) sich bezieht, ausgedrückt wird, so hat man
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\alpha^{l},\]
wo
\[hl\equiv d_{1}c_{\lambda-1}-d_{2}c_{\lambda-2}-d_{4}c_{\lambda-4}-\ldots-d_{\lambda-3}c_{3}\]
also vermöge der Congruenz \Go{or-eq-1188-16}{(16)}
\[h\varkappa\equiv hl\]
und darum
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{\varphi(\alpha)}\right).\]
Diese Gleichung giebt das Reciprocitätsgesetz für zwei primäre Primzahlen \(f(\alpha)\) und \(\varphi(\alpha)\) und zwar unter der Bedingung, daß \(f(\alpha)\) nicht eine solche complexe Primzahl ist, in Beziehung auf welche alle complexen Einheiten \(\lambda\)te Potenzreste sind und ferner, daß \(\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=1\) sei, welche letztere Bedingung durch passende Wahl der in der Determinante \(D(\alpha)\) enthaltenen beliebigen Einheit \(E(\alpha)\) für jede complexe Primzahl \(\varphi(\alpha)\) befriedigt werden kann, für welche nicht alle Einheiten \(\lambda\)te Potenzreste sind.

Der gegebene Beweis des Reciprocitätsgesetzes gilt daher vollständig für je zwei primäre complexe Primzahlen, deren keine die Eigenschaft hat, daß für sie alle Einheiten \(\lambda\)te Potenzreste sind. Wenn aber eine der zu vergleichenden Primzahlen die genannte besondere Eigenschaft hat, oder auch beide, so zeigt er nur, daß wenn die eine Zahl Rest der anderen ist, auch die andere Zahl Rest der ersten sein muß und demzufolge auch, daß \NFolio{K50}{171}wenn die eine Zahl Nichtrest der anderen ist, auch die andere Nichtrest der ersten sein muß.

Es giebt in der That solche complexe Primzahlen \(f(\alpha)\), für welche alle complexen Einheiten \(\lambda\)te Potenzreste sind, dieselben sind jedoch namentlich für die complexen Primfaktoren der Primzahlen \(p=2m\lambda+1\) ziemlich selten, da z. B. für \(\lambda=5\) unter den complexen Primfaktoren der nichtcomplexen Primzahlen von der Form \(10m+1\) im ersten Tausend gar keine vorkommen.

Um das Wenige zu ergänzen, was dem gegebenen Beweise noch an Vollständigkeit fehlt, muß man Determinanten, welche zwei verschiedene Primfaktoren \(f(\alpha)\) und \(f_{1}(\alpha)\) enthalten, in Anwendung bringen. Da nämlich in diesem Beweise zwar die Reciprocitäts-Beziehung unter den Resten sich unmittelbar ergiebt, aber die unter den verschiedenen Arten der Nichtreste nur durch die der Determinante zugefügte beliebige Einheit hervorgebracht wird: so muß in dem Falle wo alle Einheiten \(\lambda\)te Potenzreste sind und darum keinen Unterschied im Reciprocitäts-Charakter bewirken, die Stelle dieser Einheiten durch andere passende der Determinante hinzuzufügende Zahlen ersetzt werden. Für die zwei verschiedene Primfaktoren enthaltenden Determinanten sind alsdann, wie oben gezeigt worden, complexe Zahlen in \(u\) und \(u_{1}\) zu benutzen. Wendet man auf diese die in dem Vorhergehenden für den specielleren Fall entwickelte Methode mit den nöthigen Modifikationen an, indem man \(f(\alpha)\) als eine solche complexe Primzahl nimmt, für welche alle Einheiten \(\lambda\)te Potenzreste sind, \(f_{1}(\alpha)\) aber passenden speciellen Bestimmungen unterwirft, so erhält man das Reciprocitätsgesetz zwischen den \(\lambda-1\) verschiedenen Arten der Nichtreste für die complexen Primzahlen \(f(\alpha)\) und \(\varphi(\alpha)\), sowohl in dem Falle, daß \(f(\alpha)\) allein eine solche Primzahl ist, für welche alle Einheiten Reste sind, als auch für den Fall, daß \(f(\alpha)\) und \(\varphi(\alpha)\) beide diese besondere Eigenschaft haben.

\selectlanguage{german}\frenchspacing
\UnitStart{27}{PAPER 27}{27. Ergänzungssätze, zweite Arbeit (1859)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 56 (1859), pp.~270--279}
\PaperTitle{Ueber die Ergänzungssätze zu den allgemeinen Reciprocitätsgesetzen.}
\NFolio{K53}{270}\Center{(Von Herrn \Name{E. E. Kummer}.)}
In der Abhandlung Bd. 44, pag. \Go{or-f-K40-93}{93} dieses Journals, welche denselben Titel führt, habe ich gezeigt, daß die auf irgend eine ideale oder wirkliche Primzahl \(f(\alpha)\), in der Theorie der aus \(\lambda^{\text{ten}}\) Wurzeln der Einheit gebildeten complexen Zahlen, sich beziehenden Indices der Zahlen \(1-\alpha\), \(\lambda\) und der complexen Einheiten durch die Zahlen der Kreistheilung in einfacher Weise bestimmt werden. Da aber diese Bestimmung nur auf die idealen Primfactoren der nichtcomplexen Primzahlen \(p\), von der Form \(p=m\lambda+1\), Anwendung findet, so habe ich durch eine Verallgemeinerung der Theorie der Kreistheilung die entsprechenden Resultate auch für alle diejenigen idealen Primzahlen \(f(\alpha)\) gewonnen, welche Primfactoren nichtcomplexer Primzahlen von anderen linearen Formen sind. Ferner habe ich die Indices eines bestimmten unabhängigen Systems von Einheiten, durch welches alle Einheiten sich ausdrücken lassen, auch so dargestellt, daß sie nicht mehr durch die Zahlen der Kreistheilung, sondern durch die complexe Primzahl \(f(\alpha)\) selbst bestimmt werden, auf welche der Index sich bezieht. Seitdem habe ich bei Gelegenheit eines Beweises der allgemeinen Reciprocitätsgesetze für \(\lambda^{\text{te}}\) Potenzreste unter je zwei complexen Primzahlen, den ich im Februar 1858 in der Königlichen Akademie der Wissenschaften vorgetragen habe, auch für die Ergänzungssätze zu denselben einige neue, beachtenswerthe Ausdrücke gefunden, welche ich hier kurz entwickeln will.

\Head{\SecMark{27-s1}{1}1.}
Setzt man in der bekannten \Name{Lagrange}schen Resolvente der Kreistheilung
\[F(\alpha, x)=x+\alpha x^{g}+\alpha^{2}x^{g^{2}}+\cdots+\alpha^{p-2}x^{g^{p-2}},\]
in welcher \(\alpha\) eine primitive Wurzel der Gleichung \(\alpha^{\lambda}=1\), \(x\) eine primitive Wurzel der Gleichung \(x^{p}=1\), \(\lambda\) eine ungrade Primzahl, \(p\) eine Primzahl der Form \(p=m\lambda+1\) und \(g\) eine primitive Wurzel von \(p\) ist, statt der \NFolio{K53}{271}Wurzel \(\alpha\) die variable Exponentialgröße \(e^{v}\) und bildet den \(\lambda^{\text{ten}}\) Differentialquotienten des Logarithmus von \(F(e^{v}, x)\), so erhält man, nach Weglassung der mit dem Factor \(\lambda\) behafteten Glieder, die Congruenz:
\[\EqKey{or-eq-1198-1}\frac{d^{\lambda} l F(e^{v}, x)}{dv^{\lambda}}\equiv\frac{d^{\lambda} F(e^{v}, x)}{F(e^{v}, x)dv^{\lambda}}-\left(\frac{dF(e^{v}, x)}{F(e^{v}, x)dv}\right)^{\lambda}, \Mod{\lambda}. \tag{1.}\]
Man hat nämlich nach einer bekannten Formel der Differentialrechnung, wenn \(U\) eine Function von \(u\), und \(u\) eine Function von \(v\) ist:
\[\EqKey{or-eq-1198-2}\frac{d^{\lambda}U}{dv^{\lambda}}=C_{1}\frac{dU}{du}+C_{2}\frac{d^{2}U}{du^{2}}+C_{3}\frac{d^{3}U}{du^{3}}+\cdots+C_{\lambda}\frac{d^{\lambda}U}{du^{\lambda}}, \tag{2.}\]
wo \(C_{1}\), \(C_{2}\), \(C_{3}\), \(\ldots\) \(C_{\lambda}\) aus den Differentialquotienten des \(u\) nach \(v\) zusammengesetzt sind, und namentlich
\[C_{1}=\frac{d^{\lambda}u}{dv^{\lambda}},\quad C_{\lambda}=\left(\frac{du}{dv}\right)^{\lambda}\]
ist, und wo, wenn \(\lambda\) Primzahl ist, die Größen \(C_{2}\), \(C_{3}\), \(\ldots\) \(C_{\lambda-1}\) alle den Zahlenfactor \(\lambda\) enthalten. Aus dieser Gleichung folgt die obige Congruenz unmittelbar, wenn \(u=F(e^{v}, x)\), \(U=l F(e^{v}, x)=l(u)\) genommen wird, und wenn man beachtet, daß \(1.2.3\ldots(\lambda-1)\equiv -1, \Mod{\lambda}\) ist.

Setzt man nun \(v=0\), so wird:
\[\begin{aligned}F(1, x)&=x+x^{g}+x^{g^{2}}+\cdots+x^{g^{p-2}}=-1,\\ \frac{d_0 F(e^{v}, x)}{dv}&=x^{g}+2x^{g^{2}}+3x^{g^{3}}+\cdots+(p-2)x^{g^{p-2}}=\sum\limits_{0}^{p-2}{}_{h}hx^{g^{h}},\\ \frac{d_0^{\lambda} F(e^{v}, x)}{dv^{\lambda}}&=x^{g}+2^{\lambda}x^{g^{2}}+3^{\lambda}x^{g^{3}}+\cdots+(p-2)^{\lambda}x^{g^{p-2}}=\sum\limits_{0}^{p-2}{}_{h}h^{\lambda}x^{g^{h}},\end{aligned}\]
also vermöge der Congruenz \(h^{\lambda}\equiv h, \Mod{\lambda}\),
\[\frac{d_0^{\lambda} F(e^{v}, x)}{dv^{\lambda}}\equiv\frac{d_0 F(e^{v}, x)}{dv}\equiv\sum\limits_{0}^{p-2}{}_{h}hx^{g^{h}}, \Mod{\lambda};\]
die Congruenz \Go{or-eq-1198-1}{(1.)} giebt daher:
\[\EqKey{or-eq-1199-3}\frac{d_0^{\lambda} l F(e^{v}, x)}{dv^{\lambda}}\equiv-\sum\limits_{0}^{p-2}{}_{h}hx^{g^{h}}+\left(\sum\limits_{0}^{p-2}{}_{h}hx^{g^{h}}\right)^{\lambda}, \Mod{\lambda}. \tag{3.}\]
Die \(\lambda^{\text{te}}\) Potenz eines Polynoms ist aber, wenn \(\lambda\) Primzahl ist, der Summe der \(\lambda^{\text{ten}}\) Potenzen der einzelnen Glieder desselben congruent; man hat daher
\[\left(\sum\limits_{0}^{p-2}{}_{h}hx^{g^{h}}\right)^{\lambda}\equiv\sum\limits_{0}^{p-2}{}_{h}h^{\lambda}x^{\lambda g^{h}}, \Mod{\lambda},\]
oder wenn \(\lambda\), als Potenz der primitiven Wurzel dargestellt,
\[\EqKey{or-eq-1199-4}\lambda\equiv g^{i}, \Mod{p} \tag{4.}\] \NFolio{K53}{272}giebt, und wenn \(h\) statt \(h^{\lambda}\) gesetzt wird,
\[\left(\sum\limits_{0}^{p-2}{}_{h}hx^{g^{h}}\right)^{\lambda}\equiv\sum\limits_{0}^{p-2}{}_{h}hx^{g^{h+i}}, \Mod{\lambda}.\]
Verwandelt man \(h\) in \(h-i\), so wird
\[\sum\limits_{0}^{p-2}{}_{h}hx^{g^{h+i}}=\sum\limits_{0}^{p-2}{}_{h}hx^{g^{h}}-i\sum\limits_{0}^{p-2}{}_{h}x^{g^{h}}=\sum\limits_{0}^{p-2}{}_{h}hx^{g^{h}}+i,\]
die Congruenz \Go{or-eq-1199-3}{(3.)} giebt demnach
\[\EqKey{or-eq-1199-5}\frac{d_0^{\lambda} l F(e^{v}, x)}{dv^{\lambda}}\equiv i, \Mod{\lambda}.\Sic{621}\]

Es sei nun \(f(\alpha)\) einer der \(\lambda-1\) conjugirten idealen Primfactoren des \(p\), und zwar derjenige, welcher zur Congruenzwurzel \(\alpha=g^{\frac{p-1}{\lambda}}\) gehört, es bezeichne ferner Ind. den Index, welcher sich auf die Primzahl \(f(\alpha)\) bezieht, so daß
\[\left(\frac{\lambda}{f(\alpha)}\right)=\alpha^{\operatorname{Ind.}\lambda}\equiv\lambda^{\frac{Nf(\alpha)-1}{\lambda}}, \Mod{f(\alpha)}\]
ist, so hat man, weil \(Nf(\alpha)=p\) und \(\alpha\equiv g^{\frac{p-1}{\lambda}}, \Mod{f(\alpha)}\) ist,
\[\lambda^{\frac{p-1}{\lambda}}\equiv g^{\frac{p-1}{\lambda}\operatorname{Ind.}\lambda}\]
für den Modul \(f(\alpha)\), und darum auch für den Modul \(p\). Andererseits giebt die Congruenz \Go{or-eq-1199-4}{(4.)}, durch welche die Zahl \(i\) bestimmt ist,
\[\lambda^{\frac{p-1}{\lambda}}\equiv g^{\frac{p-1}{\lambda}i}, \Mod{p},\]
und aus der Vergleichung dieser beiden Congruenzen folgt:
\[i\equiv\operatorname{Ind.}\lambda, \Mod{\lambda}.\]
Die Congruenz \Go{or-eq-1199-5}{(5.)} giebt daher folgenden merkwürdigen Ausdruck des Index von \(\lambda\) in Beziehung auf \(f(\alpha)\):
\[\EqKey{or-eq-1200-6}\operatorname{Ind.}\lambda\equiv\frac{d_0^{\lambda} l F(e^{v}, x)}{dv^{\lambda}}, \Mod{\lambda}. \tag{6.}\]

\Head{\SecMark{27-s2}{2}2.}
Aus dem gefundenen, dem Gebiete der Kreistheilung angehörenden Ausdrucke des Index von \(\lambda\) erhält man einen entsprechenden durch die ideale Primzahl \(f(\alpha)\), auf welche der Index sich bezieht, unmittelbar bestimmten Ausdruck, vermittelst der Zerlegung der \(\lambda^{\text{ten}}\) Potenz von \(F(\alpha, x)\) in ihre \NFolio{K53}{273}idealen Primfactoren, nach der Formel
\[\EqKey{or-eq-1202-7}F(\alpha, x)^{\lambda}=\pm\alpha^{s}f(\alpha^{-1})^{m_{1}}f(\alpha^{-2})^{m_{2}}f(\alpha^{-3})^{m_{3}}\ldots f(\alpha^{-(\lambda-1)})^{m_{\lambda-1}}, \tag{7.}\]
in welcher die Exponenten \(m_{h}\) als die kleinsten positiven Wurzeln der Congruenzen von der Form
\[hm_{h}\equiv 1, \Mod{\lambda}\]
bestimmt sind und \(f(\alpha)\) derjenige ideale Primfactor des \(p\) ist, welcher der Congruenzwurzel \(\alpha=g^{\frac{p-1}{\lambda}}\) angehört. Um die idealen Factoren dieses Products zu wirklichen zu machen, wird auf beiden Seiten zur \(H^{\text{ten}}\) Potenz erhoben, wo \(H\) der Exponent derjenigen Potenz sein soll, für welche \(f(\alpha)^{H}=\varphi(\alpha)\) eine wirkliche complexe Zahl ist. Es soll auch angenommen werden, daß \(H\) nicht durch \(\lambda\) theilbar ist, welche Bedingung bekanntlich immer erfüllt ist, wenn \(\lambda\) nicht ein Factor des Zählers einer der ersten \(\frac{\lambda-3}{2}\) \Name{Bernoulli}schen Zahlen ist. Verwandelt man alsdann die Wurzel \(\alpha\) in die variable Exponentialgröße \(e^{v}\), so erhält man aus der Gleichung \Go{or-eq-1202-7}{(7.)} in bekannter Weise eine für jeden beliebigen Werth der Variabeln \(e^{v}\) geltende Gleichung von der Form
\[F(e^{v}, x)^{H\lambda}=\pm e^{Hsv}\prod\limits_{1}^{\lambda-1}{}_{h}\varphi(e^{-hv})^{m_{h}}+V.W, \tag{8.}\]
in welcher
\[V=1+e^{v}+e^{2v}+\cdots+e^{(\lambda-1)v}\]
und \(W\) eine ganze rationale Function von \(e^{v}\) und von der Wurzel \(x\) ist. Nimmt man auf beiden Seiten die Logarithmen, so erhält man
\[H\lambda l F(e^{v}, x)=l(\pm 1)+Hsv+\sum\limits_{1}^{\lambda-1}{}_{h}m_{h}l\varphi(e^{-hv})+l(1+VW_{1}),\]
wo
\[W_{1}=\frac{W}{\pm e^{Hsv}\prod\nolimits_{h}\varphi(e^{-hv})^{m_{h}}},\]
und wenn der \(\lambda^{\text{te}}\) Differentialquotient nach \(v\) genommen wird:
\[\EqKey{or-eq-1202-9}H\lambda\frac{d^{\lambda} l F(e^{v}, x)}{dv^{\lambda}}=\sum\limits_{1}^{\lambda-1}{}_{h}m_{h}\frac{d^{\lambda} l\varphi(e^{-hv})}{dv^{\lambda}}+\frac{d^{\lambda} l(1+VW_{1})}{dv^{\lambda}}. \tag{9.}\]
Nimmt man nun \(v=0\) und macht aus dieser Gleichung eine Congruenz nach dem Modul \(\lambda^{2}\), so hat man zunächst
\[\frac{d_0^{\lambda} l(1+VW_{1})}{dv^{\lambda}}\equiv 0, \Mod{\lambda^{2}}, \tag{10.}\] \NFolio{K53}{274}für jeden beliebigen Werth des \(W_{1}\), welcher ganz oder gebrochen sein kann, wenn nur, wie es hier der Fall ist, der Nenner desselben für \(v=0\) nicht den Factor \(\lambda\) enthält. Entwickelt man nämlich diesen Differentialquotienten des Logarithmus nach der allgemeinen Formel \Go{or-eq-1198-2}{(2.)}, so erhält man
\[\frac{d^{\lambda} l(1+VW_{1})}{dv^{\lambda}}=\frac{\frac{d^{\lambda}(VW_{1})}{dv^{\lambda}}}{1+VW_{1}}-\frac{\lambda\frac{d^{\lambda-1}(VW_{1})}{dv^{\lambda-1}}\frac{d(VW_{1})}{dv}}{(1+VW_{1})^{2}}+\cdots,\]
wo alle folgenden Glieder Producte von mindestens zwei der ersten \(\lambda-2\) Differentialquotienten von \(VW_{1}\) im Zähler enthalten. Diese \(\lambda-2\) ersten Differentialquotienten sind aber für den Werth \(v=0\) alle durch \(\lambda\) theilbar, weil \(V\) mit seinen ersten \(\lambda-2\) Differentialquotienten für \(v=0\) durch \(\lambda\) theilbar ist. Hieraus folgt, daß für \(v=0\) jedes der auf das erste folgenden Glieder dieser Entwicklung den Factor \(\lambda\) mindestens zweimal enthält, daß also
\[\frac{d_0^{\lambda} l(1+VW_{1})}{dv^{\lambda}}\equiv\frac{d_0^{\lambda}(VW_{1})}{dv^{\lambda}}\cdot\frac{1}{1+\lambda W_{1}}, \Mod{\lambda^{2}}.\]
Ferner hat man nach einer bekannten Formel für die Differentiation eines Products zweier Factoren:
\[\frac{d^{\lambda}(VW_{1})}{dv^{\lambda}}=\frac{d^{\lambda}V}{dv^{\lambda}}W_{1}+\lambda\frac{d^{\lambda-1}V}{dv^{\lambda-1}}\frac{dW_{1}}{dv}+\frac{\lambda(\lambda-1)}{1.2}\frac{d^{\lambda-2}V}{dv^{\lambda-2}}\frac{d^{2}W_{1}}{dv^{2}}+\cdots+V\frac{d^{\lambda}W_{1}}{dv^{\lambda}},\]
und weil die Differentialquotienten des \(V\) bis zum \(\lambda-2^{\text{ten}}\) einschließlich für \(v=0\) alle den Factor \(\lambda\) enthalten, und die Binomialcoefficienten der \(\lambda^{\text{ten}}\) Potenz denselben ebenfalls enthalten, so hat man
\[\frac{d_0^{\lambda}(VW_{1})}{dv^{\lambda}}\equiv\frac{d_0^{\lambda}V}{dv^{\lambda}}W_{1}+\lambda\frac{d_0^{\lambda-1}V}{dv^{\lambda-1}}\frac{d_0 W_{1}}{dv}+\lambda\frac{d_0^{\lambda}W_{1}}{dv^{\lambda}}, \Mod{\lambda^{2}}.\]
Es ist aber
\[\begin{aligned}\frac{d_0^{\lambda}V}{dv^{\lambda}}&=1^{\lambda}+2^{\lambda}+3^{\lambda}+\cdots+(\lambda-1)^{\lambda}\equiv 0, \Mod{\lambda^{2}},\\ \frac{d_0^{\lambda-1}V}{dv^{\lambda-1}}&=1^{\lambda-1}+2^{\lambda-1}+3^{\lambda-1}+\cdots+(\lambda-1)^{\lambda-1}\equiv -1, \Mod{\lambda},\\ \frac{d_0^{\lambda}W_{1}}{dv^{\lambda}}&\equiv\frac{d_0 W_{1}}{dv}, \Mod{\lambda},\end{aligned}\]
folglich
\[\frac{d_0^{\lambda}(VW_{1})}{dv^{\lambda}}\equiv 0, \Mod{\lambda^{2}},\]
und darum auch
\[\frac{d_0^{\lambda} l(1+VW_{1})}{dv^{\lambda}}\equiv 0, \Mod{\lambda^{2}},\]
wie behauptet worden.

\NFolio{K53}{275}Nimmt man nun die ideale Zahl \(f(\alpha)\), als \(H^{\text{te}}\) Wurzel aus der \emph{wirklichen} Zahl \(\varphi(\alpha)=f(\alpha)^{H}\) dargestellt, in der Form \(f(\alpha)=\sqrt[H]{\varphi(\alpha)}\), so kann man einfach
\[\frac{1}{H}\frac{d_0^{\lambda} l\varphi(e^{-hv})}{dv^{\lambda}}=\frac{d_0^{\lambda} l f(e^{-hv})}{dv^{\lambda}}\]
bezeichnen, und weil
\[\frac{d_0^{\lambda} l f(e^{-hv})}{dv^{\lambda}}=-h^{\lambda}\frac{d_0^{\lambda} l f(e^{v})}{dv^{\lambda}}\]
ist, so giebt die Gleichung \Go{or-eq-1202-9}{(9.)} folgende Congruenz:
\[\frac{\lambda d_0^{\lambda} l F(e^{v}, x)}{dv^{\lambda}}\equiv-\frac{d_0^{\lambda} l f(e^{v})}{dv^{\lambda}}\sum\limits_{1}^{\lambda-1}{}_{h}h^{\lambda}m_{h}, \Mod{\lambda^{2}},\]
also vermöge der Formel \Go{or-eq-1200-6}{(6.)}
\[\lambda\operatorname{Ind.}\lambda\equiv-\frac{d_0^{\lambda} l f(e^{v})}{dv^{\lambda}}\sum\limits_{1}^{\lambda-1}{}_{h}h^{\lambda}m_{h}, \Mod{\lambda^{2}}.\]
Weil \(hm_{h}\equiv 1, \Mod{\lambda}\), so hat man
\[\sum\limits_{1}^{\lambda-1}{}_{h}h^{\lambda}m_{h}\equiv\sum\limits_{1}^{\lambda-1}{}_{h}h^{\lambda-1}\equiv -1, \Mod{\lambda};\]
hieraus schließt man zunächst, daß \(\frac{d_0^{\lambda} l f(e^{v})}{dv^{\lambda}}\) durch \(\lambda\) theilbar sein muß, welches auch anderweitig leicht zu beweisen ist; dividirt man also durch \(\lambda\), so hat man folgenden neuen Ausdruck des Index von \(\lambda\):
\[\EqKey{or-eq-1203-11}\operatorname{Ind.}\lambda\equiv\frac{1}{\lambda}\frac{d_0^{\lambda} l f(e^{v})}{dv^{\lambda}}, \Mod{\lambda}. \tag{11.}\]

Obgleich die Methode der Herleitung dieses Ausdrucks voraussetzt, daß \(f(\alpha)\) ein complexer Primfactor einer nichtcomplexen Primzahl \(p\) der linearen Form \(m\lambda+1\) ist, so gilt derselbe dennoch ebenfalls für alle anderen idealen Primzahlen, weil für alle Primzahlen \(f(\alpha)\), welche complexe Primfactoren nichtcomplexer Primzahlen anderer linearer Formen sind, stets zugleich
\[\operatorname{Ind.}\lambda\equiv 0 \text{ und } \frac{1}{\lambda}\frac{d_0^{\lambda} l f(e^{v})}{dv^{\lambda}}\equiv 0, \Mod{\lambda}, \tag{12.}\]
statt hat. Es folgt dieß daraus, daß die conjugirten complexen Primfactoren einer jeden nichtcomplexen Primzahl \(q\), welche nicht von der Form \(m\lambda+1\) ist, zum Theil einander gleich sind, daß also für dieselben eine Gleichung von der Form
\[f(\alpha)=f(\alpha^{r})\] \NFolio{K53}{276}statt hat, in welcher \(r\) nicht congruent Eins nach dem Modul \(\lambda\) ist. Vermöge dieser Gleichung hat man
\[\frac{1}{\lambda}\frac{d_0^{\lambda} l f(e^{v})}{dv^{\lambda}}\equiv\frac{1}{\lambda}\frac{d_0^{\lambda} l f(e^{rv})}{dv^{\lambda}}\equiv r^{\lambda}\cdot\frac{1}{\lambda}\frac{d_0^{\lambda} l f(e^{v})}{dv^{\lambda}}, \Mod{\lambda},\]
also, weil \(r^{\lambda}\equiv r\), nicht \(\equiv 1\) ist,
\[\frac{1}{\lambda}\frac{d_0^{\lambda} l f(e^{v})}{dv^{\lambda}}\equiv 0, \Mod{\lambda}.\]
Ferner hat man, weil \(f(\alpha)=f(\alpha^{r})\) ist,
\[\left(\frac{\lambda}{f(\alpha)}\right)=\alpha^{\operatorname{Ind.}\lambda},\quad \left(\frac{\lambda}{f(\alpha^{r})}\right)=\alpha^{\operatorname{Ind.}\lambda},\]
und wenn man in der ersten dieser beiden Gleichungen \(\alpha^{r}\) statt \(\alpha\) setzt
\[\left(\frac{\lambda}{f(\alpha^{r})}\right)=\alpha^{r\operatorname{Ind.}\lambda},\]
und demnach
\[\alpha^{r\operatorname{Ind.}\lambda}=\alpha^{\operatorname{Ind.}\lambda},\quad r\operatorname{Ind.}\lambda\equiv\operatorname{Ind.}\lambda, \Mod{\lambda},\]
woraus, weil \(r\) nicht congruent Eins ist, \(\operatorname{Ind.}\lambda\equiv 0\) folgt.

\Head{\SecMark{27-s3}{3}3.}
Aus dem gefundenen Ausdrucke \Go{or-eq-1203-11}{(11.)} des Index von \(\lambda\), dessen Allgemeingültigkeit für alle complexen Primzahlen \(f(\alpha)\) hierdurch bewiesen ist, soll nun mit Hülfe der in der angeführten Abhandlung entwickelten Indices der Einheiten ein neuer für alle Primzahlen \(f(\alpha)\) geltender Ausdruck des Index von \(1-\alpha^{\varkappa}\) hergeleitet werden; in ähnlicher Weise, wie dies a. a. O. pag. \Go{or-f-K40-129}{129} für den speciellen Fall ausgeführt ist, wo \(\operatorname{Ind.}\lambda\equiv 0, \Mod{\lambda}\) ist.

Aus der Formel
\[\lambda=(1-\alpha)(1-\alpha^{\gamma})(1-\alpha^{\gamma^{2}})\ldots(1-\alpha^{\gamma^{\lambda-2}}),\]
in welcher \(\gamma\) eine primitive Wurzel von \(\lambda\) bezeichnet, erhält man
\[\lambda=(1-\alpha)^{\lambda-1}\alpha^{-\mu}e(\alpha)^{\lambda-1}e(\alpha^{\gamma})^{\lambda-2}e(\alpha^{\gamma^{2}})^{\lambda-3}\ldots e(\alpha^{\gamma^{\lambda-2}})^{1},\]
wo \(\mu=\frac{\lambda-1}{2}\), und wo \(e(\alpha)\) die Kreistheilungseinheit
\[e(\alpha)=\sqrt{\frac{(1-\alpha^{\gamma})(1-\alpha^{-\gamma})}{(1-\alpha)(1-\alpha^{-1})}}\]
ist. Verwandelt man \(\alpha\) in \(\alpha^{\varkappa}\) und nimmt auf beiden Seiten die Indices nach \NFolio{K53}{277}dem Modul \(f(\alpha)\), so erhält man
\[\EqKey{or-eq-1207-13}\operatorname{Ind.}\lambda\equiv-\operatorname{Ind.}(1-\alpha^{\varkappa})-\mu\varkappa\operatorname{Ind.}\alpha-\sum\limits_{0}^{\lambda-1}{}_{h}h\operatorname{Ind.}e(\alpha^{\varkappa\gamma^{h-1}}), \Mod{\lambda}. \tag{13.}\]
Drückt man nun die einfachen Kreistheilungseinheiten \(e(\alpha)\), \(e(\alpha^{\gamma})\), \(\ldots\) durch die zusammengesetzten Kreistheilungseinheiten \(\mathrm{E}_{1}(\alpha)\), \(\mathrm{E}_{2}(\alpha)\), \(\ldots\) \(\mathrm{E}_{\mu-1}(\alpha)\) aus, welche durch die Gleichung
\[\mathrm{E}_{n}(\alpha)=e(\alpha)e(\alpha^{\gamma})^{\gamma^{-2n}}e(\alpha^{\gamma^{2}})^{\gamma^{-4n}}\ldots e(\alpha^{\gamma^{\mu-1}})^{\gamma^{-2(\mu-1)n}}\]
bestimmt sind, aus welcher
\[\operatorname{Ind.}\mathrm{E}_{n}(\alpha)\equiv\sum\limits_{0}^{\mu-1}{}_{h}\gamma^{-2nh}\operatorname{Ind.}e(\alpha^{\gamma^{h}}), \Mod{\lambda}\]
und durch Umkehrung
\[\operatorname{Ind.}e(\alpha^{\gamma^{h}})\equiv-2\sum\limits_{1}^{\mu-1}{}_{n}\gamma^{2nh}\operatorname{Ind.}\mathrm{E}_{n}(\alpha), \Mod{\lambda}\]
folgt, so erhält man aus der Congruenz \Go{or-eq-1207-13}{(13.)}
\[\operatorname{Ind.}\lambda\equiv-\operatorname{Ind.}(1-\alpha^{\varkappa})-\mu\varkappa\operatorname{Ind.}\alpha+2\sum\limits_{1}^{\lambda-1}{}_{h}\sum\limits_{1}^{\mu-1}{}_{n}h\gamma^{2n(h-1)}\operatorname{Ind.}\mathrm{E}_{n}(\alpha^{\varkappa}). \tag{14.}\]
Führt man die Summation in Beziehung auf \(h\) aus und bringt \(\operatorname{Ind.}(1-\alpha^{\varkappa})\) allein auf eine Seite der Congruenz, so hat man
\[\operatorname{Ind.}(1-\alpha^{\varkappa})\equiv-\operatorname{Ind.}\lambda-\mu\varkappa\operatorname{Ind.}\alpha-2\sum\limits_{1}^{\mu-1}{}_{n}\frac{\operatorname{Ind.}\mathrm{E}_{n}(\alpha^{\varkappa})}{\gamma^{2n}-1}, \Mod{\lambda}. \tag{15.}\]
Macht man nun von dem a. a. O. pag. \Go{or-f-K40-128}{128} gegebenen Index der Einheit \(\mathrm{E}_{n}(\alpha)\) Gebrauch:
\[\EqKey{or-eq-1207-16}\operatorname{Ind.}\mathrm{E}_{n}(\alpha^{\varkappa})\equiv(-1)^{n}(\gamma^{2n}-1)\frac{B_{n}\varkappa^{\lambda-2n}}{4n}\Sic{622}\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}, \Mod{\lambda}, \tag{16.}\]
in welchem \(B_{n}\) die \(n^{\text{te}}\) \Name{Bernoulli}sche Zahl ist, und setzt der Kürze halber
\[\frac{d_0^{\varkappa} l f(e^{v})}{dv^{\varkappa}}=D_{\varkappa},\]
so erhält man, indem man für \(\operatorname{Ind.}\lambda\) den gefundenen Werth bei \Go{or-eq-1203-11}{(11.)} und für \(\operatorname{Ind.}(\alpha)\) seinen Werth \(\frac{Nf(\alpha)-1}{\lambda}\) setzt, folgenden Ausdruck des Index von \(1-\alpha^{\varkappa}\):
\[\begin{gathered}\operatorname{Ind.}(1-\alpha^{\varkappa})\equiv\\ -\frac{D_{\lambda}}{\lambda}+\frac{1}{2}\frac{Nf(\alpha)-1}{\lambda}\varkappa+B_{1}D_{\lambda-2}\frac{\varkappa^{2}}{2}-B_{2}D_{\lambda-4}\frac{\varkappa^{4}}{4}+\cdots+(-1)^{\mu}B_{\mu-1}D_{3}\frac{\varkappa^{\lambda-3}}{\lambda-3},\end{gathered} \tag{17.}\]
nach dem Modul \(\lambda\).

\NFolio{K53}{278}\Head{\SecMark{27-s4}{4}4.}
Aus den Indices der besonderen Einheiten \(\mathrm{E}_{1}(\alpha)\), \(\mathrm{E}_{2}(\alpha)\), \(\ldots\) \(\mathrm{E}_{\mu-1}(\alpha)\) läßt sich ein allgemeiner Ausdruck für den Index einer jeden beliebigen Einheit \(E(\alpha)\) auf folgende Weise ableiten. Da das System dieser \(\mu-1\) Einheiten ein vollständiges unabhängiges System ist, so läßt sich jede gegebene Einheit \(E(\alpha)\) durch dasselbe ausdrücken in der Form
\[\EqKey{or-eq-1209-18}E(\alpha)=\alpha^{m}\mathrm{E}_{1}(\alpha)^{m_{1}}\mathrm{E}_{2}(\alpha)^{m_{2}}\ldots\mathrm{E}_{\mu-1}(\alpha)^{m_{\mu-1}}, \tag{18.}\]
aus welcher man
\[\operatorname{Ind.}E(\alpha)=m\operatorname{Ind.}\alpha+m_{1}\operatorname{Ind.}\mathrm{E}_{1}(\alpha)+m_{2}\operatorname{Ind.}\mathrm{E}_{2}(\alpha)+\cdots+m_{\mu-1}\operatorname{Ind.}\mathrm{E}_{\mu-1}(\alpha) \tag{19.}\]
erhält, wo \(m_{1}\), \(m_{2}\), \(\ldots\) \(m_{\mu-1}\) auch rationale Brüche sein können, aber nicht solche, welche in ihren Nennern \(\lambda\) enthalten, wenn nämlich, wie vorausgesetzt worden ist, \(\lambda\) nicht in einer der ersten \(\frac{\lambda-3}{2}\) \Name{Bernoulli}schen Zahlen als Factor des Zählers enthalten ist. Verwandelt man nun in der Form \Go{or-eq-1209-18}{(18.)} die Wurzel \(\alpha\) in die Variable \(e^{v}\) und differentiirt logarithmisch, so werden alle ungraden Differentialquotienten des Logarithmus von \(\mathrm{E}_{n}(e^{v})\) congruent Null, nach dem Modul \(\lambda\), wegen der Eigenschaft dieser Einheit, nach welcher \(\mathrm{E}_{n}(\alpha)=\mathrm{E}_{n}(\alpha^{-1})\) ist. Ferner hat man
\[\frac{d_0^{2\varkappa} l\mathrm{E}_{n}(e^{v})}{dv^{2\varkappa}}\equiv\sum\limits_{0}^{\mu-1}{}_{h}\gamma^{-2nh}\frac{d_0^{2\varkappa} l e(e^{v\gamma^{h}})}{dv^{2\varkappa}}\equiv\frac{d_0^{2\varkappa} l e(e^{v})}{dv^{2\varkappa}}\sum\limits_{0}^{\mu-1}{}_{h}\gamma^{(2\varkappa-2n)h}, \Mod{\lambda},\]
und weil diese Summe stets congruent Null ist, mit Ausnahme des Falles \(\varkappa=n\), in welchem sie congruent \(\mu\) wird, nach dem Modul \(\lambda\), so hat man
\[\left\{\begin{aligned}&\frac{d_0^{2\varkappa} l\mathrm{E}_{n}(e^{v})}{dv^{2\varkappa}}\equiv 0, \Mod{\lambda}, \text{ wenn } \varkappa \text{ nicht gleich } n,\\ &\frac{d_0^{2n} l\mathrm{E}_{n}(e^{v})}{dv^{2n}}\equiv\mu\frac{d_0^{2n} l e(e^{v})}{dv^{2n}}, \Mod{\lambda},\end{aligned}\right. \tag{20.}\]
und weil
\[\frac{d_0^{2n} l e(e^{v})}{dv^{2n}}\equiv(-1)^{n+1}(\gamma^{2n}-1)\frac{B_{n}}{2n}, \Mod{\lambda},\]
wie in der angeführten Abhandlung pag. \Go{or-f-K40-139}{139} gezeigt worden ist, so ist
\[\frac{d_0^{2n} l\mathrm{E}_{n}(e^{v})}{dv^{2n}}\equiv(-1)^{n}(\gamma^{2n}-1)\frac{B_{n}}{4n}, \Mod{\lambda}. \tag{21.}\]
Man erhält demnach aus der Gleichung \Go{or-eq-1209-18}{(18.)} folgenden Werth des \(2n^{\text{ten}}\) Differentialquotienten von \(l E(e^{v})\):
\[\frac{d_0^{2n} l E(e^{v})}{dv^{2n}}\equiv m_{n}\frac{d_0^{2n} l\mathrm{E}_{n}(e^{v})}{dv^{2n}}\equiv m_{n}(-1)^{n}(\gamma^{2n}-1)\frac{B_{n}}{4n},\] \NFolio{K53}{279}und wenn mit \(\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}\) multiplicirt wird:
\[\frac{d_0^{2n} l E(e^{v})}{dv^{2n}}\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}\equiv m_{n}(-1)^{n}(\gamma^{2n}-1)\frac{B_{n}}{4n}\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}},\]
also vermöge der Formel \Go{or-eq-1207-16}{(16.)}
\[\frac{d_0^{2n} l E(e^{v})}{dv^{2n}}\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}\equiv m_{n}\operatorname{Ind.}\mathrm{E}_{n}(\alpha).\]
Der Ausdruck des Index der beliebigen complexen Einheit \(E(\alpha)\) wird daher, weil überdies \(\frac{d_0 l E(e^{v})}{dv}\equiv m\) ist:
\[\operatorname{Ind.}E(\alpha)\equiv\frac{d_0 l E(e^{v})}{dv}\frac{Nf(\alpha)-1}{\lambda}+\sum\limits_{1}^{\mu-1}{}_{n}\frac{d_0^{2n} l E(e^{v})}{dv^{2n}}\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}, \Mod{\lambda}. \tag{22.}\]

\Right{Berlin, im December 1858.}
\selectlanguage{german}\frenchspacing
\UnitStart{28}{PAPER 28}{28. Allgemeine Reciprocitätsgesetze (1860)}
\Source{\emph{Abhandlungen der Königlichen Akademie der Wissenschaften zu Berlin} 1859 (printed 1860), pp.~19--159}
\PaperTitle{Über die allgemeinen Reciprocitätsgesetze unter den Resten und Nichtresten der Potenzen, deren Grad eine Primzahl ist.}
\NFolio{K52}{19}\Center{Von H\(^{\text{rn.}}\) KUMMER.}
\Center{[Gelesen in der Akademie der Wissenschaften am 18. Februar 1858 und am 5. Mai 1859.]}
\noindent Die Reciprocitätsgesetze, welche unter den Resten und Nichtresten der Potenzen Statt haben, bilden gewissermaaßen den Schlußstein der Lehre von den Potenzresten und eröffnen zugleich den Weg für weitere und tiefer liegende arithmetische Untersuchungen. Sie sind in diesen beiden Beziehungen für die Zahlentheorie von großer Wichtigkeit, aber eine noch höhere Bedeutung haben sie in der geschichtlichen Entwickelung dieser mathematischen Disciplin dadurch erlangt, daß die Beweise derselben, so weit sie überhaupt gefunden sind, fast durchgängig aus neuen, bis dahin noch unerforschten Gebieten haben geschöpft werden müssen, welche so der Wissenschaft aufgeschlossen worden sind. Wegen dieser Schwierigkeit der Beweise ist man in der Erkenntniß der Reciprocitätsgesetze bisher nicht viel über die quadratischen, kubischen und biquadratischen hinausgekommen, obgleich mehrere der ausgezeichnetsten Mathematiker der neueren Zeit sie zum Gegenstande ihrer Forschungen gemacht haben.

\Name{Euler} hat das Verdienst, das Reciprocitätsgesetz für quadratische Reste zuerst bemerkt zu haben, m. s. dessen \emph{Commentationes arithmeticae collectae} Bd. 1, pg. 486, aber man kennt keinen Versuch, den er gemacht hätte dasselbe zu beweisen. Hierauf hat \Name{Legendre}, von \Name{Euler} unabhängig, dieses Gesetz ebenfalls gefunden, und weil er dessen große Wichtigkeit erkannte, einen sehr sinnreichen Beweis desselben aufgestellt, welcher nur in so fern unvollständig ist, als er voraussetzt, daß zu einer jeden Primzahl von der Form \(4n+1\) eine Primzahl der Form \(4n+3\) gefunden werden \NFolio{K52}{20}kann, in Beziehung auf welche jene quadratischer Nichtrest ist, welches Postulat leicht von dem allgemeineren Satze abhängig gemacht wird, daß jede arithmetische Reihe, in welcher nicht alle Glieder einen gemeinschaftlichen Faktor haben, nothwendig Primzahlen enthalten muß. Um diesen Mangel des \Name{Legendre}schen Beweises zu heben, hat später Hr. \Name{Dirichlet} diese Eigenschaft der arithmetischen Reihen streng bewiesen, und zwar durch die neuen, überaus fruchtbaren Methoden, durch deren Hülfe er auch die Klassenanzahl der quadratischen Formen gefunden hat. Diese berühmten Arbeiten des Hrn. \Name{Dirichlet} können daher als solche betrachtet werden, welche der Beschäftigung mit den Reciprocitätsgesetzen ihre Entstehung verdanken.

Den ersten vollständigen und strengen Beweis des quadratischen Reciprocitätsgesetzes hat \Name{Gauß} in seinen \emph{Disquisitiones arithmeticae} pg. 124, sq. gegeben, indem er gezeigt hat, daß, wenn dieses Gesetz für alle Primzahlen bis zu einer bestimmten Gränze hin richtig ist, dasselbe auch richtig bleibt, wenn diese Gränze so weit erweitert wird, daß sie eine Primzahl mehr umfaßt, woraus nach dem bekannten Schlusse der Induktionsbeweise die Allgemeingültigkeit desselben folgt. Dieser Beweis, welcher vor allen übrigen sich dadurch auszeichnet, daß er keine, dem Gebiete der Congruenzen zweiten Grades fremden Hülfsmittel braucht, ist später von Hrn. \Name{Dirichlet} in einfacherer Weise dargestellt worden in \Name{Crelle}'s Journal, Bd. 47, pg. 139.

Der zweite Beweis des \emph{theorema fundamentale,} wie \Name{Gauß} dieses Reciprocitätsgesetz der quadratischen Reste bezeichnet, findet sich ebenfalls in den \emph{Disquisitiones arithmeticae,} pg. 414, sq., wo er aus der Theorie der quadratischen Formen abgeleitet wird. Die Grundgedanken desselben werde ich weiter unten genauer zu entwickeln Gelegenheit nehmen, da es diejenigen sind, welche ich für den ersten Beweis des allgemeinen Reciprocitätsgesetzes in Anwendung gebracht habe, den ich in der gegenwärtigen Abhandlung geben will.

Außer den beiden, in den \emph{Disquisitiones arithmeticae} enthaltenen Beweisen hat \Name{Gauß} später noch vier verschiedene Beweise desselben Satzes in den Commentarien der Göttinger Akademie gegeben. Zwei von diesen, nämlich der als dritter und der als fünfter von \Name{Gauß} bezeichnete, sind beinahe eben so elementar, als der erste Beweis, da sie nur in so fern das Gebiet der Congruenzen zweiten Grades verlassen, als ein Satz über die reinen \NFolio{K52}{21}Congruenzen höherer Grade hinzugezogen wird. Beide Beweise stützen sich auch auf einen und denselben, nicht schwer zu beweisenden Satz, welcher in der Abzählung der kleinsten positiven Reste einer arithmetischen Reihe, die größer als die Hälfte des Moduls sind, ein Kriterium dafür giebt, ob eine gegebene Zahl quadratischer Rest oder Nichtrest dieses Moduls ist. Der Unterschied derselben liegt hauptsächlich nur in der Art der Abzählung dieser Reste, welche in dem einen Beweise für sich selbst betrachtet, in dem anderen aber durch die größten Ganzen ausgedrückt werden, welche in gewissen gebrochenen Zahlen enthalten sind. Als eine Modification dieser \Name{Gauß}ischen Beweise ist auch derjenige anzusehen, welchen \Name{Eisenstein} in \Name{Crelle}'s Journal, Bd. 28, pg. 246, gegeben hat. Dieser Beweis unterscheidet sich nämlich von dem dritten Gaußischen nur darin, daß geometrische Anschauungen zu Hülfe genommen, und die in den Brüchen enthaltenen größten Ganzen durch die Anzahl der in bestimmten Gränzen liegenden Gitterpunkte eines Netzes dargestellt werden.

Die anderen beiden Gaußischen Beweise haben ihre Quelle in der Theorie der Kreistheilung. Diese zeigt, wie die Quadratwurzel einer jeden gegebenen Zahl durch Wurzeln der Einheit in ganzer rationaler Form dargestellt werden kann, wobei nur der eine Punkt unentschieden bleibt: ob diese Darstellung den Werth der Quadratwurzel mit dem positiven oder mit dem negativen Vorzeichen giebt. Die Bestimmung dieses Vorzeichens ist der hauptsächlichste Gegenstand der Gaußischen Abhandlung, welche den vierten Beweis des quadratischen Reciprocitätsgesetzes enthält, und den Titel \emph{Summatio quarundam serierum singularium} führt. Dieselbe, sowohl durch die Einfachheit des für Primzahlen und für zusammengesetzte Zahlen gleichmäßig geltenden Resultats, als auch durch die Schwierigkeit des Beweises interessante Vorzeichenbestimmung, nebst dem darauf gegründeten Beweise des Reciprocitätsgesetzes, ist später von Hrn. \Name{Dirichlet}, in einer vor der Akademie im Jahre 1835 vorgetragenen Abhandlung, nach einer anderen Methode, mit Anwendung bestimmter Integrale, ausgeführt worden.

Der sechste Gaußische Beweis, welcher auch auf der Kreistheilung beruht, uud\Sic{623} zwar auf demselben Ausdrucke der Quadratwurzel aus \(p\) durch \(p\)te Wurzeln der Einheit, unterscheidet sich wesentlich dadurch von dem anderen, daß er die Bestimmung des Vorzeichens der Quadratwurzel nicht erfordert. Der eigentliche Kern dieses Beweises wird bei \Name{Gauß} dadurch \NFolio{K52}{22}etwas verhüllt, daß anstatt der \(p\)ten Wurzel der Einheit eine unbestimmte Variable \(x\) angewendet wird, was zur Folge hat, daß Congruenzen unter ganzen rationalen Funktionen von \(x\) nach dem Modul \(1+x+x^2+\ldots+x^{p-1}\) angewendet werden müssen, anstatt deren man nur einfache Gleichungen erhält, wenn dem \(x\) der specielle Werth einer primitiven \(p\)ten Wurzel der Einheit gegeben wird. Diese Vereinfachung des sechsten Gaußischen Beweises hat zuerst \Name{Jacobi} ausgeführt und im Jahre 1827 an \Name{Legendre} brieflich mitgetheilt, welcher sie im Jahre 1830 in die dritte Ausgabe seiner théorie des nombres aufgenommen hat. Mit dieser Jacobischen Darstellung des Gaußischen Beweises stimmt auch ein von \Name{Cauchy} in Férussac bulletin im Jahre 1829 gegebener Beweis des Reciprocitätsgesetzes im Wesentlichen überein. \Name{Eisenstein}, welchem \Name{Jacobi}'s und \Name{Cauchy}'s Arbeiten über diesen Gegenstand unbekannt geblieben waren, hat denselben Beweis im Jahre 1844 in \Name{Crelle}'s Journal, Bd. 28, pag. 41, reproducirt.

Die außerdem noch zu erwähnenden Beweise des quadratischen Reciprocitätsgesetzes hängen alle mit der Theorie der Kreistheilung zusammen. Am nächsten steht den von \Name{Jacobi} und \Name{Cauchy} gegebenen Beweisen derjenige, welchen Hr. \Name{Liouville} im 12ten Bande seines Journal's, pg. 95, aufgestellt hat, dessen Unterschied von jenen hauptsächlich nur darin liegt, daß Hr. \Name{Liouville} nicht den Ausdruck der Quadratwurzel aus \(p\) durch eine \Sp{Summe} von \(p\)ten Wurzeln der Einheit, sondern den Ausdruck als \Sp{Produkt} von Differenzen dieser Einheitswurzeln anwendet, welcher, wenn man von den fertigen Resultaten der Kreistheilung keinen Gebrauch machen will, viel leichter unmittelbar herzustellen ist, und darum einen Vorzug vor jenem hat. Der Beweis von Hrn. \Name{Lebesgue}, in Liouville's Journal, Bd. 3, pag. 134, beruht auf der vollständigen Potenzerhebung des Ausdrucks der Quadratwurzel aus \(p\) durch die Einheitswurzeln, wodurch die \(\frac{1}{2}(q-1)\)te Potenz von \(p\) gewonnen wird, ohne daß die Vielfachen von \(q\) weggelassen werden. Die Coefficienten dieser Entwickelung, welche nur drei verschiedene Zahlen sind, werden in bekannter Weise durch die Anzahl der Auflösungen gewisser Congruenzen definirt, und aus dem so bestimmten Ausdrucke der \(\frac{1}{2}(q-1)\)ten Potenz von \(p\) wird das Reciprocitätsgesetz für die beiden Primzahlen \(p\) und \(q\) ohne Schwierigkeit erschlossen. An diesen Beweis von Hrn. \Name{Lebesgue} schließt sich der von \Name{Eisenstein}, in \Name{Crelle}'s Journal, Bd. 27, pag. 322, gegebene Beweis sehr genau an, obgleich er \NFolio{K52}{23}scheinbar von ganz anderen Prinzipien ausgeht. \Name{Eisenstein} gebraucht in demselben gewisse Zahlenausdrücke, welche auf combinatorischem Wege aus den bekannten Legendreschen Zeichen, deren Werthe nur \(+1\) und \(-1\) sind, je nachdem eine Zahl Rest oder Nichtrest der anderen ist, zusammengesetzt werden, und er stellt durch diese die \(\frac{1}{2}(q-1)\)te Potenz von \(p\) so dar, daß durch Weglassung der Vielfachen von \(q\) das Reciprocitätsgesetz gewonnen wird. Betrachtet man aber diese Eisensteinschen Zahlenausdrücke näher, so bemerkt man leicht ihren Ursprung aus der Kreistheilung, welchen \Name{Eisenstein} selbst verschwiegen hat, und man erkennt, daß sie nichts anderes sind, als die Coefficienten der Entwickelung einer Potenz des Ausdrucks von \(\sqrt{p}\) durch die \(p\)ten Wurzeln der Einheit, und daß sie mit den von Hrn. \Name{Lebesgue} durch die Anzahl der Auflösungen gewisser Congruenzen definirten Zahlen wesentlich übereinstimmen. Dieses hat auch Hr. \Name{Lebesgue}, in Liouville's Journal, Bd. 12, pag. 457, nachgewiesen.

Für einen der schönsten Beweise dieses von den ausgezeichnetsten Mathematikern viel bewiesenen Theorems wird aber derjenige mit Recht gehalten, welchen \Name{Eisenstein} in \Name{Crelle}'s Journal, Bd. 29, pag. 177, gegeben hat. In diesem wird das Legendresche Zeichen \(\left(\frac{p}{q}\right)\) durch Kreisfunktionen so ausgedrückt, daß bei der Vertauschung von \(p\) und \(q\) dieser Ausdruck, bis auf eine leicht zu bestimmende Änderung im Vorzeichen, ungeändert bleibt. Dieser Beweis hängt in so fern ebenfalls mit der Theorie der Kreistheilung zusammen, als der Ausdruck des \(\left(\frac{p}{q}\right)\)\Sic{624} nur die Sinus der Vielfachen von \(\frac{2\pi}{p}\) enthält, welche mit den \(p\)ten Wurzeln der Einheit ganz auf derselben Stufe stehen, auch ist dieser Ausdruck mit dem von Hrn. \Name{Liouville} in seinem Beweise angewendeten Produktausdrucke der Quadratwurzel aus \(p\) nahe verwandt. Wenn dieser Eisensteinsche Beweis schon wegen seiner vorzüglichen Eleganz beachtenswerth ist, so wird der Werth desselben noch dadurch erhöht, daß er, wie \Name{Eisenstein} selbst gezeigt hat, ohne besondere Schwierigkeit auch auf die biquadratischen und die kubischen Reciprocitätsgesetze angewendet werden kann, wenn anstatt der Kreisfunktionen elliptische Funktionen mit bestimmten Moduln angewendet werden.

Was nun in dem Gebiete der Reciprocitätsgesetze für die Reste und Nichtreste höherer Potenzen bisher geleistet worden ist, beschränkt sich zwar hauptsächlich nur auf die vollständigen Beweise dieser Gesetze für die \NFolio{K52}{24}biquadratischen und die kubischen Reste und Nichtreste und darüber hinaus nur auf gewisse sehr specielle Fälle; es ist aber grade dieses für die ganze weitere Entwickelung der Zahlentheorie von den bedeutendsten Folgen gewesen, weil dadurch das Gebiet dieser mathematischen Disciplin unendlichfach erweitert worden ist, nach \Name{Gauß} eigenen Worten: \emph{ut campus Arithmeticae sublimioris infinities quasi promoveatur.} Der eben so einfache als vielumfassende Gedanke dieser Erweiterung der Zahlentheorie, nämlich die Einführung complexer ganzer Zahlen, welche unter denselben Gesichtspunkten betrachtet werden können, als die gewöhnlichen ganzen Zahlen, ist zuerst in der im Jahre 1828 erschienenen, aber der Göttinger Akademie schon im Jahre 1825 übergebenen Abhandlung von Gauß, über die biquadratischen Reste, niedergelegt, und in einer zweiten Abhandlung über denselben Gegenstand vom Jahre 1832 weiter ausgeführt. Nach \Name{Jacobi}'s Meinung ist dieser Gedanke nicht aus dem Gebiete der Arithmetik allein erwachsen, sondern unter Mitwirkung der Theorie der elliptischen Funktionen, namentlich der lemniskatischen, für die eine complexe Multiplikation mit Zahlen von der Form \(a+b\sqrt{-1}\) und die entsprechende Division Statt hat, welche \Name{Gauß} für sich schon über ein Vierteljahrhundert eher gekannt hat, als sie durch die Arbeiten von \Name{Abel} und \Name{Jacobi} ein Allgemeingut der Wissenschaft geworden ist. Zwar ist in der Gaußischen Darstellung des Gedankens der complexen Zahlen keine Spur dieses von \Name{Jacobi} vermutheten Ursprungs zu finden; da aber \Name{Gauß} in seinen Ahandlungen\Sic{625} mehr darauf ausging, die mathematischen Wahrheiten kunstgerecht aufzubauen, als sie genetisch zu entwickeln, und da er nach seinem eigenen Ausdrucke das Gerüst abtrug, wenn der Bau vollendet war, so läßt sich schwer entscheiden, ob wirklich die Lemniskatenfunktionen mit zu den Balken des Gerüstes gehört haben, mit dessen Hülfe er dieses unvergängliche Werk errichtet hat. In der Theorie der biquadratischen Reste erscheint die Einführung der complexen Zahlen von der Form \(a+b\sqrt{-1}\) dadurch motivirt, daß die biquadratischen Reciprocitätsgesetze für gewöhnliche Primzahlen sehr complicirt sind, namentlich für die Primzahlen von der Form \(4n+1\), welche sich als Summen zweier Quadratzahlen darstellen lassen, daß diese Reciprocitätsgesetze aber die einfachste Form annehmen, wenn man die gewöhnlichen Primzahlen von der Form \(p=a^2+b^2\) in die imaginären Faktoren \(a+b\sqrt{-1}\) und \(a-b\sqrt{-1}\) zerlegt, und unter diesen als den für die vorliegende \NFolio{K52}{25}Frage wahren Primzahlen die Reciprocitätsgesetze aufstellt. Dieses neue Princip ist es, welches die genannten beiden Gaußischen Abhandlungen zu Dokumenten einer bedeutenden Epoche in der geschichtlichen Entwickelung der Zahlentheorie erhebt, welche auch auf die verwandten mathematischen Disciplinen einen großen Einfluß ausgeübt hat; die in den Abhandlungen enthaltenen neuen Sätze über biquadratische Reste treten dagegen in den Hintergrund. \Name{Gauß} hat nämlich in denselben nur diejenigen Sätze vollständig bewiesen, welche als die Ergänzungssätze zu dem biquadratischen Reciprocitätsgesetze bezeichnet werden müssen, da sie grade nur die biquadratischen Charaktere derjenigen Zahlen geben, auf welche der allgemeine Ausdruck dieses Gesetzes sich nicht erstreckt. Das vollständige Reciprocitätsgesetz für die Reste der vierten Potenzen hat er nur aufgestellt, und sein Beweis desselben, welcher in der dritten Abhandlung folgen sollte, ist niemals erschienen.

Als die erste der beiden genannten Gaußischen Abhandlungen noch nicht erschienen war, sondern nur eine vorläufige Ankündigung derselben in den Göttinger gelehrten Anzeigen, aus welcher nicht mehr zu erfahren war, als daß die Lösung der Frage: ob eine Zahl biquadratischer Rest einer gegebenen Primzahl ist, oder nicht, von den Zahlenwerthen der Unbestimmten gewisser quadratischer Formen abhängig sei, in welche der Modul gesetzt werden kann, veröffentlichte Hr. \Name{Dirichlet} eine Abhandlung über die biquadratischen Reste, in \Name{Crelle}'s Journal, Bd. 3, pag. 35. In dieser ist er, ohne von dem noch nicht bekannten neuen Gaußischen Prinzipe der complexen Zahlen Gebrauch machen zu können, durch bloße Anwendung der Theorie der quadratischen Formen und Reste schon sehr tief in die Theorie der biquadratischen Reste eingedrungen, ohne jedoch das Reciprocitätsgesetz derselben finden zu können.

In demselben Jahre 1827 fand \Name{Jacobi} in der Theorie der Kreistheilung, die er bedeutend vereinfacht und weiter ausgebildet hatte, eine reiche Quelle für die Reciprocitätsgesetze der Potenzreste, aus welcher er nicht nur den oben bereits erwähnten Beweis des quadratischen Reciprocitätsgesetzes ableiten konnte, sondern auch die in \Name{Crelle}'s Journal, Bd. 2, pg. 66, von ihm aufgestellten Sätze über kubische Reste, aus welcher er auch einige Zeit später, durch Anwendung des neuen Gaußischen Prinzip's, die vollständigen Reciprocitätsgesetze für die kubischen und die biquadratischen \NFolio{K52}{26}Reste in ihrer einfachsten Gestalt hergeleitet und bewiesen hat. Die vollständige Entwickelung dieser Sätze hat \Name{Jacobi} aber nur in seinen Vorlesungen über Zahlentheorie, in denen die Lehre von der Kreistheilung den eigentlichen Kern bildete, seinen Zuhörern in Königsberg mitgetheilt, durch deren Hefte sie sodann weiter verbreitet worden sind. Außerdem hat \Name{Jacobi} der hiesigen Akademie zwei Mittheilungen darüber in den Jahren 1837 und 1839 gemacht, welche in den Monatsberichten veröffentlicht sind. In der letzteren dieser Mittheilungen spricht er auch die Erwartung aus, daß er aus derselben Quelle eben so die Reciprocitätsgesetze für die fünften und achten Potenzen werde ableiten können, eine Erwartung, welche nicht erfüllt werden konnte, wie bald näher gezeigt werden soll.

Außer \Name{Gauß}, \Name{Jacobi} und \Name{Dirichlet} hat nur noch \Name{Eisenstein} in diesem Gebiete der kubischen und biquadratischen Reste selbständig und mit Erfolg gearbeitet. Seine ersten Beweise, des kubischen Reciprocitätsgesetzes, in \Name{Crelle}'s Journal, Bd. 27, pag. 289, und des biquadratischen, ebendaselbst Bd. 28, pag. 53, sind zwar nur ganz dieselben, welche \Name{Jacobi} mehr als zehn Jahre früher gefunden hatte, auch ist der Beweis des biquadratischen Reciprocitätsgesetzes in \Name{Crelle}'s Journal, Bd. 28, p. 233\Sic{626}, welcher dem oben besprochenen ebendaselbst, Bd. 27, pag. 322, entspricht, und ebenso wie dieser seine Abstammung aus der Kreistheilung verbirgt, zwar scharfsinnig, wie alle Arbeiten \Name{Eisenstein}'s, aber doch mehr nur scheinbar als wirklich originell; aber \Name{Eisenstein} ist bei diesen nicht stehen geblieben, sondern hat bald darauf neue Beweise dieser Gesetze gegeben, welche mit zu seinen vorzüglichsten Leistungen zu rechnen sind und mit Recht die Bewunderung der ersten Mathematiker erregt haben. Es sind dieß die schon oben beiläufig erwähnten Beweise, welche die quadratischen, kubischen und biquadratischen Reciprocitätsgesetze in ähnlicher Weise umfassen, in der Art, daß zu dem Beweise des kubischen die elliptischen Funktionen mit dem Modul \(k=\sin\frac{\pi}{12}\), und für die biquadratischen Reste die elliptischen Funktionen mit dem Modul \(k=\sin\frac{\pi}{4}=\sqrt{\frac{1}{2}}\), die Lemniskatenfunktionen, angewendet werden, also in allen diesen Fällen \Sp{periodische} Funktionen, welche für die besonderen den aliquoten Theilen ihrer Perioden entsprechenden Werthe ihrer Variabeln zu Wurzeln algebraischer Gleichungen mit ganzzahligen Coefficienten werden. Es war sehr natürlich, daß \Name{Eisenstein} \NFolio{K52}{27}in dieser Anwendung der periodischen Funktionen die wahre Quelle auch für die Reciprocitätsgesetze höherer Potenzreste gefunden zu haben glaubte, so daß er schon eine größere Arbeit über dieselben ankündigte; es ist aber weder ihm selbst noch anderen bisher gelungen, mit Hülfe dieser Principien irgend welche höhere Reciprocitätsgesetze zu beweisen, oder auch nur aufzufinden. Seine eigenen Bemühungen in dieser Beziehung sind schon an den achten Potenzen gescheitert, für deren Reciprocitätsbeziehung er nur specielle Resultate hat gewinnen können. Ebenso hat \Name{Eisenstein} in einer späteren Arbeit über die allgemeineu\Sic{627} Reciprocitätsgesetze für die Reste der Potenzen, deren Exponent eine beliebige Primzahl ist, welche im Jahre 1850 durch \Name{Jacobi} der Akademie mitgetheilt, und in den Monatsberichten derselben veröffentlicht ist, nur einen sehr beschränkten Fall ergründen können, nämlich denjenigen, in welchem eine der beiden zn\Sic{628} vergleichenden Primzahlen eine nichtcomplexe ist. Er hat dazu auch nicht die Prinzipien gebraucht, auf welche er früher seine Hoffnung gesetzt hatte, sondern nur die Mittel der Kreistheilung angewendet, und zwar die von mir gefundenen Ausdrücke, welche die complexen Zahlen der Kreistheilung, in ihre wirklichen oder idealen Primfaktoren zerlegt, darstellen. Endlich ist noch eine Arbeit von \Name{Eisenstein} zu erwähnen, in \Name{Crelle}'s Journal, Bd. 39, pg. 351, in welcher er darauf ausgeht, die allgemeinen Reciprocitätsgesetze durch Induktion zu finden. Der Weg, den er dabei einschlägt, hat aber nicht zum Ziele geführt und überhaupt kein Resultat ergeben.

Der wahre Grund, warum alle die hier genannten sehr verschiedenen, scharfsinnigen und für die quadratischen, kubischen und biquadratischen Reste auch durchaus sachgemäßen Methoden auf die Erforschung der höheren Reciprocitätsgesetze entweder gar keine, oder doch nur eine sehr beschränkte Anwendung gestattet haben, liegt in einem eigenthümlichen Umstande, welcher für die, diesen Gesetzen zu Grunde zu legenden complexen Zahlen eintritt, sobald man über die vierten Potenzen hinausgeht, nämlich in der unendlichen Anzahl der Einheiten. Die complexen Primzahlen haben in Beziehung darauf, ob sie Reste oder Nichtreste sind, ganz andere Charaktere, je nachdem man die Einheiten, mit welchen sie behaftet sein können, anders und anders wählt; die einfachsten Reciprocitätsgesetze lassen sich darum erst dann aufstellen, wenn man diese Einheiten den richtigen Bestimmungen unterworfen hat, d. h. wenn man die complexen Primzahlen \NFolio{K52}{28}um die es sich handelt, in derjenigen Form gewählt hat, welche für die vorliegende Frage die angemessenste ist. Da ferner die Reciprocitätsgesetze für die \(\lambda\)ten Potenzreste, wo \(\lambda\) als Primzahl angenommen wird, zwischen je zwei aus \(\lambda\)ten Wurzeln der Einheit gebildeten complexen Primzahlen aufgestellt werden müssen, so gehört zur Erforschung dieser Gesetze nothwendig eine vollständige Theorie dieser complexen Zahlen, namentlich ihrer Primfaktoren und Einheiten. Es gehört dazu auch wesentlich die von mir in die Zahlentheorie eingeführte Erweiterung des Gaußischen Prinzips durch die \Sp{idealen} Zahlen, ohne welche die complexen Zahlen in den meisten Fällen gar keine wahren Primfaktoren haben würden, nämlich keine solchen, welche in einer gegebenen complexen Zahl als die unveränderlichen Elemente derselben enthalten sein müßten. Es gehört selbst die Kenntniß der Klassenanzahl dieser idealen Zahlen dazu, und die Unterscheidung derjenigen Exponenten \(\lambda\), für welche diese Klassenanzahl durch \(\lambda\) nicht theilbar ist, von denjenigen, welchen eine durch \(\lambda\) theilbare Klassenanzahl zukommt, so wie auch die Kenntniß der besonderen Eigenschaften, welche die Einheiten besitzen, je nachdem der Wurzelexponent \(\lambda\) der einen oder der anderen Art angehört. Erst nachdem ich diese ganze Theorie der aus \(\lambda\)ten Wurzeln der Einheit gebildeten complexen Zahlen, und zwar mit der schon in meiner ersten Schrift über diesen Gegenstand ausgesprochenen Absicht, sie für die höheren Reciprocitätsgesetze benutzen zu können, in hinreichender Vollständigkeit erarbeitet hatte, ging ich an die Erforschung dieser Gesetze selbst, und es gelang mir im Jahre 1847 dieselben für die Reste der \(\lambda\)ten Potenzen, wenn \(\lambda\) eine Primzahl ist, für welche die Klassenanzahl der idealen Zahlen durch \(\lambda\) nicht theilbar ist, in ihrer einfachsten Form aufzufinden. Nachdem ich dieselben durch berechnete Tafeln in ziemlich großer Ausdehnung verificirt hatte, theilte ich sie im Januar 1848 an Hrn. \Name{Dirichlet} und \Name{Jacobi} und später, im Mai 1850, auch der Königl. Akademie mit, m. s. die Monatsberichte. Es blieb nun noch übrig, die gefundenen Gesetze zu beweisen. Das Mittel, zu welchem ich in dieser Absicht zuerst griff, war die Theorie der Kreistheilung, welche bereits die einfachsten Beweise aller bisher ergründeten Reciprocitätsgesetze geliefert hatte, und von welcher ich um so mehr erwarten konnte, da sie durch meine Arbeiten über complexe Zahlen wesentlich gefördert worden war. Ich fand auch in der That durch dieses Mittel die einfachen Beweise der \NFolio{K52}{29}Ergänzungssätze zu dem allgemeinen Reciprocitätsgesetze, nämlich die Charaktere oder die Indices der Einheiten und der Zahl \(1-\alpha\), des Primfaktors von \(\lambda\), welche Beweise ich gleichzeitig mit dem, nur durch Induktion erhärteten, allgemeinen Reciprocitätsgesetze der Königl. Akademie mitgetheilt habe. Ich erkannte aber bald, daß die Kreistheilung allein die vollständigen Reciprocitätsgesetze für \(\lambda\)te Potenzreste zwischen je zwei complexen Primzahlen nicht geben könne, wenn \(\lambda\) größer als drei ist, oder was dasselbe ist, wenn außer den einfachen Einheiten \(\pm 1\), \(\pm\alpha\), \(\ldots\) \(\pm\alpha^{\lambda-1}\) unendlich viele Einheiten existiren. Der Grund ist der, daß in allen complexen Zahlen der Kreistheilung die conjugirten, wirklichen oder idealen Primfaktoren nur in solchen Verbindungen vorkommen, daß, wenn man einen derselben mit einer Einheit \(E(\alpha)\), für welche \(E(\alpha)=E(\alpha^{-1})\) ist, und die ihm conjugirten Primfaktoren mit den entsprechenden conjugirten Einheiten multiplicirt, diese complexen Zahlen der Kreistheilung ganz ungeändert bleiben. Wegen dieses Umstandes kann die Kreistheilung keine Reciprocitätsgesetze geben, bei denen die verschiedene Wahl solcher Einheiten in den complexen Primzahlen einen Unterschied des Potenzcharakters bewirkt. Dieses der Theorie der Kreistheilung unübersteigliche Hinderniß für die Erkenntniß der allgemeinen Reciprocitätsgesetze ist auch durch andere Methoden in \Name{Jacobi}'s und \Name{Eisenstein}'s Arbeiten selbst nicht in irgend einem besonderen Falle besiegt worden. Den ersten Schritt über diese Gränze hinaus habe ich in einem Beweise des Reciprocitätsgesetzes für \(\lambda\)te Potenzreste, welches unter je zwei conjugirten complexen Primzahlen Statt hat, in \Name{Crelle}'s Journal, Bd. 50, pag. \Go{or-f-K42-212}{212}, gemacht, und zwar mit Hülfe gewisser, aus Einheiten gebildeter Ausdrücke, welche die \Name{Lagrange}sche Resolvente der Kreistheilung als speciellen Fall in sich enthalten, und darum als eine Verallgemeinerung der Kreistheilung angesehen werden können. Aber auch dieses neue, für die Theorie der complexen Zahlen überhaupt sehr nützliche Instrument, welches in der gegenwärtigen Untersuchung ebenfalls vielfache Anwendung finden wird, hat mir die vollständigen Beweise der Reciprocitätsgesetze nicht gegeben, und ich habe mich endlich genöthigt gesehen, den bis dahin eingeschlagenen Weg der Verallgemeinerung der Kreistheilung aufzugeben und andere Mittel und Wege aufzusuchen. Ich wendete meine Aufmerksamkeit auf die Methode des zweiten Gaußischen Beweises des \emph{theorema fundamentale}, welcher auf der Theorie der quadratischen Formen beruht. Dieser Beweis, obgleich seine Methode bis dahin \NFolio{K52}{30}auf die quadratischen Reste beschränkt geblieben war, schien mir in seinen Prinzipien denjenigen Charakter der Allgemeinheit zu haben, welcher hoffen ließ, daß dieselben mit Erfolg auch auf die Untersuchung der Reste höherer Potenzen möchten angewendet werden können, und diese meine Erwartung ist in der That erfüllt worden.

Der Hauptnerv dieses zweiten Gaußischen Beweises liegt in der Eintheilung der Klassen der quadratischen Formen einer gegebenen Determinante in \emph{Genera,} welche durch die Charaktere der Klassen bestimmt sind, und namentlich darin, daß die Anzahl der wirklich vorhandenen \emph{Genera} nur höchstens halb so groß ist, als die Anzahl der angebbaren, d. h. derjenigen, welche vermöge der vorhandenen Charaktere der Klassen möglicherweise Statt haben könnten. Nachdem dieser Punkt bei \Name{Gauß} durch die Untersuchung der \emph{Classes ancipites} festgestellt ist, wird der Beweis des Reciprocitätsgesetzes in der Art geführt, daß gezeigt wird: wenn dasselbe nicht Statt hätte, so müßte die Anzahl der wirklich vorhandenen \emph{Genera} größer sein, als die Hälfte der bloß angebbaren. Um nun nach diesen Prinzipien die Reciprocitätsgesetze der Reste und Nichtreste der \(\lambda\)ten Potenzen zu ergründen, hat man anstatt der Formen des zweiten Grades mit zwei Unbestimmten hier Formen des \(\lambda\)ten Grades mit \(\lambda\) Unbestimmten zu Grunde zu legen, und zwar Formen, deren Coefficienten nicht gewöhnliche ganze Zahlen, sondern aus \(\lambda\)ten Wurzeln der Einheit gebildete complexe ganze Zahlen sind. Die Theorie dieser Formen des \(\lambda\)ten Grades muß auch bis zu dem Punkte ergründet werden, der in der Theorie der quadratischen Formen der Stelle entspricht, an welcher der Gaußische Beweis seinen Platz gefunden hat, und sogar noch bedeutend weiter, weil der Umstand, daß in der Theorie der \(\lambda\)ten Potenzreste nicht nur Reste von Nichtresten, sondern auch die Nichtreste von \(\lambda-1\) verschiedenen Arten zu unterscheiden sind, nöthig macht, daß wenigstens in gewissen Hauptfällen die Anzahl der wirklich vorhandenen \emph{Genera} genau ermittelt, und nicht bloß eine Gränze gefunden werde, welche diese Anzahl niemals überschreiten kann. Diese schwer zu bewältigende Arbeit hat offenbar der Anwendung der Principien dieses Gaußischen Beweises auf die Untersuchung der höheren Potenzreste bisher entgegengestanden. Ich selbst würde auch nicht gewagt haben, diese Arbeit zu unternehmen, wenn ich nicht die Überzeugung gehabt hätte, daß gewiße\Sic{629}, für den vorliegenden Zweck passend zu wählende specielle Formen des \(\lambda\)ten \NFolio{K52}{31}Grades mit complexen Coefficienten ausreichen möchten, und wenn ich nicht in meinem Principe der idealen Faktoren der complexen Zahlen ein Mittel gehabt hätte, die Betrachtung der zerlegbaren Formen des \(\lambda\)ten Grades durch die bei weitem einfachere Betrachtung der complexen Zahlen, welche aus den Wurzeln einer Gleichung des Grades \(\lambda\) gebildet sind, und der idealen Faktoren derselben, zu ersetzen.

Ich gebrauche zu dem vorliegenden Zwecke zwei über einander liegende Theorieen complexer Zahlen, deren niedere, nur die Wurzeln der Gleichung \(\alpha^{\lambda}=1\) enthaltende, aus meinen früheren Arbeiten als bekannt gelten kann, und deren höhere außer dieser \(\lambda\)ten Wurzel der Einheit noch die Wurzel einer Gleichung des \(\lambda\)ten Grades enthält. Diese höhere Theorie der complexen Zahlen wird alsdann weiter in drei verschiedene Stufen getheilt, welche zu einander in derselben Beziehung stehen, wie die \emph{Ordines derivati} zu dem \emph{Ordo primitivus,} welches Verhältniß in der Theorie der complexen Zahlen die eigenthümliche Bedeutung hat, daß gewisse complexe Zahlen, welche in der niederen Stufe als wirkliche \Sp{ganze} Zahlen nicht darstellbar sind, sondern nur als wirkliche \Sp{gebrochene}, und welche darum als ideale gelten müssen, innerhalb der höheren Stufe als wirkliche und ganze complexe Zahlen dargestellt werden können. Der Gedanke, welcher dieser Anwendung verschiedener einander übergeordneter Theorieen der complexen Zahlen zu Grunde liegt, nämlich daß dasjenige, was in der Theorie der gewöhnlichen Zahlen schwer oder vielleicht gar nicht zu finden ist, in einer richtig gewählten complexen Theorie gesucht werden muß, und daß ferner dasjenige, was auch diese versagt, weiter in einer passenden höheren Theorie zu suchen ist und so fort, bis das vorgesteckte Ziel vollständig erreicht ist, darf übrigens nur als eine einfache Consequenz des ursprünglichen Gaußischen Gedankens der Einführung complexer ganzer Zahlen überhaupt angesehen werden. Man hat auch bereits Beispiele des Aufsteigens von einer complexen Theorie zu einer höheren, denn wenn z. B. bei dem Jacobischen Beweise des kubischen Reciprocitätsgesetzes \(\alpha^3=1\) und \(x^p=1\) ist, und \(p\) Primzahl der Form \(6n+1\), so ist die Anwendung der Lagrangeschen Resolvente der Kreistheilung, welche die beiden Wurzeln \(\alpha\) und \(x\) zugleich enthält, nichts anderes, als das Aufsteigen von complexen Zahlen, welche \(\alpha\) allein enthalten, zu complexen Zahlen der höheren, die Wurzeln \(\alpha\) und \(x\) enthaltenden Theorie.

\NFolio{K52}{32}Nachdem ich nun den gegenwärtigen Standpunkt der Wissenschaft in der Theorie der Potenzreste, so wie auch die leitenden Gedanken für den in derselben zu machenden weiteren Fortschritt angegeben habe, werde ich in der gegenwärtigen Abhandlung die Theorie derjenigen complexen Zahlen, auf welche der hier zu gebende Beweis der allgemeinen Reciprocitätsgesetze sich gründet, in soweit entwickeln, als es für den vorliegenden Zweck nöthig ist, und sodann den Beweis der Reciprocitätsgesetze selbst folgen lassen, durch welchen dieselben genau in derjenigen Ausdehnung, in welcher ich sie im Mai 1850 der Königlichen Akademie ohne Beweise mitgetheilt habe, vollständig nnd\Sic{630} streng begründet werden.

\Head{\SecMark{28-s1}{§ 1. Definition und allgemeine Eigenschaften der complexen Zahlen, welche der gegenwärtigen Untersuchung zu Grunde gelegt werden}§. 1.\NL Definition und allgemeine Eigenschaften der complexen Zahlen, welche der gegenwärtigen Untersuchung zu Grunde gelegt werden.}
Die in der folgenden Untersuchung in Anwendung kommenden complexen Zahlen sollen außer den Wurzeln der Gleichung des \(\lambda-1\)ten Grades
\[\alpha^{\lambda-1}+\alpha^{\lambda-2}+\alpha^{\lambda-3}+\ldots+\alpha+1=0\tag{1.}\]
auch die Wurzeln der Gleichung des \(\lambda\)ten Grades
\[\EqKey{or-eq-1231-2}w^{\lambda}=D(\alpha)\tag{2.}\]
enthalten, in welcher \(D(\alpha)\) eine nur die Wurzel \(\alpha\) enthaltende ganze complexe Zahl ist. Wenn diese Zahl \(D(\alpha)\), welche als Determinante der, die Wurzeln \(\alpha\) und \(w\) enthaltenden, complexen Zahlen bezeichnet werden soll, nicht eine vollständige \(\lambda\)te Potenz ist, so ist diese Gleichung \Go{or-eq-1231-2}{(2.)} eine irreductible, in dem Sinne, daß sie nicht in Faktoren zerlegt werden kann, deren Coefficienten ganze nur die Wurzel \(\alpha\) enthaltende complexe Zahlen sind.

Jede ganze rationale Funktion der Wurzeln \(\alpha\) und \(w\) mit ganzzahligen Coefficienten soll als eine aus diesen Wurzeln gebildete ganze complexe Zahl angesehen, und kurz als \Sp{complexe Zahl in \(w\)} bezeichnet werden. Weil vermöge der Gleichung \Go{or-eq-1231-2}{(2.)} die Potenzen von \(w\), welche höher sind, als die \(\lambda-1\)te, durch niedere ersetzt werden können, so folgt, daß jede complexe Zahl in \(w\) in die Form
\[F(w)=A+A_1w+A_2w^2+\ldots+A_{\lambda-1}w^{\lambda-1}\tag{3.}\]
gesetzt werden kann, in welcher die Coefficienten \(A\), \(A_1\), \(A_2\), \(\ldots\) \(A_{\lambda-1}\) nur \NFolio{K52}{33}die Wurzel \(\alpha\) enthaltende complexe ganze Zahlen sind, welche zum Unterschiede von den außerdem auch \(w\) enthaltenden kurz als \Sp{complexe Zahlen in \(\alpha\)} bezeichnet werden. Aus der Irreductibilität der Gleichung \Go{or-eq-1231-2}{(2.)} folgt auch, daß eine jede gegebene complexe Zahl in \(w\) nur auf eine einzige Weise in diese Form gesetzt werden kann.

Die zu einer complexen Zahl \(F(w)\) \Sp{conjugirten} Zahlen sind diejenigen, welche man erhält, indem man der Wurzel \(w\) ihre \(\lambda\) verschiedenen Werthe \(w\), \(w\alpha\), \(w\alpha^2\), \(\ldots\) \(w\alpha^{\lambda-1}\) giebt. Das Produkt dieser \(\lambda\) conjugirten Zahlen
\[F(w)F(w\alpha)F(w\alpha^2)\ldots F(w\alpha^{\lambda-1})=NF(w)\]
wird die Norm einer derselben genannt, und ist eine complexe Zahl in \(\alpha\).

Es soll ferner eine bestimmte Art dieser aus den Wurzeln der Gleichung \Go{or-eq-1231-2}{(2.)} gebildeten complexen Zahlen besonders betrachtet werden, in welcher diese Wurzeln nicht einzeln, sondern nur in folgenden bestimmten Verbindungen vorkommen:
\[\EqKey{or-eq-1234-4}\begin{aligned} z_0&=\varrho(1+w+w^2+\ldots+w^{\lambda-1})\\ z_1&=\varrho(1+\alpha w+\alpha^2w^2+\ldots+\alpha^{\lambda-1}w^{\lambda-1})\\ z_2&=\varrho(1+\alpha^2w+\alpha^4w^2+\ldots+\alpha^{2\lambda-2}w^{\lambda-1})\\ \vdots&\\ z_{\lambda-1}&=\varrho(1+\alpha^{\lambda-1}w+\alpha^{2\lambda-2}w^2+\ldots+\alpha^{(\lambda-1)^2}w^{\lambda-1}), \end{aligned}\tag{4.}\]
wo \(\varrho\) als abgekürztes Zeichen für die sehr häufig vorkommende Zahl \(1-\alpha\) gesetzt ist, welche Bedeutung dieser Buchstabe auch in dem Folgenden überall behalten soll.

Der allgemeine Ausdruck
\[z_k=\varrho(1+\alpha^kw+\alpha^{2k}w^2+\ldots+\alpha^{(\lambda-1)k}w^{\lambda-1})\]
kann auch in folgende Form gesetzt werden:
\[z_k=\frac{\varrho(1-D(\alpha))}{1-\alpha_kw}\Sic{631}\]
und giebt so
\[\alpha^kw=1-\frac{\varrho(1-D(\alpha))}{z_k}.\]

Multiplicirt man mit \(z_k\) und erhebt beide Seiten dieser Gleichung zur \(\lambda\)ten Potenz, so erhält man folgende Gleichung des \(\lambda\)ten Grades:
\[D(\alpha)z_k^{\lambda}=\left(z_k-\varrho(1-D(\alpha))\right)^{\lambda},\]
welcher, weil \(k\) in den Coefficienten nicht vorkommt, alle \(\lambda\) Werthe \(z_0\), \(z_1\), \NFolio{K52}{34}\(z_2\), \(\ldots\) \(z_{\lambda-1}\) als Wurzeln genügen müssen. Schreibt man also \(z\) statt \(z_k\) und entwickelt nach Potenzen von \(z\), so erhält man
\[\EqKey{or-eq-1236-5}z^{\lambda}-\lambda\varrho z^{\lambda-1}+\frac{\lambda(\lambda-1)}{1.2}\varrho^2(1-D(\alpha))z^{\lambda-2}-\ldots-\varrho^{\lambda}(1-D(\alpha))^{\lambda-1}=0\tag{5.}\]
welche Gleichung als die, der besonderen Art von complexen Zahlen in \(w\) zu Grunde liegende Gleichung anzusehen ist, in der Art, daß eine jede rationale und ganze Funktion der Wurzeln derselben, welche ganze complexe Zahlen in \(\alpha\) zu Coefficienten hat, als eine complexe Zahl dieser besonderen Art angesehen werden soll. Zur Unterscheidung von den allgemeineren complexen Zahlen in \(w\) sollen die aus den Wurzeln der Gleichung \Go{or-eq-1236-5}{(5.)} gebildeten, als \Sp{complexe Zahlen in \(z\)} bezeichnet werden.

Nimmt man zwei verschiedene Wurzeln der Gleichung \Go{or-eq-1236-5}{(5.)}:
\[z_k=\frac{\varrho(1-D(\alpha))}{1-\alpha^kw},\quad z_h=\frac{\varrho(1-D(\alpha))}{1-\alpha^hw},\]
und eliminirt die Größe \(w\) aus diesen Ausdrücken, so erhält man
\[z_kz_h=\frac{\varrho(1-D(\alpha))}{\alpha^h-\alpha^k}(\alpha^hz_h-\alpha^kz_k).\tag{6.}\]

Diese Formel zeigt, wie das Produkt zweier beliebigen, aber verschiedenen Wurzeln der Gleichung \Go{or-eq-1236-5}{(5.)} als lineäre Funktion derselben Wurzeln ausgedrückt wird, und zwar mit Coefficienten welche ganze complexe Zahlen in \(\alpha\) sind, weil der Nenner \(\alpha^h-\alpha^k\) gegen den Faktor \(\varrho=1-\alpha\) des Zählers hinweggehoben werden kann. Es läßt sich aber auch das Quadrat einer jeden Wurzel \(z_k\) als lineäre Funktion aller Wurzeln darstellen; denn man hat aus der Gleichung \Go{or-eq-1236-5}{(5.)} die Summe aller Wurzeln
\[\EqKey{or-eq-1238-7}z_0+z_1+z_2+\ldots+z_{\lambda-1}=\lambda\varrho,\tag{7.}\]
also wenn man mit \(z_k\) multiplicirt und die Produkte zweier verschiedenen Wurzeln lineär ausdrückt, so erhält man \(z_k^2\) als lineäre Funkion\Sic{632} aller Wurzeln und zwar ebenfalls mit \Sp{ganzen} complexen Coefficienten. Da also das Produkt je zweier Wurzeln der Gleichung \Go{or-eq-1236-5}{(5.)}, sie mögen verschieden oder auch dieselben sein, als ganze lineäre Funktion aller Wurzeln mit ganzen Coefficienten sich darstellen läßt, so folgt unmittelbar, daß dasselbe auch für ein jedes Produkt beliebig vieler Wurzeln der Fall ist, und darum auch für jede ganze rationale Funktion der Wurzeln. Man hat daher folgenden Satz:

(I.) \Sp{Jede ganze rationale Funktion der Wurzeln \(z_0\), \(z_1\), \(\ldots\) \(z_{\lambda-1}\) läßt sich als lineäre Funktion dieser Wurzeln darstellen, und} \NFolio{K52}{35}\Sp{wenn die Coefficienten dieser ganzen rationalen Funktion ganze complexe Zahlen in \(\alpha\) sind, so sind auch die Coefficienten ihres Ausdrucks in der lineären Form nur ganze complexe Zahlen in \(\alpha\).}

Die complexen Zahlen in \(z\) lassen sich also stets in folgender Form darstellen:
\[F(z)=C+Bz+B_1z_1+B_2z_2+\ldots+B_{\lambda-1}z_{\lambda-1},\tag{8.}\]
in welcher die Coefficienten \(C\), \(B\), \(B_1\), \(\ldots\) \(B_{\lambda-1}\) ganze complexe Zahlen in \(\alpha\) sind. Man kann auch diese aus \(\lambda+1\) Gliedern bestehende Form mit Hülfe der Gleichung \Go{or-eq-1238-7}{(7.)} so vereinfachen, daß sie ein Glied weniger enthält. Das erste Glied \(C\) läßt sich auf diese Weise im Allgemeinen nicht entfernen, ohne daß die Coefficienten dieser Form Brüche mit dem Nenner \(\lambda\varrho\) werden, jedes andere Glied aber kann weggeschafft werden, ohne daß dieser Übelstand eintritt. Schafft man das letzte Glied weg, so erhält man die Form
\[\EqKey{or-eq-1240-9}F(z)=C+Bz+B_1z_1+B_2z_2+\ldots+B_{\lambda-2}z_{\lambda-2}.\tag{9.}\]

\Sp{Diese Form ist eine solche, in welche eine gegebene complexe Zahl \(F(z)\) sich nur auf \emph{eine} Weise setzen läßt.} Wenn nämlich die Zahl \(F(z)\) zwei verschiedene Darstellungen derselben Form hätte, so würde durch Subtraktion derselben eine Gleichung von der Form
\[\EqKey{or-eq-1241-10}0=c+bz+b_1z_1+b_2z_2+\ldots+b_{\lambda-2}z_{\lambda-2}\tag{10.}\]
entstehen, deren Coefficienten \(c\), \(b\), \(b_1\), \(\ldots\) \(b_{\lambda-2}\) nicht alle zugleich gleich Null wären. Drückt man nun vermittelst der Ausdrücke \Go{or-eq-1234-4}{(4.)} die Wurzeln \(z\), \(z_1\), \(\ldots\) \(z_{\lambda-2}\) alle durch \(w\) aus, so erhält man eine Gleichung von folgender Form:
\[\EqKey{or-eq-1241-11}o\Sic{633}=c+\varrho m+\varrho m_1w+\varrho m_2w^2+\ldots+\varrho m_{\lambda-1}w^{\lambda-1},\tag{11.}\]
in welcher die Größen \(m\), \(m_1\), \(m_2\), \(\ldots\) \(m_{\lambda-1}\) folgende Werthe haben:
\[\begin{aligned} m&=b+b_1+b_2+\ldots+b_{\lambda-2}\\ m_1&=b+\alpha b_1+\alpha^2b_2+\ldots+\alpha^{\lambda-2}b_{\lambda-2}\\ m_2&=b+\alpha^2b_1+\alpha^4b_2+\ldots+\alpha^{2\lambda-4}b_{\lambda-2}\\ \vdots&\\ m_{\lambda-1}&=b+\alpha^{\lambda-1}b_1+\alpha^{2\lambda-2}b_2+\ldots+\alpha^{(\lambda-1)(\lambda-2)}b_{\lambda-2} \end{aligned}\]
Wegen der Irreductibilität der Gleichung \(w^{\lambda}=D(\alpha)\) kann aber die Gleichung \Go{or-eq-1241-11}{(11.)} nicht anders bestehen, als wenn die Coefficienten der einzelnen Potenzen von \(w\) alle gleich Null sind, man hat daher
\NFolio{K52}{36}\[m_1=0,\quad m_2=0,\quad\ldots\quad m_{\lambda-1}=0\text{ und }c+\varrho m=0.\]
Die ersten \(\lambda-1\) Gleichungen geben nothwendig
\[b=0,\quad b_1=0,\quad b_2=0,\quad\ldots\quad b_{\lambda-2}=0,\]
weil die Determinante dieses Systems lineärer Gleichungen nicht gleich Null ist, hieraus folgt sodann, daß auch \(m=0\) sein muß, und darum auch \(c=0\). Die Gleichung \Go{or-eq-1241-10}{(10.)} kann also nicht bestehen, ohne daß alle ihre Coefficienten einzeln gleich Null sind, woraus folgt, daß die complexe Zahl \(F(z)\) nur auf eine einzige Weise in die Form \Go{or-eq-1240-9}{(9.)} gesetzt werden kann.

Als die \Sp{conjugirten} complexen Zahlen zu \(F(z)\) sollen diejenigen betrachtet werden, welche man aus dieser erhält, indem man die Indices aller Wurzeln \(z\), \(z_1\), \(z_2\), \(\ldots\) \(z_{\lambda-2}\) um eine und dieselbe Zahl vermehrt, wobei, wenn diese Indices größer als \(\lambda-1\) werden, statt derselben nur ihre kleinsten Reste nach dem Modul \(\lambda\) zu nehmen sind. Die \(\lambda\) conjugirten Zahlen, welche man auf diese Weise erhält, sollen kurz durch \(F(z)\), \(F(z_1)\), \(F(z_2)\), \(\ldots\) \(F(z_{\lambda-1})\) bezeichnet werden, so daß allgemein
\[F(z_k)=C+Bz_k+B_1z_{k+1}+B_2z_{k+2}+\ldots+B_{\lambda-1}z_{k+\lambda-1}\]
eine jede conjugirte Zahl zu \(F(z)\) darstellt. Das Produkt aller conjugirten Zahlen
\[F(z)F(z_1)F(z_2)\ldots F(z_{\lambda-1})=NF(z),\]
welches die Norm einer derselben ausmacht, ist als symmetrische Funktion aller Wurzeln der Gleichung \Go{or-eq-1231-2}{(2.)} nur eine complexe Zahl in \(\alpha\).

\Head{\SecMark{28-s2}{§ 2. Gegenseitiges Verhältniß der complexen Zahlen in z und in w}§. 2.\NL Gegenseitiges Verhältniß der complexen Zahlen in \(z\) und in \(w\).}
Alle ganzen complexen Zahlen in \(z\) sind zugleich auch ganze complexe Zahlen in \(w\), denn die Wurzeln \(z_0\), \(z_1\), \(z_2\) \(\ldots\) \(z_{\lambda-1}\) selbst sind ganze rationale Funktionen von \(w\) mit ganzen Coefficienten. Es läßt sich auch umgekehrt jede ganze rationale Funktion von \(w\) als lineäre Funktion der Wurzeln \(z_0\), \(z_1\), \(z_2\) \(\ldots\) \(z_{\lambda-1}\) darstellen, jedoch im Allgemeinen nur so, daß in den Coefficienten dieser lineären Funktion Brüche vorkommen. Durch Umkehrung des Systems der Gleichungen, welche \(z_0\), \(z_1\) \(\ldots\) \(z_{\lambda-1}\) als Funktionen von \(w\) geben, erhält man nämlich
\NFolio{K52}{37}\[\EqKey{or-eq-1244-1}\begin{aligned} \lambda\varrho&=z_0+z_1+z_2+\ldots+z_{\lambda-1}\\ \lambda\varrho w&=z_0+\alpha^{-1}z_1+\alpha^{-2}z_2+\ldots+\alpha^{-\lambda+1}z_{\lambda-1}\\ \lambda\varrho w^2&=z_0+\alpha^{-2}z_1+\alpha^{-4}z_2+\ldots+\alpha^{-2\lambda+2}z_{\lambda-1}\\ \vdots&\\ \lambda\varrho w^{\lambda-1}&=z_0+\alpha^{-(\lambda-1)}z_1+\alpha^{-(2\lambda-2)}z_2+\ldots+\alpha^{-(\lambda-1)(\lambda-1)}z_{\lambda-1} \end{aligned}\tag{1.}\]
Multiplicirt man nun den allgemeinen Ausdruck einer ganzen complexen Zahl in \(w\)
\[F(w)=A+A_1w+A_2w^2+\ldots+A_{\lambda-1}w^{\lambda-1}\]
mit \(\lambda\varrho\), und drückt die Größen \(\lambda\varrho\), \(\lambda\varrho w\), \(\lambda\varrho w^2\) \(\ldots\) \(\lambda\varrho w^{\lambda-1}\) nach diesen Formeln durch die Wurzeln \(z_0\), \(z_1\) \(\ldots\) \(z_{\lambda-1}\) aus, so erhält man einen Ausdruck des \(\lambda\varrho F(w)\) als lineäre Funktion dieser Wurzeln mit ganzen Coefficienten, welcher durch Anwendung der Summenzeichen sich folgendermaaßen darstellen läßt:
\[\lambda\varrho F(w)=\sum\limits_{0}^{\lambda-1}{}_{k}\sum\limits_{0}^{\lambda-1}{}_{h}A_k\alpha^{-kh}z_h.\]
Wenn nun mittelst der ersten der Gleichungen \Go{or-eq-1244-1}{(1.)} \(z_{\lambda-1}\) weggeschafft und durch \(\varrho\) dividirt wird, so wird:
\[\EqKey{or-eq-1244-2}\lambda F(w)=\sum\limits_{0}^{\lambda-1}{}_{k}\sum\limits_{0}^{\lambda-2}{}_{h}\frac{A_k(\alpha^{-kh}-\alpha^k)}{1-\alpha}z_h+\lambda\sum\limits_{0}^{\lambda-1}{}_{k}A_k.\tag{2.}\]
Da der Nenner \(1-\alpha\) gegen den Faktor \(\alpha^{-kh}-\alpha^k\) des Zählers sich wegheben lässt, so sind alle Coefficienten dieses lineären Ausdrucks ganz, und man hat demnach den Satz:

\LineKey{or-eq-1245-I}(I.) \Sp{Das \(\lambda\)fache einer jeden ganzen complexen Zahl in \(w\) läßt sich stets als ganze complexe Zahl in \(z\) darstellen.}

Für die speciellere complexe Zahl \((1-w)^n\), wo \(n<\lambda\), hat man
\[A=1,\quad A_1=-\frac{n}{1}\quad A_2=+\frac{n(n-1)}{2},\quad\ldots\]
und folglich
\[\lambda(1-w)^n=\sum\limits_{0}^{\lambda-2}{}_{h}\frac{(1-\alpha^{-h})^n-(1-\alpha)^n}{1-\alpha}z_h.\]
Weil die Zahl \(\lambda\) den Faktor \(\varrho=1-\alpha\) genau \(\lambda-1\) mal enthält, und außerdem nur Einheiten, so ist \(\varrho^{\lambda-1}=\lambda E(\alpha)\), wo \(E(\alpha)\) eine Einheit bezeichnet; multiplicirt man daher mit \(E(\alpha)\), und dividirt durch \(\varrho^{n-1}\), so erhält man:
\NFolio{K52}{38}\[\varrho^{\lambda-n}(1-w)^n=E(\alpha)\sum\limits_{0}^{\lambda-2}{}_{h}\left(\left(\frac{1-\alpha^{-h}}{1-\alpha}\right)^n-1\right)z_h.\]
Hieraus folgt, \Sp{daß \(\varrho^{\lambda-n}(1-w)^n\) als ganze complexe Zahl in \(z\) sich darstellen läßt, wenn \(n\) eine ganze positive Zahl und kleiner als \(\lambda\) ist.}

Die nothwendigen und hinreichenden Bedingungen dafür, daß die allgemeine complexe Zahl \(F(w)\) selbst, und nicht bloß das \(\lambda\)fache derselben, als ganze complexe Zahl in \(z\) mit ganzen Coefficienten sich darstellen läßt, liegen vermöge der Gleichung \Go{or-eq-1244-2}{(2.)} darin, daß die Congruenz
\[\sum\limits_{0}^{\lambda-1}{}_{k}A_k(\alpha^{-kh}-\alpha^k)\equiv 0, \mo{\lambda\varrho},\]
für alle Werthe des \(h=0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\) Statt habe, welche, wenn \(h\) in \(h-1\) verwandelt und durch \(\alpha^k\) dividirt wird, auch so dargestellt werden kann:
\[\EqKey{or-eq-1247-3}\sum\limits_{1}^{\lambda-1}{}_{k}A_k(\alpha^{-hk}-1)\equiv 0, \mo{\lambda\varrho},\tag{3.}\]
für \(h=1\), \(2\), \(3\) \(\ldots\) \(\lambda-1\). Anstatt des Moduls \(\lambda\varrho\) kann man, weil \(\lambda\), abgesehen von einer Einheit, der \(\lambda-1\)ten Potenz von \(\varrho\) gleich ist, auch den Modul \(\varrho^{\lambda}\) wählen. Entwickelt man nun
\[\alpha^{-kh}=(1-(1-\alpha^{-h}))^k\]
nach dem binomischen Satze und setzt der Kürze wegen
\[\sum\limits_{1}^{\lambda-1}{}_{k}\frac{k(k-1)\ldots(k-n+1)}{1.2\ldots n}A_k=G_k\Sic{634},\]
so geht die Congruenz \Go{or-eq-1247-3}{(3.)} in folgende über:
\[\EqKey{or-eq-1247-4}\begin{aligned} &-G_1(1-\alpha^{-h})+G_2(1-\alpha^{-h})^2-G_3(1-\alpha^{-h})^3+\ldots\\ &+G_{\lambda-1}(1-\alpha^{-h})^{\lambda-1}\equiv 0, \mo{\varrho^{\lambda}}. \end{aligned}\tag{4.}\]
Hebt man aus dieser Congruenz und ihrem Modul den gemeinschaftlichen Faktor \(1-\alpha^{-h}\) hinweg, und giebt sodann dem \(h\) alle Werthe \(h=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\), welchen man auch den Werth \(h=0\) hinzufügen kann, weil für diesen die Congruenz identisch erfüllt ist, so erhält man durch Addition:
\[G_1\equiv 0, \mo{\varrho^{\lambda-1}}.\]
Läßt man nun das erste Glied aus der Congruenz \Go{or-eq-1247-4}{(4.)} hinweg, da dasselbe congruent Null ist nach dem Modul \(\varrho^{\lambda}\), hebt sodann den gemeinschaftlichen \NFolio{K52}{39}Faktor \((1-\alpha^{-h})^2\) aus dieser Congruenz und dem Modul heraus, und bildet die Summe für alle Werthe \(h=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\), so erhält man
\[G_2\equiv 0, \mo{\varrho^{\lambda-2}}.\]
In derselben Weise weiter schließend erhält man allgemein
\[G_k\equiv 0, \mo{\varrho^{\lambda-k}},\]
für \(k=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\). Diese \(\lambda-1\) Congruenzen müssen also nothwendig erfüllt sein, damit \(F(w)\) als ganze complexe Zahl in \(z\) sich darstellen lasse. Daß die Erfüllung dieser Congruenzen auch zugleich die hinreichende Bedingung hierfür ist, wird leicht gezeigt, wenn man \(F(w)\) nach Potenzen von \(1-w\) entwickelt, wodurch man
\[F(w)=G+G_1(1-w)+G_2(1-w)^2+\ldots+G_{\lambda-1}(1-w)^{\lambda-1}\]
erhält. Wenn nämlich \(G_k\equiv 0, \mo{\varrho^{\lambda-k}}\) ist, so ist nach dem oben bewiesenen Satze: daß \(\varrho^{\lambda-k}(1-w)^k\) als ganze complexe Zahl in \(z\) sich darstellen läßt, nothwendig jeder einzelne Theil dieser Entwickelung von \(F(w)\), und darum auch \(F(w)\) selbst, als ganze complexe Zahl in \(z\) darstellbar. Das gefundene Resultat giebt folgenden Lehrsatz:

\LineKey{or-eq-1248-II}(II.) \Sp{Die nothwendigen und hinreichenden Bedingungen dafür, daß eine gegebene ganze complexe Zahl in \(w\):}
\[F(w)=A+A_1w+A_2w^2+\ldots+A_{\lambda-1}w^{\lambda-1}\]
\Sp{als ganze complexe Zahl in \(z\) sich darstellen läßt, sind in folgenden \(\lambda-1\) Congruenzen enthalten:}
\[\begin{aligned} A_1+2A_2+3A_3+4A_4+\ldots+(\lambda-1)A_{\lambda-1}&\equiv 0, \mo{\varrho^{\lambda-1}},\\ A_2+3A_3+6A_4+\ldots+\frac{(\lambda-1)(\lambda-2)}{1.2.}A_{\lambda-1}&\equiv 0, \mo{\varrho^{\lambda-2}},\\ A_3+4A_4+\ldots+\frac{(\lambda-1)(\lambda-2)(\lambda-3)}{1.2.3}A_{\lambda-1}&\equiv 0, \mo{\varrho^{\lambda-3}},\\ \vdots\quad&\\ A_{\lambda-1}&\equiv 0. \mo{\varrho}. \end{aligned}\]

\Head{\SecMark{28-s3}{§ 3. Die den Gleichungswurzeln der complexen Zahlen in w entsprechenden Congruenzwurzeln}§. 3.\NL Die den Gleichungswurzeln der complexen Zahlen in \(w\) entsprechenden Congruenzwurzeln.}
Es sind nun zunächst die Bedingungen zu untersuchen, unter welchen eine gegebene complexe Primzahl in \(\alpha\), welche in dieser niederen Theorie \NFolio{K52}{40}wirklich oder auch ideal sein kann, ein Divisor der Norm einer complexen Zahl der höheren Theorie in \(w\) ist. Diese Untersuchung wird zugleich auch für die Normen der complexen Zahlen in \(z\) ausreichen, weil jede ganze complexe Zahl in \(z\) als eine ganze complexe Zahl in \(w\) dargestellt werden kann.

Sei \(\varphi(\alpha)\) irgend eine wirkliche oder ideale complexe Primzahl in \(\alpha\), jedoch nicht eine von denen, welche in der Determinante \(D(\alpha)\) enthalten sind und auch nicht die besondere Primzahl \(\varrho=1-\alpha\). Dieselbe sei ein Primfaktor der nicht complexen Primzahl \(q\), und es sei \(t\) der Exponent, zu welchem \(q\) gehört, nach dem Modul \(\lambda\), so daß \(q^t\equiv 1, \mo{\lambda}\) ist, und \(t\) der kleinste Exponent welcher dieser Bedingung entspricht, alsdann hat man, wie aus der Theorie der complexen Zahlen in \(\alpha\) bekannt ist:
\[N\varphi(\alpha)=\varphi(\alpha)\varphi(\alpha^2)\varphi(\alpha^3)\ldots\varphi(\alpha^{\lambda-1})=q^t.\]
Ferner ist für jede nicht durch \(\varphi(\alpha)\) theilbare wirkliche complexe Zahl \(D(\alpha)\)
\[D(\alpha)^{\frac{1}{\lambda}(N\varphi(\alpha)-1)}=D(\alpha)^{\frac{1}{\lambda}(q^t-1)}\equiv\alpha^i, \mo{\varphi(\alpha)},\]
wo \(i\) eine der Zahlen \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\) ist, und es ist \(D(\alpha)\) ein \(\lambda\)ter Potenzrest von \(\varphi(\alpha)\), wenn \(i=0\) ist, ein Nichtrest, wenn \(i\) nicht gleich Null ist, und zwar ein Nichtrest der \(i\)ten Klasse. Es sei endlich
\[F(w)=A+A_1w+A_2w^2+\ldots+A_{\lambda-1}w^{\lambda-1}\]
eine beliebige complexe Zahl in \(w\).

Um nun zu untersuchen, ob \(\varphi(\alpha)\) ein Divisor von \(NF(w)\) ist, wird \(F(w)\) zur \(q\)ten Potenz erhoben, und zwar in der Art, daß die den Faktor \(q\) enthaltenden Glieder dieser \(q\)ten Potenz weggelassen werden, wodurch man eine Congruenz nach dem Modul \(q\) erhält\Fn{Die Congruenz zweier complexen Zahlen in \(w\) in Beziehung auf einen Modul, welcher eine nichtcomplexe Zahl, oder auch eine complexe Zahl in \(\alpha\) ist, hat die Bedeutung, daß wenn beide Seiten der Congruenz in die oben aufgestellte Normalform gesetzt werden, in welche eine gegebene complexe Zahl in \(w\) sich nur auf eine einzige Weise setzen läßt, die Coefficienten aller \(\lambda\) Glieder auf der einen Seite den entsprechenden auf der anderen Seite einzeln congruent sein müssen. Dasselbe gilt auch für die Congruenzen unter complexen Zahlen in \(z\).}. Weil in einem Polynom, welches zur \(q\)ten Potenz erhoben wird, wenn \(q\) Primzahl ist, außer den \(q\)ten Potenzen der einzelnen Theile alle übrigen Glieder den Faktor \(q\) enthalten, so wird
\[F(w)^q\equiv A^q+A_1^qw^q+A_2^qw^{2q}+\ldots+A_{\lambda-1}^qw^{(\lambda-1)q}, \mo{q}.\tag{1.}\] \NFolio{K52}{41}Erhebt man in derselben Weise \(t\) mal hinter einander zur \(q\)ten Potenz, so erhält man
\[\EqKey{or-eq-1252-2}F(w)^{q^t}\equiv A^{q^t}+A_1^{q^t}w^{q^t}+A_2^{q^t}w^{2q^t}+\ldots+A_{\lambda-1}^{q^t}w^{(\lambda-1)q^t}, \mo{q}.\tag{2.}\]
Weil die Coefficienten \(A\), \(A_1\), \(A_2\) \(\ldots\) \(A_{\lambda-1}\) complexe Zahlen in \(\alpha\) sind, und \(q^t\equiv 1, \mo{\lambda}\), so hat man, wie aus der Theorie dieser complexen Zahlen bekannt ist:
\[A_h^{q^t}\equiv A_h, \mo{q},\]
ferner ist
\[w^{q^t}=ww^{q^t-1}=wD(\alpha)^{\frac{1}{\lambda}(q^t-1)},\]
und weil
\[D(\alpha)^{\frac{1}{\lambda}(q^t-1)}\equiv\alpha^i, \mo{\varphi(\alpha)},\]
so ist
\[w^{q^t}\equiv w\alpha^i, \mo{\varphi(\alpha)}.\]
Nimmt man nun in der Congruenz \Go{or-eq-1252-2}{(2.)} anstatt des Moduls \(q\) den Modul \(\varphi(\alpha)\), welcher ein Theiler von \(q\) ist, und setzt die gefundenen Ausdrücke für \(A_h^{q^t}\) und \(w^{q^t}\) ein, so hat man
\[F(w)^{q^t}\equiv A+A_1w\alpha^i+A_2w^2\alpha^{2i}+\ldots+A_{\lambda-1}w^{\lambda-1}\alpha^{(\lambda-1)i}, \mo{\varphi(\alpha)},\]
welche Congruenz auch so dargestellt werden kann:
\[F(w)^{q^t}\equiv F(w\alpha^i), \mo{\varphi(\alpha)}.\tag{3.}\]

Erhebt man beide Seiten dieser Congruenz zu wiederholten Malen zur Potenz \(q^t\), so erhält man daraus die verallgemeinerte
\[\EqKey{or-eq-1253-4}F(w)^{q^{ht}}\equiv F(w\alpha^{hi}), \mo{\varphi(\alpha)},\tag{4.}\]
und wenn \(h\) gleich einem Vielfachen von \(\lambda\) genommen wird:
\[F(w)^{q^{k\lambda t}}\equiv F(w), \mo{\varphi(\alpha)},\]
aus welcher Congruenz unmittelbar folgender Satz hervorgeht:

(I.) \Sp{Wenn irgend eine Potenz einer complexen Zahl \(F(w)\) durch eine nicht in \(\varrho D(\alpha)\) enthaltene, wirkliche oder ideale} \NFolio{K52}{42}\Sp{Primzahl \(\varphi(\alpha)\) theilbar ist, so ist auch diese Zahl \(F(w)\) selbst durch \(\varphi(\alpha)\) theilbar.}

Es sollen nun in der Congruenz \Go{or-eq-1253-4}{(4.)} die beiden Fälle: erstens wo \(i\) nicht congruent Null ist, und zweitens wo \(i\) congruent Null ist, nach dem Modul \(\lambda\), besonders betrachtet werden.

Wenn erstens \(i\) nicht \(\equiv 0, \mo{\lambda}\), also die Determinante \(D(\alpha)\) ein Nichtrest von \(\varphi(\alpha)\) ist, so gebe man dem \(h\) in der Congruenz \Go{or-eq-1253-4}{(4.)} nach einander die Werthe \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\), und multiplicire die so erhaltenen Congruenzen, so hat man:
\[\begin{aligned} F(w)^{1+q^t+q^{2t}+\ldots+q^{(\lambda-1)t}}&\equiv F(w)F(w\alpha^i)F(w\alpha^{2i})\\ &\ldots F(w\alpha^{(\lambda-1)i}), \mo{\varphi(\alpha)}. \end{aligned}\tag{5.}\]
Setzt man der Kürze wegen
\[1+q^t+q^{2t}+\ldots+q^{(\lambda-1)t}=Q,\]
und bezeichnet das Produkt der \(\lambda\) conjugirten complexen Zahlen in \(w\), als Norm, durch \(NF(w)\), so ist
\[F(w)^Q\equiv NF(w), \mo{\varphi(\alpha)}.\]
Hieraus folgt nun, daß die Norm von \(F(w)\) niemals durch \(\varphi(\alpha)\) theilbar sein kann, ohne daß eine Potenz von \(F(w)\) durch \(\varphi(\alpha)\) theilbar ist, und weil gezeigt worden ist, daß eine Potenz von \(F(w)\) nicht durch \(\varphi(\alpha)\) theilbar sein kann, ohne daß \(F(w)\) selbst durch \(\varphi(\alpha)\) theilbar ist, so hat man folgenden Lehrsatz:

\LineKey{or-eq-1257-II}(II.) \Sp{Wenn \(\varphi(\alpha)\) eine complexe Primzahl in \(\alpha\) ist, in Beziehung auf welche die Determinante \(D(\alpha)\) ein Nichtrest ist, so enthält die Norm einer complexen Zahl \(F(w)\) nur dann den Faktor \(\varphi(\alpha)\), wenn \(F(w)\) selbst durch \(\varphi(\alpha)\) theilbar ist.}

Hieraus folgt ferner, \Sp{daß, wenn die Norm \(NF(w)\) einen Primfaktor \(\varphi(\alpha)\) enthält, für welchen die Determinante \(D(\alpha)\) Nichtrest ist, diese Norm den Primfaktor \(\varphi(\alpha)\) nothwendig \(\lambda\) mal, oder \(k\lambda\) mal enthalten muß.}

Es sei nun zweitens \(i\equiv 0, \mo{\lambda}\), also \(\varphi(\alpha)\) eine solche Primzahl, in Beziehung auf welche die Determinante \(D(\alpha)\) ein \(\lambda\)ter Potenzrest ist, so hat man:
\NFolio{K52}{43}\[D(\alpha)\equiv\xi^{\lambda}, \mo{\varphi(\alpha)},\tag{6.}\]
wo \(\xi\) eine wirkliche complexe Zahl in \(\alpha\) ist. Die \(\lambda\) Wurzeln dieser Congruenz des \(\lambda\)ten Grades sind, wenn eine derselben durch \(\xi\) bezeichnet wird:
\[\xi,\quad\xi\alpha,\quad\xi\alpha^2,\quad\ldots\quad\xi\alpha^{\lambda-1}.\]
Diese Congruenzwurzeln entsprechen vollständig den Wurzeln
\[w,\quad w\alpha,\quad w\alpha^2,\quad\ldots\quad w\alpha^{\lambda-1}\]
der Gleichung
\[D(\alpha)=w^{\lambda},\]
und können denselben auf \(\lambda\) verschiedene Weisen zugeordnet werden, in der Art, daß, wenn der bestimmten Gleichungswurzel \(w\) die Congruenzwurzel \(\xi\alpha^k\) als die entsprechende zugeordnet wird, allgemein der Gleichungswurzel \(w\alpha^h\) die Congruenzwurzel \(\xi\alpha^{k+h}\) entspricht.

Hat man irgend eine ganze und rationale Gleichung unter ganzen complexen Zahlen in \(w\), welche, wenn alle Glieder auf eine Seite gebracht werden, immer die Form
\[\Phi(w)=0\]
annimmt, wo \(\Phi(w)\) irgendwie aus Summen, Differenzen, Produkten oder Potenzen complexer Zahlen in \(w\) zusammengesetzt sein kann, so muß \(\Phi(w)\), wenn \(w\) als eine unbestimmte Größe aufgefaßt wird, nothwendig den Faktor \(w^{\lambda}-D(\alpha)\) enthalten, weil die Gleichung \(w^{\lambda}-D(\alpha)=0\) eine irreductible ist. Setzt man nun für \(w\) irgend eine der Congruenzwurzeln \(\xi\), \(\xi\alpha\), \(\ldots\) \(\xi\alpha^{\lambda-1}\), so wird der Faktor \(w^{\lambda}-D(\alpha)\), und mit ihm \(\Phi(w)\) selbst, congruent Null nach dem Modul \(\varphi(\alpha)\). Man hat also folgenden Satz:

(III.) \Sp{Aus einer jeden rationalen ganzen Gleichung unter complexen Zahlen in \(w\) erhält man eine richtige Congruenz nach einem Modul \(\varphi(\alpha)\), für welchen die Determinante \(\lambda\)ter Potenzrest ist, wenn man die Wurzel \(w\) durch irgend eine Wurzel der Congruenz}
\[\xi^{\lambda}\equiv D(\alpha), \mo{\varphi(\alpha)},\]
\Sp{ersetzt.}

Wendet man diesen Satz auf die Norm einer complexen Zahl \((Fw)\Sic{635}\) an, so hat man aus der Gleichung
\NFolio{K52}{44}\[NF(w)=F(w)F(w\alpha)F(w\alpha^2)\ldots F(w\alpha^{\lambda-1})\]
die Congruenz:
\[NF(w)\equiv F(\xi)F(\xi\alpha)F(\xi\alpha^2)\ldots F(\xi\alpha^{\lambda-1}), \mo{\varphi(\alpha)},\tag{7.}\]
und durch diese folgenden Satz:

(IV.) \Sp{Wenn die Norm einer complexen Zahl \(F(w)\) durch die complexe Primzahl \(\varphi(\alpha)\) theilbar ist, für welche \(D(\alpha)\) ein \(\lambda\)ter Potenzrest ist, so ist nothwendig eine der nur \(\alpha\) enthaltenden complexen Zahlen \(F(\xi\alpha^h)\), welche man erhält, indem man für \(w\) eine der entsprechenden Congruenzwurzeln setzt, durch \(\varphi(\alpha)\) theilbar;}

\noindent und umgekehrt:

\Sp{Wenn eine complexe Zahl \(F(w)\) die Eigenschaft hat, daß, wenn man für \(w\) eine der entsprechenden Congruenzwurzeln setzt, die daraus entstehende complexe Zahl in \(\alpha\) durch \(\varphi(\alpha)\) theilbar ist, so ist \(NF(w)\) theilbar durch \(\varphi(\alpha)\).}

Setzt man in dem Ausdrucke einer beliebigen complexen Zahl in \(w\)
\[F(w)=A+A_1w+A_2w^2+\ldots+A_{\lambda-1}w^{\lambda-1},\]
für \(w\) nach einander die \(\lambda\) Werthe \(w\), \(w\alpha\), \(w\alpha^2\), \(\ldots\) \(w\alpha^{\lambda-1}\), multiplicirt die so erhaltenen Gleichungen der Reihe nach mit \(1\), \(\alpha\),\Sic{636} \(\alpha^{-h}\), \(\alpha^{-2h}\), \(\ldots\) \(\alpha^{-(\lambda-1)h}\) und addirt, so erhält man:
\[F(w)+\alpha^{-h}F(w\alpha)+\alpha^{-2h}F(w\alpha^2)+\ldots+\alpha^{-(\lambda-1)h}F(w\alpha^{\lambda-1})=\lambda A_hw^h,\]
und wenn man anstatt \(w\) in dieser Gleichung die Congruenzwurzel \(\xi\) setzt, so hat man die Congruenz:
\[\begin{aligned} F(\xi)+\alpha^{-h}F(\xi\alpha)+\alpha^{-2h}F(\xi\alpha^2)+\ldots+\alpha^{-(\lambda-1)h}F(\xi\alpha^{-1}\Sic{637})&\\ \equiv\lambda A_h\xi^h, \mo{\varphi(\alpha)}.& \end{aligned}\]
Wenn nun die complexen Zahlen \(F(\xi)\), \(F(\xi\alpha)\), \(F(\xi\alpha^2)\) \(\ldots\) alle durch \(\varphi(\alpha)\) theilbar sind, so muß nothwendig \(A_h\equiv 0\) sein, nach dem Modul \(\varphi(\alpha)\), für alle Werthe \(h=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\), also alle Coefficienten von \(F(w)\) müssen durch \(\varphi(\alpha)\) theilbar sein. Man hat daher folgenden Satz:

(V.) \Sp{Wenn die complexe Zahl \(F(w)\) die Eigenschaft hat, daß alle die complexen Zahlen in \(\alpha\), welche man aus ihr erhält, indem man für \(w\) die \(\lambda\) entsprechenden Congruenzwurzeln setzt, den Faktor \(\varphi(\alpha)\) enthalten, so enthält \(F(w)\) selbst den Faktor \(\varphi(\alpha)\).}

\NFolio{K52}{45}\Head{\SecMark{28-s4}{§ 4. Die idealen Primfaktoren der complexen Zahlen in w und in z}§. 4.\NL Die idealen Primfaktoren der complexen Zahlen in \(w\) und in \(z\).}
Bei der Untersuchung der idealen Primfaktoren der complexen Zahlen in \(w\) hat man von den complexen Primzahlen in \(\alpha\) auszugehen, welche innerhalb dieser niederen Theorie selbst ideal oder wirklich sein können, und man hat diese mit Hülfe der Wurzeln der Gleichung \(w^{\lambda}=D(\alpha)\) weiter in diejenigen Faktoren zu zerlegen, welche innerhalb dieser höheren Theorie der complexen Zahlen in \(w\) als die wahren Primfaktoren anzusehen sind; denn die complexen Zahlen in \(w\) stehen zu denen in \(\alpha\) genau in demselben Verhältniß, wie diese selbst zu den gewöhnlichen ganzen Zahlen stehen: was in der niederen Theorie nothwendig als Primzahl angesehen werden muß, wird in der höheren Theorie im Allgemeinen weiter zerlegbar, sei es in wirklicher oder in idealer Weise. Wenn also \(\varphi(\alpha)\) eine wirkliche oder ideale complexe Primzahl in der Theorie der complexen Zahlen in \(\alpha\) ist, so handelt es sich darum von dem Standpunkte der Theorie der complexen Zahlen in \(w\) aus, diese Zahl \(\varphi(\alpha)\) weiter in diejenigen idealen oder wirklichen Faktoren zu zerlegen, welche innerhalb dieser höheren Theorie als die Primfaktoren anzusehen sind. Wenn nur diejenigen Primzahlen \(\varphi(\alpha)\) in Betracht gezogen werden, welche in \(\varrho D(\alpha)\) nicht enthalten sind, so sind dieselben wieder in der Rücksicht besonders zu betrachten: ob für sie die Determinante \(D(\alpha)\) Nichtrest oder Rest einer \(\lambda\)ten Potenz ist.

Ich stelle nun zunächst für diese beiden verschiedenen Arten der Primzahlen \(\varphi(\alpha)\) die Definitionen der idealen Primfaktoren innerhalb der Theorie der complexen Zahlen in \(w\) fest, und werde alsdann zeigen, daß die so definirten idealen Primfaktoren die wesentliche und erschöpfende Eigenschaft wahrer Primfaktoren besitzen, nämlich die, daß sie in einer jeden gegebenen complexen Zahl stets in unveränderlicher Weise enthalten sind, und daß sie in allen Fällen, wo \Sp{wirkliche} Primfaktoren existiren, mit diesen vollständig übereinstimmen.

Definition: \Sp{Wenn \(\varphi(\alpha)\) eine ideale oder wirkliche complexe Primzahl innerhalb der Theorie der complexen Zahlen in \(\alpha\) ist, für welche \(D(\alpha)\) ein Nichtrest einer \(\lambda\)ten Potenz ist, so soll \(\varphi(\alpha)\) auch in der Theorie der complexen Zahlen in \(w\) als Primzahl angesehen werden.}

\NFolio{K52}{46}Für die Zerlegung der complexen Primzahlen der anderen Art, für welche \(D(\alpha)\) ein \(\lambda\)ter Potenzrest ist, benutze ich folgende complexe Zahl:
\[\Psi(w)=(w-\xi\alpha)(w-\xi\alpha^2)\ldots(w-\xi\alpha^{\lambda-1}),\tag{1.}\]
in welcher \(\xi\) ebenso wie oben eine Wurzel der Congruenz \(\xi^{\lambda}\equiv D(\alpha), \mo{\varphi(\alpha)}\), bezeichnet. Diese complexe Zahl kann auch so dargestellt werden:
\[\EqKey{or-eq-1272-2}\Psi(w)=w^{\lambda-1}+\xi w^{\lambda-2}+\xi^2w^{\lambda-3}+\ldots\Sic{638}\xi^{\lambda-1},\tag{2.}\]
oder in Form eines Bruches:
\[\Psi(w)=\frac{w^{\lambda}-\xi^{\lambda}}{w-\xi}.\]
Mit Hülfe dieser complexen Zahl \(\Psi(w)\) gebe ich nun folgende Definition der idealen Primfaktoren des \(\varphi(\alpha)\) in der Theorie der complexen Zahlen in \(w\):

Definition: \Sp{Wenn \(\varphi(\alpha)\) eine ideale oder wirkliche complexe Primzahl innerhalb der Theorie der complexen Zahlen in \(\alpha\) ist, für welche \(D(\alpha)\) ein \(\lambda\)ter Potenzrest ist, und man hat}
\[\Psi(w\alpha^{-k})F(w)\equiv 0, \mo{\varphi(\alpha)},\]
\Sp{so soll von \(F(w)\) ausgesagt werden: es enthält einen idealen Primfaktor des \(\varphi(\alpha)\) und zwar denjenigen, welcher zur Congruenzwurzel \(\xi\alpha^k\) gehört. Wenn ferner}
\[\Psi(w\alpha^{-k})^m\cdot F(w)\equiv 0, \mo{\varphi(\alpha)^m},\]
\Sp{aber}
\[\Psi(w\alpha^{-k})^{m+1}\cdot F(w)\text{ nicht }\equiv 0, \mo{\varphi(\alpha)^{m+1}},\]
\Sp{so soll von der complexen Zahl \(F(w)\) ausgesagt werden: sie enthält den zur Congruenzwurzel \(\xi\alpha^k\) gehörenden idealen Primfaktor des \(\varphi(\alpha)\) genau \(m\) mal.}

Nach dieser Definition giebt es in der Theorie der complexen Zahlen in \(w\) so viele verschiedene ideale Primfaktoren einer complexen Primzahl \(\varphi(\alpha)\) der niederen Theorie, für welche die Determinante \(D(\alpha)\) ein \(\lambda\)ter Potenzrest ist, als die Congruenz
\[\xi^{\lambda}\equiv D(\alpha), \mo{\varphi(\alpha)}\]
verschiedene Wurzeln hat, also \(\lambda\), welche als \Sp{conjugirte} ideale Primfaktoren des \(\varphi(\alpha)\) bezeichnet werden sollen, und deren Produkt, die Norm des \NFolio{K52}{47}idealen Primfaktors, überall der Primzahl \(\varphi(\alpha)\) selbst gleich genommen werden soll.

Ich beweise nun zunächst, daß die so definirten idealen Primfaktoren der folgenden ersten Bedingung wahrer Primzahlen genügen:

(I.) \Sp{Wenn zwei oder mehrere complexe Zahlen einen bestimmten idealen Primfaktor nicht enthalten, so enthält das Produkt derselben diesen Primfaktor ebenfalls nicht.}

Es seien \(F(w)\) und \(G(w)\) zwei complexe Zahlen und \(H(w)\) das Produkt derselben, also \(F(w)\cdot G(w)=H(w)\). Es sei ferner zunächst \(\varphi(\alpha)\) eine complexe Primzahl der ersten Art, für welche \(D(\alpha)\) Nichtrest ist, so ist nach der Definition \(\varphi(\alpha)\) selbst auch in der Theorie der complexen Zahlen in \(w\) eine Primzahl. Wenn nun \(F(w)\) und \(G(w)\) den Faktor \(\varphi(\alpha)\) nicht enthalten, so enthalten nach dem zweiten der im \Go{or-28-s3}{§. 3}. bewiesenen Sätze \(NF(w)\) und \(NG(w)\) denselben ebenfalls nicht, und weil diese Normen nur complexe Zahlen in \(\alpha\) sind, so enthält das Produkt derselben \(NF(w)\cdot NG(w)=NH(w)\) diesen Primfaktor \(\varphi(\alpha)\) auch nicht, woraus nach demselben erwähnten Satze des \Go{or-28-s3}{§. 3}. folgt, daß auch \(H(w)\) denselben nicht enthält. Es sei nun zweitens \(\varphi(\alpha)\) eine Primzahl der zweiten Art, für welche \(D(\alpha)\) ein \(\lambda\)ter Potenzrest ist, und \(F(w)\) so wie \(G(w)\) enthalten den zur Congruenzwurzel \(\xi\alpha^k\) gehörenden idealen Primfaktor des \(\varphi(\alpha)\) nicht, so hat man nach der Definition
\[\begin{aligned} \Psi(w\alpha^{-k})F(w)\text{ nicht }&\equiv 0,\\ \Psi(w\alpha^{-k})G(w)\text{ nicht }&\equiv 0, \end{aligned}\mo{\varphi(\alpha)}.\]
Wenn nun eine complexe Zahl in \(w\) durch \(\varphi(\alpha)\) nicht theilbar ist, so muß dieselbe nach dem letzten Satze des \Go{or-28-s3}{§. 3}., wenn man anstatt \(w\) die Congruenzwurzeln \(\xi\), \(\xi\alpha\), \(\xi\alpha^2\), \(\ldots\) \(\xi\alpha^{\lambda-1}\) setzt, wenigstens für einen dieser Werthe durch \(\varphi(\alpha)\) nicht theilbar sein; da aber \(\Psi(w)\), wie der Produktausdruck dieser complexen Zahl zeigt, congruent Null wird, sobald für \(w\) eine der Congruenzwurzeln \(\xi\alpha\), \(\xi\alpha^2\), \(\ldots\) \(\xi\alpha^{\lambda-1}\) gesetzt wird, und nur für die eine Substitution der Congruenzwurzel \(\xi\) nicht congruent Null ist, nach dem Modul \(\varphi(\alpha)\), so folgt, daß die beiden complexen Zahlen
\[\Psi(w\alpha^{-k})F(w)\text{ und }\Psi(w\alpha^{-k})G(w)\]
für die Substitution der Congruenzwurzel \(\xi\alpha^k\) anstatt \(w\), nicht congruent Null werden, nach dem Modul \(\varphi(\alpha)\). Es ist also
\NFolio{K52}{48}\[\begin{aligned} \Psi(\xi)F(\xi\alpha^k)\text{ nicht }&\equiv 0,\\ \Psi(\xi)G(\xi\alpha^k)\text{ nicht }&\equiv 0, \end{aligned}\mo{\varphi(\alpha)},\]
also auch
\[F(\xi\alpha^k)\text{ nicht }\equiv 0,\quad G(\xi\alpha^k)\text{ nicht }\equiv 0, \mo{\varphi(\alpha)},\]
und weil diese nur complexe Zahlen in \(\alpha\) sind, so ist auch
\[F(\xi\alpha^k)G(\xi\alpha^k)\text{ nicht }\equiv 0, \mo{\varphi(\alpha)}.\]
Enthielte nun aber \(F(w)G(w)=H(w)\) den idealen Primfaktor des \(\varphi(\alpha)\) welcher zur Congruenzwurzel \(\xi\alpha^k\) gehört, so müßte nach der Definition sein:
\[\Psi(w\alpha^{-k})F(w)G(w)\equiv 0, \mo{\varphi(\alpha)},\]
also, wenn für \(w\) die Congruenzwurzel \(\xi\alpha^k\) gesetzt wird, so müßte auch
\[\Psi(\xi)F(\xi\alpha^k)G(\xi\alpha^k)\equiv 0, \mo{\varphi(\alpha)},\]
sein, und weil \(\Psi(\xi)\) nicht congruent Null ist, so müßte
\[F(\xi\alpha^k)G(\xi\alpha^k)\equiv 0, \mo{\varphi(\alpha)}\]
sein, welches nicht der Fall ist. Das Produkt \(F(w)G(w)=H(w)\) enthält also keinen idealen Primfaktor, welcher nicht schon in einem der beiden Faktoren enthalten ist, und dieser für das Produkt zweier Faktoren bewiesene Satz wird ohne Schwierigkeit auch auf jedes Produkt einer beliebigen Anzahl von Faktoren ausgedehnt.

Auf diesen soeben bewiesenen specielleren Satz stützt sich nun der Beweis des folgenden allgemeineren Satzes:

(II.) \Sp{Das entwickelte Produkt zweier oder mehrerer complexer Zahlen in \(w\) enthält genau dieselben idealen Primfaktoren, und zwar jeden derselben genau so oft, als die Faktoren dieses Produkts zusammengenommen.}

Es sei wieder \(F(w)G(w)=H(w)\), und es sei erstens \(\varphi(\alpha)\) eine complexe Primzahl der ersten Art, für welche \(D(\alpha)\) Nichtrest einer \(\lambda\)ten Potenz ist, welche also auch in der Theorie der complexen Zahlen in \(w\) als Primzahl definirt ist. Diese Primzahl \(\varphi(\alpha)\) sei in \(F(w)\) genau \(m\) mal und in \(G(w)\) genau \(n\) mal enthalten, so daß man setzen kann:
\[F(w)=\varphi(\alpha)^mF_1(w),\quad G(w)=\varphi(\alpha)^nG_1(w),\]
so ist
\[H(w)=\varphi(\alpha)^{m+n}F_1(w)G_1(w),\] \NFolio{K52}{49}also \(H(w)\) enthält den Primfaktor \(\varphi(\alpha)\) \(m+n\) mal. Daß es denselben auch nicht mehr als \(m+n\) mal enthält, folgt aber daraus, daß weder \(F_1(w)\) noch \(G_1(w)\) denselben enthält, und folglich nach dem vorigen Satze auch das Produkt \(F_1(w)G_1(w)\) ihn nicht enthalten kann.

Es sei nun zweitens \(\varphi(\alpha)\) eine complexe Primzahl der zweiten Art, für welche \(D(\alpha)\) ein \(\lambda\)ter Potenzrest ist, und es enthalte \(F(w)\) den zur Congruenzwurzel \(\xi\alpha^k\) gehörenden idealen Primfaktor des \(F(\alpha)\Sic{639}\) genau \(m\) mal, \(G(w)\) enthalte denselben genau \(n\) mal, so hat man:
\[\begin{aligned} \Psi(w\alpha^{-k})^mF(w)&\equiv 0 \mo{\varphi(\alpha)^m},\\ \Psi(w\alpha^{-k})^nG(w)&\equiv 0 \mo{\varphi(\alpha)^n}, \end{aligned}\]
also kann man setzen:
\[\begin{aligned} \Psi(w\alpha^{-k})^mF(w)&=\varphi(\alpha)^mP(w),\\ \Psi(w\alpha^{-k})^nG(w)&=\varphi(\alpha)^nQ(w), \end{aligned}\]
woraus folgt:
\[\Psi(w\alpha^{-k})^{m+n}F(w)G(w)=\varphi(\alpha)^{m+n}P(w)Q(w),\]

Diese Gleichung zeigt, daß das Produkt \(F(w)G(w)=H(w)\) den zur Congruenzwurzel \(\xi\alpha^k\) gehörenden idealen Primfaktor des \(\varphi(\alpha)\) \(m+n\) mal enthält. Daß es denselben auch nicht mehr als \(m+n\) mal enthält, wird folgendermaaßen bewiesen. Nach der Voraussetzung, daß \(F(w)\) den in Rede stehenden idealen Primfaktor nicht mehr als \(m\) mal, und \(G(w)\) denselben nicht mehr als \(n\) mal enthält, hat man:
\[\begin{aligned} \Psi(w\alpha^{-k})^{m+1}F(w)\text{ nicht }&\equiv 0, \mo{\varphi(\alpha)^{m+1}},\\ \Psi(w\alpha^{-k})^{n+1}G(w)\text{ nicht }&\equiv 0, \mo{\varphi(\alpha)^{n+1}}, \end{aligned}\]
also
\[\begin{aligned} \Psi(w\alpha^{-k})\varphi(\alpha)^mP(w)\text{ nicht }&\equiv 0, \mo{\varphi(\alpha)^{m+1}},\\ \Psi(w\alpha^{-k})\varphi(\alpha)^nQ(w)\text{ nicht }&\equiv 0, \mo{\varphi(\alpha)^{n+1}}, \end{aligned}\]
und folglich auch:
\[\begin{aligned} \Psi(w\alpha^{-k})P(w)\text{ nicht }&\equiv 0, \mo{\varphi(\alpha)},\\ \Psi(w\alpha^{-k})Q(w)\text{ nicht }&\equiv 0, \mo{\varphi(\alpha)}, \end{aligned}\] \NFolio{K52}{50}woraus folgt, daß weder \(P(w)\) noch \(Q(w)\) diesen idealen Primfaktor enthält, und mithin das Produkt derselben ihn ebenfalls nicht enthalten kann, oder was dasselbe ist, daß das Produkt
\[\Psi(w\alpha^{-k})P(w)Q(w)\]
den Faktor \(\varphi(\alpha)\) nicht enthalten kann. Aus der Gleichung
\[\Psi(w\alpha^{-k})^{m+n}F(w)G(w)=\varphi(\alpha)^{m+n}P(w)Q(w)\]
folgt aber:
\[\Psi(w\alpha^{-k})^{m+n+1}F(w)G(w)=\varphi(\alpha)^{m+n}\Psi(w\alpha^{-k})P(w)Q(w),\]
und hieraus:
\[\Psi(w\alpha^{-k})^{m+n+1}F(w)G(w)\text{ nicht }\equiv 0, \mo{\varphi(\alpha)^{m+n+1}};\]
also das Produkt \(F(w)G(w)\) enthält den zur Congruenzwurzel \(\xi\alpha^k\) gehörenden idealen Primfaktor des \(\varphi(\alpha)\) nicht mehr als \(m+n\) mal. Eine wiederholte Anwendung dieses für zwei Faktoren bewiesenen Satzes zeigt, daß derselbe ebenso für ein Produkt beliebig vieler Faktoren gültig ist.

\Head{\SecMark{28-s5}{§ 5. Verhältniß der idealen complexen Zahlen zu den wirklichen}§. 5.\NL Verhältniß der idealen complexen Zahlen zu den wirklichen.}
Der in dem vorhergehenden Paragraphen bewiesene Hauptsatz zeigt, daß die idealen Primfaktoren, wie sie oben definirt sind, die erste Grundeigenschaft wahrer Primfaktoren haben, nämlich in einer und derselben Zahl in unveränderlicher Weise enthalten zu sein, und unabhängig davon, ob diese Zahl in entwickelter Form, oder in Form eines Produkts gegeben ist. Es sind nun weiter diejenigen Sätze zu entwickeln, welche die Übereinstimmung dieser idealen Primfaktoren mit den wirklichen, wo solche existiren, nachweisen, und welche zeigen, welchen Gebrauch man von den idealen Primfaktoren, vorzüglich in der Multiplikation und Division der complexen Zahlen in \(w\) machen kann.

\LineKey{or-eq-1285-I}(I.) \Sp{Wenn eine complexe Zahl \(F(w)\) alle \(\lambda\) idealen Primfaktoren einer Primzahl \(\varphi(\alpha)\) enthält, für welche die Determinante \(D(\alpha)\) ein \(\lambda\)ter Potenzrest ist, und zwar jeden derselben mindestens \(m\) mal, so ist \(F(w)\) durch \(\varphi(\alpha)^m\) theilbar.}

\NFolio{K52}{51}Nach der Voraussetzung dieses Satzes hat man nämlich:
\[\Psi(w\alpha^{-k})^mF(w)\equiv 0, \mo{\varphi(\alpha)^m},\]
für alle Werthe des \(k=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\). Giebt man nun dem \(k\) nach einander alle diese \(\lambda\) Werthe und summirt, so erhält man:
\[\left(\Psi(w)^m+\Psi(w\alpha^{-1})^m+\ldots+\Psi(w\alpha^{-(\lambda-1)})^m\right)F(w)\equiv 0, \mo{\varphi(\alpha)^m}.\]
Die Summe innerhalb der Klammern, als symmetrische Funktion aller Wurzeln der Gleichung \(w^{\lambda}=D(\alpha)\), enthält die Wurzel \(w\) selbst nicht, und ist nur eine complexe Zahl in \(\alpha\), welche durch \(\Phi(\alpha)\) bezeichnet werden mag. Nimmt man nun \(F(w)\) in der Form
\[F(w)=A+A_1w+A_2w^2+\ldots+A_{\lambda-1}w^{\lambda-1},\]
so hat man:
\[\Phi(\alpha)(A+A_1w+A_2w^2+\ldots+A_{\lambda-1}w^{\lambda-1})\equiv 0, \mo{\varphi(\alpha)^m}.\]
Vermöge der Irreductibilität der Gleichung \(w^{\lambda}=D(\alpha)\) kann aber diese Congruenz nicht bestehen, ohne daß folgende \(\lambda\) einzelnen Congruenzen Statt haben:
\[\Phi(\alpha)A\equiv 0,\quad\Phi(\alpha)A_1\equiv 0,\quad\ldots,\quad\Phi(\alpha)A_{\lambda-1}\equiv 0, \mo{\varphi(\alpha)^m}.\]
\(\Phi(\alpha)\) aber enthält den Faktor \(\varphi(\alpha)\) nicht; denn wenn man in der Gleichung
\[\Phi(\alpha)=\Psi(w)^m+\Psi(w\alpha^{-1})^m+\ldots+\Psi(w\alpha^{-(\lambda-1)})^m\]
die Wurzel \(w\) durch die Congruenzwurzel \(\xi\) ersetzt, und bemerkt, daß die in der Gleichung \Go{or-eq-1272-2}{(2.)} \Go{or-28-s4}{§. 4}. gegebene Form des \(\Psi(w)\)
\[\Psi(\xi\alpha^{-h})\equiv\xi^{\lambda-1}(\alpha^h+\alpha^{2h}+\alpha^{3h}+\ldots+\alpha^{(\lambda-1)h}+1), \mo{\varphi(\alpha)},\]
ergiebt, also allgemein:
\[\Psi(\xi\alpha^{-h})\equiv 0, \mo{\varphi(\alpha)},\text{ wenn }h\text{ nicht }=0,\]
aber für \(h=0\):
\[\Psi(\xi)\equiv\lambda\xi^{\lambda-1}, \mo{\varphi(\alpha)},\]
so hat man:
\[\Phi(\alpha)\equiv\lambda^m\xi^{(\lambda-1)m}, \mo{\varphi(\alpha)};\]
also \(\Phi(\alpha)\) nicht durch \(\varphi(\alpha)\) theilbar. Hieraus folgt, daß die Coefficienten \NFolio{K52}{52}\(A\), \(A_1\), \(A_2\), \(\ldots\) \(A_{\lambda-1}\) alle einzeln den Faktor \(\varphi(\alpha)^m\) enthalten müssen, daß also \(F(w)\) durch \(\varphi(\alpha)^m\) theilbar sein muß, w. z. b. w.

\LineKey{or-eq-1287-II}(II.) \Sp{Wenn eine complexe Zahl \(F(w)\) genau \(m\) ideale Primfaktoren einer Primzahl \(\varphi(\alpha)\) enthält, für welche die Determinante \(D(\alpha)\) ein \(\lambda\)ter Potenzrest ist, dieselben mögen verschieden sein, oder auch nicht, so enthält die Norm von \(F(w)\) den Faktor \(\varphi(\alpha)\) genau \(m\) mal.}

Die Norm \(NF(w)\), als das Produkt der \(\lambda\) conjugirten complexen Zahlen, muß nach der Voraussetzung des Satzes jeden der \(\lambda\) verschiedenen idealen Primfaktoren des \(\varphi(w)\Sic{640}\) genau \(m\) mal enthalten; also muß sie, vermöge des vorigen Satzes, den Faktor \(\varphi(\alpha)^m\) enthalten. Dieselbe kann auch nicht eine höhere Potenz von \(\varphi(\alpha)\) enthalten, weil sie sonst einen jeden der \(\lambda\) idealen Primfaktoren des \(\varphi(\alpha)\) mehr als \(m\) mal enthalten müßte.

Dieser Lehrsatz, verbunden mit dem Lehrsatz \Go{or-eq-1257-II}{II.} \Go{or-28-s3}{§. 3}., zeigt nicht nur, \Sp{daß die Anzahl der in einer gegebenen complexen Zahl \(F(w)\) enthaltenen idealen Primfaktoren stets eine endliche bestimmte ist}, sondern er gewährt auch ein leichtes Mittel um zu erkennen, wie viele ideale Primfaktoren dieselbe enthält, und von welchen Primzahlen in der niederen Theorie der complexen Zahlen in \(\alpha\) sie herrühren. Bildet man nämlich die Norm \(NF(w)\), zerlegt dieselbe als complexe Zahl in \(\alpha\) in ihre, dieser niederen Theorie angehörenden Primfaktoren, und unterscheidet dabei diejenigen Primfaktoren, für welche die Determinante Nichtrest einer \(\lambda\)ten Potenz ist, von denen, wo sie Rest ist: so muß erstens die Anzahl, wie viel mal eine solche Primzahl der ersten Art in \(NF(w)\) vorkommt, ein Vielfaches von \(\lambda\) sein, und wenn dieselbe gleich \(k\lambda\) ist, so ist dieser ideale Primfaktor, welcher in der höheren Theorie ebenfalls Primfaktor ist, genau \(k\) mal in \(F(w)\) enthalten; wenn zweitens irgend eine Primzahl der zweiten Art genau \(m\) mal in der Norm vorkommt, so muß \(F(w)\) selbst nothwendig \(m\) ideale Primfaktoren derselben in der höheren Theorie der complexen Zahlen in \(w\) enthalten. Die Norm \(NF(w)\) kann außerdem noch Primfaktoren der Determinante \(D(\alpha)\), oder auch den Primfaktor \(1-\alpha\) enthalten, von deren zugehörenden idealen Primfaktoren in der Theorie der complexen Zahlen in \(w\) aber erst weiter unten die Rede sein wird.

(III.) \Sp{Wenn \(f(w)\) eine wirkliche complexe Zahl in \(w\) ist, deren Norm keinen gemeinschaftlichen Faktor mit \(\varrho D(\alpha)\) hat,} \NFolio{K52}{53}\Sp{und \(F(w)\) eine andere wirkliche complexe Zahl in \(w\), welche alle idealen Primfaktoren des \(f(w)\), jeden mindestens eben so oft, als \(f(w)\) selbst enthält, so ist \(F(w)\) durch \(f(w)\) theilbar.}

Man kann den Quotienten der beiden Zahlen \(F(w)\) und \(f(w)\) in folgende Form setzen:
\[\frac{F(w)}{f(w)}=\frac{F(w).f(w\alpha)f(w\alpha^2)\ldots f(w\alpha^{\lambda-1})}{Nf(w)}.\]
Wenn nun erstens \(f(w)\) irgend einen Primfaktor \(\varphi(\alpha)\) \(n\) mal enthält, für welchen \(D(\alpha)\) Nichtrest ist, welcher also in der niederen und in der höheren Theorie zugleich Primfaktor ist, so kommt derselbe in dem Nenner \(Nf(w)\) nothwendig \(n\lambda\) mal vor, und eben so viel mal mindestens kommt er auch in dem Zähler vor, weil jede der complexen Zahlen \(f(w\alpha)\), \(f(w\alpha^2)\), \(\ldots\) \(f(w\alpha^{\lambda-1})\) denselben genau \(n\) mal, und \(F(w)\) denselben nach der Voraussetzung des Satzes mindestens \(n\) mal enthält. Jeder solcher Faktor hebt sich also aus dem Nenner des Bruches vollständig hinweg. Wenn nun zweitens \(f(w)\) irgend welche idealen Primfaktoren einer Primzahl der niederen Theorie \(\varphi(\alpha)\) enthält, für welche \(D(\alpha)\) Rest einer \(\lambda\)ten Potenz ist, und die Anzahl dieser idealen Primfaktoren ist \(m\), so enthält der Nenner \(Nf(w)\) den Faktor \(\varphi(\alpha)\) genau \(m\) mal, der Zähler \(F(w)f(w\alpha)f(w\alpha^2)\ldots f(w\alpha^{\lambda-1})\) enthält aber alle idealen Primfaktoren des \(\varphi(\alpha)\), jeden mindestens \(m\) mal, weil \(F(w)\) alle idealen Primfaktoren des \(f(w)\) enthält, also vermöge des Satzes \Go{or-eq-1287-II}{(II.)}\Sic{641} enthält der Zähler den Faktor \(\varphi(\alpha)\) nothwendig \(m\) mal, also auch ein jeder solcher Faktor muß sich vollständig aus dem Nenner hinwegheben. Da endlich in \(Nf(w)\) nach der Voraussetzung des Satzes keine anderen, als die hier untersuchten Faktoren vorkommen, indem die in \(\varrho D(\alpha)\) enthaltenen ausgeschlossen sind, so folgt, daß der ganze Nenner \(Nf(w)\) gegen den Zähler sich hinwegheben muß, und daß der Quotient \(\frac{F(w)}{f(w)}\) eine \Sp{ganze} complexe Zahhl\Sic{642} ist, w. z. b. w.

(IV.) \Sp{Wenn zwei wirkliche complexe Zahlen in \(w\) genau dieselben idealen Primfaktoren enthalten, und wenn ihre Normen keinen gemeinschaftlichen Faktor mit \(\varrho D(\alpha)\) haben, so unterscheiden sich diese Zahlen nur durch Einheiten, welche als Faktoren hinzutreten können.}

Die beiden wirklichen complexen Zahlen, von denen der Satz handelt, seien \(F(w)\) und \(f(w)\), so ist vermöge des vorhergehenden Satzes:
\NFolio{K52}{54}\[\frac{F(w)}{f(w)}=E(w),\quad F(w)=E(w)f(w),\]
wo \(E(w)\) eine ganze complexe Zahl ist, und zwar eine wirkliche. Nimmt man nun auf beiden Seiten die Normen, so hat man:
\[NF(w)=NE(w)\cdot Nf(w).\]
Die beiden Normen \(NF(w)\) und \(Nf(w)\), welche complexe Zahlen in \(\alpha\) sind, enthalten nun genau dieselben Primfaktoren, auch in dieser niederen Theorie. Dieselben können sich daher nur durch eine Einheit \(E(\alpha)\) unterscheiden, und man hat:
\[NF(w)=E(\alpha)Nf(w),\]
und diese Gleichung, mit der vorhergehenden verbunden, ergiebt:
\[NE(w)=E(\alpha).\]
Die ganze complexe Zahl \(E(w)\) ist also eine solche, deren Norm eine Einheit in \(\alpha\) ist, sie ist daher eine Einheit in der Theorie der complexen Zahlen in \(w\), weil überhaupt als Einheit in dieser Theorie eine jede ganze complexe Zahl, deren Norm eine Einheit der niederen Theorie der complexen Zahlen in \(\alpha\) ist, definirt wird.

Aus den hier angenommenen Resultaten ergiebt sich nun leicht der Satz, welcher noch erfordert wird, um die gegebenen Definitionen der idealen Primfaktoren zu rechtfertigen, nämlich:

(V.) \Sp{In jedem Falle, wo in der Theorie der complexen Zahlen in \(w\) ein Primfaktor einer Primzahl \(\varphi(\alpha)\) der niederen Theorie, für welche \(D(\alpha)\) ein \(\lambda\)ter Potenzrest ist, als ein wirklicher existirt, und darum als eine complexe Zahl in \(w\) definirt werden kann, deren Norm, abgesehen von einer Einheit, gleich \(\varphi(\alpha)\) ist, stimmt die oben gegebene allgemeine Definition vollständig mit dieser beschränkteren zusammen.}

Es sei \(f(w)\) ein wirklicher complexer Primfaktor der Primzahl \(\varphi(\alpha)\) der niederen Theorie, also \(Nf(w)=E(\alpha)\varphi(\alpha)\), wo \(E(\alpha)\) eine Einheit ist, so muß für eine bestimmte Wurzel der Congruenz \(\xi^{\lambda}\equiv D(\alpha), \mo{\varphi(\alpha)}\), welche statt \(w\) gesetzt wird, z. B. für die Wurzel \(\xi\alpha^k\), wie oben \Go{or-28-s3}{§. 3}. bewiesen worden, \(f(\xi\alpha^k)\equiv 0, \mo{\varphi(\alpha)}\), sein, und es ist alsdann \(f(w)\) als der zur Congruenzwurzel \(\xi\alpha^k\) gehörende Primfaktor des \(\varphi(\alpha)\) zu bezeichnen. \NFolio{K52}{55}Wenn nun eine wirkliche complexe Zahl \(F(w)\) alle idealen Primfaktoren des \(f(w)\), im vorliegenden Falle also nur den einen zur Congruenzwurzel \(\xi\alpha^k\) gehörenden Primfaktor des \(\varphi(\alpha)\) enthält, so ist, wie oben gezeigt worden, \(F(w)\) durch \(f(w)\) theilbar, also:
\[\frac{F(w)}{f(w)}=G(w)\text{ oder }F(w)=f(w)G(w),\]
wo \(G(w)\) eine ganze und wirkliche complexe Zahl ist. Der in \(F(w)\) enthaltene ideale Primfaktor tritt also in diesem Falle als der wirkliche heraus.

Es würde jetzt eigentlich noch übrig sein, auch von den idealen Primfaktoren derjenigen complexen Primzahlen in \(\alpha\) zu handeln, welche in der Determinante \(D(\alpha)\) enthalten sind, so wie über die Zerlegung von \(1-\alpha=\varrho\) in der höheren Theorie der complexen Zahlen in \(w\). Es treten aber bei der Zerlegung dieser Primzahlen in einfachere Faktoren der höheren Theorie ganz eigenthümliche Umstände ein, welche bewirken, daß es im Allgemeinen unmöglich ist, wahre ideale Primfaktoren der in \(\varrho D(\alpha)\) enthaltenen complexen Primzahlen anzugeben, welche im vollen Sinne diesen Namen verdienen, so wie die hier behandelten; namentlich treten diese störenden Umstände immer dann ein, wenn ein Primfaktor mehr als einmal in der Determinante enthalten ist. Für den vorliegenden Zweck ist es aber nicht nöthig, die Zerlegung der in \(\varrho D(\alpha)\) enthaltenen Faktoren der niederen Theorie in die idealen Faktoren, welche sie innerhalb der höheren Theorie der complexen Zahlen in \(w\) haben möchten, näher zu untersuchen. Der Ausdruck „idealer Primfaktor” oder „ideale Primzahl” dieser höheren Theorie, wird darum überall nur von den im \Go{or-28-s4}{§. 4}. definirten idealen Primfaktoren gebraucht werden, deren Normen ausschließlich nur die in \(\varrho D(\alpha)\) nicht enthaltenen Primzahlen der niederen Theorie sind. Ebenso soll auch der Ausdruck „ideale complexe Zahl” in der höheren Theorie nur von einer Zusammensetzung der definirten idealen Primfaktoren gebraucht werden, d. h. von dem gleichzeitigen Bestehen beliebig vieler, der die idealen Primfaktoren charakterisirenden Congruenzbedingungen, oder von dem Bestehen einer derjenigen Congruenzbedingungen, welche ausdrücken, daß eine complexe Zahl einen idealen Primfaktor mehrmals enthält, niemals aber soll von \Sp{idealen} Zahlen die Rede sein, deren Normen irgend welche Faktoren mit \(\varrho D(\alpha)\) gemein haben möchten. Dadurch soll jedoch die Anwendung \Sp{wirklicher} complexer Zahlen in \(w\) oder \(z\) nicht ausgeschlossen werden, deren \NFolio{K52}{56}Normen den Faktor \(\varrho\) oder Primfaktoren der Determinante \(D(\alpha)\) enthalten, von denen vielmehr in dem Folgenden mit großem Nutzen Gebrauch gemacht werden wird.

\Head{\SecMark{28-s6}{§ 6. Eintheilung der idealen complexen Zahlen in die Klassen und Bestimmung der Klassenanzahl}§. 6.\NL Eintheilung der idealen complexen Zahlen in die Klassen und Bestimmung der Klassenanzahl.}
Die idealen Primfaktoren der complexen Zahlen in \(w\), welche in den vorhergehenden beiden Paragraphen durch Congruenzbedingungen definirt und in ihren wesentlichen Grundeigenschaften betrachtet worden sind, bleiben vollkommen dieselben, wenn man die speciellere Theorie der complexen Zahlen in \(z\) zu Grunde legt, denn jede ganze complexe Zahl in \(z\) ist zugleich auch eine ganze complexe Zahl in \(w\). Die Definition der Aequivalenz, nach welcher zwei ideale Zahlen äquivalent heißen, wenn sie mit einer und derselben dritten idealen Zahl zusammengesetzt, wirkliche complexe Zahlen ergeben, so wie die allgemeinen Sätze über Zusammensetzung, Aequivalenz und Klassifikation der idealen Zahlen, sind sogar nicht nur für die beiden Arten der complexen Zahlen in \(z\) und in \(w\), sondern für die idealen Zahlen aller complexen Theorieen, welche überhaupt existiren, vollständig dieselben. Es sind dieß die Sätze, welche ich im \Go{or-28-s5}{§. 5}\Sic{643}. meines \emph{Memoire sur la théorie des nombres complexes} etc. in Liouville's Journal, Bd. 16, pg. 439 etc. von den aus \(\lambda\)ten Wurzeln der Einheit gebildeten, und später in einer vor der Königlichen Akademie vorgetragenen, in den Abhandlungen vom Jahre 1856 gedruckten Abhandlung, auch von den, aus beliebigen Wurzeln der Einheiten, deren Wurzelexponenten nicht Primzahlen sind, gebildeten complexen Zahlen vollständig bewiesen habe, nämlich folgende:

(I.) Es giebt stets eine endliche bestimmte Anzahl idealer Multiplikatoren, welche hinreichen, um alle idealen Zahlen zu wirklichen zu machen, wenn sie mit denselben zusammengesetzt werden, oder die Anzahl aller nichtäquivalenten Klassen der idealen Zahlen ist eine endliche bestimmte.

(II.) Die Eintheilung der nichtäquivalenten idealen Zahlen in die verschiedenen Klassen ist von der zufälligen Wahl der idealen Multiplikatoren ganz unabhängig.

(III.) Wenn zwei ideale Zahlen einer dritten äquivalent sind, so sind sie unter einander äquivalent.

\NFolio{K52}{57}(IV.) Aequivalente ideale Zahlen mit äquivalenten zusammengesetzt, geben äquivalente Produkte.

(V.) Jede ideale Zahl wird durch Erhebung zu einer bestimmten Potenz zu einer wirklichen, und kann daher als Wurzel aus einer wirklichen complexen Zahl dargestellt werden.

(VI.) Der Exponent der niedrigsten Potenz einer idealen Zahl, welche zu einer wirklichen wird, ist ein genauer Theil der Anzahl aller verschiedenen Klassen.

Die Beweise dieser Sätze für die Theorie der complexen Zahlen in \(w\) oder \(z\) will ich hier unterdrücken, da dieselben größtentheils fast wörtlich mit den an den angeführten Orten, für die aus Einheitswurzeln gebildeten, complexen Zahlen, gegebenen übereinstimmen würden. Nur in dem Beweise des ersten Satzes, über die endliche Anzahl der Klassen, müssen gewisse Modifikationen eintreten, welche jedoch eben so wenig neue principielle Schwierigkeiten darbieten. Ich kann in Betreff dieser, so wie überhaupt der allgemeinen Sätze, welche allen Theorieen complexer Zahlen gemein sind auch auf eine Arbeit von Hrn. \Name{Kronecker} verweisen, welche nächstens erscheinen wird, in welcher die Theorie der allgemeinsten complexen Zahlen, in ihrer Verbindung mit der Theorie der zerlegbaren Formen aller Grade, vollständig und in großartiger Einfachheit entwickelt ist.

Man kann auch in ähnlicher Weise wie ich dieß im \Go{or-16-sVIII}{§. VIII} der angeführten Abhandlung in Liouville's Journal, Bd. 16, pag. \Go{or-f-K39-454}{454} etc. für die aus Wurzeln der Einheit gebildeten, complexen Zahlen vollständig ausgeführt habe, nach den \Name{Dirichlet}schen Methoden einen Ausdruck für die Klassenanzahl der complexen Zahlen in \(w\) entwickeln, und ebenso den entsprechenden für die complexen Zahlen in \(z\). Da dieser Ausdruck für eine der folgenden Untersuchungen von Wichtigkeit ist, so will ich denselben hier in der Kürze entwickeln, indem ich mich begnüge, die Hauptmomente der Methode anzugeben, die Ausführung im Einzelnen aber, in so weit sie keinerlei Schwierigkeit hat, übergehe.

Es wird folgende Reihe zu Grunde gelegt:
\[R=(s-1)\sum\frac{1}{(NNF(w))^s},\tag{1.}\]
in welcher \(F(w)\) alle verschiedenen idealen Zahlen in \(w\) repräsentirt, d. h. alle, welchen verschiedene Zerlegungen in ihre Primfaktoren zukommen, \NFolio{K52}{58}wo ferner \(NNF(w)\) die Norm von \(F(w)\), zuerst in Beziehung auf \(w\), und sodann in Beziehung auf \(\alpha\) genommen bedeutet, und \(s\) eine Zahl \(>1\) ist. Die in Beziehung auf \(w\) genommene Norm von \(F(w)\), als complexe Zahl in \(\alpha\) in ihre Primfaktoren dieser niederen Theorie zerlegt, hat stets folgende Form:
\[NF(w)=\varphi(\alpha)^m\varphi_1(\alpha)^{m_1}\ldots\psi(\alpha)^{n\lambda}\psi_1(\alpha)^{n_1\lambda}\ldots\]
wo \(\varphi(\alpha)\), \(\varphi_1(\alpha)\) \(\ldots\) Primzahlen sind, für welche \(D(\alpha)\) ein \(\lambda\)ter Potenzrest ist, dagegen \(\psi(\alpha)\), \(\psi_1(\alpha)\) solche, deren Nichtrest \(D(\alpha)\) ist. Es giebt nun genau
\[\frac{\lambda(\lambda+1)\ldots(\lambda+m-1)}{1.2.\ldots m}\cdot\frac{\lambda(\lambda+1)\ldots(\lambda+m_1-1)}{1.2.\ldots m_1}\ldots\]
verschiedene ideale Zahlen \(F(w)\), welche diese selbe Norm haben, weil jede der Zahlen \(\varphi(\alpha)\) \(\lambda\) verschiedene ideale Primfaktoren hat, jede der Zahlen \(\psi(\alpha)\) aber auch in der höheren Theorie selber Primzahl ist, also \(\varphi(\alpha)^m\) auf so viele Weisen entstehen kann, als man die \(\lambda\) idealen Primfaktoren des \(\varphi(\alpha)\) mit Wiederholungen, aber ohne Versetzungen zu je \(m\) verbinden kann, \(\psi(\alpha)^n\) aber nur auf \Sp{eine} Weise entstehen kann. Demnach ist:
\[R=(s-1)\sum\frac{\frac{\lambda(\lambda+1)\ldots(\lambda+m-1)}{1.2.\ldots m}\cdot\frac{\lambda(\lambda+1)\ldots(\lambda+m_1-1)}{1.2.\ldots m_1}\ldots}{N\varphi(\alpha)^{ms}N\varphi_1(\alpha)^{m_1s}\ldots N\psi(\alpha)^{n\lambda s}N\psi_1(\alpha)^{n_1\lambda s}\ldots},\tag{2.}\]
wo die Summe auf alle ganzzahligen Werthe der Größen \(m\), \(m_1\) \(\ldots\) \(n\), \(n_1\) \(\ldots\) von Null bis Unendlich sich bezieht. Führt man diese einzelnen Summationen nach dem binomischen Lehrsatze aus, so erhält man:
\[R=(s-1)\left(1-\frac{1}{N\varphi(\alpha)^s}\right)^{-\lambda}\cdot\left(1-\frac{1}{N\varphi_1(\alpha)^s}\right)^{-\lambda}\ldots\left(1-\frac{1}{N\psi(\alpha)^{\lambda s}}\right)^{-1}\ldots\tag{3.}\]
Die beiden verschiedenen Arten der Faktoren dieses Produkts werden mit Hülfe des \Name{Legendre}schen Zeichens \(\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)\) leicht unter eine und dieselbe Form gebracht, denn das Produkt
\[\prod\limits_{0}^{\lambda-1}{}_{k}\left(1-\frac{\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)^k}{N\varphi(\alpha)^s}\right)^{-1}\]
giebt, wenn \(D(\alpha)\) Rest von \(\varphi(\alpha)\) ist, einen Faktor der ersten Art. und wenn \(D(\alpha)\) Nichtrest von \(\varphi(\alpha)\) ist, einen Faktor der zweiten Art. Man erhält so, \NFolio{K52}{59}wenn der Kürze wegen das auf alle idealen Primzahlen in \(\alpha\), mit Ausschluß der in \(\varrho D(\alpha)\) enthaltenen, bezogene unendliche Produkt:
\[\prod\left(1-\frac{\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)^k}{N\varphi(\alpha)^s}\right)^{-1}=L_k\tag{4.}\]
gesetzt wird:
\[R=(s-1)L_0L_1L_2\ldots L_{\lambda-1}.\tag{5.}\]
Durch Entwickelung der \((-1)\)ten Potenz der zweitheiligen Größe und Ausführung der angedeuteten Multiplikation erhält man aus dem Produktausdrucke des \(L_k\) nach bekannter Methode folgenden Summenausdruck:
\[L_k=\sum\frac{\left(\frac{D(\alpha)}{F(\alpha)}\right)^k}{NF(\alpha)^s},\tag{6.}\]
in welchem \(F(\alpha)\) alle verschiedenen idealen Zahlen in der Theorie der complexen Zahlen in \(\alpha\) bezeichnet, welche keinen gemeinschaftlichen Faktor mit \(\varrho D(\alpha)\) haben, \(\left(\frac{D(\alpha)}{F(\alpha)}\right)\) das in bekannter Weise für zusammengesetzte Moduln verallgemeinerte \Name{Legendre}sche Zeichen ist, und das Summenzeichen auf alle verschiedenen, idealen Zahlen \(F(\alpha)\) zu beziehen ist. Der Werth der Reihe \((s-1)L_0\), für \(s=1\), jedoch mit Zulassung der idealen Zahlen \(F(\alpha)\), welche mit \(\varrho D(\alpha)\) gemeinschaftliche Faktoren haben, ist in meiner Abhandlung in Liouville's Journal, Bd. 16, pag. \Go{or-f-K39-460}{460} gegeben, und ist, um in den Zahlen \(F(\alpha)\) die mit \(\varrho D(\alpha)\) gemeinschaftlichen Faktoren auszuschließen, wenn \(D(\alpha)\) die verschiedenen Primfaktoren \(f(\alpha)\), \(f_1(\alpha)\), \(\ldots\) enthält, nur mit
\[\EqKey{or-eq-1308-7}\left(1-\frac{1}{\lambda}\right)\left(1-\frac{1}{Nf(\alpha)}\right)\left(1-\frac{1}{Nf_1(\alpha)}\right)\ldots=C\tag{7.}\]
zu multipliciren. Man hat daher:
\[\EqKey{or-eq-1308-8}(s-1)L_0=\frac{2^{\mu-1}\pi^{\mu}CPD}{\lambda^{2\mu-\frac{1}{2}}},\text{ für }s=1,\tag{8.}\]
wo \(\mu=\frac{\lambda-1}{2}\), und \(P\) und \(D\) die am angeführten Orte angegebenen Bedeutungen haben, und wenn dieser gefundene Werth der Einfachheit wegen mit \(K\) bezeichnet wird:
\[\EqKey{or-eq-1308-9}R=KL_1L_2L_3\ldots L_{\lambda-1},\text{ für }s=1.\tag{9.}\]

\NFolio{K52}{60}Es wird nun der Werth der Reihe \(R\) für den Gränzwerth \(s=1\) nach einer anderen Methode gefunden, indem diese Reihe in so viel besondere Reihen zerlegt wird, als es verschiedene Klassen der idealen Zahlen \(F(w)\) giebt. Sei \(H\) die Anzahl dieser Klassen, und \(F_0(w)\), \(F_1(w)\), \(\ldots\) \(F_{H-1}(w)\) bezeichnen alle idealen Zahlen beziehungsweise der ersten, zweiten u. s. w. Klasse, so ist:
\[R=\sum\frac{s-1}{NNF_0(w)^{s}}+\sum\frac{s-1}{NNF_1(w)^{s}}+\ldots+\sum\frac{s-1}{NNF_{H-1}(w)^{s}}. \tag{10.}\]
Es wird hier zunächst auf dieselbe Weise, wie in der genannten Abhandlung pag. \Go{or-f-K39-469}{469} gezeigt, daß für \(s=1\) alle diese \(H\) verschiedenen Summen denselben Werth erhalten, so daß es hinreicht die erste derselben, in welcher \(F_0(w)\) die erste Klasse, die der wirklichen complexen Zahlen in \(w\) repräsentirt, zu finden. Man kann nun jede wirkliche complexe Zahl \(F_0(w)\), welche \(\lambda\) complexe Zahlen in \(\alpha\) als Coefficienten hat, deren jeder wieder \(\lambda-1\) nichtcomplexe Coefficienten enthält, die als unbestimmte Zahlen mit \(x_{h,k}\) bezeichnet werden sollen, so darstellen:
\[\EqKey{or-eq-1309-11}F_0(w)=\sum\limits_{0}^{\lambda-2}{}_{h}\sum\limits_{0}^{\lambda-1}{}_{k}x_{h,k}\alpha^{h}w^{k}. \tag{11.}\]
Für alle möglichen Werthe der ganzzahligen Coefficienten \(x_{h,k}\) erhält man nun aber nicht bloß \Sp{verschiedene} wirkliche complexe Zahlen \(F_0(w)\), sondern auch alle diejenigen, welche sich nur durch Einheiten unterscheiden. Um in dieser Form eine jede complexe Zahl nur \Sp{einmal} zu haben, muß man mit Hülfe der Fundamental-Einheiten die Coefficienten den nöthigen Beschränkungen unterwerfen. Nach Hrn. \Name{Dirichlet}'s Untersuchungen über die allgemeinen Einheiten, giebt es aber für die complexen Zahlen in \(w\) \(\frac{\lambda(\lambda-1)}{2}-1\) Fundamental-Einheiten, über welche weiter unten vollständig gehandelt werden wird, und wenn man dieselben durch \(\varepsilon_1(w)\), \(\varepsilon_2(w)\), etc. bezeichnet, so sind \Sp{alle} Einheiten in der Form
\[\alpha_1\varepsilon_1(w)^{m_1}\varepsilon_2(w)^{m_2}\ldots\varepsilon_{\nu-1}(w)^{m_{\nu-1}} \tag{12.}\]
enthalten, in welcher \(\alpha_1\) eine der \(2\lambda^2\) Wurzeln der Gleichung \(\alpha_1^{2\lambda^2}=1\), \(\nu=\frac{\lambda(\lambda-1)}{2}\) ist, und \(m_1\), \(m_2\), \(\ldots\) \(m_{\nu-1}\) alle möglichen positiven und negativen ganzen Zahlen sein können. Bezeichnet man nun mit \(MF(w)\) und \(M\varepsilon_k(w)\) die \Sp{analytischen} Moduln der imaginären Größen \(F(w)\) und \(\varepsilon_k(w)\), so erhält \NFolio{K52}{61}man in ähnlicher Weise, wie in der erwähnten Abhandlung, das Resultat: Wenn die Coefficienten \(x_{h,k}\) in der complexen Zahl \(F_0(w)\) so beschränkt werden, daß in dem Systeme von Gleichungen, welches man aus der Gleichung
\[\EqKey{or-eq-1309-13}\operatorname{log.}MF_0(w)=y_1\operatorname{log.}M\varepsilon_1(w)+y_2\operatorname{log.}M\varepsilon_2(w)+\ldots+y_{\nu-1}\operatorname{log.}M\varepsilon_{\nu-1}(w) \tag{13.}\]
erhält, indem man zu den darin enthaltenen complexen Zahlen ihre conjugirten nimmt, die Größen \(y_1\), \(y_2\), \(\ldots\) \(y_{\nu-1}\) alle in den Gränzen \(0\) und \(1\) liegen müssen: so enthält die Form \(F_0(w)\) alle verschiedenen wirklichen complexen Zahlen, jede genau \(2\lambda^2\) mal. Unter den conjugirten werden aber hier alle diejenigen verstanden, welche man erhält, indem man dem \(w\) seine \(\lambda\) Werthe \(w\), \(w\alpha\), \(\ldots\) \(w\alpha^{\lambda-1}\) giebt, und alsdann auch dem \(\alpha\) (auch insofern es in \(w=\sqrt[\lambda]{D(\alpha)}\) enthalten ist) die Werthe \(\alpha\), \(\alpha^2\) \(\ldots\) \(\alpha^{\lambda-1}\) giebt. Dabei wird die eine Hälfte der so entstandenen \(\lambda(\lambda-1)\) Gleichungen der andern Hälfte gleich, und ist deshalb zu verwerfen, von den übrig bleibenden \(\nu\) Gleichungen ist alsdann noch eine beliebige, als mit den übrigen identisch, wegzulassen, so daß genau \(\nu-1\) Gleichungen bleiben, mit ebenso vielen Größen \(y_1\), \(y_2\), \(\ldots\) \(y_{\nu-1}\).

Mit Hülfe der \Name{Dirichlet}schen Sätze wird nun der Gränzwerth, welchen die Reihe \(R\) für \(s=1\) annimmt, vollständig durch ein \(\lambda(\lambda-1)\)faches Integral bestimmt, nämlich:
\[R=\frac{C\cdot H}{2\lambda^2}\int dx_{0,0}dx_{0,1}\ldots dx_{\lambda-2,\lambda-1}, \tag{14.}\]
in welchen\Sic{644} die Größen \(x_{0,0}\) etc. als continuirliche Variable auftreten, und die Integrationen auf alle Werthe derselben von \(-\infty\) bis \(+\infty\) sich erstrecken, für welche die Variabeln \(y_1\), \(y_2\) \(\ldots\) \(y_{\nu-1}\) des obigen Systems in die Gränzen \(0\) und \(1\) zu liegen kommen, und für welche auch die Norm \(NNF_0(w)\) in denselben Gränzen \(0\) und \(1\) liegt. Der Faktor \(C\), welcher derselbe ist, als in der Gleichung \Go{or-eq-1308-7}{(7.)} rührt daher, daß auch in \(F_0(w)\) die Werthe ausgeschlossen sind, für welche \(NF_0(w)\) durch \(\varrho\), oder durch einen Primfaktor der Determinante \(D(\alpha)\) theilbar sein würde.

Dieses \(\lambda(\lambda-1)\)fache Integral wird nun zunächst so transformirt, daß anstatt der Variabeln \(x_{0,0}\) etc. die \(\lambda(\lambda-1)\) zu \(F_0(w)\) conjugirten complexen Zahlen, welche durch die zu der Gleichung \Go{or-eq-1309-11}{(11.)} conjugirten Gleichungen mit den alten Variabeln verbunden sind, als neue Variable eingeführt werden. \NFolio{K52}{62}Die Funktional-Determinante dieser lineären Substitution erhält den einfachen Werth:
\[\EqKey{or-eq-1311-15}\delta=(-1)^{\frac{\mu}{2}}\lambda^{\frac{2\lambda^2-3\lambda}{2}}(ND(\alpha))^{\mu}, \tag{15.}\]
welcher nicht schwer zu finden ist.

Hierauf werden diese \(\lambda(\lambda-1)\) Variabeln \(F_0(w)\) mit allen conjugirten durch die Variabeln \(u_k\) und \(v_k\) ersetzt, welche aus jenen erhalten werden, indem man die Logarithmen derselben in die Form \(u+\sqrt{-1}v\) setzt, wo \(u\) und \(v\) reale Größen sind. Diese neue Substitution giebt:
\[R=\frac{2^{\nu}C\cdot H}{2\lambda^2\delta}\int e^{2u_1}e^{2u_2}\ldots e^{2u_{\nu}}du_1du_2\ldots du_{\nu}dv_1dv_2\ldots dv_{\nu}. \tag{16.}\]
Da die Integrationen in Beziehung auf die Variabeln \(v_1\), \(v_2\), \(\ldots\) \(v_{\nu}\) alle in den Gränzen \(-\frac{\pi}{2}\) bis \(+\frac{3\pi}{2}\) auszuführen sind, so hat man hieraus das \(\nu\)fache Integral:
\[R=\frac{2^{2\nu}\pi^{\nu}C\cdot H}{2\lambda^2\delta}\int e^{2u_1}e^{2u_2}\ldots e^{2u_{\nu}}du_1du_2\ldots du_{\nu}. \tag{17.}\]
Wird die Integration in Beziehung auf \(u_{\nu}\) in den, durch die Bedingung, daß \(NNF(w)\) positiv und kleiner als Eins sein muß bestimmten Gränzen ausgeführt, so erhält man:
\[R=\frac{2^{2\nu}\pi^{\nu}C\cdot H}{4\lambda^2\delta}\int du_1du_2\ldots du_{\nu-1}. \tag{18.}\]
Endlich werden nun anstatt dieser \(\nu-1\) Variabeln die Variabeln \(y_1\), \(y_2\) \(\ldots\) \(y_{\nu-1}\) aus dem Systeme der Gleichungen, welche aus \Go{or-eq-1309-13}{(13.)} entstehen, eingeführt, und weil diese nur in den Gränzen \(0\) und \(1\) zu integriren sind, so erhält man:
\[R=\frac{2^{2\nu}\pi^{\nu}CH\Delta}{4\lambda^2\delta},\text{ für }s=1, \tag{19.}\]
wo \(\Delta\) die Determinante aus den Logarithmen der analytischen Moduln der Fundamentaleinheiten in \(w\) und ihrer conjugirten bezeichnet.

Aus der Vergleichung dieses Resultats mit \Go{or-eq-1308-9}{(9.)} hat man nun den Ausdruck der Klassenzahl \(H\), für die hier betrachtete Theorie der complexen Zahlen in \(w\):
\[H=\frac{4\lambda^2\delta K}{2^{2\nu}\pi^{\nu}\Delta C}\cdot L_1L_2L_3\ldots L_{\lambda-1}, \tag{20.}\] \NFolio{K52}{63}oder wenn für \(K\) und \(\delta\) ihre Werthe bei \Go{or-eq-1308-8}{(8.)} und \Go{or-eq-1311-15}{(15.)} gesetzt werden:
\[H=\frac{\lambda^{2\nu-3\mu+2}(ND(\alpha))^{\mu}P\cdot D}{2^{2\nu-\mu-1}\pi^{\nu-\mu}\Delta}L_1L_2L_3\ldots L_{\lambda-1}. \tag{21.}\]
Die Summation der unendlichen Reihen \(L_1\), \(L_2\) \(\ldots\) würde diesem Ausdrucke erst seine Vollendung geben; dieselbe scheint aber äußerst schwierig zu sein, und bietet wenigstens den gewöhnlichen Mitteln Trotz. Für die Anwendung, die in dem Folgenden von dem gefundenen Resultate gemacht werden soll, kommt es aber nur darauf an, daß das Produkt \(L_1L_2\ldots L_{\lambda-1}\), einen endlichen und von Null verschiedenen Werth hat, und dieses geht unmittelbar daraus hervor, daß sowohl die Klassenanzahl \(H\), als auch die Größen \(\Delta\), \(P\) und \(D\) endliche, von Null verschiedene Werthe haben.

Die Klassenanzahl der complexen idealen Zahlen in \(z\) ist nur ein Vielfaches der gefundenen Klassenanzahl der idealen Zahlen in \(w\), und zwar wird sie aus dieser durch Multiplikation mit einer Potenz von \(\lambda\) erhalten, deren nähere Bestimmung ich hier übergehe, weil sie für das Folgende nicht nöthig ist.

\Head{\SecMark{28-s7}{§ 7. Eintheilung der verschiedenen Klassen der idealen Zahlen in z in ihre Gattungen}§. 7.\NL Eintheilung der verschiedenen Klassen der idealen Zahlen in \(z\) in ihre Gattungen.}
Es soll nun die Theorie der complexen Zahlen in \(z\) in's Besondere, und zwar zunächst die Eintheilung der verschiedenen Klassen der idealen Zahlen dieser Theorie in ihre Gattungen (\emph{Genera}) behandelt werden. Hierbei soll, wie überhaupt in allen folgenden Paragraphen dieser Abhandlung, angenommen werden, daß die Primzahl \(\lambda\) nicht eine von denen ist, welche ich in meinen Untersuchungen über die complexen Zahlen in \(\alpha\) als \Sp{Ausnahmszahlen} bezeichnet habe, also nicht eine solche, welche als Faktor des Zählers einer der ersten \(\frac{\lambda-3}{2}\) \Name{Bernoulli}schen Zahlen vorkommt. Nach Ausschliessung dieser besonderen Werthe der Primzahl \(\lambda\) gelten für die complexen Zahlen und Einheiten dieser niederen Theorie folgende Sätze, welche ich in dem \emph{Mémoire} in Liouville's Journal, Bd. 16, \Go{or-16-sIX}{§. 9}, und in der Abhandlung über die Ergänzungssätze zu den allgemeinen Reciprocitätsgesetzen in \Name{Crelle}'s Journal, Bd. 44, pag. \Go{or-f-K40-138}{138} etc. bewiesen habe:

Die Klassenanzahl der idealen Zahlen in \(\alpha\) ist nicht durch \(\lambda\) theilbar.

\NFolio{K52}{64}Der kleinste Exponent der Potenz, zu welcher eine ideale Zahl \(f(\alpha)\) erhoben werden muß, um zu einer \Sp{wirklichen} zu werden, ist nicht durch \(\lambda\) theilbar.

Jede Einheit \(E(\alpha)\), welche einer nichtcomplexen ganzen Zahl congruent ist, nach dem Modul \(\lambda\), ist eine \(\lambda\)te Potenz einer anderen Einheit \(\varepsilon(\alpha)\).

Jede nicht durch \(1-\alpha\) theilbare, wirkliche complexe Zahl \(F(\alpha)\) läßt sich durch Multiplikation mit einer passenden Einheit in die primäre Form bringen, in welcher sie die Bedingungen erfüllt: daß erstens das Produkt \(F(\alpha)F(\alpha^{-1})\) einer nichtcomplexen Zahl congruent ist, nach dem Modul \(\lambda\), und daß zweitens \(F(\alpha)\) selbst einer nichtcomplexen Zahl congruent ist, nach dem Modul \((1-\alpha)^2\).

Es sei nun
\[F(z)=C+Bz+B_1z_1+\ldots+B_{\lambda-1}z_{\lambda-1}\]
eine wirkliche complexe Zahl in \(z\). Die Norm derselben, als Produkt aller conjugirten, ist eine symmetrische Funktion aller Wurzeln \(z\), \(z_1\), \(\ldots\) \(z_{\lambda-1}\) der Gleichung \Go{or-eq-1236-5}{(5.)}, \Go{or-28-s1}{§. 1}. In dieser Norm ist \(C^{\lambda}\) das einzige, kein \(z\) enthaltende Glied, außer welchem noch symmetrische Funktionen der ersten, zweiten u. s. w. bis \(\lambda\)ten Dimension vorkommen. Alle diese symmetrischen Funktionen sind aber durch die Gleichungs-Coefficienten rational und ganz darstellbar, und müssen nothwendig alle den Faktor \(\lambda\varrho\) enthalten, weil alle Gleichungscoefficienten denselben enthalten. Läßt man nun die durch \(\lambda\varrho\) theilbaren Glieder der Norm weg, so hat man die Congruenz:
\[NF(z)\equiv C^{\lambda}, \mo{\lambda\varrho}, \tag{1.}\]
wo \(C\) eine ganze complexe Zahl in \(\alpha\) ist. Bezeichnet man dieselbe durch \(C(\alpha)\) und nimmt \(NF(z)=F(\alpha)\), so hat man:
\[\EqKey{or-eq-1321-2}F(\alpha)\equiv C(\alpha)^{\lambda}, \mo{\lambda\varrho}. \tag{2.}\]
Weil die \(\lambda\)te Potenz einer complexen Zahl in \(\alpha\) einer nichtcomplexen Zahl congruent ist, nach dem Modul \(\lambda\), so erkennt man hieraus, \Sp{daß die Norm jeder wirklichen complexen Zahl in \(z\) einer nichtcomplexen ganzen Zahl congruent ist, nach dem Modul \(\lambda\).}

Giebt man in der Congruenz \Go{or-eq-1321-2}{(2.)} dem \(\alpha\) nach einander alle seine \(\lambda-1\) Werthe, (wobei der Modul \(\lambda\varrho\) wesentlich derselbe bleibt), und multiplicirt diese \(\lambda\Sic{645}\) Congruenzen, so hat man:
\[NF(\alpha)\equiv(NC(\alpha))^{\lambda}, \mo{\lambda\varrho}.\] \NFolio{K52}{65}Weil nun \(NC(\alpha)\), als Norm einer nicht durch \(\varrho\) theilbaren complexen Zahl in \(\alpha\), von der Form \(1+m\lambda\) ist, die \(\lambda\)te Potenz davon also von der Form \(1+m\lambda^2\), weil ferner zwei nichtcomplexe ganze Zahlen, welche nach dem Modul \(\lambda\varrho\) congruent sind, nothwendig auch nach dem Modul \(\lambda^2\) congruent sein müssen, so hat man:
\[NF(\alpha)\equiv 1, \mo{\lambda^2}. \tag{3.}\]

Setzt man jetzt die wirkliche complexe Zahl \(F(z)\) in die Form einer complexen Zahl in \(w\):
\[F(z)=A+A_1w+A_2w^2+\ldots+A_{\lambda-1}w^{\lambda-1},\]
und nimmt die Norm derselben, so ist diese Norm eine ganze rationale Funktion von \(w^{\lambda}\), d. i. von \(D(\alpha)\), und es ist \(A^{\lambda}\) das einzige Glied der Norm, welches \(w^{\lambda}\) nicht enthält. Läßt man nun alle Glieder weg, welche \(w^{\lambda}\) enthalten, so hat man die Congruenz:
\[NF(z)=F(\alpha)\equiv A^{\lambda}, \mo{D(\alpha)}. \tag{4.}\]
Wenn nun die Determinante \(D(\alpha)\) die von einander verschiedenen Primfaktoren \(f(\alpha)\), \(f_1(\alpha)\), \(f_2(\alpha)\) \(\ldots\) enthält, welche ideal sein können, während \(D(\alpha)\) als wirkliche complexe Zahl in \(\alpha\) vorausgesetzt worden ist, so erkennt man aus dieser Congruenz, daß in Beziehung auf alle diese Primfaktoren der Determinante die Norm der wirklichen complexen Zahl einer \(\lambda\)ten Potenz congruent ist, oder daß man hat:
\[\left(\frac{F(\alpha)}{f(\alpha)}\right)=1, \left(\frac{F(\alpha)}{f_1(\alpha)}\right)=1, \left(\frac{F(\alpha)}{f_2(\alpha)}\right)=1\ldots \tag{5.}\]

Aus den hier entwickelten Eigenschaften der Normen der wirklichen complexen Zahlen \(F(z)\) ergeben sich nun die bestimmten Charaktere, welche die Normen der \Sp{idealen} Zahlen dieser Theorie besitzen. Die Norm einer \Sp{idealen} Zahl \(F(z)\), als complexe Zahl in \(\alpha\), welche in dieser niederen Theorie auch selbst noch ideal sein kann, ist in Betreff der Einheiten in \(\alpha\), mit denen sie behaftet genommen werden kann, vollständig unbestimmt. Um diese Unbestimmtheit zu heben setze ich fest, \Sp{daß die Norm einer jeden idealen Zahl in \(z\), als complexe Zahl in \(\alpha\), in der primären Form genommen werden soll,} wie diese oben definirt ist, welche Bestimmung sich dadurch rechtfertigt, daß sie für die Normen der wirklichen complexen Zahlen in \(z\) von selbst erfüllt ist, da jede solche Norm einer nicht complexen ganzen Zahl congruent ist, nach dem Modul \(\lambda\), wie \NFolio{K52}{66}oben gezeigt worden. Wenn \(F(\alpha)\), als Norm der idealen Zahl \(F(z)\), selbst noch ideal ist, so wird die niedrigste Potenz derselben, welche wirklich wird, in der primären Form genommen.

Wenn nun \(F(z)\) eine ideale Zahl in \(z\) bezeichnet und \(F(\alpha)\) die Norm derselben, wobei der Fall, daß \(F(z)\) auch wirklich sein kann, nicht ausgeschlossen wird, wenn ferner \(f(\alpha)\), \(f_1(\alpha)\) \(\ldots\) die verschiedenen, in der Determinante \(D(\alpha)\) enthaltenen Primfaktoren sind und wenn die Determinante den Faktor \(\varrho=1-\alpha\) nicht enthält, welche Bestimmung auch in dem Folgenden überall beibehalten werden soll: so sollen die Zahlenwerthe folgender \(\frac{\lambda-3}{2}\) Differenzialquotienten des Logarithmus von \(F(e^{v})\):
\[\begin{aligned}\frac{d_0^{3}lF(e^{v})}{dv^{3}}&\equiv C_3,\\ \frac{d_0^{5}lF(e^{v})}{dv^{5}}&\equiv C_5,\quad\mo{\lambda},\\ \vdots\quad&\quad\vdots\\ \frac{d_0^{\lambda-2}lF(e^{v})}{dv^{\lambda-2}}&\equiv C_{\lambda-2},\end{aligned} \tag{6.}\]
ferner die Zahl
\[\frac{1-NF(\alpha)}{\lambda}\equiv C_{\lambda-1}, \mo{\lambda}. \tag{7.}\]
und endlich auch die, durch die \Name{Legendre}schen Zeichen:
\[\begin{gathered}\left(\frac{F(\alpha)}{f(\alpha)}\right)=\alpha^{K}\\ \left(\frac{F(\alpha)}{f_1(\alpha)}\right)=\alpha^{K_1}\end{gathered} \tag{8.}\]
u. s. w. bestimmten Zahlen \(K\), \(K_1\) \(\ldots\) als \Sp{Charaktere der idealen Zahl} \(F(z)\), oder auch als \Sp{Charaktere der Norm derselben} \(F(\alpha)\) bezeichnet werden. Aus dieser Erklärung der Charaktere ergiebt sich zunächst fast unmittelbar der Satz:

\LineKey{or-eq-1326-I}(I.) \Sp{Die Charaktere des Produkts zweier oder mehrerer idealen Zahlen werden gefunden, wenn man die Charaktere der einzelnen Faktoren zu einander addirt.}

Für die, als Differenzialquotienten der Logarithmen ausgedrückten Charaktere folgt die Richtigkeit dieses Satzes aus der analogen Eigenschaft der Logarithmen, und für die durch die \Name{Legendre}schen Zeichen definirten aus der Eigenschaft dieser Zeichen, nach welcher
\NFolio{K52}{67}\[\left(\frac{F(\alpha)\cdot\varphi(\alpha)}{f(\alpha)}\right)=\left(\frac{F(\alpha)}{f(\alpha)}\right)\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\]
ist. Um dieselbe auch für den mit \(C_{\lambda-1}\) bezeichneten Charakter nachzuweisen, kann man von der Congruenz
\[(1-NF(\alpha))(1-N\varphi(\alpha))\equiv 0, \mo{\lambda^2},\]
ausgehen, welche nothwendig Statt hat, weil sowohl \(1-NF(\alpha)\) als \(1-N\varphi(\alpha)\) durch \(\lambda\) theilbar sind. Entwickelt man das Produkt dieser beiden Faktoren, bringt \(NF(\alpha)N\varphi(\alpha)\) auf die andere Seite, addirt auf beiden Seiten Eins und dividirt durch \(\lambda\), so hat man:
\[\frac{1-NF(\alpha)}{\lambda}+\frac{1-N\varphi(\alpha)}{\lambda}\equiv\frac{1-N(F(\alpha)\varphi(\alpha))}{\lambda}, \mo{\lambda}, \tag{9.}\]
und der auf diese Weise für zwei Faktoren geführte Beweis wird durch bloße Wiederholung auf beliebig viele Faktoren ausgedehnt, und giebt, wenn die Faktoren einander gleich angenommen werden:
\[\frac{k(1-NF(\alpha))}{\lambda}\equiv\frac{1-NF(\alpha)^{k}}{\lambda}, \mo{\lambda}. \tag{10.}\]

Die Benennung Charaktere kommt diesen Zahlen darum zu, weil sie nicht nur einzelnen idealen Zahlen angehören, sondern für alle idealen Zahlen einer Klasse dieselben bleiben. Um dieß zu beweisen, bemerke ich zunächst, daß für die Klasse der \Sp{wirklichen} complexen Zahlen in \(z\) alle diese Charaktere den Werth Null haben. In der That sind erstens die \(\frac{\lambda-3}{2}\), als Differenzialquotienten von \(lF(e^{v})\) definirten, alle congruent Null, weil \(F(\alpha)\) einer \(\lambda\)ten Potenz congruent ist, nach dem Modul \(\lambda\); zweitens ist der Charakter \(C_{\lambda-1}\) congruent Null, weil \(1-NF(\alpha)\) durch \(\lambda^2\) theilbar ist, und drittens sind auch \(K\), \(K_1\), \(\ldots\) congruent Null, weil \(F(\alpha)\) einer \(\lambda\)ten Potenz congruent ist, nach dem Modul \(D(\alpha)\), und somit auch nach den Moduln \(f(\alpha)\), \(f_1(\alpha)\) \(\ldots\) Es seien nun \(F_r(z)\) und \(F_s(z)\) zwei \Sp{äquivalente ideale} Zahlen, und \(\Phi(z)\) ein Multiplikator, welcher beide zu wirklichen macht, also sowohl \(\Phi(z)F_r(z)\) als auch \(\Phi(z)F_s(z)\) wirklich. Es sei auch \(NF_r(z)=F_r(\alpha)\), \(NF_s(z)=F_s(\alpha)\) und \(N\Phi(z)=\Phi(\alpha)\), so hat man:
\[\begin{gathered}\frac{d_0^{2n+1}l(\Phi(e^{v})\cdot F_r(e^{v}))}{dv^{2n+1}}\equiv 0, \mo{\lambda},\\ \frac{d_0^{2n+1}l(\Phi(e^{v})\cdot F_s(e^{v}))}{dv^{2n+1}}\equiv 0, \mo{\lambda},\end{gathered}\]
also auch
\NFolio{K52}{68}\[\frac{d^{2n+1}lF_r(e^{v})}{dv^{2n+1}}\Sic{646}\equiv\frac{d^{2n+1}lF_s(e^{v})}{dv^{2n+1}}\Sic{647}, \mo{\lambda}. \tag{11.}\]
Ferner hat man für die Normen der \Sp{wirklichen} Zahlen \(\Phi(z)F_r(z)\) und \(\Phi(z)F_s(z)\):
\[\begin{gathered}N(\Phi(\alpha)F_r(\alpha))\equiv 1, \mo{\lambda^2},\\ N(\Phi(\alpha)F_s(\alpha))\equiv 1, \mo{\lambda^2},\end{gathered}\]
woraus folgt:
\[NF_r(\alpha)\equiv NF_s(\alpha), \mo{\lambda^2},\]
und
\[\frac{NF_r(\alpha)-1}{\lambda}\equiv\frac{NF_s(\alpha)-1}{\lambda}, \mo{\lambda}. \tag{12.}\]
Endlich hat man auch für die Normen dieser \Sp{wirklichen} Zahlen:
\[\left(\frac{\Phi(\alpha)F_r(\alpha)}{f(\alpha)}\right)=1, \left(\frac{\Phi(\alpha)F_s(\alpha)}{f(\alpha)}\right)=1,\]
also
\[\left(\frac{\Phi(\alpha)}{f(\alpha)}\right)\cdot\left(\frac{F_r(\alpha)}{f(\alpha)}\right)=1, \left(\frac{\Phi(\alpha)}{f(\alpha)}\right)\cdot\left(\frac{F_s(\alpha)}{f(\alpha)}\right)=1,\]
demnach
\[\left(\frac{F_r(\alpha)}{f(\alpha)}\right)=\left(\frac{F_s(\alpha)}{f(\alpha)}\right), \tag{13.}\]
und ebenso für alle verschiedenen Primfaktoren \(f_1(\alpha)\), \(f_2(\alpha)\) \(\ldots\) der Determinante. Man hat also den Satz:

(II.) \Sp{Alle äquivalenten, einer und derselben Klasse angehörenden, idealen Zahlen haben gleiche Charaktere.}

Die aufgestellten Charaktere sind somit nicht bloß Charaktere der einzelnen idealen Zahlen, sondern Charaktere der Klassen. Aus diesem Grunde wird auf sie die Eintheilung der Klassen in die Gattungen (\emph{Genera}) gegründet, indem alle nicht äquivalenten Klassen, welche vollständig dieselben Charaktere haben, einer und derselben Gattung, diejenigen aber, für welche nicht alle Charaktere dieselben sind, verschiedenen Gattungen zugetheilt werden.

Wenn die Anzahl der verschiedenen, in der Determinante \(D(\alpha)\) enthaltenen Primfaktoren gleich \(r\) ist, so giebt es für jede ideale Zahl in \(z\) \(\frac{\lambda-1}{2}+r\) besondere Charaktere, deren jeder einen der \(\lambda\) Werthe \(0\), \(1\), \(2\), \(\ldots\) \NFolio{K52}{69}\(\lambda-1\) haben kann. Die Anzahl aller möglichen Combinationen dieser Werthe der einzelnen Charaktere ist gleich der \((\frac{\lambda-1}{2}+r)\)ten Potenz von \(\lambda\), welches also die Anzahl aller Gesammtcharaktere ist die überhaupt möglicherweise Statt haben können, oder die Anzahl aller angebbaren Gattungen. Weil aber der Fall eintreten kann, und wie in dem Folgenden gezeigt werden wird auch wirklich eintritt, daß gewisse dieser angebbaren Gattungen gar keine Klassen idealer Zahlen enthalten, so sind von diesen bloß angebbaren, die wirklich vorhandenen Gattungen wohl zu unterscheiden. Diejenige Gattung, deren Charaktere alle gleich Null sind, welcher, wie oben gezeigt worden ist die Klasse der wirklichen complexen Zahlen angehört, welche also immer eine wirklich vorhandene ist, soll die \Sp{Hauptgattung} (\emph{Genus principale}) genannt werden.

Über die Vertheilung der einzelnen Klassen in die Gattungen wird nun zunächst folgender Satz bewiesen:

(III.) \Sp{Alle wirklich vorhandenen Gattungen enthalten gleich viele Klassen idealer Zahlen.}

Setzt man nämlich alle Klassen einer gegebenen Gattung mit einer bestimmten Klasse zusammen, so gehören alle dadurch entstehenden verschiedenen Klassen wieder einer und derselben Gattung an, weil sie, wie der Satz \Go{or-eq-1326-I}{(I.)} zeigt, alle dieselben Charaktere haben. Durch passende Wahl dieser einen Klasse kann man aber aus einer jeden gegebenen Gattung, welche \(n\) Klassen enthält eben so viele verschiedene Klassen einer jeden anderen gegebenen Gattung erzeugen. Wählt man nun für die eine Gattung, aus welcher alle übrigen erzeugt werden, eine solche, welche nicht weniger Klassen enthält als irgend eine andere, so folgt, daß alle anderen Klassen\Sic{648} nicht nur nicht mehr, sondern auch nicht weniger Klassen enthalten können als diese, wodurch die Richtigkeit des Satzes bewiesen ist.

Außer der Eintheilung in die Gattungen ist noch eine andere Eintheilung der nichtäquivalenten Klassen beachtenswerth, welche von den verschiedenen Klassen der idealen Zahlen in \(\alpha\) herrührt. Wenn \(h\) die Anzahl der nichtäquivalenten Klassen dieser niederen Theorie ist, und die idealen Zahlen \(\varphi(\alpha)\), \(\varphi_1(\alpha)\), \(\varphi_2(\alpha)\), \(\ldots\) \(\varphi_{h-1}(\alpha)\) repräsentiren diese verschiedenen Klassen, wenn ferner \(F(z)\) eine ideale Zahl in \(z\) ist, so stellen
\[\varphi(\alpha)F(z), \varphi_1(\alpha)F(z), \ldots\varphi_{h-1}(\alpha)F(z)\] \NFolio{K52}{70}\(h\) nichtäquivalente Klassen dieser höheren Theorie dar, welche in gewissem Sinne als zusammengehörig zu betrachten sind, und eine Gruppe bilden. Ist \(F_1(z)\) eine nicht in dieser Gruppe enthaltene ideale Zahl, so hat man aus ihr eine zweite Gruppe von Klassen:
\[\varphi(\alpha)F_1(z), \varphi_1(\alpha)F_1(z), \ldots\varphi_{h-1}(\alpha)F_1(z),\]
welche weder unter sich, noch mit den Klassen der ersten Gruppe äquivalent sind. In dieser Weise fortfahrend kann man alle Klassen der idealen Zahlen in \(z\) in solche Gruppen von je \(h\) Klassen zusammenfassen, woraus beiläufig folgt, daß die Klassenanzahl der idealen Zahlen in \(z\) durch die Klassenanzahl der idealen Zahlen in \(\alpha\) theilbar ist. Diese Eintheilung in die Gruppen wird bei einigen der zu erörternden Hauptfragen ihre Anwendung finden, in welchen der Unterschied der, einer und derselben Gruppe angehörenden Klassen nur als ein unwesentlicher anzusehen sein wird. Aus diesem Grunde sollen nur diejenigen Klassen der idealen Zahlen in \(z\), welche verschiedenen Gruppen angehören, \Sp{wesentlich verschiedene Klassen} benannt werden. Nimmt man aus jeder Klasse eine einzige ideale Zahl, welche als Repräsentant der ganzen Klasse angesehen wird, so kann man dieselbe immer so wählen, daß sie keinen \Sp{wirklichen} Faktor enthält, namentlich auch keinen wirklichen Faktor, welcher nur eine complexe Zahl in \(\alpha\) ist, weil durch das Weglassen eines wirklichen Faktors an der Klasse, welcher eine ideale Zahl angehört, nichts geändert wird. Nimmt man ferner aus jeder der Gruppen von \(h\) Klassen eine der idealen Zahlen, welche diese Klassen repräsentiren, als Repräsentant der Gruppe, so kann man dieselbe immer so wählen, daß sie niemals \Sp{alle} \(\lambda\) conjugirten idealen Primfaktoren irgend einer idealen Primzahl \(\varphi(\alpha)\) der niederen Theorie, und somit \(\varphi(\alpha)\) selbst als Faktor enthält; denn wenn man den idealen Faktor \(\varphi(\alpha)\) aus der idealen Zahl wegläßt, so erhält man eine ideale Zahl derselben Gruppe. Schließt man, wie es bei gewissen Untersuchungen nützlich ist, diejenigen idealen Zahlen in \(z\) vollständig aus, welche ideale Faktoren \(\varphi(\alpha)\) der niederen Theorie enthalten, so gehören alle nichtäquivalenten Klassen nothwendig auch verschiedenen Gruppen an, und geben darum nur alle diejenigen Klassen, welche wir als wesentlich verschiedene bezeichnet haben. Die Anzahl dieser ist gleich dem \(h\)ten Theile der Anzahl aller nichtäquivalenten Klassen.

\NFolio{K52}{71}Die Eintheilung in die Gruppen ordnet sich der Eintheilung in die Gattungen vollständig unter, da alle Klassen einer und derselben Gruppe nothwendig auch einer und derselben Gattung angehören. Die Charaktere der idealen Zahlen \(\varphi(\alpha)\), \(\varphi_1(\alpha)\), \(\ldots\) \(\varphi_{h-1}(\alpha)\), welche hier als ideale Zahlen in \(z\) auftreten, sind nämlich alle gleich Null, weil die Normen dieser idealen Zahlen in Beziehung auf \(z\) nur die \(\lambda\)ten Potenzen derselben sind, ihre Charaktere also alle gleich Null, so daß durch das Hinzutreten derselben an den Charakteren einer idealen Zahl \(F(z)\) nichts geändert wird.

Conjugirte ideale Zahlen gehören im Allgemeinen verschiedenen Klassen und verschiedenen Gruppen, aber stets nur einer und derselben Gattung an, weil die Charaktere nur von der Norm abhängen, welche für alle conjugirten dieselbe ist. Wenn aber von conjugirten Zahlen zwei derselben Klasse angehören, also äquivalent sind, so sind alle \(\lambda\) conjugirten äquivalent; denn wenn \(\varphi(z)\) eine ideale Zahl ist, welche einer ihrer conjugirten \(\varphi(z_k)\) äquivalent ist, so giebt es einen Multiplikator \(\psi(z)\), für welchen \(\psi(z)\varphi(z)\) und \(\psi(z)\varphi(z_k)\) beide zugleich wirklich sind; verwandelt man nun \(z\) in \(z_k\), so sind auch \(\psi(z_k)\varphi(z_k)\) und \(\psi(z_k)\varphi(z_{2k})\) beide zugleich wirklich, woraus \(\varphi(z_k)\) äquivalent mit \(\varphi(z_{2k})\) geschlossen wird, und auf diese Weise weiter fortschließend sieht man, daß alle conjugirten äquivalent sind.

Eine ideale Zahl, welche die Eigenschaft hat, daß sie ihren conjugirten äquivalent ist, soll eine \Sp{ambige ideale Zahl} genannt werden, und die Klasse, welcher sie angehört, eine \Sp{ambige Klasse}, ähnlich wie bei \Name{Gauß} in der Theorie der quadratischen Formen, diejenige Klasse, welche eine ihrer entgegengesetzten, also conjugirten äquivalente Form enthält, als \emph{Classis anceps} bezeichnet wird. In Betreff der Gruppen von je \(h\) Gliedern ist zu bemerken, daß wenn eine Klasse einer Gruppe eine ambige ist, nothwendig alle \(h\) Klassen derselben ambige sein müssen.

Die Anzahl der ambigen Klassen, und namentlich der wesentlich verschiedenen, steht mit der Anzahl der wirklich vorhandenen Gattungen in einem sehr innigen Zusammenhange, welcher in dem Folgenden genauer erörtert werden wird. Für jetzt soll in dieser Beziehung nur der eine Hauptsatz bewiesen werden:

\LineKey{or-eq-1340-IV}(IV.) \Sp{Die Anzahl aller wirklich vorhandenen Gattungen ist nicht größer, als die Anzahl aller wesentlich verschiedenen, nicht äquivalenten ambigen Klassen.}

\NFolio{K52}{72}Wenn \(f(z)\) eine beliebige ideale Zahl ist, \(f(z_1)\) ihre erste conjugirte, so giebt es immer eine ideale Zahl \(F(z)\) von der Art, daß \(F(z)f(z_1)\) mit \(f(z)\) äquivalent ist, welches ich so ausdrücke:
\[\EqKey{or-eq-1341-14}f(z)\text{ aeqv. }F(z)f(z_1). \tag{14.}\]
Untersucht man nun, unter welcher Bedingung zwei verschiedene Klassen idealer Zahlen, welche durch \(f(z)\) und \(g(z)\) repräsentirt werden, in dieser Äquivalenz eine und dieselbe Klasse \(F(z)\) ergeben, indem man diese Äquivalenz mit der folgenden:
\[g(z)\text{ aeqv. }F(z)g(z_1)\]
verbindet, so kann man die Klasse \(g(z)\) durch \(f(z)\varphi(z)\) ersetzen, wo \(\varphi(z)\) stets so bestimmt werden kann, daß \(g(z)\) äquivalent \(f(z)\varphi(z)\) ist, woraus sodann geschlossen wird, daß auch die conjugirte Zahl \(g(z_1)\) der conjugirten \(f(z_1)\varphi(z_1)\) äquivalent ist. Man hat daher:
\[f(z)\varphi(z)\text{ aeqv. }F(z)f(z_1)\varphi(z_1)\]
und hieraus nach der Äquivalenz \Go{or-eq-1341-14}{(14.)}:
\[\varphi(z)\text{ aeqv. }\varphi(z_1),\]
woraus folgt, daß \(\varphi(z)\) eine Ambige sein muß, und umgekehrt, wenn \(\varphi(z)\) eine Ambige ist, daß \(f(z)\) und \(f(z)\varphi(z)\) in der Äquivalenz \Go{or-eq-1341-14}{(14.)} dieselbe Klasse \(F(z)\) ergeben. Also alle diejenigen verschiedenen Klassen \(f(z)\), welche aus einer derselben entstehen, indem man dieselbe mit allen ambigen Klassen zusammensetzt, ergeben für \(F(z)\) eine und dieselbe Klasse, diejenigen aber, welche nicht auf diese Weise aus einer einzigen erzeugt werden können, ergeben verschiedene Klassen für \(F(z)\). Wenn man nun bei dieser Frage nur wesentlich verschiedene Klassen in Betracht zieht, und die Anzahl derselben mit \(\mathfrak{H}\), die Anzahl der wesentlich verschiedenen\Sic{649} Klassen aber mit \(\mathfrak{A}\) bezeichnet, so hat man die Anzahl aller wesentlich verschiedenen Klassen \(F(z)\), welche der Äquivalenz \Go{or-eq-1341-14}{(14.)} genügen, wenn für \(f(z)\) alle verschiedenen Klassen genommen werden, gleich \(\frac{\mathfrak{H}}{\mathfrak{A}}\).

Es gehört nun aber jede Klasse \(F(z)\), welche der Äquivalenz \Go{or-eq-1341-14}{(14.)} genügen kann, nothwendig der \Sp{Hauptgattung} an, deren Charaktere alle gleich Null sind; denn die Charaktere des Produkts \(F(z)f(z_1)\) findet man, indem man die Charaktere von \(F(z)\) zu den entsprechenden von \(f(z_1)\), die \NFolio{K52}{73}denen von \(f(z)\) gleich sind, addirt, und weil die Charaktere von \(F(z)f(z_1)\) denen von \(f(z)\), wegen der Äquivalenz beider idealen Zahlen, gleich sind, so folgt, daß die Charaktere von \(F(z)\) alle gleich Null sein müssen.

Die Hauptgattung enthält also nothwendig diese \(\frac{\mathfrak{H}}{\mathfrak{A}}\) wesentlich verschiedenen Klassen, wobei der Fall nicht ausgeschlossen ist, daß sie außerdem auch noch andere enthalten könnte. Da aber alle wirklich vorhandenen Gattungen gleich viele Klassen, und darum auch gleich viele der wesentlich verschiedenen Klassen enthalten, so folgt, daß jede der vorhandenen Gattungen \Sp{mindestens} \(\frac{\mathfrak{H}}{\mathfrak{A}}\) wesentlich verschiedene Klassen enthält, wodurch der aufgestellte Satz bewiesen ist.

\Head{\SecMark{28-s8}{§ 8. Die idealen ambigen Zahlen, insofern sie in gewissen wirklichen complexen Zahlen in z enthalten sind}§. 8.\NL Die idealen ambigen Zahlen, insofern sie in gewissen wirklichen complexen Zahlen in \(z\) enthalten sind.}
Sei \(\varphi(z)\) eine ideale Ambige, und zwar eine solche, welche nicht alle \(\lambda\) conjugirten idealen Primfaktoren einer Primzahl \(\varphi(\alpha)\) der niederen Theorie und keinen complexen Primfaktor in \(\alpha\) welcher in der Theorie der complexen Zahlen in \(z\) Primfaktor ist, also überhaupt keinen idealen oder wirklichen Faktor dieser niederen Theorie enthält. Sei ferner \(\psi(z)\) ein idealer Multiplikator, welcher mit \(\varphi(z)\) und der conjugirten \(\varphi(z_1)\) zusammengesetzt, \Sp{wirkliche} complexe Zahlen ergiebt, so daß
\[G(z)=\psi(z)\varphi(z)\text{ und }G_1(z)=\psi(z)\varphi(z_1)\]
wirkliche complexe Zahlen sind. Da \(G(z)\) und \(G(z_1)\Sic{650}\), lediglich durch die idealen Faktoren bestimmt sind, welche sie enthalten, so können sie beliebig mit Einheiten in \(z\) behaftet angenommen werden, diese können aber stets so gewählt werden, daß die Normen der Zahlen \(G(z)\) und \(G_1(z)\) einander gleich werden. Die Normen \(NG(z)\) und \(NG_1(z)\) sind nämlich erstens genau aus denselben idealen Faktoren in \(z\) zusammengesetzt, und können sich daher nur durch eine Einheit in \(z\) unterscheiden, sie sind zweitens complexe Zahlen der niederen Theorie in \(\alpha\), darum kann diese Einheit, durch welche sie sich unterscheiden, nur eine Einheit \(E(\alpha)\) sein, und man hat
\NFolio{K52}{74}\[NG(z)=E(\alpha)NG_1(z).\]
Die Normen aller \Sp{wirklichen} complexen Zahlen in \(z\) sind aber, nach dem Modul \(\lambda\), nichtcomplexen ganzen Zahlen congruent, es muß also auch die Einheit \(E(\alpha)\) einer nichtcomplexen Zahl congruent sein, nach dem Modul \(\lambda\), also in Folge des im \Go{or-28-s7}{§. 7}. citirten Satzes, muß sie eine \(\lambda\)te Potenz einer Einheit sein, also:
\[E(\alpha)=\varepsilon(\alpha)^{\lambda}.\]
Nimmt man \(\varepsilon(\alpha)G(z)\) anstatt \(G(z)\Sic{651}\), wozu man berechtigt ist, weil die Wahl der \(G(z)\) und \(G_1(z)\) behaftenden Einheiten völlig frei ist, so hat man:
\[NG(z)=NG_1(z). \tag{1.}\]

Wenn nun \(G(z)\) und \(G_1(z)\) so gewählt sind, daß sie dieser Bedingung genügen, so setze ich
\[\EqKey{or-eq-1346-2}\frac{G(z)}{G_1(z)}=E(z). \tag{2.}\]
Aus dieser gebrochenen complexen Zahl \(E(z)\), deren Norm gleich Eins ist, bilde ich einen der Ausdrücke, deren Theorie ich in \Name{Crelle}'s Journal, Bd. 50, pag. \Go{or-f-K42-212}{212} behandelt habe, nämlich
\[\begin{gathered}P(E(z))=1+E(z)+E(z)E(z_1)+E(z)E(z_1)E(z_2)+\ldots\\ \ldots+E(z)E(z_1)\ldots E(z_{\lambda-2}).\end{gathered} \tag{3.}\]
Dieser Ausdruck, welcher selbst eine wirkliche gebrochene complexe Zahl in \(z\) ist, kann, wenn die Wurzeln \(z\), aus den Nennern der Brüche entfernt werden, in folgende Form gesetzt werden:
\[\EqKey{or-eq-1346-4}PE(z)=\frac{Af(z)}{B}, \tag{4.}\]
wo \(A\) und \(B\) wirkliche complexe Zahlen in \(\alpha\) sind, und \(f(z)\) eine wirkliche ganze complexe Zahl in \(z\). Vermöge der ersten allgemeinen Grundeigenschaft des mit \(PE(z)\) bezeichneten Ausdrucks, nämlich
\[E(z)P(E(z_1))=P(E(z)),\]
hat man nun, wenn man die Form \Go{or-eq-1346-4}{(4.)} einsetzt, und \(\frac{A}{B}\) als gemeinschaftlichen Faktor wegläßt:
\[E(z)f(z_1)=f(z),\] \NFolio{K52}{75}oder, wenn für \(E(z)\) sein Werth bei \Go{or-eq-1346-2}{(2.)} zurückgesetzt, und mit \(G_1(z)\) multiplicirt wird:
\[\EqKey{or-eq-1346-5}G(z)f(z_1)=G_1(z)f(z). \tag{5.}\]

Es ist hier zu bemerken, daß der weggehobene gemeinschaftliche Faktor \(\frac{A}{B}\) unter Umständen gleich Null sein kann, und daß dadurch diese Gleichungen illusorisch werden können, nämlich wenn \(PE(z)\) gleich Null ist. In diesem Falle kann man aber anstatt der Einheit \(E(z)\) die Einheit \(\alpha^{k}E(z)\) nehmen und die Zahl \(k\) so bestimmen, daß \(P(\alpha^{k}E(z))\) nicht gleich Null ist. Daß unter den \(\lambda\) Werthen dieses Ausdrucks für \(k=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\), wenigstens einer nicht gleich Null ist, folgt unmittelbar daraus, daß die Summe derselben gleich \(\lambda\) ist. Dieselbe Bemerkung ist ebenso auf alle Anwendungen zu beziehen, welche in dem Folgenden von diesen aus Einheiten zusammengesetzten Ausdrücken gemacht werden mögen.

Die ideale Ambige \(\varphi(z)\) hat die Eigenschaft, daß ihre \(h\lambda\)te Potenz wirklich ist, wenn \(h\) die Klassenanzahl der idealen complexen Zahlen in \(\alpha\) bezeichnet; denn weil die Ambige allen ihren conjugirten äquivalent ist, so hat man:
\[N\varphi(z)\text{ aeqv. }\varphi(z)^{\lambda}\]
und wenn zur \(h\)ten Potenz erhoben wird, so wird \((NF\Sic{652}(z))^{h}\) wirklich, weil \(N\varphi(z)\) nur eine complexe ideale Zahl in \(\alpha\) ist, deren \(h\)te Potenz nothwendig wirklich ist; es ist also auch \(\varphi(z)^{h\lambda}\) wirklich. Setzt man nun
\[\varphi(z)^{h\lambda}=\Phi(z),\quad\psi(z)^{h\lambda}=\Psi(z),\]
wo \(\Phi(z)\) und \(\Psi(z)\) wirklich sind, so hat man:
\[\begin{aligned}G(z)^{h\lambda}&=\Psi(z)\Phi(z)\varepsilon(z)\\ G_1(z)^{h\lambda}&=\Psi(z)\Phi(z_1)\varepsilon_1(z)\end{aligned}\]
und darum giebt die Gleichung \Go{or-eq-1346-5}{(5.)} zur \(h\lambda\)ten Potenz erhoben, wenn der gemeinschaftliche wirkliche Faktor \(\Psi(z)\) hinweggehoben, und der Quotient der beiden Einheiten \(\varepsilon(z)\) und \(\varepsilon_1(z)\) durch \(e(z)\) bezeichnet wird:
\[\EqKey{or-eq-1348-6}e(z)\Phi(z)f(z_1)^{h\lambda}=\Phi(z_1)f(z)^{h\lambda}. \tag{6.}\]
Die Einheit \(e(z)\) ist hier eine ganze Einheit, und zwar eine solche, deren Norm gleich Eins ist. Man hat nun:
\NFolio{K52}{76}\[\EqKey{or-eq-1348-7}\frac{f(z)^{h\lambda}}{\Phi(z)}=\frac{f(z)^{h\lambda}\Phi(z_1)\Phi(z_2)\ldots\Phi(z_{\lambda-1})}{N\Phi(z)}=\frac{F(z)}{N\Phi(z)}, \tag{7.}\]
wenn dieser Zähler der Einfachheit wegen durch \(F(z)\) bezeichnet wird, und demnach aus der Gleichung \Go{or-eq-1348-6}{(6.)}:
\[\EqKey{or-eq-1348-8}e(z)F(z_1)=F(z). \tag{8.}\]

Die complexe Zahl \(F(z)\), welche dieser Gleichung \Go{or-eq-1348-8}{(8.)} genügt, hat die Eigenschaft, daß sie zu jedem idealen Primfaktor, welchen sie enthält, auch alle seine conjugirten enthalten muß. Ist nämlich \(p(z)\) ein in \(F(z)\) enthaltener idealer Primfaktor, so muß vermöge der Gleichung \Go{or-eq-1348-8}{(8.)} derselbe auch in \(F(z_1)\) enthalten sein, und wenn \(z\) in \(z_{\lambda-1}\), \(z_1\) in \(z\), u. s. w. verwandelt wird, wodurch \(F(z_1)\) in \(F(z)\) übergeht, so folgt, daß \(F(z)\) auch den Primfaktor \(p(z_{\lambda-1})\) enthalten muß. Hieraus folgt weiter, vermöge der Gleichung \Go{or-eq-1348-8}{(8.)}, daß auch \(F(z_1)\) den Primfaktor \(p(z_{\lambda-1})\) enthalten muß, und wenn wieder \(z\) in \(z_{\lambda-1}\) verwandelt wird, daß \(F(z)\) den Faktor \(p(z_{\lambda-2})\) enthalten muß. So fortschließend findet man, daß \(F(z)\) alle \(\lambda\) conjugirten idealen Primfaktoren, und folglich die complexe Primzahl \(p(\alpha)\) der niederen Theorie enthalten muß, zu welcher sich dieselben zusammensetzen. Da dasselbe für alle definirten idealen Primfaktoren gilt, so folgt, daß \(F(z)\) sich in zwei Faktoren zerlegen läßt, deren einer nur eine complexe Zahl in \(\alpha\) ist, der andere aber eine complexe Zahl in \(z\), welche die Eigenschaft hat, keinen der definirten idealen Primfaktoren zu enthalten. Der erste dieser Faktoren könnte auch eine \Sp{ideale} Zahl in \(\alpha\) sein, um ihn also gewiß zu einem wirklichen zu machen, erhebe ich \(F(z)\) zur \(h\)ten Potenz, weil hierdurch, wenn \(h\) die Klassenanzahl der idealen Zahlen in \(\alpha\) ist, der erste Faktor wirklich wird, so muß der zweite auch wirklich werden, und es wird:
\[F(z)^{h}=C\Delta(z), \tag{9.}\]
wo \(C\) eine wirkliche complexe Zahl in \(\alpha\) ist, und \(\Delta(z)\) eine wirkliche complexe Zahl in \(z\), welche keinen der definirten idealen Primfaktoren enthält, deren Norm also lediglich aus den Faktoren der Determinante \(D(\alpha)\) und einer Potenz von \(\varrho\) bestehen kann.

Ich erhebe nun die Gleichung \Go{or-eq-1348-7}{(7.)} zur \(h\)ten Potenz, und setze den gefundenen Werth des \(F(z)^{h}\) ein, so wird:
\[f(z)^{h^2\lambda}=\frac{C\Delta(z)\Phi(z)^{h}}{(N\Phi(z))^{h}}. \tag{10.}\] \NFolio{K52}{77}Es sei nun \(p(z)\) ein idealer Primfaktor von \(\varphi(z)\), also auch von \(\Phi(z)\), so enthält \(N\Phi(z)\) alle seine conjugirten, welche zusammen den Primfaktor \(p(\alpha)\) der niederen Theorie bilden. \(\Phi(z)^{h}\) im Zähler, enthält (nach der Voraussetzung, daß \(\varphi(z)\) nicht einen idealen Faktor in \(\alpha\) enthalten soll,) nicht alle conjugirten idealen Primfaktoren zu \(p(z)\), \(\Delta(z)\) enthält keinen derselben, also muß \(C\) einen oder einige derselben enthalten, weil alle diese Faktoren des Nenners gegen die des Zählers sich hinwegheben müssen. \(C\) aber, als complexe Zahl in \(\alpha\), kann nicht ideale Primfaktoren in \(z\) enthalten, ohne daß sie alle conjugirten zugleich, und folglich \(p(\alpha)\) enthält. Der Faktor \(p(\alpha)\) des Nenners \((N\Phi(z))^{h}\) hebt sich also vollständig gegen den Faktor \(C\) des Zählers hinweg, und weil dasselbe für alle Faktoren des Nenners gilt, so folgt, daß \(C\) durch \((N\Phi(z))^{h}\) theilbar ist. Bezeichnet man diesen Quotienten mit \(K\), so hat man:
\[f(z)^{h^2\lambda}=K\Delta(z)\Phi(z)^{h} \tag{11.}\]
und wenn durch \(\varphi(z)^{h^2\lambda}=\Phi(z)^{h}\) dividirt wird:
\[\left(\frac{f(z)}{\varphi(z)}\right)^{h^2\lambda}=K\Delta(z). \tag{12.}\]
Hieraus folgt, daß \(f(z)\) alle idealen Primfaktoren des \(\varphi(z)\) enthalten muß, und ferner, daß zu jedem idealen Primfaktor in \(z\), welchen es ausserdem enthalten könnte, alle conjugirten in \(f(z)\) enthalten sein müssen, welche sich zu einer complexen Zahl in \(\alpha\) zusammensetzen. Verbindet man diese complexe Zahl in \(\alpha\) mit der Ambigen \(\varphi(z)\), wodurch dieselbe in eine andere, derselben Gruppe angehörende, also nicht wesentlich verschiedene Ambige übergeht, so läßt sich das gefundene Resultat so aussprechen:

(I.) \Sp{Jede ideale Ambige \(\varphi(z)\), wenn sie von den Faktoren, welche sich zu idealen oder wirklichen complexen Zahlen in \(\alpha\) zusammensetzen, befreit angenommen wird, ist in einer wirklichen complexen Zahl \(f(z)\) so enthalten, daß diese wirkliche Zahl \(f(z)\) die ideale Ambige \(\varphi(z)\), aber ausserdem keinen der definirten idealen Primfaktoren weiter enthält.}

Wenn alle in einer wirklichen complexen Zahl \(f(z)\) enthaltenen, idealen Primfaktoren zusammen eine Ambige \(\varphi(z)\) ausmachen, so soll von der Zahl \(f(z)\) ausgesagt werden: \Sp{sie enthält die Ambige \(\varphi(z)\).}

\NFolio{K52}{78}Wenn nun \(f(z)\) die Ambige \(\varphi(z)\) enthält, so ist
\[Nf(z)=\Delta(\alpha)\cdot N\varphi(z), \tag{13.}\]
und es enthält \(\Delta(\alpha)\) keine anderen Primfaktoren in \(\alpha\), als die in der Determinante \(D(\alpha)\) enthaltenen, und ausserdem eine Potenz von \(\varrho\).

Es sollen nun die nothwendigen und hinreichenden Bedingungen dafür gefunden werden, daß eine wirkliche complexe Zahl in \(z\) eine ideale Ambige enthalte. Es sei also \(\varphi(z)\) eine ideale Ambige, welche in der wirklichen Zahl \(f(z)\) enthalten ist, so ist der Complex aller in \(f(z)^{h\lambda-1}f(z_1)\) enthaltenen idealen Faktoren gleich \(\varphi(z)^{h\lambda-1}\varphi(z_1)\), welches, wegen der Bedingung \(\varphi(z)\text{ aeqv. }\varphi(z_1)\), mit \(\varphi(z)^{h\lambda}\), also mit einer wirklichen complexen Zahl äquivalent, und darum selbst wirklich ist. Setzt man nun der Kürze wegen:
\[\varphi(z)^{h\lambda-1}\varphi(z_1)=\Phi(z), \tag{14.}\]
so hat man:
\[\EqKey{or-eq-1354-15}f(z)^{h\lambda-1}f(z_1)=\Delta(z)\Phi(z), \tag{15.}\]
wo \(\Delta(z)\) und \(\Phi(z)\) zwei wirkliche complexe Zahlen sind, deren erste keinen idealen Primfaktor in \(z\) enthält, und darum in ihrer Norm nur die in \(\varrho D(\alpha)\) enthaltenen Primfaktoren haben kann, von denen dagegen die zweite nur aus idealen Primfaktoren in \(z\) zusammengesetzt, also ihre Norm zu \(\varrho D(\alpha)\) relative Primzahl ist. Umgekehrt, wenn der Complex aller in \(f(z)^{h\lambda-1}f(z_1)\) enthaltenen idealen Primfaktoren eine wirkliche complexe Zahl in \(z\) ist, und \(\varphi(z)\) stellt den Complex aller in \(f(z)\) enthaltenen idealen Primfaktoren dar, so ist \(\varphi(z)^{h\lambda-1}\varphi(z_1)\) wirklich, und hieraus folgt, daß \(\varphi(z)\) äquivalent \(\varphi(z_1)\), also eine Ambige ist. Man hat daher folgenden Satz:

\LineKey{or-eq-1355-II}(II.) \Sp{Wenn die wirkliche complexe Zahl \(\varphi\Sic{653}(z)\) eine Ambige enthält, so läßt sich \(f(z)^{h\lambda-1}f(z_1)\) in zwei wirkliche Faktoren zerlegen, welche so beschaffen sind, daß die Norm des einen nur die Primfaktoren von \(\varrho D(\alpha)\), die Norm des andern dagegen keinen dieser Primfaktoren enthält, und umgekehrt: wenn diese complexe Zahl eine solche Zerlegung in zwei Faktoren gestattet, so enthält \(f(z)\) eine Ambige.}

Man kann die Bedingung dafür, daß \(f(z)\) eine Ambige enthält, auch noch auf eine etwas einfachere und zweckmäßigere Weise ausdrücken. Da \NFolio{K52}{79}die \(h\lambda\)te Potenz einer jeden Ambigen wirklich wird, so folgt, daß wenn \(f(z)\) eine Ambige \(\varphi(z)\) enthält, \(f(z)^{h\lambda}\) sich in zwei wirkliche Faktoren zerlegen läßt, deren einer keinen der idealen Primfaktoren, der andere nur ideale Primfaktoren enthält, also:
\[f(z)^{h\lambda}=d(z)\cdot\Psi(z) \tag{16.}\]
wo \(\Psi(z)=\varphi(z)^{h\lambda}\) ist, und \(Nd(z)\) keine anderen Primfaktoren, als \(\varrho\) und die Primfaktoren der Determinante enthält. Diese Gleichung mit \Go{or-eq-1354-15}{(15.)} verbunden giebt:
\[\EqKey{or-eq-1356-17}\Psi(z)f(z_1)=\frac{\Delta(z)}{d(z)}\Phi(z)f(z). \tag{17.}\]
Nimmt man auf beiden Seiten die Norm, und dividirt durch \(Nf(\alpha\Sic{654})\), so hat man:
\[N\Psi(z)=N\left(\frac{\Delta(z)}{d(z)}\right)N\Phi(z). \tag{18.}\]
Die Normen von \(\Psi(z)\) und \(\Phi(z)\) sind aber vollständig aus denselben idealen Faktoren zusammengesetzt, können sich also nur durch eine Einheit unterscheiden, welche eine Einheit in \(\alpha\) sein muß; dieselbe muß auch einer nichtcomplexen Zahl congruent sein, nach dem Modul \(\lambda\), weil die Normen der wirklichen Zahlen \(\Psi(z)\) und \(\Phi(z)\) diese Eigenschaft haben, und hieraus wird geschlossen, daß diese Einheit nur eine \(\lambda\)te Potenz sein kann. Man hat daher
\[N\left(\frac{\Delta(z)}{d(z)}\right)=e(\alpha)^{\lambda}, \tag{19.}\]
und folglich:
\[N\left(\frac{\Delta(z)}{e(\alpha)d(z)}\right)=1. \tag{20.}\]
Bezeichnet man diese gebrochene complexe Zahl, deren Norm gleich Eins ist, mit \(e(z)\), und bildet den Ausdruck:
\[Pe(z)=1+e(z)+e(z)e(z_1)+\ldots+e(z)e(z_1)\ldots e(z_{\lambda-2}), \tag{21.}\]
welcher selbst eine gebrochene Zahl in \(z\) ist, und darum in die Form
\[Pe(z)=\frac{A\cdot\delta(z)}{B} \tag{22.}\]
gesetzt werden kann, so hat man vermöge der Grundeigenschaft dieses Ausdrucks, nach welcher
\NFolio{K52}{80}\[e(z)Pe(z_1)=Pe(z)\]
ist, die Gleichung:
\[\EqKey{or-eq-1356-23}\Delta(z)\delta(z_1)=e(\alpha)d(z)\delta(z). \tag{23.}\]
Aus dieser Gleichung wird nun leicht gefolgert, daß wenn \(\delta(z)\) irgend einen idealen Primfaktor in \(z\) enthält, es zugleich auch alle seine conjugirten enthalten muß, welche sich zu einem Primfaktor in \(\alpha\) zusammensetzen. Wenn nämlich \(p(z)\) ein idealer Primfaktor des \(\delta(z)\) ist, so muß \(\delta(z_1)\) denselben ebenfalls enthalten, weil \(\Delta(z)\) überhaupt keinen idealen Primfaktor in \(z\) enthält. Weil nun \(\delta(z_1)\) den Primfaktor \(p(z)\) enthält, so folgt, daß \(\delta(z)\) auch den Primfaktor \(p(z_{-1})\) enthalten muß, denselben muß darum auch wieder \(\delta(z_1)\) enthalten, und folglich \(\delta(z)\) auch den Primfaktor \(p(z_{-2})\) u. s. w. Setzt man nun den Werth des \(\Delta(z)\) aus \Go{or-eq-1356-23}{(23.)} in \Go{or-eq-1356-17}{(17.)} ein, so hat man:
\[\Psi(z)f(z_1)\delta(z_1)=e(\alpha)\Phi(z)f(z)\delta(z). \tag{24.}\]
Man kann nun \(\delta(z)\), welches keine anderen idealen Faktoren in \(z\) enthält, als welche sich zu Faktoren der niederen Theorie in \(\alpha\) zusammensetzen, mit \(f(z)\) verbinden, ohne daß dadurch die in \(f(z)\) enthaltene Ambige wesentlich geändert wird. Schreibt man also einfach \(f(z)\) statt \(f(z)\delta(z)\), so hat man:
\[\Psi(z)f(z_1)=e(\alpha)\Phi(z)f(z),\]
und wenn mit \(\Psi(z_1)\Psi(z_2)\ldots\Psi(z_{\lambda-1})\) multiplicirt wird:
\[N\Psi(z)f(z_1)=e(\alpha)\Phi(z)\Psi(z_1)\Psi(z_2)\ldots\Psi(z_{\lambda-1})f(z),\]
welche Gleichung in der einfacheren Form
\[\EqKey{or-eq-1356-25}L(\alpha)f(z_1)=M(z)f(z) \tag{25.}\]
dargestellt werden kann, wo \(M(z)\) eine wirkliche complexe Zahl in \(z\) ist, deren Norm ebenfalls keinen gemeinschaftlichen Faktor mit \(\varrho D(\alpha)\) hat, und \(L(\alpha)\) eine complexe Zahl in \(\alpha\), deren \(\lambda\)te Potenz die Norm von \(M(z)\) ist.

Dieser einfachen Gleichung \Go{or-eq-1356-25}{(25.)} also müssen alle wirklichen complexen Zahlen \(f(z)\) genügen, welche Ambigen enthalten, und umgekehrt, jede wirkliche Zahl \(f(z)\), welche einer solchen Gleichung genügt, enthält eine Ambige, wie man sogleich sieht, wenn man mit \(f(z^{h\lambda-1})\Sic{655}\) multiplicirt, wodurch man auf die Bedingung des Satzes \Go{or-eq-1355-II}{(II.)} zurückkommt. Diejenigen Ambigen, welche sich nur durch ideale oder wirkliche Faktoren der niederen \NFolio{K52}{81}Theorie unterscheiden, sind dabei nur als eine und dieselbe gerechnet. Man hat also folgenden Satz:

\LineKey{or-eq-1358-III}\Sic{656}\Sp{Wenn eine wirkliche complexe Zahl \(f(z)\) einer Gleichung}
\[L(\alpha)f(z_1)=M(z)f(z)\]
\Sp{genügt, in welcher \(L(\alpha)\) eine wirkliche complexe Zahl in \(\alpha\) ist, die mit \(\varrho D(\alpha)\) keinen gemeinschaftlichen Faktor hat, \(M(z)\) eine wirkliche complexe Zahl in \(z\), deren Norm keinen gemeinschaftlichen Faktor mit \(\varrho D(\alpha)\) hat, so enthält \(f(z)\) eine Ambige. Umgekehrt: wenn \(f(z)\) eine Ambige enthält, so genügt es stets einer solchen Gleichung.}

\Head{\SecMark{28-s9}{§ 9. Darstellung der ambigen idealen Zahlen in z, als wirkliche complexe Zahlen in u, u1, u2 …}§. 9.\NL Darstellung der ambigen idealen Zahlen in \(z\), als wirkliche complexe Zahlen in \(u\), \(u_1\), \(u_2\) \(\ldots\)}
Die wirkliche complexe Zahl \(f(z)\), welche eine ideale Ambige enthalten soll, soll nun als eine complexe Zahl in \(w\) dargestellt werden. In dieser Form einer ganzen rationalen Funktion von \(w\), des Grades \(\lambda-1\), tritt, wenn die Norm von \(f(z)\) durch \(\varrho\) theilbar ist, eine Potenz von \(\varrho\) als gemeinschaftlicher Faktor aller Glieder heraus, auch wenn \(f(z)\) in der Form einer lineären Funktion der Wurzeln \(z\), \(z_1\), \(\ldots\) \(z_{\lambda-1}\) den Faktor \(\varrho\) nicht enthält. Man hat also:
\[f(z)=\varrho^{\nu}f(w),\]
und demgemäß auch
\[f(z_1)=\varrho^{\nu}f(w\alpha),\]
und wenn diese Ausdrücke in die im Satz \Go{or-eq-1358-III}{(III.)} des vorigen Paragraphen gegebene Gleichung eingesetzt, und der Faktor \(\varrho^{\nu}\) gehoben wird:
\[\EqKey{or-eq-1360-1}L(\alpha)f(w\alpha)=M(z)f(w). \tag{1.}\]
Diese Gleichung kann nun anstatt der obigen als diejenige benutzt werden, welche alle idealen Ambigen gewährt, nämlich als in denjenigen wirklichen complexen Zahlen \(f(w)\) enthalten, die dieser Gleichung genügen; denn die complexe Zahl \(f(w)\) enthält genau dieselben idealen Primfaktoren, als \(f(z)\), von welcher sie sich nur durch einen Faktor \(\varrho^{\nu}\) unterscheidet.

\NFolio{K52}{82}In den folgenden Untersuchungen ist es nun vortheilhaft die Determinante \(D(\alpha)\), welche der Theorie der complexen Zahlen in \(w\) und in \(z\) zu Grunde gelegt ist, einer neuen Beschränkung zu unterwerfen, welche darin besteht, \Sp{daß \((1-D(\alpha))\) durch \(\varrho\) theilbar sein soll, aber nicht durch \(\varrho^2\).} Diese Annahme über die Determinante soll hier, so wie in dem Folgenden überall gemacht werden.

Es sei nun
\[f(w)=A+A_1w+A_2w^2+\ldots+A_{\lambda-1}w^{\lambda-1},\]
sei ferner \(M(z)\), in die Form einer complexen Zahl in \(w\) gesetzt:
\[M(z)=B+B_1w+B_2w^2+\ldots+B_{\lambda-1}w^{\lambda-1}.\]
Setzt man nun
\[M(z)f(w)=C+C_1w+C_2w^2+\ldots+C_{\lambda-1}w^{\lambda-1},\]
so hat man durch Ausführung der Multiplikation für die \(\lambda\) Coefficienten \(C\), \(C_1\), \(C_2\) \(\ldots\) \(C_{\lambda-1}\) ebensoviele Gleichungen, welche durch die eine
\[\begin{gathered}C_k=A_kB+A_{k-1}B_1+\ldots+AB_k+\\ w^{\lambda}(A_{\lambda-1}B_{k+1}+\ldots+A_{k+1}B_{\lambda-1}),\end{gathered} \tag{2.}\]
für \(k=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\), repräsentirt werden. Die Gleichung \Go{or-eq-1360-1}{(1.)} giebt daher unter den Coefficienten von \(M(z)\) und \(f(w)\) ein System von \(\lambda\) Gleichungen, welches durch die folgende repräsentirt wird:
\[\EqKey{or-eq-1362-3}\begin{gathered}A_k(B-\alpha^{k}L(\alpha))+A_{k-1}B_1+\ldots+AB_k+\\ w^{\lambda}(A_{\lambda-1}B_{k+1}+\ldots+A_{k+1}B_{\lambda-1})=0,\end{gathered} \tag{3.}\]
für \(k=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\).

Ich mache nun aus diesem Systeme von \(\lambda\) Gleichungen ein System von Congruenzen, nach dem Modul \(\varrho^2\). Die Coefficienten \(B\), \(B_1\), \(B_2\), \(\ldots\) \(B_{\lambda-1}\), als Coefficienten einer complexen Zahl in \(w\), welche zugleich eine ganze complexe Zahl in \(z\) ist, müssen dem Systeme der Congruenzen (7.)\Sic{657} \Go{or-28-s2}{§. 2}. genügen, aus welchem unmittelbar folgt, erstens, daß alle, mit Ausschluß des ersten, durch \(\varrho\) theilbar sein müssen, und zweitens, daß alle, mit Ausschluß des ersten, unter einander congruent sein müssen, nach dem Modul \(\varrho^2\). Die Gleichung \Go{or-eq-1362-3}{(3.)} giebt daher zunächst für den Modul \(\varrho\) die Congruenz:
\[A_k(B-\alpha^{k}L(\alpha))\equiv 0, \mo{\varrho}, \tag{4.}\] \NFolio{K52}{83}für \(k=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\), und weil \(A_k\) nicht für alle Werthe des \(k\) durch \(\varrho\) theilbar sein soll, so folgt hieraus, daß
\[B\equiv L(\alpha), \mo{\varrho}, \tag{5.}\]
sein muß. Ferner giebt die Gleichung \Go{or-eq-1362-3}{(3.)} nach dem Modul \(\varrho^2\), weil
\[B_1\equiv B_2\equiv B_3\ldots\equiv B_{\lambda-1}, \mo{\varrho^2}\]
ist, die Congruenz:
\[\begin{gathered}A_k(B-\alpha^{k}L(\alpha))+\\ B_1(A_{k-1}+A_{k-2}+\ldots+A+A_{\lambda-1}+\ldots+A_{k+1})\Sic{658}, \mo{\varrho^2},\end{gathered}\]
welche, wenn zum zweiten Theile \(B_1A_k\) addirt, und dasselbe vom ersten Theile subtrahirt wird, auch so dargestellt werden kann:
\[A_k(B-\alpha^{k}L(\alpha)-B_1)+B_1(A+A_1+\ldots+A_{\lambda-1})\equiv 0, \mo{\varrho^2}.\]
Setzt man nun, da \(B-L(\alpha)\) und \(B_1\) beide durch \(\varrho\) theilbar sind:
\[B-L(\alpha)\equiv c\varrho,\quad B_1\equiv b\varrho, \mo{\varrho^2},\]
und beachtet, daß \(w^{\lambda}-1\) durch \(\varrho\) theilbar, und
\[\alpha^{k}\equiv 1-k\varrho, \mo{\varrho^2},\]
ist, so hat man, wenn der gemeinschaftliche Faktor \(\varrho\) hinweggehoben wird:
\[\EqKey{or-eq-1363-6}A_k(kB+c-b)+b(A+A_1+\ldots+A_{\lambda-1})\equiv 0, \mo{\varrho}. \tag{6.}\]

Ich setze nun erstens den Fall, es sei
\[A+A_1+A_2+\ldots+A_{\lambda-1}\equiv 0, \mo{\varrho},\]
so wäre auch:
\[A_k(kB+c-b)\equiv 0, \mo{\varrho}, \tag{7.}\]
für \(k=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\); weil nun \(B\) nicht durch \(\varrho\) theilbar ist, so kann die Congruenz \(kB+c-b\equiv 0, \mo{\varrho}\), nur für \Sp{einen} Werth des \(k\) Statt haben, für alle übrigen Werthe des \(k\) müsste also \(A_k\) durch \(\varrho\) theilbar sein, und es müsste, weil die Summe aller Coefficienten \(A\), \(A_1\), \(\ldots\) \(A_{\lambda-1}\) durch \(\varrho\) theilbar angenommen worden ist, sogar auch dieser eine Coefficient durch \(\varrho\) theilbar sein, also alle Coefficienten des \(f(w)\) müssten einzeln durch \(\varrho\) theilbar sein, welches nicht Statt hat, weil bei der Verwandlung der complexen Zahl \(f(z)\) in \(f(w)\) aus letzterer \(\varrho^{\nu}\), als höchste Potenz von \(\varrho\), welche sie enthalten kann, herausgehoben worden ist. Es folgt hieraus, daß in einer Zahl \(f(w)\), welche \NFolio{K52}{84}der Gleichung \Go{or-eq-1360-1}{(1.)} genügt, die Summe ihrer Coefficienten nicht durch \(\varrho\) theilbar sein kann.

Die Congruenz
\[A+A_1+A_2+\ldots+A_{\lambda-1}\equiv 0, \mo{\lambda}\Sic{659},\]
enthält aber genau die nothwendige und hinreichende Bedingung dafür, daß die Norm von \(f(w)\) durch \(\varrho\) theilbar sei. Entwickelt man nämlich diese Norm, als Produkt der \(\lambda\) conjugirten Faktoren, und läßt alle Vielfachen von \(\lambda\) weg, so erhält man:
\[Nf(w)\equiv A^{\lambda}+A_1^{\lambda}w^{\lambda}+A_2^{\lambda}w^{2\lambda}+\ldots+A_{\lambda-1}^{\lambda}w^{(\lambda-1)\lambda}, \mo{\lambda}; \tag{8.}\]
da nun \(w^{\lambda}\equiv 1, \mo{\varrho}\), und da die \(\lambda\)te Potenz einer jeden complexen Zahl in \(\alpha\) dieser einfachen complexen Zahl congruent ist, nach dem Modul \(\varrho\), so erhält man:
\[Nf(w)\equiv A+A_1+A_2+\ldots+A_{\lambda-1}, \mo{\varrho}. \tag{9.}\]
Da man also anstatt der Bedingung, daß die Summe der Coefficienten von \(f(w)\) nicht durch \(\varrho\) theilbar sei, die setzen kann, daß die Norm von \(f(w)\) nicht durch \(\varrho\) theilbar sei, so hat man folgenden Satz:

(I.) \Sp{Eine wirkliche complexe Zahl \(f(w)\), deren Norm durch \(\varrho\) theilbar ist, ohne daß \(f(w)\) selbst durch \(\varrho\) theilbar ist, kann niemals eine Ambige enthalten.}

Nimmt man nun zweitens in der Congruenz \Go{or-eq-1363-6}{(6.)}
\[A+A_1+A_2+\ldots+A_{\lambda-1}\text{ nicht }\equiv 0, \mo{\varrho},\]
und bemerkt, daß für einen bestimmten der \(\lambda\) Werthe des \(k=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\)
\[kB+c-b\equiv 0, \mo{\varrho}, \tag{10.}\]
sein muß, so hat man aus der Congruenz \Go{or-eq-1363-6}{(6.)} nothwendig \(b\equiv 0, \mo{\varrho}\), und hieraus folgt weiter, daß \(A_k\), für alle Werthe des \(k\equiv 0\Sic{660}\), \(1\), \(2\), \(\ldots\) \(\lambda-1\), mit Ausschluß des einen Werthes des \(k\), welcher \(kB+c-b\equiv 0, \mo{\varrho}\), giebt, durch \(\varrho\) theilbar sein muß. Man hat daher folgenden Satz:

\LineKey{or-eq-1368-II}(II.) \Sp{Wenn die wirkliche complexe Zahl \(f(w)\) eine Ambige enthält, so müssen alle Coefficienten derselben, mit Ausschluß eines einzigen, durch \(\varrho\) theilbar sein.}

Es sollen nun die in der Determinante \(D(\alpha)\) enthaltenen verschiedenen Primfaktoren in \(\alpha\) in Betracht gezogen werden, welche mit \(f(\alpha)\), \(f_1(\alpha)\), \NFolio{K52}{85}\(f_2(\alpha)\) \(\ldots\) bezeichnet werden sollen, so daß die Determinante, in ihre Primfaktoren zerlegt, folgenden Ausdruck hat:
\[D(\alpha)=E(\alpha)f(\alpha)^{m}f_1(\alpha)^{m_1}f_2(\alpha)^{m_2}\cdots, \tag{11.}\]
in welchem \(E(\alpha)\) eine Einheit bezeichnet. Es soll auch angenommen werden, daß in diesem Ausdrucke die Faktoren \(f(\alpha)^{m}\), \(f_1(\alpha)^{m_2}\Sic{661}\) u. s. w. nur \Sp{wirkliche} complexe Zahlen in \(\alpha\) sind, durch welche Annahme die Primfaktoren \(f(\alpha)\), \(f_1(\alpha)\), \(\ldots\) keiner einschränkenden Bedingung unterworfen werden, sondern lediglich die Exponenten \(m\), \(m_1\), \(\ldots\), da derselben z. B. immer dadurch genügt werden kann, daß für alle diese Exponenten beliebige Vielfache der Klassenanzahl \(h\) genommen werden.

Macht man nun aus dem Systeme der \(\lambda\) Gleichungen bei \Go{or-eq-1363-6}{(6}\Sic{662}.) ein System von Congruenzen, nach dem Modul \(f(\alpha)^{m}\), indem\Sic{663} bemerkt, daß \(w^{\lambda}\) nach diesem Modul congruent Null ist, so hat man:
\[\EqKey{or-eq-1370-12}A_k(B-\alpha^{k}L(\alpha))+A_{k-1}B_1+\ldots+AB_k\equiv 0, \mo{f(\alpha)^{m}}, \tag{12.}\]
für \(k=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\).

Wenn nun angenommen wird, daß von den Coefficienten des \(f(w)\) die ersten \(n\) durch \(f(\alpha)\) theilbar sind, der \((n+1)\)te aber nicht theilbar, welches den Fall \(n=0\), wo der erste Coefficient \(A\) durch \(f(\alpha)\) nicht theilbar ist, nicht ausschließen soll, so giebt die Congruenz \Go{or-eq-1370-12}{(12.)}, für \(k=n\), weil \(A\), \(A_1\), \(\ldots\) \(A_{n-1}\) congruent Null sind:
\[A_n(B-\alpha^{n}L(\alpha))\equiv 0, \mon{f(\alpha)}, \tag{13.}\]
und weil \(A_n\) nicht durch \(f(\alpha)\) theilbar ist:
\[B-\alpha^{n}L(\alpha)\equiv 0, \mo{f(\alpha)}.\]
Es kann aber \(B-\alpha^{k}L(\alpha)\) nur für diesen einen Werth \(k=n\) durch \(f(\alpha)\) theilbar sein, denn hätte man zugleich
\[B-\alpha^{n}L(\alpha)\equiv 0,\text{ und }B-\alpha^{\nu}L(\alpha)\equiv 0,\]
so würde daraus folgen:
\[(\alpha^{n}-\alpha^{\nu})L(\alpha)\equiv 0, \mo{f(\alpha)},\]
und hieraus:
\[L(\alpha)\equiv 0, \mo{f(\alpha)},\] \NFolio{K52}{86}welches unmöglich ist, weil \(L(\alpha)\) keinen Faktor der Determinante enthält. Die Congruenz \Go{or-eq-1370-12}{(12.)} giebt nun für \(k=0\), \(1\), \(2\), \(\ldots\) \(n-1\),
\[\begin{aligned}&A(B-F\Sic{664}(\alpha))\equiv 0,\\ &A_1(B-\alpha F\Sic{665}(\alpha))+AB_1\equiv 0,\\ &A_2(B-\alpha^2F\Sic{666}(\alpha))+A_1B_1+AB_2\equiv 0,\quad\mo{f(\alpha)^{m}}.\\ &\vdots\\ &A_{n-1}(B-\alpha^{n-1}F\Sic{667}(\alpha))+A_{n-2}B_1+\ldots+AB_{n-1}\equiv 0.\end{aligned} \Sic{668}\tag{13.}\]
Da \(B-F\Sic{669}(\alpha)\) nicht durch \(f(\alpha)\) theilbar ist, so folgt aus der ersten dieser Congruenzen, daß \(A\) den Faktor \(f(\alpha)^{m}\) enthalten muß. Hieraus, und weil auch \(B-\alpha F\Sic{670}(\alpha)\) nicht durch \(f(\alpha)\) theilbar ist, ergiebt die zweite Congruenz, daß \(A_1\) durch \(f(\alpha)^{m}\) theilbar sein muß, und so fortschließend erhält man:
\[A\equiv 0, A_1\equiv 0, \ldots A_{n-1}\equiv 0, \mo{f(\alpha)^{m}}.\]
Also wenn die ersten \(n\) Coefficienten durch \(f(\alpha)\) theilbar sind, so müssen sie auch durch \(f(\alpha)^{m}\) theilbar sein, und dieses für den einen Faktor der Determinante bewiesene Resultat gilt nothwendig eben so für alle anderen.

Ich setze nun:
\[\begin{gathered}u^{\lambda}=e(\alpha)f(\alpha)^{m}, u_1^{\lambda}=e_1(\alpha)f_1(\alpha)^{m_1}, u_2^{\lambda}=e_2(\alpha)f_2(\alpha)^{m_2}\ldots\\ e(\alpha)e_1(\alpha)e_2(\alpha)\ldots=E(\alpha),\end{gathered} \tag{14.}\]
so ist:
\[D(\alpha)=u^{\lambda}\cdot u_1^{\lambda}\cdot u_2^{\lambda}\ldots\]
also:
\[w=uu_1u_2\ldots\]
Wenn nun die ersten \(n\) Coefficienten des \(f(w)\) durch \(f(\alpha)\), also auch durch \(f(\alpha)^{m}\), oder was dasselbe ist, durch \(u^{\lambda}\) theilbar sind, ferner die ersten \(n_1\) Coefficienten theilbar durch \(f_1(\alpha)\), also auch durch \(f_1(\alpha)^{m_1}\), oder \(u_1^{\lambda}\), u. s. w. und man setzt \(uu_1u_2\ldots\) statt \(w\), so hebt sich aus \(f(w)\) der Faktor \(u^{n}\), ebenso der Faktor \(u_1^{n_1}\) u. s. w. heraus, und man hat:
\[f(w)=u^{n}u_1^{n_1}u_2^{n_2}\ldots f(u,u_1,u_2\ldots), \tag{15.}\]
wo \(f(u,u_1,u_2\ldots)\) eine aus den Irrationalitäten \(u\), \(u_1\), \(u_2\) \(\ldots\) gebildete complexe Zahl von folgender Form ist:
\NFolio{K52}{87}\[\EqKey{or-eq-1372-16}f(u,u_1,u_2\ldots)=\sum\nolimits_{k}A_ku^{|k-n|}u_1^{|k-n_1|}u_2^{|k-n_2|}\ldots \tag{16.}\]
wenn allgemein \(|c|\) den kleinsten, nicht negativen Rest der Zahl \(c\), nach dem Modul \(\lambda\), bezeichnet. Die Bedingung, daß in dem Ausdrucke des \(f(w)\) der Coefficient \(A_n\) der erste nicht durch \(f(\alpha)\) theilbare, der Coeffiicient\Sic{671} \(A_{n_1}\) der erste nicht durch \(f_1(\alpha)\) theilbare, u. s. w. sein soll, ergiebt für diesen Ausdruck der complexen Zahl \(f(u,u_1,u_2\ldots)\), daß auch \(A_n\) nicht durch \(f(\alpha)\), \(A_{n_1}\) nicht durch \(f_1(\alpha)\), \(A_{n_2}\) nicht durch \(f_2(\alpha)\) u. s. w. theilbar sein darf.

Die zu \(f(u,\penalty300 u_1,\penalty300 u_2,\penalty300 \ldots)\) conjugirten complexen Zahlen erhält man, wenn man nur einer einzigen der Wurzelgrößen \(u\), \(u_1\), \(u_2\), \(\ldots\) ihre \(\lambda\) Werthe giebt. Die Norm von \(f(u,u_1,u_2\ldots)\), als Produkt dieser \(\lambda\) coujugirten\Sic{672}, ist alsdann eine, von den Irrationalitäten \(u\), \(u_1\), \(u_2\) \(\ldots\) vollständig freie, complexe Zahl in \(\alpha\). Vermöge der Bedingungen, daß \(A_n\) nicht durch \(f(\alpha)\), \(A_{n_1}\) nicht durch \(f_1(\alpha)\) u. s. w. theilbar ist, kann diese Norm von \(f(u,u_1,u_2\ldots)\) keinen der Primfaktoren \(f(\alpha)\), \(f_1(\alpha)\), \(f_2(\alpha)\) \(\ldots\) enthalten. Um dieß zu beweisen, bemerke ich, daß in dem Ausdrucke \Go{or-eq-1372-16}{(16.)} das \(n\)te Glied, welches \(u^{|n-n|}\), also nur \(u^{0}\) enthält, das einzige Glied ist, welches \(u\) nicht enthält, und daß demgemäß in der Norm von \(f(u,u_1,u_2\ldots)\), in welcher \(u\) selbst nicht mehr vorkommt, sondern nur noch \(u^{\lambda}\), die \(\lambda\)te Potenz dieses \(n\)ten Gliedes das einzige Glied sein muß, welches \(u^{\lambda}\) nicht enthält, daß also:
\[Nf(u,u_1,u_2\ldots)\equiv A_n^{\lambda}u_1^{|n-n_1|\lambda}u_2^{|n-n_2|\lambda}\ldots\mo{u^{\lambda}},\]
und weil \(A_n\), \(u_1^{\lambda}\), \(u_2^{\lambda}\), \(\ldots\) den Faktor \(f(\alpha)\) nicht enthalten, daß diese Norm den Faktor \(f(\alpha)\) nicht enthält. In derselben Weise wird gezeigt, daß sie auch keinen der übrigen Faktoren der Determinante enthalten kann.

Da nun zuerst im \Go{or-28-s8}{§. 8}. gezeigt worden ist, daß jede ideale Ambige in einer wirklichen Zahl \(f(z)\) als Complex aller idealen Primfaktoren enthalten ist, so daß die Norm dieser Zahl \(f(z)\) außer der Norm der in ihr enthaltenen Ambigen nur noch die Primfaktoren der Determinante und eine Potenz von \(\varrho\) enthalten kann; da ferner in dem gegenwärtigen Paragraphen gezeigt worden ist, daß, wenn diese, die Ambige enthaltende Zahl \(f(z)\) als complexe Zahl in \(w\) dargestellt, und von einer Potenz von \(\varrho\), welche in dieser Form als gemeinschaftlicher Faktor aller ihrer Coefficienten heraustreten kann, befreit wird, aus derselben eine complexe Zahl \(f(w)\) entsteht, deren \NFolio{K52}{88}Norm nicht mehr \(\varrho\) enthält; da endlich gezeigt worden ist, daß diese die Ambige enthaltende Zahl \(f(w)\) durch Einführung der Wurzeln \(u\), \(u_1\), \(u_2\) \(\ldots\), und nachdem die Potenzen von \(u\), \(u_1\), \(u_2\), \(\ldots\), welche dabei als gemeinschaftliche Faktoren aller Glieder heraustreten, entfernt werden, eine wirkliche complexe Zahl \(f(u,\penalty300 u_1,\penalty300 u_2,\penalty300 \ldots)\) ergiebt, deren Norm keinen Faktor der Determinante weiter enthält: so folgt, daß \(f(u,u_1,u_2\ldots)\) die in \(f(z)\) enthaltene Ambige nicht nur ebenfalls enthält, sondern daß sie als diese Ambige selbst angesehen werden muß, welche somit als ideale Zahl in \(z\), in der Theorie der complexen Zahlen in \(u\), \(u_1\), \(u_2\) \(\ldots\) als wirkliche complexe Zahl dargestellt werden kann. Also:

(III.) \Sp{Jede ideale Ambige in \(z\) läßt sich als eine wirkliche complexe Zahl von der Form \(f(u,u_1,u_2\ldots)\) darstellen, welche so beschaffen ist, daß sie durch Multiplikation mit \(u^{n}u_1^{n_1}u_2^{n_2}\ldots\), wenn die Exponenten \(n\), \(n_1\), \(n_2\) \(\ldots\) passend bestimmt werden, in eine complexe Zahl in \(w\) übergeht.}

\Head{\SecMark{28-s10}{§ 10. Untersuchung aller wirklichen complexen Zahlen in u, u1, u2, …, welche ideale ambige Zahlen in z darstellen}§. 10.\NL Untersuchung aller wirklichen complexen Zahlen in \(u\), \(u_1\), \(u_2\), \(\ldots\), welche ideale ambige Zahlen in \(z\) darstellen.}
Die in den vorhergehenden Paragraphen bewiesenen Sätze gewähren die Mittel, alle idealen Ambigen in der Theorie der complexen Zahlen in \(z\) zn\Sic{673} finden, und zwar in der Form von wirklichen complexen Zahlen, welche aus den Wurzeln \(u\), \(u_1\), \(u_2\) \(\ldots\) gebildet sind. Als den einfachsten Weg zu diesem Ziele zu gelangen, wähle ich den, zunächst alle wirklichen Zahlen \(f(w)\) zu finden, welche einer Gleichung von der Form \Go{or-eq-1360-1}{(1.)} \Go{or-28-s9}{§. 9}:
\[\EqKey{or-eq-1377-1}L(\alpha)f(w\alpha)=M(z)f(w) \tag{1.}\]
genügen, in welcher Gleichung vorläufig in \(L(\alpha)\) und in \(NM(z)\) die Faktoren der Determinante \(f(\alpha)\), \(f_1(\alpha)\), \(\ldots\) zugelassen werden sollen, der Faktor \(\varrho\) aber ausgeschlossen sein soll. Diese Aufgabe läßt sich folgendermaaßen aussprechen:

Alle wirklichen complexen Zahlen \(f(w)\) zu finden, welche der Bedingung genügen, daß \(\frac{f(w\alpha)}{f(w)}\) als eine gebrochene, wirkliche complexe Zahl \NFolio{K52}{89}in \(z\) sich darstellen lasse, in der Art, daß die Norm des Nenners nicht durch \(\varrho\) theilbar sei.

Zunächst ist klar, daß wenn \(f(w)\) dieser Bedingung genügt, auch \(w^{k}f(w)\) derselben genügen muß, für jeden Werth des \(k\). Da nun oben \Go{or-28-s9}{§. 9}. im Satze \Go{or-eq-1368-II}{(II.)} bewiesen worden ist, daß in einer jeden Zahl \(f(w)\), welche den Bedingungen der vorliegenden Aufgabe genügt, alle Coefficienten, mit Ausschluß eines einzigen, durch \(\varrho\) theilbar sein müssen, so kann man durch Multiplikation mit einer passenden Potenz von \(w\) das Glied, welches diesen Coefficienten hat, zum ersten Gliede machen, d. h. zu dem Gliede, welches die irrationale Wurzel \(w\) nicht enthält, wodurch \(f(w)\) die Form
\[f(w)=C+\varrho\psi(w) \tag{2.}\]
erhält, wo \(C\) eine durch \(\varrho\) nicht theilbare complexe Zahl in \(\alpha\) ist, welche auch als nichtcomplexe ganze Zahl angenommen werden kann. Es reicht also hin, nur die in dieser Form enthaltenen, der Aufgabe genügenden Zahlen \(f(w)\) zu finden.

Ferner folgt unmittelbar, wenn \(f(w)\) der Aufgabe genügt, daß auch \(f(w)F(z)\) derselben genügen muß, wenn \(F(z)\) eine wirkliche complexe Zahl in \(z\) ist, deren Norm nicht durch \(\varrho\) theilbar ist.

Endlich ergiebt sich auch sehr leicht, daß wenn \(f(w)\) der Aufgabe genügt, ebenso alle complexen Zahlen in \(w\), welche congruent \(f(w)\) sind, nach dem Modul \(\lambda\), der Aufgabe genügen müssen; denn es ist:
\[f(w)+\lambda g(w)=f(w)\left(1+\frac{\lambda g(w)}{f(w)}\right),\]
und wenn man den Bruch \(\frac{g(w)}{f(w)}\) in die Form bringt, daß sein Nenner eine complexe Zahl in \(\alpha\) wird, also:
\[\frac{g(w)}{f(w)}=\frac{G(w)}{F(\alpha)},\]
und bemerkt, daß nach dem Satze \Go{or-eq-1245-I}{(I.)} \Go{or-28-s2}{§. 2} \(\lambda G(w)\) eine ganze complexe Zahl in \(z\) ist, so hat man:
\[f(w)+\lambda g(w)=\frac{f(w)\Phi(z)}{F(\alpha)}, \tag{3.}\]
wo \(N\Phi(z)\) nicht durch \(\varrho\) theilbar ist, also:
\NFolio{K52}{90}\[\frac{f(w\alpha)+\lambda g(w\alpha)}{f(w)+\lambda g(w)}=\frac{f(w\alpha)\Phi(z_1)}{f(w)\Phi(z)}, \tag{4.}\]
woraus die Richtigkeit der aufgestellten Behauptung erhellt.

Da hiernach nur alle nach dem Modul \(\lambda\) incongruenten Zahlen \(f(w)\) von der Form \(C+\varrho\psi(w)\) zu suchen sind, welche den Bedingungen der Aufgabe genügen, so wird es zweckmäßig sein, bei dieser Untersuchung die Logarithmen der complexen Zahlen, nach dem Modul \(\lambda\), anstatt dieser complexen Zahlen selbst anzuwenden, in ähnlicher Weise, wie ich dieselben schon früher für die Theorie der complexen Zahlen in \(\alpha\) mit Erfolg angewendet habe.

Zunächst ist zu bemerken, daß eine jede Zahl von der Form \(C+\varrho\psi(w)\) stets auf verschiedene Weisen in diese Form gesetzt werden kann, da man dem \(\psi(w)\) beliebig eine complexe Zahl in \(\alpha\) hinzufügen kann, wenn man dafür das \(\varrho\)fache derselben von \(C\) hinwegnimmt. Um diese Willkürlichkeit auszuschließen, setze ich fest: es soll \(\psi(w)\) in dieser Form stets so gewählt werden, daß es für \(w=1\) gleich Null wird, welches immer geleistet werden kann, indem man von \(\psi(w)\) die Summe aller seiner Coefficienten abzieht, und das \(\varrho\)fache dieser Summe dem \(C\) zulegt.

Ich entwickele nun den Logarithmus
\[l\left(\frac{f(w)}{C}\right)=l\left(1+\frac{\varrho\psi(w)}{C}\right) \tag{5.}\]
so nach Potenzen von \(\varrho\), daß in dieser Entwickelung alle diejenigen Glieder, welche Vielfache von \(\lambda\) werden, wegfallen. Das \(k\)te Glied der Entwickelung dieses Logarithmus ist:
\[\frac{-(-1)^{k}\varrho^{k}\psi(w)^{k}}{kC^{k}}.\]
Da nun \(\varrho^{\lambda-1}\) ein Vielfaches von \(\lambda\) ist, so folgt, daß das \(\lambda-1\)te Glied wegfällt, so wie auch alle folgenden, insofern sie nicht \(\lambda\) auch im Nenner enthalten, also insofern nicht \(k\) durch \(\lambda\) theilbar ist. Wenn aber \(k\) ein Vielfaches von \(\lambda\) ist, so nehme man \(k=m\lambda^{n}\), wo \(m\) nicht weiter durch \(\lambda\) theilbar sein soll; man hat alsdann \(\varrho^{m\lambda^{n}}=\varrho^{m\lambda^{n-1}(\lambda-1)}\varrho^{m\lambda^{n-1}}\), also theilbar durch \(\lambda^{m\lambda^{n-1}}\), und demnach muß \(\frac{1}{k}\varrho^{k}\) für einen solchen Werth des \(k\) den Faktor \(\lambda\) mindestens \(m\lambda^{n-1}-n\) mal enthalten. Diese Anzahl ist aber stets größer als Eins, außer in dem einen Falle, wo zugleich \(n=1\) und \(m=1\), also \(k=\lambda\) \NFolio{K52}{91}ist. Von allen Gliedern dieser Entwickelung des Logarithmus bleiben also nur die ersten \(\lambda-2\), und außerdem das \(\lambda\)te Glied, welches den Faktor \(\frac{1}{\lambda}\varrho^{\lambda}\) hat, der bekanntlich gleich \(\varrho\), multiplicirt mit einer Einheit ist. Man hat daher:
\[\EqKey{or-eq-1384-6}l\left(\frac{f(w)}{C}\right)\equiv\frac{\varrho\psi(w)}{1\cdot C}-\frac{\varrho^2\psi(w)^2}{2\cdot C^2}+\ldots+\frac{\varrho^{\lambda-2}\psi(w)^{\lambda-2}}{(\lambda-2)C^{\lambda-2}}+K, \mo{\lambda}, \tag{6.}\]
wo der Kürze wegen
\[K=\frac{\varrho E(\alpha)\psi(w)^{\lambda}}{C^{\lambda}}\]
gesetzt ist. Denkt man sich nun diesen ganzen Ausdruck nach den Potenzen von \(w\) entwickelt, und als ganze rationale Funktion von \(w\) des \(\lambda-1\)ten Grades dargestellt; denkt man sich ferner die Brüche, deren Nenner die Potenzen von \(C\) sind, durch die ganzen Zahlen ersetzt, welchen sie congruent sind, nach dem Modul \(\lambda\); setzt man alsdann überall \(1-\varrho\) für \(\alpha\), und ordnet nach Potenzen von \(\varrho\); setzt man endlich \(1-v\) statt \(w\) und ordnet das, was in die einzelnen Potenzen des \(\varrho\) multiplicirt ist, nach Potenzen von \(v\): so erhält man eine Entwickelung von folgender Form:
\[\EqKey{or-eq-1384-7}l\left(\frac{f(w)}{C}\right)\equiv\varrho\psi_1(v)+\varrho^2\psi_2(v)+\ldots+\varrho^{\lambda-2}\psi_{\lambda-2}(v), \mo{\lambda}, \tag{7.}\]
in welcher \(\psi_1(v)\), \(\psi_2(v)\) u. s. w. ganze rationale Funktionen von \(v\), vom Grade \(\lambda-1\) sind, mit nichtcomplexen ganzen Zahlen als Coefficienten. Von der ersten derselben \(\psi_1(v)\) insbesondere ist noch zu bemerken, daß für \(v=0\) auch \(\psi_1(v)=0\) werden muß, vermöge der Festsetzung, daß in \(f(w)=C+\varrho\psi(w)\), für \(w=1\), \(\psi(w)=0\) sein soll.

Wenn nun die logarithmische Entwickelung einer complexen Zahl der Form \(C+\varrho\psi(w)\) nach den angegebenen Regeln gebildet ist, so ist sie nach dem Modul \(\lambda\) eine vollständig bestimmte, d. h. eine gegebene complexe Zahl hat nur \Sp{eine} Entwickelung ihres Logarithmus, nach dem Modul \(\lambda\). Wenn nun aber umgekehrt die logarithmische Entwickelung gegeben ist, so ist die Frage: in wie weit dadurch die complexe Zahl selbst bestimmt ist. Um dieß zu untersuchen, gehe ich von dem ganz speciellen Falle aus, wo die logarithmische Entwickelung congruent Null ist, also
\[l\left(\frac{f(w)}{C}\right)\equiv l\left(\frac{C+\varrho\psi w}{C}\Sic{674}\right)\equiv 0, \mo{\lambda}. \tag{8.}\] \NFolio{K52}{92}In diesem Falle hat man aus der Congruenz \Go{or-eq-1384-6}{(6.)}, wenn man dieselbe zunächst nur für den Modul \(\varrho^2\) betrachtet:
\[0\equiv\varrho\psi(w), \mo{\varrho^2},\]
also \(\psi(w)\) durch \(\varrho\) theilbar. Setzt man nun \(\psi(w)=\varrho\chi(w)\), und betrachtet die Congruenz \Go{or-eq-1384-6}{(6.)} nach dem Modul \(\varrho^3\), so ergiebt sie, daß \(\chi(w)\) weiter durch \(\varrho\) theilbar sein muß, also \(\psi(w)\) theilbar durch \(\varrho^2\), so fortschließend erhält man zuletzt: \(\psi(w)\) theilbar durch \(\varrho^{\lambda-2}\), also \(\varrho\psi(w)\) ein Vielfaches von \(\lambda\), d. h. die logarithmische Entwickelung von \(f(w)\) ist nur dann congruent Null, wenn \(f(w)\) einer complexen Zahl in \(\alpha\) congruent ist, nach dem Modul \(\lambda\). Wenn nun die logarithmischen Entwickelungen zweier Zahlen \(f(w)\) und \(f'(w)\) congruent sind, also der Unterschied derselben congruent Null, so hat man
\[l\left(\frac{f(w)}{C}\right)-l\left(\frac{f'(w)}{C'}\right)\equiv 0, \mo{\lambda},\]
also
\[l\left(\frac{C'f(w)}{Cf'(w)}\right)\equiv 0, \mo{\lambda},\]
woraus folgt, daß \(\frac{C'f(w)}{Cf'(w)}\) einer complexen Zahl in \(\alpha\) congruent sein muß, nach dem Modul \(\lambda\), oder was dasselbe ist: \(Af(w)\equiv f'(w), \mo{\lambda}\), wo \(A\) eine complexe Zahl in \(\alpha\) ist.

Nachdem diese allgemeinen Eigenschaften der logarithmischen Entwickelungen der complexen Zahlen von der Form \(C+\varrho\psi(w)\) festgestellt sind, wende ich dieselben zum Zwecke der Lösung der vorliegenden Aufgabe an. Ich verwandle in der Congruenz \Go{or-eq-1384-7}{(7.)} \(w\) in \(w\alpha\), wodurch \(v=1-w\) in \(1-w\alpha=v+\varrho(1-v)\) übergeht, entwickele die rationalen Funktionen von \(v+\varrho(1-v)\) nach dem Taylorschen Satze nach Potenzen von \(\varrho\), und ziehe die unveränderte Congruenz \Go{or-eq-1384-7}{(7.)} von diesen ab, so ist:
\[\begin{aligned}l\left(\frac{f(w\alpha)}{f(w)}\right)\equiv\varrho^2(1-v)\psi_1'(v)+\frac{\varrho^3(1-v)^2\psi_1''(v)}{1.2.}+\frac{\varrho^4(1-v)^3\psi_1'''(v)}{1.2.3.}&+\ldots\\ +\varrho^3(1-v)\psi_2'(v)+\frac{\varrho^4(1-v)^2\psi_2''(v)}{1.2.}&+\ldots\\ +\varrho^4(1-v)\psi_3'(v)&+\ldots\end{aligned} \tag{9.}\]

Ich entwickele nun den Logarithmus der complexen Zahl \(\frac{M(z)}{L(\alpha)}\), welche nach den Bedingungen der Aufgabe gleich \(\frac{f(w\alpha)}{f(w)}\) werden soll. Setzt \NFolio{K52}{93}man \(M(z)\) zunächst in die Form einer complexen Zahl in \(w\), so hat man, wie im \Go{or-28-s2}{§. 2} gezeigt worden:
\[M(z)=G+G_1(1-w)+G_2(1-w)^2+\ldots+G_{\lambda-1}(1-w)^{\lambda-1}, \tag{10.}\]
wo \(G_{\lambda-1}\) durch \(\varrho\), \(G_{\lambda-2}\) durch \(\varrho^2\), \(G_{\lambda-3}\) durch \(\varrho^3\) etc. theilbar ist. Dividirt man durch \(L(\alpha)\), ersetzt die Brüche, mit dem Nenner \(L(\alpha)\) durch die ganzen complexen Zahlen, denen sie nach dem Modul \(\lambda\) congruent sind, nimmt ferner \(1-w=v\) und \(1-\alpha=\varrho\) und ordnet nach Potenzen von \(\varrho\), so hat man:
\[\begin{gathered}\frac{M(z)}{L(\alpha)}\equiv 1+\mathfrak{b}_1v^{\lambda-1}\varrho+(\mathfrak{a}_2+\mathfrak{b}_2v^{\lambda-1}\mathfrak{c}_2v^{\lambda-2})\Sic{675}+\\ +(\mathfrak{a}_3+\mathfrak{b}_3v^{\lambda-1}+\mathfrak{c}_3v^{\lambda-2}+\mathfrak{d}_3v^{\lambda-3})\varrho^3+\ldots\end{gathered} \tag{11.}\]
nach dem Modul \(\lambda\), wo \(\mathfrak{b}_1\), \(\mathfrak{a}_2\), \(\mathfrak{b}_2\), \(\mathfrak{a}_3\) u. s. w. nichtcomplexe ganze Zahlen sind. Hieraus erhält man nach der obigen Methode folgende Form der Entwickelung des Logarithmus:
\[\EqKey{or-eq-1387-12}\begin{gathered}l\left(\frac{M(z)}{L(\alpha)}\right)\equiv\mathfrak{B}_1v^{\lambda-1}\varrho+(\mathfrak{A}_2+\mathfrak{B}_2v^{\lambda-1}+\mathfrak{C}_2v^{\lambda-2})\varrho^2+\\ +(\mathfrak{A}_3+\mathfrak{B}_3v^{\lambda-1}+\mathfrak{C}_3v^{\lambda-2}+\mathfrak{D}_3v^{\lambda-3})\varrho^3+\ldots\end{gathered} \tag{12.}\]
nach dem Modul \(\lambda\), wo \(\mathfrak{B}_1\), \(\mathfrak{A}_2\), \(\mathfrak{B}_2\) u. s. w. ebenfalls nichtcomplexe ganze Zahlen sind. Weil nun
\[\frac{f(w\alpha)}{f(w)}=\frac{M(z)}{L(\alpha)}\]
sein soll, so muß der Logarithmus der einen dieser complexen Zahlen dem Logarithmus der anderen congruent sein. Die Vergleichung der einzelnen Glieder beider Entwickelungen ergiebt folgende Congruenzen:
\[\EqKey{or-eq-1387-13}\begin{aligned}&(1-v)\psi_1'(v)\equiv\mathfrak{A}_2+\mathfrak{B}_2v^{\lambda-1}+\mathfrak{C}_2v^{\lambda-2}\\ &(1-v)\psi_2'(v)+\frac{(1-v)^2\psi'(v)}{1.2.}\Sic{676}\equiv\mathfrak{A}_3+\mathfrak{B}_3v^{\lambda-1}+\mathfrak{C}_3v^{\lambda-2}+\mathfrak{D}_3v^{\lambda-3}\\ &(1-v)\psi_3'(v)+\frac{(1-v)^2\psi_1''(v)}{1.2.}\Sic{677}+\frac{(1-v)^3\psi_1'''(v)}{1.2.3}\\ &\quad\equiv\mathfrak{A}_4+\mathfrak{B}_4v^{\lambda-1}+\mathfrak{C}_4v^{\lambda-2}+\mathfrak{D}_4v^{\lambda-3}+\mathfrak{E}_4v^{\lambda-4}\end{aligned} \tag{13.}\]
u. s. w., nach dem Modul \(\lambda\). Setzt man nun
\[\Psi_1(v)\Sic{678}=\alpha_1v+\alpha_2v^2+\ldots+\alpha_{\lambda-1}\Sic{679}v^{\lambda-1},\]
so hat man
\NFolio{K52}{94}\[\begin{gathered}(1-v)\psi_1'(v)=a_1+(2a_2-a_1)v+(3a_3-2a_2)v^2+\\ \ldots-(\lambda-1)a_{\lambda-1}v^{\lambda-1},\end{gathered} \tag{14.}\]
und weil vermöge der ersten der Congruenzen \Go{or-eq-1387-13}{(13.)} die Glieder dieses Ausdrucks, welche \(v\), \(v^2\), \(\ldots\) \(v^{\lambda-3}\) enthalten, congruent Null sein müssen, so hat man:
\[2a_2-a_1\equiv 0, 3a_3-2a_2\equiv 0, \ldots(\lambda-2)a_{\lambda-2}-(\lambda-3)a_{\lambda-3}\equiv 0,\]
woraus unmittelbar folgt:
\[a_1\equiv\frac{c_1}{1},\quad a_2\equiv\frac{c_1}{2},\quad a_3\equiv\frac{c_1}{3}\ldots a_{\lambda-2}\equiv\frac{c_1}{\lambda-2},\]
so daß man für \(\psi_1(v)\) folgenden Ausdruck erhält:
\[\psi_1(v)\equiv c_1\left(\frac{v}{1}+\frac{v^2}{2}+\frac{v^3}{3}+\ldots+\frac{v^{\lambda-1}}{\lambda-1}\right)+B_1v^{\lambda-1}, \tag{15.}\]
wo \(c_1\) und \(B_1\) beliebige ganze Zahlen sind. Mit Hülfe dieses gefundenen Ausdrucks des \(\psi_1(v)\) findet man aus der zweiten der Congruenzen \Go{or-eq-1387-13}{(13.)} ohne Schwierigkeit folgenden Ausdruck des \(\psi_2(v)\):
\[\psi_2(v)\equiv c_2\left(\frac{v}{1}+\frac{v^2}{2}+\ldots+\frac{v^{\lambda-1}}{\lambda-1}\right)+A_2+B_2v^{\lambda-1}+C_2v^{\lambda-2}, \tag{16.}\]
wo \(c_2\), \(A_2\), \(B_2\), \(C_2\) beliebige ganze Zahlen sind. Ebenso findet man weiter aus der dritten der Congruenzen \Go{or-eq-1387-13}{(13.)}:
\[\begin{gathered}\psi_3(v)\equiv c_3\left(\frac{v}{1}+\frac{v^2}{2}+\ldots+\frac{v^{\lambda-1}}{\lambda-1}\right)\\ +A_3+B_3v^{\lambda-1}+C_3v^{\lambda-2}+D_3v^{\lambda-3}.\end{gathered} \tag{17.}\]
Allgemein hat \(\psi_k(v)\) nach den Congruenzen \Go{or-eq-1387-13}{(13.)} einen Ausdruck, welcher sich von den hier für \(k=1\), \(2\), \(3\) gegebenen nur dadurch unterscheidet, daß die Glieder, welche dem ersten Theile hinzuzufügen sind, bis zu dem Gliede mit \(v^{\lambda-k}\) einschließlich gehen. Setzt man nun der Kürze wegen:
\[W\equiv\frac{v}{1}+\frac{v^2}{2}+\frac{v^3}{3}+\ldots+\frac{v^{\lambda-1}}{\lambda-1},\]
so hat man vermöge der gefundenen Ausdrücke der \(\psi_1(v)\), \(\psi_2(v)\) u. s. w.
\[\begin{gathered}l\left(\frac{f(w)}{C}\right)\equiv(c_1\varrho+c_2\varrho^2+\ldots+c_{\lambda-2}\varrho^{\lambda-2})W+B_1v^{\lambda-1}\varrho+\\ +(A_2+B_2v^{\lambda-1}+C_2v^{\lambda-2})\varrho^2+(A_3+B_3v^{\lambda-1}+C_3v^{\lambda-2}+D_3v^{\lambda-3})\varrho^3+\ldots\end{gathered} \tag{18.}\]
Vergleicht man den Ausdruck auf der rechten Seite dieser Congruenz, welcher auf das erste Glied folgt, mit der Congruenz \Go{or-eq-1387-12}{(12.)}, so erkennt man, \NFolio{K52}{95}daß derselbe den Logarithmus einer complexen Zahl in \(z\) darstellt. Man hat daher:
\[\EqKey{or-eq-1387-19}l\left(\frac{f(w)}{C}\right)\equiv(c_1\varrho+c_2\varrho^2+\ldots+c_{\lambda-2}\varrho^{\lambda-2})W+l\left(\frac{F(z)}{F(\alpha)}\right), \mo{\lambda}, \tag{19.}\]
als nothwendige Bedingung dafür, daß die Zahl \(f(w)\) eine\Sic{680} Gleichung von der Form
\[L(\alpha)f(w\alpha)=M(z)f(w)\]
genüge, in welcher \(NM(z)\) und \(L(\alpha)\) nicht durch \(\varrho\) theilbar sind. Daß diese Bedingung auch eine hinreichende ist, folgt daraus, daß wenn \(w\) in \(w\alpha\) verwandelt wird, also \(v\) in \(v+\varrho(1-v)\), und von der so veränderten Congruenz \Go{or-eq-1387-19}{(19.)} die unveränderte abgezogen wird, der Logarithmus von \(\frac{f(w\alpha)}{f(w)}\) in der That congruent dem Logarithmus einer complexen Zahl in \(z\) gefunden wird. Von dem mit \(W\) bezeichneten Ausdrucke bemerke ich noch, daß derselbe, wenn \(v=1-w\) gesetzt wird, und man nach Potenzen von \(w\) ordnet, in einen Ausdruck derselben Form übergeht, oder daß
\[W\equiv\frac{w}{1}+\frac{w^2}{2}+\frac{w^3}{3}+\ldots+\frac{w^{\lambda-1}}{\lambda-1}, \mo{\lambda}. \tag{20.}\]

Vergleicht man den Ausdruck \Go{or-eq-1387-19}{(19.)} des Logarithmus einer der Gleichung \Go{or-eq-1377-1}{(1.)} genügenden Zahl \(f(w)\) mit dem Ausdrucke \Go{or-eq-1387-12}{(12.)} des Logarithmus einer complexen Zahl in \(z\), so erkennt man sogleich, daß, wenn \(f(w)\) eine complexe Zahl in \(z\) sein soll, nothwendig die \(\lambda-2\) Zahlen \(c_1\), \(c_2\), \(\ldots\) \(c_{\lambda-2}\) alle congruent Null sein müssen, \(\mo{\lambda}\); denn die Glieder \(c_1\varrho v\), \(c_2\varrho^2v\), \(\ldots\) \(c_{\lambda-2}\varrho^{\lambda-2}v\), welche im Logarithmus von \(f(w)\) enthalten sind, kommen in dem Logarithmus einer complexen Zahl in \(z\) nicht vor. Umgekehrt, wenn \(c_1\), \(c_2\) \(\ldots\) \(c_{\lambda-2}\) alle congruent Null sind, \(\mo{\lambda}\), so ist der Logarithmus von \(f(w)\) derselbe, als der Logarithmus einer complexen Zahl in \(z\), und darum \(f(w)\equiv AF(z), \mo{\lambda}\), oder \(f(w)=AF(z)+\lambda G(w)\), also weil \(\lambda G(w)\) eine complexe Zahl in \(z\) ist, ist \(f(w)\) nothwendig eine complexe Zahl in \(z\).

Wenn nun zwei Zahlen \(f(w)\) und \(f'(w)\), welche beide den Bedingungen der Aufgabe genügen, in ihren Logarithmen dieselben Werthe der Zahlen \(c_1\), \(c_2\) \(\ldots\) \(c_{\lambda-2}\) haben, nach dem Modul \(\lambda\), so giebt die Differenz ihrer Logarithmen, also der Logarithmus ihres Quotienten, den Logarithmus einer complexen Zahl in \(z\), und man hat:
\NFolio{K52}{96}\[l\left(\frac{C'f'(w)}{Cf(w)}\Sic{681}\right)\equiv l\left(\frac{F(z)}{M}\right), \mo{\lambda}. \tag{21.}\]
Hieraus folgt, wie oben gezeigt worden, daß die eine complexe Zahl der anderen, multiplicirt mit einer complexen Zahl in \(\alpha\), congruent sein muß, also:
\[\frac{f'(w)}{f(w)}\equiv\frac{AF(z)}{M}, \mo{\lambda}. \tag{22.}\]
Macht man nun aus dieser Congruenz eine Gleichung, indem man das \(\lambda\)fache einer complexen Zahl in \(w\) hinzufügt, welches ebenfalls eine complexe Zahl in \(z\) ist, so erhält man:
\[\EqKey{or-eq-1389-23}f'(w)=\frac{f(w)F'(z)}{M'}, \tag{23.}\]
wo \(F'(z)\) eine ganze complexe Zahl in \(z\), \(M'\) eine ganze complexe Zahl in \(\alpha\) ist, welche den Faktor \(\varrho\) nicht enthält. Die eine dieser beiden Zahlen \(f(w)\) und \(f'(w)\) entsteht also aus der anderen durch Multiplikation mit einer gebrochenen complexen Zahl in \(z\), deren Nenner kein \(\varrho\) enthält. Umgekehrt, wenn \(f(w)\) und \(f'(w)\) in dieser durch die Gleichung \Go{or-eq-1389-23}{(23.)} ausgedrückten Beziehung zu einander stehen, so hat man
\[l\left(\frac{f'(w)}{C'}\right)-l\left(\frac{f(w)}{C}\right)\equiv\frac{lF'(z)}{M'}, \mo{\lambda}, \tag{24.}\]
woraus folgt, daß die Logarithmen von \(f(w)\) und von \(f'(w)\) dieselben Werthe der Zahlen \(c_1\), \(c_2\), \(\ldots\) \(c_{\lambda-1}\Sic{682}\) haben müssen, nach dem Modul \(\lambda\).

Es kann nun eine jede der \(\lambda-2\) Zahlen \(c_1\), \(c_2\), \(\ldots\) \(c_{\lambda-2}\) die \(\lambda\) verschiedenen Werthe \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\) erhalten, die Anzahl aller verschiedenen Werthverbindungen dieser Zahlen\Sic{683}, und nur diese, geben aber solche der Aufgabe genügende Zahlen \(f(w)\), welche sich nicht durch Multiplikation mit complexen Zahlen in \(z\) eine aus der andern erzeugen lassen. Dieses Resultat giebt folgenden Satz:

\Sp{Es giebt genau \(\lambda^{\lambda-2}\) ursprüngliche complexe Zahlen \(f(w)\), welche der Bedingung genügen, daß \(\frac{f(w\alpha)}{f(w)}\) einer gebrochenen complexen Zahl in \(z\) gleich sei, deren Nenner \(\varrho\) nicht enthält, welche in der Art von einander unabhängig sind, daß keine aus einer anderen durch Multiplikation mit einer gebrochenen complexen Zahl in \(z\), deren Nenner \(\varrho\) nicht enthält, erzeugt werden kann.}

\NFolio{K52}{97}\Head{\SecMark{28-s11}{§ 11. Anzahl der wesentlich verschiedenen Ambigen}§. 11.\NL Anzahl der wesentlich verschiedenen Ambigen.}
Aus den Zahlen \(f(w)\), welche der im vorigen Paragraphen gestellten und gelösten Aufgabe genügen, sollen nun die Ambigen selbst, als wirkliche complexe Zahlen in \(u\), \(u_1\), \(u_2\) \(\ldots\) hergeleitet werden.

Es sei
\[f(w)=C+\varrho C_1w+\varrho C_2w^2+\ldots+\varrho C_{\lambda-1}w^{\lambda-1} \tag{1.}\]
irgend eine der \(\lambda^{\lambda-2}\) complexen Zahlen, welche als ursprüngliche Lösungen der Aufgabe bezeichnet worden sind, so ist \(f(w)+\lambda g(w)\) ebenfalls eine der Aufgabe genügende Zahl, aber eine solche, welche aus der ursprünglichen \(f(w)\) durch Multiplikation mit einer wirklichen complexen Zahl in \(z\) entsteht, und man hat:
\[f(w)+\lambda g(w)=C+\lambda B+(\varrho C_1+\lambda B_1)w+(\varrho C_2+\lambda B_2)w^2+\ldots \tag{2.}\]
In dieser complexen Zahl kann und soll nun über die Zahlen \(B\), \(B_1\), \(B_2\), \(\ldots\) \(B_{\lambda-1}\) so verfügt werden, daß die \(n\) ersten Glieder durch \(u^{\lambda}\), d. h. durch \(f(\alpha)^{m}\) theilbar werden, das \(n+1\)te Glied aber nicht durch \(f(\alpha)\) theilbar, ferner daß die ersten \(n_1\) Glieder durch \(u_1^{\lambda}\), d. i. durch \(f_1(\alpha)^{m_1}\) theilbar werden, das \(n_1+1\)te Glied aber nicht durch \(f_1(\alpha)\) theilbar; ferner daß die \(n_2\) ersten Glieder durch \(u_2^{\lambda}\), d. i. \(f_2(\alpha)^{m_2}\) theilbar werden, das \(n_2+1\)te Glied aber nicht durch \(f_2(\alpha)\) theilbar u. s. f. Setzt man alsdann für \(w\) seinen Werth \(w=uu_1u_2\ldots\), so kann man die Faktoren \(u^{n}\), \(u_1^{n_1}\), \(u_2^{n_2}\) \(\ldots\) heraus heben, und erhält so:
\[f(w)+\lambda g(w)=u^{n}u_1^{n_1}u_2^{n_2}\ldots f(u,u_1,u_2,\ldots). \tag{3.}\]
Es ist nun, wie im \Go{or-28-s9}{§. 9}. gezeigt worden, \(f(u,\penalty300 u_1,\penalty300 u_2,\penalty300 \ldots)\) eine complexe Zahl in \(u\), \(u_1\), \(u_2\) \(\ldots\), deren Norm keinen Faktor der Determinante \(D(\alpha)\) enthält, und auch nicht durch \(\varrho\) theilbar ist, welche also eine Ambige selbst darstellt, nämlich die in \(f(w)+\lambda g(w)\) enthaltene Ambige, und welche einer Gleichung von der Form
\[\EqKey{or-eq-1394-4}L(\alpha)f(u\alpha,u_1,u_2\ldots)=M(z)f(u,u_1,u_2\ldots) \tag{4.}\]
genügt, in der \(L(\alpha)\) und \(NM(z)\) keinen Faktor der Determinante und kein \(\varrho\) enthalten.

\NFolio{K52}{98}Wenn nun die Anzahl der in der Determinante \(D(\alpha)\) enthaltenen verschiedenen Primfaktoren \(f(\alpha)\), \(f_1(\alpha)\) u. s. w. gleich \(r\) ist, so hat man \(r\) Zahlen \(n\), \(n_1\), \(n_2\), \(\ldots\) \(n_{r-1}\), denen man einzeln alle Werthe \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\) geben kann, welche also \(\lambda^{r}\) verschiedene Werthverbindungen zulassen. Man erhält also aus jeder der \(\lambda^{\lambda-2}\) ursprünglichen Zahlen \(f(w)\) genau \(\lambda^{r}\) complexe Zahlen \(f(u,u_1,u_2\ldots)\), welche eben so viele Ambigen darstellen. Die Anzahl aller Ambigen, welche auf diese Weise erhalten werden, ist also gleich \(\lambda^{\lambda-2+r}\), welche in so fern ebenfalls als ursprünglich angesehen werden können, als keine derselben aus einer andern durch Multiplikation mit einer wirklichen complexen Zahl in \(z\) erzeugt werden kann. Alle anderen Ambigen aber können aus diesen \(\lambda^{\lambda-2+r}\) durch Multiplikation mit wirklichen complexen Zahlen in \(z\) erzeugt werden.

Aus den gefundenen Ambigen sollen nun die nichtäquivalenten ambigen Klassen ermittelt werden. Aus der Definition der Äquivalenz, nach welcher zwei ideale complexe Zahlen in \(z\) äquivalent sind, wenn sie durch Zusammensetzung mit einer und derselben dritten idealen Zahl zu wirklichen complexen Zahlen in \(z\) werden, folgt zunächst, daß alle Ambigen, welche aus einer einzigen \(f(u,\penalty300 u_1,\penalty300 u_2,\penalty300 \ldots)\) entstehen, indem diese mit wirklichen complexen Zahlen in \(z\) zusammengesetzt wird, nothwendig äquivalent sind; denn wenn \(F(u,u_1,u_2\ldots)\) ein in der Theorie der complexen Zahlen in \(z\) idealer Multiplikator ist, welcher mit \(f(u,u_1,u_2\ldots)\) zusammengesetzt, eine wirkliche complexe Zahl in \(z\) ergiebt, so ergiebt derselbe auch in seiner Zusammensetzung mit \(f(u,u_1,u_2\ldots)G(z)\) eine wirkliche complexe Zahl in \(z\), wenn \(G(z)\) wirklich ist. Die nichtäquivalenten Klassen der Ambigen sind aus diesem Grunde nur unter den \(\lambda^{\lambda-2+r}\) aufzusuchen, welche sich nicht durch Multiplikation mit wirklichen complexen Zahlen in \(z\) aus einander erzeugen lassen.

Wenn nun \(f(u,u_1,u_2\ldots)\), als wirkliche complexe Zahl in der Theorie der aus den Wurzeln \(u\), \(u_1\), \(u_2\) gebildeten complexen Zahlen, eine ideale Zahl in der Theorie der complexen Zahlen in \(z\) darstellt, und \(E(u,u_1,u_2\ldots)\) bezeichnet eine Einheit in \(u\), \(u_1\), \(u_2\) \(\ldots\), d. h. eine wirkliche complexe Zahl dieser Theorie, deren Norm eine Einheit in \(\alpha\) ist, so muß nothwendig \(E(u,\penalty300 u_1,\penalty300 u_2\ldots)f(u,\penalty300 u_1,\penalty300 u_2\ldots)\) vollständig dieselbe ideale Zahl in \(z\) darstellen, als \(f(u,u_1,u_2\ldots)\), weil eine ideale Zahl in Beziehung auf Einheiten, mit denen sie behaftet sein kann, vollständig unbestimmt ist. Zugleich \NFolio{K52}{99}ist klar, daß \(E(u,\penalty300 u_1,\penalty300 u_2\ldots)f(u,\penalty300 u_1,\penalty300 u_2\ldots)\) alle Darstellungen einer und derselben idealen Zahl als wirkliche complexe Zahl in \(u\), \(u_1\), \(u_2\) \(\ldots\) erschöpft, weil die durch ihre idealen Primfaktoren definirten, wirklichen complexen Zahlen sich lediglich durch Einheiten unterscheiden können. Wenn es sich aber, wie in dem vorliegenden Falle nur um solche Zahlen \(f(u,u_1,u_2\ldots)\) handelt, die einer Gleichung von der Form \Go{or-eq-1394-4}{(4.)} genügen, so muß die Einheit \(E(u,u_1,u_2\ldots)\), mit welcher \(f(u,u_1,u_2\ldots)\) behaftet genommen werden kann, selbst einer Gleichung von derselben Form genügen. Diese Bedingung läßt sich so ausdrücken: der Quotient zweier conjugirten Einheiten \(E(u\alpha,u_1,u_2\ldots)\) und \(E(u,u_1,u_2\ldots)\) muß einer wirklichen complexen Zahl in \(z\) gleich sein, der Quotient zweier Einheiten aber ist selbst wieder eine Einheit, es muß also
\[\frac{E(u\alpha,u_1,u_2\ldots)}{E(u,u_1,u_2\ldots)}=E(z) \tag{5.}\]
sein, wo \(E(z)\) eine ganze Einheit in \(z\) ist. Eine Einheit \(E(u,u_1,u_2\ldots)\), welche dieser Bedingung genügt, soll in dem Folgenden eine \Sp{ambige Einheit} genannt werden.

Die Untersuchung, ob unter den \(\lambda^{\lambda-2+r}\) Ambigen der Form \(f(u,u_1,u_2\ldots)\) noch äquivalente vorhanden sind, und die Zurückführung derselben auf das System der nichtäquivalenten wird nun in folgender Weise geleistet. Es seien \(f(u,u_1,u_2\ldots)\) und \(f'(u,u_1,u_2\ldots)\) zwei beliebige dieser \(\lambda^{\lambda-2+r}\) Ambigen, so ist
\[\frac{Nf(u,u_1,u_2\ldots)}{f(u,u_1,u_2\ldots)}=F(u,u_1,u_2\ldots) \tag{6.}\]
eine ganze complexe Zahl in \(u\), \(u_1\), \(u_2\) \(\ldots\), welche mit \(f(u,u_1,u_2\ldots)\) multiplicirt ein in der Theorie der complexen Zahlen in \(z\) wirkliches Produkt giebt. Wenn nun \(f(u,u_1,u_2\ldots)\) mit \(f'(u,u_1,u_2\ldots)\) äquivalent sein soll, so muß dieselbe Zahl \(F(u,u_1,u_2\ldots)\) auch mit der andern zusammengesetzt eine \Sp{wirkliche} complexe Zahl in \(z\) ergeben. Weil aber die Zahl \(f'(u,u_1,u_2\ldots)\), in so fern sie eine ideale Zahl in \(z\) darstellt, und in so fern sie einer Gleichung von der Form \Go{or-eq-1394-4}{(4.)} genügen soll, mit einer beliebigen ambigen Einheit \(E(u,u_1,u_2\ldots)\) multiplicirt genommen werden kann, so hat man
\[F(u,u_1,u_2\ldots)E(u,u_1,u_2\ldots)f'(u,u_1,u_2\ldots)=G(z) \tag{7.}\]
gleich einer ganzen complexen Zahl in \(z\). Multiplicirt man diese Gleichung \NFolio{K52}{100}mit \(f(u, u_1, u_2 \ldots)\) und dividirt durch \(G(z)\), so kann man diese Bedingung auch so aussprechen:

(I.) \Sp{Alle Ambigen von der Form \(f(u, u_1, u_2 \ldots)\), welche aus einer derselben entstehen, indem diese mit einer ambigen Einheit und mit einer wirklichen complexen Zahl in \(z\) multiplicirt wird, (welche letztere gebrochen sein kann, aber so, daß sie in der Norm ihres Nenners weder \(\varrho\) noch die Faktoren von \(D(\alpha)\) enthält), sind mit dieser Ambigen äquivalent, und umgekehrt: alle Ambigen, welche mit einer derselben äquivalent sind, lassen sich auf die angegebene Weise aus dieser einen ableiten.}

Es seien jetzt \(E(u, u_1, u_2 \ldots)\) und \(E_1(u, u_1, u_2 \ldots)\) zwei verschiedene ambige Einheiten, von der Art, daß die eine aus der anderen nicht durch Multiplikation mit einer Einheit \(E(z)\) entstehen kann; es sei ferner \(f(u, u_1, u_2 \ldots)\) eine Ambige, so sind
\[E(u, u_1, u_2 \ldots) f(u, u_1, u_2 \ldots)\text{ und }E_1(u, u_1, u_2 \ldots) f(u, u_1, u_2 \ldots)\]
zwei Ambigen, welche durch Multiplikation mit einer complexen Zahl in \(z\) nicht aufeinander zurückgeführt werden können, welche also dem Systeme der oben als ursprünglich bezeichneten \(\lambda^{\lambda-2+r}\) Ambigen angehören, und dabei äquivalent sind. Es folgt hieraus, daß eine jede Ambige in diesem Systeme der ursprünglichen Ambigen genau so viele äquivalente hat, als es ambige Einheiten giebt, die durch Multiplikation mit Einheiten in \(z\) auf einander nicht zurückgeführt werden können. Also wenn die Anzahl der in diesem Sinne von einander unabhängigen ambigen Einheiten mit \(E\) bezeichnet wird, so sind genau je \(E\) dieser \(\lambda^{\lambda-2+r}\) Ambigen äquivalent, und die Anzahl aller nicht äquivalenten Ambigen ist darum gleich dem \(E\)ten Theile von \(\lambda^{\lambda-2+r}\). Es folgt hieraus, daß \(E\) eine Potenz von \(\lambda\) sein muß, und daß \(E=\lambda^{\varepsilon}\) gesetzt werden kann. Das gefundene Resultat giebt folgenden Satz:

\LineKey{or-eq-1401-II}(II.) \Sp{Wenn die Anzahl der ambigen Einheiten, welche durch Multiplikation mit Einheiten in \(z\) sich nicht auf einander zurückführen lassen, gleich \(\lambda^{\varepsilon}\) ist, und die Anzahl der in der Determinante \(D(\alpha)\) enthaltenen verschiedenen Primfaktoren gleich \(r\), so ist die Anzahl aller nicht äquivalenten Klassen der Ambigen gleich \(\lambda^{\lambda-2+r-\varepsilon}\).}

\NFolio{K52}{101}\Head{\SecMark{28-s12}{§ 12. Die complexen Einheiten in w und in z}§. 12.\NL Die complexen Einheiten in \(w\) und in \(z\).}
Zur vollständigen Bestimmung der Anzahl aller nichtäquivalenten, ambigen Klassen in der Theorie der complexen Zahlen in \(z\), ist jetzt nur noch erforderlich, die Anzahl \(E=\lambda^{\varepsilon}\) der von einander unabhängigen ambigen Einheiten zu finden. Hierbei mache ich von den Resultaten Gebrauch, welche Hr. \Name{Dirichlet} in seinen Untersuchungen über die, in der Theorie der allgemeinen, zerlegbaren Formen vorkommenden Einheiten gefunden, und im März 1846 der Königlichen Akademie mitgetheilt hat, m. s. den Monatsbericht.

Wenn eine irreduktible Gleichung des \(2\nu\)ten Grades, mit nichtcomplexen, ganzzahligen Coefficienten zu Grunde gelegt wird, deren Wurzeln alle imaginär sind, so giebt es nach \Name{Dirichlet} in der Theorie der complexen Zahlen, welche rationale Funktionen einer Wurzel der gegebenen Gleichung, mit ganzzahligen Coefficienten sind, genau \(\nu-1\) complexe Einheiten, welche ein vollständiges, unabhängiges System von Einheiten dieser Theorie bilden. Ein System von Einheiten wird ein unabhängiges genannt, wenn ein Produkt von Potenzen dieser Einheiten nicht gleich Eins sein kann, ohne daß die Exponenten der Potenzen alle einzeln gleich Null sind, und ein solches System von unabhängigen Einheiten ist zugleich ein vollständiges, wenn demselben keine Einheit weiter hinzugefügt werden kann, ohne daß die Eigenschaft der Unabhängkeit\Sic{684} des Systems dadurch verloren geht. Ein unabhängiges und vollständiges System hat die Eigenschaft, daß alle complexen Einheiten dieser Theorie als Produkte von Potenzen der unabhängigen Einheiten sich darstellen lassen, wenn noch gewisse einfache Einheiten, welche nur Einheitswurzeln sind, als Faktoren hinzugenommen werden. Die Exponenten derjenigen Potenzen der unabhängigen Einheiten, durch deren Produkte alle Einheiten dargestellt werden können, haben niemals andere als \Sp{rationale} Zahlenwerthe. Ein unabhängiges und vollständiges System, durch welches alle Einheiten sich so darstellen lassen, daß die Exponenten der Potenzen nur \Sp{ganze} Zahlen sind, heißt ein System von Fundamentaleinheiten.

\NFolio{K52}{102}Um nun diese allgemeinen Resultate auf die Untersuchung der Einheiten in \(w\) und in \(z\) anzuwenden, welche außer den irrationalen Größen \(w\) oder \(z\) auch noch die Wurzel \(\alpha\) enthalten, muß man eine irreduktible Gleichung mit nichtcomplexen, ganzzahligen Coefficienten aufstellen, von der Art, daß durch eine Wurzel derselben, so wohl \(\alpha\), als auch \(w\), und demgemäß auch \(z\), sich rational darstellen lasse. Ich wähle hierzu diejenige Gleichung, deren Wurzel \(y=\alpha+w\) ist. Diese giebt zunächst
\[(y-\alpha)^{\lambda}-D(\alpha)=0, \tag{1.}\]
und demgemäß, wenn für \(\alpha\) seine \(\lambda-1\) Werthe \(\alpha\), \(\alpha^2\), \(\ldots\) \(\alpha^{\lambda-1}\) gesetzt werden, und das Produkt gebildet wird:
\[\EqKey{or-eq-1405-2}((y-\alpha)^{\lambda}-D(\alpha)) ((y-\alpha^2)^{\lambda}-D(\alpha^2)) \ldots ((y-\alpha^{\lambda-1})^{\lambda}-D(\alpha^{\lambda-1}))=0, \tag{2.}\]
welche Gleichung vom Grade \(\lambda(\lambda-1)\), vollständig entwickelt, nichtcomplexe ganze Zahlen zu Coefficienten hat. Daß diese Gleichung irreduktibel ist, folgt daraus, daß die \(\lambda-1\) Faktoren, aus denen sie zusammengesetzt ist, einzeln in dem Sinne irreduktibel sind, daß sie nicht in Faktoren niederer Grade, deren Coefficienten rational in \(\alpha\) wären, sich zerlegen lassen, wenn nämlich die Determinante \(D(\alpha)\), wie überall vorausgesetzt wird, nicht eine vollständige \(\lambda\)te Potenz ist. Ein jeder Faktor der Gleichung \Go{or-eq-1405-2}{(2.)}, welcher nichtcomplexe rationale Zahlen als Coefficienten hätte, müsste darum nur ein Produkt einer Anzahl jener \(\lambda-1\) Faktoren des \(\lambda\)ten Grades sein. Entwickelt man aber ein solches Produkt nach Potenzen von \(y\), so erkennt man schon aus der Betrachtung des Coefficienten des zweiten Gliedes, daß dasselbe nicht anders rationale Coefficienten haben kann, als wenn es alle diese \(\lambda-1\) Faktoren der Gleichung \Go{or-eq-1405-2}{(2.)} umfasst.

Um nun \(\alpha\) als rationale Funktion von \(y\) zu bestimmen, hat man nur die gemeinsame Wurzel \(\alpha\) der beiden Gleichungen
\[(y-\alpha)^{\lambda}-D(\alpha)=0\text{ und }1+\alpha+\alpha^2+\ldots+\alpha^{\lambda-1}=0\]
zu suchen. Diese Gleichungen haben nämlich nur die eine gemeinschaftliche Wurzel \(\alpha\); denn hätten sie außerdem auch eine andere Wurzel \(\alpha^{k}\) mit einander gemein, so müsste die Wurzel \(y=\alpha+w\) der Wurzel \(y=\alpha^{k}+\sqrt[\lambda]{D(\alpha^{k})}\) gleich sein, und die Gleichung \Go{or-eq-1405-2}{(2.)} wäre nicht irreduktibel. Da also \(\alpha\) eine rationale Funktion von \(y\) ist, so kann man demselben die Form
\NFolio{K52}{103}\[\alpha=\frac{f(y)}{\delta}\]
geben, wo \(\delta\) ein von der Determinante \(D(\alpha)\) abhängiger, nichtcomplexer ganzzahliger Nenner ist, nnd\Sic{685} \(f(y)\) eine ganze, rationale Funktion von \(y\) des Grades \(\lambda(\lambda-1)-1\), mit ganzzahligen Coefficienten. Es ist alsdann \(w=y-\alpha\) eine rationale Funktion derselben Art, mit demselben Nenner \(\delta\), und da demnach auch die Potenzen \(\alpha\), \(\alpha^2\), \(\alpha^3\), \(\ldots\) \(\alpha^{\lambda-1}\), so wie die Potenzen \(w\), \(w^2\), \(w^3\), \(\ldots\) \(w^{\lambda-1}\) sich als rationale Funktionen von \(y\) ausdrücken lassen, deren Nenner nur Potenzen von \(\delta\) sind, so folgt, daß jede ganze und ganzzahlige Funktion von \(\alpha\) und \(w\), d. i. jede complexe Zahl in \(w\) sich als gebrochene rationale Funktion von \(y\) darstellen läßt, deren Nenner eine bestimmte, nur von der Determinante \(D(\alpha)\) abhängige, ganze nichtcomplexe Zahl \(\Delta\) ist, daß also
\[\Delta F(w, \alpha)=F(y) \tag{3.}\]
ist, wo \(F(y)\), als ganze und ganzzahlige rationale Funktion von \(y\), auch complexe Zahl in \(y\) genannt werden kann. Das \(\Delta\)fache einer jeden ganzen complexen Zahl in \(w\) läßt sich also als ganze complexe Zahl in \(y\) darstellen.

Eine ganze complexe Zahl in \(w\) enthält im Ganzen \(\lambda(\lambda-1)\) Coefficienten, welche nichtcomplexe ganze Zahlen sind, wenn man alle ihre Glieder, welche verschiedene Potenzen von \(\alpha\) und \(w\) enthalten, besonders betrachtet. In Beziehung auf einen gegebenen Modul \(\Delta\) kann jeder dieser \(\lambda(\lambda-1)\) Coefficienten die \(\Delta\) verschiedenen Reste \(0\), \(1\), \(2\), \(\ldots\) \(\Delta-1\) geben, es giebt daher nach dem Modul \(\Delta\) nicht mehr als \(\Delta^{\lambda(\lambda-1)}\) incongruente complexe Zahlen in \(w\). Erhebt man nun eine complexe Einheit in \(w\): \(E(w)\) zu Potenzen, so müssen in der Reihe
\[1, E(w), E(w)^2, E(w)^3, E(w)^4 \ldots\]
wenn dieselbe so weit fortgesetzt wird, daß sie mehr als \(\Delta^{\lambda(\lambda-1)}\) Glieder enthält, nothwendig nach dem Modul \(\Delta\) congruente Glieder vorkommen, man hat also
\[E(w)^{m}\equiv E(w)^{n}, \mo{\Delta},\]
wo \(m\) und \(n\) verschiedene Zahlen sind und nicht größer als \(\Delta^{\lambda(\lambda-1)}\). Es hat nun \(E(w)\), als Einheit, keinen gemeinschaftlichen Faktor mit dem Modul \(\Delta\), man kann also, wenn \(n<m\) ist, diese Congruenz durch \(E(w)^{n}\) dividiren, und erhält so
\NFolio{K52}{104}\[E(w)^{m-n}\equiv 1, \mo{\Delta},\]
oder als Gleichung geschrieben:
\[E(w)^{m-n}=1+\Delta F(w), \tag{4.}\]
und weil \(\Delta F(w)\), wie oben gezeigt worden, eine ganze complexe Zahl in \(y\) ist, so erkennt man hieraus, daß eine bestimmte Potenz einer jeden complexen Einheit in \(w\) sich als ganze complexe Einheit in \(y\) darstellen läßt.

Aus der Definition eines vollständigen Systems von Einheiten geht hervor, daß dasselbe diese beiden Eigenschaften behält, wenn man die einzelnen Einheiten, aus welchen es besteht, zu irgend welchen ganzen Potenzen erhebt; wenn man daher die Einheiten eines vollständigen, unabhängigen Systems in \(w\) zu denjenigen Potenzen erhebt, welche diese zu ganzen complexen Einheiten in \(y\) machen, so muß man ein unabhängiges und vollständiges System von Einheiten in \(y\) erhalten, und weil die Anzahl der Einheiten aus welchen dieses besteht, nach dem \Name{Dirichlet}schen Satze gleich \(\frac{\lambda(\lambda-1)}{2}-1\) ist, so muß ein vollständiges, unabhängiges System von Einheiten in \(w\) nothwendig genau eben so viele Einheiten enthalten. Weil ferner die \(\lambda\)te Potenz einer jeden complexen Zahl in \(w\) eine complexe Zahl in \(z\), also auch die \(\lambda\)te Potenz einer jeden Einheit in \(w\) eine Einheit in \(z\) ist, so folgt, daß auch ein vollständiges unabhängiges System von Einheiten in \(z\) genau \(\frac{\lambda(\lambda-1)}{2}-1\) Einheiten enthalten muß.

Die complexen Einheiten der niederen Theorie in \(\alpha\) sind unter den Einheiten der höheren Theorie in \(w\) oder in \(z\) als besondere mit enthalten, die unabhängigen Einheiten dieser niederen Theorie können also auch mit als unabhängige Einheiten der höheren Theorie benutzt werden. Setzt man nun, wie im \Go{or-28-s6}{§. 6}. der Kürze halben \(\mu=\frac{\lambda-1}{2}\), \(\nu=\frac{\lambda(\lambda-1)}{2}\), so hat man \(\mu-1\) unabhängige Einheiten in \(\alpha\), und da die Anzahl aller unabhängigen Einheiten in \(w\) oder in \(z\) gleich \(\nu-1\) ist, so hat man zu diesen \(\mu-1\) Einheiten in \(\alpha\) noch \(\nu-\mu\) Einheiten in \(w\) oder in \(z\) hinzuzunehmen, damit das System vollständig werde. Diese \(\nu-\mu\) Einheiten der höheren Theorie kann man immer so wählen, daß ihre Normen, welche nicht\Sic{686} complexe Einheiten in \(\alpha\) sind, gleich Eins selbst werden. Wenn nämlich eine Einheit \(E(w)\) diese Bedingung nicht erfüllt, sondern die Norm \(\varepsilon(\alpha)\) hat, so nehme man anstatt derselben ihre \(\lambda\)te Potenz, dividirt durch \(\varepsilon(\alpha)\), wobei weder die Vollständigkeit noch die Unabhängigkeit des Systems beeinträchtigt wird, \NFolio{K52}{105}die an die Stelle von \(E(w)\) tretende Einheit aber die verlangte Eigenschaft hat; wenn es sich um eine Einheit \(E(z)\) handelt, so ist deren Norm schon von selbst eine \(\lambda\)te Potenz, gleich \(\varepsilon(\alpha)^{\lambda}\), man hat sie daher nur durch \(\varepsilon(\alpha)\) zu dividiren. Also:

(I.) \Sp{Es giebt genau \(\nu-\mu=\frac{(\lambda-1)(\lambda-1)}{2}\) unabhängige complexe Einheiten in \(w\) oder in \(z\), deren Normen gleich Eins sind.}

Um die nun folgenden Sätze leichter beweisen und anschaulicher darstellen zu können, mache ich von einer eigenthümlichen Art der Bezeichnung Gebrauch, welche Hr. \Name{Kronecker} in seiner Dissertation \emph{de unitatibus complexis.} Berol. 1845. zuerst eingeführt hat, und welche in allen Fällen, wo man es mit Produkten von Potenzen conjugirter Einheiten zu thun hat, höchst vortheilhaft ist. Ich bezeichne, wie dieß Hr. \Name{Kronecker} in einer ähnlichen Untersuchung gethan hat, ein Produkt von der Form
\[E(w)^{a} E(w\alpha)^{a_1} E(w\alpha^2)^{a_2} \ldots E(w\alpha^{\lambda-1})^{a_{\lambda-1}},\]
gleichsam als Potenz mit einem complexen Exponenten durch
\[E(w)^{a+a_1\alpha+a_2\alpha^2+\ldots+a_{\lambda-1}\alpha^{\lambda-1}}\]
oder noch kürzer, wenn der Exponent als complexe Zahl in \(\alpha\) mit \(a(\alpha)\) bezeichnet wird:
\[E(w)^{a} E(w\alpha)^{a_1} E(w\alpha^2)^{a_2} \ldots E(w\alpha^{\lambda-1})^{a_{\lambda-1}}=E(w)^{a(\alpha)}. \tag{5.}\]
Ebenso, wenn es sich um complexe Einheiten in \(z\) handelt, hat man
\[E(z)^{a} E(z_1)^{a_1} E(z_2)^{a_2} \ldots E(z_{\lambda-1})^{a_{\lambda-1}}=E(z)^{a(\alpha)}. \tag{6.}\]
Wenn den Potenzen der Einheiten mit complexen Exponenten dieser bestimmte Sinn gegeben wird, so kann man den complexen Exponenten \(a(\alpha)\) mit Hülfe der Gleichung \(1+\alpha+\alpha^2+\ldots+\alpha^{\lambda-1}=0\) beliebig verändern, ohne daß dieses Zeichen seinen Werth ändert, denn es ist
\[E(w)^{1+\alpha+\alpha^2+\ldots+\alpha^{\lambda-1}}=E(w) E(w\alpha) E(w\alpha^2) \ldots E(w\alpha^{\lambda-1})=1. \tag{7.}\]
Ferner findet für diese Potenzen mit complexen Exponenten genau dieselbe Regel der Multiplikation Statt, als für gewöhnliche Potenzen, denn man hat:
\[E(w)^{a(\alpha)} E(w)^{b(\alpha)}=E(w)^{a(\alpha)+b(\alpha)}, \tag{8.}\] \NFolio{K52}{106}weil die eine, so wie die andere Seite nichts anderes darstellt, als das Produkt
\[E(w)^{a+b} E(w\alpha)^{a_1+b_1} E(w\alpha^2)^{a_2+b_2} \ldots E(w\alpha^{\lambda-1})^{a_{\lambda-1}+b_{\lambda-1}}.\]
Ebenso findet für diese Potenzen mit complexen Exponenten auch dieselbe Regel der Potenzerhebung einer Potenz Statt, wie für gewöhnliche Potenzen, denn man hat die Regel:
\[\left(E(w)^{a(\alpha)}\right)^{b(\alpha)}=E(w)^{a(\alpha) b(\alpha)}, \tag{9.}\]
von deren Richtigkeit man sich sogleich überzeugen kann, wenn man auf beiden Seiten dieser Gleichung die Potenzen der Einheit mit complexen Exponenten als Produkte von Potenzen der conjugirten Einheiten darstellt.

Mit Hülfe solcher Potenzen von Einheiten mit complexen Exponenten will ich nun zeigen, wie ein vollständiges System der \(\nu-\mu\) unabhängigen Einheiten in \(w\) oder in \(z\), deren Normen gleich Eins sind, durch \(\mu\) verschiedene Einheiten dieser Art, mit ihren conjugirten dargestellt werden kann.

Wenn \(E(w)\) irgend eine Einheit ist, deren Norm gleich Eins ist, so zeige ich zunächst, daß die \(\lambda-1\) conjugirten Einheiten
\[E(w), E(w\alpha), E(w\alpha^2), \ldots E(w\alpha^{\lambda-2})\]
von einander unabhängig sind, daß also die Gleichung
\[E(w)^{m} E(w\alpha)^{m_1} E(w\alpha^2)^{m_2} \ldots E(w\alpha^{\lambda-2})^{m_{\lambda-2}}=1, \tag{10.}\]
in welcher die Exponenten \(m\), \(m_1\), \(m_2\), \(\ldots\) \(m_{\lambda-2}\) rationale, oder was hier dasselbe ist, ganze Zahlen sind, nicht bestehen kann, ohne daß sie alle den Werth Null erhalten. Setzt man
\[m+m_1\alpha+m_2\alpha^2+\ldots+m_{\lambda-2}\alpha^{\lambda-2}=m(\alpha),\]
und erhebt beide Seiten der Gleichung
\[E(w)^{m(\alpha)}=1\]
zur Potenz \(M(\alpha)\), wo \(M(\alpha)\) durch die Gleichung \(M(\alpha) m(\alpha)=N m(\alpha)\) bestimmt ist, so erhält man
\[E(w)^{N m(\alpha)}=1. \tag{11.}\] \NFolio{K52}{107}Der Exponent Norm von \(m(\alpha)\), ist eine nichtcomplexe Zahl, diese Potenz ist also eine Potenz im gewöhnlichen Sinne, welche, wenn \(E(w)\) nicht eine einfache Wurzel der Einheit ist, nicht gleich Eins sein kann, ohne daß \(N m(\alpha)=0\) ist, also \(m(\alpha)=0\) und folglich \(m=0\), \(m_1=0\), \(\ldots\) \(m_{\lambda-2}=0\), wegen der Irreduktibilität der Gleichung \(1+\alpha+\alpha^2+\ldots+\alpha^{\lambda-1}=0\). Die \(\lambda-1\) conjugirten Einheiten
\[E(w), E(w\alpha), E(w\alpha^2) \ldots, E(w\alpha^{\lambda-2})\]
bilden also in der That ein unabhängiges, aber unvollständiges System. Es sei nun \(E_1(w)\) eine andere Einheit, deren Norm gleich Eins ist, welche mit dieser\Sic{687} zusammen ein unabhängiges System bilde, so behaupte ich, daß die conjugirten \(\lambda-1\) Einheiten
\[E_1(w), E_1(w\alpha), E_1(w\alpha^2) \ldots E_1(w\alpha^{\lambda-2})\]
mit den obigen zusammen ein unabhängiges System von \(2(\lambda-1)\) Einheiten bilden, daß also die Gleichung
\[E(w)^{m(\alpha)} E_1(w)^{m_1(\alpha)}=1 \tag{12.}\]
nicht bestehen kann, ohne daß die complexen Exponenten \(m(\alpha)\) und \(m_1(\alpha)\) beide gleich Null sind. Erhebt man nämlich diese Gleichung zur Potenz \(M_1(\alpha)\), wo \(M_1(\alpha)\) durch die Gleichung \(M_1(\alpha) m_1(\alpha)=N m_1(\alpha)\) bestimmt ist, so hat man
\[E(w)^{M_1(\alpha) m(\alpha)} E_1(w)^{N m_1(\alpha)}=1, \tag{13.}\]
welches, da \(N m_1(\alpha)\) eine nichtcomplexe Zahl ist, und darum \(E_1(w)^{N m_1(\alpha)}\) eine Potenz im gewöhnlichen Sinne des Wortes, der Voraussetzung widerspricht, nach welcher \(E_1(w)\) eine Einheit ist, die mit den \(\lambda-1\) zu \(E(w)\) conjugirten ein unabhängiges System bildet. Wenn nun \(E_2(w)\) eine andere Einheit mit der Norm Eins ist, welche mit den bereits aufgestellten \(2(\lambda-1)\) Einheiten zusammen ein unabhängiges System bildet, so wird ganz auf dieselbe Weise bewiesen, daß auch die conjugirten \(\lambda-1\) Einheiten
\[E_2(w), E_2(w\alpha), E_2(w\alpha^2), \ldots E_2(w\alpha^{\lambda-2})\]
mit jenen \(2(\lambda-1)\) Einheiten zusammen ein unabhängiges System von \(3(\lambda-1)\) Einheiten bilden. Auf diese Weise kann man nun fortfahren, bis man ein \Sp{vollständiges} unabhängiges System von Einheiten, deren Normen gleich \NFolio{K52}{108}Eins sind, erlangt hat, welches, wie oben gezeigt worden ist, aus \(\nu-\mu\) Einheiten besteht. Da \(\nu-\mu=\frac{\lambda(\lambda-1)}{2}-\frac{\lambda-1}{2}=\mu(\lambda-1)\) ist, so folgt, daß die Anzahl der Einheiten, welche mit ihren conjugirten zusammen ein vollständiges System bilden, gleich \(\mu\) ist. Was hier von den Einheiten in \(w\) bewiesen ist, gilt nothwendig auch von den Einheiten der specielleren Theorie in \(z\), man hat also folgenden Satz:

(II.) \Sp{Es giebt genau \(\mu\) Einheiten in \(w\) oder in \(z\), welche, wenn man von einer jeden derselben \(\lambda-1\) conjugirte nimmt, ein vollständiges unabhängiges System von \(\mu(\lambda-1)\) Einheiten bilden, deren Normen gleich Eins sind.}

Wenn nun die \(\mu\) Einheiten:
\[E(w), E_1(w), E_2(w), \ldots E_{\mu-1}(w)\]
mit ihren conjugirten ein vollständiges und unabhängiges System aller derjenigen Einheiten bilden, deren Normen gleich Eins sind, so kann aus diesem Systeme stets ein anderes hergestellt werden, dessen \(\mu\) Einheiten
\[\varepsilon(w), \varepsilon_1(w), \varepsilon_2(w), \ldots \varepsilon_{\mu-1}(w)\]
so beschaffen sind, daß keine in der Form
\[\varepsilon(w)^{M} \varepsilon_1(w)^{M_1} \varepsilon_2(w)^{M_2} \ldots \varepsilon_{\mu-1}(w)^{M_{\mu-1}}\]
enthaltene Einheit eine \(\varrho\)te Potenz einer Einheit sein kann, ohne daß die ganzen complexen Exponenten \(M\), \(M_1\), \(M_2\) \(\ldots\) \(M_{\mu-1}\) alle einzeln durch \(\varrho\) theilbar sind. Ein so beschaffenes System kann ein beziehungsweise fundamentales genannt werden, nämlich fundamental in Beziehung auf den Exponenten \(\varrho\). Dasselbe wird aus dem gegebenen Systeme der Einheiten \(E(w)\), \(E_1(w)\) \(\ldots\) \(E_{\mu-1}(w)\) auf folgende Weise hergeleitet.

Durch das gegebene System der Einheiten möge sich eine \(\varrho^{k}\)te Potenz einer Einheit so darstellen lassen, daß die complexen Exponenten nicht alle durch \(\varrho\) theilbar sind, aber eine \(\varrho^{k+1}\)te Potenz einer Einheit soll nicht mehr in dieser Weise durch dieses System darstellbar sein, so hat man
\[E(w)^{A} E_1(w)^{A_1} E_2(w)^{A_2} \ldots E_{\mu-1}(w)^{A_{\mu-1}}=\varepsilon(w)^{\varrho^{k}} \tag{14.}\]
für bestimmte Werthe der complexen Exponenten \(A\), \(A_1\), \(\ldots\) \(A_{\mu-1}\), und weil wenigstens einer derselben durch \(\varrho\) nicht theilbar ist, so kann man den ersten \(A\) als einen solchen wählen. Durch die \(\mu-1\) Einheiten \(E_1(w)\), \NFolio{K52}{109}\(E_2(w)\), \(\ldots\) \(E_{\mu-1}(w)\), mit Ausschluß von \(E(w)\), lasse sich eine \(\varrho^{k_1}\)te, aber nicht eine \(\varrho^{k_1+1}\)te Potenz einer Einheit so darstellen, daß nicht alle complexen Exponenten dieser Einheiten durch \(\varrho\) theilbar sind, so hat man
\[E_1(w)^{B_1} E_2(w)^{B_2} \ldots E_{\mu-1}(w)^{B_{\mu-1}}=\varepsilon_1(w)^{\varrho^{k_1}}, \tag{15.}\]
und man kann hier ebenfalls den ersten Exponenten \(B_1\) als einen der durch \(\varrho\) nicht theilbaren nehmen. Ebenso sei durch diese Einheiten, wenn weiter die Einheit \(E_1(w)\) ausgeschlossen wird, noch eine \(\varrho^{k_2}\)te Potenz, aber nicht eine \(\varrho^{k_2+1}\)te Potenz einer Einheit darstellbar, so hat man
\[E_2(w)^{C_2} E_3(w)^{C_3} \ldots E_{\mu-1}(w)^{C_{\mu-1}}=\varepsilon_2(w)^{\varrho^{k_2}}. \tag{16.}\]
wo wieder \(C_2\) als einer der nicht durch \(\varrho\) theilbaren Exponenten genommen werden kann. So fortfahrend erhält man die \(\mu\) Einheiten \(\varepsilon(w)\), \(\varepsilon_1(w)\), \(\ldots\) \(\varepsilon_{\mu-1}(w)\), von denen nun bewiesen werden soll, daß sie ein System bilden, welches die verlangte Eigenschaft besitzt.

Gesetzt es wäre für irgend welche bestimmte ganze complexe Exponenten \(M\), \(M_1\), \(\ldots\) \(M_{\mu-1}\), die nicht alle durch \(\varrho\) theilbar sind,
\[\varepsilon(w)^{M} \varepsilon_1(w)^{M_1} \ldots \varepsilon_{\mu-1}(w)^{M_{\mu-1}}=e(w)^{\varrho}, \tag{17.}\]
und \(M_r\) der erste, nicht durch \(\varrho\) theilbare Exponent, so hätte man auch
\[\varepsilon_r(w)^{M_r} \varepsilon_{r+1}(w)^{M_{r+1}} \ldots \varepsilon_{\mu-1}(w)^{M_{\mu-1}}=e_1(w)^{\varrho}. \tag{18.}\]
Wenn nun zur \(\varrho^{k_r}\)ten Potenz erhoben wird, so kann man, weil von den Zahlen \(k\), \(k_1\), \(k_2\) \(\ldots\) keine folgende größer sein kann, als die vorhergehende, die in diesem Ausdrucke vorkommenden \(\varrho^{k_r}\)ten Potenzen der Einheiten \(\varepsilon_r(w)\), \(\varepsilon_{r+1}(w)\), \(\ldots\) \(\varepsilon_{\mu-1}(w)\) alle durch die Einheiten \(E_r(w)\), \(E_{r+1}(w)\) \(\ldots\) \(E_{\mu-1}(w)\) ausdrücken, und erhält so einen Ausdruck von folgender Form:
\[\EqKey{or-eq-1417-19}E_r(w)^{K_r} E_{r+1}(w)^{K_{r+1}} \ldots E_{\mu-1}(w)^{K_{\mu-1}}=e_1(w)^{\varrho^{k_r+1}}, \tag{19.}\]
in welchem der complexe Exponent \(K_r\) der ersten Einheit gleich dem Produkte des Exponenten \(M_r\) und des Exponenten \(H_r\) in dem Ausdrucke
\[E_r(w)^{H_r} E_{r+1}(w)^{H_{r+1}} \ldots E_{\mu-1}(w)^{H_{\mu-1}}=\varepsilon_r(w)^{\varrho^{k_r}} \tag{20.}\] \NFolio{K52}{110}ist, und weil \(M_r\) und \(H_r\) nach der Voraussetzung nicht durch \(\varrho\) theilbar sind, so ist \(K_r=M_r H_r\) ebenfalls nicht durch \(\varrho\) theilbar. Es ist aber nach der Voraussetzung unmöglich, eine \(\varrho^{k_r+1}\)te Potenz einer Einheit durch die Form \Go{or-eq-1417-19}{(19.)} auszudrücken, ohne daß alle complexen Exponenten \(K_r\), \(K_{r+1}\), \(\ldots\) \(K_{\mu-1}\) durch \(\varrho\) theilbar sind, also ist es auch unmöglich, durch die Einheiten \(\varepsilon(w)\), \(\varepsilon_1(w)\) \(\ldots\) \(\varepsilon_{\mu-1}(w)\) eine \(\varrho\)te Potenz irgend einer Einheit in dieser Weise auszudrücken. Genau dieselben Schlüsse gelten auch, wenn man anstatt der Einheiten in \(w\) die specielleren Einheiten in \(z\) zu Grunde legt, man hat also folgenden Satz:

\LineKey{or-eq-1418-III}(III.) \Sp{Es giebt für Einheiten in \(w\) (oder in \(z\)), deren Normen gleich Eins sind, ein vollständiges und unabhängiges System von \(\mu\) Einheiten mit ihren conjugirten, welches so beschaffen ist, daß ein Produkt von Potenzen dieser \(\mu\) Einheiten mit ganzen complexen Exponenten nicht eine \(\varrho\)te Potenz einer Einheit in \(w\) (oder in \(z\)) darstellen kann, ohne daß die complexen Exponenten der Potenzen aus denen dieses Produkt besteht, alle einzeln durch \(\varrho\) theilbar sind.}

Weil das System der \(\mu\) Einheiten \(\varepsilon(w)\), \(\varepsilon_1(w)\), \(\ldots\) \(\varepsilon_{\mu-1}(w)\) mit ihren conjugirten ein vollständiges unabhängiges System für alle Einheiten ist, deren Normen gleich Eins sind, so kann man durch dasselbe alle Einheiten, deren Normen gleich Eins sind, darstellen, wenn man in den Coefficienten der complexen Exponenten \(M\), \(M_1\), \(\ldots\) \(M_{\mu-1}\) der Form
\[\EqKey{or-eq-1419-21}\varepsilon(w)^{M} \varepsilon_1(w)^{M_1} \ldots \varepsilon_{\mu-1}(w)^{M_{\mu-1}} \tag{21.}\]
rationale Brüche zuläßt, oder was dasselbe ist, wenn man diese Exponenten als gebrochene complexe Zahlen in \(\alpha\) passend bestimmt. Diese gebrochenen Exponenten können nun, vermöge der in dem Satze \Go{or-eq-1418-III}{(III.)} ausgesprochenen Eigenthümlichkeit des vorliegenden Systems der unabhängigen Einheiten, in ihren Nennern niemals den Faktor \(\varrho\) enthalten, wenn gemeinschaftliche Faktoren der Zähler und Nenner nicht Statt haben, aus welchem Grunde ein solches System oben als ein in Beziehung auf \(\varrho\) fundamentales bezeichnet worden ist. Gesetzt es wäre eine ganze complexe Einheit \(e(w)\) durch die Form \Go{or-eq-1419-21}{(21.)} so darstellbar, daß irgend welche der gebrochenen complexen Exponenten \(M\), \(M_1\), \(\ldots\) \(M_{\mu-1}\) in ihren Nennern \(\varrho\) enthielten, aber nicht in ihren Zählern, und es wäre \(\varrho^{h}\) die höchste Potenz von \(\varrho\), welche \NFolio{K52}{111}in einem dieser Nenner vorkommt, so würde der kleinste gemeinschaftliche Nenner, den man allen diesen gebrochenen Exponenten geben könnte, von der Form \(\varrho^{h} N\) sein, wo \(N\) eine nicht weiter durch \(\varrho\) theilbare complexe Zahl in \(\alpha\) wäre. Wenn man also eine durch die Form \Go{or-eq-1419-21}{(21.)} ausgedrückte Einheit zur \(\varrho^{h} N\)ten Potenz erhöbe, so würde man die Potenz, welche eine \(\varrho\)te Potenz einer Einheit ist, durch dieselbe Form \Go{or-eq-1419-21}{(21.)} aber mit ganzen complexen Exponenten, welche alle nicht\Sic{688} durch \(\varrho\) theilbar sind, ausgedrückt erhalten. Da dieses nicht möglich ist, so folgt, daß die gebrochenen Exponenten \(M\), \(M_1\), \(\ldots\) \(M_{\mu-1}\) in ihren Nennern niemals den Faktor \(\varrho\) enthalten können.

Wegen dieser Eigenschaft der Exponenten \(M\), \(M_1\), \(\ldots\) \(M_{\mu-1}\) kann man von denselben die kleinsten nicht negativen, ganzen, nichtcomplexen Zahlen absondern, denen sie congruent sind nach dem Modul \(\varrho\), und erhält so:
\[M=a+\varrho M', M_1=a_1+\varrho M_1', \ldots M_{\mu-1}=a_{\mu-1}+\varrho M_{\mu-1}', \tag{22.}\]
wo die Zahlen \(a\), \(a_1\), \(\ldots\) \(a_{\mu-1}\) nur die Werthe \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\) haben können. Die Form \Go{or-eq-1419-21}{(21.)} giebt demnach folgende Form:
\[\varepsilon(w)^{a} \varepsilon_1(w)^{a_1} \ldots \varepsilon_{\mu-1}(w)^{a_{\mu-1}} \left(\varepsilon(w)^{M'} \varepsilon_1(w)^{M_1'} \ldots \varepsilon_{\mu-1}(w)^{M_{\mu-1}'}\right)^{\varrho}, \tag{23.}\]
welche ebenfalls alle Einheiten darstellt, deren Normen gleich Eins sind. Also alle Einheiten, deren Normen gleich Eins sind, entstehen aus den in der Form
\[\EqKey{or-eq-1420-24}\varepsilon(w)^{a} \varepsilon_1(w)^{a_1} \ldots \varepsilon_{\mu-1}(w)^{a_{\mu-1}} \tag{24.}\]
enthaltenen, in welcher \(a\), \(a_1\),\Sic{689} \(a_{\mu-1}\) nur alle Werthe \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\) haben, wenn diese mit \(\varrho\)ten Potenzen von Einheiten multiplicirt werden. Von zwei verschiedenen, in dieser Form \Go{or-eq-1420-24}{(24.)} enthaltenen Einheiten kann aber niemals eine aus der andern durch Multiplikation mit einer \(\varrho\)ten Potenz einer Einheit erzeugt werden; denn hätte man
\[\varepsilon(w)^{a} \varepsilon_1(w)^{a_1} \ldots \varepsilon_{\mu-1}(w)^{a_{\mu-1}}=\varepsilon(w)^{b} \varepsilon_1(w)^{b_1} \ldots \varepsilon_{\mu-1}(w)^{b_{\mu-1}} E(w)^{\varrho},\]
so wäre auch
\[\varepsilon(w)^{a-b} \varepsilon_1(w)^{a_1-b_1} \ldots \varepsilon_{\mu-1}(w)^{a_{\mu-1}-b_{\mu-1}}=E(w)^{\varrho}, \tag{25.}\]
und weil durch diese Form keine \(\varrho\)te Potenz einer Einheit ausgedrückt werden \NFolio{K52}{112}kann, ohne daß alle Exponenten einzeln durch \(\varrho\) theilbar sind, so müssen \(a-b\), \(a_1-b_1\), \(\ldots\) \(a_{\mu-1}-b_{\mu-1}\) alle durch \(\varrho\), und weil es nichtcomplexe ganze Zahlen sind, alle durch \(\lambda\) theilbar sein, welches nur dann möglich ist, wenn \(a=b\), \(a_1=b_1\) \(\ldots\) \(a_{\mu-1}=b_{\mu-1}\), also nur dann, wenn die beiden in der Form \Go{or-eq-1420-24}{(24.)} enthaltenen Einheiten dieselben sind. Da die Anzahl aller verschiedenen in dieser Form enthaltenen Einheiten gleich \(\lambda^{\mu}\) ist, indem jeder der \(\mu\) Exponenten \(a\), \(a_1\), \(\ldots\) \(a_{\mu-1}\) alle \(\lambda\) Werthe \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\) annehmen kann, so hat man folgenden Satz:

\LineKey{or-eq-1421-IV}(IV.) \Sp{Es giebt genau \(\lambda^{\mu}\) complexe Einheiten in \(w\) (oder in \(z\)), deren Normen gleich Eins sind, von denen keine aus der andern durch Multiplikation mit einer \(\varrho\)ten Potenz einer Einheit abgeleitet werden kann, welche alle als Produkte von Potenzen von \(\mu\), in Beziehung auf \(\varrho\), fundamentalen Einheiten so dargestellt werden können, daß den Potenzexponenten alle Werthe \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\) gegeben werden.}

\Head{\SecMark{28-s13}{§ 13. Die ambigen Einheiten und die nichtäquivalenten Ambigen. Schluß auf die Anzahl der wirklich vorhandenen Gattungen}§. 13.\NL Die ambigen Einheiten und die nichtäquivalenten Ambigen. Schluß auf die Anzahl der wirklich vorhandenen Gattungen.}
Aus den Einheiten in \(z\), deren Normen gleich Eins sind, werden nun die ambigen Einheiten in folgender Weise hergeleitet. Wenn \(E(z)\) eine solche Einheit ist, so bilde man den Ausdruck:
\[P E(z)=1+E(z)+E(z) E(z_1) \ldots E(z)\Sic{690} E(z_1) \ldots E(z_{\lambda-2}),\]
welcher als ganze complexe Zahl in \(z\) einfach durch \(F(z)\) bezeichnet werden soll. Vermöge der Grundeigenschaft des Ausdrucks \(P E(z)\), nach welcher
\[E(z) P E(z_1)=P E(z)\]
ist, hat man
\[\EqKey{or-eq-1423-1}E(z) F(z_1)=F(z). \tag{1.}\]
Die Zahl \(F(z)\), welche einer solchen Gleichung genügt, hat aber, wie im \Go{or-28-s8}{§. 8}. gezeigt worden ist, die Eigenschaft, daß ihre \(h\)te Potenz, wenn \(h\) die Klassenanzahl der idealen Zahlen in \(\alpha\) bezeichnet, sich in zwei Faktoren
\[\EqKey{or-eq-1423-2}F(z)^{h}=C\cdot\Delta(z) \tag{2.}\] \NFolio{K52}{113}zerlegen läßt, deren einer, \(C\), eine wirkliche, ganze complexe Zahl in \(\alpha\) ist, der andere, \(\Delta(z)\), eine wirkliche complexe Zahl in \(z\), deren Norm keinen anderen Primfaktor enthält, als die, welche in \(\varrho D(\alpha)\) vorkommen. Diese Zahl \(\Delta(z)\) genügt vermöge der Gleichungen \Go{or-eq-1423-1}{(1.)} und \Go{or-eq-1423-2}{(2.)} der Gleichung:
\[\EqKey{or-eq-1423-3}E(z)^{h} \Delta(z_1)=\Delta(z). \tag{3.}\]

Es ist nun oben im \Go{or-28-s9}{§. 9}. gezeigt worden, daß eine jede Zahl \(f(z)\), welche einer Gleichung von der Form
\[L(\alpha) f(z_1)=M(z) f(z)\]
genügt, wenn sie zuerst als complexe Zahl in \(w\) dargestellt, und sodann \(w=u u_1 u_2 \ldots\) gesetzt wird, folgende Form annimmt:
\[f(z)=\varrho^{\nu} u^{n} u_1^{n_1} u_2^{n_2} \ldots f(u, u_1, u_2 \ldots), \tag{4.}\]
in welcher die Norm von \(f(u, u_1, u_2 \ldots)\) keinen Faktor mit \(\varrho D(\alpha)\) gemein hat. Wendet man dieses Resultat auf die Zahl \(\Delta(z)\) an, welche einer Gleichung derselben Form genügt, nämlich für \(M(z)=E(z)^{-h}\) und \(L(\alpha)=1\), und beachtet, daß die Norm von \(\Delta(z)\) keinen anderen Primfaktor enthält, als \(\varrho\) und die Primfaktoren der Determinante \(D(\alpha)\), so hat man
\[\Delta(z)=\varrho^{\nu} u^{n} u_1^{n_1} u_2^{n_2} \ldots E(u, u_1, u_2 \ldots) \tag{5.}\]
wo \(E(u, u_1, u_2 \ldots)\) eine Einheit ist, weil ihre Norm weder die in \(\varrho D(\alpha)\) enthaltenen, noch auch die in \(\varrho D(\alpha)\) nicht enthaltenen Primfaktoren haben darf. Verwandelt man ferner \(u\) in \(u\alpha\), wodurch \(z\) in \(z_1\) übergeht, so hat man
\[\Delta(z_1)=\varrho^{\nu} \alpha^{n} u^{n} u_1^{n_1} u_2^{n_2} \ldots E(u\alpha, u_1, u_2 \ldots), \tag{6.}\]
also vermöge der Gleichung \Go{or-eq-1423-3}{(3.)}
\[\frac{E(u\alpha, u_1, u_2 \ldots)}{E(u, u_1, u_2 \ldots)}=\alpha^{-n} E(z)^{-h} \tag{7.}\]
Die Einheit \(E(u, u_1, u_2 \ldots)\) ist also \Sp{eine ambige Einheit}. Auf dieselbe Weise läßt sich aus jeder Einheit in \(z\), deren Norm gleich Eins ist, eine ambige Einheit erzeugen.

Es ist nun weiter zu untersuchen, unter welchen Bedingungen zwei verschiedene Einheiten \(E(z)\) und \(E_1(z)\) zwei in der Art verschiedene ambige Einheiten erzeugen, daß die eine aus der andern durch Multiplikation mit \NFolio{K52}{114}einer Einheit in \(z\) nicht hergeleitet werden kann. Aus den beiden Einheiten \(E(z)\) und \(E_1(z)\) erhalte man die Ambigen \(E(u, u_1, u_2 \ldots)\) und \(E_1(u, u_1, u_2 \ldots)\), so ist
\[\EqKey{or-eq-1425-8}\frac{E(u\alpha, u_1, u_2 \ldots)}{E(u, u_1, u_2 \ldots)}=\alpha^{-n} E(z)^{-h}, \tag{8.}\]
\[\EqKey{or-eq-1425-9}\frac{E_1(u\alpha, u_1, u_2 \ldots)}{E_1(u, u_1, u_2 \ldots)}=\alpha^{-n_1} E_1(z)^{-h}. \tag{9.}\]
Wenn nun die beiden ambigen Einheiten so beschaffen sind, daß
\[E_1(u, u_1, u_2 \ldots)=E(u, u_1, u_2 \ldots) e(z), \tag{10.}\]
so erhält man aus den beiden vorhergehenden Gleichungen
\[\EqKey{or-eq-1425-11}E_1(z)^{h}=\alpha^{n-n_1} E(z)^{h} e(z)^{\varrho}. \tag{11.}\]
Da \(h\) nicht durch \(\lambda\) theilbar ist, so kann man zwei ganze Zahlen \(b\) und \(c\) so bestimmen, daß sie der Gleichung \(bh=1+c\lambda\) genügen, erhebt man daher die Gleichung \Go{or-eq-1425-11}{(11.)} zur \(b\)ten Potenz und nimmt \(bh=1+c\lambda\), so erhält man
\[E_1(z)=E(z) \alpha^{(n-n_1)b} E_1(z)^{-c\lambda} E(z)^{c\lambda} e(z)^{b\varrho}, \tag{12.}\]
und weil eine \(\lambda\)te Potenz einer Einheit zugleich als eine \(\varrho\)te Potenz angesehen werden kann, so folgt, daß abgesehen von einer Potenz von \(\alpha\), welche zu jeder Einheit \(E(z)\) beliebig hinzugenommen werden kann, die Einheit \(E_1(z)\) aus der Einheit \(E(z)\) entsteht, indem diese mit einer \(\varrho\)ten Potenz einer Einheit multiplicirt wird. Umgekehrt, wenn
\[E_1(z)=\alpha^{k} e(z)^{\varrho} E(z) \tag{13.}\]
ist, so erhält man aus den beiden Gleichungen \Go{or-eq-1425-8}{(8.)} und \Go{or-eq-1425-9}{(9.)}:
\[\frac{E_1(u\alpha, u_1, u_2 \ldots)}{E_1(u, u_1, u_2 \ldots)}=\alpha^{n-n_1-hk} \frac{E(u\alpha, u_1, u_2 \ldots) e(z_1)^{h}}{E(u, u_1, u_2 \ldots) e(z)^{h}}, \tag{14.}\]
setzt man also
\[\frac{E_1(u, u_1, u_2 \ldots)}{E(u, u_1, u_2 \ldots) e(z)^{h}}=\varepsilon(u, u_1, u_2 \ldots), \tag{15.}\]
so hat man
\[\EqKey{or-eq-1425-16}\varepsilon(u\alpha, u_1, u_2 \ldots)=\alpha^{-n+n_1+hk}\Sic{691} \varepsilon(u, u_1, u_2 \ldots). \tag{16.}\] \NFolio{K52}{115}Muliplicirt\Sic{692} man nun mit einem passend gewählten Produkte von der Form \(u^{m} u_1^{m_1} u_2^{m_2} \ldots\), um die complexe Einheit \(\varepsilon(u, u_1, u_2 \ldots)\) in eine complexe Zahl in \(w\) zu verwandeln und setzt
\[u^{m} u_1^{m_1} u_2^{m_2} \ldots \varepsilon(u, u_1, u_2 \ldots)=f(w), \tag{17.}\]
so giebt die Gleichung \Go{or-eq-1425-16}{(16.)} eine Gleichung von der Form:
\[f(w\alpha)=\alpha^{s} f(w), \tag{18.}\]
aus welcher folgt, daß \(f(w)\) nur eine Potenz von \(w\) sein kann, multiplicirt mit einer complexen Zahl in \(\alpha\). Man hat daher
\[u^{m} u_1,\Sic{693}^{m_1} u_2^{m_2} \ldots \varepsilon(u, u_1, u_2 \ldots)=C w^{s}\]
und wenn für \(w\) der Werth \(u u_1 u_2 \ldots\) gesetzt wird:
\[\varepsilon(u, u_1, u_2 \ldots)=C u^{s-m} u_1^{s-m_1} u_2^{s-m_2} \ldots, \tag{19.}\]
da aber \(\varepsilon(u, u_1, u_2 \ldots)\) eine Einheit ist, und darum keinen Faktor \(u\), \(u_1\), \(u_2\) \(\ldots\) enthalten kann, so folgt, daß \(m=s\), \(m_1=s\), \(m_2=s\) \(\ldots\) sein muß, und \(C\) eine complexe Einheit in \(\alpha\), also
\[\varepsilon(u, u_1, u_2 \ldots)=E(\alpha), \tag{20.}\]
und folglich
\[E_1(u, u_1, u_2 \ldots)=E(u, u_1, u_2 \ldots) E(\alpha) e(z)^{h} \tag{21.}\]
Die eine dieser ambigen Einheiten entsteht also aus der andern durch Multiplikation mit einer Einheit in \(z\). Das gefundene Resultat giebt den Satz:

(I.) \Sp{Alle ambigen Einheiten, welche durch Multiplikation mit Einheiten in \(z\) sich nicht auf einander zurückführen lassen, und nur diese, entstehen aus allen denjenigen Einheiten in \(z\), mit der Norm gleich Eins, welche sich durch Multplikation\Sic{694} mit \(\varrho\)ten Potenzen von Einheiten in \(z\) nicht auf einander zurückführen lassen.}

Nach dem Satze \Go{or-eq-1421-IV}{(IV.)} \Go{or-28-s12}{§. 12}. ist die Anzahl derjenigen Einheiten in \(z\) mit der Norm Eins, welche durch Multiplikation mit \(\varrho\)ten Potenzen von Einheiten in \(z\) sich nicht auf einander zurückführen lassen, gleich \(\lambda^{\mu}\); daher ergiebt der gefundene Satz zugleich den folgenden:

\NFolio{K52}{116}(II.) \Sp{Die Anzahl aller ambigen Einheiten, welche durch Multiplikation mit Einheiten in \(z\) sich nicht auf einander zurückführen lassen, ist gleich \(\lambda^{\mu}\).}

Im \Go{or-28-s11}{§. 11}. ist diese Anzahl der ambigen Einheiten mit \(E=\lambda^{\varepsilon}\) bezeichnet worden, man hat also \(\varepsilon=\mu=\frac{\lambda-1}{2}\), \(\lambda-2+r-\varepsilon=\mu+r-1\), und demnach ergiebt der Satz \Go{or-eq-1401-II}{(II.)} \Go{or-28-s11}{§. 11}. den folgenden:

(III.) \Sp{Wenn die Anzahl der in der Determinante \(D(\alpha)\) enthaltenen verschiedenen Primfaktoren gleich \(r\) ist, so ist die Anzahl aller wesentlich verschiedenen, nicht äquivalenten Klassen der Ambigen gleich \(\lambda^{\mu+r-1}\).}

In Betreff der wirklich vorhandenen Gattungen der verschiedenen Klassen der idealen Zahlen in \(z\) giebt daher der Satz (V.\Sic{695}) \Go{or-28-s7}{§. 7}:

\LineKey{or-eq-1432-IV}(IV.) \Sp{Die Anzahl der wirklich vorhandenen Gattungen der idealen Klassen in der Theorie der complexen Zahlen in \(z\) ist nicht größer als \(\lambda^{\mu+r-1}\).}

Da die Anzahl der verschiedenen Charaktere der idealen Zahlen in \(z\) gleich \(\mu+r\) ist, und mithin die Anzahl aller Gesamtcharaktere, oder die Anzahl aller angebbaren Gattungen gleich \(\lambda^{\mu+r}\) ist, so kann man diesen Satz auch so aussprechen:

(V.) \Sp{Die Anzahl der wirklich vorhandenen Gattungen ist nicht größer als der \(\lambda\)te Theil aller bloß angebbaren Gattungen oder Gesamtcharaktere.}

\Head{\SecMark{28-s14}{§ 14. Congruenzbedingung für die Darstellbarkeit einer complexen Zahl in α als Norm einer wirklichen complexen Zahl in w}§. 14.\NL Congruenzbedingung für die Darstellbarkeit einer complexen Zahl in \(\alpha\) als Norm einer wirklichen complexen Zahl in \(w\).}
Für die Anwendung dieser Theorie der complexen Zahlen auf den Beweis der allgemeinen Reciprocitätsgesetze reicht das gefundene Resultat über die Anzahl der Gattungen: daß die Anzahl der wirklich vorhandenen nicht größer ist, als der \(\lambda\)te Theil der angebbaren Gesamtcharaktere, nicht aus, es ist zu diesem Zwecke erforderlich auf die Frage: ob der \(\lambda\)te Theil der angebbaren Gesamtcharaktere auch wirklich vorhandene Gattungen giebt, näher einzugehen und dieselbe wenigstens in gewissen besonderen Fällen \NFolio{K52}{117}vollständig zu lösen. Ein Mittel hierzu gewähren die complexen Zahlen in \(w\) und die complexen Zahlen in \(u\), \(u_1\), \(u_2\) \(\ldots\) Da nämlich die \Sp{wirklichen} complexen Zahlen in diesen Theorieen sich als \Sp{ideale} Zahlen in der Theorie der complexen Zahlen in \(z\) darstellen, so kann man untersuchen, in wie weit es gelingt, dnrch\Sic{696} diese die \(\lambda^{\mu+r-1}\) Gattungen, welche nach dem gefundenen Satze Statt haben können, auszufüllen, d. h. in wie weit man für jeden von den \(\lambda^{\mu+r-1}\) Gesamtcharakteren eine entsprechende wirkliche complexe Zahl in \(w\) oder in \(u\), \(u_1\), \(u_2\) \(\ldots\) finden kann. Die Grundlage dieser Untersuchung bildet eine Congruenz unter den Charakteren \(C_3\), \(C_5\), \(\ldots\) \(C_{\lambda-1}\) einer jeden idealen Zahl in \(z\), welche als wirkliche complexe Zahl in \(w\) dargestellt werden kann, welche darum jetzt hergeleitet werden soll.

Zunächst ist es hierzu nöthig den Charakter
\[C_{\lambda-1}=\frac{N F(\alpha)-1}{\lambda}\Sic{697}\]
in ähnlicher Weise wie die anderen ebenfalls durch Differenzialquotienten eines Logarithmus auszudrücken, welches vermittelst einer allgemeineren Formel geschehen kann, die folgendermaaßen gefunden wird: Man nehme eine ganze rationale Funktion der Variabeln \(x\), \(\varphi(x)\), vom \(\lambda-1\)ten Grade, deren Coefficienten beliebige Constanten sein können, und bilde das Produkt von \(\lambda\) Faktoren
\[\prod\limits_{0}^{\lambda-1}{}_{r} \varphi(x+k(\alpha^{r}-1))=\Phi(x, k). \tag{1.}\]
Dasselbe ist, als Funktion von \(k\) betrachtet, eine ganze rationale Funktion vom Grade \(\lambda(\lambda-1)\), welche die Eigenschaft hat, daß alle Glieder, welche \(k^{\lambda}\) und die höheren Potenzen von \(k\) enthalten, Vielfache von \(\lambda^2\) sind, wovon man sich leicht überzeugt, wenn man bemerkt, daß mit jedem einfachen \(k\) ein Faktor \(\alpha^{r}-1\), also ein Faktor \(\varrho\) verbunden vorkommt, also mit \(k^{n}\) nothwendig der Faktor \(\varrho^{n}\), statt dessen, wenn \(n>\lambda-1\) ist, auch \(\lambda\varrho^{n-\lambda+1}\) genommen werden kann. Jedes Glied, welches \(k^{n}\) enthält, ist also, wenn \(n>\lambda-1\) ist, durch \(\lambda\varrho\) theilbar, und weil das entwickelte Produkt die Wurzel \(\alpha\) nicht enthält, so kann das mit \(k^{n}\) behaftete Glied derselben\Sic{698} nicht durch \(\lambda\varrho\) theilbar sein, ohne durch \(\lambda^2\) theilbar zu sein. Bei der Untersuchung des Ausdrucks \(\Phi(x, k)\) in Beziehung auf den Modul \(\lambda^2\) kann man also alle Glieder, welche \(k^{\lambda}\) und höhere Potenzen des \(k\) enthalten, als durch \(\lambda^2\) theilbar vernachlässigen. Ich entwickele nun den Logarithmus
\NFolio{K52}{118}\[\begin{aligned} l\varphi(x+k(\alpha^{r}-1))=l\varphi(x)+\frac{(\alpha^{r}-1)k}{1} \frac{d l\varphi(x)}{dx}+\frac{(\alpha^{r}-1)^2 k^2}{1.2.} \frac{d^2 l\varphi(x)}{dx^2}+ \\ +\ldots+k^{\lambda}A, \end{aligned}\]
wo \(k^{\lambda}A\) den Rest der Reihe vorstellt, vom \(\lambda\)ten Gliede an. Giebt man dem \(r\) die Werthe \(0\), \(1\), \(2\) \(\ldots\) \(\lambda-1\) und summirt, indem man bemerkt, daß
\[(\alpha-1)^{n}+(\alpha^2-1)^{n}+(\alpha^3-1)^{n}+\ldots+(\alpha^{\lambda-1}-1)^{n}=(-1)^{n}\lambda\]
ist, für alle Werthe des \(n\), welche kleiner als \(\lambda\) sind, so erhält man:
\[\EqKey{or-eq-1437-2}\begin{aligned} l\Phi(x, k)=\lambda\left\{l\Phi(x)\Sic{699}-\frac{k}{1} \frac{d l\varphi(x)}{dx}+\frac{k^2}{1.2.} \frac{d^2 l\varphi(x)}{dx^2}-\ldots+\right. \\ \left.+\frac{k^{\lambda-1}}{1.2.\ldots(\lambda-1)} \frac{d^{\lambda-1} l\varphi(x)}{dx^{\lambda-1}}\right\}+k^{\lambda}B \end{aligned} \tag{2.}\]
Entwickelt man nun den Logarithmus von \(\varphi(x+k(e^{v}-1))\) in eine nach Potenzen von \(k\) geordnete Reihe, und nimmt von dieser den \(\lambda-1\)ten Differenzialquotienten nach \(v\), für den besonderen Werth \(v=1\Sic{700}\), so erhält man:
\[\begin{aligned} \frac{d_0^{\lambda-1} l\varphi(x+k(e^{v}-1))}{dv^{\lambda-1}}=\frac{k}{1} \frac{d l\varphi(x)}{dx}+\frac{(2^{\lambda-1}-2.1^{\lambda-1})k^2}{1.2.} \frac{d^2 l\varphi(x)}{dx^2}+ \\ \frac{(3^{\lambda-1}-3.2^{\lambda-1}+3.1^{\lambda-1})k^3}{1.2.3.} \frac{d^3 l\varphi(x)}{dx^3}+\ldots \end{aligned}\]
welche Reihe eine endliche ist, und nur \(\lambda-1\) Glieder hat. Die Zahlencoefficienten, welche die \(\lambda-1\)ten Differenzialquotienten von \((e^{v}-1)^{n}\) sind, für \(v=0\), sind abwechselnd congruent \(+1\) und \(-1\), nach dem Modul \(\lambda\), man hat daher:
\[\EqKey{or-eq-1437-3}\begin{aligned} \frac{d_0^{\lambda-1} l\varphi(x+k(e^{v}-1))}{dv^{\lambda-1}}=\frac{k}{1} \frac{d l\varphi(x)}{dx}-\frac{k^2}{1.2.} \frac{d^2 l\varphi(x)}{dx^2}+ \\ +\ldots-\frac{k^{\lambda-1}}{1.2.\ldots(\lambda-1)} \frac{d^{\lambda-1} l\varphi(x)}{dx^{\lambda-1}}+\lambda P, \end{aligned} \tag{3.}\]
wo \(P\) eine ganze rationale Funktion von \(k\), des \(\lambda-1\)ten Grades ist, deren Zahlencoefficienten, insofern sie Brüche sind, in den Nennern kein \(\lambda\) enthalten. Die Vergleichung der beiden Ausdrücke \Go{or-eq-1437-2}{(2.)} und \Go{or-eq-1437-3}{(3.)} giebt:
\[l\Phi(x, k)=\lambda l\varphi(x)-\lambda \frac{d_0^{\lambda-1} l\varphi(x+k(e^{v}-1))}{dv^{\lambda-1}}+\lambda^2 P+k^{\lambda}B.\]
Nimmt man nun die Exponentialgrößen und entwickelt, indem man die Glieder wegläßt, welche \(\lambda^2\) und die welche \(k^{\lambda}\) oder höhere Potenzen von \(k\) enthalten, so hat man
\NFolio{K52}{119}\[\Phi(x, k)\equiv\varphi(x)^{\lambda}\left(1-\lambda \frac{d_0^{\lambda-1} l\varphi(x+k(e^{v}-1))}{dv^{\lambda-1}}\right), \mo{\lambda^2}, \tag{4.}\]
und demnach für \(k=x\):
\[\varphi(x) \varphi(x\alpha) \ldots \varphi(x\alpha^{\lambda-1})\equiv\varphi(x)^{\lambda}\left(1-\frac{d_0^{\lambda-1} l\varphi(x e^{v})}{dv^{\lambda-1}}\Sic{701}\right), \mo{\lambda^2}. \tag{5.}\]
Wenn die Coefficienten von \(\varphi(x)\) ganze Zahlen sind, deren Summe nicht durch \(\lambda\) theilbar ist, so hat man hieraus, wenn man \(x=1\) setzt und durch \(\varphi(1)\) dividirt:
\[N\varphi(\alpha)\equiv\varphi(1)^{\lambda-1}\left(1-\lambda \frac{d_0^{\lambda-1} l\varphi(e^{v})}{dv^{\lambda-1}}\right), \mo{\lambda^2}. \tag{6.}\]
für jede complexe Zahl in \(\alpha\), welche den Faktor \(\varrho\) nicht enthält. Hieraus folgt weiter, weil \(\varphi(1)^{\lambda-1}\equiv 1, \mo{\lambda}\), ist:
\[\EqKey{or-eq-1437-7}\frac{1-N\varphi(\alpha)}{\lambda}\equiv\frac{d_0^{\lambda-1} l\varphi(e^{v})}{dv^{\lambda-1}}-\frac{\varphi(1)^{\lambda-1}-1}{\lambda}, \mo{\lambda}, \tag{7.}\]
welches den gesuchten Ausdruck des oben mit \(C_{\lambda-1}\) bezeichneten Charakters durch den Differenzialquotienten des Logarithmus giebt.

Es sei nun \(F(w)\) eine wirkliche complexe Zahl in \(w\), und \(F(\alpha)\) die Norm derselben, welche nicht durch \(\varrho\) theilbar sein soll, also wenn
\[F(w)=A+A_1 w+A_2 w^2+\ldots+A_{\lambda-1} w^{\lambda-1}\]
gesetzt wird,
\[A+A_1+A_2+\ldots+A_{\lambda-1}\text{ nicht }\equiv 0, \mo{\varrho}.\]
Es seien ferner \(a\), \(a_1\), \(a_2\) \(\ldots\) \(a_{\lambda-1}\) die nichtcomplexen ganzen Zahlen, welchen die complexen Coefficienten \(A\), \(A_1\), \(A_2\), \(\ldots\) \(A_{\lambda-1}\) congruent sind, nach dem Modul \(\varrho\), und
\[\varphi(w)=a+a_1 w+a_2 w^2+\ldots\Sic{702} a_{\lambda-1} w^{\lambda-1},\]
so hat man:
\[F(w)=\varphi(w)+\varrho\psi(w),\]
wo \(\psi(w)\) irgend eine complexe Zahl in \(w\) ist, aus welcher Gleichung ohne Schwierigkeit die Congruenz
\[N F(w)\equiv N\varphi(w), \mo{\lambda\varrho}, \tag{8.}\]
gefolgert wird. Entwickelt man nun die Norm von \(\varphi(w)\), und zwar so, daß in dieser Entwickelung vorläufig \(w\) als eine beliebige unbestimmte Größe \NFolio{K52}{120}betrachtet wird, so erhält man, von dem \Name{Fermat}schen Satze \(a^{\lambda}\equiv a, \mo{\lambda}\), Gebrauch machend, folgende Form:
\[\EqKey{or-eq-1438-9}N\varphi(w)=a+a_1 w^{\lambda}+a^2\Sic{703} w^{2\lambda}+\ldots\Sic{704} a_{\lambda-1} w^{(\lambda-1)\lambda}+\lambda R(w^{\lambda}), \tag{9.}\]
wo alle durch \(\lambda\) theilbaren Glieder als \(\lambda R(w^{\lambda})\) zusammengefaßt sind. Bezeichnet man nun mit \(g(\alpha)\) die ganze complexe Zahl:
\[g(\alpha)=a+a_1\alpha+a_2\alpha^2+\ldots+a^{\lambda-1}\Sic{705}\alpha^{\lambda-1},\]
und nimmt \(w=1\), so giebt diese Gleichung:
\[\EqKey{or-eq-1438-10}g(1) N g(\alpha)=g(1)+\lambda R(1). \tag{10.}\]
Giebt man aber dem \(w\) in der Gleichung \Go{or-eq-1438-9}{(9.)} seinen Werth als Wurzel der Gleichung \(w^{\lambda}=D(\alpha)\), und macht aus derselben eine Congruenz nach dem Modul \(\lambda\varrho\), so erhält man, weil \(w^{\lambda}\equiv 1, \mo{\varrho}\) ist, indem man für \(N\varphi(w)\) den nach dem Modul \(\lambda\varrho\) congruenten Werth \(N F(w)=F(\alpha)\) setzt:
\[\EqKey{or-eq-1438-11}\begin{aligned} F(\alpha)\equiv a+a_1 D(\alpha)+a_2 D(\alpha)^2+\ldots+a_{\lambda-1} D(\alpha)^{\lambda-1}+ \\ +\lambda R(1), \mo{\lambda\varrho}. \end{aligned} \tag{11.}\]
Die Determinante hat nach der Voraussetzung die Eigenschaft, \(D(\alpha)\equiv 1, \mo{\varrho}\), also für \(\alpha=1\), \(D(1)\equiv 1, \mo{\lambda}\), man kann daher \(D(1)=1\) nehmen. Hierdurch wird vermöge der Congruenz \Go{or-eq-1438-11}{(11.)}
\[F(1)\equiv g(1)+\lambda R(1), \mo{\lambda^2},\]
und wenn zur \(\lambda-1\)ten Potenz erhoben wird:
\[F(1)^{\lambda-1}\equiv g(1)^{\lambda-1}-\lambda g(1)^{\lambda-2} R(1), \mo{\lambda^2},\]
also
\[\frac{F(1)^{\lambda-1}-1}{\lambda}\equiv\frac{g(1)^{\lambda-1}-1}{\lambda}-g(1)^{\lambda-2} R(1), \mo{\lambda},\]
oder wenn für \(R(1)\) sein Werth aus der Gleichung \Go{or-eq-1438-10}{(10.)} gesetzt wird; weil \(g(1)^{\lambda-1}\equiv 1, \mo{\lambda}\) ist:
\[\frac{F(1)^{\lambda-1}-1}{\lambda}\equiv\frac{g(1)^{\lambda-1}-1}{\lambda}+\frac{1-N g(\alpha)}{\lambda}, \mo{\lambda}.\]
Vermöge der Congruenz \Go{or-eq-1437-7}{(7.)} erhält man hieraus
\[\frac{F(1)^{\lambda-1}-1}{\lambda}\equiv\frac{d_0^{\lambda-1} l g(e^{v})}{dv^{\lambda-1}}, \mo{\lambda},\]
und weil nach derselben Congruenz \Go{or-eq-1437-7}{(7.)}
\NFolio{K52}{121}\[C_{\lambda-1}\equiv\frac{1-N F(\alpha)}{\lambda}\equiv\frac{d_0^{\lambda-1} l F(e^{v})}{dv^{\lambda-1}}-\frac{F(1)^{\lambda-1}-1}{\lambda}, \mo{\lambda},\]
so hat man endlich
\[C_{\lambda-1}\equiv\frac{d_0^{\lambda-1} l F(e^{v})}{dv^{\lambda-1}}-\frac{d_0^{\lambda-1} l g(e^{v})}{dv^{\lambda-1}}. \tag{12.}\]

Ich bezeichne nun auch diejenigen Differenzialquotienten des Logarithmus von \(F(e^{v})\), welche nicht als Charaktere auftreten, ebenfalls mit \(C\) und dem entsprechenden Index, so daß
\[C_n\equiv\frac{d_0^{n} l F(e^{v})}{dv^{n}}, \mo{\lambda},\]
ist, für alle Werthe des \(n=1\), \(2\), \(3\), \(\ldots\) \(\lambda-2\). Ferner bezeichne ich die Differenzialquotienten des Logarithmus der Determinante \(D(\alpha)\) mit dem Buchstaben \(D\) und dem zugehörigen Index, so daß
\[D_n\equiv\frac{d_0^{n} l D(e^{v})}{dv^{n}}, \mo{\lambda},\]
ist, für alle Werthe des \(n=1\), \(2\), \(3\), \(\ldots\) \(\lambda-2\) und
\[D_{\lambda-1}\equiv\frac{1-N D(\alpha)}{\lambda}, \mo{\lambda},\]
welcher Ausdruck vermöge der Congruenz \Go{or-eq-1437-7}{(7.)}, da \(D(1)=1\) ist,
\[D_{\lambda-1}\equiv\frac{d_0^{\lambda-1} l D(e^{v})}{dv^{\lambda-1}}, \mo{\lambda},\]
giebt.

Ich mache jetzt von den bekannten Formeln der Differenzialrechnung Gebrauch, welche zeigen, wie die Differenzialquotienten der Funktion einer Funktion gefunden werden. Sei \(y\) eine Funktion von \(x\), und \(x\) eine Funktion von \(v\), so hat man:
\[\EqKey{or-eq-1440-13}\begin{aligned} \frac{dy}{dv}&=\frac{dx}{dv} \frac{dy}{dx} \\ \frac{d^2 y}{dv^2}&=\frac{d^2 x}{dv^2} \frac{dy}{dx}+\left(\frac{dx}{dv}\right)^2 \frac{d^2 y}{dx^2} \\ \frac{d^3 y}{dx^3}\Sic{706}&=\frac{d^3 x}{dv^3} \frac{dy}{dx}+3\frac{dx}{dv} \frac{d^2 x}{dv^2} \frac{d^2 y}{dx^2}+\left(\frac{dx}{dv}\right)^3 \frac{d^3 y}{dx^3} \end{aligned} \tag{13.}\]
und allgemein
\[\frac{d^{n} y}{dx^{n}}\Sic{707}=V_1 \frac{dy}{dx}+V_2 \frac{d^2 y}{dx^2}+V_3 \frac{d^3 y}{dx^3}+\ldots+V_n \frac{d^{n} y}{dx^{n}}.\] \NFolio{K52}{122}Die Größen \(V_1\), \(V_2\), \(\ldots\) \(V_n\) können nach bekannten Regeln auf combinatorischem Wege für jeden Werth des \(n\) gefunden werden. Aus diesen Regeln ergiebt sich auch, was hier von Wichtigkeit ist, daß wenn \(n=\lambda\) eine Primzahl ist, die Ausdrücke \(V_2\), \(V_3\), \(\ldots\) \(V_{\lambda-1}\) in allen ihren Gliedern den numerischen Faktor \(\lambda\) haben. Außerdem ist zu bemerken, daß für \(n=\lambda\), \(V_1=\frac{d^{\lambda} x}{dv^{\lambda}}\) und \(V_{\lambda}=\left(\frac{dx}{dv}\right)^{\lambda}\) ist.

Ich setze nun \(y=l F(e^{v})\) und \(x=l D(e^{v})\). Es ist so \(y\) in der That eine Funktion von \(x\), wenn man den Ausdruck aus Congruenz \Go{or-eq-1438-11}{(11.)}:
\[F(\alpha)\equiv a+a_1 D(\alpha)+a_2 D(\alpha)^2+\ldots+a_{\lambda-1} D(\alpha)^{\lambda-1}, \mo{\lambda},\]
anwendet. Für diese Werthe des \(y\) und \(x\) geben die Gleichungen \Go{or-eq-1440-13}{(13.)}, wenn nach geschehener Differenziation \(v=0\) gesetzt wird, und wenn der Kürze wegen noch
\[\frac{d_0^{n} l g(e^{v})}{dv^{n}}=g_n,\]
für \(n=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\), gesetzt wird:
\[\EqKey{or-eq-1441-14}\begin{aligned} C_1&\equiv D_1 g_1 \\ C_2&\equiv D_2 g_1+D_1^2 g_2 \\ C_3&\equiv D_3 g_1+3 D_1 D_2 g_2+D_1^3 g_3 \\ \vdots& \\ C_{\lambda-1}+g_{\lambda-1}&\equiv D_{\lambda-1} g_1+V_2 g_2+V_3 g_3+\ldots+D_1^{\lambda-1} g_{\lambda-1}. \end{aligned}\Sic{708}\]
Aus der schon oben festgesetzten Bedingung, daß \(D(\alpha)-1\) den Faktor \(\varrho\) einmal, aber nicht öfter enthalten soll, folgt, daß \(D(e^{v})=1+(1-e^{v})\psi(e^{v})\) ist, wo \(\psi(e^{v})\), für \(v=0\), nicht congruent Null ist, man hat daher \(D_1=\frac{d_0 l D(e^{v})}{dv}\) offenbar nicht congruent Null, nach dem Modul \(\lambda\), und folglich \(D_1^{\lambda-1}\equiv 1, \mo{\lambda}\). Wegen dieser Congruenz fällt die Größe \(g_{\lambda-1}\) aus der letzten Congruenz von selbst weg und man hat \(\lambda-1\) Congruenzen, aus welchen die \(\lambda-2\) Größen \(g_1\), \(g_2\), \(g_3\) \(\ldots\) \(g_{\lambda-2}\) zu eliminiren sind, um die gesuchte Congruenz unter den Größen \(C_1\), \(C_2\), \(C_3\) \(\ldots\) \(C_{\lambda-1}\) zu erhalten.

Diese Elimination wird am leichtesten auf folgende Weise ausgeführt. In der allgemeinen Formel \Go{or-eq-1440-13}{(13.)} setze man:
\[y=\int l F(e^{v}) \frac{dx}{dv}\cdot dv, \quad x=l D(e^{v}),\] \NFolio{K52}{123}so hat man für \(n=\lambda\) und \(v=0\):
\[\begin{aligned} \frac{d_0^{\lambda-1}\left(l F(e^{v}) \frac{d l D(e^{v})}{dv}\right)}{dv^{\lambda-1}}=V_1 l F(1)+V_2 g_2+V_3 g_3\Sic{709}+\ldots+ \\ +V_{\lambda} g_{\lambda-1}, \end{aligned} \tag{15.}\]
entwickelt man nun denselben Differenzialquotienten nach der bekannten Formel für die Differenziation eines Produkts von zwei Faktoren, so erhält man für \(v=0\), indem man von den oben festgesetzten Bezeichnungen der Differenzialquotienten von \(l F(e^{v})\) und \(l D(e^{v})\) Gebrauch macht:
\[\begin{aligned} \frac{d_0^{\lambda-1}\left(l F(e^{v}) \frac{d l D(e^{v})}{dv}\right)}{dv^{\lambda-1}}=\frac{d_0^{\lambda} l D(e^{v})}{dv^{\lambda}} l F(1)+\frac{\lambda-1}{1} D_{\lambda-1} C_1+ \\ +\frac{(\lambda-1)(\lambda-1)}{1.2}\Sic{710} D_{\lambda-2} C_2+\ldots+D_1(C_{\lambda-1}+g_{\lambda-1}). \end{aligned} \tag{16.}\]
Vergleicht man nun diese beiden Ausdrücke mit einander, indem man beachtet, daß
\[V_1=\frac{d_0^{\lambda} l D(e^{v})}{dv^{\lambda}}, \quad V_{\lambda}=D_1^{\lambda},\]
und daß \(V_2\), \(V_3\), \(\ldots\) \(V_{\lambda-1}\) alle den Faktor \(\lambda\) enthalten, so erhält man, wenn man die Vielfachen von \(\lambda\) wegläßt, folgende Congruenz:
\[\EqKey{or-eq-1442-17}D_{\lambda-1} C_1-D_{\lambda-2} C_2+D_{\lambda-3} C_3-\ldots-D_1 C_{\lambda-1}\equiv 0, \mo{\lambda}, \tag{17.}\]
welches die gesuchte Congruenz ist.

Es soll nun gezeigt werden, daß diese Congruenz auch die einzige Bedingung enthält, welche diese Größen \(C_1\), \(C_2\), \(\ldots\) \(C_{\lambda-1}\) erfüllen müssen, damit eine wirkliche Zahl \(F(w)\) existire, deren Norm \(F(\alpha)\) irgend welche gegebene Werthe der Größen \(C_1\), \(C_2\), \(\ldots\) \(C_{\lambda-1}\) habe.

Wenn in den ersten \(\lambda-2\) Congruenzen bei \Go{or-eq-1441-14}{(14.)} die \(\lambda-2\) Größen \(C_1\), \(C_2\), \(\ldots\) \(C_{\lambda-2}\) als gegebene betrachtet werden, so lassen sich durch dieselben die \(\lambda-2\) Größen \(g_1\), \(g_2\), \(\ldots\) \(g_{\lambda-2}\) vollständig bestimmen, weil \(D_1\) nicht congruent Null ist, durch diese Größen \(g_1\), \(g_2\), \(\ldots\) \(g_{\lambda-2}\) werden nun weiter die Zahlen \(a\), \(a_1\), \(a_2\), \(\ldots\) \(a_{\lambda-1}\) in folgender Weise bestimmt: Man hat, wenn \(u\) irgend eine Funktion von \(v\) ist, unter den Differenzialquotienten von \(u\) und denen des Logarithmus von \(u\) folgende Gleichungen:
\NFolio{K52}{124}\[\begin{aligned} \frac{du}{dv}&=u\frac{d l u}{dv} \\ \frac{d^2 u}{dv^2}&=\frac{du}{dv} \frac{d l u}{dv}+u \frac{d^2 l u}{dv^2} \\ \frac{d^3 u}{dv^3}&=\frac{d^2 u}{dv^2} \frac{d l u}{dv}+2 \frac{du}{dv} \frac{d^2 l u}{dv^2}+u \frac{d^3 l u}{dv^3} \\ &\text{u. s. w.} \end{aligned} \tag{18.}\]
Nimmt man nun \(u=g(e^{v})\) und setzt nach geschehener Differenziation \(v=0\), so hat man, indem man von der Bezeichnung der Differenzialquotienten des Logarithmus von \(g(e^{v})\) durch \(g_1\), \(g_2\), \(\ldots\) \(g_{\lambda-1}\) Gebrauch macht, und außerdem der Kürze wegen
\[\frac{d_0^{n} g(e^{v})}{dv^{n}}=b_n\]
nimmt, folgende Gleichungen:
\[\begin{aligned} b_1&=b_0 g_1 \\ b_2&=b_1 g_1+b_0 g_2 \\ b_3&=b_2 g_1+2 b_1 g_2+b_0 g_3 \\ \vdots&\quad \vdots \\ b_{\lambda-2}&=b_{\lambda-3} g_1+\frac{\lambda-3}{1} b_{\lambda-4} g_2+\frac{(\lambda-3)(\lambda-4)}{1.2} b_{\lambda-5} g_3+\ldots \\ &\quad +b_0 g_{\lambda-2}. \end{aligned} \tag{19.}\]
Vermittelst dieser Gleichungen, welche man auch bloß als Congruenzen nach dem Modul \(\lambda\) aufzufassen braucht, kann man nun, wenn \(g_1\), \(g_2\), \(\ldots\) \(g_{\lambda-2}\) gegeben sind, die Größen \(b_1\), \(b_2\), \(\ldots\) \(b_{\lambda-2}\) vollständig bestimmen, wobei der Werth des \(b_0\) unbestimmt bleibt. Endlich hat man aus dem Ausdrucke des \(g(\alpha)\):
\[g(e^{v})=a+a_1 e^{v}+a_2 e^{2v}+\ldots+a_{\lambda-1} e^{(\lambda-1)v}\]
die Congruenzen:
\[\begin{array}{rcrrrr} b_0-a&\equiv&a_1+&a_2+&a_3+\ldots+&a_{\lambda-1} \\ b_1&\equiv&1 a_1+&2 a_2+&3 a_3+\ldots+&(\lambda-1) a_{\lambda-1} \\ b_2&\equiv&1^2 a_1+&2^2 a_2+&3^2 a_3+\ldots+&(\lambda-1)^2 a_{\lambda-1} \\ \vdots& &\vdots& & & \\ b_{\lambda-2}&\equiv&1^{\lambda-2} a_1+&2^{\lambda-2} a_2+&3^{\lambda-2} a_3+\ldots+&(\lambda-1)^{\lambda-2} a_{\lambda-1}, \end{array} \tag{20.}\]
aus denen, weil die Determinante dieses Systems nicht durch \(\lambda\) theilbar ist, die Zahlen \(a_1\), \(a_2\), \(\ldots\) \(a_{\lambda-1}\) vermittelst der gegebenen \(b_1\), \(b_2\), \(\ldots\) \(b_{\lambda-2}\) bestimmt \NFolio{K52}{125}werden, wobei \(a\) zugleich mit \(b_0\) unbestimmt bleibt. Für alle gegebenen Werthe von \(C_1\), \(C_2\), \(C_3\) \(\ldots\) \(C_{\lambda-2}\) giebt es darum stets zugehörige Werthe der Zahlen \(a\), \(a_1\), \(a_2\) \(\ldots\) \(a_{\lambda-1}\), und demnach auch zugehörige Werthe der \(A\), \(A_1\), \(A_2\) \(\ldots\) \(A_{\lambda-1}\), welche nur dadurch bestimmt sind, daß sie den Zahlen \(a\), \(a_1\), \(a_2\) \(\ldots\) \(a_{\lambda-1}\) nach dem Modul \(\varrho\) congruent sein müssen. Es giebt also auch wirkliche complexe Zahlen
\[F(w)=A+A_1 w+A_2 w^2+\ldots+A_{\lambda-1} w^{\lambda-1},\]
welchen die Größen \(C_1\), \(C_2\), \(\ldots\) \(C_{\lambda-2}\) angehören, für alle Werthe, die man denselben beilegen mag, und wenn die letzte dieser Größen \(C_{\lambda-1}\) aus den übrigen durch die Congruenz \Go{or-eq-1442-17}{(17.)} bestimmt ist, so gehört auch diese der complexen Zahl \(F(w)\) an. Das Resultat dieser ganzen Untersuchung ist in dem folgenden Satze enthalten:

\LineKey{or-eq-1445-I}(I.) \Sp{Wenn eine complexe Zahl \(F(\alpha)\) die Norm einer wirklichen complexen Zahl in \(w\), der Determinante \(D(\alpha)\) ist, so muß sie der Congruenz}
\[D_{\lambda-1} C_1-D_{\lambda-2} C_2+D_{\lambda-3} C_3-\ldots-D_1 C_{\lambda-1}\equiv 0, \mo{\lambda},\]
\Sp{genügen, in welcher}
\[C_n=\frac{d_0^{n} l F(e^{v})}{dv^{n}}, \quad D_n=\frac{d_0^{n} l D(e^{v})}{dv^{n}},\]
\Sp{für \(n=1\), \(2\), \(3\),\Sic{711} \(\lambda-2\) und}
\[C_{\lambda-1}=\frac{1-N F(\alpha)}{\lambda}, \quad D_{\lambda-1}=\frac{1-N D(\alpha)}{\lambda},\]
\Sp{und wenn die Zahlenwerthe der Größen \(C_1\), \(C_2\), \(C_3\), \(\ldots\) \(C_{\lambda-1}\) irgend wie gegeben sind, mit der alleinigen Bedingung, daß sie dieser Congruenz genügen, so kann man stets eine wirkliche complexe Zahl \(F(w)\) der Determinante \(D(\alpha)\) angeben, deren Norm \(F(\alpha)\) diese gegebenen Zahlenwerthe der Größen \(C_1\), \(C_2\), \(C_3\), \(\ldots\) \(C_{\lambda-1}\) hat.}

Die Congruenz \Go{or-eq-1442-17}{(17.)}, welche für die Theorie der complexen Zahlen in \(w\) von großer Bedeutung ist, und namentlich dadurch sich auszeichnet, daß die Norm \(F(\alpha)\) und die Determinante \(D(\alpha)\) in denselben\Sic{712} vollkommen symmetrisch vorkommen, kann auch in eine andere höchst einfache Form gebracht werden, welche ich mit Hülfe eines in meiner Abhandlung \Sp{über die Ergänzungssätze zu den allgemeinen Reciprocitätsgesetzen}, \NFolio{K52}{126}\Name{Crelle}'s Journal, Bd. 44. bewiesenen Satzes hier entwickeln will. Ich habe daselbst, pag. \Go{or-f-K40-144}{144}, folgende Formel bewiesen:
\[\operatorname{Ind.} \varphi(\alpha)\equiv\operatorname{Ind.} \varphi_1(\alpha)+\sum\limits_{0}^{\mu-1}\Sic{713}{}_{n} \frac{d_0^{2n} l\varphi(e^{v})}{dv^{2n}}\cdot\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}, \mo{\lambda},\]
in welcher \(\varphi(\alpha)\) eine beliebige complexe Zahl ist, die nur der einen Bedingung unterworfen ist, daß sie einer nichtcomplexen, von Null verschiededenen\Sic{714} Zahl congruent ist, nach dem Modul \(\varrho^2\), und \(\varphi_1(\alpha)\) dieselbe Zahl darstellt als \(\varphi(\alpha)\), aber primär genommen, wo ferner das Zeichen des Index: Ind. auf die Primzahl \(f(\alpha)\) sich beziehend, durch die Gleichung
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\alpha^{\operatorname{Ind.} \varphi(\alpha)}\]
definirt ist. Es ist nun für den gegenwärtigen Zweck nöthig, die complexe Zahl \(\varphi(\alpha)\) auch noch von der einen ihr auferlegten Beschränkung zu befreien, daß sie nach dem Modul \(\varrho^2\) einer nichtcomplexen Zahl congruent sein soll, welches geschieht, indem sie mit einer beliebigen Potenz von \(\alpha\) multiplicirt wird. Man hat
\[\operatorname{Ind.} (\alpha^{k} \varphi(\alpha))\equiv\operatorname{Ind.} \varphi(\alpha)+k \operatorname{Ind.} (\alpha),\]
ferner ist
\[\frac{d_0 l(e^{vk} \varphi(e^{v}))}{dv}\equiv k, \quad \frac{d_0^{2n} l(e^{vk} \varphi(e^{v}))}{dv^{2n}}\equiv\frac{d_0^{2n} l\varphi(e^{v})}{dv^{2n}},\]
und weil nach der Definition des Legendreschen Zeichens oder des Index
\[\operatorname{Ind.} (\alpha)\equiv\frac{N f(\alpha)-1}{\lambda}\]
ist, so hat man, wenn anstatt \(\alpha^{k} \varphi(\alpha)\) einfach \(\varphi(\alpha)\) geschrieben wird:
\[\begin{aligned} \operatorname{Ind.} \varphi(\alpha)\equiv\operatorname{Ind.} \varphi_1(\alpha)-\frac{d_0 l\varphi(e^{v})}{dv} \left(\frac{1-N f(\alpha)}{\lambda}\right)+ \\ +\sum\limits_{0}^{\mu-1}\Sic{715}{}_{n} \frac{d_0^{2n} l\varphi(e^{v})}{dv^{2n}} \frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}, \end{aligned} \tag{21.}\]
in welcher Formel \(\varphi(\alpha)\) eine jede beliebige (nicht durch \(\varrho\) theilbare) complexe Zahl ist, und \(\varphi_1(\alpha)\) dieselbe in der primären Form.

Verallgemeinert man nun das Legendresche Zeichen in der Art, daß es auch auf zusammengesetzte Moduln anwendbar ist, indem man definirt, daß wenn \(\psi(\alpha)=E(\alpha) f(\alpha)^{m} f_1(\alpha)^{m_1} f_2(\alpha)^{m_2} \ldots\) ist, wo \(E(\alpha)\) eine Einheit bezeichnet,
\NFolio{K52}{127}\[\left(\frac{\varphi(\alpha)}{\psi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)^{m} \left(\frac{\varphi(\alpha)}{f_1(\alpha)}\right)^{m_1} \left(\frac{\varphi(\alpha)}{f_2(\alpha)}\right)^{m_2} \ldots\]
sein soll, und verallgemeinert man demgemäß auch das Zeichen des Index Ind., so daß es auch für die zusammengesetzte Zahl \(\psi(\alpha)\) durch die Gleichung
\[\left(\frac{\varphi(\alpha)}{\psi(\alpha)}\right)=\alpha^{\operatorname{Ind.} \varphi(\alpha)}\]
definirt ist, und bemerkt, daß für den angegebenen Werth des \(\psi(\alpha)\)
\[\begin{aligned} \frac{d_0^{n} l\psi(e^{v})}{dv^{n}}\equiv m \frac{d_0^{n} l f(e^{v})}{dv^{n}}+m_1 \frac{d_0^{n} l f_1(e^{v})}{dv^{n}}+\ldots \\ \frac{1-N\psi(\alpha)}{\lambda}\equiv m \frac{1-N f(\alpha)}{\lambda}+m_1 \frac{1-N f_1(\alpha)}{\lambda}+\ldots \end{aligned}\]
so erhält man die allgemeinere, für alle beliebigen, nicht durch \(\varrho\) theilbaren Zahlen \(\varphi(\alpha)\) und \(\psi(\alpha)\) geltende Congruenz:
\[\EqKey{or-eq-1447-22}\begin{aligned} \operatorname{Ind.} \varphi(\alpha)\equiv\operatorname{Ind.} \varphi_1(\alpha)-\frac{d_0 l\varphi(e^{v})}{dv}\cdot\frac{1-N\psi(\alpha)}{\lambda}+ \\ +\sum\limits_{1}^{\mu-1}{}_{n} \frac{d_0^{2n} l\varphi(e^{v})}{dv^{2n}}\cdot\frac{d_0^{\lambda-2n} l\psi(e^{v})}{dv^{\lambda-2n}}, \end{aligned} \tag{22.}\]
welche auch so dargestellt werden kann:
\[\EqKey{or-eq-1447-23}\left(\frac{\varphi(\alpha)}{\psi(\alpha)}\right)=\left(\frac{\varphi_1(\alpha)}{\psi(\alpha)}\right) \alpha^{\Sigma}, \tag{23.}\]
wo
\[\begin{aligned} \Sigma\equiv-\frac{d_0 l\varphi(e^{v})}{dv}\cdot\frac{1-N\psi(\alpha)}{\lambda}+ \\ +\sum\limits_{1}^{\mu-1}{}_{n} \frac{d_0^{2n} l\varphi(e^{v})}{dv^{2n}}\cdot\frac{d_0^{\lambda-2n} l\psi(e^{v})}{dv^{\lambda-2n}}, \mo{\lambda}. \end{aligned}\]

Diese Formel giebt auch einen neuen Ausdruck für den Index einer beliebigen Einheit \(E(\alpha)\). Nimmt man nämlich in derselben \(\varphi_1(\alpha)=1\), so ist \(\varphi(\alpha)\) eine ganz beliebige Einheit \(E(\alpha)\), und man hat:
\[\EqKey{or-eq-1448-24}\begin{aligned} \operatorname{Ind.} E(\alpha)\equiv-\frac{d_0 l E(e^{v})}{dv}\cdot\frac{1-N\psi(\alpha)}{\lambda}+ \\ +\sum\limits_{1}^{\mu-1}{}_{n} \frac{d_0^{2n} l E(e^{v})}{dv^{2n}}\cdot\frac{d_0^{\lambda-2n} l\psi(e^{v})}{dv^{\lambda-2n}}, \end{aligned} \tag{24.}\]
oder was dasselbe ist:
\NFolio{K52}{128}\[\EqKey{or-eq-1448-25}\left(\frac{E(\alpha)}{\psi(\alpha)}\right)=\alpha^{\frac{-d_0 l E(e^{v})}{dv}\cdot\frac{1-N\psi(\alpha)}{\lambda}+\sum\limits_{1}^{\mu-1}{}_{n} \frac{d_0^{2n} l E(e^{v})}{dv^{2n}}\cdot\frac{d_0^{\lambda-2n} l\psi(e^{v})}{dv^{\lambda-2n}}} \tag{25.}\]

Um nun die gefundene Formel \Go{or-eq-1447-22}{(22.)} auf die Umformung der Congruenz \Go{or-eq-1442-17}{(17.)} anzuwenden, nehme ich zunächst \(\varphi(\alpha)=F(\alpha)\), \(\psi(\alpha)=D(\alpha)\), und setze \(F(\alpha)=E(\alpha) F_1(\alpha)\), wo \(F_1(\alpha)\) primär sein soll, und \(E(\alpha)\) eine Einheit ist. Für diese Zahlen \(F(\alpha)\) und \(D(\alpha)\) giebt die Congruenz \Go{or-eq-1447-22}{(22.)} unter Anwendung der eingeführten Zeichen für die Differenzialquotienten der Logarithmen der betreffenden complexen Zahlen:
\[\operatorname{ind.} E(\alpha)\equiv-C_1 D_{\lambda-1}+C_2 D_{\lambda-2}+C_4 D_{\lambda-4}+\ldots+C_{\lambda-3} D_3, \tag{26.}\]
wo das Zeichen des Index: ind. auf den Modul \(D(\alpha)\) sich bezieht. Setzt man zweitens in der Formel \Go{or-eq-1447-22}{(22.)} \(\varphi(\alpha)=D(\alpha)\), \(\psi(\alpha)=F(\alpha)\) und \(D(\alpha)=\varepsilon(\alpha) D_1(\alpha)\), wo \(D_1(\alpha)\) primär sein soll, und \(\varepsilon(\alpha)\) diejenige Einheit, welche aus \(D(\alpha)\) herausgehoben werden muß, damit es primär werde, so hat man:
\[\operatorname{Ind.} \varepsilon(\alpha)\equiv-D_1 C_{\lambda-1}+D_2 C_{\lambda-2}+D_4 C_{\lambda-4}+\ldots+D_{\lambda-3} C_3, \tag{27.}\]
wo der Index: Ind. auf den Modul \(F(\alpha)\) sich bezieht. Vergleicht man endlich die beiden Ausdrücke des \(\operatorname{ind.} E(\alpha)\) und des \(\operatorname{Ind.} \varepsilon(\alpha)\) mit der Congruenz \Go{or-eq-1442-17}{(17.)}, so hat man die gesuchte Umformung derselben, nämlich:
\[\operatorname{ind.} E(\alpha)\equiv\operatorname{Ind.} \varepsilon(\alpha), \mo{\lambda}, \tag{28.}\]
welche in den Legendreschen Zeichen so ausgedrückt wird:
\[\EqKey{or-eq-1449-29}\left(\frac{E(\alpha)}{D(\alpha)}\right)=\left(\frac{\varepsilon(\alpha)}{F(\alpha)}\right). \tag{29.}\]
Dieses Resultat kann nun vollständig so ausgesprochen werden:

(II.) \Sp{Die Congruenz, welcher eine jede complexe Zahl \(F(\alpha)\) genügen muß, wenn sie als Norm einer wirklichen complexen Zahl in \(w\) der Determinante \(D(\alpha)\) darstellbar ist, nämlich:}
\[D_{\lambda-1} C_1-D_{\lambda-2} C_2+D_{\lambda-3} C_3-\ldots-D_1 C_{\lambda-1}\equiv 0, \mo{\lambda},\]
\Sp{ist gleichbedeutend mit der Gleichung:}
\[\left(\frac{E(\alpha)}{D(\alpha)}\right)=\left(\frac{\varepsilon(\alpha)}{F(\alpha)}\right),\]
\Sp{in welcher \(E(\alpha)\) und \(\varepsilon(\alpha)\) diejenigen Einheiten bezeichnen, welche durch die Gleichungen}
\[F(\alpha)=E(\alpha) F_1(\alpha), \quad D(\alpha)=\varepsilon(\alpha) D_1(\alpha)\]
\Sp{bestimmt werden, in denen \(F_1(\alpha)\) und \(D_1(\alpha)\) primär sind.}

\NFolio{K52}{129}\Head{\SecMark{28-s15}{§ 15. Sätze über die genaue Anzahl der wirklich vorhandenen Gattungen der idealen Zahlen in z}§. 15.\NL Sätze über die genaue Anzahl der wirklich vorhandenen Gattungen der idealen Zahlen in \(z\).}
In den jetzt folgenden Untersuchungen wird eine besondere Art von complexen Primzahlen in \(\alpha\) auftreten, welche in einigen allgemeinen Sätzen Ausnahmen begründen, oder doch eine besondere Behandlung erfordern, nämlich die complexen Primzahlen, welche die besondere Eigenschaft haben, daß alle Einheiten für sie \(\lambda\)te Potenzreste sind. Wenn \(\psi(\alpha)\) eine complexe Primzahl dieser besonderen Art ist, so zeigt der bei \Go{or-eq-1448-24}{(24.)} \Go{or-28-s14}{§. 14}. gegebene Ausdruck des Index einer beliebigen Einheit, daß für dieselbe die Ausdrücke
\[\frac{d_0^3 l\psi(e^{v})}{dv^3}, \frac{d_0^5 l\psi(e^{v})}{dv^5}, \ldots \frac{d_0^{\lambda-2} l\psi(e^{v})}{dv^{\lambda-2}}, \frac{1-N\psi(\alpha)}{\lambda},\]
alle einzeln congruent Null sein müssen, nach dem Modul \(\lambda\), und umgekehrt, wenn diese Ausdrücke alle congruent Null sind, daß jede beliebige Einheit \(E(\alpha)\) ein \(\lambda\)ter Potenzrest von \(\psi(\alpha)\) ist. In Rücksicht auf dieses Verhalten gegen die Einheiten unterscheide ich darum zwei verschiedene Arten von complexen Primzahlen, und nenne diejenigen complexen Primzahlen in \(\alpha\), welche die besondere Eigenschaft haben, daß für sie alle Einheiten in \(\alpha\) \(\lambda\)te Potenzreste sind: \Sp{complexe Primzahlen der zweiten Art}, diejenigen aber, welche diese besondere Eigenschaft nicht haben, \Sp{complexe Primzahlen der ersten Art}.

Ich bemerke, daß in der Theorie der quadratischen Reste, wo es sich nur um gewöhnliche ganze Zahlen handelt, den hier als Primzahlen der ersten Art bezeichneten die Primzahlen von der Form \(4n+3\) entsprechen, dagegen den als Primzahlen der zweiten Art bezeichneten die Primzahlen von der Form \(4n+1\). Es giebt nämlich hier nur die beiden Einheiten \(+1\) und \(-1\), und diese sind für die Primzahlen der Form \(4n+1\) beide quadratische Reste, für die Primzahlen der Form \(4n+3\) aber ist \(-1\) ein Nichtrest.

Ich wende nun den im vorigen Paragraphen gefundenen Satz \Go{or-eq-1445-I}{(I.)} auf die Bestimmung der genauen Anzahl der Gattungen der idealen Zahlen in \(z\) \NFolio{K52}{130}an, und zwar zunächst für den Fall, daß die Determinante \(D(\alpha)\) nur \Sp{einen} Primfaktor enthält. Wenn die als Charaktere bezeichneten Größen
\[C_3, C_5, C_7, \ldots C_{\lambda-2}, C_{\lambda-1},\]
deren jede in Beziehung auf den Modul \(\lambda\) die Werthe \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\) haben kann, irgend wie gegeben sind, so kann man, da noch die Größen \(C_1\), \(C_2\), \(C_4\), \(\ldots\) \(C_{\lambda-3}\) verfügbar bleiben, diese im allgemeinen so wählen, daß der Congruenz
\[D_{\lambda-1} C_1-D_{\lambda-2} C_2+D_{\lambda-3} C_3-\ldots-D_1 C_{\lambda-1}\equiv 0, \mo{\lambda},\]
genügt wird. Nur in dem einen besonderen Falle wird dieß nicht möglich sein, wenn von den Größen \(C_1\), \(C_2\), \(C_4\), \(\ldots\) \(C_{\lambda-3}\) keine in dieser Congruenz vorkommt, also nur dann, wenn die Determinante \(D(\alpha)\) so beschaffen ist, daß für dieselbe die Größen
\[D_3, D_5, D_7, \ldots D_{\lambda-2}, D_{\lambda-1}\]
alle einzeln congruent Null sind. In diesem Falle können die genannten Charaktere einer idealen Zahl in \(z\), welche sich als wirkliche complexe Zahl in \(w\) darstellen läßt, nicht mehr alle beliebigen Werthe haben, sondern nur diejenigen Werthe, welche der Congruenz
\[D_{\lambda-3} C_3+D_{\lambda-5} C_5+\ldots+D_2 C_{\lambda-2}-D_1 C_{\lambda-1}\equiv 0, \mo{\lambda}, \tag{1.}\]
genügen. Für alle anderen Determinanten \(D(\alpha)\) aber, welche nicht diese besondere Eigenschaft haben, kann man, wie auch die Charaktere \(C_3\), \(C_5\), \(\ldots\) \(C_{\lambda-2}\), \(C_{\lambda-1}\) gegeben sein mögen, stets wirkliche complexe Zahlen in \(w\) finden, welche, als ideale Zahlen in \(z\) betrachtet, diese gegebenen Charaktere haben. Da die Anzahl dieser Einzelcharaktere gleich \(\mu=\frac{\lambda-1}{2}\) ist, und jeder die \(\lambda\) Werthe \(0\), \(1\), \(2\) \(\ldots\) \(\lambda-1\) haben kann, so folgt, daß die Anzahl aller Werthverbindungen derselben gleich \(\lambda^{\mu}\) ist, daß also \(\lambda^{\mu}\) Gattungen wirklich existiren, da man zu jeder derselben ideale Zahlen angeben kann, welche sie enthält. Da ferner nach dem Satze \Go{or-eq-1432-IV}{(IV.)} \Go{or-28-s13}{§. 13}, in dem vorliegenden Falle, wo die Determinante nicht mehr als \Sp{einen} Primfaktor enthält, nicht mehr als \(\lambda^{\mu}\) Gattungen existiren, so folgt, daß der mit \(K\) bezeichnete Charakter durch die Charaktere \(C_3\), \(C_5\), \(\ldots\) \(C_{\lambda-1}\) vollständig bestimmt ist, so daß alle idealen Zahlen in \(z\), welche dieselben Werthe dieser Charaktere haben, auch denselben Werth des Charakters \(K\) haben müssen. Der Ausnahmefall, in welchem \(D_3\), \(D_5\), \(\ldots\) \(D_{\lambda-1}\) alle congruent Null sind, \NFolio{K52}{131}\(\mo{\lambda}\), tritt nur dann, und immer dann ein, wenn die eine in der Determinante \(D(\alpha)\) enthaltene Primzahl eine complexe Primzahl der zweiten Art ist, denn diese Bedingungen stimmen mit den oben für die Primzahlen der zweiten Art angegebenen vollständig überein. Man hat also folgende zwei Sätze:

\LineKey{or-eq-1455-I}(I.) \Sp{Wenn die Determinante nur einen Primfaktor enthält, und zwar eine Primzahl der ersten Art, so ist die Anzahl der wirklich vorhandenen Gattungen der idealen Zahlen in \(z\) genau gleich \(\lambda^{\mu}\), also genau gleich dem \(\lambda\)ten Theile aller angebbaren Gesamtcharaktere, und der Charakter \(K\) ist durch die Charaktere \(C_3\), \(C_5\), \(\ldots\) \(C_{\lambda-1}\) vollständig bestimmt.}

\LineKey{or-eq-1456-II}(II.) \Sp{Unter derselben Voraussetzung enthält jede wirklich vorhandene Gattung solche ideale Zahlen in \(z\), welche sich als wirkliche complexe Zahlen in \(w\) darstellen lassen.}

Es soll nun weiter auch in dem Falle, wo die Determinante zwei verschiedene Primfaktoren enthält, untersucht werden, in wie weit es gelingt, die \(\lambda^{\mu+1}\) Gattungen, welche nach dem Satze \Go{or-eq-1432-IV}{(IV.)}, \Go{or-28-s13}{§. 13}. noch Statt haben können, durch solche ideale Zahlen in \(z\), welche sich als wirkliche complexe Zahlen in \(u\), \(u_1\) darstellen lassen, vollständig auszufüllen, und dadurch nachzuweisen, daß die Anzahl der wirklich vorhandenen Gattungen in diesem Falle genau gleich \(\lambda^{\mu+1}\) ist. Es sei nach der im \Go{or-28-s9}{§. 9}. eingeführten Bezeichnung
\[\EqKey{or-eq-1457-2}\begin{gathered} u^{\lambda}=e(\alpha) f(\alpha)^{m}, \quad u_1^{\lambda}=e_1(\alpha) f_1(\alpha)^{m_1} \\ D(\alpha)=u^{\lambda} u_1^{\lambda}, \quad w=u u_1 \\ F(u, u_1)=\sum\limits_{0}^{\lambda-1}{}_{k} A_k u^{|k-n|} u_1^{|k-n_1|} \end{gathered} \tag{2.}\]
wo \(|k-n|\) und \(|k-n_1|\) die kleinsten nicht negativen Reste von \(k-n\) und \(k-n_1\), nach dem Modul \(\lambda\), bezeichnen. Es sei ferner:
\[\begin{gathered} u^{n} u_1^{n_1} F(u, u_1)=F'(w) \\ N F'(w)=F'(\alpha), \quad N F(u, u_1)=F(\alpha), \\ e(\alpha) f(\alpha)^{m}=d(\alpha), \quad e_1(\alpha) f_1(\alpha)^{m_1}=\delta(\alpha), \end{gathered} \tag{3.}\] \NFolio{K52}{132}so ist
\[\EqKey{or-eq-1457-4}F'(\alpha)=d(\alpha)^{n} \delta(\alpha)^{n_1} F(\alpha). \tag{4.}\]

Weil nun \(F'(w)\) eine wirkliche complexe Zahl in \(w\) ist, deren Norm den Faktor \(\varrho\) nicht enthält, so findet für dieselbe die Congruenz des Satzes \Go{or-eq-1445-I}{(I.)} \Go{or-28-s14}{§. 14}. Statt:
\[\EqKey{or-eq-1458-5}D_{\lambda-1} C_1'-D_{\lambda-2} C_2'+D_{\lambda-3} C_3'-\ldots-D_1 C_{\lambda-1}'\equiv 0, \mo{\lambda}, \tag{5.}\]
in welcher
\[C_k'=\frac{d_0^{k} l F'(e^{v})}{dv^{k}}, \quad C_{\lambda-1}'=\frac{1-N F'(\alpha)}{\lambda}\]
gesetzt ist. Bezeichnet man dem entsprechend die Differenzialquotienten der Logarithmen für die complexen Zahlen \(d(\alpha)\) und \(\delta(\alpha)\) durch
\[\begin{gathered} d_k=\frac{d_0^{k} l d(e^{v})}{dv^{k}}, \quad d_{\lambda-1}=\frac{1-N d(\alpha)}{\lambda}, \\ \delta_k=\frac{d_0^{k} l\delta(e^{v})}{dv^{k}}, \quad \delta_{\lambda-1}=\frac{1-N\delta(\alpha)}{\lambda}, \end{gathered}\]
so hat man vermöge der Gleichung \Go{or-eq-1457-4}{(4.)}:
\[C_k'\equiv n d_k+n_1\delta_k+C_k, \mo{\lambda}, \tag{6.}\]
und vermöge der Gleichung \(D(\alpha)=d(\alpha) \delta(\alpha)\):
\[D_k\equiv d_k+\delta_k, \mo{\lambda}, \tag{7.}\]
für alle Werthe \(k=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\). Setzt man diese Ausdrücke in die Congruenz \Go{or-eq-1458-5}{(5.)} ein, indem man der Einfachheit wegen die Summenzeichen gebraucht, so hat man
\[\sum\limits_{1}^{\lambda-1}{}_{k} (-1)^{k} (d_{\lambda-k}+\delta_{\lambda-k}) (C_k+n d_k+n_1\delta_k)\equiv 0, \mo{\lambda}, \tag{8.}\]
und wenn die Multiplikation unter dem Summenzeichen ausgeführt wird:
\[\begin{aligned} \sum (-1)^{k} (d_{\lambda-k}+\delta_{\lambda-k}) C_k+n\sum (-1)^{k} d_{\lambda-k} d_k+n\sum (-1)^{k} \delta_{\lambda-k} d_k \\ +n_1\sum (-1)^{k} d_{\lambda-k} \delta_k+n_1\sum (-1)^{k} \delta_{\lambda-k} \delta_k\equiv 0, \mo{\lambda}. \end{aligned}\]
Die zweite und fünfte dieser Summen verschwinden von selbst, weil in ihnen die vom Anfange und vom Ende gleich weit entfernten Glieder gleich sind und entgegengesetzte Vorzeichen haben, die vierte Summe aber ist gleich der dritten mit entgegengesetzten Vorzeichen, wie man sogleich sieht, wenn man in derselben \(k-\lambda\Sic{716}\) statt \(k\) setzt. Man hat daher folgende Congruenz, \NFolio{K52}{133}welcher alle complexen Zahlen \(F(\alpha)\) genügen müssen, die sich als Normen von wirklichen complexen Zahlen in \(u\), \(u_1\) darstellen lassen:
\[\EqKey{or-eq-1458-9}\sum (-1)^{k} (d_{\lambda-k}+\delta_{\lambda-k}) C_k+(n-n_1) \sum (-1)^{k} \delta_{\lambda-k} d_k\equiv 0, \mo{\lambda}. \tag{9.}\]
Um diese Congruenz in einer übersichtlicheren Form darzustellen, führe ich folgende abgekürzte Bezeichnungen der auch in dem Folgenden mehrfach wiederkehrenden Ausdrücke ein:
\[\EqKey{or-eq-1458-10}\begin{aligned} mS&\equiv-d_{\lambda-1} C_1+d_{\lambda-2} C_2+d_{\lambda-4} C_4+\ldots+d_3 C_{\lambda-3}, \\ m_1 S_1&\equiv-\delta_{\lambda-1} C_1+\delta_{\lambda-2} C_2+\delta_{\lambda-4} C_4+\ldots+\delta_3 C_{\lambda-3}, \\ ms&\equiv-d_{\lambda-1} \delta_1+d_{\lambda-2} \delta_2+d_{\lambda-4} {}_4\delta\Sic{717}+\ldots+d_3 \delta_{\lambda-3}, \quad \mo{\lambda}. \\ m_1 s_1&\equiv-\delta_{\lambda-1} d_1+\delta_{\lambda-2} d_2+\delta_{\lambda-4} d_4+\ldots+\delta_3 d_{\lambda-3}, \\ T&\equiv-(d_1+\delta_1) C_{\lambda-1}+(d_2+\delta_2) C_{\lambda-2}+(d_4+\delta_4) C_{\lambda-4}+ \\ &\quad +\ldots+(d_{\lambda-3}+\delta_{\lambda-3}) C_3. \end{aligned} \tag{10.}\]
Vermittelst dieser Zeichen stellt sich die gefundene Congruenz \Go{or-eq-1458-9}{(9.)} in folgender Weise dar:
\[\EqKey{or-eq-1458-11}T-mS-m_1 S_1+(n-n_1) (ms-m_1 s_1)\equiv 0, \mo{\lambda}. \tag{11.}\]

Es ist nun auch umgekehrt zu zeigen, wenn die Werthe der Größen \(C_1\), \(C_2\), \(C_3\), \(C_4\), \(\ldots\) \(C_{\lambda-1}\) und der Zahlen \(n\) und \(n_1\) irgend wie gegeben sind, mit der einzigen Bedingung, daß sie dieser Congruenz \Go{or-eq-1458-11}{(11.)} genügen, daß man stets eine wirkliche complexe Zahl in \(u\), \(u_1\), \(F(u, u_1)\) finden kann, welcher diese Werthe angehören. Man kann zunächst, wie oben gezeigt worden ist, immer wirkliche complexe Zahlen \(F'(w)\) finden, denen die Werthe \(C_1'\), \(C_2'\), \(C_3'\), \(\ldots\) \(C_{\lambda-1}'\) angehören, wenn dieselben irgend wie so gegeben sind, daß sie der Congruenz \Go{or-eq-1458-5}{(5.)} genügen. Ist nun \(F'(w)\) eine solche passende Zahl, so ist allgemein \(F'(w)+\varrho\psi(w)\) eine complexe Zahl, welche dieselben Werthe der Größen \(C_1'\), \(C_2'\), \(C_3'\), \(\ldots\) \(C_{\lambda-1}'\) giebt, wo \(\psi(w)\) vollständig beliebig ist; denn es ist die Norm von \(F'(w)+\varrho\psi(w)\) der Norm von \(F'(w)\) congruent, nach dem Modul \(\lambda\varrho\). Die beliebige Zahl \(\psi(w)\) kann nun immer so bestimmt werden, daß in der complexen Zahl \(F'(w)+\varrho\psi(w)\) die ersten \(n\) Coefficienten durch \(u^{\lambda}=d(\alpha)\) theilbar sind, der \(n+1\)te aber nicht theilbar durch \(f(\alpha)\), und daß die ersten \(n_1\) Coefficienten durch \(u_1^{\lambda}=\delta(\alpha)\) theilbar sind, der \(n_1+1\)te aber nicht theilbar durch \(f_1(\alpha)\). Hierdurch wird aber
\[F'(w)+\varrho\psi(w)=u^{n} u_1^{n_1} F(u, u_1),\] \NFolio{K52}{134}und die Congruenz \Go{or-eq-1458-5}{(5.)} geht in die Congruenz \Go{or-eq-1458-11}{(11.)} über, welche letztere darum die nothwendige und hinreichende Bedingung giebt, daß wirkliche complexe Zahlen \(F(u, u_1)\) existiren, denen gegebene Werthe von \(C_1\), \(C_2\), \(C_3\), \(\ldots\) \(C_{\lambda-1}\), \(n\) und \(n_1\) angehören.

Ich ziehe nun auch einen der beiden mit \(K\) und \(K_1\) bezeichneten Charaktere mit in Betracht, welche in dem vorliegenden Falle Statt haben, wo die Determinante die beiden verschiedenen Primfaktoren \(f(\alpha)\) und \(f_1(\alpha)\) enthält. Der Charakter \(K\) ist definirt durch die Gleichung
\[\EqKey{or-eq-1460-12}\left(\frac{F_1(\alpha)}{f(a)}\Sic{718}\right)=\alpha^{K}, \tag{12.}\]
in welcher \(F_1(\alpha)\) die complexe Zahl \(F(\alpha)=N F(u, u_1)\) in ihrer primären Form bezeichnet. Da nämlich die Charaktere für die Normen der idealen Zahlen in \(z\) Statt haben, von welchen festgesetzt worden ist, daß sie stets in der primären Form genommen werden sollen, so ist in dieser Bestimmung des Charakters \(K\) die Norm der idealen Zahl in \(z\) nicht in der, gewöhnlich nicht primären Form zu nehmen, in welcher sie als Norm der wirklichen Zahl \(F(u, u_1)\) erhalten wird, sondern auf die primäre Form zu bringen.

Aus der bei \Go{or-eq-1457-2}{(2.)} gegebenen Form der complexen Zahl \(F(u, u_1)\), in welcher das \(n+1\)te Glied: \(A_n u_1^{|n-n_1|}\) das einzige ist, welches \(u\) nicht enthält, folgt nun, daß in der Norm \(N F(u, u_1)\) das Glied \(A_n^{\lambda} u^{|n-n_1|\lambda}\Sic{719}\) das einzige sein muß, welches \(u^{\lambda}\) nicht enthält, man hat daher die Congruenz:
\[F(\alpha)\equiv A_n^{\lambda} \delta(\alpha)^{|n-n_1|}, \mo{d(\alpha)},\]
welche folgende Gleichung giebt:
\[\left(\frac{F(\alpha)}{d(\alpha)}\right)=\left(\frac{\delta(\alpha)}{d(\alpha)}\right)^{n-n_1}. \tag{13.}\]
Man kann nun, weil \(d(\alpha)=e(\alpha) f(\alpha)^{m}\) ist, die Gleichung \Go{or-eq-1460-12}{(12.)} auch in folgende Form setzen:
\[\left(\frac{F_1(\alpha)}{d(\alpha)}\right)=\alpha^{mK}, \tag{14.}\]
und erhält so, indem man die in diesen beiden Gleichungen enthaltenen Legendreschen Zeichen für das nicht primäre \(F(\alpha)\) und für das zugehörige primäre \(F_1(\alpha)\) nach der Formel \Go{or-eq-1447-23}{(23.)} \Go{or-28-s14}{§. 14}. aufeinander zurückführt:
\[\left(\frac{\delta(\alpha)}{d(\alpha)}\right)^{n-n_1}=\alpha^{mK-d_{\lambda-1} C_1+d_{\lambda-2} C_2+d_{\lambda-4} C_4+\ldots+d_3 C_{\lambda-3}}\] \NFolio{K52}{135}und wenn man von dem bei \Go{or-eq-1458-10}{(10.)} angegebenen abgekürzten Zeichen Gebrauch macht:
\[\EqKey{or-eq-1461-15}\left(\frac{\delta(\alpha)}{d(\alpha)}\right)^{n-n_1}=\alpha^{mK+mS}. \tag{15.}\]
Ich nehme nun die in \(\delta(\alpha)\) enthaltene Primzahl \(f_1(\alpha)\) primär, also auch \(f_1(\alpha)^{m_1}\) primär, und drücke wieder nach der Formel \Go{or-eq-1447-23}{(23.)} \Go{or-28-s14}{§. 14}. das Legendresche Zeichen der Gleichung \Go{or-eq-1461-15}{(15.)} für das nichtprimäre \(\delta(\alpha)\) durch das entsprechende Zeichen für das zugehörige primäre \(f_1(\alpha)^{m_1}\) aus, so ist:
\[\left(\frac{\delta(\alpha)}{d(\alpha)}\right)=\left(\frac{f_1(\alpha)}{d(\alpha)}\right)^{m_1} \alpha^{-d_{\lambda-1} \delta_1+d_{\lambda-2} \delta_2+d_{\lambda-4} \delta_4+\ldots+d_3 \delta_{\lambda-3}}\]
und wenn von dem bei \Go{or-eq-1458-10}{(10.)} angegebenen abgekürzten Zeichen Gebrauch gemacht wird:
\[\EqKey{or-eq-1461-16}\left(\frac{\delta(\alpha)}{d(\alpha)}\right)=\left(\frac{f_1(\alpha)}{d(\alpha)}\right)^{m_1} \alpha^{ms}. \tag{16.}\]
Weil nun \(d(\alpha)=e(\alpha) f(\alpha)^{m}\) ist, so ist
\[\left(\frac{f_1(\alpha)}{d(\alpha)}\right)=\left(\frac{f_1(\alpha)}{f(\alpha)}\right)^{m},\]
und wenn
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\alpha^{i}\]
gesetzt wird, so erhält man aus den Gleichungen \Go{or-eq-1461-15}{(15.)} und \Go{or-eq-1461-16}{(16.)} die Congruenz
\[\EqKey{or-eq-1461-17}K+S\equiv(n-n_1) (m_1 i+s), \mo{\lambda}. \tag{17.}\]

Vermittelst der beiden Congruenzen \Go{or-eq-1458-11}{(11.)} und \Go{or-eq-1461-17}{(17.)} kann nun die Frage: ob es möglich ist für jede der \(\lambda^{\mu+1}\) Werthverbindungen, welche die Charaktere \(C_3\), \(C_5\), \(\ldots\) \(C_{\lambda-1}\) und \(K\) haben können, eine ideale Zahl in \(z\) zu finden, welche sich als wirkliche complexe Zahl in \(u\), \(u_1\) darstellen läßt, vollständig gelöst werden; denn wenn für alle möglichen gegebenen Werthe der Charaktere \(C_3\), \(C_5\), \(\ldots\) \(C_{\lambda-1}\) und \(K\) die verfügbar bleibenden Werthe der Größen \(C_1\), \(C_2\), \(C_4\), \(\ldots\) \(C_{\lambda-3}\) und der Zahl \(n-n_1\) sich so bestimmen lassen, daß diesen beiden Congruenzen genügt wird, und auch nur unter dieser Bedingung, giebt es für alle Werthverbindungen dieser Charaktere auch wirkliche complexe Zahlen in \(u\), \(u_1\). Bei der großen Anzahl der verfügbar bleibenden Größen, nämlich \(\mu+1\), mittelst deren man nur zwei Congruenzen zu \NFolio{K52}{136}genügen hat, ist klar, daß die Aufgabe im Allgemeinen immer lösbar sein wird, und daß wieder nur gewisse besondere Werthe der Determinante \(D(\alpha)\) Ausnahmen begründen können. Für den Zweck der gegenwärtigen Abhandlung ist es nicht erforderlich, diese Ausnahmen einzeln zu erörtern, es reicht vielmehr hin, nur den einen Fall vollständig zu untersuchen, wo von den beiden in der Determinante enthaltenen Primzahlen \(f(\alpha)\) und \(f_1(\alpha)\) in Beziehung auf die Einheiten die eine der ersten Art, die andere der zweiten Art angehört, uud\Sic{720} wo die Primzahl der ersten Art \(f_1(\alpha)\) Nichtrest der Primzahl der zweiten Art \(f(\alpha)\) ist.

In diesem besonderen Falle hat man, weil in Beziehung auf \(f(\alpha)\) und darum auch in Beziehung auf \(d(\alpha)\) alle Einheiten \(\lambda\)te Potenzreste sind:
\[d_3\equiv 0, \quad d_5\equiv 0, \quad \ldots d_{\lambda-2}\equiv 0, \quad d_{\lambda-1}\equiv 0, \mo{\lambda},\]
und darum
\[S\equiv 0\text{ und }s\equiv 0, \mo{\lambda},\]
die beiden Congruenzen \Go{or-eq-1458-11}{(11.)} und \Go{or-eq-1461-17}{(17.)} nehmen daher folgende einfachere Formen an:
\[\EqKey{or-eq-1463-18}\EqKey{or-eq-1463-19}\begin{array}{lr} \text{(18.)}&T-m_1 S_1-(n-n_1) m_1 s_1\equiv 0, \\ \text{(19.)}&K-(n-n_1) m_1 i\equiv 0, \end{array} \quad \mo{\lambda}.\]
Weil nach der Voraussetzung \(f_1(\alpha)\) Nichtrest von \(f(\alpha)\) ist, so ist \(i\) nicht \(\equiv 0, \mo{\lambda}\), und da auch \(m_1\) nicht durch \(\lambda\) theilbar ist, so folgt, daß der Congruenz \Go{or-eq-1463-19}{(19.)} durch passende Bestimmung der Zahl \(n-n_1\) immer genügt werden kann. In der Congruenz \Go{or-eq-1463-18}{(18.)} kommen nun die noch verfügbaren Größen \(C_1\), \(C_2\), \(C_4\), \(\ldots\) \(C_{\lambda-3}\) alle nur lineär vor, sie wird also durch dieselben stets erfüllt werden können, wenn diese nicht alle aus der Congruenz dadurch verschwinden, daß die Größen, mit denen sie multiplicirt sind, alle einzeln congruent Null sind. Diese Größen, mit denen sie behaftet vorkommen, sind folgende: \(d_3+\delta_3\), \(d_5+\delta_5\), \(\ldots\) \(d_{\lambda-2}+\delta_{\lambda-2}\), \(d_{\lambda-1}+\delta_{\lambda-1}\) oder weil \(d_3\), \(d_5\), \(\ldots\) \(d_{\lambda-2}\), \(d_{\lambda-1}\) alle congruent Null sind, \(\delta_3\), \(\delta_5\), \(\ldots\) \(\delta_{\lambda-2}\), \(\delta_{\lambda-1}\), und da \(f_1(\alpha)\) nach der Voraussetzung eine Primzahl der ersten Art ist, so sind dieselben nicht alle congruent Null, es kann also auch der Congruenz \Go{or-eq-1463-18}{(18.)} immer genügt werden. Man kann also zu jeder der \(\lambda^{\mu+1}\) Werthverbindungen, welche die Charaktere \(C_3\), \(C_5\), \(\ldots\) \(C_{\lambda-1}\) und \(K\) haben können, zugehörige ideale Zahlen in \(z\) angeben, und zwar solche, \NFolio{K52}{137}welche als wirkliche complexe Zahlen in \(u\), \(u_1\) darstellbar sind. Es existiren also \(\lambda^{\mu+1}\) Gattungen der idealen Zahlen in \(z\) als wirklich vorhandene, und da nach dem Satze \Go{or-eq-1432-IV}{(IV.)}, \Go{or-28-s13}{§. 13}. in dem gegenwärtigen Falle, wo die Determinante zwei verschiedene Primzahlen enthält, nicht mehr als \(\lambda^{\mu+1}\) wirklich vorhanden sein können, so folgt, daß dieß die genaue Anzahl derselben ist. Man hat demnach folgende zwei Sätze:

\LineKey{or-eq-1464-III}(III.) \Sp{Wenn die Determinante zwei verschiedene Primfaktoren enthält, und zwar einen der ersten Art \(f_1(\alpha)\) und einen der zweiten Art \(f(\alpha)\), und wenn \(f_1(\alpha)\) in der primären Form ein Nichtrest von \(f(\alpha)\) ist, so ist die Anzahl der wirklich vorhandenen Gattungen der idealen Zahlen in \(z\) genau gleich \(\lambda^{\mu+1}\), also genau gleich dem \(\lambda\)ten Theile aller angebbaren Gesamtcharaktere, und der Charakter \(K_1\) ist durch die Charaktere \(C_3\), \(C_5\), \(\ldots\) \(C_{\lambda-1}\) und \(K\) vollständig bestimmt.}

\LineKey{or-eq-1465-IV}(IV.) \Sp{Unter denselben Voraussetzungen enthält jede wirklich vorhandene Gattung solche ideale Zahlen in \(z\), welche sich als wirkliche complexe Zahlen in \(u\), \(u_1\) darstellen lassen.}

\Head{\SecMark{28-s16}{§ 16. Allgemeine Bestimmung der genauen Anzahl der wirklich vorhandenen Gattungen für die idealen Zahlen in z}§. 16.\NL Allgemeine Bestimmung der genauen Anzahl der wirklich vorhandenen Gattungen für die idealen Zahlen in \(z\).}
Die vollständige Erledignng\Sic{721} der Frage nach der wahren Anzahl der wirklich vorhandenen Gattungen der idealen Zahlen in \(z\), namentlich auch für diejenigen Determinanten, welche in den im vorigen Paragraphen gegebenen Sätzen Ausnahmen begründen, kann mit den daselbst angewandten Mitteln, nämlich mit Hülfe derjenigen idealen Zahlen in \(z\), welche sich als wirkliche complexe Zahlen in \(w\) oder \(u\), \(u_1\), \(u_2\) \(\ldots\) darstellen lassen, nicht geleistet werden; weil für gewisse Determinanten in der That solche Gattungen existiren, denen keine, als wirkliche Zahl in \(w\) oder in \(u\), \(u_1\), \(u_2\) \(\ldots\) darstellbare, ideale Zahl in \(z\) angehört. Die wahre Anzahl der wirklich vorhandenen Gattungen ist auch in diesen Fällen immer genau gleich dem \(\lambda\)ten Theile aller angebbaren Gesamtcharaktere, nach der Methode aber, durch welche ich die Richtigkeit dieses Satzes begründet habe, sind zu dem \NFolio{K52}{138}Beweise desselben die Reciprocitätsgesetze selbst erforderlich. Dessenungeachtet will ich diese Untersuchung hier so weit durchführen, daß sie durch den nachher zu gebenden Beweis der Reciprocitätsgesetze vollständig abgeschlossen wird, und zwar hauptsächlich aus dem Grunde, weil der Hauptsatz, auf welchem diese Methode beruht, auch in dem Beweise der Reciprocitätsgesetze seine Anwendung finden wird. Dieser jetzt zu beweisende Satz ist folgender:

\LineKey{or-eq-1468-I}(I.) \Sp{Wenn \(F(\alpha)\), \(F_1(\alpha)\), \(F_2(\alpha)\) \(\ldots\) \(F_{n-1}(\alpha)\) wirkliche complexe Zahlen sind, welche die eine Bedingung erfüllen, daß das Produkt}
\[F(\alpha)^{m} F_1(\alpha)^{m_1} F_2(\alpha)^{m_2} \ldots F_{n-1}(\alpha)^{m_{n-1}}\]
\Sp{für ganzzahlige Werthe der Exponenten \(m\), \(m_1\), \(m_2\) \(\ldots\) \(m_{n-1}\) nicht anders eine \(\lambda\)te Potenz werden kann, als wenn diese Exponenten alle congruent Null sind, nach dem Modul \(\lambda\), so giebt es stets unendlich viele verschiedene Primzahlen \(\varphi(\alpha)\), in Beziehung auf welche die Indices der complexen Zahlen \(F(\alpha)\), \(F_1(\alpha)\), \(\ldots\) \(F_{n-1}(\alpha)\) beliebig gegebenen Zahlen proportional sind, nach dem Modul \(\lambda\).}

Um diesen Satz zu beweisen, wende ich die Methode von Hrn. \Name{Dirichlet} an, durch welche derselbe den Satz bewiesen hat, daß in jeder arithmetischen Reihe, in welcher nicht alle Glieder einen gemeinschaftlichen Faktor haben, unendlich viele Primzahlen enthalten sind. Ich setze
\[\EqKey{or-eq-1469-1}F(\alpha)^{b} F_1(\alpha)^{b_1} F_2(\alpha)^{b_2} \ldots F_{n-1}(\alpha)^{b_{n-1}}=D(\alpha) \tag{1.}\]
und bilde das unendliche Produkt:
\[\prod \left(1-\frac{\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)^{k}}{(N\varphi(\alpha))^{s}}\right)^{-1}=L_k, \tag{2.}\]
in welchem das Produktzeichen \(\prod\) auf alle unendlich vielen verschiedenen Primzahlen \(\varphi(\alpha)\) sich bezieht, mit Ausschluß der in \(\varrho D(\alpha)\) enthaltenen, welches Produkt bereits im \Go{or-28-s6}{§. 6}., bei der Untersuchung der Klassenanzahl der idealen complexen Zahlen in \(w\), seine Anwendung gefunden hat.

Der Logarithmus von \(L_k\) entwickelt giebt:
\NFolio{K52}{139}\[\EqKey{or-eq-1470-3}\begin{aligned} \operatorname{log.} L_k=\sum \frac{\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)^{k}}{(N\varphi(\alpha))^{s}}+\frac{1}{2} \sum \frac{\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)^{2k}}{(N\varphi(\alpha))^{2s}}+ \\ +\frac{1}{3} \sum \frac{\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)^{3k}}{(N\varphi(\alpha))^{3s}}+\ldots \end{aligned} \tag{3.}\]
wo die Summenzeichen auf alle verschiedenen, nicht in \(D(\alpha)\) enthaltenen Primzahlen \(\varphi(\alpha)\) zu beziehen sind. Alle diese Summen, mit Ausschluß der ersten, haben die Eigenschaft, daß sie für \(s=1\) nur endliche bestimmte Werthe haben, selbst dann, wenn \(D(\alpha)\) eine \(\lambda\)te Potenz ist, wo \(\frac{D(\alpha)}{\varphi(\alpha)}\Sic{722}\) stets den Werth Eins hat, denn in den Nennern der Brüche, aus welchen sie bestehen, kommen nur die Quadrate oder Cuben oder höhere Potenzen der nichtcomplexen Primzahlen vor, und zwar jede derselben nur \(\lambda\) mal, weil es nicht mehr als \(\lambda\) conjugirte Primzahlen \(\varphi(\alpha)\) giebt, welche dieselbe Norm haben. Wenn daher mit \(G(s)\) eine jede beliebige eindeutige Funktion von \(s\) bezeichnet wird, welche in den Grenzen \(s=1\) bis \(s=\infty\) continuirlich ist, und auch für \(s=1\) einen endlichen bestimmten Werth behält, so kann die Gleichung \Go{or-eq-1470-3}{(3.)} einfacher so dargestellt werden:
\[\EqKey{or-eq-1470-4}\operatorname{log.} L_k=\sum \frac{\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)^{k}}{(N\varphi(\alpha))^{s}}+G(s). \tag{4.}\]

Wenn nun der Kürze wegen folgender, aus den in \(D(\alpha)\) enthaltenen Zahlen \(b\), \(b_1\), \(b_2\), \(\ldots\) \(b_{n-1}\) und aus anderen \(n\) Zahlen \(c\), \(c_1\), \(c_2\), \(\ldots\) \(c_{n-1}\) gebildete Ausdruck:
\[bc+b_1 c_1+b_2 c_2+\ldots\Sic{723} b_{n-1} c_{n-1} \tag{5.}\]
mit \(C\) bezeichnet wird, und man multiplicirt die Gleichung \Go{or-eq-1470-4}{(4.)} mit \(\alpha^{-C}\), und nimmt sodann die Summe für alle Werthe des \(b=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\), \(b_1=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\) u. s. w. so erkennt man zunächst, weil
\[\begin{aligned} \alpha^{-C} \left(\frac{D(\alpha)}{\varphi(\alpha)}\right)^{k}=\alpha^{-bc} \left(\frac{F(\alpha)}{\varphi(\alpha)}\right)^{bk}\cdot\alpha^{-b_1 c_1} \left(\frac{F_1(\alpha)}{\varphi(\alpha)}\right)^{b_1 k} \ldots \\ \ldots \alpha^{-b_{n-1} c_{n-1}} \left(\frac{F_{n-1}(\alpha)}{\varphi(\alpha)}\right)^{b_{n-1} k}, \end{aligned}\]
daß die, in Beziehung auf die angegebenen Werthe der Zahlen \(b\), \(b_1\), \(b_2\), \NFolio{K52}{140}\(\ldots\) \(b_{n-1}\) genommene Summe dieses Ausdrucks immer gleich Null wird, wenn nicht gleichzeitig
\[\EqKey{or-eq-1471-6}\left(\frac{F(\alpha)}{\varphi(\alpha)}\right)^{k}=\alpha^{c}, \quad \left(\frac{F_1(\alpha)}{\varphi(\alpha)}\right)^{k}=\alpha^{c_1} \ldots \left(\frac{F_{n-1}(\alpha)}{\varphi(\alpha)}\right)^{k}=\alpha^{c_{n-1}}, \tag{6.}\]
daß aber, wenn diese Gleichungen zugleich Statt haben, diese Summe gleich \(\lambda^{n}\) ist. Es folgt dieß unmittelbar daraus, daß die Legendreschen Zeichen nur Potenzen von \(\alpha\) sind, und daß \(1+\alpha^{r}+\alpha^{2r}+\ldots+\alpha^{(\lambda-1)r}\) gleich Null ist, wenn \(r\) nicht durch \(\lambda\) theilbar ist, aber gleich \(\lambda\), wenn \(r\) durch \(\lambda\) theilbar ist. Man hat daher:
\[S\alpha^{-C} \operatorname{log.} L_k=\lambda^{n}\sum \frac{1}{(N\varphi(\alpha))^{s}}+G(s), \tag{7.}\]
wo das Summenzeichen \(S\) auf alle Werthe der in \(C\) und \(L_k\) enthaltenen Zahlen \(b=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\), \(b_1=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\) u. s. w. sich bezieht, das Summenzeichen \(\sum\) aber auf alle diejenigen Primzahlen \(\varphi(\alpha)\), welche den bei \Go{or-eq-1471-6}{(6.)} gegebenen Bedingungen genügen, und wo \(G(s)\) eine Funktion von \(s\) von derselben Beschaffenheit ist, als die oben mit demselben Zeichen belegte. Endlich gebe ich noch der unbestimmten Zahl \(k\) die Werthe \(1\), \(2\), \(3\) \(\ldots\) \(\lambda-1\) und summire, so wird:
\[S\alpha^{-C} \operatorname{log.} (L_1, L_2, L_3\Sic{724} \ldots L_{\lambda-1})=\lambda^{n}\sum \frac{1}{(N\varphi(\alpha))^{s}}+G(s), \tag{8.}\]
wo das Summenzeichen \(\sum\) auf alle diejenigen complexen Primzahlen \(\psi\Sic{725}(\alpha)\) sich erstreckt, welche den Bedingungen \Go{or-eq-1471-6}{(6.)}, für irgend welche Werthe des \(k=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\) genügen.

Das Produkt \(L_1 L_2 L_3 \ldots L_{\lambda-1}\) ist, wie im \Go{or-28-s6}{§. 6}. gezeigt worden ist, für den Werth \(s=1\) ein Faktor der Klassenanzahl aller idealen Zahlen in \(w\) der Determinante \(D(\alpha)\), welche den bei \Go{or-eq-1469-1}{(1.)} angegebenen Werth hat. Dieses Produkt ist daher für \(s=1\) immer endlich, sobald \(D(\alpha)\) die einzige Bedingung erfüllt, welche bei der Entwickelung dieser Klassenanzahl gemacht worden ist, nämlich, daß die Determinante nicht eine vollständige \(\lambda\)te Potenz sei, in welchem Falle von complexen Zahlen in \(w\) gar nicht die Rede sein kann. Nach der Voraussetzung des Satzes ist aber \(D(\alpha)\) niemals eine \(\lambda\)te Potenz, wenn nicht alle Exponenten \(b\), \(b_1\), \(b_2\), \(\ldots\) \(b_{n-1}\) einzeln congruent Null sind, nach dem Modul \(\lambda\); darum ist das eine Glied der Summe \(S\), für welches \(b=0\), \(b_1=0\), \(b_2=0\),\Sic{726} \(b_{n-1}=0\) ist, das einzige, welches für \(s=1\) nicht einen endlichen Werth behalten muß. Wirft man nun alle \NFolio{K52}{141}die Glieder dieser Summe, von denen fest steht, daß sie für \(s=1\) endliche Werthe behalten, auf die andere Seite der Gleichung und vereinigt sie dort mit den durch \(G(s)\) bezeichneten Theilen, so hat man, weil das unendliche Produkt \(L_k\) für \(D(\alpha)=1\) dasselbe ist als \(L_0\):
\[(\lambda-1) \operatorname{log.} L_0=\lambda^{n}\sum \frac{1}{(N\varphi(\alpha))^{s}}+G(s). \tag{9.}\]
Läßt man nun \(s\) bis zur Gränze \(s=1\) abnehmen, so wird \(L_0\) unendlich groß, wie im \Go{or-28-s6}{§. 6}. gezeigt worden ist, \(G(s)\) aber bleibt endlich; darum muß die Summe \(\sum\), welche sich auf die Primzahlen \(\varphi(\alpha)\) bezieht unendlich groß werden, es muß also unendlich viele Primzahlen \(\varphi(\alpha)\) geben, welche den bei \Go{or-eq-1471-6}{(6.)} angegebenen Bedingungen, für gewisse Werthe des \(k=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\) genügen. Setzt man diese Bedingungen, indem man anstatt der Legendreschen Zeichen die Indices anwendet, welche sich auf die Primzahl \(\varphi(\alpha)\) als Modul beziehen, in die Form
\[k\operatorname{Ind.} F(\alpha)\equiv c, \quad k\operatorname{Ind.} F_1(\alpha)\equiv c_1, \ldots k\operatorname{Ind.} F_{n-1}(\alpha)\equiv c_{n-1}, \mon{\lambda}. \tag{10.}\]
so hat man die Indices dieser complexen Zahlen \(F(\alpha)\), \(F_1(\alpha)\) \(\ldots\) \(F_{n-1}(\alpha)\) proportional den beliebig gegebenen Zahlen \(c\), \(c_1\), \(\ldots\) \(c_{n-1}\), nach dem Modul \(\lambda\), was zu beweisen war.

Um den gefundenen Satz auf die Frage wegen der wahren Anzahl der wirklich vorhandenen Gattungen der idealen Zahlen in \(z\) anzuwenden, nehme ich für die Zahlen \(F(\alpha)\), \(F_1(\alpha)\), \(F_2(\alpha)\) \(\ldots\) \(F_{n-1}(\alpha)\) folgende \(\mu+r\):
\[\EqKey{or-eq-1473-11}\Sic{727}E_1(\alpha), E_2(\alpha), \ldots E_{\mu-1}(\alpha), f(\alpha)^{m}, f_1(\alpha)^{m_1}, \ldots f_{r-1}(\alpha)^{m_{r-1}} \tag{11.}\]
wo \(E_n(\alpha)\) folgende zusammengesetzte Kreistheilungseinheit bezeichnet:
\[E_n(\alpha)=e(\alpha)e(\alpha^{\gamma})^{\gamma^{-2n}} e(\alpha^{\gamma^{2}})^{\gamma^{-4n}} \ldots e(\alpha^{\gamma^{\mu-1}})^{\gamma^{-2(\mu-1)n}}, \tag{12.}\]
von welcher ich in der Abhandlung über die Ergänzungssätze zu den allgemeinen Reciprocitätsgesetzen bewiesen habe, daß ihr Index in Beziehung auf die Primzahl \(\varphi(\alpha)\) folgenden Werth hat:
\[\EqKey{or-eq-1473-13}\operatorname{Ind.} E_n(\alpha)\equiv (-1)^{n}(\gamma^{2n}-1)\frac{B_n}{4n} \frac{d_0^{\lambda-2n}l\varphi(e^{v})}{dv^{\lambda-2n}}, \mo{\lambda}. \tag{13.}\]
wenn \(B_n\) die \(n\)te Bernoullische Zahl ist, und \(\gamma\) die in \(E_n(\alpha)\) enthaltene, primitive Wurzel der Primzahl \(\lambda\); wo ferner \(f(\alpha)\), \(f_1(\alpha)\), \(\ldots\) \(f_{r-1}(\alpha)\) verschiedene \NFolio{K52}{142}Primzahlen sind, welche alle primär genommen werden sollen, und die Exponenten \(m\), \(m_1\), \(\ldots\) \(m_{r-1}\) so beschaffen, daß diese Potenzen wirklich werden, wenn die complexen Zahlen selbst ideal sind. Diese \(\mu+r\) wirklichen complexen Zahlen erfüllen die in dem Satze ausgesprochene Bedingung, daß ein Produkt von Potenzen derselben nicht eine \(\lambda\)te Potenz sein kann, ohne daß die Exponenten der Potenzen alle einzeln durch \(\lambda\) theilbar sind. Wenn nämlich das Produkt:
\[\begin{gathered}\alpha^{b} E_1(\alpha)^{b_1} E_2(\alpha)^{b_2} \ldots E_{\mu-1}(\alpha)^{b_{\mu-1}} f(\alpha)^{b_{\mu}m} f_1(\alpha)^{b_{\mu+1}m_1} \ldots \\ \ldots f_{r-1}(\alpha)^{b_{\mu+r-1}m_{r-1}}\end{gathered} \tag{14.}\]
eine \(\lambda\)te Potenz sein soll, so müssen zunächst, weil \(f(\alpha)\), \(f_1(\alpha)\), \(\ldots\) \(f_{r-1}(\alpha)\) verschiedene Primzahlen sind, \(b_{\mu}\), \(b_{\mu+1}\), \(\ldots\) \(b_{\mu+r-1}\) alle Vielfache von \(\lambda\) sein, weil \(m\), \(m_1\) \(\ldots\) \(m_{r-1}\) nicht durch \(\lambda\) theilbar sind; ferner muß \(b\) ein Vielfaches von \(\lambda\) sein, weil die \(\lambda\)te Potenz einer wirklichen complexen Zahl in \(\alpha\) nothwendig einer nichtcomplexen Zahl congruent ist nach dem Modul \(\lambda\) und weil, wenn \(b\) nicht durch \(\lambda\) theilbar ist, dieses Produkt selbst nicht für den Modul \(\varrho^{2}\) einer nichtcomplexen Zahl congruent sein kann. Es bleibt also nur noch zu zeigen, daß auch das Produkt
\[E_1(\alpha)^{b_1} E_2(\alpha)^{b_2} \ldots E_{\mu-1}(\alpha)^{b_{\mu-1}}\]
nicht eine \(\lambda\)te Potenz sein kann, ohne daß \(b_1\), \(b_2\), \(\ldots\) \(b_{\mu-1}\) alle durch \(\lambda\) theilbar sind. Dieses wird am leichtesten mit Hülfe des in der genannten Abhandlung pag. \Go{or-f-K40-139}{134}\Sic{728}. gegebenen Ausdrucks des Logarithmus der Einheit \(E_n(\alpha)\) gezeigt, nach welchem
\[\begin{gathered}l\left(\frac{E_n(\alpha)}{E(1)}\Sic{729}\right)\equiv -(-1)^{n}(\gamma^{2n}-1)\frac{B_n}{4n}\chi_{2n}(\alpha), \mo{\lambda}, \\ \chi_{2n}(\alpha)=\alpha+\gamma^{-2n}\alpha^{\gamma}+\gamma^{-4n}\alpha^{\gamma^{2}}+\ldots+\gamma^{-2(\lambda-2)n}\alpha^{\gamma^{\lambda-2}}.\end{gathered} \tag{15.}\]
Vermöge dieses Ausdrucks wird der Logarithmus des obigen Produkts congruent:
\[-b_1\beta_1\chi_2(\alpha)-b_2\beta_2\chi_4(\alpha)-\ldots-b_{\mu-1}\beta_{\mu-1}\chi_{2\mu-2}(\alpha), \tag{16.}\]
nach dem Modul \(\lambda\), wo der Kürze wegen
\NFolio{K52}{143}\[(-1)^{n}(\gamma^{2n}-1)\frac{B_n}{4n}=\beta_n\]
gesetzt ist. Dieser Ausdruck des Logarithmus des Produkts muß congruent Null sein, wenn das Produkt eine \(\lambda\)te Potenz ist, welches nicht anders geschehen kann, als daß alle Glieder einzeln congruent Null sind, also \(b_1\beta_1\equiv 0\), \(b_2\beta_2\equiv 0\),\Sic{730} \(b_{\mu-1}\beta_{\mu-1}\equiv 0\), und weil keine der Zahlen \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\mu-1}\) durch \(\lambda\) theilbar ist, so müssen die Zahlen \(b_1\), \(b_2\), \(\ldots\) \(b_{\mu-1}\) alle durch \(\lambda\) theilbar sein.

Da also die bei \Go{or-eq-1473-11}{(11.)} angenommenen complexen Zahlen den Bedingungen des Satzes \Go{or-eq-1468-I}{(I.)} entsprechen, so folgt, daß es unendlich viele Primzahlen \(\varphi(\alpha)\) giebt, für welche
\[\begin{gathered}k\operatorname{Ind.} (\alpha)\equiv -C_{\lambda-1}, \quad k\operatorname{Ind.} E_1(\alpha)\equiv \beta_1 C_{\lambda-2}, \quad k\operatorname{Ind.} E_2(\alpha)\equiv \beta_2 C_{\lambda-4} \\ \ldots k\operatorname{Ind.} E_{\mu-1}(\alpha)\equiv \beta_{\mu-1}C_3, \quad k\operatorname{Ind.} f(\alpha)^{m}\equiv mK, \\ \ldots k\operatorname{Ind.} f_{\mu-1}\Sic{731}(\alpha)^{m_{r-1}}\equiv m_{r-1}K_{r-1}\end{gathered} \tag{17.}\]
ist, für alle beliebig gegebenen Werthe der Zahlen \(C_{\lambda-1}\), \(C_{\lambda-2}\), \(C_{\lambda-4}\) \(\ldots\) \(C_3\), \(K\), \(K_1\), \(\ldots\) \(K_{r-1}\). Diese Congruenzen können vermöge des bei \Go{or-eq-1473-13}{(13.)} gegebenen Ausdrucks des Index der Einheit \(E_n(\alpha)\), und vermittelst des Legendreschen Zeichens auch so dargestellt werden:
\[\begin{gathered}k\frac{1-N\varphi(\alpha)}{\lambda}\equiv C_{\lambda-1}, \quad k\frac{d_0^{\lambda-2}l\varphi(e^{v})}{dv^{\lambda-2}}\equiv C_{\lambda-2}, \\ k\frac{d_0^{\lambda-4}l\varphi(e^{v})}{dv^{\lambda-4}}\equiv C_{\lambda-4} \ldots \quad k\frac{d_0^{3}l\varphi(e^{v})}{dv^{3}}\equiv C_3, \\ \left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{k}\equiv \alpha^{K} \ldots \left(\frac{f_{r-1}(\alpha)}{\varphi(\alpha)}\right)^{k}\equiv \alpha^{K_{r-1}}.\end{gathered} \tag{18.}\]

Es ist nun die Bedingung einzuführen, daß die Primzahl \(\varphi(\alpha)\) die Norm einer idealen Primzahl \(\varphi(z)\) der Determinante
\[D(\alpha)=\varepsilon(\alpha)f(\alpha)^{m} f_1(\alpha)^{m_1} \ldots f_{r-1}(\alpha)^{m_{r-1}}\]
ist, welche darin besteht, daß \(\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=1\) sei. Setzt man der Kürze wegen:
\[\frac{d_0^{n}l\varepsilon(e^{v})}{dv^{n}}=\varepsilon_n,\] \NFolio{K52}{144}so hat man zunächst nach der \Go{or-28-s14}{§. 14}., bei \Go{or-eq-1448-25}{(25.)} gegebenen Formel,
\[\left(\frac{\varepsilon(\alpha)}{\varphi(\alpha)}\right)\Sic{732}=\alpha^{-\varepsilon_1 C_{\lambda-1}+\varepsilon_2 C_{\lambda-2}+\varepsilon_4 C_{\lambda-4}+\ldots+\varepsilon_{\lambda-3}C_3},\]
die Bedingung \(\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=1\) giebt daher:
\[\EqKey{or-eq-1475-19}\begin{gathered}-\varepsilon_1 C_{\lambda-1}+\varepsilon_2 C_{\lambda-2}+\varepsilon_4 C_{\lambda-4}+\ldots+\varepsilon_{\lambda-3}C_3+mK+m_1K_1 \\ +\ldots+m_{r-1}K_{r-1}\equiv 0, \mo{\lambda}.\end{gathered} \tag{19.}\]
Vermöge dieser Congruenz wird eine der \(\mu+r\) Größen \(C_{\lambda-1}\), \(C_{\lambda-2}\), \(\ldots\) \(C_3\), \(K\), \(K_1\), \(\ldots\) \(K_{r-1}\), als welche die letzte \(K_{r-1}\) genommen werden kann, durch die übrigen \(\mu+r-1\) bestimmt, deren jede einzelne alle Werthe \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\) annehmen kann, so daß im Ganzen \(\lambda^{\mu+r-1}\) Werthverbindungen der Größen \(C_{\lambda-1}\), \(C_{\lambda-2}\), \(\ldots\) \(C_3\), \(K\), \(K_1\), \(\ldots\) \(K_{r-1}\) bestehen, für welche \(\varphi(\alpha)\) die Norm einer idealen Zahl \(\varphi(z)\) ist.

Wenn nun, wie in dem Folgenden bewiesen werden wird, zwischen je zwei complexen primären Primzahlen \(f(\alpha)\) und \(\varphi(\alpha)\) das Reciprocitätsgesetz
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\]
besteht, so kann man demgemäß statt
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right), \left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right), \ldots \left(\frac{f_{r-1}(\alpha)}{\varphi(\alpha)}\right)\]
die Ausdrücke
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right), \left(\frac{\varphi(\alpha)}{f_1(\alpha)}\right),\Sic{733} \left(\frac{\varphi(\alpha)}{f_{r-1}(\alpha)}\right)\]
nehmen und die Congruenzen folgendermaaßen darstellen:
\[\begin{gathered}\frac{1-N\varphi(\alpha)^{k}}{\lambda}\equiv C_{\lambda-1}, \quad \frac{d_0^{\lambda-2}l\varphi(e^{v})^{k}}{dv^{\lambda-2}}\equiv C_{\lambda-2}, \quad \frac{d_0^{\lambda-4}l\varphi(e^{v})^{k}}{dv^{\lambda-4}}\equiv C_{\lambda-4} \ldots \\ \frac{d_0^{3}l\varphi(e^{v})^{k}}{dv^{3}}\equiv C_3, \quad \left(\frac{\varphi(\alpha)^{k}}{f(\alpha)}\right)=\alpha^{K}, \ldots \left(\frac{\varphi(\alpha)^{k}}{f_{r-1}(\alpha)}\right)=\alpha^{K_{r-1}}.\end{gathered} \tag{20.}\]
Die ideale Zahl \(\varphi(z)^{k}\), deren Norm gleich \(\varphi(\alpha)^{k}\), ist also eine solche, welche die Charaktere \(C_{\lambda-1}\), \(C_{\lambda-2}\), \(C_{\lambda-4}\), \(\ldots\) \(C_3\), \(K\), \(K_1\), \(\ldots\) \(K_{r-1}\) hat, welche der einzigen Bedingung \Go{or-eq-1475-19}{(19.)} unterworfen sind, und wie auch die Werthe dieser Charaktere gewählt werden mögen, wenn sie nur der in der Congruenz \Go{or-eq-1475-19}{(19.)} gegebenen Bedingung genügen, so giebt es stets ideale Zahlen \NFolio{K52}{145}\(\varphi(z)^{k}\), welchen diese Charaktere zukommen. Die Anzahl der angebbaren Gesamtcharaktere, welche gleich \(\lambda^{\mu+r}\) ist, weil jeder der \(\mu+r\) Charaktere die \(\lambda\) Werthe \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\) haben kann, wird durch die Congruenz \Go{or-eq-1475-19}{(19.)} genau auf den \(\lambda\)ten Theil eingeschränkt, diese \(\lambda^{\mu+r-1}\) Gesamtchararaktere\Sic{734} geben aber ebensoviele wirklich vorhandene Gattungen, weil jedem derselben ideale Zahlen in \(z\) angehören.

Hiermit ist, unter der Voraussetzung, daß unter je zwei primären complexen Primzahlen \(f(\alpha)\) und \(\varphi(\alpha)\) das Reciprocitätsgesetz \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\) gültig ist, der Satz bewiesen:

\LineKey{or-eq-1478-II}(II.) \Sp{Die Anzahl der wirklich vorhandenen Gattungen der idealen Zahlen in \(z\) ist genau gleich dem \(\lambda\)ten Theile aller angebbaren Gesamtcharaktere.}

\Head{\SecMark{28-s17}{§ 17. Beweis der allgemeinen Reciprocitätsgesetze}§. 17.\NL Beweis der allgemeinen Reciprocitätsgesetze.}
In dem Beweise der allgemeinen Reciprocitätsgesetze zwischen je zwei complexen Primzahlen in \(\alpha\), welcher sich auf die in dem Vorhergehenden entwickelte Theorie der complexen Zahlen in \(z\), und namentlich auf die Eintheilung der idealen Zahlen dieser Theorie in die Gattungen stützt, sind diejenigen complexen Primzahlen in \(\alpha\), in Beziehung auf welche alle Einheiten \(\lambda\)te Potenzreste sind, die als complexe Primzahlen der zweiten Art bezeichneten, von denen, welche diese besondere Eigenschaft nicht haben, den complexen Primzahlen der ersten Art, zu unterscheiden und namentlich folgende drei Fälle besonders zu behandeln: erstens der Fall, wo beide zu vergleichenden complexen Primzahlen der ersten Art angehören, zweitens, wo eine der ersten Art, die andere der zweiten Art angehört und drittens, wo beide der zweiten Art angehören.

Für den ersten dieser drei Fälle reicht es hin, nur solche complexe Zahlen in \(z\) anzuwenden, deren Determinante nicht mehr als \Sp{einen} idealen Primfaktor enthält. Es sei also:
\[D(\alpha)=e(\alpha)f(\alpha)^{m},\]
\(f(\alpha)\) eine complexe Primzahl der ersten Art, welche \Sp{primär} angenommen \NFolio{K52}{146}werden soll, \(m\) ein nicht durch \(\lambda\) theilbarer Exponent, welcher bewirkt, daß \(f(\alpha)^{m}\) wirklich ist, wenn \(f(\alpha)\) selbst ideal sein sollte, und \(e(\alpha)\) eine beliebige Einheit, welche jedoch durch die Bedingung, daß \(D(\alpha)-1\) durch \(\varrho\), aber nicht durch \(\varrho^{2}\) theilbar sein soll, einer gewissen Beschränkung unterworfen ist.

Unter diesen Voraussetzungen ist von den \(\mu+1\) Charakteren \(C_3\), \(C_5\), \(\ldots\) \(C_{\lambda-1}\) und \(K\), welche überhaupt Statt haben, der letzte durch die übrigen vollständig bestimmt, in der Art, daß alle idealen Zahlen in \(z\), welche dieselben Werthe der Charaktere \(C_3\), \(C_5\), \(\ldots\) \(C_{\lambda-1}\) haben, auch denselben Werth des Charakters \(K\) haben müssen. (Satz \Go{or-eq-1468-I}{(I.)} \Go{or-28-s16}{§. 16}\Sic{735}.). Wenn ferner \(\varphi(z)\) irgend eine ideale Primzahl in \(z\) ist, so giebt es stets eine wirkliche complexe Zahl in \(w\), \(F(w)\), welche als ideale Zahl in \(z\) betrachtet, dieselben Werthe der Charaktere \(C_3\), \(C_5\), \(\ldots\) \(C_{\lambda-1}\) hat, als \(\varphi(z)\), (Satz \Go{or-eq-1478-II}{(II.)} \Go{or-28-s16}{§. 16}\Sic{736}.), und welche darum auch denselben Werth des letzten Charakters \(K\) haben muß, als diese. Wird nun die Norm der idealen Primzahl \(\varphi(z)\) mit \(\varphi(\alpha)\) bezeichnet, wo \(\varphi(\alpha)\) nach der allgemeinen Festsetzung über die Normen der idealen Zahlen in \(z\) primär ist; wird ferner die Norm der wirklichen complexen Zahl \(F(w)\) mit \(F(\alpha)\) bezeichnet, und dieselbe in der primären Form genommen durch \(F_1(\alpha)\), so hat man:
\[\left(\frac{F_1(\alpha)}{f(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\alpha^{K}, \tag{1.}\]
oder, was nach der \Go{or-28-s14}{§. 14}. gegebenen Definition dieses Legendreschen Zeichens für zusammengesetzte Moduln dasselbe ist:
\[\EqKey{or-eq-1482-2}\left(\frac{F_1(\alpha)}{D(\alpha)}\right)=\alpha^{mK}. \tag{2.}\]
Nimmt man nun
\[F(w)=A+A_1w+A_2w^{2}+\ldots+A_{\lambda-1}w^{\lambda-1},\]
und entwickelt die Norm von \(F(w)\), so ist \(A^{\lambda}\) das einzige Glied dieser Norm, welches \(w^{\lambda}\) nicht enthält, man hat also
\[NF(w)=F(\alpha)\equiv A^{\lambda}, \mo{D(\alpha)},\]
oder was dasselbe ist:
\[\EqKey{or-eq-1482-3}\left(\frac{F(\alpha)}{D(\alpha)}\right)=1. \tag{3.}\] \NFolio{K52}{147}Drückt man nun nach Formel \Go{or-eq-1447-23}{(23.)}, \Go{or-28-s14}{§. 14}. das Legendresche Zeichen für das nicht primäre \(F(\alpha)\) durch das entsprechende Zeichen für das primäre \(F_1(\alpha)\) aus, so hat man
\[\left(\frac{F(\alpha)}{D(\alpha)}\right)=\left(\frac{F_1(\alpha)}{D(\alpha)}\right)\alpha^{-C_1D_{\lambda-1}+C_2D_{\lambda-2}+C_4D_{\lambda-4}+\ldots+C_{\lambda-3}D_3},\]
also vermöge der Gleichungen \Go{or-eq-1482-2}{(2.)} und \Go{or-eq-1482-3}{(3.)}:
\[\EqKey{or-eq-1482-4}mK-C_1D_{\lambda-1}+C_2D_{\lambda-2}+C_4D_{\lambda-4}+\ldots+C_{\lambda-3}D_3\equiv 0, \mo{\lambda}. \tag{4.}\]
Ferner hat man nach derselben Formel \Go{or-eq-1447-23}{(23.)}, \Go{or-28-s14}{§. 14}, weil \(f(\alpha)^{m}\) die complexe Zahl \(D(\alpha)\) in ihrer primären Form darstellt:
\[\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{m}\alpha^{-D_1C_{\lambda-1}+D_2C_{\lambda-2}+C_4D_{\lambda-4}+\ldots+D_{\lambda-3}C_3}\Sic{737}.\]
Setzt man nun
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\alpha^{K'}\]
und beachtet, daß \(\varphi(\alpha)\) als Norm einer idealen Zahl in \(z\) der Determinante \(D(\alpha)\) der Bedingung
\[\EqKey{or-eq-1482-5}\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=1 \tag{5.}\]
genügen muß, so hat man
\[\EqKey{or-eq-1482-6}mK'-D_1C_{\lambda-1}+D_2C_{\lambda-2}+D_4C_{\lambda-4}+\ldots+D_{\lambda-3}C_3\equiv 0, \mo{\lambda}. \tag{6.}\]
Verbindet man nun die beiden Congruenzen \Go{or-eq-1482-4}{(4.)} und \Go{or-eq-1482-6}{(6.)} mit der Congruenz
\[\begin{gathered}D_{\lambda-1}C_1-D_{\lambda-2}C_2+D_{\lambda-3}C_3-D_{\lambda-4}C_4+\ldots+D_1\Sic{738}C_{\lambda-1}\equiv 0, \\ \mo{\lambda},\end{gathered} \tag{7.}\]
welche nach dem Satze \Go{or-eq-1445-I}{(I.)} \Go{or-28-s14}{§. 14}. Statt haben muß, weil \(F(\alpha)\) die Norm der wirklichen complexen Zahl \(F(w)\) ist, so erhält man:
\[mK\equiv mK', \mo{\lambda},\]
und weil \(m\) nicht durch \(\lambda\) theilbar ist:
\[K\equiv K', \mo{\lambda},\]
also
\NFolio{K52}{148}\[\EqKey{or-eq-1482-8}\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{\varphi(\alpha)}\right). \tag{8.}\]

Diese Gleichung giebt das Reciprocitätsgesetz unter den beiden primären Primzahlen \(f(\alpha)\) und \(\varphi(\alpha)\), deren erste eine complexe Primzahl der ersten Art ist, und die andere \(\varphi(\alpha)\) eine Primzahl, welche der einen in der Gleichung \Go{or-eq-1482-5}{(5.)} enthaltenen Bedingung unterworfen ist, daß
\[\EqKey{or-eq-1483-9}\left(\frac{e(\alpha)}{\varphi(\alpha)}\right)\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{m}=1 \tag{9.}\]
sein muß.

Wenn nun \(f\Sic{739}(\alpha)\) ebenfalls eine complexe Primzahl der ersten Art ist, also Einheiten \(e(\alpha)\) existiren, für welche \(\left(\frac{e(\alpha)}{\varphi(\alpha)}\right)\) nicht gleich Eins ist, so kann man, welchen Werth auch \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)\) habe, die Einheit \(e(\alpha)\) in der Regel so wählen, daß die Bedingung \Go{or-eq-1483-9}{(9.)} erfüllt wird, woraus folgt, daß in der Reciprocitätsgleichung \Go{or-eq-1482-8}{(8.)} die Primzahl \(\varphi(\alpha)\) eine jede primäre Primzahl der ersten Art darstellt. In einem ganz besonderen Falle jedoch wird durch die Bedingung, welcher die Determinante \(D(\alpha)\) unterworfen ist, daß \(D(\alpha)-1\) durch \(\varrho\) aber nicht durch \(\varrho^{2}\) theilbar sein soll, eine Ausnahme begründet. Der primäre Faktor der Determinante: \(f(\alpha)^{m}\) hat als solcher die Eigenschaft einer nichtcomplexen Zahl congruent zu sein, nach dem Modul \(\varrho^{2}\); ferner, wenn die Einheit \(e(\alpha)\) in die Form \(\alpha^{k}\varepsilon(\alpha)\) gesetzt wird, wo \(\varepsilon(\alpha)\) eine, nur die zweigliedrigen Perioden \(\alpha+\alpha^{-1}\), \(\alpha^{2}+\alpha^{-2}\), \(\ldots\) enthaltende Einheit ist, welche Form einer jeden Einheit in \(\alpha\) gegeben werden kann, so hat auch \(\varepsilon(\alpha)\) die Eigenschaft, einer nichtcomplexen Zahl congruent zu sein, nach dem Modul \(\varrho^{2}\); da aber \(D(\alpha)\) diese Eigenschaft nicht haben darf, so folgt, daß \(\alpha^{k}\) dieselbe Eigenschaft nicht haben darf. Es ist aber \(\alpha^{k}\equiv 1-k\varrho, \mo{\varrho^{2}}\), woraus folgt, daß \(k\) nicht durch \(\varrho\) theilbar, oder was dasselbe ist, \(k\) nicht gleich Null sein darf. Wenn nun die Primzahl \(\varphi(\alpha)\) die ganz besondere Eigenschaft hat, daß für dieselbe alle aus den zweigliedrigen Perioden gebildeten Einheiten \(\varepsilon(\alpha)\) \(\lambda\)te Potenzreste sind, und wenn zugleich auch \(f(\alpha)\) ein \(\lambda\)ter Potenzrest von \(\varphi(\alpha)\) ist, so ist die Bedingung \Go{or-eq-1482-8}{(8}\Sic{740}.) nicht zu befriedigen, weil in \(e(\alpha)=\alpha^{k}\varepsilon(\alpha)\) die Zahl \(k\) nicht gleich Null sein darf, es folgt aber auch, daß dieß der einzige Ausnahmefall ist. Es ist indessen leicht auch für diese besonderen Primzahlen \(\varphi(\alpha)\) die Gültigkeit der Reciprocitätsgleichung \Go{or-eq-1482-8}{(8.)} zu erschließen. Weil nämlich dieser Ausnahmefall niemals eintritt, sobald \NFolio{K52}{149}\(f(\alpha)\) ein Nichtrest von \(\varphi(\alpha)\) ist, so zeigt die Gleichung \Go{or-eq-1482-8}{(8.)} zunächst, daß, wenn eine der beiden Primzahlen der ersten Art \(f(\alpha)\) und \(\varphi(\alpha)\) ein Nichtrest der anderen ist, auch diese andere Nichtrest der ersten sein muß, und hieraus folgt sodann, daß wenn die eine Rest der anderen ist, auch die andere Rest der ersten sein muß; denn wäre die zweite ein Nichtrest der ersten, so müsste auch die erste ein Nichtrest der zweiten sein. Die Beschränkung der Determinante, daß \(D(\alpha)-1\) nicht durch \(\varrho^{2}\) theilbar sein darf, begründet also keine Ausnahme in der Allgemeingültigkeit des Reciprocitätsgesetzes \Go{or-eq-1482-8}{(8.)} für je zwei beliebige complexe Primzahlen der ersten Art, und man hat das Resultat:

\LineKey{or-eq-1485-I}(I.) \Sp{Wenn \(f(\alpha)\) und \(\varphi(\alpha)\) zwei primäre complexe Primzahlen der ersten Art sind, so besteht unter ihnen das Reciprocitätsgesetz:}
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{\varphi(\alpha)}\right).\]

Wenn nun zweitens die Primzahl \(\varphi(\alpha)\) in der Gleichung \Go{or-eq-1482-8}{(8.)} eine complexe Primzahl der zweiten Art ist, für welche alle Einheiten \(\lambda\)te Potenzreste sind, so folgt aus der Gleichung \Go{or-eq-1483-9}{(9.)}, daß \(\varphi(\alpha)\) die Bedingung \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=1\) erfüllen muß, und daß, wenn diese Bedingung erfüllt ist, die Reciprocitätsgleichung \Go{or-eq-1482-8}{(8.)} Statt hat. Man hat also folgenden Satz:

\LineKey{or-eq-1487-II}(II.) \Sp{Wenn eine primäre complexe Primzahl der ersten Art, \(f(\alpha)\), ein \(\lambda\)ter Potenzrest einer primären complexen Primzahl der zweiten Art, \(\varphi(\alpha)\) ist, so ist auch \(\varphi(\alpha)\) ein \(\lambda\)ter Potenzrest von \(f(\alpha)\).}

Daß die Umkehrung dieses Satzes ebenfalls richtig ist, kann aus dem Vorhergehenden noch nicht erschlossen werden.

Um nun die Reciprocitätsgesetze auch für die Fälle, wo von den beiden zu vergleichenden Primzahlen die eine der ersten Art, die andere der zweiten Art angehört, und wo beide der zweiten Art angehören, vollständig zu entwickeln, wende ich complexe Zahlen in \(z\) an, deren Determinante zwei verschiedene Primfaktoren \(f(\alpha)\) und \(f_1(\alpha)\) enthält, für welche also
\[D(\alpha)=e(\alpha)f(\alpha)^{m}\cdot e_1(\alpha)f_1(\alpha)^{m_1}\]
ist. Es sollen auch hier \(f(\alpha)\) und \(f_1(\alpha)\) als primär angenommen, und \(m\) und \NFolio{K52}{150}\(m_1\) so gewählt werden, daß \(f(\alpha)^{m}\) und \(f_1(\alpha)^{m_1}\) wirklich werden, wenn \(f(\alpha)\) oder \(f_1(\alpha)\) ideal sind; ferner soll, entsprechend den Voraussetzungen des Satzes \Go{or-eq-1464-III}{(III)}, \Go{or-28-s15}{§. 15}. festgesetzt werden, daß \(f(\alpha)\) eine Primzahl der zweiten Art, \(f_1(\alpha)\) aber eine Primzahl der ersten Art, und daß \(f_1(\alpha)\) Nichtrest von \(f(\alpha)\) sei.

Unter diesen Voraussetzungen findet nach dem Satze \Go{or-eq-1465-IV}{(IV}\Sic{741}.) \Go{or-28-s15}{§. 15}. unter den Charakteren \(C_3\), \(C_5\), \(\ldots\) \(C_{\lambda-1}\), \(K\) und \(K_1\) einer jeden idealen Zahl \(\varphi(z)\) die Beziehung Statt, daß der Charakter \(K_1\) durch die übrigen Charaktere vollständig bestimmt ist, in der Art, daß alle idealen Zahlen in \(z\), welche dieselben Werthe der Charaktere \(C_3\), \(C_5\), \(\ldots\) \(C_{\lambda-1}\) und \(K\) haben, auch denselben Werth des Charakters \(K_1\) haben müssen. Es giebt auch zu jeder idealen Zahl \(\varphi(z)\) eine wirkliche complexe Zahl \(F(u, u_1)\), welche als ideale Zahl in \(z\) betrachtet vollständig dieselben Werthe der Charaktere hat, als \(\varphi(z)\). Wenn nun wieder \(\varphi(z)\) als ideale Primzahl angenommen wird, und \(\varphi(\alpha)\) die Norm derselben, also primär ist; wenn ferner \(F(\alpha)\) die Norm von \(F(u, u_1)\) bezeichnet und \(F_1(\alpha)\) die primäre Form der Zahl \(F(\alpha)\), und wenn auch die übrigen im \Go{or-28-s15}{§. 15}. festgesetzten Bezeichnungen beibehalten werden, so hat man:
\[\left(\frac{F_1(\alpha)}{f(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\alpha^{K}, \tag{10.}\]
\[\left(\frac{F_1(\alpha)}{f_1(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f_1(\alpha)}\right)=\alpha^{K_1}. \tag{11.}\]
Aus dem Ausdrucke der complexen Zahl \(F(u, u_1)\) folgt ferner für die Norm derselben \(F(\alpha)\), außer der schon im \Go{or-28-s15}{§. 15}. entwickelten Gleichung:
\[\left(\frac{F(\alpha)}{f(\alpha)}\right)=\left(\frac{\delta(\alpha)}{f(\alpha)}\right)^{n-n_1}, \tag{12.}\]
ebenso auch die Gleichung:
\[\left(\frac{F(\alpha)}{f_1(\alpha)}\right)=\left(\frac{d(\alpha)}{f_1(\alpha)}\right)^{n_1-n}. \tag{13.}\]
Wenn nun nach der schon mehrmals benutzten Formel \Go{or-eq-1447-23}{(23.)}, \Go{or-28-s14}{§. 14}. die in diesen beiden Gleichungen vorkommenden Legendreschen Zeichen für die nichtprimären Zahlen \(F(\alpha)\), \(\delta(\alpha)\) und \(d(\alpha)\) durch die entsprechenden für die primären Zahlen \(F_1(\alpha)\), \(f_1(\alpha)^{m_1}\) und \(f(\alpha)^{m}\) ausgedrückt werden, und
\NFolio{K52}{151}\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\alpha^{i}, \quad \left(\frac{f(a)}{f_1(\alpha)}\Sic{742}\right)=\alpha^{i'}\]
gesetzt wird, so erhält man die beiden Congruenzen:
\[\EqKey{or-eq-1490-14}\EqKey{or-eq-1490-15}\left.\begin{aligned}\text{(14.)}\quad & K\equiv (n-n_1)m_1i, \\ \text{(15.)}\quad & K_1+S_1\equiv (n_1-n)(mi'+s_1),\end{aligned}\right. \mo{\lambda},\]
deren erstere schon im \Go{or-28-s15}{§. 15}. hergeleitet worden ist.

Aus der Bedingung, daß \(\varphi(z)\) ein idealer Primfaktor von \(\varphi(\alpha)\) ist, hat man ferner
\[\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{e(\alpha)e_1(\alpha)}{\varphi(\alpha)}\right)\cdot\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{m}\cdot\left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right)^{m_1}=1,\]
und wenn man das \Name{Legendre}sche Zeichen für die nichtprimäre Zahl \(D(\alpha)\) durch das entsprechende für die primäre Zahl \(f(\alpha)^{m}f_1(\alpha)^{m_1}\) ausdrückt, und der Kürze wegen
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\alpha^{K'}, \quad \left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right)=\alpha^{K_1'}\]
setzt, so erhält man aus der Bedingung, daß \(D(\alpha)\) Rest von \(\varphi(\alpha)\) ist, die Congruenz:
\[\EqKey{or-eq-1491-16}T+mK'+m_1K_1'\equiv 0, \mo{\lambda}. \tag{16.}\]

Endlich, weil \(F(\alpha)\) die Norm der wirklichen complexen Zahl \(F(u, u_1)\) ist, hat man noch die \Go{or-28-s15}{§. 15}, bei \Go{or-eq-1463-18}{(18.)} entwickelte Congruenz:
\[\EqKey{or-eq-1492-17}T-m_1S_1-(n-n_1)m_1s_1\equiv 0, \mo{\lambda}. \tag{17.}\]

Aus den vier Congruenzen \Go{or-eq-1490-14}{(14.)}, \Go{or-eq-1490-15}{(15.)}, \Go{or-eq-1491-16}{(16.)} und \Go{or-eq-1492-17}{(17.)} erhält man nun durch Elimination der drei Größen \(T\), \(S_1\) und \(n-n_1\), durch welche \(s_1\) von selbst mit weggeht, die Congruenz:
\[\EqKey{or-eq-1493-18}m(iK'-i'K)+m_1i(K_1'-K_1)\equiv 0, \mo{\lambda}, \tag{18.}\]
aus welcher das Reciprocitätsgesetz für die beiden Fälle: erstens, wo eine der beiden Zahlen \(f(\alpha)\) und \(\varphi(\alpha)\) der ersten Art, die andere der zweiten Art angehört, und zweitens, wo beide der zweiten Art angehören, entwickelt werden soll.

Ich nehme zuerst \(\varphi(\alpha)\) als eine Primzahl der ersten Art. Für eine solche Primzahl gilt, weil \(f_1(\alpha)\) ebenfalls der ersten Art angehört, nach dem Satze \Go{or-eq-1485-I}{(I.)} das Reciprocitätsgesetz:
\NFolio{K52}{152}\[\left(\frac{\varphi(\alpha)}{f_1(\alpha)}\right)=\left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right),\]
man hat also
\[K_1\equiv K_1', \mo{\lambda},\]
Aus der Congruenz \Go{or-eq-1493-18}{(18.)} fällt daher das zweite Glied hinweg, und dieselbe giebt, wenn durch \(m\) dividirt wird, welches den Faktor \(\lambda\) nicht enthält:
\[iK'\equiv i'K, \mo{\lambda}, \tag{19.}\]
oder
\[\EqKey{or-eq-1494-20}\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{i}=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)^{i'}. \tag{20.}\]

Es ist nun auch hier zunächst zu ermitteln, in wie weit die Primzahl der ersten Art \(\varphi(\alpha)\) von den beiden Primzahlen \(f(\alpha)\) und \(f_1(\alpha)\) unabhängig ist. Dieselbe ist der einzigen Bedingung unterworfen, daß \(\left(\frac{D(\alpha)}{f(\alpha)}\Sic{743}\right)=1\) sein muß, welche, da \(\varphi(\alpha)\) eine Primzahl der ersten Art ist, durch passende Wahl der in \(D(\alpha)\) enthaltenen beliebigen Einheit \(e(\alpha)e_1(\alpha)\) immer erfüllt werden kann, wenn nicht, ebenso wie in dem obigen ersten Falle, die Bedingung, daß \(D(\alpha)-1\) nicht durch \(\varrho^{2}\) theilbar sein darf, eine Ausnahme begründet. Dieses kann nur dann der Fall sein, wenn \(\varphi(\alpha)\) die ganz besondere Eigenschaft hat, daß alle aus den zweigliedrigen Perioden gebildeten Einheiten \(\lambda\)te Potenzreste von \(\varphi(\alpha)\) sind, die Einheit \(\alpha\) aber Nichtrest ist, und wenn außerdem
\[\EqKey{or-eq-1495-21}\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{m}\cdot\left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right)^{m^{1}}\Sic{744}=1 \tag{21.}\]
ist. Weil ferner die Zahlen \(m\) und \(m_1\) nur in so weit bestimmt sind, daß sie nicht durch \(\lambda\) theilbar sein dürfen und daß \(f(\alpha)^{m}\) und \(f_1(\alpha)^{m_1}\) wirkliche complexe Zahlen sein sollen, so kann man anstatt \(m\) auch \(km\) setzen, wo \(k\) eine jede der Zahlen \(1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\) vorstellt. Hieraus folgt, daß man die Zahlen \(m\) und \(m_1\) immer so wählen kann, daß die Gleichung \Go{or-eq-1495-21}{(21.)} nicht Statt hat, ausgenommen in dem Falle, daß \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)\) und \(\left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right)\) beide einzeln den Werth Eins haben. Die Primzahl der ersten Art \(\varphi(\alpha)\) kann also in der Gleichung \Go{or-eq-1494-20}{(20.)} namentlich alle diejenigen Werthe ohne Ausnahme erhalten, für welche \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)\) nicht gleich Eins ist, und es wird hinreichen, diese allein in Betracht zu ziehen.

\NFolio{K52}{153}Die erste Folgerung, welche ich aus der Gleichung \Go{or-eq-1494-20}{(20.)} ziehe, ist die, daß, wenn \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)\) nicht gleich Eins ist, \(i'\) nicht congruent Null sein kann; da nämlich nach der Voraussetzung \(i\) nicht congruent Null ist, so ist auch \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{i}\) nicht gleich Eins und darum \(i'\) nicht congruent Null. Also wenn \(f_1(\alpha)\) Nichtrest von \(f(\alpha)\) ist, so ist auch \(f(\alpha)\) Nichtrest von \(f_1(\alpha)\). Die Gültigkeit dieses Schlusses hängt jedoch davon ab, daß man immer eine Primzahl \(\varphi(\alpha)\) der ersten Art finden kann, für welche eine beliebig gegebene Primzahl \(f(\alpha)\) der zweiten Art Nichtrest ist, welches Postulat demjenigen vollständig analog ist, daß zu jeder gegebenen Primzahl der Form \(4n+1\), eine Primzahl der Form \(4n+3\) gefunden werden kann, in Beziehung auf welche jene quadratischer Nichtrest ist, welches \Name{Legendre} in seinem Beweise des quadratischen Reciprocitätsgesetzes gemacht und unbewiesen gelassen hat. Aus dem im \Go{or-28-s16}{§. 16}. bewiesenen Satze \Go{or-eq-1468-I}{(I.)} folgt aber fast unmittelbar, daß es stets unendlich viele Primzahlen \(\varphi(\alpha)\) giebt, welche dieser Forderung genügen. Betrachtet man nämlich in diesem Satze nur zwei gegebene, wirkliche complexe Zahlen, und nimmt für die eine eine Einheit \(E(\alpha)\), für die andere aber \(f(\alpha)^{m}\), so zeigt derselbe, daß es unendlich viele Primzahlen \(\varphi(\alpha)\) von der Art giebt, daß
\[\left(\frac{E(\alpha)}{\varphi(\alpha)}\right)^{k}=\alpha^{c}, \quad \left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{mk}=\alpha^{c_1}\]
ist, wo \(c\) und \(c_1\) beliebig gegebene Zahlen sind, und \(k\) nicht durch \(\lambda\) theilbar. Wählt man also \(c\) und ebenso auch \(c_1\) nicht durch \(\lambda\) theilbar, so ist \(\left(\frac{E(\alpha)}{\varphi(\alpha)}\right)\) nicht gleich Eins, also \(\varphi(\alpha)\) eine Primzahl der ersten Art, und auch \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)\) nicht gleich Eins, wodurch die Existenz unendlich vieler, der Forderung entsprechender Primzahlen bewiesen ist. Die somit streng bewiesene Folgerung: wenn eine Primzahl der ersten Art Nichtrest einer Primzahl der zweiten Art ist, so ist auch diese Nichtrest von jener, bildet die Ergänzung des Satzes \Go{or-eq-1487-II}{(II.)} und giebt folgenden vollständigeren Satz:

\LineKey{or-eq-1497-III}(III.) \Sp{Wenn von zwei primären complexen Primzahlen, deren eine der ersten, die andere der zweiten Art angehört, die eine \(\lambda\)ter Potenzrest der andern ist, so ist auch diese \(\lambda\)ter Potenzrest von jener.}

\NFolio{K52}{154}Um nun für den gegenwärtigen Fall, wo die eine der beiden zu vergleichenden Zahlen der ersten Art angehört, die andere aber der zweiten Art, das Reciprocitätsgesetz auch für die \(\lambda-1\) verschiedenen Klassen der Nichtreste in derselben einfachen Form zu erhalten wie im ersten Falle, zeige ich, daß in der Gleichung \Go{or-eq-1494-20}{(20.)} nothwendig \(i=i'\) sein muß. Zu diesem Zwecke wende ich die eine Reciprocitätsgleichung an, welche die Kreistheilung gewährt, nämlich folgende:
\[\EqKey{or-eq-1498-22}\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\cdot\left(\frac{\varphi(\alpha)}{f(\alpha^{\gamma})}\right) \ldots \left(\frac{\varphi(\alpha)}{f(\alpha^{\gamma^{e-1}})}\right)=\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)\cdot\left(\frac{f(\alpha^{\gamma})}{\varphi(\alpha)}\right) \ldots \left(\frac{f(\alpha^{\gamma^{e-1}})}{\varphi(\alpha)}\right), \tag{22.}\]
in welcher \(\varphi(\alpha)\) ein complexer Primfaktor der Primzahl \(p\) von der Form \(n\lambda+1\) ist, \(f(\alpha)\) ein complexer Primfaktor der Primzahl \(q\), welche zum Exponenten \(f\) gehört, nach dem Modul \(\lambda\), \(ef=\lambda-1\) und \(\gamma\) eine primitive Wurzel von \(\lambda\), so daß \(f(\alpha)\), \(f(\alpha^{\gamma})\) \(\ldots\) \(f(\alpha^{\gamma^{e-1}})\) die \(e\) verschiedenen idealen Primfaktoren des \(q\) sind. Man sehe die Abhandlung von \Name{Eisenstein} in den Monatsberichten der Akademie vom Mai 1850.

Ich wähle nun die Primzahl \(\varphi(\alpha)\) in der Gleichung \Go{or-eq-1498-22}{(22.)} so, daß die \(e-1\) zu \(f(\alpha)\) conjugirten Zahlen \(f(\alpha^{\gamma})\), \(f(\alpha^{\gamma^{2}})\), \(\ldots\) \(f(\alpha^{\gamma^{e-1}})\) \(\lambda\)te Potenzreste für \(\varphi(\alpha)\) sind, die Zahl \(f(\alpha)\) selbst aber ein Nichtrest von \(\varphi(\alpha)\). Daß es stets Primzahlen \(\varphi(\alpha)\) giebt, welche diesen Bedingungen genügen, folgt unmittelbar aus dem Satze \Go{or-eq-1468-I}{(I.)} \Go{or-28-s16}{§. 16}., wenn in demselben für \(F(\alpha)\), \(F_1(\alpha)\), \(\ldots\) die \(e\) wirklichen complexen Zahlen \(f(\alpha)^{h}\), \(f(\alpha^{\gamma})^{h}\), \(\ldots\) \(f(\alpha^{\gamma^{e-1}})^{h}\) und irgend eine Einheit \(E(\alpha)\) genommen, und die Zahlen, welchen die Indices derselben proportional sein sollen, mit Ausschluß des Index von \(f(\alpha)\) und des Index der Einheit \(E(\alpha)\) alle gleich Null gewählt werden. Wenn die Primzahl \(\varphi(\alpha)\) in dieser Weise bestimmt ist, so erfüllt sie die eine Bedingung: daß die Norm derselben eine nichtcomplexe Primzahl \(p\) von der Form \(n\lambda+1\) sei, von selbst; denn die nichtcomplexe Zahl \(q=f(\alpha)f(\alpha^{\gamma}) \ldots f(\alpha^{\gamma^{e-1}})\) ist ein Nichtrest von \(\varphi(\alpha)\) und eine nichtcomplexe Zahl kann nur für solche complexe Primzahlen Nichtrest sein, welche zum Exponenten Eins gehören, das heißt deren Normen Primzahlen der Form \(n\lambda+1\) sind.

Wenn nun die complexen Primzahlen \(f(\alpha^{\gamma})\), \(f(\alpha^{\gamma^{2}})\) \(\ldots\) \(f(\alpha^{\gamma^{e-1}})\) \(\lambda\)te Potenzreste von \(\varphi(\alpha)\) sind, so ist nach dem Satze \Go{or-eq-1497-III}{(III.)} auch umgekehrt \(\varphi(\alpha)\) ein \(\lambda\)ter Potenzrest für jene, und die Gleichung \Go{or-eq-1498-22}{(22.)} giebt, wenn für die \NFolio{K52}{155}\Name{Legendre}schen Zeichen, deren Werth gleich Eins ist, dieser Werth gesetzt wird:
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{\varphi(\alpha)}\right). \tag{23.}\]
Für eine solche speciell bestimmte Primzahl \(\varphi(\alpha)\) ist also in der Gleichung \Go{or-eq-1494-20}{(20.)} \(i\equiv i'\) und weil \(i\) und \(i'\) für alle complexen Primzahlen \(\varphi(\alpha)\) der ersten Art, für welche \(f(\alpha)\) ein Nichtrest ist, dieselben Werthe haben müssen, so folgt, daß für alle diese ebenfalls \(i\equiv i'\) oder
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{i}=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)^{i},\]
woraus unmittelbar folgt, daß auch
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right) \tag{24.}\]
ist, wodurch dieses einfache Reciprocitätsgesetz für die verschiedenen \(\lambda-1\) Klassen der Nichtreste bewiesen ist. Da dasselbe nach dem Satze \Go{or-eq-1497-III}{(III.)} für die Reste bereits fest steht, so hat man den allgemeineren Satz:

\LineKey{or-eq-1501-IV}(IV.) \Sp{Wenn von zwei primären complexen Primzahlen \(\varphi(\alpha)\) und \(f(\alpha)\) die eine der ersten Art, die andere der zweiten Art angehört, so besteht unter denselben das Reciprocitätsgesetz:}
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right).\]

Es bleibt nun noch übrig, das Reciprocitätsgesetz auch für den dritten Fall zu entwickeln, wo die zu vergleichenden primären Primzahlen \(f(\alpha)\) und \(\varphi(\alpha)\) beide der zweiten Art angehören. Nimmt man zu diesem Zwecke in der Congruenz \Go{or-eq-1493-18}{(18.)} \(\varphi(\alpha)\) als eine primäre Primzahl der zweiten Art, so hat man, weil das Reciprocitätsgesetz für zwei primäre complexe Primzahlen, deren eine der ersten die andere der zweiten Art angehört, gültig ist:
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_1(\alpha)}\right), \quad \left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f_1(\alpha)}\right), \tag{25.}\]
also
\[i\equiv i', \quad K_1\equiv K_1' \mo{\lambda}. \tag{26.}\]
Die Congruenz \Go{or-eq-1493-18}{(18.)} giebt daher, weil \(i\) nicht \(\equiv 0\) ist:
\[K'\equiv K, \mo{\lambda},\] \NFolio{K52}{156}und mithin
\[\EqKey{or-eq-1502-27}\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right), \tag{27.}\]
welches Resultat für jede complexe Primzahl der zweiten Art \(\varphi(\alpha)\) gültig ist, die der Bedingung \(\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=1\) genügt. Diese Bedingung giebt, weil in Beziehung auf \(\varphi(\alpha)\) als Primzahl der zweiten Art jede Einheit ein \(\lambda\)ter Potenzrest ist:
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{m}\left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right)^{m_1}=1, \tag{28.}\]
welcher man durch passende Wahl der Zahlen \(m\) und \(m_1\) immer genügen kann, wenn keines der beiden Zeichen \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)\) und \(\left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right)\) den Werth Eins hat. Wenn man also die Primzahl der ersten Art \(f_1(\alpha)\) so wählt, daß \(\left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right)\) nicht gleich Eins ist, und daß auch \(\left(\frac{f_1(\alpha)}{f(\alpha)}\right)\) nicht gleich Eins ist, so gilt unter den beiden Primzahlen der zweiten Art \(f(\alpha)\) und \(\varphi(\alpha)\) das Reciprocitätsgesetz \Go{or-eq-1502-27}{(27.)} für den Fall, daß die eine Nichtrest der andern ist; wenn dasselbe aber für die Nichtreste besteht, so folgt von selbst, daß es auch gelten muß, wenn die eine Primzahl Rest der andern ist. Es bleibt also nur noch zu zeigen, daß man, wie auch die beiden Primzahlen der zweiten Art \(f(\alpha)\) und \(\varphi(\alpha)\) gegeben sein mögen, stets eine Primzahl der ersten Art finden kann, welche Nichtrest von \(f(\alpha)\) und auch Nichtrest von \(\varphi(\alpha)\) ist. Wählt man in dem Satze \Go{or-eq-1468-I}{(I.)} \Go{or-28-s16}{§. 16}. für \(F(\alpha)\), \(F_1(\alpha)\) \(\ldots\) die wirklichen complexen Zahlen \(f(\alpha)^{h}\), \(\varphi(\alpha)^{h}\) und eine Einheit \(E(\alpha)\), so zeigt derselbe unmittelbar, daß es Primzahlen der ersten Art \(f_1(\alpha)\) giebt, für welche \(f(\alpha)\) und \(\varphi(\alpha)\) Nichtreste sind, und hieraus folgt nach dem Satze \Go{or-eq-1501-IV}{(IV.)}, daß auch umgekehrt diese Zahlen \(f_1(\alpha)\) sowohl für \(f(\alpha)\), als auch für \(\varphi(\alpha)\) Nichtreste sind. Somit ist die Gültigkeit des einfachen Reciprocitätsgesetzes auch für je zwei Primzahlen der zweiten Art bewiesen, und man hat den Satz:

(V.) \Sp{Wenn zwei primäre complexe Primzahlen \(f(\alpha)\) und \(\varphi(\alpha)\) beide der zweiten Art angehören, so besteht unter denselben das Reciprocitätsgesetz:}
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right).\]

\NFolio{K52}{157}Es besteht also in allen drei unterschiedenen Fällen: wenn beide Primzahlen der ersten Art angehören, wenn eine der ersten Art, die andere der zweiten Art angehört, und wenn beide der zweiten Art angehören, dasselbe einfache Reciprocitätsgesetz. Das Resultat dieser Untersuchung oder das allgemeine Reciprocitätsgesetz, in so weit es hier streng bewiesen worden ist, kann daher vollständig so ausgesprochen werden:

(VI.) \Sp{Wenn \(\lambda\) eine ungrade Primzahl ist, welche in keiner der \(\frac{\lambda-3}{2}\) ersten Bernoullischen Zahlen als Faktor des Zählers enthalten ist, so findet unter je zwei, aus \(\lambda\)ten Wurzeln der Einheit gebildeten, wirklichen oder idealen, primären complexen Primzahlen \(f(\alpha)\) und \(\varphi(\alpha)\) das Reciprocitätsgesetz Statt:}
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right);\]
\Sp{wo das dem Legendreschen analog gebildete Zeichen der Reste und Nichtreste der \(\lambda\)ten Potenzen durch folgende Congruenz bestimmt ist:}
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\equiv \varphi(\alpha)^{\frac{Nf(\alpha)-1}{\lambda}}\equiv \alpha^{K}, \mo{f(\alpha)},\]
\Sp{oder wenn \(\varphi(\alpha)\) ideal, aber \(\varphi(\alpha)^{h}\) wirklich ist, durch die Congruenz:}
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)^{h}\equiv (\varphi(\alpha)^{h})^{\frac{Nf(\alpha)-1}{\lambda}}\equiv \alpha^{hK}, \mo{f(\alpha)},\]
\Sp{und wo die Bedingung, daß eine complexe Zahl \(\varphi(\alpha)\) primär ist, durch die beiden Congruenzen:}
\[\begin{gathered}\varphi(\alpha)\varphi(\alpha^{-1})\equiv \varphi(1)^{2}, \mo{\lambda}, \\ \varphi(\alpha)\equiv \varphi(1), \mo{\varrho^{2}},\end{gathered}\]
\Sp{oder wenn \(\varphi(\alpha)\) ideal, aber \(\varphi(\alpha)^{h}\) wirklich ist, durch die Congruenzen:}
\[\begin{gathered}\varphi(\alpha)^{h}\varphi(\alpha^{-1})^{h}\equiv (\varphi(1)^{h})^{2}, \mo{\lambda}, \\ \varphi(\alpha)^{h}\equiv \varphi(1)^{h}, \mo{\varrho^{2}},\end{gathered}\]
\Sp{bestimmt ist.}

\NFolio{K52}{158}Schließlich bemerke ich, daß ich außer dem hier gegebenen Beweise noch zwei andere Beweise des allgemeinen Reciprocitätsgesetzes gefunden habe, welche insofern einfacher sind, als sie bedeutend weniger Vorarbeiten erfordern. Dieselben stützen sich nämlich auf die Theorie der complexen Zahlen in \(w\) allein, so daß die ganze Theorie der complexen Zahlen in \(z\), die Eintheilung der idealen Zahlen dieser Theorie in die Klassen und Gattungen, die ganze Lehre von den ambigen Klassen und die schwierige Bestimmung der Anzahl der wirklich vorhandenen Gattungen erspart wird. Ich habe aber den hier gegebenen Beweis, auch nachdem ich die beiden kürzeren gefunden hatte, nicht unterdrücken wollen, weil er die allgemeine Anwendbarkeit der Principien des entsprechenden \Name{Gauß}ischen Beweises für die quadratischen Reste ins Licht stellt, und weil er, wenn die nöthigen Sätze aus der Theorie der complexen Zahlen in \(z\) einmal entwickelt sind, eben so einfach ist, als diese beiden neuen Beweise, welche ich der Königlichen Akademie bei einer anderen Gelegenheit vorzutragen gedenke.

\ShortRule
\NFolio{K52}{159}\Head{\SecMark{28-h1508}{Inhaltsverzeichniß}Inhaltsverzeichniß.}
\Right{Seite.}
Einleitung 19

\Go{or-28-s1}{§. 1}. Definition und allgemeine Eigenschaften der complexen Zahlen, welche der gegenwärtigen Untersuchung zu Grunde gelegt werden 32

\Go{or-28-s2}{§. 2}. Gegenseitiges Verhältniß der complexen Zahlen in \(z\) und in \(w\) 36

\Go{or-28-s3}{§. 3}. Die den Gleichungswurzeln der complexen Zahlen entsprechenden Congruenzwurzeln 39

\Go{or-28-s4}{§. 4}. Die idealen Primfaktoren der complexen Zahlen in \(z\) und in \(w\). 45

\Go{or-28-s5}{§. 5}. Verhältniß der idealen complexen Zahlen zu den wirklichen. 50

\Go{or-28-s6}{§. 6}. Eintheilung der idealen complexen Zahlen in die Klassen und Bestimmung der Klassenanzahl 56

\Go{or-28-s7}{§. 7}. Eintheilung der verschiedenen Klassen der idealen Zahlen in \(z\) in ihre Gattungen 63

\Go{or-28-s8}{§. 8}. Die idealen ambigen Zahlen, in so fern sie in gewissen wirklichen complexen Zahlen in \(z\) enthalten sind. 73

\Go{or-28-s9}{§. 9}. Darstellung der ambigen idealen Zahlen in \(z\) als wirkliche complexe Zahlen in \(u\), \(u_1\), \(u_2\) \(\ldots\) 81

\Go{or-28-s10}{§. 10}. Untersuchung aller wirklichen complexen Zahlen in \(u\), \(u_1\), \(u_2\) \(\ldots\) welche ideale ambige Zahlen in \(z\) darstellen. 88

\Go{or-28-s11}{§. 11}. Anzahl der wesentlich verschiedenen idealen Ambigen. 97

\Go{or-28-s12}{§. 12}. Die complexen Einheiten in \(w\) und in \(z\). 101

\Go{or-28-s13}{§. 13}. Die ambigen Einheiten und die nichtäquivalenten Ambigen. Schluß auf die Anzahl der wirklich vorhandenen Gattungen. 112

\Go{or-28-s14}{§. 14}. Congruenzbedingung für die Darstellbarkeit einer complexen Zahl in \(\alpha\), als Norm einer wirklichen complexen Zahl in \(w\). 116

\Go{or-28-s15}{§. 15}. Sätze über die genaue Anzahl der wirklich vorhandenen Gattungen der idealen Zahlen in \(z\). 129

\Go{or-28-s16}{§. 16}. Allgemeine Bestimmung der Anzahl der wirklich vorhandenen Gattungen für die idealen Zahlen in \(z\). 137

\Go{or-28-s17}{§. 17}. Beweis der allgemeinen Reciprocitätsgesetze. 145

\selectlanguage{german}\frenchspacing
\UnitStart{29}{PAPER 29}{29. 29te Einheitswurzeln (1861)}
\Source{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1860 (printed 1861), pp.~734--735}
\OurTitle{Bemerkungen über die aus 29ten Einheitswurzeln gebildeten complexen Zahlen}
\NFolio{K55}{734}Hieran knüpfte Hr. \Name{Kummer} folgende Bemerkungen:

Die aus \(29\)ten Einheitswurzeln gebildeten complexen Zahlen haben darum ein besonderes Interesse, weil bei ihnen zuerst die Irregularität auftritt, daß schon die Quadrate aller \Sp{idealen} Zahlen \Sp{wirklich} sind, während die Klassenanzahl nicht zwei, sondern acht ist, wie ich in einem Aufsatze in den Monatsberichten vom Juni 1853 nachgewiesen habe. Durch die von \NFolio{K55}{735}Hrn. Prof. \Name{Reuschle} berechneten idealen Primfaktoren der Zahlen \(59\), \(233\), \(349\), \(523\), \(929\) bin ich nun in den Stand gesetzt worden zu untersuchen, wie die je achtundzwanzig conjugirten idealen Zahlen sich unter die vorhandenen acht Klassen vertheilen. Es geschieht dieß in der Art, daß eine jede der sieben Klassen, welche die \Sp{idealen} Zahlen enthalten, vier von den achtuudzwanzig\Sic{745} conjugirten erhält und zwar stets diejenigen vier, deren Einheitswurzeln zusammen eine viergliedrige Periode bilden:
\[f(\alpha^{\gamma^{k}}), f(\alpha^{\gamma^{k+7}}), f(\alpha^{\gamma^{k+14}}), f(\alpha^{\gamma^{k+21}}),\]
wo \(\gamma\) eine primitive Wurzel von \(29\) ist und \(k\) eine der sieben Zahlen \(0\), \(1\), \(2\), \(3\), \(4\), \(5\), \(6\).

Die Methoden, nach denen Hr. Prof. \Name{Reuschle} diese idealen Primfaktoren berechnet hat, welche er anderweitig zu veröffentlichen gedenkt, haben ihn namentlich für \(p=349\) und \(p=523\), nicht zu den einfachsten Ausdrücken geführt. Nach einer andern Art der Berechnung habe ich für diese idealen Primfaktoren folgende einfachere Ausdrücke gefunden:
\[\begin{aligned}& p=349, \quad u=228, \quad (f(\alpha))^{2}=1+\alpha+\alpha^{2}+\alpha^{3}+\alpha^{4}+ \\ & +\alpha^{8}+\alpha^{10}+\alpha^{22}+\alpha^{25}, \\ & p=523, \quad u=226, \quad (f(\alpha))^{2}=1+\alpha^{3}+\alpha^{9}+\alpha^{16}+\alpha^{22}+ \\ & +\alpha^{24}-\alpha^{8}\Sic{746},\end{aligned}\]
welche aus den von Hrn. Prof. \Name{Reuschle} gegebenen auch durch Multiplikation mit passend gewählten Einheiten würden gewonnen werden können.

\selectlanguage{german}\frenchspacing
\UnitStart{30}{PAPER 30}{30. Zwei neue Beweise der Reciprocitätsgesetze (1862)}
\Source{\emph{Abhandlungen der Königlichen Akademie der Wissenschaften zu Berlin} 1861 (printed 1862), pp.~81--122}
\PaperTitle{Zwei neue Beweise der allgemeinen Reciprocitätsgesetze unter den Resten und Nichtresten der Potenzen, deren Grad eine Primzahl ist.}
\NFolio{K60}{81}\Center{Von H\(^{\text{rn.}}\) KUMMER.}
\Center{[Gelesen in der Akademie der Wissenschaften am 11. Juli 1861.]}
\Head{\SecMark{30-h1533}{Einleitung}Einleitung.}
\noindent Der erste Beweis der allgemeinen Reciprocitätsgesetze für Potenzreste, deren Grad eine Primzahl \(\lambda\) ist, welchen ich in den Abhandlungen der Akademie vom Jahre 1859 gegeben habe, stützt sich auf die Theorie gewisser Formen des \(\lambda\)ten Grades mit \(\lambda\) Unbestimmten, in denen die Coefficienten sowohl, als die Unbestimmten aus \(\lambda\)ten Einheitswurzeln gebildete complexe Zahlen sind. Diese Formen des \(\lambda\)ten Grades, welche ich als Normen complexer Zahlen einer höheren Ordnung behandle, stehen mit den allgemeinen Reciprocitätsgesetzen für \(\lambda\)te Potenzreste in einem eben so innigen Zusammenhange, als die quadratischen Formen mit den Reciprocitätsgesetzen für die quadratischen Reste, und man kann durch die Theorie derselben nicht nur auf dem Wege, welchen ich in der angeführten Abhandlung nach Analogie des zweiten Gaußischen Beweises des \emph{theorema fundamentale} eingeschlagen und durchgeführt habe, sondern auch auf anderen und zwar kürzeren Wegen zu den allgemeinen Reciprocitätsgesetzen gelangen. Die beiden neuen Beweise, welche ich aus dieser Quelle herleiten werde, haben ebenso wie jener zuerst gegebene ihre analogen, aus der Theorie der quadratischen Formen zu schöpfenden Beweise der quadratischen Reciprocitätsgesetze, deren kurze Entwickelung ich als Einleitung voranschicken will, um an diesen einfachsten Beispielen den Gedankengang der folgenden allgemeineren Untersuchung darzulegen.

\NFolio{K60}{82}Der erste der in dem Folgenden auszuführenden Beweise der allgemeinen Reciprocitätsgesetze beruht wesentlich nur auf der Theorie der Einheiten der, aus den Wurzeln der Gleichungen \(\alpha^{\lambda}=1\) und \(w^{\lambda}=D(\alpha)\) gebildeten, complexen Zahlen, der analoge Beweis des quadratischen Reciprocitätsgesetzes also auf der Pellschen Gleichung \(t^{2}-Du^{2}=1\). \Name{Legendre} hat bekanntlich den einen Fall, wo die zu vergleichenden Primzahlen beide von der Form \(4n+3\) sind, durch diese Pellsche Gleichung bewiesen, während er für die anderen Fälle andere Hülfsmittel aus der Theorie der quadratischen Formen anwendet, es läßt sich aber dasselbe Princip consequent für alle Fälle durchführen, wenn man einige Hülfssätze über die Existenz von Primzahlen, die gewisse Bedingungen erfüllen müssen, anwendet, welche jetzt mit Hülfe der Dirichletschen Methoden vollkommen streng bewiesen werden können.

Nimmt man in der Pellschen Gleichung
\[t^{2}-Du^{2}=1\]
die Determinante \(D\) als eine Zahl von der Form \(4n+1\), so ist nothwendig \(t\) ungrade und \(u\) grade, und diese Gleichung in die Form
\[(t+1)(t-1)=Du^{2}\]
gesetzt, ergiebt:
\[t+1=2m\varkappa^{2}, \quad t-1=2m'\lambda^{2};\]
wo
\[mm'=D \text{ und } 2\varkappa\lambda=u\]
ist. Man erhält hieraus
\[1=m\varkappa^{2}-m'\lambda^{2}.\]
Es sind nun so viele verschiedene Fälle zu betrachten, als es verschiedene Zerlegungen der Zahl \(D\) in zwei Faktoren \(m\) und \(m'\) giebt. Nimmt man für \(t\) und \(u\) die kleinsten der Pellschen Gleichung genügenden positiven Zahlen, so findet von allen diesen Fällen stets nur ein einziger wirklich Statt, auch wird dadurch der Fall, wo \(m=1\), \(m'=D\) ist, ausgeschlossen, weil \(\varkappa\) und \(\lambda\) kleiner sind, als \(t\) und \(u\). Für die eine Gleichung der Form \(1=m\varkappa^{2}-m'\lambda^{2}\), welche wirklich Statt hat, muß \(m\) quadratischer Rest von \(m'\), also auch von allen Primfaktoren des \(m'\) sein, und ebenso \(-m'\) quadratischer Rest von \(m\), also auch von allen Primfaktoren des \(m\).

\NFolio{K60}{83}Es sei nun erstens \(D=pp'\), gleich dem Produkte zweier verschiedenen Primzahlen der Form \(4n+3\), so fällt außer \(1=\varkappa^{2}-pp'\lambda^{2}\) auch \(1=pp'\varkappa^{2}-\lambda^{2}\) weg, und es bleiben nur folgende zwei Fälle übrig:
\[\begin{aligned}& 1=p\varkappa^{2}-p'\lambda^{2}, \text{ wenn } \left(\frac{p}{p'}\right)=+1, \quad \left(\frac{p'}{p}\right)=-1, \\ & 1=p'\varkappa^{2}-p\lambda^{2}, \text{ wenn } \left(\frac{p'}{p}\right)=+1, \quad \left(\frac{p}{p'}\right)=-1,\end{aligned}\]
man hat daher:
\[\begin{aligned}& \text{Wenn } \left(\frac{p}{p'}\right)=+1, \text{ so ist } \left(\frac{p'}{p}\right)=-1. \\ & \text{Wenn } \left(\frac{p}{p'}\right)=-1, \text{ so ist } \left(\frac{p'}{p}\right)=+1.\end{aligned}\]

Es sei zweitens \(D=pp'q\), und \(p\) und \(p'\) Primzahlen der Form \(4n+3\), aber \(q\) eine Primzahl der Form \(4n+1\), so sind acht Zerfällungen der Determinante \(D\) in zwei Faktoren vorhanden, und demgemäß acht verschiedene Fälle besonders zu betrachten, deren erster \(m=1\), \(m'=pp'q\) wegfällt, weil \(t\) und \(u\) die kleinsten der Pellschen Gleichung genügenden Zahlen sein sollen. Wählt man nun die Primzahl \(p'\) so, daß
\[\left(\frac{p'}{p}\right)=-1 \text{ und } \left(\frac{p'}{q}\right)=-1\]
ist, so ist nach dem bereits bewiesenen Falle des Reciprocitätsgesetzes \(\left(\frac{p}{p'}\right)=+1\), und es bleiben alsdann, wenn man die diesen Bedingungen widersprechenden Fälle ausschließt, nur folgende drei übrig:
\[\begin{aligned}& 1=p\varkappa^{2}-p'q\lambda^{2}, \text{ wenn } \left(\frac{p}{q}\right)=+1, \quad \left(\frac{q}{p}\right)=+1, \\ & 1=q\varkappa^{2}-pp'\lambda^{2}, \text{ wenn } \left(\frac{q}{p}\right)=+1, \quad \left(\frac{q}{p'}\right)=+1, \quad \left(\frac{p}{q}\right)=-1, \\ & 1=pp'\varkappa^{2}-q\lambda^{2}, \text{ wenn } \left(\frac{q}{p}\right)=-1, \quad \left(\frac{q}{p'}\right)=-1, \quad \left(\frac{p}{q}\right)=-1.\end{aligned}\]
Wenn \(\left(\frac{p}{q}\right)=+1\) ist, so findet nur der erste dieser drei Fälle Statt, welcher zugleich \(\left(\frac{q}{p}\right)=+1\) giebt; wenn ferner \(\left(\frac{q}{p}\right)=-1\) ist, so findet nur der dritte Statt, welcher zugleich \(\left(\frac{p}{q}\right)=-1\) giebt, also:
\NFolio{K60}{84}\[\begin{aligned}& \text{Wenn } \left(\frac{p}{q}\right)=+1, \text{ so ist } \left(\frac{q}{p}\right)=+1. \\ & \text{Wenn } \left(\frac{q}{p}\right)=-1, \text{ so ist } \left(\frac{p}{q}\right)=-1.\end{aligned}\]
Bestimmt man die Primzahl \(p'\) in anderer Weise, und zwar so, daß
\[\left(\frac{p}{p'}\right)=+1 \text{ und } \left(\frac{q}{p'}\right)=-1\]
ist, woraus nach den bereits bewiesenen Fällen des Reciprocitätsgesetzes \(\left(\frac{p'}{p}\right)=-1\) und \(\left(\frac{p'}{q}\right)=-1\) folgt, so bleiben nur die beiden Fälle
\[\begin{aligned}& 1=p\varkappa^{2}-p'q\lambda^{2}, \text{ wenn } \left(\frac{p}{q}\right)=+1, \quad \left(\frac{q}{p}\right)=+1, \\ & 1=pp'\varkappa^{2}-q\lambda^{2}, \text{ wenn } \left(\frac{p}{q}\right)=-1, \quad \left(\frac{q}{p}\right)=-1,\end{aligned}\]
übrig, aus welchen folgt:
\[\begin{aligned}& \text{Wenn } \left(\frac{p}{q}\right)=-1, \text{ so ist } \left(\frac{q}{p}\right)=-1. \\ & \text{Wenn } \left(\frac{q}{p}\right)=+1, \text{ so ist } \left(\frac{p}{q}\right)=+1.\end{aligned}\]

Es sei nun drittens \(D=pp'qq'\), wo \(p\) und \(p'\) Primzahlen von der Form \(4n+3\), \(q\) und \(q'\) Primzahlen der Form \(4n+1\) sind. Weil hier \(D\) auf sechzehn verschiedene Weisen in zwei Faktoren zerlegt werden kann, so sind sechzehn Fälle besonders zu betrachten, deren erster \(m=1\), \(m'=pp'qq'\) jedoch aus dem oben angegebenen Grunde wegfällt. Wählt man nun die Primzahlen \(p\) und \(p'\) in der Art, daß
\[\left(\frac{p}{q}\right)=-1, \quad \left(\frac{p}{q'}\right)=+1, \quad \left(\frac{p'}{q}\right)=+1, \quad \left(\frac{p'}{q'}\right)=-1,\]
woraus nach dem bereits Bewiesenen
\[\left(\frac{q}{p}\right)=-1, \quad \left(\frac{q'}{p}\right)=+1, \quad \left(\frac{q}{p'}\right)=+1, \quad \left(\frac{q'}{p'}\right)=-1\]
folgt, so bleiben nach Ausschließung der diesen Bedingungen widersprechenden Fälle nur folgende drei bestehen:
\[\begin{aligned}& 1=pq\varkappa^{2}-p'q'\lambda^{2}, \text{ wenn } \left(\frac{p}{p'}\right)=+1, \quad \left(\frac{q}{q'}\right)=+1, \quad \left(\frac{q'}{q}\right)=+1, \\ & 1=p'q\varkappa^{2}-pq'\lambda^{2}, \text{ wenn } \left(\frac{p'}{p}\right)=-1, \quad \left(\frac{q}{q'}\right)=-1, \quad \left(\frac{q'}{q}\right)=-1, \\ & 1=p'q'\varkappa^{2}-pq\lambda^{2}, \text{ wenn } \left(\frac{p'}{p}\right)=+1, \quad \left(\frac{q'}{q}\right)=+1, \quad \left(\frac{q}{q'}\right)=+1.\end{aligned}\] \NFolio{K60}{85}Wenn nun \(\left(\frac{q}{q'}\right)=-1\) ist, so findet nur der zweite dieser drei Fälle Statt, und man hat \(\left(\frac{q'}{q}\right)=-1\), wenn aber \(\left(\frac{q}{q'}\right)=+1\) ist, so kann nur der erste oder dritte dieser Fälle Statt haben, der eine so wie der andere ergiebt aber alsdann auch \(\left(\frac{q'}{q}\right)=+1\), also:
\[\begin{aligned}& \text{Wenn } \left(\frac{q}{q'}\right)=-1, \text{ so ist } \left(\frac{q'}{q}\right)=-1. \\ & \text{Wenn } \left(\frac{q}{q'}\right)=+1, \text{ so ist } \left(\frac{q'}{q}\right)=+1.\end{aligned}\]

Zur Vervollständigung dieses Beweises würde noch der Nachweis gehören, daß immer Primzahlen der Art existiren, wie sie hier als Hülfszahlen angewendet worden sind, ebenso wie zur Vollständigkeit des von \Name{Legendre} gegebenen Beweises noch der Beweis des Satzes gehörte, daß zu einer jeden Primzahl von der Form \(4n+1\) eine Primzahl der Form \(4n+3\) gefunden werden kann, für welche jene quadratischer Rest\Sic{747} ist; da ich aber hier nicht beabsichtige einen neuen Beweis der quadratischen Reciprocitätsgesetze aufzustellen, sondern lediglich ein einfaches und genaues Schema des analogen Beweises der allgemeinen Reciprocitätsgesetze zu geben, so würde es überflüssig sein auf den Beweis dieser Hülfssätze einzugehen, welcher durch die Dirichletschen Methoden ausgeführt werden kann.

Der andere neue Beweis der allgemeinen Reciprocitätsgesetze entspricht keinem der bisher bekannten Beweise für das quadratische Reciprocitätsgesetz; das Princip, auf welchem derselbe beruht, ist aber ebenso auf diesen besonderen Fall anwendbar, und liefert einen neuen und zwar sehr einfachen Beweis dieses Fundamentaltheorems, welchen ich hier ebenfalls ausführen will, um in ihm die Umrisse der betreffenden allgemeineren Untersuchung einfach und klar zu zeigen.

Es seien \(p\) und \(p'\) Primzahlen der Form \(4n+3\), \(q\) und \(q'\) Primzahlen der Form \(4n+1\), und \(r\) eine Primzahl, welche sich durch eine quadratische Form der Determinante \(-p\) darstellen läßt, welche also der Bedingung
\[\left(\frac{-p}{r}\right)=1\]
genügt: so wird im allgemeinen \(r\) nicht durch die Hauptklasse darstellbar sein, sondern durch irgend eine andere Klasse der Formen dieser Determinante. \NFolio{K60}{86}Es ist aber alsdann nothwendig eine Potenz von \(r\) durch die Hauptform \(x^{2}+p\gamma^{2}\Sic{748}\) darstellbar, und der Exponent der niedrigsten, durch die Haupform\Sic{749} darstellbaren Potenz von \(r\) ist ein Theiler der Klassenanzahl der quadratischen Formen der Determinante \(-p\), m. s. \Name{Gauß} \emph{disq. arithm. art.} 305. Diese Klassenanzahl ist aber nothwendig eine ungrade Zahl, weil für die Determinante \(-p\) außer der Hauptklasse keine \emph{classis anceps} existirt und außer dieser einen Hauptklasse alle anderen Klassen, wenn man zu jeder ihre entgegengesetzte hinzunimmt, paarweise vorkommen, m. s. \Name{Gauß} \emph{disq. arith. art.} 303. Es ist daher auch der Exponent der Potenz, zu welcher \(r\) erhoben werden muß, um durch die Hauptform darstellbar zu sein, nothwendig ungrade. Bezeichnet man denselben mit \(2h+1\), so hat man
\[x^{2}+py^{2}=r^{2h}\cdot r,\]
und diese Gleichung als Congruenz nach dem Modul \(p\) betrachtet, zeigt, daß \(\left(\frac{r}{p}\right)=1\) sein muß, also:
\[\text{Wenn } \left(\frac{-p}{r}\right)=+1, \text{ so ist } \left(\frac{r}{p}\right)=+1.\]
Nimmt man nun erstens \(r=p'\) von der Form \(4n+3\), und zweitens \(r=q\) von der Form \(4n+1\), so hat man:
\[\begin{aligned}& \text{Wenn } \left(\frac{p}{p'}\right)=-1, \text{ so ist } \left(\frac{p'}{p}\right)=+1. \\ & \text{Wenn } \left(\frac{p}{q}\right)=+1, \text{ so ist } \left(\frac{q}{p}\right)=+1.\end{aligned}\]
Es sei zweitens \(r\) irgend eine Primzahl, welche sich durch quadratische Formen der Determinante \(+q\) darstellen läßt, für welche also
\[\left(\frac{q}{r}\right)=+1\]
ist. Es ist alsdann nothwendig eine bestimmte Potenz von \(r\), deren Exponent ein Divisor der Klassenanzahl der quadratischen Formen der Determinante \(+q\) ist, durch die Hauptform \(x^{2}-qy^{2}\) darstellbar, und weil für die Determinante \(+q\) ebenfalls nur die eine Hauptklasse als \emph{classis anceps} existirt, so ist die Klassenanzahl und folglich auch der Exponent der durch die Hauptform darstellbaren Potenz von \(r\) eine ungrade Zahl. Bezeichnet man denselben mit \(2h+1\), so hat man
\NFolio{K60}{87}\[x^{2}-qy^{2}=r^{2h}\cdot r,\]
und diese Gleichung, als Congruenz nach dem Modul \(q\) betrachtet, giebt \(\left(\frac{r}{q}\right)=1\), also:
\[\text{Wenn } \left(\frac{q}{r}\right)=+1, \text{ so ist } \left(\frac{r}{q}\right)=+1.\]
Nimmt man nun \(r\) einerseits als Primzahl \(p\) von der Form \(4n+3\), andererseits als Primzahl \(q'\) von der Form \(4n+1\), so hat man:
\[\begin{aligned}& \text{Wenn } \left(\frac{q}{p}\right)=+1, \text{ so ist } \left(\frac{p}{q}\right)=+1. \\ & \text{Wenn } \left(\frac{q}{q'}\right)=+1, \text{ so ist } \left(\frac{q'}{q}\right)=+1.\end{aligned}\]
Die hier bewiesenen vier Fälle erschöpfen die quadratischen Reciprocitätsgesetze unter je zwei ungraden Primzahlen vollständig, weil die vier anderen Fälle, nämlich:
\[\begin{aligned}& \text{Wenn } \left(\frac{p}{p'}\right)=+1, \text{ so ist } \left(\frac{p'}{p}\right)=-1, \\ & \text{Wenn } \left(\frac{p}{q}\right)=-1, \text{ so ist } \left(\frac{q}{p}\right)=-1, \\ & \text{Wenn } \left(\frac{q}{p}\right)=-1, \text{ so ist } \left(\frac{p}{q}\right)=-1, \\ & \text{Wenn } \left(\frac{q}{q'}\right)=-1, \text{ so ist } \left(\frac{q'}{q}\right)=-1,\end{aligned}\]
aus denselben unmittelbar folgen.

Der Vortheil, welchen dieser sehr einfache Beweis vor dem obigen voraus hat, daß er keine Hülfssätze über die Existenz von Primzahlen, welche gewisse Bedingungen erfüllen, nöthig hat, geht in dem allgemeineren Falle verloren, wo es sich um \(\lambda\)te Potenzreste handelt. Es scheint überhaupt, daß die allgemeinen Reciprocitätsgesetze aus der von mir zu Grunde gelegten Theorie complexer Zahlen ohne Anwendung solcher Hülfs-Primzahlen sich nicht möchten vollständig beweisen lassen; aber diese Theorie liefert zugleich auch den Beweis für die Existenz aller dieser Hülfsprimzahlen, so daß der vollkommenen Strenge der Beweise durch deren Anwendung nichts vergeben wird.

\NFolio{K60}{88}Die beiden neuen Beweise der allgemeinen Reciprocitätsgesetze sind besonders auch darum einfacher, als der erste, in den Abhandlungen der Akademie vom Jahre 1859 gegebene, weil sie die Betrachtung derjenigen besonderen Art complexer Zahlen, welche ich dort als complexe Zahlen in \(z\) bezeichnet habe, nicht erfordern, sondern lediglich auf der Theorie der, aus den Wurzeln der Gleichungen \(\alpha^{\lambda}=1\) und \(w^{\lambda}=D(\alpha)\) gebildeten complexen Zahlen in \(w\) beruhen. Die Resultate der in jener Abhandlung entwickelten Theorie der complexen Zahlen in \(w\) werden daher in der gegenwärtigen Untersuchung überall ihre Anwendung finden. Da dieselben aber für den gegenwärtigen Zweck noch nicht ausreichen, so soll diese Theorie zunächst noch in so weit vervollständigt und weiter ausgeführt werden, daß alsdann die allgemeinen Reciprocitätsgesetze mit Leichtigkeit aus ihr gefolgert werden können.

\Head{\SecMark{30-s1}{§ 1. Die complexen Zahlen in w, deren Normen keine anderen Primfaktoren enthalten, als die der Determinante D(α) und 1-α und Einheiten in α}§. 1.\NL Die complexen Zahlen in \(w\), deren Normen keine anderen Primfaktoren enthalten, als die der Determinante \(D(\alpha)\) und \(1-\alpha\) und Einheiten in \(\alpha\).}
Die complexen Zahlen in \(w\), welche keinen der im \Go{or-28-s4}{§. 4}. der ersten Abhandlung über die allgemeinen Reciprocitätsgesetze vom Jahre 1859 definirten idealen Primfaktoren enthalten, deren Normen also lediglich aus den Primfaktoren der Determinante \(D(\alpha)\), dem Faktor \(1-\alpha=\varrho\) und Einheiten in \(\alpha\) zusammengesetzt sind, stehen mit den Einheiten in \(w\) im genausten Zusammenhange. Dieselben werden aus dem, pag. \Go{or-f-K52-111}{111}. der genannten Abhandlung aufgestellten Systeme der in der Form
\[\EqKey{or-eq-1546-1}\varepsilon(w)^{a} \varepsilon_1(w)^{a_1} \ldots \varepsilon_{\mu-1}(w)^{a_{\mu-1}} \tag{1.}\]
enthaltenen Einheiten abgeleitet, deren Normen gleich Eins sind, und welche in so fern von einander unabhängig sind, daß der Quotient je zweier derselben niemals eine \(\varrho\)te Potenz einer Einheit sein kann.

Die in dieser Form \Go{or-eq-1546-1}{(1.)} enthaltenen Einheiten, deren Anzahl gleich \(\lambda^{\mu}\) ist, weil jeder der \(\mu\) Exponenten \(a\), \(a_1\), \(\ldots\) \(a_{\mu-1}\) alle \(\lambda\) Werthe \(0\), \(1\), \(2\),\Sic{750} \(\lambda-1\) erhalten kann, haben noch eine gewisse Unbestimmtheit an sich, da sie mit den Potenzen der einfachen Einheit \(\alpha\) beliebig multiplicirt genommen werden können. Wenn
\NFolio{K60}{89}\[E(w)=A+A_1w+A_2w^{2}+\ldots+A_{\lambda-1}w^{\lambda-1}\]
irgend eine dieser \(\lambda^{\mu}\) Einheiten ist, so hat man
\[NE(w)=1\equiv A^{\lambda}, \mo{D(\alpha)},\]
also
\[(A-1)(A\alpha-1)(A\alpha^{2}-1) \ldots (A\alpha^{\lambda-1}-1)\equiv 0, \mo{D(\alpha)}.\]
Wenn nun \(f(\alpha)\) irgend ein beliebig zu wählender Primfaktor der Determinante \(D(\alpha)\) ist, so muß nothwendig einer, und auch nur einer der Faktoren dieses Produkts durch \(f(\alpha)\) theilbar sein, man hat daher
\[A\alpha^{k}-1\equiv 0, \mo{f(\alpha)},\]
für einen bestimmten Werth des \(k\). Nimmt man nun die Einheit \(\alpha^{k}E(w)\) statt \(E(w)\), so ist \(A\alpha^{k}\) der erste Coefficient der Entwickelung, welcher demnach congruent Eins ist, nach dem Modul \(f(\alpha)\). Man kann also jede Einheit, deren Norm gleich Eins ist, durch Multiplication mit einer passenden Einheit \(\alpha^{k}\) so einrichten, daß in ihrer Darstellung als ganze rationale Funktion von \(w\) das erste, \(w\) nicht enthaltende Glied congruent Eins ist, für irgend einen beliebig zu wählenden Primfaktor der Determinante als Modul.

Es sei nun \(E(w)\) irgend eine in der Form \Go{or-eq-1546-1}{(1.)} enthaltene Einheit, so gewählt, daß in dem Ausdrucke
\[E(w)=A+A_1w+A_2w^{2}+\ldots+A_{\lambda-1}w^{\lambda-1}\]
das erste Glied \(A\) congruent Eins sei, nach dem als Primfaktor in der Determinante \(D(\alpha)\) enthaltenen Modul \(f(\alpha)\), so hat der Ausdruck
\[PE(w)=1+E(w)+E(w)E(w\alpha)+\ldots+E(w)E(w\alpha) \ldots E(w\alpha^{\lambda-2})\]
die Eigenschaft, daß
\[E(w)PE(w\alpha)=PE(w)\]
ist. Bezeichnet man diesen Ausdruck \(PE(w)\), als ganze rationale Funktion von \(w\) oder complexe Zahl in \(w\), mit \(F(w)\), so hat man
\[\EqKey{or-eq-1548-2}E(w)F(w\alpha)=F(w). \tag{2.}\]
Diese Gleichung würde nichtssagend sein, wenn \(PE(w)\) d. i. \(F(w)\) gleich Null wäre, es ist aber leicht zu zeigen, daß dieser Fall niemals eintreten kann. Ordnet man nämlich den Ausdruck \(PE(w)\) nach Potenzen von \(w\), ohne von der Gleichung \(w^{\lambda}=D(\alpha)\) Gebrauch zu machen, so erhält man
\[PE(w)=C+C_1w+C_2w^{2}+C_3w^{3}+\ldots\]
wo
\[C=1+A+A^{2}+A^{3}+\ldots+A^{\lambda-1},\] \NFolio{K60}{90}und man hat
\[NPE(w)\equiv C^{\lambda}, \mo{D(\alpha)}.\]
Nach dem Modul \(f(\alpha)\), Primfaktor von \(D(\alpha)\), ist aber
\[A\equiv 1, \mo{f(\alpha)},\]
und folglich
\[C\equiv \lambda, \mo{f(\alpha)},\]
also
\[NPE(w)\equiv \lambda^{\lambda}, \mo{f(\alpha)}.\]
Da nun die Norm von \(PE(w)\) nicht congruent Null ist, nach dem Modul \(f(\alpha)\), so kann sie auch nicht gleich Null sein, und es kann darum auch \(PE(w)\), d. i. \(F(w)\) selbst nicht gleich Null sein.

Wenn nun die complexe Zahl \(F(w)\) irgend einen der definirten idealen Primfaktoren \(\varphi(w)\) enthält, so zeigt die Gleichung \Go{or-eq-1548-2}{(2.)}, daß auch \(F(w\alpha)\) denselben enthalten muß, und wenn \(w\) in \(w\alpha\), \(w\alpha^{2}\), \(\ldots\) verwandelt wird, daß auch alle zu \(F(w)\) conjugirten complexen Zahlen denselben enthalten müssen. Es muß darum \(F(w)\) außer dem idealen Primfaktor \(\varphi(w)\) auch alle zu demselben conjugirten enthalten, welche sich zu einem complexen Faktor in \(\alpha\) zusammensetzen. Weil in derselben Weise alle in \(F(w)\) enthaltenen definirten idealen Primfaktoren sich zu complexen Faktoren in \(\alpha\) zusammensetzen, so hat man
\[\EqKey{or-eq-1549-3}F(w)=\Psi(\alpha)F_1(w), \tag{3.}\]
wo \(F_1(w)\) keinen definirten idealen Primfaktor weiter enthält. Wenn nun \(\Psi(\alpha)\) eine \Sp{wirkliche} complexe Zahl in \(\alpha\) ist, so muß auch \(F_1(w)\) eine wirkliche complexe Zahl in \(w\) sein, wenn aber \(\Psi(\alpha)\) \Sp{ideal} ist und \(h\) bezeichnet die Klassenzahl der idealen Zahlen in \(\alpha\), so ist \(\Psi(\alpha)^{h}\) wirklich, und darum auch \(F_1(w)^{h}\) wirklich. Die Gleichungen \Go{or-eq-1548-2}{(2.)} und \Go{or-eq-1549-3}{(3.)} geben alsdann
\[E(w)^{h}F_1(w\alpha)^{h}=F_1(w)^{h}.\]
Bestimmt man nun die Zahlen \(i\) und \(k\) so, daß
\[hk=1+i\lambda\]
ist, welches stets möglich ist, weil \(h\) nicht durch \(\lambda\) theilbar, und erhebt zur \(k\)ten Potenz, so wird
\[E(w)^{1+i\lambda}F_1(w\alpha)^{hk}=F\Sic{751}(w)^{hk}.\]
Es ist nun \(E(w)^{i\lambda}\), als \(\lambda\)te Potenz einer Einheit, deren Norm gleich Eins ist, zugleich eine \(\varrho\)te Potenz einer solchen Einheit, man kann daher setzen:
\[E(w)^{i\lambda}=E_1(w)^{\varrho}=\frac{E_1(w)}{E_1(w\alpha)},\] \NFolio{K60}{91}man hat demnach
\[E(w)\frac{F_1(w\alpha)^{hk}}{E_1(w\alpha)}=\frac{F_1(w)^{hk}}{E_1(w)},\]
und wenn
\[\frac{F_1(w)^{hk}}{E_1(w)}=\Delta(w)\]
gesetzt wird:
\[\EqKey{or-eq-1549-4}E(w)\Delta(w\alpha)=\Delta(w), \quad E(w)=\frac{\Delta(w)}{\Delta(w\alpha)}, \tag{4.}\]
wo \(\Delta(w)\) eine wirkliche und ganze complexe Zahl in \(w\) ist, welche keinen definirten Primfaktor enthält, und welche von allen Faktoren in \(\alpha\), den wirklichen, so wie den idealen befreit anzunehmen ist. Man hat daher folgenden Satz:

I. \Sp{Jede Einheit \(E(w)\), deren Norm gleich Eins ist, läßt sich als Quotient zweier conjugirten, wirklichen Zahlen \(\Delta(w)\) und \(\Delta(w\alpha)\) darstellen, deren Normen keine anderen Faktoren enthalten, als die der Determinante \(D(\alpha)\) und außerdem \(1-\alpha\) und Einheiten in \(\alpha\).}

\noindent Zu bemerken ist noch, daß wenn \(E(w)\) eine der \(\lambda^{\mu}\) in der Form \Go{or-eq-1546-1}{(1.)} enthaltenen Einheiten ist, \(\Delta(w)\) niemals eine Einheit sein kann, deren Norm gleich Eins ist.

Um die complexen Zahlen \(\Delta(w)\) noch näher zu bestimmen, setze ich:
\[\begin{aligned}\Delta(w) & =B+B_1w+B_2w^{2}+\ldots+B_{\lambda-1}w^{\lambda-1}, \\ E(w) & =A+A_1w+A_2w^{2}+\ldots+A_{\lambda-1}w^{\lambda-1}, \\ E(w)\Delta(w\alpha) & =C+C_1w+C_2w^{2}+\ldots+C_{\lambda-1}w^{\lambda-1}.\end{aligned}\]
Die Ausführung der Multiplikation ergiebt alsdann:
\[\begin{aligned}C & =AB+w^{\lambda}(A_1B_{\lambda-1}\alpha^{\lambda-1}+A_2B_{\lambda-2}\alpha^{\lambda-2}+\ldots+A_{\lambda-1}B_1\alpha), \\ C_1 & =AB_1\alpha+A_1B+w^{\lambda}(A_2B_{\lambda-1}\alpha^{\lambda-1}+\ldots+A_{\lambda-1}B_2\alpha^{2}), \\ C_2 & =AB_2\alpha^{2}+A_1B_1\alpha+A_2B+w^{\lambda}(A_3B_{\lambda-1}\alpha^{\lambda-1}+\ldots+A_{\lambda-1}B_3\alpha^{3}), \\ & \text{etc.} \quad \text{etc.}\end{aligned}\]

Die Gleichung \Go{or-eq-1549-4}{(4.)} giebt demnach folgendes System von \(\lambda\) Congruenzen für den Modul \(w^{\lambda}=D(\alpha)\):
\NFolio{K60}{92}\[\EqKey{or-eq-1553-5}\left.\begin{aligned}& (A-1)B\equiv 0, \\ & (A\alpha-1)B_1+A_1B\equiv 0, \\ & (A\alpha^{2}-1)B_2+A_1B_1\alpha+A_2B\equiv 0, \\ & (A\alpha^{3}-1)B_3+A_1B_2\alpha^{2}+A_2B_1\alpha+A_3B\equiv 0, \\ & \text{etc.} \quad \text{etc.}\end{aligned}\right. \mo{D(\alpha)}. \tag{5.}\]
Es seien nun eben so, wie im \Go{or-28-s9}{§. 9}, pag. \Go{or-f-K52-86}{86} der früheren Abhandlung: \(f(\alpha)\), \(f_1(\alpha)\), \(\ldots\) \(f_{r-1}(\alpha)\) die verschiedenen, in der Determinante \(D(\alpha)\) enthaltenen Primfaktoren, und
\[D(\alpha)=E(\alpha)\cdot f(\alpha)^{m}\cdot f_1(\alpha)^{m_1} \ldots f_{r-1}(\alpha)^{m_{r-1}}.\]
Ferner sei
\[\begin{gathered}\begin{array}{lll}u^{\lambda} & =e(\alpha)f(\alpha)^{m} & =\delta(\alpha), \\ u_1^{\lambda} & =e_1(\alpha)f_1(\alpha)^{m_1} & =\delta_1(\alpha), \\ \vdots & \vdots & \vdots \\ u_{r-1}^{\lambda} & =e_{r-1}(\alpha)f_{r-1}(\alpha)^{m_{r-1}} & =\delta_{r-1}(\alpha),\end{array} \\ E(\alpha)=e(\alpha)e_1(\alpha) \ldots e_{r-1}(\alpha), \quad D(\alpha)=\delta(\alpha)\delta_1(\alpha) \ldots \delta_{r-1}(\alpha), \\ w=uu_1 \ldots u_{r-1},\end{gathered}\]
wo die Exponenten \(m\), \(m_1\) \(\ldots\) \(m_{r-1}\) nicht durch \(\lambda\) theilbar sind, und nur solche Werthe haben, daß die Faktoren der Determinante \(\delta(\alpha)\), \(\delta_1(\alpha)\) \(\ldots\) \(\delta_{r-1}(\alpha)\) alle einzeln wirklich sind, auch für ideale Primfaktoren \(f(\alpha)\), \(f_1(\alpha)\) \(\ldots\) \(f_{r-1}(\alpha)\).

Wenn die Congruenzen \Go{or-eq-1553-5}{(5.)}, welche für den Modul \(D(\alpha)\) gelten, in Beziehung auf den Faktor \(\delta_s(\alpha)\) oder den Primfaktor \(f_s(\alpha)\) aufgefaßt werden, so muß, wie oben gezeigt worden, eine der Zahlen \(A-1\), \(A\alpha-1\), \(\ldots\) \(A\alpha^{\lambda-1}-1\), und nur eine durch \(f_s(\alpha)\) theilbar sein. Diese eine sei \(A\alpha^{n_s}-1\), so ergeben die Congruenzen \Go{or-eq-1553-5}{(5.)}, daß die ersten \(n_s\) Coefficienten
\[B, B_1, \ldots B_{n_s-1},\]
alle durch \(\delta_s(\alpha)\) theilbar sein müssen, daß aber der Coefficient \(B_{n_s}\) nicht durch \(f_s(\alpha)\) theilbar sein kann, weil sonst alle Coefficienten von \(\Delta(w)\) durch \(f_s(\alpha)\) theilbar wären, und darum \(\Delta(w)\) selbst diesen complexen Faktor in \(\alpha\) enthalten würde.

Da nun die \(n\) ersten Coefficienten des \(\Delta(w)\) durch \(\delta(\alpha)=u^{\lambda}\) theilbar sind, der \(n+1\)te aber nicht durch \(f(\alpha)\) theilbar, ferner die \(n_1\) ersten Coefficienten \NFolio{K60}{93}durch \(\delta_1(\alpha)=u_1^{\lambda}\) theilbar, der \(n_1+1\)te aber nicht durch \(f_1(\alpha)\) theilbar u. s. w., so kann man aus \(\Delta(w)\) die Faktoren \(u^{n}\), \(u_1^{n_1}\), u. s. w. herausheben, und erhält demnach
\[\Delta(w)=u^{n}\cdot u_1^{n_1} \ldots u_{r-1}^{n_{r-1}}f(u, u_1 \ldots u_{r-1}), \tag{6.}\]
wo \(f(u, u_1, \ldots u_{r-1})\) eine aus den Irrationalitäten \(u\), \(u_1\), \(\ldots\) \(u_{r-1}\) gebildete complexe Zahl von folgender Form ist:
\[f(u, u_1 \ldots u_{r-1})=\sum\nolimits_{k} a_k u^{|k-n|} u_1^{|k-n_1|} \ldots u_{r-1}^{|k-n_{r-1}|}, \tag{7.}\]
für \(k=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\), und \(|k-n|\), \(|k-n_1|\) \(\ldots\) \(|k-n_{r-1}|\) die kleinsten nicht negativen Reste der Zahlen \(k-n\), \(k-n_1\) \(\ldots\) \(k-n_{r-1}\), nach dem Modul \(\lambda\) bezeichnen, und wo die Norm von \(f(u, u_1 \ldots n_{r-1}\Sic{752})\) keinen der Primfaktoren der Determinante \(f(\alpha)\), \(f_1(\alpha)\) \(\ldots\) \(f_{r-1}(\alpha)\) weiter enthält, also nur noch aus einer Potenz von \(\varrho\) und einer Einheit \(E(\alpha)\) bestehen kann, man vergleiche pag. \Go{or-f-K52-86}{86}. und \Go{or-f-K52-87}{87}. der früheren Abhandlung.

Nach der oben für die Einheit \(E(w)\) festgesetzten Bestimmung ist \(A-1\) durch \(f(\alpha)\) theilbar und darum \(n=0\), man hat also
\[\Delta(w)=u_1^{n_1} u_2^{n_2} \ldots u_{r-1}^{n_{r-1}}f(u, u_1 \ldots u_{r-1}),\]
und
\[N\Delta(w)=\delta_1(\alpha)^{n_1} \ldots \delta_{r-1}(\alpha)^{n_{r-1}}\varrho^{k}\cdot \alpha^{c}\varepsilon_1(\alpha)^{c_1}\varepsilon_2(\alpha)^{c_2} \ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}},\]
wenn \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\) \(\ldots\) \(\varepsilon_{\mu-1}(\alpha)\) ein vollständiges System von Fundamentaleinheiten in \(\alpha\) bezeichnen. Sucht man nun für jede der \(\lambda^{\mu}\) verschiedenen, in der Form \Go{or-eq-1546-1}{(1.)} enthaltenen Einheiten die zugehörige complexe Zahl \(\Delta(w)\), so erhält man \(\lambda^{\mu}\) solche Zahlen \(\Delta(w)\), welche alle wesentlich von einander verschieden sind, in der Art, daß in den Normen derselben die Exponenten \(n\), \(n_1\), \(\ldots\) \(n_{r-1}\), \(k\), \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\) nicht nur nicht gleich, sondern auch nicht alle congruent sein können, nach dem Modul \(\lambda\), oder was dasselbe ist, daß der Quotient der Normen zweier solcher Zahlen nicht eine \(\lambda\)te Potenz sein kann.

Es seien \(E(w)\) und \(E_1(w)\) zwei verschiedene Einheiten der Form \Go{or-eq-1546-1}{(1.)} und \(\Delta(w)\) und \(\Delta_1(w)\) die ihnen zugehörigen complexen Zahlen, so daß
\[E(w)=\frac{\Delta(w)}{\Delta(w\alpha)}, \quad E_1(w)=\frac{\Delta_1(w)}{\Delta_1(w\alpha)},\] \NFolio{K60}{94}sei ferner
\[\frac{E(w)}{E_1(w)}=E_2(w),\]
so ist \(E_2(w)\) ebenfalls eine in der Form \Go{or-eq-1546-1}{(1.)} enthaltene Einheit. Dieselbe gebe
\[E_2(w)=\frac{\Delta_2(w)}{\Delta_2(w\alpha)},\]
so hat man
\[\frac{\Delta_1(w\alpha)\Delta_2(w\alpha)}{\Delta(w\alpha)}=\frac{\Delta_1(w)\Delta_2(w)}{\Delta(w)}.\]
Da dieser Ausdruck ungeändert bleibt, wenn \(w\) in \(w\alpha\) verwandelt wird, so folgt wegen der Irreduktibilität der Gleichung \(w^{\lambda}-D(\alpha)=0\), daß er eine symmetrische Funktion aller Wurzeln dieser Gleichung sein muß und darum eine complexe Zahl in \(\alpha\), welche jedoch auch eine gebrochene sein kann. Es ist demnach
\[\frac{\Delta_1(w)\Delta_2(w)}{\Delta(w)}=\Psi(\alpha),\]
und hieraus folgt
\[N\Delta_1(w)N\Delta_2(w)=\Psi(\alpha)^{\lambda}N\Delta(w).\]

Wäre nun der Quotient der Normen \(N\Delta(w)\) und \(N\Delta_1(w)\) einer \(\lambda\)ten Potenz gleich, so müßte auch \(N\Delta_2(w)\) eine \(\lambda\)te Potenz sein, und zwar die \(\lambda\)te Potenz einer ganzen complexen Zahl in \(\alpha\), und weil \(N\Delta_2(w)\) dieselbe Form hat, wie \(N\Delta(w)\), nämlich
\[N\Delta_2(w)=\delta_1(\alpha)^{n_1} \ldots \delta_{r-1}(\alpha)^{n_{r-1}}\varrho^{k}\alpha^{c}\varepsilon_1(\alpha)^{c_1} \ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}},\]
so müßten die Exponenten \(n_1\) \(\ldots\) \(n_{r-1}\) \(k\), \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\), alle einzeln durch \(\lambda\) theilbar sein. Da die Exponenten \(n_1\), \(n_2\) \(\ldots\) \(n_{r-1}\) kleiner als \(\lambda\) sind, so müßten diese nothwendig gleich Null sein. Was den Exponenten \(k\) betrifft, so müßte dieser ebenfalls gleich Null sein. Um dieses letztere vollständig zu beweisen, setze ich die complexe Zahl \(\Delta_2(w)\) in die Form:
\[\Delta_2(w)=G+G_1(1-w)+G_2(1-w)^{2}+\ldots+G_{\lambda-1}(1-w)^{\lambda-1}.\]
Wenn nun \(G_i\) der erste nicht durch \(\varrho\) theilbare Coefficient dieser Form ist, so hat man:
\[\Delta_2(w)=(1-w)^{i}\Phi(w)+\varrho\Psi(w),\]
wo
\[\Phi(w)=G_i+G_{i+1}(1-w)+\ldots+G_{\lambda-1}(1-w)^{\lambda-i-1},\]
also \(N\Phi(w)\) nicht durch \(\varrho\) theilbar. Aus dieser Form des \(\Delta_2(w)\) folgt
\[N\Delta_2(w)\equiv N(1-w)^{i}N\Phi(w), \mo{\varrho^{\lambda}},\] \NFolio{K60}{95}also \(N\Delta_2(w)\) enthält den Faktor \(\varrho\) genau ebenso oft, als \(N(1-w)^{i}\), also genau \(i\) mal, und weil \(i<\lambda\) ist, so folgt daß \(N\Delta_2(w)\) den Faktor \(\varrho\) nur dann mehr als \(\lambda-1\) mal enthalten kann, wenn \(\Delta_2(w)\) selbst den Faktor \(\varrho\) enthält, welcher Fall dadurch ausgeschlossen ist, daß \(\Delta_2(w)\) überhaupt keinen Faktor in \(\alpha\) enthalten soll. Es folgt hieraus, daß \(k\), welches durch \(\lambda\) theilbar und kleiner als \(\lambda\) sein muß, nur den Werth Null haben kann. Man hat demnach
\[N\Delta_2(w)=E(\alpha)^{\lambda},\]
und wenn \(\frac{\Delta_2(w)}{E(\alpha)}\), als ganze complexe Zahl, deren Norm gleich Eins ist, mit \(\mathrm{E}(w)\) bezeichnet wird, so hat man
\[E_2(w)=\frac{\Delta_2(w)}{\Delta_2(w\alpha)}=\frac{\mathrm{E}(w)}{\mathrm{E}(w\alpha)}=\mathrm{E}(w)^{\varrho}.\]
Die Einheit \(E_2(w)\) ist also nothwendig eine \(\varrho\)te Potenz einer Einheit, woraus folgt, daß wenn der Quotient der Normen \(N\Delta(w)\) und \(N\Delta_1(w)\) eine \(\lambda\)te Potenz ist, der Quotient der entsprechenden Einheiten \(E(w)\) und \(E_1(w)\) eine \(\varrho\)te Potenz einer Einheit ist, und folglich \(E(w)\) und \(E_1(w)\) nicht zwei verschiedene Einheiten der Form \Go{or-eq-1546-1}{(1.)}.

Die \(\lambda^{\mu}\) wesentlich verschiedenen complexen Zahlen \(\Delta(w)\), welche man aus den \(\lambda^{\mu}\) verschiedenen Einheiten der Form \Go{or-eq-1546-1}{(1.)} erhält, haben alle die Eigenschaft, daß sie den einen Primfaktor \(f(\alpha)\) der Determinante \(D(\alpha)\) nicht enthalten. Will man diesen Primfaktor ebenfalls in den Normen zulassen, so hat man nur jede der \(\lambda^{\mu}\) Zahlen \(\Delta(w)\) mit den Größen \(1\), \(w\), \(w^{2}\) \(\ldots\) \(w^{\lambda-1}\) zu multipliciren, wodurch man \(\lambda^{\mu+1}\) Zahlen \(\Delta(w)\) erhält, deren Normen von der Form
\[\EqKey{or-eq-1559-8}N\Delta(w)=\delta(\alpha)^{n}\delta_1(\alpha)^{n_1} \ldots \delta_{r-1}(\alpha)^{n_{r-1}}\varrho^{k}\alpha^{c}\varepsilon_1(\alpha)^{c_1} \ldots \varepsilon_{\mu-1}(\alpha)^{c^{\mu-1}}\Sic{753}, \tag{8.}\]
nur verschiedene, d. i. nach dem Modul \(\lambda\) nicht congruente Exponenten \(n\), \(n_1\) \(\ldots\) \(n_{r-1}\), \(k\), \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\) haben, und welche die Eigenschaft besitzen, daß
\[\frac{\Delta(w)}{\Delta(w\alpha)}=E(w)\]
gleich einer Einheit ist, deren Norm gleich Eins ist. Da nur \(\lambda^{\mu+1}\) wesentlich verschiedene complexe Zahlen \(\Delta(w)\) existiren, welche aus den Einheiten der Form \Go{or-eq-1546-1}{(1.)} erzeugt werden können, und da die in \(N\Delta(w)\) enthaltenen \(\mu+1+r\) Exponenten \(n\), \(n_1\) \(\ldots\) \(n_{r-1}\), \(k\), \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\), \(\lambda^{\mu+1+r}\) verschiedene, nach dem \NFolio{K60}{96}Modul \(\lambda\) nicht congruente Werthverbindungen zulassen, so folgt, daß diese nicht alle Statt haben können, sondern daß unter diesen Exponenten gewisse einschränkende Bedingungen Statt haben müssen, welche jetzt entwickelt werden sollen.

Wenn man die Zahl \(\Delta(w)\), deren Norm den bei \Go{or-eq-1559-8}{(8.)} gegebenen Ausdruck hat, mit \(w^{\lambda-n_s}\) multiplicirt, wo \(n_s\) der Exponent der in der Norm enthaltenen Potenz \(\delta_s^{n_s}\) ist, so wird \(w^{\lambda-n_s}\Delta(w)\) durch \(\delta_s(\alpha)\) theilbar, wenn nun
\[\frac{w^{\lambda-n_s}\Delta(w)}{\delta_s(\alpha)}=\Delta'(w)\]
gesetzt wird, so kommt in der Norm von \(\Delta'(w)\) der Faktor \(\delta_s(\alpha)\) nicht vor, und die Exponenten der Potenzen von \(\delta(\alpha)\), \(\delta_1(\alpha)\) \(\ldots\) \(\delta_{r-1}(\alpha)\), mit Ausschluß von \(\delta_s(\alpha)\) werden \(\lambda+n-n_s\), \(\lambda+n_1-n_s\), \(\ldots\) \(\lambda+n_{r-1}-n_s\). Nimmt man nun in Beziehung auf den in \(\delta_s(\alpha)\) enthaltenen Primfaktor \(f_s(\alpha)\) den Index, welcher durch \(\operatorname{Ind}_s\) bezeichnet werden soll, so daß allgemein für jede complexe Zahl \(\varphi(\alpha)\)
\[\varphi(\alpha)^{\frac{Nf_s(\alpha)-1}{\lambda}}\equiv \left(\frac{\varphi(\alpha)}{f_s(\alpha)}\right)\equiv \alpha^{\operatorname{Ind}_s \varphi(\alpha)}, \mo{f_s(\alpha)},\]
ist, und bemerkt, daß die Norm einer jeden complexen Zahl in \(w\) in Beziehung auf jeden Primfaktor der Determinante \(D(\alpha)\) einer \(\lambda\)ten Potenz congruent, also der Index derselben congruent Null ist, \(\mo{\lambda}\), so erhält man:
\[\EqKey{or-eq-1560-9}\begin{gathered}0\equiv (n-n_s)\operatorname{Ind}_s \delta(\alpha)+(n_1-n_s)\operatorname{Ind}_s \delta_1(\alpha)+\ldots+(n_{r-1}-n_s)\operatorname{Ind}_s \delta_{r-1}(\alpha) \\ +k\operatorname{Ind}_s \varrho+c\operatorname{Ind}_s (\alpha)+c_1\operatorname{Ind}_s \varepsilon_1(\alpha)+\ldots+c_{\mu-1}\operatorname{Ind}_s \varepsilon_{\mu-1}(\alpha),\end{gathered} \tag{9.}\]
nach dem Modul \(\lambda\), welche Congruenz, da \(s\) die Werthe \(0\), \(1\), \(2\), \(\ldots\) \(r-1\) haben kann, ein System von \(r\) Congruenzen repräsentirt.

Wenn diese \(r\) Congruenzen so beschaffen sind, daß eine Anzahl \(r\) der Zahlen \(n\), \(n_1\) \(\ldots\) \(n_{r-1}\), \(k\), \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\) durch die \(\mu+1\) übrigen vollständig bestimmt wird, d. h. wenn diese \(r\) Congruenzen nicht identisch und von einander unabhängig sind, so bleiben von den \(\mu+r+1\) Exponenten nur \(\mu+1\) beliebig, die Anzahl aller verschiedenen Normen von der Form \Go{or-eq-1559-8}{(8.)} ist alsdann gleich \(\lambda^{\mu+1}\), und da dieses genau die Anzahl aller wesentlich verschiedenen complexen Zahlen \(\Delta(w)\) ist, welche aus den Einheiten der Form \Go{or-eq-1546-1}{(1.)} erzeugt werden können, so folgt, daß diese alle in der That als Normen von complexen Zahlen in \(w\) darstellbar sein müssen.

\NFolio{K60}{97}Man hat demnach folgenden Satz:

\LineKey{or-eq-1563-II}II. \Sp{Wenn die Determinante \(D(\alpha)=\delta(\alpha)\cdot \delta_1(\alpha) \ldots \delta_{r-1}(\alpha)\) \(r\) verschiedene Primfaktoren \(f(\alpha)\), \(f_1(\alpha)\) \(\ldots\) \(f_{r-1}(\alpha)\) enthält, und}
\[\delta(\alpha)=e(\alpha)f(\alpha)^{m}, \quad \delta_1(\alpha)=e_1(\alpha)f_1(\alpha)^{m_1}, \ldots\]
\Sp{wo die Exponenten \(m\), \(m_1\) \(\ldots\) \(m_{r-1}\) nicht durch \(\lambda\) theilbar, und so beschaffen sind, daß \(\delta(\alpha)\), \(\delta_1(\alpha)\) \(\ldots\) wirklich sind, auch für ideale Primzahlen \(f(\alpha)\), \(f_1(\alpha)\) \(\ldots\), so sind alle complexen Zahlen der Form}
\[\delta(\alpha)^{n}\cdot \delta_1(\alpha)^{n_1} \ldots \delta_{r-1}(\alpha)^{n_{r-1}}\varrho^{k}\alpha^{c}\varepsilon_1(\alpha)^{c_1} \ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}},\]
\Sp{in welcher die Exponenten \(n\), \(n_1\) \(\ldots\) \(n_{r-1}\), \(k\), \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\) dem Systeme der \(r\) Congruenzen}
\[\begin{gathered}0\equiv (n-n_s)\operatorname{Ind}_s \delta(\alpha)+(n_1-n_s)\operatorname{Ind}_s \delta_1(\alpha)+\ldots+(n_{r-1}-n_s)\operatorname{Ind}_s \delta_{r-1}(\alpha) \\ +k\operatorname{Ind}_s \varrho+c\operatorname{Ind}_s (\alpha)+c_1\operatorname{Ind}_s \varepsilon_1(\alpha)+\ldots+c_{\mu-1}\operatorname{Ind}_s \varepsilon_{\mu-1}(\alpha),\end{gathered}\]
\Sp{nach dem Modul \(\lambda\), für \(s=0\), \(1\), \(2\), \(\ldots\) \(r-1\), genügen, unter der Bedingung, daß diese \(r\) Congruenzen nicht identisch und von einander unabhängig sind, als Normen von wirklichen complexen Zahlen in \(w\) darstellbar, und diese lassen sich in die Form}
\[\Delta(w)=u^{n} u_1^{n_1} \ldots u_{r-1}^{n_{r-1}}f(u, u_1 \ldots u_{r-1})\]
\Sp{setzen, in welcher \(Nf(u, u_1 \ldots u_{r-1})\) nur eine Potenz von \(\varrho\) und Einheiten in \(\alpha\) enthält.}

\Head{\SecMark{30-s2}{§ 2. Die idealen Ambigen der complexen Zahlen in w}§. 2.\NL Die idealen Ambigen der complexen Zahlen in \(w\).}
Eine ideale Zahl in \(w\), welche ihren conjugirten äquivalent ist, soll eine ideale Ambige in dieser Theorie der complexen Zahlen in \(w\) genannt werden.

Wenn \(\varphi(w)\) eine Ambige ist, also \(\varphi(w)\) äquivalent \(\varphi(w\alpha)\), und allgemein \(\varphi(w)\) äquivalent \(\varphi(w\alpha^{k})\), und es ist \(\psi(\alpha)\) irgend eine ideale Zahl in \(\alpha\), so ist \(\psi(\alpha)\varphi(w)\) ebenfalls eine Ambige, wenn daher die Anzahl der nicht äquivalenten Klassen der idealen Zahlen in \(\alpha\) gleich \(h\) ist, und
\[\psi(\alpha), \psi_1(\alpha), \psi_2(\alpha) \ldots \psi_{h-1}(\alpha)\] \NFolio{K60}{98}sind die Repräsentanten der \(h\) verschiedenen Klassen, so sind
\[\psi(\alpha)\varphi(w), \psi_1(\alpha)\varphi(w), \ldots \psi_{h-1}(\alpha)\varphi(w)\]
\(h\) nicht äquivalente Ambige, welche alle zu einer und derselben Gruppe gerechnet werden sollen, weil man nur eine derselben zu kennen braucht, um alle übrigen dieser Gruppe zu haben.

Es sei nun \(\varphi(w)\) eine ideale Ambige, welche von jedem idealen Faktor in \(\alpha\) befreit angenommen werden soll, so giebt es einen idealen Multiplikator \(\psi(w)\), welcher die beiden äquivalenten idealen Zahlen \(\varphi(w)\) und \(\varphi(w\alpha)\) zu wirklichen macht, und man hat
\[\begin{aligned}\psi(w)\varphi(w) & =G(w), \\ \psi(w)\varphi(w\alpha) & =G_1(w),\end{aligned}\]
wo \(G(w)\) und \(G_1(w)\) wirkliche complexe Zahlen in \(w\) bezeichnen, welche in Betreff der Einheiten, die sie enthalten können, ganz unbestimmt sind, so daß ihnen Einheiten nach Belieben zugefügt werden können. Die Norm von \(G(w)\) und die Norm von \(G_1(w)\) enthalten genau dieselben idealen Faktoren in \(w\), dieselben können sich daher nur durch eine Einheit unterscheiden, welche eine Einheit in \(\alpha\) sein muß, weil diese Normen complexe Zahlen in \(\alpha\) sind. Man hat daher
\[NG_1(w)=E(\alpha)NG(w),\]
und weil die Normen von wirklichen complexen Zahlen in \(w\) in Beziehung auf jeden Faktor der Determinante \(D(\alpha)\) \(\lambda\)ten Potenzen congruent sind, so erhält man hieraus \(E(\alpha)\) einer \(\lambda\)ten Potenz congruent, nach dem Modul \(f_s(\alpha)\), und wenn man den Index in Beziehung auf den Primfaktor \(f_s(\alpha)\) anwendet:
\[\operatorname{Ind}_s E(\alpha)\equiv 0, \mo{\lambda},\]
oder wenn \(E(\alpha)\) durch die Fundamental-Einheiten ausgedrückt wird:
\[E(\alpha)=\alpha^{c}\varepsilon_1(\alpha)^{c_1} \ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}},\]
so hat man
\[\EqKey{or-eq-1567-1}0\equiv c\operatorname{Ind}_s (\alpha)+c_1\operatorname{Ind}_s \varepsilon_1(\alpha)+\ldots+c_{\mu-1}\operatorname{Ind}_s \varepsilon_{\mu-1}(\alpha), \mo{\lambda}, \tag{1.}\]
für \(s=0\), \(1\), \(2\), \(\ldots\) \(r-1\). Es soll nun angenommen werden, daß die Determinante \(D(\alpha)\) so beschaffen ist, daß das System der \(r\) Congruenzen bei \Go{or-eq-1560-9}{(9.)} im \Go{or-30-s1}{§. 1}. ein unabhängiges ist, alsdann lassen sich, nach dem daselbst bewiesenen Satze, alle complexen Zahlen der Form
\[\delta(\alpha)^{n}\cdot \delta_1(\alpha)^{n_1} \ldots \delta_{r-1}(\alpha)^{n_{r-1}}\varrho^{k}\alpha^{c}\varepsilon_1(\alpha)^{c_1} \ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}},\] \NFolio{K60}{99}welche diesen Congruenzen genügen, als Normen von wirklichen complexen Zahlen in \(w\) darstellen. Nimmt man nun \(n=n_1=\ldots n_{r-1}=0\) und \(k=0\), so genügt die Einheit \(E(\alpha)\), wie die Congruenzen bei \Go{or-eq-1567-1}{(1.)} zeigen, jenen Congruenzen bei \Go{or-eq-1560-9}{(9.)}, \Go{or-30-s1}{§. 1}., darum muß die Einheit \(E(\alpha)\) sich als Norm einer wirklichen complexen Zahl in \(w\) darstellen lassen, welche hier nur eine Einheit in \(w\) sein kann; man hat daher
\[E(\alpha)=N E(w).\]
Verbindet man nun die Einheit \(E(w)\) mit der wirklichen complexen Zahl \(G(w)\), und schreibt einfach \(G(w)\) statt \(E(w) G(w)\), so hat man
\[N G(w)=N G_1(w), \tag{2.}\]
also
\[N\left(\frac{G(w)}{G_1(w)}\right)=1.\]
Aus diesem Quotienten, dessen Norm gleich Eins ist, wird nun der Ausdruck
\[P\left(\frac{G(w)}{G_1(w)}\right)=1+\frac{G(w)}{G_1(w)}+\frac{G(w) G(w\alpha)}{G_1(w) G_1(w\alpha)}+\ldots+\frac{G(w) G(w\alpha)\ldots G(w\alpha^{\lambda-2})}{G_1(w) G_1(w\alpha)\ldots G_1(w\alpha^{\lambda-2})}\]
gebildet, welcher, wenn \(N G_1(w)=B\) als gemeinschaftlicher Nenner aller Glieder genommen wird, in die Form
\[P\left(\frac{G(w)}{G_1(w)}\right)=\frac{A F(w)}{B}\]
gesetzt werden kann, wo \(A\) und \(B\) ganze und wirkliche complexe Zahlen in \(\alpha\) sind, und \(F(w)\) von jedem nur \(\alpha\) enthaltenden Faktor befreit genommen werden soll. Die identische Gleichung
\[\frac{G(w)}{G_1(w)} P\left(\frac{G(w\alpha)}{G_1(w\alpha)}\right)=P\left(\frac{G(w)}{G_1(w)}\right)\]
giebt alsdann
\[\EqKey{or-eq-1567-3}G(w) F(w\alpha)=G_1(w) F(w). \tag{3.}\]
Erhebt man diese Gleichung zur \(h\lambda\)ten Potenz und setzt
\[\varphi(w)^{h\lambda}=\Phi(w), \quad \psi(w)^{h\lambda}=\Psi(w),\]
so sind \(\Phi(w)\) und \(\Psi(w)\) wirkliche complexe Zahlen, und man hat
\[\begin{aligned} G(w)^{h\lambda}&=\Psi(w) \Phi(w) \varepsilon(w),\\ G_1(w)^{h\lambda}&=\Psi(w) \Phi(w\alpha) \varepsilon_1(w), \end{aligned}\]
wo \(\varepsilon(w)\) und \(\varepsilon_1(w)\) beliebige Einheiten sind. Die Gleichung \Go{or-eq-1567-3}{(3.)} giebt demnach, wenn der gemeinschaftliche und wirkliche Faktor \(\Psi(w)\) hinweggehoben, und
\NFolio{K60}{100}\[\frac{\varepsilon_1(w)}{\varepsilon(w)}=e(w)\]
gesetzt wird:
\[\Phi(w) F(w\alpha)^{h\lambda}=\Phi(w\alpha) F(w)^{h\lambda} e(w).\]
Nimmt man auf beiden Seiten die Normen, so erkennt man, daß die Einheit \(e(w)\) eine solche ist, deren Norm gleich Eins ist, man hat daher
\[e(w)=\frac{\Delta(w)}{\Delta(w\alpha)},\]
wo \(\Delta(w)\) keinen definirten idealen Faktor enthält, und wenn dieser Ausdruck der Einheit eingesetzt wird, so ist
\[\frac{F(w\alpha)^{h\lambda} \Delta(w\alpha)}{\Phi(w\alpha)}=\frac{F(w)^{h\lambda} \Delta(w)}{\Phi(w)}.\]
Weil der Ausdruck auf der rechten Seite dieser Gleichung bei der Verwandlung von \(w\) in \(w\alpha\) ungeändert bleibt, so folgt in derselben Weise, wie in dem analogen Falle im vorigen Paragraphen, daß derselbe nur eine complexe Zahl in \(\alpha\) sein kann, und wenn diese mit \(C\) bezeichnet wird, so hat man
\[F(w)^{h\lambda} \Delta(w)=C\Phi(w).\]
Da die Ambige \(\varphi(w)\) frei von jedem, auch idealen Faktor in \(\alpha\) angenommen worden ist, so enthält auch \(\Phi(w)=\varphi(w)^{h\lambda}\) keinen complexen Faktor in \(\alpha\); es muß darum \(C\) eine \Sp{ganze} complexe Zahl in \(\alpha\) sein, denn enthielte es einen Nenner, so müßte derselbe sich gegen \(\Phi(w)\) hinwegheben, welches unmöglich ist. Weil ferner \(\Phi(w)\) nur definirte ideale Primfactoren enthält, aber \(\Delta(w)\) keinen solchen, so muß \(F(w)^{h\lambda}\) durch \(\Phi(w)\) theilbar sein, und folglich \(F(w)\) die ideale Ambige \(\varphi(w)\) als Faktor enthalten. Setzt man
\[\frac{F(w)^{h\lambda}}{\Phi(w)}=F_1(w),\]
so hat man
\[F_1(w) \Delta(w)=C,\]
woraus weiter folgt, daß wenn \(F_1(w)\) noch definirte ideale Primfaktoren enthielte, diese sich zu complexen Zahlen in \(\alpha\) zusammensetzen müßten. Es kann darum auch \(F(w)\) außer der Ambigen \(\varphi(w)\) keine anderen definirten idealen Faktoren enthalten, als solche welche sich zu complexen Faktoren in \(\alpha\) zusammensetzen; fügt man diese nun der Ambigen \(\varphi(w)\) hinzu, wodurch man eine andere Ambige derselben Gruppe erhält, so ist diese ideale Ambige \NFolio{K60}{101}in \(F(w)\) enthalten, und außer dieser kein anderer definirter idealer Faktor. Man hat daher den Satz:

I. \Sp{Wenn die Determinante \(D(\alpha)\) so beschaffen ist, daß die \(r\) Congruenzen \Go{or-eq-1560-9}{(9.)} \Go{or-30-s1}{§. 1}. nicht identisch und von einander unabhängig sind, so ist jede ideale Ambige \(\varphi(w)\), bei passender Wahl der idealen Zahl in \(\alpha\), mit welcher sie behaftet sein kann, in einer wirklichen complexen Zahl \(F(w)\) enthalten, welche außer dieser Ambigen keine anderen definirten idealen Faktoren enthält.}

Hat man eine wirkliche complexe Zahl \(F(w)\) gefunden, welche die ideale Ambige \(\varphi(w)\) und außer dieser keine anderen definirten idealen Faktoren enthält, so kann man aus derselben sogleich eine ganze Reihe anderer herleiten, welche dieselbe Eigenschaft haben, nämlich dadurch, daß man die Zahl \(F(w)\) mit den \(\lambda^{\mu+1}\) wirklichen complexen Zahlen \(\Delta(w)\) multiplicirt, welche keine definirten idealen Primfaktoren enthalten. Wenn die \(r\) Congruenzen \Go{or-eq-1560-9}{(9.)} \Go{or-30-s1}{§. 1}. erfüllt werden können, ohne daß \(k=0\) sein muß, so giebt es unter den \(\lambda^{\mu+1}\) Zahlen \(\Delta(w)\) auch solche, deren Normen alle verschiedenen Potenzen von \(\varrho\) enthalten. Wenn ferner die Norm von \(F(w)\) den Faktor \(\varrho\) genau \(\nu\)mal enthält, und man multiplicirt \(F(w)\) mit einer Zahl \(\Delta(w)\), deren Norm den Faktor \(\varrho\) genau \(\lambda-\nu\) mal enthält, so enthält die Norm von \(\Delta(w) F(w)\) den Faktor \(\varrho\) genau \(\lambda\)mal, woraus folgt, daß \(\Delta(w) F(w)\) durch \(\varrho\) theilbar sein muß, und wenn dieser Faktor hinweggehoben wird, so hat man eine, die Ambige \(\varphi(w)\) enthaltende Zahl, deren Norm den Faktor \(\varrho\) nicht enthält.

Die Gleichung \Go{or-eq-1567-3}{(3.)}
\[G(w) F(w\alpha)=G_1(w) F(w),\]
welcher jede, eine Ambige enthaltende wirkliche Zahl \(F(w)\) genügt, wird durch Multiplikation mit
\[G_1(w\alpha) G_1(w\alpha^{2})\ldots G_1(w\alpha^{\lambda-1})\]
in folgende Form gebracht:
\[\EqKey{or-eq-1570-4}H(w) F(w\alpha)=K F(w), \tag{4.}\]
wo \(K=N G_1(w)\) eine complexe Zahl in \(\alpha\) ist, welche keinen Faktor der Determinante \(D(\alpha)\) und auch keinen Faktor \(\varrho\) enthält. Setzt man nun
\NFolio{K60}{102}\[\begin{aligned} H(w)&=A+A_1 w+A_2 w^{2}+\ldots+A_{\lambda-1} w^{\lambda-1},\\ F(w)&=B+B_1 w+B_2 w^{2}+\ldots+B_{\lambda-1} w^{\lambda-1}, \end{aligned}\]
so erhält man aus der Gleichung \Go{or-eq-1570-4}{(4.)} in derselben Weise wie oben bei \Go{or-eq-1553-5}{(5.)} \Go{or-30-s1}{§. 1}. die Congruenzen
\[\begin{aligned} &(A-K) B\equiv 0,\\ &(A\alpha-K) B_1+A_1 B\equiv 0,\\ &(A\alpha^{2}-K) B_2+A_1 B_1\alpha+A_2 B\equiv 0,\\ &(A\alpha^{3}-K) B_3+A_1 B_2\alpha^{2}+A_2 B_1\alpha+A_3 B\equiv 0,\\ &\text{etc.}\quad \text{etc.} \end{aligned} \quad \mo{D(\alpha)}. \tag{5.}\]
aus welchen eben so wie oben geschlossen wird, daß \(F(w)\) die Form
\[F(w)=u^{n} u_1^{n_1}\ldots u_{r-1}^{n_{r-1}} f(u, u_1\ldots u_{r-1})\]
hat, wo die Norm von \(f(u, u_1\ldots u_{r-1})\) keinen Faktor der Determinante \(D(\alpha)\) enthält. Hat man nun \(F(w)\) so gewählt, daß die Norm dieser Zahl den Faktor \(\varrho\) nicht enthält, welches, wie gezeigt worden ist, immer geschehen kann, wenn das System der Congruenzen \Go{or-eq-1560-9}{(9.)} \Go{or-30-s1}{§. 1}. unabhängig ist, und nicht nothwendig \(k=0\) ergiebt, so enthält \(f(u, u_1\ldots u_{r-1})\) nur alle in \(F(w)\) enthaltenen definirten idealen Faktoren, also genau die in \(F(w)\) enthaltene Ambige, welche somit als wirkliche complexe Zahl in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\) dargestellt ist. Man hat also folgenden Satz:

\LineKey{or-eq-1571-II}II. \Sp{Wenn die \(r\) Congruenzen bei \Go{or-eq-1560-9}{(9.)} \Go{or-30-s1}{§. 1}. nicht identisch und unabhängig sind, und wenn dieselben erfüllt werden können, ohne daß \(k=0\) ist, so ist jede Ambige, wenn die ideale Zahl in \(\alpha\), mit welcher sie behaftet sein kann, passend gewählt wird, als wirkliche complexe Zahl in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\) darstellbar.}

\Head{\SecMark{30-s3}{§ 3. Die Bedingungen, unter welchen die Exponenten derjenigen Potenzen, zu welchen die idealen Zahlen in w erhoben werden müssen, um wirkliche Zahlen in u, u1 … ur-1 zu werden, nicht durch λ theilbar sind}§. 3.\NL Die Bedingungen, unter welchen die Exponenten derjenigen Potenzen, zu welchen die idealen Zahlen in \(w\) erhoben werden müssen, um wirkliche Zahlen in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\) zu werden, nicht durch \(\lambda\) theilbar sind.}
Wenn es eine ideale Zahl in \(w\) giebt, welche zu einer Potenz, deren Exponent durch \(\lambda\) theilbar ist, erhoben werden muß, um als wirkliche complexe Zahl in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\) darstellbar zu sein, so muß es auch eine ideale Zahl in \(w\) geben, deren \(\lambda\)te Potenz in dieser Weise als wirkliche Zahl darstellbar \NFolio{K60}{103}ist; denn wenn \(f(w)\) eine ideale Zahl ist, deren \(k\lambda\)te Potenz als wirkliche Zahl in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\) darstellbar ist, aber keine niedere, so ist offenbar \(f(w)^{k}\) eine ideale Zahl, deren \(\lambda\)te Potenz diese Eigenschaft hat.

Es sei nun \(\varphi(w)\) eine ideale Zahl, deren \(\lambda\)te Potenz als wirkliche Zahl in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\) darstellbar ist, ohne daß sie selbst in dieser Weise dargestellt werden kann, so haben die conjugirten Zahlen \(\varphi(w\alpha)\), \(\varphi(w\alpha^{2})\) \(\ldots\) offenbar dieselbe Eigenschaft. Bildet man nun folgende Reihe von idealen Zahlen:
\[\EqKey{or-eq-1574-1}\begin{aligned} \varphi_1(w)&=\varphi(w)^{\lambda-1} \varphi(w\alpha),\\ \varphi_2(w)&=\varphi_1(w)^{\lambda-1} \varphi_1(w\alpha),\\ \varphi_3(w)&=\varphi_2(w)^{\lambda-1} \varphi_2(w\alpha),\\ \text{etc.}&\quad \text{etc.} \end{aligned} \tag{1.}\]
so hat man allgemein für jeden Werth des \(n\):
\[\varphi_n(w)=\varphi(w)^{(\lambda-1)^{n}} \varphi(w\alpha)^{\frac{n}{1}(\lambda-1)^{n-1}} \varphi(w\alpha^{2})^{\frac{n(n-1)}{1\cdot 2}(\lambda-1)^{n-2}}\ldots \varphi(w\alpha^{n}),\]
und wenn \(n=\lambda\) genommen wird, so hat man \(\varphi_\lambda(w)\) gleich einer \(\lambda\)ten Potenz einer complexen Zahl, welche nur aus den conjugirten idealen Zahlen \(\varphi(w)\), \(\varphi(w\alpha) \varphi(w\alpha^{2})\ldots\) zusammengesetzt ist. Es ist daher \(\varphi_\lambda(w)\) als wirkliche Zahl in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\) darstellbar.

Da nun in der Reihe der complexen Zahlen
\[\varphi(w), \varphi_1(w), \varphi_2(w)\ldots \varphi_\lambda(w),\]
die erste als wirkliche Zahl in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\) nicht darstellbar, die letzte aber als solche darstellbar ist, so muß eine bestimmte Zahl dieser Reihe die erste sein, welche diese Eigenschaft besitzt. Dieselbe sei \(\varphi_{s+1}(w)\), so ist \(\varphi_s(w)\) nicht als wirklich in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\) darstellbar, aber \(\varphi_s(w)^{\lambda-1} \varphi_s(w\alpha)\) ist darstellbar. Weil ferner die \(\lambda\)te Potenz einer jeden wirklichen complexen Zahl in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\) eine wirkliche complexe Zahl in \(w\) ist, so ist \(\varphi_s(w)^{\lambda^{2}}\) eine wirkliche Zahl in \(w\), und weil \(\varphi_s(w)^{\lambda(\lambda-1)}\) eben so wie \(\varphi_s(w)^{\lambda-1} \varphi_s(w\alpha)\) als wirklich in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\) darstellbar ist, so ist auch das Produkt derselben, nämlich \(\varphi_s(w)^{\lambda^{2}-1} \varphi_s(w\alpha)\), eine wirkliche complexe Zahl in \(u\), \(u_1\), \(\ldots\) \(u_{r-1}\). Setzt man nun einfach \(f(w)\) statt \(\varphi_s(w)\), so hat man:
\[\EqKey{or-eq-1575-2}\begin{aligned} &f(w)^{\lambda^{2}}=G(w),\\ &f(w)^{\lambda^{2}-1} f(w\alpha)=G_1(u, u_1\ldots u_{r-1}), \end{aligned} \tag{2.}\] \NFolio{K60}{104}wo \(G(w)\) und \(G_1(u, u_1\ldots u_{r-1})\) beide wirklich sind. Die Normen dieser beiden complexen Zahlen sind, wie die Gleichungen \Go{or-eq-1574-1}{(1.}\Sic{754}) zeigen, genau aus denselben idealen Faktoren zusammengesetzt, dieselben können sich also nur durch Einheiten unterscheiden, welche nothwendig Einheiten in \(\alpha\) sein müssen, da diese Normen selbst complexe Zahlen in \(\alpha\) sind. Man hat also
\[\EqKey{or-eq-1575-3}E(\alpha) N G(w)=N G_1(u, u_1\ldots u_{r-1}). \tag{3.}\]
Nimmt man nun
\[\begin{gathered} G(w)=A+A_1 w+A_2 w^{2}+\ldots+A_{\lambda-1} w^{\lambda-1},\\ G_1(u, u_1\ldots u_{r-1})=\sum\nolimits_{k} a_k u^{|k-n|} u_1^{|k-n_1|}\ldots u_{r-1}^{|k-n_{r-1}|}, \end{gathered}\]
so hat man in Beziehung auf den Modul \(\delta_s(\alpha)\) oder \(f_s(\alpha)\)
\[\begin{gathered} N G(w)\equiv A^{\lambda},\\ N G_1(u, u_1\ldots u_{r-1})\equiv a_{n_s}^{\lambda} \delta(\alpha)^{|n_s-n|}\cdot \delta_1(\alpha)^{|n_s-n_1|}\ldots \delta_{r-1}(\alpha)^{|n_s-n_{r-1}|}, \end{gathered}\]
also
\[E(\alpha) A^{\lambda}\equiv a_{n_s}^{\lambda}\cdot \delta(\alpha)^{|n_s-n|} \delta_1(\alpha)^{|n_s-n_1|}\ldots \delta_{r-1}(\alpha)^{|n_s-n_{r-1}|},\]
und wenn man die Indices nimmt in Beziehung auf \(f_s(\alpha)\):
\[\begin{aligned} \operatorname{Ind}_s E(\alpha)&\equiv (n_s-n) \operatorname{Ind}_s \delta(\alpha)+(n_s-n_1) \operatorname{Ind}_s \delta_1(\alpha)+\ldots\\ &\quad +(n_s-n_{r-1}) \operatorname{Ind}_s \delta_{r-1}(\alpha), \end{aligned} \tag{4.}\]
nach dem Modul \(\lambda\), für \(s=0,\penalty300  1,\penalty300  2,\penalty300  \ldots r-1\). Drückt man die Einheit \(E(\alpha)\) durch die Fundamental-Einheiten aus:
\[E(\alpha)=\alpha^{c} \varepsilon_1(\alpha)^{c_1} \varepsilon_2(\alpha)^{c_2}\ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}},\]
so stimmt dieses System von \(r\) Congruenzen mit dem Systeme bei \Go{or-eq-1560-9}{(9.)} \Go{or-30-s1}{§. 1}. für den besonderen Werth \(k=0\) vollständig überein; also wenn die Determinante \(D(\alpha)\) so beschaffen ist, daß dieses System ein unabhängiges ist, so giebt es eine complexe Zahl \(\Delta(w)\) von der Art, daß
\[\Delta(w)=u^{n} u_1^{n_1}\ldots u_{r-1}^{n_{r-1}} E(u, u_1\ldots u_{r-1}),\]
und
\[N\Delta(w)=\delta(\alpha)^{n} \delta_1(\alpha)^{n_1}\ldots \delta_{r-1}(\alpha)^{n_{r-1}} E(\alpha).\]

Die Gleichung
\[N E(u, u_1\ldots u_{r-1})=E(\alpha)\]
mit \Go{or-eq-1575-3}{(3.)} verbunden, giebt
\NFolio{K60}{105}\[N G(w)=N\left(\frac{G_1(u, u_1\ldots u_{r-1})}{E(u, u_1\ldots u_{r-1})}\right),\]
ferner ist \(u^{n} u_1^{n_1}\ldots u_{r-1}^{n_{r-1}} G_1(u, u_1\ldots u_{r-1})\) eine wirkliche complexe Zahl in \(w\), und diese durch \(\Delta(w)\) dividirt, zeigt, daß
\[\frac{G_1(u, u_1\ldots u_{r-1})}{E(u, u_1\ldots u_{r-1})}\]
ebenfalls eine wirkliche complexe Zahl in \(w\) ist, und zwar eine ganze, weil der Nenner dieses Bruches nur eine Einheit ist. Setzt man nun
\[\frac{G_1(u, u_1\ldots u_{r-1})}{E(u, u_1\ldots u_{r-1})}=G_1(w),\]
so hat man
\[N G(w)=N G_1(w),\]
und
\[f(w)^{\lambda^{2}-1} f(w\alpha)=E(u, u_1\ldots u_{r-1}) G_1(w).\]
Weil \(f(w)^{\lambda^{2}-1} f(w\alpha)\), als wirkliche complexe Zahl in \(u\), \(u_1\), \(\ldots\) \(u_{r-1}\) nur durch die idealen Faktoren bestimmt ist, welche sie enthält, so kann man derselben beliebige Einheiten in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\) hinzufügen, oder von derselben wegnehmen, man kann daher die Einheit \(E(u, u_1\ldots u_{r-1})\) weglassen, und hat so in \(G_1(w)\) eine wirkliche complexe Zahl in \(w\), welche genau dieselben idealen Faktoren hat, als \(f(w)^{\lambda^{2}-1} f(w\alpha)\).

Die beiden Gleichungen
\[\begin{aligned} f(w)^{\lambda^{2}}&=G(w),\\ f(w)^{\lambda^{2}-1} f(w\alpha)&=G_1(w), \end{aligned}\]
zeigen, daß \(f(w)\) äquivalent \(f(w\alpha)\) ist, da beide mit \(f(w)^{\lambda^{2}-1}\) multiplicirt wirklich sind, daß also \(f(w)\) eine Ambige ist. Nach dem Satze \Go{or-eq-1571-II}{II.} \Go{or-30-s2}{§. 2}. ist also, unter den daselbst angegebenen Bedingungen, \(f(w)\) als wirkliche complexe Zahl in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\) darstellbar, woraus folgt, daß es überhaupt keine ideale Zahl \(f(w)\) giebt, welche zur \(\lambda\)ten Potenz erhoben, als wirklich in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\) dargestellt werden kann, ohne selbst eine wirkliche Zahl in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\) zu sein. Also:

\Sp{Wenn die \(r\) Congruenzen \Go{or-eq-1560-9}{(9.)} \Go{or-30-s1}{§. 1}. nicht identisch und unabhängig sind, und wenn dieselben erfüllt werden können,} \NFolio{K60}{106}\Sp{ohne daß \(k\) nothwendig gleich Null ist, so sind die Exponenten der niedrigsten Potenzen, zu welchen die idealen Zahlen in \(w\) erhoben werden müssen, um zu wirklichen complexen Zahlen in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\) zu werden, niemals durch \(\lambda\) theilbar.}

\Head{\SecMark{30-s4}{§ 4. Zweiter Beweis der allgemeinen Reciprocitätsgesetze}§. 4.\NL Zweiter Beweis der allgemeinen Reciprocitätsgesetze.}
Es sei \(\Delta(w)\) eine von den \(\lambda^{\mu+1}\) verschiedenen wirklichen complexen Zahlen, welche im \Go{or-30-s1}{§. 1}. vollständig behandelt worden sind, und zwar sei es eine solche, deren Norm den Faktor \(\varrho\) nicht enthält, so ist
\[N\Delta(w)=\delta(\alpha)^{n} \delta_1(\alpha)^{n_1}\ldots \delta_{r-1}(\alpha)^{n_{r-1}} \alpha^{c} \varepsilon_1(\alpha)^{c_1}\ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}} \tag{1.}\]
und die Exponenten \(n\), \(n_1\) \(\ldots\) \(n_{r-1}\), \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\) genügen den \(r\) Congruenzen:
\[\EqKey{or-eq-1580-2}\begin{aligned} 0&\equiv (n-n_s) \operatorname{Ind}_s \delta(\alpha)+(n_1-n_s) \operatorname{Ind}_s \delta_1(\alpha)+\ldots+(n_{r-1}-n_s) \operatorname{Ind}_s \delta_{r-1}(\alpha)\\ &\quad +c \operatorname{Ind}_s (\alpha)+c_1 \operatorname{Ind}_s \varepsilon_1(\alpha)+\ldots+c_{\mu-1} \operatorname{Ind}_s \varepsilon_{\mu-1}(\alpha), \end{aligned} \tag{2.}\]
\(\mo{\lambda}\), für \(s=0,\penalty300  1,\penalty300  2,\penalty300  \ldots r-1\). Nach dem Satze \Go{or-eq-1563-II}{II.} \Go{or-30-s1}{§. 1}. sind dieß auch die einzigen Bedingungen, denen diese Exponenten unterworfen sind, sobald dieses System von \(r\) Congruenzen ein unabhängiges ist.

Setzt man für \(\delta(\alpha)\), \(\delta_1(\alpha)\ldots\) ihre Werthe \(e(\alpha) f(\alpha)^{m}\), \(e_1(\alpha) f_1(\alpha)^{m_1}\), \(\ldots\) in welchen die Primzahlen \(f(\alpha)\), \(f_1(\alpha)\) \(\ldots\) \Sp{in der primären Form} angenommen werden sollen, und setzt außerdem der Kürze halber
\[\alpha^{c} \varepsilon_1(\alpha)^{c_1}\ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}}=E(\alpha),\]
so kann man die \(r\) Congruenzen \Go{or-eq-1580-2}{(2.)} auch so darstellen:
\[\EqKey{or-eq-1581-3}0\equiv \sum (n_t-n_s) m_t \operatorname{Ind}_s f_t(\alpha)+\sum (n_t-n_s) \operatorname{Ind}_s e_t(\alpha)+\operatorname{Ind}_s E(\alpha), \tag{3.}\]
\(\mo{\lambda}\), für \(s=0,\penalty300  1,\penalty300  2,\penalty300  \ldots r-1\), wo die Summenzeichen \(\sum\) sich auf die Werthe \(t=0,\penalty300  1,\penalty300  2,\penalty300  \ldots r-1\) beziehen.

Andererseits besteht für \(\Delta(w)\), als wirkliche complexe Zahl in \(w\), die im \Go{or-28-s14}{§. 14}. der Abhandlung v. J. 1859 entwickelte allgemeine Gleichung \Go{or-eq-1449-29}{(29.)}, welche hier, wo \(f(\alpha)^{mn}\cdot f_1(\alpha)^{m_1 n_1}\ldots f_{r-1}(\alpha)^{m_{r-1} n_{r-1}}\) die primäre Zahl \(N\Delta(w)\) ist, und \(e(\alpha)^{n} e_1(\alpha)^{n_1}\ldots e_{r-1}(\alpha)^{n_{r-1}} E(\alpha)\) die begleitende Einheit, und wo die Determinante \(D(\alpha)\) in der primären Form gleich \(f(\alpha)^{m} f_1(\alpha)^{m_1}\) \NFolio{K60}{107}\(\ldots f_{r-1}(\alpha)^{m_{r-1}}\) ist, mit der begleitenden Einheit \(e(\alpha) e_1(\alpha)\ldots e_{r-1}(\alpha)\), durch das verallgemeinerte Legendresche Zeichen folgendermaaßen dargestellt wird:
\[\left(\frac{e(\alpha)^{n} e_1(\alpha)^{n_1}\ldots e_{r-1}(\alpha)^{n_{r-1}} E(\alpha)}{f(\alpha)^{m} f_1(\alpha)^{m_1}\ldots f_{r-1}(\alpha)^{m_{r-1}}}\right)=\left(\frac{e(\alpha) e_1(\alpha)\ldots e_{r-1}(\alpha)}{f(\alpha)^{mn} f_1(\alpha)^{m_1 n_1}\ldots f_{r-1}(\alpha)^{m_{r-1} n_{r-1}}}\right). \tag{4.}\]
Wendet man anstatt des verallgemeinerten Legendreschen Zeichens die Indices an, so wird diese Gleichung folgendermaaßen als Congruenz dargestellt:
\[\sum\sum m_s n_t \operatorname{Ind}_s e_t(\alpha)+\sum m_s \operatorname{Ind}_s E(\alpha)\equiv \sum\sum m_s n_s \operatorname{Ind}_s e_t(\alpha), \tag{5.}\]
\(\mo{\lambda}\), wo die beiden Summenzeichen sich auf die Werthe \(s=0,\penalty300  1,\penalty300  2,\penalty300  \ldots r-1\) und \(t=0,\penalty300  1,\penalty300  2,\penalty300  \ldots r-1\) beziehen.

Verbindet man diese Congruenz mit der Congruenz \Go{or-eq-1581-3}{(3.)}, indem man den Werth des \(\operatorname{Ind}_s E(\alpha)\) aus jener in diese einsetzt, so erhalt\Sic{755} man:
\[\begin{aligned} &\sum\sum m_s n_t \operatorname{Ind}_s e_t(\alpha)-\sum\sum (n_t-n_s) m_t m_s \operatorname{Ind}_s f_t(\alpha)-\\ &-\sum\sum (n_t-n_s) m_s \operatorname{Ind}_s e_t(\alpha)\equiv \sum\sum m_s n_s \operatorname{Ind}_s e_t(\alpha), \end{aligned}\]
wo die beiden Summenzeichen sich ebenfalls auf alle Werthe \(s=0,\penalty300  1,\penalty300  2,\penalty300  \ldots r-1\) und \(t=0,\penalty300  1,\penalty300  2,\penalty300  \ldots r-1\) beziehen. Hebt man nun die Glieder hinweg, welche sich gegenseitig vernichten, so bleibt
\[\sum\sum (n_t-n_s) m_t m_s \operatorname{Ind}_s f_t(\alpha)\equiv 0, \mo{\lambda},\]
für \(t=0,\penalty300  1,\penalty300  2,\penalty300  \ldots r-1\), \(s=0,\penalty300  1,\penalty300  2,\penalty300  \ldots r-1\), oder wenn die je zwei Glieder, welche durch Vertauschung von \(s\) und \(t\) in einander übergehen, in eins zusammengefaßt werden, so erhalt\Sic{756} man schließlich:
\[\EqKey{or-eq-1583-6}\sum\sum (n_t-n_s) m_t m_s \left(\operatorname{Ind}_s f_t(\alpha)-\operatorname{Ind}_t f_s(\alpha)\right)\equiv 0, \tag{6.}\]
wo die beiden Summenzeichen nur auf die Werthe \(t=1,\penalty300  2,\penalty300  3,\penalty300  \ldots r-1\) und \(s=0,\penalty300  1,\penalty300  2,\penalty300  \ldots t-1\) zu beziehen sind.

Um nun aus dieser allgemeinen Congruenz die einfachen Reciprocitätsgesetze zu entwickeln, ist es nöthig nicht allein die complexen Primzahlen der ersten Art, für welche nicht alle Einheiten \(\lambda\)te Potenzreste derselben sind, zu unterscheiden, (m. vergl. pag. \Go{or-f-K52-129}{129} der Abhandlung v. J. 1859) sondern auch noch gewisse Beziehungen, welche unter den Primzahlen der ersten Art Statt haben können, besonders zu betrachten.

Zwei Primzahlen der ersten Art \(f(\alpha)\) nnd\Sic{757} \(f_1(\alpha)\), welche in der besonderen Beziehung zu einander stehen, daß für jede beliebige Einheit \(E(\alpha)\) die Indices \(\operatorname{Ind} E(\alpha)\) und \(\operatorname{Ind}_1 E(\alpha)\) dasselbe Verhältniß nach dem Modul \(\lambda\) zu \NFolio{K60}{108}einander haben, sollen \Sp{ähnliche Primzahlen} genannt werden, wenn aber die Verhältnisse dieser beiden Indices nicht für alle Einheiten dieselben sind, so sollen sie als \Sp{unähnliche Primzahlen} bezeichnet werden. Da alle Einheiten durch die \(\mu-1\) Fundamentaleinheiten \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\) \(\ldots\) \(\varepsilon_{\mu-1}(\alpha)\) und die einfache Einheit \(\alpha\) ausgedrückt werden können, so können die ähnlichen und unähnlichen Primzahlen auch so definirt werden: Wenn den \(\mu\) Congruenzen
\[\begin{aligned} \operatorname{Ind} \alpha&\equiv z \operatorname{Ind}_1 (\alpha),\\ \operatorname{Ind} \varepsilon_1(\alpha)&\equiv z \operatorname{Ind}_1 \varepsilon_1(\alpha),\\ \vdots\quad &\quad \vdots\\ \operatorname{Ind} \varepsilon_{\mu-1}(\alpha)&\equiv z \operatorname{Ind}_1 \varepsilon_{\mu-1}(\alpha), \end{aligned} \quad \mo{\lambda},\]
durch denselben Werth des \(z\) genügt wird, so sind die beiden Primzahlen \(f(\alpha)\) und \(f_1(\alpha)\), auf welche die Indices \(\operatorname{Ind}\) und \(\operatorname{Ind}_1\) sich beziehen, ähnliche Primzahlen, wenn nicht, unähnliche.

Es wird nun zunächst angenommen, daß die Determinante \(D(\alpha)\) nur zwei verschiedene Primfaktoren \(f(\alpha)\) und \(f_1(\alpha)\) enthält, welche überdieß Primzahlen der ersten Art, und zwar unähnliche sein sollen, so ist
\[N\Delta(w)=\delta(\alpha)^{n} \delta_1(\alpha)^{n_1} \alpha^{c} \varepsilon_1(\alpha)^{c_1}\ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}},\]
und die Exponenten \(n\), \(n_1\), \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\) genügen den beiden Congruenzen
\[\begin{aligned} 0&\equiv (n-n_1) \operatorname{Ind} \delta_1(\alpha)+c \operatorname{Ind} \alpha+c_1 \operatorname{Ind} \varepsilon_1(\alpha)+\ldots+c_{\mu-1} \operatorname{Ind} \varepsilon_{\mu-1}(\alpha),\\ 0&\equiv (n_1-n) \operatorname{Ind}_1 \delta(\alpha)+c \operatorname{Ind}_1 \alpha+c_1 \operatorname{Ind}_1 \varepsilon_1(\alpha)+\ldots+c_{\mu-1} \operatorname{Ind}_1 \varepsilon_{\mu-1}(\alpha). \end{aligned} \tag{7.}\]
Diese beiden Congruenzen sind nicht identisch und von einander unabhängig, denn wenn eine derselben identisch erfüllt sein sollte, so müßten nothwendig die Indices aller Einheiten gleich Null sein, also die betreffende Primzahl \(f(\alpha)\) oder \(f_1(\alpha)\) eine Primzahl der zweiten Art, und wenn sie von einander abhängig sein sollten, so müßte die eine, mit einer bestimmten Zahl multiplicirt, der anderen gleich sein, und darum müßten \(f(\alpha)\) und \(f_1(\alpha)\) ähnliche Primzahlen sein. Aus der Unabhängigkeit dieser beiden Congruenzen folgt nach dem Satze \Go{or-eq-1563-II}{II}, \Go{or-30-s1}{§. 1}, daß für die Exponenten \(n\), \(n_1\), \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\) alle Werthe statthaft sind, welche diesen Congruenzen genügen, unter denen namentlich auch solche sind, für welche \(n\) nicht gleich \(n_1\) ist. Die Congruenz \Go{or-eq-1583-6}{(6.)}, welche in diesem Falle nur aus einem Gliede besteht, nämlich
\[(n_1-n) m_1 m \left(\operatorname{Ind} f_1(\alpha)-\operatorname{Ind}_1 f(\alpha)\right)\equiv 0,\]
giebt nun, weil \(n_1-n\) nicht congruent Null ist, und auch \(m_1\) und \(m\) nicht congruent Null:
\NFolio{K60}{109}\[\operatorname{Ind} f_1(\alpha)\equiv \operatorname{Ind}_1 f(\alpha), \tag{8.}\]
oder in den Legendreschen Zeichen:
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_1(\alpha)}\right)\]
Also: \Sp{unter je zwei unähnlichen Primzahlen der ersten Art \(f(\alpha)\) und \(f_1(\alpha)\) besteht das Reciprocitätsgesetz}
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_1(\alpha)}\right)\]

Um das Reciprocitätsgesetz auch zwischen zwei einander ähnlichen Primzahlen der ersten Art \(f(\alpha)\) und \(f_1(\alpha)\) zu beweisen, muß man einen dritten Primfaktor der Determinante \(f_2(\alpha)\) hinzunehmen. Es sei also
\[\begin{gathered} D(\alpha)=\delta(\alpha) \delta_1(\alpha) \delta_2(\alpha),\\ \delta(\alpha)=e(\alpha) f(\alpha)^{m}, \quad \delta_1(\alpha)=e_1(\alpha) f_1(\alpha)^{m_1}, \quad \delta_2(\alpha)=e_2(\alpha) f_2(\alpha)^{m_2}. \end{gathered}\]
Es giebt alsdann \(\lambda^{\mu}\) verschiedene Zahlen \(\Delta(w)\), für welche
\[N\Delta(w)=\delta(\alpha)^{n} \delta_1(\alpha)^{n_1} \delta_2(\alpha)^{n_2} E(\alpha),\]
wo
\[E(\alpha)=\alpha^{c} \varepsilon_1(\alpha)^{c_1}\ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}},\]
in denen die Exponenten \(n\), \(n_1\), \(n_2\), \(c\), \(c_1\), \(\ldots\) \(c_{\mu-1}\) folgenden drei Congruenzen genügen müssen:
\[\EqKey{or-eq-1587-9}\begin{aligned} (n-n_1) \operatorname{Ind} \delta_1(\alpha)+(n-n_2) \operatorname{Ind} \delta_2(\alpha)+\operatorname{Ind} E(\alpha)&\equiv 0,\\ (n_1-n) \operatorname{Ind}_1 \delta(\alpha)+(n_1-n_2) \operatorname{Ind}_1 \delta_2(\alpha)+\operatorname{Ind}_1 E(\alpha)&\equiv 0,\\ (n_2-n) \operatorname{Ind}_2 \delta(\alpha)+(n_2-n_1) \operatorname{Ind}_2 \delta_1(\alpha)+\operatorname{Ind}_2 E(\alpha)&\equiv 0. \end{aligned} \tag{9.}\]
Weil \(f(\alpha)\) und \(f_1(\alpha)\) ähnliche Primzahlen sind, so giebt es eine bestimmte Zahl \(z\), welche der Congruenz
\[\operatorname{Ind} E(\alpha)\equiv z \operatorname{Ind}_1 E(\alpha), \mo{\lambda},\]
genügt, für alle verschiedenen Einheiten \(E(\alpha)\), also für alle möglichen Werthe der Exponenten \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\), multiplicirt man daher die zweite Congruenz mit \(z\) und subtrahirt sie von der ersten, so erhält man
\[\EqKey{or-eq-1587-10}\begin{aligned} &(n-n_1) \left(\operatorname{Ind} \delta_1(\alpha)+z \operatorname{Ind}_1 \delta(\alpha) \delta_2(\alpha)\right)+\\ &+(n-n_2) \left(\operatorname{Ind} \delta_2(\alpha)-z \operatorname{Ind}_1 \delta_2(\alpha)\right)\equiv 0. \end{aligned} \tag{10.}\]

Es soll nun die Primzahl \(f_2(\alpha)\) so gewählt werden, daß sie eine Primzahl der ersten Art sei, und mit \(f(\alpha)\), also auch mit \(f_1(\alpha)\) unähnlich, und daß
\[\operatorname{Ind}_2 f(\alpha)-z \operatorname{Ind}_2 f_1(\alpha) \text{ nicht } \equiv 0\] \NFolio{K60}{110}sei. Daß es in der That Primzahlen \(f_2(\alpha)\) giebt, welche diesen Bedingungen genügen, folgt unmittelbar aus dem Satze \Go{or-eq-1468-I}{I.}, \Go{or-28-s16}{§. 16}., der Abhandlung vom Jahre 1859, nach welchem es unendlich viele Primzahlen giebt, für welche die Indices der wirklichen complexen Zahlen
\[f(\alpha)^{m}, f_1(\alpha)^{m_1}, \alpha, \varepsilon_1(\alpha), \ldots \varepsilon_{\mu-1}(\alpha),\]
beliebig gegebenen Zahlenwerthen proportional sind, nach dem Modul \(\lambda\).

Setzt man an die Stelle der ersten der drei Congruenzen \Go{or-eq-1587-9}{(9.)} die Congruenz \Go{or-eq-1587-10}{(10.)}, welche aus der Verbindung der ersten mit der zweiten entstanden ist, und beachtet, daß \(f_1(\alpha)\) und \(f_2(\alpha)\) unähnliche Primzahlen der ersten Art sind, für welche die Indices der Einheiten nicht alle gleich Null sind, auch nicht alle in demselben Verhältniß stehen, so erkennt man, daß diese drei Congruenzen von einander unabhängig sind, wenn nur die Congruenz \Go{or-eq-1587-10}{(10.)} nicht identisch ist. Daß dieses letztere aber nicht der Fall ist, folgt aus \(\operatorname{Ind}_2 f(\alpha)-z \operatorname{Ind}_2 f_1(\alpha)\) nicht gleich Null, welche Bedingung, weil nach dem bereits bewiesenen Falle des Reciprocitätsgesetzes unter je zwei unähnlichen Primzahlen der ersten Art \(\operatorname{Ind}_2 f(\alpha)\equiv \operatorname{Ind} f_2(\alpha)\) und \(\operatorname{Ind}_2 f_1(\alpha)\equiv \operatorname{Ind}_1 f_2(\alpha)\) ist,
\[\operatorname{Ind} f_2(\alpha)-z \operatorname{Ind}_2\Sic{758} f_2(\alpha) \text{ nicht } \equiv 0,\]
und wenn mit \(m_2\) multiplicirt, und \(\operatorname{Ind} e(\alpha)-z \operatorname{Ind}_1 e(\alpha)\Sic{759}\equiv 0\) hinzuaddirt wird,
\[\operatorname{Ind} \delta_2(\alpha)-z \operatorname{Ind}_1 \delta_2(\alpha) \text{ nicht } \equiv 0\]
ergiebt. Die lineare Congruenz \Go{or-eq-1587-10}{(10.)}, in welcher der Coefficient von \(n-n_2\) nicht verschwindet, ist darum keine identische.

Wegen der Unabhängigkeit dieser drei Congruenzen können die Zahlen \(n\), \(n_1\), \(n_2\), \(c\), \(c_1\), \(\ldots\) \(c_{\mu-1}\) alle diejenigen Werthe erhalten, welche diesen Congruenzen genügen, und unter diesen sind immer solche, für welche \(n-n_1\) nicht congruent Null ist.

Die Congruenz \Go{or-eq-1583-6}{(6.)} giebt in dem gegenwärtigen Falle, wo \(r=3\) ist:
\[\EqKey{or-eq-1591-11}\begin{aligned} &(n_1-n) m_1 m \left(\operatorname{Ind} f_1(\alpha)-\operatorname{Ind}_1 f(\alpha)\right)\\ &+(n_2-n) m_2 m \left(\operatorname{Ind} f_2(\alpha)-\operatorname{Ind}_2 f(\alpha)\right)\\ &+(n_2-n_1) m_2 m_1 \left(\operatorname{Ind}_1 f_2(\alpha)-\operatorname{Ind}_2 f_1(\alpha)\right)\equiv 0, \end{aligned} \tag{11.}\]
weil nun vermöge des bereits bewiesenen Falles des Reciprocitätsgesetzes zwischen unähnlichen Primzahlen der ersten Art \(\operatorname{Ind}_1 f_2(\alpha)\equiv \operatorname{Ind}_2 f_1(\alpha)\) und \(\operatorname{Ind} f_2(\alpha)\equiv \operatorname{Ind}_2 f(\alpha)\) ist, so bleibt
\NFolio{K60}{111}\[(n_1-n) m_1 m (\operatorname{Ind} f_1(\alpha)-\operatorname{Ind}_1 f(\alpha))\equiv 0,\]
und weil \(n\) und \(n_1\) so gewählt werden künnen\Sic{760}, daß \(n_1-n\) nicht congruent Null ist, auch \(m_1\) und \(m_2\Sic{761}\) nicht congruent Null sind, so folgt
\[\operatorname{Ind} f_1(\alpha)\equiv \operatorname{Ind}_1 f(\alpha), \tag{12.}\]
oder nach den Legendreschen Zeichen:
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_1(\alpha)}\right).\]
Also auch \Sp{unter je zwei ähnlichen primären Primzahlen der ersten Art \(f(\alpha)\) und \(f_1(\alpha)\) besteht das Reciprocitätsgesetz:}
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_1(\alpha)}\right).\]

Es sei jetzt ebenfalls \(r=3\) und \(f(\alpha)\) eine beliebige Primzahl der zweiten Art, \(f_1(\alpha)\) eine beliebige Primzahl der ersten Art, \(f_2(\alpha)\) eine mit \(f_1(\alpha)\) unähnliche Primzahl der ersten Art, für welche \(\operatorname{Ind}_2 f(\alpha)\) nicht congruent Null ist.

Die erste der drei Congruenzen \Go{or-eq-1587-9}{(9.)} giebt hier, weil die in Beziehung auf \(f(\alpha)\) genommenen Indices aller Einheiten congruent Null sind:
\[(n-n_1) m_1 \operatorname{Ind} f_1(\alpha)+(n-n_2) m_2 \operatorname{Ind} f_2(\alpha)\equiv 0. \tag{13.}\]
Die Congruenz \Go{or-eq-1591-11}{(11.)} giebt, weil \(f_2(\alpha)\) und \(f_1(\alpha)\) Primzahlen der ersten Art sind, für welche das Reciprocitatsgesetz\Sic{762} bereits bewiesen ist,
\[\EqKey{or-eq-1593-14}(n_1-n) m_1 \left(\operatorname{Ind} f_1(\alpha)-\operatorname{Ind}_1 f(\alpha)\right)+(n_2-n) m_2 \left(\operatorname{Ind} f_2(\alpha)-\operatorname{Ind}_2 f(\alpha)\right)\equiv 0, \tag{14.}\]
und wenn die vorhergehende zu dieser addirt wird:
\[\EqKey{or-eq-1593-15}(n-n_1) m_1 \operatorname{Ind}_1 f(\alpha)+(n-n_2) m_2 \operatorname{Ind}_2 f(\alpha)\equiv 0. \tag{15.}\]

Es giebt nun unter den \(\lambda^{\mu}\) verschiedenen complexen Zahlen \(\Delta(w)\), deren Normen den Faktor \(\varrho\) nicht enthalten, nothwendig auch solche, für welche nicht zugleich \(n\equiv n_1\) und \(n\equiv n_2\) ist; denn diese beiden Congruenzen, verbunden mit den aus \Go{or-eq-1587-9}{(9.)} folgenden:
\[\begin{aligned} c \operatorname{Ind}_1 (\alpha)+c_1 \operatorname{Ind}_1 \varepsilon_1(\alpha)+\ldots+c_{\mu-1} \operatorname{Ind}_1 \varepsilon_{\mu-1}(\alpha)&\equiv 0,\\ c \operatorname{Ind}_2 (\alpha)+c_1 \operatorname{Ind}_2 \varepsilon_1(\alpha)+\ldots+c_{\mu-1} \operatorname{Ind}_2 \varepsilon_{\mu-1}(\alpha)&\equiv 0, \end{aligned}\]
welche nicht identisch und von einander unabhängig sind, weil \(f_1(\alpha)\) und \(f_2(\alpha)\) unähnliche Primzahlen der ersten Art sind, würden, weil unter den \(\mu+3\) Exponenten \(n\), \(n_1\), \(n_2\), \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\) vier unabhängige Congruenzen \NFolio{K60}{112}\(\mo{\lambda}\) beständen, die Anzahl aller wesentlich verschiedenen Zahlen \(\Delta(w)\), deren Normen den Faktor \(\varrho\) nicht enthalten, auf \(\lambda^{\mu-1}\) einschränken.

Wenn daher die Zahl \(\Delta(w)\) so gewählt wird, daß nicht zugleich \(n\equiv n_1\) und \(n\equiv n_2\) ist, und wenn zunächst der Fall betrachtet wird, wo \(\operatorname{Ind}_2\Sic{763} f(\alpha)\equiv 0\) ist, so zeigt die Congruenz \Go{or-eq-1593-15}{(15.)}, daß in diesem Falle \(n\equiv n_2\) sein muß, und weil alsdann \(n\) nicht congruent \(n_1\) ist, so folgt aus der Congruenz \Go{or-eq-1593-14}{(14.)} \(\operatorname{Ind} f_1(\alpha)\equiv 0\). Also: \Sp{wenn irgend eine Primzahl der zweiten Art Rest einer Primzahl der ersten Art ist, so ist auch diese Rest von jener.}

Es sei ferner \(\operatorname{Ind}_1 f(\alpha)\) nicht congruent Null, so ist nach Congruenz \Go{or-eq-1593-15}{(15.)} auch \(n-n_2\) nicht congruent Null, und ebenso \(n-n_1\) nicht congruent Null. Die Congruenz \Go{or-eq-1593-14}{(14.)} zeigt alsdann, daß, wenn \(\operatorname{Ind} f_2(\alpha)\equiv \operatorname{Ind}_2 f(\alpha)\) ist, auch \(\operatorname{Ind} f_1(\alpha)\equiv \operatorname{Ind}_1 f(\alpha)\) sein muß, also daß, wenn das Reciprocitätsgesetz für \(f_2(\alpha)\) und \(f(\alpha)\) gilt, dasselbe auch für \(f_1(\alpha)\) und \(f(\alpha)\) gelten muß.

Ich unterwerfe nun die Primzahl \(f_2(\alpha)\) außer den bereits festgesetzten Bedingungen, daß sie eine mit \(f_1(\alpha)\) unähnliche Primzahl der ersten Art sei, und daß \(\operatorname{Ind}_2 f(\alpha)\) nicht congruent Null sei, noch der Bedingung, daß alle zu \(f(\alpha)\) conjugirten Primzahlen Reste von \(f_2(\alpha)\) sein sollen, \(f(\alpha)\) selbst aber ein Nichtrest. Ist \(f(\alpha)\) ein Primfaktor von \(q\), und \(q\) eine Primzahl, welche zum Exponenten \(f\) gehört, nach dem Modul \(\lambda\), so daß \(q^{f}\equiv 1, \mo{\lambda}\), aber keine niedere Potenz von \(q\) der Eins congruent ist, so besteht bekanntlich \(f(\alpha)\) nur aus den Perioden von je \(f\) Gliedern, welche aus den Wurzeln \(\alpha\), \(\alpha^{2}\), \(\ldots\) \(\alpha^{\lambda-1}\) gebildet werden können, und wenn \(\lambda-1=ef\) ist, so giebt es \(e\) conjugirte Zahlen \(f(\alpha)\), \(f\left(\alpha^{\gamma}\right)\) \(\ldots\) \(f\left(\alpha^{\gamma^{e-1}}\right)\), wo \(\gamma\) eine primitive Wurzel von \(\lambda\) bezeichnet. Die neu hinzukommenden Bedingungen, welche \(f_2(\alpha)\) erfüllen soll, sind also die, daß \(\operatorname{Ind}_2 f\left(\alpha^{\gamma}\right)\), \(\operatorname{Ind}_2 f\left(\alpha^{\gamma^{2}}\right)\) \(\ldots\) \(\operatorname{Ind}_2 f\left(\alpha^{\gamma^{e-1}}\right)\) congruent Null sein sollen, aber \(\operatorname{Ind}_2 f(\alpha)\) nicht congruent Null. Aus dem allgemeinen Satze \Go{or-eq-1468-I}{I.} \Go{or-28-s16}{§. 16}. der früheren Abhandlung folgt unmittelbar, daß es unendlich viele Primzahlen \(f_2(\alpha)\) giebt, welche diesen Bedingungen und den obigen zugleich genügen, weil die complexen Zahlen
\[f(\alpha), f\left(\alpha^{\gamma}\right), \ldots f\left(\alpha^{\gamma^{e-1}}\right), \alpha, \varepsilon_1(\alpha), \ldots \varepsilon_{\mu-1}(\alpha),\]
auf welche sich diese Bedingungen beziehen, die in dem Satze verlangte Eigenschaft haben, daß ein Produkt von Potenzen derselben nicht anders \NFolio{K60}{113}eine \(\lambda\)te Potenz werden kann, als daß alle Potenzexponenten einzeln Vielfache von \(\lambda\) sind.

Aus den für \(f_2(\alpha)\) festgesetzten Bedingungen folgt, daß diese complexe Zahl Primfaktor einer Primzahl \(p\) von der Form \(n\lambda+1\) sein muß; denn die nicht complexe Zahl \(q=f(\alpha) f\left(\alpha^{\gamma}\right)\ldots f\left(\alpha^{\gamma^{e-1}}\right)\) ist ein Nichtrest von \(f_2(\alpha)\), da der erste Faktor \(f(\alpha)\) ein Nichtrest ist, die übrigen Faktoren aber Reste, und eine nicht complexe Zahl kann nur für solche complexe Primzahlen Nichtrest sein, deren Normen Primzahlen der Form \(n\lambda+1\) sind.

Wendet man nun die eine Reciprocitätsgleichung an, welche die Kreistheilung gewährt, nämlich
\[\EqKey{or-eq-1599-16}\left(\frac{f_2(\alpha)}{f(\alpha)}\right)\left(\frac{f_2(\alpha)}{f(\alpha^{\gamma})}\right)\ldots\left(\frac{f_2(\alpha)}{f\left(\alpha^{\gamma^{e-1}}\right)}\right)=\left(\frac{f(\alpha)}{f_2(\alpha)}\right)\left(\frac{f(\alpha^{\gamma})}{f_2(\alpha)}\right)\ldots\left(\frac{f\left(\alpha^{\gamma^{e-1}}\right)}{f_2(\alpha)}\right), \tag{16.}\]
so hat man nach den für \(f_2(\alpha)\) festgesetzten Bedingungen
\[\left(\frac{f\left(\alpha^{\gamma}\right)}{f_2(\alpha)}\right)=1, \quad \left(\frac{f\left(\alpha^{\gamma^{2}}\right)}{f_2(\alpha)}\right)=1, \ldots \left(\frac{f\left(\alpha^{\gamma^{e-1}}\right)}{f_2(\alpha)}\right)=1,\]
und weil oben bewiesen worden, daß wenn eine Primzahl der zweiten Art Rest einer Primzahl der ersten Art ist, auch diese Rest von jener sein muß, so ist auch
\[\left(\frac{f_2(\alpha)}{f\left(\alpha^{\gamma}\right)}\right)=1, \quad \left(\frac{f_2(\alpha)}{f\left(\alpha^{\gamma^{2}}\right)}\right)=1, \ldots \left(\frac{f_2(\alpha)}{f\left(\alpha^{\gamma^{e-1}}\right)}\right)=1,\]
und folglich
\[\left(\frac{f_2(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_2(\alpha)}\right),\]
oder
\[\operatorname{Ind} f_2(\alpha)\equiv \operatorname{Ind}_2 f(\alpha).\]
Die Congruenz \Go{or-eq-1593-14}{(14.)} giebt daher:
\[(n_1-n) m_1 \left(\operatorname{Ind} f_1(\alpha)-\operatorname{Ind}_1 f(\alpha)\right)\equiv 0, \tag{17.}\]
und weil \(n_1-n\) und \(m_1\) nicht congruent Null sind:
\[\operatorname{Ind} f_1(\alpha)\equiv \operatorname{Ind}_1 f(\alpha),\]
oder
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_1(\alpha)}\right),\]
wo \(f(\alpha)\) und \(f_1(\alpha)\) keinen anderen Einschränkungen unterworfen sind, als \NFolio{K60}{114}daß die eine eine Primzahl der zweiten Art, die andere der ersten Art ist, und daß \(\operatorname{Ind}_1 f(\alpha)\) nicht congruent Null ist. Diese Gleichung zeigt, daß wenn eine der beiden Primzahlen Nichtrest der andern ist, auch diese Nichtrest von jener sein muß, und hieraus folgt von selbst, daß wenn die eine Rest der andern ist, auch diese Rest von jener sein muß, so daß diese Reciprocitätsgleichung auch gültig bleiben muß, wenn \(\operatorname{Ind}_1 f(\alpha)\) congruent Null ist. Also: \Sp{unter je zwei primären Primzahlen \(f(\alpha)\) und \(f_1(\alpha)\), deren eine der ersten, die andere der zweiten Art angehört, besteht das Reciprocitätsgesetz}
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_1(\alpha)}\right).\]

Um nun endlich noch das Reciprocitätsgesetz unter je zwei Primzahlen der zweiten Art zu beweisen, muß man complexe Zahlen \(\Delta(w)\) anwenden, für welche die Determinante \(D(\alpha)\) vier verschiedene Primfaktoren enthält. Es sei also \(D(\alpha)=\delta(\alpha) \delta_1(\alpha) \delta_2(\alpha) \delta_3(\alpha)\), \(f(\alpha)\) und \(f_1(\alpha)\) zwei beliebige Primzahlen der zweiten Art, und \(f_2(\alpha)\) und \(f_3(\alpha)\) zwei Primzahlen der ersten Art,
\[\begin{aligned} N\Delta(w)&=\delta(\alpha)^{n} \delta_1(\alpha)^{n_1} \delta_2(\alpha)^{n_2} \delta_3(\alpha)^{n_3} E(\alpha),\\ E(\alpha)&=\alpha^{c} \varepsilon_1(\alpha)^{c_1}\ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}}. \end{aligned}\]
Weil nach den bereits bewiesenen Fällen des Reciprocitätsgesetzes \(\operatorname{Ind}_s f_t(\alpha)-\operatorname{Ind}_t f_s(\alpha)\equiv 0\) ist, sobald \(f_s(\alpha)\) und \(f_t(\alpha)\) nicht beide Primzahlen der zweiten Art sind, so bleibt von der allgemeinen Congruenz \Go{or-eq-1583-6}{(6.)} hier nur das erste Glied stehen, und man hat:
\[\EqKey{or-eq-1600-18}(n_1-n) m_1 m \left(\operatorname{Ind} f_1(\alpha)-\operatorname{Ind}_1 f(\alpha)\right)\equiv 0, \tag{18.}\]
welche Congruenz das gesuchte Reciprocitätsgesetz giebt, wenn nicht \(n_1\equiv n\) ist. Es bleibt also nur noch zu beweisen, daß die complexe Zahl \(\Delta(w)\) stets so gewählt werden kann, daß die Exponenten \(n\) und \(n_1\) nicht congruent sind.

Zu diesem Zwecke unterwerfe ich die beiden Primzahlen der ersten Art \(f_2(\alpha\Sic{764}\) und \(f_3(\alpha)\) noch folgenden näheren Bestimmungen: Die Primzahl \(f_2(\alpha)\) soll so gewählt werden, daß \(\operatorname{Ind}_2 f(\alpha)\equiv 0\) ist, aber \(\operatorname{Ind}_2 f_1(\alpha)\) nicht congruent Null, und die Primzahl \(f_3(\alpha)\) soll so gewählt werden, daß sie der Primzahl \(f_2(\alpha)\) unähnlich ist, und daß \(\operatorname{Ind}_3 f(\alpha)\) nicht congruent Null ist, \NFolio{K60}{115}aber \(\operatorname{Ind}_3 f_1(\alpha)\equiv 0\). Die Existenz solcher Primzahlen \(f_2(\alpha)\) und \(f_3(\alpha)\) folgt wieder unmittelbar aus dem allgemeinen Satze \Go{or-eq-1468-I}{I.} \Go{or-28-s16}{§. 16}. der früheren Abhandlung. Weil unter je zwei Primzahlen, deren eine der ersten, die andere der zweiten Art angehört, das Reciprocitätsgesetz gültig ist, so folgt aus diesen für \(f_2(\alpha)\) und \(f_3(\alpha)\) festgesetzten Bestimmungen auch \(\operatorname{Ind} f_2(\alpha)\equiv 0\), \(\operatorname{Ind}_1 f_2(\alpha)\) nicht congruent Null, und \(\operatorname{Ind} f_3(\alpha)\) nicht congruent Null, \(\operatorname{Ind}_1 f_3(\alpha)\equiv 0\).

Die beiden ersten der vier Congruenzen, durch welche die Exponenten \(n\), \(n_1\), \(n_2\), \(n_3\), \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\) bestimmt werden, geben nun, wenn alle Glieder weggelassen werden, welche vermöge der über die Primzahlen \(f(\alpha)\), \(f_1(\alpha)\), \(f_2(\alpha)\), \(f_3(\alpha)\) festgesetzten Bestimmungen congruent Null sind:
\[\begin{aligned} (n_1-n) m_1 \operatorname{Ind} f_1(\alpha)+(n_3-n) m_3 \operatorname{Ind} f_3(\alpha)&\equiv 0,\\ (n-n_1) m \operatorname{Ind}_1 f(\alpha)+(n_2-n_1) m_2 \operatorname{Ind}_1 f_2(\alpha)&\equiv 0. \end{aligned}\]

Wenn nun \(n\equiv n_1\) wäre, so müßte nach diesen beiden Congruenzen auch \(n\equiv n_3\) und \(n_1\equiv n_2\) sein, also auch \(n\equiv n_2\). Die dritte und vierte der Congruenzen, durch welche die Exponenten \(n\), \(n_1\), \(n_2\), \(n_3\), \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\) bestimmt werden, geben in diesem Falle:
\[\begin{aligned} 0&\equiv c \operatorname{Ind}_2 (\alpha)+c_1 \operatorname{Ind}_2 \varepsilon_1(\alpha)+\ldots+c_{\mu-1} \operatorname{Ind}_2 \varepsilon_{\mu-1}(\alpha),\\ 0&\equiv c \operatorname{Ind}_3 (\alpha)+c_1 \operatorname{Ind}_3 \varepsilon_1(\alpha)+\ldots+c_{\mu-1} \operatorname{Ind}_3 \varepsilon_{\mu-1}(\alpha), \end{aligned}\]
welches zwei nicht identische und von einander unabhängige Congruenzen unter den Exponenten \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\) sind, weil \(f_2(\alpha)\) und \(f_3(\alpha)\) Primzahlen der ersten Art und einander unähnlich sind. Diese beiden Congruenzen mit den drei Congruenzen \(n\equiv n_1\), \(n\equiv n_2\), \(n\equiv n_3\) würden aber fünf unabhängige Congruenzen unter den \(\mu+4\) Exponenten \(n\), \(n_1\), \(n_2\), \(n_3\), \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\) ausmachen, durch welche die Anzahl aller möglichen Werthverbindungen derselben auf \(\lambda^{\mu-1}\) eingeschränkt werden würde; es würde also nur \(\lambda^{\mu-1}\) wesentlich verschiedene complexe Zahlen \(\Delta(w)\) geben, welches absurd ist, da die Anzahl derselben gleich \(\lambda^{\mu}\) ist. Es giebt also nothwendig auch solche complexe Zahlen \(\Delta(w)\), für welche \(n-n_1\) nicht congruent Null ist. Aus der Congruenz \Go{or-eq-1600-18}{(18.)} folgt daher nothwendig:
\[\operatorname{Ind} f_1(\alpha)\equiv \operatorname{Ind}_1 f(\alpha),\]
oder in den Legendreschen Zeichen:
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_1(\alpha)}\right).\] \NFolio{K60}{116}Also auch \Sp{unter je zwei primären Primzahlen der zweiten Art \(f(\alpha)\) und \(f_1(\alpha)\) gilt dieses Reciprocitätsgesetz.}

Faßt man die bewiesenen besonderen Fälle zusammen, so hat man den vollständigen Beweis des allgemeinen Reciprocitätsgesetzes für je zwei beliebige primäre complexe Primzahlen \(f(\alpha)\) und \(f_1(\alpha)\):
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_1(\alpha)}\right).\]

\Head{\SecMark{30-s5}{§ 5. Dritter Beweis der allgemeinen Reciprocitätsgesetze}§. 5.\NL Dritter Beweis der allgemeinen Reciprocitätsgesetze.}
Wendet man den im \Go{or-30-s3}{§. 3}. bewiesenen allgemeinen Satz zunächst auf den besonderen Fall an, wo die Determinante \(D(\alpha)\) der complexen Zahlen in \(w\) nur \Sp{einen} Primfaktor enthält, also \(D(\alpha)=e(\alpha) f(\alpha)^{m}\) ist, so zeigt derselbe, daß die Exponenten der niedrigsten Potenzen, zu welchen die idealen Zahlen in \(w\) erhoben werden müssen, um zu wirklichen complexen Zahlen in \(w\) zu werden, niemals durch \(\lambda\) theilbar sind, sobald die Congruenz
\[0\equiv k \operatorname{Ind} \varrho+c \operatorname{Ind} (\alpha)+c_1 \operatorname{Ind} \varepsilon_1(\alpha)+\ldots+c_{\mu-1} \operatorname{Ind} \varepsilon_{\mu-1}(\alpha)\]
nicht identisch erfüllt ist, und für \(k\) auch andere Werthe als \(k=0\) zuläßt. Diese beiden Bedingungen sind offenbar erfüllt, wenn \(f(\alpha)\) eine Primzahl der ersten Art ist.

Es sei also \(f(\alpha)\) eine primäre complexe Primzahl der ersten Art, ferner sei \(\varphi(\alpha)\) eine beliebige andere primäre complexe Primzahl der ersten Art, so kann man die in \(D(\alpha)=e(\alpha) f(\alpha)^{m}\) enthaltene Einheit \(e(\alpha)\) stets so bestimmen, daß
\[\EqKey{or-eq-1607-1}\left(\frac{e(\alpha) f(\alpha)^{m}}{\varphi(\alpha)}\right)=1 \tag{1.}\]
ist, welche Gleichung die nothwendige und hinreichende Bedingung dafür ist, daß \(\varphi(\alpha)\) in \(\lambda\) ideale, complexe Primfaktoren in \(w\) zerlegbar sei. Es sei demnach \(\varphi(w)\) ein idealer Primfaktor von \(\varphi(\alpha)\), und \(H\) der Exponent derjenigen Potenz, zu welcher \(\varphi(w)\) erhoben werden muß, damit \(\varphi(w)^{H}\) eine wirkliche complexe Zahl in \(w\) sei, so ist \(H\) nicht durch \(\lambda\) theilbar. Es sei ferner
\[N\varphi(w)^{H}=\varphi(\alpha)^{H} E(\alpha),\]
so hat man vermöge der im \Go{or-28-s14}{§. 14}. der Abhandlung v. J. 1859 entwickelten allgemeinen Bedingung \Go{or-eq-1449-29}{(29.)}, welcher alle wirklichen complexen Zahlen in \NFolio{K60}{117}\(w\) genügen müssen:
\[\left(\frac{E(\alpha)}{f(\alpha)^{m}}\right)=\left(\frac{e(\alpha)}{\varphi(\alpha)^{H}}\right),\]
oder was dasselbe ist:
\[\EqKey{or-eq-1607-2}\left(\frac{E(\alpha)}{f(\alpha)}\right)^{m}=\left(\frac{e(\alpha)}{\varphi(\alpha)}\right)^{H}, \tag{2.}\]
und weil die Norm der wirklichen complexen Zahl \(\varphi(w)^{H}\) in Beziehung auf den Primfaktor \(f(\alpha)\) der Determinante einer \(\lambda\)ten Potenz congruent ist, so ist
\[\EqKey{or-eq-1607-3}\left(\frac{\varphi(\alpha)^{H} E(\alpha)}{f(\alpha)}\right)=1. \tag{3.}\]
Aus den drei Gleichungen \Go{or-eq-1607-1}{(1.)}, \Go{or-eq-1607-2}{(2.)} und \Go{or-eq-1607-3}{(3.)} folgt nun durch Elimination von \(\left(\frac{e(\alpha)}{f(\alpha)}\Sic{765}\right)\) und \(\left(\frac{E(\alpha)}{f(\alpha)}\right)\)
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{mH}=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)^{mH},\]
und weil weder \(m\) noch \(H\) durch \(\lambda\) theilbar ist:
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right), \tag{4.}\]
\Sp{wodurch das Reciprocitätsgesetz für je zwei primäre complexe Primzahlen \(f(\alpha)\) und \(\varphi(\alpha)\) der ersten Art bewiesen ist.}

Es ist hierbei zu bemerken, daß in dem ganz besonderen Falle, wo \(\varphi(\alpha)\) eine solche Primzahl der ersten Art ist, für welche alle aus den zweigliedrigen Perioden \(\alpha+\alpha^{-1}\), \(\alpha^{2}+\alpha^{-2}\), gebildeten Einheiten \(\lambda\)te Potenzreste sind, und nur die Einheit \(\alpha^{k}\) ein Nichtrest, und wo zugleich \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=1\) ist, die Einheit \(e(\alpha)\) sich nicht so bestimmen läßt, daß der Gleichung \Go{or-eq-1607-1}{(1.)}, und zugleich auch der für die Determinante \(D(\alpha)\) allgemein festgesetzten Eigenschaft, nach welcher \(D(\alpha)-1\) durch \(\varrho\), aber nicht durch \(\varrho^{2}\) theilbar ist, genügt werde; daß dieser Umstand jedoch keine Lücke in dem gegebenen Beweise begründet, weil es hinreicht das Reciprocitätsgesetz für alle Nichtreste bewiesen zu haben, da alsdann die Gültigkeit desselben für die Reste eine unmittelbare Folge ist. Man vergleiche den ersten Beweis in der Abhandlung v. J. 1859, p. \Go{or-f-K52-148}{148}.

Nimmt man \(\varphi(\alpha)\) als eine complexe Primzahl der zweiten Art, so daß \(\left(\frac{e(\alpha)}{\varphi(\alpha)}\right)=1\) ist, für jede beliebige Einheit \(e(\alpha)\), so wird die Gleichung \Go{or-eq-1607-1}{(1.)} \NFolio{K60}{118}noch in dem Falle befriedigt, daß \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=1\) ist. In diesem Falle findet also ebenfalls das Reciprocitätsgesetz Statt: \Sp{Wenn eine primäre Primzahl der ersten Art ein \(\lambda\)ter Potenzrest einer primären Primzahl der zweiten Art ist, so ist auch diese ein \(\lambda\)ter Potenzrest von jener.}

Zu dem Beweise der übrigen Fälle des allgemeinen Reciprocitätsgesetzes sind complexe Zahlen in \(w\) anzuwenden, deren Determinante zwei verschiedene Primfaktoren enthält. Es sei also
\[D(\alpha)=\delta(\alpha) \delta_1(\alpha)=e(\alpha) f(\alpha)^{m}\cdot e_1(\alpha) f_1(\alpha)^{m_1},\]
wo \(f(\alpha)\) und \(f_1(\alpha)\) primär, \(m\) und \(m_1\) nicht durch \(\lambda\) theilbar, und so gewählt sein sollen, daß \(f(\alpha)^{m}\) und \(f_1(\alpha)^{m_1}\) wirklich sind. Ferner soll \(f(\alpha)\) eine Primzahl der zweiten Art sein, \(f_1(\alpha)\) eine Primzahl der ersten Art, und zwar eine solche, welche Nichtrest von \(f(\alpha)\) ist, so daß \(\operatorname{Ind} f_1(\alpha)\) nicht congruent Null ist.

Nach dem im \Go{or-30-s3}{§. 3}. bewiesenen allgemeinen Satze sind nun die kleinsten Exponenten der Potenzen, zu welchen die idealen Zahlen in \(w\) erhoben werden müssen, um als wirkliche complexe Zahlen in \(u\), \(u_1\) darstellbar zu werden, niemals durch \(\lambda\) theilbar, sobald die beiden Congruenzen
\[\begin{aligned} 0&\equiv (n_1-n) \operatorname{Ind} \delta_1(\alpha)+k \operatorname{Ind} \varrho+c \operatorname{Ind} (\alpha)+c_1 \operatorname{Ind} \varepsilon_1(\alpha)+\ldots+c_{\mu-1} \operatorname{Ind} \varepsilon_{\mu-1}(\alpha),\\ 0&\equiv (n-n_1) \operatorname{Ind}_1 \delta(\alpha)+k \operatorname{Ind}_1 \varrho+c \operatorname{Ind}_1 (\alpha)+c_1 \operatorname{Ind}_1 \varepsilon_1(\alpha)+\ldots+c_{\mu-1} \operatorname{Ind}_1 \varepsilon_{\mu-1}(\alpha), \end{aligned}\]
nicht identisch und von einander unabhängig sind, und für \(k\) auch andere Werthe zulassen, als \(k\equiv 0\). Die erste dieser Congruenzen giebt, weil \(f(\alpha)\) eine Primzahl der zweiten Art ist, für welche die Indices aller Einheiten congruent Null sind:
\[0\equiv (n_1-n) m_1 \operatorname{Ind} f_1(\alpha)+k \operatorname{Ind} \varrho,\]
dieselbe ist nicht identisch erfüllt, weil \(\operatorname{Ind} f_1(\alpha)\) nicht congruent Null ist. Ebenso ist auch die zweite nicht identisch erfüllt, weil \(f_1(\alpha)\) eine Primzahl der ersten Art ist, für welche die Indices der Einheiten \(\alpha\), \(\varepsilon_1(\alpha)\) \(\ldots\) \(\varepsilon_{\mu-1}(\alpha)\) nicht alle congruent Null sind, und aus demselben Grunde ist auch die zweite von der ersten unabhängig. Nach den über \(f(\alpha)\) und \(f_1(\alpha)\) festgesetzten Bestimmungen sind also die Exponenten der niedrigsten Potenzen, zu welcher\Sic{766} die idealen Zahlen in \(w\) erhoben werden müssen, um als wirkliche complexe Zahlen in \(u\), \(u_1\) darstellbar zu sein, hier niemals durch \(\lambda\) theilbar.

\NFolio{K60}{119}Es sei nun \(\varphi(\alpha)\) eine complexe Primzahl, welche als primär angenommen werden soll, und welche der Bedingung \(\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=1\) genügt, also
\[\EqKey{or-eq-1612-5}\left(\frac{e(\alpha) f(\alpha)^{m} e_1(\alpha) f_1(\alpha)^{m_1}}{\varphi(\alpha)}\right)=1, \tag{5.}\]
so ist \(\varphi(\alpha)\) in \(\lambda\) ideale Primfaktoren in \(w\) zerlegbar, und wenn \(\varphi(w)\) einer dieser Primfaktoren des \(\varphi(\alpha)\) ist, so ist \(\varphi(w)^{H}\) als wirkliche complexe Zahl in \(u\), \(u_1\) darstellbar, und \(H\) nicht durch \(\lambda\) theilbar. Es sei demnach
\[\varphi(w)^{H}=F(u, u_1),\]
so ist
\[N F(u, u_1)=\varphi(\alpha)^{H} E(\alpha),\]
wo \(E(\alpha)\) eine Einheit ist. Die allgemeine Form einer jeden wirklichen complexen Zahl in \(u\), \(u_1\):
\[F(u, u_1)=\sum a_k u^{|k-n|} u_1^{|k-n_1|}\]
giebt, wenn die Norm nach dem Modul \(\delta(\alpha)\) oder \(f(\alpha)\) und nach dem Modul \(\delta_1(\alpha)\) oder \(f_1(\alpha)\) betrachtet wird:
\[\begin{aligned} N F(u, u_1)&\equiv a_n^{\lambda} \delta_1(\alpha)^{n-n_1}, \quad \mo{\delta(\alpha)},\\ N F(u, u_1)&\equiv a_{n_1}^{\lambda} \delta(\alpha)^{n_1-n}, \quad \mo{\delta_1(\alpha)}, \end{aligned}\]
und diese beiden Congruenzen geben
\[\EqKey{or-eq-1612-6}\left(\frac{\varphi(\alpha)^{H} E(\alpha)}{f(\alpha)}\right)=\left(\frac{e_1(\alpha) f_1(\alpha)^{m_1}}{f(\alpha)}\right)^{n-n_1}, \tag{6.}\]
\[\EqKey{or-eq-1612-7}\left(\frac{\varphi(\alpha)^{H} E(\alpha)}{f_1(\alpha)}\right)=\left(\frac{e(\alpha) f(\alpha)^{m}}{f_1(\alpha)}\right)^{n_1-n}. \tag{7.}\]
Endlich, weil \(u^{n} u_1^{n_1} F(u, u_1)\) eine wirkliche complexe Zahl in \(w\) ist, deren Norm gleich \(\delta(\alpha)^{n}\penalty700 \delta_1(\alpha)^{n_1}\penalty700 \varphi(\alpha)^{H}\penalty700 E(\alpha)\) den primären Theil \(f(\alpha)^{mn} f_1(\alpha)^{m_1 n_1} \varphi(\alpha)^{H}\) und die Einheit \(e(\alpha)^{n} e_1(\alpha)^{n_1} E(\alpha)\) enthält, so gilt für dieselbe die allgemeine Gleichung \Go{or-eq-1449-29}{(29.)} \Go{or-28-s14}{§. 14}. der Abhandlung v. J. 1859, welche im gegenwärtigen Falle
\[\EqKey{or-eq-1612-8}\left(\frac{e(\alpha)^{n} e_1(\alpha)^{n_1} E(\alpha)}{f(\alpha)^{m} f_1(\alpha)^{m_1}}\right)=\left(\frac{e(\alpha) e_1(\alpha)}{f(\alpha)^{mn} f_1(\alpha)^{m_1 n_1} \varphi(\alpha)^{H}}\right) \tag{8.}\]
giebt.

\NFolio{K60}{120}Wendet man anstatt der Legendre'schen Zeichen die Zeichen der Indices an, und bezeichnet den in Beziehung auf die Primzahl \(\varphi(\alpha)\) genommenen Index durch \(\operatorname{ind}\), die in Beziehung auf \(f(\alpha)\) und \(f_1(\alpha)\) genommenen wie oben durch \(\operatorname{Ind}\) und \(\operatorname{Ind}_1\), so kann man die gefundenen vier Gleichungen \Go{or-eq-1612-5}{(5.)}, \Go{or-eq-1612-6}{(6.)}, \Go{or-eq-1612-7}{(7.)} und \Go{or-eq-1612-8}{(8.)} auch so darstellen:
\[\operatorname{ind} e(\alpha)+\operatorname{ind} e_1(\alpha)+m \operatorname{ind} f(\alpha)+m_1 \operatorname{ind} f_1(\alpha)\equiv 0, \tag{9.}\]
\[\EqKey{or-eq-1613-10}H \operatorname{Ind} \varphi(\alpha)+\operatorname{Ind} E(\alpha)-(n-n_1) \operatorname{Ind} e_1(\alpha)-(n-n_1) m_1 \operatorname{Ind} f_1(\alpha)\equiv 0, \tag{10.}\]
\[H \operatorname{Ind}_1 \varphi(\alpha)+\operatorname{Ind}_1 E(\alpha)+(n-n_1) \operatorname{Ind}_1 e(\alpha)+(n-n_1) m \operatorname{Ind}_1 f(\alpha)\equiv 0, \tag{11.}\]
\[\begin{aligned} &m_1 (n-n_1) \operatorname{Ind}_1 e(\alpha)-m (n-n_1) \operatorname{Ind} e_1(\alpha)+m \operatorname{Ind} E(\alpha)+\\ &\quad +m\Sic{767} \operatorname{Ind}_1 E(\alpha)-H \operatorname{ind} e(\alpha)-H \operatorname{ind} e_1(\alpha)\equiv 0. \end{aligned} \tag{12.}\]
Diese vier Congruenzen der Reihe nach mit \(H\), \(-m\), \(-m_1\), \(1\) multiplicirt und addirt, geben:
\[\EqKey{or-eq-1613-13}\begin{aligned} &mH \left(\operatorname{ind} f(\alpha)-\operatorname{Ind} \varphi(\alpha)\right)+m_1 H \left(\operatorname{ind} f_1(\alpha)-\operatorname{Ind}_1 \varphi(\alpha)\right)+\\ &\quad +m m_1 (n-n_1) \left(\operatorname{Ind} f_1(\alpha)-\operatorname{Ind}_1 f(\alpha)\right)\equiv 0. \end{aligned} \tag{13.}\]

Es sei nun zunächst \(\varphi(\alpha)\) eine Primzahl der ersten Art, so gilt für die beiden Primzahlen \(f_1(\alpha)\) und \(\varphi(\alpha)\) das Reciprocitätsgesetz \(\operatorname{ind} f_1(\alpha)\equiv \operatorname{Ind}_1 \varphi(\alpha)\). Die Congruenz \Go{or-eq-1613-13}{(13.)} wird daher
\[\EqKey{or-eq-1614-14}H \left(\operatorname{ind} f(\alpha)-\operatorname{Ind} \varphi(\alpha)\right)+m_1 (n-n_1) \left(\operatorname{Ind} f_1(\alpha)-\operatorname{Ind}_1 f(\alpha)\right)\equiv 0. \tag{14.}\]
Ferner, weil \(f(\alpha)\) eine Primzahl der zweiten Art ist, für welche die Indices aller Einheiten congruent Null sind, giebt die Congruenz \Go{or-eq-1613-10}{(10.)}
\[H \operatorname{Ind} \varphi(\alpha)-m_1 (n-n_1) \operatorname{Ind} f_1(\alpha)\equiv 0, \tag{15.}\]
und wenn diese Congruenz zur vorhergehenden addirt wird:
\[\EqKey{or-eq-1614-16}H \operatorname{ind} f(\alpha)-m_1 (n-n_1) \operatorname{Ind}_1 f(\alpha)\equiv 0. \tag{16.}\]

Die Primzahl \(\varphi(\alpha)\) wird nun außer den bereits festgesetzten Bedingungen, daß sie eine Primzahl der ersten Art sei, und daß \(\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=1\) sei, d. i. \(\operatorname{ind} D(\alpha)\equiv 0\), noch der Bedingung unterworfen, daß alle zu \(f(\alpha)\) conjugirten Zahlen Reste von \(\varphi(\alpha)\) sein sollen, aber \(f(\alpha)\) selbst ein Nichtrest, welchen Bedingungen vermöge des allgemeinen Satzes \Go{or-eq-1468-I}{I.} \Go{or-28-s16}{§. 16}. der Abhandlung v. J. 1859 stets genügt werden kann. Die eine Reciprocitätsgleichung zwischen \(\varphi(\alpha)\) und \(f(\alpha)\), welche die Kreistheilung gewährt, \Go{or-eq-1599-16}{(16.)} \Go{or-30-s4}{§. 4}., giebt alsdann in derselben Weise, wie dieß in dem ersten Beweise pag. \Go{or-f-K52-154}{154}. der Abhandlung von 1859, so wie auch in dem betreffenden Passus des zweiten Beweises näher entwickelt worden ist:
\[\operatorname{ind} f(\alpha)\equiv \operatorname{Ind} \varphi(\alpha).\] \NFolio{K60}{121}Die Congruenz \Go{or-eq-1614-14}{(14.)} wird demnach
\[m_1 (n-n_1) \left(\operatorname{Ind} f_1(\alpha)-\operatorname{Ind}_1 f(\alpha)\right)\equiv 0. \tag{17.}\]

Es ist nun \(n-n_1\) nicht congruent Null; denn wäre \(n-n_1\equiv 0\), so müßte, da \(H\) nicht congruent Null ist, vermöge Congruenz \Go{or-eq-1614-16}{(16.)}, \(\operatorname{ind} f(\alpha)\equiv 0\) sein, welches der Voraussetzung widerspricht, daß \(f(\alpha)\) Nichtrest von \(\varphi(\alpha)\) ist. Da überdieß \(m_1\) nicht durch \(\lambda\) theilbar ist, so folgt:
\[\EqKey{or-eq-1616-18}\operatorname{Ind} f_1(\alpha)\equiv \operatorname{Ind}_1 f(\alpha), \tag{18.}\]
oder nach den Legendreschen Zeichen:
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_1(\alpha)}\right),\]
wo die Primzahl der zweiten Art \(f(\alpha)\) ganz beliebig, die Primzahl der ersten Art \(f_1(\alpha)\) aber nur der einen Bedingung unterworfen ist, daß \(\operatorname{Ind} f_1(\alpha)\) nicht congruent Null ist. Dieselbe Congruenz \Go{or-eq-1616-18}{(18.)} ist aber, nach dem bereits bewiesenen besonderen Falle des Reciprocitätsgesetzes zwischen einer Primzahl der zweiten und einer der ersten Art, auch richtig, wenn \(\operatorname{Ind} f_1(\alpha)\equiv 0\) ist, so daß auch diese Einschränkung wegfällt. Also: \Sp{unter je zwei primären complexen Zahlen \(f(\alpha)\) und \(f_1(\alpha)\), deren eine der ersten Art, die andere der zweiten Art angehört, besteht das Reciprocitätsgesetz}
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_1(\alpha)}\right).\]

Um nun noch für je zwei primäre Primzahlen der zweiten Art das Reciprocitätsgesetz zu beweisen, nehme ich \(\varphi(\alpha)\) als eine Primzahl der zweiten Art, während \(f(\alpha)\) und \(f_1(\alpha)\) die ihnen oben beigelegte Bedeutung behalten, nach welcher \(f(\alpha)\) Primzahl der zweiten Art, \(f_1(\alpha)\) Primzahl der ersten Art ist und \(\operatorname{Ind} f_1(\alpha)\) nicht congruent Null.

Die Congruenz \Go{or-eq-1613-13}{(13.)} giebt nun, weil nach dem so eben bewiesenen Falle des Reciprocitätsgesetzes \(\operatorname{Ind} f_1(\alpha)\equiv \operatorname{Ind}_1 f(\alpha)\) und \(\operatorname{ind} f_1(\alpha)\equiv \operatorname{Ind}_1 \varphi(\alpha)\) ist:
\[mH \left(\operatorname{ind} f(\alpha)-\operatorname{Ind} \varphi(\alpha)\right)=0\Sic{768},\]
und weil weder \(m\) noch \(H\) durch \(\lambda\) theilbar ist:
\[\operatorname{ind} f(\alpha)=\operatorname{Ind}\Sic{769} \varphi(\alpha),\]
oder nach den Legendreschen Zeichen:
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right).\] \NFolio{K60}{122}Die Zahl \(\varphi(\alpha)\) ist hier der Bedingung \(\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=1\) unterworfen, welche, wenn für \(D(\alpha)\) sein Werth \(e(\alpha) f(\alpha)^{m} e_1(\alpha) f_1(\alpha)^{m_1}\) gesetzt und beachtet wird, daß für die Primzahl der zweiten Art \(\varphi(\alpha)\) die Einheiten \(e(\alpha)\) und \(e_1(\alpha)\) \(\lambda\)te Potenzreste sind,
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{m}\left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right)^{m_1}=1\]
giebt. Dieser Bedingung kann durch passende Wahl der Primzahl \(f_1(\alpha)\) der ersten Art und ihres Exponenten \(m_1\) immer genügt werden, für alle beliebigen Primzahlen \(f(\alpha)\) und \(\varphi(\alpha)\) der zweiten Art, (man vergleiche pag. \Go{or-f-K52-156}{166}\Sic{770} des ersten Beweises). Also: \Sp{unter je zwei primären complexen Primzahlen der zweiten Art \(f(\alpha)\) und \(\varphi(\alpha)\) besteht das Reciprocitätsgesetz}
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right).\]

Die bewiesenen besonderen Fälle: erstens wo beide Primzahlen der ersten Art angehören, zweitens wo eine der ersten Art, die andere der zweiten Art angehört, und drittens wo beide der zweiten Art angehören, geben zusammengefaßt das allgemeine Reciprocitätsgesetz für je zwei beliebige primäre complexe Primzahlen \(f(\alpha)\) und \(\varphi(\alpha)\):
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right).\]

\selectlanguage{german}\frenchspacing
\UnitStart{31}{PAPER 31}{31. Klassenanzahl, nte Einheitswurzeln (1862)}
\Source{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1861 (printed 1862), pp.~1051--1053}
\OurTitle{Über die Klassenanzahl der aus \(n\)ten Einheitswurzeln gebildeten complexen Zahlen}
\NFolio{K59}{1051}\Center{9. Decemb. Sitzung der physikalisch-mathematischen Klasse.}
Hr. \Name{Kummer} las \Sp{über die Klassenanzahl der aus \(n\)ten Einheitswurzeln gebildeten complexen Zahlen.}

Die Arbeiten des Hrn. Prof. \Name{Reuschle} über die Zerlegung der Zahlen in ihre complexen Primfaktoren, welche derselbe gegenwärtig auch für den allgemeineren Fall ausführt, wo der Wurzelexponent der Einheitswurzeln eine zusammengesetzte Zahl ist, haben mich veranlaßt, für diese complexen Zahlen die Klassenanzahl zu bestimmen. Der gefundene Ausdruck derselben, dessen Entwickelung ich der Königlichen Akademie nächstens mitzutheilen gedenke, läßt sich auf eine Form bringen, welche der, für den besonderen Fall, wo der Wurzelexponent eine Primzahl ist, früher von mir gegebenen ganz analog ist. Namentlich besteht dieser allgemeinere Ausdruck ebenso aus zwei verschiedenen Faktoren, welche als erster und zweiter Faktor der Klassenanzahl zu unterscheiden sind, deren ersterer nur aus Einheitswurzeln und ganzen Zahlen, der andere aber aus den Logarithmen der Kreistheilungseinheiten und der Fundamentaleinheiten zusammengesetzt ist. Wenn \(n\) eine beliebige ganze Zahl ist, und \(\omega\) eine primitive \(n\)te Wurzel der Einheit, so ist der zweite Faktor für sich selbst die Klassenanzahl der, aus den Größen \(\omega+\omega^{-1}\), \(\omega^{2}+\omega^{-2}\), \(\omega^{3}+\omega^{-3}\), \(\ldots\) gebildeten complexen \NFolio{K59}{1052}Zahlen, derselbe ist also nothwendig eine ganze Zahl. In dem früher von mir behandelten speciellen Falle, wo \(n\) eine Primzahl ist, so wie auch noch in den Fällen, wo \(n\) nur Potenz einer Primzahl ist, hat der erste Faktor der Klassenanzahl ebenfalls die Eigenschaft ganzzahlig zu sein; wenn aber \(n\) eine aus verschiedenen Primzahlen zusammengesetzte Zahl ist, so tritt der merkwürdige Umstand ein, daß dieser erste Faktor nicht mehr ganzzahlig ist. Die Klassenanzahl der aus den Größen \(\omega+\omega^{-1}\), \(\omega^{2}+\omega^{-2}\), \(\omega\Sic{771}+\omega^{-3}\) \(\ldots\) gebildeten complexen Zahlen ist also nicht mehr ein genauer Theil der Klassenanzahl der aus den einfachen Einheitswurzeln \(\omega\), \(\omega^{2}\), \(\omega^{3}\) \(\ldots\) gebildeten complexen Zahlen. Die Nenner, welche in dem ersten Faktor vorkommen, sind aber keine anderen, als Potenzen der Zahl \(2\), deren Höhe hauptsächlich (jedoch nicht allein) von der Anzahl der in \(n\) enthaltenen verschiedenen Primzahlen abhängt.

Da es mir zunächst darauf ankam, zu bestimmen, welche Idealitäten bei der Zerlegung der Zahlen in ihre aus \(n\)ten Einheitswurzeln gebildeten complexen Primfaktoren vorkommen müssen, so habe ich die numerischen Werthe des ersten Faktors der Klassenanzahl, für alle Werthe bis \(n=100\), ausgerechnet; außerdem hat auch der Hr. Dr. \Name{Fuchs} hierselbst diese Rechnung vollständig durchgeführt, und aus der Vergleichung dieser von einander ganz unabhängig gewonnenen Resultate, ist die folgende, von Rechnungsfehlern freie Tafel festgestellt worden, durch welche die früher von mir für den Fall, wo \(n\) eine Primzahl ist, in Liouvilles Journal Bd. 16 pag. \Go{or-f-K39-473}{473} gegebenen Zahlenwerthe des ersten Faktors vervollständigt werden.
\[\begin{array}{ll} P'(2)=1. & P'(13)=1.\\ P'(3)=1. & P'(14)=1.\\ P'(4)=1. & P'(15)=\frac{1}{2}.\\ P'(5)=1. & P'(16)=1.\\ P'(6)=1. & P'(17)=1.\\ P'(7)=1. & P'(18)=1.\\ P'(8)=1. & P'(19)=1.\\ P'(9)=1. & P'(20)=\frac{1}{2}.\\ P'(10)=1. & P'(21)=\frac{1}{2}.\\ P'(11)=1. & P'(22)=1.\\ P'(12)=\frac{1}{2}. & P'(23)=3. \end{array}\]
\NFolio{K59}{1053}\[\begin{array}{ll} P'(24)=\frac{1}{2}. & P'(63)=\frac{1}{2}. 7.\\ P'(25)=1. & P'(64)=17.\\ P'(26)=1. & P'(65)=2^{5}.\\ P'(27)=1. & P'(66)=\frac{1}{2}.\\ P'(28)=\frac{1}{2}. & P'(67)=67. 12739.\\ P'(29)=2^{3}. & P'(68)=2^{3}\Sic{772}.\\ P'(30)=\frac{1}{2}. & P'(69)=\frac{1}{2}. 3. 23.\\ P'(31)=3^{2}. & P'(70)=\frac{1}{2}.\\ P'(32)=1. & P'(71)=7. 7. 79241.\\ P'(33)=\frac{1}{2}. & P'(72)=\frac{1}{2}. 3.\\ P'(34)=1. & P'(73)=89. 134353.\\ P'(35)=\frac{1}{2}. & P'(74)=37.\\ P'(36)=\frac{1}{2}. & P'(75)=\frac{1}{2}. 11.\\ P'(37)=37. & P'(76)=\frac{1}{2}. 19.\\ P\Sic{773}(38)=1. & P'(77)=2^{7}. 5.\\ P'(39)=1. & P'(78)=1.\\ P\Sic{774}(40)=\frac{1}{2}. & P'(79)=5. 53. 377911.\\ P'(41)=11^{2}. & P'(80)=\frac{1}{2}. 5.\\ P'(42)=\frac{1}{2}. & P'(81)=2593.\\ P'(43)=211. & P'(82)=11^{2}.\\ P'(44)=\frac{1}{2}. & P'(83)=3. 279405653.\\ P'(45)=\frac{1}{2}. & P'(84)=\frac{1}{2}.\\ P'(46)=3. & P'(85)=\frac{1}{2}. 5. 17. 73.\\ P'(47)=5. 139. & P'(86)=211.\\ P'(48)=\frac{1}{2}. & P'(87)=2^{8}. 3.\\ P'(49)=43. & P'(88)=\frac{1}{2}. 5. 11.\\ P'(50)=1. & P'(89)=113. 118401449.\\ P'(51)=\frac{1}{2}. 5. & P'(90)=\frac{1}{2}.\\ P'(52)=\frac{1}{2}. 3. & P'(91)=2^{3}. 7. 13. 37.\\ P'(53)=4889. & P'(92)=\frac{1}{2}. 3. 67^{2}\Sic{775}.\\ P'(54)=1. & P'(93)=\frac{1}{2}. 3^{2}. 5. 151.\\ P'(55)=5. & P'(94)=5. 139.\\ P'(56)=1. & P'(95)=2. 13. 19. 109.\\ P'(57)=\frac{1}{2}. 3^{2}. & P'(96)=\frac{1}{2}. 3^{2}.\\ P'(58)=2^{3}. & P'(97)=3457. 118982593.\\ P'(59)=3. 59. 233. & P'(98)=43.\\ P'(60)=\frac{1}{2}. & P'(99)=\frac{1}{2}. 3. 31^{2}.\\ P'(61)=41. 1861. & P'(100)=\frac{1}{2}. 5. 11.\\ P'(62)=3^{2}. & \end{array}\]

\selectlanguage{german}\frenchspacing
\UnitStart{32}{PAPER 32}{32. Klassenanzahl, zusammengesetzte Wurzeln (1864)}
\Source{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1863 (printed 1864), pp.~21--28}
\OurTitle{Über die Klassenanzahl der aus zusammengesetzten Einheitswurzeln gebildeten idealen complexen Zahlen}
\NFolio{K62}{21}\Center{8. Januar. Gesammtsitzung der Akademie.}
Hr. \Name{Kummer} las \Sp{über die Klassenanzahl der aus zusammengesetzten Einheitswurzeln gebildeten idealen complexen Zahlen.}

Die vorliegende Arbeit kann als eine Fortsetzung der in den Abhandlungen der Akademie vom Jahre 1856 niedergelegten Theorie der idealen Primfaktoren der complexen Zahlen, welche aus den Wurzeln der Gleichung \(\omega^{n}=1\) gebildet sind, angesehen werden. Die daselbst gefundenen Resultate über die Natur und die Eigenschaften der idealen Primfaktoren dieser Theorie sind vollkommen hinreichend um die Dirichletschen Methoden zur Bestimmung der Klassenanzahl derselben mit Erfolg anwenden zu können; auch sind die in der Summation gewisser unendlicher Reihen und in der Werthbestimmung eines vielfachen Integrales bestehenden analytischen Schwierigkeiten nicht größer, als in dem besonderen Falle, wo \(n\) eine einfache Primzahl ist, welchen Fall ich ausführlich in Liouville's Journal Bd. XVI behandelt habe. Es tritt aber hier eine besondere Schwierigkeit anderer Art ein, nämlich die Complication, welche die Betrachtung zusammengesetzter Zahlen gewöhnlich mit sich führt, und welche bei der Bestimmung dieser Klassenanzahl auch aus dem Endresultate nicht leicht zu entfernen ist. Wenn nämlich \(n\) eine zusammengesetzte Zahl ist, so enthält die Klassenanzahl der aus \(n\)ten Einheitswurzeln gebildeten idealen complexen Zahlen eigentlich so viele verschiedenartige Bestandtheile \NFolio{K62}{22}in sich, als die Zahl \(n\) verschiedene Divisoren hat, mit Ausschluß des Divisors Eins. So z. B. wenn \(n=pp_1\) das Produkt zweier verschiedenen ungraden Primzahlen \(p\) und \(p_1\) ist, hat die Klassenanzahl drei verschiedene Bestandtheile, deren erster und zweiter für sich die Klassenanzahlen der aus \(p\)ten und der aus \(p_1\)ten Einheitswurzeln gebildeten complexen Zahlen sind, der dritte aber gewissermaßen als ein \Sp{primitiver} Faktor für die \(pp_1\)ten Einheitswurzeln anzusehen ist. Alle diese verschiedenartigen Bestandtheile lassen sich aber unter eine gemeinsame Form vereinigen, und zwar in der Art, daß sie aus dieser allgemeinen Form mit Leichtigkeit als individuell verschiedene Bestandtheile dargestellt werden können.

In dem Falle, daß \(n\) eine grade, und zwar durch \(4\) theilbare Zahl ist, ist der Ausdruck der Klassenanzahl etwas verschieden von dem für ungrade Werthe des \(n\) geltenden, weshalb es zweckmäßig ist ihn für diese beiden Fälle besonders aufzustellen. Der Fall aber, wo \(n\) eine grade, nicht durch \(4\) theilbare Zahl ist, kann ganz unberücksichtigt gelassen werden, weil in diesem Falle die \(n\)ten Wurzeln der Einheit von den \(\frac{n}{2}\)ten Einheitswurzeln nur in den Vorzeichen verschieden sind, also die aus \(n\)ten Einheitswurzeln gebildeten complexen Zahlen keine anderen, als die aus \(\frac{n}{2}\)ten Einheitswurzeln gebildeten, und demnach die Klassenanzahlen beider dieselben.

Es sei nun erstens \(n\) eine ungrade Zahl
\[n=p^{\pi}.p_1^{\pi_1}.p_2^{\pi_2}\ldots\]
wo \(p\), \(p_1\), \(p_2\) \(\ldots\) verschiedene ungrade Primzahlen sind und \(\pi\), \(\pi_1\), \(\pi_2\) \(\ldots\) beliebige nicht negative ganze Zahlen. Seien \(\operatorname{Ind}\), \(\operatorname{Ind}_1\), \(\operatorname{Ind}_2\), \(\ldots\) die Indices für die Moduln \(p^{\pi}\), \(p_1^{\pi_1}\), \(p_2^{\pi_2}\), \(\ldots\) und für irgend welche primitive Wurzeln dieser Primzahlpotenzen; seien \(\xi\), \(\xi_1\), \(\xi_2\) \(\ldots\) primitive Wurzeln der Gleichungen
\[\xi^{p^{\pi-1}(p-1)}=1, \quad \xi_1^{p_1^{\pi_1-1}(p_1-1)}=1, \quad \xi_2^{p_2^{\pi_2-1}(p_2-1)}=1, \ldots\]
\(\omega\) eine primitive Wurzel der Gleichung \(\omega^{n}=1\) und \(e(\omega^{k})\) die sogenannte Kreistheilungseinheit
\[e(\omega^{k})=\sqrt{(1-\omega^{k})(1-\omega^{-k})}.\] \NFolio{K62}{23}Es bezeichne ferner \(K(c, c_1, c_2\ldots)\) folgende Summe
\[K(c, c_1, c_2, \ldots)=\sum\nolimits_{k} \xi^{c \operatorname{Ind} k} \xi_1^{c_1 \operatorname{Ind}_1 k} \xi_2^{c_2 \operatorname{Ind}_2 k}\ldots k,\]
in welcher das Summenzeichen sich auf alle diejenigen ganzzahligen Werthe des \(k=1, 2, \ldots n-1\) bezieht, für welche die in der Summe wirklich vorkommenden Indices nicht absurd werden, so daß in dem Falle, wo keine der Zahlen \(c\), \(c_1\), \(c_2\) \(\ldots\) gleich Null ist, also alle Indices in der Formel wirklich vorkommen, \(k\) nur alle diejenigen Werthe erhalten muß, welche kleiner als \(n\) sind und relative Primzahlen zu \(n\), daß aber, wenn z. B. \(c\) gleich Null ist, und darum der Index \(\operatorname{Ind}\), welcher sich auf den Modul \(p^{\pi}\) bezieht, in der Formel nicht wirklich vorkommt, für \(k\) auch die durch \(p\) theilbaren Werthe zugelassen sind; ebenso wenn \(c_1=0\) ist, daß die durch \(p_1\) theilbaren Werthe des \(k\) zugelassen sind u. s. w. In ähnlicher Weise bezeichne \(L(c, c_1, c_2\ldots)\) die Summe:
\[L(c, c_1, c_2\ldots)=\sum\nolimits_{k} \xi^{c \operatorname{Ind} k} \xi_1^{c_1 \operatorname{Ind}_1 k} \xi_2^{c_2 \operatorname{Ind}_2 k}\ldots l e(\omega^{k})\]
in welcher \(l e(\omega^{k})\) der natürliche Logarithmus der Kreistheilungseinheit ist, und wo das Summenzeichen auf alle diejenigen Werthe des \(k\) zwischen \(0\) und \(\frac{n}{2}\) sich bezieht, für welche die in der Formel wirklich vorkommenden Indices nicht absurd werden.

Es sei ferner \(P\) das Produkt aller derjenigen \(\frac{1}{2}\varphi(n)\) Summen \(K(c,\penalty300  c_1,\penalty300  c_2,\penalty300  \ldots)\), [\(\varphi(n)\) Anzahl der Zahlen, welche kleiner als \(n\) und relative Primzahlen zu \(n\) sind] welche man erhält, indem man den Zahlen \(c\), \(c_1\), \(c_2\) \(\ldots\) alle diejenigen der Werthe \(c=0, 1, \ldots \varphi(p^{\pi})-1\), \(c_1=0, 1, \ldots \varphi(p_1^{\pi_1})-1\), \(c_2=0, 1, \ldots \varphi(p_2^{\pi_2})-1\) \(\ldots\) giebt, welche der Bedingung genügen, daß \(c+c_1+c_2+\ldots\) eine ungrade Zahl ist. In ähnlicher Weise sei \(\Theta\) das Produkt aller derjenigen \(\frac{1}{2}\varphi(n)-1\) Summen \(L(c,\penalty300  c_1,\penalty300  c_2,\penalty300  \ldots)\), welche man erhält indem man den Zahlen \(c\), \(c_1\), \(c_2\) \(\ldots\) von den angegebenen Werthen alle diejenigen giebt, welche der Bedingung genügen, daß \(c+c_1+c_2+\ldots\) eine grade Zahl ist, mit Ausschluß der einen Werthverbindung \(c=0\), \(c_1=0\), \(c_2=0\), \(\ldots\)

\NFolio{K62}{24}Endlich sei \(\Delta\) die Determinante der natürlichen Logarithmen der \(\frac{1}{2}\varphi(n)-1\) Fundamentaleinheiten und der zu denselben conjugirten, so wird die gesuchte Klassenanzahl \(H\) durch folgenden Ausdruck dargestellt:
\[H=\frac{P}{(2n)^{\frac{1}{2}\varphi(n)-1}}\cdot \frac{\Theta}{\Delta}.\]

Es sei zweitens \(n\) eine grade, den Faktor \(2\) mindestens zweimal enthaltende Zahl, also
\[n=2^{\mu}.p^{\pi}.p_1^{\pi_1}\ldots\]
wo \(\mu\geqq 2\) ist. Werden für diesen Fall die bereits festgesetzten Bezeichnungen der auf die Moduln \(p^{\pi}\), \(p_1^{\pi_1}\), \(\ldots\) bezüglichen Indices und der Wurzeln \(\xi\), \(\xi_1\), \(\ldots\) beibehalten, und wird außerdem in Beziehung auf den Modul \(2^{\mu}\) ein Index \(\operatorname{ind}\) durch die Congruenz
\[5^{\operatorname{ind} k}\equiv \pm k, \mo{2^{\mu}}\]
definirt, und \(\eta\) als eine primitive Wurzel der Gleichung
\[\eta^{2^{\mu-2}}=1,\]
so sind hier für die im vorigen Falle mit \(K\) und \(L\) bezeichneten beiden Summen die folgenden zu nehmen:
\[\begin{aligned} K(a, b, c, c_1\ldots)&=\sum\nolimits_{k} (-1)^{\frac{a(k-1)}{2}} \eta^{b \operatorname{ind} k} \xi^{c \operatorname{Ind} k} \xi_1^{c_1 \operatorname{Ind}_1 k}\ldots k\\ L(a, b, c, c_1\ldots)&=\sum\nolimits_{k} (-1)^{\frac{a(k-1)}{2}} \eta^{b \operatorname{ind} k} \xi^{c \operatorname{Ind} k} \xi_1^{c_1 \operatorname{Ind}_1 k}\ldots l e(\omega^{k}) \end{aligned}\]
in denen ebenso dem \(k\) alle diejenigen Werthe zwischen \(0\) und \(n\) in der ersteren aber nur zwischen \(0\) und \(\frac{n}{2}\) in der letzteren zu geben sind, für welche die in den Summen wirklich vorkommenden Indices nicht absurd werden, und für welche \(\frac{a(k-1)}{2}\) eine ganze Zahl ist, also im allgemeinen nur diejenigen Werthe des \(k\), welche relative Primzahlen zu \(n\) sind, aber in den besondern Fällen, wo zugleich \(a=0\) und \(b=0\), auch die durch \(2\) theilbaren, wenn \(c=0\) auch die durch \(p\) theilbaren u. s. w. hinzuzunehmen \NFolio{K62}{25}sind. Ferner ist für das oben mit \(P\) bezeichnete Produkt das Produkt aller derjenigen \(\frac{1}{2}\varphi(n)\) Summen \(K(a,\penalty300  b,\penalty300  c,\penalty300  c_1,\penalty300  \ldots)\) zu nehmen, welche man erhält, indem man den Zahlen \(a\), \(b\), \(c\), \(c_1\) \(\ldots\) alle diejenigen der Werthe \(a=0, 1\), \(b=0, 1, \ldots 2^{\mu-2}-1\), \(c=0, 1, \ldots \varphi(p^{\pi})-1\), \(c_1=0, 1, \ldots \varphi(p_1^{\pi_1})-1\) u. s. w. giebt, welche der Bedingung genügen, daß \(a+c+c_1+\ldots\) eine ungrade Zahl ist. Ebenso ist für \(\Theta\) das Produkt aller derjenigen \(\frac{1}{2}\varphi(n)-1\) Summen \(L(a,\penalty300  b,\penalty300  c,\penalty300  c_1,\penalty300  \ldots)\) zu nehmen, welche man erhält, indem man den Zahlen \(a\), \(b\), \(c\), \(c_1\), \(\ldots\) von den angegebenen Werthen alle diejenigen giebt, für welche \(a+c+c_1+\ldots\) eine grade Zahl ist, mit Auschluß\Sic{776} der einen Werthverbindung \(a=0\), \(b=0\), \(c=0\), \(c_1=0\), \(\ldots\) Die Klassenanzahl \(H\), für grade, durch \(4\) theilbare Werthe des \(n\), hat alsdann folgenden Ausdruck:
\[H=\frac{P}{2.(2n)^{\frac{1}{2}\varphi(n)-1}}\cdot \frac{\Theta}{\Delta}.\]

Diese Ausdrucke\Sic{777} der Klassenanzahl haben ganz dieselbe Form, als der früher für den besonderen Fall, wo \(n\) eine Primzahl ist von mir gegebene; sie enthalten ebenso zwei getrennte Faktoren, den ersten, welcher als Norm einer complexen Zahl aufgefaßt werden kann und den zweiten, welcher aus den Logarithmen der Kreistheilungseinheiten und der Fundamentaleinheiten gebildet ist. Für den ersten dieser beiden Faktoren habe ich die von Hrn. Dr. \Name{Fuchs} und mir berechneten Zahlenwerthe, für alle Zahlen \(n\) im ersten Hundert, der Akademie bereits im December 1861 mitgetheilt\Fn{Ich bemerke hierbei, daß Hr. Prof. \Name{Reuschle}, welcher diese Tafel der Werthe des ersten Faktors der Klassenanzahl selbständig auch über \(n=100\) hinaus ausgerechnet hat, mir ein kleines Versehen angezeigt hat, welches in derselben vorkommt, nämlich daß \(P'(92)=\frac{1}{2}. 3. 67\) ist, nicht \(\frac{1}{2}. 3. 67^{2}\) wie jene Tafel irrthümlich angiebt, da der Faktor \(67\) nicht zweimal, sondern nur einmal in \(P'(92)\) enthalten ist.}; auch habe ich daselbst bemerkt, daß der zweite Faktor für sich selbst genommen die Klassenanzahl der aus den zweigliedrigen Perioden \(\omega+\omega^{-1}\), \(\omega^{2}+\omega^{-2}\), \(\ldots\) gebildeten complexen Zahlen ist, und darum nothwendig eine ganze Zahl, während der erste Faktor im allgemeinen \NFolio{K62}{26}eine gebrochene Zahl ist, welche jedoch im Nenner nur eine Potenz von \(2\) enthalten kann. Zur numerischen Berechnung eignen sich aber die hier gegebenen Ausdrücke weniger, als diejenigen, welche man aus denselben erhält, indem man die verschiedenartigen Bestandtheile von einander trennt, die sie in einer gemeinsamen Form enthalten, wodurch man zugleich den Vortheil erhält, daß die überflüssigen gemeinsamen Faktoren des Zählers und Nenners entfernt werden.

Bezeichnet man den ersten Faktor der Klassenanzahl mit \(P'(n)\), so sind \(P'(2^{\mu})\), \(P'(p^{\pi})\) und überhaupt die Zahlenwerthe des ersten Faktors in allen Fällen wo \(n\) eine einfache Primzahl oder eine Potenz einer solchen ist, stets ganze Zahlen. Wenn nun \(n\) nur zwei verschiedene ungrade Primzahlen enthält, also \(n=p^{\pi} p_1^{\pi_1}\) ist, so läßt sich dieser erste Faktor in folgende Form setzen:
\[P'(p^{\pi} p_1^{\pi_1})=\frac{1}{2} P'(p^{\pi}) P'(p_1^{\pi_1}) Q(p^{\pi} p_1^{\pi_1})\]
in welcher
\[Q(p^{\pi} p_1^{\pi_1})=\prod\nolimits_{c} \prod\nolimits_{c_1} \sum\nolimits_{h} \sum\nolimits_{h_1} \xi^{c \operatorname{Ind} h} \xi_1^{c_1 \operatorname{Ind}_1 h_1}\]
ist, wo die beiden Produktzeichen sich auf alle diejenigen Werthe des \(c=1, 2, \ldots \varphi(p^{\pi})-1\), \(c_1=1, 2, \ldots \varphi(p_1^{\pi_1})-1\) beziehen, für welche \(c+c_1\) ungrade ist, die beiden Summenzeichen aber auf alle diejenigen Werthe des \(h\) und \(h_1\), welche beziehungsweise kleiner als \(p^{\pi}\) und relative Primzahlen zu \(p^{\pi}\), und kleiner als \(p_1^{\pi_1}\) uud\Sic{778} relative Primzahlen zu \(p_1^{\pi_1}\) sind, und zugleich der Bedingung genügen, daß
\[\frac{h}{p^{\pi}}+\frac{h_1}{p_1^{\pi_1}}<1\]
ist.

Wenn \(n=p^{\pi} p_1^{\pi_1} p_2^{\pi_2}\) drei verschiedene ungrade Primfaktoren enthält, so findet man in ähnlicher Weise:
\[\begin{aligned} P'(p^{\pi} p_1^{\pi_1} p_2^{\pi_2})&=\frac{1}{2^{2}} P'(p^{\pi}) P'(p_1^{\pi_1}) P'(p_2^{\pi_2}) Q(p^{\pi} p_1^{\pi_1}).\\ &\quad Q(p^{\pi} p_2^{\pi_2}) Q(p_1^{\pi_1} p_2^{\pi_2}) R(p^{\pi} p_1^{\pi_1} p_2^{\pi_2}), \end{aligned}\] \NFolio{K62}{27}wo \(Q(p^{\pi} p_1^{\pi_1})\), \(Q(p^{\pi} p_2^{\pi_2})\), \(Q(p_1^{\pi_1} p_2^{\pi_2})\) die im vorigen Falle definirten Größen sind, aber
\[\begin{aligned} &R(p^{\pi} p_1^{\pi_1} p_2^{\pi_2})\\ &\quad =\prod\nolimits_{c} \prod\nolimits_{c_1} \prod\nolimits_{c_2} \sum\nolimits_{h} \sum\nolimits_{h_1} \sum\nolimits_{h_2} \xi^{c \operatorname{Ind} h} \xi_1^{c_1 \operatorname{Ind}_1 h_1} \xi_2^{c_2 \operatorname{Ind}_2 h_2}, \end{aligned}\]
in welchem Ausdrucke die drei Produktenzeichen sich auf alle Werthe des \(c=1, 2, \ldots \varphi(p^{\pi})-1\), \(c_1=1, 2, \ldots \varphi(p_1^{\pi_1})-1\), \(c_2=1, 2, \ldots \varphi(p_2^{\pi_2})-1\) beziehen, welche der Bedingung genügen, daß \(c+c_1+c_2\) eine ungrade Zahl ist, die drei Summenzeichen aber auf alle diejenigen Werthe des \(h\), \(h_1\) und \(h_2\), welche beziehungsweise kleiner als \(p^{\pi}\) und relative Primzahlen zu \(p^{\pi}\), kleiner als \(p_1^{\pi_1}\) und relative Primzahlen zu \(p_1^{\pi_1}\) und kleiner als \(p_2^{\pi_2}\) und relative Primzahlen zu \(p_2^{\pi_2}\) sind, und welche der Bedingung genügen, daß
\[\frac{h}{p^{\pi}}+\frac{h_1}{p_1^{\pi_1}}+\frac{h_2}{p_2^{\pi_2}}<1\]
ist.

Die entsprechenden Ausdrücke des ersten Faktors der Klassenanzahl für den Fall, daß \(n\) eine durch \(4\) theilbare Zahl ist, sind:
\[\begin{gathered} P'(2^{\mu} p^{\pi})=\frac{1}{2} P'(2^{\mu}) P'(p^{\pi}) Q(2^{\mu} p^{\pi}),\\ Q(2^{\mu} p^{\pi})=\prod\nolimits_{a} \prod\nolimits_{b} \prod\nolimits_{c} \sum\nolimits_{k} \sum\nolimits_{h} (-1)^{\frac{a(k-1)}{2}} \eta^{b \operatorname{Ind} k}\Sic{779} \xi^{c \operatorname{Ind} h}, \end{gathered}\]
wo die drei Produktzeichen auf alle diejenigen Werthe von \(a=0, 1\), \(b=0, 1, \ldots 2^{\mu-2}-1\), \(c=1, 2 \ldots \varphi(p^{\pi})-1\) sich beziehen, für welche \(a+c\) ungrade ist, und nicht \(a\) und \(b\) beide zugleich gleich Null sind, die Summenzeichen aber auf alle Werthe des \(k=1,\penalty300  3,\penalty300  5,\penalty300  \ldots 2^{\mu}-1\) und \(h=1, 2, \ldots \varphi(p^{\pi})\Sic{780}-1\), mit Ausschluß der durch \(p\) theilbaren, welche der Bedingung genügen, daß
\[\frac{k}{2^{\mu}}+\frac{h}{p^{\pi}}<1\]
ist. Ferner.
\NFolio{K62}{28}\[\begin{aligned} P'(2^{\mu} p^{\pi} p_1^{\pi_1})&=\frac{1}{2^{2}} P'(2^{\mu}) P'(p^{\pi}) P'(p_1^{\pi_1}). Q(2^{\mu} p^{\pi})\\ &\quad Q(2^{\mu} p_1^{\pi_1}) Q(p^{\pi} p_1^{\pi_1}) R(2^{\mu} p^{\pi} p_1^{\pi_1})\\ R(2^{\mu} p^{\pi} p_1^{\pi_1})&\\ &=\prod\nolimits_{a} \prod\nolimits_{b} \prod\nolimits_{c} \prod\nolimits_{c_1} \sum\nolimits_{k} \sum\nolimits_{h} \sum\nolimits_{h_1} (-1)^{\frac{a(k-1)}{2}} \eta^{b \operatorname{ind} k} \xi^{c \operatorname{Ind} h} \xi_1^{c_1 \operatorname{Ind}_1 h_1}, \end{aligned}\]
wo die vier Produktzeichen auf alle diejenigen Werthe des \(a=0, 1\), \(b=0, 1, \ldots 2^{\mu-2}-1\), \(c=1, 2, \ldots \varphi(p^{\pi})-1\), \(c_1=1, 2, \ldots \varphi(p_1^{\pi_1})-1\) sich beziehen, für welche \(a+c+c_1\) ungrade ist und nicht zugleich \(a=0\) und \(b=0\), die Summenzeichen aber auf die Werthe des \(k\), \(h\) und \(h_1\) welche beziehungsweise kleiner als \(2^{\mu}\) und nicht durch \(2\) theilbar, kleiner als \(p^{\pi}\) und nicht durch \(p\) theilbar, kleiner als \(p_1^{\pi_1}\) und nicht durch \(p_1\) theilbar sind, und der Bedingung
\[\frac{k}{2^{\mu}}+\frac{h}{p^{\pi}}+\frac{h_1}{p_1^{\pi_1}}<1\]
genügen.

Ebenso lassen sich auch die entsprechenden Verwandlungen des ersten Faktors der Klassenanzahl allgemein ausführen, wenn \(n\) nicht nur zwei oder drei, sondern eine beliebige Anzahl \(r\) verschiedener Primzahlen enthält; derselbe zerfällt alsdann in ein Produkt von \(2^{r}-1\) besonderen Faktoren, welche für sich ganzzahlig sind und die Potenz von \(2\), welche als Nenner bleibt, ist \(2^{r-1}\). Der erste Faktor der Klassenanzahl enthält also den Faktor Zwei als Nenner höchstens \(r-1\) mal.

\selectlanguage{german}\frenchspacing
\UnitStart{33}{PAPER 33}{33. Einfachste Darstellung (1871)}
\Source{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1870 (printed 1871), pp.~409--420}
\OurTitle{Über die einfachste Darstellung der aus Einheitswurzeln gebildeten complexen Zahlen, welche durch Multiplikation mit Einheiten bewirkt werden kann}
\NFolio{K78}{409}\Center{16. Juni. Gesammtsitzung der Akademie.}
Hr. \Name{Kummer} las \Sp{über die einfachste Darstellung der aus Einheitswurzeln gebildeten complexen Zahlen, welche durch Multiplikation mit Einheiten bewirkt werden kann.}

Unter den complexen Primfaktoren, welche Hr. \Name{Reuschle} ausgerechnet und der Akademie übergeben hat, befindet sich ein idealer Primfaktor, dessen neunte Potenz wirklich ist und zwar ist dies ein idealer Primfaktor der Zahl \(2\), für die aus \(31\)ten Einheitswurzeln gebildeten complexen Zahlen. Die neunte Potenz dieses idealen Primfaktors der Zahl \(2\) stellt sich, weil \(2^{5}\equiv 1 \mo{31}\) ist, als wirklich\Sic{781} complexe Zahl dar, welche nur die fünfgliedrigen Perioden der \(31\)ten Wurzeln der Einheit enthält. Bezeichnet man die \(31\)te Wurzel der Einheit mit \(\alpha\) und nimmt die sechs fünfgliedrigen Perioden:
\NFolio{K78}{410}\[\begin{aligned} \eta&=\alpha+\alpha^{16}+\alpha^{8}+\alpha^{4}+\alpha^{2}\\ \eta_1&=\alpha^{3}+a^{17}\Sic{782}+\alpha^{24}+\alpha^{12}+\alpha^{6}\\ \eta_2&=\alpha^{9}+\alpha^{20}+\alpha^{10}+\alpha^{5}+\alpha^{18}\\ \eta_3&=\alpha^{27}+\alpha^{29}+\alpha^{30}+\alpha^{15}+\alpha^{23}\\ \eta_4&=\alpha^{19}+\alpha^{25}+\alpha^{28}+\alpha^{14}+\alpha^{7}\\ \eta_5&=\alpha^{26}+\alpha^{13}+\alpha^{22}+\alpha^{11}+\alpha^{21} \end{aligned}\]
so läßt sich die von Hrn. \Name{Reuschle} gefundene neunte Potenz des idealen Primfaktors der \(2\) in der einfachsten Form darstellen als:
\[f(\eta)^{9}=3+\eta_2+\eta_3+\eta_5, \tag{1.}\]
welche complexe Zahl wirklich die Bedingung erfüllt, daß ihre Norm gleich \(2^{9}=512\) ist und daß sie nur \Sp{einen} der sechs conjugirten idealen Primfaktoren neunmal enthält. Ich bemerke noch, daß dieselbe neunte Potenz der idealen Zahl in gebrochener Form sich auch so darstellen läßt:
\[f(\eta)^{9}=\frac{(1-\eta_4)^{2}}{1+\eta_4}. \tag{2.}\]

Da dieser eine gefundene ideale Primfaktor zur Auffindung aller derjenigen aus \(31\)ten Einheitswurzeln gebildeten idealen Primfaktoren, deren neunte Potenzen wirklich werden, den Weg eröffnet, so habe ich versucht mit Hülfe desselben auch einen von denjenigen idealen Primfaktoren auszurechnen, welche nicht aus Perioden, sondern aus den \(31\)ten Einheitswurzeln selbst gebildet sind, welche also \(30\) conjugirte ideale Primfaktoren haben. Nach den aus dem Canon arithmeticus zu entnehmenden \(30\) Congruenzwurzeln, welche für \(p=311\) den Einheitswurzeln entsprechen, findet man sogleich, daß die complexe Zahl
\[1+\alpha^{6}-\alpha^{16}\]
einen idealen Primfaktor der Zahl \(311\) enthält. Bildet man nun die Norm, so findet man
\[N(1+\alpha^{6}-\alpha^{16})=2^{5}. 311, \tag{3.}\]
woraus folgt, daß diese complexe Zahl außer dem \Sp{einen} idealen Primfaktor von \(311\) nur noch \Sp{einen} idealen Primfaktor von \(2\) \NFolio{K78}{411}enthält, und zwar, wie die für diesen vorhandenen Congruenzbedingungen zeigen, denselben, dessen neunte Potenz oben dargestellt ist. Bezeichnet man nun den idealen Primfaktor von \(311\) mit \(\varphi(\alpha)\), so hat man
\[\EqKey{or-eq-1640-4}\varphi(\alpha)^{9}=\frac{(1+\alpha^{6}-\alpha^{16})^{9}}{3+\eta_2+\eta_3+\eta_5}. \tag{4.}\]

Hiermit ist die neunte Potenz des gesuchten idealen Primfaktors als wirkliche complexe Zahl dargestellt, aber noch in gebrochener Form; um dieselbe als ganze complexe Zahl darzustellen, muß man Zähler und Nenner mit der complexen Zahl \(\psi(\eta)\) multipliciren, welche das Produkt der fünf zu \(3+\eta_2+\eta_3+\eta_5\) conjugirten complexen Zahlen ist und daher die Eigenschaft hat, daß
\[\psi(\eta)(3+\eta_2+\eta_3+\eta_5)=2^{9}\]
ist und ausgerechnet folgenden Werth ergiebt:
\[\psi(\eta)=101+51\eta-31\eta_1-6\eta_2-58\eta_3+35\eta_4. \tag{5.}\]
Hiernach erhält man
\[\varphi(\alpha)^{9}=\frac{(1+\alpha^{6}-\alpha^{16})^{9}\psi(\eta)}{2^{9}}. \tag{6.}\]
Nach Ausführung der Potenzerhebung und Multiplikation im Zähler hebt sich der Nenner \(2^{9}\) von selbst hinweg und man erhält folgendes Resultat:
\[\EqKey{or-eq-1641-7}\begin{aligned} \varphi(\alpha)^{9}=&-254+26\alpha+792\alpha^{2}+135\alpha^{3}-414\alpha^{4}-354\alpha^{5}\\ &-695\alpha^{6}+44\alpha^{7}+629\alpha^{8}+10\alpha^{9}-108\alpha^{10}-458\alpha^{11}\\ &-831\alpha^{12}+197\alpha^{13}+480\alpha^{14}+185\alpha^{15}+285\alpha^{16}\\ &-515\alpha^{17}-634\alpha^{18}+316\alpha^{19}+330\alpha^{20}+541\alpha^{21}\\ &+502\alpha^{22}-521\alpha^{23}-383\alpha^{24}+172\alpha^{25}+150\alpha^{26}\\ &+801\alpha^{27}+403\alpha^{28}-517\alpha^{29}-295\alpha^{30}. \end{aligned} \tag{7.}\]

Die Prüfung der Richtigkeit der numerischen Rechnung ergiebt sich zum Theil schon daraus, daß der Nenner \(2^{9}\) sich wirklich hinweghebt, ich habe aber außerdem auch in allen einzelnen Stadien dieser und auch der folgenden Rechnung die Congruenzen \NFolio{K78}{412}für den Modul \(31\) angewendet, welche alle Gleichungen erfüllen müssen, wenn \(\alpha=1\) gesetzt wird. Endlich habe ich das gefundene Resultat auch dadurch geprüft, daß \(\varphi(\alpha)^{9}\equiv 0, \mo{311}\) sein muß, wenn für die Einheitswurzeln die entsprechenden Congruenzwurzeln gesetzt werden. Die wirkliche Berechnung der Norm des gefundenen Ausdrucks von \(\varphi(\alpha)^{9}\) würde eine unverhältnißmäßig große Arbeit erfordern.

Da eine jede complexe Zahl, insofern sie nur durch die in ihr enthaltenen (idealen) Primfaktoren bestimmt ist, mit Einheiten ganz beliebig behaftet sein, und so in unendlich vielen verschiedenen Gestalten dargestellt werden kann, unter denen diejenigen, welche möglichst kleine Zahlen als Coëfficienten enthalten, offenbar den Vorzug verdienen, so habe ich durch Multiplication mit passend gewählten Einheiten die gefundene complexe Zahl zu vereinfachen gesucht und bin so bis zu folgender einfacheren Darstellung gelangt:
\[\EqKey{or-eq-1643-8}\begin{aligned} \varphi(\alpha)^{9}=&-5-2\alpha+5\alpha^{2}+8\alpha^{3}+7\alpha^{4}-4\alpha^{5}+4\alpha^{6}+\alpha^{7}\\ &+5\alpha^{9}+5\alpha^{10}-6\alpha^{11}-2\alpha^{12}+\alpha^{13}-2\alpha^{14}-\alpha^{15}\\ &+4\alpha^{16}\Sic{783}-\alpha^{18}-2\alpha^{19}+2\Sic{784}\alpha^{20}-4\alpha^{21}-10\alpha^{22}+2\alpha^{23}\\ &-2\alpha^{24}-5\alpha^{25}+3\alpha^{26}+7\alpha^{27}-2\alpha^{28}-2\alpha^{29}-2\alpha^{30}. \end{aligned} \tag{8.}\]

Da auf dem bis dahin von mir eingeschlagenen Wege der nach einem bestimmten Principe angestellten Versuche eine weitere Vereinfachung sich nicht erreichen ließ, und da ich dessenungeachtet die Überzeugung hatte, daß dies noch nicht die einfachste Form dieser complexen Zahl sei, so suchte ich eine Methode, durch welche man in den Stand gesetzt würde in directer Weise die einfachste Form einer jeden gegebenen complexen Zahl zu finden. Diese Methode will ich hier auseinandersetzen.

Wenn wir in dem Vorhergehenden diejenige complexe Zahl als die einfachere angesehen haben, deren Coëfficienten kleinere Zahlen sind, so ist diese Bestimmung insofern ungenau, als von zwei gegebenen Complexen von je \(n\) Zahlen sich nicht immer mit Bestimmtheit angeben läßt, welcher von ihnen die größeren oder die kleineren Zahlen enthält; es ist darum zunächst genau zu definiren, welche Form der complexen Zahl als die einfachere oder einfachste anzusehen ist. Diese Bestimmung ist an die wesentlicheren Eigenschaften der complexen Zahl anzuknüpfen.

\NFolio{K78}{413}Es sei \(\lambda\) eine Primzahl, \(\alpha^{\lambda}=1\), und \(f(\alpha)\) eine aus \(\lambda\)ten Wurzeln der Einheit gebildete complexe Zahl, so ist das Produkt \(f(\alpha) f(\alpha^{-1})\), sowie auch alle seine conjugirten, stets real und positiv. Setzt man nun der Kürze halber \(\frac{\lambda-1}{2}=\mu\) und bezeichnet mit \(\gamma\) eine primitive Wurzel der Primzahl \(\lambda\), so ist die Summe dieser \(\mu\) conjugirten complexen Zahlen
\[M=f(\alpha) f(\alpha^{-1})+f(\alpha^{\gamma}) f(\alpha^{-\gamma})+\cdots+f(\alpha^{\gamma^{\mu-1}}) f(\alpha^{-\gamma^{\mu-1}}) \tag{9.}\]
als symmetrische Funktion aller Wurzeln \(\alpha\), \(\alpha^{2}\), \(\ldots\) \(\alpha^{\lambda-1}\) eine nichtcomplexe ganze Zahl. Diese Summe \(M\) nimmt andere und andere Werthe an, wenn \(f(\alpha)\) mit anderen und anderen Einheiten multiplicirt wird, das Produkt dieser \(\mu\) conjugirten complexen Zahlen, welches gleich der Norm \(N f(\alpha)\) ist, ist aber von den Einheiten, mit welchen \(f(\alpha)\) multiplicirt werden kann, ganz unabhängig. Da das Produkt dieser \(\mu\) stets positiven Größen unverändert bleibt, so wird nach einem bekannnten\Sic{785} Satze ihre Summe \(M\) den kleinsten Werth erhalten, wenn die einzelnen Theile derselben möglichst nahe einander gleich werden und umgekehrt, wenn \(M\) den möglichst kleinsten Werth erhält, werden die conjugirten complexen Zahlen, aus welchen diese Summe zusammengesetzt ist, möglichst nahe einander gleich werden. Da die möglichst nahe Gleichheit der Werthe dieser conjugirten complexen Zahlen, die wesentlichste Bedingung der Einfachheit der complexen Zahl \(f(\alpha)\) ausmacht, so definire ich:

Unter allen complexen Zahlen \(f(\alpha)\), welche nur durch hinzugefügte Einheiten sich unterscheiden, soll diejenige als die einfachste betrachtet werden, für welche die Summe \(M\) der mit \(f(\alpha) f(\alpha^{-1})\) conjugirten \(\mu\) complexen Zahlen den kleinsten Werth erhält.

Nimmt man
\[f(\alpha)=a+a_1\alpha+a_2\alpha^{2}+\cdots+a_{\lambda-1}\alpha^{\lambda-1},\]
so erhält man für die Summe \(M\) folgenden Ausdruck
\[2M=\lambda(a^{2}+a_1^{2}+a_2^{2}+\cdots+a_{\lambda-1}^{2})^{2}\Sic{786}-(a+a_1+a_2+\cdots+a_{\lambda-1})^{2} \tag{10.}\]
m. vergl. meine Abhandlung in \Name{Lionvilles\Sic{787}} Journal Bd. XVI p 442, welcher auch so dargestellt werden kann:
\NFolio{K78}{414}\[\begin{aligned} 2M = (a-a_1)^2+(a-a_2)^2+(a-a_3)^2+\cdots+(a-a_{\lambda-1})^2 & \\ +(a_1-a_2)^2+(a_1-a_3)^2+\cdots+(a_1-a_{\lambda-1})^2 & \\ +(a_2-a_3)^2+\cdots+(a_2-a_{\lambda-1})^2 & \\ \vdots\qquad & \\ +(a_{\lambda-2}-a_{\lambda-1})^2. & \end{aligned}\tag{11.}\]
Man hat daher mit der obigen Definition vollkommen übereinstimmend auch die folgende:

Unter allen complexen Zahlen, welche nur durch hinzugefügte Einheiten sich unterscheiden, soll diejenige als die einfachste betrachtet werden, für welche die Summe der Quadrate der Unterschiede je zweier ihrer \(\lambda\) Coëfficienten den kleinsten Werth hat.

Die Aufgabe für eine gegebene complexe Zahl \(f(\alpha)\) die einfachste Form zu finden, d. h. eine Einheit \(E(\alpha)\) von der Art zu finden, daß für \(E(\alpha)f(\alpha)\) die Summe der Quadrate der Differenzen je zweier Coëfficienten den kleinsten Werth erhalte, wird nun durch folgende direkte Methode gelöst:

Es sei \(e_1\), \(e_2\), \(e_3\), \(\ldots\) \(e_{\mu-1}\) ein System von Fundamentaleinheiten, so daß jede beliebige Einheit sich in der Form
\[\pm \alpha^{k} e_1^{x_1} e_2^{x_2} e_3^{x_3} \ldots e_{\mu-1}^{x_{\mu-1}}\]
darstellen läßt, so handelt es sich darum die Exponenten \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu-1}\) so zu bestimmen, daß
\[e_1^{x_1} e_2^{x_2} \ldots e_{\mu-1}^{x_{\mu-1}} f(\alpha) = f'(\alpha)\tag{12.}\]
die einfachste Form erhalte. Es wird nun, weil die Einheiten unverändert bleiben, wenn \(\alpha\) in \(\alpha^{-1}\) verwandelt wird
\[e^{2x_1} e^{2x_2}\Sic{788} \ldots e_{\mu-1}^{2x_{\mu-1}} f(\alpha)f(\alpha^{-1}) = f'(\alpha)f'(\alpha^{-1})\]
und wenn die Logarithmen genommen werden:
\[\EqKey{or-eq-1651-13}\begin{aligned} & x_1 l(e_1^2)+x_2 l(e_2^2)+\cdots+x_{\mu-1} l(e_{\mu-1}^2) \\ & = l(f'(\alpha)f'(\alpha^{-1}))-l(f(\alpha)f(\alpha^{-1})), \end{aligned}\tag{13.}\]
welche Gleichung, da statt der Wurzel \(\alpha\) auch \(\alpha^{\gamma}\), \(\alpha^{\gamma^2}\), \(\ldots\) \(\alpha^{\gamma^{\mu-1}}\) genommen werden kann, ein System von \(\mu\) Gleichungen repräsentirt, \NFolio{K78}{415}von denen jedoch nur \(\mu-1\) unabhängig sind, da die Summe aller \(\mu\)-Gleichungen identisch \(0=0\) ergiebt.

Wenn man nun vorläufig darauf verzichtet, daß die Größen \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu-1}\) ganze Zahlen sein sollen, so kann man dieselben so bestimmen, daß die numerischen Werthe der \(\mu\) conjugirten complexen Zahlen
\[\EqKey{or-eq-1652-14}f'(\alpha)f'(\alpha^{-1}), \quad f'(\alpha^{\gamma})f'(\alpha^{-\gamma}), \quad \ldots f'(\alpha^{\gamma^{\mu-1}})f'(\alpha^{-\gamma^{\mu-1}})\tag{14.}\]
nicht nur möglichst nahe, sondern sogar vollständig einander gleich werden, daß also, da ihr Produkt gleich der Norm \(Nf(\alpha)\) ist, jede derselben den Werth \(\sqrt[\mu]{Nf(\alpha)}\) erhält. Man erhält so zur Bestimmung der \(\mu-1\) Größen \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu-1}\) ein System von \(\mu-1\) unabhängigen lineären Gleichungen, welches durch
\[\EqKey{or-eq-1652-15}\begin{aligned} & x_1 l(e_1^2)+x_2 l(e_2^2)+\cdots+x_{\mu-1} l(e_{\mu-1}^2) \\ & = \frac{1}{\mu} l N f(\alpha)-l(f(\alpha)f(\alpha^{-1})) \end{aligned}\tag{15.}\]
repräsentirt wird, wo die Einheitswurzel \(\alpha\) die \(\mu-1\) verschiedenen Werthe \(\alpha\), \(\alpha^{\gamma}\), \(\alpha^{\gamma^2}\) \(\ldots\) \(\alpha^{\gamma^{\mu-1}}\Sic{789}\) annimmt. Da nun die aus diesem Systeme von \(\mu-1\) unabhängigen lineären Gleichungen zu bestimmenden, nicht ganzzahligen Werthe der Größen \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu-1}\) die vollständige Gleichheit der \(\mu\) conjugirten complexen Zahlen \Go{or-eq-1652-14}{(14)} ergeben, so wird man die nahe Gleichheit derselben und somit einen sehr kleinen Werth ihrer Summe \(M\) erlangen, wenn man für die Exponenten \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu-1}\) diejenigen ganzen Zahlen nimmt, welche diesen gefundenen nicht ganzzahligen Werthen am nächsten liegen, namentlich diejenigen, welche sich nur um weniger als eine halbe Einheit von ihnen unterscheiden. Man kann jedoch nicht mit Sicherheit darauf rechnen, daß man durch Multiplikation der complexen Zahl \(f(\alpha)\) durch die nach dieser Methode bestimmte Einheit die absolut einfachste Darstellung derselben erhält, für welche \(M\) den absolut kleinsten Werth hat, sondern nur darauf, daß man eine Darstellung der complexen Zahl erhält, welche der absolut einfachsten sehr nahe liegt.

Der mehr oder minder günstige Erfolg dieser Methode hängt nothwendig auch von der Wahl des Systems der Fundamentaleinheiten ab, durch welche die zu findende Einheit ausgedrückt wird. \NFolio{K78}{416}Aus dem Systeme der Gleichungen \Go{or-eq-1651-13}{(13}\Sic{790}) ersieht man unmittelbar, daß diejenigen Fundamentaleinheiten die vortheilhaftesten sein werden, für welche kleine Änderungen der Größen \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu-1}\) nur möglichst kleine Änderungen der Werthe von \(\frac{1}{\mu} l N f(\alpha)-f(\alpha)f(\alpha^{-1})\Sic{791}\) zur Folge haben und dies ist offenbar der Fall, wenn die Größen
\[l(e_1^2), \quad l(e_2^2), \quad \ldots l(e_{\mu-1}^2)\]
und ihre conjugirten die möglichst kleinsten Werthe haben, d. h. dem Werthe \(0\) möglichst nahe kommen. Hieraus folgt, daß die Quadrate der zu Grunde zu legenden Fundamentaleinheiten und der ihnen conjugirten, welche zum Theil größer und zum Theil kleiner als Eins sind, alle dem Werthe Eins möglichst nahe liegen müssen, daß also für eine jede dieser Fundamentaleinheiten die oben mit \(M\) bezeichnete Zahl den möglichst kleinsten Werth erhalten muß, daß also diejenigen Fundamentaleinheiten zu wählen sind, welche in dem oben definirten Sinne selbst als die einfachsten anzusehen sind.

Da man in der Theorie der hier behandelten complexen Zahlen bis jetzt noch in keinem einzigen Falle ein fundamentaleres System unabhängiger Einheiten kennt, als das der conjugirten Kreistheilungseinheiten, so wird man für jetzt nothwendig nur ein solches zu Grunde zu legen haben; aber auch diese werden nach dem oben Bemerkten nicht alle gleich vortheilhaft sein, und man wird in jedem Falle denjenigen den Vorzug zu geben haben, für welche die Zahl \(M\), also die Summe der Quadrate der Differenzen je zweier Coëfficienten den kleinsten Werth erhält. In dem Falle, wo \(\pm 2\) eine primitive Wurzel der Primzahl \(\lambda\) ist, hat man das unabhängige System der zu \(\alpha+\alpha^{-1}\) conjugirten Einheiten zu wählen, für welches die Zahl \(M\) den Werth \(\lambda-2\) hat; wenn \(\pm 3\) die kleinste primitive Wurzel von \(\lambda\) ist, so hat man die zu \(1+\alpha+\alpha^{-1}\) conjugirten Einheiten zu wählen, für welche \(M=\frac{3(\lambda-3)}{2}\) ist u. s. w.

Das System lineärer Gleichungen, durch welche die Exponenten \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu-1}\) bestimmt werden, hat in dem Falle, wo ein System conjugirter Kreistheilungseinheiten zu Grunde gelegt wird.\Sic{792} eine sehr einfache Auflösung. Nimmt man
\NFolio{K78}{417}\[e_h^2 = \frac{(1-\alpha^{\gamma^{h+1}})(1-\alpha^{-\gamma^{h+1}})}{(1-\alpha)(1-\alpha^{-1})}\Sic{793},\tag{16.}\]
wo \(\pm\gamma\) eine primitive Wurzel der Primzahl \(\lambda\) ist, so bilden
\[e, e_1, e_2 \ldots e_{\mu-1}\]
ein System conjugirter Kreistheilungseinheiten, welches, da unter denselben nur die eine Gleichung
\[e.e_1.e_2 \ldots e_{\mu-1} = 1\]
besteht, ein System von \(\mu-1\) unabhängigen Einheiten ist. Nimmt man nun
\[E = e^{x} e_1^{x_1} e_2^{x_2} \ldots e_{\mu-1}^{x_{\mu-1}}\tag{17.}\]
als die Einheit mit welcher \(f(\alpha)\) zu multipliciren ist, damit es in der einfachsten Form dargestellt werde, so kann man ohne diese Einheit zu ändern die \(\mu\)-Exponenten \(x\), \(x_1\), \(\ldots\) \(x^{-1}\Sic{794}\) alle um eine und dieselbe Größe vermehren oder vermindern, sodaß einer derselben, oder wenn man will die Summe aller unbestimmt bleibt und beliebig gewählt werden kann. Setzt man nun zur Vereinfachung
\[l(e_h^2) = \varepsilon_h, \quad \frac{1}{\mu} l N f(\alpha)-l\left(f(\alpha^{\gamma^h})f(\alpha^{-\gamma^h})\right) - A_h\Sic{795},\]
so hat man folgendes System von Gleichungen:
\[\begin{aligned} \varepsilon x+\varepsilon_1 x_1+\varepsilon_2 x_2+\cdots+\varepsilon_{\mu-1} x_{\mu-1} & = A \\ \varepsilon_1 x+\varepsilon_2 x_1+\varepsilon_3 x_2+\cdots+\varepsilon x_{\mu-1} & = A_1 \\ \varepsilon_2 x+\varepsilon_3 x_1+\varepsilon_4 x_2+\cdots+\varepsilon_1 x_{\mu-1} & = A_2 \\ \vdots\qquad\qquad & \quad \vdots \\ \varepsilon_{\mu-1} x+\varepsilon x_1+\varepsilon_1 x_2+\cdots+\varepsilon_{\mu-2} x_{\mu-1} & = A_{\mu-1} \end{aligned}\tag{18.}\]
wo
\[\begin{aligned} \varepsilon+\varepsilon_1+\varepsilon_2+\cdots+\varepsilon_{\mu-1} & = 0 \\ A+A_1+A_2+\cdots+A_{\mu-1} & = 0 \end{aligned}\tag{19.}\]
ist, sodaß nur \(\mu-1\) dieser \(\mu\)-Gleichungen von einander unabhängig sind und eine derselben eine Folge der übrigen ist. Bezeichnet man nun mit \(\beta\) eine primitive Wurzel der Gleichung
\NFolio{K78}{418}\[\beta^{\mu} = 1,\]
als welche
\[\beta = \cos \frac{2\pi}{\mu}+i\sin \frac{2\pi}{\mu}\]
gewählt werden soll, so erhält man durch Multiplikation dieser lineären Gleichungen mit \(1\), \(\beta^{h}\), \(\beta^{2h}\) \(\ldots\) \(\beta^{(\mu-1)h}\) und Addition:
\[\begin{aligned} & (\varepsilon+\varepsilon_1\beta^{h}+\cdots+\varepsilon_{\mu-1}\beta^{(\mu-1)h})(x+x_1\beta^{-h}+\cdots+x_{\mu-1}\beta^{-(\mu-1)h}) \\ & = A+A_1\beta^{h}+\cdots+A_{\mu-1}\beta^{(\mu-1)h} \end{aligned}\]
also
\[\begin{aligned} & x+\beta^{-h}x_1+\cdots+\beta^{-(\mu-1)h}x_{\mu-1} \\ & = \frac{A+\beta^{h}A_1+\cdots+\beta^{(\mu-1)h}A_{\mu-1}}{\varepsilon+\beta^{h}\varepsilon_1+\cdots+\beta^{(\mu-1)h}\varepsilon_{\nu-1}}\Sic{796} \end{aligned}\]
und hieraus, wenn man mit \(\beta^{kh}\) multiplicirt und für \(h=1\), \(2\), \(\ldots\) \(\mu-1\) die Summe nimmt:
\[\mu x_k-S = \sum\limits_{1}^{\mu-1}{}_{h} \frac{\beta^{kh}(A+\beta^{h}A_1+\cdots+\beta^{(\mu-1)h}A_{\mu-1}}{\varepsilon+\beta^{h}\varepsilon_1+\cdots+\beta^{(\mu-1)h}\varepsilon_{\mu-1}}\Sic{797}\tag{20.}\]
wo \(S=x+x_1+\cdots+x_{\mu-1}\) die Summe aller Exponenten bezeichnet, welche, wie oben gezeigt worden ist, beliebig gewählt werden kann. Hieraus folgt weiter, daß die Werthe der Exponenten \(x\), \(x_1\), \(\cdots\) \(x_{\mu-1}\) in folgende Form gesetzt werden können
\[\EqKey{or-eq-1655-21}\begin{aligned} \mu x & = S+CA+C_1A_1+\cdots+C_{\mu-1}A_{\mu-1} \\ \mu x_1 & = S_1\Sic{798}+C_1A+C_2A_1+\cdots+CA_{\mu-1} \\ \vdots & \\ \mu x_{\mu-1} & = S+C_{\mu-1}A+CA_1+\cdots+C_{\mu-2}A_{\mu-1}. \end{aligned}\tag{21.}\]
Die Coëfficienten \(C\), \(C_1\), \(\ldots\) \(C_{\mu-1}\) sind in realer Form durch folgenden Ausdruck gegeben
\[\EqKey{or-eq-1655-22}C_n = \sum\limits_{1}^{\mu-1}{}_{h} \frac{\cos \frac{2nh\pi}{\mu}E_h+\sin \frac{2nh\pi}{\mu}E_h'}{E_h^2+E_h'^2}\tag{22.}\]
wo
\[\varepsilon+\beta^{h}\varepsilon_1+\cdots+\beta^{(\mu-1)h}\varepsilon_{\mu-1} = E_h+iE_h'.\] \NFolio{K78}{419}Die Summen von \(\mu-1\) Gliedern, durch welche die \(C\), \(C_1\) \(\ldots\) \(C_{\mu-1}\) zu berechnen sind, reduciren sich auf die Hälfte der Glieder, weil je zwei vom Anfange und Ende gleich abstehende Glieder einander gleich sind, welches daraus folgt, daß
\[\begin{aligned} & E_{\mu-h} = E_h & \quad & \cos\left(\frac{2n(\mu-h)\pi}{\mu}\right) = \cos \frac{2nh\pi}{\mu}, \\ & E_{\mu-h}' = -E_h' & \quad & \sin \frac{2n(\mu-h)\pi}{\mu} = -\sin \frac{2nh\pi}{\mu}. \end{aligned}\]

Da die Größe \(S\) in dem Ausdrucke \Go{or-eq-1655-22}{(22}\Sic{799}.) ganz beliebig gewählt werden kann, oder, was dasselbe ist, da man die Werthe der \(x\), \(x_1\), \(\ldots\) \(x_{\mu-1}\) alle gleichzeitig um eine und dieselbe beliebige Größe vermehren und vermindern kann, ohne das Resultat zu ändern, so folgt, daß es nicht bloß ein einziges bestimmtes System von ganzzahligen Werthen dieser Exponenten giebt, welche sich von den gebrochenen Werthen um weniger als eine halbe Einheit unterscheiden, sondern daß es im Allgemeinen \(\mu\) solcher Werthsysteme giebt, welche man mit gleichem Rechte wählen könnte. Unter diesen hat man daher schließlich noch dasjenige auszusuchen, welches den kleinsten Werth der Summe \(M\) ergiebt.

Nach dieser Methode habe ich nun für die oben gegebene complexe Zahl, welche die neunte Potenz eines idealen Primfaktors von \(p=311\) für \(\lambda=31\) giebt, die nöthigen Rechnungen vollständig ausgeführt und gefunden, daß dieselbe folgende sehr einfache Form annimmt.
\[\EqKey{or-eq-1657-23}\begin{aligned} \varphi(\alpha)^9 = {} & 2 * -2\alpha^2-2\alpha^3-\alpha^4+2\alpha^5+\alpha^6 * -\alpha^8 \\ & * * +3\alpha^{11} * * +\alpha^{14}-\alpha^{15}+2\alpha^{16} * \\ & +2\alpha^{18}+\alpha^{19}+\alpha^{20} * -\alpha^{22}-\alpha^{23} * -\alpha^{25} \\ & -\alpha^{26}+3\alpha^{27}+2\alpha^{28}+3\alpha^{29}+2\alpha^{30}. \end{aligned}\tag{23.}\]
Aus der bei \Go{or-eq-1643-8}{(8.)} gegebenen schon etwas vereinfachten Form erhält man diese einfache durch Multiplikation mit der Einheit
\[E = e^{3} e_1^{4} e_2^{3} e_3^{2} e_4^{2} e_5^{3} e_6^{3} e_7^{2} e_8^{2} e_9^{2} e_{11}^{4} e_{12}^{5} e_{13}^{4} e_{14}^{4},\tag{24.}\]
wo
\[e_h = 1+\alpha^{\gamma^{h}}+\alpha^{-\gamma^{h}}.\] \NFolio{K78}{420}Aus der bei \Go{or-eq-1641-7}{(7.)} gegebenen, ursprünglich gefundenen Form geht dieselbe einfache Form hervor durch Multiplikation mit der Einheit
\[E = e^{5} e_1^{7}\Sic{800} e_2^{5}\Sic{801} e_3^{1} e_4^{2} e_5^{4} e_6^{7} e_7^{5} e_8^{5} e_9^{5} e_{11}^{4} e_{12}^{5} e_{13}^{4} e_{14}^{7}.\tag{25.}\]
Die Zahl \(M\), durch welche der Grad der Einfachheit der complexen Zahl bestimmt wird, ist für die ursprüngliche Form \Go{or-eq-1641-7}{(7.)} \(M=96625316\), für die etwas vereinfachte Form \Go{or-eq-1643-8}{(8.)} \(M=8039\Sic{802}\) und für die einfache Form \Go{or-eq-1657-23}{(23.)} \(M=987\). Wenn durch Multiplikation mit Einheiten die Theile der Summe \(M\) nicht bloß angenähert, sondern vollständig gleich gemacht werden könnten, so würde der Werth des \(M\) sich bis auf \(\Sic{803}\sqrt[\mu]{Nf(\alpha)}\) herabbringen lassen, also in dem vorliegenden Falle bis auf \(\Sic{804}\sqrt[15]{(311)^9}=496,621\Sic{805}\ldots\)

Bei Ausführung der numerischen Rechnungen mit Hülfe der Logarithmen hat man nur denjenigen Grad der Genauigkeit einzuhalten, welcher dafür bürgt, daß die gefundenen Werthe der Exponenten \(x\), \(x_1\), \(\ldots\) \(x_{\mu-1}\) in den Ganzen, Zehnteln und Hunderteln genau erlangt werden, es werden also im Allgemeinen Logarithmentafeln von einer sehr geringen Stellenzahl ausreichen. Es tritt aber, wenn die ursprünglich gegebene complexe Zahl \(f(\alpha)\) wenig einfach ist, allemal der Umstand ein, daß von den zu \(f(\alpha)f(\alpha^{-1})\) conjugirten complexen Zahlen, deren Werthe man berechnen muß, eine oder einige außerordentlich klein werden, wodurch ihre Berechnung und die Berechnung ihrer Logarithmen, welche man auf einige Stellen genau kennen muß, außerordentlich mühsam werden würde, wenn man ihre Ausdrücke als Summen von \(\mu+1\) Gliedern zu Grunde legen wollte. Bei der Durchführung der Rechnung, deren Resultat ich hier gegeben habe, ließ sich diese Unzuträglichkeit dadurch vermeiden, daß bei der Berechnung dieser Zahlenwerthe nicht die entwickelte Form \Go{or-eq-1641-7}{(7.)}, sondern die unentwickelte gebrochene Form \Go{or-eq-1640-4}{(4.)} zu Grunde gelegt wurde.

Schließlich bemerke ich noch, daß diese Methode der Reinigung der complexen Zahlen von den sie behaftenden Einheiten ohne Schwierigkeit auch auf die nicht aus den Einheitswurzeln selbst, sondern aus den Perioden gebildeten complexen Zahlen sich anwenden läßt.

\selectlanguage{german}\frenchspacing
\UnitStart{34}{PAPER 34}{34. 31te Wurzeln der Einheit (1871)}
\Source{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1870 (printed 1871), pp.~755--766}
\PaperTitle{Über die aus 31ten Wurzeln der Einheit gebildeten complexen Zahlen.}
\NFolio{K79}{755}\Center{10. October. Sitzung der physikalisch-mathematischen Klasse.}
Hr. \Name{Kummer} las: \Sp{Über die aus 31ten Wurzeln der Einheit gebildeten complexen Zahlen.}

Für die aus \(31\)ten Einheitswurzeln gebildeten complexen Zahlen ist, wie ich früher nachgewiesen habe, der erste Faktor der Klassenzahl gleich \(9\). Da diese Zahl ein Quadrat ist, so bleibt es unentschieden, ob es ideale complexe Zahlen giebt, deren neunte Potenz, und keine niedere, wirklich wird, oder ob schon die dritten Potenzen aller hierhin gehörenden idealen Zahlen wirklich sind, also ob in Beziehung auf diese Klassenzahl \(9\) im \Name{Gaußi}schen Sinne Regularität Statt hat, oder Irregularität. Die Analogie mit den aus \(29\)ten Einheitswurzeln gebildeten complexen Zahlen, für welche der erste Faktor der Klassenzahl gleich \(8\) ist, für welche aber, wie ich aus der Theorie der Kreistheilung bewiesen habe, schon die zweiten Potenzen aller idealen Zahlen wirklich sind, giebt einen Anlaß zu der Vermuthung, daß dies in dem hier zu betrachtenden Falle in ähnlicher Weise Statt haben möchte. Da nun Hr. \Name{Reuschle} für die aus \(31\)ten Einheitswurzeln gebildeten idealen Primfaktoren der Zahl \(2\) eine wirkliche Darstellung der \NFolio{K79}{756}neunten Potenz gefunden hat, während es ihm nicht gelungen ist, die dritte Potenz dieses idealen Primfaktors in wirklicher Form darzustellen, und da von der Zerlegung der einen Zahl \(2\) die Zerlegungen aller in dieselbe Kategorie gehörenden Primzahlen abhängig sind, so schien es mir namentlich auch für das von ihm herauszugebende Werk über die Zerlegung der Zahlen in ihre complexen Primfaktoren von Wichtigkeit vollständig zu ergründen, ob keine niedere als die neunte Potenz des idealen Primfaktors von \(2\) in dieser Theorie wirklich wird, oder was dasselbe ist: ob die dritte Potenz dieses idealen Primfaktors als wirkliche complexe Zahl sich darstellen läßt, oder nicht.

Bezeichnet man mit \(\overset{5}{\eta}\), \(\overset{5}{\eta}_{1}\), \(\overset{5}{\eta}_{2}\), \(\overset{5}{\eta}_{3}\), \(\overset{5}{\eta}_{4}\), \(\overset{5}{\eta}_{5}\) die sechs fünfgliedrigen, aus \(31\)ten Einheitswurzeln gebildeten Perioden, geordnet nach der primitiven Wurzel \(3\), und die drei zehngliedrigen Perioden
\[\overset{5}{\eta}+\overset{5}{\eta}_{3} = \overset{10}{\eta}, \quad \overset{5}{\eta}_{1}+\overset{5}{\eta}_{4} = \overset{10}{\eta}_{1}, \quad \overset{5}{\eta}_{2}+\overset{5}{\eta}_{5} = \overset{10}{\eta}_{2}\]
so hat man unter denselben die Gleichungen:
\[\begin{aligned} \overset{5}{\eta}\overset{5}{\eta} & = *+\overset{5}{\eta}+2\overset{5}{\eta}_{1}+2\overset{5}{\eta}_{2} * * * \\ \overset{5}{\eta}\overset{5}{\eta}_{1} & = *+\overset{5}{\eta} * +\overset{5}{\eta}_{2} * +2\overset{5}{\eta}_{4}+\overset{5}{\eta}_{5} \\ \overset{5}{\eta}\overset{5}{\eta}_{2} & = * * +\overset{5}{\eta}_{1}+\overset{5}{\eta}_{2} * +\overset{5}{\eta}_{4}+2\overset{5}{\eta}_{5} \\ \overset{5}{\eta}\overset{5}{\eta}_{3} & = 5+\overset{5}{\eta}+\overset{5}{\eta}_{1} * +\overset{5}{\eta}_{3}+\overset{5}{\eta}_{4} * \\ \overset{5}{\eta}\overset{5}{\eta}_{4} & = *+\overset{5}{\eta} * +\overset{5}{\eta}_{2}+2\overset{5}{\eta}_{3} * +\overset{5}{\eta}_{5} \\ \overset{5}{\eta}\overset{5}{\eta}_{5} & = * * +\overset{5}{\eta}_{1} * +2\overset{5}{\eta}_{3}+\overset{5}{\eta}_{4}+\overset{5}{\eta}_{5} \end{aligned}\]
und
\[\begin{aligned} \overset{10}{\eta}\overset{10}{\eta} & = 10+3\overset{10}{\eta}+4\overset{10}{\eta}_{1}+2\overset{10}{\eta}_{2} \\ \overset{10}{\eta}\overset{10}{\eta}_{1} & = *+4\overset{10}{\eta}+2\overset{10}{\eta}_{1}+4\overset{10}{\eta}_{2} \\ \overset{10}{\eta}\overset{10}{\eta}_{2} & = *+2\overset{10}{\eta}+4\overset{10}{\eta}_{1}+4\overset{10}{\eta}_{2} \end{aligned}\] \NFolio{K79}{757}Ferner hat man die nach dem Modul \(2\) den Perioden entsprechenden Congruenzwurzeln:
\[\overset{5}{\eta}\equiv 1, \quad \overset{5}{\eta}_{1}\equiv 1, \quad \overset{5}{\eta}_{2}\equiv 0, \quad \overset{5}{\eta}_{3}\equiv 0, \quad \overset{5}{\eta}_{4}\equiv 1, \quad \overset{5}{\eta}_{5}\equiv 0\]
welche zu dem idealen Primfaktor \(f(\overset{5}{\eta})\) der Zahl \(2\) gehören sollen.

Betrachtet man nun die complexe Zahl
\[1+\overset{5}{\eta}+\overset{5}{\eta}_{3} = 1+\overset{10}{\eta},\]
so findet man vermöge dieser Congruenzbedingungen, daß sie die beiden idealen Primfaktoren von \(2\) \(f(\overset{5}{\eta})\) und \(f(\overset{5}{\eta}_{3})\) enthält und weil
\[(1+\overset{10}{\eta})(1+\overset{10}{\eta}_{1})(1+\overset{10}{\eta}_{2}) = 2\]
ist, so folgt, daß sie außerdem keine anderen Primfaktoren enthält. Man hat daher die ideale Zerlegung
\[1+\overset{10}{\eta} = f(\overset{5}{\eta})f(\overset{5}{\eta}_{3}).\]
Wenn nun die dritte Potenz des idealen Primfaktors der \(2\) sich als wirkliche complexe Zahl \(F(\overset{5}{\eta})\) darstellen ließe, so würde auch die dritte Potenz von \(1+\overset{10}{\eta}\), multiplicirt mit einer passenden Einheit, sich als Produkt der beiden wirklichen complexen Zahlen \(F(\overset{5}{\eta})\) und \(F(\overset{5}{\eta}_{3})\) darstellen lassen, man würde also haben
\[(1+\overset{10}{\eta})^3 E(\overset{10}{\eta}) = F(\overset{5}{\eta})F(\overset{5}{\eta}_{3}),\]
wo \(E(\overset{10}{\eta})\) irgend eine Einheit bezeichnet, welche nothwendig nur die zehngliedrigen Perioden enthält, weil alle Einheiten der aus den fünfgliedrigen Perioden gebildeten complexen Zahlen nur die zehngliedrigen Perioden enthalten können. Die drei conjugirten Kreistheilungseinheiten sind hier:
\NFolio{K79}{758}\[\begin{aligned} e(\overset{10}{\eta}) & = 7+4\overset{10}{\eta}+2\overset{10}{\eta}_{1} \\ e(\overset{10}{\eta}_{1}) & = 7+4\overset{10}{\eta}_{1}+2\overset{10}{\eta}_{2} \\ e(\overset{10}{\eta}_{2}) & = 7+4\overset{10}{\eta}_{2}+2\overset{10}{\eta} \end{aligned}\]
die numerischen Werthe der drei zehngliedrigen Perioden sind:
\[\overset{10}{\eta} = +3,08387, \quad \overset{10}{\eta}_{1} = -0,78680, \quad \overset{10}{\eta}_{2} = -3,29707\]
und demnach
\[\begin{aligned} & e(\overset{10}{\eta}) = +17,76188, \quad e(\overset{10}{\eta}_{1}) = -2,74134, \quad e(\overset{10}{\eta}_{2}) = -0,02054, \\ & 1+\overset{10}{\eta} = +4,08387, \quad 1+\overset{10}{\eta}_{1} = +0,21320, \quad 1+\overset{10}{\eta}_{2} = -2,29707. \end{aligned}\]
Es folgt hieraus, daß
\[-(1+\overset{10}{\eta})^3 e(\overset{10}{\eta}_{1}), \quad -(1+\overset{10}{\eta}_{1})^3 e(\overset{10}{\eta}_{2}), \quad -(1+\overset{10}{\eta}_{2})^3 e(\overset{10}{\eta})\]
alle drei positive Werthe haben. Sondert man nun von der Einheit \(E(\overset{10}{\eta})\) die Einheit \(-e(\overset{10}{\eta}_{1})\) ab, indem man setzt
\[E(\overset{10}{\eta}) = -e(\overset{10}{\eta}_{1})E'(\overset{10}{\eta}),\]
so daß
\[-(1+\overset{10}{\eta})^3 e(\overset{10}{\eta}_{1})E'(\overset{10}{\eta}) = F(\overset{5}{\eta})F(\overset{5}{\eta}_{3}),\]
so muß, weil \(F(\overset{5}{\eta})F(\overset{5}{\eta}_{3})\) überhaupt nur positiv sein kann, diese Einheit \(E'(\overset{10}{\eta})\) die Eigenschaft haben, daß sie mit ihren beiden conjugirten zugleich nur positive Werthe hat. Eine solche Einheit \(E'(\overset{10}{\eta})\) muß aber nothwendig das Quadrat einer Einheit sein, wie leicht folgendermaßen gezeigt wird. Man kann zwar nicht eine jede Einheit selbst, aber doch eine gewisse Potenz einer jeden Einheit als Produkt von Potenzen der Kreistheilungseinheiten ausdrücken. Man hat daher
\[E'(\overset{10}{\eta})^{n} = \pm e(\overset{10}{\eta})^{\alpha}.e(\overset{10}{\eta}_{1})^{\beta},\] \NFolio{K79}{759}wo \(n\), \(\alpha\), \(\beta\) ganze Zahlen sind, welche nicht alle drei grade sein können, weil sonst schon die \(\frac{n}{2}\) Potenz von \(E'(\overset{10}{\eta})\) sich durch Kreistheilungseinheiten ausdrücken ließe. Aus den numerischen Werthen der \(e(\overset{10}{\eta})\), \(e(\overset{10}{\eta}_{1})\), \(e(\overset{10}{\eta}_{2})\) ersieht man nun sogleich, daß die drei Größen
\[e(\overset{10}{\eta})^{\alpha} e(\overset{10}{\eta}_{1})^{\beta}, \quad e(\overset{10}{\eta}_{1})^{\alpha} e(\overset{10}{\eta}_{2})^{\beta}, \quad e(\overset{10}{\eta}_{2})^{\alpha} e(\overset{10}{\eta})^{\beta}\]
nicht alle drei ein und dasselbe Vorzeichen haben können, außer wenn \(\alpha\) und \(\beta\) beide grade sind und darum \(n\) ungrade, \(n=2\nu+1\). Es muß also \(E'(\overset{10}{\eta})^{2\nu+1}\) das Quadrat einer Einheit sein und darum auch \(E'(\eta\Sic{806})\) selbst das Quadrat einer Einheit \(E'(\overset{10}{\eta})=(\varepsilon(\overset{10}{\eta}))^2\). Setzt man nun \(F(\overset{5}{\eta})\varepsilon(\overset{10}{\eta})\) statt \(F(\overset{5}{\eta})\) und demgemäß auch \(F(\overset{5}{\eta}_{3})\varepsilon(\overset{10}{\eta})\) statt \(F(\overset{5}{\eta}_{3})\), so erhält man die Gleichung
\[-(1+\overset{10}{\eta})^3 e(\overset{10}{\eta}_{1}) = F(\overset{5}{\eta})F(\overset{5}{\eta}_{3}),\]
oder entwickelt:
\[-134\eta-113\eta_1-155\eta_2\Sic{807} = F(\overset{5}{\eta})F(\overset{5}{\eta}_{3}).\]
Die nothwendige und hinreichende Bedingung dafür, daß die dritte Potenz eines idealen Primfaktors der \(2\) eine wirklich\Sic{808} complexe Zahl sei, liegt also darin, daß es eine wirkliche complexe Zahl \(F(\overset{5}{\eta})\) gebe, welche dieser Gleichung genügt.

Setzt man nun
\[F(\overset{5}{\eta}) = a\overset{5}{\eta}+a_1\overset{5}{\eta}_{1}+a_2\overset{5}{\eta}_{2}+a_3\overset{5}{\eta}_{3}+a_4\overset{5}{\eta}_{4}+a_5\overset{5}{\eta}_{5}\]
und entwickelt das Produkt in die Form
\[F(\overset{5}{\eta})F(\overset{5}{\eta}_{3}) = -A\overset{10}{\eta}-A_1\overset{10}{\eta}_{1}-A_2\overset{10}{\eta}_{2},\]
so erhält man, weil \(A=134\), \(A_1=113\), \(A_2=155\) sein muß, folgende drei Gleichungen:
\NFolio{K79}{760}\[\EqKey{or-eq-1665-A}\begin{aligned} 134 & = 5Q-P^2+a_1^2+a_4^2-(a-a_3)(a_1-a_4) \\ & \qquad +2(aa_5+a_3a_2)+aa_3, \\ 113 & = 5Q-P^2+a_2^2+a_5^2-(a_1-a_4)(a_2-a_5) \\ & \qquad +2(a_1a+a_4a_3)+a_1a_4, \\ 155 & = 5Q-P^2+a_3^2+a^2-(a_2-a_5)(a_3-a) \\ & \qquad +2(a_2a_1+a_5a_4)+a_2a_5, \end{aligned}\tag{A.}\]
wo der Abkürzung halber
\[\begin{aligned} P & = a+a_1+a_2+a_3+a_4+a_5, \\ Q & = a^2+a_1^2+a_2^2+a_3^2+a_4^2+a_5^2, \end{aligned}\]
gesetzt ist. Addirt man diese drei Gleichungen und multiplicirt mit \(2\), so erhält man
\[\EqKey{or-eq-1665-B}804 = 31Q-5P^2.\tag{B.}\]
Setzt man außerdem
\[\begin{aligned} R = (a-a_1)^2+(a-a_2)^2+(a-a_3)^2+(\alpha\Sic{809}-a_4)^2+(a-a_5)^2 & \\ +(a_1-a_2)^2+(a_1-a_3)^2+(a_1-a_4)^2+(a_1-a_5)^2 & \\ +(a_2-a_3)^2+(a_2-a_4)^2+(a_2-a_5)^2 & \\ +(a_3-a_4)^2+(a_3-a_5)^2 & \\ +(a_4-a_5)^2 & \end{aligned}\]
so hat man die identische Gleichung
\[31Q-5P^2 = Q+5R,\]
also auch
\[\EqKey{or-eq-1665-C}804 = Q+5R.\tag{C.}\]

Nachdem so die ganze Frage darauf reducirt ist: ob die drei Gleichungen \Go{or-eq-1665-A}{(A.)} mit \(6\) unbestimmten Größen in ganzen Zahlen lösbar sind, oder nicht, untersuche ich zunächst die Congruenzbedingungen für den Modul \(2\) und sodann für den Modul \(8\), welche diese sechs Zahlen erfüllen müssen.

Da die Zahl \(F(\eta)\) den idealen Primfaktor \(f(\eta)\)\Sic{810} der Zahl \(2\) enthalten soll und da sie keinen der übrigen fünf conjugirten enthalten \NFolio{K79}{761}darf, so hat man nach den oben angegebenen Congruenzwurzeln, welche den Perioden für den Modul \(2\) entsprechen:
\[\begin{aligned} a+a_1+a_4 & \equiv 0, \\ a_1+a_2+a_5 & \equiv 1, \\ a_2+a_3+a & \equiv 1, \\ a_3+a_4+a_1 & \equiv 1, \\ a_4+a_5+a_2 & \equiv 1, \\ a_5+a+a_3 & \equiv 1, \end{aligned} \quad \mo{2}.\]
woraus folgt, daß die drei Zahlen \(a\), \(a_2\), \(a_5\) grade sein müssen und die drei Zahlen \(a_1\), \(a_3\), \(a_4\) ungrade, oder
\[\begin{gathered} a = 2b, \quad a_1 = 2b_1+1, \quad a_2 = 2b_2, \quad a_3 = 2b_3+1, \\ a_4 = 2b_4+1, \quad a_5 = 2b_5. \end{gathered}\]
Um weiter die nothwendigen Congruenzbedingungen nach dem Modul \(8\) zu entwickeln, setze ich diese gefundenen Werthe der \(a\), \(a_1\ldots\) in die Gleichungen \Go{or-eq-1665-A}{(A.)} ein und erhalte so zunächst:
\[\begin{aligned} 4(b-b_3)(b_1-b_4)+4bb_3+4b_5 & \equiv 2-2b+2b_1-2b_4, \\ 4(b_1-b_4)(b_2-b_5)+4b_1b_4+4b_3 & \equiv -2b_1+2b_4, \\ 4(b_2-b_5)(b_3-b)+4b_2b_5+4 & \equiv -2b_2+2b_5, \end{aligned} \quad \mo{8}.\]
aus welchen Congruenzen zunächst folgt, daß
\[b_1\equiv b_4, \quad b_2\equiv b_5, \quad b\equiv 1, \mo{2}.\]
sein muß, wodurch diese Congruenzen sich weiter vereinfachen:
\[\begin{aligned} 4b_1+4b_5 & \equiv 2-2b, \\ 4b_3 & \equiv 2b_1+2b_4, \\ 4 & \equiv 2b_2+2b_5, \end{aligned} \quad \mo{8}.\]
und wenn statt der Zahlen \(b\) wieder die Zahlen \(a\) eingeführt werden:
\NFolio{K79}{762}\[\begin{aligned} 2a_1+2a_5 & \equiv 4-a, \\ 2a_3 & \equiv a_1+a_4, \\ 4 & \equiv a_2+a_5, \end{aligned} \quad \mo{8}.\]

Macht man nun die Gleichung \Go{or-eq-1665-B}{(B.)} zu einer Congruenz nach dem Modul \(31\), so hat man
\[2\equiv 5P^2, \mo{31}.\]
also
\[P^2\equiv 19, \quad P\equiv \pm 9, \mo{31}.\]
Da man alle Vorzeichen der \(6\) Zahlen \(a\), \(a_1\ldots\) gleichzeitig ändern kann, so reicht es hin \(P\) positiv zu nehmen; beachtet man außerdem, daß \(P\) ungrade ist, so erhält man für \(P\) folgende Reihe möglicher Werthe:
\[P = 9, 53, 71, 115, \ldots\]
Die aus \Go{or-eq-1665-B}{(B.)} zu berechnenden zugehörenden Werthe des \(Q\) sind
\[Q = 39, 479, 839, 2159, \ldots\]
und die aus \Go{or-eq-1665-C}{(C.)} zu berechnenden zugehörenden Werthe des \(R\)
\[R = 153, 65, -7, -272\Sic{811}, \ldots\]
Da aber \(R\) als Summe von Quadraten nothwendig positiv ist, so bleiben nur die beiden Fälle übrig:
\[\begin{aligned} & \text{1)}\quad P = 9, \quad Q = 39, \quad R = 153, \\ & \text{2)}\quad P = 53, \quad Q = 479, \quad R = 65. \end{aligned}\]
Da in beiden Fällen \(P\equiv 1, \mo{4}\) ist, so hat man
\[a+a_1+a_2+a_3+a_4+a_5\equiv 1 \mo{4}.\]
also
\[2b+2b_1+2b_2+2b_3+2b_4+2b_5\equiv 2 \mo{4}.\]
also nach den oben gegebenen Congruenzen für den Modul \(8\):
\[b_3\equiv 0, \mo{2}, \quad a_3\equiv 1, \mo{4}.\]
Diese Congruenzen ergeben deshalb folgende Resultate:
\NFolio{K79}{763}\[\EqKey{or-eq-1668-D}\begin{aligned} a & \equiv 2, \mo{4}, & \quad a_2+a_5 & \equiv 4, \mo{8}, \\ a_3 & \equiv 1, \mo{4}, & \quad a_1+a_4 & \equiv 2, \mo{8}. \end{aligned}\tag{D.}\]

Ich untersuche nun zunächst den ersten der beiden unterschiedenen Fälle, nämlich
\[\begin{aligned} a+a_1+a_2+a_3+a_4+a_5 & = 9, \\ a_2\Sic{812}+a_1^2+a_2^2+a_3^2+a_4^2+a_5^2 & = 39. \end{aligned}\]
Zerlegt man die Zahl \(39\) auf alle möglichen Weisen in die Summe von \(6\) Quadraten, und wählt man die Vorzeichen so, daß die Summe der sechs Wurzeln gleich \(9\) ist, so erhält man folgende acht verschiedene Fälle für die Werthe der Zahlen \(a\), \(a_1\), \(a_2\), \(a_3\), \(a_4\), \(a_5\), welche diesen beiden Gleichungen genügen:
\[\begin{array}{rrrrrrr} \text{1)} & +6, & +1, & +1, & +1, & 0, & 0, \\ \text{2)} & +5, & +3, & +2, & 0, & 0, & -1, \\ \text{3)} & +5, & +2, & +2, & +2, & -1, & -1, \\ \text{4)} & +5, & +2, & +2, & +1, & +1, & -2, \\ \text{5)} & +4, & +4, & +2, & +1, & -1, & -1, \\ \text{6)} & +4, & +4, & +1, & +1, & +1, & -2, \\ \text{7)} & +4, & +3, & +3, & +1, & 0, & -2, \\ \text{8)} & +3, & +3, & +2, & +2, & +2, & -3. \end{array}\]
Die Fälle \(1\), \(2\), \(5\) und \(6\) sind aber mit den für die drei graden Zahlen \(a\), \(a_2\), \(a_5\) bestehenden beiden Congruenzbedingungen \Go{or-eq-1668-D}{(D.)} unvereinbar. Ferner sind die Fälle \(3\), \(7\) und \(8\) mit den unter den drei ungraden Zahlen \(a_1\), \(a_3\), \(a_4\) bestehenden beiden Congruenzbedingungen \Go{or-eq-1668-D}{(D.)} unvereinbar. Es bleibt also nur noch der Fall \(4\) übrig, welcher mit diesen vier Congruenzbedingungen bestehen kann, wenn
\[\begin{gathered} a = -2, \quad a_1 = +1, \quad a_2 = +2, \quad a_3 = +5, \quad a_4 = +1, \\ a_5 = +2 \end{gathered}\]
genommen wird. Um zu sehen, ob diese Werthe der Aufgabe wirklich genügen, muß man zu den Gleichungen \Go{or-eq-1665-A}{(A.)} zurückgehen. Man erhält für diese Werthe:
\NFolio{K79}{764}\[\begin{aligned} & 5Q-P^2+a_1^2+a_4^2-(a-a_3)(a_1-a_4) \\ & \quad +2(aa_5+a_3a_2)+aa_3 = 118, \end{aligned}\]
sie genügen also schon der ersten dieser drei Gleichungen nicht, nach welcher dieser Ausdruck den Werth \(134\) haben muß. Es giebt also in dem ersten Hauptfalle wo \(P=9\) \(Q=39\) sein muß überhaupt keine den drei Gleichungen \Go{or-eq-1665-A}{(A.)} genügenden Zahlen.

Es bleibt nun noch übrig auch den zweiten Hauptfall zu untersuchen, wo
\[P = 53, \quad Q = 479, \quad R = 65.\]
Es sei \(m\) die kleinste der sechs Zahlen \(a\), \(a_1\), \(a_2\), \(a_3\), \(a_4\), \(a_5\); die übrigen fünf seien \(m+c_1\), \(m+c_2\), \(m+c_3\), \(m+c_4\), \(m+c_5\), so sind \(c_1\), \(c_2\), \(c_3\), \(c_4\), \(c_5\) positive Zahlen, bei welchen jedoch auch der Werth \(0\) nicht auszuschließen ist. Setzt man nun zur Abkürzung
\[\begin{aligned} & c_1+c_2+c_3+c_4+c_5 = p, \\ & c_1^2+c_2^2+c_3^2+c_4^2+c_5^2 = q, \\ & (c_1-c_2)^2+(c_1-c_3)^2+(c_1-c_4)^2+(c_1-c_5)^2+(c_2-c_3)^2 \\ & \qquad +(c_2-c_4)^2+(c_2-c_5)^2+(c_3-c_4)^2+(c_3-c_5)^2 \\ & \qquad +(c_4-c_5)^2 = r, \end{aligned}\]
so hat man
\[\begin{aligned} 53 & = 6m+p, \\ 479 & = 6m^2+2mp+q, \\ 65 & = q+r, \end{aligned}\]
und wenn man aus diesen drei Gleichungen \(p\) und \(q\) eliminirt:
\[414 = 106m-6m^2-r,\]
und weil \(p\), \(q\), \(r\) positive Zahlen sind, so ist
\[\begin{aligned} 53 & > 6m, \\ 414 & < 106m-m^2\Sic{813}, \end{aligned}\]
woraus folgt, daß \(m\) nur die drei Werthe \(m=8\), \(m=7\) und \(m=6\) erhalten kann.

Nimmt man zuerst \(m=8\), so ist für diesen Werth
\[p = 5, \quad q = 15, \quad r = 50.\] \NFolio{K79}{765}Die einzige Art wie die Zahl \(q=15\) in fünf Quadrate zerlegt werden kann ist aber
\[15 = 3^2+2^2+1^2+1^2+0^2,\]
welche, weil keine der Zahlen \(c_1\), \(c_2\), \(c_3\), \(c_4\), \(c_5\) negativ ist, nicht \(p=5\), sondern \(p=7\) giebt. Der Fall \(m=8\) giebt also keine Auflösung der Aufgabe.

Nimmt man zweitens \(m=7\), so hat man
\[p = 11, \quad q = 31, \quad r = 34.\]
Die Zahl \(q=31\) läßt sich aber nur auf folgende drei Arten als Summe von \(5\) Quadratzahlen darstellen:
\[\begin{aligned} 31 & = 5^2+2^2+1^2+1^2+0^2, \\ 31 & = 4^2+3^2+2^2+1^2+1^2, \\ 31 & = 3^2+3^2+3^2+2^2+0^2. \end{aligned}\]
Die erste derselben ist zu verwerfen, weil sie nicht \(p=11\), sondern \(p=9\) ergiebt; die zweite und dritte sind mit dieser Bedingung im Einklange und ergeben für die fünf Zahlen \(c_1\), \(c_2\), \(c_3\), \(c_4\), \(c_5\) die Werthe
\[\begin{gathered} 4, 3, 2, 1, 1, \\ 3, 3, 3, 2, 0, \end{gathered}\]
und demgemäß für die sechs Zahlen \(a\), \(a_1\), \(a_2\), \(a_3\), \(a_4\), \(a_5\) die Werthe
\[\begin{gathered} 11, 10, 9, 8, 8, 7, \\ 10, 10, 10, 9, 7, 7. \end{gathered}\]
Die ersteren sind aber mit den unter den drei graden Zahlen \(a\), \(a_2\), \(a_5\) nothwendigen beiden Congruenzbedingungen \Go{or-eq-1668-D}{(D.)} und die anderen mit den unter den drei ungraden Zahlen \(a_1\), \(a_3\), \(a_4\) nothwendig Statt habenden Congruenzbedingungen \Go{or-eq-1668-D}{(D.)} unvereinbar. Der Fall \(m=7\) giebt also ebenfalls keine Lösung der Aufgabe.

Nimmt man endlich \(m=6\), so hat man:
\[p = 17, \quad q = 59, \quad r = 6.\]
Da \(r\) eine Summe von \(10\) Quadraten ist, so ist die Zahl \(6\) als Summe von \(10\) Quadraten darzustellen, welches auf folgende zwei verschiedene Arten möglich ist:
\NFolio{K79}{766}\[\begin{aligned} 6 & = 2^2+1^2+1^2+7.0^2, \\ 6 & = 1^2+1^2+1^2+1^2+1^2+1^2+4.0^2. \end{aligned}\]
Es ist aber unmöglich, daß von den \(10\) Differenzen je zweier der fünf Größen \(c_1\), \(c_2\), \(c_3\), \(c_4\), \(c_5\), aus deren Quadraten \(r=6\) besteht, genau \(7\) gleich Null sind; denn wenn selbst vier dieser Zahlen einander gleich wären, so würden nur \(6\) dieser Differenzen gleich Null sein. Es bleibt also nur die zweite Darstellung von \(r=6\) zu betrachten, für welche \(3\) von den fünf Zahlen \(c_1\), \(c_2\), \(c_3\), \(c_4\), \(c_5\) einander gleich sein müssen und die übrigen beiden auch einander gleich und wo die Differenzen\Sic{814} der ersten drei gleichen von den anderen zwei gleichen gleich Eins ist. Da die Summe \(p\) dieser Zahlen gleich \(17\) sein muß, so genügen keine anderen Werthe der \(c_1\), \(c_2\), \(c_3\), \(c_4\), \(c_5\) als
\[4, 4, 3, 3, 3.\]
Die zugehörenden Werthe der \(6\) Zahlen \(a\), \(a_1\), \(a_2\), \(a_3\), \(a_4\), \(a_5\) sind demnach:
\[10, 10, 9, 9, 9, 6,\]
welche sich in der That den einzelnen Zahlen \(a\), \(a_1\), \(a_2\), \(a_3\), \(a_4\), \(a_5\) so zuordnen lassen, daß den vier Congruenzbedingungen \Go{or-eq-1668-D}{(D.)} genügt wird, und zwar nur auf folgende Weise:
\[a = 6, \quad a_1 = 9, \quad a_2 = 10, \quad a_3 = 9, \quad a_4 = 9, \quad a_5 = 10.\]
Aber auch diese Werthe genügen den drei Gleichungen \Go{or-eq-1665-A}{(A.)} nicht, denn man erhält für dieselben
\[\begin{gathered} 5Q-P^2+a_1^2+a_4^2-(a-a_3)(a_1-a_4)+2(aa_5+a_3a_2) \\ +aa_3 = 102, \end{gathered}\]
und nicht \(134\), welchen Werth dieser Ausdruck vermöge der ersten dieser Gleichungen haben muß.

Es ist also in allen Fällen unmöglich, die sechs Zahlen \(a\), \(a_1\), \(a_2\), \(a_3\), \(a_4\), \(a_5\) so zu bestimmen, daß sie den drei Gleichungen \Go{or-eq-1665-A}{(A.)} genügen und darum ist es unmöglich die dritte Potenz eines idealen Primfaktors der Zahl \(2\) als wirkliche complexe Zahl \(F(\eta\Sic{815})\) darzustellen; es giebt also keine niedere Potenz des idealen Primfaktors der \(2\), als die neunte, welche wirklich ist.

\selectlanguage{german}\frenchspacing
\UnitStart{35}{PAPER 35}{35. Zweiter Faktor der Klassenzahl (1871)}
\Source{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1870 (printed 1871), pp.~855--880}
\PaperTitle{Über eine Eigenschaft der Einheiten der aus den Wurzeln der Gleichung \(\alpha^{\lambda}=1\) gebildeten complexen Zahlen und über den zweiten Faktor der Klassenzahl.}
\NFolio{K80}{855}\Center{1. December. Gesammtsitzung der Akademie.}
Hr. \Name{Kummer} las: \Sp{Über eine Eigenschaft der Einheiten der aus den Wurzeln der Gleichung \(\alpha^{\lambda}=1\) gebildeten complexen Zahlen und über den zweiten Faktor der Klassenzahl.}

Die Einheiten der complexen Zahlen sind, wenn man von den einfachen Einheitswurzeln absieht, welche als Faktoren hinzutreten können, stets reale Größen. Betrachtet man eine beliebige solche Einheit mit allen ihren conjugirten zusammen, so erhält man eine Reihe von realen Größen, welche im Allgemeinen zum Theil positiv, zum Theil negativ sein werden, welche aber in dem besonderen Falle, wo die gegebene Einheit ein Quadrat ist, nothwendig alle positiv sind. Hieran knüpft sich nun die Frage, ob auch umgekehrt alle diejenigen Einheiten, welche die Eigenschaft haben, daß sie mit allen ihren conjugirten nur positive Werthe haben, vollständige Quadrate von Einheiten sein müssen, oder wenn dies nicht der Fall ist, welche weitere Bedingungen hierzu nöthig sind. Diese Frage ist es, welche ich hier für die aus \(\lambda\)ten Einheitswurzeln gebildeten complexen Zahlen erörtern will; sie hat auch darum ein besonderes Interesse, weil ihre Lösung eine neue Eigenschaft des schwer zugänglichen zweiten Faktors der Klassenzahl ergiebt, nämlich eine Bedingung seiner Theilbarkeit durch Zwei.

\NFolio{K80}{856}Es sei \(\gamma\) eine primitive Wurzel der Primzahl \(\lambda\), ferner sei \(\gamma_k\) der kleinste positive Rest von \(\gamma^{k}\), nach dem Modul \(\lambda\), und \(\alpha^{\lambda}=1\), so wird das System der conjugirten Kreistheilungseinheiten dargestellt durch
\[e_k = \frac{\alpha^{\gamma_{k+1}}-\alpha^{-\gamma_{k+1}}}{\alpha^{\gamma_k}-\alpha^{-\gamma_k}},\]
für \(k=0\), \(1\), \(2\), \(\ldots\) \(\mu-1\), wo \(\mu\), wie auch in dem Folgenden, gleich \(\frac{\lambda-1}{2}\) ist. Weil
\[\alpha = \cos \frac{2\pi}{\lambda}+i\sin \frac{2\pi}{\lambda},\]
so hat man auch
\[e_k = \frac{\sin\left(\frac{2\gamma_{k+1}\pi}{\lambda}\right)}{\sin\left(\frac{2\gamma_k\pi}{\lambda}\right)},\]
woraus man ersieht, daß \(e_k\) positiv ist, wenn \(\gamma_k\) und \(\gamma_{k+1}\) beide zugleich kleiner als \(\frac{\lambda}{2}\), oder beide zugleich größer als \(\frac{\lambda}{2}\) sind und daß \(e_k\) negativ ist, wenn von den beiden Zahlen \(\gamma_k\) und \(\gamma_{k+1}\) die eine größer als \(\frac{\lambda}{2}\), die andere aber kleiner als \(\frac{\lambda}{2}\) ist. Da
\[e e_1 e_2 \ldots e_{\mu-1} = -1\]
ist, so folgt, daß die Anzahl der negativen unter den conjugirten Kreistheilungseinheiten eine ungrade ist, daß diese also niemals alle positiv sind.

Es soll nun weiter untersucht werden, unter welchen Bedingungen eine aus den Kreistheilungseinheiten zusammengesetzte Einheit, welche sich als ein Produkt von Potenzen der conjugirten Kreistheilungseinheiten darstellt, die Eigenschaft haben kann, daß sie mit allen ihren conjugirten nur positive Werthe hat. Es sei die zu betrachtende Einheit
\[E = e^{x} e_1^{x_1} e_2^{x_2} \ldots e_{\mu-1}^{x_{\mu-1}},\] \NFolio{K80}{857}wo \(x\), \(x_1\), \(\ldots\) \(x_{\mu-1}\) irgend welche ganze Zahlen sind, so handelt es sich darum diese Exponenten so zu bestimmen, daß allgemein
\[E_k = e_k^{x} e_{k+1}^{x_1} e_{k+2}^{x_2} \ldots e_{k-1}^{x_{\mu-1}}\]
positiv sei, für jeden der Werthe \(k=0\), \(1\), \(2\), \(\ldots\) \(\mu-1\). Ich bestimme nun die Zahl \(c_k\) so, daß sie für jeden Werth des \(k\) nur einen der beiden Werthe \(0\) oder \(1\) habe und zwar:
\[\begin{aligned} & c_k = 0 \text{ für die Werthe des } k, \text{ für welche } e_k \text{ positiv,} \\ & c_k = 1 \text{ für die Werthe des } k, \text{ für welche } e_k \text{ negativ ist.} \end{aligned}\]
Die Bedingung, daß \(E_k\) positiv sei, ist alsdann gleichbedeutend mit der, daß
\[c_k x+c_{k+1}x_1+c_{k+2}x_2+\cdots+c_{k-1}x_{\mu-1}\]
eine grade Zahl ist und weil diese Bedingung für jeden der \(\mu\) Werthe des \(k\) erfüllt sein soll, so hat man das System der Congruenzen:
\[\EqKey{or-eq-1679-C}\begin{aligned} cx+c_1x_1+c_2x_2+\cdots+c_{\mu-1}x_{\mu-1} & \equiv 0, \\ c_1x+c_2x_1+c_3x_2+\cdots+cx_{\mu-1} & \equiv 0, \\ c_2x+c_3x_1+c_4x_2+\cdots+c_1x_{\mu-1} & \equiv 0, \\ \vdots\qquad\qquad\qquad\vdots\qquad & \\ c_{\mu-1}x+cx_1+c_1x_2+\cdots+c_{\mu-2}x_{\mu-1} & \equiv 0. \end{aligned} \quad \mo{2}.\tag{C.}\]
Dieses System läßt sich wie bekannt durch die \(\mu\)ten Wurzeln der Einheit auflösen; bezeichnet man mit \(w\) eine jede beliebige primitive oder nicht primitive Wurzel der Gleichung \(w^{\mu}=1\), multiplicirt diese Congruenzen der Reihe nach mit \(1\), \(w\), \(w^2\), \(\ldots\) \(w^{\mu-1}\) und addirt, so erhält man
\[\EqKey{or-eq-1679-D}\begin{gathered} (c+c_1w+c_2w^2+\cdots+c_{\mu-1}w^{\mu-1})(x+x_1w^{-1}+x_2w^{-2}+\cdots+x_{\mu-1}w) \\ \equiv 0, \mo{2}. \end{gathered}\tag{D}\]
Ich setze nun zur Abkürzung
\NFolio{K80}{858}\[c+c_1w+c_2w^2+\cdots+c_{\mu-1}w^{\mu-1} = \psi(w),\]
so ist die Determinante dieses Systems von Congruenzen gleich der vollständigen, über alle primitiven und nicht primitiven Wurzeln der Gleichung \(w^{\mu}=1\) sich erstreckenden Norm von \(\psi(w)\), welche ich durch \(N\psi(w)\) bezeichne. Wenn nun diese Determinante \(N\psi(w)\) nicht congruent Null ist, \(\mo{2}\), so müssen bekanntlich alle Werthe der Unbekannten \(x\), \(x_1\), \(\ldots\) \(x_{\mu-1}\) einzeln congruent Null sein, nach dem Modul \(2\), also die Einheit \(E\) muß in diesem Falle ein vollständiges Quadrat sein.

Wenn nur\Sic{816} \(E\) eine Einheit ist, welche sich nicht als ein Produkt von Potenzen der Kreistheilungseinheiten darstellen läßt, so läßt sich nach einem bekannten Satze doch stets eine bestimmte Potenz von \(E\) in dieser Weise ausdrücken und man hat allgemein für jede Einheit \(E\) eine Gleichung von der Form
\[E^{n} = e^{x} e_1^{x_1} e_2^{x_2} \ldots e_{\mu-1}^{x_{\mu-1}},\]
wo \(n\), \(x\), \(x_1\), \(\ldots\) \(x_{\mu-1}\) ganze Zahlen sind, deren eine man gleich Null nehmen kann, und welche nicht alle zugleich einen gemeinschaftlichen Faktor haben. Wenn nun \(N\psi(w)\) nicht durch \(2\) theilbar ist, so kann \(E^{n}\) mit seinen conjugirten nicht stets positiv sein, ohne daß \(x\), \(x_1\), \(\ldots\) \(x_{\mu-1}\) alle grade sind; alsdann muß \(n\), welches nicht mit allen diesen einen gemeinschaftlichen Faktor haben soll, ungrade sein und weil \(E^{n}\) ein Quadrat ist und \(n\) ungrade, so muß \(E\) selbst ein Quadrat sein. Man hat demnach folgenden Satz:

\LineKey{or-eq-1681-I}(I.) „Für alle diejenigen Werthe der Primzahl \(\lambda\), für welche die vollständige, über alle der Gleichung \(w^{\mu}=1\) genügenden \(\mu\) Werthe des \(w\) sich erstreckende Norm \(N\psi(w)\) nicht durch \(2\) theilbar ist, ist eine jede aus \(\lambda\)ten Einheitswurzeln gebildete Einheit, welche mit allen ihren conjugirten nur positive Werthe hat, nothwendig ein Quadrat einer Einheit.

Die Bedingung, daß die vollständige Norm \(N\psi(w)\) nicht durch Zwei theilbar sei, ist identisch mit der Bedingung, daß der erste Faktor der Klassenzahl der aus \(\lambda\)ten Einheitswurzeln gebildeten complexen Zahlen nicht durch Zwei theilbar sei. Um dies zu zeigen, verwandle ich den Ausdruck der complexen Zahl \(\psi(w)\) in folgender Weise:

\NFolio{K80}{859}Es sei \(r\) der Index von \(2\), für die primitive Wurzel \(\gamma\), oder \(\gamma^{r}\equiv 2, \mo{\lambda}\), so ist
\[\begin{aligned} & 2\gamma_k = \gamma_{k+r}, & \quad & \text{wenn } \gamma_k < \frac{\lambda}{2}, \\ & 2\gamma_k = \gamma_{k+r}+\lambda, & \quad & \text{wenn } \gamma_k > \frac{\lambda}{2}, \end{aligned}\]
also wenn \(\gamma_k\) und \(\gamma_{k+1}\) beide zugleich \(<\frac{\lambda}{2}\) oder beide zugleich \(>\frac{\lambda}{2}\) sind, d. i. wenn \(c_k=0\) ist, so hat man
\[2\gamma_k-2\gamma_{k+1} = \gamma_{k+r}-\gamma_{k+1+r},\]
wenn aber von den beiden Zahlen \(\gamma_k\) und \(\gamma_{k+1}\) die eine größer, die andere kleiner als \(\frac{\lambda}{2}\) ist, d. i. wenn \(c_k=1\) ist, so hat man
\[2\gamma_k-2\gamma_{k+1} = \gamma_{k+r}-\gamma_{k+1+r}\pm\lambda,\]
also in beiden Fällen hat man allgemein
\[2\gamma_k-2\gamma_{k+1} = \gamma_{k+r}-\gamma_{k+1+r}\pm c_k\lambda\]
und demgemäß
\[c_k\equiv \gamma_{k+r}-\gamma_{k+1+r}, \mo{2}.\]
Hieraus folgt
\[\psi(w) = \sum\limits_{0}^{\mu-1}{}_{k} c_k w^{k}\equiv \sum\limits_{0}^{\mu-1}{}_{k} (\gamma_{k+r}-\gamma_{k+1+r})w^{k}, \mo{2}.\]
und weil für jeden Werth des \(k\), \(\gamma_{k+\mu}=\lambda-\gamma_k\) und demgemäß \(\gamma_{k+\mu}-\gamma_{k+1+\mu}\equiv \gamma_k-\gamma_{k+1}, \mo{2}\), ist und \(w^{k+\mu}=w^{k}\), so kann man diese Summe auch so darstellen:
\[\EqKey{or-eq-1683-E}\psi(w)\equiv w^{-r} \sum\limits_{0}^{\mu-1}{}_{k} (\gamma_k-\gamma_{k+1})w^{k}, \mo{2}.\tag{E.}\]

Betrachtet man nun andererseits den ersten Faktor der Klassenzahl, welchen ich (Crelle's Journal Bd. 40 p. \Go{or-f-K34-110}{110}) so dargestellt habe:
\[P' = \frac{\varphi(\beta)\varphi(\beta^3)\varphi(\beta^5) \ldots \varphi(\beta^{\lambda-2})}{2^{\mu-1} \lambda^{\mu-1}},\] \NFolio{K80}{860}wo \(\beta\) eine primitive Wurzel der Gleichung \(\beta^{\lambda-1}=1\) ist und
\[\varphi(\beta) = 1+\gamma_1\beta+\gamma_2\beta^2+\cdots+\gamma_{\lambda-2}\beta^{\lambda-1}\Sic{817}\]
und welcher, wenn \(\beta\) eine jede Wurzel der Gleichung \(\beta^{\mu}=-1\) bezeichnet, auch so dargestellt werden kann:
\[P' = \frac{N\varphi(\beta)}{2^{\mu-1}\lambda^{\mu-1}},\]
wo die Norm über alle \(\mu\) Wurzeln der Gleichung \(\beta^{\mu}=-1\) sich erstreckt; so hat man zunächst
\[(1-\beta^{-1})\varphi(\beta) = \sum\limits_{0}^{\lambda-2} (\gamma_k-\gamma_{k+1})\beta^{k}\]
und weil
\[(\gamma_{k+\mu}-\gamma_{k\,1+\mu}\Sic{818})\beta^{k+\mu} = (\gamma_k-\gamma_{k+1})\beta^{k},\]
so ist
\[(1-\beta^{-1})\varphi(\beta) = 2\sum\limits_{0}^{\mu-1}{}_{k} (\gamma_k-\gamma_{k+1})\beta^{k},\]
also wenn durch \(2\) dividirt und mit \(\beta^{-r}\) multiplicirt wird:
\[\frac{1}{2}\beta^{-r}(1-\beta^{-1})\varphi(\beta) = \psi(\beta),\]
wo
\[\psi(\beta) = \beta^{-r} \sum\limits_{0}^{\mu-1} (\gamma_k-\gamma_{k+1})\beta^{k}.\]
Nimmt man nun die vollständige Norm in Beziehung auf alle Werthe, welche der Gleichung \(\beta^{\mu}=-1\) genügen, so hat man \(N(1-\beta^{-1})=2\) und demgemäß
\[\lambda^{\mu-1}P' = N\psi(\beta),\]
oder als Congruenz nach dem Modul \(2\):
\[P'\equiv N\psi(\beta), \mo{2}.\]

Die complexe Zahl \(\psi(\beta)\) hat nach dem Modul \(2\) ganz dieselben Coefficienten, als die obige complexe Zahl \(\psi(w)\). Da ferner in den beiden Gleichungen \(\mu\)ten Grades
\NFolio{K80}{861}\[\beta^{\mu} = -1 \text{ und } w^{\mu} = +1\]
alle Coëfficienten der einen den Coëfficienten der andern congruent sind, nach dem Modul \(2\), so folgt, daß auch eine jede symmetrische Funktion aller Wurzeln der Gleichung \(\beta^{\mu}=-1\) derselben symmetrischen Funktion der Wurzeln der Gleichung \(w^{\mu}=1\) congruent sein muß, nach dem Modul \(2\). Es ist daher
\[N\psi(w)\equiv N\psi(\beta)\equiv P', \mo{2}.\]
Die Bedingung, daß \(N\psi(w)\) nicht durch \(2\) theilbar sei, ist also identisch mit der, daß der erste Faktor der Klassenzahl nicht durch \(2\) theilbar sei. Der obige Satz läßt sich daher auch so aussprechen:

\LineKey{or-eq-1686-II}(II.) „Für alle diejenigen Primzahlen \(\lambda\), für welche der erste Faktor der Klassenzahl nicht durch Zwei theilbar ist, ist jede complexe Einheit, welche mit ihren conjugirten nur positive Werthe hat, ein Quadrat einer Einheit.

Hieraus ergiebt sich nun unmittelbar die Bedingung dafür, daß der zweite Faktor der Klassenzahl nicht durch \(2\) theilbar sei. Wenn nämlich der zweite Faktor der Klassenzahl durch Zwei theilbar ist, so giebt es nothwendig eine Einheit \(E\) von der Art, daß
\[E^2 = e^{x} e_1^{x_1} e_2^{x_2} \ldots e_{\mu-1}^{x_{\mu-1}},\]
wo \(x\), \(x_1\) \(\ldots\) \(x_{\mu-1}\) ganze Zahlen sind, deren eine gleich Null genommen werden kann, und welche nicht alle den gemeinschaftlichen Faktor \(2\) haben. Wenn aber der erste Faktor der Klassenzahl nicht durch \(2\) theilbar ist, so giebt es keine solche Einheit
\[e^{x} e_1^{x_1} e_2^{x_2} \ldots e_{\mu-1}^{x_{\mu-1}},\]
welche mit allen ihren conjugirten positive Werthe hat, ein solches Produkt von Potenzen von Kreistheilungseinheiten kann also nicht ein Quadrat, also nicht gleich \(E^2\) sein. Hieraus folgt:

(III.) „Der zweite Faktor der Klassenzahl ist niemals durch Zwei theilbar, wenn nicht zugleich auch der erste Faktor der Klassenzahl durch Zwei theilbar ist. \NFolio{K80}{862}Dieser Satz über die Theilbarkeit der Klassenzahl durch \(2\) ist vollkommen analog dem früher von mir bewiesenen Satze über die Theilbarkeit der Klassenzahl durch \(\lambda\).

Wenn der erste Faktor der Klassenzahl durch \(2\) theilbar ist, also die Bedingung der Gültigkeit der oben aufgestellten Sätze \Go{or-eq-1681-I}{(I.)} und \Go{or-eq-1686-II}{(II.)} nicht erfüllt ist, so giebt es stets Einheiten von der Form
\[E = e^{x} e_1^{x_1} e_2^{x_2} \ldots e_{\mu-1}^{x_{\mu-1}},\]
welche mit allen ihren conjugirten nur positive Werthe haben, ohne daß die Exponenten \(x\), \(x_1\) \(\ldots\) alle durch \(2\) theilbar sind. Eine solche Einheit \(E\) ist nur in dem Falle ein vollständiges Quadrat, wo nicht nur der erste, sondern auch der zweite Faktor der Klassenzahl durch \(2\) theilbar ist, welches im Allgemeinen nicht der Fall ist, wie die folgenden ausgeführten Beispiele zeigen.

Unter den Primzahlen \(\lambda\), welche im ersten Hundert liegen, giebt es nur eine, für welche der erste Faktor der Klassenzahl durch \(2\) theilbar ist, nämlich \(\lambda=29\). Unter den \(14\) conjugirten Kreistheilungseinheiten sind, wenn die primitive Wurzel \(\gamma=3\) zu Grunde gelegt wird, nur folgende fünf negativ:
\[e_2, e_4, e_8, e_9, e_{10},\]
es ist also
\[\begin{gathered} c_2 = c_4 = c_8 = c_9 = c_{10} = 1, \\ c = c_1 = c_3 = c_5 = c_6 = c_7 = c_{11} = c_{12} = c_3\Sic{819} = 0. \end{gathered}\]
Setzt man diese Werthe der Größen \(c\) in das System der Congruenzen \Go{or-eq-1679-C}{(C.)} ein, so erhält man durch Auflösung desselben alle Werthe der Exponenten \(x\), die demselben genügen, dargestellt durch
\[\begin{aligned} & x\equiv 1, x_1\equiv 1, x_2\equiv 1, x_3\equiv 0, x_4\equiv 1, x_5\equiv 0, x_6\equiv 0 \\ & x_7\equiv 1, x_8\equiv 1, x_9\equiv 1, x_{10}\equiv 0, x_{11}\equiv 1, x_{12}\equiv 0, x_{13}\equiv 0 \end{aligned} \quad \mo{2},\]
und durch die cyklischen Vertauschungen derselben, deren es nur \(7\) verschiedene giebt. Es folgt hieraus, daß für \(\lambda=29\) alle Einheiten, welche mit ihren conjugirten nur positive Werthe haben, durch die eine Einheit
\[E = e e_1 e_2 e_4 e_7 e_8 e_9 e_{11}\] \NFolio{K80}{863}und durch ihre conjugirten gegeben sind, wenn man von den Quadraten von Kreistheilungseinheiten absieht, welche beliebig hinzutreten können, weil die Exponenten \(x\) nur nach dem Modul \(2\) bestimmt sind. Die Ausdrücke der Kreistheilungseinheiten sind hier:
\[\begin{aligned} e & = 1+\alpha^{2}+\alpha^{-2}, \\ e_1 & = 1+\alpha^{6}+\alpha^{-6}, \\ e_2 & = 1+\alpha^{11}+\alpha^{-11}, \\ e_3 & = 1+\alpha^{4}+\alpha^{-4}, \\ e_4 & = 1+\alpha^{12}+\alpha^{-12}, \\ e_5 & = 1+\alpha^{7}+\alpha^{-7}, \\ e_6 & = 1+\alpha^{8}+\alpha^{-8}, \\ e_7 & = 1+\alpha^{5}+\alpha^{-5}, \\ e_8 & = 1+\alpha^{14}+\alpha^{-14}, \\ e_9 & = 1+\alpha^{13}+\alpha^{-13}, \\ e_{10} & = 1+\alpha^{10}+\alpha^{-10}, \\ e_{11} & = 1+\alpha+\alpha^{-1}, \\ e_{12} & = 1+\alpha^{3}+\alpha^{-3}, \\ e_{13} & = 1+\alpha^{9}+\alpha^{-9}. \end{aligned}\]
Aus diesen folgt:
\[e e_1 e_2 = -(\alpha+\alpha^{-1}), \quad e_7 e_8 e_9 = -(\alpha^{12}+\alpha^{-12}),\]
also
\[E = (\alpha+\alpha^{-1})(\alpha^{12}+\alpha^{-12})(1+\alpha+\alpha^{-1})(1+\alpha^{12}+\alpha^{-12}).\]
Die Einheit \(E\) ist, wie man hieraus ersieht, nur von den viergliedrigen Perioden der Wurzeln der Gleichung \(\alpha^{29}=1\) abhängig, bezeichnet man diese, nach der primitiven Wurzel \(\gamma=3\) geordnet, durch \(\eta\), \(\eta_1\), \(\eta_2\), \(\eta_3\), \(\eta_4\), \(\eta_5\), \(\eta_6\), so erhält man durch Ausführung der Multiplikation
\[E(\eta) = \eta_5(\eta+\eta_5+1)\]
und hieraus weiter
\[E(\eta) = 4+2\eta+\eta_1+2\eta_3+\eta_4+\eta_5+\eta_6.\] \NFolio{K80}{864}Um nun zu untersuchen, ob diese Einheit \(E(\eta)\) ein vollständiges Quadrat ist, oder ob nicht, reicht es hin von einer Congruenzbedingung nach dem Modul \(4\) Gebrauch zu machen, welche jede complexe Zahl \(f(\alpha)\) erfüllen muß, wenn sie ein vollständiges Quadrat sein soll, nämlich die Bedingung
\[f(\alpha)^2-f(\alpha^2)\equiv 0, \mo{4}.\]
Wenn nämlich \(f(\alpha)=\varphi(\alpha)^2\) ist, so ist \(f(\alpha)\equiv \varphi(\alpha^2), \mo{2}\), also \(f(\alpha)^2\equiv \varphi(\alpha^2)^2, \mo{4}\), also auch \(f(\alpha)^2\equiv f(\alpha^2), \mo{4}\). Damit \(E(\eta)\) ein Quadrat sei, muß also \(E(\eta)^2-E(\eta_3)\equiv 0, \mo{4}\), sein. Die Ausführung der Rechnung ergiebt aber
\[E(\eta)^2-E(\eta_3)\equiv 2\eta_1+2\eta_4, \mo{4},\]
also nicht \(\equiv 0\). Die Einheit \(E(\eta)\) ist also nicht ein Quadrat; also für \(\lambda=29\) ist der zweite Faktor der Klassenzahl nicht durch \(2\) theilbar.

Um noch ein zweites Beispiel dieser Art zu erhalten, habe ich auch einige Primzahlen \(\lambda\) im zweiten Hundert untersucht und unter diesen \(\lambda=113\) als eine solche gefunden, deren erster Faktor der Klassenzahl durch \(2\) theilbar ist.

Für \(\lambda=113\) wird, wenn die primitive Wurzel \(\gamma=10\) genommen wird, \(e_k\) negativ und folglich \(c_k=1\) für folgende \(29\) Werthe des \(k\):
\[\begin{aligned} k = {} & 1, 3, 4, 9, 14, 16, 17, 18, 19, 20, 22, 24, 26, 27, 30, \\ & 31, 34, 35, 36, 37, 39, 42, 44, 45, 46, 49, 50, 51, 53. \end{aligned}\]
Für die übrigen \(27\) Werthe des \(k\) ist \(c_k=0\). Die Auflösung der Congruenzen \Go{or-eq-1679-C}{(C.)} ergiebt nun folgende Werthe der Exponenten \(x\):
\[\begin{aligned} x_k\equiv 1 \text{ für } k = {} & 0, 7, 14, 21, 28, 35, 42, 49 \\ & 1, 8, 15, 22, 29, 36, 43, 50 \\ & 2, 9, 16, 23, 30, 37, 44, 51 \\ & 5, 12, 19, 26, 33, 40, 47, 54 \end{aligned}\]
für die übrigen \(24\) Werthe des \(k\) ist \(x_k\equiv 0, \mo{2}\). Setzt man nun
\NFolio{K80}{865}\[H_k = e_k e_{k+7} e_{k+14} e_{k+21} e_{k+28} e_{k+35} e_{k+42} e_{k+49},\]
so ist, abgesehen von Quadraten der Kreistheilungseinheiten,
\[E = H H_1 H_2 H_5\]
mit ihren conjugirten die einzige, als Produkt von Potenzen der Kreistheilungseinheiten darstellbare Einheit, welche nur positive Werthe hat. Um diese Einheit \(E\), welche wie man hieraus ersieht nur aus den \(7\) Perioden von je \(16\) der Wurzeln der Gleichung \(\alpha^{113}=1\) zusammengesetzt ist, die ich nach der primitiven Wurzel \(10\) geordnet mit \(\eta\), \(\eta_1\), \(\eta_2\), \(\eta_3\), \(\eta_4\), \(\eta_5\), \(\eta_6\) bezeichne,\Sic{820} bemerke ich zunächst, daß
\[e e_1 e_2 \ldots e_{51} = \frac{\alpha^{+2}-\alpha^{-2}}{\alpha-\alpha^{-1}} = \alpha+\alpha^{-1}\]
ist. Wird nun der Abkürzung wegen
\[\alpha^{\gamma^{k}}+\alpha^{-\gamma^{k}} = e_k'\]
gesetzt, und
\[\varepsilon_k = e_k' e_{k+7}' e_{k+14}' e_{k+21}' e_{k+28}' e_{k+35}' e_{k+42}' e_{k+49}',\]
so zeigt die Ausführung der Multiplikation, daß \(\varepsilon_k\) gleich dem Produkte zweier Perioden
\[\varepsilon_k = \eta_k \eta_{k+5}\]
ist, und daß durch die Einheiten \(H\), \(H_1\) \(\ldots\) ausgedrückt
\[\varepsilon_k = -H_k H_{k+1} H_{k+2}\]
ist. Hieraus folgt weiter
\[\varepsilon_1 \varepsilon_3 \varepsilon_4 \varepsilon_5 = H H_1 H_2 H_5 (H_3 H_4 H_5 H_6)^2,\]
also, wenn von dem quadratischen Faktor abgesehen wird,
\[\varepsilon_1 \varepsilon_3 \varepsilon_4 \varepsilon_5 = E\]
und durch die Perioden ausgedrückt, wird
\[\varepsilon_1 \varepsilon_3 \varepsilon_4 \varepsilon_5 = \eta_2 \eta_4 \eta_5\Sic{821} (\eta_1 \eta_3)^2,\]
also, wenn wieder von dem quadratischen Faktor abgesehen wird, \NFolio{K80}{866}stellt sich die Einheit, welche mit ihren conjugirten nur positive Werthe hat, dar als
\[E(\eta) = \eta_2 \eta_4 \eta_5 \eta_6.\]
Die Ausführung der Multiplikation ergiebt:
\[E(\eta) = 12-\eta+\eta_1+2\eta_2+\eta_4-4\eta_6.\]
Wenn diese Etnheit\Sic{822} ein Quadrat sein sollte, so müßte, wie im vorigen Beispiele gezeigt worden,
\[E(\eta)^2-E(\eta_3)\equiv 0, \mo{4}\]
sein; man findet aber
\[E(\eta)^2-E(\eta_3)\equiv 2\eta+2\eta_1+2\eta_4+2\eta_5+2\eta_6, \mo{4}.\]
Es ist also \(E(\eta)\) nicht ein Quadrat, und darum auch für \(\lambda=113\) der zweite Faktor der Klassenzahl nicht durch Zwei theilbar.

Nach dieser Methode läßt sich auch allgemein eine neue Bedingung dafür ableiten, daß der zweite Faktor der Klassenzahl durch \(2\) theilbar sei. Wenn dieser Fall statt haben soll, so muß es eine Einheit
\[E(\alpha) = e(\alpha)^{x} e(\alpha^{\gamma})^{x_1} \ldots e(\alpha^{\gamma^{\mu-1}})^{x_{\mu-1}}\]
geben, welche ein Quadrat einer Einheit ist, ohne daß die Exponenten \(x\), \(x_1\) \(\ldots\) \(x_{\mu-1}\) alle durch \(2\) theilbar sind, wenn einer derselben gleich Null genommen wird, wo \(e(\alpha)\), \(e(\alpha^{\gamma})\) \(\ldots\) \(e(\alpha^{\gamma^{\mu-1}})\) die oben mit \(e\), \(e_1\) \(\ldots\) \(e_{\mu-1}\) bezeichneten Kreistheilungseinheiten sind, also
\[e(\alpha) = \frac{\alpha^{\gamma}-\alpha^{-\gamma}}{\alpha-\alpha^{-1}}.\]
Hieraus erhält man
\[\begin{aligned} e(\alpha)^2-e(\alpha^2) & = \frac{\alpha^{2\gamma}+\alpha^{-2\gamma}-2}{\alpha^2+\alpha^{-2}-2}-\frac{\alpha^{2\gamma}-\alpha^{-2\gamma}}{\alpha^2-\alpha^{-2}} \\ & = \frac{2\left((\alpha^{2\gamma}-\alpha^{-2\gamma})(1-\alpha^{-2})-(\alpha^2-\alpha^{-2})(1-\alpha^{-2\gamma})\right)}{(\alpha^2+\alpha^{-2}-2)(\alpha^2-\alpha^{-2})} \end{aligned}\]
also wenn gesetzt wird
\NFolio{K80}{867}\[e(\alpha)^2\equiv e(\alpha^2)\left(1+2f(\alpha)\right), \mo{4},\]
so erhält man
\[f(\alpha)\equiv \frac{-1}{1-\alpha^2}+\frac{1}{1-\alpha^{2\gamma}}, \mo{2}.\]
Demnach wird
\[E(\alpha)^2\equiv E(\alpha^2)\left(1+2\left(xf(\alpha)+x_1f(\alpha^{\gamma})+\cdots+x_{\mu-1}f(\alpha^{\gamma^{\mu-1}})\right)\right), \mo{4}.\]
Wenn nun \(E(\alpha)\) ein Quadrat sein soll, so muß, wie oben gezeigt worden,
\[E(\alpha)^2\equiv E(\alpha^2). \mo{4}\]
sein, folglich auch
\[xf(\alpha)+x_1f(\alpha^{\gamma})+\cdots+x_{\mu-1}f(\alpha^{\gamma^{\mu-1}})\equiv 0, \mo{2},\]
welche Congruenz, weil sie ebenso für die \(\mu\) mit \(\alpha\) conjugirten Wurzeln \(\alpha\), \(\alpha^{\gamma}\), \(\ldots\) \(\alpha^{\gamma^{\mu-1}}\) gelten muß, ein System von \(\mu\) Congruenzen repräsentirt. Setzt man für \(f(\alpha)\) seinen Werth ein, und wendet das Summenzeichen an, so kann man dieses System von Congruenzen auch so darstellen:
\[\sum\limits_{0}^{\mu-1}{}_{k} x_k\left(\frac{-1}{1-\alpha^{2\gamma^{k}}}+\frac{1}{1-\alpha^{2\gamma^{k+1}}}\right)\equiv 0, \mo{2}.\]
Multiplicirt man nun mit \(\alpha^{-2\gamma^{h+1}}\) und summirt in Beziehung auf alle \(\lambda-1\) verschiedenen Werthe der Wurzel \(\alpha\), so hat man
\[\sum\limits_{0}^{\mu-1}{}_{k} x_k\left(\sum\nolimits_{\alpha} \frac{-\alpha^{-2\gamma^{h+1}}}{1-\alpha^{2\gamma^{k}}}+\sum\nolimits_{\alpha} \frac{\alpha^{-2\gamma^{h+1}}}{1-\alpha^{2\gamma^{k+1}}}\right)\equiv 0, \mo{2}.\]
In den beiden Summen, welche sich über alle Werthe der Wurzel \(\alpha\) erstrecken, kann man statt dieser Wurzel eine beliebige andere zu Grunde legen; setzt man daher in der ersteren Summe \(\alpha\) statt \(\alpha^{2\gamma^{k}}\) und in der anderen \(\alpha\) statt \(\alpha^{2\gamma^{k+1}}\), so erhält man
\NFolio{K80}{868}\[\sum\limits_{0}^{\mu-1}{}_{k} x_k\left(\sum\nolimits_{\alpha} \frac{-\alpha^{-\gamma^{h-k+1}}}{1-\alpha}+\sum\nolimits_{\alpha} \frac{\alpha^{-\gamma^{h-k}}}{1-\alpha}\right)\equiv 0, \mo{2}.\]
Aus der Gleichung
\[\frac{-\lambda}{1-\alpha} = \alpha+2\alpha^2+3\alpha^3+\cdots+(\lambda-1)\alpha^{\lambda-1},\]
welche auch so dargestellt werden kann:
\[\frac{-\lambda}{1-\alpha} = \alpha+\gamma_1\alpha^{\gamma}+\gamma_2\alpha^{\gamma^2}+\cdots+\gamma_{\lambda-2}\alpha^{\gamma^{\lambda-2}},\]
folgt aber, wenn mit \(\alpha^{-\gamma^{n}}\) multiplicirt und in Beziehung auf alle \(\lambda-1\) verschiedenen Werthe der Wurzel \(\alpha\) der Gleichung \(\alpha^{\lambda-1}+\alpha^{\lambda-2}+\cdots+\alpha+1=0\) summirt wird:
\[-\lambda\sum\nolimits_{\alpha} \frac{\alpha^{-\gamma^{n}}}{1-\alpha} = -1-\gamma_1-\gamma_2-\cdots-\gamma_{\lambda-2}+\lambda\gamma_n\]
und weil
\[1+\gamma_1+\gamma_2+\cdots+\gamma_{\lambda-2} = \frac{\lambda(\lambda-1)}{2},\]
so folgt, wenn durch \(\lambda\) dividirt wird:
\[\sum\nolimits_{\alpha} \frac{\alpha^{-\gamma^{n}}}{1-\alpha} = \frac{\lambda-1}{2}-\gamma_n.\]
Macht man von dieser Summation Gebrauch, so hat man:
\[\sum\limits_{0}^{\mu-1}{}_{k} x_k(\gamma_{h-k+1}-\gamma_{h-k})\equiv 0, \mo{2}.\]
Durch Multiplikation mit \(w^{-h}\), wo \(w\) eine jede primitive oder nicht primitive Wurzel der Gleichung \(w^{\mu}=1\) bezeichnet und durch Summation in Beziehung auf die Werthe \(h=k\), \(k+1\), \(\ldots\) \(k+\mu-1\) wird dieses System von \(\mu\) Congruenzen in folgende Form gebracht:
\[\sum\limits_{0}^{\mu-1}{}_{k} \sum\limits_{k}^{k+\mu-1}{}_{h} (\gamma_{h-k+1}-\gamma_{h-k})w^{-h+k}x_k w^{-k}\equiv 0, \mo{2},\] \NFolio{K80}{869}woraus endlich, wenn \(h\) in \(h+k\) verwandelt wird, folgt
\[\sum\limits_{0}^{\mu-1}{}_{h} (\gamma_{h+1}-\gamma_h)w^{-h}.\sum\limits_{0}^{\mu-1}{}_{k} x^{k}\Sic{823}w^{-k}\equiv 0, \mo{2}.\]
Nach der oben gegebenen Congruenz \Go{or-eq-1683-E}{(E.)} ist aber
\[\sum\limits_{0}^{\mu-1}{}_{h} (\gamma_{h+1}-\gamma_h)w^{-h}\equiv -w^{-r}\psi(w^{-1}), \mo{2},\]
also hat man
\[\EqKey{or-eq-1693-F}\psi(w^{-1}).\sum\limits_{0}^{\mu-1}{}_{k} x_k w^{-k}\equiv 0, \mo{2},\tag{F.}\]
als neue Bedingung für die Bestimmung der Exponenten \(x\), \(x_1\) \(\ldots\) \(x_{\mu-1}\), während die nach der anderen Methode gefundene bei \Go{or-eq-1679-D}{(D.)} aufgestellte
\[\psi(w).\sum\limits_{0}^{\mu-1}{}_{k} x_k w^{-k}\equiv 0, \mo{2},\]
war. Die schon oben hieraus abgeleitete nothwendige Bedingung dafür, daß nicht alle Exponenten \(x\), \(x_1\) \(\ldots\) \(x_{\mu-1}\) congruent Null sein müssen, nach dem Modul \(2\), daß also der zweite Faktor der Klassenzahl durch \(2\) theilbar sein könne, nämlich daß die vollständige Norm von \(\psi(w)\) durch \(2\) theilbar sein muß, läßt sich aber auch so aussprechen, daß die complexe Zahl \(\psi(w)\) einen complexen (idealen) Primfaktor von \(2\) enthalten muß. Die Vergleichung der Congruenz \Go{or-eq-1693-F}{(F.)} mit der obigen \Go{or-eq-1679-D}{(D.)} ergiebt nun, daß die complexe Zahl \(\psi(w^{-1})\) \Sp{denselben} complexen Primfaktor von \(2\) enthalten muß als \(\psi(w)\). Also

(IV.) „Wenn der zweite Faktor der Klassenzahl durch Zwei theilbar ist, so enthält die complexe Zahl \(\psi(w^{-1})\) nothwendig \Sp{denselben} complexen Primfaktor von Zwei, welchen \(\psi(w)\) enthält.

\noindent Es ist leicht zu erkennen, daß die nothwendige Bedingung dieses Satzes für die Werthe \(\lambda=29\) und \(\lambda=113\) nicht erfüllt ist, daß also der zweite Faktor der Klassenzahl für dieselben nicht durch Zwei theilbar ist, was oben durch specielle Ausrechnungnachgewiesen\Sic{824} worden ist.

\NFolio{K80}{870}Die Methode, nach welcher diese nothwendige Bedingung der Theilbarkeit des zweiten Faktors der Klassenzahl durch \(2\) gefunden worden ist, läßt sich mit demselben Erfolge auch auf die Theilbarkeit dieses zweiten Faktors der Klassenzahl durch irgend eine ungrade von \(\lambda\) verschiedene Primzahl \(q\) anwenden. Es muß hier die Einheit
\[E(\alpha) = e(\alpha)^{x} e(\alpha^{\gamma})^{x_1} \ldots e(\alpha^{\gamma^{\mu-1}})^{x_{\mu-1}}\]
eine \(q\)te Potenz einer Einheit sein, ohne daß die Exponenten \(x\), \(x_1\) \(\ldots\) \(x_{\mu-1}\) alle durch \(q\) theilbar sind, wenn einer derselben gleich Null genommen wird. Eine nothwendige Bedingung dafür, daß \(E(\alpha)\) eine \(q\)te Potenz sei, ist aber
\[E(\alpha)^{q}\equiv E(\alpha^{q}), \mo{q^2};\]
denn setzt man \(E(\alpha)=\psi(\alpha)^{q}\), so hat man bekanntlich
\[\psi(\alpha)^{q}\equiv \psi(\alpha^{q}), \mo{q}\]
oder
\[\psi(\alpha)^{q} = \psi(\alpha^{q})+q\chi(\alpha),\]
und wenn man diese Gleichung auf beiden Seiten zur \(q\)ten Potenz erhebt und die Vielfachen von \(q^2\) wegläßt, so hat man
\[\psi(\alpha)^{q^2}\equiv \psi(\alpha^{q})^{q}, \mo{q^2},\]
und wenn für \(\psi(\alpha)^{q}\) sein Werth \(E(\alpha)\) und für \(\psi(\alpha^{q})^{q}\) ebenso \(E(\alpha^{q})\) zurückgesetzt wird, so erhält man die aufgestellte Congruenz.

Um dieselbe anzuwenden, ist zunächst die \(q\)te Potenz von
\[e(\alpha) = \frac{\alpha^{\gamma}-\alpha^{-\gamma}}{\alpha-\alpha^{-1}}\]
nach dem Modul \(q^2\) zu entwickeln. Erhebt man \(\alpha-\alpha^{-1}\) zur \(q\)ten Potenz, so erhält man
\[(\alpha-\alpha^{-1})^{q}\equiv \alpha^{q}-\alpha^{-q}+q\varphi(\alpha), \mo{q^2},\]
wo
\NFolio{K80}{871}\[\varphi(\alpha)\equiv \alpha^{q-2}-\alpha^{-(q-2)}+\frac{1}{2}(\alpha^{q-4}-\alpha^{-(q-4)})+\cdots+\frac{1}{\frac{q-1}{2}}(\alpha-\alpha^{-1}), \mo{q},\]
und demnach
\[e(\alpha)^{q}\equiv \frac{\alpha^{q\gamma}-\alpha^{-q\gamma}+q\varphi(\alpha^{\gamma})}{\alpha^{q}-\alpha^{-q}+q\varphi(\alpha)}, \mo{q^2},\]
welches man auch in folgende Form setzen kann:
\[e(\alpha)^{q}\equiv e(\alpha^{q})\left(1+qf(\alpha)\right), \mo{q^2},\]
wo
\[f(\alpha)\equiv \frac{\varphi(\alpha)}{\alpha^{q}-\alpha^{-q}}-\frac{\varphi(\alpha^{\gamma})}{\alpha^{q\gamma}-\alpha^{-q\gamma}}, \mo{q}.\]
Hieraus folgt ohne Schwierigkeit
\[E(\alpha)^{q}\equiv E(\alpha^{q})\left(1+qF(\alpha)\right), \mo{q^2},\]
wo
\[F(\alpha)\equiv xf(\alpha)+x_1f(\alpha^{\gamma})+\cdots+x_{\mu-1}f(\alpha^{\gamma^{\mu-1}}), \mo{q},\]
und weil
\[E(\alpha)^{q}\equiv E(\alpha^{q}), \mo{q^2}\]
sein soll, so folgt hieraus
\[F(\alpha)\equiv 0, \mo{q}.\]
Die complexe Zahl \(F(\alpha)\) hat die Eigenschaft, daß sie unverändert bleibt, wenn \(\alpha\) in \(\alpha^{-1}\) verwandelt wird, sie enthält daher nur die zweigliedrigen Perioden und kann in die Form gesetzt werden:
\[F(\alpha) = C(\alpha+\alpha^{-1})+C_1(\alpha^{\gamma}+\alpha^{-\gamma})+\cdots+C_{\mu-1}(\alpha^{\gamma^{\mu-1}}+\alpha^{-\gamma^{\mu-1}}).\]
Die Bedingung, daß \(F(\alpha)\) congruent Null sei, nach dem Modul \(q\), erfordert also, daß die Coefficienten \(C\), \(C_1\) \(\ldots\) \(C_{\mu-1}\) alle einzeln congruent Null seien nach dem Modul \(q\). Multiplicirt man \(F(\alpha)\) mit \(\alpha^{\gamma^{h}}+\alpha^{-\gamma^{h}}-2\) und nimmt die Summe in Beziehung auf alle \(\lambda-1\) verschiedenen Wurzeln \(\alpha\), so erhält man
\NFolio{K80}{872}\[2\lambda C_h = \sum\nolimits_{\alpha} (\alpha^{\gamma^{h}}+\alpha^{-\gamma^{h}}-2)F(\alpha).\]
Multiplicirt man nun weiter mit \(w^{h}\), wo \(w\) eine jede beliebige Wurzel der Gleichung \(w^{\mu}=1\) bezeichnet, mit alleiniger Ausnahme von \(w=1\), und nimmt die Summe für \(h=0\), \(1\), \(2\), \(\ldots\) \(\mu-1\), so erhält man
\[2\lambda\sum\limits_{0}^{\mu-1}{}_{h} C_h w^{h} = \sum\nolimits_{\alpha} \sum\limits_{0}^{\mu-1}{}_{h} (\alpha^{\gamma^{h}}+\alpha^{-\gamma^{h}})w^{h}F(\alpha).\]
Es ist aber
\[\sum\limits_{0}^{\mu-1}{}_{h} (\alpha^{\gamma^{h}}+\alpha^{-\gamma^{h}})w^{h} = \sum\limits_{0}^{\lambda-2}{}_{h} \alpha^{\gamma^{h}}w^{h} = (w,\alpha)\]
die bekannte Lagrangesche Resolvente der Kreistheilung, also
\[2\lambda\sum\limits_{0}^{\mu-1}{}_{h} C_h w^{h} = \sum\nolimits_{\alpha} (w,\alpha)F(\alpha).\]
Setzt man nun den oben gegebenen Werth des \(F(\alpha)\), und in demselben den Werth des \(f(\alpha)\) ein und bemerkt, daß nach einer bekannten Eigenschaft der Lagrangeschen Resolvente der Kreistheilung
\[(w,\alpha) = w^{k}(w,\alpha^{\gamma^{k}}) = w^{k+1}(w,\alpha^{\gamma^{k+1}}),\]
so erhält man:
\[\begin{aligned} & 2\lambda\sum\limits_{0}^{\mu-1}{}_{h} C_h w^{h} = \\ & \sum\limits_{0}^{\mu-1}{}_{k} \sum\nolimits_{\alpha} \frac{x_k w^{k}(w,\alpha^{\gamma^{k}})\varphi(\alpha^{\gamma^{k}})}{\alpha^{p\gamma^{k}}-\alpha^{-p\gamma^{k}}}\Sic{825}-\sum\limits_{0}^{\mu-1}{}_{k} \sum\nolimits_{\alpha} \frac{x_k w^{k+1}(w,\alpha^{\gamma^{k+1}})\varphi(\alpha^{\gamma^{k+1}})}{\alpha^{p\gamma^{k+1}}-\alpha^{-p\gamma^{k+1}}}\Sic{826}. \end{aligned}\]
Setzt man in der ersten dieser beiden Summen \(\alpha\) statt \(\alpha^{\gamma^{k}}\) und in der zweiten \(\alpha\) statt \(\alpha^{\gamma^{k+1}}\), wodurch nichts geändert wird, weil alle Werthe des \(\alpha\) genau dieselben sind, als alle Werthe des \(\alpha^{\gamma^{k}}\) oder \(\alpha^{\gamma^{k+1}}\), so wird:
\[2\lambda\sum\limits_{0}^{\mu-1}{}_{h} C_h w^{h} = (1-w)\sum\limits_{0}^{\mu-1}{}_{k} x_k w^{k}.\sum\nolimits_{\alpha} \frac{(w,\alpha)\varphi(\alpha)}{a^{q}-\alpha^{-q}}\Sic{827}.\]
Ich setze nun
\NFolio{K80}{873}\[2\lambda\Psi(w) = \sum\nolimits_{\alpha} \frac{(w,\alpha)\varphi(\alpha)}{\alpha^{q}-\alpha^{-q}},\]
so ist, wenn für \(\varphi(\alpha)\) der oben angegebene Werth eingesetzt wird
\[2\lambda\Psi(w) = \sum\limits_{0}^{\mu-1}{}_{h} \sum\limits_{1}^{\frac{q-1}{2}}{}_{i} \frac{w^{h}}{i} \sum\nolimits_{\alpha} \frac{(\alpha^{\gamma^{h}}+\alpha^{-\gamma^{h}})(\alpha^{q-2i}-\alpha^{-(q-2i)})}{\alpha^{q}-\alpha^{-q}}.\]
Um den einfachsten Ausdruck des \(\Psi(w)\) zu finden, betrachte ich die allgemeine Summe
\[S = \sum\nolimits_{\alpha} \frac{(\alpha^{c}+\alpha^{-c})(\alpha^{b}-\alpha^{-b})}{\alpha^{a}-\alpha^{-a}},\]
ich setze in derselben \(\alpha\) statt \(\alpha^{a}\) und bezeichne mit \(\left|\frac{b}{a}\right|\) die kleinste positive Wurzel der Congruenz
\[ax\equiv b, \mo{\lambda},\]
so wird
\[S = \sum\nolimits_{\alpha} \frac{\left(\alpha^{\left|\frac{c}{a}\right|}+\alpha^{-\left|\frac{c}{a}\right|}\right)\left(\alpha^{\left|\frac{b}{a}\right|}-\alpha^{-\left|\frac{b}{a}\right|}\right)}{\alpha-\alpha^{-1}}\]
und weil
\[\frac{\alpha^{\left|\frac{b}{a}\right|}-\alpha^{-\left|\frac{b}{a}\right|}}{\alpha-\alpha^{-1}} = \alpha^{\left|\frac{b}{a}\right|-1}+\alpha^{\left|\frac{b}{a}\right|-3}+\cdots+\alpha^{-\left|\frac{b}{a}\right|+3}+\alpha^{-\left|\frac{b}{a}\right|+1},\]
so erhält man
\[S = \sum\nolimits_{\alpha} \left\{\begin{aligned} & \alpha^{\left|\frac{b}{a}\right|+\left|\frac{c}{a}\right|-1}+\alpha^{\left|\frac{b}{a}\right|+\left|\frac{c}{a}\right|-3}+\cdots+\alpha^{-\left|\frac{b}{a}\right|+\left|\frac{c}{a}\right|+1} \\ & +\alpha^{\left|\frac{b}{a}\right|-\left|\frac{c}{a}\right|-1}+\alpha^{\left|\frac{b}{a}\right|-\left|\frac{c}{a}\right|-3}+\cdots+\alpha^{-\left|\frac{b}{a}\right|-\left|\frac{c}{a}\right|+1} \end{aligned}\right\}\]
Die in Beziehung auf alle Werthe des \(\alpha\) zu nehmenden Summen der einzelnen Theile, deren Anzahl gleich \(2\left|\frac{b}{a}\right|\) ist, werden, wenn \NFolio{K80}{874}der Exponent der Potenz von \(\alpha\) nicht durch \(\lambda\) theilbar ist, gleich \(-1\), wenn aber dieser Exponent durch \(\lambda\) theilbar ist, so geben sie \(\lambda-1\). Es wird aber einer der Exponenten in der ersten Zeile und zugleich der entsprechende gleiche, aber negative Exponent der zweiten Zeile nur in folgenden zwei Fällen durch \(\lambda\) theilbar: erstens wenn \(\left|\frac{b}{a}\right|+\left|\frac{c}{a}\right|\) grade ist und größer als \(\lambda\), zweitens wenn \(\left|\frac{b}{a}\right|-\left|\frac{c}{a}\right|\) ungrade ist und größer als Null. Da der erste Fall auch \(\left|\frac{b}{a}\right|-\left(\lambda-\left|\frac{c}{a}\right|\right)\) ungrade und größer als Null ausgesprochen werden kann, oder was dasselbe ist, \(\left|\frac{b}{a}\right|-\left|\frac{-c}{a}\right|\) ungrade und größer als Null, da ferner die eine der beiden Zahlen \(\left|\frac{b}{a}\right|-\left|\frac{c}{a}\right|\) und \(\left|\frac{b}{a}\right|-\left|\frac{-c}{a}\right|\) stets grade, die andere aber ungrade ist, so erhält man folgenden Werth der Summe \(S\):
\[S = 2\lambda\varepsilon-2\left|\frac{b}{a}\right|,\]
wo \(\varepsilon=1\) ist, wenn die ungrade der beiden Zahlen \(\left|\frac{b}{a}\right|-\left|\frac{c}{a}\right|\) und \(\left|\frac{b}{a}\right|-\left|\frac{-c}{a}\right|\) positiv ist, und wo im entgegengesetzten Falle \(\varepsilon\) den Werth Null hat.

Um dieses Resultat auf den vorliegenden Ausdruck des \(\Psi(w)\) anzuwenden, nehme ich \(a=q\), \(b=q-2i\), \(c=\gamma^{h}\), so wird
\[\left|\frac{b}{a}\right| = \left|\frac{q-2i}{q}\right|, \quad \left|\frac{c}{a}\right| = \left|\frac{\gamma^{h}}{q}\right| = \gamma_{h-\varrho},\]
wenn \(q\equiv \gamma^{\varrho}, \mo{\lambda}\) ist. Es wird demnach
\[2\lambda\Psi(w) = \sum\limits_{0}^{\mu-1}{}_{h} \sum\limits_{1}^{\frac{q-1}{2}}{}_{i} \frac{w^{h}}{i}\left(2\lambda\varepsilon-2\left|\frac{q-2i}{q}\right|\right)\]
und weil \(\left|\frac{q-2i}{q}\right|\) von \(h\) unabhängig und \(\sum\limits_{0}^{\mu-1}{}_{h} w^{h}=0\) ist, so fällt \NFolio{K80}{875}dieser Theil weg und man hat, wenn der gemeinschaftliche Factor \(2\lambda\) weggehoben wird:
\[\Psi(w) = \sum\limits_{0}^{\mu-1}{}_{h} \sum\limits_{1}^{\frac{q-1}{2}}{}_{i} \frac{\varepsilon w^{h}}{i}.\]
Die Größe \(\varepsilon\) hat nur die beiden Werthe \(1\) und \(0\) und zwar ist, wenn \(\left|\frac{q-2i}{q}\right|\) einfach durch \(\nu_i\) bezeichnet wird, \(\varepsilon=1\), wenn von den beiden Zahlen \(\nu_i-\gamma_{h-\varrho}\) und \(\nu_i-\gamma_{h-\varrho+\mu}\), deren eine nothwendig grade, die andere ungrade ist, die ungrade zugleich positiv ist, im entgegengesetzten Falle ist \(\varepsilon=0\). Setzt man \(\gamma_{h-\varrho}=n\), so wird \(h-\varrho\equiv \operatorname{ind} n, \mo{\lambda-1}\), setzt man ferner \(\gamma_{h-\varrho+\mu}=n'\), so wird \(h-\varrho+\mu\equiv \operatorname{ind} n', \mo{\lambda-1}\), also \(\operatorname{ind} n'\equiv \operatorname{ind} n, \mo{\mu}\), also wenn man von der in Beziehung auf \(h\) zu nehmenden Summe nur diejenigen Glieder beibehält, für welche \(\varepsilon\) nicht gleich \(0\), sondern gleich \(1\) ist, so hat man:
\[\Psi(w) = w^{\varrho} \sum\limits_{1}^{\frac{q-1}{2}}{}_{i} \frac{1}{i}(w^{\operatorname{ind}(\nu_i-1)}+w^{\operatorname{ind}(\nu_i-3)}+w^{\operatorname{ind}(\nu_i-5)}+\cdots),\tag{G.}\]
welche Reihe, wenn \(\nu_i\) grade ist, bis zu dem Gliede \(w^{\operatorname{ind}(1)}\), und wenn \(\nu_i\) ungrade ist, bis zum Gliede \(w^{\operatorname{ind}(2)}\) fortzusetzen ist.

Die nothwendige Bedingung dafür, daß die zusammengesetzte Kreistheilungseinheit \(E(\alpha)\) eine \(q\)te Potenz einer Einheit sei, welche oben darauf zurückgeführt ist, daß die Coëfficienten \(C_h\) alle congruent Null, \(\mo{p}\Sic{828}\), sein müssen, stellt sich demnach dar, als:
\[\Psi(w).\sum\limits_{0}^{\mu-1}{}_{k} x_k w^{k}\Sic{829}, \mo{q},\tag{H.}\]
welche Congruenz für jeden Werth der Wurzel \(w\) der Gleichung
\[w^{\mu-1}+w^{\mu-2}+\cdots+w+1 = 0\]
Statt haben muß. Es folgt hieraus, daß wenn \(\Psi(w)\) keinen complexen (idealen) Primfaktor des \(q\) enthält, also die vollständige Norm \(N\Psi(w)\) nicht durch \(q\) theilbar ist, nothwendig der andere Faktor \(\sum\limits_{0}^{\mu-1}{}_{k} x_k w^{k}\) alle complexen Primfaktoren des \(q\) enthalten und \NFolio{K80}{876}folglich durch \(q\) theilbar sein muß, für jeden der \(\mu-1\) Werthe des \(w\). Die aus den Wurzeln \(w\) der Gleichung \(w^{\mu-1}+w^{\mu-2}+\cdots+w+1=0\) gebildete complexe Zahl \(\sum\limits_{0}^{\mu-1}{}_{k}\, x_k w^k\), welche vermittelst dieser Gleichung auf den \(\mu-2\)ten Grad erniedrigt wird, kann aber nicht für alle Wurzeln \(w\) congruent Null sein, nach dem Modul \(q\), wenn nicht die \(\mu-1\) Coëfficienten \(x-x_{\mu-1}\), \(x_1-x_{\mu-1}\), \(\ldots\) \(x_{\mu-2}-x_{\mu-1}\) einzeln congruent Null sind, oder, was dasselbe ist, wenn nicht die \(\mu\) Exponenten \(x\), \(x_1\), \(\ldots\) \(x_{\mu-1}\) alle einer und derselben Zahl congruent sind, für welche man auch die Null nehmen kann, weil man einen beliebigen derselben gleich Null setzen kann. Also:

(V.) „Wenn die Einheit
\[E(\alpha)=e(\alpha)^{x}e(\alpha^{\gamma})^{x_1}\ldots e(\alpha^{\gamma^{\mu-1}})^{x_{\mu-1}}\]
eine \(q\)te Potenz einer anderen, fundamentaleren Einheit ist, so daß die Exponenten \(x\), \(x_1\) \(\ldots\) \(x_{\mu-1}\) der Kreistheilungseinheiten nicht alle congruent Null sind, nach dem Modul \(q\), wenn einer derselben \(=0\) genommen wird, so muß die complexe Zahl \(\Psi(w)\) einen complexen (idealen) Primfaktor von \(q\) enthalten und demgemäß die vollständige Norm von \(\Psi(w)\) durch \(q\) theilbar sein.

Hieraus folgt sodann unmittelbar der Satz:

(VI.) „Eine ungrade Primzahl \(q\) kann nicht Theiler des zweiten Faktors der Klassenzahl sein, wenn nicht die complexe Zahl \(\Psi(w)\) einen complexen Primfaktor von \(q\) enthält, also die vollständige Norm von \(\Psi(w)\) durch \(q\) theilbar ist.

Wenn die für die Theilbarkeit des zweiten Faktors der Klassenzahl durch die Primzahl \(q\) nothwendige, aber nicht hinreichende Bedingung erfüllt ist, daß \(\Psi(w)\) einen idealen Primfaktor von \(q\) enthält, so kann der Fall eintreten, daß dieser Primfaktor des \(q\) in \(\Psi(w)\) nicht für die primitiven Wurzeln \(w\) der Gleichung \(w^{\mu}=1\) vorhanden ist, sondern für gewisse nicht primitive Wurzeln, welche der Gleichung niederen Grades \(w'^{m}=1\) angehören, wo \(m\) ein Factor von \(\mu\) ist. Es sei \(\mu=mm'\) und die Norm von \(\Psi(w')\), für \NFolio{K80}{877}alle primitiven Wurzeln der Gleichung \(w'^{m}=1\) sei durch \(q\) theilbar, so zeigt die Congruenz
\[\Psi(w).\sum\limits_{0}^{\mu-1}{}_{k}\, x_k w^k\equiv 0, \mo{q},\]
daß für alle diejenigen Werthe des \(w\), für welche \(\Psi(w)\) keinen complexen Primfaktor des \(q\) enthält, \(\sum\limits_{0}^{\mu-1}{}_{k}\, x_k w^k\) congruent Null sein muß, nach dem Modul \(q\). Es sind dies die Werthe des \(w\), welche der Gleichung \(w^{mm'}=1\) genügen, ohne der Gleichung \(w^{m}=1\) zu genügen, also die Werthe des \(w\), welche der Gleichung
\[\frac{1-w^{mm'}}{1-w^{m}}=1+w^{m}+w^{2m}+\cdots+w^{(m'-1)m}=0\]
genügen. Hieraus schließt man, daß
\[\sum\limits_{0}^{\mu-1}{}_{k}\, x_k w^k\equiv (1+w^{m}+w^{2m}+\cdots+w^{(m'-1)m})F(w)\]
sein muß, wo \(F(w)\) nur bis zum Grade \(m-1\) in \(w\) aufsteigt und hieraus folgert man weiter, daß
\[x_k\equiv x_{k+m}\equiv x_{k+2m}\ldots\equiv x_{k+(m'-1)m}, \mo{q},\]
sein muß. Man hat daher folgenden Satz:

\LineKey{or-eq-1704-VII}(VII.) „Wenn die complexe Zahl \(\Psi(w)\) nicht für die primitiven Wurzeln \(w\) der Gleichung \(w^{\mu}=1\), sondern für die primitiven Wurzeln der Gleichung \(w^{m}=1\), wo \(\mu=mm'\), einen idealen Primfaktor von \(q\) enthält, so kann die fundamentalere Einheit, deren \(q\)te Potenz sich als Produkt von Potenzen der Kreistheilungseinheiten ausdrücken läßt, nur die \(m\) Perioden von je \(2m'\) Gliedern der Wurzeln der Gleichung \(\alpha^{\lambda}=1\) enthalten.

Ein einfaches Beispiel für den Fall, wo der zweite Faktor der Klassenzahl nicht gleich Eins ist, ist \(\lambda=229\). Für diesen Werth des \(\lambda\) haben schon die aus den zwei Perioden von je 114 Gliedern gebildeten complexen Zahlen drei verschiedene Klassen, \NFolio{K80}{878}welche durch die drei verschiedenen quadratischen Formen \(x^2+xy-57y^2\), \(3x^2+xy-19y^2\) und \(3x^2-xy-19y^2\) repräsentirt werden. Der zweite Faktor der Klassenzahl muß darum für \(\lambda=229\) durch drei theilbar sein. Bezeichnet man die beiden je 114 Glieder enthaltenden Perioden mit \(\eta\) und \(\eta_1\), so findet man die aus der Entwickelung des Produktes \(e e_2 e_4\ldots e_{112}\) zu bildende Kreistheilungseinheit gleich
\[1823+226\eta=(8+\eta)^3.\]
Die vollständige Norm der complexen Zahl \(\Psi(w)\) ist hier in der That durch 3 theilbar, da für den Werth \(w=-1\) \(\Psi(w)=6\) wird. Die fundamentalere Einheit \(8+\eta\), deren dritte Potenz sich durch die Kreistheilungseinheit ausdrücken läßt, enthält auch, wie der letzte Satz es verlangt, nur die 2 Perioden von je 114 Gliedern.

Der Werth \(\lambda=257\) giebt ein zweites Beispiel derselben Art, wo der zweite Faktor der Klassenzahl durch 3 theilbar ist.

Ein Beispiel anderer Art giebt \(\lambda=163\). Dasselbe ist darum besonders bemerkenswerth, weil hier nicht wie im vorigen Beispiele die quadratische Form, sondern die cubische Form, in welche die Normform gesetzt werden kann, bewirkt, daß der zweite Faktor der Klassenzahl nicht gleich Eins ist, sondern durch Zwei theilbar. Für \(\lambda=163\) und für die primitive Wurzel \(\gamma=70\) des Canon arithmeticus erhält man den Werth der bei \Go{or-eq-1683-E}{(E.)} gegebenen complexen Zahl \(\Psi\Sic{830}(w)\):
\[\psi(w)\equiv w^{-71}\left\{\begin{aligned}&1+w^{6}+w^{8}+w^{9}+w^{10}+w^{12}+w^{14}\\&+w^{16}+w^{18}+w^{19}+w^{21}+w^{23}+w^{24}+w^{25}\\&+w^{30}+w^{31}+w^{35}+w^{38}+w^{44}+w^{46}+w^{47}\\&+w^{51}+w^{52}+w^{55}+w^{58}+w^{59}+w^{61}+w^{62}\\&+w^{63}+w^{64}+w^{65}+w^{66}+w^{67}+w^{74}+w^{76}\end{aligned}\right. \mo{2}\]
wo \(w\) eine beliebige primitive oder nicht primitive Wurzel der Gleichung \(w^{81}=1\) ist. Nimmt man nun für \(w\) eine dritte Wurzel der Einheit, so daß \(w^3=1\) ist, so erhält man
\NFolio{K80}{879}\[\psi(w)\equiv 13+11w+11w^2, \mo{2},\]
also
\[\psi(w)\equiv 0, \mo{2}.\]
Es sind also hier die beiden nothwendigen Bedingungen der Theilbarkeit des zweiten Faktors der Klassenzahl durch 2 erfüllt, daß \(\Psi\Sic{831}(w)\) einen complexen Faktor von 2 enthalte, und daß \(\Psi\Sic{832}(w^{-1})\) eben denselben enthalte. Der zweite Faktor der Klassenzahl \Sp{kann} also für \(\lambda=163\) durch 2 theilbar sein. Daß dies auch wirklich der Fall ist, wird nun aus der Betrachtung der Kreistheilungseinheiten nachgewiesen, welche in der That als Quadrate von fundamentaleren Einheiten sich darstellen. Diese Einheiten können hier, nach dem oben bewiesenen Satze \Go{or-eq-1704-VII}{(VII.)} nur die drei Perioden von je 54 Gliedern enthalten. Werden dieselben, nach der primitiven Wurzel \(\gamma=70\) geordnet, mit \(\eta\), \(\eta_1\), \(\eta_2\) bezeichnet, so hat man für die Rechnung mit denselben die Formeln
\[\begin{aligned}\eta^2&=54+20\eta+16\eta_1+17\eta_2,\\ \eta\eta_1&=16\eta+17\eta_1+21\eta_2,\\ \eta\eta_2&=17\eta+21\eta_1+16\eta_2.\end{aligned}\]
Als das System der unabhängigen Kreistheilungseinheiten kann hier gewählt werden:
\[e_k=\alpha^{\gamma^{k}}+\alpha^{-\gamma^{k}}.\]
Bildet man nun das Produkt
\[E=-e.e_3.e_6\ldots e_{78},\]
so erhält man nach Ausführung der Multiplikation, die aus den 3 Perioden von je 54 Gliedern gebildete Kreistheilungseinheit
\[E=-63\eta-62\eta_1-49\eta_2,\]
welche, wenn ihre conjugirten mit \(E_1\) und \(E_2\) bezeichnet werden,
\[E.E_1E_2=+1\] \NFolio{K80}{880}giebt. Die nothwendige und zugleich auch hinreichende Bedingung dafür, daß für \(\lambda=163\) der zweite Faktor der Klassenzahl durch 2 theilbar sei, ist nun die, daß die zusammengesetzte Kreistheilungseinheit
\[E^{x}.E_1^{x_1}E_2^{x_2}\]
gleich einem Quadrate einer Einheit sei, für irgend welche Werthe der \(x\), \(x_1\), \(x_2\), welche nur gleich 0 oder 1 zu nehmen sind. Es ist aber hier schon \(E\) selbst ein vollständiges Quadrat, denn man hat
\[-63\eta-62\eta_1-49\eta_2=(5+\eta_2)^2,\]
wie vermittelst der Formeln für die Multiplikation der Perioden leicht nachgewiesen wird.

Für \(\lambda=163\) ist also der zweite Faktor der Klassenzahl durch Zwei theilbar und man hat in diesem Falle die Einheiten \(5+\eta\), \(5+\eta_1\), \(5+\eta_2\), welche fundamentaler sind, als die Kreistheilungseinheiten.

Ein anderes Beispiel dieser Art, wo die kubische Form bewirkt, daß der zweite Faktor der Klassenzahl durch Zwei theilbar ist, giebt \(\lambda=937\).

\selectlanguage{german}\frenchspacing
\UnitStart{36}{PAPER 36}{36. Primzahlen λ, Klassenzahl durch λ theilbar (1875)}
\Source{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1874 (printed 1875), pp.~239--248}
\PaperTitle{Über diejenigen Primzahlen \(\lambda\), für welche die Klassenzahl der aus \(\lambda\)ten Einheitswurzeln gebildeten complexen Zahlen durch \(\lambda\) theilbar ist.}
\NFolio{K85}{239}\Center{19. März. Gesammtsitzung der Akademie.}
Hr. \Name{Kummer} las: \Sp{Über diejenigen Primzahlen \(\lambda\), für welche die Klassenzahl der aus \(\lambda\)ten Einheitswurzeln gebildeten complexen Zahlen durch \(\lambda\) theilbar ist.}

In der Theorie der aus \(\lambda\)ten Einheitswurzeln gebildeten complexen Zahlen sind diejenigen Primzahlen \(\lambda\), für welche die Klassenzahl durch \(\lambda\) theilbar ist, in vielen wesentlichen Beziehungen von denen verschieden, für welche die Klassenzahl den Faktor \(\lambda\) nicht enthält. Auch in den Anwendungen dieser Theorie auf den Beweis des Fermat'schen Lehrsatzes für \(\lambda\)te Potenzen und auf die allgemeinen Reciprocitätsgesetze unter den Resten und Nichtresten von \(\lambda\)ten Potenzen tritt diese Verschiedenheit so bedeutend auf, \NFolio{K85}{240}dass die von mir für diese beiden Probleme gegebenen Beweismethoden nur für den Fall gelten, wo \(\lambda\) eine Primzahl ist, welche in der Klassenzahl als Faktor nicht enthalten ist. Eine nähere Untersuchung der besonderen Eigenschaften derjenigen Primzahlen \(\lambda\), für welche die Klassenzahl durch \(\lambda\) theilbar ist, hat mich schon oft und dauernd beschäftigt. Ich habe gezeigt, dass diese besonderen Primzahlen die Eigenschaft haben, dass eine der ersten \(\frac{\lambda-3}{2}\) Bernoullischen Zahlen durch \(\lambda\) theilbar sein muss und dass, wenn die Klassenzahl der aus \(\lambda\)ten Einheitswurzeln gebildeten complexen Zahlen überhaupt durch \(\lambda\) theilbar ist, nothwendig der erste der beiden Faktoren, aus welchem\Sic{833} die Klassenzahl besteht, durch \(\lambda\) theilbar sein muss. Ferner habe ich gezeigt, dass im ersten Hundert der Zahlen nur die drei Primzahlen \(\lambda=37\), \(\lambda=59\) und \(\lambda=67\) vorkommen, welche diese besondere Eigenschaft besitzen und dass für \(\lambda=37\) die 16te, für \(\lambda=59\) die 22te, für \(\lambda=67\) die 29te Bernoullische Zahl durch diese Primzahl \(\lambda\) theilbar ist.

Um nun das auf diese genannten drei Primzahlen beschränkte kleine Gebiet der über diese besondere Art von Primzahlen zu machenden Erfahrungen etwas zu erweitern, habe ich die vollständige Berechnung des ersten Faktors der Klassenzahl über die im ersten Hundert befindlichen Primzahlen hinaus fortgesetzt bis zur Primzahl 163. Die Resultate dieser mühsamen Rechnungen, welche in so fern auf Zuverlässigkeit Anspruch machen können, als keine derselben ohne mehrfache Controle ausgeführt ist, will ich hier mittheilen.

Der erste Faktor der Klassenzahl hat den Ausdruck
\[P'=\frac{P}{(2\lambda)^{\frac{\lambda-3}{2}}},\]
wo
\[P=\varphi(\beta)\varphi(\beta^{3})\varphi(\beta^{5})\ldots\varphi(\beta^{\lambda-2})\]
ist und
\[\varphi(\beta)=1+\gamma_1\beta+\gamma_2\beta^{2}+\gamma_3\beta^{3}+\cdots+\gamma_{\lambda-2}\beta^{\lambda-1}\Sic{834},\]
\(\beta\) eine primitive Wurzel der Gleichung \(\beta^{\lambda-1}=1\) ist und \(\gamma_1\), \(\gamma_2\), \(\gamma_3\), \(\ldots\) die kleinsten positiven Reste der Potenzen einer primitiven Wurzel \(\gamma\), \(\gamma^{2}\), \(\gamma^{3}\), \(\ldots\) sind, nach dem Modul \(\lambda\).

Das Produkt \(P\) zerfällt stets in eine Anzahl verschiedener rationaler Faktoren, welche Normen complexer Zahlen sind, genommen \NFolio{K85}{241}in Beziehung auf alle primitiven Wurzeln einer Gleichung von der Form
\[\beta^{\frac{\lambda-1}{m}}=1.\]
Wenn nämlich 1, \(m\), \(m'\), \(m''\) \(\ldots\) alle ungeraden Divisoren von \(\lambda-1\) sind, so ist:
\[P=N\varphi(\beta).N\varphi(\beta^{m}).N\varphi(\beta^{m'})\ldots\]
Das Produkt \(P\) besteht also aus eben so vielen rationalen und ganzzahligen Faktoren, als es ungerade Divisoren der Zahl \(\lambda-1\) giebt.

Die complexe Zahl \(\varphi(\beta^{m})\) enthält stets den Faktor \(\lambda\), ausser für den Fall \(m=1\), wo ihr stets einer der idealen Primfaktoren des \(\lambda\) fehlt; deshalb enthält \(N\varphi(\beta^{m})\) den Faktor \(\lambda\) nothwendig so vielmal als die Gleichung \(\beta^{\frac{\lambda-1}{m}}=1\) primitive Wurzeln hat, also sovielmal, als es Zahlen giebt, welche kleiner als \(\frac{\lambda-1}{m}\) und zu \(\frac{\lambda-1}{m}\) relative Primzahlen sind. Nur für \(m=1\) enthält \(\varphi(\beta)\) nicht den Faktor \(\lambda\) und \(N\varphi(\beta)\) enthält den Faktor \(\lambda\) im Allgemeinen nur einmal weniger, als die Anzahl der relativen Primzahlen zu \(\lambda-1\), welche kleiner sind als \(\lambda-1\). Ebenso enthält auch \(\varphi(\beta^{m})\) stets den Faktor 2, mit alleiniger Ausnahme des Falles, wo \(m\) der grösste ungerade Divisor von \(\lambda-1\) ist. \(N\varphi(\beta^{m})\) enthält also den Faktor 2 nothwendig ebenso vielmal als die Anzahl der primitiven Wurzeln der Gleichung \(\beta^{\frac{\lambda-1}{m}}=1\) beträgt und nur in dem Falle, wo \(m\) der grösste ungerade Divisor von \(\lambda-1\) ist, ist die Anzahl dieser Faktoren 2 um eine Einheit niedriger. Man sieht hieraus, wie die in \(P\) nothwendig enthaltenen Faktoren 2 und \(\lambda\), deren jeder darin \(\frac{\lambda-3}{2}\)mal enthalten sein muss, sich auf die einzelnen Normen vertheilen, aus welchen \(P\) zusammengesetzt ist. Ausser diesen in \(P\) nothwendig vorkommenden Faktoren 2 und \(\lambda\) können diese beiden Faktoren für besondere Werthe des \(\lambda\) noch öfter in \(P\) enthalten sein, und es sind grade die Fälle, wo \(\lambda\) noch ausserdem in \(P\), also in \(P'\) enthalten sind\Sic{835}, welche hier unsere besondere Aufmerksamkeit fesseln.

\NFolio{K85}{242}Da es für manche Untersuchungen von besonderer Wichtigkeit ist nicht nur den ersten Faktor der Klassenzahl selbst, sondern auch die Werthe der einzelnen Normen zu kennen, aus welchen \(P'\) sich zusammensetzt, so werde ich diese besonders mit angeben. Für die primitiven Wurzeln habe ich bei der Berechnung überall diejenigen gewählt, welche im Canon arithmeticus von \Name{Jacobi} zu Grunde gelegt sind.

\ShortRule
\Head{\SecMark{36-h1719}{Für λ=101}Für \(\lambda=101\)}
\noindent sind 1, 5, 25 die ungeraden Divisoren von 100 und es ist:
\[\begin{aligned}N\varphi(\beta)&=2^{40}.(101)^{39}.5^{2}.1135169401;\\ N\varphi(\beta^{5})&=2^{8}.(101)^{8}.5^{2};\\ N\varphi(\beta^{25})&=2.(101)^{2}.5;\end{aligned}\]
also
\[P'=5^{5}.1135169401.\]
Diese Klassenzahl ist durch \(\lambda=101\) theilbar, und man hat
\[P'=5^{5}.101.11239301.\]
Hieraus folgt, dass die Primzahl 101 als Faktor des Zählers einer der ersten 49 Bernoullischen Zahlen vorkommen muss, und es ergiebt sich aus bekannten Sätzen der Theorie der complexen Zahlen, dass es die 34te Bernoullische Zahl sein muss, welche den Faktor 101 enthält.

\NFolio{K85}{243}\Head{\SecMark{36-h1721}{Für λ=103}Für \(\lambda=103\)}
\noindent sind 1, 3, 17, 51 die ungeraden Divisoren von 102 und es ist:
\[\begin{aligned}N\varphi(\beta)&=2^{32}.(103)^{31}.2816812173;\\ N\varphi(\beta^{3})&=2^{16}.(103)^{16}.1021;\\ N\varphi(\beta^{17})&=2^{2}.(103)^{2}.1;\\ N\varphi(\beta^{51})&=103.5;\end{aligned}\]
also
\[P'=5.1021.2816812173.\]
Diese Klassenzahl ist durch \(\lambda=103\) theilbar und man hat
\[P'=5.1021.103.27347691.\]
Es ist die 12te Bernoullische Zahl, welche durch 103 theilbar ist.

\ShortRule
\Head{\SecMark{36-h1724}{Für λ=107}Für \(\lambda=107\)}
\noindent sind 1, 53 die beiden ungeraden Divisoren von 106 und es ist:
\[\begin{aligned}N\varphi(\beta)&=2^{52}.(107)^{51}.21144977847541;\\ N\varphi(\beta^{53})&=107.3;\end{aligned}\]
also
\[P'=3.21144977847541.\]
Diese Klassenzahl ist durch \(\lambda=107\) nicht theilbar.

\ShortRule
\Head{\SecMark{36-h1727}{Für λ=109}Für \(\lambda=109\)}
\noindent sind 1, 3, 9, 27 die ungeraden Divisoren von 108 und es ist:
\[\begin{aligned}N\varphi(\beta)&=2^{36}.(109)^{35}.9431866153;\\ N\varphi(\beta^{3})&=2^{12}.(109)^{12}.1009;\\ N\varphi(\beta^{9})&=2^{4}.(109)^{4}.1;\\ N\varphi(\beta^{27})&=2.(109)^{2}.17;\end{aligned}\]
also
\[P'=17.1009.9431866153.\]
Diese Klassenzahl ist durch \(\lambda=109\) nicht theilbar.

\ShortRule
\NFolio{K85}{244}\Head{\SecMark{36-h1730}{Für λ=113}Für \(\lambda=113\)}
\noindent sind 1, 7 die ungeraden Divisoren von 112 und es ist:
\[\begin{aligned}N\varphi(\beta)&=2^{48}.(113)^{47}.11853470598257.2^{3};\\ N\varphi(\beta^{7})&=2^{7}.(113)^{8}.17;\end{aligned}\]
also
\[P'=17.2^{3}.11853470598257.\]
Diese Klassenzahl ist durch \(\lambda=113\) nicht theilbar.

\ShortRule
\Head{\SecMark{36-h1733}{Für λ=127}Für \(\lambda=127\)}
\noindent sind 1, 3, 7, 9, 21, 63 die ungeraden Divisoren von 126 und es ist:
\[\begin{aligned}N\varphi(\beta)&=2^{36}.(127)^{35}.553286917;\\ N\varphi(\beta^{3})&=2^{12}.(127)^{12}.547;\\ N\varphi(\beta^{7})&=2^{6}.(127)^{6}.3079;\\ N\varphi(\beta^{9})&=2^{6}.(127)^{6}.43;\\ N\varphi(\beta^{21})&=2^{2}.(127)^{2}.13;\\ N\varphi(\beta^{63})&=127.5;\end{aligned}\]
also
\[P'=5.13.43.3079.547.553286917.\]
Diese Klassenzahl ist durch \(\lambda=127\) nicht theilbar.

\ShortRule
\Head{\SecMark{36-h1736}{Für λ=131}Für \(\lambda=131\)}
\noindent sind 1, 5, 13, 65 die ungeraden Divisoren von 130 und es ist:
\[\begin{aligned}N\varphi(\beta)&=2^{48}.(131)^{47}.796544506758131;\\ N\varphi(\beta^{5})&=2^{12}.(131)^{12}.3^{3}.53;\\ N\varphi(\beta^{13})&=2^{4}.(131)^{4}.5;\\ N\varphi(\beta^{65})&=131.5;\end{aligned}\]
also
\NFolio{K85}{245}\[P'=5.5.3^{3}.53.796544506758131.\]
Diese Klassenzahl ist durch 131 theilbar und man hat
\[P'=5.5.3^{3}.53.131.6080492418001.\]
Es ist die 11te Bernoullische Zahl, welche durch 131 theilbar ist.

\ShortRule
\Head{\SecMark{36-h1739}{Für λ=137}Für \(\lambda=137\)}
\noindent sind 1, 17 die ungeraden Divisoren von 136 und es ist:
\[\begin{aligned}N\varphi(\beta)&=2^{64}.(137)^{63}.17.2238413737630453177;\\ N\varphi(\beta^{14}\Sic{836})&=2^{3}.(137)^{4}.17;\end{aligned}\]
also
\[P'=17.17.2238413737630453177.\]
Diese Klassenzahl ist nicht durch \(\lambda=137\) theilbar.

\ShortRule
\Head{\SecMark{36-h1742}{Für λ=139}Für \(\lambda=139\)}
\noindent sind 1, 3, 23, 69 die ungeraden Divisoren von 138 und es ist:
\[\begin{aligned}N\varphi(\beta)&=2^{44}.(139)^{43}.318474147982831;\\ N\varphi(\beta^{3})&=2^{22}.(139)^{22}.623209;\\ N\varphi(\beta^{23})&=2^{2}.(139)^{2}.3;\\ N\varphi(\beta^{69})&=139.3;\end{aligned}\]
also
\[P'=3.3.623209.318474147982831.\]
Diese Klassenzahl ist durch \(\lambda=139\) nicht theilbar.

\NFolio{K85}{246}\Head{\SecMark{36-h1744}{Für λ=149}Für \(\lambda=149\)}
\noindent sind 1, 37 die ungeraden Divisoren von 148 und es ist:
\[\begin{aligned}N\varphi(\beta)&=2^{72}.(149)^{71}.76431984409686080013689;\\ N\varphi(\beta^{37})&=2.(149)^{2}.3^{2};\end{aligned}\]
also
\[P'=3^{2}.76431984409686080013689.\]
Diese Klassenzahl ist durch \(\lambda=149\) theilbar und es ist
\[P'=3^{2}.149.512966338320040805461.\]
Es ist die 65te Bernoullische Zahl, welche durch 149 theilbar ist.

\ShortRule
\Head{\SecMark{36-h1747}{Für λ=151}Für \(\lambda=151\)}
\noindent sind 1, 3, 5, 15, 25, 75 die ungeraden Divisoren von 150 und es ist:
\[\begin{aligned}N\varphi(\beta)&=2^{40}.(151)^{39}.377809313842801;\\ N\varphi(\beta^{3})&=2^{20}.(151)^{20}.25951;\\ N\varphi(\beta^{5})&=2^{8}.(151)^{8}.11.11;\\ N\varphi(\beta^{15})&=2^{4}.(151)^{4}.281;\\ N\varphi(\beta^{25})&=2^{2}.(151)^{2}.1;\\ N\varphi(\beta^{75})&=151.7;\end{aligned}\]
also
\[P'=7.281.11.11.25951.377809313842801.\]
Diese Klassenzahl ist durch \(\lambda=151\) nicht theilbar.

\NFolio{K85}{247}\Head{\SecMark{36-h1749}{Für λ=157}Für \(\lambda=157\)}
\noindent sind 1, 3, 13, 39 die ungeraden Divisoren von 156 und es ist:
\[\begin{aligned}N\varphi(\beta)&=2^{60}\Sic{837}.(157)^{59}\Sic{838}.13.21136212634488121;\\ N\varphi(\beta^{3})&=2^{24}.(157)^{24}.3148601;\\ N\varphi(\beta^{13})&=2^{4}.(157)^{4}.13;\\ N\varphi(\beta^{39})&=2.(157)^{2}\Sic{839};\end{aligned}\]
also
\[P'=5.13.3148601.13.21136212634488121.\]
Diese Klassenzahl enthält den Faktor \(\lambda=157\) und zwar \Sp{zweimal}, sie giebt das erste Beispiel dieser Art. Es ist
\[P'=5.13.3148601.13.157.157.857487631729.\]
Die beiden Bernoullischen Zahlen unter den ersten 77, welche den Faktor 137\Sic{840} enthalten, sind die 31te und die 55te Bernoullische Zahl.

\ShortRule
\Head{\SecMark{36-h1752}{Für λ=163}Für \(\lambda=163\)}
\noindent sind 1, 3, 9, 27, 81 die ungeraden Divisoren von 162 und es ist:
\[\begin{aligned}N\varphi(\beta)&=2^{54}.(163)^{53}.1023624204620784393\Sic{841};\\ N\varphi(\beta^{3})&=2^{18}.(163)^{18}.365473;\\ N\varphi(\beta^{9})&=2^{6}.(163)^{6}.73;\\ N\varphi(\beta^{27})&=2^{2}.(163)^{2}.1;\\ N\varphi(\beta^{81})&=163.1;\end{aligned}\]
also
\[P'=73.365473.1023624204620784393\Sic{842}.\]
Diese Klassenzahl ist durch \(\lambda=163\) nicht theilbar.

\ShortRule
\NFolio{K85}{248}Aus den hier gegebenen Resultaten der Berechnung des ersten Faktors der Klassenzahl ergiebt sich, dass unter den ersten 13 Primzahlen im zweiten Hundert von \(\lambda=101\) bis \(\lambda=163\) fünf Primzahlen \(\lambda\) vorkommen, für welche die Klassenzahl durch \(\lambda\) theilbar ist, von denen eine diesen Faktor sogar zweimal enthält, während unter den 24 ungeraden Primzahlen innerhalb des ersten Hunderts sich nur drei Zahlen dieser Art befinden. Es scheint also, als ob die Häufigkeit des Vorkommens dieser besonderen Art von Primzahlen eine mit der Grösse der Primzahlen wachsende sei. Diese Häufigkeit könnte sogar vielleicht so stark wachsen, dass von einer bestimmten Gränze an alle Primzahlen nur dieser besonderen Art angehören möchten, oder was dasselbe ist, dass es vielleicht nur eine endliche bestimmte Anzahl von Primzahlen geben könnte, für welche die Klassenzahl nicht durch \(\lambda\) theilbar wäre. Es scheint dieses jedoch nicht der Fall zu sein, vielmehr kann man nach einfachen Principien der Wahrscheinlichkeitsrechnung, deren Anwendbarkeit auf die vorliegende Frage jedoch zweifelhaft bleibt, schliessen, oder vielmehr nur vermuthen, dass die Häufigkeit dieser besonderen Art von Primzahlen nur so weit wächst, bis sie schliesslich im Vergleich zu der Häufigkeit der Primzahlen, welche dieser besonderen Art nicht angehören, das Verhältniss von Eins zu Zwei asymptotisch erreicht.

\selectlanguage{german}\frenchspacing
\UnitStart{L1}{LETTERS}{Briefe an seine Mutter}
\Source{\emph{Festschrift zur Feier des 100. Geburtstages Eduard Kummers}, Leipzig and Berlin: Teubner, 1910, pp.~41--46}
\PaperTitle{Kummers Briefe an seine Mutter.}
\NFolio{KB}{41}\Letter{L1-1}{\Sp{Halle}, d. 8. Juli 1828.}{Halle, 8. Juli 1828}
\Center{Meine theuerste Mutter!}
Sie haben uns durch die Ueberschickung des Geldes sehr erfreut, was mir aber das liebste war, das war, daß Sie meinen Entschluß nicht für Schwäche und Wankelmüthigkeit gehalten haben. Wahrlich es ist wohl nichts weniger als dieß, denn wäre ich wankelmüthig und schwach, so würde ich wohl nicht eine sichere Aussicht auf ein ruhiges sorgenloses bequemes Leben mit der unsicheren Aussicht auf eine Versorgung als Lehrer der Mathematik vertauschen, auch würde ich nicht das bei weitem leichtere Studium, was für ein Theologen-Examen gehört mit dem schwereren mathematischen vertauschen. --- Glauben sie nicht daß ich von ängstigenden Zweifeln umstrickt sei, nein, es ist nie klarer vor meine Seele getreten daß der Mensch unter jeder Bedingung recht handeln soll ohne auf irgend einen Lohn zu sehen, aber ich halte nicht das äußere Glück für das höchste Gut des Menschen, sondern die Seelenruhe, welche aus dem Bewußtsein hervorgeht recht gehandelt zu haben. Solange ich dieß Bewußtsein habe werde ich mich nie von einem niedrigen Unmuthe hinreißen lassen an einem Gott und einer Unsterblichkeit zu verzweifeln, wenn ich auch auf dem Wege der Vernunft erkannt habe daß der Geist unsterblich ist, und daß ein Gott ist, welcher diesen Geist ins Dasein gerufen hat nicht um ihn zu vernichten, sondern um ihn zu seiner höchsten Vollkommenheit sich erheben zu lassen, in welcher seine Seeligkeit bestehen wird. Jetzt kann ich mit gutem Gewissen nicht fortfahren Theologie zu studiren, darum habe ich es aufgegeben, und habe mir die Mathematik erwählt, weil es die Wissenschaft ist, in welcher der tiefer forschende von andern nicht mißverstanden, oder für gottlos und schlecht gehalten wird sondern in welcher was einer wahres findet von allen anerkannt werden muß und anerkannt wird. Ich glaube sie werden meinen Entschluß \NFolio{KB}{42}billigen, denn wahrlich er stammt aus reinen Beweggründen. \ldots{} Nun leben Sie wohl meine theuerste Mutter; sehnlich hofft auf eine baldige Antwort Ihr Sie innig liebender Sohn

\Right{\Name{Eduard Kummer}.}
\Letter{L1-2}{\Sp{Halle}, d. 5. Aug. 1831.}{Halle, 5. August 1831}
\Center{Meine innigst geliebte Mutter!}
Vorgestern war ja nun jener wichtige Tag meines Ruhmes. Früh beendigte ich zuerst meine zweite Examenarbeit, ganz und gar, auch schon eingeschrieben, sodaß ich nun die Freude habe schon 2 Arbeiten fertig vor mir zu sehen. Um eilf Uhr sodann ging ich mit \Name{Karlen} auf das Waisenhaus, wo in einem sehr großen Saale eine lateinische Rede von einem der Professoren gehalten ward. Es war alles höchst feierlich, als wir ein Weilchen da waren, so kamen zuerst die 3 Pedelle jeder einen feuerrothen langen Mantel um und einen silbernen Scepter in der Hand, hinter diesen kam der Hr. Prorector \Name{Heffter} (der Bruder des Sorauer \Name{Heffter}) mit breitem Hut und Staatsdegen, und sodann die übrigen Professoren. Zuerst wurde mit Trompeten und Pauken ein Lied an den König gesungen, sodann bestieg der Redner den Katheder. Dieser brachte nun in seiner lateinischen Rede alle seit Jahrtausenden abgedroschenen Floskeln alle wieder einmal zum Vorschein, sodaß die lange Weile sehr arg war, besonders da er so undeutlich sprach, daß man auch von diesen nur wenig verstehen konnte. Als er endlich mit seiner Rede nach einer Stunde fertig war so kam er daran die eingegangenen Preisfragen zu beurtheilen, und die noch versiegelten Namen der Autoren zu entsiegeln und vorzulesen. Zuerst fielen die Theologen schmählich weg, denn 4 Theologische Arbeiten welche eingegangen waren fielen alle durch, die medicinische hatte keiner gemacht, die Juristische wurde unter zwei getheilt, welche ebenfalls nicht sonderlich gelobt wurden, Philologische waren zwei gegeben von denen eine nur bearbeitet worden war welche nur aus Gnaden den Preis bekam. Endlich unter allen zuletzt kam die Mathematische und der Redner drückte sich so aus, daß durch irgend ein Ohngefähr grade diejenige Arbeit zuletzt dran komme, welche von allen zuerst verdient hätte erwähnt zu werden. Er las nun das Urtheil über dieselbe vor, ich paßte zwar nicht wenig auf konnte aber von dem was er vorlas fast gar nichts hören, weil ich zu entfernt saß. Nachdem er das Urtheil vorgelesen hatte erbrach er meine Kapsel und las: \Name{Ernestus Eduardus} \NFolio{KB}{43}\Name{Kummer}, Soranus. Nach diesem glänzenden Schlusse wurde noch ein Lied gesungen und als das ganze aus war so kam zuerst der Professor \Name{Scherk} auf mich zu, umarmte und küßte mich und gratulirte mir zuerst, dann gratulirten mir auch noch einige andere Professoren und ich ging nach Hause ohne jedoch noch das Urtheil über meine Arbeit zu kennen, denn \Name{Karl}, \Name{Jacobi}, und mehrere andere hatten ebensowenig verstanden als ich. Heute aber war ich beim Hr. Prof. \Name{Scherk} und dieser sagte mir dann das Urtheil hätte ohngefähr so gelautet: Die Arbeit wäre in 2 Theile getheilt gewesen, im ersten Theile hätte der Verfasser das wiedergegeben was die Mathematiker schon früher über dieses Problem geschrieben hätten, und hätte dieß berichtigt, und vervollständigt. Im zweiten Theile sodann hätte der Verfasser seine eigenen Untersuchungen mit so großem Scharfsinn entwickelt, daß ihm schon um dieses einen Theiles willen der Preis hätte zuerkannt werden müssen. Dies ist aber das Urtheil nur ohngefähr, denn es war weit länger. In acht oder vierzehn Tagen erscheint nun ein Programm über das ganze Fest, worin die Sieger und die Urtheile abgedruckt sind, sobald dieß erschienen ist, so kaufe ich mir es natürlich und dann will ich ihnen auch eine genaue wörtliche Uebersetzung meines Urtheils zukommen lassen, denn dieß ist in lateinischer Sprache geschrieben. Ich werde mir nun nächstens meine 50 Thaler auszahlen lassen, und ruhig bis zu meiner Doctor-Promotion aufheben. Sobald ich nun mein Oberlehrerexamen fertig habe, so werde ich ihnen auf der Stelle meine Zeugnisse schicken, daß sie diese dem Hr. Rector geben und der kann dann unterdessen immer an das Ministerium schreiben während ich hier mein zweites Examen mache, denn es wäre sehr gut, wenn ich schon zu Michaelis, oder wenigstens bald nachher Stunden an der Schule geben könnte, daß ich wenn es nöthig ist nachher noch vor dem 23. Jahre mein Militärjahr abdienen kann. Ich mache nun noch frisch über meiner philologischen Arbeit, die philosophische ist wieder 11 Bogen stark. Meinen Preis können Sie dem Hr. Rector mittheilen welcher sich gewiß sehr darüber freuen wird. \ldots{} Nun leben Sie recht wohl meine liebe Mutter, freuen Sie sich über meinen Preis, und noch mehr auf meine Ankunft. Denn es wird ja nun nicht mehr lange dauern, so wird in Ihren Armen liegen

\Right{Ihr Sie innig liebender Sohn}
\Right{\Name{Ed. Kummer}.}
Für das schöne Tuch welches Sie uns geschickt haben und für das andere danke ich von Herzen.

\NFolio{KB}{44}\Letter{L1-3}{[\Sp{Halle}, den 30. August 1831.]}{Halle, 30. August 1831}
\Center{Meine herzlich geliebte Mutter!}
Es freut mich daß ich Ihnen nun auch mein glücklich überstandenes Examen melden kann, welches am Sonnabende war. Schon vor einer Woche hatte mir \Name{Scherk} gesagt daß auf den Sonnabend mein Examen sein sollte, aber ich wartete immer auf eine Citation bis Freitag früh, dann warf ich mich in Frack und ging selbst zum Vorsteher der Prüfungscommission, welcher vergessen hatte mich citiren zu lassen. Er sagte mir nun wer mich alles examiniren würde, und so hatte ich grade nur noch Zeit genug an diesem Morgen zu allen herumzulaufen. Hier kam mir das erstemal meine Preisschrift zustatten, denn da die Examinatoren alle bei der Vertheilung derselben zugegen gewesen waren und ihr großes Lob (welches immer noch nicht im Druck erschienen ist) gehört hatten, so schnitten sie mir erst darüber Elogen und meinten sie würden es nun in dem übrigen nicht so streng nehmen. Sonnabend früh um zehn Uhr wurde ich zuerst vom Professor \Name{Gruber} im Deutschen examinirt. Dieser lobte zuerst wieder meine philosophische Examenarbeit, daß ich eine große Kenntniß der Sachen und ein selbstständiges Urtheil vereinigt hätte und examinirte dann ein bischen deutsche Literatur. Sodann wurde ich von 11--12 in der Theologie examinirt, wo ich so glänzend bestand, daß ich ohne Spaß höchstwahrscheinlich den Religionsunterricht durch alle Klassen erhalten werde. Ich mußte aus dem neuen Testamente übersetzen und weil dort von der Rechtfertigung durch Christum die Rede war, so mußte ich diese entwickeln. Ferner wurde ich in der Moral und Kirchengeschichte examinirt, wo ich zufällig alles wußte was gefragt wurde, zuletzt entwickelte ich noch da ich den zweiten Psalm aus dem Hebräischen übersetzen mußte (den ich früher einmal hebräisch auswendig gekonnt hatte) eine große Kenntniß des Hebräischen und der Examinator war so zufrieden daß er mir zum Schlusse die Hand drückte. Nachmittag hatte ich nun noch 3 Stunden in der Philologie Geschichte und Mathematik. Ich kam um 2 Uhr zuerst zu dem Philologen Prof. \Name{Bernhardi} (denn alle 3, welche mich Nachmittag examinirten hatten sichs bequem gemacht und ließen mich auf ihre Stuben kommen). Dieser kam zuerst mit seinen echtphilologischen Fragen hervor, ich gestand ihm aber gleich immer wo ich nichts wußte, und so legte er mir denn ein griechisches Buch vor was ich übersetzen sollte. Dieß war nun grade meine stärkste Seite, und ich übersetzte \NFolio{KB}{45}es ihm deutsch und lateinisch ganz gut. Er meinte wenn ich ein Wort nicht wisse so sollte ich ihn nur fragen, ich wußte sie aber alle außer einem, von dem er selbst sagte daß es ein sehr seltenes Wort sei. Kurz wir unterhielten uns recht gut, weil ihm wie es mir schien meine Offenherzigkeit gefiel und er sah daß ich mein Wissen grade so gab wie es war. Er meinte er werde mir den Unterricht in den unteren Klassen geben, was ich auch bloß gewünscht hatte. In der Geschichte wurde ich sowohl in der ältsten als neusten und mittlern examinirt, in den beiden ersten ging es recht gut, aber in der mittlern wußte ich leider nicht viel. Beim Professor \Name{Scherk} sodann, zu dem ich ging, setzten wir uns etwas aufs Sopha und unterhielten uns, und er meinte er brauche mich eigentlich gar nicht zu examiniren, wenn er nicht darüber Bericht erstatten müßte. Er hatte eben einen Brief von einem seiner ehemaligen Schüler erhalten, welcher ihn bei einer Aufgabe um Rath frug, er gab sie mir, und ich löste denn die Schwierigkeit sogleich; sodann frug er mich noch in der Mechanik und Physik und ich blieb ihm keine einzige Antwort schuldig. Ich dachte Ende gut alles gut! \ldots{} Nun leben Sie indessen recht wohl und freuen Sie Sich immer darauf Ihre beiden Söhne recht bald wiederzusehen.

\Right{\Name{Eduard Kummer}.}
\Letter{L1-4}{Breslau, d. 30. Jan. 1834.}{Breslau, 30. Januar 1834}
\Center{Meine herzlich geliebte Mutter!}
Sie haben mir zu meinem Geburtstage durch das niedliche Feuerzeugtäschchen eine sehr große Freude gemacht und ich sage Ihnen meinen herzlichsten Dank dafür. Um uns zu Weihnachten und zu unseren Geburtstagen beschenken zu können dürfen Sie sich nicht mehr wünschen in der Lotterie zu gewinnen, denn über eine Arbeit von Ihrer Hand freuen wir uns doch mehr, als über pomphafte Geschenke. Beiläufig gesagt: ich habe nicht in die Lotterie gesetzt, weil ich denke der Sperling in der Hand ist besser als die Taube auf dem Dache oder weil die 9 Thaler die ich mir dadurch gewiß erspare besser sind als alle Gewinne zusammen wenn ich keinen derselben bekomme. Ich soll nun einmal ein armer Schlucker bleiben, denn wenn ich es auch einmal dahin bringe Professor zu werden so habe ich dann auch wahrscheinlich keinen großen Gehalt. Mein Osterprogramm ist nun fertig es ist zwar klein und füllt nur anderthalb Bogen aber es ist \NFolio{KB}{46}inhaltsschwer. Ich habe auch schon einen Brief an einen großen Mathematiker in Königsberg fertig, welchem ich es überschicken werde. Dieß kann mir nun freilich sonst nichts nutzen, aber es ist dafür um so besser, denn man muß ja nicht alles des Nutzens wegen thun. Ich überschicke es ihm bloß darum weil er gerade die größten Entdeckungen in dem Fache gemacht hat worüber mein Programm handelt und er wird sich darüber wundern und freuen zugleich, daß ein Musketier dieselben Gegenstände behandelt als er. \ldots{}

\Right{Ihr Sie innig liebender Sohn}
\Right{\Name{Eduard}.}
\selectlanguage{german}\frenchspacing
\UnitStart{L2}{LETTERS}{Briefe an Leopold Kronecker}
\Source{\emph{Festschrift zur Feier des 100. Geburtstages Eduard Kummers}, Leipzig and Berlin: Teubner, 1910, pp.~46--102}
\PaperTitle{Kummers Briefe an Leopold Kronecker.}
\Letter{L2-1}{}{ohne Datum}
\Center{Mein herzlich geliebter Freund und Schüler!}
Wenn Sie Ihren alten Lehrer D. K. wieder sehen wollen, woran ich nicht zweifle, so kommen Sie Sonntag früh zur Ankunft der Personenpost (wie ich glaube um 5 Uhr) in das Berliner Postgebäude, dort werden Sie ihn vom Wagen absteigen sehen, und zwar ist das mein voller Ernst. Alles übrige mündlich.

\Right{Ihr Sie herzlich liebender}
\Right{\Name{E. Kummer}.}
\Letter{L2-2}{\Sp{Liegnitz}, d. 16. Januar 1842.}{Liegnitz, 16. Januar 1842}
\Center{Herzlich geliebter Freund!}
Ich komme mit der Beantwortung Ihres mir sehr lieben Briefes über \Name{Schellings} Vorlesungen und über andere wichtige Gegenstände etwas spät, ebenso auch mit der Meldung meines neusten Avancements zum ordentlichen Professor an der Universität Breslau, ich verschwende aber die Zeit nicht erst mit Entschuldigungen. --- Seit ich bei meiner letzten Anwesenheit in Berlin merkte, es könne mit Breslau Ernst werden, so setzte ich mich zu Hause hin und arbeitete sehr fleißig um so etwas wie eine Dissertation zur Habilitirung zu arbeiten, und ich fing bei etwas mir ganz neuem an, nämlich bei den Cubischen Resten der Primzahlen \(6n+1\). Ich habe seitdem einige bemerkenswerthe Dinge \NFolio{KB}{47}darin gefunden, bin aber mit den früheren oder vielmehr bisherigen Leistungen Anderer in diesem Fache ganz unbekannt, und um damit nicht unbekannt zu bleiben, so richte ich an Sie die Bitte einmal \Name{Dirichlet} hierüber zu befragen, sich recht genau darüber zu instruiren, und mir es nachher brieflich mitzutheilen. Wenn ich mich selbst an \Name{Dirichlet} wendete so würde ich diesen zu einem ihm unangenehmen Geschäfte zum Briefschreiben nothzüchtigen und das will ich ihm nicht anthun; Sie besorgen es mir ja gern und gut. Wenn Sie sich deshalb an \Name{Dirichlet} wenden, so grüßen Sie ihn bestens von mir, versichern ihn meiner Hochachtung u. s. w. und sagen Sie ihm ich werde nächstens an ihn schreiben, nächstens heißt so viel als etwa vor Ostern. Ich könnte Ihnen nun etwas von meiner Arbeit mittheilen und will es auch thun immer im Vergleich mit quadratischen Resten. So wie dort Zahlen \(a\) und \(b\) (Reste und Nichtreste) zu unterscheiden sind, so gibt es hier drei Zahlenreihen \(\alpha\), \(\beta\) und \(\gamma\), so wie dort \(\left(\frac{a}{p}\right)=+1\), \(\left(\frac{b}{p}\right)=-1\), wenn \(p\) die Primzahl ist, so ist hier nach einer ähnlichen Bezeichnung, die ich anwende \(\left(\frac{\alpha}{p}\right)=+1\), \(\left(\frac{\beta}{p}\right)=\frac{-1+\sqrt{-3}}{2}\), \(\left(\frac{\gamma}{p}\right)=\frac{-1-\sqrt{-3}}{2}\), so wie dort die Reihen \(\sum\cos\frac{2a\pi}{p}\), \(\sum\cos\frac{2b\pi}{p}\), eine wichtige Rolle spielen, ebenso hier die Reihen \(\sum\cos\frac{2\alpha\pi}{p}\), \(\sum\cos\frac{2\beta\pi}{p}\), \(\sum\cos\frac{2\gamma\pi}{p}\), von denen \Name{Gauss} im letzten Abschnitte der disq. arith. gezeigt hat, daß sie die drei reellen Wurzeln einer cubischen Gleichung sind. Aus jeder Reihe \(A+A_1\cos v+A_2\cos 2v+A_3\cos 3v+\cdots\) kann man die Summe der Glieder \(\sum A_a\) deren Indices quadratische Reste sind und \(\sum A_b\) apart finden, ebenso hier die drei Summen \(\sum A_\alpha\), \(\sum A_\beta\) und \(\sum A_\gamma\). So wie \(4\cdot\frac{1-x^p}{1-x}\) in die Form \(X^2\pm pY^2\) gesetzt werden kann, ebenso kann \(27\cdot\frac{1-x^p}{1-x}\) in eine ternäre cubische Form gesetzt werden von der Art wie \Name{Dirichlet} dieselben nimmt, \(\sum\alpha\), \(\sum\beta\) und \(\sum\gamma\), auch \(\sum\alpha^n\), \(\sum\beta^n\), \(\sum\gamma^n\) fehlen hier ebenfalls nicht und geben sehr interessante Resultate. Kurz es ist in der Theorie der quadratischen Reste nichts was nicht sein Analogon in der Theorie der cubischen Reste hätte. In specie hätte ich auch gern Auskunft darüber, ob der Satz bekannt ist: wenn \(4p=t^2+27u^2\), daß \(t\) und \(u\) beides cubische Reste der Primzahl \(p\) sind. Eine zweite Schwierigkeit, wenn Sie mir die Quellen der Geschichte der cubischen Reste werden mitgetheilt haben, wird die sein, wie ich mir dieselben werde verschaffen können, aber ich rechne \NFolio{KB}{48}hierin auch schon im Voraus auf Ihren Beistand. Die Einführung der Zeichen und Begriffe \(\left(\frac{n}{p}\right)=1\), wenn \(n^{\frac{p-1}{3}}\equiv 1\) und \(\left(\frac{n}{p}\right)=\frac{-1\pm\sqrt{-3}}{2}\) wenn \(n^{\frac{p-1}{3}}\) nicht \(\equiv 1\) nehme ich, bis ich darüber werde enttäuscht worden sein, für eine meiner Erfindungen und zwar für eine recht fruchtbare.

Somit beschließe ich den mathematischen Theil meiner Epistel und komme nun zu dem philosophischen, d. i. zu \Name{Schelling}. Nach Allem, was Sie mir schreiben liegt der wesentlichste Unterschied \Name{Schelling}scher und \Name{Hegel}scher Philosophie darin, daß \Name{Schelling} das Sein und Denken als ursprünglich verschieden setzt und sie sich erst einander nähern läßt oder vielmehr nur das Denken dem Sein zu nähern sucht, während sie bei \Name{Hegel} ursprünglich eine ungetrennte Einheit ausmachen. Mir scheint die Trennung des Denkens und Seins der früheren niederen Bildungsstufe der Philosophie anzugehören und so auch \Name{Schelling} insofern er an dieser Trennung fest hält. Sonst aber ist \Name{Schelling} gewiß die interessanteste und größte philosophische Person gegenwärtiger Zeit und in seinem Colleg zu sitzen und zuzuhören einer der größten philosophischen Genüsse die man in gegenwärtiger Zeit haben kann. Denn wenn auch ein anderer Philosoph besser vorträgt oder auch ebenso wahre und wahrere Dinge sagen kann als er, so ist er doch der einzige welthistorische Philosoph der noch lebt und insofern ist ein Wort von ihm gesprochen gewichtiger als von irgend einem Andern. Wenn ich ehe ich \Name{Schelling} gehört hatte der Meinung war es reiche hin für die Ehre Preußens und für die Belebung philosophischen Interesses, wenn er auf dem Oranienburger Kirchhofe begraben würde, so bin ich jetzt anderer Meinung, denn ein Colleg wie das seinige setzt mehr als irgend eines eine Masse geistiger Kräfte in Thätigkeit und Bewegung und ist schon insofern von unschätzbarem Gewinne. \ldots{}

Leben Sie recht wohl und behalten sie immer lieb Ihren Sie von ganzem Herzen liebenden

\Right{\Name{E. Kummer}.}
\Letter{L2-3}{\Sp{Liegnitz}, d. 9. Febr. 1842.}{Liegnitz, 9. Februar 1842}
\Center{Herzlich geliebter Freund!}
Meinen besten Dank für ihre gütige prompte Besorgung, die ich Ihnen in meinem vorigen Briefe aufgetragen hatte. \Name{Jacobis} Aufsatz \NFolio{KB}{49}commentatio de resid. cub. im 2. Bande von Crelles Journal habe ich seitdem gelesen, bei weitem begieriger aber wäre ich auf \Name{Jacobis} Abhandlung in der Berliner Academie wo er die complexen Zahlen anwendet, wenn Sie mir diese doch irgendwie verschaffen könnten. Auf \Name{Lebesque} bin ich nicht so piquirt, denn meine Weise ist den Franzosen noch fremd, da sie mehr der Weise von \Name{Dirichlet} wie derselbe die den 2. Grad betreffenden Reste und Geschichten behandelt sich anschließt. Was ich Ihnen in meinem vorigen Briefe geschrieben habe, konnte ich selbst gar nicht alles für neu halten, da vieles sich jedem, der die cubischen Reste behandelt, nothwendig darbieten muß; es war vielmehr nur meine Absicht Ihnen eine Uebersicht über die zu behandelnden Gegenstände zu geben, und nur einiges namentlich bezeichnete hielt ich für neu. Heute nun will ich fortfahren Ihnen was ich seitdem gearbeitet habe mitzutheilen und da Sie so wie auch \Name{Dirichlet} auf \(\sum\alpha\), \(\sum\beta\), \(\sum\gamma\) begierig scheinen so will ich zuerst mittheilen was ich über diese weiß: Dieß gründet sich auf die Lösung folgender Aufgabe: Wenn \(f(v)=A_1\cos v+A_2\cos 2v+A_3\cos 3v+\cdots\) etc. gegeben ist, die Summe folgender Reihe zu finden:
\[\left(\frac{1}{p}\right)_3A_1+\left(\frac{2}{p}\right)_3A_2+\left(\frac{3}{p}\right)_3A_3+\cdots\text{ wo }\left(\frac{\varkappa}{p}\right)_3=1, \frac{-1+\sqrt{-3}}{2}, \frac{-1-\sqrt{-3}}{2}\]
jenachdem \(\varkappa\) der Reihe der \(\alpha\), \(\beta\), oder \(\gamma\) resp. angehört. Die Lösung ist sehr leicht es ist nämlich
\[3\sum\limits_{1}^{p-1}{}_{\varkappa}\left(\frac{\varkappa}{p}\right)_3^2f\left(\frac{2\varkappa\pi}{p}\right)=(z_1+h^2z_2+hz_3)\cdot\sum\limits_{1}^{\infty}{}_{m}\left(\frac{m}{p}\right)_3A_m\]
wo
\[h=\frac{-1+\sqrt{-3}}{2},\quad\text{ oder }h^3=1\]
und
\[z_1=\sum\limits_{0}^{p-1}{}_{\varkappa}\cos\frac{2\alpha\varkappa^3\pi}{p},\quad z_2=\sum\limits_{0}^{p-1}{}_{\varkappa}\cos\frac{2\beta\varkappa^3\pi}{p},\quad z_3=\sum\limits_{0}^{p-1}{}_{\varkappa}\cos\frac{2\gamma\varkappa^3\pi}{p}.\]
Dieser Satz ist die Quelle folgender Resultate, für welche ich noch einige Bezeichnungen mittheilen muß: Wenn man unter \(\sum\alpha\), \(\sum\beta\), \(\sum\gamma\) die Summen aller \(\alpha\), \(\beta\), \(\gamma\) zwischen 0 und \(p\) versteht so sind diese Summen ohne Interesse, alle einander gleich, nämlich \(=\frac{p(p-1)}{6}\), es sind also darunter nur die Summen zwischen 0 und \(\frac{p}{2}\) zu verstehen; die Summen der Quadrate aber \(\sum\alpha^2\), \(\sum\beta^2\), \(\sum\gamma^2\) sind verschieden, und \NFolio{KB}{50}können in den Grenzen 0 und \(p\) genommen werden. Unter dieser Voraussetzung lassen sich \(\sum\alpha^2\), \(\sum\beta^2\), \(\sum\gamma^2\) durch \(\sum\alpha\), \(\sum\beta\), \(\sum\gamma\) ausdrücken, und zwar sind die Ausdrücke ganz verschieden jenachdem die Zahl 2 der Reihe der \(\alpha\), \(\beta\) oder \(\gamma\) angehört. Es verhält sich ähnlich wie bei den quadratischen Resten der Zahlen \(4n+1\). Die Summation der Reihe \(\sum\nolimits_{0}\left(\frac{2m+1}{p}\right)_3\frac{1}{(2m+1)^2}\) nach dem obigen Satze lehrt nun wie die dreimal drei Größen \(z_1\), \(z_2\), \(z_3\); \(\sum\alpha\), \(\sum\beta\), \(\sum\gamma\), und \(\sum\frac{1}{\alpha_1^2}\), \(\sum\frac{1}{\beta_1^2}\), \(\sum\frac{1}{\gamma_1^2}\) in welchen letzteren \(\alpha_1\) alle ungeraden cubischen Reste von 1 bis ins unendliche \(\beta_1\) alle etc. etc. bezeichnet, so zusammen hängen, daß aus \(z_1\), \(z_2\), \(z_3\) und \(\sum\alpha\), \(\sum\beta\), \(\sum\gamma\), die übrigen drei nämlich \(\sum\frac{1}{\alpha_1^2}\), \(\sum\frac{1}{\beta_1^2}\), \(\sum\frac{1}{\gamma_1^2}\) bestimmt werden können und ebenso \(\sum\alpha\), \(\sum\beta\), \(\sum\gamma\) aus den übrigen sechs, und auch \(z_1\), \(z_2\), \(z_3\) aus den übrigen sechs. Dieß ist ein Beispiel von der Anwendung der obigen Methode und zwar eins der interessantesten. Mit Hilfe der hierdurch erlangten Formeln kann man auch \Sp{gewissermaßen} die Aufgabe lösen: welche von den drei Wurzeln der cubischen Gleichung dem \(z_1\), welche dem \(z_2\), und welche dem \(z_3\) zugehört oder gleich ist, ich sage gewissermaßen, weil man dazu die berechneten Werthe der \(\sum\alpha\), \(\sum\beta\) und \(\sum\gamma\) braucht, welches nicht gut ist, da man lieber aus der Zahl \(p\) oder aus \(4p=t^2+27u^2\) schon entscheiden möchte welche Wurzel jedem der \(z_1\), \(z_2\) und \(z_3\) angehört. Ich habe die Werthe der \(\sum\alpha\), \(\sum\beta\) und \(\sum\gamma\) für die Primzahlen von der Form \(6n+1\) unter 200 alle berechnet, und die Werthe der \(z_1\), \(z_2\), \(z_3\) für alle diese bestimmt, um durch Induction zu finden welches Gesetz obwaltet, habe aber aus den Factoren von \(p-1\) oder aus den Zahlen \(t\) und \(u\) keines finden können. Die drei Wurzeln der cubischen Gleichung liegen eine in den Grenzen \(-2\sqrt{p}\) und \(-\sqrt{p}\), die andere in den Grenzen \(-\sqrt{p}\) und \(+\sqrt{p}\), die dritte in den Grenzen \(+\sqrt{p}\) und \(+2\sqrt{p}\), und es liegt \(z_1=\sum\limits_{0}^{p-1}{}_{\varkappa}\cos\frac{2\varkappa^3\pi}{p}\) in den Grenzen \(-2\sqrt{p}\) bis \(-\sqrt{p}\) für \(p=97\), 139, 151, 199, aber \(z_1\) in den Grenzen \(-\sqrt{p}\) bis \(+\sqrt{p}\) für \(p=13\), 19, 37, 61, 109, 157, 193 und \(z_1\) in den Grenzen \(+\sqrt{p}\) bis \(+2\sqrt{p}\) für \(p=31\), 43, 67, 73, 79, 103, 127, 163, 181. Ich schreibe Ihnen dieß, damit Sie sich an einer Induction versuchen können, wenn Sie wollen. Durch die lineäre Form des \(p\) wie bei \(\sum\cos\frac{2\varkappa^2\pi}{p}\), oder bei den quadratischen Resten, ist hier nichts \NFolio{KB}{51}gethan, auch gelten die Resultate hier nicht so wie dort auch für zusammengesetzte Zahlen, sondern stellen sich da ganz anders; wenn nämlich \(P\) eine zusammengesetzte Zahl bedeutet, so ist \(\sum\limits_{0}^{P-1}\cos\frac{2\varkappa^3\pi}{P}\) wenn \(P=2^r\cdot 3^s\cdot a^\alpha\cdot b^\beta\cdot c^\gamma\cdots\) in folgenden Fällen gleich Null: 1) sobald einer der Primfactoren \(a\), \(b\), \(c\) die Form \(6n-1\) hat, 2) wenn der Exponent der 2 nämlich \(r\) von der Form \(3n+1\) ist, und 3) wenn \(s\) von der Form \(3n+1\) ist. Wenn keiner der Exponenten \(r\), \(s\), \(\alpha\), \(\beta\), \(\gamma\) \(\ldots\) die Form \(3n+1\) hat, so ist \(\sum\limits_{0}^{P-1}\cos\frac{2\varkappa^3\pi}{P}=\) einer ganzen Zahl, welche nur die Factoren 2, 3, \(a\), \(b\), \(c\), \(\ldots\) enthält, wenn aber irgend welche der Factoren \(a\), \(b\), \(c\) einen Exponenten von der Form \(3n+1\) haben, z. B. wenn \(\alpha=3n+1\) und \(\gamma=3m+1\), so ist
\[\sum\limits_{0}^{P-1}\cos\frac{2\varkappa^3\pi}{P}=M\sum\limits_{0}^{a-1}\cos\frac{2\varkappa^3\pi}{a}\cdot\sum\limits_{0}^{c-1}\cos\frac{2\varkappa^3\pi}{c},\]
wo \(M\) eine ganze Zahl ist. Von den drei unendlichen Reihen
\[\sum\frac{1}{{\alpha_1}^2}, \sum\frac{1}{{\beta_1}^2}, \sum\frac{1}{{\gamma_1}^2}\]
ist zu bemerken, daß sie ebenfalls die drei Wurzeln einer cubischen Gleichung mit ganzzahligen Coefficienten sind und daß sie folgenden endlichen Reihen gleich sind
\[c\cdot\sum\limits_{0}^{p-1}{}_{\varkappa}\frac{1}{\left(\cos\frac{2\alpha\varkappa^3\pi}{p}\right)^2},\quad c\cdot\sum\limits_{0}^{p-1}{}_{\varkappa}\frac{1}{\left(\cos\frac{2\beta\varkappa^3\pi}{p}\right)^2},\quad c\cdot\sum\limits_{0}^{p-1}{}_{\varkappa}\frac{1}{\left(\cos\frac{2\gamma\varkappa^3\pi}{p}\right)^2}.\]

Einem Reciprocitätsgesetze für cubische Reste habe ich ebenfalls gleich anfangs nachgestrebt, als ich die cubischen Reste zum Gegenstande meiner Untersuchungen machte, jetzt da ich weiß daß \Name{Jacobi} dieses in der einfachsten Gestalt für complexe Zahlen aufgestellt hat, habe ich vorläufig mit complexen Zahlen von der Form \(\frac{a+b\sqrt{-3}}{2}\) mich befaßt, denn diese Art gehört den cubischen Resten an oder die Art \(a+bh+ch^2\), wo \(h^3=1\) ist. Dieß entfernte mich aber von meinen Reihen \(z_1=\sum\cos\frac{2\varkappa^3\pi}{p}\) etc. die ich durch viele darauf verwandte Mühe lieb gewonnen habe. Erst in der ganz neuen Zeit habe ich die complexen Zahlen \(\frac{a+b\sqrt{-3}}{2}\) wieder mit mehr Liebe angesehen, seit sie mir \NFolio{KB}{52}ein Aequivalent für meine verloren gegangenen \(z_1\), \(z_2\), \(z_3\) zu bieten versprechen, nämlich in den Reihen die aus elliptischen Functionen auf ähnliche Weise gebildet sind, wie jene aus Kreisfunctionen. Die Elliptischen Functionen haben nämlich die reale und imaginäre Periode und so wie \(\cos\frac{2\varkappa\pi}{p}\) dasselbe bleibt wenn man für \(\varkappa\) eine andere Zahl \(\varkappa'\) nimmt, so daß \(\varkappa\equiv\varkappa' \mon{p}\), so ist dieß ähnlich für complexe Zahlen bei \(\operatorname{cos am}\frac{Km+K'ni}{p}\). So wie aber für complexe Zahlen von der Form \(a+b\sqrt{-1}\) die Lemniscate oder das Integral \(\int\frac{dx}{\sqrt{1-x^4}}\) aus der Theorie der Elliptischen Functionen zugeordnet ist, so habe ich gefunden daß für die complexen Zahlen von der Form \(\frac{a+b\sqrt{-3}}{2}\) das Integral \(\int\frac{dx}{\sqrt{1-x^6}}\) dieselbe Rolle spielt, dieß ist nämlich dasjenige elliptische Integral der ersten Art dessen Modul \(=\sqrt{\frac{2-\sqrt{3}}{4}}=\sin 15^{0}\). Es sollte mich sehr wundern, wenn dieß \Name{Jacobi} entgangen sein sollte, überhaupt wenn so einer einen Gegenstand schon behandelt hat, und unser einer macht sich daran, so bleibt einem wenig mehr übrig als eine Ausführung derjenigen Ideen, welche von ihm schon ausgesprochen, oder wenigstens schon gehegt worden sind. Ich studiere jetzt, in Rücksicht auf diese complexen Zahlen, von neuem elliptische Functionen, namentlich die erste Abhandlung von \Name{Abel} in Crelles Journal und ich glaube es wird sich etwas machen lassen, gemacht aber ist bis jetzt noch nichts, nämlich von mir in diesem Fache. Ich habe Sie nun wieder einmal ganz von dem Stande meiner Angelegenheiten au fait gesetzt, und wenn \Name{Dirichlet} dafür sich auch interessiert, so theilen sie ihm davon mit was Sie wollen, ich wollte nur es wäre etwas besseres, was seiner Aufmerksamkeit mehr werth wäre. Wenn Sie einmal zufällig in seinem Ciguarren-Kasten seinen rothen Adler sehen (denn dort soll sein gewöhnlicher Aufenthaltsort sein, wie mir \Name{Arnold} geschrieben hat) so gratuliren Sie ihm in meinem Namen zu dieser Ritterschaft. Wenn \Name{Dirichlet} Ihnen im nächsten Sommer complexe Zahlen-Theorie liest, so nehmen Sie dies dankbar an, ich selbst würde gern mit zuhören, wenn ich könnte, denn Sie können glauben es ist etwas mühsam sich dergleichen alles allein zu machen, wenn man wie ich nur etwa die Haupt-Ideen von anderen erfahren hat. \ldots{}

Leben Sie recht wohl und schreiben Sie mir recht bald wieder. Daß Sie \Name{Dirichlet} und meine Vettern in Berlin von mir grüßen, versteht sich von selbst. Ihr Sie herzlich liebender

\Right{\Name{E. Kummer}.}
\NFolio{KB}{53}\Letter{L2-4}{\Sp{Breslau}, den 10. Apr. 1844.}{Breslau, 10. April 1844}
\Center{Herzlich geliebter Freund!}
Weil ich Sie jetzt nicht hier habe um über unsere complexen Zahlen mündlich conferiren zu können, so theile ich Ihnen einiges schriftlich mit, welches wie ich glaube für Sie um so mehr Interesse haben wird weil es speciell das betrifft worüber Sie hier zuletzt arbeiteten. Ich gehe aber erst von einer anderen Sache aus, nämlich von dem Satze:

Wenn \(f(\alpha)\) die Norm \(p\) hat (\(p\) Primzahl \(\lambda n+1\)), so ist jede complexe Zahl einer reellen congruent für den Modul \(f(\alpha)\).

Hierbei ist nur zu zeigen, daß \(\alpha\equiv\xi \mon{f(\alpha)}\), wo \(\xi\) reell. Dieß scheint sich von selbst zu verstehen, weil \(\xi-\alpha\) wenn
\[1+\xi+\xi^2+\cdots+\xi^{\lambda-1}\equiv 0 \mon{p}\]
stets einen Factor mit \(p\) gemein hat, wie in dem Beweise, daß jede Primzahl \(p\) sich in \(\lambda-1\) complexe Factoren zerlegen läßt gezeigt wird. Es versteht sich aber bei näherer Betrachtung nicht von selbst, sondern bedarf folgenden Beweises. Ich fange den Beweis mit einem Hülfssatze an, der wenn Sie ihn nicht schon selbst allgemein bewiesen haben Ihnen erwünscht sein wird, nämlich wenn
\[f\alpha^2\cdot f\alpha^3\cdot f\alpha^4\cdots f\alpha^{\lambda-1}=A+A_1\alpha+A_2\alpha^2+\cdots+A_{\lambda-1}\alpha^{\lambda-1}\]
so ist allgemein für jeden Werth des \(n\)
\[(A_n-A_{n+1})^2\equiv(A_{n-1}-A_n)(A_{n+1}-A_{n+2}) \mon{p}.\]

Sei
\[A+A_1\alpha+A_2\alpha^2+\cdots+A_{\lambda-1}\alpha^{\lambda-1}=f\alpha^2f\alpha^3f\alpha^4\cdots f\alpha^{\lambda-1}=\Psi(\alpha)\]
so folgt nach sehr bekannten Methoden
\[\begin{aligned}&\lambda A_n-(A+A_1+A_2+\cdots+A_{\lambda-1})\\&=\alpha^n\Psi\alpha+\alpha^{2n}\Psi\alpha^2+\alpha^{3n}\Psi\alpha^3+\cdots+\alpha^{(\lambda-1)n}\Psi\alpha^{\lambda-1}\end{aligned}\]
also wenn \(n+1\) statt \(n\) gesetzt und subtrahirt wird
\[\begin{aligned}&\lambda(A_n-A_{n+1})=\alpha^n(1-\alpha)\Psi\alpha\\&+\alpha^{2n}(1-\alpha^2)\Psi\alpha^2+\alpha^{3n}(1-\alpha^3)\Psi\alpha^3+\cdots+\alpha^{(\lambda-1)n}(1-\alpha^{\lambda-1})\Psi\alpha^{\lambda-1}.\end{aligned}\]
Setzt man hierin wieder erstens \(n+1\) statt \(n\), zweitens \(n-1\) statt \(n\) und bildet den Ausdruck
\[\lambda^2(A_n-A_{n+1})^2-\lambda^2(A_{n-1}-A_n)(A_{n+1}-A_{n+2}),\]
so übersieht man in der That sehr leicht, daß diejenigen Glieder welche \NFolio{KB}{54}das Quadrat eines \(\Psi\) enthalten, nämlich \((\Psi\alpha)^2\), \((\Psi\alpha^2)^2\), \((\Psi\alpha^3)^2\) etc. alle verschwinden, und daß nur diejenigen bleiben, welche Produkte zweier verschiedenen \(\Psi\) enthalten. Jedes Produkt zweier verschiedener \(\Psi\) enthält aber die Factoren \(f\alpha f\alpha^2f\alpha^3\cdots f\alpha^{\lambda-1}\) also den Factor \(p\). Dieser Ausdruck ist daher durch \(p\) theilbar, also die obige Congruenz erwiesen.

Von hier manövrire ich weiter zu meinem Ziele hin. Ich setze:
\[\frac{A_n-A_{n+1}}{A_{n+1}-A_{n+2}}\equiv\xi \mon{p},\]
so ist nach der obigen Congruenz \(\xi\) von \(n\) unabhängig, man hat also die Congruenzen
\[\begin{aligned}A\xi-A_{\lambda-1}&\equiv A_1\xi-A\equiv A_2\xi-A_1\equiv A_3\xi-A_2\equiv\cdots\\&\equiv A_{\lambda-1}\xi-A_{\lambda-2}, \mon{p},\end{aligned}\]
welche ich um des Folgenden willen auch so darstelle
\[\EqKey{or-eq-1797-A}\begin{gathered}A_{\lambda-1}-A\equiv(A-A_1)\xi,\quad A_{\lambda-2}-A_{\lambda-1}\equiv(A-A_1)\xi^2,\\ A_{\lambda-3}-A_{\lambda-2}\equiv(A-A_1)\xi^3,\quad\ldots A_1-A_2\equiv(A-A_1)\xi^{\lambda-1};\end{gathered}\tag{A}\]

Ich schreibe diese Congruenzen auch als Gleichungen
\[\begin{aligned}A\xi-A_{\lambda-1}&=mp+\mu\\ A_1\xi-A&=m_1p+\mu\\ A_2\xi-A_1&=m_2p+\mu\\ \vdots\\ A_{\lambda-1}\xi-A_{\lambda-2}&=m_{\lambda-1}p+\mu.\end{aligned}\]

Diese Gleichungen multiplicire ich resp. mit 1, \(\alpha\), \(\alpha^2\), \(\ldots\) \(\alpha^{\lambda-1}\) und addire, wodurch ich erhalte:
\[\begin{aligned}&(\xi-\alpha)(A+A_1\alpha+A_2\alpha^2+\cdots+A_{\lambda-1}\alpha^{\lambda-1})\\&=p(m+m_1\alpha+m_2\alpha^2+\cdots+m_{\lambda-1}\alpha^{\lambda-1})\end{aligned}\]
und wenn für \(p\) sein Werth
\[p=f(\alpha)\cdot(A+A_1\alpha+A_2\alpha^2+\cdots+A_{\lambda-1}\alpha^{\lambda-1})\]
gesetzt wird und aufgehoben wird so hat man endlich
\[\xi-\alpha=f(\alpha)\cdot(m+m_1\alpha+m_2\alpha^2+\cdots+m_{\lambda-1}\alpha^{\lambda-1})\]
oder
\[\xi-\alpha\equiv 0 \mon{f(\alpha)}.\]
Daß die Zahl \(\xi\) eine Wurzel der Congruenz \(1+\xi+\xi^2+\cdots+\xi^{\lambda-1}\equiv 0 \mon{p}\) ist versteht sich von selbst.

Ich rücke jetzt Ihrem Satze daß zwei verschiedene Zerlegungen des \(p\) sich nur durch Einheiten unterscheiden, wieder einen Schritt \NFolio{KB}{55}näher, aber noch zuvor mache ich eine andere wichtige Angelegenheit ab.

Sei
\[\begin{gathered}f(\alpha)=a+a_1\alpha+a_2\alpha^2+\cdots+a_{\lambda-1}\alpha^{\lambda-1};\\ f\alpha^2f\alpha^3f\alpha^4\cdots f\alpha^{\lambda-1}=A+A_1\alpha+A_2\alpha^2+\cdots+A_{\lambda-1}\alpha^{\lambda-1}\end{gathered}\]
so ist
\[(a+a_1\alpha+a_2\alpha^2+\cdots+a_{\lambda-1}\alpha^{\lambda-1})(A+A_1\alpha+A_2\alpha^2+\cdots+A_{\lambda-1}\alpha^{\lambda-1})=p,\]
entwickelt man dieses Product und zieht das Glied, welches \(\alpha\) enthält, von dem ab, welches kein \(\alpha\) enthält, so erhält man offenbar:
\[(A-A_1)a+(A_{\lambda-1}-A)a_2\Sic{843}+(A_{\lambda-2}-A_{\lambda-1})a_2+\cdots+(A_1-A_2)a_{\lambda-1}=p;\]
macht man nun von den bei \Go{or-eq-1797-A}{(A)} angegebenen Congruenzen Gebrauch so erhält man
\[(A-A_1)(a+a_1\xi+a_2\xi^2+\cdots+a_{\lambda-1}\xi^{\lambda-1})\equiv 0 \mon{p},\]
also auch
\[a+a_1\xi+a_2\xi^2+\cdots+a_{\lambda-1}\xi^{\lambda-1}\equiv 0 \mon{p}\]
oder wenn \(f(\alpha)\) ein Divisor von \(\xi-\alpha\), so ist \(f(\xi)\) durch \(p\) theilbar.

Jetzt endlich betrachte ich zwei verschiedene Zerlegungen der Primzahl \(p\) nämlich
\[p=f\alpha f\alpha^2f\alpha^3\cdots f\alpha^{\lambda-1}\text{ und }p=\varphi(\alpha)\varphi(\alpha^2)\varphi(\alpha^3)\cdots\varphi(\alpha^{\lambda-1}).\]
Nun ist oben erwiesen daß jeder Factor \(f\) ein Divisor von \(\xi-\alpha\) oder \(\xi^2-\alpha\) oder \(\xi^3-\alpha\) \(\ldots\) \(\xi^{\lambda-1}-\alpha\) sein muß, wo \(1+\xi+\xi^2+\cdots+\xi^{\lambda-1}\equiv 0, \mon{p}\), ebenso muß jeder Factor \(\varphi\) ein Divisor einer dieser Größen sein, und zwar so, daß für einen bestimmten Werth des \(\xi\), die Zahl \(\xi-\alpha\) sowohl einen Divisor unter den \(f\) als auch einen Divisor unter den \(\varphi\) haben muß. Als diese Divisoren welche beide in \(\xi-\alpha\) theilbar sind nehme ich \(f(\alpha)\) und \(\varphi(\alpha)\), (welches im Grunde dasselbe ist als wenn ich \(f(\alpha^\mu)\) und \(\varphi(\alpha^\nu)\) genommen hätte). Ich bilde nun das Product
\[\begin{gathered}\varphi(\alpha)\cdot f\alpha^2f\alpha^3f\alpha^4\ldots f\alpha^{\lambda-1}\\=(b+b_1\alpha+b_2\alpha^2+\cdots+b_{\lambda-1}\alpha^{\lambda-1})(A+A_1\alpha+A_2\alpha^2+\cdots+A_{\lambda-1}\alpha^{\lambda-1})\end{gathered}\]
dessen Entwicklung sei
\[C+C_1\alpha+C_2\alpha^2+\cdots+C_{\lambda-1}\alpha^{\lambda-1}.\]
Durch Ausführung der Multiplication erhält man hiernach folgende Werthe der \(C\), \(C_1\), \(C_2\), \(\ldots\) \(C_{\lambda-1}\):
\NFolio{KB}{56}\[\begin{aligned}Ab+A_{\lambda-1}b_1+A_{\lambda-2}b_2+\cdots+A_1b_{\lambda-1}&=C\\ A_1b+Ab_1+A_{\lambda-1}b_2+\cdots+A_2b_{\lambda-1}&=C_1\\ A_2b+A_1b_1+Ab_2+\cdots+A_3b_{\lambda-1}&=C_2\\ \vdots\\ A_{\lambda-1}b+A_{\lambda-2}b_1+A_{\lambda-3}b_2+\cdots+Ab_{\lambda-1}&=C_{\lambda-1}\end{aligned}\]
und hieraus durch Subtraction:
\[\begin{aligned}(A-A_1)b+(A_{\lambda-1}-A)b_1+(A_{\lambda-2}-A_{\lambda-1})b_2+\cdots+(A_1-A_2)b_{\lambda-1}&=C-C_1\\ (A_1-A_2)b+(A-A_1)b_1+(A_{\lambda-1}-A)b_2+\cdots+(A_2-A_3)b_{\lambda-1}&=C_1-C_2\\ (A_2-A_3)b+(A_1-A_2)b_1+(A-A_1)b_2+\cdots+(A_3-A_4)b_{\lambda-1}&=C_2-C_3\\ \vdots\\ (A_{\lambda-2}-A_{\lambda-1})b+(A_{\lambda-3}-A_{\lambda-2})b_1+(A_{\lambda-4}-A_{\lambda-3})b_2+\cdots+(A_{\lambda-1}-A)b_{\lambda-1}&=C_{\lambda-2}-C_{\lambda-1}\end{aligned}\]
Durch Anwendung der Congruenzen \Go{or-eq-1797-A}{(A)} erhält man hieraus
\[\begin{aligned}(A-A_1)(b+b_1\xi+b_2\xi^2+\cdots+b_{\lambda-1}\xi^{\lambda-1})&\equiv C-C_1\\ \xi^{\lambda-1}(A-A_1)(b+b_1\xi+b_2\xi^2+\cdots+b_{\lambda-1}\xi^{\lambda-1})&\equiv C_1-C_2\\ \xi^{\lambda-2}(A-A_1)(b+b_1\xi+b_2\xi^2+\cdots+b_{\lambda-1}\xi^{\lambda-1})&\equiv C_2-C_3\\ \vdots\\ \xi^2(A-A_1)(b+b_1\xi+b_2\xi^2+\cdots+b_{\lambda-1}\xi^{\lambda-1})&\equiv C_{\lambda-2}-C_{\lambda-1}.\end{aligned}\]
Nun ist aber nach der Voraussetzung \(\varphi(\alpha)\) ein Divisor von \(\xi-\alpha\), also \(\varphi(\xi)\equiv 0\), d. i.
\[b+b_1\xi+b_2\xi^2+\cdots+b_{\lambda-1}\xi^{\lambda-1}\equiv 0 \mon{p},\]
also
\[C\equiv C_1\equiv C_2\equiv C_3\equiv\cdots\equiv C_{\lambda-1} \mon{p}\]
Das Product \(\varphi(\alpha)\cdot f\alpha^2f\alpha^3f\alpha^4\ldots f\alpha^{\lambda-1}\) ist also ein vielfaches von \(p\). Darum darf man setzen
\[\varphi(\alpha)f\alpha^2f\alpha^3f\alpha^4\cdots f\alpha^{\lambda-1}=p\cdot\Psi(\alpha)\]
und wenn mit \(f(\alpha)\) multiplicirt und \(p\) weggehoben wird hat man
\[\varphi(\alpha)=f(\alpha)\cdot\Psi(\alpha).\]
Bildet man die Norm und hebt alsdann auf beiden Seiten \(p\), so hat man
\[1=\Psi\alpha\Psi\alpha^2\Psi\alpha^3\cdots\Psi\alpha^{\lambda-1}\]
also \(\Psi(\alpha)\) ist eine Einheit und es unterscheiden sich in der That die Factoren der einen Zerlegung des \(p\) von denen einer anderen Zerlegung nur dadurch, daß Einheiten als Factoren hinzutreten können.

\NFolio{KB}{57}Wenn ich nun weder bescheiden noch unbescheiden, sondern so wie es mir vorkommt selbst mein Urtheil über diese Methoden sagen soll, so finde ich sie trotz dem daß es nur Beweise von Dingen sind, die sich gewissermaßen von selbst verstehen, recht erbaulich und elegant und wenn sich noch manches andere ebenso leicht gestaltet, so gedenke ich diese Dinge im nächsten Semester meinen Zuhörern der Kreistheilung mitzutheilen.

Ich erwarte zur Belohnung für diesen langen Brief, daß Sie mir auch bald einmal von Liegnitz aus schreiben und wenn Sie durch Umstände wie sich allenfalls erwarten läßt gehindert sind hübsche Dinge über unsere complexen Zahlen zu suchen und zu finden so schreiben Sie mir wenigstens den unmathematischen Theil eines Briefes als da ist: Nachrichten über die socialen Zustände von Liegnitz, über bestimmte Personen, über Gymnasium und Academie, über \Name{Köhler} und \Name{Müller}, über \Name{Matthäus} abgeschriebenes Programm, über Ihr und der Ihrigen Befinden, wobei ich zugleich bemerke, daß mein ganzer Hausstand in sehr erwünschtem Wohlsein ist. Einen Rückfall meines Schnupfens habe ich mir neulich mit einem guten warmen Punsche sehr gründlich curirt, so daß ich von Stund an wieder ganz wohl war, und ich rathe Ihnen in ähnlichen Fällen dasselbe Mittel anzuwenden. \ldots{} Nun leben Sie recht wohl, grüßen Sie Ihre Eltern und alle anderen Bekannten und Freunde. Ihr Sie herzlich liebender

\Right{\Name{E. Kummer}.}
\Letter{L2-5}{\Sp{Breslau}, d. 2. Oct. 44.}{Breslau, 2. Oktober 1844}
\Center{Geliebter Freund!}
Da Sie wohl auf Ihren Reisen die Arbeiten über complexe Zahlen und resp. Einheiten etwas werden vernachläßigt haben und mir darum vielleicht hierüber noch nichts Neues zu schreiben haben, so fange ich selbst die Fortsetzung des neuen Briefwechsels an.

Seit unserer Trennung habe ich einiges erarbeitet, und zwar zunächst ein kleines Aufsätzchen für \Name{Crelle}: „Ueber die Divisoren gewisser Formen der Zahlen, welche aus der Theorie der Kreistheilung entstehen“ \ldots{} Ist nämlich \(p-1=e\cdot f\), und man theilt die Wurzeln der Gleichung \(x^p=1\) in \(e\) Perioden von je \(f\) Gliedern, welche ich mit \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{e-1}\) bezeichne, so ist bekanntlich
\[(y-\eta)(y-\eta_1)(y-\eta_2)\cdots(y-\eta_{e-1})=y^e+c_1y^{e-1}+c_2y^{e-2}+\cdots+c_e=\Phi(y)\]
eine ganze rationale Function mit ganzzahligen Coefficienten. Die \NFolio{KB}{58}Divisoren dieser Form \(\Phi(y)\) untersuche ich zunächst und finde folgende Sätze: I. Jede Primzahl \(q\), welche ein \(e^{\text{ter}}\) Potenzrest von \(p\) ist, ist Divisor von \(\Phi(y)\) oder genauer die Congruenz \(\Phi(y)\equiv 0 \Mon{q}\) hat wenn \(q\) ein \(e^{\text{ter}}\) Potenzrest von \(p\) und Primzahl ist immer \(e\) reale Wurzeln. II. \(p\) selbst ist auch Divisor von \(\Phi(y)\). III. Wenn der Grad \(e\) der Form \(\Phi(y)\) eine Primzahl ist, so hat \(\Phi(y)\) keine anderen Divisoren als solche welche \(e^{\text{te}}\) Potenzreste von \(p\) sind und den Divisor \(p\) selbst. IV. Wenn \(e\) eine zusammengesetzte Zahl ist und die von Eins verschiedenen Divisoren \(d\), \(d'\), \(d''\) \(\ldots\) hat, so kann \(\Phi(y)\) außer den Primfactoren welche \(e^{\text{te}}\) Potenzreste des \(p\) sind und \(p\) selbst auch eine \Sp{endliche Anzahl} anderer Primfactoren enthalten, welche nur \(d^{\text{te}}\) oder \(d'^{\text{te}}\) etc. Potenzreste von \(p\) sind. Dieselben Sätze gelten auch von der Form
\[F(\eta)F(\eta_1)F(\eta_2)\cdots F(\eta_{e-1})=\Psi\]
in welcher \(F(\eta)=z\eta+z_1\eta_1+z_2\eta_2+\cdots+z_{e-1}\eta_{e-1}\), auch kommt nebenbei noch manches in dem Aufsätzchen vor.

Ferner habe ich in diesen Tagen einen wahrhaftigen strengen Beweis dafür gesucht und gefunden, daß jede Primzahl \(p=5m+1\) in die Form \(p=f(\alpha)f(\alpha^2)f(\alpha^3)f(\alpha^4)\) gesetzt werden kann. Nach \Go{or-4-s9}{§ 9} meiner Dissertation hängt alles nur von dem Beweise des Satzes ab, daß wenn \(c\), \(c_1\), \(c_2\), \(c_3\), \(c_4\) beliebige Größen sind die complexe Zahl \(c+c_1\alpha+c_2\alpha^2+c_3\alpha^3+c_4\alpha^4\), dadurch daß man diese Größen um ganze Zahlen vermehrt oder vermindert immer dahin gebracht werden kann daß ihre Norm kleiner als Eins wird. Die hierzu hinreichenden ganzen Zahlen werden zunächst so gewählt, daß \(c-\varkappa\), \(c_1-\varkappa_1\), \(c_2-\varkappa_2\), \(c_3-\varkappa_3\), \(c_4-\varkappa_4\) alle in einem Intervalle liegen welches kleiner als Eins ist oder daß der Unterschied der größten und kleinsten kleiner als Eins wird. Dieß kann auf 5 wesentlich verschiedene Arten geschehen, wie leicht einzusehen ist; von diesen 5 Arten wähle ich diejenige für welche das ganze Intervall das möglichst kleinste wird. Oder wenn man die um ganze Zahlen veränderten Coefficienten der Größe nach ordnet, und den Unterschied des größten vom nächst kleineren \(\delta_1\) nennt, den Unterschied dieses vom nächsten \(\delta_2\), etc., so ist das ganze Intervall \(\delta_1+\delta_2+\delta_3+\delta_4\), welches \(<1\) ist, (die \(\delta\) sind alle positiv). Macht man den größten Coefficienten durch Subtraction von 1 zum kleinsten so bleibt das Intervall in welchem alle liegen kleiner als 1, etc. Setzt man nun \(1=\delta+\delta_1+\delta_2+\delta_3+\delta_4\), so kann man immer die Sache so einrichten, daß \(\delta\) größer wird als alle \(\delta_1\), \(\delta_2\), \(\delta_3\), \(\delta_4\). Alles dieß war mir und auch Ihnen schon bekannt, nun kommt aber erst die Anwendung.

\NFolio{KB}{59}Es ist
\[f(\alpha)f(\alpha^4)=-P(\alpha+\alpha^4)-Q(\alpha^2+\alpha^3),\]
wenn
\[f(\alpha)=a+a_1\alpha+a_2\alpha^2+a_3\alpha^3+a_4\alpha^4\]
wo
\[\begin{aligned}P&=a^2+a_1^2+a_2^2+a_3^2+a_4^2-aa_1-a_1a_2-a_2a_3-a_3a_4-a_4a\\ Q&=a^2+a_1^2+a_2^2+a_3^2+a_4^2-aa_2-a_1a_3-a_2a_4-a_3a_5\Sic{844}-a_4a_1\end{aligned}\]
oder
\[\begin{aligned}2P&=(a-a_1)^2+(a_1-a_2)^2+(a_2-a_3)^2+(a_3-a_4)^2+(a_4-a)^2\\ 2Q&=(a-a_2)^2+(a_1-a_3)^2+(a_2-a_4)^2+(a_3-a)^2+(a_4-a_1)^2\end{aligned}\]
ferner wird \(Nf(\alpha)=-P^2-Q^2+3PQ=PQ-(P-Q)^2\). Hieraus folgt zunächst, daß wenn \(P\) und \(Q\) beide kleiner als 1 sind, auch \(Nf(\alpha)\) kleiner als 1 sein muß. Löst man ferner die Gleichung \(-P^2-Q^2+3PQ-Nf(\alpha)=0\) auf, so wird \(P=\frac{3Q\pm\sqrt{5Q^2-4Nf(\alpha)}}{2}\) woraus folgt, daß \(Nf(\alpha)<\frac{5}{4}Q^2\) ist, also wenn \(Q^2<\frac{4}{5}\), so ist \(Nf(\alpha)<1\), ebenso wenn \(P^2<\frac{4}{5}\) ist \(Nf(\alpha)<1\).

Nun kann man ohne daß \(Nf(\alpha)\) sich ändert den ersten Coefficienten zum größten machen und den zweiten zum nächstgrößten (nämlich durch Multiplikation mit einer passenden Potenz von \(\alpha\) und durch Substitution von \(\alpha^\varkappa\) statt \(\alpha\)), es sei also \(a\) der größte \(a_1\) der nächstgrößte Coefficient. Wegen der Größe der übrigen sind nun folgende 6 Fälle zu unterscheiden:
\[\begin{aligned}\text{1.}\quad&a>a_1>a_2>a_3>a_4; a-a_1=\delta_1, a_1-a_2=\delta_2, a_2-a_3=\delta_3, a_3-a_4=\delta_4;\\&2P=\delta_1^2+\delta_2^2+\delta_3^2+\delta_4^2+(\delta_1+\delta_2+\delta_3+\delta_4)^2;\\&2Q=(\delta_1+\delta_2)^2+(\delta_2+\delta_3)^2+(\delta_3+\delta_4)^2+(\delta_1+\delta_2+\delta_3)^2+(\delta_2+\delta_3+\delta_4)^2.\end{aligned}\]
\[\begin{aligned}\text{2.}\quad&a>a_1>a_2>a_4>a_3, a-a_1=\delta_1, a_1-a_2=\delta_2, a_2-a_4=\delta_3, a_4-a_3=\delta_4;\\&2P=\delta_1^2+\delta_2^2+(\delta_3+\delta_4)^2+\delta_4^2+(\delta_1+\delta_2+\delta_3)^2;\\&2Q=(\delta_1+\delta_2)^2+(\delta_2+\delta_3+\delta_4)^2+\delta_3^2+(\delta_1+\delta_2+\delta_3+\delta_4)^2+(\delta_2+\delta_3)^2.\end{aligned}\]
\[\begin{aligned}\text{3.}\quad&a>a_1>a_3>a_2>a_4; a-a_1=\delta_1, a_1-a_3=\delta_2, a_3-a_2=\delta_3, a_2-a_4=\delta_4;\\&2P=\delta_1^2+(\delta_2+\delta_3)^2+\delta_3^2+(\delta_3+\delta_4)^2+(\delta_1+\delta_2+\delta_3+\delta_4)^2;\\&2Q=(\delta_1+\delta_2+\delta_3)^2+\delta_2^2+\delta_4^2+(\delta_1+\delta_2)^2+(\delta_2+\delta_3+\delta_4)^2.\end{aligned}\]
\[\begin{aligned}\text{4.}\quad&a>a_1>a_3>a_4>a_2, a-a_1=\delta_1, a_1-a_3=\delta_2, a_3-a_4=\delta_3, a_4-a_2=\delta_4;\\&2P=\delta_1^2+(\delta_2+\delta_3+\delta_4)^2+(\delta_3+\delta_4)^2+\delta_3^2+(\delta_1+\delta_2+\delta_3)^2;\\&2Q=(\delta_1+\delta_2+\delta_3+\delta_4)^2+\delta_2^2+\delta_4^2+(\delta_1+\delta_2)^2+(\delta_2+\delta_3)^2.\end{aligned}\]
\[\begin{aligned}\text{5.}\quad&a>a_1>a_4>a_2>a_3, a-a_1=\delta_1, a_1-a_4=\delta_2, a_4-a_2=\delta_3, a_2-a_3=\delta_4;\\&2P=\delta_1^2+(\delta_2+\delta_3)^2+\delta_4^2+(\delta_3+\delta_4)^2+(\delta_1+\delta_2)^2;\\&2Q=(\delta_1+\delta_2+\delta_3)^2+(\delta_2+\delta_3+\delta_4)^2+\delta_3^2+(\delta_1+\delta_2+\delta_3+\delta_4)^2+\delta_2^2.\end{aligned}\]
\NFolio{KB}{60}\[\begin{aligned}\text{6.}\quad&a>a_1>a_4>a_3>a_2, a-a_1=\delta_1, a_1-a_4=\delta_2, a_4-a_3=\delta_3, a_3-a_2=\delta_4;\\&2P=\delta_1^2+(\delta_2+\delta_3+\delta_4)^2+\delta_4^2+\delta_3^2+(\delta_1+\delta_2)^2;\\&2Q=(\delta_1+\delta_2+\delta_3+\delta_4)^2+(\delta_2+\delta_3)^2+(\delta_3+\delta_4)^2+(\delta_1+\delta_2+\delta_3)^2+\delta_2^2.\end{aligned}\]
Für die Fälle 1, 2, 5, 6 beweist man sehr leicht daß \(P<(\delta_1+\delta_2+\delta_3+\delta_4)^2\), weil \(\delta_1\), \(\delta_2\), \(\delta_3\), \(\delta_4\) in allen Fällen positiv sind. Es ist aber \(\delta_1+\delta_2+\delta_3+\delta_4\) immer kleiner als \(\frac{4}{5}\), weil \(1=\delta+\delta_1+\delta_2+\delta_3+\delta_4\) und \(\delta\) größer als \(\delta_1\), \(\delta_2\), \(\delta_3\), \(\delta_4\), also \(P<(\frac{4}{5})^2\), also auch \(P<\frac{4}{5}\), also \(Nf(\alpha)<1\).

Für die Fälle 3 und 4 reicht dieses nicht aus. Hier wird aber ebenso leicht bewiesen daß \(P\) und \(Q\) beide \(<1\) sind. Es ist nämlich für den Fall 3
\[\begin{gathered}P=\delta_1^2+\delta_2^2+2\delta_3^2+\delta_4^2+2\delta_2\delta_3+2\delta_3\delta_4+\delta_1\delta_2+\delta_1\delta_3+\delta_1\delta_4+\delta_2\delta_4,\\ \text{also }P<(\delta_1+\delta_2+2\delta_3+\delta_4)^2\\ Q=\delta_1^2+2\delta_2^2+\delta_3^2+\delta_4^2+2\delta_1\delta_2+2\delta_2\delta_3+\delta_1\delta_3+\delta_2\delta_4+\delta_3\delta_4,\\ \text{also }Q<(\delta_1+2\delta_2+\delta_3+\delta_4)^2,\end{gathered}\]
für den Fall 4
\[\begin{gathered}P=\delta_1^2+\delta_2^2+2\delta_3^2+\delta_4^2+2\delta_2\delta_3+2\delta_3\delta_4+\delta_2\delta_4+\delta_1\delta_2+\delta_1\delta_3,\\ \text{also }P<(\delta_1+\delta_2+2\delta_3+\delta_4)^2,\\ Q=\delta_1^2+2\delta_2^2+\delta_3^2+\delta_4^2+2\delta_1\delta_2+\delta_1\delta_3+\delta_1\delta_4+2\delta_2\delta_3+\delta_2\delta_4+\delta_3\delta_4,\\ \text{also }Q<(\delta_1+2\delta_2+\delta_3+\delta_4)^2,\end{gathered}\]
es ist aber
\[\delta_1+2\delta_2+\delta_3+\delta_4<\delta+\delta_1+\delta_2+\delta_3+\delta_4\quad\text{ also }<1,\]
ebenso
\[\delta_1+\delta_2+2\delta_3+\delta_4<(\delta+\delta_1+\delta_2+\delta_3+\delta_4)\quad\text{ also }<1,\]
da also in beiden Fällen \(P\) und \(Q\) kleiner als 1 sind so ist auch hier \(Nf(\alpha)<1\), w. z. b. w.

Ich habe schon etwas daran gearbeitet einen ähnlichen Beweis für \(\lambda=7\) zu machen, natürlich müßten dabei die 120 verschiedenen Fälle welche den obigen 6 analog sind, unter gemeinsame Gesichtspunkte gefaßt werden. Es wird mir zum Beweise glaube ich folgender einfache Satz behilflich sein. Es ist immer
\[c^2+c_1^2+c_2^2+\cdots+c_n^2>\frac{(c+c_1+c_2+\cdots+c_n)^2}{n+1},\]
was auch die \(n+1\) Größen \(c\), \(c_1\), etc. sein mögen.

Elegant ist der gefundene Beweis der Zerlegbarkeit der Primzahlen \(p=5m+1\) in vier complexe Factoren nicht, indessen es ist doch ein strenger Beweis, und wenn es mir gelingen sollte auf diesem Wege weiterzugehen, so glaube ich wird schon der Beweis für den \NFolio{KB}{61}Fall \(\lambda=7\) auf den für \(\lambda=5\) günstig zurückwirken, denn beim weitergehen wird man genöthigt das mehr Zufällige außer Acht zu lassen und das Wesentliche festzuhalten.

Ich erwarte nun nächstens einen recht ausführlichen Brief von Ihnen nicht allein über Ihre Arbeiten in unserem Gebiete, sondern auch über die Berliner Mathematiker überhaupt und über deren Bestrebungen u. s. w. auch über Ihren Besuch bei \Name{Scherk} in Kiel, und wie Sie mein kleines Pathchen daselbst gefunden haben. \Name{Jacobi} hat mir noch nicht geschrieben, hat mir aber durch \Name{Rosenhain} versprechen lassen es bald nach seiner Ankunft in Berlin zu thun. Ich beneide Sie eigentlich darum, daß Sie jetzt in Berlin an der Quelle mathematischen Wissens sitzen, obgleich es mir andererseits auch gar nicht unlieb ist, daß ich fern von unmittelbarer Einwirkung der großen Mathematiker meine mathematische Selbstständigkeit besser habe bewahren können als mancher andere meines Gleichen. Nun leben Sie recht wohl mein herzlich geliebter Freund und schreiben Sie recht bald

\Right{Ihrem}
\Right{\Name{Kummer}.}
\Letter{L2-6}{\Sp{Breslau} den 16. Octbr. 1844.}{Breslau, 16. Oktober 1844}
\Center{Herzlich geliebter Freund!}
Ich bin zu Ende der Ferien noch ziemlich fleißig gewesen und theile Ihnen als meinem Mitarbeiter im Reiche der complexen Zahlen einige Resultate meines Fleißes mit, welche Sie in dem beiliegenden Nachtrage zu meinem Programme finden. Nachdem Sie denselben durchgelesen haben bitte ich Sie ihn mit den gehörigen Empfehlungen von mir, an \Name{Jacobi} zu übergeben, welchem dieser Nachtrag ebenso wie das Programm selbst gewidmet ist. Sie werden aus demselben ersehen, daß der Beweis der Zerfällbarkeit in 4 compl. Factoren der Primzahlen \(5m+1\) in der That noch schöner Vereinfachungen fähig war, und daß der Fall \(\lambda=7\) sich ganz nach denselben Principien abmachen läßt. Es ist in diesen beiden Fällen möglich gemacht worden die verschiedene Stellung der Coefficienten \(a\), \(a_1\), \(a_2\), \(\ldots\) \(a_{\lambda-1}\) in der complexen Zahl \(a+a_1\alpha+a_2\alpha^2+\cdots+a_{\lambda-1}\alpha^{\lambda-1}\) ganz außer Acht zu lassen, weil der Beweis sich auf eine Größe stützt welche eine symmetrische Function aller dieser Coeffieienten\Sic{845}, und auch der Differenzen je zweier derselben ist. Weiter auszudehnen geht diese Art des Beweises \NFolio{KB}{62}nicht, ich zweifle aber nicht daran, daß auch für \(\lambda=11\), 13, 17, 19 sich ähnliche einfache Beweise werden finden lassen.

Ferner habe ich alle Hauptresultate meines Programmes jetzt auch für diejenigen complexen Zahlen bewiesen, welche nicht aus den Wurzeln \(\alpha\) der Gleichung \(\alpha^\lambda=1\), sondern aus den \Sp{Perioden} dieser Wurzeln gebildet sind. Es gestalten sich auch diese allgemeineren Resultate ebenso einfach und zum Theil noch eleganter als die für den speciellen Fall, wo die Perioden eingliedrig also die Wurzeln selbst sind.

Es ist nun aber nachdem ich Ihnen so fleißig Nachrichten gegeben habe wohl auch an der Zeit, daß Sie mir einmal schreiben. Thun Sie dieß ja recht bald, sonst drohe ich Ihnen mit meiner ganzen Ungnade. Grüßen Sie \Name{Joachimsthal}, \Name{Arnold} und alle welche mir lieb und werth sind, von Ihrem Sie herzlich liebenden

\Right{\Name{E. Kummer}.}
\Letter{L2-7}{\Sp{Breslau} den 26. Decbr. 1844.}{Breslau, 26. Dezember 1844}
\Center{Herzlich geliebter Freund!}
Tausend Dank für Ihre beiden Briefe. Leider werde ich Ihnen dießmal wenig oder gar nichts mathematisches schreiben können, denn ich bin seit längerer Zeit sehr faul gewesen, und habe mich damit begnügt meine beiden Collegien ordentlich nicht nur zu lesen, sondern auch auszuarbeiten. Außerdem habe ich in der Philomathie, die Sie ja wohl dem Namen nach kennen (einem Vereine von Professoren die alle 14 Tage einmal zusammen kommen von einem einen Vortrag oder Abhandlung anhören und dann essen) einen Vortrag gehalten und zwar über das quantitativ Unendliche. Derselbe bestand aus zwei Theilen einem allgemeinen welchen ich aufgeschrieben hatte und ablas und einem speciellen welchen ich frei vortrug. Dieser Vortrag hat mich einige Zeit ganz beschäftigt und sehr interessirt, er hatte überall philosophische Form und es ist mir wirklich gelungen bei denen meiner Zuhörer welche überhaupt zu denken sich nicht scheuen nicht nur Interesse sondern auch Achtung vor dem mathematischen zu erwecken.

Ehe ich nun speciell auf den Inhalt Ihrer Mittheilungen eingehe will ich Ihnen noch einmal den guten Rath wiederholen, mit ihren mathematischen Untersuchungen Epoche zu machen, nämlich recht zu verstehen ἐπ-οχή von ἐπέχω anhalten abschließen. Halten Sie einen Augenblick an bei dem was Sie haben, formen Sie es \NFolio{KB}{63}zu einem Ganzen, wenn auch nicht alles, doch das Hauptsächlichste, alsdann lassen Sie sich so rasch als möglich zum Doctor machen. Ich rathe Ihnen zu dieser Eile hauptsächlich darum weil ich sehe daß Sie sich in Berlin nicht nur übel befinden sondern auch langweilen, trotz aller Arbeit. Es fehlt Ihnen dort ein Haupterforderniß des guten Gelingens: das Arbeiten mit Muße und mit Freude an allem was man zu Tage fördert, diese kann und muß man rein genießen und hat dabei durchaus nicht nöthig eitel zu sein, oder seine eigenen Productionen zu überschätzen. Vor ein paar Tagen erhielt ich als Ergänzung zu einem Theile Ihrer Mittheilungen das \Name{Crelle}sche Journal mit der Abhandlung von \Name{Eisenstein} über die cubischen Formen. Es ist eine vortreffliche Abhandlung, welche uns manches aufklärt was wir bisher nur unbestimmt gleichsam vermuthet hatten, nur eins habe ich als eine Hauptsache bei oberflächlicher Lectüre noch vermißt, nämlich daß jede Primzahl welche cubischer Rest von \(p\) ist sich entweder durch die Hauptform oder durch eine der nichtäquivalenten associirten Formen darstellen läßt und nur durch eine.

Was übrigens die Anzahl der Zahlen \(\Psi(\alpha)\) betrifft welche die Kreistheilung gewährt, so ist dieselbe durch folgende höchst einfache Regel gegeben: „Die Anzahl der wesentlich verschiedenen Zahlen \(\Psi(\alpha)\) ist immer gleich derjenigen ganzen Zahl welche nur um einen echten Bruch größer ist als \(\frac{\lambda}{6}\)“; also für \(\lambda=5\) ist die Anzahl 1, für \(\lambda=7\) Anzahl 2, für \(\lambda=11\) Anzahl 2, \(\lambda=13\) giebt diese Anzahl 3, \(\lambda=17\) ebenfalls 3, \(\lambda=19\) Anzahl 4 etc. Schon bei \(\lambda=11\) giebt die Kreistheilung nicht mehr alle möglicherweise durch die \(f(\alpha)\) zu bildenden \(\Psi(\alpha)\) welche der Gleichung \(\Psi(\alpha)\Psi(\alpha^{-1})=p\) genügen.

Von besonderer Wichtigkeit scheint mir der Gesichtspunkt den Sie mir mitgetheilt haben: wenn \(p\) nicht als \(Nf(\alpha)\) darstellbar ist, daß alsdann immer einige Zahlen (endlich viele und zwar wenige) existiren von der Art daß \(mp\) als \(Nf(\alpha)\) darstellbar sei für alle möglichen Werthe des \(p=2\varkappa\lambda+1\). Es ist auch leicht anderweitig zu zeigen daß eine endliche Anzahl dieser \(m\) ausreichend ist, wie viele aber nöthig und ausreichend sind mag wohl denselben Rang der Schwierigkeit haben als die Untersuchung der Anzahl quadratischer Formen für eine Determinante.

\Name{Eisensteins} Art und Weise zu den associirten Formen zu gelangen gefällt mir nicht recht, ich glaube man müsse dazu durch die Lösung folgender Aufgabe kommen nämlich: zu untersuchen welche Formen des \(e^{\text{ten}}\) Grades mit \(e\) Unbestimmten haben die Eigenschaft \NFolio{KB}{64}daß sie nur solche Divisoren haben, welche \(e^{\text{te}}\) Potenzreste von einer gegebenen Primzahl \(p\) sind (wo \(e\) auch vorläufig Primzahl ist) und \(p\equiv 1 \mon{e}\).

Grüßen Sie \Name{Joachimsthal}, \Name{Rühle} und \Name{Eisenstein} recht herzlich von mir, ich werde ihnen nichts schuldig bleiben sondern nächstens bei passender Gelegenheit als z. B. zu meinem Geburtstage auch auf deren und Ihr Wohl trinken. Ich fasse nun ihren Geburtstag und das Neujahr zusammen und schenke Ihnen nichts weniger als meine herzliche Liebe wie immer

\Right{Ihr}
\Right{\Name{Kummer}.}
\Letter{L2-8}{\Sp{Breslau} den 18. October 1845.}{Breslau, 18. Oktober 1845}
\Center{Herzlich geliebter Freund!}
Nicht allein in der Absicht, daß Sie meine Arbeiten kennen lernen um sie wo es sein kann bei Ihren eigenen zu benutzen, sondern besonders auch um meiner selbst Willen, um für mich etwas Ordnung und Klarheit hineinzubringen schreibe ich Ihnen schon wieder davon, und zwar heute nur über allgemeine Theorie der complexen Zahlen, ohne Anwendungen. Ich werde Ihnen vorzüglich nur eine Sammlung von Sätzen geben können aber in einer wohlgeordneten Folge, so daß Sie sich allenfalls Schritt für Schritt die Beweise selbst machen können, auch werde ich dieselben wohl hier und da mit Glossen versehen. Die Bezeichnungen, welche ich habe, werden Ihnen wohl aus dem vorigen Briefe und sonst schon bekannt sein, nämlich \(\lambda-1=e\cdot f\) und \(q\) zum Exponenten \(f\) gehörig modulo \(\lambda\) und Primzahl \Sp{aber kein Factor von} \(N(\eta-\eta_r)\). Ich unterscheide auch hier gar nicht mehr Primzahlen \(p\) von den \(q\), sondern nehme die zum Exponenten 1 gehörigen Primzahlen als eben in demselben Rechte befindlich als die andern, es sind für diese nur die Perioden eingliedrig und \(f=1\).

Nun beginnt die Reihe von Sätzen:

1. Lehrsatz: Jede complexe Zahl \(f(\alpha)\) läßt sich und zwar nur auf eine einzige Weise in die Form setzen
\[f(\alpha)=\Phi(\eta)+\alpha\Phi_1(\eta)+\alpha^2\Phi_2(\eta)+\cdots+\alpha^{f-1}\Phi_{f-1}(\eta).\]

2. Erklärung: Wenn für \(\eta=u\) (\(u\) Wurzel der bekannten Congruenz) zugleich folgende Congruenzen Statt haben:
\[\Phi(u)\equiv 0, \Phi_1(u)\equiv 0, \Phi_2(u)\equiv 0, \ldots \Phi_{f-1}(u)\equiv 0 \mon{q}\] \NFolio{KB}{65}so soll dieses kurz ausgedrückt werden durch: \(f(\alpha)\equiv 0 \mon{q}\), für \(u=\eta\).

3. Lehrsatz: Wenn \(f(\alpha)\equiv 0 \mon{q}\) für \(u=\eta\), so ist \(Nf(\alpha)\equiv 0 \mon{q^f}\) und umgekehrt; wenn \(Nf(\alpha)\equiv 0 \mon{q^f}\), so ist \(f(\alpha)\equiv 0 \mon{q}\) für \(\eta=u\) (d. h. nicht für eine bestimmte, sondern für irgend eine Congruenzwurzel \(u\)). Dieß ist der Satz welchen ich Ihnen schon bei Ihrer Anwesenheit in Breslau mitgetheilt habe. \ldots{}

Bemerkung: Die jetzt folgenden Sätze über Theilbarkeit einer complexen Zahl durch eine ganze Zahl beziehen sich alle nur auf den Fall, wo die complexe Zahl nicht in ihrem entwickelten Zustande fertig ist, sondern als Product complexer Factoren gegeben.

4. Lehrsatz: Wenn eine complexe Zahl aus Factoren besteht, und es wird ein Factor \(\equiv 0 \mon{q}\) für \(u=\eta_r\), so behält auch die Zahl nach Ausführung der Multiplication diese Eigenschaft; und umgekehrt: Wenn eine entwickelte complexe Zahl \(\equiv 0 \mon{q}\) für \(u=\eta_r\) ist, und dieselbe läßt sich in Factoren zerlegen, so muß auch einer der Factoren \(\equiv 0 \mon{q}\) für \(u=\eta_r\) sein.

Ein wichtiger Satz, welcher sich fast von selbst zu verstehen scheint, aber doch eines Beweises bedarf so gut als die übrigen; daß ich diesen Satz als sich von selbst verstehend angenommen, und auch auf den Fall stillschweigend übertragen hatte, wo zwei Factoren für \(u=\eta\) congruent Null werden \(\mon{q}\), wo also das Product \(\equiv 0 \mon{q^2}\) wird, hat mich lange an einer richtigen Erkenntnis des Gegenstandes gehindert, in diesem Falle ist nämlich für \(u=\eta\) die Form des unentwickelten Productes durch \(q^2\) theilbar in der entwickelten Form aber ist es nur durch \(q\) theilbar.

Lehrsatz: Wenn eine (in Form eines Productes erscheinende) complexe Zahl für alle verschiedenen Congruenzwurzeln \(u=\eta\), \(u_1=\eta\), \(u_2=\eta\), \(\ldots\) \(u_{e-1}=\eta\) einzeln congruent Null wird \(\mon{q}\), so ist sie selbst durch \(q\) theilbar, wenn aber diese complexe Zahl für irgend eine Congruenzwurzel \(u_r=\eta\) nicht \(\equiv 0\) wird \(\mon{q}\), so ist diese Zahl auch nicht durch \(q\) theilbar.

Es bezeichne jetzt \(f(\eta)\) eine complexe Zahl nur aus Perioden gebildet, von der Art daß \(f(\eta)f(\eta_1)f(\eta_2)\ldots f(\eta_{e-1})\) durch \(q\), aber nicht durch \(q^2\), theilbar ist, es sei ferner \(f(\eta_1)f(\eta_2)\ldots f(\eta_{e-1})=F(\eta)\) und \(u\) sei diejenige Congruenzwurzel welche der Bedingung \(f(\eta)\equiv 0 \mon{q}\) \NFolio{KB}{66}für \(\eta=u\) genügt (eine dieser Wurzeln muß bekanntlich dieser Bedingung genügen).

Erklärung des Ausdruckes \Sp{idealer Primfactor} einer complexen Zahl:

Wenn eine complexe Zahl, nachdem sie mit \(F(\eta_r)\) multiplicirt ist, durch \(q\) theilbar ist, so wollen wir dieß so ausdrücken: \Sp{sie enthält den zu \(\eta_r=u\) gehörigen idealen Primfactor des \(q\).}

Wenn ferner eine complexe Zahl, nachdem sie durch eine beliebig hohe Potenz von \(F(\eta_r)\) als \(\{F(\eta_r)\}^m\) multiplicirt ist, den realen Factor \(q^{\mu}\), aber nicht \(q^{\mu+1}\) enthält, wo \(\mu<m\) ist so wollen wir dieß so ausdrücken: \Sp{sie enthält den zu \(\eta_r=u\) gehörigen idealen Primfactor des \(q\)} \(\mu\) mal.

Es wird Sie diese Definition beim ersten Anblick ziemlich kalt lassen, und Sie können vielleicht denken es wäre einfacher zu definiren daß wenn \(\Phi(\alpha)\) für \(\eta=u\) den realen Factor \(q\) \(\mu\) mal enthält sie als den entsprechenden idealen Factor ebenso oft enthaltend anzusehen sei. Dieß stimmt für den Fall \(\mu=1\) vollkommen mit der gegebenen Erklärung; für \(\mu>1\) aber ist es ganz nichtsnutzig, weil dann eine und dieselbe complexe Zahl jenachdem sie als Product oder entwickelt erscheint den idealen Factor das einemal öfter als das anderemal enthalten würde. Bei der von mir gewählten Definition sind die idealen Factoren einer Zahl vollkommen fest, welches in den folgenden Sätzen festgestellt wird.

Lehrsatz: Wenn man durch Multiplication mit \((F(\eta)_r)^m\Sic{846}\) gefunden hat, daß eine complexe Zahl den zu \(u=\eta_r\) gehörigen idealen Primfaktor des \(q\) \(\mu\) mal enthält, so bleibt dasselbe Resultat auch feststehen, wenn man \(m\) beliebig anders jedoch immer \(m\geqq\mu\) wählt.

Lehrsatz: Wenn man zur Aufsuchung der idealen Primfactoren statt der complexen Zahl \(f(\eta)\) aus welcher \(F(\eta)\) gebildet ist, irgend eine andere mit denselben oben angegebenen Eigenschaften wählt, so erhält man immer dieselben idealen Primfactoren.

Lehrsatz: Das entwickelte Product mehrer complexen Zahlen hat genau dieselben idealen Primfactoren und auch jeden genau eben so oft, als die Factoren des Productes zusammengenommen.

Lehrsatz: Wenn \(\Phi(\alpha)\) \(m\) ideale Primfactoren des \(q\) (verschiedene oder gleiche) enthält, so enthält \(N\Phi(\alpha)\) den Factor \NFolio{KB}{67}\(q^{mf}\), und umgekehrt wenn \(N\Phi(\alpha)\) den Factor \(q^{mf}\) enthält, so enthält \(\Phi(\alpha)\) \(m\) ideale Primfactoren des \(q\).

Lehrsatz: Jede bestimmte complexe Zahl enthält eine endliche Anzahl idealer Primfactoren, welche nur auf eine Weise in ihr vorhanden sind (die complexen Einheiten machen hiervon eine Ausnahme).

Lehrsatz: Wenn zwei complexe Zahlen \(\Phi(\alpha)\) und \(\Psi(\alpha)\) dieselben idealen Primfactoren haben, so sind sie einander gleich bis auf eine complexe Einheit welche als Factor der einen Zahl hinzutreten kann.

Lehrsatz: Eine complexe Zahl \(\Phi(\alpha)\) ist durch eine andere \(\Psi(\alpha)\) theilbar, wenn jene alle idealen Primfactoren von dieser, und zwar alle wenigstens ebenso oft enthält, und es ist diese Bedingung nicht allein hinreichend zur Theilbarkeit, sondern auch nothwendig. Der Quotient enthält den Ueberschuß der idealen Factoren des Dividendus über die des Divisors.

Dieser letzte Satz rechtfertigt die Benennung \Sp{idealer Primfactor} vollkommen, denn man kann mit ihnen nun wie mit numerischen ganzzahligen Primfactoren rechnen. Die idealen Primfactoren sind für die ganzen complexen Zahlen ohngefähr ebenso nothwendig wie die imaginären Wurzeln für die Theorie der Gleichungen oder der Zerlegung einer ganzen rationalen Function von \(x\) in ihre lineären Factoren. Sie sind, will man sie begreifen im philosophischen Sinne, ganz abstruse Dinge, sonst aber sind sie in mathematischer Hinsicht ganz einfache Ausdrücke bestimmter Eigenschaften gegebener complexer Zahlen. Ich bemerke noch folgendes: Wenn eine complexe Zahl nur einen einzigen zu \(u=\eta_r\) gehörigen idealen Primfactor des \(q\) enthält, so ist sie statt eines idealen ein realer Primfactor des \(q\). Es vereinigen sich auch oft mehrere in einer complexen Zahl steckende ideale Factoren mannigfaltig zu einem einzigen realen Factor. Die Gesetze dieser Vereinigung aber, denen noch nachzuspüren ist, sind nicht so simpel als die Vereinigung der beiden imaginären Factoren \(a+bi\) und \(a-bi\) zu dem realen \(a^2+b^2\). Die ganze Theorie der complexen Zahlen, welche aus \(\lambda^{\text{ten}}\) Wurzeln der Einheit oder aus Perioden derselben gebildet sind, scheint mir nun in diesem letzten Satze in so weit vollendet und abgemacht zu sein, als man die Frage nach der Realität oder bloßen Idealität der Primfactoren unberücksichtigt läßt, und noch einige Nebensachen und Ausführungen abgerechnet. \(\ldots\)

\NFolio{KB}{68}Uebermorgen, als den Mondtag gehen meine Vorlesungen an und zwar gleich drei auf einmal zu denen ich mich noch präpariren soll, was bei dem Anfange allemal Schwierigkeiten hat, wenn man sich nicht gleich in medias res hineinstürzen will oder kann.

Leben Sie recht wohl

\Right{Ihr}
\Right{E. \Name{Kummer}.}
\Letter{L2-9}{\Sp{Breslau} d. 14. Juni 1846.}{Breslau, 14. Juni 1846}
Herzlich geliebter Freund!

\(\ldots\) Ueber die idealen Factoren habe ich mehreres mit \Name{Dirichlet} und einiges mit \Name{Jacobi} verhandelt. Ich gebrauchte dabei immer die bildliche Ausdrucksweise, aus der Chemie entnommen: Die Primfactoren sind die Elemente, die \Sp{idealen} Primfactoren sind diejenigen Elemente welche nicht für sich darstellbar nur in Verbindung mit anderen vorkommen, äquivalente complexe ideale Zahlen sind an sich dasselbe als äquivalente Gewichtsmengen der chemischen Stoffe. Die Aufsuchung der idealen Primfactoren ist die chemische Analyse, die in meinem Aufsatze mit \(\psi\) oder \(\Psi\) bezeichneten complexen Zahlen sind die Reagentien und die ganze Zahl \(q\), welche als realer Factor heraustritt, ist der Niederschlag welcher nach Anwendung des richtigen Reagens sich zeigt. Kurz die ganze Begriffssphäre der Chemie stimmt auf eine eclatante Weise mit derjenigen zusammen in welcher sich die Lehre von den complexen Zahlen bewegt. \Name{Dirichlet} hat mich sehr ermahnt die Theorie bald fertig auszuarbeiten und \Name{Crelle} zum Drucke zu übergeben. Auch hat er mir erzählt und gezeigt, nämlich aus mündlichen und schriftlichen Aeußerungen von \Name{Gauss}, daß \Name{Gauss} schon bei Anfertigung des Abschnittes de compositione formarum aus den Disqu. arith. etwas ähnliches wie ideale Factoren zu seinem Privatgebrauche gehabt hat, daß er dieselben aber nicht auf sicheren Grund zurückgeführt hat, er sagt nämlich in einer Note seiner Abhandlung über die Zerfällung der ganzen rat. Functionen in lineäre Factoren ohngefähr so: „Wenn ich hätte auf dieselbe Weise verfahren wollen wie die früheren Mathematiker mit dem imaginären, so würde eine andere meiner Untersuchungen die sehr schwierig ist sich auf sehr leichte Weise haben machen lassen.“ Daß hier die compositio formarum gemeint ist, hat \Name{Dirichlet} später mündlich von \Name{Gauss} erfahren. Ich habe ferner \Name{Dirichlet} meine Vermuthung mitgetheilt daß zwischen \NFolio{KB}{69}den Formenanzahlen wie sie \Name{Dirichlet} gefunden hat, und zwischen den Summen der Potenzreste gewisse einfache Beziehungen Statt haben möchten, und ich habe ihm versprochen ihm meine Arbeit über diejenigen Exponenten, zu welchen die idealen Primfactoren erhoben zu wirklichen complexen Zahlen werden, mitzutheilen. Noch ist zu bemerken daß ich mit \Name{Dirichlet} als meinem Vetter Brüderschaft gemacht habe. \Name{Borchard\Sic{847}} habe ich besucht und kennen gelernt. \Name{Eisenstein} hat keinen recht guten Eindruck dießmal auf mich gemacht, er spielt zu sehr den Sonderling, er sucht noch seine vierte Dimension und ich habe als sein väterlicher Freund ihn überhaupt vor der Art des \Sp{Götzendienstes} gewarnt, nach welcher man das, was rein analytischer Natur ist, sich räumlich zu versinnbildlichen trachtet, dasselbe kann dadurch leichter faßlich und anschaulich werden, aber es wird dadurch aus seiner höheren Stellung herabgezogen. \Name{Joachimsthal} ist inzwischen ein sehr berühmter Mathematiker geworden, die comptes rendus sind seiner Ehre voll und \Name{Liouvilles} Journal hat einen Aufsatz wo sein Name im Titel florirt. \(\ldots\)

Von meinen eigenen Arbeiten erwähne ich noch eine recht nette Sache. Ich habe nämlich ganz allgemein die Aufgabe gelöst Vierecke zu finden, deren Seiten und Diagonalen rational sind. Dieselbe wird dadurch interessant daß \Name{Chasles} (fälschlich) meint die Inder hätten sich diese Aufgabe gestellt und in ihrer Weise gelöst, ferner dadurch daß die Pointe des ganzen darauf hinauskommt eine Wurzel \(\sqrt{a+bx+cx^2+dx^3+ex^4}\) rational zu machen, welches \Name{Euler} schon in der Algebra behandelt und wovon \Name{Jacobi} später gezeigt hat daß die Theorie der elliptischen Functionen diese Aufgabe löst. Jede einzelne Lösung dieser Aufgabe giebt eine allgemeine, drei willkürliche rationale Zahlen enthaltende Lösung der obigen Aufgabe über das Viereck. Die Vierecke, welche man so erhält, sind Vierecke \Sp{ohne Eigenschaften} oder besser ohne andere gewöhnliche Eigenschaften, neben anderen, welche z. B. einem Kreise eingeschrieben sind und dergl. Nun aber schreibe ich nichts weiter als daß ich Sie nochmals bitte recht bald hierher zu kommen, damit wir alles was wir einander mitzutheilen haben mündlich besprechen können.

Ihr Sie herzlich liebender Freund

\Right{E. \Name{Kummer}.}
\NFolio{KB}{70}\Letter{L2-10}{\Sp{Breslau} d. 13. Aug. 1846.}{Breslau, 13. August 1846}
Herzlich geliebter Freund!

\(\ldots\) Ihre Untersuchungen über die allgemeinsten zerlegbaren Formen, sind mir von sehr großem Interesse, weil dadurch die Willkürlichkeit in den zu untersuchenden Formen aufgehoben wird, ebenso die Untersuchungen über die \Name{Abel}schen Gleichungen.

Unsere mathematische Literatur besteht wie Sie wissen aus Abhandlungen, kleineren und größeren. Darum wollte ich Ihnen den wohlmeinenden lehrerlichen Rath geben, Ihre mathematischen Studien bald anfangs so zu betreiben, daß Abhandlungen entstehen, d. h. daß Sie gewisse Stoffe zu einer gewissen Abrundung verarbeiten, sodaß sie wenn auch nach vielen Seiten hin das Bedürfniß nach weiterem Fortschritte in sich tragend, doch als etwas abgeschlossenes Ganzes gelten können. Was ich hier sage ist von einer allgemeinen Bedeutung, es betrifft nämlich überhaupt alles was \Sp{Entwickelung} ist, also auch die Weltgeschichte das Leben der Staaten der Individuen etc. Ueberall hier ist dies unbefriedigende jedes besonderen Zustandes oder des bisher erreichten vorhanden und zwar nothwendig weil dieses den Fortschritt nothwendig bedingt, aber es ist auch ebenso das Bedürfniß da die errungenen Zustände zu fixiren in der relativen Vollendung, welche sie erreicht haben. Es ist überall nicht ein bloßer Fortschritt sondern auch ein Bestehen, überall mouvement und Stabilität. Huldigen Sie darum auch in richtigem Maaße der letzteren, so werden schöne Abhandlungen entstehen, und damit sie wie \Name{Dirichlet} sagt lesbar werden, so müssen Sie etwas episches Moment hineinbringen, nur nicht zu viel, sonst werden sie langweilig wie so manche epische Versuche in \Name{Crelles} Journal.

Ich arbeite jetzt mein rationales Viereck aus. Außerdem habe ich noch etwas anderes gefunden. Sie wissen vielleicht, daß ich vor zwei Jahren einem meiner Zuhörer Namens \Name{Wittiber} die Aufgabe zu einer zu fertigenden Dissertation gab „Systeme von Curven zu suchen, welche sich selbst überall rechtwinklig schneiden“, so wie die Kegelschnitte welche dieselben beiden Brennpunkte haben. Dieser hat nun endlich nach zweijähriger Arbeit ein solches System von Curven vierten Grades gefunden. Dasselbe interessirte mich sehr und ich griff selbst noch einmal die Aufgabe an und fand eine allgemeine Formel für dergleichen Systeme welche noch eine ganz willkürliche Function in sich enthält. Die in dieser allgemeinen Formel enthaltenen Systeme \NFolio{KB}{71}haben unter andern stets die Eigenschaft eine Anzahl Brennpunkte (nach \Name{Plückers} Definition) zu enthalten, welche für alle Curven eines Systems dieselben sind, wie bei den confocalen Kegelschnitten. \(\ldots\)

Ihr Sie herzlich liebender

\Right{E. \Name{Kummer}.}
\Letter{L2-11}{}{ohne Datum}
Geliebter Freund!

Ihre freundliche Einladung nehme ich an, wie sich von selbst versteht, ich komme Sonnabend mit dem ersten Zuge etwa um 10 Uhr in Haynau an, wo es mich sehr freuen wird Sie mit „drachenbespannter Kalesche“ zu finden. Ich bringe mir erstens gute Wasserstiefeln mit und zweitens drei Abhandlungen die ich seit Ihrem letzten Hiersein ins Reine geschrieben habe: 1. über Gamma, 2. Systeme sich rechtwinklig schneidender Curven, 3. die Zerlegung der complexen. Die Zeit wird uns nicht lang werden, selbst wenn das Wetter zur Jagd nicht immer günstig sein sollte. Die Fortsetzung mündlich auf den Sonnabend d. 26.

\Right{Ihr}
\Right{E. \Name{Kummer}.}
\Letter{L2-12}{}{Breslau, 23. September 1846}
\Sp{Breslau} d. 23. Septbr. 1846.

Herzlich geliebter Freund!

Ihre mir versprochene Gelegenheit um die Bücher, welche ich richtig besorgt habe, Ihnen zuzuschicken währt mir etwas zu lange, darum entschließe ich mich jetzt Ihnen dieselben per Post zu schicken und Ihnen zugleich zu melden, daß mir die Strapazen der Jagd sehr gut bekommen sind. Einer der beiden Hasen, die Sie mir mitgegeben haben und welcher beiläufig gesagt sehr gut geschmeckt hat wie auch \Name{Cauer} bezeugen kann, mußte offenbar auch von mir geschossen oder wenigstens angeschossen sein, denn seine Wunden hatten unterwegs wo er zu meinen Füßen lag von neuem so stark geblutet, daß es sogar durch die Tasche hindurchgedrungen war, welches bekanntlich ein sicheres Zeichen von der Gegenwart des Mörders ist. Da ich nun einmal bei der Jagd stehe, so füge ich hier sogleich die Bitte bei beiliegendes Jagdmesser dem Herrn Förster \Name{Hönel} in meinem Namen zu übergeben und ihm für die Mühe die er sich unverdrossen um meinetwillen gegeben hat nochmals zu danken.

\NFolio{KB}{72}Die Abhandlung von \Name{Vandermonde} habe ich, wenn auch noch nicht mit der gehörigen Andacht, durchgelesen und sie auch, was die Darstellung betrifft, gedankenreich und vortrefflich gefunden, weniger wird Ihnen der Artikel \Name{Bernoulli}sche Zahlen in \Name{Klügels} math. Wörterbuch genügen, ich lege darum außerdem \Name{Scherk}s Abhandlung bei welche, so viel ich weiß, mehr enthält.

Die Factorenzerfällung des \((\alpha,x)\) habe ich vollständig ergründet zunächst das Beispiel wo \(\beta^{21}=1\), \(\alpha^3=1\), \(x^7=1\), oder \(\alpha=\beta^7\), \(x=\beta^3\), hier ist
\[(\alpha,x)=x+x^6+\alpha(x^3+x^4)+\alpha^2(x^2+x^5)=(\alpha^2-x-x^2)^2(\alpha-x-x^2)^4E(\beta)\]
wo \(E(\beta)\) eine complexe Einheit ist. Die sechs zusammengehörigen Zahlen
\[\alpha-x-x^2,\quad \alpha-x^2-x^4,\quad \alpha-x^3-x^6,\quad \alpha-x^4-x,\quad \alpha-x^5-x^3,\quad \alpha-x^6-x^5,\]
sind nämlich als gleich zu erachten, weil sie sich nur durch complexe Einheiten unterscheiden, oder jede derselben ist durch jede andere theilbar, und der Quotient eine Einheit, ebenso wie \(1-x\), \(1-x^2\), \(1-x^3\ldots\) Doch nun zum allgemeinen: sei \(\beta^{p\lambda}=1\), \(\alpha^{\lambda}=1\), \(x^p=1\), \(p=\mu\lambda+1\), \(p\) und \(\lambda\) Primzahlen \(\alpha=\beta^p\), \(x=\beta^{\lambda}\), so läßt sich \(p\) wirklich oder ideal stets folgendermaßen in ein Product von \((p-1)\cdot(\lambda-1)\) Factoren zerlegen:
\[\begin{gathered}p=\{f(\alpha x)f(\alpha x^2)f(\alpha x^3)\cdots f(\alpha x^{p-1})\}\cdot\{f(\alpha^2x)f(\alpha^2x^2)f(\alpha^2x^3)\cdots f(\alpha^2x^{p-1})\}\ldots\\ \{f(\alpha^{\lambda-1}x)f(\alpha^{\lambda-1}x^2)f(\alpha^{\lambda-1}x^3)\cdots f(\alpha^{\lambda-1}x^{p-1})\}.\end{gathered}\]
Hierbei unterscheiden sich die je \(p-1\) in Klammern eingeschlossenen Factoren nur durch complexe Einheiten, oder es ist allgemein \(f(\alpha^{\varkappa}x^m)=f(\alpha^{\varkappa}x^n)E(\beta)\). Dieselben lassen sich also durch eine \((p-1)^{\text{te}}\) Potenz ersetzen, sodaß man auch hat
\[p=f(\alpha x)^{p-1}f(\alpha^2x)^{p-1}f(\alpha^3x)^{p-1}\cdots f(\alpha^{\lambda-1}x)^{p-1}\cdot E(\beta)\FnM{or1}\]\FnT{or1}{NB. Die mit \(E(\beta)\) bezeichneten complexen Einheiten sind nicht überall dieselben, sondern nur überhaupt Einheiten, quod vix monendum erat.}
oder
\[p=\{f(\alpha x)f(\alpha^2x)f(\alpha^3x)\cdots f(\alpha^{\lambda-1}x)\}^{p-1}E(\beta).\]
Mit Hilfe dieser wirklichen oder idealen Factoren des \(p\) wird nun \((\alpha,x)\) folgendermaßen zerlegt
\[(\alpha,x)=f(\alpha x)^{\mu m_1}\cdot f(\alpha^2x)^{\mu m_2}\cdot f(\alpha^3x)^{\mu m_3}\cdots f(\alpha^{\lambda-1}x)^{\mu m_{\lambda-1}}\cdot E(\beta),\]
wo \(\mu=\frac{p-1}{\lambda}\) und \(m_1\), \(m_2\), \(m_3\) \(\ldots\) \(m_{\lambda-1}\) dieselben Zahlen sind als im \NFolio{KB}{73}Königsberger Programm, nämlich \(\varkappa\cdot m_{\varkappa}\equiv 1, \mon{\lambda}\) und alle in den Grenzen \(0\) und \(\lambda\) excl.

Was Ihre Bemerkung betrifft durch welche Sie die Widersinnigkeit einer solchen Zerlegung darthun wollten, so wollen wir jetzt \((\alpha,x)\) als Function von \(\beta\) allein ansehen, so daß \((\alpha,x)=F(\beta)\) ist, so ist allemal \(F(\beta^{p(\lambda-2)+1})=(\alpha^{-1},x)\); der reciproke Ausdruck \((\alpha^{-1},x)\) läßt sich also wirklich immer darstellen, indem man nur statt \(\beta\) eine passende Potenz von \(\beta\) setzt. Uebrigens enthält wirklich wie Sie sehen \((\alpha,x)\) gewisse Factoren mit \((\alpha^{-1},x)\) gemein, welches aber nichts schadet, weil die Factoren nur gruppenweise verschieden sind.

Mir scheint vorläufig, daß dieser Zerlegung des \((\alpha,x)\) nicht dieselbe Bedeutung zukommt, als der Zerlegung des \((\alpha,x)^{\lambda}\) in die von \(\alpha\) allein abhängigen Primfactoren, es ist aber ganz angenehm sie einmal ergründet zu haben. \(\ldots\)

Leben Sie wohl besuchen Sie mich möglichst bald einmal und lassen Sie wenn dies nicht geschehen kann wenigstens schriftlich bald etwas von sich hören.

\Right{Ihr Sie herzlich liebender Freund}
\Right{E. \Name{Kummer}}
\Sp{Breslau}, d. 17. Octbr. 1846.

\Letter{L2-13}{\Sp{Breslau}, d. 7. Decbr. 1846.}{Breslau, 7. Dezember 1846}
Herzlich geliebter Freund!

Ich gratulire zum Geburtstage! und wenn Sie meine Gratulation auch erst morgen bekommen, so habe ich doch zur rechten Zeit gratulirt. \(\ldots\) Ihre mathematischen Mittheilungen haben mich sehr erfreut. Treiben Sie nur das Geschäft der Redaction Ihrer Arbeiten mit rechter Liebe und Sorgfalt, und erinnern Sie sich der epischen Breite, welche wenn sie mit Maaß angewendet wird sehr vorzüglich ist, namentlich das Aussprechen des Gedankengehalts der Arbeiten sodaß der Leser alsbald weiß worauf es überall ankommt. Den 19. Band von \Name{Crelles} Journal hatte ich an \Name{Morbach} verliehen, habe mir ihn aber seit einiger Zeit wiedergeholt, um, wenn ein Bote von Ihnen kommt, denselben bereit zu haben. Die Bücher aus der hiesigen Bibliothek schicken Sie mir wohl der Verabredung gemäß entweder noch vor Weihnachten oder bringen Sie selbst zu Weihnachten mit. Vor einigen Tagen habe ich aus unserer Bibliothek endlich den Band der Petersb. Academie \NFolio{KB}{74}erhalten in welchem \Name{Euler}s Abhandlung über die Rationalität von \(\sqrt{A+Bx+Cx^2+Dx^3+Ex^4}\) steht. \Name{Euler}s Methode ist zweckmäßiger als die, welche ich selbst gefunden habe, auch viel einfacher als die Anwendung der Elliptischen Functionen, mit welcher sie nur in gewissem Sinne zusammenfällt, welches ich nicht sogleich näher angeben kann. Ich arbeite immerfort noch über dem rationalen Vierecke, und werde noch lange daran arbeiten können, wenn ich auch interessante Besonderheiten mit einschließe.

Meine zahlentheoretischen Nachdenkungen führen mich soeben dahin über die Anzahl Ihrer Jahre, nämlich 23 Betrachtungen anzustellen. Sie sind jetzt in der Zahl der Jahre, für welche notorisch die Zerlegbarkeit in 22 complexe Factoren nicht mehr Statt hat. Die Zerlegbarkeit in zwei reciproke complexe Factoren findet aber immer Statt, wenn Sie daher in diesem Jahre sich in zwei reciproke complexe Factoren zerlegen wollen, so steht von zahlentheoretischem Standpunkte nichts entgegen. \(\ldots\) Nun leben Sie wohl und behalten Sie immer lieb Ihren Sie herzlich liebenden Freund

\Right{E. \Name{Kummer}.}
\Letter{L2-14}{\Sp{Breslau}, d. 20. Febr. 1847.}{Breslau, 20. Februar 1847}
Herzlich geliebter Freund!

Als Antwort auf Ihr letztes liebes Schreiben kommt dieß Briefchen zwar etwas spät, ich will Ihnen aber dennoch namentlich über Ihren vorläufig auf unbestimmte Zeit veränderten Lebensplan etwas schreiben, und zwar zunächst nur dieß, daß ich Sie darum nur um so höher schätze, daß Sie um Ihrer Familie willen dieses Opfer bringen. Es ist auch gar nicht nöthig, daß Ihre Banquier-Geschäfte auf Ihre Wissenschaft auf die Dauer einen nachtheiligen Einfluß üben, nehmen Sie als Beispiel mich selbst, ich habe zu der Zeit wo ich in Liegnitz mit 24 Stunden unter denen fast gar keine mathematischen waren, in den ersten Jahren meines dasigen Aufenthaltes wenigstens ebenso viel geleistet als später unter den äußerlich günstigsten Verhältnissen. Ferner \Name{Lavoisier}, der berühmte Chemiker war in Paris vor der Revolution Generalpächter und nebenbei eine der ersten Zierden der Academie. Wenn Sie für einige Zeit sich jetzt ganz den Geschäften widmen um sich ordentlich einzuarbeiten, so werden Sie um so eher wieder sich der Wissenschaft widmen können. Die Landwirtschaft \NFolio{KB}{75}erscheint allerdings günstiger für wissenschaftliche Studien, aber Geldgeschäfte schließen dieselben auch nicht aus. Ich selbst habe in diesem Jahre vielleicht noch weniger mathematisch gearbeitet als Sie. Ich habe nämlich noch keinen neuen Stoff gefunden, und um doch etwas zu thun, werde ich eine Recension über die von \Name{Jacobi} herausgegebenen dem Könige dedicirten Abhandlungen schreiben. \(\ldots\) --- Ich hoffte immer Sie in kurzem einmal hier zu sehen, denn ich denke, die Geschäfte müssen Sie bald einmal herführen, sollten diese es nicht thun, so thun Sie es doch selbst recht bald. Die besten Grüße von den Meinen an Sie und die Ihrigen Ihr Sie herzlich liebender

\Right{E. \Name{Kummer}.}
\Letter{L2-15}{\Sp{Breslau}, d. 2. April 1847.}{Breslau, 2. April 1847}
Herzlich geliebter Freund!

Versetzen Sie sich wieder einmal in die complexen Zahlen und Einheiten, wo \(\lambda\), \(\alpha\), u. s. w. lauter bekannte Zeichen sind. Nehmen Sie auch vorläufig einmal folgenden Satz als bewiesen an:

I. „Wenn eine Einheit \(E(\alpha)\) die Form hat \(E(\alpha)=c+\lambda f(\alpha)\), (\(c\) reale g. Z.), so ist \(E(\alpha)\) eine \(\lambda^{\text{te}}\) Potenz einer andern Einheit.“

Der umgekehrte Satz versteht sich ganz von selbst, aber auch dieser ist für \(\lambda=5\) und \(\lambda=7\) sehr leicht zu beweisen, und so überall wo man die Fundamental-Einheiten kennt. Einen allgemeinen Beweis habe ich bisher noch nicht.

II. \Sp{Es sei ferner \(\lambda\) eine solche Primzahl, für welche die Anzahl aller nicht äquivalenten Formen} (oder nach meiner Auffassung der nicht äquivalenten idealen complexen Zahlen) \Sp{nicht durch \(\lambda\) selbst theilbar ist.} Dieß gilt offenbar wieder für \(\lambda=5\), \(\lambda=7\), und für unendlich viele Primzahlen \(\lambda\), ich weiß nicht ob für alle. Es wird unter dieser Voraussetzung, wenn \((f(\alpha))^{\lambda}\) eine \Sp{wirkliche} complexe Zahl ist, allemal auch \(f(\alpha)\) selbst eine \Sp{wirkliche} complexe Zahl sein; denn die Potenz, welche die ideale Zahl zur wirklichen macht, hat stets mit der Anzahl der nicht äquivalenten Formen einen gemeinschaftlichen Factor.

Für alle diejenigen Primzahlen \(\lambda\), welche diesen beiden Bedingungen I und II genügen kann ich nun die Unmöglichkeit der Gleichung \(x^{\lambda}-y^{\lambda}=z^{\lambda}\) vollständig beweisen wie folgt.

\NFolio{KB}{76}Zunächst beweise ich, daß wenn \(x^{\lambda}-y^{\lambda}=z^{\lambda}\) Statt haben soll, eine der drei Zahlen durch \(\lambda\) theilbar sein muß. Sei \(x\) nicht durch \(\lambda\) theilbar, so giebt \(x^{\lambda}=z^{\lambda}+y^{\lambda}\) folgende Gleichungen:
\[z+y=a^{\lambda}\text{ und }z+\alpha^ry=E(\alpha)f(\alpha)^{\lambda}\]
ich verwandle \(\alpha\) in \(\alpha^{-1}\), wodurch
\[z+\alpha^{-r}y=E(\alpha^{-1})f(\alpha^{-1})^{\lambda}\]
es ist aber
\[E(\alpha^{-1})=\pm\alpha^{\varkappa}E(\alpha),\text{ also }z+\alpha^{-r}y=\pm\alpha^{\varkappa}E(\alpha)f(\alpha^{-1})^{\lambda}\]
also wenn \(E(\alpha)\) eliminirt wird
\[\pm\alpha^{\varkappa}(z+\alpha^ry)f(\alpha^{-1})^{\lambda}=(z+\alpha^{-r}y)f(\alpha)^{\lambda}.\]
Hieraus eine Congruenz \(\mon{\lambda}\) gemacht, giebt \(f(\alpha)^{\lambda}\equiv c \mon{\lambda}\), ebenso \(f(\alpha^{-1})\Sic{848}\equiv c \mon{\lambda}\) also, weil \(c\) nicht durch \(\lambda\) theilbar ist,
\[\pm\alpha^{\varkappa}(z+\alpha^ry)\equiv z+\alpha^{-r}y \mon{\lambda}\]
oder
\[0\equiv z+\alpha^{-r}y\mp\alpha^{\varkappa}z\mp\alpha^{\varkappa+r}y \mon{\lambda}.\]
Diese Congruenz kann nicht bestehen, ohne daß eine der Zahlen \(z\) oder \(y\) durch \(\lambda\) theilbar ist. q. e. d. Es sei also \(z\) die durch \(\lambda\) theilbare Zahl.

Anstatt der Gleichung \(x^{\lambda}-y^{\lambda}=z^{\lambda}\), wo \(z\) durch \(\lambda\) theilbar ist, behandle ich die allgemeinere Gleichung für complexe Zahlen:
\[\EqKey{or-eq-1908-1}u^{\lambda}-v^{\lambda}=E(\alpha)(1-\alpha)^{m\lambda}w^{\lambda}\quad(E(\alpha)\text{ Einheit})\tag*{1)}\]
wo \(u\), \(v\), \(w\) complexe Zahlen sind, \(w\) den Factor \(1-\alpha\) nicht weiter enthaltend, und ich setze von \(u\) und \(v\) nur das voraus, daß sie in folgende Form gebracht werden können:
\[\EqKey{or-eq-1908-2}u=c+(1-\alpha)^{m\lambda-\lambda+1}\cdot\Phi(\alpha);\quad v=c+(1-\alpha)^{m\lambda-\lambda+1}\cdot\Psi(\alpha).\quad(c\text{ real}).\tag*{2)}\]

Ich zerlege nun \(u^{\lambda}-v^{\lambda}\) in seine \(\lambda\) complexen Factoren, \(u-v\), \(u-\alpha v\), \(u-\alpha^2v\), etc. Diese Factoren haben unter sich keinen gemeinschaftlichen Factor außer \(1-\alpha\), diesen aber haben sie alle und zwar jedes nur einmal, eins aber hat ihn alle übrigen male, und dieß ist nach der Voraussetzung (siehe 2)) \(u-v\) es ist also
\[u-v=e(\alpha)(1-\alpha)^{m\lambda-\lambda+1}\cdot w_1^{\lambda}\tag*{3)}\]
\[\EqKey{or-eq-1909-4}u-\alpha^rv=e_r(\alpha)(1-\alpha^r)t_r^{\lambda}\tag*{4)}\]
\(e(\alpha)\) und \(e_r(\alpha)\) sind Einheiten, \(w_1\) und \(t_r\) complexe Zahlen.

(Der Satz: „wenn eine Potenz einer complexen Zahl in Factoren zerlegt wird, welche relative Primzahlen sind, so müssen diese Factoren \NFolio{KB}{77}selbst ebensolche Potenzen sein, multiplicirt mit Einheiten“, folgt klar aus meinen früheren Untersuchungen, noch ist zu bemerken, daß weil \(w_1^{\lambda}\) und \(t_r^{\lambda}\) wirkliche complexe Zahlen sind, auch \(w_1\) und \(t_r\) selbst solche sein müssen, nach der obigen Voraussetzung.)

Ich substituire in 4) die Werthe des \(u\) und \(v\) aus 2), so wird, wenn durch \(1-\alpha^r\) dividirt ist:
\[\EqKey{or-eq-1911-5}c+(1-\alpha)^{m\lambda-\lambda}\cdot\left(\frac{1-\alpha}{1-\alpha^r}\right)(\Phi(\alpha)-\alpha^r\Psi(\alpha))=e_r(\alpha)t_r^{\lambda}\tag*{5)}\]

Hieraus mache ich eine Congruenz modulo \(\lambda\) und bemerke, daß \((1-\alpha)^{m\lambda-\lambda}\) durch \(\lambda\) theilbar ist, \Sp{wenn} \(m>1\), welches hier vorausgesetzt wird, so ist
\[c\equiv e_r(\alpha)t_r^{\lambda} \mon{\lambda};\]
es ist aber die \(\lambda^{\text{te}}\) Potenz der complexen Zahl allemal einer realen Zahl congruent, also \(t_r^{\lambda}\equiv b \mon{\lambda}\) folglich
\[c\equiv e_r(\alpha)b \mon{\lambda},\]
und weil \(e_r(\alpha)\) einer realen Zahl congruent ist modulo \(\lambda\), so ist, nach dem oben angenommenen Satze, \(e_r(\alpha)\) gleich einer \(\lambda^{\text{ten}}\) Potenz einer andern Einheit, also \(e_r(\alpha)t_r^{\lambda}\) gleich einer \(\lambda^{\text{ten}}\) Potenz, gleich \(u_1^{\lambda}\).

Dieß in der Gleichung \Go{or-eq-1909-4}{(4)} substituirt, giebt
\[u-\alpha^rv=(1-\alpha^r)u_1^{\lambda}\tag*{6)}\]
ebenso hat man für irgend einen anderen Werth des \(r\), welchen ich \(s\) nenne
\[u-\alpha^sv=(1-\alpha^s)v_1^{\lambda}\tag*{7)}\]
und wenn noch die Gleichung 3) hinzugenommen wird:
\[u-v=e(\alpha)(1-\alpha)^{m\lambda-\lambda+1}\cdot w_1^{\lambda}\tag*{3)}\]
und aus diesen \(u\) und \(v\) eliminirt werden, so erhält man
\[u_1^{\lambda}-v_1^{\lambda}=\frac{(\alpha^r-\alpha^s)e(\alpha)(1-\alpha)^{m\lambda-\lambda+1}\cdot w_1^{\lambda}}{(1-\alpha^r)(1-a^s)}\Sic{849}\]
und wenn
\[\frac{(\alpha^r-\alpha^s)(1-\alpha)}{(1-\alpha^r)(1-\alpha^s)}e(\alpha)=E_1(\alpha)\]
gesetzt wird
\[\EqKey{or-eq-1913-8}u_1^{\lambda}-v_1^{\lambda}=E_1(\alpha)(1-\alpha)^{(m-1)\lambda}\cdot w_1^{\lambda}.\tag*{8)}\]
Diese Gleichung 8) ist nun dieselbe als 1) nur \(m-1\) statt \(m\) gesetzt. Um aber zu zeigen, daß dieselbe Verwandlung sich wieder mit dieser Gleichung vornehmen läßt, müssen wir auch noch beweisen, daß die \NFolio{KB}{78}Bedingungen \Go{or-eq-1908-2}{(2)}, welchen \(u\) und \(v\) unterworfen sind, analog auch für \(u_1\) und \(v_1\) gelten, oder dass
\[u_1=c_1+(1-\alpha)^{(m-2)\lambda+1}\Phi_1(\alpha),\quad v_1=c_1+(1-\alpha)^{(m-2)\lambda+1}\Psi_1(\alpha).\]
Zu diesem Zwecke wende ich die Gleichung \Go{or-eq-1911-5}{(5)} an, in welcher, wie oben gezeigt worden, \(e_r(\alpha)t_r^{\lambda}=u_1^{\lambda}\) zu setzen ist, dieselbe giebt so:
\[\EqKey{or-eq-1913-9}c\equiv u_1^{\lambda} \mon{(1-\alpha)^{(m-1)\lambda}}.\tag*{9)}\]

Ich setze ferner
\[u_1=a+(1-\alpha)\Theta,\]
(wo \(a\) real, \(\Theta\) complex, in diese Form kann jede complexe Zahl gesetzt werden), so ist:
\[u_1^{\lambda}=a^{\lambda}+\lambda(1-\alpha)a^{\lambda-1}\Theta+\lambda\left(\frac{\lambda-1}{2}\right)(1-\alpha)^2a^{\lambda-2}\Theta^2+\cdots+(1-\alpha)^{\lambda}\Theta^{\lambda}\tag*{10)}\]
und weil
\[\lambda=(1-\alpha)^{\lambda-1}e(\alpha),\]
so folgt
\[\EqKey{or-eq-1914-11}u_1^{\lambda}\equiv a^{\lambda} \mon{(1-\alpha)^{\lambda}}.\tag*{11)}\]

Aus \Go{or-eq-1913-9}{(9)} und \Go{or-eq-1914-11}{(11)} folgt nun
\[c\equiv a^{\lambda} \mon{(1-\alpha)^{\lambda}}\]
und hieraus
\[c\equiv a^{\lambda} \mon{\lambda^2}.\]
(Ich glaube diese Folgerung wird Ihnen klar sein.)

Wenn aber \(c\equiv a^{\lambda} \mon{\lambda^2}\) so hat man auch \(c\equiv c_1^{\lambda} \mon{\lambda^n}\), wo \(n\) jede beliebig große Zahl bedeutet also auch
\[c\equiv c_1^{\lambda} \mon{(1-\alpha)^{(m-1)\lambda}}.\]

Diese Congruenz mit 9 verbunden giebt
\[u_1^{\lambda}\equiv c_1^{\lambda}, \mon{(1-\alpha)^{(m-1)\lambda}}\]
hieraus folgt nun, daß von den \(\lambda\) Factoren des \(u_1^{\lambda}-c_1^{\lambda}\) jeder einen Factor \(1-\alpha\) enthalten muß, nur einer dieser Factoren, für welchen man offenbar den Factor \(u_1-c_1\) nehmen kann, muß den Ueberschuß enthalten, also den Factor \(1-\alpha\) \(((m-1)\lambda-\lambda+1)\) mal, sodaß
\[u_1=c_1+(1-\alpha)^{(m-2)\lambda+1}\Phi_1(\alpha).\]
Was nun für \(u_1\) bewiesen ist gilt offenbar ebenso für \(v_1\), also hat man auch
\[v_1=c_1+(1-\alpha)^{(m-2)\lambda+1}\Psi_1(\alpha).\]

\NFolio{KB}{79}Aus der Gleichung \Go{or-eq-1908-1}{(1)} mit ihren Bedingungen für \(u\) und \(v\) folgt also eine ebensolche Gleichung \Go{or-eq-1913-8}{(8)} in welcher \(m\) um eine Einheit kleiner geworden ist, mit den entsprechenden Bedingungen für \(u_1\) und \(v_1\). Aus dieser folgt nun ebenso eine neue Gleichung mit ihren Bedingungen und so fort, bis man endlich zu dem Werthe \(m=1\) gelangt, oder zu der Gleichung
\[u^{\lambda}-v^{\lambda}=E_{m-1}(\alpha)(1-\alpha)^{\lambda}w^{\lambda}\]
wo \(w\) keinen Factor \(1-\alpha\) enthält. \Sp{Diese Gleichung aber ist unmöglich weil \(u^{\lambda}-v^{\lambda}\), wenn es überhaupt durch \(1-\alpha\) theilbar ist, diesen Factor wenigstens \(\lambda+1\) mal enthalten muß.}

Dieß beweise ich endlich so: Wenn von den \(\lambda\) Factoren des \(u^{\lambda}-v^{\lambda}\) nämlich \(u-v\), \(u-\alpha v\), \(u-\alpha^2v\), etc. einer durch \(1-\alpha\) theilbar ist, so sind es alle, man hat also
\[u-v=(1-\alpha)\Theta,\quad u-\alpha v=(1-\alpha)\Theta_1,\quad u-\alpha^2v=(1-\alpha)\Theta_2\quad\text{etc.}\]
aus \(u=v+(1-\alpha)\Theta\) folgt aber
\[\begin{gathered}u^{\lambda}=v^{\lambda}+\lambda(1-\alpha)v^{\lambda-1}\Theta+\lambda\left(\frac{\lambda-1}{2}\right)(1-\alpha)^2v^{\lambda-2}\Theta^2+\cdots\\ +\lambda(1-\alpha)^{\lambda-1}v\Theta^{\lambda-1}+(1-\alpha)^{\lambda}\Theta^{\lambda},\end{gathered}\]
hieraus mache ich eine Congruenz modulo \((1-\alpha)^{\lambda+1}\), so ist
\[\begin{gathered}u^{\lambda}\equiv v^{\lambda}+\lambda(1-\alpha)v^{\lambda-1}\Theta+(1-\alpha)^{\lambda}\Theta^{\lambda};\\ u^{\lambda}-v^{\lambda}\equiv(1-\alpha)^{\lambda}\left\{\frac{(1-\alpha)(1-\alpha^2)(1-\alpha^3)\ldots(1-\alpha^{\lambda-1})}{(1-\alpha)(1-\alpha)(1-\alpha)\ldots(1-\alpha)}v^{\lambda-1}\Theta+\Theta^{\lambda}\right\} \mon{(1-\alpha)^{\lambda+1}},\end{gathered}\]
der in Klammern eingeschlossene Ausdruck wird nun noch einmal modulo \(1-\alpha\) untersucht, wo sich findet, daß er durch dasselbe theilbar ist. Es ist nämlich
\[\frac{(1-\alpha)(1-\alpha^2)(1-\alpha^3)\ldots(1-\alpha^{\lambda-1})}{(1-\alpha)(1-\alpha)(1-\alpha)\ldots(1-\alpha)}\equiv 1\cdot 2\cdot 3\cdots(\lambda-1) \mon{(1-\alpha)}\]
also nach dem \Name{Wilson}schen Satze congruent \(-1\); ferner ist \(\Theta\equiv b \mon{(1-\alpha)}\), \(v\equiv c \mon{(1-\alpha)}\), also der in Klammern eingeschlossene Ausdruck, wie leicht zu sehen, durch \(1-\alpha\) theilbar, also \(u^{\lambda}-v^{\lambda}\) durch \((1-\alpha)^{\lambda+1}\) theilbar.

Die Gleichung
\[u^{\lambda}-v^{\lambda}=E(\alpha)(1-\alpha)^{\lambda}w^{\lambda},\]
in welcher \(w\) nicht durch \(1-\alpha\) theilbar ist, kann also nicht Statt haben, also auch nicht die Gleichung
\[u^{\lambda}-v^{\lambda}=E(\alpha)(1-\alpha)^{m\lambda}w^{\lambda}\] \NFolio{KB}{80}wenn
\[u=c+(1-\alpha)^{m\lambda-\lambda+1}\cdot\Phi\text{ und }v=c+(1-\alpha)^{m\lambda-\lambda+1}\cdot\Psi\]
also auch nicht die Gleichung, welche ein spezieller Fall von dieser ist
\[x^{\lambda}-y^{\lambda}=z^{\lambda},\]
wo \(z\) durch \(\lambda\) theilbar ist. q. e. d.

\ShortRule
Wenn Sie mir einen Gefallen thun wollen, so lesen Sie diesen Beweis nur mit dem größten Mißtrauen durch, und mit der Absicht, irgendwo einen Fehler, etwas unhaltbares, zu finden. Ich selbst halte ihn für so sicher bewiesen als irgend einen Satz der Zahlentheorie. \(\ldots\)

Der obige Beweis von \(x^{\lambda}+y^{\lambda}=z^{\lambda}\) ist erst drei Tage alt, denn erst nach Beendigung der Recension fiel es mir ein wieder einmal diese alte Gleichung vorzunehmen, und ich kam diesmal bald auf den richtigen Weg. Ich wiederhole meine Ermahnungen zur Pünktlichkeit mit der Bemerkung, daß mir eigentlich weit mehr daran liegt von Ihnen Nachrichten zu erhalten, als gerade die Recension zu haben, welche wohl noch ein paar Tage warten kann ehe sie nach Jena geschickt wird.

Empfehlen Sie mich Ihren Eltern, grüßen Sie \Name{Aulich}

\Right{Ihr}
\Right{E. \Name{Kummer}.}
\Letter{L2-16}{\Sp{Breslau} d. 17. Maj 1847.}{Breslau, 17. Mai 1847}
Herzlich geliebter Freund!

\(\ldots\) Nun noch einiges über Voraussetzung II, betreffend die Formenzahl, und Voraussetzung I betreffend die Einheiten welche \(\lambda^{\text{te}}\) Potenzen sind. Ich glaube seit Ihrer Abreise von hier darin wieder eine wichtige Einsicht erlangt zu haben welche in dem noch \Sp{nicht vollständig} von mir bewiesenen Satze liegt:

„Für jede Primzahl \(\lambda\), welche als Factor einer der ersten \(\frac{\lambda-3}{2}\) \Name{Bernouilli}schen Zahlen vorkommt, ist die Formenanzahl durch \(\lambda\) theilbar.“

Vollständig bewiesen aber habe ich folgenden Satz:

„Wenn \(f(\alpha)\) eine \Sp{ideale} complexe Zahl ist und \(f(\alpha)\) nicht äquivalent \(f(\alpha^{-1})\), sondern \(f(\alpha)\varphi(\alpha)\) äquivalent \(f(\alpha^{-1})\) wo \(\varphi(\alpha)\) \Sp{ideal} ist, so kann die \(\lambda^{\text{te}}\) Potenz von \(\varphi(\alpha)\) d. i. \(\varphi(\alpha)^{\lambda}\) nur dann zu einer wirklichen \NFolio{KB}{81}complexen Zahl werden, wenn \(\lambda\) eine solche Primzahl ist, welche als Factor einer der ersten \(\frac{\lambda-3}{2}\) \Name{Bernouilli}schen Zahlen vorkommt.“

Sollte der erste dieser beiden Sätze sich als wahr bestätigen, wie er im speciellen Falle welchen der zweite Satz enthält wirklich wahr ist, so wäre die Identität der Voraussetzung I mit II bewiesen und zugleich wüßte man, für welche Primzahlen mein Beweis giltig ist.

\Right{Ihr}
\Right{E. \Name{Kummer}.}
\Letter{L2-17}{\Sp{Breslau} d. 25. Febr. 1848.}{Breslau, 25. Februar 1848}
Herzlich geliebter Freund!

Wenn Sie mich jetzt bald einmal besuchen könnten, so würde ich Sie außer unserer sonstigen freundschaftlichen Unterhaltung auch noch mit schönen und interessanten mathematischen Sachen bewirthen können. Ich habe nämlich den Werth von
\[\left(\frac{e(\alpha^{\gamma^i})}{f(\alpha)}\right),\text{ wo }e(\alpha)=\sqrt{\frac{(1-\alpha^{\gamma})(1-\alpha^{-\gamma})}{(1-\alpha)(1-\alpha^{-1})}}\text{ und }Nf(\alpha)=p\text{ ist},\]
allgemein gefunden und \Sp{bewiesen}, ja nicht nur bewiesen, sondern durch eine genetische Methode gefunden. Dieser Werth ist folgender:

Setzt man
\[\left(\frac{e(\alpha^{\gamma^i})}{f(\alpha)}\right)\equiv e(\alpha^{\gamma^i})^{\frac{p-1}{\lambda}}\equiv\alpha^{\varkappa},\]
so ist \(\Mod{\lambda}\)
\[\varkappa\equiv\frac{\gamma^{2i}(\gamma^2-1)B_1m_{\lambda-3}}{2\cdot s^2\cdot h}-\frac{\gamma^{4i}(\gamma^4-1)B_2m_{\lambda-5}}{4\cdot s^2\cdot h}+\cdots+\frac{(-1)^{\frac{\lambda-3}{2}}\gamma^{(\lambda-3)i}(\gamma^{\lambda-3}-1)B_{\frac{\lambda-3}{2}}m_2}{(\lambda-3)s^2\cdot h}\Sic{850},\]
wo \(B_1\), \(B_2\), \(\ldots\) \(B_{\frac{\lambda-3}{2}}\) die \Name{Bernouilli}schen Zahlen sind, \(h\) der Exponent der Potenz, zu welcher \(f(\alpha)\) erhoben werden muß, um wirklich zu werden
\[\begin{aligned}f(\alpha)^h&=c+c_1\alpha+c_2\alpha^2+\cdots+c_{\lambda-1}\alpha^{\lambda-1}\\ s&=c+c_1+c_2+\cdots+c_{\lambda-1}\\ m_{2\varkappa}&=K_1+2^{2\varkappa}K_2+3^{2\varkappa}K_3+\cdots+(\lambda-1)^{2\varkappa}K_{\lambda-1}\\ K_r&=rcc_r+(r+1)c_1c_{r+1}+\cdots+(r+\lambda-1)c_{\lambda-1}c_{r+\lambda-1}\end{aligned}\]
oder
\[m_{2\varkappa}=\sum\limits_{0}^{\lambda-1}{}_{r}\sum\limits_{0}^{\lambda-1}{}_{t}r^{2\varkappa}(r+t)c_r\Sic{851}c_{r+t}\]

\(\gamma\) primit. Wurzel von \(\lambda\). \NFolio{KB}{82}\(\varkappa\) ist in Beziehung auf die Coefficienten von \(f(\alpha)^h\) vom \Sp{zweiten} Grade. Auch läßt sich \(\varkappa\) durch die Coefficienten von \(\psi_1(\alpha)\) \(\psi_2(\alpha)\) etc. wo \(\psi_r(\alpha)=\frac{(\alpha,x)(\alpha^r,x)}{(\alpha^{r+1},x)}\) ausdrücken und zwar als \Sp{lineäre} Function derselben. Ich ziehe aber den Ausdruck durch die Coefficienten von \(f(\alpha)^h\) vor.

Da ich nun diesen nicht unwichtigen Punkt erobert und der Herrschaft der Wissenschaft unterthänig gemacht habe, so können Sie sich denken, daß ich jetzt versuche von hier aus weiter gegen meinen Hauptfeind, das simple Reciprocitätsgesetz, zu operiren. Es fehlt mir auch nicht an Muth dazu, da ich durch die bisherigen Erfolge kühner gemacht worden bin, und da ich mir bewußt bin bis jetzt noch täglich an der gründlicheren Kenntnis meines Gegenstandes zu gewinnen.

\(\ldots\) Leben Sie wohl, empfehlen Sie mich Ihrer Fräulein Braut und den Ihrigen allen und kommen Sie ja recht bald zu Ihrem Freunde

\Right{E. \Name{Kummer}.}
\Letter{L2-18}{\Sp{Breslau} d. 5. Maj 1848.}{Breslau, 5. Mai 1848}
\(\ldots\) Können Sie sich wohl vorstellen, daß ich seit acht Tagen mich zweimal als Volksredner versucht habe? Bei einer Versammlung unseres Wahlbezirks trat ich zuerst auf, und sprach über die Eigenschaften eines guten Wahlmannes, welches sehr großen Anklang fand. Ich wurde darauf einstimmig zum Vorsitzenden für die nächste Versammlung gewählt. Auch hatte ich bei dieser ersten Versammlung mein Terrain recognoscirt und gefunden, daß der demokratische Klubb ganz dominierte und zwar nur durch unbedeutende Personen, welche sich zu Wahlmännern aufwerfen wollten. Diese schmeichelten den Arbeitern um zu reüssiren, verdächtigten die Beamten und gebrauchten alle die gewöhnlichen Kunstgriffe. Ich faßte darum den Entschluß wenigstens einen dieser Leute durch meine Person zu verdrängen und hielt in der zweiten Versammlung eine zweite Rede vorzüglich an die Arbeiter gerichtet. Obgleich ich nun gerade die entgegengesetzten Mittel anwendete, als jene Demokraten, nämlich den Arbeitern zu zeigen, was sie seit dem 18. März wirklich erreicht hätten, und ihnen Vertrauen zu der gegenwärtigen Regierung einzuflößen, so reüssirte ich doch vollständig. Die Demokraten hielten zwar noch eine Versammlung am Sonntage, wo sie mich zu verdrängen suchten, es gelang ihnen aber nicht, wie Sie aus der Liste der Wahlmänner ersehen haben. Neben mir sind außer zwei hiesigen Bürgern allerdings nur Mitglieder \NFolio{KB}{83}des demokratischen Klubbs für Berlin und Frankfurt gewählt worden; überhaupt haben die Demokraten hier durchgängig gesiegt. Ich selbst bin auch gar nicht gegen die Demokraten überhaupt eingenommen, wenn sie es nur gegenwärtig mit der Befestigung einer durchaus freisinnigen constitutionellen Monarchie redlich meinen, und nicht gegen das Königthum zu Felde ziehen, auch nicht streben es heimlich zu untergraben, so sind mir die Demokraten im Grunde lieber als die philisterhaften Bürger, welche an den Wahlen für Frankfurt fast gar nicht mehr Theil nahmen, weil sie für diese wenig oder gar kein Interesse hatten. Die Anforderungen, die ich an einen Deputirten nach Berlin stelle sind 1. wahre Vaterlandsliebe, 2. Einsicht und Verstand, 3. Charakterfestigkeit. Speciellere Anforderungen stelle ich nicht, weil wir die Candidaten nehmen müssen wie sie eben zuletzt bei den engeren und engsten Wahlen übrig bleiben. Wohl uns, wenn wir zuletzt aus zwei guten den besten wählen können, es kann aber auch kommen, daß wir zuletzt aus zwei Uebeln noch das geringere zu wählen haben. Für einen Deputirten nach Frankfurt würden die Anforderungen dieselben sein, nur daß seine Vaterlandsliebe mehr in dem einigen Deutschland als in Preußen ihre Hauptwurzel haben müsse, und daß auch seine Einsicht sich mehr auf das allgemeinere erstrecken möchte. --- Ich bin auf meine Würde als Wahlmann sehr stolz wie Sie daraus ersehen können, daß ich mich in Fürstenstein, wo wir am Mittwoch waren, als E. \Name{Kummer}, \Sp{Wahlmann} eingeschrieben habe, meine Frau als \Sp{Wahlweib}, den Vetter als \Sp{Urwähler} und \Name{Louise Cauer} als Wahlverwandtschaft. Ich freue mich aber wirklich, daß es mir gelungen ist, besonders darum weil mich nur wahrer Patriotismus dazu vermocht hat meine Schüchternheit zu überwinden, und als Redner vor einer solchen gemischten Versammlung aufzutreten. Sobald ich meinen Pflichten als Bürger werde genügt haben, nämlich unmittelbar nach den Wahlen für die Frankfurter Versammlung, werde ich sogleich wieder meine mathematischen Arbeiten mit voller Kraft vornehmen, denn dann habe ich für Politik für den Augenblick nichts weiter zu thun. Wenn Sie mich in nächster Woche besuchen, worauf ich mich sehr freue so erzähle ich Ihnen das nähere über die hiesigen Wahlen und will Ihnen auch das Concept meiner ersten Rede mittheilen, die zweite war fast ganz frei gesprochen, und nur im allgemeinen prämeditirt. Leben Sie wohl, \(\ldots\) und empfangen Sie \(\ldots\) die herzlichsten Grüße der meinigen

Ihr Sie herzlich liebender Freund

\Right{E. \Name{Kummer}.}
\NFolio{KB}{84}\Letter{L2-19}{\Sp{Breslau} d. 17. Sept. 1849.}{Breslau, 17. September 1849}
\(\ldots\) Die von der Pariser Akademie gestellte Preisfrage lautet: Trouver pour un exposant entier \Sp{quelconque} \(n\) les solutions en nombres entiers et inégaux de l'équation \(x^n+y^n=z^n\), ou prouver qu'elle n'en a pas. Sie verlangt also etwas, was ich nicht kann und was wahrscheinlich auch keiner außer mir leisten wird, da ich selbst doch bisher in dieser Sache am weitesten vorgeschritten bin. Ich werde aber doch noch einige Versuche machen, wozu eine genauere Ergründung der complexen Zahlen für den Fall gehört, daß mein \(\lambda\) im Zähler einer der ersten \Name{Bernouilli}schen Zahlen als Faktor vorkommt. \(\ldots\)

\Letter{L2-20}{\Sp{Breslau}, d. 28. Decbr. 1849.}{Breslau, 28. Dezember 1849}
Herzlich geliebter Freund!

1. Wenn \(\lambda\) keine Ausnahmszahl wie 37, so haben die beiden Voraussetzungen I und II immer Statt. 2. Wenn \(\lambda\) eine solche Ausnahmszahl wie 37 ist, so ist die Klassenanzahl, und zwar der erste Faktor derselben allemal durch \(\lambda\) theilbar, die Voraussetzung I kann Statt haben oder auch nicht, dies habe ich noch nicht ergründet, für \(\lambda=37\) habe ich berechnet daß die Voraussetzung I nicht Statt findet, weil es hier wirklich eine Einheit giebt, welche congruent der ganzen Zahl \(c\) ist, \(\Mon{\lambda}\), ohne eine \(\lambda^{\text{te}}\) Potenz einer anderen Einheit zu sein. 3. Für die Ausnahmszahlen ist der Ausdruck \(\frac{D}{\Delta}\) nicht nothwendig durch \(\lambda\) theilbar, ich gehe ja sogar darauf aus zu beweisen, daß dieser zweite Faktor der Formenanzahl \Sp{niemals} also auch für keine der bekannten Ausnahmszahlen durch \(\lambda\) theilbar ist.

Wenn Du mir schreibst „vermuthest Du nicht ferner, daß grade für alle Zahlen \(\lambda\) deine Voraussetzung I stattfände und deshalb auch überall \(\frac{D}{\Delta}\) nicht durch \(\lambda\) theilbar sei?“ so liegt hierin ein großer Irrthum deinerseits, denn das steht felsenfest: Wenn für eine Ausnahmezahl \(\lambda\) die Voraussetzung I Statt hat, so ist allemal auch \(\frac{D}{\Delta}\) durch \(\lambda\) theilbar. Wenn die \(n^{\text{te}}\) \Name{Bernouilli}sche Zahl wo \(n<\frac{\lambda-1}{2}\) durch \(\lambda\) theilbar ist, \(\gamma\) eine primitive Wurzel von \(\lambda\), so ist allemal
\[e(\alpha)e(\alpha^{\gamma})^{\gamma^{-2n}}e(\alpha^{\gamma^2})^{\gamma^{-4n}}\ldots e(\alpha^{\gamma^{\mu-1}})^{\gamma^{-2(\mu-1)n}}\equiv c, \Mon{\lambda},\quad\left(\mu=\frac{\lambda-1}{2}\right)\] \NFolio{KB}{85}wäre aber
\[e(\alpha)e(\alpha^{\gamma})^{\gamma^{-2n}}\ldots e(\alpha^{\gamma^{\mu-1}})^{\gamma^{-2(\mu-1)n}}=E(\alpha)^{\lambda}\]
so wäre \(\frac{D}{\Delta}\) durch \(\lambda\) theilbar.

Deine auf dieser falschen Ansicht beruhenden Folgerungen fallen somit von selbst weg. Ich gedenke vielmehr den Beweis des \Name{Fermat}schen Satzes auf folgendes zu gründen:

1. Auf den noch zu beweisenden Satz, daß es für die Ausnahmszahlen \(\lambda\) stets Einheiten giebt, welche ganzen Zahlen congruent sind für den Modul \(\lambda\), ohne darum \(\lambda^{\text{te}}\) Potenzen anderer Einheiten zu sein, oder was dasselbe ist, daß hier niemals \(\frac{D}{\Delta}\) durch \(\lambda\) theilbar wird.

2. Daß es aber für diese Ausnahmszahlen \(\lambda\) niemals eine Einheit giebt, welche congruent einer ganzen Zahl ist, für den Modul \(\lambda^2\), ohne eine \(\lambda^{\text{te}}\) Potenz einer anderen Einheit zu sein.

Für den Fall, daß es einige Zahlen \(n\), \(n'\), \(n''\), giebt welche \(<\frac{\lambda-1}{2}\) sind und für welche alle \(B_n\equiv 0\) \(B_{n'}\equiv 0\), \(B_{n''}\equiv 0\) ist \(\mon{\lambda}\), kann ich leicht beweisen, wenn gesetzt wird
\[m(\beta)=1+\gamma^{-2n}\beta+\gamma^{-4n}\beta^2+\cdots+\gamma^{-2(\mu-1)n}\beta^{\mu-1}\]
und analog
\[m'(\beta)=1+\gamma^{-2n'}\beta+\gamma^{-4n'}\beta^2+\cdots+\gamma^{-2(\mu-1)n'}\beta^{\mu-1},\]
und ebenso
\[m''(\beta)=1+\gamma^{-2n''}\beta+\cdots\]
daß immer
\[e(\alpha)^{r\cdot m(\beta)}\cdot e(\alpha)^{r'\cdot m'(\beta)}\cdot e(\alpha)^{r''\cdot m''(\beta)}\cdots\equiv c \Mon{\lambda}\text{ ist},\]
wo \(r\), \(r'\), \(r''\) beliebige ganze Zahlen sind. Die Einheit
\[e(\alpha)^{r\cdot m(\beta)}\cdot e(\alpha)^{r'\cdot m'(\beta)}\cdot e(\alpha)^{r''\cdot m''(\beta)}\cdots\]
kann aber niemals eine \(\lambda^{\text{te}}\) Potenz einer anderen Einheit werden, wenn nicht \(e(\alpha)^{r\cdot m(\beta)}\), \(e(\alpha)^{r'\cdot m'(\beta)}\), \(e(\alpha)^{r''\cdot m''(\beta)}\) einzeln für sich gleich \(\lambda^{\text{ten}}\) Potenzen von Einheiten sind. (Sehr wichtiger Satz, welcher eine große Schwierigkeit hebt!)

Dieß wird, glaube ich, Dir über Deine an mich gerichteten Fragen die nöthige Aufklärung geben. Außer diesem hätte ich Dir noch sehr viel zu sagen, aber ich weiß nicht wo ich anfangen soll. Die Untersuchung der Logarithmen complexer Zahlen, oder derjenigen complexen Zahlen, welchen die Logarithmen anderer congruent sind für den Modul \(\lambda\), \NFolio{KB}{86}oder \(\lambda^2\), oder \(\lambda^3\) etc. habe ich abgeschlossen und auf die einfachsten Ausdrücke gebracht. Hierüber theile ich Dir folgenden Satz mit

Sei
\[F(\alpha)=A+A_1(\alpha+\alpha^{-1})+A_2(\alpha^2+\alpha^{-2})+\cdots+A_{\mu}(\alpha^{\mu}+\alpha^{-\mu})\]
sei ferner
\[\begin{gathered}\Psi_r(\alpha)=\alpha+\alpha^{-1}+\gamma^{-2r\lambda}(\alpha^{\gamma}+\alpha^{-\gamma})+\gamma^{-4r\lambda}(\alpha^{\gamma^2}+\alpha^{-\gamma^2})+\cdots\\ +\gamma^{-2(\mu-1)r\lambda}(\alpha^{\gamma^{\mu-1}}+\alpha^{-\gamma^{\mu-1}})\end{gathered}\]
(sodaß eigentlich \(\Psi_r(\alpha)=(\beta,\alpha)\) ist wenn für \(\beta\) gesetzt wird \(\gamma^{-2r\lambda}\)).

Sei ferner
\[\Phi(v)=A+2A_1\cos v+2A_2\cos 2v+\cdots+2A_{\mu}\cos\mu v\]
wo \(v\) eine Variable ist, so ist
\[\sum\limits_{0}^{\mu-1}{}_{h}\gamma^{-2r\lambda h}l\left(\frac{F(\alpha^{\gamma^h})}{F(1)}\right)\equiv(-1)^r\Psi_r(\alpha)\frac{d^{2n\lambda}l\left(\frac{\Phi(v)}{\Phi(o)}\right)}{dv^{2n\lambda}}\Sic{852}\Sic{853}\Sic{854} \Mon{\lambda^2}\]
wenn noch\Sic{855} der Differenziation \(v=0\) gesetzt wird.

Diese Congruenz repräsentirt für \(r=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\mu-1\), \(\mu-1\) Congruenzen, aus denen man unmittelbar auch \(l\left(\frac{F(\alpha)}{F(1)}\right)\) erhält, wenn man dieses apart zu haben wünscht.

Für den Fall, daß \(F(\alpha)=e(\alpha)\) die Kreistheilungs-Einheit ist, wird \(\frac{\Phi(v)}{\Phi(o)}\Sic{856}=\frac{\sin\gamma\frac{v}{2}}{\gamma\sin\frac{v}{2}}\) und weil die Entwicklung von \(l\left(\frac{\sin\gamma\frac{v}{2}}{\gamma\sin\frac{v}{2}}\right)\) nach Potenzen von \(v\) bekannt ist, so erhält man unmittelbar
\[\sum\limits_{0}^{\mu-1}{}_{h}\gamma^{-2r\lambda h}l\left(\frac{e(\alpha^{\gamma^h})}{e(1)}\right)\equiv(-1)^{n-1}\Sic{857}\Psi_r(\alpha)\frac{B_{r\lambda}(\gamma^{2r\lambda}-1)}{2r\lambda}\cdots \Mon{\lambda^2}.\]
Hierbei ist zu bemerken, daß \(B_{r\lambda}\) (wo \(B_{r\lambda}\) die \(r\lambda^{\text{te}}\) \Name{Bernouilli}sche Zahl) immer durch \(\lambda\) theilbar ist, (außer für \(\lambda=3\)), und daß
\[\frac{B_{r\lambda}}{r\lambda}\equiv\frac{(-1)^{\mu}\cdot rB_{r+\mu}}{r+\mu}\Sic{858}-\frac{(2r-1)B_r}{r} \Mon{\lambda^2}\quad(r<\mu).\]
Wenn Du mir doch von dieser Congruenz einen einfachen Beweis liefern könntest, und auch einen von der Congruenz
\[\frac{B_r}{r}\equiv\frac{(-1)^{\mu}B_{r+\mu}}{r+\mu}, \Mon{\lambda}.\]
Du bist mir auch noch Deinen Ausdruck der \Name{Bernouilli}schen Zahlen schuldig!

\NFolio{KB}{87}Schreibe mir nur ja recht bald wieder über dieses und über alle Deine Observationen in dieser ganzen Sache, denn in Ermangelung mündlicher Unterhaltung mit Dir schreibe ich Dir sehr gern was mich beschäftigt. \(\ldots\) Bald nach Empfang Deines Briefes, welchen ich erwarte, werde ich Dir einen weiteren Bericht über meine Studien geben; bis dahin lebe wohl. Dein treuer Freund

\Right{E. \Name{Kummer}.}
\Letter{L2-21}{\Sp{Breslau}, den 14. Jan. 1850.}{Breslau, 14. Januar 1850}
Geliebter Freund!

Indem ich für Deine Mittheilung in dem heutigen Schreiben über die Sätze von den \Name{Bernouilli}schen Zahlen Dir herzlich danke, bemerke ich, daß ich eine ähnliche Art des Beweises wie Du sie mir vorschlägst schon angewendet habe. Ich habe aber die Sache alsdann weit tiefer ergründet und erkannt, daß diese Eigenschaft der \Name{Bernouilli}schen Zahlen eine ganz allgemeine Eigenschaft der Entwicklungs-Coefficienten der Functionen ist. Hier hast Du alles in folgendem Satze.

Lehrsatz: Wenn \(\Phi(v)\) eine Function von \(v\) ist, welche in eine nach aufsteigenden ganzen Potenzen von \(\left(2\sin\frac{v}{2}\right)^2\) geordnete Reihe so entwickelt werden kann, daß die Coefficienten dieser Entwicklung rationale Zahlen sind, in deren Nennern die Primzahl \(\lambda\) nicht als Faktor vorkommt, wenn ferner außerdem
\[\Phi(v)=A+\frac{A_1v^2}{1\cdot 2}+\frac{A_2v^4}{1\cdot 2\cdot 3\cdot 4}+\text{ etc.}\]
so ist
\[\begin{gathered}A_m-(-1)^{\mu}A_{m+\mu}\equiv 0, \Mon{\lambda}\quad\left(\mu=\frac{\lambda-1}{2}\right)\\ A_m-2\cdot(-1)^{\mu}A_{m+\mu}+A_{m+2\mu}\equiv 0, \Mon{\lambda^2}\quad\text{wenn }m>1\\ A_m-3\cdot(-1)^{\mu}A_{m+\mu}+3A_{m+2\mu}-(-1)^{\mu}A_{m+3\mu}\equiv 0, \Mon{\lambda^3}\quad m>1\end{gathered}\]
allgemein
\[\begin{gathered}A_m-\frac{r}{1}(-1)^{\mu}A_{m+\mu}+\frac{r(r-1)}{1\cdot 2}A_{m+2\mu}-(-1)^{\mu}\frac{r(r-1)(r-2)}{1\cdot 2\cdot 3}A_{m+3\mu}-\cdots\Sic{859}\\ \pm A_{m+r\mu}\equiv 0, \Mon{\lambda^r}\quad\text{wenn }2m>r\end{gathered}\]
Dieses hat auf die Sekanten-Coefficienten unmittelbare Anwendung. \NFolio{KB}{88}Auf die \Name{Bernouilli}schen Zahlen wende ich es an indem ich
\[\Phi(v)=\frac{d^2l\left(\frac{\sin\gamma\frac{v}{2}}{\gamma\sin\frac{v}{2}}\right)}{dv^2}\]
nehme (\(\gamma\) primitive Wurzel von \(\lambda\)). Außerdem kann man noch manches damit machen.

Die Congruenz der \Name{Bernouilli}schen Zahlen
\[\frac{B_{n\lambda}}{n\lambda}\equiv(-1)^{\mu}\frac{2nB_{n+\mu}}{n+\mu}-\frac{(2n-1)B_n}{n}, \Mon{\lambda^2}\]
entspringt aus einer Wiederholung der Congruenz
\[\frac{B_n}{n}-2(-1)^{\mu}\frac{B_{n+\mu}}{n+\mu}+\frac{B_{n+2\mu}}{n+2\mu}\equiv 0, \Mon{\lambda^2},\]
welche durch den allgemeinen Satz geliefert wird.

Ich halte den allgemeinen Satz welchen ich Dir mitgetheilt habe für ein ganz nettes Früchtchen meiner Untersuchungen. Auf die Frucht von 3000 Franks aber werde ich, so weit ich es jetzt übersehe, wohl verzichten müssen, denn ich werde zwar wohl damit zu Stande kommen den \Name{Fermat}schen Satz weiter zu beweisen auch für die Primzahlen \(\lambda\), für welche \(B_n\equiv 0 \mon{\lambda}\) ist und \(n<\frac{\lambda-1}{2}\), aber der Beweis wird sich wieder nicht auf alle diese Primzahlen \(\lambda\) erstrecken, es werden hier wieder diejenigen die Ausnahme machen, für welche außerdem \(B_{n\lambda}\equiv 0 \mon{\lambda^2}\Sic{860}\) ist und \(B_n\equiv 0\), \(n<\frac{\lambda-1}{2}\). Wenn ich dieß erst noch werde ergründet haben, ob es so ist oder nicht, dann werde ich die habsüchtigen Pläne gänzlich fallen lassen, und wieder nur für die Wissenschaft arbeiten, namentlich für die Reciprocitätsgesetze, für welche ich schon neue Ideen gefaßt habe.

Lebe wohl empfiehl mich Deiner lieben Frau und Deinen Eltern freue Dich immer über Deinen kleinen Jungen so recht von Herzen, Du weißt wie hoch auch ich solche Liebe schätze. Die Meinigen sind alle wohl und grüßen herzlich. Dein treuer Freund

\Right{E. \Name{Kummer}.}
\NFolio{KB}{89}\Letter{L2-22}{\Sp{Breslau}, den 4. Decbr. 1851.}{Breslau, 4. Dezember 1851}
Geliebter Freund!

Ich gratulire Dir zu Deinem Geburtstage und wünsche Dir von Herzen alles Gute sowohl für Dich als für Deine ganze Familie. Namentlich aber wünsche ich Dir außer den allgemeinen Wünschen als Gesundheit, Wohlergehen und dergleichen insbesondere auch Zeit, Zeit für wissenschaftliche Arbeiten und Zeit daß Du einmal Deinen Freund \Name{Kummer} ordentlich besuchen könnest, denn ich habe Dich wer weiß wie lange nicht mehr gesehen und in Ruhe gesprochen schon fast seit einem Jahre nicht mehr. Seit ich Dich das letztemal gesehen habe, habe ich wieder eine größere Abhandlung ablaufen lassen, und ich hätte sehr gewünscht, sie Dir vorher einmal zeigen zu können. Eine genaue Entwicklung ihres Inhalts und der Fortschritte in der Erkenntniß der Reciprocitätsgesetze, die sie enthält, kann ich Dir nur mündlich geben. Hier theile ich Dir die Ueberschriften der fünf Paragraphen mit, die sie enthält. Der erste Paragraph enthält die Bestimmung der Symbole \(\left(\frac{\lambda}{f(\alpha)}\right)\), \(\left(\frac{1-\alpha^{\varkappa}}{f(\alpha)}\right)\), \(\left(\frac{\varepsilon(\alpha)}{f(\alpha)}\right)\) für den Fall daß \(f(\alpha)\) eine ideale complexe Primzahl von der Art ist, daß \(Nf(\alpha)=p\) eine Primzahl der Form \(n\lambda+1\) ist. Es ist dieser Paragraph die Ausführung dessen, was ich in meiner letzten Mittheilung an die Academie in Berlin im Abrisse gegeben habe. \Sp{Der zweite Paragraph} führt den Titel: Eine Erweiterung der Theorie der Kreistheilung. Die durch die Kreistheilung erzeugten complexen Zahlen enthalten bekanntlich alle nur Primfactoren der realen Primzahl \(p\) von der Form \(n\lambda+1\). Hier aber erzeuge ich auf ganz analoge Weise complexe Zahlen welche nur complexe Primfactoren des \(q\) enthalten, wo \(q\) eine zu irgend einem Exponenten \(t\) gehörende Primzahl ist, \(q^t\equiv 1, \Mon{\lambda}\). Die dem \(\psi_r(\alpha)\) der Kreistheilung entsprechenden Zahlen dieser neuen Methode haben die analogen Eigenschaften wie diese und das analoge Bildungsgesetz. \Sp{Der dritte Paragraph} giebt, auf die im vorigen § entwickelte Methode sich stützend, die Bestimmungen der Symbole \(\left(\frac{\lambda}{f(\alpha)}\right)\), \(\left(\frac{1-\alpha^{\varkappa}}{f(\alpha)}\right)\), \(\left(\frac{E(\alpha)}{f\alpha}\right)\) für den allgemeinen Fall daß \(f(\alpha)\) ein beliebiger idealer Primfactor ist, doch allgemein ein Primfactor einer Primzahl \(q\), welche zum Exponenten \(t\) gehört für den Modul \(\lambda\). Dieser Paragraph ist, so wie der vorhergehende ganz neuen Ursprungs. \Sp{Der vierte Paragraph} enthält meine, Dir bekannte Methode die Logarithmen der complexen Zahlen für den Modul \(\lambda\) oder \(\lambda^n\) zu entwickeln und anzuwenden.

\NFolio{KB}{90}\Sp{Der fünfte Paragraph} enthält eine Anwendung der gefundenen Resultate auf das allgemeine Reciprocitätsgesetz, bestehend in der vollständigen Lösung der bestimmten Aufgabe. Wenn das Reciprocitäts-Verhältniß zweier complexen Primzahlen in der \Sp{primären} Form derselben (nach meiner Definition des Primären) als gegeben angesehen wird, daraus das Reciprocitäts-Verhältniß derselben beiden Zahlen zu finden, wenn dieselben nicht primär sondern beliebig mit Einheiten belastet sind. Das Resultat dieser Aufgabe ist sehr merkwürdig, nämlich wie folgt: Wenn \(f(\alpha)\) und \(\varphi(\alpha)\) zwei beliebige complexe Zahlen sind, \(f_1(\alpha)\), \(\varphi_1(\alpha)\) dieselben in der primären Form, so ist
\[\frac{\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)}{\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)}=\frac{\left(\frac{f_1(\alpha)}{\varphi_1(\alpha)}\right)}{\left(\frac{\varphi_1(\alpha)}{f_1(\alpha)}\right)}\cdot\alpha^{\sum}\]
wo
\[\begin{gathered}\sum=\frac{d_0^{2}lf(e^{v})}{dv^{2}}\cdot\frac{d_0^{\lambda-2}l\varphi(e^{v})}{dv^{\lambda-2}}-\frac{d_0^{3}lf(e^{v})}{dv^{3}}\cdot\frac{d_0^{\lambda-3}l\varphi(e^{v})}{dv^{\lambda-3}}+\frac{d_0^{4}lf(e^{v})}{dv^{4}}\cdot\frac{d_0^{\lambda-4}l\varphi(e^{v})}{dv^{\lambda-4}}\\ -\cdots-\frac{d_0^{\lambda-2}lf(e^{v})}{dv^{\lambda-2}}\cdot\frac{d_0^{2}l\varphi(e^{v})}{dv^{2}};\end{gathered}\]
die Differentialquotienten für den Werth \(v=0\) genommen.

NB. Wenn \(f(\alpha)\) oder \(\varphi(\alpha)\) ideal sind, so ist dafür \(\sqrt[H]{(f(\alpha)^H)}\) zu nehmen wo \(f(\alpha)^H\) wirklich ist. Ebenso in den Differentialquotienten \(\frac{d_0^{\varkappa}lf(e^{v})}{dv^{\varkappa}}\) etc.

Wenn das von mir gefundene Reciprocitäts-Gesetz richtig ist, nach welchem \(\left(\frac{f_1(\alpha)}{\varphi_1(\alpha)}\right)=\left(\frac{\varphi_1(\alpha)}{f_1(\alpha)}\right)\), so ist allgemein für beliebige complexe Primzahlen, die nicht primär sind
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\cdot\alpha^{\sum}\]

Nach meiner Vermuthung stimmt dieses mit dem \Name{Eisenstein}schen Resultate im 39. Bande von \Name{Crelles} Journal überein, wo es jedoch weder in seiner einfachsten noch besten Gestalt so verworren dargestellt ist, daß es schwer fällt die Übereinstimmung zu ergründen. \Name{Eisenstein} hätte, wenn dieß wahr ist, durch seine Methode also wirklich mein einfaches Reciprocitätsgesetz finden können, wenn er es geschickter angefangen hätte und wenn er etwas mehr von dem Einflusse der Einheiten auf die complexen Zahlen gewußt hätte. Seine Bedingungen aber, die er dafür angiebt, daß die einfache Reciprocität zwischen zwei Zahlen Statt habe, sind zwar nicht falsch aber unerfüllbar.

\NFolio{KB}{91}Ein Concept der ganzen Abhandlung wird dir vorgelegt werden sobald Du einmal zu mir kommst. Jetzt nur noch die Nachricht, daß ich gestern einen großen schwarz gesiegelten Brief erhalten habe, aus welchem ein Schreiben mit einem breiten schwarzen Trauerrande sich entwickelte, nebst einem Diplome. Die Trauer bezog sich auf den seeligen \Name{Ernst August} von Hannover, das Diplom, mit \Name{Gauss} Unterschrift, ernennt mich zum correspondirenden Mitgliede der Göttinger Akademie. Lebe wohl empfiehl mich Deiner lieben Frau und besuche bald einmal Deinen Freund

\Right{E. \Name{Kummer}.}
\Letter{L2-23}{\Sp{Breslau}, den 2. Jan. 1852.}{Breslau, 2. Januar 1852}
Geliebtester Freund!

Ich bin Dir sehr dankbar für Deine interessanten mathematischen Mittheilungen, durch welche, wenn ich sie ein halbes Jahr eher erhalten hätte, meine neue Redaction der Theorie der complexen Zahlen, die in \Name{Liouville} erscheinen soll, nicht unbedeutend hätte abgekürzt und verbessert werden können. Besonders begierig aber bin ich auf den versprochenen Beweis, daß in \(x^{\lambda}+y^{\lambda}=z^{\lambda}\) eine der Zahlen \(x\), \(y\), \(z\) durch \(\lambda\) theilbar sein muß. Ein allgemeiner Beweis dieses Satzes existiert noch nicht. Meine Voraussetzung daß \(\lambda\) nicht eine Ausnahmszahl sei, daß \(B_n\) nicht \(\equiv 0 \Mon{\lambda}\) sei für einen der Werthe \(n=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\frac{\lambda-3}{2}\), ist von \Name{Cauchy} schon dahin zurückgeführt, daß die Summe \(1^{\lambda-4}+2^{\lambda-4}+\cdots+\left(\frac{\lambda-1}{2}\right)^{\lambda-4}\) nicht durch \(\lambda\) theilbar sei, welches darauf hinausläuft, daß nur \(B_{\frac{\lambda-3}{2}}\) nicht \(\equiv 0 \Mon{\lambda}\) sein muß, ohne diese Voraussetzung aber geht es nicht. Ich habe dieselbe später noch weiter eingeschränkt, nämlich dahin, wenn nur nicht beide \Name{Bernouilli}schen Zahlen \(B_{\frac{\lambda-3}{2}}\) und \(B_{\frac{\lambda-5}{2}}\) zugleich durch \(\lambda\) theilbar sind so muß eine der Zahlen \(x\), \(y\), \(z\) durch \(\lambda\) theilbar sein, ich kann auch noch mehr Bedingungen hinzufügen, aber ein voraussetzungsloser Beweis ist auch nach meiner Methode nicht hervorgegangen, denn ich kann nicht beweisen, daß \(B_{\frac{\lambda-3}{2}}\) niemals durch \(\lambda\) theilbar ist, auch nicht daß keine Zahl \(\lambda\) existirt, für welche \(B_{\frac{\lambda-3}{2}}\) und \(B_{\frac{\lambda-5}{2}}\) zugleich durch \(\lambda\) theilbar sind. \(\ldots\)

Dein Dich herzlich liebender

\Right{E. \Name{Kummer}.}
\NFolio{KB}{92}\Letter{L2-24}{\Sp{Breslau} d. 12. März 1853.}{Breslau, 12. März 1853}
Geliebtester Freund!

Ich habe mir schon die ganze Woche selbst Vorwürfe gemacht, daß ich Deinen ersten Brief noch nicht beantwortet habe und bin nun doppelt beschämt, daß Du mir noch einen zweiten nachschickst \(\ldots\) Ueber den Fortschritt Deiner Arbeit freue ich mich so sehr, als ob es meine eigene wäre. Daß die idealen Primzahlen für eine \Sp{algebraische} Untersuchung nicht wesentlich, sondern allenfalls Erleichterungs- und Hilfsmittel sein könnten, war mir eigentlich von vornherein klar. Ich kann es daher nur billigen, daß Du dieselben hier als unwesentlich ausscheidest, namentlich da ohne dieselben der Zweck einfacher erreicht wird. Erst dann, wenn man die gefundenen algebraischen Resultate auf Zahlentheorie wird anwenden wollen, werden dieselben zu ihrem vollen Rechte gelangen, weil dieses ihr eigentlicher Beruf ist, den sie aber auch in so ausgezeichneter Weise erfüllen, daß ich nicht zweifle sie werden eine bleibende Errungenschaft der mathematischen Wissenschaften für alle folgenden Zeiten sein. Daß ich die von Dir gefundenen Resultate für richtig halte, versteht sich von selbst, ich habe nicht den geringsten Grund daran zu zweifeln, wenn auch die rein objective Unzweifelbarkeit erst dann vorhanden ist, wenn man die vollständig ausgearbeiteten Beweise derselben vor sich hat, und wenn man dieselben Schritt für Schritt in seinem eigenen Geiste reproducirt hat. Bis dahin kann man immer noch meinen, daß einem etwas entgangen sein könnte, oder daß irgend eine nothwendige Grundlage der ganzen Schlußfolge fehlen könnte. Die einfachste Form der Wurzeln der \Name{Abel}schen Gleichungen zu finden, deren Coefficienten bestimmte Irrationalitäten sind, scheint mir vollständig ausgeführt noch eine sehr große Arbeit auszumachen, namentlich wenn Du nicht etwa auch hier eine Methode findest, durch welche das Ideale vermieden wird, denn von den idealen Primfactoren der complexen Zahlen, welche aus den Wurzeln einer beliebigen irreduktiblen Gleichung des \(n^{\text{ten}}\) Grades gebildet sind, habe ich selbst keine recht klare Vorstellung. Es fällt mir hierbei ein, daß ich Dir noch eine Antwort auf eine früher mir gestellte Frage schuldig bin, wie ein idealer Primfactor als Wurzel einer wirklichen complexen Zahl \Sp{definirt} werden könne. Diese Definition ist höchst einfach die folgende: Wenn man eine wirkliche complexe Zahl \(\Phi(\eta)\) hat, wo \(\eta\) Periode von \(t\) Gliedern ist, deren Norm, in Beziehung auf die Perioden genommen, gleich der \(h^{\text{ten}}\) Potenz der Primzahl \(q\) ist, \NFolio{KB}{93}welche zum Exponenten \(t\) gehört, und wenn das Produkt
\[\Phi(\eta_1)\Phi(\eta_2)\ldots\Phi\left(\eta_{\frac{p-1}{t}-1}\Sic{861}\right)\]
(d. h. das Produkt aller Faktoren der Norm mit Ausschluß eines einzigen), nicht durch \(q\) theilbar ist, so ist \(\sqrt[h]{\Phi(\eta)}\) ein idealer Primfaktor des \(q\). \(\ldots\)

Nun lebe wohl, komme bald zu mir, begrenze Dir Deine mathematische Arbeit in der Art, daß sie ein vollständiges Ganze bildet, und daß sie für eine baldige Vollendung nicht zu viel Arbeit erfordert und arbeite dann innerhalb der Dir selbst gesteckten Grenzen bis Du alles vollständig erkannt hast und was Du erkannt hast das arbeite so bald als möglich \Sp{aus}.

\Right{Dein}
\Right{E. \Name{Kummer}.}
\Letter{L2-25}{\Sp{Breslau} den 24. April 1853.}{Breslau, 24. April 1853}
Geliebtester Freund!

\(\ldots\) Ueber meine eigenen mathematischen Arbeiten habe ich Dir etwas trauriges zu melden, nämlich eine ganze ziemlich lange Zeit verlorener Mühe. Ich ging an die Ausarbeitung des Beweises des Reciprocitätsgesetzes für \Sp{conjugirte} complexe Primzahlen und war schon mit der \Sp{Reinschrift} für \Name{Crelles} Journal beschäftigt, als ich ein ganz kleines Versehen bemerkte, als ich demselben weiter nachforschte, entdeckte ich denn, daß dieser Beweis wirklich \Sp{nicht für alle} Primzahlen giltig ist, sondern nur für diejenigen, für welche \(\operatorname{Ind} E_n(\alpha)\) nicht congruent Null ist, obgleich meine Zahlenbeispiele, die ich für diesen Zweck noch besonders zahlreich gemacht habe, immer die Richtigkeit des Reciprocitätsgesetzes zeigen. Hiermit hängt auch zusammen, daß eines meiner Hauptresultate, auf welches ich seit einem Vierteljahre gebaut hatte, daß der zweite Faktor der Klassenzahl \(\frac{D}{\Delta}\) niemals durch \(\lambda\) theilbar ist, \Sp{falsch} ist oder wenigstens unbewiesen. Das ganz kleine Versehen, welches dieses alles hervorgebracht hatte, besteht nämlich lediglich darin, daß ich Einheiten \(E(\alpha,\eta)\) deren Normen in Beziehung auf die Perioden genommen wirklich nicht gleich Eins sind, sondern Einheiten \(E(\alpha)\), dem zu bildenden Ausdrucke \(P\varepsilon(\alpha,\eta)\) zu Grunde gelegt hatte in der Meinung daß \(N_{\eta}\varepsilon(\alpha,\eta)=1\) sei, nämlich in den Fällen, wo die Kreistheilungs-Einheiten in diesem Ausdrucke nicht \NFolio{KB}{94}den erwünschten Erfolg geben und wo immer fundamentalere Einheiten existiren. Daß diese dann wirklich existiren ist ganz richtig, aber leider eben so richtig, daß sie zwar an sich recht schöne Einheiten sind aber die hier nothwendige Eigenschaft nicht besitzen, daß ihre Normen in Beziehung auf die Perioden allein genommen schon gleich Eins sein müssen. Einen Fortschritt der Erkenntniß habe ich auch durch diese Enttäuschung gemacht, welche mir noch lange verborgen geblieben wäre, wenn ich nicht daran gegangen wäre meine gefundenen Resultate vollständig auszuarbeiten. Ich habe ferner hieraus ersehen, daß meine Ausdrücke \(P\varepsilon(\alpha,\eta)\) so schön sie auch sind, doch für einen hinreichenden Beweis des Reciprocitätsgesetzes nicht ausreichen, daß ich also wenn ich diese Aufgabe, die mich seit langer Zeit beschäftigt, nicht ganz will fallen lassen, andere fruchtbare neue Gedanken fassen muß, welches eine Sache ist, die ich nicht in meiner Gewalt habe. Ich werde also vorläufig hauptsächlich meinen Fleiß nur auf die Weiterführung der Theorie der complexen Zahlen wenden, und dann sehen, ob etwas daraus entsteht, was auch über jene Aufgabe Licht verbreitet. \(\ldots\)

\Right{Dein}
\Right{E. \Name{Kummer}.}
\Letter{L2-26}{\Sp{Berlin} den 29. Nov. 1856.}{Berlin, 29. November 1856}
Geliebtester Freund!

\(\ldots\) Mit Deinen mathematischen Arbeiten hast Du eine getäuschte Erwartung gehabt aber eine Erkenntniß gewonnen, also doch einen Fortschritt gehabt. Uebrigens betrifft diese getäuschte Erwartung ja nur einen untergeordneten Punkt, denn so viel ich verstanden habe wird dadurch Deine Aussicht in den \Name{Abel}schen Transcendenten die wahren auflösenden Gleichungen für alle Grade, namentlich für den \(5^{\text{ten}}\) Grad in den Modulargleichungen der elliptischen Functionen zu finden, nicht alterirt. Ehe ich Dir etwas Näheres über den Zusammenhang der Einheiten \(e(z)\) mit den ambigen Einheiten \(e(w)\) schreibe muß ich Dir mittheilen, daß ich ein Avancement gehabt habe, indem ich in der Göttinger Akademie vom correspondierenden zum auswärtigen Mitgliede befördert worden bin. Du weißt in welchem Sinne ich so etwas auffasse, es macht mir manchmal etwas bange, weil ich meine Verdienste zu meinen Ehren auch ohne weitere Beförderungen schon im richtigen Verhältniß weiß, so besorge ich es könnte dieses richtige \NFolio{KB}{95}Verhältniß durch weitere Beförderung gestört werden, oder es möchten mir daraus Verpflichtungen erwachsen, denen zu genügen ich nicht im Stande bin.

Nun über die Einheiten. Jede Einheit \(e(z)\) hat wie jede wirkliche Zahl \(f(z)\) die Eigenschaft, daß \(Ne(z)\equiv c \mon{\lambda}\) wo \(c\) eine nichtcomplexe weder \(z\) noch \(\alpha\) enthaltende ganze Zahl ist; weil nun \(Ne(z)\) auch \(=E(\alpha)\) ist also \(E(\alpha)\equiv c \mon{\lambda}\), so muß \(E(\alpha)\) eine \(\lambda^{\text{te}}\) Potenz einer Einheit sein, also \(Ne(z)=\varepsilon(\alpha)^{\lambda}\) darum ist \(\frac{e(z)}{\varepsilon(\alpha)}\) eine Einheit \(e(z)\) deren Norm gleich Eins ist. Nun ist, wenn
\[\begin{gathered}Pe(z)=1+\alpha^re(z)+\alpha^{2r}e(z)e(z_1)+\cdots+\alpha^{(\lambda-1)r}e(z)e(z_1)\cdots e(z_{\lambda-2})\\ e(z)\cdot Pe(z_1)=Pe(z),\text{ also }e(z)=\frac{Pe(z)}{Pe(z_1)}.\end{gathered}\]
Ich stelle \(Pe(z)\) als durch \(w\) ausgedrückt dar, so treten aus demselben gewisse Factoren \(1-\alpha\) heraus. Sei
\[Pe(z)=\varrho^{\varkappa}F(w)\]
so ist
\[Pe(z_1)=\varrho^{\varkappa}F(w\alpha)\]
also
\[e(z)=\frac{F(w)}{F(w\alpha)}.\]
Aus dieser Gleichung geht hervor daß \(F(w)\), nachdem die mit \(F(w\alpha)\) gemeinschaftl. Factoren, welche nur \(\alpha\) enthalten, hinweggehoben sind, nur noch von der Art sein kann, daß \(NF(w)\) nichts als \(1-\alpha\) und die Factoren von \(w^{\lambda}\) enthält. Ich zeige ferner, daß wenn \(w^{\lambda}\) nur Potenz einer Primzahl \(f(\alpha)\), ist \(NF(w)\) den Factor \(f(\alpha)\) nicht enthält, wenn man in \(Pe(z)\) die simple Einheit \(\alpha^r\) richtig bestimmt, und zweitens daß \(NF(w)\) nicht durch \(\varrho=1-\alpha\) theilbar sein kann, sodaß \(F(w)\) nichts als eine Einheit \(E(w)\) ist, und zwar eine ambige, weil
\[e(z)=\frac{E(w)}{E(w\alpha)}.\]
Ich bin damit beschäftigt in ähnlicher Weise von jeder Einheit \(e(w)\) deren Norm gleich Eins ist (oder was dasselbe ist \(Ne(w)=E(\alpha)^{\lambda}\)) zu einer Einheit \(\varepsilon(w)\) zurückzusteigen
\[e(w)=\frac{\varepsilon(w)}{\varepsilon(w\alpha)}\]
welche Zurücksteigung zu fundamentaleren Einheiten so weit fortzusetzen sein wird, bis man auf eine Einheit \(\varepsilon(w)\) kommt, deren Norm eine Einheit \(\varepsilon(\alpha)\) ist welche nicht eine \(\lambda^{\text{te}}\) Potenz ist. Es fehlt mir \NFolio{KB}{96}dazu einzig und allein nur der vollkommene Beweis des Satzes daß wenn \(Ne(w)=1\) ist, \(e(w)=1+(1-\alpha)\Phi(w)\) sein muß, ein Satz den ich für durchaus richtig halte, da ich leicht beweisen kann, daß wenn \(Ne(w)=1\) ist, und man setzt \(e(w)=1+\Psi(w)\), die Norm \(N\Psi(w)\equiv 0 \mon{\lambda}\) sein muß.

Lebe wohl geliebter Freund empfiehl mich Deiner Frau und Mutter und nimm die herzlichsten Grüße von meiner Frau.

\Right{Dein}
\Right{E. \Name{Kummer}.}
\Letter{L2-27}{\Sp{Berlin} d. 10. Decbr. 1856.}{Berlin, 10. Dezember 1856}
Geliebtester Freund!

\(\ldots\) In meinen mathematischen Studien habe ich wieder manches ergründet und dabei unter andern auch gefunden, daß die Art und Weise wie ich aus der wirklichen Darstellung der unabhängigen ambiguae das Reciprocitätsgesetz für \(5^{\text{te}}\) Potenzreste bewiesen habe, eben \Sp{nur für die \(5^{\text{ten}}\) Potenzreste anwendbar ist}, für die höheren aber nicht. Der Grund hiervon liegt darin, daß wenn für das allgemeine \(\lambda>5\) und wenn \(w^{\lambda}=D(\alpha)\) nur eine einzige Primzahl enthält oder eine Potenz einer einzigen, von den \(\frac{\lambda-1}{2}\) unabhängigen ambiguis \Sp{nur} die zwei auf der Hand liegenden, nämlich \(w\) und \(1-w\) nicht dem Genus principale angehören, alle übrigen aber nothwendig dem Genus principale angehören, da sie sogar die Form haben
\[f(w)=a+\varrho\Phi(w),\text{ also }Nf(w)\equiv a^{\lambda} \mon{\lambda}\]
für dieselben ist, so daß die Charaktere alle \(\equiv 0\) sind. Uebrigens muß ich bemerken, daß mir zum vollen Beweise dieses nicht grade angenehmen Factums noch das Niederschreiben oder Ausarbeiten des im Kopfe fertigen fehlt und daß doch noch vielleicht ein Loch für andere ambiguas gelassen sein könnte, welches mir entgangen wäre und welches sich noch beim Ausarbeiten ergeben könnte. Ich habe nämlich jenes System von \((\lambda-1)+(\lambda-2)+(\lambda-3)+\cdots+2+1\) Congruenzen jetzt gebändigt, wenn auch nur für den Fall, auf den hier zunächst alles ankommt, nämlich wo alle diese Congruenzen nur in Beziehung auf den einfachen Modul \(\varrho\) betrachtet werden. Es ist mir so mit meiner Untersuchung ähnlich ergangen wie Dir mit der \NFolio{KB}{97}Deinen, aber ich lasse darum auch den Muth eben so wenig sinken als Du. Ich habe noch die feste Ueberzeugung daß ich in meiner jetzigen Arbeit die Ingredienzien zur Ergründung der Reciprocitätsgesetze besitze, und daß es wenn nicht auf die erste so doch auf eine andere Weise gelingen wird auch für \(\lambda=7\), \(11\), \(13\), etc. aus der Betrachtung der complexen Zahlen \(F(z)\) mit Zuziehung der complexen Zahlen \(f(w)\) das Reciprocitätsgesetz zu beweisen. Es fehlt nur noch an der vollen Erkenntniß der ambiguae und der mit denselben verwandten Einheiten, darum steuere ich jetzt auf diese los. \(\ldots\)

\Right{Dein}
\Right{E. \Name{Kummer}.}
\Letter{L2-28}{\Sp{Berlin} den 6. Juli 1860.}{Berlin, 6. Juli 1860}
Geliebter Freund!

\(\ldots\) Ich habe \(\ldots\) das vollständig ausgearbeitet und ins Reine geschrieben, was ich den nächsten Donnerstag in der Akademie vorzutragen habe: \Sp{über atmosphärische Strahlenbrechung}, dasselbe ist sehr kurz behandelt, so daß es nur für die Monatsberichte eingerichtet ist, wo es etwa einen Bogen füllen wird. Leider kann ich es Dir vor dem Drucke nicht zur Durchsicht vorlegen. In drei Wochen, in unserer nächsten Klassensitzung, will ich noch etwas vortragen, nämlich über die drei Arten von Strahlenbündeln (deren Modelle ich vorzeigen werde), in wiefern dieselben in der Natur wirklich vorkommen. Ich weiß nicht ob ich Dir den Hauptsatz, der dieses vollständig und höchst anschaulich löst, schon mitgetheilt habe. Derselbe lautet etwa so: Wenn einem Krystalle die Wellenfläche \(W=0\) zukommt (welche die \Name{Fresnel}sche oder das Rotationsellipsoid, oder jede andere sein kann), so denke man sich diese Wellenfläche in beliebiger Größe um den Krystall herum passend beschrieben (so daß die Axen die richtige Lage haben). An einem beliebigen Punkte der Wellenfläche denke man sich den unendlich kleinen \Name{Dupin}schen Kegelschnitt, die Indikatrix und für diesen irgend zwei \Sp{conjugirte Durchmesser}, so sind die beiden Ebenen, welche durch den Mittelpunkt der Wellenfläche und durch diese beiden conjugirten Durchmesser hindurchgelegt werden, die Fokalebenen eines Strahlenbündels, welches in der betreffenden Richtung (d. h. in der Richtung vom Mittelpunkte des \Name{Dupin}schen Kegelschnitts nach dem Mittelpunkte der Wellenfläche) im Krystalle wirklich existiert und durch ein passend angebrachtes auf \NFolio{KB}{98}den Krystall auffallendes normales Strahlenbündel im Krystalle hervorgebracht werden kann. In der betreffenden Richtung existiert auch kein anderes Strahlenbündel im Krystalle als ein solches dessen Fokalebenen aus der Wellenfläche diese conjugirten Richtungen ausschneiden. Ist die Indikatrix eine Hyperbel, so finden auch imaginäre conjugirte Richtungen Statt, also auch Strahlenbündel mit imaginären Fokalebenen.

\(\ldots\) Mit herzlichen Grüßen von mir und den Meinen an Dich und Deine Frau

\Right{Dein}
\Right{E. \Name{Kummer}.}
\Letter{L2-29}{\Sp{Berlin}, d. 2. Decbr. 1860 (Abends).}{Berlin, 2. Dezember 1860}
Geliebter Freund!

Das Produkt
\[\begin{gathered}P_{\varkappa}=\sin\frac{2\varkappa\pi}{29}\cdot\sin\frac{2\cdot 5\varkappa\pi}{29}\cdot\sin\frac{2\cdot 11\varkappa\pi}{29}\cdot\sin\frac{2\cdot 12\varkappa\pi}{29}\cdot\sin\frac{2\cdot 15\varkappa\pi}{29}\cdot\sin\frac{2\cdot 16\varkappa\pi}{29}\\ \cdot\sin\frac{2\cdot 23\varkappa\pi}{29}\cdot\sin\frac{2\cdot 27\varkappa\pi}{29}\end{gathered}\]
hat für alle Werthe des \(\varkappa=1,\penalty300 2,\penalty300 3,\penalty300 \ldots 14\), und darum auch für die übrigen \(\varkappa=15,16,\ldots 28\) stets einen positiven Werth; es wird dieß am leichtesten gezeigt, wenn man die Zahlen \(1\), \(5\), \(11\), \(12\), \(15\), \(16\), \(23\), \(27\) nach einander mit \(1\), \(3\), \(3^2\), \(3^3\) \(\ldots\) multiplicirt statt mit \(1\), \(2\), \(3\), \(4\) \(\ldots\) und die Vielfachen von \(29\) wegläßt. Man erhält so:
\[\begin{array}{rrrrrrrrrc}1,&5,&11,&12,&\underline{15},&\underline{16},&\underline{23},&\underline{27},&-\ 4&\text{neg.}\\ 3,&\underline{15},&4,&7,&\underline{16},&\underline{19},&11,&\underline{23},&-\ 4&\text{„}\\ 9,&\underline{16},&12,&\underline{21},&\underline{19},&\underline{28},&4,&11,&-\ 4&\text{„}\\ \underline{27},&\underline{19},&7,&5,&\underline{28},&\underline{26},&12,&4,&-\ 4&\text{„}\\ \underline{23},&\underline{28},&\underline{21},&\underline{15},&\underline{26},&\underline{20},&7,&12,&-\ 6&\text{„}\\ 11,&\underline{26},&5,&\underline{16},&\underline{20},&2,&\underline{21},&7,&-\ 4&\text{„}\\ 4,&\underline{20},&\underline{15},&\underline{19},&2,&6,&5,&\underline{21},&-\ 4&\text{„}\\ 12,&2,&\underline{16},&\underline{28},&6,&\underline{18},&\underline{15},&5,&-\ 4&\text{„}\\ 7,&6,&\underline{19},&\underline{26},&\underline{18},&\underline{25},&\underline{16},&\underline{15},&-\ 6&\text{„}\\ \underline{21},&\underline{18},&\underline{28},&\underline{20},&\underline{25},&\underline{17},&\underline{19},&\underline{16},&-\ 8&\text{„}\\ 5,&\underline{25},&\underline{26},&2,&\underline{17},&\underline{22},&\underline{28},&\underline{19},&-\ 6&\text{„}\\ \underline{15},&\underline{17},&\underline{20},&6,&\underline{22},&8,&\underline{26},&\underline{28},&-\ 6&\text{„}\\ \underline{16},&\underline{22},&2,&\underline{18},&8,&\underline{24},&\underline{20},&\underline{26},&-\ 6&\text{„}\\ \underline{19},&8,&6,&\underline{25},&\underline{24},&14,&2,&\underline{20},&-\ 4&\text{„}\end{array}\] \NFolio{KB}{99}Die Zahlen größer als \(\frac{29}{2}\) geben negative Sinus, die übrigen positive, die Anzahl der negativen, welche unterstrichen sind, ist stets eine grade.

Du wirst vielleicht längst selbst gefunden haben, daß die Bedingung, nach welcher die Kreistheilungseinheiten die ein Quadrat einer Einheit geben sollen stets positiv für alle conjugirten sein müssen nichts weiter ergiebt, als das uns beiden bekannte, daß, wenn
\[\varepsilon(\alpha)^2=e(\alpha)^{m(\beta)}=e(\alpha)^me(\alpha^{\gamma})^{m_1}\ldots e(\alpha^{\gamma^{\mu-1}})^{m_{\mu-1}}\]
gesetzt wird, wo \(e(\alpha)\) die Kreistheilungseinheit ist, und \(\beta\) \Sp{irgend} eine Wurzel der Gleichung \(\beta^{\mu}=+1\) \(\left(\mu=\frac{\lambda-1}{2}\right)\), \(m(\beta)\) einen idealen oder wirklichen Primfaktor von \(2\) enthalten muß. Aus der Forderung, daß
\[e(\alpha^{\gamma^h})^me(\alpha^{\gamma^{h+1}})^{m_1}e(\alpha^{\gamma^{h+2}})^{m_2}\ldots e(\alpha^{\gamma^{h+\mu-1}})^{m_{\mu-1}}\]
für alle Werthe des \(h\) positiv sein soll habe ich direct gefolgert, daß
\[m+m_1\beta+m_2\beta^2+\cdots+m_{\mu-1}\beta^{\mu-1}\]
einen complexen Primfactor von \(2\) enthalten muß, aber umgekehrt findet dieser Satz nicht Statt, sondern nur der folgende:

Wenn \(b_0+b_1\beta+b_2\beta^2+\cdots+b_{\mu-1}\beta^{\mu-1}\), einen complexen Primfactor von \(2\) enthält, (wo \(b_0\), \(b_1\), \(\ldots\) \(b_{\mu-1}\) dieselben Zahlen sind, wie in meinem Memoir, nämlich \(\lambda b_{\varkappa}=\gamma\gamma_{\varkappa-1}-\gamma_{\varkappa}\) und die primitive Wurzel \(\gamma\) ungerade angenommen ist) so kann man stets die Exponenten \(m\), \(m_1\), \(\ldots\) \(m_{\mu-1}\) so bestimmen, daß
\[e(\alpha)^me(\alpha^{\gamma})^{m_1}\ldots e(\alpha^{\gamma^{\mu-1}})^{m_{\mu-1}}\]
mit allen seinen conjugirten stets positiv ist. Es folgt hieraus auch, daß dieß niemals der Fall ist, wenn nicht der erste Faktor der Klassenanzahl durch \(2\) theilbar ist. Darum habe ich als schlagendes Beispiel nur \(\lambda=29\) nehmen müssen.

Ich habe übrigens dieß alles in den zwei Stunden ergründet, die seit der Absendung meines ersten Stadtpostbriefes an Dich verflossen sind, woraus Du abnehmen kannst, daß es leicht zu zeigen war.

Lebe wohl, ich erwarte bald Nachricht von Dir.

\Right{Dein}
\Right{E. \Name{Kummer}.}
\NFolio{KB}{100}\Letter{L2-30}{\Sp{Berlin}, d. 14. Jan. 1861, 12 Uhr früh.}{Berlin, 14. Januar 1861}
Geliebter Freund!

Mit herzlichem Danke für Deine Mittheilung, die ich soeben erhalte, melde ich Dir, daß ich gestern Abend das was Du andeutest vollständig ausgeführt habe. Der Ausdruck der Klassenanzahl für compl. Zahlen aus \(n^{\text{ten}}\) Einheitswurzeln ist wenn \(n=p^{\pi}p_1^{\pi_1}p_2^{\pi_2}\ldots\) (den Fall wo \(n\) gerade ist habe ich vorläufig bei Seite liegen lassen) ist folgender
\[H=\frac{(p-1)(p_1-1)\ldots}{(p^{\tau}-1)^{\theta}(p_1^{\tau_1}-1)^{\theta_1}\ldots}\frac{P}{(2n)^{\frac{1}{2}\varphi(n)-1}}\cdot\frac{D}{\Delta}\]
\[\begin{array}{ccccccll}\text{wenn}&p&\text{zum}&\text{Exp.}&\tau&\text{gehört}&\mon{\varphi\left(\frac{n}{p^{\pi}}\right)}\Sic{862}&\tau\theta=\varphi\left(\frac{n}{p^{\pi}}\right)\\ \text{„}&p_1&\text{„}&\text{„}&\tau_1&\text{„}&\mon{\varphi\left(\frac{n}{p_1^{\pi_1}}\right)}\Sic{863}&\tau_1\theta_1=\varphi\left(\frac{n}{p_1^{\pi_1}}\right)\\ &&&&\text{etc.}&&\text{etc.}&\end{array}\]
\[P=\prod\sum\nolimits_{m}w^{c\operatorname{ind}m}w_1^{c_1\operatorname{ind}_1m}w_2^{c_2\operatorname{ind}_2m}\ldots m\]
wo das Produktzeichen \(\prod\) auf alle Werthverbindungen der \(c\), \(c_1\), \(c_2\) \(\ldots\) geht für
\[c=0,1,2,\ldots,\varphi(p^{\pi})-1,\quad c_1=0,1,2,\ldots\varphi(p_1^{\pi_1})-1,\text{ etc.}\]
für welche \(c+c_1+c_2\ldots\) \Sp{ungrade} ist, \(w\) prim. Wurzel von \(w^{\varphi(p^{\pi})}=1\) etc. \(m\) alle Zahlen kleiner als \(n\) u. rel. Prz. zu \(n\).

Es ist ganz angenehm so alles unter einem Hute zu haben, nur der erste Faktor, der nicht das \(n\) sondern das \(p\), \(p_1\), \(p_2\) einzeln enthält, ist störend. Zum Rechnen aber ist diese Form nicht wohl zu gebrauchen, weil die im \(P\) enthaltenen überflüssigen Faktoren zu störend sind. Dein

\Right{E. \Name{Kummer}.}
\Letter{L2-31}{\Sp{Berlin}, den 25. Juli 1862.}{Berlin, 25. Juli 1862}
Geliebter Freund!

\(\ldots\) Ich habe Dir nun einige wissenschaftliche Mittheilungen zu machen, aber nicht über meine eigenen Arbeiten, die keine nennenswerthen Ergebnisse gebracht haben, sondern mehr litterarische. \Name{Salmon} in Dublin hat eine Geometry of three dimensions herausgegeben, welche ich mir angeschafft habe und in welcher ich mit Fleiß und mit Lust studire. Ich finde darin vielfach Aufschlüsse grade über die Fragen \NFolio{KB}{101}die für mich ein besonderes Interesse haben, unter andern auch über die Theorie der algebraischen Kurven doppelter Krümmung und die damit zusammenhängenden algebraischen Fragen. \Name{Salmon} stützt diese Theorie auf einen sehr einfachen Satz, der aber bei ihm nicht hinlänglich bewiesen wird, so daß ich nicht weiß, ob er auch allgemein wahr sein mag, nämlich auf den Satz: Eine Raum-Curve des \(r^{\text{ten}}\) Grades hat mit einer Fläche des \(p^{\text{ten}}\) Grades \(pr\) Punkte gemein (hat sie mehr mit derselben gemein, so liegt sie ganz auf der Fläche, wenn nämlich Curve und Fläche irreductibel sind). Erschöpfend ist \Name{Salmon}s Art der Behandlung der algebraischen Raumcurven nicht, aber es ist vieles von dem, was wir damals erörtert haben, sehr nett und einfach entwickelt. Schaffe Dir doch auch dieses Buch gleich an und außerdem vielleicht auch noch die anderen desselben Verfasser\Sic{864} treatise on conic sections, und treatise on higher plane curves, die ich besitze, und Lessons on higher Algebra, die ich mir bestellt habe, auf welche er in der Geometrie vielfach verweist und welche nicht bloß die formalen Geschichten von \Name{Cayley} und \Name{Sylvester}, sondern die realeren Fragen behandelt, wie ich aus den Zitaten schließe. Ein anderes Werk desselben Verf. Sermons preached in the chapel of Trinity College wird für uns weniger Interesse haben. \(\ldots\)

Der Dr. \Name{Quincke} hat eine experimentelle Untersuchuug\Sic{865} der dünnen optischen Strahlenbündel ausgeführt, in welcher überall nachgewiesen wird, daß meine theoretisch ermittelten Resultate über die Winkel der beiden Fokalebenen in einfach brechenden Medien im einaxigen Kalkspath und im zweiaxigen Aragonit richtig sind; seine beobachteten Winkel weichen von meinen berechneten höchstens um einen halben Grad ab. Er hat mit ausgezeichneter Genauigkeit experimentirt. Seine sehr gut geschriebene Abhandlung hierüber habe ich am vorigen Donnerstag in der Akademie vorgetragen und sie erscheint in den Monatsberichten für den Juli. \(\ldots\)

Herzliche Grüße an Dich und Deine Frau von den Meinen Dein

\Right{E. \Name{Kummer}.}
\Letter{L2-32}{\Sp{Berlin} den 10. Juni 1865.}{Berlin, 10. Juni 1865}
Geliebter Freund!

Die sechs Strahlensysteme zweiter Ordnung und zweiter Klasse, welche auf einer Fläche vierten Grades mit 16 singulären Punkten liegen, sind in der That so beschaffen, daß ein jedes derselben 16 singuläre \NFolio{KB}{102}Punkte hat, von welchen Strahlbüschel ausgehen, welche in den 16 singulären Tangentialebenen liegen. Ein einziges bestimmtes dieser sechs Strahlensysteme hat in jedem der 16 singulären Punkte nur \Sp{ein} Strahlbüschel, welches in \Sp{einer} der 6 durch diesen Punkt gehenden Ebenen liegt, die übrigen fünf Strahlensysteme vertheilen ihre von diesem singulären Punkte ausgehenden Strahlbüschel in die übrigen fünf durch diesen singulären Punkt gehenden sing. Tangentialebenen. Nähert man sich von einem beliebigen Punkte der Fläche ausgehend irgend einem Punkte der Curve in welcher eine singuläre Tangentialebene die Fläche \(4^{\text{ten}}\) Grades berührt, so nähern sich die sechs von diesem Punkte ausgehenden, den verschiedenen 6 Systemen angehörenden Strahlen den Richtungen welche nach den 6 in dieser singulären Tangentialebene liegenden singulären Punkten führen, und sobald man in diese Berührungscurve hineintritt, gehen die 6 Strahlen nach diesen sechs singulären Punkten. Diese 6 singulären Punkte sind daher die Mittelpunkte von 6 Strahlbüscheln welche in dieser singulären Tangentialebene liegen und welche den 6 verschiedenen Systemen angehören. Dieß ist die vollständige Lösung der Schwierigkeit, welche wir in unseren Ueberlegungen dieser Sache fanden.

Daß ein jedes System \(2^{\text{ter}}\) Ordnung und \(2^{\text{ter}}\) Klasse singuläre Punkte mit ebenen Strahlbüscheln haben muß, habe ich a priori noch nicht beweisen können.

\Right{Dein treuer Freund}
\Right{E. \Name{Kummer}.}
\selectlanguage{german}\frenchspacing
\UnitStart{L3}{LETTERS}{Leopold Kronecker an Kummer}
\Source{\emph{Festschrift zur Feier des 100. Geburtstages Eduard Kummers}, Leipzig and Berlin: Teubner, 1910, pp.~102--103}
\PaperTitle{Leopold Kronecker an E. Kummer.}
\Letter{L3-1}{Nach Mitternacht des 9. September 1881,}{Berlin, 9. September 1881}
\Right{noch in \Sp{Berlin}, Bellevuestr. 13.}
Geliebtester Freund!

In der ersten Stunde des Tages Deines Doctor-Jubiläums schreibe ich diese Zeilen, die ich im Laufe des Tages selber in Deine Wohnung tragen will. In der ersten Stunde dieses Tages will ich Dir meinen Glückwunsch \Sp{aufschreiben}, da es mir versagt ist, Dir ihn persönlich zu überbringen. Wie herzlich mein Glückwunsch ist, weißt Du, aber weit mehr als Wunsch --- denn Du brauchst ihn kaum --- bringe ich Dir Dank! Früh hast Du mir Liebe, dann Freundschaft geschenkt, Du \NFolio{KB}{103}hast mir mein mathematisches, ja überhaupt den wesentlichsten Theil meines geistigen Lebens gegeben, und so habe ich Dich immer ganz wie einen Vater geliebt und verehrt, und es hat mich gedrängt, meinen Empfindungen der Pietät zu Deinem Gedenktage Ausdruck zu geben. Darum habe ich es unternommen, aus allem meinem mathematischen Denken, das Du mich einst gelehrt, die Summe zu ziehen und eine Festschrift zu Deinem Jubiläum zu veröffentlichen, in welcher die Liebe zu Dir in der Liebe zur Wissenschaft erscheint, der Du mich geweiht hast. Ich habe mit aller Freudigkeit und mit aller Anstrengung und auch mit Erfolg gearbeitet --- denn auf den Werken der Liebe und Pietät ruht der Segen! Theuerster Freund, weniger als das Beste, was ich zu leisten vermag, wollte ich Dir nicht widmen; darum habe ich seit Monaten gedanklich geschafft und seit Wochen geschrieben, bis ich nun wirklich zum Tage fertig geworden bin und schon den ersten Druckbogen bei mir habe. \(\ldots\) Mit der Abhandlung, die ich Dir jetzt zu Deinem Gedenktage widme, und die den Titel hat „Grundzüge eine\Sic{866} arithmetischen Theorie der algebraischen Größen“, erscheint zusammen ein neuer und vervollständigter Abdruck meiner Dir gewidmeten Dissertation. Das früheste und dieses späte Zeichen meiner Liebe und Dankbarkeit sollen verbunden Zeugniß ablegen von der Innigkeit und Stetigkeit derselben, sie sollen die zwei um 36 Jahre auseinanderliegenden Punkte eines seltenen Freundschaftslebens bezeichnen, das einen wesentlichen Theil meines Glückes bildet.

\Right{Dein ältester treuer Freund}
\Right{\Name{Leopold Kronecker}.}

\clearpage\endgroup
\begingroup\EnterLanguage{en}{or}{English}{Original}\EnModtrue
\bookmark[dest=Kummer-en-1,level=0]{English AI translation}
% Ernst Eduard Kummer, papers on the theory of numbers, 1837 to 1874, and letters. English translation.
% AI translation from the original text of this edition by OpenAI GPT-6.2 Sol at reasoning effort max, 28 December 2026, read beside the original by Claude Opus 5.6
% at effort medium and corrected. The formulas are carried over from the original by program. CC0 1.0.
\selectlanguage{english}\frenchspacing
\clearpage\AtKey{\Here-1}
\UnitStart{1}{PAPER 1}{1. On the equation x\string^2λ+y\string^2λ=z\string^2λ (1837)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 17 (1837), no.~10, pp.~203--209}
\PaperTitle{On Solving the Equation \(x^{2\lambda}+y^{2\lambda}=z^{2\lambda}\) in Integers}
\NFolio{K08}{203}\Center{(By \Name{E. E. Kummer}, Ph.D., a schoolmaster at the Liegnitz Gymnasium.)}
\noindent The assertion of the celebrated \Name{Fermat} that the equation \(x^{n+2}+y^{n+2}=z^{n+2}\) cannot be solved in integers surely ranks among the most elegant theorems yet proposed about the properties of numbers, but its proof seems beset with the gravest difficulties. For although number theory has made great strides in our own time, the eminent mathematicians who have worked on this theorem have managed to prove only a few of the simpler cases. For the third, fourth, fifth, and fourteenth powers, the celebrated \Name{Euler}, \Name{Legendre}, and \Name{Lejeune Dirichlet} found proofs of this theorem that agree in one respect: from the given equation they derive another of the same form whose variables have smaller values than those of the given equation. But the devices by which they reached this similar equation differ greatly from one power to another and do not carry over to other cases. So the matter has not advanced very far. In a matter this difficult, unless we are willing to come away with nothing, it seems to us that we must begin with what is easier. We therefore propose to treat Fermat's equation for even exponents. We have not yet managed to bring even this easier investigation to an end; nevertheless, we will share with mathematicians some of the main results that seem to move the matter forward a little.

Our investigation rests chiefly on the following theorem:

\Sp{Theorem} 1. ``If \(n\) is prime and \(a\) and \(b\) are relatively prime, the quantities \(a\pm b\) and \(\frac{a^{n}\pm b^{n}}{a\pm b}\) have no common factor except the number \(n\). But if \(a^{n}\pm b^{n}\) has the factor \(n\), then \(a\pm b\) must have that factor too, and the number of factors \(n\) in \(a^{n}\pm b^{n}\) exceeds the number of factors \(n\) in \(a\pm b\) by one.''

\NFolio{K08}{204}This theorem is easily proved from the identity
\[\EqKey{en-eq-4-1}\begin{aligned} &\frac{a^{n}\pm b^{n}}{a\pm b}=(a\pm b)^{n-1}\mp n(a\pm b)^{n-3}ab+\frac{n(n-3)}{1\cdot 2}(a\pm b)^{n-5}a^{2}b^{2}\mp\ldots\\ &\ldots(\mp 1)^{h}\frac{n(n-h-1)(n-h-2)\ldots(n-2h+1)}{1\cdot 2\cdot 3\ldots h}(a\pm b)^{n-2h-1}a^{h}b^{h}+\ldots(\mp 1)^{\frac{n-1}{2}}n(ab)^{\frac{n-1}{2}}. \end{aligned}\tag*{1.}\]
For if \(\frac{a^{n}\pm b^{n}}{a\pm b}\) and \(a\pm b\) have a common factor, then \(n(ab)^{\frac{n-1}{2}}\) (the only term on the right of equation \Go{en-eq-4-1}{(1.)} that does not contain the factor \(a\pm b\)) must also be divisible by that factor. And since \(ab\) and \(a\pm b\) are relatively prime, the greatest common divisor that the quantities \(\frac{a^{n}\pm b^{n}}{a\pm b}\) and \(a\pm b\) can have is the number \(n\). To prove the second part of the theorem, I note that the coefficients
\[\frac{n}{1},\quad \frac{n(n-3)}{1\cdot 2},\ldots\quad \frac{n(n-h-1)(n-h-2)\ldots(n-2h+1)}{1\cdot 2\cdot 3\ldots h},\ldots\]
are all divisible by \(n\), since they are integers and the prime \(n\) in the numerator cannot be canceled by the smaller factors in the denominator. It follows that \(a^{n}\pm b^{n}\) cannot contain the factor \(n\) unless \(a\pm b\) is also divisible by \(n\). Putting \(a^{n}\pm b^{n}=C\cdot n^{\varkappa}\) and \(a\pm b=c\cdot n^{\lambda}\), we see from equation \Go{en-eq-4-1}{(1.)} that \(\lambda=\varkappa-1\), which is what had to be proved.

With these preliminaries in place, let us turn to the proposed equation:
\[x^{2\lambda}+y^{2\lambda}=z^{2\lambda}.\tag*{2.}\]
Without loss of generality, we take the numbers \(x\), \(y\), \(z\) to be relatively prime to one another and \(\lambda\) to be prime. For if two of the numbers \(x\), \(y\), \(z\) had a common factor, the third would also be divisible by it, and this factor common to all three could be canceled. Moreover, if \(\lambda\) were composite, with prime factorization \(\lambda=\alpha\cdot \beta\cdot \gamma\ldots\), the equation \(x^{2\lambda}+y^{2\lambda}=z^{2\lambda}\) could not be satisfied unless the equations \(x'^{2\alpha}+y'^{2\alpha}=z'^{2\alpha}\), \(x''^{2\beta}+y''^{2\beta}=z''^{2\beta}\), etc. could all be solved in integers at the same time. It is also clear that one of the numbers \(x\), \(y\), \(z\) is even and the others are odd. And since the sum of two relatively prime squares is not divisible by any power of 2 higher than the first, it follows that the even number is not \(z\) but one of the numbers \(x\) and \(y\). We will always take \(y\) to be the even number.

Let us now apply the theorem proved above to the proposed equation. If we write the equation in the form
\[(z^{2}-y^{2})\left(\frac{z^{2\lambda}-y^{2\lambda}}{z^{2}-y^{2}}\right)=x^{2\lambda},\tag*{3.}\]
\NFolio{K08}{205}we see first that if \(x\) does not contain the factor \(\lambda\), then, since \(z^{2}-y^{2}\) and \(\frac{z^{2\lambda}-y^{2\lambda}}{z^{2}-y^{2}}\) are relatively prime, we have
\[z^{2}-y^{2}=a^{2\lambda};\tag*{4.}\]
and since \(z+y\) and \(z-y\) have no common factor,
\[z+y=\upsilon^{2\lambda},\quad z-y=\omega^{2\lambda}.\tag*{5.}\]
If, on the other hand, \(x\) is divisible by \(\lambda\) and the highest power of \(\lambda\) contained in \(x\) is \(\lambda^{\mu}\), then \(x^{2\lambda}\), and hence \(z^{2\lambda}-y^{2\lambda}\), have the factor \(\lambda^{2\lambda\mu}\). Thus by Theorem \Go{en-eq-4-1}{(1.)} \(z^{2}-y^{2}\) will contain the factor \(\lambda^{2\lambda\mu-1}\). Finally, since \(z^{2}-y^{2}\) and \(\frac{z^{2\lambda}-y^{2\lambda}}{z^{2}-y^{2}}\) are relatively prime apart from the single common factor \(\lambda\), we must have
\[z^{2}-y^{2}=\lambda^{2\lambda\mu-1}a^{2\lambda},\tag*{6.}\]
and hence
\[z\pm y=\lambda^{2\lambda\mu-1}\upsilon^{2\lambda},\quad z\mp y=\omega^{2\lambda}.\tag*{7.}\]

Similarly, from the equation \(z^{2\lambda}-x^{2\lambda}=y^{2\lambda}\), if \(y\) does not contain the factor \(\lambda\), it follows that
\[z^{2}-x^{2}=b^{2\lambda}.\tag*{8.}\]
By hypothesis \(y\) is even and \(z\) and \(x\) are odd. Thus if the highest power of 2 contained in \(y\) is \(2^{\nu}\), then \(y^{2\lambda}\) has the factor \(2^{2\lambda\nu}\), and \(z^{2}-x^{2}\) has the same factor. Since the greatest common divisor of \(z+x\) and \(z-x\) is 2, it follows that
\[z\pm x=2\cdot p^{2\lambda},\quad z\mp x=2^{2\lambda\nu-1}\cdot q^{2\lambda}.\tag*{9.}\]
But if \(y\) is divisible by \(\lambda\) and the highest power of \(\lambda\) contained in \(y\) is \(\lambda^{\mu}\), then by Theorem \Go{en-eq-4-1}{(1.)} we have
\[z^{2}-x^{2}=\lambda^{2\lambda\mu-1}b^{2\lambda}.\tag*{10.}\]
Further, if we take the highest power of 2 contained in \(y\) to be \(2^{\nu}\), then, since \(b\) must also have that factor \(2^{\nu}\), we have:
\[\begin{aligned} &\text{11.}\quad \text{either } z\pm x=2\cdot p^{2\lambda}\text{ and } z\mp x=2^{2\lambda\nu-1}\cdot \lambda^{2\lambda\mu-1}\cdot q^{2\lambda},\\ &\text{12.}\quad \text{or } z\pm x=2\cdot \lambda^{2\lambda\mu-1}p^{2\lambda}\text{ and } z\mp x=2^{2\lambda\nu-1}\cdot q^{2\lambda}. \end{aligned}\]

We must therefore distinguish four special cases: the first, in which neither of the numbers \(x\) and \(y\) is divisible by \(\lambda\); the second, in which the odd number \(x\) has the factor \(\lambda\); and the third and fourth, in which the even number \(y\) is divisible by \(\lambda\). For each of these cases we have
\[\EqKey{en-eq-8-13}\left\{\begin{aligned} &\text{I. }z+y=\upsilon^{2\lambda},&&z-y=\omega^{2\lambda},&&z\pm x=2p^{2\lambda},&&z\mp x=2^{2\lambda\nu-1}q^{2\lambda},\\ &\text{II. }z\pm y=\lambda^{2\lambda\mu-1}\cdot \upsilon^{2\lambda},&&z\mp y=\omega^{2\lambda},&&z\pm x=2p^{2\lambda},&&z\mp x=2^{2\lambda\nu-1}q^{2\lambda},\\ &\text{III. }z+y=\upsilon^{2\lambda},&&z-y=\omega^{2\lambda},&&z\pm x=2p^{2\lambda},&&z\mp x=2^{2\lambda\nu-1}\cdot \lambda^{2\lambda\mu-1}\cdot q^{2\lambda},\\ &\text{IV. }z+y=\upsilon^{2\lambda},&&z-y=\omega^{2\lambda},&&z\pm x=2\cdot \lambda^{2\lambda\mu-1}\cdot p^{2\lambda},&&z\mp x=2^{2\lambda\nu-1}\cdot q^{2\lambda}, \end{aligned}\right.\tag*{13.}\]
\NFolio{K08}{206}from which we deduce the forms of the numbers \(x\), \(y\), \(z\):
\[\EqKey{en-eq-8-14}\left\{\begin{aligned} &\text{I. }z=\frac{\upsilon^{2\lambda}+\omega^{2\lambda}}{2},&&y=\frac{\upsilon^{2\lambda}-\omega^{2\lambda}}{2},\\ &z=p^{2\lambda}+2^{2\lambda \nu-2}\cdot q^{2\lambda},&&\pm x=p^{2\lambda}-2^{2\lambda \nu-2}\cdot q^{2\lambda};\\ &\text{II. }z=\frac{\lambda^{2\lambda\mu-1}\cdot \upsilon^{2\lambda}+\omega^{2\lambda}}{2},&&\pm y=\frac{\lambda^{2\lambda\mu-1}\upsilon^{2\lambda}-\omega^{2\lambda}}{2},\\ &z=p^{2\lambda}+2^{2\lambda\nu-2}q^{2\lambda},&&\pm x=p^{2\lambda}-2^{2\lambda\nu-2}q^{2\lambda};\\ &\text{III. }z=\frac{\upsilon^{2\lambda}+\omega^{2\lambda}}{2},&&y=\frac{\upsilon^{2\lambda}-\omega^{2\lambda}}{2},\\ &z=p^{2\lambda}+2^{2\lambda \nu-2}\cdot \lambda^{2\lambda\mu-1}\cdot q^{2\lambda},&&\pm x=p^{2\lambda}-2^{2\lambda\nu-2}\cdot \lambda^{2\lambda\mu-1}\cdot q^{2\lambda};\\ &\text{IV. }z=\frac{\upsilon^{2\lambda}+\omega^{2\lambda}}{2},&&y=\frac{\upsilon^{2\lambda}-\omega^{2\lambda}}{2},\\ &z=\lambda^{2\lambda\mu-1}\cdot p^{2\lambda}+2^{2\lambda\nu-2}\cdot q^{2\lambda},&&\pm x=\lambda^{2\lambda\mu-1}\cdot p^{2\lambda}-2^{2\lambda\nu-2}\cdot q^{2\lambda}. \end{aligned}\right.\tag*{14.}\]
And on equating the two forms of \(z\), we have
\[\EqKey{en-eq-8-15}\left\{\begin{aligned} &\text{I. }\upsilon^{2\lambda}+\omega^{2\lambda}&&=2p^{2\lambda}+2^{2\lambda\nu-1}\cdot q^{2\lambda},\\ &\text{II. }\lambda^{2\lambda\mu-1}\cdot \upsilon^{2\lambda}+\omega^{2\lambda}&&=2p^{2\lambda}+2^{2\lambda\nu-1}\cdot q^{2\lambda},\\ &\text{III. }\upsilon^{2\lambda}+\omega^{2\lambda}&&=2p^{2\lambda}+2^{2\lambda \nu-1}\cdot \lambda^{2\lambda\mu-1}\cdot q^{2\lambda},\\ &\text{IV. }\upsilon^{2\lambda}+\omega^{2\lambda}&&=2\cdot \lambda^{2\lambda\mu-1}\cdot p^{2\lambda}+2^{2\lambda\nu-1}\cdot q^{2\lambda}. \end{aligned}\right.\tag*{15.}\]
In all these equations the numbers \(\upsilon\), \(\omega\), \(p\), and \(q\) are odd and relatively prime to one another; \(\upsilon\) and \(\omega\) are factors of \(x\), and \(p\) and \(q\) are factors of \(y\).

From the proposed equation \(x^{2\lambda}+y^{2\lambda}=z^{2\lambda}\) it also follows that \((z^{\lambda}+y^{\lambda})(z^{\lambda}-y^{\lambda})=x^{2\lambda}\); and since the factors \(z^{\lambda}+y^{\lambda}\) and \(z^{\lambda}-y^{\lambda}\) are relatively prime,
\[z^{\lambda}+y^{\lambda}=A^{2\lambda},\quad z^{\lambda}-y^{\lambda}=B^{2\lambda}.\tag*{16.}\]
Similarly, we have \((z^{\lambda}\pm x^{\lambda})(z^{\lambda}\mp x^{\lambda})=y^{2\lambda}\); so since the greatest common divisor of \(z^{\lambda}\pm x^{\lambda}\) and \(z^{\lambda}\mp x^{\lambda}\) is 2 and, by hypothesis, the highest power of 2 that \(y\) contains is \(2^{\nu}\), we have
\[\EqKey{en-eq-9-17}z^{\lambda}\pm x^{\lambda}=2\cdot C^{2\lambda},\quad z^{\lambda}\mp x^{\lambda}=2^{2\lambda\nu-1}\cdot D^{2\lambda}.\tag*{17.}\]
The paired signs \(\pm\) and \(\mp\) are to be taken to agree with the signs in equations \Go{en-eq-8-13}{(13.)}, \Go{en-eq-8-14}{(14.)}, and \Go{en-eq-8-15}{(15.)}; wherever the upper or lower signs apply in those equations, the same signs will apply here.

Since it seems likely that not all four of the cases we have distinguished above can occur for every number \(\lambda\), we should decide which cases can occur for particular values of \(\lambda\). First let us take the prime \(\lambda\) to be such that \(2\lambda+1\) is also prime, as happens, for example, for \(\lambda=3\), 5, 11, 23, 29, 41, 53, \(\ldots\) and for countless others. On this assumption, let us ask whether the two sides of the equations \Go{en-eq-8-15}{(15.)} can be congruent modulo \(2\lambda+1\). Since, by the \NFolio{K08}{207}familiar theorem, every \(2\lambda\)th power is congruent to unity modulo \(2\lambda+1\) (a prime number) unless it is divisible by \(2\lambda+1\), it is easy to see that in equations \Go{en-eq-8-15}{(15.)} cases I and III. cannot occur unless \(q\) is divisible by \(2\lambda+1\), whereas cases II and IV cannot occur at all (except in the case \(\lambda=3\)). We can also prove that the first case must be ruled out. For we have the identity
\[\EqKey{en-eq-10-18}\frac{z^{2\lambda}-x^{2\lambda}}{z^{2}-x^{2}}=(z^{2}-x^{2})^{\lambda-1}+\lambda(z^{2}-x^{2})^{\lambda-3}z^{2}x^{2}+\ldots+\lambda(zx)^{\lambda-1};\tag*{18.}\]
further, \(z^{2\lambda}-x^{2\lambda}=y^{2\lambda}\), and in the first case, which is the one at issue, \(z^{2}-x^{2}=2^{2\lambda\nu}\cdot p^{2\lambda}\cdot q^{2\lambda}\). Thus \(\frac{z^{2\lambda}-x^{2\lambda}}{z^{2}-x^{2}}\) is a \(2\lambda\)th power, say \(y'^{2\lambda}\). Since we found above that in the first case the number \(q\) must be divisible by \(2\lambda+1\), \(z^{2}-x^{2}\) must also contain this factor. So, dropping from equation \Go{en-eq-10-18}{(18.)} the terms divisible by \(z^{2}-x^{2}\) and hence by \(2\lambda+1\), we have the congruence
\[y'^{2\lambda}\equiv\lambda(zx)^{\lambda-1}\Mod{2\lambda+1}.\tag*{19.}\]
Finally, from the equations \(z=p^{2\lambda}+2^{2\lambda\nu-2}q^{2\lambda}\) and \(\pm x=p^{2\lambda}-2^{2\lambda\nu-2}q^{2\lambda}\) it follows that \(\pm x\equiv 1\) and \(z\equiv 1\) modulo \(2\lambda+1\), so \((zx)^{\lambda-1}\equiv 1\Mod{2\lambda+1}\). Thus congruence 19. becomes
\[y'^{2\lambda}\equiv\lambda\Mod{2\lambda+1},\tag*{20.}\]
which cannot hold at all. Only the third case therefore remains, and we have

\Sp{Theorem} 2. ``If \(\lambda\) and \(2\lambda+1\) are both prime, the equation \(x^{2\lambda}+y^{2\lambda}=z^{2\lambda}\) cannot be solved in integers unless \(y\), which is even, is divisible by both \(\lambda\) and \(2\lambda+1\) and the numbers \(x\), \(y\), \(z\) have the forms: \(z=\frac{\upsilon^{2\lambda}+\omega^{2\lambda}}{2}\), \(y=\frac{\upsilon^{2\lambda}-\omega^{2\lambda}}{2}\), \(z=p^{2\lambda}+2^{2\lambda\nu-2}\cdot \lambda^{2\lambda\mu-1}\cdot q^{2\lambda}\), \(\pm x=p^{2\lambda}-2^{2\lambda\nu-2}\lambda^{2\lambda\mu-1}\cdot q^{2\lambda}\).''

We also consider the residues that equations \Go{en-eq-8-15}{(15.)} give modulo 8. Since the squares, and so all powers with an even exponent, of the odd numbers \(p\), \(q\), \(\upsilon\), \(\omega\) are congruent to unity modulo 8, those equations give the following congruences: for the second case, \(1+\lambda\equiv 2\Mod{8}\), and for the fourth, \(1+1\equiv 2\lambda\Mod{8}\). It is clear from these that the second case can occur only if \(\lambda\) has the form \(8n+1\), and the fourth only if \(\lambda=4n+1\). But we can prove a more general result.

\Sp{Theorem} 3. ``The first, second, and fourth cases can occur only if \(\lambda\) has the form \(8n+1\); for the other forms of the number \(\lambda\), \(8n+3\), \(8n+5\), and \(8n+7\), only the third case can occur.''

\NFolio{K08}{208}This theorem follows from the identity
\[\EqKey{en-eq-14-21}\frac{z^{\lambda}\mp x^{\lambda}}{z\mp x}=(z\mp x)^{\lambda-1}\pm\lambda(z\mp x)^{\lambda-3}xz+\ldots+\lambda(\pm xz)^{\frac{\lambda-1}{2}}.\tag*{21.}\]
For in cases I, II, and IV we have \(z^{\lambda}\mp x^{\lambda}=2^{2\lambda\nu-1}D^{2\lambda}\) and \(z\mp x=2^{2\lambda\nu-1}q^{2\lambda}\), so
\[\frac{z^{\lambda}\mp x^{\lambda}}{z\mp x}=E^{2\lambda}.\tag*{22.}\]
Thus, on dropping the terms divisible by 8, equation \Go{en-eq-14-21}{(21.)} becomes the congruence
\[\EqKey{en-eq-14-23}E^{2\lambda}\equiv\lambda(\pm xz)^{\frac{\lambda-1}{2}}\Mod{8}.\tag*{23.}\]
Now the forms of \(\pm x\) and \(z\) given in \Go{en-eq-8-14}{(14.)} show that \(\pm xz\equiv 1\Mod{8}\) in every case, so congruence \Go{en-eq-14-23}{(23.)} becomes
\[1\equiv\lambda\Mod{8},\tag*{24.}\]
which gives the theorem just stated.

We return to equations \Go{en-eq-9-17}{(17.)}, which can be put in the form
\[\EqKey{en-eq-15-25}z^{\lambda}-C^{2\lambda}=2^{2\lambda\nu-2}\cdot D^{2\lambda},\quad C^{2\lambda}\mp x^{\lambda}=2^{2\lambda\nu-2}D^{2\lambda}.\tag*{25.}\]
In cases I, II, and IV, \(z\mp x\) does not contain the factor \(\lambda\); so in those cases neither \(z^{\lambda}\mp x^{\lambda}\) nor \(D\) can contain the factor \(\lambda\). Thus by the first theorem, equations \Go{en-eq-15-25}{(25.)} give
\[z-C^{2}=2^{2\lambda\nu-2}r^{2\lambda},\quad C^{2}\mp x=2^{2\lambda\nu-2}\cdot s^{2\lambda},\tag*{26.}\]
and adding these gives
\[z\mp x=2^{2\lambda\nu-2}(r^{2\lambda}+s^{2\lambda}).\tag*{27.}\]
Since in cases I, II, and IV we have \(z\mp x=2^{2\lambda\nu-1}q^{2\lambda}\), it follows that
\[\EqKey{en-eq-15-28}r^{2\lambda}+s^{2\lambda}=2\cdot q^{2\lambda}.\tag*{28.}\]
In the third case \(z\mp x\) contains the factor \(\lambda^{2\lambda\mu-1}\), so \(z^{\lambda}\mp x^{\lambda}\) will have the factor \(\lambda^{2\lambda\mu}\) and \(D\) the factor \(\lambda^{\mu}\). Thus by the first theorem we deduce from equations \Go{en-eq-15-25}{(25.)}, for this third case,
\[z-C^{2}=2^{2\lambda\nu-2}\cdot \lambda^{2\lambda\mu-1}\cdot r^{2\lambda},\quad C^{2}\mp x=2^{2\lambda\nu-2}\cdot \lambda^{2\lambda\mu-1}\cdot s^{2\lambda},\tag*{29.}\]
and adding these gives
\[z\mp x=2^{2\lambda\nu-2}\cdot \lambda^{2\lambda\mu-1}\cdot (r^{2\lambda}+s^{2\lambda}).\tag*{30.}\]
And since we found \(z\mp x=2^{2\lambda\nu-1}\cdot \lambda^{2\lambda\mu-1}\cdot q^{2\lambda}\) for the third case, we have
\[\EqKey{en-eq-15-31}r^{2\lambda}+s^{2\lambda}=2\cdot q^{2\lambda}.\tag*{31.}\]
The numbers \(r\), \(s\), and \(q\) in equations \Go{en-eq-15-28}{(28.)} and \Go{en-eq-15-31}{(31.)} are factors of \(D\) and hence also of \(y\), and these equations contain a remarkable theorem:

\Sp{Theorem} 4. ``If the equation \(x^{2\lambda}+y^{2\lambda}=z^{2\lambda}\) can be solved in integers, three numbers \(r\), \(s\), and \(q\) can always be found that are factors of the number \(y\) and satisfy the equation \(r^{2\lambda}+s^{2\lambda}=2\cdot q^{2\lambda}\).''

\NFolio{K08}{209}It seems that a few words should be added about the numbers \(r\), \(s\), and \(q\). They are determined by the numbers \(x\), \(y\), and \(z\) as follows:
\[\text{in cases I, II, and IV }\left\{\begin{aligned} &\text{32.}\quad z-\left(\frac{z^{\lambda}\pm x^{\lambda}}{2}\right)^{\frac{1}{\lambda}}=2^{2\lambda\nu-2}\cdot r^{2\lambda},\\ &\text{33.}\quad \left(\frac{z^{\lambda}\pm x^{\lambda}}{2}\right)^{\frac{1}{\lambda}}\mp x=2^{2\lambda\nu-2}\cdot s^{2\lambda},\\ &\text{34.}\quad z\mp x=2^{2\lambda\nu-1}\cdot q^{2\lambda}. \end{aligned}\right.\]
\[\text{in case III }\left\{\begin{aligned} &\text{35.}\quad z-\left(\frac{z^{\lambda}\pm x^{\lambda}}{2}\right)^{\frac{1}{\lambda}}=2^{2\lambda\nu-2}\cdot \lambda^{2\lambda\mu-1}\cdot r^{2\lambda},\\ &\text{36.}\quad \left(\frac{z^{\lambda}\pm x^{\lambda}}{2}\right)^{\frac{1}{\lambda}}\mp x=2^{2\lambda\nu-2}\cdot \lambda^{2\lambda\mu-1}\cdot s^{2\lambda},\\ &\text{37.}\quad z\mp x=2^{2\lambda\nu-1}\cdot \lambda^{2\lambda\mu-1}\cdot q^{2\lambda}. \end{aligned}\right.\]

The numbers \(r\), \(s\), and \(q\) given by these equations may have common factors. But since they must be common to all three, they can be canceled from the equation \(r^{2\lambda}+s^{2\lambda}=2\cdot q^{2\lambda}\). I maintain further that, once these common factors are removed, all factors of the numbers \(r\) and \(s\) have the form \(2\lambda n+1\). For it is known that all factors of the expression \(z^{\lambda}\mp x^{\lambda}\) that are not factors of \(z\mp x\) have this form. Thus all factors of \(D\) that are not factors of \(z\mp x\), or of \(q\), likewise have this form. Since the numbers \(r\) and \(s\) are factors of \(D\) from which, by hypothesis, the factors common to them and \(q\) have been removed, all their factors have the form \(2\lambda n+1\). If we take a particular prime factor of \(r\) to be \(2\lambda m+1\), the equation \(r^{2\lambda}+s^{2\lambda}=2q^{2\lambda}\) gives the congruence
\[s^{2\lambda}\equiv 2\cdot q^{2\lambda}\Mod{2\lambda m+1},\tag*{38.}\]
and hence
\[s^{2\lambda m}\equiv 2^{m}\cdot q^{2\lambda m}\Mod{2\lambda m+1}.\tag*{39.}\]
Since by hypothesis \(2\lambda m+1\) is prime, we must have
\[s^{2\lambda m}\equiv 1\text{ and }q^{2\lambda m}\equiv 1\text{ modulo }2\lambda m+1.\]
Thus
\[2^{m}\equiv 1\Mod{2\lambda m+1}.\tag*{40.}\]
Every prime factor of \(r\) must therefore satisfy this congruence, and clearly the same holds for the prime factors of \(s\).

Liegnitz, Oct. 1835.

\selectlanguage{english}\frenchspacing
\UnitStart{2}{PAPER 2}{2. A problem on cubic residues (1842)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 23 (1842), no.~12, pp.~285--286}
\PaperTitle{A Problem Concerning the Theory of Cubic Residues}
\NFolio{K16}{285}\Center{(By Professor Dr. \Name{Kummer} in Breslau.)}
\noindent If \(p\) is a prime of the form \(3n+1\) and \(g\) is a primitive root of it, the sequence 1, \(g\), \(g^{2}\), \(g^{3}\), \(\ldots\) \(g^{p-2}\) can be arranged in three different sequences: 1, \(g^{3}\), \(g^{6}\), \(\ldots\) \(g^{p-4}\); then \(g\), \(g^{4}\), \(g^{7}\), \(\ldots\) \(g^{p-3}\); and \(g^{2}\), \(g^{5}\), \(g^{8}\), \(\ldots\) \(g^{p-2}\). The residues of the first sequence for the modulus \(p\) are the cubic residues, an arbitrary one of which we denote by \(\alpha\); the residues of the second and third sequences, which we denote by \(\beta\) and \(\gamma\), respectively, are the cubic non-residues. Now if \(\alpha\), \(\beta\), and \(\gamma\) have the meanings just given, then, as \Name{Gauss} has shown, the following three series
\[z_{1}=\sum\limits_{0}^{p-1}{}_{k}\cos\frac{2\alpha k^{3}\pi}{p},\quad z_{2}=\sum\limits_{0}^{p-1}{}_{k}\cos\frac{2\beta k^{3}\pi}{p},\quad z_{3}=\sum\limits_{0}^{p-1}{}_{k}\cos\frac{2\gamma k^{3}\pi}{p}\]
are the three roots of the cubic equation
\[z^{3}=3pz+pt,\]
where \(t\) is completely determined by the equation \(4p=t^{2}+27u^{2}\), to be solved in integers, and by the condition that it be taken positive or negative according as its magnitude has the form \(3h+1\) or \(3h-1\). The three series \(z_{1}\), \(z_{2}\), \(z_{3}\) play a very important part in the theory of cubic residues, but this cubic equation does not yet determine them precisely, for it leaves entirely undecided which of its three roots is equal to each of these series. All the results we get about cubic residues with the help of these series therefore share this uncertainty. I have, to be sure, solved the problem of removing this uncertainty in a certain sense, but the solution is not quite satisfactory, because it presupposes that we know the sum of all the cubic residues less than \(\frac{1}{2}p\), and likewise the sums of the two different kinds of non-residues. From these sums, once calculated, I have indeed determined completely \NFolio{K16}{286}the values of the three series \(z_{1}\), \(z_{2}\), \(z_{3}\) for all primes of the form \(3n+1\) below 400, and I will give the results here so that perhaps someone else may find by induction the general law that has so far eluded me.

First I note that, since \(t\) lies between the limits \(-2\sqrt{p}\) and \(+2\sqrt{p}\), the three roots of the cubic equation must always lie in the following three intervals: one between the limits \(-2\sqrt{p}\) and \(-\sqrt{p}\), another between the limits \(-\sqrt{p}\) and \(+\sqrt{p}\), and the third between the limits \(+\sqrt{p}\) and \(+2\sqrt{p}\). I note further that once one of the three series is completely determined, there is no further difficulty in determining the other two, since they can be expressed rationally in terms of it. I therefore determine here only the series \(z_{1}=\sum\limits_{0}^{p-1}{}_{k}\cos\frac{2\alpha k^{3}\pi}{p}\), in which we may also take \(\alpha=1\). According to my calculations, this series lies

1) between the limits \(-2\sqrt{p}\) and \(-\sqrt{p}\) for the primes
\[97,\quad 139,\quad 151,\quad 199,\quad 211,\quad 331;\]

2) between the limits \(-\sqrt{p}\) and \(+\sqrt{p}\) for the primes
\[13,\quad 19,\quad 37,\quad 61,\quad 109,\quad 157,\quad 193,\quad 241,\quad 283,\quad 367,\quad 373,\quad 379,\quad 397;\]

3) between the limits \(+\sqrt{p}\) and \(+2\sqrt{p}\) for the primes
\[\begin{gathered} 7,\quad 31,\quad 43,\quad 67,\quad 73,\quad 79,\quad 103,\quad 127,\quad 163,\quad 181,\quad 223,\quad 229,\quad 271,\quad 277,\\ 307,\quad 313,\quad 337,\quad 349. \end{gathered}\]
The task now would be to find what distinguishing properties each of these three sequences has that no prime in either of the other two shares. The linear form of the primes does not seem to matter here, but the quadratic form \(4p=t^{2}+27u^{2}\) does seem to matter, and perhaps so does the form \(p=r^{2}+3\cdot s^{2}\). But since I could discover no law from these either, I took refuge in the numbers to which \(\beta^{\frac{p-1}{3}}\) and \(\gamma^{\frac{p-1}{3}}\) are congruent, with just as little success. Nor did it decide anything whether certain numbers, especially 2 and 3, are cubic residues or not. In any case, the law seems to lie rather deep, but to be well worth a closer investigation.

\selectlanguage{english}\frenchspacing
\UnitStart{3}{PAPER 3}{3. On cubic residues (1846)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 32 (1846), no.~31, pp.~341--359}
\PaperTitle{Some Analytic Investigations on Cubic Residues}
\NFolio{K17}{341}\Center{(By \Name{E. E. Kummer}, professor of mathematics in Breslau.)}
\noindent When the celebrated \Name{Gauss} published his Disquisitiones Arithmeticae forty-one years ago, very few mathematicians could grasp his most profound mathematical ideas. But the new theorems he had made known to everyone on dividing the circle geometrically, for example into seventeen parts, aroused universal admiration. Spurred chiefly by these celebrated discoveries, mathematicians devoted a great deal of effort to number theory, and above all to that work of Gauss's. But only a few succeeded in what they set out to do, for the task is made harder by the fact that everything in this book is so closely connected that if one proposition is passed over, what follows can scarcely be understood. Only much later, when mathematics had come to flourish more fully in Germany, did some appear who not only understood \Name{Gauss}'s Disquisitiones thoroughly but themselves carried number theory further with new discoveries. Two eminent men must be mentioned above all the rest, \Name{Jacobi} and \Name{Lejeune Dirichlet}, whose discoveries and methods are closely connected with what we will discuss in this paper. The celebrated \Name{Jacobi} was the first to find the remarkably simple law of reciprocity for cubic residues that sums up the whole theory, and the celebrated \Name{Lejeune Dirichlet} applied the analysis of continuous quantities to number theory with such success that he won everyone's admiration and made his name famous far and wide. The investigations he has published so far deal chiefly with quadratic residues and forms, and therefore seem far removed from the investigations we will undertake into cubic residues. Nevertheless, we acknowledge that in almost everything we have followed in his footsteps. For cubic residues are closely analogous to quadratic residues, especially those of numbers of the form \(4n+1\), and many theorems and methods that apply to the latter can be carried over to the former with the necessary changes. We have also recently heard that a French mathematician, \Name{Lebesgue}, wrote a paper on cubic residues in 1837, but we have not been able to get hold of it. In addition, a few notes of lesser importance on this subject have appeared in \Name{Crelle}'s Journal, by those celebrated men \Name{Clausen} and \Name{Stern}.

\NFolio{K17}{342}\Head{\SecMark{3-s1}{§ 1}§. 1.}
First of all we must recall some elementary notions and propositions about cubic residues on which our investigations rest. Any number \(\alpha\) congruent to some cube modulo \(p\), a prime of the form \(6n+1\), is called a cubic residue of that prime; those that cannot be congruent to a cube are called non-residues. That is, if the congruence \(x^{3}\equiv k\), modulo \(p\), has a root, \(k\) is a residue, but if this congruence has no root, \(k\) is a non-residue of the prime \(p\). Since congruent numbers are always both residues or both non-residues, we need consider here only numbers less than the modulus \(p\). For the various values of \(x\), the power \(x^{\frac{1}{3}(p-1)}\) has only three incongruent residues. One is unity; if we take the second \(=f\), the third \(\equiv f^{2}\), and \(1+f+f^{2}\equiv 0\). We denote the numbers \(x\) for which \(x^{\frac{1}{3}(p-1)}\equiv 1\) by \(\alpha\), those that give \(x^{\frac{1}{3}(p-1)}\equiv f\) by \(\beta\), and those that give \(x^{\frac{1}{3}(p-1)}\equiv f^{2}\) by \(\gamma\), adding indices to these letters where needed. All numbers less than the modulus \(p\) are found to be distributed equally among these three classes, so that there are \(\frac{1}{3}(p-1)\) numbers \(\alpha\), and just as many \(\beta\) and \(\gamma\). If \(g\) is a primitive root for the modulus \(p\), the residues of the powers \(g^{0}\), \(g^{3}\), \(g^{6}\), \(\ldots\) \(g^{p-4}\) are the numbers \(\alpha\), \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\); the residues of the powers \(g^{1}\), \(g^{4}\), \(g^{7}\), \(\ldots\), \(g^{p-3}\) are the numbers \(\beta\), \(\beta_{1}\), \(\beta_{2}\), \(\ldots\); and the residues of the powers \(g^{2}\), \(g^{5}\), \(g^{8}\), \(\ldots\) \(g^{p-2}\) are the numbers \(\gamma\), \(\gamma_{1}\), \(\gamma_{2}\), \(\ldots\). The sequence of numbers \(\alpha\), \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) also contains \(p-\alpha\), \(p-\alpha_{1}\), \(p-\alpha_{2}\), \(\ldots\). So it is enough to know just those numbers \(\alpha\), \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\) that are less than \(\frac{1}{2}p\), as they give us the other half at the same time. The same applies to the numbers \(\beta\), \(\beta_{1}\), \(\beta_{2}\), \(\ldots\), and to the numbers \(\gamma\), \(\gamma_{1}\), \(\gamma_{2}\), \(\ldots\). The terms of the sequence \(\alpha\), \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\), increased by one, are \(\alpha+1\), \(\alpha_{1}+1\), \(\alpha_{2}+1\), \(\ldots\). Except for the last, which is \(p\) and in whose place we put 1, they all occur in one of the sequences \(\alpha\), \(\beta\), and \(\gamma\). Let the number of those in the sequence \(\alpha\) be \(a\), that of those in the sequence \(\beta\) be \(b\), and that of the rest, which occur in the sequence \(\gamma\), be \(c\). The numbers \(a\), \(b\), \(c\) so defined satisfy the two equations
\[a+b+c=\frac{1}{3}(p-1),\text{ and }(6a-3b-3c-2)^{2}+27(c-b)^{2}=4p.\]
Thus, putting \(6a-3b-3c-2=t\) and \(c-b=u\), we have \(4p=t^{2}+27u^{2}\). Since the number \(4p\) can be put in this form in only one way, \(t\) and \(u\) are completely determined apart from the signs \(\pm\). The sign of \(t\) is determined by the fact that \(t=6a-3b-3c-2\) must be a number of the form \(3m+1\). But the sign of \(u\) cannot be determined in this way, because we have not yet distinguished which cubic non-residues are to be denoted by \(\beta\) and which by \(\gamma\); for if we interchange the sequences of numbers \(\beta\) and \(\gamma\), the sign of \(u\) changes as well. From this, however, \NFolio{K17}{343}we get a precise way to distinguish the sequences \(\beta\), \(\beta_{1}\), \(\beta_{2}\), \(\ldots\) and \(\gamma\), \(\gamma_{1}\), \(\gamma_{2}\), \(\ldots\): we decide always to choose them so that \(u=c-b\) is positive. The celebrated \Name{Gauss} found that the three sums of greatest importance in the theory of cubic residues,
\[\sum\cos\frac{2\alpha\pi}{p}=y_{1},\quad \sum\cos\frac{2\beta\pi}{p}=y_{2},\quad \sum\cos\frac{2\gamma\pi}{p}=y_{3},\]
are roots of the cubic equation
\[y^{3}+y^{2}-\frac{1}{3}(p-1)y-\frac{1}{27}(pt+3p-1)=0.\]
In what follows, however, we will use these sums in their place:
\[\sum\cos\frac{2\alpha\varkappa^{3}\pi}{p}=z_{1},\quad \sum\cos\frac{2\beta\varkappa^{3}\pi}{p}=z_{2},\quad \sum\cos\frac{2\gamma\varkappa^{3}\pi}{p}=z_{3},\]
in which the summation signs are to run over the values \(\varkappa=0\), 1, 2, \(\ldots\) \(p-1\). These sums \(z_{1}\), \(z_{2}\), and \(z_{3}\) are roots of the simpler equation
\[\EqKey{en-eq-29-1}z^{3}=3pz+pt\tag*{1.}\]
and are related to the sums \(y_{1}\), \(y_{2}\), \(y_{3}\) by \(z_{1}=1+3y_{1}\), \(z_{2}=1+3y_{2}\), \(z_{3}=1+3y_{3}\). This gives the equations
\[\left\{\begin{aligned} &z_{1}+z_{2}+z_{3}=0,\quad z_{1}z_{2}+z_{2}z_{3}+z_{3}z_{1}=-3p,\quad z_{1}z_{2}z_{3}=pt,\\ &z_{1}^{2}+z_{2}^{2}+z_{3}^{2}=6p,\quad z_{1}^{3}+z_{2}^{3}+z_{3}^{3}=3pt. \end{aligned}\right.\tag*{2.}\]
We also have six equations by which each of the roots \(z_{1}\), \(z_{2}\), \(z_{3}\) is determined rationally in terms of another:
\[\EqKey{en-eq-29-3}\left\{\begin{aligned} &3uz_{2}=-z_{1}^{2}+\frac{1}{2}(t-3u)z_{1}+2p,\quad 3uz_{3}=z_{1}^{2}-\frac{1}{2}(t+3u)z_{1}-2p,\\ &3uz_{3}=-z_{2}^{2}+\frac{1}{2}(t-3u)z_{2}+2p,\quad 3uz_{1}=z_{2}^{2}-\frac{1}{2}(t+3u)z_{2}-2p,\\ &3uz_{1}=-z_{3}^{2}+\frac{1}{2}(t-3u)z_{3}+2p,\quad 3uz_{2}=z_{3}^{2}-\frac{1}{2}(t+3u)z_{3}-2p. \end{aligned}\right.\tag*{3.}\]
Subtracting these equations in pairs gives
\[\left\{\begin{aligned} &3u(z_{2}-z_{3})=-2z_{1}^{2}+tz_{1}+4p,\\ &3u(z_{3}-z_{1})=-2z_{2}^{2}+tz_{2}+4p,\\ &3u(z_{1}-z_{2})=-2z_{3}^{2}+tz_{3}+4p, \end{aligned}\right.\tag*{4.}\]
and multiplying the resulting equations and simplifying gives
\[\EqKey{en-eq-29-5}(z_{1}-z_{2})(z_{2}-z_{3})(z_{3}-z_{1})=27pu.\tag*{5.}\]
Solving the cubic equation \Go{en-eq-29-1}{(1.)} gives the three roots
\[z=-\sqrt{p}\cdot\sin\frac{1}{3}\nu-\sqrt{(3p)}\cos\frac{1}{3}\nu,\quad z=2\sqrt{p}\cdot\sin\frac{1}{3}\nu,\quad z=-\sqrt{p}\cdot\sin\frac{1}{3}\nu+\sqrt{(3p)}\cos\frac{1}{3}\nu,\]
in which \(\nu\) is the shortest arc with sine \(=\frac{-t}{2\sqrt{p}}\), lying between the limits \(-\frac{1}{2}\pi\) and \(+\frac{1}{2}\pi\). It follows that one of these roots lies between \(-2\sqrt{p}\) and \(-\sqrt{p}\), another between \(-\sqrt{p}\) and \(+\sqrt{p}\), and the third between \(+\sqrt{p}\) and \(+2\sqrt{p}\). But which of the specified roots \(z_{1}\), \(z_{2}\), \(z_{3}\) belongs within each of these limits is a most difficult question, which we will discuss more fully below.

\NFolio{K17}{344}\Head{\SecMark{3-s2}{§ 2}§. 2.}
In the theory of quadratic residues, the sums of the two series \(\sum\cos\frac{2a\varkappa^{2}\pi}{p}\) and \(\sum\cos\frac{2b\varkappa^{2}\pi}{p}\), which correspond to the series \(z_{1}\), \(z_{2}\), and \(z_{3}\), can easily be extended to any composite \(p\). We will make the same extension for the sums of the series \(z_{1}\), \(z_{2}\), and \(z_{3}\), and this will show how greatly they differ from the sums for quadratic residues. For the theorems found for those sums with prime moduli can be stated even more elegantly for composite moduli, and the whole matter turns on the residues of the composite number \(p\) modulo 4. Here, by contrast, it is the linear forms of the prime factors, not of the composite number itself, and the number of equal factors that determine the sums. Before we deal with arbitrary composite moduli, we will settle the special case where the modulus is a power of a prime, considering separately the prime factors of the forms \(6r+1\) and \(6r-1\), and also the primes 2 and 3.

If \(p\) is a prime of the form \(6r+1\) and \(n\) is an integer greater than one, the residues of the numbers \(1^{3}\), \(2^{3}\), \(3^{3}\), \(4^{3}\), \(\ldots\) \((p^{n}-1)^{3}\), modulo \(p^{n}\), are all of the form \(\alpha+\mu p\) once the multiples of \(p\) are set aside. Here \(\alpha\) denotes any cubic residue of \(p\), and \(\mu\) any of the numbers 0, 1, 2, 3, \(\ldots\) \((p^{n-1}-1)\). For the congruence \(x^{3}\equiv A\), modulo \(p^{n}\), cannot be satisfied unless \(x^{3}\equiv A\) modulo \(p\), or, what amounts to the same thing, \(A=\alpha+\mu p\). Now the number of cubic residues \(\alpha\) is \(\frac{1}{3}(p-1)\), and there are \(p^{n-1}\) values of \(\mu\) that make the expression \(\alpha+\mu p\) less than the modulus \(p^{n}\). It follows that the total number of cubic residues modulo \(p^{n}\) cannot exceed \(\frac{1}{3}p^{n-1}(p-1)\). It is also known that the congruence \(x^{3}\equiv A\), modulo \(p^{n}\), has no more than three incongruent roots. Since three at a time, but no more, of the numbers \(1^{3}\), \(2^{3}\), \(3^{3}\), \(\ldots\) \((p^{n}-1)^{3}\) can give the same residue, the total number of residues cannot be less than a third of the number of those cubes, which is \(\frac{1}{3}p^{n-1}(p-1)\). It follows that all numbers of the form \(\alpha+\mu p\), and no others, are residues of the numbers \(1^{3}\), \(2^{3}\), \(3^{3}\), \(\ldots\) \((p^{n}-1)^{3}\), modulo \(p^{n}\), and that each of these residues occurs three times. The multiples of \(p\) in the sequence \(0^{3}\), \(1^{3}\), \(2^{3}\), \(3^{3}\), \(\ldots\) \((p^{n}-1)^{3}\) are \(0^{3}\), \(1^{3}\cdot p^{3}\), \(2^{3}\cdot p^{3}\), \(\ldots\) \((p^{n-1}-1)^{3}p^{3}\), and their residues modulo \(p^{n}\) are all zero if \(n\) is no greater than 3. If, however, \(n>3\), we drop the common factor \(p^{3}\) and seek the residues of the numbers 0, \(1^{3}\), \(2^{3}\), \(3^{3}\), \(\ldots\) \((p^{n-1}-1)^{3}\), modulo \(p^{n-3}\). These are plainly the residues of the numbers 0, \(1^{3}\), \(2^{3}\), \(3^{3}\), \(\ldots\) \((p^{n-3}-1)^{3}\), each repeated \(p^{2}\) times. With this established, \NFolio{K17}{345}if \(n>3\) and \(m\) is any number prime to \(p^{n}\), the sum we seek can be written as follows:
\[\sum\cos\frac{2m\varkappa ^{3}\pi}{p^{n}}=p^{2}\sum\cos\frac{2m\lambda^{3}\pi}{p^{n-3}}+3\sum\sum\cos\frac{2m(\alpha+\mu p)\pi}{p^{n}}.\]
The summation signs in this formula mean that the letter \(\varkappa\) is to take the values 0, 1, 2, \(\ldots\) \((p^{n}-1)\), the letter \(\lambda\) the values 0, 1, 2, \(\ldots\) \((p^{n-3}-1)\), the letter \(\mu\) the values 0, 1, 2, 3, \(\ldots\) \((p^{n-1}-1)\), and the letter \(\alpha\) the values of all the cubic residues of \(p\). Summing over the letter \(\mu\), which is very easily done using the familiar trigonometric formulas, gives zero. Thus this part of the equation vanishes altogether, leaving the very simple formula
\[\EqKey{en-eq-32-6}\sum\cos\frac{2m\varkappa^{3}\pi}{p^{n}}=p^{2}\sum\cos\frac{2m\lambda^{3}\pi}{p^{n-3}}.\tag*{6.}\]

Thus for any number \(n\) the sum of this series is reduced to the cases \(n=1\), 2, and 3. For \(n=2\) and \(n=3\) we can easily conclude from what we have just shown that
\[\sum\cos\frac{2m\varkappa^{3}\pi}{p^{2}}=p,\quad \sum\cos\frac{2m\varkappa^{3}\pi}{p^{3}}=p^{2},\]
so applying formula \Go{en-eq-32-6}{(6.)} gives in general
\[\left\{\begin{aligned} &\sum\cos\frac{2m\varkappa^{3}\pi}{p^{n}}=p^{\frac{1}{3}(2n-2)}\sum\cos\frac{2m\varkappa^{3}\pi}{p},\text{ if }n\equiv 1\text{ modulo }3,\\ &\sum\cos\frac{2m\varkappa^{3}\pi}{p^{n}}=p^{\frac{1}{3}(2n-1)},\text{ if }n\equiv 2,\text{ modulo }3,\\ &\sum\cos\frac{2m\varkappa^{3}\pi}{p^{n}}=p^{\frac{2}{3}n},\text{ if }n\equiv 0,\text{ modulo }3. \end{aligned}\right.\tag*{7.}\]

Next, if \(q\) is a prime of the form \(6r-1\), the residues of the cubes \(1^{3}\), \(2^{3}\), \(3^{3}\), \(\ldots\) \((q^{n}-1)^{3}\), omitting the multiples of \(q\), are exactly the numbers less than \(q^{n}\) and prime to \(q\). To prove this, we show that no two of these cubes \(x^{3}\) and \(y^{3}\) can give the same residue. For if \(x^{3}\equiv y^{3}\), we would have \((x-y)(x^{2}+xy+y^{2})\equiv 0\), and since the form \(x^{2}+xy+y^{2}\) cannot have the factor \(q=6r-1\), we would have to have \(x-y\equiv 0\), \(\ldots\), modulo \(q^{n}\). Since \(x\) and \(y\) are assumed to be less than \(q^{n}\), this is impossible. It follows easily that all these residues have the form \(\nu+\mu q\), where \(\nu=1\), 2, 3, \(\ldots\) \(q-1\). As for the residues of the cubes divisible by \(q\), the same holds as we found above for the modulus \(p^{n}\). That is, if \(n\) is not \(>3\), these residues, of which there are \(q^{n-1}\), are all zero. But if \(n>3\), then, after dropping the common factor \(q^{3}\), they are equal to the residues of the numbers \(0^{3}\), \(1^{3}\), \(2^{3}\), \(3^{3}\), \(\ldots\) \((q^{n-3}-1)^{3}\), each taken \(q^{2}\) times. Thus, just as above, we have: \NFolio{K17}{346}\[\sum\cos\frac{2m\varkappa^{3}\pi}{q^{n}}=q^{2}\sum\cos\frac{2m\lambda^{3}\pi}{q^{n-3}}+\sum\sum\cos\frac{2m(\nu+\mu q)\pi}{q^{n}},\]
where \(\varkappa=0\), 1, 2, 3, \(\ldots\) \(q^{n}-1\), \(\lambda=0\), 1, 2, 3, \(\ldots\) \(q^{n-3}-1\), \(\mu=0\), 1, 2, \(\ldots\) \(q^{n-1}-1\), and \(\nu=1\), 2, 3, \(\ldots\) \(q-1\). Once we sum over all values of the letter \(\mu\), this double sum vanishes and we get the simple formula
\[\sum\cos\frac{2m\varkappa^{3}\pi}{q^{n}}=q^{2}\sum\cos\frac{2m\lambda^{3}\pi}{q^{n-3}}.\]
Finally, since
\[\sum\cos\frac{2m\varkappa^{3}\pi}{q}=0,\quad \sum\cos\frac{2m\varkappa^{3}\pi}{q^{2}}=q,\quad \sum\cos\frac{2m\varkappa^{3}\pi}{q^{3}}=q^{2},\]
we have in general:
\[\left\{\begin{aligned} &\sum\cos\frac{2m\varkappa^{3}\pi}{q^{n}}=0,&&\text{ if }n\equiv 1,\text{ modulo }3,\\ &\sum\cos\frac{2m\varkappa^{3}\pi}{q^{n}}=q^{\frac{1}{3}(2n-1)},&&\text{ if }n\equiv 2,\text{ modulo }3,\\ &\sum\cos\frac{2m\varkappa^{3}\pi}{q^{n}}=q^{\frac{2}{3}n},&&\text{ if }n\equiv 0,\text{ modulo }3. \end{aligned}\right.\tag*{8.}\]

The same sums hold also for \(q=2\), and the proof is no different, except that here the form \(x^{2}+xy+y^{2}\) cannot have the factor \(q=2\) because it is the sum of three odd numbers.

Finally, modulo \(3^{n}\), the residues of the cubes not divisible by 3, \(1^{3}\), \(2^{3}\), \(4^{3}\), \(5^{3}\), \(\ldots\) \((3^{n}-1)^{3}\), have the form \(9\mu\pm 1\). For if we take one of these cubes to be \(x^{3}\), then \(x\) has the form \(3r\pm 1\), and the congruence \(x^{3}\equiv A\), modulo \(3^{n}\), gives \(27r^{3}\pm27r^{2}+9r\pm 1\equiv A\). Thus \(A\), divided by 9, gives the residue \(\pm 1\), as we claimed. Further, the congruence \(x^{3}\equiv y^{3}\) has three incongruent roots. So the residues of the numbers \(1^{3}\), \(2^{3}\), \(4^{3}\), \(\ldots\) \((3^{n}-1)^{3}\) are equal in threes, and there are \(2\cdot 3^{n-2}\) distinct residues. Since this is the number of all the numbers of the form \(9\mu\pm 1\) less than the modulus \(3^{n}\), we conclude that all of them occur among those residues. As for the cubes divisible by 3, namely 0, \(1^{3}\cdot 3^{3}\), \(2^{3}\cdot 3^{3}\), \(3^{3}\cdot 3^{3}\), \(\ldots\) \((3^{n-1}-1)^{3}\cdot 3^{3}\), after dropping the common factor \(3^{3}\) their residues are just the residues of the cubes 0, \(1^{3}\), \(2^{3}\), \(3^{3}\), \(\ldots\) \((3^{n-3}-1)^{3}\), each repeated nine times. It follows that
\[\sum\cos\frac{2m\varkappa^{3}\pi}{3^{n}}=9\sum\cos\frac{2m\lambda^{3}\pi}{3^{n-3}}+3\sum\cos\frac{2m(9\mu\pm 1)\pi}{3^{n}},\]
where \(\varkappa=0\), 1, 2, \(\ldots\) \((3^{n}-1)\), \(\lambda=0\), 1, 2, \(\ldots\) \(3^{n-3}-1\), \(\mu=0\), 1, 2, \(\ldots\) \(3^{n-2}-1\), and \(m\) is any number not containing the factor 3. In this case too the third term vanishes when we sum over the values of the letter \(\mu\), leaving
\[\sum\cos\frac{2m\varkappa^{3}\pi}{3^{n}}=9\sum\cos\frac{2m\lambda^{3}\pi}{3^{n-3}}.\]
\NFolio{K17}{347}And since for \(n=1\), \(n=2\), and \(n=3\) we easily find the sums we seek to be
\[\sum\cos\frac{2m\varkappa^{3}\pi}{3}=0,\quad \sum\cos\frac{2m\varkappa^{3}\pi}{9}=3\left(1+2\cos\frac{2m\pi}{9}\right),\quad \sum\cos\frac{2m\varkappa^{3}\pi}{27}=9,\]
we have in general:
\[\left\{\begin{aligned} &\sum\cos\frac{2m\varkappa^{3}\pi}{3^{n}}=0,\text{ if }n\equiv 1,\text{ modulo }3,\\ &\sum\cos\frac{2m\varkappa^{3}\pi}{3^{n}}=3^{\frac{1}{3}(2n-1)}\left(1+2\cos\frac{2m\pi}{9}\right),\text{ if }n\equiv 2,\text{ modulo }3,\\ &\sum\cos\frac{2m\varkappa^{3}\pi}{3^{n}}=3^{\frac{2}{3}n},\text{ if }n\equiv 0,\text{ modulo }3. \end{aligned}\right.\tag*{9.}\]

With these special cases settled, we can easily find the sum of the proposed series for any composite modulus using the theorem expressed in this equation:
\[\sum\cos\frac{2mQ^{2}\varkappa^{3}\pi}{P}\cdot\sum\cos\frac{2mP^{2}\lambda^{3}\pi}{Q}=\sum\cos\frac{2m\mu^{3}\pi}{PQ}.\tag*{10.}\]
The sums are to run over the numbers \(\varkappa=0\), 1, 2, 3, \(\ldots\) \(P-1\); \(\lambda=0\), 1, 2, 3, \(\ldots\) \(Q-1\); and \(\mu=0\), 1, 2, 3, \(\ldots\) \(PQ-1\), and the letters \(P\), \(Q\), \(m\) denote any numbers relatively prime to one another. We first observe that the series \(\sum\cos\frac{2m\varkappa^{3}\pi}{P}\) is the same as \(\sum e^{\frac{2m\varkappa^{3}\pi\sqrt{-1}}{P}}\), whose imaginary part vanishes of itself. Thus in these series we can use imaginary exponentials in place of cosines. So by simple multiplication we have
\[\sum e^{\frac{2mQ^{2}\varkappa^{3}\pi\sqrt{-1}}{P}}\cdot\sum e^{\frac{2mP^{2}\lambda^{3}\pi\sqrt{-1}}{Q}}=\sum\sum e^{\frac{2m(Q^{3}\varkappa^{3}+P^{3}\lambda^{3})\pi\sqrt{-1}}{PQ}}.\]
Introducing the factor \(e^{6m\varkappa\lambda(Q\varkappa+P\lambda)\pi\sqrt{-1}}\), with value \(=1\), puts this double sum in the form
\[\sum\sum e^{\frac{2m(Q\varkappa+P\lambda)^{3}\pi\sqrt{-1}}{PQ}}.\]

The formula \(Q\varkappa+P\lambda\) gives no two values congruent modulo \(PQ\). For if \(Q\varkappa+P\lambda\equiv Q\varkappa^{1}+P\lambda^{1}\) modulo \(PQ\), it would follow that \(Q(\varkappa-\varkappa^{1})+P(\lambda-\lambda^{1})\equiv 0\). And since \(P\) and \(Q\) are relatively prime by hypothesis, this congruence cannot hold unless \(\varkappa-\varkappa^{1}\equiv 0\) modulo \(P\) and \(\lambda-\lambda^{1}\equiv 0\) modulo \(Q\). But since \(\varkappa\) and \(\varkappa^{1}\) are less than \(P\) and unequal, and \(\lambda\) and \(\lambda^{1}\) are less than \(Q\) and unequal, this is absurd. Moreover, the total number of values of the form \(Q\varkappa+P\lambda\) is plainly \(PQ\). It follows that when multiples of the modulus \(PQ\) are dropped, these values agree with the numbers 0, 1, 2, 3, \(\ldots\) \(PQ-1\). The double sum thus becomes a single sum, and when we drop the imaginary parts, which cancel one another, we get the equation given above. Now if \(R=2^{\alpha}\cdot 3^{\beta}\cdot p^{\gamma}\cdot\overset{1}{p}^{\gamma'}\ldots q^{\delta}\cdot\overset{1}{q}^{\delta'}\ldots\) is any \NFolio{K17}{348}composite number, in which \(p\), \(\overset{1}{p}\), \(\ldots\) denote primes of the form \(6m+1\) and \(q\), \(\overset{1}{q}\), \(\ldots\) primes of the form \(6r-1\), this theorem splits the sum \(\sum\cos\frac{2m\varkappa^{3}\pi}{R}\) into a product of as many sums as there are relatively prime factors of \(R\), namely
\[\begin{aligned} &\sum\cos\frac{2m\varkappa^{3}\pi}{R}=\sum\cos\frac{2ma\varkappa^{3}\pi}{2^{\alpha}}\cdot\sum\cos\frac{2mb\varkappa^{3}\pi}{3^{\beta}}\cdot\sum\cos\frac{2mc\varkappa^{3}\pi}{p^{\gamma}}\cdot\sum\cos\frac{2mc^{1}\varkappa^{3}\pi}{\overset{1}{p}^{\gamma'}}\ldots\\ &\ldots\sum\cos\frac{2md\varkappa^{3}\pi}{q^{\delta}}\cdot\sum\cos\frac{2md^{1}\varkappa^{3}\pi}{\overset{1}{q}^{\delta'}}\ldots. \end{aligned}\tag*{11.}\]
For brevity we have written \(\left(\frac{R}{2^{\alpha}}\right)^{2}=a\), \(\left(\frac{R}{3^{\beta}}\right)^{2}=b\), \(\left(\frac{R}{p^{\gamma}}\right)^{2}=c\), etc. in this formula, and we found the individual sums, whose moduli are powers of primes, above. The character of the sum \(\sum\cos\frac{2m\varkappa^{3}\pi}{R}\) therefore depends chiefly on the residues modulo 3 of the exponents \(\alpha\), \(\beta\), \(\gamma\), \(\overset{1}{\gamma}\), \(\ldots\) \(\delta\), \(\overset{1}{\delta}\), \(\ldots\) of the prime factors of \(R\). For if any of the numbers \(\alpha\), \(\beta\), \(\delta\), \(\overset{1}{\delta}\), \(\ldots\) has the form \(3r+1\), we always have \(\sum\cos\frac{2m\varkappa^{3}\pi}{R}=0\). But if none of the exponents \(\alpha\), \(\beta\), \(\gamma\), \(\overset{1}{\gamma}\), \(\ldots\) \(\delta\), \(\overset{1}{\delta}\), \(\ldots\) has the form \(3r+1\), this sum is equal to an integer \(C\) dividing \(R\), to which, if \(\beta=3r+2\), we must also append the factor \(1+2\cos\frac{2m\pi}{9}\). Finally, if any of the numbers \(\gamma\), \(\overset{1}{\gamma}\), \(\ldots\) have the form \(3r+1\), for example the two numbers \(\gamma\) and \(\overset{1}{\gamma}\) themselves, this sum is equal to that integer \(C\) multiplied by the sums \(\sum\cos\frac{2m\varkappa^{3}\pi}{\overset{1}{p}}\cdot\sum\cos\frac{2m\varkappa^{3}\pi}{p}\). Putting \(R=421375500=2^{2}\cdot 3^{3}\cdot 5^{3}\cdot 7^{4}\cdot 13\), we have
\[\sum\cos\frac{2m\varkappa^{3}\pi}{R}=22050\sum\cos\frac{6m\varkappa^{3}\pi}{7}\cdot\sum\cos\frac{4m\varkappa^{3}\pi}{13};\]
putting \(R=1000=2^{3}\cdot 5^{3}\), we have
\[\sum\cos\frac{2m\varkappa^{3}\pi}{1000}=100.\]

\Head{\SecMark{3-s3}{§ 3}§. 3.}
The symbol \(\left(\frac{m}{p}\right)\) is familiar to everyone. The celebrated \Name{Legendre} introduced it for quadratic residues, and it was later adopted by almost all mathematicians because of the exceptional elegance it lends to the formulas in which it is used. It is set \(=+1\) or \(=-1\) according as \(m\) is a quadratic residue or non-residue of the prime \(p\). The same symbol is also of great use for cubic residues, but for them \(\left(\frac{m}{p}\right)\) must \NFolio{K17}{349}be set equal not to a square root of unity but to a cube root of unity. Thus we take \(\left(\frac{m}{p}\right)=1\) if \(m\) is a cubic residue, that is, if \(m\) is one of the numbers \(\alpha\), \(\alpha_{1}\), \(\alpha_{2}\), \(\ldots\); further, \(\left(\frac{m}{p}\right)=\frac{-1+\sqrt{-3}}{2}\) if \(m\) is one of the numbers \(\beta\), \(\beta_{1}\), \(\beta_{2}\), \(\ldots\); and finally, \(\left(\frac{m}{p}\right)=\frac{-1-\sqrt{-3}}{2}\) if \(m\) is among the numbers \(\gamma\), \(\gamma_{1}\), \(\gamma_{2}\), \(\ldots\). This extension of the symbol's meaning is due to the celebrated \Name{Jacobi}, who used it to express the law of reciprocity for cubic residues in its simplest form in a letter on divisions of the circle and their applications to number theory, submitted to the Royal Academy of Letters in Berlin in October 1837. The fundamental equations for this symbol are
\[\left(\frac{m}{p}\right)\cdot\left(\frac{n}{p}\right)=\left(\frac{mn}{p}\right),\quad \left(\frac{p-m}{p}\right)=\left(\frac{m}{p}\right),\quad \left(\frac{m+\varkappa p}{p}\right)=\left(\frac{m}{p}\right).\tag*{12.}\]
When \(m=\varkappa p\) is a multiple of \(p\), we give the symbol \(\left(\frac{m}{p}\right)\) the value zero. We now set ourselves the following problem, on which our further investigations chiefly rest:

\emph{Given the sum of the series}
\[\varphi(v)=A_{1}\cos v+A_{2}\cos 2v+A_{3}\cos 3v+A_{4}\cos 4v+\ldots,\]
\emph{find the sum of this series:}
\[\left(\frac{1}{p}\right)A_{1}+\left(\frac{2}{p}\right)A_{2}+\left(\frac{3}{p}\right)A_{3}+\left(\frac{4}{p}\right)A_{4}+\ldots.\]

To this end, consider the sum \(\sum\left(\frac{m\varkappa}{p}\right)^{2}\cos\frac{2m\varkappa\pi}{p}\) for \(\varkappa=0\), 1, 2, \(\ldots\) \((p-1)\). On separating the cases in which \(m\varkappa\) belongs to the sequence of numbers \(\alpha\) or \(\beta\) or \(\gamma\), it splits into these three sums:
\[\sum\left(\frac{m\varkappa}{p}\right)^{2}\cos\frac{2m\varkappa\pi}{p}=\sum\cos\frac{2\alpha\pi}{p}+\frac{-1-\sqrt{-3}}{2}\sum\cos\frac{2\beta\pi}{p}+\frac{-1+\sqrt{-3}}{2}\sum\cos\frac{2\gamma\pi}{p}.\]
From now on we will always denote the cube root of unity \(\frac{-1+\sqrt{-3}}{2}\) by the letter \(h\), so the other imaginary root \(\frac{-1-\sqrt{-3}}{2}\) is to be denoted by \(h^{2}\). Above we denoted the individual sums in this formula by the letters \(y_{1}\), \(y_{2}\), \(y_{3}\) and replaced them by the new sums \(z_{1}=1+3y_{1}\), \(z_{2}=1+3y_{2}\), \(z_{3}=1+3y_{3}\). With this notation the formula takes the simpler form
\[3\sum\left(\frac{m\varkappa}{p}\right)^{2}\cos\frac{2m\varkappa\pi}{p}=z_{1}+h^{2}z_{2}+hz_{3}.\tag*{13.}\]
\NFolio{K17}{350}Since \(\left(\frac{m\varkappa}{p}\right)^{2}=\left(\frac{m}{p}\right)^{2}\cdot\left(\frac{\varkappa}{p}\right)^{2}\) and \(\left(\frac{m}{p}\right)^{3}=1\), multiplying by \(\left(\frac{m}{p}\right)\) gives
\[\EqKey{en-eq-42-14}3\sum\left(\frac{\varkappa}{p}\right)^{2}\cos\frac{2m\varkappa\pi}{p}=\left(\frac{m}{p}\right)(z_{1}+h^{2}z_{2}+hz_{3});\quad \varkappa=0,1,2,\ldots(p-1).\tag*{14.}\]
The terms of this sum are equal in pairs at equal distances from the beginning and the end. Combining each pair into a single term gives
\[\EqKey{en-eq-42-15}6\sum\left(\frac{\varkappa}{p}\right)^{2}\cos\frac{2m\varkappa\pi}{p}=\left(\frac{m}{p}\right)(z_{1}+h^{2}z_{2}+hz_{3});\quad \varkappa=0,1,2,\ldots\frac{1}{2}(p-1).\tag*{15.}\]

Now if, in the equation
\[\varphi(v)=A_{1}\cos v+A_{2}\cos 2v+A_{3}\cos 3v+A_{4}\cos 4v+\ldots,\]
which must hold between the limits \(v=0\) and \(v=2\pi\), we put \(v=\frac{2\varkappa\pi}{p}\), multiply by \(3\cdot\left(\frac{\varkappa}{p}\right)^{2}\), and sum for \(\varkappa=1\), 2, 3, \(\ldots\) \(p-1\), then formula \Go{en-eq-42-14}{(14.)} gives
\[3\sum\left(\frac{\varkappa}{p}\right)^{2}\varphi\left(\frac{2\varkappa\pi}{p}\right)=(z_{1}+h^{2}z_{2}+hz_{3})\left(\left(\frac{1}{p}\right)A_{1}+\left(\frac{2}{p}\right)A_{2}+\left(\frac{3}{p}\right)A_{3}+\ldots\right)\tag*{16.}\]
for \(\varkappa=1\), 2, 3, 4, \(\ldots\) \((p-1)\). Similarly, if the equation
\[\varphi(v)=A_{1}\cos v+A_{2}\cos 2v+A_{3}\cos 3v+\ldots\]
holds between the limits \(v=0\) and \(v=\pi\), we deduce from formula \Go{en-eq-42-15}{(15.)} that
\[\EqKey{en-eq-43-17}6\sum\left(\frac{\varkappa}{p}\right)^{2}\varphi\left(\frac{2\varkappa\pi}{p}\right)=(z_{1}+h^{2}z_{2}+hz_{3})\left(\left(\frac{1}{p}\right)A_{1}+\left(\frac{2}{p}\right)A_{2}+\left(\frac{3}{p}\right)A_{3}+\ldots\right)\tag*{17.}\]
for \(\varkappa=1\), 2, 3, \(\ldots\) \(\frac{1}{2}(p-1)\). These formulas (16. and 17.) give the solution of the proposed problem.

\Head{\SecMark{3-s4}{§ 4}§. 4.}
To illustrate the use of the general formulas with a few examples, let us first put
\[\varphi(v)=\cos v+\frac{\cos 3v}{3^{2}}+\frac{\cos 5v}{5^{2}}+\ldots.\]
The sum of this series between the limits \(v=0\) and \(v=\pi\) is \(\varphi(v)=-\frac{1}{4}\pi v+\frac{1}{8}\pi^{2}\). Substituting in formula \Go{en-eq-43-17}{(17.)} gives
\[6\sum\left(\frac{\varkappa}{p}\right)^{2}\left(\frac{\pi^{2}}{8}-\frac{\pi^{2}\varkappa}{2p}\right)=(z_{1}+h^{2}z_{2}+hz_{3})\left(\left(\frac{1}{p}\right)+\left(\frac{3}{p}\right)\frac{1}{3^{2}}+\left(\frac{5}{p}\right)\frac{1}{5^{2}}+\ldots\right)\]
for \(\varkappa=0\), 1, 2, 3, \(\ldots\) \(\frac{1}{2}(p-1)\). Separating the cases in which \(\left(\frac{\varkappa}{p}\right)=1\), \(\left(\frac{\varkappa}{p}\right)=h\), and \(\left(\frac{\varkappa}{p}\right)=h^{2}\) gives
\[\EqKey{en-eq-45-18}-\frac{3\pi^{2}}{p}\left(\sum\alpha+h^{2}\sum\beta+h\sum\gamma\right)=(z_{1}+h^{2}z_{2}+hz_{3})\left(\left(\frac{1}{p}\right)+\left(\frac{3}{p}\right)\frac{1}{3^{2}}+\left(\frac{5}{p}\right)\frac{1}{5^{2}}+\ldots\right),\tag*{18.}\]
\NFolio{K17}{351}where the summation signs are to run over all values of the numbers \(\alpha\), \(\beta\), \(\gamma\) less than \(\frac{1}{2}p\). In the same way this infinite series, too, splits into three separate series. For if we put
\[\sum\frac{1}{\alpha^{2}}=A,\quad \sum\frac{1}{\beta^{2}}=B,\quad \sum\frac{1}{\gamma^{2}}=C,\]
where the summation signs are to run over all odd values of the numbers \(\alpha\), \(\beta\), \(\gamma\) without limit, we get
\[\left(\frac{1}{p}\right)+\left(\frac{3}{p}\right)\frac{1}{3^{2}}+\left(\frac{5}{p}\right)\frac{1}{5^{2}}+\ldots=A+hB+h^{2}C\]
and hence
\[\EqKey{en-eq-45-19}\frac{-3\pi^{2}}{p}\left(\sum\alpha+h^{2}\sum\beta+h\sum\gamma\right)=(z_{1}+h^{2}z_{2}+hz_{3})(A+hB+h^{2}C).\tag*{19.}\]

The formulas that follow become much simpler if, in place of the sums \(\sum\alpha\), \(\sum\beta\), \(\sum\gamma\) themselves, we use the differences between their arithmetic mean and the sums, which we will denote by the letters \(m_{1}\), \(m_{2}\), and \(m_{3}\). We therefore put
\Wide{\small}{3pt}{\[\frac{1}{3}\left(\sum\beta+\sum\gamma-2\sum\alpha\right)=m_{1},\quad \frac{1}{3}\left(\sum\alpha+\sum\gamma-2\sum\beta\right)=m_{2},\quad \frac{1}{3}\left(\sum\alpha+\sum\beta-2\sum\gamma\right)=m_{3},\]}
or, since \(\sum\alpha+\sum\beta+\sum\gamma=1+2+3+\ldots+\frac{1}{2}(p-1)=\frac{1}{8}(p^{2}-1)\),
\[\frac{1}{24}(p^{2}-1)-\sum\alpha=m_{1},\quad \frac{1}{24}(p^{2}-1)-\sum\beta=m_{2},\quad \frac{1}{24}(p^{2}-1)-\sum\gamma=m_{3}.\]
The numbers \(m_{1}\), \(m_{2}\), \(m_{3}\), which are clearly integers, are such that their sum is zero, or \(m_{1}+m_{2}+m_{3}=0\), and putting them in place of the sums \(\sum\alpha\), \(\sum\beta\), \(\sum\gamma\) gives formula \Go{en-eq-45-19}{(19.)} this form:
\[\EqKey{en-eq-46-20}\frac{3\pi^{2}}{p}(m_{1}+h^{2}m_{2}+hm_{3})=(z_{1}+h^{2}z_{2}+hz_{3})(A+hB+h^{2}C).\tag*{20.}\]
Since \(h\) is imaginary, this equation contains two real equations. If we add the equations \(m_{1}+m_{2}+m_{3}=0\), \(A+B+C=\frac{\pi^{2}(p^{2}-1)}{8p^{2}}\), and \(z_{1}+z_{2}+z_{3}=0\), these real equations can be written in three ways, according as we take \(m_{1}\), \(m_{2}\), \(m_{3}\), or \(A\), \(B\), \(C\), or \(z_{1}\), \(z_{2}\), \(z_{3}\) as the unknowns. This gives the elegant equations
\[\EqKey{en-eq-46-21}\left\{\begin{aligned} &\frac{3\pi^{2}}{p}m_{1}=Az_{1}+Bz_{2}+Cz_{3},\\ &\frac{3\pi^{2}}{p}m_{2}=Az_{2}+Bz_{3}+Cz_{1},\\ &\frac{3\pi^{2}}{p}m_{3}=Az_{3}+Bz_{1}+Cz_{2}, \end{aligned}\right.\tag*{21.}\]
\NFolio{K17}{352}\[\left\{\begin{aligned} &A=\frac{\pi^{2}(p^{2}-1)}{24p^{2}}+\frac{\pi^{2}}{3p^{2}}(m_{1}z_{1}+m_{2}z_{2}+m_{3}z_{3}),\\ &B=\frac{\pi^{2}(p^{2}-1)}{24p^{2}}+\frac{\pi^{2}}{3p^{2}}(m_{1}z_{2}+m_{2}z_{3}+m_{3}z_{1}),\\ &C=\frac{\pi^{2}(p^{2}-1)}{24p^{2}}+\frac{\pi^{2}}{3p^{2}}(m_{1}z_{3}+m_{2}z_{1}+m_{3}z_{2}), \end{aligned}\right.\tag*{22.}\]
and
\[\EqKey{en-eq-46-23}\left\{\begin{aligned} &z_{1}=\frac{2p^{2}(Am_{1}+Bm_{3}+Cm_{2})}{\pi^{2}(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})}=\frac{-2p^{2}((A-B)m_{3}+(A-C)m_{2})}{\pi^{2}(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})},\\ &z_{2}=\frac{2p^{2}(Am_{2}+Bm_{1}+Cm_{3})}{\pi^{2}(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})}=\frac{-2p^{2}((A-B)m_{1}+(A-C)m_{3})}{\pi^{2}(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})},\\ &z_{3}=\frac{2p^{2}(Am_{3}+Bm_{2}+Cm_{1})}{\pi^{2}(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})}=\frac{-2p^{2}((A-B)m_{2}+(A-C)m_{1})}{\pi^{2}(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})}. \end{aligned}\right.\tag*{23.}\]
We add to these the differences between pairs of the quantities \(z_{1}\), \(z_{2}\), and \(z_{3}\), which will serve our purpose:
\[\EqKey{en-eq-46-24}\left\{\begin{aligned} &z_{1}-z_{2}=\frac{2p^{2}((A-2B+C)m_{1}-(A-2C+B)m_{2})}{\pi^{2}(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})},\\ &z_{2}-z_{3}=\frac{2p^{2}((A-2B+C)m_{2}-(A-2C+B)m_{3})}{\pi^{2}(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})},\\ &z_{3}-z_{1}=\frac{2p^{2}((A-2B+C)m_{3}-(A-2C+B)m_{1})}{\pi^{2}(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})}. \end{aligned}\right.\tag*{24.}\]

Now if we knew not only the numbers \(m_{1}\), \(m_{2}\), \(m_{3}\) but also the infinite series \(A\), \(B\), \(C\), we could determine the values of the quantities \(z_{1}\), \(z_{2}\), \(z_{3}\) exactly from equations \Go{en-eq-46-23}{(23.)}. For the present question, however, it is enough to know that \(A-B\), \(A-C\), \(A-2B+C\), and \(A-2C+B\) are all positive. This follows because \(A=1+\frac{1}{\alpha_{1}^{2}}+\frac{1}{\alpha_{2}^{2}}+\ldots\), so \(A>1\), while \(A+B+C<\frac{1}{8}\pi^{2}<\frac{5}{4}\); thus \(B+C<\frac{1}{4}\), and also \(B<\frac{1}{4}\) and \(C<\frac{1}{4}\). Of the numbers \(m_{1}\), \(m_{2}\), \(m_{3}\), whose sum is zero, one is largest in absolute value, and the other two are smaller and have the same sign, opposite to that of the largest. Suppose first that \(m_{1}\) is the largest and is positive, so that \(m_{2}\) and \(m_{3}\) are smaller and negative. Then by equations \Go{en-eq-46-23}{(23.)} and \Go{en-eq-46-24}{(24.)}, \(z_{1}\) is positive, \(z_{1}-z_{2}\) is positive, and \(z_{1}-z_{3}\) is positive. Thus \(z_{1}\) is the largest positive root of the cubic equation, lying between the limits \(+2\sqrt{p}\) and \(+\sqrt{p}\). Similarly, if \(m_{1}\) is largest in absolute value but negative, \(m_{2}\) and \(m_{3}\) will be positive, and by equations \Go{en-eq-46-23}{(23.)} and \Go{en-eq-46-24}{(24.)} \(z_{1}\), \(z_{1}-z_{2}\), and \(z_{1}-z_{3}\) will all be negative. It follows that \(z_{1}\) is the smallest root of the cubic equation, lying between the limits \(-\sqrt{p}\) and \(-2\sqrt{p}\). If \(m_{2}\) is largest in absolute value, we likewise have \(z_{2}\) between the limits \(+2\sqrt{p}\) and \(+\sqrt{p}\) if \(m_{2}\) is positive, but if \(m_{2}\) is negative, \(z_{2}\) lies between \NFolio{K17}{353}\(-\sqrt{p}\) and \(-2\sqrt{p}\). Finally, if \(m_{3}\) is largest in absolute value, \(z_{3}\) lies between \(+2\sqrt{p}\) and \(\sqrt{p}\) if \(m_{3}\) is positive, and between \(-\sqrt{p}\) and \(-2\sqrt{p}\) if \(m_{3}\) is negative. Thus one of the roots \(z_{1}\), \(z_{2}\), \(z_{3}\) is always completely determined by the numbers \(m_{1}\), \(m_{2}\), \(m_{3}\), and since the other roots are expressed rationally in terms of one root, they are all now determined. But note that to assign the other two roots to their intervals we do not need equations \Go{en-eq-29-3}{(3.)}; equation \Go{en-eq-29-5}{(5.)} settles this question quite easily. For in all there are six ways in which the three roots \(z_{1}\), \(z_{2}\), \(z_{3}\) can be assigned to the three intervals from \(-2\sqrt{p}\) to \(-\sqrt{p}\), from \(-\sqrt{p}\) to \(+\sqrt{p}\), and from \(+\sqrt{p}\) to \(+2\sqrt{p}\). But since by equation \Go{en-eq-29-5}{(5.)} \((z_{1}-z_{2})(z_{2}-z_{3})(z_{3}-z_{1})=27pu\), and \(u\) is positive, the intervals corresponding to the individual roots must be chosen so that \((z_{1}-z_{2})(z_{2}-z_{3})(z_{3}-z_{1})\) is positive. Thus three cases must be ruled out, and only the following three can occur:
\[\begin{aligned} &z_{1}\text{ between }-2\sqrt{p}\text{ and }-\sqrt{p},&&z_{2}\text{ between }-\sqrt{p}\text{ and }+\sqrt{p},&&z_{3}\text{ between }+\sqrt{p}\text{ and }+2\sqrt{p},\\ &z_{1}\text{ between }-\sqrt{p}\text{ and }+\sqrt{p},&&z_{2}\text{ between }+\sqrt{p}\text{ and }+2\sqrt{p},&&z_{3}\text{ between }-2\sqrt{p}\text{ and }-\sqrt{p},\\ &z_{1}\text{ between }+\sqrt{p}\text{ and }+2\sqrt{p},&&z_{2}\text{ between }-2\sqrt{p}\text{ and }-\sqrt{p},&&z_{3}\text{ between }-\sqrt{p}\text{ and }+\sqrt{p}. \end{aligned}\]

In this way the individual roots of the equation are exactly determined. But this solution of the problem is not one that can satisfy experts on every point. What one wants is to be able to tell from the nature of the prime \(p\) itself which intervals the roots \(z_{1}\), \(z_{2}\), \(z_{3}\) belong to, not from the nature of the numbers \(m_{1}\), \(m_{2}\), \(m_{3}\), which take some work to compute for a given number \(p\). We computed the numbers \(m_{1}\), \(m_{2}\), \(m_{3}\) for all primes of the form \(6n+1\) up to 499 using the tables of the Canon arithmeticus published by the celebrated \Name{Jacobi}. From them, by the method just given, we found the following. I°, \(z_{1}\) lies between the limits \(-2\sqrt{p}\) and \(-\sqrt{p}\) for the primes \(p=97\), 139, 151, 199, 211, 331, 433. II°, \(z_{1}\) lies between the limits \(-\sqrt{p}\) and \(+\sqrt{p}\) for the primes \(p=13\), 19, 37, 61, 109, 157, 193, 241, 283, 367, 373, 379, 397, 487. III°, \(z_{1}\) lies between the limits \(+\sqrt{p}\) and \(+2\sqrt{p}\) for the primes \(p=7\), 31, 43, 67, 73, 79, 103, 127, 163, 181, 223, 229, 271, 277, 307, 313, 337, 349, 409, 421, 439, 457, 463, 499. In this way all primes of the form \(6n+1\) are divided into three classes, and of the 45 primes below 500, 7 belong to the first class, 14 to the second, and 24 to the third. The ratio of these numbers is approximately \(1:2:3\), and it is not unlikely that the same ratio will continue to hold for a larger number of primes as well. Since the history of number theory teaches us by many examples that arithmetical truths have been found by induction and only then proved, we have tried in many ways to use such an induction to distinguish these three classes of primes. But so far we have looked in vain for a \NFolio{K17}{354}criterion by which the numbers of any one class can be distinguished from the remaining primes of the form \(6n+1\).

\Head{\SecMark{3-s5}{§ 5}§. 5.}
From equations (20--23) given above we will also deduce some properties of the numbers \(m_{1}\), \(m_{2}\), \(m_{3}\) and of the infinite series \(A\), \(B\), \(C\). Squaring and adding the three equations \Go{en-eq-46-21}{(21.)} and using the equations \(z_{1}^{2}+z_{2}^{2}+z_{3}^{2}=6p\) and \(z_{1}z_{2}+z_{2}z_{3}+z_{3}z_{1}=-3p\) gives
\[\frac{3\pi^{4}}{2p^{3}}(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})=A^{2}+B^{2}+C^{2}-AB-BC-CA.\tag*{25.}\]
The quantity \(A^{2}+B^{2}+C^{2}-AB-BC-CA\), which we will denote for short by the letter \(\delta\), is confined within narrow limits. The easiest way to find them is to express this quantity \(\delta\) as an infinite product. For this purpose we denote by the letter \(r\) all odd primes that are cubic residues of \(p\), and by the letter \(n\) all odd primes that are cubic non-residues of the same number \(p\). From the principles that the great \Name{Euler} already set out in his Introductio in analysin infinitorum, we conclude that
\[\begin{aligned} &\prod\frac{1}{1-\frac{1}{r^{2}}}\prod\frac{1}{1-\left(\frac{n}{p}\right)\frac{1}{n^{2}}}=1+\left(\frac{3}{p}\right)\frac{1}{3^{2}}+\left(\frac{5}{p}\right)\frac{1}{5^{2}}+\left(\frac{7}{p}\right)\frac{1}{7^{2}}+\ldots,\\ &\prod\frac{1}{1-\frac{1}{r^{2}}}\prod\frac{1}{1-\left(\frac{n}{p}\right)^{2}\frac{1}{n^{2}}}=1+\left(\frac{3}{p}\right)^{2}\frac{1}{3^{2}}+\left(\frac{5}{p}\right)^{2}\frac{1}{5^{2}}+\left(\frac{7}{p}\right)^{2}\frac{1}{7^{2}}+\ldots \end{aligned}.\]
One of these series is \(A+hB+h^{2}C\) and the other is \(A+h^{2}B+hC\), and their product is \(\delta\). So multiplying the two formulas gives
\[\prod\frac{1}{1-\frac{2}{r^{2}}+\frac{1}{r^{4}}}\prod\frac{1}{1+\frac{1}{n^{2}}+\frac{1}{n^{4}}}=\delta.\]
We also have
\[\begin{aligned} &\prod\frac{1}{1-\frac{1}{r^{2}}}\prod\frac{1}{1-\frac{1}{n^{2}}}=1+\frac{1}{3^{2}}+\frac{1}{5^{2}}+\frac{1}{7^{2}}+\ldots=\frac{\pi^{2}}{8}\left(1-\frac{1}{p^{2}}\right),\\ &\prod\frac{1}{1-\frac{1}{r^{6}}}\prod\frac{1}{1-\frac{1}{n^{6}}}=1+\frac{1}{3^{6}}+\frac{1}{5^{6}}+\frac{1}{7^{6}}+\ldots=\frac{\pi^{6}}{960}\left(1-\frac{1}{p^{6}}\right), \end{aligned}\]
and dividing one of these equations by the other gives
\[\prod\frac{1}{1+\frac{1}{r^{2}}+\frac{1}{r^{4}}}\prod\frac{1}{1+\frac{1}{n^{2}}+\frac{1}{n^{4}}}=\frac{\pi^{4}}{120}\left(1+\frac{1}{p^{2}}+\frac{1}{p^{4}}\right).\]
\NFolio{K17}{355}This equation lets us eliminate non-residues from the expression for the quantity \(\delta\), giving
\[\delta=\frac{\pi^{4}}{120}\left(1+\frac{1}{p^{2}}+\frac{1}{p^{4}}\right)\prod\left(\frac{1+\frac{1}{r^{2}}+\frac{1}{r^{4}}}{1-\frac{2}{r^{2}}+\frac{1}{r^{4}}}\right).\tag*{26.}\]
Similarly, \(\delta\) can be expressed in terms of the non-residues \(n\):
\[\delta=\frac{\pi^{4}}{64}\left(1-\frac{1}{p^{2}}\right)^{2}\prod\left(\frac{1-\frac{2}{n^{2}}+\frac{1}{n^{4}}}{1+\frac{1}{n^{2}}+\frac{1}{n^{4}}}\right).\tag*{27.}\]
One of these infinite products is greater than unity, the other less than unity. Hence \(\delta>\frac{\pi^{4}}{120}\left(1+\frac{1}{p^{2}}+\frac{1}{p^{4}}\right)>\frac{\pi^{4}}{120}\), and \(\delta<\frac{\pi^{4}}{64}\left(1-\frac{1}{p^{2}}\right)^{2}<\frac{\pi^{4}}{64}\). Thus the limits within which \(\delta\) lies are \(\frac{\pi^{4}}{120}\) and \(\frac{\pi^{4}}{64}\), and the bounds on the sum of squares \(m_{1}^{2}+m_{2}^{2}+m_{3}^{2}\) are
\[\EqKey{en-eq-50-28}m_{1}^{2}+m_{2}^{2}+m_{3}^{2}>\frac{p^{3}}{180},\quad m_{1}^{2}+m_{2}^{2}+m_{3}^{2}<\frac{p^{3}}{96}.\tag*{28.}\]

From this we easily deduce the limits that the largest of the numbers \(m_{1}\), \(m_{2}\), \(m_{3}\), which we take to be \(m_{1}\), cannot exceed. For \(m_{1}+m_{2}+m_{3}=0\), so \(m_{1}^{2}+m_{2}^{2}+m_{3}^{2}=2(m_{1}^{2}+m_{1}m_{2}+m_{2}^{2})\). Further, \(m_{2}\) has the opposite sign to \(m_{1}\), so \(m_{1}m_{2}\) is negative; moreover, \(m_{1}m_{2}+m_{2}^{2}=-m_{2}m_{3}\) is negative, from which it follows that \(m_{1}^{2}+m_{2}^{2}+m_{3}^{2}<2m_{1}^{2}\). But the expression \(m_{1}^{2}+m_{1}m_{2}+m_{2}^{2}\) attains its minimum at \(m_{2}=-\frac{1}{2}m_{1}\), so we have \(m_{1}^{2}+m_{2}^{2}+m_{3}^{2}>\frac{3}{2}m_{1}^{2}\). Comparing these bounds with formulas \Go{en-eq-50-28}{(28.)}, we have
\[\begin{aligned} &2m_{1}^{2}>\frac{p^{3}}{180}\text{ and }\frac{3}{2}m_{1}^{2}<\frac{p^{3}}{96},\\ &\pm m_{1}>\frac{p\sqrt{p}}{6\sqrt{10}}\text{ and }\pm m_{1}<\frac{p\sqrt{p}}{12}. \end{aligned}\]

\Head{\SecMark{3-s6}{§ 6}§. 6.}
The series \(A\), \(B\), \(C\) have this special property: they are the roots of a cubic equation whose coefficients are all integers if we multiply the roots \(A\), \(B\), and \(C\) by \(\frac{p^{2}}{\pi^{2}}\). The equation takes its simplest form, however, if we take as roots the quantities
\[\frac{p^{2}}{\pi^{2}}A-\frac{p^{2}-1}{24}=\xi_{1},\quad \frac{p^{2}}{\pi^{2}}B-\frac{p^{2}-1}{24}=\xi_{2},\quad \frac{p^{2}}{\pi^{2}}C-\frac{p^{2}-1}{24}=\xi_{3},\]
whose sum is zero. We will deduce the equation \NFolio{K17}{356}we seek from formula \Go{en-eq-46-20}{(20.)} with the help of the following lemma, which is easy to prove:

If \(a\), \(b\), \(c\) denote any quantities whose sum is zero, and \(h\) is an imaginary root of the equation \(h^{3}=1\), then
\[\begin{aligned} &(a+h^{2}b+hc)^{3}=\frac{1}{2}\cdot 27abc+\frac{1}{2}\cdot 3\sqrt{-3}(a-b)(b-c)(c-a),\\ &(a+h^{2}b+hc)(a+hb+h^{2}c)=-3(ab+bc+ca). \end{aligned}\]

If we introduce the new quantities \(\xi_{1}\), \(\xi_{2}\), and \(\xi_{3}\) in place of \(A\), \(B\), and \(C\), formula \Go{en-eq-46-20}{(20.)} takes the form
\[3p(m_{1}+h^{2}m_{2}+hm_{3})=(z_{1}+h^{2}z_{2}+hz_{3})(\xi_{1}+h\xi_{2}+h^{2}\xi_{3}),\]
and multiplying both sides by \((z_{1}+hz_{2}+h^{2}z_{3})\) gives
\[\EqKey{en-eq-55-29}(z_{1}+hz_{2}+h^{2}z_{3})(m_{1}+h^{2}m_{2}+hm_{3})=3(\xi_{1}+h\xi_{2}+h^{2}\xi_{3}).\tag*{29.}\]
Replacing \(h\) by \(h^{2}\), so that \(h^{2}\) becomes \(h^{4}=h\), and multiplying the resulting equation by the preceding one gives
\[p(m_{1}m_{2}+m_{2}m_{3}+m_{3}m_{1})=\xi_{1}\xi_{2}+\xi_{2}\xi_{3}+\xi_{3}\xi_{1}.\tag*{30.}\]
Further, by the lemma given above, we have
\[\begin{aligned} &(m_{1}+h^{2}m_{2}+hm_{3})^{3}=\frac{1}{2}\cdot 27m_{1}m_{2}m_{3}+\frac{1}{2}\cdot 3\sqrt{-3}(m_{1}-m_{2})(m_{2}-m_{3})(m_{3}-m_{1}),\\ &(\xi_{1}+h\xi_{2}+h^{2}\xi_{3})^{3}=\frac{1}{2}\cdot 27\xi_{1}\xi_{2}\xi_{3}-\frac{1}{2}\cdot 3\sqrt{-3}(\xi_{1}-\xi_{2})(\xi_{2}-\xi_{3})(\xi_{3}-\xi_{1}),\\ &(z_{1}+hz_{2}+h^{2}z_{3})^{3}=\frac{1}{2}\cdot 27p(t-3u\sqrt{-3}). \end{aligned}\]
Cubing both sides of equation \Go{en-eq-55-29}{(29.)} therefore gives
\[\begin{aligned} &\frac{1}{2}p(t-3u\sqrt{-3})\left(\frac{1}{2}\cdot 27m_{1}m_{2}m_{3}+\frac{1}{2}\cdot 3\sqrt{-3}(m_{1}-m_{2})(m_{2}-m_{3})(m_{3}-m_{1})\right)\\ &=\frac{1}{2}\cdot 27\xi_{1}\xi_{2}\xi_{3}-\frac{1}{2}\cdot 3\sqrt{-3}(\xi_{1}-\xi_{2})(\xi_{2}-\xi_{3})(\xi_{3}-\xi_{1}), \end{aligned}\]
and separating its real and imaginary parts splits this equation into the following two:
\[\begin{aligned} \xi_{1}\xi_{2}\xi_{3}&=\frac{1}{2}p\left(tm_{1}m_{2}m_{3}+u(m_{1}-m_{2})(m_{2}-m_{3})(m_{3}-m_{1})\right),\\ (\xi_{1}-\xi_{2})(\xi_{2}-\xi_{3})(\xi_{3}-\xi_{1})&=\frac{1}{2}p\left(27um_{1}m_{2}m_{3}-t(m_{1}-m_{2})(m_{2}-m_{3})(m_{3}-m_{1})\right). \end{aligned}\]
Once the quantities \(\xi_{1}+\xi_{2}+\xi_{3}\), \(\xi_{1}\xi_{2}+\xi_{2}\xi_{3}+\xi_{3}\xi_{1}\), \(\xi_{1}\xi_{2}\xi_{3}\) have been found, we can at once form the cubic equation
\[\begin{gathered} x^{3}+p(m_{1}m_{2}+m_{2}m_{3}+m_{3}m_{1})x-\frac{1}{2}p\left(tm_{1}m_{2}m_{3}+u(m_{1}-m_{2})(m_{2}-m_{3})(m_{3}-m_{1})\right)\\ =0, \end{gathered}\tag*{31.}\]
whose roots are \(x=\frac{p^{2}}{\pi^{2}}A-\frac{p^{2}-1}{24}\), \(x=\frac{p^{2}}{\pi^{2}}B-\frac{p^{2}-1}{24}\), \(x=\frac{p^{2}}{\pi^{2}}C-\frac{p^{2}-1}{24}\).

The general formula \Go{en-eq-43-17}{(17.)} gives noteworthy expressions for the sums of the infinite series \(A\), \(B\), and \(C\) if we put
\[\varphi(v)=\cos 8v+2\cos 16v+3\cos 24v+\ldots+\frac{1}{2}(p-1)\cdot\cos 4(p-1)v.\]
The sum of this series is
\[\varphi(v)=\frac{p+1}{4}\cdot\frac{\sin 4pv}{\sin 4v}-\frac{1}{2}\left(\frac{\sin 2(p+1)v}{\sin 4v}\right)^{2},\]
\NFolio{K17}{357}which, on setting \(v=\frac{2\varkappa\pi}{p}\), gives
\[\varphi\left(\frac{2\varkappa\pi}{p}\right)=-\frac{1}{8}\sec^{2}\frac{4\varkappa\pi}{p}.\]
Substituting in formula \Go{en-eq-43-17}{(17.)}, we have
\[\begin{gathered} -\frac{3}{4}\sum\left(\frac{\varkappa}{p}\right)^{2}\sec^{2}\frac{4\varkappa\pi}{p}\\ =(z_{1}+h^{2}z_{2}+hz_{3})\left(\left(\frac{1}{p}\right)+\left(\frac{2}{p}\right)\cdot 2+\left(\frac{3}{p}\right)\cdot 3+\ldots+\left(\frac{\frac{1}{2}(p-1)}{p}\right)\frac{1}{2}(p-1)\right). \end{gathered}\]
Separating the cases in which \(\left(\frac{\varkappa}{p}\right)=1\), \(\left(\frac{\varkappa}{p}\right)=h\), and \(\left(\frac{\varkappa}{p}\right)=h^{2}\), we can write this formula as follows:
\[\begin{gathered} -\frac{3}{4}\left(\sum\sec^{2}\frac{4\alpha\pi}{p}+h^{2}\sum\sec^{2}\frac{4\beta\pi}{p}+h\sum\sec^{2}\frac{4\gamma\pi}{p}\right)\\ =(z_{1}+h^{2}z_{2}+hz_{3})\left(\sum\alpha+h\sum\beta+h^{2}\sum\gamma\right). \end{gathered}\]
Substituting the value of the expression \(\sum\alpha+h\sum\beta+h^{2}\sum\gamma\) given by equation \Go{en-eq-45-19}{(19.)}, with \(h\) replaced by \(h^{2}\), changes this formula to
\[\sum\sec^{2}\frac{4\alpha\pi}{p}+h^{2}\sum\sec^{2}\frac{4\beta\pi}{p}+h\sum\sec^{2}\frac{4\gamma\pi}{p}=\frac{4p^{2}}{\pi^{2}}(A+h^{2}B+hC).\]
Combined with the easily proved equation
\[\sum\sec^{2}\frac{4\alpha\pi}{p}+\sum\sec^{2}\frac{4\beta\pi}{p}+\sum\sec^{2}\frac{4\gamma\pi}{p}=\frac{4p^{2}}{\pi^{2}}(A+B+C),\]
it splits into the following simple equations:
\[A=\frac{\pi^{2}}{4p^{2}}\sum\sec^{2}\frac{4\alpha\pi}{p},\quad B=\frac{\pi^{2}}{4p^{2}}\sum\sec^{2}\frac{4\beta\pi}{p},\quad C=\frac{\pi^{2}}{4p^{2}}\sum\sec^{2}\frac{4\gamma\pi}{p}.\tag*{32.}\]

\Head{\SecMark{3-s7}{§ 7}§. 7.}
The sums of the numbers \(\alpha\), \(\beta\), \(\gamma\) less than \(\frac{1}{2}p\), namely \(\sum\alpha\), \(\sum\beta\), \(\sum\gamma\), take a good deal of work to compute if \(p\) is large, since each consists of \(\frac{1}{6}(p-1)\) terms. Here, however, by a particular use of the general method set out in \Go{en-3-s3}{§ 3}, we will find simple formulas that reduce these sums to similar sums containing only those numbers \(\alpha\), \(\beta\), and \(\gamma\) that are less than \(\frac{1}{4}p\), cutting the work in half. To this end we use the infinite series
\[\varphi(v)=\cos v+\frac{\cos 2v}{2^{2}}+\frac{\cos 3v}{3^{2}}+\frac{\cos 5v}{5^{2}}+\frac{\cos 6v}{6^{2}}+\ldots,\]
in which all the terms whose denominators are multiples of 4 are missing. \NFolio{K17}{358}The sum of this series is
\[\begin{aligned} &\varphi(v)=\frac{-3\pi v}{8}+\frac{5\pi^{2}}{32},\text{ if }v\text{ lies between }0\text{ and }\frac{1}{2}\pi,\\ &\varphi(v)=\frac{-\pi v}{8}+\frac{\pi^{2}}{32},\text{ if }v\text{ lies between }\frac{1}{2}\pi\text{ and }\pi, \end{aligned}\]
so we have
\[\begin{aligned} &\varphi\left(\frac{2\varkappa\pi}{p}\right)=\frac{-3\pi^{2}\varkappa}{4p}+\frac{5\pi^{2}}{32},\text{ if }\varkappa\text{ lies between }0\text{ and }\frac{1}{4}p,\\ &\varphi\left(\frac{2\varkappa\pi}{p}\right)=\frac{-\pi^{2}\varkappa}{4p}+\frac{\pi^{2}}{32},\text{ if }\varkappa\text{ lies between }\frac{1}{4}p\text{ and }\frac{1}{2}p. \end{aligned}\]
Substituting these in the general formula \Go{en-eq-43-17}{(17.)}, we have
\[\EqKey{en-eq-58-33}\begin{aligned} &6\pi^{2}\sum\left(\frac{\varkappa}{p}\right)^{2}\left(\frac{-3\varkappa}{4p}+\frac{5}{32}\right)+6\pi^{2}\sum\left(\frac{\varkappa}{p}\right)^{2}\left(\frac{-\varkappa}{4p}+\frac{1}{32}\right)\\ &=(z_{1}+h^{2}z_{2}+hz_{3})\left(\left(\frac{1}{p}\right)+\left(\frac{2}{p}\right)\frac{1}{2^{2}}+\left(\frac{3}{p}\right)\frac{1}{3^{2}}+\left(\frac{5}{p}\right)\frac{1}{5^{2}}+\ldots\right). \end{aligned}\tag*{33.}\]
In this formula the first summation sign is to run over all integers \(\varkappa\) lying between 0 and \(\frac{1}{4}p\), and the second over those lying between \(\frac{1}{4}p\) and \(\frac{1}{2}p\). The right side of this equation is easily put in the form
\[(z_{1}+h^{2}z_{2}+hz_{3})\left(1+\left(\frac{2}{p}\right)\frac{1}{4}\right)\left(\left(\frac{1}{p}\right)+\left(\frac{3}{p}\right)\frac{1}{3^{2}}+\left(\frac{5}{p}\right)\frac{1}{5^{2}}+\left(\frac{7}{p}\right)\frac{1}{7^{2}}+\ldots\right),\]
which formula \Go{en-eq-45-18}{(18.)} transforms into
\[-\frac{3\pi^{2}}{p}\left(1+\left(\frac{2}{p}\right)\frac{1}{4}\right)\left(\sum\alpha+h^{2}\sum\beta+h\sum\gamma\right).\]

On the left side of formula \Go{en-eq-58-33}{(33.)} we must also separate the values of the letter \(\varkappa\) for which \(\left(\frac{\varkappa}{p}\right)=1\), \(\left(\frac{\varkappa}{p}\right)=h\), and \(\left(\frac{\varkappa}{p}\right)=h^{2}\). For this purpose we use the symbol \(\sum\nolimits_{1}\alpha\) to denote the sum of those numbers \(\alpha\) that are less than \(\frac{1}{4}p\), and \(\sum\nolimits_{2}\alpha\) for the sum of those lying between the limits \(\frac{1}{4}p\) and \(\frac{1}{2}p\). This also makes clear the meaning of the symbols \(\sum\nolimits_{1}\beta\), \(\sum\nolimits_{2}\beta\), \(\sum\nolimits_{1}\gamma\), and \(\sum\nolimits_{2}\gamma\). Further, let \(\lambda\) be the number of terms in the sum \(\sum\nolimits_{1}\alpha\) and \(\lambda_{1}\) the number of terms in the sum \(\sum\nolimits_{2}\alpha\), and likewise let \(\mu\) and \(\mu_{1}\), \(\nu\) and \(\nu_{1}\) be the numbers of terms in the sums \(\sum\nolimits_{1}\beta\) and \(\sum\nolimits_{2}\beta\), \(\sum\nolimits_{1}\gamma\) and \(\sum\nolimits_{2}\gamma\). With this notation formula \Go{en-eq-58-33}{(33.)} takes the form
\[\begin{aligned} &\left(-\frac{3}{2}\sum\nolimits_{1}\alpha+\frac{5\lambda p}{16}-\frac{1}{2}\sum\nolimits_{2}\alpha+\frac{\lambda_{1}p}{16}\right)+h^{2}\left(-\frac{3}{2}\sum\nolimits_{1}\beta+\frac{5\mu p}{16}-\frac{1}{2}\sum\nolimits_{2}\beta+\frac{\mu_{1}p}{16}\right)\\ &+h\left(-\frac{3}{2}\sum\nolimits_{1}\gamma+\frac{5\nu p}{16}-\frac{1}{2}\sum\nolimits_{2}\gamma+\frac{\nu_{1}p}{16}\right)=-\left(1+\left(\frac{2}{p}\right)\frac{1}{4}\right)\left(\sum\alpha+h^{2}\sum\beta+h\sum\gamma\right). \end{aligned}\]
The equations
\[\begin{aligned} &\sum\nolimits_{1}\alpha+\sum\nolimits_{2}\alpha=\sum\alpha,\quad \sum\nolimits_{1}\beta+\sum\nolimits_{2}\beta=\sum\beta,\quad \sum\nolimits_{1}\gamma+\sum\nolimits_{2}\gamma=\sum\gamma,\\ &\lambda+\lambda_{1}=\frac{1}{6}(p-1),\quad \mu+\mu_{1}=\frac{1}{6}(p-1),\quad \nu+\nu_{1}=\frac{1}{6}(p-1), \end{aligned}\]
make this formula much simpler. \NFolio{K17}{359}With their help it becomes
\[\left(4\sum\nolimits_{1}\alpha-p\lambda\right)+h^{2}\left(4\sum\nolimits_{1}\beta-p\mu\right)+h\left(4\sum\nolimits_{1}\gamma-p\nu\right)=\left(2+\left(\frac{2}{p}\right)\right)\left(\sum\alpha+h^{2}\sum\beta+h\sum\gamma\right).\]

This equation, which involves the imaginary cube root of unity \(h\), contains two real equations. Together with the equation \(\sum\alpha+\sum\beta+\sum\gamma=\frac{1}{8}(p^{2}-1)\), they suffice to determine the individual quantities \(\sum\alpha\), \(\sum\beta\), and \(\sum\gamma\). Here we must distinguish three cases: the first when \(\left(\frac{2}{p}\right)=1\), the second when \(\left(\frac{2}{p}\right)=h\), and the third when \(\left(\frac{2}{p}\right)=h^{2}\). The calculations indicated can be carried out without any difficulty in each case, so we will not write them out. The sums are as follows:

I. If \(\left(\frac{2}{p}\right)=1\), that is, if 2 is a cubic residue:
\[\begin{aligned} 3\sum\alpha&=4\sum\nolimits_{1}\alpha-p\lambda+\frac{1}{6}p(p-1),\\ 3\sum\beta&=4\sum\nolimits_{1}\beta-p\mu+\frac{1}{6}p(p-1),\\ 3\sum\gamma&=4\sum\nolimits_{1}\gamma-p\nu+\frac{1}{6}p(p-1). \end{aligned}\]

II. If \(\left(\frac{2}{p}\right)=h\), that is, if 2 occurs in the sequence of numbers \(\beta\):
\[\begin{aligned} 3\sum\alpha&=4\sum\nolimits_{1}\alpha-4\sum\nolimits_{1}\beta-p\lambda+p\mu+\frac{1}{8}(p^{2}-1),\\ 3\sum\beta&=4\sum\nolimits_{1}\beta-4\sum\nolimits_{1}\gamma-p\mu+p\nu+\frac{1}{8}(p^{2}-1),\\ 3\sum\gamma&=4\sum\nolimits_{1}\gamma-4\sum\nolimits_{1}\alpha-p\nu+p\lambda+\frac{1}{8}(p^{2}-1). \end{aligned}\]

III. If \(\left(\frac{2}{p}\right)=h^{2}\), that is, if 2 occurs in the sequence of numbers \(\gamma\):
\[\begin{aligned} 3\sum\alpha&=4\sum\nolimits_{1}\alpha-4\sum\nolimits_{1}\gamma-p\lambda+p\nu+\frac{1}{8}(p^{2}-1),\\ 3\sum\beta&=4\sum\nolimits_{1}\beta-4\sum\nolimits_{1}\alpha-p\mu+p\lambda+\frac{1}{8}(p^{2}-1),\\ 3\sum\gamma&=4\sum\nolimits_{1}\gamma-4\sum\nolimits_{1}\beta-p\nu+p\mu+\frac{1}{8}(p^{2}-1). \end{aligned}\]

The same formulas can also be proved by the direct methods customary in number theory, but here we chose to give their derivation by the analytic method with which we first found them. Let these investigations we have undertaken on cubic residues suffice as specimens.

\selectlanguage{english}\frenchspacing
\UnitStart{4}{PAPER 4}{4. On complex numbers (1844)}
\Source{\emph{Gratulationsschrift der Universität Breslau zur Jubelfeier der Universität Königsberg}, 1844, pp.~1--28}
\PaperTitle{On Complex Numbers Composed of Roots of Unity and Real Integers.}
\noindent \NFolio{K20}{1}The complex numbers that the great \Name{Gauss} first introduced into the theory of numbers, and with whose help he completed the theory of biquadratic residues, have the form \(a+b\sqrt{-1}\). But besides these, countless other complex numbers can be devised that bear the same relation to other parts of the theory of numbers as this simplest kind of complex number bears, in particular, to quadratic and biquadratic residues. Especially deserving of notice among them are the complex numbers composed of higher roots of unity multiplied by real integers. They serve in the theory of the division of the circle and of higher power residues, and are so closely bound up with those subjects that they might almost be said to spring from them. What has so far been published on these numbers is due to that eminent geometer, \Sp{the celebrated Jacobi}, who first proved that every prime of the form \(m\lambda+1\) can be broken up into two complex factors of this kind. The same prime \(p\) can be split into two factors in several different ways, and certain products formed from these factors are divisible by other factors, though these other factors cannot be canceled against the former ones. This fact, which is of the greatest importance, shows that the factors are not prime but composite. \Sp{The celebrated Jacobi} completed the further resolution into prime factors for the numbers that contain fifth, eighth, and twelfth roots of unity, and communicated the result to the Royal Academy of Sciences in Berlin. Questions of this kind are also the subject of what I venture to present \Sp{to you, most illustrious men of learning of the venerable Albertina University}, as a token, offered on this solemn occasion, of my deep esteem and reverence for \Sp{you}.

\NFolio{K20}{2}\Head{\SecMark{4-s1}{§ 1}§ 1.}
If \(\alpha\) is a primitive root of the equation \(\alpha^{\lambda}=1\), I call any polynomial in the root \(\alpha\) whose coefficients are all integers a complex integer. By means of the equation \(\alpha^{\lambda}=1\), such a function can at once be reduced to degree \(\lambda-1\), so the general form of the complex numbers we are going to treat is this:
\[f(\alpha)=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1}.\]
Here we take the number \(\lambda\) to be prime throughout. This is the most important case and, as it were, the source from which the whole theory flows. On discarding the root \(\alpha=1\), which under this condition is the only nonprimitive root, we have the equation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0,\]
by means of which one term can be removed from the representation of the complex number \(f(\alpha)\), for example the last. This lowers the degree of the complex number in the root \(\alpha\) to \(\lambda-2\). We will not, however, generally adopt this reduction, which would disturb the symmetry of the sums. Instead, we retain all the terms and coefficients \(a\), \(a_{1}\), \(a_{2}\), etc., and use the equation \(1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0\) to give us some control over the sum of all the coefficients \(a+a_{1}+a_{2}+\ldots+a_{\lambda-1}\). For \emph{if all the coefficients of the complex number \(f(\alpha)\) are increased or diminished by the same number, the number \(f(\alpha)\) itself does not change}, since nothing is added but a multiple of the form \(1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}\), which is equal to zero. Conversely, \emph{two complex numbers cannot be equal unless, on increasing or diminishing all the coefficients by the same number, one becomes exactly the same as the other.} For, setting
\[\begin{aligned} &f(\alpha)=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\\ &\varphi(\alpha)=b+b_{1}\alpha+b_{2}\alpha^{2}+\ldots+b_{\lambda-1}\alpha^{\lambda-1} \end{aligned},\]
if \(f(\alpha)=\varphi(\alpha)\), we have
\[0=a-b+(a_{1}-b_{1})\alpha+(a_{2}-b_{2})\alpha^{2}+\ldots+(a_{\lambda-1}-b_{\lambda-1})\alpha^{\lambda-1}.\]
But this equation of degree \(\lambda-1\) must be equivalent to the equation \(1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0\): if it were otherwise, combining the two equations would give another equation of lower degree with rational coefficients, and we know from \Name{Gauss}'s Disquisitiones arithmeticae that this is impossible. Thus the equality of the numbers \(f(\alpha)\) and \(\varphi(\alpha)\) gives
\[a-b=a_{1}-b_{1}=a_{2}-b_{2}=\ldots=a_{\lambda-1}-b_{\lambda-1}.\]

\NFolio{K20}{3}In the complex number \(f(\alpha)\), \(\alpha\) is a root of the equation \(1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0\), whose other roots are powers of \(\alpha\) alone. Substituting all these roots for \(\alpha\) in \(f(\alpha)\) gives us \(\lambda-1\) complex numbers \(f(\alpha)\), \(f(\alpha^{2})\), \(f(\alpha^{3})\), \(\ldots\), \(f(\alpha^{\lambda-1})\), which we will call \emph{conjugate numbers}. Among them there are pairs corresponding to reciprocal roots, namely \(f(\alpha^{\mu})\) and \(f(\alpha^{-\mu})\), which it is convenient to call \emph{reciprocal numbers}. The product of all the conjugate numbers, being an invariant polynomial in all the roots of the equation \(1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0\), is always a real integer, which is called the \emph{norm} of the complex number. From the definition of the norm itself we see at once the simple propositions \emph{that conjugate numbers have the same norm}, and \emph{that the norm of a product equals the product of the norms of the individual factors.} Following \Sp{the celebrated Lejeune Dirichlet}, we denote the norm of the complex number \(f(\alpha)\) by placing the letter \(N\) in front of it, so that
\[Nf(\alpha)=f(\alpha)f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1}).\]
These propositions can thus be written as follows:
\[Nf(\alpha^{r})=Nf(\alpha)\text{ and }N(f(\alpha)\varphi(\alpha))=Nf(\alpha)\cdot N\varphi(\alpha).\]

\Head{\SecMark{4-s2}{§ 2}§ 2.}
If all the coefficients of the complex number \(f(\alpha)\) are taken as indeterminates and the product of all the factors that make up the norm is expanded, we get a homogeneous form of degree \(\lambda-1\) in \(\lambda\) indeterminates. One of these, however, can be chosen at will, leaving \(\lambda-1\) indeterminates. All investigations of complex numbers can therefore be taken as investigations of such forms of degree \(\lambda-1\) in just as many indeterminates. As to how this form arises, we may note that it can be taken as the equation obtained by eliminating the quantity \(\alpha\) from the two equations
\[\begin{aligned} &0=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\\ &0=1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1} \end{aligned}.\]
That this gives the very same equation as \(f(\alpha)f(\alpha^{2})\ldots f(\alpha^{\lambda-1})=0\) is clear from the most familiar rules of algebra. Another way to find the norm is as the common denominator of the unknowns when a system of linear equations is solved. \Sp{The celebrated Jacobi} gave such denominators the name of determinants and treated them with the greatest ingenuity in several places. We take the following system of linear equations: \NFolio{K20}{4}\[\begin{aligned} &ab+a_{\lambda-1}b_{1}+a_{\lambda-2}b_{2}+\ldots+a_{1}b_{\lambda-1}=c+m\\ &a_{1}b+ab_{1}+a_{\lambda-1}b_{2}+\ldots+a_{2}b_{\lambda-1}=c_{1}+m\\ &a_{2}b+a_{1}b_{1}+ab_{2}+\ldots+a_{3}b_{\lambda-1}=c_{2}+m\\ &\qquad\vdots\qquad\qquad\vdots\\ &a_{\lambda-1}b+a_{\lambda-2}b_{1}+a_{\lambda-3}b_{2}+\ldots+ab_{\lambda-1}=c_{\lambda-1}+m \end{aligned}.\tag{A}\]
Let its unknowns be \(b\), \(b_{1}\), \(b_{2}\), \(\ldots\), \(b_{\lambda-1}\). We multiply the equations in order by 1, \(\alpha\), \(\alpha^{2}\), \(\ldots\), \(\alpha^{\lambda-1}\), after which their sum is easily put into the form
\[\begin{gathered} (a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1})(b+b_{1}\alpha+b_{2}\alpha^{2}+\ldots+b_{\lambda-1}\alpha^{\lambda-1})=\\ c+c_{1}\alpha+c_{2}\alpha^{2}+\ldots+c_{\lambda-1}\alpha^{\lambda-1}. \end{gathered}\]
Thus, setting
\[\begin{aligned} &f(\alpha)=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\\ &\varphi(\alpha)=b+b_{1}\alpha+b_{2}\alpha^{2}+\ldots+b_{\lambda-1}\alpha^{\lambda-1}\\ &\psi(\alpha)=c+c_{1}\alpha+c_{2}\alpha^{2}+\ldots+c_{\lambda-1}\alpha^{\lambda-1} \end{aligned},\]
we have
\[f(\alpha)\cdot \varphi(\alpha)=\psi(\alpha),\]
and multiplying both sides by \(f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1})\) gives
\[\varphi(\alpha)\cdot Nf(\alpha)=\psi(\alpha)f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1}),\]
or
\[\varphi(\alpha)=\frac{\psi(\alpha)f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1})}{Nf(\alpha)}.\]
This shows that the general denominator of the quantities \(b\), \(b_{1}\), \(b_{2}\), \(\ldots\), \(b_{\lambda-1}\), which make up the expression \(\varphi(\alpha)\), is the norm \(Nf(\alpha)\), as we claimed.

Since the norm is a form of degree \(\lambda-1\) in \(\lambda-1\) indeterminates, the question at once arises which numbers can be represented by this form and which cannot. We have not yet been able to settle this most important question, which must surely be counted among the deepest mysteries of the theory of numbers. Just one elementary proposition bearing on it, \emph{that the norm always has the form \(m\lambda+1\), or \(m\lambda\)}, can easily be proved here, as it were on the threshold of our investigations. To this end we use the three complex numbers \(f(\alpha)\), \(\varphi(\alpha)\), and \(\psi(\alpha)\), the same ones we have just used, but now with all their \NFolio{K20}{5}coefficients integral. If \(f(\alpha)\cdot \varphi(\alpha)=\psi(\alpha)\), the linear equations \((A)\) must hold between the coefficients of these complex numbers, and on adding them we get
\[\begin{gathered} (a+a_{1}+a_{2}+\ldots+a_{\lambda-1})(b+b_{1}+b_{2}+\ldots+b_{\lambda-1})=c+c_{1}+c_{2}+\ldots+c_{\lambda-1}\\ +\lambda m \end{gathered}.\]
Turning this equation into a congruence for the modulus \(\lambda\) shows that \emph{the sum of the coefficients of the product of two complex numbers is congruent to the product of the sums of the coefficients of the two factors, for the modulus \(\lambda\).} This proposition extends very easily to a product of any number of factors. The norm is always a product of \(\lambda-1\) complex factors whose sums of coefficients are the same, so for the norm the product formed from the sums of coefficients of all the factors becomes a power with exponent \(\lambda-1\). Hence we have
\[(a+a_{1}+a_{2}+\ldots+a_{\lambda-1})^{\lambda-1}\equiv Nf(\alpha),\mo{\lambda}.\]
Thus, by Fermat's theorem,
\[Nf(\alpha)\equiv 1,\mo{\lambda},\]
unless it happens that \(a+a_{1}+a_{2}+\ldots+a_{\lambda-1}\equiv 0,\mo{\lambda}\), in which case \(Nf(\alpha)\equiv 0\mo{\lambda}\).

\Head{\SecMark{4-s3}{§ 3}§ 3.}
The norm is especially useful in dividing complex numbers, since with its help a complex divisor can always be changed into a real divisor. For if we set
\[F(\alpha)=f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1}),\]
we get
\[\frac{\varphi(\alpha)}{f(\alpha)}=\frac{\varphi(\alpha)F(\alpha)}{Nf(\alpha)}.\]
If \(\varphi(\alpha)\) is divisible by \(f(\alpha)\), that is, if this quotient equals a complex integer, then \(\varphi(\alpha)\cdot F(\alpha)\) must be divisible by the real integer \(Nf(\alpha)\). But a complex number is divisible by a real number only if its coefficients, when divided by that number, all leave the same remainder. We have thus found a general criterion for deciding whether one complex number is divisible by another or not: \emph{The complex number \(\varphi(\alpha)\) is divisible by the other number \(f(\alpha)\) if, when the product \(\varphi(\alpha)f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1})\) is expanded, all its coefficients are congruent for the modulus \(Nf(\alpha)\); but if these coefficients are not all congruent, \(\varphi(\alpha)\) is certainly not divisible by \(f(\alpha)\).}

\NFolio{K20}{6}Division of complex numbers can also be carried out in another way, by reducing it to division of polynomials. For if we allow higher powers of the root \(\alpha\), the number \(\varphi(\alpha)\) can be represented in infinitely many different ways, all included in the general form
\[\varphi(\alpha)-(1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1})\psi(\alpha),\]
where \(\psi(\alpha)\) denotes any polynomial, which can be chosen to suit the purpose of each particular problem. Now I say that \emph{if \(\varphi(\alpha)\) is divisible by \(f(\alpha)\), we can always give the number \(\varphi(\alpha)\) a form such that for any value of the quantity \(\alpha\), viewed as a variable, the division succeeds and leaves no remainder.} By hypothesis the quotient \(\frac{\varphi(\alpha)}{f(\alpha)}\) equals some complex number \(F(\alpha)\), so that
\[\frac{\varphi(\alpha)}{f(\alpha)}=F(\alpha)\text{ or }\varphi(\alpha)=f(\alpha)F(\alpha).\]
Now if we change the symbol \(\alpha\) to \(x\), we see that the polynomial \(\varphi(x)-f(x)F(x)\) in the variable \(x\) vanishes if \(x\) is made equal to any root of the equation \(1+x+x^{2}+\ldots+x^{\lambda-1}=0\). This polynomial must therefore have the factor \(1+x+x^{2}+\ldots+x^{\lambda-1}\), so it can be put in the form
\[\varphi(x)-f(x)F(x)=(1+x+x^{2}+\ldots+x^{\lambda-1})\psi(x),\]
from which the theorem stated follows of itself.

\Head{\SecMark{4-s4}{§ 4}§ 4.}
Among complex numbers, those whose norm is unity are particularly deserving of notice. We give all of them the name of complex units. These units play much the same part in the theory of complex numbers as the solutions of Pell's equation \(x^{2}-Dy^{2}=\pm 1\) play in the theory of quadratic forms of positive determinant. Except in the one case \(\lambda=3\), there are always infinitely many of these units, and much as in solving Pell's equation, there are always certain fundamental units from which infinitely many other units can be derived by raising them to powers and multiplying them together. The simplest units are \(\pm 1\), \(\pm\alpha\), \(\pm\alpha^{2}\), \(\ldots\), \(\pm\alpha^{\lambda-1}\), which suggest themselves. But besides these, others are easily found by considering the complex number \(1+\alpha+\alpha^{2}+\ldots+\alpha^{r-1}\), in \NFolio{K20}{7}which \(r\) is any integer less than \(\lambda\). This number is written as a fraction in this way:
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{r-1}=\frac{1-\alpha^{r}}{1-\alpha},\]
and its norm is
\[\frac{(1-\alpha^{r})(1-\alpha^{2r})(1-\alpha^{3r})\ldots(1-\alpha^{(\lambda-1)r})}{(1-\alpha)(1-\alpha^{2})(1-\alpha^{3})\ldots(1-\alpha^{\lambda-1})}.\]
If we replace the exponents \(r\), \(2r\), \(3r\), \(\ldots\), \((\lambda-1)r\) by their least residues for the modulus \(\lambda\), the individual factors in the numerator become the same as those in the denominator, so the norm equals unity. Now since \(1+\alpha+\alpha^{2}+\ldots+\alpha^{r-1}\) is a unit, and the norm of a product equals the product formed from the norms of its factors, it follows that the general form
\[\begin{gathered} \pm\alpha^{k}(1+\alpha+\alpha^{2}+\ldots+\alpha^{r-1})^{l}(1+\alpha+\alpha^{2}+\ldots+\alpha^{s-1})^{m}(1+\alpha+\alpha^{2}\\ +\ldots+\alpha^{t-1})^{n}\ldots \end{gathered}\]
gives complex units for all the numbers \(k\), \(l\), \(m\), \(n\), \(\ldots\), \(r\), \(s\), \(t\). We can determine exactly both the number of different factors that must be raised to powers and multiplied to get different units and the numbers \(r\), \(s\), \(t\) for each value of \(\lambda\). We pass over this investigation here, however, and will prove a general property of units that we will use later, namely that \emph{complex units are linear functions not so much of the individual roots 1, \(\alpha\), \(\alpha^{2}\), \(\ldots\), \(\alpha^{\lambda-1}\) as of the periods formed from them in pairs, \(\alpha+\alpha^{\lambda-1}\), \(\alpha^{2}+\alpha^{\lambda-2}\), etc., if we disregard the additional factor \(\pm\alpha^{k}\)}, or \emph{that all units have this form}:
\[\pm\alpha^{k}\left\{c+c_{1}(\alpha+\alpha^{\lambda-1})+c_{2}(\alpha^{2}+\alpha^{\lambda-2})+\ldots+c_{\frac{\lambda-1}{2}}\left(\alpha^{\frac{\lambda-1}{2}}+\alpha^{\frac{\lambda+1}{2}}\right)\right\}.\]
From the product \(1=\varphi(\alpha)\varphi(\alpha^{2})\varphi(\alpha^{3})\ldots\varphi(\alpha^{\lambda-1})\) I choose one half of the factors at will, but in such a way that reciprocal factors are not in the same half and the reciprocal of each factor is found in the other half. Let the product of these factors be \(\psi(\alpha)\). Then the product of the other half is \(\psi(\alpha^{-1})\), and \(\psi(\alpha)\psi(\alpha^{-1})=1\). Set
\[\psi(\alpha)=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1},\]
so that
\[\psi(\alpha^{-1})=a+a_{1}\alpha^{\lambda-1}+a_{2}\alpha^{\lambda-2}+\ldots+a_{\lambda-1}\alpha,\]
and let multiplication give
\[\psi(\alpha)\psi(\alpha^{-1})=A+A_{1}\alpha+A_{2}\alpha^{2}+\ldots+A_{\lambda-1}\alpha^{\lambda-1};\]
\NFolio{K20}{8}\[\begin{aligned} \text{then we have }&A=a^{2}+a_{1}^{2}+a_{2}^{2}+\ldots+a_{\lambda-1}^{2}\\ &A_{1}=aa_{1}+a_{1}a_{2}+a_{2}a_{3}+\ldots+a_{\lambda-1}a\\ &A_{2}=aa_{2}+a_{1}a_{3}+a_{2}a_{4}+\ldots+a_{\lambda-1}a_{1}\\ &\text{etc.}\quad\text{etc.} \end{aligned},\]
and the sum of the coefficients is
\[A+A_{1}+A_{2}+\ldots+A_{\lambda-1}=(a+a_{1}+a_{2}+\ldots+a_{\lambda-1})^{2}.\]
Besides, since \(A+A_{1}\alpha+A_{2}\alpha^{2}+\ldots +A_{\lambda-1}\alpha^{\lambda-1}=1\), we have \(A_{1}=A_{2}=A_{3}=\ldots=A_{\lambda-1}=m\) and \(A=m+1\), so that \(m\lambda+1=(a+a_{1}+a_{2}+\ldots+a_{\lambda-1})^{2}\)
\[\text{and }\pm 1\equiv a+a_{1}+a_{2}+\ldots+a_{\lambda-1}\mo{\lambda}.\]
The sum of these coefficients, which is congruent to \(\pm 1\) for the modulus \(\lambda\), can also be taken equal to \(\pm 1\). This gives \(m=0\), \(A=1\), and since \(A\) is the sum of positive integral squares \(A=a^{2}+a_{1}^{2}+a_{2}^{2}+\ldots+a_{\lambda-1}^{2}\), it cannot equal unity unless one of the numbers \(a\), \(a_{1}\), \(a_{2}\), etc., is equal to unity and the rest are equal to zero. We therefore have
\[\psi(\alpha)=\pm\alpha^{k}.\]
Since \(\psi(\alpha)\) contains one half of the factors of the norm 1, chosen with the sole condition that it not contain reciprocal factors, there will always be several products \(\psi(\alpha)\) equal to a simple unit \(\pm\alpha^{k}\). I choose two of these products, \(\psi(\alpha)\) and \(\psi_{1}(\alpha)\), that have all their factors but one in common, and let the one factor by which \(\psi(\alpha)\) differs \emph{from} \(\psi_{1}(\alpha)\) be \(\varphi(\alpha^{\mu})\). The factor that \(\psi_{1}(\alpha)\) contains but \(\psi(\alpha)\) does not is then \(\varphi(\alpha^{-\mu})\). Combining the equations \(\psi(\alpha)=\pm\alpha^{k}\) and \(\psi_{1}(\alpha)=\pm\alpha^{h}\) gives \(\psi_{1}(\alpha)=\pm\alpha^{h-k}\psi(\alpha)\), and after canceling the common factors and setting \(h-k=m\), we have
\[\varphi(\alpha^{-\mu})=\pm\alpha^{m}\varphi(\alpha^{\mu}).\]
\emph{Every complex unit thus has the property that it differs from its reciprocal only by an additional factor which is itself a simple unit.} From this the truth of the theorem stated above is very easily seen.

For \(\lambda=3\), all units must have this form:
\[\varphi(\alpha)=\pm\alpha^{k}(c+c_{1}(\alpha+\alpha^{2}))\text{ and since }\alpha+\alpha^{2}=-1,\varphi(\alpha)=\pm\alpha^{k}(c-c_{1}),\]
from which it follows that \(c-c_{1}=1\). There are therefore no units in this case other than the simple units \(\pm 1\), \(\pm\alpha\), \(\pm\alpha^{2}\).

\NFolio{K20}{9}For \(\lambda=5\), the general form of the units is
\[\varphi(\alpha)=\pm\alpha^{k}(c+c_{1}(\alpha+\alpha^{4})+c_{2}(\alpha^{2}+\alpha^{3})).\]
Using the equation \(1+\alpha+\alpha^{2}+\alpha^{3}+\alpha^{4}=0\) and setting \(c-c_{2}=t\), \(c_{1}-c_{2}=u\), we can put it in the simpler form
\[\varphi(\alpha)=\pm\alpha^{k}(t+u(\alpha+\alpha^{4})),\]
from which we get
\[\varphi(\alpha)\varphi(\alpha^{2})=\pm\alpha^{3k}(t^{2}-tu-u^{2}),\]
so that \(t^{2}-tu-u^{2}=\pm 1\). The solutions of this equation are well known, and all of them are contained in the forms
\[t=\frac{\left(\frac{-1+\sqrt{5}}{2}\right)^{n-1}-\left(\frac{-1-\sqrt{5}}{2}\right)^{n-1}}{\sqrt{5}},\quad u=\frac{\left(\frac{-1+\sqrt{5}}{2}\right)^{n}-\left(\frac{-1-\sqrt{5}}{2}\right)^{n}}{\sqrt{5}},\]
which, since \(\alpha+\alpha^{4}=\frac{-1+\sqrt{5}}{2}\) and \(\alpha^{2}+\alpha^{3}=\frac{-1-\sqrt{5}}{2}\), can also be written as follows:
\[t=\frac{(\alpha+\alpha^{4})^{n-1}-(\alpha^{2}+\alpha^{3})^{n-1}}{\alpha+\alpha^{4}-\alpha^{2}-\alpha^{3}},\quad u=\frac{(\alpha+\alpha^{4})^{n}-(\alpha^{2}+\alpha^{3})^{n}}{\alpha+\alpha^{4}-\alpha^{2}-\alpha^{3}}.\]
Simple transformations give from them
\[t+u(\alpha+\alpha^{4})=(\alpha+\alpha^{4})^{n},\quad \varphi(\alpha)=\pm\alpha^{k}(\alpha+\alpha^{4})^{n}.\]
Thus for \(\lambda=5\) all complex units are powers of a single fundamental unit, which may also be multiplied by simple units of the form \(\pm\alpha^{k}\); there are no others. For larger values of \(\lambda\), finding all the units is much more difficult and calls for principles of its own, which we have not yet examined closely enough. We have all the more reason to leave this question aside, since we have learned that the celebrated \Name{Lejeune Dirichlet} has quite recently worked out fundamental theorems on these complex units in Italy, where he still is, and we are eager to see him publish them soon. Here I will also note that the young geometer \Name{Leopold Kronecker}, who is now studying mathematics in Breslau, has found a subtle method for working out the units belonging to the number \(\lambda=7\), which, unless I am mistaken, can be applied successfully to treating units of higher orders.

\NFolio{K20}{10}\Head{\SecMark{4-s5}{§ 5}§ 5.}
We go on to investigate those complex numbers whose norm is a prime \(p\), so that
\[p=f(\alpha)f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1}).\]
A prime that can be resolved in this way into \(\lambda-1\) factors must, by the theorem stated in the second section, have the linear form \(m\lambda+1\), unless it is the number \(\lambda=p\) itself, which is resolved into \(\lambda-1\) factors in this way:
\[\lambda=(1-\alpha)(1-\alpha^{2})(1-\alpha^{3})\ldots(1-\alpha^{\lambda-1}).\]
\emph{The factors \(f(\alpha)\), \(f(\alpha^{2})\), etc., are prime complex numbers, which cannot be resolved further into factors if complex units are excluded.} For if we suppose that \(f(\alpha)\) consists of the factors \(\varphi(\alpha)\cdot \psi(\alpha)\), we have \(f(\alpha)=\varphi(\alpha)\cdot \psi(\alpha)\) and \(Nf(\alpha)=N\varphi(\alpha)\cdot N\psi(\alpha)\). Since \(Nf(\alpha)=p\) is prime, one of the real integer factors \(N\varphi(\alpha)\) and \(N\psi(\alpha)\) must equal unity, so one of the factors \(\varphi(\alpha)\) and \(\psi(\alpha)\) will be a complex unit and \(f(\alpha)\) a prime complex number. We prove further that \emph{these factors \(f(\alpha)\), \(f(\alpha^{2})\), etc., are all different from one another.} From the equality of two factors \(f(\alpha^{\mu})=f(\alpha^{\nu})\), by substituting another suitable root for \(\alpha\), we would get \(f(\alpha)=f(\alpha^{n})\), and by repeatedly substituting \(\alpha^{n}\) for \(\alpha\), we would have \(f(\alpha)=f(\alpha^{n})=f(\alpha^{n^{2}})=f(\alpha^{n^{3}})=\) etc. Now if the lowest power of the number \(n\) that is congruent to unity for the modulus \(\lambda\) is \(n^{h}\), then in the product of the \(\lambda-1\) factors of the number \(p\) there will be \(h\) equal factors. By substituting another root not found among the roots \(\alpha\), \(\alpha^{n}\), \(\alpha^{n^{2}}\), etc., we at once get another \(h\) equal factors, and so on until all the factors have been exhausted. Thus the first consequence of the equality of two factors would be that \(p\) is the \(h\)th power of the product of those complex factors that are different from one another. The roots \(\alpha\), \(\alpha^{n}\), \(\alpha^{n^{2}}\), etc., make up a period of \(h\) terms. If the polynomial \(f(\alpha)\) remains unchanged when all the roots of the period are substituted for \(\alpha\), then, as we know, it is itself a polynomial in all the similar periods, and hence also of one of them. The other distinct factors can differ from this one only in being functions of the other periods, and the product of all the distinct factors, as an invariant function of all the similar periods, must be a real integer. In the end it would follow that \(p\) is a power of a real number with exponent \(h\). Since that is absurd, we conclude that all those prime complex factors of the number \(p\) are different from one another.

\NFolio{K20}{11}If we use such a prime complex factor of the number \(p\) as a modulus or divisor, the product of the other factors,
\[F(\alpha)=f(\alpha^{2})\cdot f(\alpha^{3})\ldots f(\alpha^{\lambda-1}),\]
which lets us reduce division by the complex number \(f(\alpha)\) to division by the real number \(Nf(\alpha)\), is at the same time of great importance. We therefore cannot pass over the chief properties of this product. Let \(p=f(\alpha)F(\alpha)\), and let the expansion of the product \(F(\alpha)\) give
\[F(\alpha)=A+A_{1}\alpha+A_{2}\alpha^{2}+\ldots+A_{\lambda-1}\alpha^{\lambda-1};\]
then we also have
\[\begin{aligned} &F(\alpha^{2})=A+A_{1}\alpha^{2}+A_{2}\alpha^{4}+\ldots+A_{\lambda-1}\alpha^{2\lambda-2}\\ &F(\alpha^{3})=A+A_{1}\alpha^{3}+A_{2}\alpha^{6}+\ldots+A_{\lambda-1}\alpha^{3\lambda-3}\\ &\quad\vdots\\ &F(\alpha^{\lambda-1})=A+A_{1}\alpha^{\lambda-1}+A_{2}\alpha^{2\lambda-2}+\ldots+A_{\lambda-1}\alpha^{(\lambda-1)(\lambda-1)} \end{aligned}.\]
Multiplying these equations in order by \(\alpha^{-n}\), \(\alpha^{-2n}\), \(\alpha^{-3n}\), \(\ldots\), \(\alpha^{-(\lambda-1)n}\) and adding them, we have
\[\alpha^{-n}F(\alpha)+\alpha^{-2n}F(\alpha^{2})+\ldots+\alpha^{-(\lambda-1)n}F(\alpha^{\lambda-1})=\lambda A_{n}-(A+A_{1}+A_{2}+\ldots+A_{\lambda-1}).\]
Changing \(n\) to \(n-1\) and subtracting then gives
\[\alpha^{-n}(1-\alpha)F(\alpha)+\alpha^{-2n}(1-\alpha^{2})F(\alpha^{2})+\ldots+\alpha^{-(\lambda-1)n}(1-\alpha^{\lambda-1})F(\alpha^{\lambda-1})=\lambda(A_{n}-A_{n-1}).\]
From this expression, changing \(n\) again to \(n+1\) and \(n+2\), we get similar expressions for \(\lambda(A_{n+1}-A_{n})\) and \(\lambda(A_{n+2}-A_{n+1})\). By multiplying these expressions together, let us expand the form
\[\lambda^{2}(A_{n+1}-A_{n})^{2}-\lambda^{2}(A_{n+2}-A_{n+1})(A_{n}-A_{n-1}).\]
It is easy to see that this expansion contains no squares of the complex numbers \(F(\alpha)\), \(F(\alpha^{2})\), etc., but only products of two different ones, which contain all the factors \(f(\alpha)f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1})\) together and therefore contain the real factor \(p\). Since \(p\), then, is a common factor of all the terms of this expanded expression, dropping the factor \(\lambda^{2}\) gives the congruence
\[(A_{n+1}-A_{n})^{2}\equiv(A_{n+2}-A_{n+1})(A_{n}-A_{n-1})\mo{p},\]
which can also be written as follows:
\[\frac{A_{n+1}-A_{n}}{A_{n+2}-A_{n+1}}\equiv\frac{A_{n}-A_{n-1}}{A_{n+1}-A_{n}}\mo{p}.\]
If, then, we set \NFolio{K20}{12}\[\frac{A_{n+1}-A_{n}}{A_{n+2}-A_{n+1}}\equiv\xi\mo{p},\]
we see that the number \(\xi\) remains the same for all the different values of \(n\). If we write this congruence as
\[A_{n+1}\xi-A_{n}\equiv A_{n+2}\xi-A_{n+1}\mo{p},\]
we see that \(A_{n+1}\xi-A_{n}\equiv\eta\mo{p}\) likewise does not vary with the different values of \(n\), so we have the congruences
\[\begin{aligned} &A\xi&&-A_{\lambda-1}&&\equiv\eta\\ &A_{1}\xi&&-A&&\equiv\eta\\ &A_{2}\xi&&-A_{1}&&\equiv\eta\ldots\mo{p}\\ &\vdots&&&&\quad\vdots\\ &A_{\lambda-1}\xi&&-A_{\lambda-2}&&\equiv\eta \end{aligned}.\tag{A}\]
There is also another system of congruences that the coefficients of the product \(F(\alpha)\) must satisfy; from the congruence
\[A_{n+1}\xi-A_{n}\equiv A_{n+2}\xi-A_{n+1}\mo{p}\text{ we easily derive it:}\]
\[\begin{aligned} &A_{\lambda-1}-A&&\equiv(A-A_{1})\xi\\ &A_{\lambda-2}-A_{\lambda-1}&&\equiv(A-A_{1})\xi^{2}\\ &A_{\lambda-3}-A_{\lambda-2}&&\equiv(A-A_{1})\xi^{3}\\ &\quad\vdots&&\quad\vdots\\ &A_{1}-A_{2}&&\equiv(A-A_{1})\xi^{\lambda-1} \end{aligned}.\tag{B}\]
If we add these congruences and drop the factor \(A-A_{1}\), which cannot be congruent to zero, it follows that \(\xi\) is one of the \(\lambda-1\) real roots of the congruence
\[1+\xi+\xi^{2}+\xi^{3}+\ldots+\xi^{\lambda-1}\equiv 0\mo{p}.\]

\Head{\SecMark{4-s6}{§ 6}§ 6.}
Multiplying the individual congruences \((A)\) of the preceding section, in the order in which they are written, by the factors 1, \(\alpha\), \(\alpha^{2}\), \(\ldots\), \(\alpha^{\lambda-1}\), we can easily put their sum into the form
\[(\xi-\alpha)(A+A_{1}\alpha+A_{2}\alpha^{2}+\ldots+A_{\lambda-1}\alpha^{\lambda-1})\equiv 0\mo{p},\]
or
\[(\xi-\alpha)F(\alpha)\equiv 0\mo{p}.\]
\NFolio{K20}{13}Canceling the common factor \(F(\alpha)\) from the modulus \(p=f(\alpha)\cdot F(\alpha)\) and from the congruence itself, we have
\[\xi-\alpha\equiv 0 \mo{f(\alpha)}.\]
This makes it clear that for any complex number \(\varphi(\alpha)\) we always have
\[\varphi(\alpha)\equiv\varphi(\xi) \mo{f(\alpha)}.\]
We have thus found a remarkable theorem: \emph{For a complex modulus \(f(\alpha)\) whose norm is prime, all complex numbers are congruent to real numbers.} This theorem opens the way to all congruences of complex numbers whose modulus has a prime norm, but here we leave that way as soon as we have opened it.

From the congruence \(\alpha\equiv\xi \mo{f(\alpha)}\) it follows that \(f(\alpha)\equiv f(\xi) \mo{f(\alpha)}\), and hence \(f(\xi)\equiv 0 \mo{f(\alpha)}\). But the real integer \(f(\xi)\), which contains the factor \(f(\alpha)\), must also contain all the factors conjugate to it and hence the factor \(p\). We conclude that the complex factors of the number \(p\) have this property: if a certain root of the congruence \(1+\xi+\xi^{2}+\ldots+\xi^{\lambda-1}\equiv 0 \mo{p}\) is put in place of \(\alpha\), one of these factors becomes divisible by \(p\). We note further that for each number \(\xi\) one and no more than one of the factors \(f(\xi)\), \(f(\xi^{2})\), \(f(\xi^{3})\), etc., is divisible by \(p\). For if we had both \(f(\xi)\equiv 0\) and \(f(\xi^{r})\equiv 0 \mo{p}\), then by the congruence \(\xi\equiv\alpha \mo{f(\alpha)}\) we would also have \(f(\alpha^{r})\equiv 0 \mo{f(\alpha)}\). The two factors \(f(\alpha)\) and \(f(\alpha^{r})\) would therefore have to be equal, which we proved above to be impossible. Since all the roots of the congruence \(1+\xi+\xi^{2}+\ldots+\xi^{\lambda-1}\equiv 0 \mo{p}\) can be represented as powers of one root, it is clear that if any other root is put in place of \(\xi\), a different factor of the product \(f(\xi)\cdot f(\xi^{2})\cdot f(\xi^{3})\ldots f(\xi^{\lambda-1})\) becomes divisible by \(p\). \emph{Thus the individual \(\lambda-1\) factors \(f(\alpha)f(\alpha^{2})\ldots f(\alpha^{\lambda-1})\) are linked with the individual \(\lambda-1\) roots of the congruence \(1+\xi+\xi^{2}+\ldots+\xi^{\lambda-1}\equiv 0\) in such a way that for a given root \(\xi\) a particular one of those factors becomes divisible by \(p\) when \(\xi\) is substituted for \(\alpha\), and that same factor is a divisor of the number \(\xi-\alpha\).}

Now we have reached the point where we can settle a most important question: whether several complex numbers can have the same norm when that norm is prime, or in other words, whether the same prime \(p\) can be resolved into \(\lambda-1\) prime complex factors in several different ways. Suppose two complex numbers \(f(\alpha)\) and \(\psi(\alpha)\) have the same norm \(p\), a prime, so that
\[\begin{aligned} p&=f(\alpha)f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1})\\ p&=\psi(\alpha)\psi(\alpha^{2})\psi(\alpha^{3})\ldots\psi(\alpha^{\lambda-1}). \end{aligned}\]
\NFolio{K20}{14}Since the individual factors of these products correspond to the individual roots of the congruence \(1+\xi+\xi^{2}+\ldots+\xi^{\lambda-1}\equiv 0 \mo{p}\), let us arrange the factors of one product so that \(\psi(\alpha)\) and \(f(\alpha)\) correspond to the same root \(\xi\). Both will then be divisors of the number \(\xi-\alpha\), and \(\psi(\xi)\equiv 0\), \(f(\xi)\equiv 0 \mo{p}\). So, setting
\[\begin{gathered} \psi(\alpha)=c+c_1\alpha+c_2\alpha^{2}+\ldots+c_{\lambda-1}\alpha^{\lambda-1}\\ F(\alpha)=f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1})=A+A_1\alpha+A_2\alpha^{2}+\ldots+A_{\lambda-1}\alpha^{\lambda-1}\\ \text{ and }\psi(\alpha)\cdot F(\alpha)=C+C_1\alpha+C_2\alpha^{2}+\ldots+C_{\lambda-1}\alpha^{\lambda-1} \end{gathered},\]
we have on multiplying out this product
\[\begin{array}{llllll} C&=Ac&+A_{\lambda-1}c_1&+A_{\lambda-2}c_2&+\ldots&+A_1c_{\lambda-1}\\ C_1&=A_1c&+Ac_1&+A_{\lambda-1}c_2&+\ldots&+A_2c_{\lambda-1}\\ \vdots&&&\vdots&&\\ C_{\lambda-1}&=A_{\lambda-1}c&+A_{\lambda-2}c_1&+A_{\lambda-3}c_2&+\ldots&+Ac_{\lambda-1} \end{array}.\]
If we subtract pairs of adjacent equations, we get
\Wide{\normalsize}{3.5pt}{\[\begin{array}{llllll} C-C_1&=(A-A_1)c&+(A_{\lambda-1}-A)c_1&+(A_{\lambda-2}-A_{\lambda-1})c_2&+\ldots&+(A_1-A_2)c_{\lambda-1}\\ C_1-C_2&=(A_1-A_2)c&+(A-A_1)c_1&+(A_{\lambda-1}-A)c_2&+\ldots&+(A_2-A_3)c_{\lambda-1}\\ \vdots&&&\vdots&&\\ C_{\lambda-2}-C_{\lambda-1}&=(A_{\lambda-2}-A_{\lambda-1})c&+(A_{\lambda-3}-A_{\lambda-2})c_1&+(A_{\lambda-4}-A_{\lambda-3})c_2&+\ldots&+(A_{\lambda-1}-A)c_{\lambda-1} \end{array},\]}
which by the congruences \((B)\) of \Go{en-4-s5}{§ 5} become
\[\begin{array}{lll} C-C_1&\equiv(A-A_1)(c+c_1\xi+c_2\xi^{2}+\ldots+c_{\lambda-1}\xi^{\lambda-1})&\\ C_1-C_2&\equiv(A_1-A_2)(c+c_1\xi+c_2\xi^{2}+\ldots+c_{\lambda-1}\xi^{\lambda-1})&\mo{p}\\ \vdots&\qquad\vdots&\\ C_{\lambda-2}-C_{\lambda-1}&\equiv(A_{\lambda-2}-A_{\lambda-1})(c+c_1\xi+c_2\xi^{2}+\ldots+c_{\lambda-1}\xi^{\lambda-1})& \end{array}.\]
Since \(\psi(\xi)=c+c_1\xi+c_2\xi^{2}+\ldots+c_{\lambda-1}\xi^{\lambda-1}\equiv 0 \mo{p}\), we have
\[C\equiv C_1\equiv C_2\equiv\ldots\equiv C_{\lambda-1}, \mo{p},\]
from which it follows that the product \(\psi(\alpha)\cdot F(\alpha)\) is divisible by \(p\). We may therefore set
\[\psi(\alpha)\cdot F(\alpha)=p\varphi(\alpha),\]
and since \(p=f(\alpha)\cdot F(\alpha)\), canceling the common factor \(F(\alpha)\) gives
\[\psi(\alpha)=f(\alpha)\cdot \varphi(\alpha),\]
so that we also have
\[N\psi(\alpha)=Nf(\alpha)N\varphi(\alpha).\]
Since \(Nf(\alpha)=N\psi(\alpha)=p\), we can cancel this factor and get
\[N\varphi(\alpha)=1.\]
\NFolio{K20}{15}Thus \(\varphi(\alpha)\) is a complex unit, and we have the theorem: \emph{All complex numbers with the same norm, when that norm is prime, differ only by the complex units by which they may have been multiplied.} We are not considering here the obvious differences between conjugate numbers. The same theorem may also be stated as follows: \emph{If a real prime can in any way be resolved into \(\lambda-1\) complex factors, it can always be represented as a product of \(\lambda-1\) complex factors in infinitely many other ways, but all these factors are derived from the factors of one representation with the help of complex units.}

\Head{\SecMark{4-s7}{§ 7}§ 7.}
Complex numbers whose norms contain a prime factor \(p\) of the form \(m\lambda+1\) are easily found. For \emph{if \(\xi\) is some root of the congruence \(1+\xi+\xi^{2}+\ldots+\xi^{\lambda-1}\equiv 0 \mo{p}\), and if the coefficients of the complex number \(\psi(\alpha)=a+a_1\alpha+a_2\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\) satisfy the congruence \(a+a_1\xi+a_2\xi^{2}+\ldots+a_{\lambda-1}\xi^{\lambda-1}\equiv 0\), we always have} \(N\psi(\alpha)\equiv 0 \mo{p}\). Indeed, if we set
\[a_1(\xi-\alpha)+a_2(\xi^{2}-\alpha^{2})+a_3(\xi^{3}-\alpha^{3})+\ldots+a_{\lambda-1}(\xi^{\lambda-1}-\alpha^{\lambda-1})=pP-\psi(\alpha)\]
and give the left side of this equation the form \((\xi-\alpha)\varphi(\alpha)\), we have
\[\psi(\alpha)=pP-(\xi-\alpha)\varphi(\alpha).\]
The norm of this complex number plainly has the factor \(p\), provided that, as we have assumed, the norm of the number \(\xi-\alpha\), that is, \(1+\xi+\xi^{2}+\ldots+\xi^{\lambda-1}\), is divisible by \(p\).

That this theorem lets us find \emph{all} the complex numbers whose norms have the factor \(p\) is clear from the fact that the converse also holds, namely: \emph{If the norm of the complex number \(\psi(\alpha)=a+a_1\alpha+a_2\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\) contains the factor \(p\), there is always some root \(\xi\) of the congruence \(1+\xi+\xi^{2}+\ldots+\xi^{\lambda-1}\equiv 0 \mo{p}\) that makes the number \(\psi(\xi)=a+a_1\xi+a_2\xi^{2}+\ldots+a_{\lambda-1}\xi^{\lambda-1}\) divisible by \(p\).} Consider this polynomial in the variable \(x\):
\[\psi(x)\psi(x^{2})\psi(x^{3})\ldots\psi(x^{\lambda-1})-N\psi(\alpha).\]
As it plainly vanishes for \(x=\alpha\), \(\alpha^{2}\), \(\alpha^{3}\), \(\ldots\), \(\alpha^{\lambda-1}\), it must have the factor \(1+x+x^{2}+\ldots+x^{\lambda-1}\). For this reason, if \(x\) is set equal to any root of the congruence \(1+x+x^{2}+\ldots+x^{\lambda-1}\equiv 0 \mo{p}\), the function is divisible by \(p\). If, then, as we did above, we denote some root of this congruence by the letter \(\xi\), one factor of the product \(\psi(\xi)\psi(\xi^{2})\psi(\xi^{3})\ldots\psi(\xi^{\lambda-1})\) must always be \NFolio{K20}{16}divisible by \(p\). Moreover, since all the roots of that congruence are powers of one root \(\xi\), it is immediately clear that for another root \(\xi\) another factor of this product becomes divisible by \(p\). Thus for each factor there must be some particular root \(\xi\) whose substitution makes it congruent to zero.

\Head{\SecMark{4-s8}{§ 8}§ 8.}
Now that we have shown how to find all the infinitely many complex numbers whose norms have the factor \(p\), we think we should ask whether among them there are always complex numbers whose norm is the number \(p\) itself, or, what amounts to the same thing, whether every prime \(p\) of the form \(m\lambda+1\) can be split into \(\lambda-1\) conjugate prime factors. To this end let us suppose that \(p=f(\alpha)f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1})\) and see what follows for the number \(p\). Let us divide the factors of this product into periods according to the roots of unity \(\alpha\), \(\alpha^{2}\), \(\alpha^{3}\), \(\ldots\), \(\alpha^{\lambda-1}\) that they contain. By the familiar theorems of \Sp{the celebrated Gauss}, the product of the factors belonging to the same period will be a linear polynomial in all the similar periods. Now if \(\lambda-1\) consists of the factors \(e\) and \(f\), and we take \(e\) periods of \(f\) terms, which we denote in \Name{Gauss}'s notation by \((f,1)\), \((f,g)\), \((f,g^{2})\), \(\ldots\), \((f,g^{e-1})\), the product of the factors that make up the same period has the form
\[b+b_1(f,1)+b_2(f,g)+\ldots+b_e(f,g^{e-1}),\]
and similarly the products of the factors that make up the other periods are
\[\begin{gathered} b+b_1(f,g)+b_2(f,g^{2})+\ldots+b_e(f,1)\\ b+b_1(f,g^{2})+b_2(f,g^{3})+\ldots+b_e(f,g)\\ \text{etc.}\quad\text{etc.} \end{gathered}.\]
As the product of all these expressions is an invariant (symmetric) function of all the periods, it is free of those periods and gives a certain form of degree \(e\) in \(e+1\) indeterminates \(b\), \(b_1\), \(b_2\), \(\ldots\), \(b_e\), which are easily reduced to \(e\) indeterminate numbers. Thus if \(e\), \(e'\), \(e''\), \(\ldots\) are divisors of the number \(\lambda-1\), the number \(p\) must be representable by a certain form of degree \(e\) in \(e\) indeterminates, and also by a form of degree \(e'\) in \(e'\) indeterminates, etc. We see very easily that this cannot be done for certain numbers \(p\) and \(\lambda\) by looking at the form of degree two in two indeterminates that \(p\) must take if it can be split into \(\lambda-1\) \NFolio{K20}{17}prime complex factors. For the two periods, one corresponding to the quadratic residues and the other to the non-residues, have the values \(\frac{-1+\sqrt{\pm\lambda}}{2}\) and \(\frac{-1-\sqrt{\pm\lambda}}{2}\). Thus the product formed from one half of the complex factors of the number \(p\) will have the form \(\frac{a\pm b\sqrt{\pm\lambda}}{2}\), and the number \(p\) itself will have the form \(p=\frac{a^{2}\mp\lambda b^{2}}{4}\) or \(4p=a^{2}\mp\lambda b^{2}\). Numbers of the form \(m\lambda+1\) do not always admit this form, since besides the principal form there are also other inequivalent forms of degree two with determinant \(\pm\lambda\). In the same way, forms of higher degree may also prevent the number \(p\) from being resolved into \(\lambda-1\) prime complex factors.

Since real primes of the form \(m\lambda+1\) cannot always be represented as products of \(\lambda-1\) complex factors, complex numbers also lack many of the simple properties of real integers. The fundamental proposition that every number is the product of simple complex factors that are always the same if complex units are disregarded does not hold for them in general. In fact, the same composite number can sometimes be split into simple complex factors in several different ways. The same point can also be stated as follows: if one complex number can be divided by another so that the quotient is a complex integer, the simple factors of the divisor cannot always be canceled against the simple factors of the dividend. To prove this we again call to our aid the number \(\xi\), a root of the familiar congruence, which splits into factors as follows: \((\xi-\alpha)(\xi-\alpha^{2})\ldots(\xi-\alpha^{\lambda-1})\equiv 0 \mo{p}\). Now if the factors of the divisor \(p\) canceled against factors of the dividend, \(p\) would have a common factor with some one of the factors \(\xi-\alpha\), \(\xi-\alpha^{2}\), etc., and therefore also with each one. Let \(f(\alpha)\) be this common factor of the numbers \(p\) and \(\xi-\alpha\). Then \(f(\alpha^{2})\) will be a common factor of the numbers \(p\) and \(\xi-\alpha^{2}\), and so on. Thus all the conjugate complex numbers \(f(\alpha)\), \(f(\alpha^{2})\), \(\ldots\), \(f(\alpha^{\lambda-1})\) would be factors of the number \(p\), and all different from one another, since \(\xi-\alpha\), \(\xi-\alpha^{2}\), etc., cannot have any common factors except those whose norm is \(1\) or \(\lambda\), namely \(\alpha-\alpha^{2}\), \(\alpha-\alpha^{3}\), etc. It would follow that every prime \(p=m\lambda+1\) is a product of \(\lambda-1\) conjugate complex factors, which we proved above does not hold in general for all values of the numbers \(p\) and \(\lambda\). It seems \NFolio{K20}{18}most regrettable that complex numbers do not share the virtue of real numbers that they can be resolved into prime factors which are always the same for a given number. If they did, this whole theory, which still labors under great difficulties, could easily be worked out and brought to completion. For that very reason, the complex numbers we are treating here seem imperfect, and one might wonder whether they should be preferred to the others that could be devised, or whether we ought to look for others that preserve the analogy with real integers in this fundamental matter. Yet these complex numbers composed of roots of unity and real integers were not made up at will, but were born of the theory of numbers itself, and they are of such a nature that we simply cannot do without them if we are to advance the theory of the division of the circle and of higher power residues.

\Head{\SecMark{4-s9}{§ 9}§ 9.}
Since some primes of the form \(m\lambda+1\) can be broken up into \(\lambda-1\) complex factors and others cannot, the task is to find which numbers \(\lambda\) and \(p\) admit such a representation and what characterizes them, and, for those that have only a smaller number of prime factors, to find how many factors there are and what form they take. But this problem must be left to the further investigations of learned men. To learn more about the matter and to be guided by examples, I computed the prime factors of all the primes below a thousand having the forms
\[5m+1, 7m+1, 11m+1, 13m+1, 17m+1, 19m+1 \text{ and } 23m+1,\]
and I will publish here both the methods I used and the prime factors I computed.

One method rests on finding a common factor of two complex numbers, a problem to be solved in much the same way as for real integers. If \(\varphi(\alpha)\) and \(f(\alpha)\) are the complex numbers whose greatest common divisor we are looking for, and \(N\varphi(\alpha)>Nf(\alpha)\), I subtract a certain integer \(\psi(\alpha)\) from the fractional number \(\frac{\varphi(\alpha)}{f(\alpha)}\), choosing it, if possible, so that the norm of the remainder is less than unity, or
\[N\left(\frac{\varphi(\alpha)}{f(\alpha)}-\psi(\alpha)\right)<1.\]
\NFolio{K20}{19}To do this I expand the product \(F(\alpha)=f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1})\) and with its help also the product
\[\varphi(\alpha)F(\alpha)=C+C_1\alpha+C_2\alpha^{2}+\ldots+C_{\lambda-1}\alpha^{\lambda-1}.\]
Next I take \(\psi(\alpha)=c+c_1\alpha+c_2\alpha^{2}+\ldots+c_{\lambda-1}\alpha^{\lambda-1}\) and write simply \(n\) for \(Nf(\alpha)\). Then
\[\frac{\varphi(\alpha)}{f(\alpha)}-\psi(\alpha)=\frac{\varphi(\alpha)F(\alpha)}{n}-\psi(\alpha),\]
and if we set
\[\frac{\varphi(\alpha)F(\alpha)}{n}-\psi(\alpha)=k+k_1\alpha+k_2\alpha^{2}+\ldots+k_{\lambda-1}\alpha^{\lambda-1},\]
we have
\[k=\frac{C}{n}-c, k_1=\frac{C_1}{n}-c_1, k_2=\frac{C_2}{n}-c_2 \text{ etc.}\]
Now I choose the numbers \(c\), \(c_1\), \(c_2\), etc., as the greatest integers not exceeding the respective fractions \(\frac{C}{n}\), \(\frac{C_1}{n}\), \(\frac{C_2}{n}\), etc., so that the numbers \(k\), \(k_1\), \(k_2\), etc., will all be positive and less than unity. The norm of such a complex number \(k+k_1\alpha+k_2\alpha^{2}+\ldots+k_{\lambda-1}\alpha^{\lambda-1}\) will certainly be small, but it is not yet clear that it will always be less than unity, nor is that always the case. Here, however, we must note that the numbers \(k\), \(k_1\), \(k_2\), etc., are not yet completely determined by the conditions we have set. For if we increase all the coefficients \(C\), \(C_1\), \(C_2\), etc., by the same number, \(\varphi(\alpha)\cdot F(\alpha)\) does not change, but the greatest integers contained in the fractions \(\frac{C}{n}\), \(\frac{C_1}{n}\), \(\frac{C_2}{n}\), etc., may indeed change. For if we let the numbers \(C\), \(C_1\), \(C_2\), etc., all increase equally, the numbers \(k\), \(k_1\), \(k_2\), etc., will all increase in the same way until the largest of them exceeds unity. It must then be reduced by unity and suddenly becomes the smallest of all. Repeating the same change, we see that in general we get \(\lambda\) complex numbers \(k+k_1\alpha+k_2\alpha^{2}+\ldots+k_{\lambda-1}\alpha^{\lambda-1}\) with different norms. Now if none of these norms is less than unity, our method fails us. But we will prove below that this failure is not to be blamed on the method, but is made necessary by the nature of the problem itself. If, however, as nearly always happens, such a norm turns out to be less than unity, we have
\[N\left(\frac{\varphi(\alpha)}{f(\alpha)}-\psi(\alpha)\right)<1 \text{ and hence } N(\varphi(\alpha)-f(\alpha)\psi(\alpha))<Nf(\alpha).\]
\NFolio{K20}{20}Setting \(\varphi(\alpha)-f(\alpha)\psi(\alpha)=R(\alpha)\), we see that the greatest common divisor of the numbers \(\varphi(\alpha)\) and \(f(\alpha)\) is the same as that of the numbers \(f(\alpha)\) and \(R(\alpha)\). Finding the common factor thus comes down to finding the common factor of two other numbers whose norms are smaller. So by repeating the method, unless the unfavorable case mentioned above should occur, we finally reach two numbers one of which is a factor of the other, and hence is itself the common factor we are looking for. If its norm is unity, the numbers are relatively prime.

This method can easily be applied to finding the prime factors of the number \(p=m\lambda+1\), provided that \(p\) really is a product of \(\lambda-1\) conjugate factors. To this end, let us find some root \(\xi\) of the congruence \(1+\xi+\xi^{2}+\ldots+\xi^{\lambda-1}\equiv 0 \mo{p}\). If \(p\) can be split into \(\lambda-1\) conjugate factors, this root is always such that \(\xi-\alpha\) and \(p\) have a common complex factor. This common factor, then, found by the method just given, will be a simple complex factor of the number \(p\). We saw above that for certain numbers \(p\) and \(\lambda\) there is no such common factor of the numbers \(\xi-\alpha\) and \(p\), although the norm of the number \(\xi-\alpha\) is divisible by \(p\). Further, if we look by the given method for complex numbers of smaller norms, it is clear that all their norms are divisible by \(p\), so we cannot possibly reach a norm of unity. Thus a common factor different from unity would always be found, even where we have proved that there is no such factor, unless in all such calculations the norm of that fractional complex number \(k+k_1\alpha+k_2\alpha^{2}+\ldots+k_{\lambda-1}\alpha^{\lambda-1}\) could not be made less than unity, in which case our method cannot reach its intended goal.

The other method is less direct, to be sure, but gives the prime complex factors of the number \(p=m\lambda+1\) with much less trouble. In it we use all the roots \(\xi\), \(\xi^{2}\), \(\xi^{3}\), etc., of the congruence \(1+\xi+\xi^{2}+\ldots+\xi^{\lambda-1}\equiv 0 \mo{p}\). Once these have been taken from the Canon arithmeticus published by \Sp{the celebrated Jacobi}, or found in some other way, we look for solutions of the congruence \(a+a_1\xi+a_2\xi^{2}+\ldots+a_{\lambda-1}\xi^{\lambda-1}\equiv 0 \mo{p}\). From each set of numbers \(a\), \(a_1\), \(a_2\), \(\ldots\), \(a_{\lambda-1}\) that satisfy this congruence, we form a complex number \(f(\alpha)=a+a_1\alpha+a_2\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\). Of all these numbers, whose norms have the factor \(p\) by the theorem proved above in \Go{en-4-s7}{§ 7}, we choose the one that is simplest and seems to have the smallest possible norm. We must now compute the norm itself to see whether it really is \NFolio{K20}{21}equal to the number \(p\) itself or to a multiple of it. If this norm turns out not to be \(p\) itself but a multiple of it, we would have to look for and examine another of the complex numbers whose norms are divisible by \(p\), and so on. If, however, none of these complex numbers has norm \(p\) itself, this prime \(p\) must be counted among those that do not consist of \(\lambda-1\) conjugate complex factors.

\Head{\SecMark{4-s10}{§ 10}§ 10.}
Before setting down the prime complex factors we have found for the real primes, we should say a few words about them. For \(\lambda=5\), \(7\), \(11\), \(13\), \(17\), and \(19\), we resolved all the primes of the form \(m\lambda+1\) in the first thousand into \(\lambda-1\) factors. The first number \(\lambda\) for which prime factors of this kind do not always exist is \(\lambda=23\). For of the eight primes of the form \(23m+1\) below a thousand, three consist of twenty-two prime factors. The remaining five, since they do not admit the quadratic form \(4p=a^{2}+23b^{2}\), cannot be resolved into twenty-two conjugate factors, but we managed to break them up into eleven prime complex factors. Such numbers seem to have the same character as the primes not of the form \(m\lambda+1\), which we left out of this program. Those primes all have fewer prime complex factors, which are linear functions not so much of the individual roots of the equation \(\alpha^{\lambda}=1\) as of periods. In the same way, the prime complex factors we found for these five primes contain periods of two roots. With these remarks we now give the factors themselves.

\Head{\SecMark{4-h99}{1) If λ=5 and α Is a Root of the Equation α\string^5=1}1) If \(\lambda=5\) and \(\alpha\) Is a Root of the Equation \(\alpha^{5}=1\).}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{rlrl} 11&=N(2+\alpha)&181&=N(4+3\alpha)\\ 31&=N(2-\alpha)&191&=N(4+\alpha+2\alpha^{2})\\ 41&=N(3+2\alpha+\alpha^{2})&211&=N(3-2\alpha)\\ 61&=N(3+\alpha)&241&=N(4-\alpha+\alpha^{2})\\ 71&=N(3-\alpha+\alpha^{2})&251&=N(5+2\alpha+\alpha^{4})\\ 101&=N(3+\alpha-\alpha^{2})&271&=N(3-3\alpha+\alpha^{2})\\ 131&=N(3+\alpha-\alpha^{4})&281&=N(4+\alpha-\alpha^{2})\\ 151&=N(3+2\alpha-\alpha^{4})&311&=N(5+3\alpha+2\alpha^{2}+\alpha^{3}) \end{array}\]
\NFolio{K20}{22}\[\begin{array}{rlrl} 331&=N(4-2\alpha+\alpha^{2})&661&=N(5+\alpha-\alpha^{2}+3\alpha^{3})\\ 401&=N(4+3\alpha-\alpha^{4})&691&=N(3-3\alpha-2\alpha^{2})\\ 421&=N(5+2\alpha+2\alpha^{2})&701&=N(4-\alpha-2\alpha^{2}+\alpha^{3})\\ 431&=N(4-2\alpha-\alpha^{4})&751&=N(6+4\alpha+3\alpha^{2})\\ 461&=N(4-\alpha-\alpha^{2})&761&=N(5-2\alpha+\alpha^{2})\\ 491&=N(5+3\alpha+\alpha^{3})&811&=N(3-3\alpha-2\alpha^{2}+\alpha^{3})\\ 521&=N(5+\alpha)&821&=N(4-\alpha-2\alpha^{2}+2\alpha^{3})\\ 541&=N(3-3\alpha-\alpha^{2})&881&=N(6+2\alpha+\alpha^{2})\\ 571&=N(6+5\alpha+3\alpha^{2})&911&=N(5+\alpha^{2}-2\alpha^{4})\\ 601&=N(5+2\alpha-\alpha^{2})&941&=N(4+3\alpha-3\alpha^{2}-\alpha^{3})\\ 631&=N(4-2\alpha-\alpha^{3})&971&=N(5-2\alpha-\alpha^{4})\\ 641&=N(5+3\alpha+4\alpha^{2})&991&=N(6+\alpha+\alpha^{3}) \end{array}\]\par\endgroup

\Head{\SecMark{4-h101}{2) If λ=7 and α Is a Root of the Equation α\string^7=1}2) If \(\lambda=7\) and \(\alpha\) Is a Root of the Equation \(\alpha^{7}=1\).}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{rlrl} 29&=N(1+\alpha-\alpha^{2})&491&=N(3+\alpha+\alpha^{3}-\alpha^{5})\\ 43&=N(2+\alpha)&547&=N(3+\alpha)\\ 71&=N(2+\alpha+\alpha^{3})&617&=N(2+\alpha+\alpha^{2}-2\alpha^{5})\\ 113&=N(2-\alpha+\alpha^{5})&631&=N(2+2\alpha-\alpha^{2}+\alpha^{3}+\alpha^{6})\\ 127&=N(2-\alpha)&659&=N(2+2\alpha-\alpha^{2}+\alpha^{5})\\ 197&=N(3+\alpha+\alpha^{5}+\alpha^{6})&673&=N(4+3\alpha+2\alpha^{2}+\alpha^{4}+2\alpha^{6})\\ 211&=N(3+\alpha+2\alpha^{2})&701&=N(3+\alpha+\alpha^{4}-\alpha^{5}+\alpha^{6})\\ 239&=N(3+2\alpha+2\alpha^{2}+\alpha^{3})&743&=N(3+2\alpha-\alpha^{3}-\alpha^{4})\\ 281&=N(2-\alpha-2\alpha^{3})&757&=N(3+2\alpha+\alpha^{3})\\ 337&=N(2+\alpha-\alpha^{2}-\alpha^{4}+\alpha^{5})&827&=N(2+2\alpha-\alpha^{4}-\alpha^{6})\\ 379&=N(3+2\alpha+\alpha^{2})&883&=N(2-\alpha^{2}-2\alpha^{3}-\alpha^{5})\\ 421&=N(3+\alpha+\alpha^{2})&911&=N(3+2\alpha-\alpha^{3}+\alpha^{4})\\ 449&=N(2+\alpha-\alpha^{3}-\alpha^{6})&953&=N(3+\alpha-\alpha^{2}-\alpha^{3})\\ 463&=N(3+2\alpha)&967&=N(2+2\alpha-\alpha^{3}+2\alpha^{5}) \end{array}\]\par\endgroup

\Head{\SecMark{4-h103}{3) If λ=11 and α Is a Root of the Equation α\string^11=1}3) If \(\lambda=11\) and \(\alpha\) Is a Root of the Equation \(\alpha^{11}=1\).}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{rlrl} 23&=N(1+\alpha+\alpha^{9})&89&=N(1+\alpha+\alpha^{4}+\alpha^{6})\\ 67&=N(1+\alpha+\alpha^{2}+\alpha^{4}+\alpha^{5})&199&=N(1+\alpha-\alpha^{2}) \end{array}\]
\NFolio{K20}{23}\[\begin{array}{rlrl} 331&=N(1-\alpha+\alpha^{3}+\alpha^{5})&661&=N(1+\alpha-\alpha^{2}+\alpha^{4}-\alpha^{8})\\ 353&=N(1+\alpha+\alpha^{3}+\alpha^{4}-\alpha^{7})&683&=N(2+\alpha)\\ 397&=N(1+\alpha+\alpha^{6}-\alpha^{7})&727&=N(1+\alpha+\alpha^{3}-\alpha^{8}-\alpha^{9})\\ 419&=N(1+\alpha-\alpha^{2}+\alpha^{3})&859&=N(1+\alpha+\alpha^{2}+\alpha^{3}+\alpha^{7}-\alpha^{8})\\ 463&=N(1-\alpha-\alpha^{2}+\alpha^{5}+\alpha^{6})&881&=N(1+\alpha+\alpha^{2}+\alpha^{3}-\alpha^{4}-\alpha^{7}-\alpha^{9})\\ 617&=N(2+\alpha+\alpha^{3}+\alpha^{10})&947&=N(2+\alpha^{3}-\alpha^{4}-\alpha^{6})\\ \multicolumn{4}{c}{991=N(2+\alpha+\alpha^{3})} \end{array}\]\par\endgroup

\Head{\SecMark{4-h105}{4) If λ=13 and α Is a Root of the Equation α\string^13=1}4) If \(\lambda=13\) and \(\alpha\) Is a Root of the Equation \(\alpha^{13}=1\).}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{rlrl} 53&=N(1+\alpha+\alpha^{3})&521&=N(1+\alpha-\alpha^{12})\\ 79&=N(1-\alpha+\alpha^{10})&547&=N(1-\alpha-\alpha^{2}+\alpha^{3}+\alpha^{6})\\ 131&=N(1-\alpha+\alpha^{11})&599&=N(1+\alpha-\alpha^{7}+\alpha^{8}-\alpha^{11})\\ 157&=N(1+\alpha+\alpha^{2}+\alpha^{5})&677&=N(1-\alpha-\alpha^{4}+\alpha^{6}+\alpha^{9})\\ 313&=N(1-\alpha+\alpha^{3}+\alpha^{6})&859&=N(1+\alpha-\alpha^{2}-\alpha^{5}+\alpha^{7})\\ 443&=N(1+\alpha-\alpha^{3}+\alpha^{8})&911&=N(1+\alpha^{3}+\alpha^{5}-\alpha^{7}-\alpha^{11})\\ \multicolumn{4}{c}{937=N(1+\alpha^{3}-\alpha^{7}+\alpha^{8}-\alpha^{10})} \end{array}\]\par\endgroup

\Head{\SecMark{4-h107}{5) If λ=17 and α Is a Root of the Equation α\string^17=1}5) If \(\lambda=17\) and \(\alpha\) Is a Root of the Equation \(\alpha^{17}=1\).}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{rlrl} 103&=N(1+\alpha^{2}+\alpha^{9})&443&=N(1+\alpha+\alpha^{2}+\alpha^{3}-\alpha^{15})\\ 137&=N(1+\alpha-\alpha^{3})&613&=N(1+\alpha^{2}-\alpha^{3})\\ 239&=N(1+\alpha+\alpha^{3})&647&=N(1+\alpha+\alpha^{13}+\alpha^{15})\\ 307&=N(1-\alpha+\alpha^{7})&919&=N(1+\alpha+\alpha^{4}+\alpha^{5}+\alpha^{9})\\ 409&=N(1-\alpha^{3}+\alpha^{8})&953&=N(1+\alpha+\alpha^{9}-\alpha^{13}) \end{array}\]\par\endgroup

\Head{\SecMark{4-h109}{6) If λ=19 and α Is a Root of the Equation α\string^19=1}6) If \(\lambda=19\) and \(\alpha\) Is a Root of the Equation \(\alpha^{19}=1\).}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{rlrl} 191&=N(1+\alpha+\alpha^{16})&457&=N(1+\alpha+\alpha^{3})\\ 229&=N(1-\alpha-\alpha^{5})&571&=N(1+\alpha+\alpha^{2}+\alpha^{3}-\alpha^{5})\\ 419&=N(1+\alpha-\alpha^{8})&647&=N(1-\alpha^{2}+\alpha^{9})\\ \multicolumn{4}{c}{761=N(1-\alpha^{2}+\alpha^{12})} \end{array}\]\par\endgroup

\NFolio{K20}{24}\Head{\SecMark{4-h111}{7) If λ=23 and α Is a Root of the Equation α\string^23=1}7) If \(\lambda=23\) and \(\alpha\) Is a Root of the Equation \(\alpha^{23}=1\).}
\begingroup\predisplaypenalty=10000\noindent \[\begin{array}{rlrl} 599&=N(1+\alpha^{15}-\alpha^{16})&691&=N(1+\alpha+\alpha^{5})\\ \multicolumn{4}{c}{829=N(1+\alpha^{11}+\alpha^{20})} \end{array}.\]
The remaining primes of the form \(23m+1\) below a thousand consist of eleven prime factors each:
\[\begin{array}{rcl} 47&\text{has the factor}&\alpha^{10}+\alpha^{13}+\alpha^{8}+\alpha^{15}+\alpha^{7}+\alpha^{16}\\ 139&\text{„}&\alpha^{10}+\alpha^{13}+\alpha^{8}+\alpha^{15}+\alpha^{4}+\alpha^{19}\\ 277&\text{„}&2+\alpha+\alpha^{22}+\alpha^{7}+\alpha^{16}\\ 461&\text{„}&\alpha+\alpha^{22}+\alpha^{10}+\alpha^{13}+\alpha^{8}+\alpha^{15}+\alpha^{9}+\alpha^{14}\\ 967&\text{„}&2+\alpha^{11}+\alpha^{12}+\alpha^{4}+\alpha^{19} \end{array}.\]\par\endgroup

\Head{\SecMark{4-s11}{§ 11}§ 11.}
What we have worked out about complex numbers and their prime factors can be applied with the greatest success to the theory of the division of the circle. For in this theory complex numbers of this kind and their products are of the greatest importance, and their true nature comes into the clearest light when they are split into prime factors.

Let \(p\) be a real prime of the form \(m\lambda+1\), \(\alpha\) an imaginary root of the equation \(\alpha^{\lambda}=1\), \(g\) a primitive root of the prime \(p\), and let
\[(\alpha,x)=x+\alpha x^{g}+\alpha^{2}x^{g^{2}}+\ldots+\alpha^{p-2}x^{g^{p-2}}.\]
At the heart of nearly the whole theory of the division of the circle is the power of this form \((\alpha,x)\) with exponent \(\lambda\). This power does not depend on the root \(x\) but is a polynomial in the root \(\alpha\), and hence a complex number of the kind we treated above. The formula \((\alpha,x)\) itself, which \Sp{the celebrated Lagrange} first used, has remarkable properties, the most important of which \Sp{the celebrated Jacobi} was the first to find:
\[\begin{gathered} (\alpha,x)(\alpha^{-1},x)=p\\ \frac{(\alpha^{m},x)(\alpha^{n},x)}{(\alpha^{m+n},x)}=\psi(\alpha)=A+A_1\alpha+A_2\alpha^{2}+\ldots+A_{\lambda-1}\alpha^{\lambda-1} \end{gathered}.\]
The complex number \(\psi(\alpha)\) is always such that
\[\psi(\alpha)\psi(\alpha^{-1})=p.\]

\NFolio{K20}{25}Then, setting
\[\begin{array}{ll} (\alpha,x)(\alpha,x)&=\psi_1(\alpha)(\alpha^{2},x)\\ (\alpha,x)(\alpha^{2},x)&=\psi_2(\alpha)(\alpha^{3},x)\\ (\alpha,x)(\alpha^{3},x)&=\psi_3(\alpha)(\alpha^{4},x)\\ \qquad\vdots&\qquad\vdots\\ (\alpha,x)(\alpha^{\lambda-2},x)&=\psi_{\lambda-2}(\alpha)(\alpha^{\lambda-1},x) \end{array}\]
and multiplying these equations together, we get, using the formula \((\alpha,x)(\alpha^{-1},x)=p\),
\[(\alpha,x)^{\lambda}=p\cdot \psi_1(\alpha)\psi_2(\alpha)\ldots\psi_{\lambda-2}(\alpha).\]
The complex integers that make up this product, \(\psi_1(\alpha)\), \(\psi_2(\alpha)\), etc., depend on one another in such a way that although they cannot each be expressed in terms of one of them, their product can. But we have no need of such a reduction if, instead of the complex numbers \(p\), \(\psi_1(\alpha)\), \(\psi_2(\alpha)\), etc., which are composite, we use their prime factors. The representation of the form \((\alpha,x)^{\lambda}\) will then contain only the conjugate prime factors of the number \(p\). Restricting our investigation to those primes \(p\) that can be split into \(\lambda-1\) conjugate complex factors, we have
\[p=f(\alpha)f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1}).\]
The complex numbers \(\psi_1(\alpha)\), \(\psi_2(\alpha)\), etc., can have no prime factors other than those found in \(p\), since for every number \(r\) we have \(\psi_r(\alpha)\psi_r(\alpha^{-1})=p\), and we proved above in \Go{en-4-s6}{§ 6} that the number \(p\) cannot be resolved into \(\lambda-1\) prime factors in several different ways if we disregard the complex units by which the factors may be multiplied. Each of the numbers \(\psi_r(\alpha)\) is therefore the product of one half of the factors \(f(\alpha)\), \(f(\alpha^{2})\), etc. If we denote by \(\varphi(\alpha)\) the complex unit that may occur as an additional factor, it must satisfy the condition \(\varphi(\alpha)\varphi(\alpha^{-1})=1\), and so, by what we found in \Go{en-4-s4}{§ 4}, must be a simple unit \(\pm\alpha^{k}\). Replacing the composite factors by simple factors thus gives us the form
\[(\alpha,x)^{\lambda}=\pm\alpha^{k}f(\alpha)^{m_1}f(\alpha^{2})^{m_2}f(\alpha^{3})^{m_3}\ldots f(\alpha^{\lambda-1})^{m_{\lambda-1}},\]
in which \(m_1\), \(m_2\), \(m_3\), etc., are positive integer exponents that we will now determine. First, from the simple formula
\[(\alpha,x)(\alpha^{-1},x)=p=f(\alpha)f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1}),\]
it is plain that \(m_1+m_{\lambda-1}=\lambda\), \(m_2+m_{\lambda-2}=\lambda\), etc., that is, the sum of two exponents equidistant from the beginning and the end is constant and \NFolio{K20}{26}equal to the number \(\lambda\). It follows that all these exponents are smaller than \(\lambda\). Next, by the more general formula
\[\frac{(\alpha,x)(\alpha^{r},x)}{(\alpha^{r+1},x)}=\psi_r(\alpha),\]
we get
\[\frac{f(\alpha)^{m_1}f(\alpha^{2})^{m_2}\ldots f(\alpha^{\lambda-1})^{m_{\lambda-1}}\cdot f(\alpha^{r})^{m_1}f(\alpha^{2r})^{m_2}\ldots f(\alpha^{r\lambda-r})^{m_{\lambda-1}}}{f(\alpha^{r+1})^{m_1}f(\alpha^{2r+2})^{m_2}\ldots f(\alpha^{(\lambda-1)(r+1)})^{m_{\lambda-1}}}=(\psi_r(\alpha))^{\lambda}.\]
A quotient formed from such complex numbers, whose norm is prime, cannot be integral unless each factor in the denominator is canceled against a factor in the numerator. And since this quotient is equal to the \(\lambda\)\emph{th} power of a complex number, on combining each set of three powers of the prime number \(f(\alpha^{k})\) into one, we easily see that for every number \(k\) we must have
\[m_k+m_\mu-m_\nu\equiv 0, \text{ if } \mu\equiv\frac{k}{r}, \nu\equiv\frac{k}{r+1} \mo{\lambda}.\]
Setting \(km_k\equiv n_k\), or \(m_k\equiv\frac{n_k}{k} \mo{\lambda}\), gives
\[m_\mu\equiv\frac{n_\mu}{\mu}\equiv\frac{rn_\mu}{k} \text{ and } m_\nu\equiv\frac{n_\nu}{\nu}\equiv\frac{(r+1)n_\nu}{k} \mo{\lambda},\]
and on substituting these, the congruence \(m_k+m_\mu-m_\nu\equiv 0\) becomes
\[\frac{n_k}{k}+\frac{r\cdot n_\mu}{k}-\frac{(r+1)n_\nu}{k}\equiv 0 \mo{\lambda},\]
so that on setting \(k=1\) we have
\[n_1+rn_\mu-(r+1)n_\nu\equiv 0, \text{ if } \mu\equiv\frac{1}{r} \text{ and } \nu\equiv\frac{1}{r+1} \mo{\lambda}.\]
Now if we first take \(r=1\), \(n_1\) equals the number \(n\) whose index is congruent to \(1/2\). Next, on setting \(r=2\), it is found to equal the number \(n\) whose index is congruent to \(1/3\). Then, on setting \(r=3\), the \(n\) with index \(1/4\) is also equal to the others, and so on. But the fractions \(1/1\), \(1/2\), \(1/3\), etc., are congruent to all the integers \(1\), \(2\), \(3\), etc., though in a different order, for the modulus \(\lambda\). Thus the numbers \(n\) are the same for all the different indices and need not be distinguished. This gives
\[m_k\equiv\frac{n}{k} \mo{\lambda}.\]
\NFolio{K20}{27}This determination does indeed satisfy the congruence \(m_k+m_\mu-m_\nu\equiv 0\) for every value of the numbers \(k\) and \(r\). Hence we have the remarkable theorem: \emph{If \(f(\alpha)\) is a prime complex factor of the number \(p\) whose norm is the number \(p\) itself, then}
\[(\alpha,x)^{\lambda}=\pm\alpha^{k}f(\alpha)^{m_1}f(\alpha^{2})^{m_2}f(\alpha^{3})^{m_3}\ldots f(\alpha^{\lambda-1})^{m_{\lambda-1}},\tag{C}\]
\emph{and the exponents \(m_1\), \(m_2\), \(m_3\)} etc., \emph{are determined as the least positive numbers which, when multiplied by the exponents of the powers of the root \(\alpha\) to which they belong, all become congruent to the same number for the modulus \(\lambda\).} By choosing a different imaginary root of the equation \(\alpha^{\lambda}=1\), we can also denote the prime complex number \(f(\alpha)\) by \(f(\alpha^{r})\). Here \(r\) is an arbitrary integer, and if we choose it so that \(nr\equiv 1 \mo{\lambda}\), the exponents \(m_1\), \(m_2\), \(m_3\), etc., are determined no longer by the congruence \(m_k\equiv\frac{n}{k}\) but by the simpler congruence \(m_k\equiv\frac{1}{k} \mo{\lambda}\). Besides, since they must all be smaller than \(\lambda\), nothing is left undetermined except the root \(\alpha\), to be chosen from all the imaginary roots of the equation \(\alpha^{\lambda}=1\), and the simple unit \(\pm\alpha^{k}\) by which the product is multiplied. Thus the representation of the form \((\alpha,x)^{\lambda}\), which is at the heart of the division of the circle, has been brought to its simplest form for all numbers \(p\) that can be split into \(\lambda-1\) conjugate complex factors. All the difficulties and longer calculations have been reduced to finding the prime complex factors of the number \(p=m\lambda+1\), which is easily done with the help of the methods given above. Since the number \(f(\alpha)\) whose norm is \(p\), provided such a number really exists, is not completely determined but can always be given in infinitely many different ways, one might wonder which of these numbers should be taken, were it not for this property of the product, that it is always the same for all these different numbers. This is easily proved with the help of the theorems of the fourth section. For if \(f(\alpha)\) is one of the numbers whose norm is \(p\), we have proved that all the others are included in the form \(f(\alpha)\varphi(\alpha)\), in which \(\varphi(\alpha)\) is a complex unit. If, then, we substitute \(f(\alpha)\varphi(\alpha)\) for \(f(\alpha)\) in formula \((C)\), the additional factor is
\[\varphi(\alpha)^{m_1}\varphi(\alpha^{2})^{m_2}\varphi(\alpha^{3})^{m_3}\ldots\varphi(\alpha^{\lambda-1})^{m_{\lambda-1}}=\Phi(\alpha).\]
Multiplying this unit \(\Phi(\alpha)\) by its reciprocal \(\Phi(\alpha^{-1})\) gives, because \(m_1+m_{\lambda-1}=\lambda\), \(m_2+m_{\lambda-2}=\lambda\), etc.,
\[\Phi(\alpha)\Phi(\alpha^{-1})=(\varphi(\alpha)\varphi(\alpha^{2})\varphi(\alpha^{3})\ldots\varphi(\alpha^{\lambda-1}))^{\lambda}=1.\]
\NFolio{K20}{28}But a complex unit that gives real unity when multiplied by its reciprocal is equal to a simple unit \(\pm\alpha^{n}\). Thus, since \(\Phi(\alpha)=\pm\alpha^{n}\), we see that substituting other complex numbers \(f(\alpha)\) that satisfy the equation \(Nf(\alpha)=p\) can make only one change in formula \((C)\), and a slight one: it can replace the factor \(\alpha^{k}\) by any other root of the equation \(\alpha^{\lambda}=1\).

To get a better sense of the true character of the method explained in this section, let us look at the one \Sp{the celebrated Gauss} used in the seventh section of the Disquisitiones arithmeticae, § 358, where he treated the case \(\lambda=3\) with the greatest ingenuity. There he reduced the whole matter to putting the number \(4p\) into the form \(t^{2}+27u^{2}\), and when he had reached that point, he considered the problem solved in every respect. Similarly, with our method the number \(p\) must be put into a certain form of degree \(\lambda-1\) in just as many indeterminates. Once that is done, all the difficulties are removed. For since the norm is a certain form of degree \(\lambda-1\) in \(\lambda-1\) indeterminates, finding such a prime complex factor of the number \(p\) is the same as putting this number into the form in question. If all primes \(p\) of the form \(m\lambda+1\) could be put into this form, or, what amounts to the same thing, if they could be broken up into \(\lambda-1\) conjugate complex factors, the greater part of the whole theory of the division of the circle would be complete. But since not all numbers \(p\) admit representation by that form, it remains to find for them as well the particular form of the expression \((\alpha,x)^{\lambda}\). This matter, however, is beset by the greatest difficulties, and it will take much labor from learned men to overcome them.

\selectlanguage{english}\frenchspacing
\UnitStart{5}{PAPER 5}{5. Divisors of certain forms of numbers (1846)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 30 (1846), no.~7, pp.~107--116}
\PaperTitle{On the Divisors of Certain Forms of Numbers Arising from the Theory of Cyclotomy}
\NFolio{K23}{107}\Center{(By Dr. \Name{E. E. Kummer}, Professor at the University of Breslau.)}
\noindent If the imaginary roots of the equation \(x^{p}=1\), where \(p\) is a prime, are divided into periods, namely into \(e\) periods of \(f\) terms each when \(p-1=e\cdot f\), then, as is well known, the periods are the roots of an algebraic equation of degree \(e\) in which the coefficient of the highest term is one and all the other coefficients are integers. If \(x\) is any imaginary root of the equation \(x^{p}=1\) and \(g\) is a primitive root for the prime \(p\), then these periods, which we will denote briefly by \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{e-1}\), have the following values:
\[\begin{array}{llllll} \eta&=x&+x^{g^{e}}&+x^{g^{2e}}&+\ldots&+x^{g^{(f-1)e}},\\ \eta_1&=x^{g}&+x^{g^{e+1}}&+x^{g^{2e+1}}&+\ldots&+x^{g^{(f-1)e+1}},\\ \hdotsfor{6}\\ \eta_{e-1}&=x^{g^{e-1}}&+x^{g^{2e-1}}&+x^{g^{3e-1}}&+\ldots&+x^{g^{fe-1}}. \end{array}\]
If we now set
\[\varphi(y)=(y-\eta)(y-\eta_1)(y-\eta_2)\ldots(y-\eta_{e-1}),\]
we also have
\[\varphi(y)=y^{e}+a_1y^{e-1}+a_2y^{e-2}+\ldots+a_{e-1}y+a_e,\]
where \(a_1\), \(a_2\), \(a_3\), \(\ldots\) \(a_e\) are integers that can be determined in each particular case. We will now treat this polynomial \(\varphi(y)\) of degree \(e\) as a form in which certain numbers can be represented, and in particular investigate what divisors this form can have. For this purpose we will use congruences that involve not only real integers but also the irrational, often imaginary periods \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{e-1}\), so we must first establish what these congruences are to mean. As is well known, any polynomial in these periods with integer coefficients can be put in the linear form \(c\eta+c_1\eta_1+c_2\eta_2+\ldots+c_{e-1}\eta_{e-1}\), and in only one way. For our present purpose, then, we will \NFolio{K23}{108}extend the notion of congruence by calling two polynomials in the periods congruent for the modulus \(q\), which is to be an integer, if, after their difference has been put in the form \(c\eta+c_1\eta_1+\ldots+c_{e-1}\eta_{e-1}\), all the coefficients \(c\), \(c_1\), \(c_2\), \(\ldots\), \(c_{e-1}\) are divisible by \(q\). By this definition, just as in ordinary congruences, we can drop all terms that contain the modulus \(q\) as a factor; we can likewise add, subtract, and multiply these congruences and raise them to powers.

We start from the familiar theorem that if \(q\) is a prime, the coefficients \(b_1\), \(b_2\), \(\ldots\) \(b_{q-1}\) of the expanded product
\[z(z-1)(z-2)\ldots(z-q+1)=z^{q}-b_1z^{q-1}+b_2z^{q-2}-\ldots+b_{q-1}z\]
are all divisible by \(q\), except for the last one, \(b_{q-1}\), which leaves the residue \(-1\) when divided by \(q\). For at every value of \(z\) this product, as a product of \(q\) consecutive integers, is divisible by \(q\), so we also have
\[z^{q}-b_1z^{q-1}+b_2z^{q-2}-\ldots+b_{q-1}z\equiv 0 \Mo{q},\]
and since by \Name{Fermat}'s theorem \(z^{q}\equiv z\), we also have
\[-b_1z^{q-1}+b_2z^{q-2}-\ldots+(b_{q-1}+1)z\equiv 0 \Mo{q}.\]
But this congruence of degree \(q-1\) cannot have \(q\) distinct roots. It must therefore hold identically, from which it follows that \(b_1\equiv b_2\equiv b_3\equiv\ldots\equiv b_{q-2}\equiv b_{q-1}+1\equiv 0 \Mo{q}\).

If we now take \(z=y-\eta_k\) in the equation above and leave out the terms divisible by \(q\), we get the congruence
\[\begin{gathered} (y-\eta_k)(y-1-\eta_k)(y-2-\eta_k)\ldots(y-q+1-\eta_k)\\ \equiv(y-\eta_k)^{q}-(y-\eta_k) \Mo{q}. \end{gathered}\tag{A.}\]
In the binomial expansion of a \(q\)th power, as is well known, if \(q\) is a prime, all the terms except the first and last are divisible by \(q\), so \((y-\eta_k)^{q}\equiv y^{q}-\eta_k^{q}\). Further, \(\eta_k\) is a polynomial of \(f\) terms, and when such a polynomial is raised to the \(q\)th power, the coefficients of all the terms are divisible by \(q\) except those of the \(q\)th powers of the individual \(f\) terms. Thus
\[\eta_k^{q}\equiv x^{qg^{k}}+x^{qg^{e+k}}+x^{qg^{2e+k}}+\ldots+x^{qg^{(f-1)e+k}} \Mo{q},\]
and if \(q\equiv g^{r} \Mo{p}\), we accordingly have
\[\eta_k^{q}\equiv\eta_{r+k} \Mo{q};\]
\NFolio{K23}{109}in the special case where \(q=p\), however, we have
\[\eta_k^{p}\equiv f \Mo{p}.\]
The congruence \((y-\eta_k)^{q}\equiv y^{q}-\eta_k^{q} \Mo{q}\) thus becomes \((y-\eta_k)^{q}\equiv y-\eta_{k+r} \Mo{q}\) in general, and in the special case \(q=p\) it gives \((y-\eta_k)^{p}\equiv y-f \Mo{p}\).

If we now give \(k\) the values \(0\), \(1\), \(2\), \(\ldots\) \(e-1\) in succession and form the product, we get
\[(\varphi(y))^{p}\equiv(y-f)^{e} \Mo{p},\]
from which it follows that \(\varphi(y)\) has the factor \(p\) for \(y\equiv f\) but for no other value of \(y\); or that the congruence \(\varphi(y)\equiv 0 \Mo{p}\) always has a real root, namely \(y=f=\frac{p-1}{e}\).

We now return to the general prime factor \(q\), for which \(q\equiv g^{r} \Mo{p}\). By the congruence \((y-\eta_k)^{q}\equiv y-\eta_{k+r}\), congruence \((A.)\) becomes
\[(y-\eta_k)(y-1-\eta_k)(y-2-\eta_k)\ldots(y-q+1-\eta_k)\equiv\eta_k-\eta_{k+r} \Mo{q}.\tag{B.}\]
Two cases must be considered separately: first, when \(r\) is divisible by \(e\), and second, when it is not. If \(r\) is divisible by \(e\), then \(\eta_k=\eta_{k+r}\), so
\[(y-\eta_k)(y-1-\eta_k)(y-2-\eta_k)\ldots(y-q+1-\eta_k)\equiv 0 \Mo{q}.\]
If we now set \(k=0\), \(1\), \(2\), \(\ldots\) \(e-1\) in turn and form the product of all these congruences, we get
\[\varphi(y)\varphi(y-1)\varphi(y-2)\ldots\varphi(y-q+1)\equiv 0 \Mo{q^{e}}.\]
Thus \(e\) of these factors must always be divisible by \(q\), or some of them must contain the factor \(q\) more than once, if \(q\equiv g^{r} \Mo{p}\) and \(r\) is divisible by \(e\), that is, if \(q\) is an \(e\)th power residue of the prime \(p\). This gives us the following theorem:

``Every prime that is an \(e\)th power residue of \(p\) is a divisor of the form \(\varphi(y)\); or, to put it another way, if the modulus \(q\) is a prime and also an \(e\)th power residue of \(p\), the congruence \(\varphi(y)\equiv 0 \Mo{q}\) always has \(e\) real roots, some of which may coincide in special cases.''

\noindent The special case in which the periods have one term each, and so are the imaginary roots of the equation \(x^{p}=1\) themselves, gives the familiar result that the congruence \(x^{p-1}+x^{p-2}+x^{p-3}+\ldots+x+1\equiv 0 \Mo{q}\) always has \(p-1\) real roots \NFolio{K23}{110}when the prime \(q\) is a \(p-1\)th power residue of \(p\), that is, when \(q=2mp+1\).

Now that we have shown that all primes that are \(e\)th power residues of \(p\) are divisors of the form \(\varphi(y)\), the second question is whether this form can have any other divisors besides those already named and the divisor \(p\). So let \(q\equiv g^{r} \Mo{p}\) again, but let \(r\) not be divisible by \(e\). In this case, if we set \(k=0\), \(1\), \(2\), \(\ldots\) \(e-1\) in turn and form the product, congruence \((B.)\) gives
\[\varphi(y)\varphi(y-1)\varphi(y-2)\ldots\varphi(y-q+1)\equiv P \Mo{q},\]
where
\[P=(\eta-\eta_r)(\eta_1-\eta_{r+1})(\eta_2-\eta_{r+2})\ldots(\eta_{e-1}-\eta_{r+e-1}).\]

As a symmetric function of all the periods, \(P\) is an integer. For given \(p\) and \(e\), this number, even if we allow all the different values of \(r\), can contain only a finite, definite, and comparatively very small number of distinct prime factors. And since \(\varphi(y)\) cannot contain any prime factors of the kind in question except those that also occur in \(P\), it follows that \(\varphi(y)\) can contain prime factors that are not \(e\)th power residues of \(p\) only exceptionally, and their number is always limited. To examine more closely when such exceptional prime factors of \(P\), and hence of \(\varphi(y)\), can occur, we use the congruence
\[(\eta_k-\eta_{r+k})^{q}\equiv\eta_{k+r}-\eta_{k+2r} \Mo{q},\]
which is plainly correct by the principles laid down above. Raising both sides of this congruence repeatedly to the \(q\)th power gives the more general congruence
\[(\eta_k-\eta_{r+k})^{q^{h}}\equiv\eta_{hr+k}-\eta_{(h+1)r+k} \Mo{q}.\tag{C.}\]
If we put \(h=0\), \(1\), \(2\), \(\ldots\) \(e-1\) in turn and form the product, we get
\[(\eta_k-\eta_{r+k})^{1+q+q^{2}+\ldots+q^{e-1}}\equiv(\eta_k-\eta_{r+k})(\eta_{r+k}-\eta_{2r+k})\ldots(\eta_{(e-1)r+k}-\eta_{er+k}) \Mo{q}.\]
Now if \(r\) has no factor in common with \(e\), the indices of the periods \(k\), \(r+k\), \(2r+k\), \(\ldots\) \((e-1)r+k\), taken in a different order, are congruent to the indices \(0\), \(1\), \(2\), \(\ldots\) \(e-1\) for the modulus \(e\). The product on the right is therefore none other than the product \(P\), and since by hypothesis \(P\) is to be divisible by \(q\), we have
\[(\eta_k-\eta_{r+k})^{1+q+q^{2}+\ldots+q^{e-1}}\equiv 0 \Mo{q}.\]
\NFolio{K23}{111}If we now raise this to the power \(q-1\), we have
\[(\eta_k-\eta_{r+k})^{q^{e}-1}\equiv 0 \Mo{q},\]
and if we multiply by \(\eta_k-\eta_{r+k}\), we have
\[(\eta_k-\eta_{k+r})^{q^{e}}\equiv 0 \Mo{q},\]
from which by congruence \((C.)\) it follows that
\[\eta_k-\eta_{r+k}\equiv 0 \Mo{q},\]
which is impossible. Thus the product \(P\) has no prime factor \(q\) such that \(q\equiv g^{r} \Mo{p}\) with \(r\) having no factor in common with \(e\). For the case in which \(e\) is prime, then, we have the following theorem:

``If the degree \(e\) of the form \(\varphi(y)\) is a prime, then, apart from the divisor \(p\), the form has only divisors that are \(e\)th power residues of \(p\).''

\noindent But if the degree of the form \(\varphi(y)\) is not a prime, the result we have found can be stated as follows.

``Apart from the divisor \(p\), the form \(\varphi(y)\) in general has only primes that are \(e\)th power residues of \(p\) as divisors. It can, however, also have a finite, definite number of other divisors, which, if \(e\) has the divisors \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) other than one, must be \(\alpha\)th or \(\beta\)th or \(\gamma\)th power residues of \(p\).''

The conditions under which \(\varphi(y)\) has such special divisors that are not \(e\)th power residues can be stated a little more precisely. For if the greatest common divisor of \(r\) and \(e\) is \(\alpha\), and \(r=r'\alpha\), \(e=e'\alpha\), put \(h=0\), \(1\), \(2\), \(\ldots\) \(e'-1\) in turn in congruence \((C.)\) and form the product of the resulting congruences:
\[(\eta_k-\eta_{r+k})^{1+q+q^{2}+\ldots+q^{e'-1}}\equiv(\eta_k-\eta_{r+k})(\eta_{r+k}-\eta_{2r+k})\ldots(\eta_{(e'-1)r+k}-\eta_{e'r+k}).\]
If we next give \(k\) the values \(0\), \(1\), \(2\), \(\ldots\) \(\alpha-1\) and form the product, the product on the right becomes equal to \(P\). This is immediately clear once we notice that the numbers of the form \(hr+k\) for \(h=0\), \(1\), \(2\), \(\ldots\) \(e'-1\) and \(k=0\), \(1\), \(2\), \(\ldots\) \(\alpha-1\), when \(r=r'\alpha\) and \(e=e'\alpha\), give all the residues \(0\), \(1\), \(2\), \(3\), \(\ldots\) \(e-1\) for the modulus \(e\). Since \(P\) is to be divisible by \(q\), we therefore have
\[\{(\eta-\eta_r)(\eta_1-\eta_{r+1})\ldots(\eta_{\alpha-1}-\eta_{\alpha+r-1})\}^{1+q+q^{2}+\ldots+q^{e'-1}}\equiv 0 \Mo{q}.\]
Raising this again to the power \(q-1\) and multiplying by \((\eta-\eta_r)(\eta_1-\eta_{r+1})\ldots(\eta_{\alpha-1}-\eta_{\alpha+r-1})\) gives
\[\{(\eta-\eta_r)(\eta_1-\eta_{r+1})\ldots(\eta_{\alpha-1}-\eta_{\alpha+r-1})\}^{q^{e'}}\equiv 0 \Mo{q},\]
\NFolio{K23}{112}which by congruence \((C.)\) takes the following simpler form:
\[(\eta-\eta_r)(\eta_1-\eta_{r+1})\ldots(\eta_{\alpha-1}-\eta_{\alpha+r-1})\equiv 0 \Mo{q}.\]
So the first \(\alpha\) factors of the product \(P\) must already contain the factor \(q\) for \(P\) or \(\varphi(y)\) to be able to contain it. This restrictive condition might lead us to suspect that such exceptional factors that are not \(e\)th power residues cannot occur at all, even when \(e\) is a composite number. But the following simple example shows that this is not so, and that such factors really do occur. Taking \(p=109\), \(e=6\), we get by familiar methods
\[\varphi(y)=y^{6}+y^{5}-45y^{4}-10y^{3}+135y^{2}+9y-27,\]
from which we can easily calculate the following values of \(\varphi(y)\) for \(y=0\), \(1\), \(2\), \(3\), \(4\), \(5\): \(\varphi(0)=-3^{3}\); \(\varphi(1)=2^{6}\); \(\varphi(2)=-173\); \(\varphi(3)=-2^{6}\cdot 3^{3}\); \(\varphi(4)=-4871\); \(\varphi(5)=-2^{6}\cdot 113\). The divisors \(2\) and \(3\) that occur here are not \(6\)th power residues of \(109\), so they are such exceptional divisors; and \(2\) is a cubic residue and \(3\) a quadratic residue of \(109\), which agrees very well with the theorem found above. Incidentally, \(2\) and \(3\) are in this case the only prime factors of \(\varphi(y)\) that are not sixth power residues.

We now show that in two important special cases such factors that are not \(e\)th power residues of \(p\) can never occur: namely, when the periods have one term and when they have two terms. If \(e=p-1\) and \(f=1\), then \(\eta=x\), \(\eta_1=x^{g}\), \(\eta_2=x^{g^{2}}\), etc.; thus
\[P=(x-x^{g})(x^{g}-x^{g^{2}})\ldots(x^{g^{p-2}}-x^{g^{p-1}}),\]
and if we take out \(x\) from the first factor, \(x^{g}\) from the second, \(x^{g^{2}}\) from the third, etc., this becomes
\[P=(1-x^{g-1})(1-x^{g(g-1)})\ldots(1-x^{g^{p-2}(g-1)}).\]
And since
\[(z-x^{m})(z-x^{mg})\ldots(z-x^{m\cdot g^{p-2}})=z^{p-1}+z^{p-2}+\ldots+ z+1,\]
taking \(z=1\) and \(m=g-1\) gives
\[P=p.\]
Since \(P\) has no factor other than \(p\), the familiar theorem follows: apart from the divisor \NFolio{K23}{113}\(p\), the form \(y^{p-1}+y^{p-2}+\ldots+y+1\) can contain only divisors that are \(p-1\)th power residues of \(p\), whose linear form is therefore \(q=2mp+1\).

Further, if the periods have two terms, so that \(e=\frac{1}{2}(p-1)\) and \(f=2\), then \(\eta=x+x^{-1}\), \(\eta_1=x^{g}+x^{-g}\), \(\eta_2=x^{g^{2}}+x^{-g^{2}}\), etc., and for this case, as is well known, we have
\[\varphi(y)=y^{e}+y^{e-1}-\frac{e-1}{1}y^{e-2}-\frac{e-2}{1}y^{e-3}+\frac{(e-2)(e-3)}{1\cdot 2}y^{e-4}+\frac{(e-3)(e-4)}{1\cdot 2}y^{e-5}-\ldots.\]
Further, we have
\[\eta_k-\eta_{r+k}=x^{g^{k}}+x^{-g^{k}}-x^{g^{r+k}}-x^{-g^{r+k}},\]
which factors as follows:
\[\eta_k-\eta_{r+k}=x^{g^{k}}(1-x^{(g^{r}-1)g^{k}})(1-x^{-(g^{r}+1)g^{k}}).\]
Giving \(k\) the values \(0\), \(1\), \(2\), \(\ldots\) \(p-2\) and forming the product, we readily get
\[P^{2}=p^{2}, \text{ so } P=\pm p.\]
In this case, then, \(P\) likewise has no divisor other than \(p\), from which it follows that the form
\[\varphi(y)=y^{e}+y^{e-1}-\frac{e-1}{1}y^{e-2}-\frac{e-2}{1}y^{e-3}+\ldots\]
has, apart from the divisor \(p\), only divisors that are \(\frac{1}{2}(p-1)\)th power residues of \(p\), hence of the form \(2mp\pm 1\).

\ShortRule
The same method used above for the form \(\varphi(y)\) gives, in much the same way, the prime factors of a far more general and very remarkable form of degree \(e\) in \(e\) indeterminates. For if we multiply together the following corresponding linear functions of the periods,
\[\begin{array}{llllll} F(\eta)&=z\eta&+z_1\eta_1&+z_2\eta_2&+\ldots&+z_{e-1}\eta_{e-1},\\ F(\eta_1)&=z\eta_1&+z_1\eta_2&+z_2\eta_3&+\ldots&+z_{e-1}\eta,\\ \hdotsfor{6}\\ F(\eta_{e-1})&=z\eta_{e-1}&+z_1\eta&+z_2\eta_1&+\ldots&+z_{e-1}\eta_{e-2} \end{array},\]
their product
\[\Psi=F(\eta)F(\eta_1)F(\eta_2)\ldots F(\eta_{e-1})\]
is a homogeneous form of degree \(e\) in the \(e\) indeterminates \(z\), \(z_1\), \(z_2\), \(\ldots\) \(z_{e-1}\), with integer coefficients. This form, as we will show \NFolio{K23}{114}in a moment, agrees exactly in its divisors with the more special form \(\varphi(y)\) investigated above. We first prove the following theorem:

``Every prime \(q\) that is an \(e\)th power residue of \(p\), as well as \(p\) itself, is a divisor of the form \(\Psi\).''

We first examine the divisor \(p\). On the same principles as before, we have
\[F(\eta_k)^{p}\equiv(z+z_1+z_2+\ldots+z_{e-1})f. \Mon{p},\]
so if the indeterminates \(z\), \(z_1\), \(z_2\), \(\ldots\) \(z_{e-1}\) are chosen so that their sum is divisible by \(p\), then \(F(\eta_k)^{p}\equiv 0 \Mo{p}\); and if we put \(k=0\), \(1\), \(2\), \(\ldots\) \(e-1\) and multiply these congruences together, we get \(\Psi^{p}\equiv 0 \Mo{p}\), and hence also \(\Psi\equiv 0 \Mo{p}\). So \(p\) is a divisor of the form \(\Psi\).

To prove next that every prime \(q\) that is an \(e\)th power residue of \(p\) is also always a divisor of \(\Psi\), I express the second period \(\eta_1\) as a polynomial in the first period \(\eta\), which, as is well known, is always possible. Let \(\eta_1=\Theta(\eta)\); then \(\eta_2=\Theta\Theta(\eta)\), \(\eta_3=\Theta\Theta\Theta(\eta)\), etc. Now replace \(\eta\) by an indeterminate quantity \(y\) and form the expression
\[F(y)\cdot F(\Theta y)\cdot F(\Theta\Theta y)\ldots F(\Theta^{(e-1)}y)-\Psi,\]
which will be a polynomial in \(y\). It plainly vanishes when we take \(y=\eta\) or \(y=\eta_1\) or \(y=\eta_2\), etc., and must therefore contain the factor \((y-\eta)(y-\eta_1)(y-\eta_2)\ldots(y-\eta_{e-1})\), which we denoted above by \(\varphi(y)\). Thus
\[F(y)F(\Theta y)F(\Theta\Theta y)\ldots F(\Theta^{(e-1)}y)-\Psi=\varphi(y)\cdot\Phi,\]
where \(\Phi\) too denotes a polynomial in \(y\). If we now take for \(y\) any root of the congruence \(\varphi(y)\equiv 0 \Mo{q}\) (which, if \(q\) is an \(e\)th power residue of \(p\), always has \(e\) real roots, as we showed above), we have
\[F(y)F(\Theta y)F(\Theta\Theta y)\ldots F(\Theta^{(e-1)}y)\equiv\Psi \Mo{q}.\]
So if any factor of this product becomes divisible by \(q\), then \(\Psi\) too is always divisible by \(q\). The indeterminates \(z\), \(z_1\), \(z_2\), \(\ldots\) \(z_{e-1}\) can therefore always be chosen so that the form \(\Psi\) has the divisor \(q\). The way to choose them is simply this: after substituting in
\[F(\eta)=z\eta+z_1\eta_1+z_2\eta_2+\ldots+z_{e-1}\eta_{e-1}\]
for \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{e-1}\) not the roots of the equation \(\varphi(y)=0\) any longer, \NFolio{K23}{115}but the roots of the congruence \(\varphi(y)\equiv 0 \Mo{q}\), taken in the proper order, we must have \(F(\eta)\equiv 0 \Mo{q}\).

The prime factors that are \(e\)th power residues of \(p\) are the main divisors of the form \(\Psi\) here too, and besides these, certain others occur only as exceptions. We will now look more closely at the conditions for these exceptions. Let \(q\) be a prime such that \(q\equiv g^{r} \Mo{p}\) and \(r\) is not divisible by \(e\). Then
\[F(\eta)^{q}\equiv F(\eta_r) \Mo{q}.\]
Raising this repeatedly to the power \(q\) gives
\[F(\eta)^{q^{h}}\equiv F(\eta_{hr}) \Mo{q}.\]
If we put \(h=0\), \(1\), \(2\), \(3\), \(\ldots\) \(e-1\) in turn and multiply the resulting congruences together, we get
\[F(\eta)^{1+q+q^{2}+\ldots+q^{e-1}}\equiv F(\eta)F(\eta_r)F(\eta_{2r})\ldots F(\eta_{(e-1)r}) \Mo{q}.\]
Now if \(r\) and \(e\) have no common factor, the indices \(0\), \(r\), \(2r\), \(3r\), \(\ldots\) \((e-1)r\), in a different order, are congruent to the indices \(0\), \(1\), \(2\), \(\ldots\) \(e-1\) for the modulus \(e\), so the product on the right is equal to \(\Psi\). If \(\Psi\) is to contain the divisor \(q\), it follows that we must have
\[F(\eta)^{1+q+q^{2}+\ldots+q^{e-1}}\equiv 0 \Mo{q},\]
from which, just as above, it follows that \(F(\eta)\equiv 0 \Mo{q}\). But for \(F(\eta)\) to be divisible by \(q\), all the individual coefficients of the periods, that is, the indeterminates \(z\), \(z_1\), \(z_2\), \(\ldots\) \(z_{e-1}\), must be divisible by \(q\). This gives us the following theorem:

``If the indeterminates of the form \(\Psi\) do not all have a common factor, then apart from the divisor \(p\) this form contains only prime factors that are \(e\)th power residues of \(p\); or, if \(e\) has the divisors \(\alpha\), \(\beta\), \(\gamma\), \(\ldots\) other than one, the form may also contain prime factors that are \(\alpha\)th or \(\beta\)th or \(\gamma\)th \(\ldots\) power residues of \(p\).''

\noindent This also gives the following corollary:

``If the indeterminates of the form \(\Psi\) do not all contain a common factor, and the degree \(e\) of this form is a prime, then apart from the divisor \(p\) it contains only divisors that are \(e\)th power residues of \(p\).''

If \(e\) is not a prime, but \(\alpha\) is a divisor of \(e\), let \(q\equiv g^{r} \Mo{p}\), and let \(\alpha\) be the greatest common divisor of \(r\) and \(e\), so that \(r= r'\alpha\) and \NFolio{K23}{116}\(e=e'\alpha\). In this case, by the congruence
\[F(\eta_k)^{q^{h}}\equiv F(\eta_{rh+k}) \Mo{q},\]
if we put \(h=0\), \(1\), \(2\), \(\ldots\) \(e'-1\) in turn and then give \(k\) the values \(0\), \(1\), \(2\), \(\ldots\) \(\alpha-1\) for each of these values of \(h\), we have
\[\{F(\eta)F(\eta_1)F(\eta_2)\ldots F(\eta_{\alpha-1})\}^{1+q+q^{2}+\ldots+q^{e'-1}}\equiv\Psi \Mo{q};\]
for the product on the right is plainly equal to \(\Psi\), since for the indicated values of \(h\) and \(k\), \(hr+k\) takes values congruent to all the numbers \(0\), \(1\), \(2\), \(\ldots\) \(e-1\) for the modulus \(e\). If \(\Psi\) is to have the factor \(q\), it follows that we must have
\[\{F(\eta)F(\eta_1)\ldots F(\eta_{\alpha-1})\}^{1+q+q^{2}+\ldots+q^{e'-1}}\equiv 0 \Mo{q},\]
from which we readily infer that we must also have
\[F(\eta)F(\eta_1)F(\eta_2)\ldots F(\eta_{\alpha-1})\equiv 0 \Mo{q}.\]
Thus if \(\Psi\) is to have a prime factor \(q\) that is not an \(e\)th power residue but only an \(\alpha\)th power residue of \(p\), where \(\alpha\) is a divisor of \(e\), the product of the first \(\alpha\) factors of \(\Psi\) must always already contain this factor \(q\).

\selectlanguage{english}\frenchspacing
\UnitStart{6}{PAPER 6}{6. On the theory of complex numbers (1847)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 35 (1847), no.~15, pp.~319--326}
\PaperTitle{On the Theory of Complex Numbers}
\NFolio{K21}{319}\Center{(By Professor \Name{Kummer} in Breslau.)}
\Center{(Extract from the Reports of the Royal Academy of Sciences in Berlin for March 1846.)}
\noindent I have succeeded in completing and simplifying the theory of those complex numbers that are formed from higher roots of unity and that, as is well known, play an important part in cyclotomy and in the theory of power residues and of forms of higher degree. I have done so by introducing imaginary divisors of a special kind, which I call \emph{ideal complex numbers}; I take the liberty of giving a brief account of them here.

If \(\alpha\) is an imaginary root of the equation \(\alpha^{\lambda}=1\), \(\lambda\) is a prime, and \(a\), \(a_1\), \(a_2\), etc. are integers, then \(f(\alpha)=a+a_1\alpha+a_2\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\) is a complex integer. Such a complex number can either be decomposed into factors of the same kind or not. In the first case it is a composite number; in the second it has until now been called a complex prime. But I have now noticed that even if \(f(\alpha)\) cannot in any way be decomposed into complex factors, it does not on that account alone have the true nature of a complex prime, for it usually lacks the very first and most important property of primes: namely, that the product of two primes is divisible by no prime distinct from them. Rather, although such numbers \(f(\alpha)\) cannot be decomposed into complex factors, they still have the nature of composite numbers; but their factors are then not actual complex numbers, but \emph{ideal complex numbers}. The same simple idea underlies the introduction of such ideal complex numbers as underlies the introduction of imaginary formulas in algebra and analysis, especially in the decomposition of polynomials into their simplest factors, the linear ones. And it was the very same need that first led \Name{Gauss} to introduce complex numbers of the form \(a+b\sqrt{-1}\) in his investigations of biquadratic residues (since here all prime factors of the form \(4m+1\) have the nature of composite numbers).

\NFolio{K21}{320}To arrive, then, at a precise definition of the true (usually ideal) prime factors of complex numbers, it was necessary to find the properties of the prime factors of complex numbers that hold under all circumstances and are quite independent of whether an actual decomposition happens to be possible. It is rather like speaking in geometry of the common chord of two circles even when the circles do not intersect, and looking for an actual definition of this ideal common chord that fits all positions of the circles. There are several such enduring properties of complex numbers that can serve as definitions of the ideal prime factors; they all come down to the same result, and I have chosen one of them as the simplest and most general.

If \(p\) is a prime of the form \(m\lambda+1\), it can in many cases be represented as a product of the following \(\lambda-1\) complex factors: \(p=f(\alpha)\cdot f(\alpha^{2})\cdot f(\alpha^{3})\ldots f(\alpha^{\lambda-1})\); but where decomposition into actual complex prime factors is not possible, the ideal prime factors are to step in and do it. If \(f(\alpha)\) is an actual complex number and a prime factor of \(p\), it has the property that when a particular congruence root of \(\xi^{\lambda}\equiv 1, \mo{p}\) is substituted for the root of the equation \(\alpha^{\lambda}=1\), then \(f(\xi)\equiv 0, \mo{p}\). Thus if any complex number \(\Phi(\alpha)\) contains the prime factor \(f(\alpha)\), we also have \(\Phi(\xi)\equiv 0, \mo{p}\); and conversely, if \(\Phi(\xi)\equiv 0, \mo{p}\) and \(p\) can be decomposed into \(\lambda-1\) complex prime factors, then \(\Phi(\alpha)\) contains the prime factor \(f(\alpha)\). Now the property \(\Phi(\xi)\equiv 0, \mo{p}\) in itself does not depend at all on whether the number \(p\) can be decomposed into \(\lambda-1\) prime factors. It can therefore serve as a definition: we stipulate that the complex number \(\Phi(\alpha)\) contains the ideal prime factor of \(p\) belonging to \(\alpha=\xi\) if \(\Phi(\xi)\equiv 0, \mo{p}\). Each of the \(\lambda-1\) complex prime factors of \(p\) is thus replaced by a congruence condition. This is enough to show that the complex prime factors, whether actual or only ideal, give complex numbers the same definite character. But we do not use the congruence conditions in the form given here as definitions of the ideal prime factors, because they would not suffice to represent several equal ideal prime factors occurring in a complex number, and because they would be too restricted, giving ideal prime factors only for the real primes of the form \(m\lambda+1\).

\NFolio{K21}{321}Every prime factor of a complex number is always also a prime factor of some real prime \(q\), and the nature of the ideal prime factors depends in particular on the exponent to which \(q\) belongs for the modulus \(\lambda\). Let this exponent be \(f\), so that \(q^{f}\equiv 1, \mo{\lambda}\) and \(\lambda-1=e\cdot f\). Such a prime \(q\) can never be decomposed into more than \(e\) complex prime factors, which, when this decomposition can actually be carried out, can be represented as linear functions of the \(e\) periods of \(f\) terms each. I denote these periods of the roots of the equation \(\alpha^{\lambda}=1\) by \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{e-1}\), in the order in which each goes over into the next when \(\alpha\) is changed to \(\alpha^{\gamma}\), where \(\gamma\) is a primitive root of \(\lambda\). As is well known, the periods are the \(e\) roots of an equation of degree \(e\); and this equation, taken as a congruence for the modulus \(q\), always has \(e\) real congruence roots. I denote them by \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\) and take them in an order corresponding to that of the periods. For this we need, besides the congruence of degree \(e\), some other congruences that are easy to find. Now if we write the complex number \(c'\eta+c_1'\eta_1+c_2'\eta_2+\ldots+c_{e-1}'\eta_{e-1}\) formed from periods briefly as \(\Phi(\eta)\), then among the primes \(q\) belonging to the exponent \(f\) there are always some that can be put in the form
\[q=\Phi(\eta)\Phi(\eta_1)\Phi(\eta_2)\ldots\Phi(\eta_{e-1}),\]
in which none of the \(e\) factors admits any further decomposition either. If we substitute the corresponding congruence roots for the periods, choosing arbitrarily which period is to correspond to a given congruence root, one of the \(e\) prime factors always becomes congruent to zero for the modulus \(q\). Now if any complex number \(f(\alpha)\) contains the prime factor \(\Phi(\eta)\), it will have the property of becoming congruent to zero for the modulus \(q\) when \(\eta=u_k\), \(\eta_1=u_{k+1}\), \(\eta_2=u_{k+2}\), etc. This property (which in fact comprises \(f\) separate congruence conditions that it would take us too far afield to develop here) is an enduring one, even for primes \(q\) that cannot be decomposed into the \(e\) actual complex prime factors. It could therefore be used as a definition of the complex prime factors, but it would have the drawback of not expressing the repeated ideal prime factors present in a complex number.

The definition I have chosen for the ideal complex prime factors agrees in substance with the one just outlined, but is simpler and more general. It rests on the fact that, as I prove separately, one can always find a complex number \(\psi(\eta)\) formed from periods \NFolio{K21}{322}such that \(\psi(\eta)\psi(\eta_1)\psi(\eta_2)\ldots\psi(\eta_{e-1})\) (which is an integer) is divisible by \(q\) but not by \(q^{2}\). This complex number \(\psi(\eta)\) then always has the property stated above, that it becomes congruent to zero, modulo \(q\), when the corresponding congruence roots are substituted for the periods, so that \(\psi(\eta)\equiv 0, \mo{q}\) for \(\eta=u\), \(\eta_1=u_1\), \(\eta_2=u_2\), etc. I now set \(\psi(\eta_1)\psi(\eta_2)\ldots\psi(\eta_{e-1})=\Psi(\eta)\) and define the ideal primes as follows:

If \(f(\alpha)\) has the property that the product \(f(\alpha)\cdot \Psi(\eta_r)\) is divisible by \(q\), we will express this by saying that \(f(\alpha)\) contains the ideal prime factor of \(q\) belonging to \(u=\eta_r\). Further, if \(f(\alpha)\) has the property that \(f(\alpha)(\Psi(\eta_r))^{\mu}\) is divisible by \(q^{\mu}\) but \(f(\alpha)(\Psi(\eta_r))^{\mu+1}\) is not divisible by \(q^{\mu+1}\), this is to mean that \(f(\alpha)\) contains the ideal prime factor of \(q\) belonging to \(u=\eta_r\) exactly \(\mu\) times.

It would take me too far afield here to explain how this definition is connected with and agrees with the ones outlined above, which are given by congruence conditions. I merely note that the condition that \(f(\alpha)\Psi(\eta_r)\) be divisible by \(q\) is entirely equivalent to \(f\) distinct congruence conditions, and that the condition that \(f(\alpha)(\Psi(\eta_r))^{\mu}\) be divisible by \(q^{\mu}\) can always be replaced in full by \(\mu\cdot f\) congruence conditions. The entire theory of ideal complex numbers, which I have already worked out in full and whose main theorems I will give here, justifies both the definition given and the name I have chosen. These main theorems are the following:

The product of two or more complex numbers has exactly the same ideal prime factors as the factors taken together.

If a complex number (occurring as a product of factors) contains all \(e\) prime factors of \(q\), it is also divisible by \(q\) itself. But if any one of these ideal prime factors is missing from it, it is not divisible by \(q\).

If a complex number (in the form of a product) contains all \(e\) ideal prime factors of \(q\), each at least \(\mu\) times, then it is divisible by \(q^{\mu}\).

If \(f(\alpha)\) contains exactly \(m\) ideal prime factors of \(q\), whether they are distinct, partly equal, or all equal, then the norm \(Nf(\alpha)=f(\alpha)f(\alpha^{2})\ldots f(\alpha^{\lambda-1})\) contains exactly the factor \(q^{mf}\).

\NFolio{K21}{323}Every complex number contains only a finite, definite number of ideal prime factors.

Two complex numbers that contain exactly the same ideal prime factors differ only by a complex unit, which can enter as an additional factor.

One complex number is divisible by another if all the ideal prime factors of the divisor are also contained in the dividend; and the quotient contains exactly the excess of the ideal prime factors of the dividend over those of the divisor.

It follows from these theorems that, with the introduction of ideal prime factors, calculating with complex numbers has become just the same as calculating with integers and their real integer prime factors. This settles the complaint I voiced on p. \Go{en-f-K20-18}{18} of the Breslau program for the jubilee of the University of Königsberg: \emph{Maxime dolendum videtur, quod haec numerorum realium virtus, ut in factores primos dissolvi possint, qui pro eodem numero semper iidem sint, non eadem est numerorum complexorum, quae si esset tota haec doctrina, quae magnis adhuc difficultatibus laborat, facile absolvi et ad finem perduci posset. etc.}\Qm{1}\Qt{1}{``It seems most regrettable that this virtue of real numbers, that they can be resolved into prime factors that are always the same for the same number, is not likewise a virtue of complex numbers. If it were, this whole theory, which still labors under great difficulties, could easily be completed and brought to a conclusion. etc.''} We also see that the ideal prime factors unlock the inner nature of complex numbers, make them, as it were, transparent, and show their inner crystalline structure. For if a complex number is given only in the form \(a+a_1\alpha+a_2\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\), there is little we can say about it at first, until through its ideal prime factors (which can always be found completely here by direct methods) we have found its simplest qualitative characteristics, which serve as the foundations of all further investigations in number theory.

As we have seen, the ideal factors of complex numbers occur as factors of actual complex numbers. So ideal factors, when multiplied by suitable others, must always give actual complex numbers as products. Now this question of composing ideal factors into actual complex numbers is of great interest, as I will show from the results I have already found, because it is closely connected with the most important parts of number theory. The two most important results on this question are the following:

\NFolio{K21}{324}There is always a finite, definite number of ideal complex multipliers that are necessary and sufficient to make all possible ideal complex numbers actual\Fn{A proof of this important theorem, though in far less generality and in quite a different form, can be found in the dissertation \emph{De unitatibus complexis}\Qm{2} by \Name{L. Kronecker}, Berlin 1845.}\Qt{2}{``On Complex Units''}.

Every \emph{ideal} complex number has the property that a certain integer power of it becomes an \emph{actual} complex number.

I will go into these two theorems in a little more detail. I call two ideal complex numbers that both become actual complex numbers when multiplied by one and the same ideal number \emph{equivalent}, or say that they belong to the same class, because this investigation of actual and ideal complex numbers is entirely identical with the classification of certain related forms of degree \(\lambda-1\) in \(\lambda-1\) variables. \Name{Dirichlet} has found the main results on these forms but has not yet published them, so I do not know exactly whether his principle of classification agrees precisely with the one that follows from the theory of complex numbers. These investigations also include, as a special case, the theory of forms of degree two in two variables, though only when the determinant is a prime \(\lambda\), and here our classification agrees with \Name{Gauss}'s but not with \Name{Legendre}'s. It also sheds a clearer light on \Name{Gauss}'s classification of forms of degree two, and on the true reason for the distinction between \emph{Aequivalentia propria et impropria}\Qm{3}\Qt{3}{``Proper and improper equivalence''}, which, as there is no denying, always looks somewhat out of place as it appears in the \emph{Disquisitiones arithmeticae}. For when two forms like \(ax^{2}+2bxy+cy^{2}\) and \(ax^{2}-2bxy+cy^{2}\), or \(ax^{2}+2bxy+cy^{2}\) and \(cx^{2}+2bxy+ay^{2}\), are treated there as belonging to different classes, whereas in fact no essential difference between them can be found, and when on the other hand \Name{Gauss}'s classification must still be acknowledged as the one that best fits the nature of the matter, we are forced to regard forms like \(ax^{2}+2bxy+cy^{2}\) and \(ax^{2}-2bxy+cy^{2}\), which really differ from one another only outwardly, merely as representatives of two other, but essentially different, concepts of number theory. These, in truth, are nothing but two different ideal factors belonging to one and the same number. The whole theory of \NFolio{K21}{325}forms of degree two in two variables can, in fact, be treated as a theory of complex numbers of the form \(x+y\sqrt{D}\), and then necessarily leads to ideal complex numbers of the same kind. These in turn are classified in just the same way according to the ideal multipliers that are necessary and sufficient to make them actual complex numbers of the form \(x+y\sqrt{D}\). Agreeing as they do with \Name{Gauss}'s classification, they thus reveal its true basis.

The general investigation of ideal complex numbers bears the closest analogy to the section \emph{De compositione formarum}\Qm{4}\Qt{4}{``On the Composition of Forms''}, which \Name{Gauss} treats in a very difficult way, and the main results that \Name{Gauss} proved for quadratic forms on p. 337 ff. hold for the composition of general ideal complex numbers as well. Here, for every class of ideal numbers there is another class which, when multiplied by it, yields actual complex numbers (the actual complex numbers are the analogue of the \emph{Classis principalis} here). There are also classes here which give actual complex numbers (the \emph{Classis principalis}) when multiplied by themselves, and are therefore \emph{ancipites}; in particular, the \emph{Classis principalis} itself is always a \emph{Classis anceps}. If we take an ideal complex number \(f(\alpha)\) and raise it to successive powers, then by the second of the above theorems we always reach a power that is an actual complex number. If \(h\) is the least number for which \((f(\alpha))^{h}\) is an actual complex number, then \(f(\alpha)\), \((f(\alpha))^{2}\), \((f(\alpha))^{3}\), \(\ldots\) \(f(\alpha)^{h}\) all belong to different classes. It may now happen that these exhaust all the classes there are, especially if \(f(\alpha)\) is suitably chosen. If not, it is easy to prove that the total number of classes is at least always a multiple of \(h\). For the time being I have not gone any deeper into this part of the theory of complex numbers; in particular, I have not yet investigated the actual number of classes, because I have heard in conversation that \Name{Dirichlet} has already found this number, on principles similar to those in his famous papers on quadratic forms. I will only add this one point about the character of ideal complex numbers: by the second of the above theorems, they can always be viewed and represented as particular roots of actual complex numbers, or, in other words, they always take the form \(\sqrt[h]{(\Phi(\alpha))}\), where \(\Phi(\alpha)\) is an actual complex number and \(h\) is an integer.

\NFolio{K21}{326}Of the various applications I have already made of this theory of complex numbers, I will single out only the application to cyclotomy, as it completes what I reported earlier in the program I mentioned. If we set
\[(\alpha,x)=x+\alpha x^{g}+\alpha^{2}x^{g^{2}}+\ldots+\alpha^{p-2}x^{g^{p-2}},\]
where \(\alpha^{\lambda}=1\), \(x^{p}=1\), \(p=m\lambda+1\), and \(g\) is a primitive root of the prime \(p\), then, as is well known, \((\alpha,x)^{\lambda}\) is a complex number independent of \(x\) and formed from the roots of the equation \(\alpha^{\lambda}=1\). In the program mentioned above, on the assumption that \(p\) can be decomposed into \(\lambda-1\) actual complex prime factors, one of which is \(f(\alpha)\), I found the following expression for it:
\[(\alpha,x)^{\lambda}=\pm\alpha^{h}f(\alpha)^{m_1}\cdot f(\alpha^{2})^{m_2}\cdot f(\alpha^{3})^{m_3}\ldots f(\alpha^{\lambda-1})^{m_{\lambda-1}},\]
in which the exponents \(m_1\), \(m_2\), \(m_3\), etc. are determined by the general conditions that \(m_k\) be positive and less than \(\lambda\) and that \(k\cdot m_k\equiv 1, \mo{\lambda}\). Exactly the same simple expression now holds quite generally, as is easy to prove, even when \(f(\alpha)\), the prime factor of \(p\), is not actual but only ideal. But in this latter case, to express \((\alpha,x)^{\lambda}\) in the form of an actual complex number, one need only represent the ideal \(f(\alpha)\) as a root of an actual complex number, or use one of the methods (even if indirect) for producing an actual complex number whose ideal prime factors are given.

\selectlanguage{english}\frenchspacing
\UnitStart{7}{PAPER 7}{7. Decomposition into prime factors (1847)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 35 (1847), no.~16, pp.~327--367}
\PaperTitle{On the Decomposition of Complex Numbers Formed from Roots of Unity into Their Prime Factors}
\NFolio{K27}{327}\Center{(By Dr. \Name{E. E. Kummer}, Professor in Breslau.)}
\noindent In the preceding article, which I ask the reader to take as an introduction to the one that follows here, I set down some time ago the results of my investigations into the decomposition of complex numbers. Developing and establishing those results is now the subject of this paper.

\Head{\SecMark{7-s1}{§ 1}§. 1.}
Let \(\lambda\) be a prime and \(\alpha\) an imaginary root of the equation \(\alpha^{\lambda}=1\). Then the most general form of the complex numbers we are investigating here is
\[\varphi(\alpha)=a_1\alpha+a_2\alpha^{2}+a_3\alpha^{3}+\ldots+a_{\lambda-1}\alpha^{\lambda-1},\]
where the coefficients \(a_1\), \(a_2\), \(a_3\), etc. are \emph{integers}. In particular cases all the coefficients of the complex number that multiply roots of unity belonging to the same period may be equal to one another, so that the complex number becomes a linear function of the periods. The investigation of this special kind of complex number, which on the other hand includes the general complex number as a special case, since the periods can also have only one term, provides the basis for finding the prime factors of all complex numbers formed from roots of unity. That is why we must deal only with these first.

If the number \(\lambda-1\) is made up of the two factors \(e\) and \(f\), so that \(\lambda-1=e\cdot f\), and \(\gamma\) denotes a primitive root of \(\lambda\), the imaginary roots of the equation \(\alpha^{\lambda}=1\) can be grouped as follows into \(e\) periods of \(f\) terms each:
\[\begin{array}{llllll} \eta&=\alpha&+\alpha^{\gamma^{e}}&+\alpha^{\gamma^{2e}}&+\ldots&+\alpha^{\gamma^{(f-1)e}},\\ \eta_1&=\alpha^{\gamma}&+\alpha^{\gamma^{e+1}}&+\alpha^{\gamma^{2e+1}}&+\ldots&+\alpha^{\gamma^{(f-1)e+1}},\\ \eta_2&=\alpha^{\gamma^{2}}&+\alpha^{\gamma^{e+2}}&+\alpha^{\gamma^{2e+2}}&+\ldots&+\alpha^{\gamma^{(f-1)e+2}},\\ \hdotsfor{6}\\ \eta_{e-1}&=\alpha^{\gamma^{e-1}}&+\alpha^{\gamma^{2e-1}}&+\alpha^{\gamma^{3e-1}}&+\ldots&+\alpha^{\gamma^{fe-1}}. \end{array}\]

\NFolio{K27}{328}As is well known, the product of two periods can be represented as a linear function of similar periods with integer coefficients. So let
\[\EqKey{en-eq-173-1}\eta\cdot \eta_k=\overset{k}{\mu}f+\overset{k}{m}\eta+\overset{k}{m}_{1}\eta_1+\overset{k}{m}_{2}\eta_2+\ldots+\overset{k}{m}_{e-1}\eta_{e-1},\tag{1.}\]
from which the apparently more general equation also follows:
\[\EqKey{en-eq-173-2}\eta_r\eta_{r+k}=\overset{k}{\mu}f+\overset{k}{m}\eta_r+\overset{k}{m}_{1}\eta_{r+1}+\overset{k}{m}_{2}\eta_{r+2}+\ldots+\overset{k}{m}_{e-1}\eta_{r+e-1}.\tag{2.}\]
The coefficient \(\overset{k}{\mu}\) is always zero, except when \(f\) is even and \(k=0\), or when \(f\) is odd and at the same time \(k=\frac{1}{2}e\); in those two cases \(\overset{k}{\mu}=1\). The other coefficients \(\overset{k}{m}_{h}\) have very simple relations to one another, which we will briefly derive. When two periods of \(f\) terms are multiplied together, the total number of terms in the expanded product is \(ff\). Therefore, if the periods in equation \Go{en-eq-173-1}{(1.)} are viewed as sums of \(f\) roots each, the sum of all the coefficients must be \(ff\), so
\[ff=\overset{k}{\mu}f+\overset{k}{m}f+\overset{k}{m}_{1}f+\overset{k}{m}_{2}f+\ldots+\overset{k}{m}_{e-1}f,\]
and hence we must have
\[\EqKey{en-eq-173-3}f=\overset{k}{\mu}+\overset{k}{m}+\overset{k}{m}_{1}+\overset{k}{m}_{2}+\ldots+\overset{k}{m}_{e-1}.\tag{3.}\]
Next, if in equation \Go{en-eq-173-2}{(2.)} we set \(r=0\), \(1\), \(2\), \(\ldots\) \(e-1\) in turn and take the sum, we get
\[\sum\limits_{0}^{e-1}{}_{r}\eta_r\eta_{r+k}=ef\overset{k}{\mu}-\overset{k}{m}-\overset{k}{m}_{1}-\overset{k}{m}_{2}-\ldots-\overset{k}{m}_{e-1};\]
so by \Go{en-eq-173-3}{(3.)}, and since \(ef=\lambda-1\), we have
\[\EqKey{en-eq-173-4}\sum\limits_{0}^{e-1}{}_{r}\eta_r\eta_{r+k}=\overset{k}{\mu}\lambda-f.\tag{4.}\]
If we also take into account the value of \(\overset{k}{\mu}\) given above, we see that this sum is always equal to \(-f\), with two exceptions: first, when \(f\) is even and \(k=0\), and second, when \(f\) is odd and \(k=\frac{1}{2}e\); in these cases the sum is equal to \(\lambda-f\).

Next, if we change \(k\) to \(e-k\) in equation \Go{en-eq-173-2}{(2.)}, we get
\[\eta_r\eta_{r-k}=\overset{e-k}{\mu}f+\overset{e-k}{m}\eta_r+\overset{e-k}{m}_{1}\eta_{r+1}+\overset{e-k}{m}_{2}\eta_{r+2}+\ldots+\overset{e-k}{m}_{e-1}\eta_{r+e-1}.\]
But if instead we put \(r-k\) for \(r\) in the same equation \Go{en-eq-173-2}{(2.)}, we have
\[\eta_r\eta_{r-k}=\overset{k}{\mu}f+\overset{k}{m}\eta_{r-k}+\overset{k}{m}_{1}\eta_{r-k+1}+\overset{k}{m}_{2}\eta_{r-k+2}+\ldots+\overset{k}{m}_{e-1}\eta_{r-k+e-1}.\]
\NFolio{K27}{329}Comparing these two expressions gives, in general,
\[\overset{k}{m}_{h}=\overset{e-k}{m}_{h-k}.\tag{5.}\]
Finally, if we multiply equation \Go{en-eq-173-2}{(2.)} by \(\eta_{h+r}\) and take the sum for \(r=0\), \(1\), \(2\), \(\ldots\) \(e-1\), formula \Go{en-eq-173-4}{(4.)} gives
\[\begin{aligned} &\sum\limits_{0}^{e-1}{}_{r}\eta_r\eta_{k+r}\eta_{h+r}=-ff+\lambda\overset{k}{m}_{h}, \text{ when } f \text{ is even and }\\ &\sum\limits_{0}^{e-1}{}_{r}\eta_r\eta_{k+r}\eta_{h+r}=-ff+\lambda\overset{k}{m}_{h+\frac{1}{2}e}, \text{ when } f \text{ is odd;} \end{aligned};\]
and since \(h\) and \(k\) can be interchanged in the sums on the left, it follows that
\[\left\{\begin{aligned} \overset{k}{m}_{h}&=\overset{h}{m}_{k}, \text{ when } f \text{ is even and }\\ \overset{k}{m}_{h+\frac{1}{2}e}&=\overset{h}{m}_{k+\frac{1}{2}e}, \text{ when } f \text{ is odd.} \end{aligned}\right..\tag{6.}\]

Equation \Go{en-eq-173-1}{(1.)}, on which every calculation with the periods rests, actually expresses a system of \(e\) different equations for \(k=0\), \(1\), \(2\), \(\ldots\) \(e-1\). Taken together, they are also just sufficient to find the \(e\) periods themselves. For if we eliminate every period except the first, \(\eta\), we get an equation of degree \(e\) for \(\eta\), precisely the familiar equation whose roots are all the \(e\) periods. Further, if we leave out any one of the \(e\) equations contained in \Go{en-eq-173-1}{(1.)} and take the first period \(\eta\) as known and the remaining \(e-1\) periods as unknown, we get a system of \(e-1\) equations in \(e-1\) unknowns, and a linear system at that, from which \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{e-1}\) can all be expressed rationally in terms of \(\eta\). This gives us the expressions for the periods as rational functions of the first (that is, of any other period), which \Name{Gauss} derives in a different way.

We now take the system of equations contained in \Go{en-eq-173-1}{(1.)} as a system of congruences for the modulus \(q\), where \(q\) is to be a prime satisfying \(q^{f}\equiv 1 \mo{\lambda}\). In place of the periods \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{e-1}\) we put the indeterminate integers \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\). This gives the following system of congruences:
\[\EqKey{en-eq-176-7}uu_k\equiv\overset{k}{\mu}f+\overset{k}{m}u+\overset{k}{m}_{1}u_1+\overset{k}{m}_{2}u_2+\ldots+\overset{k}{m}_{e-1}u_{e-1}, \mo{q},\tag{7.}\]
for \(k=0\), \(1\), \(2\), \(\ldots\) \(e-1\). Now there are always \(e\) actual integers \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\) that satisfy this system of congruences. For if here too we eliminate all the unknowns except the first, \(u\), \NFolio{K27}{330}we get a congruence of degree \(e\) for \(u\), which agrees exactly with the equation for \(\eta\) that has all the periods as roots.

Let this equation be
\[y^{e}+A_1y^{e-1}+A_2y^{e-2}+\ldots+A_e=Y=0.\tag{8.}\]
Then the congruence \(Y\equiv 0 \mo{q}\) (as I proved in the paper Über die Divisoren gewisser Formen der Zahlen, welche aus der Theorie der Kreistheilung entstehen, in this journal, vol. 30, p. \Go{en-f-K23-107}{107}) always has \(e\) real roots, provided, as we have assumed, that \(q\) is a prime such that \(q^{f}\equiv 1, \mo{\lambda}\). Now once \(u\) has been determined from the congruence \(Y\equiv 0, \mo{q}\), the equations contained in \Go{en-eq-176-7}{(7.)} determine \(u_1\), \(u_2\), \(u_3\), \(\ldots\) \(u_{e-1}\) by linear equations alone. No impossibility can therefore arise, especially since the modulus is prime. The single congruence \(Y\equiv 0 \mo{q}\) would also suffice to determine all the numbers \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\), since they are all roots of this congruence on the same footing. But this would not tell us in what order to take the roots of this congruence so that they also satisfy the congruences contained in \Go{en-eq-176-7}{(7.)}.

Since we can take any one of the \(e\) congruence roots of \(Y\equiv 0 \mo{q}\) as the first (after that, only the order of the others has to follow suit, and their cyclic order always remains the same), it follows that the numbers \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\) that satisfy the congruences contained in \Go{en-eq-176-7}{(7.)} also satisfy the apparently more general congruence corresponding to equation \Go{en-eq-173-2}{(2.)},
\[u_ru_{r+k}\equiv\overset{k}{\mu}f+\overset{k}{m}u_r+\overset{k}{m}_{1}u_{r+1}+\overset{k}{m}_{2}u_{r+2}+\ldots+\overset{k}{m}_{e-1}u_{r-1}, \mo{q},\tag{9.}\]
for all values of the numbers \(r\) and \(k\). Thus to each of the \(e\) periods \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{e-1}\) there corresponds one of the congruence roots \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\), in such a way that if the corresponding congruence roots are substituted for the periods in equations \Go{en-eq-173-2}{(2.)}, these equations become correct congruences for the modulus \(q\).

\Head{\SecMark{7-s2}{§ 2}§. 2.}
As we showed in the preceding section, in multiplication the congruence roots \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\) obey exactly the same laws as the periods. And since addition and subtraction are in any case the same for the congruence roots as for the periods, the important theorem follows: \emph{To every equation among the periods involving only additions, \NFolio{K27}{331}subtractions, and multiplications of them there must always be a corresponding congruence, which we get simply by substituting the corresponding congruence roots for the periods.} In addition, there are always \(e-1\) conjugates of any single such rational equation, formed by interchanging the periods while keeping their cyclic order, or, what amounts to the same thing, by increasing all the indices of the periods by the same amount. From indices that become larger than \(e-1\) we subtract \(e\) or multiples of \(e\). That we are always allowed to change any rational equation among the periods in this way, which can equally well be regarded as simply changing the root \(\alpha\) of the equation \(\frac{\alpha^{\lambda}-1}{\alpha-1}=0\), follows very easily from the irreducibility of this equation. Likewise, such an equation among the periods really has not just one but always \(e\) corresponding congruences, since we can match the congruence roots to the periods in \(e\) different ways while keeping their cyclic order.

For example, the equation \(\eta+\eta_1+\eta_2+\ldots+\eta_{e-1}=-1\) gives the congruence
\[u+u_1+u_2+\ldots+u_{e-1}\equiv-1 \mo{q};\tag{1.}\]
and equation \Go{en-eq-173-4}{(4.)} of \Go{en-7-s1}{§ 1} gives the congruence
\[\EqKey{en-eq-181-2}\sum\limits_{0}^{e-1}{}_{r}u_ru_{r+k}\equiv-f \mo{q},\tag{2.}\]
with two exceptions: first, when \(f\) is even and \(k=0\), and second, when \(f\) is odd and \(k=\frac{1}{2}e\); in these cases the sum is congruent to \(\lambda-f\).

Further, let \(F(\eta)\) denote any polynomial with integer coefficients in the periods \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{e-1}\), whether it appears as a product of factors or as a sum of such products. Then, as is well known, it can always be put in the form
\[\EqKey{en-eq-182-3}F(\eta)=a\eta+a_1\eta_1+a_2\eta_2+\ldots+a_{e-1}\eta_{e-1}.\tag{3.}\]
Now if we substitute the congruence roots for the periods, putting \(u_r\) in place of \(\eta\), \(u_{r+1}\) in place of \(\eta_1\), \(u_{r+2}\) in place of \(\eta_2\), etc., and denote the integer that \(F(\eta)\) becomes in this case by \(F(u_r)\), we have
\[F(u_r)\equiv au_r+a_1u_{r+1}+a_2u_{r+2}+\ldots+a_{e-1}u_{r-1} \mo{q},\tag{4.}\]
for any value of \(r\). If \(F(\eta)\) contains the real factor \(q\), then \NFolio{K27}{332}once this complex number has been put in the simple basic form \Go{en-eq-182-3}{(3.)}, all the coefficients \(a\), \(a_1\), \(a_2\), \(\ldots\) \(a_{e-1}\) must be individually divisible by \(q\). In this case, then, we must also have \(F(u_r)\equiv 0 \mo{q}\) for every value of \(r\). Now imagine not only the complex number \(F(\eta)\) but also all its conjugates, which arise by changing the periods cyclically, put in the simple basic form. We then get
\[\EqKey{en-eq-182-5}\left\{\begin{array}{llllll} F(\eta)&=a\eta&+a_1\eta_1&+a_2\eta_2&+\ldots&+a_{e-1}\eta_{e-1},\\ F(\eta_1)&=a\eta_1&+a_1\eta_2&+a_2\eta_3&+\ldots&+a_{e-1}\eta,\\ F(\eta_2)&=a\eta_2&+a_1\eta_3&+a_2\eta_4&+\ldots&+a_{e-1}\eta_1,\\ \hdotsfor{6}\\ F(\eta_{e-1})&=a\eta_{e-1}&+a_1\eta&+a_2\eta_1&+\ldots&+a_{e-1}\eta_{e-2}. \end{array}\right.\tag{5.}\]
If we multiply these equations in order by \(\eta_k\), \(\eta_{k+1}\), \(\eta_{k+2}\), \(\ldots\), etc., and add them, then by equation \Go{en-eq-173-4}{(4.)} of \Go{en-7-s1}{§ 1} we get, when \(f\) is \emph{even},
\[\begin{gathered} \eta_kF(\eta)+\eta_{k+1}F(\eta_1)+\eta_{k+2}F(\eta_2)+\ldots+\eta_{k-1}F(\eta_{e-1})\\ =a_k\lambda-(a+a_1+\ldots+a_{e-1})f; \end{gathered}\tag{6.}\]
and since adding all the equations \Go{en-eq-182-5}{(5.)} gives
\[F(\eta)+F(\eta_1)+F(\eta_2)+\ldots+F(\eta_{e-1})=-(a+a_1+\ldots+a_{e-1}),\tag{7.}\]
we get
\[(\eta_k-f)F(\eta)+(\eta_{k+1}-f)F(\eta_1)+\ldots+(\eta_{k-1}-f)F(\eta_{e-1})=a_k\cdot \lambda.\tag{8.}\]
If \(f\) is \emph{odd}, this result differs only in that we then get \(a_{k+\frac{1}{2}e}\cdot \lambda\) instead of \(a_k\cdot \lambda\). Now if we substitute the congruence roots for the periods, we get
\[(u_k-f)F(u)+(u_{k+1}-f)F(u_1)+\ldots+(u_{k-1}-f)F(u_{e-1})\equiv a_k\cdot \lambda, \mo{q};\]
if \(f\) is \emph{odd}, the sum on the left is congruent to \(a_{k+\frac{1}{2}e}\cdot \lambda\) instead. If \(F(u_r)\equiv 0 \mo{q}\) for every value of \(r\), it follows from this congruence that all the coefficients \(a\), \(a_1\), \(a_2\), \(\ldots\) \(a_{e-1}\) are divisible by \(q\), and thus that the complex number \(F(\eta)\) has the real factor \(q\). We have therefore proved the following two theorems, one of which is the converse of the other:

\emph{If a polynomial in the periods with integer coefficients is divisible by the real factor \(q\), then all the integers that result from substituting for the periods their corresponding congruence roots for the modulus \(q\) are also divisible by \(q\);} \NFolio{K27}{333}and conversely:

\emph{If all the \(e\) integers that result from a polynomial in the periods when the congruence roots for the modulus \(q\) are substituted for the periods are divisible by \(q\), then this function of the periods is itself divisible by \(q\).}

If \(\varphi(\eta)\) is any complex number formed from the periods, we call the product of all the conjugate complex numbers, which is always an integer, \emph{the norm} of the complex number \(\varphi(\eta)\) and denote it by
\[N\varphi(\eta) = \varphi(\eta)\varphi(\eta_1)\varphi(\eta_2)\ldots\varphi(\eta_{e-1}).\]
If we now apply the theorems we have just found to this norm, it follows \emph{that if the norm \(N\varphi(\eta)\) is divisible by \(q\), then one of the integers \(\varphi(u)\), \(\varphi(u_1)\), \(\varphi(u_2)\), \(\ldots\) \(\varphi(u_{e-1})\) must always be divisible by \(q\) as well; and conversely, that if one of these numbers is divisible by \(q\), then the norm must be divisible by \(q\) too.}

\Head{\SecMark{7-s3}{§ 3}§. 3.}
In investigating the prime factors of any given complex number, it is also very important to prove that there are always complex numbers formed from periods whose norm is divisible by \(q\) but not by \(q^2\), and at the same time to show how these complex numbers can be found. In general, the complex numbers \(u-\eta\), \(u_1-\eta\), \(u_2-\eta\), \(\ldots\) \(u_{e-1}-\eta\), whose norms are all divisible by \(q\), will themselves include some with the required property. Indeed, it is easy to prove that at least one of these complex numbers always suffices as soon as there is even one among the congruence roots \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\) that is not equal to any other. But this really is not always so, especially for very small values of \(q\) and large values of \(e\), so to find the required complex numbers we use the following method, which is always sure to reach the goal.

First we look for a complex number \(\varphi(\eta)\) such that the product \(\varphi(\eta_r)\varphi(\eta_s)\) is divisible by \(q\) whenever \(r\) and \(s\) are \emph{different}, but not divisible by \(q\) whenever \(r\) and \(s\) are \emph{equal} to one another. The following is always such a number:
\[\varphi(\eta) = f+u\eta+u_1\eta_1+u_2\eta_2+\ldots+u_{e-1}\eta_{e-1}. \tag{1.}\]

\NFolio{K27}{334}For we have
\[\varphi(u_r) \equiv f+uu_r+u_1u_{r+1}+u_2u_{r+2}+\ldots+u_{e-1}u_{r-1}, \mo{q},\]
and so, by congruence \Go{en-eq-181-2}{(2.)} of \Go{en-7-s2}{§ 2},
\[\varphi(u_r) \equiv 0, \mo{q},\]
with two exceptions: first, when \(f\) is \emph{even} and \(r=0\), and second, when \(f\) is \emph{odd} and \(r=\frac{1}{2}e\); in these cases \(\varphi(u_r)\equiv\lambda\). Likewise \(\varphi(u_s)\equiv 0\), or \(\equiv\lambda\), under the same conditions. Thus for the product we have
\[\EqKey{en-eq-189-2}\varphi(u_r)\varphi(u_s) \equiv 0, \mo{q}, \tag{2.}\]
for every value of \(r\) and \(s\), with two exceptions: first, when \(r=s=0\) and \(f\) is \emph{even}, and second, when \(r=s=\frac{1}{2}e\) and \(f\) is \emph{odd}. If we now let the congruence roots run through all their possible values, keeping their cyclic order, this single congruence \Go{en-eq-189-2}{(2.)} in fact contains \(e\) congruences. By the second theorem in the preceding section it immediately follows from them that
\[\varphi(\eta_r)\varphi(\eta_s) \equiv 0, \mo{q},\]
with the sole exception of the case \(r=s\), as required.

I now go on to examine the norm of the complex number \(\lambda-\varphi(\eta)=\psi(\eta)\):
\[N\psi(\eta) = (\lambda-\varphi(\eta))(\lambda-\varphi(\eta_1))(\lambda-\varphi(\eta_2))\ldots(\lambda-\varphi(\eta_{e-1})).\]

Expanding the product on the right and leaving out all the parts divisible by \(q\), we get, by the congruence \(\varphi(\eta_r)\varphi(\eta_s)\equiv 0, \mo{q}\), the following congruence:
\[N\psi(\eta) \equiv \lambda^{e}-\lambda^{e-1}(\varphi(\eta)+\varphi(\eta_1)+\varphi(\eta_2)+\ldots+\varphi(\eta_{e-1})), \mo{q};\]
and since
\[\varphi(\eta)+\varphi(\eta_1)+\varphi(\eta_2)+\ldots+\varphi(\eta_{e-1}) \equiv \lambda, \mo{q},\]
we have
\[N\psi(\eta) \equiv 0, \mo{q}.\]

We will now likewise examine whether the complex number
\[\begin{aligned} \Psi(\eta) &= \psi(\eta_1)\psi(\eta_2)\ldots\psi(\eta_{e-1}) \text{ or }\\ \Psi(\eta) &= (\lambda-\varphi(\eta_1))(\lambda-\varphi(\eta_2))\ldots(\lambda-\varphi(\eta_{e-1})) \end{aligned},\]
which contains all the factors of the norm of \(\psi(\eta)\) except the first, is divisible by \(q\). Expanding and dropping all the parts divisible by \(q\), we get
\[\Psi(\eta) \equiv \lambda^{e-1}-\lambda^{e-2}(\varphi(\eta_1)+\varphi(\eta_2)+\ldots+\varphi(\eta_{e-1})), \mo{q};\]
\NFolio{K27}{335}and since
\[\varphi(\eta_1)+\varphi(\eta_2)+\ldots+\varphi(\eta_{e-1}) \equiv \lambda-\varphi(\eta),\]
we have
\[\Psi(\eta) \equiv \lambda^{e-1}-\lambda^{e-2}(\lambda-\varphi(\eta)) \equiv \lambda^{e-2}\varphi(\eta), \mo{q}.\]
Thus \(\Psi(\eta)\) is not divisible by \(q\). I now claim that either \(\psi(\eta)\) or at least \(\psi(\eta)+q\) is always one of the required complex numbers whose norm contains the factor \(q\) once but not more than once. To prove this, I expand \(N(\psi(\eta)+q)\) for the modulus \(q^2\), which gives
\[N(\psi(\eta)+q) \equiv N\psi(\eta)+q(\Psi(\eta)+\Psi(\eta_1)+\ldots+\Psi(\eta_{e-1})), \mo{q^2}.\]
So if \(\psi(\eta)\) really is not one of the numbers we are looking for, but is divisible not only by \(q\) but also by \(q^2\), then
\[N(\psi(\eta)+q) \equiv q(\Psi(\eta)+\Psi(\eta_1)+\ldots+\Psi(\eta_{e-1})), \mo{q^2}.\]
Multiplying by \(\Psi(\eta)\) and bearing in mind that \(\Psi(\eta)\Psi(\eta_r)\) always contains the factor \(q\) except when \(r=0\), we get
\[\Psi(\eta)N(\psi(\eta)+q) \equiv q(\Psi(\eta))^2, \mo{q^2};\]
and since \((\Psi(\eta))^2\) is not divisible by \(q\), it follows that \(N(\psi(\eta)+q)\) is not divisible by \(q^2\). Thus there are always complex numbers whose norms contain a given real prime factor \(q\) \emph{only once}.

\Head{\SecMark{7-s4}{§ 4}§. 4.}
We now turn to the more general complex numbers, formed not from the periods but in any way from the roots of the equation \(\alpha^{\lambda}=1\), and which can therefore be put in the form
\[f(\alpha) = a_1\alpha+a_2\alpha^2+a_3\alpha^3+\ldots+a_{\lambda-1}\alpha^{\lambda-1}.\]
Every complex number is a factor of some real integer; in particular, it is always a factor of its norm. Thus every prime factor of a complex number is also a prime factor of a real integer, and in fact always a prime factor of the norm. For this reason we must first look for the conditions under which the norm of a complex number contains a given real prime factor \(q\). As is well known, all numbers not divisible by \(\lambda\) can be divided according to the different exponents to which they belong for the modulus \(\lambda\) (see \Name{Gauss}, Disquisitiones arithm. § 52); this division also underlies the essentially different characters of the divisors of the norm.

Let \(q\), then, be a prime belonging to the exponent \(f\) (a divisor of \(\lambda-1\)), so that \(q^f\equiv 1, \mo{\lambda}\), but no lower \NFolio{K27}{336}power of \(q\) is congruent to one. Then we have (cf. the paper Über die Divisoren etc. in this journal, vol. XXX, p. \Go{en-f-K23-115}{115})
\[(f(\alpha))^{q} \equiv f(\alpha^{q}), \mo{q}; \tag{1.}\]
thus, on raising repeatedly to the \(q\)th power,
\[(f(\alpha))^{q^h} \equiv f(\alpha^{q^h}), \mo{q}; \tag{2.}\]
and consequently, on setting \(h=0\), \(1\), \(2\), \(\ldots\) \(f-1\) and multiplying,
\[(f(\alpha))^{1+q+q^2+\cdots+q^{f-1}} \equiv f(\alpha)f(\alpha^{q})f(\alpha^{q^2})\ldots f(\alpha^{q^{f-1}}), \mo{q}. \tag{3.}\]

If we now substitute \(\alpha^{\gamma^m}\) for \(\alpha\) and, wherever \(q\) occurs as an exponent of \(\alpha\), substitute its congruent value as a power of a primitive root \(\gamma\)---this power, since \(q^f\equiv 1, \mo{\lambda}\), must be an \(e\)th power, so that \(q\equiv\gamma^{re}, \mo{\lambda}\)---we get
\[(f(\alpha^{\gamma^m}))^{1+q+q^2+\cdots+q^{f-1}} \equiv f(\alpha^{\gamma^m})f(\alpha^{\gamma^{re+m}})f(\alpha^{\gamma^{2re+m}})\ldots f(\alpha^{\gamma^{(f-1)re+m}}), \mo{q}. \tag{4.}\]
Now \(r\) has no common factor with \(f\), because by assumption \(q\) belongs to the exponent \(f\) in such a way that \(q^f\), but no lower power of \(q\), is congruent to one for the modulus \(\lambda\). If, then, we give \(m\) in turn \(e\) values that are all incongruent to one another for the modulus \(e\) and multiply these congruences, we get on the right the product of all the conjugate complex numbers, that is, the norm of the complex number \(f(\alpha)\). Consequently
\[(\prod f(\alpha^{\gamma^m}))^{1+q+q^2+\cdots+q^{f-1}} \equiv Nf(\alpha), \mo{q}, \tag{5.}\]
where the product sign \(\prod\) ranges over the \(e\) different values of \(m\), subject to the single condition that they must all be incongruent to one another for the modulus \(e\). Now if the norm \(Nf(\alpha)\) is divisible by \(q\), we also have
\[(\prod f(\alpha^{\gamma^m}))^{1+q+q^2+\cdots+q^{f-1}} \equiv 0, \mo{q},\]
from which it necessarily follows that
\[\prod f(\alpha^{\gamma^m}) \equiv 0, \mo{q}. \tag{6.}\]
Thus we have the following theorem:

\emph{If \(Nf(\alpha)\) is divisible by \(q\), where \(q\) denotes a prime belonging to the exponent \(f\), then among the \(\lambda-1\) conjugate complex numbers \(f(\alpha)\), \(f(\alpha^{\gamma})\), \(f(\alpha^{\gamma^2})\), etc., any \(e\) whose roots belong to distinct ones of the \(e\) periods of \(f\) terms each must always give a product divisible by \(q\).}

\noindent We also have the following corollary:

\emph{If the norm \(Nf(\alpha)\) is divisible by the} \NFolio{K27}{337}\emph{prime factor \(q\) belonging to the exponent \(f\), then it must always contain \(f\) times the factor \(q\), or be divisible by \(q^f\).}

To go on to find the congruence conditions that the coefficients of the complex number \(f(\alpha)\) must satisfy for its norm to be divisible by \(q\), we will give this complex number a form in which, as far as possible, the periods of \(f\) terms each take the place of the individual roots \(\alpha\), \(\alpha^2\), \(\alpha^3\), etc. According to \Name{Gauss}, Disqu. arithm. § 348, all the roots that occur in a period of \(f\) terms are also roots of an equation of degree \(f\) of the form
\[\alpha^{f}+P_1\alpha^{f-1}+P_2\alpha^{f-2}+\ldots+P_f = 0,\]
whose coefficients are polynomials, with integer coefficients, in the periods of \(f\) terms each. With this equation we can eliminate from the expression
\[f(\alpha) = a_1\alpha+a_2\alpha^2+a_3\alpha^3+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\]
all the powers of \(\alpha\) from \(\alpha^{\lambda-1}\) down to \(\alpha^{f}\), and so get an expression of the following form:
\[f(\alpha) = \varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^2\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta), \tag{7.}\]
where \(\varphi(\eta)\), \(\varphi_1(\eta)\), \(\varphi_2(\eta)\), etc. are complex integers formed from the periods of \(f\) terms each. Moreover, there is only one way to put a given complex number \(f(\alpha)\) in this form.

The theorem we have found about divisibility of the norm by the prime factor \(q\) can now be stated as follows:

If \(Nf(\alpha)\) is divisible by the prime factor \(q\) belonging to the exponent \(f\), then the product of the \(e\) factors
\[\left\{\begin{aligned} &(cf(\alpha)+c_1f(\alpha^{\gamma^{e}})+c_2f(\alpha^{\gamma^{2e}})+\ldots+c_{f-1}f(\alpha^{\gamma^{(f-1)e}})),\\ &(\overset{1}{c}f(\alpha^{\gamma})+\overset{1}{c}_1f(\alpha^{\gamma^{e+1}})+\overset{1}{c}_2f(\alpha^{\gamma^{2e+1}})+\ldots+\overset{1}{c}_{f-1}f(\alpha^{\gamma^{(f-1)e+1}})),\\ \hdotsfor{2}\\ &(\overset{e-1}{c}f(\alpha^{\gamma^{e-1}})+\overset{e-1}{c}_1f(\alpha^{\gamma^{2e-1}})+\overset{e-1}{c}_2f(\alpha^{\gamma^{3e-1}})+\ldots+\overset{e-1}{c}_{f-1}f(\alpha^{\gamma^{fe-1}})) \end{aligned}\right. \tag{8.}\]
must always be divisible by \(q\), for all arbitrary values of the \(\lambda-1\) coefficients denoted by \(c\): for by the theorem above every single term of this expanded product is divisible by \(q\), quite apart from the coefficients. If we now substitute for \(f(\alpha)\) the expression we found,
\[f(\alpha) = \varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^2\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta),\]
and for brevity set \NFolio{K27}{338}\[\EqKey{en-eq-202-9}\left\{\begin{array}{rrrrrl} \overset{k}{c}+ & \overset{k}{c}_1+ & \overset{k}{c}_2+ & \ldots+ & \overset{k}{c}_{f-1} & = \overset{k}{C},\\ \alpha\overset{k}{c}+ & \alpha^{\gamma^{e}}\overset{k}{c}_1+ & \alpha^{\gamma^{2e}}\overset{k}{c}_2+ & \ldots+ & \alpha^{\gamma^{(f-1)e}}\overset{k}{c}_{f-1} & = \overset{k}{C}_1,\\ \alpha^2\overset{k}{c}+ & \alpha^{2\gamma^{e}}\overset{k}{c}_1+ & \alpha^{2\gamma^{2e}}\overset{k}{c}_2+ & \ldots+ & \alpha^{2\gamma^{(f-1)e}}\overset{k}{c}_{f-1} & = \overset{k}{C}_2,\\ \hdotsfor{6}\\ \alpha^{f-1}\overset{k}{c}+ & \alpha^{(f-1)\gamma^{e}}\overset{k}{c}_1+ & \alpha^{(f-1)\gamma^{2e}}\overset{k}{c}_2+ & \ldots+ & \alpha^{(f-1)\gamma^{(f-1)e}}\overset{k}{c}_{f-1} & = \overset{k}{C}_{f-1}, \end{array}\right. \tag{9.}\]
this product becomes
\[\EqKey{en-eq-202-10}\left\{\begin{aligned} &(C\varphi(\eta)+C_1\varphi_1(\eta)+C_2\varphi_2(\eta)+\ldots+C_{f-1}\varphi_{f-1}(\eta))\\ \times&(\overset{1}{C}\varphi(\eta_1)+\overset{1}{C}_1\varphi_1(\eta_1)+\overset{1}{C}_2\varphi_2(\eta_1)+\ldots+\overset{1}{C}_{f-1}\varphi_{f-1}(\eta_1))\\ \hdotsfor{2}\\ \times&(\overset{e-1}{C}\varphi(\eta_{e-1})+\overset{e-1}{C}_1\varphi_1(\eta_{e-1})+\overset{e-1}{C}_2\varphi_2(\eta_{e-1})+\ldots+\overset{e-1}{C}_{f-1}\varphi_{f-1}(\eta_{e-1})). \end{aligned}\right. \tag{10.}\]
It too must therefore be divisible by \(q\), and for all arbitrary values of the \(\lambda-1\) quantities \(C\): for since the quantities denoted by \(c\) were entirely arbitrary, it follows from equations \Go{en-eq-202-9}{(9.)} that the same is true of the coefficients \(C\). If we take these coefficients to be independent of \(\alpha\) and set \(\overset{k}{C}_h=C_h\) throughout, the product \Go{en-eq-202-10}{(10.)} becomes the norm of the complex number formed from periods alone,
\[C\varphi(\eta)+C_1\varphi_1(\eta)+C_2\varphi_2(\eta)+\ldots+C_{f-1}\varphi_{f-1}(\eta).\]
For this norm to have the factor \(q\), we must have, by \Go{en-7-s2}{§ 2}, on substituting the corresponding congruence roots for the periods,
\[C\varphi(u_r)+C_1\varphi_1(u_r)+C_2\varphi_2(u_r)+\ldots+C_{f-1}\varphi_{f-1}(u_r) \equiv 0, \mo{q} \tag{11.}\]
for some value of \(r\). But since the coefficients are still entirely arbitrary, this congruence cannot hold unless the individual terms are congruent to zero, hence not unless
\[\varphi(u_r) \equiv 0, \quad \varphi_1(u_r) \equiv 0, \quad \varphi_2(u_r) \equiv 0, \quad \ldots \quad \varphi_{f-1}(u_r) \equiv 0, \mo{q}.\]
Conversely, if these \(f\) congruences are satisfied, then we also have
\[f(\alpha)f(\alpha^{\gamma})f(\alpha^{\gamma^2})\ldots f(\alpha^{\gamma^{e-1}}) \equiv 0, \mo{q},\]
so \(Nf(\alpha)\) is divisible by \(q^f\). These results can be stated in the following theorem:

\emph{If \(Nf(\alpha)\) is divisible by the prime \(q\) that belongs to the exponent \(f\) for the modulus \(\lambda\), then the \(f\) congruence conditions}
\[\varphi(u_r) \equiv 0, \quad \varphi_1(u_r) \equiv 0, \quad \varphi_2(u_r) \equiv 0, \quad \ldots \quad \varphi_{f-1}(u_r) \equiv 0, \mo{q}\]
\NFolio{K27}{339}\emph{must be satisfied for some value of \(r\). We get these congruences by putting \(f(\alpha)\) in the form}
\[f(\alpha) = \varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^2\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta)\]
\emph{and substituting the corresponding congruence roots for the periods in \(\varphi(\eta)\), \(\varphi_1(\eta)\), \(\varphi_2(\eta)\), \(\ldots\). Conversely, if the \(f\) congruence conditions are satisfied, then \(Nf(\alpha)\) is divisible by \(q\) (and thus also by \(q^f\)).}

There is another, but less useful, way to express the condition that \(Nf(\alpha)\) be divisible by \(q\). If we form the product
\[f(\alpha)f(\alpha^{\gamma^{e}})f(\alpha^{\gamma^{2e}})\ldots f(\alpha^{\gamma^{(f-1)e}}) = F(\eta),\]
which, as a symmetric function of the roots contained in a period, is a function of the periods of \(f\) terms each, we get
\[Nf(\alpha) = F(\eta)F(\eta_1)F(\eta_2)\ldots F(\eta_{e-1}).\]
For \(Nf(\alpha)\) to be divisible by \(q\), it is necessary and sufficient that \(F(u_r)\equiv 0, \mo{q}\) for some value of \(r\). It is remarkable that we have found only a single congruence condition here, and one of degree \(f\) in the coefficients of \(f(\alpha)\), whereas above we found \(f\) congruence conditions of the first degree for the divisibility of the norm \(Nf(\alpha)\) by the prime \(q\); and since both are equally sufficient and necessary, we must conclude that the one congruence of degree \(f\), \(F(u_r)\equiv 0, \mo{q}\), expresses exactly the same thing as the \(f\) linear congruences \(\varphi(u_r)\equiv 0\), \(\varphi_1(u_r)\equiv 0\), \(\ldots\) \(\varphi_{f-1}(u_r)\equiv 0, \mo{q}\), or that this one congruence cannot be satisfied unless these \(f\) congruences are satisfied at the same time.

\Head{\SecMark{7-s5}{§ 5}§. 5.}
If for a complex number \(f(\alpha)\) put in the form
\[f(\alpha) = \varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^2\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta)\]
the \(f\) congruence conditions
\[\varphi(u_r) \equiv 0, \quad \varphi_1(u_r) \equiv 0, \quad \varphi_2(u_r) \equiv 0, \quad \ldots \quad \varphi_{f-1}(u_r) \equiv 0, \mo{q}\]
are satisfied, we will henceforth say, for short, that \(f(\alpha)\equiv 0, \mo{q}\) for \(\eta=u_r\). Since the cyclic order of the periods and of the roots always stays the same, assigning a single congruence root to one period at the same time \NFolio{K27}{340}determines the corresponding congruence root for every period. In other words, the one assignment \(\eta=u_r\) carries with it the following: \(\eta_1=u_{r+1}\), \(\eta_2=u_{r+2}\), etc., and also \(\eta_{e-r}=u\).

From this it is easy to see that if \(f(\alpha)\) is given as a product of factors, and one of them has the property of becoming congruent to zero for \(\eta=u_r\), then the expanded product must have the same property. Indeed, if
\[f(\alpha)g(\alpha) = h(\alpha) \tag{1.}\]
and \(f(\alpha)\equiv 0, \mo{q}\) for \(\eta=u_r\), and we put \(f(\alpha)\) in the form
\[f(\alpha) = \varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^2\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta),\]
then every term of the product \(f(\alpha)g(\alpha)\) is a multiple of one of the complex numbers \(\varphi(\eta)\), \(\varphi_1(\eta)\), \(\varphi_2(\eta)\), etc.; so they all become divisible by \(q\) for \(\eta=u_r\). But to prove the converse theorem, namely that if \(h(\alpha)\equiv 0, \mo{q}\) for \(\eta=u_r\) and \(g(\alpha)\) is not congruent to zero for \(\eta=u_r\), we must necessarily have \(f(\alpha)\equiv 0, \mo{q}\) for \(\eta=u_r\), I set
\[\begin{aligned} f(\alpha)f(\alpha^{\gamma^{e}})f(\alpha^{\gamma^{2e}})\ldots f(\alpha^{\gamma^{(f-1)e}}) &= F(\eta),\\ g(\alpha)g(\alpha^{\gamma^{e}})g(\alpha^{\gamma^{2e}})\ldots g(\alpha^{\gamma^{(f-1)e}}) &= G(\eta),\\ h(\alpha)h(\alpha^{\gamma^{e}})h(\alpha^{\gamma^{2e}})\ldots h(\alpha^{\gamma^{(f-1)e}}) &= H(\eta). \end{aligned}\]
Then from the equation \(f(\alpha)g(\alpha)=h(\alpha)\) we get
\[\EqKey{en-eq-207-2}F(\eta)G(\eta) = H(\eta). \tag{2.}\]
Now if \(h(\alpha)\equiv 0, \mo{q}\) for \(\eta=u_r\), then we also have \(H(\eta)\equiv 0, \mo{q}\) for \(\eta=u_r\), or (as we have always written it for short so far) \(H(u_r)\equiv 0, \mo{q}\). Thus, when we substitute \(u_r\) for \(\eta\) in \Go{en-eq-207-2}{(2.)}, one of the two integers \(F(u_r)\) or \(G(u_r)\) must also be divisible by \(q\); and if, as we assume, \(g(\alpha)\) is not \(\equiv 0, \mo{q}\) for \(\eta=u_r\), then \(G(u_r)\) too is not congruent to zero, so \(F(u_r)\equiv 0, \mo{q}\). But the condition \(F(u_r)\equiv 0, \mo{q}\), as shown at the end of the preceding section, is identical to the condition \(\varphi(u_r)\equiv 0\), \(\varphi_1(u_r)\equiv 0\), \(\varphi_2(u_r)\equiv 0\), \(\ldots\) \(\varphi_{f-1}(u_r)\equiv 0, \mo{q}\), and thus also identical to the condition \(f(\alpha)\equiv 0, \mo{q}\) for \(\eta=u_r\).

Now that we have proved that the condition \(f(\alpha)\equiv 0, \mo{q}\) for \(\eta=u_r\) always stays the same, whether \(f(\alpha)\) is written in expanded form or as a product of two, and hence also of several, complex numbers, the following theorem is immediate:

\emph{If a complex number given as a product of factors is divisible by \(q\), then for all the values \(\eta=u\), \(\eta=u_1\), \(\eta=u_2\), \(\ldots\) \(\eta=u_{e-1}\) one or another of its factors must become congruent to zero, \(\mo{q}\).} \NFolio{K27}{341}And conversely:

\emph{If for each of the values \(\eta=u\), \(\eta=u_1\), \(\eta=u_2\), \(\ldots\) \(\eta=u_{e-1}\) some factor of a complex number becomes congruent to zero, \(\mo{q}\), then the number contains the real factor \(q\).}

There is another, very simple way to express the \(f\) congruence conditions that we sum up in the expression \(f(\alpha)\equiv 0, \mo{q}\) for \(\eta=u_r\). Indeed, let \(\psi(\eta)\) be a complex number of the kind we found in \Go{en-7-s3}{§ 3}, namely one whose norm, or the product \(\psi(\eta)\psi(\eta_1)\psi(\eta_2)\ldots\psi(\eta_{e-1})\), is divisible by \(q\) but not by \(q^2\). Then, as shown above, we must have \(\psi(u_r)\equiv 0, \mo{q}\) for some particular value of \(r\). If we now set, as in \Go{en-7-s3}{§ 3},
\[\Psi(\eta) = \psi(\eta_1)\psi(\eta_2)\ldots\psi(\eta_{e-1}),\]
I claim \emph{that the condition} \(f(\alpha)\equiv 0, \mo{q}\) for \(\eta=u_r\) \emph{is identical to the condition} \(f(\alpha)\Psi(\eta)\equiv 0, \mo{q}\). Indeed, because \(\Psi(\eta)\) contains the \(e-1\) factors \(\psi(\eta_1)\), \(\psi(\eta_2)\), \(\ldots\) \(\psi(\eta_{e-1})\), it is divisible by \(q\) for all the values \(\eta=u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\) except the value \(\eta=u_r\). Thus, if \(f(\alpha)\equiv 0, \mo{q}\) for \(\eta=u_r\), the product \(f(\alpha)\Psi(\eta)\) is congruent to zero, \(\mo{q}\), for all the values \(\eta=u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\) without exception, and so contains the real factor \(q\). Conversely, if \(f(\alpha)\Psi(\eta)\) is divisible by \(q\), then the two factors taken together must be divisible by \(q\) for all the values \(\eta=u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\), and since \(\Psi(\eta)\) is not divisible by \(q\) for \(\eta=u_r\), it must be the other factor that is divisible: \(f(\alpha)\equiv0, \mo{q}\) for \(\eta=u_r\).

\Head{\SecMark{7-s6}{§ 6}§. 6.}
As shown in \Go{en-7-s2}{§ 2}, the coefficients of a complex number of the form
\[\varphi(\eta) = a\eta+a_1\eta_1+a_2\eta_2+\ldots+a_{e-1}\eta_{e-1}\]
can be chosen in infinitely many different ways so that the norm \(N\varphi(\eta)\) is divisible by the prime \(q\) belonging to the exponent \(f\), and is thus a multiple of \(q\). In many cases, but not always, we can even find complex numbers whose norm is the real prime \(q\) itself, so that \(q=\varphi(\eta)\varphi(\eta_1)\varphi(\eta_2)\ldots\varphi(\eta_{e-1})\). Then, when the corresponding congruence roots are substituted for the periods, the complex number \(\varphi(\eta)\) must become divisible by \(q\), so that \(\varphi(u_r)\equiv 0, \mo{q}\) for some particular value of \(r\). Now if the norm of \(\varphi(\eta)\) equals \(q\), then \(\varphi(\eta)\) is a \NFolio{K27}{342}prime factor of the real number \(q\) that cannot be decomposed any further into factors. Indeed, if \(\varphi(\eta)\) could be decomposed into two complex factors, so that \(\varphi(\eta)=f(\alpha)g(\alpha)\), then first of all, since \(\varphi(\eta)\equiv 0, \mo{q}\) for \(\eta=u_r\), one of the two factors, which I take to be \(f(\alpha)\), would also have to be congruent to zero, \(\mo{q}\), for \(\eta=u_r\). But it follows further from \(\varphi(\eta)=f(\alpha)g(\alpha)\), on changing \(\alpha\) to \(\alpha^{\gamma}\), \(\alpha^{\gamma^2}\), \(\ldots\) \(\alpha^{\gamma^{e-1}}\) and multiplying the equations, that
\[\begin{gathered} \varphi(\eta)\varphi(\eta_1)\varphi(\eta_2)\ldots\varphi(\eta_{e-1})\\ = f(\alpha)f(\alpha^{\gamma})f(\alpha^{\gamma^2})\ldots f(\alpha^{\gamma^{e-1}})g(\alpha)g(\alpha^{\gamma})g(\alpha^{\gamma^2})\ldots g(\alpha^{\gamma^{e-1}}). \end{gathered}\]
Now since \(f(\alpha)\equiv 0\) for \(\eta=u_r\), the product \(f(\alpha)f(\alpha^{\gamma})f(\alpha^{\gamma^2})\ldots f(\alpha^{\gamma^{e-1}})\) is divisible by \(q\) and hence equal to \(qF(\alpha)\); and since \(\varphi(\eta)\varphi(\eta_1)\varphi(\eta_2)\ldots\varphi(\eta_{e-1})=q\), canceling the common factor \(q\) gives
\[1 = F(\alpha)g(\alpha)g(\alpha^{\gamma})g(\alpha^{\gamma^2})\ldots g(\alpha^{\gamma^{e-1}}).\]
Thus the factors on the right must all be nothing but complex units, and in particular \(g(\alpha)\) must be a complex unit. Thus, however we decompose the number \(\varphi(\eta)\), whose norm is the prime \(q\), into two factors, one of them is always just a complex unit, and \(\varphi(\eta)\) really is a complex \emph{prime}. Now if any complex number \(f(\alpha)\) contains this prime factor \(\varphi(\eta)\) of the real prime \(q\) as a factor, so that \(f(\alpha)=\varphi(\eta)g(\alpha)\), we must have \(f(\alpha)\equiv 0, \mo{q}\) for \(\eta=u_r\), because \(\varphi(u_r)\equiv 0, \mo{q}\). We cannot simply state a converse to this theorem, for in many cases there is no such prime factor of \(q\), even though the congruence condition \(f(\alpha)\equiv 0, \mo{q}\) for \(\eta=u_r\) is actually satisfied. But this congruence condition, as the enduring property of a complex number that does not depend on the accident of whether \(q\) can be represented as a product of \(e\) conjugate complex numbers, will now serve as the definition of the complex prime factors. These may or may not then be representable on their own as actual complex numbers; in the latter case they will be called \emph{ideal} prime factors. Instead of the congruence condition itself, though, we will choose the way of expressing it at the end of the preceding section, because this is the easiest to extend to the case where a complex number contains one and the same prime factor several times.

The general definition of the real or ideal prime factors of a given complex number is therefore as follows:

\emph{Let \(\psi(\eta)\) be a complex number formed from the \(e\) periods of \(f\) terms each, of such a kind that its norm \(\psi(\eta)\psi(\eta_1)\psi(\eta_2)\ldots\psi(\eta_{e-1})\)} \NFolio{K27}{343}\emph{is divisible by the real prime \(q\) belonging to the exponent \(f\) but not by \(q^2\), and that \(\psi(u)\equiv 0, \mo{q}\). Then set}
\[\Psi(\eta) = \psi(\eta_1)\psi(\eta_2)\ldots\psi(\eta_{e-1}).\]
\emph{If now any complex number \(f(\alpha)\) has the property that the product \(f(\alpha)\Psi(\eta_r)\) is divisible by \(q\), we will express this by saying that \(f(\alpha)\) contains the prime factor of \(q\) belonging to \(\eta_r=u\). If further \(f(\alpha)\) has the property that \(f(\alpha)(\Psi(\eta_r))^{\mu}\) is divisible by \(q^{\mu}\) but \(f(\alpha)(\Psi(\eta_r))^{\mu+1}\) is not divisible by \(q^{\mu+1}\), we will say that \(f(\alpha)\) contains the prime factor of \(q\) belonging to \(\eta_r=u\) exactly \(\mu\) times.}

The usefulness of this definition can become clear only from the theory based on it. In that theory we will show that we can calculate with the properties of complex numbers that we have just defined as their prime factors, and that in many cases also give \emph{actual} prime factors of those numbers, in exactly the same way as with the integer prime factors of composite integers. But first we still have to show here that these prime factors are entirely independent of the \emph{particular} properties of the complex number \(\Psi(\eta)\) used to find them, or that we always get exactly the same prime factors even if we use another number with the same \emph{general} properties given above in place of the complex number \(\Psi(\eta)\).

Let \(\psi'(\eta)\), then, be another complex number such that \(\psi'(\eta)\psi'(\eta_1)\psi'(\eta_2)\ldots\psi'(\eta_{e-1})\) is divisible by \(q\) but not by \(q^2\), and \(\psi'(u)\equiv 0, \mo{q}\); also let \(\Psi'(\eta)=\psi'(\eta_1)\psi'(\eta_2)\ldots\psi'(\eta_{e-1})\). The claim is that if \(f(\alpha)(\Psi(\eta_r))^{\mu}\) is divisible by \(q^{\mu}\) but \(f(\alpha)(\Psi(\eta_r))^{\mu+1}\) is not divisible by \(q^{\mu+1}\), then \(f(\alpha)(\Psi'(\eta_r))^{\mu}\) must also be divisible by \(q^{\mu}\), but \(f(\alpha)(\Psi'(\eta_r))^{\mu+1}\) must not be divisible by \(q^{\mu+1}\). By assumption we have
\[f(\alpha)(\Psi(\eta_r))^{\mu} = q^{\mu}Q(\alpha),\]
and \(Q(\alpha)\Psi(\eta_r)\) is not divisible by \(q\), or, what amounts to the same thing, \(Q(\alpha)\) is not congruent to zero, \(\mo{q}\), for \(\eta_r=u\). Multiplying now by \((\psi(\eta_r))^{\mu}(\Psi'(\eta_r))^{\mu}\) gives
\[f(\alpha)(\psi(\eta_r))^{\mu}(\Psi(\eta_r))^{\mu}(\Psi'(\eta_r))^{\mu} = q^{\mu}Q(\alpha)(\psi(\eta_r))^{\mu}(\Psi'(\eta_r))^{\mu}.\]
Now \(\psi(\eta_r)\Psi(\eta_r)\), the norm of \(\psi(\eta)\), equals \(qP\), where \(P\) is an integer not divisible by \(q\); moreover, \(\psi(\eta_r)\Psi'(\eta_r)=qR(\eta_r)\), that is, it is a complex number divisible by \(q\). Substituting these expressions in the equation and \NFolio{K27}{344}canceling the common factor \(q^{\mu}\), we get
\[f(\alpha)(\Psi'(\eta_r))^{\mu}P^{\mu} = q^{\mu}Q(\alpha)(R(\eta_r))^{\mu};\]
and since \(P\) is not divisible by \(q\), it follows that \(f(\alpha)(\Psi'(\eta_r))^{\mu}\) must be divisible by \(q^{\mu}\). Multiplying once more by \(\Psi'(\eta_r)\) gives
\[f(\alpha)(\Psi'(\eta_r))^{\mu+1}P^{\mu} = q^{\mu}Q(\alpha)(R(\eta_r))^{\mu}\Psi'(\eta_r).\]
But \(Q(\alpha)(R(\eta_r))^{\mu}\Psi'(\eta_r)\) is not divisible by \(q\), because none of the three factors is divisible by \(q\) for \(\eta_r=u\); so \(f(\alpha)(\Psi'(\eta_r))^{\mu+1}\) is not divisible by \(q^{\mu+1}\) either. It really makes no difference, then, whether we use the complex number \(\Psi(\eta)\) or \(\Psi'(\eta)\) to investigate the prime factor contained in \(f(\alpha)\).

We have expressed the condition that \(f(\alpha)\) contain the prime factor of \(q\) belonging to \(\eta_r=u\) once by means of \(f\) congruences that the coefficients of the complex number \(f(\alpha)\) must satisfy. We will now also show how to express by congruences the condition that \(f(\alpha)\) contain such a prime factor several times. Putting \(f(\alpha)\) back in the form
\[f(\alpha) = \varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^2\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta)\]
gives
\[f(\alpha)\Psi(\eta_r) = \varphi(\eta)\Psi(\eta_r)+\alpha\varphi_1(\eta)\Psi(\eta_r)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta)\Psi(\eta_r).\]
Now if \(f(\alpha)\) contains once the prime factor belonging to \(\eta_r=u\) of the real prime \(q\) belonging to the exponent \(f\), so that \(f(\alpha)\Psi(\eta_r)\) is divisible by \(q\), then, as \Go{en-7-s4}{§ 4} shows, \(\varphi(\eta)\), \(\varphi_1(\eta)\), \(\ldots\) \(\varphi_{f-1}(\eta)\) must all contain the same ideal prime factor. Hence \(\varphi(\eta)\Psi(\eta_r)\), \(\varphi_1(\eta)\Psi(\eta_r)\), \(\ldots\) \(\varphi_{f-1}(\eta)\Psi(\eta_r)\) must all be divisible by \(q\) as well. Accordingly, if we set
\[\varphi(\eta)\Psi(\eta_r) = q\varphi'(\eta), \quad \varphi_1(\eta)\Psi(\eta_r) = q\varphi_1'(\eta), \quad \ldots \quad \varphi_{f-1}(\eta)\Psi(\eta_r) = q\varphi_{f-1}'(\eta),\]
we get
\[f(\alpha)\Psi(\eta_r) = q[\varphi'(\eta)+\alpha\varphi_1'(\eta)+\alpha^2\varphi_2'(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}'(\eta)].\]
Now if \(f(\alpha)\) contains the prime factor of \(q\) belonging to \(\eta_r=u\) twice, then \(f(\alpha)(\Psi(\eta_r))^2\) is divisible by \(q^2\); so if we multiply once more by \(\Psi(\eta_r)\), then \(\varphi'(\eta)\Psi(\eta_r)\), \(\varphi_1'(\eta)\Psi(\eta_r)\), \(\ldots\) \(\varphi_{f-1}'(\eta)\Psi(\eta_r)\) must again each be divisible by \(q\), and consequently \(\varphi(\eta)(\Psi(\eta_r))^2\), \(\varphi_1(\eta)(\Psi(\eta_r))^2\), \(\ldots\) \(\varphi_{f-1}(\eta)(\Psi(\eta_r))^2\) must all be divisible by \(q^2\). Continuing in this way, we see that if \(f(\alpha)(\Psi(\eta_r))^{\mu}\) is divisible by \(q^{\mu}\), then \(\varphi(\eta)(\Psi(\eta_r))^{\mu}\), \(\varphi_1(\eta)(\Psi(\eta_r))^{\mu}\), \(\ldots\) \(\varphi_{f-1}(\eta)(\Psi(\eta_r))^{\mu}\) must always each be divisible by \(q^{\mu}\) as well. Or, what amounts to the same thing, if \(f(\alpha)\) contains \(\mu\) times the prime factor of \(q\) \NFolio{K27}{345}belonging to \(\eta_r=u\), then each of the complex numbers \(\varphi(\eta)\), \(\varphi_1(\eta)\), \(\varphi_2(\eta)\), \(\ldots\) \(\varphi_{f-1}(\eta)\), formed from the periods, must contain the same prime factor \(\mu\) times. Now if we expand the product \(\varphi_k(\eta)(\Psi(\eta_r))^{\mu}\) in linear form, so that
\[\varphi_k(\eta)(\Psi(\eta_r))^{\mu} = C\eta+C_1\eta_1+C_2\eta_2+\ldots+C_{e-1}\eta_{e-1},\]
it follows very easily that
\[\begin{gathered} \varphi_k(\eta)(\Psi(\eta_r))^{\mu}+\varphi_k(\eta_1)(\Psi(\eta_{r+1}))^{\mu}+\ldots+\varphi_k(\eta_{e-1})(\Psi(\eta_{r+e-1}))^{\mu}\\ = -(C+C_1+C_2+\ldots+C_{e-1}) \end{gathered}.\]
Multiplying once more by \((\Psi(\eta_r))^{\mu}\) and noting that \(\Psi(\eta_r)\Psi(\eta_s)\) is always divisible by \(q\) except in the one case \(r=s\), we get
\[\varphi_k(\eta)(\Psi(\eta_r))^{2\mu} \equiv -(C+C_1+C_2+\ldots+C_{e-1})(\Psi(\eta_r))^{\mu}, \mo{q^{\mu}}.\]

It follows that the condition that \(\varphi_k(\eta)(\Psi(\eta_r))^{\mu}\) be divisible by \(q^{\mu}\) is identical to the condition \(C+C_1+C_2+\ldots+C_{e-1}\equiv 0, \mo{q^{\mu}}\). Thus the condition that \(f(\alpha)\) contain \(\mu\) times the (ideal) prime factor of \(q\) belonging to \(\eta_r=u\) is expressed by \(f\) congruences for the modulus \(q^{\mu}\) that must hold among the coefficients of the complex number \(f(\alpha)\). We also point out explicitly that these congruences are only of the first degree in the coefficients of \(f(\alpha)\); for \(\varphi_k(\eta)\) contains them only linearly, and \((\Psi(\eta_r))^{\mu}\) does not contain them at all. Thus \(C\), \(C_1\), \(C_2\), \(\ldots\) \(C_{e-1}\) too contain the coefficients only linearly.

\Head{\SecMark{7-s7}{§ 7}§. 7.}
We now have to state and prove, for the ideal or actual prime factors of complex numbers defined in the preceding section, the same simple theorems that hold for calculating with the real integer prime factors of integers. Let us first prove the following theorem:

\emph{The expanded product of two or more complex numbers has exactly the same prime factors as the factors of the product taken together.}

Let \(f(\alpha)\) and \(g(\alpha)\) be two complex factors, and \(h(\alpha)\) their expanded product, so that \(f(\alpha)g(\alpha)=h(\alpha)\). Let \(f(\alpha)\) contain the prime factor of \(q\) belonging to \(\eta_r=u\) exactly \(\mu\) times, and \(g(\alpha)\) the same factor exactly \(\nu\) times. The claim is that \(h(\alpha)\) contains it exactly \(\mu+\nu\) times. By assumption, \(f(\alpha)(\Psi(\eta_r))^{\mu}=q^{\mu}Q(\alpha)\) and \(g(\alpha)(\Psi(\eta_r))^{\nu}=q^{\nu}R(\alpha)\), and \NFolio{K27}{346}neither \(Q(\alpha)\Psi(\eta_r)\) nor \(R(\alpha)\Psi(\eta_r)\) is divisible by \(q\), since otherwise \(f(\alpha)\) or \(g(\alpha)\) would contain \(\mu+1\) times or \(\nu+1\) times the prime factor of \(q\) belonging to \(\eta_r=u\), contrary to the assumption. It follows that \(f(\alpha)g(\alpha)(\Psi(\eta_r))^{\mu+\nu}=q^{\mu+\nu}Q(\alpha)R(\alpha)\), and hence also that \(h(\alpha)(\Psi(\eta_r))^{\mu+\nu}=q^{\mu+\nu}Q(\alpha)R(\alpha)\). If we multiply once more by \(\Psi(\eta_r)\), then \(h(\alpha)(\Psi(\eta_r))^{\mu+\nu+1}\) is still not divisible by any power higher than \(q^{\mu+\nu}\), for \(Q(\alpha)R(\alpha)\Psi(\eta_r)\) is not divisible by \(q\), since none of the three factors of this product becomes congruent to zero for \(\eta_r=u\). What we have proved here for an arbitrary ideal prime factor plainly holds for all; and since each factor of the product can in turn be imagined decomposed into factors, it is clear that the theorem holds just the same for any product of arbitrarily many factors.

That a complex number given as a product of several factors is divisible by \(q\) when it contains all \(e\) ideal prime factors of \(q\), and is not divisible by \(q\) when any one of these prime factors is missing from it, has already been shown above in \Go{en-7-s5}{§ 5}. The only difference is that we did not yet use the expression \emph{ideal prime factor} there, but instead used the congruence condition that means the same thing. Here we extend the theorem as follows:

\emph{If a complex number \(f(\alpha)\) contains all the ideal prime factors of \(q\), and the one occurring least often in it occurs \(\mu\) times, then the number is divisible by \(q^{\mu}\).}

By assumption we have the following congruences:
\[f(\alpha)(\Psi(\eta))^{\mu} \equiv 0, \quad f(\alpha)(\Psi(\eta_1))^{\mu} \equiv 0, \quad \ldots \quad f(\alpha)(\Psi(\eta_{e-1}))^{\mu} \equiv 0, \mo{q^{\mu}}.\]
So we also have their sum:
\[f(\alpha)[(\Psi(\eta))^{\mu}+(\Psi(\eta_1))^{\mu}+\ldots+(\Psi(\eta_{e-1}))^{\mu}] \equiv 0, \mo{q^{\mu}}.\]
The expression in brackets, however, is a real integer not divisible by \(q\), because, as is easy to show, it does not contain even a single ideal prime factor of \(q\). Thus \(f(\alpha)\) must be divisible by \(q^{\mu}\), as claimed.

\emph{If the complex number \(f(\alpha)\) contains exactly \(m\) ideal prime factors of the real prime \(q\) belonging to the exponent \(f\), whether they are distinct, partly the same, or all the same, then the norm \(Nf(\alpha)\) contains the factor \(q^{mf}\), but no higher power of \(q\).}

The conjugate complex numbers \(f(\alpha)\), \(f(\alpha^{\gamma})\), \(f(\alpha^{\gamma^2})\), \(\ldots\) \(f(\alpha^{\gamma^{\lambda-2}})\) all contain the same number of ideal prime factors of \(q\), exactly \(m\) each. \NFolio{K27}{347}Indeed, if we just change the names of the prime factors in \(f(\alpha^{\gamma^{h}})\), each by one step, we get the prime factors contained in \(f(\alpha^{\gamma^{h+1}})\). The product of all these \(\lambda-1\) conjugate factors, which equals \(Nf(\alpha)\), must therefore contain exactly \((\lambda-1)m\), that is, \(e\cdot f\cdot m\) ideal prime factors of \(q\). Moreover, it is easy to see that all \(e\) different prime factors of \(q\) occur equally often in this product, for otherwise \(Nf(\alpha)\) could not even be an integer. Each of these prime factors must therefore occur exactly \(mf\) times, so the exact power dividing \(Nf(\alpha)\) must be \(q^{fm}\).

This gives us at once the following important theorem:

\emph{Every given complex number contains only a definite finite number of (ideal) prime factors.}

But conversely, if we know the ideal prime factors of a complex number, we have to ask whether they can belong to only a single definite complex number or to different complex numbers as well. If \(f(\alpha)\) and \(\varphi(\alpha)\) are two complex numbers that contain exactly the same (ideal) prime factors, then first of all it is clear from the theorem just proved that their norms must be equal, so that we must have \(Nf(\alpha)=N\varphi(\alpha)\). Let \(f(\alpha)\) and \(\varphi(\alpha)\) each contain \(m\) prime factors of the prime \(q\) belonging to the exponent \(f\), \(m'\) prime factors of the prime \(q'\) belonging to the exponent \(f'\), \(m''\) prime factors of the prime \(q''\) belonging to the exponent \(f''\), etc. Then
\[Nf(\alpha) = N\varphi(\alpha) = q^{mf}\cdot q'^{m'f'}\cdot q''^{m''f''}\ldots.\]
Since \(f(\alpha)\) contains the same (ideal) prime factors as \(\varphi(\alpha)\), the product \(f(\alpha)\varphi(\alpha^{\gamma})\varphi(\alpha^{\gamma^2})\ldots\varphi(\alpha^{\gamma^{\lambda-2}})\) must also contain exactly the same ones as \(N\varphi(\alpha)\). Thus it must contain all the (ideal) prime factors of \(q\), each \(mf\) times, all the prime factors of \(q'\), each \(m'f'\) times, all the prime factors of \(q''\), each \(m''f''\) times, etc. Hence, by a theorem proved above, \(f(\alpha)\varphi(\alpha^{\gamma})\varphi(\alpha^{\gamma^2})\ldots\varphi(\alpha^{\gamma^{\lambda-2}})\) must be divisible by \(q^{mf}\), and likewise by \(q'^{m'f'}\), by \(q''^{m''f''}\), etc., and consequently also by their product, that is, by \(N\varphi(\alpha)\). We thus have
\[\frac{f(\alpha)\varphi(\alpha^{\gamma})\varphi(\alpha^{\gamma^2})\ldots\varphi(\alpha^{\gamma^{\lambda-2}})}{N\varphi(\alpha)} = \frac{f(\alpha)}{\varphi(\alpha)} = E(\alpha),\]
where \(E(\alpha)\) denotes a complex integer. It follows further that
\[f(\alpha) = \varphi(\alpha)E(\alpha) \text{ and } Nf(\alpha) = N\varphi(\alpha)\cdot NE(\alpha),\]
and since \(N\varphi(\alpha)=Nf(\alpha)\), it follows that
\[NE(\alpha) = 1.\]
\NFolio{K27}{348}So \(E(\alpha)\) is a complex unit, and we have the following theorem:

\emph{Two complex numbers that have exactly the same (ideal) prime factors differ only by a complex unit, which may be introduced as a factor.}

Let a divisor \(\varphi(\alpha)\) now have exactly the same (ideal) prime factors as we just assumed for this complex number; but let a dividend \(f(\alpha)\) not only have those same factors but have others besides, or have the same ones several times. Then it is easy to show that \(f(\alpha)\) is divisible by \(\varphi(\alpha)\), that is, that the quotient is a complex \emph{integer}. For if we again put the quotient in the form
\[\frac{f(\alpha)}{\varphi(\alpha)} = \frac{f(\alpha)\varphi(\alpha^{\gamma})\varphi(\alpha^{\gamma^2})\ldots\varphi(\alpha^{\gamma^{\lambda-2}})}{N\varphi(\alpha)},\]
the numerator \(f(\alpha)\varphi(\alpha^{g})\varphi(\alpha^{g^2})\ldots\varphi(\alpha^{g^{\lambda-2}})\) has all the (ideal) prime factors that the denominator \(N\varphi(\alpha)\) contains, since by assumption \(f(\alpha)\) contains all the prime factors of \(\varphi(\alpha)\). This numerator thus contains all the prime factors of \(q\), each \(mf\) times, which is why it must be divisible by \(q^{mf}\). It further contains all the prime factors of \(q'\), each \(m'f'\) times, which is why it must be divisible by \(q'^{m'f'}\), etc. The numerator thus contains as a factor the integer \(q^{mf}q'^{m'f'}q''^{m''f''}\ldots\), which equals \(N\varphi(\alpha)\). Consequently
\[\frac{f(\alpha)}{\varphi(\alpha)} = Q(\alpha),\]
and \(Q(\alpha)\) is a complex integer. It follows further that \(f(\alpha)=\varphi(\alpha)Q(\alpha)\); and since the product contains the ideal prime factors of both factors taken together, it follows that \(Q(\alpha)\) must contain exactly all the prime factors that make up the excess of the prime factors of the dividend \(f(\alpha)\) over those of the divisor \(\varphi(\alpha)\). Thus we have the following theorem:

\emph{A complex number is divisible by another if all the (ideal) prime factors of the divisor are also contained in the dividend, and the quotient contains exactly the excess of the (ideal) prime factors of the dividend over those of the divisor.}

We have dealt here with the prime factors of those primes that belong to divisors of \(\lambda-1\) for the modulus \(\lambda\); the prime factors of \(\lambda\) itself still need special mention. Since
\[(x-\alpha)(x-\alpha^2)\ldots(x-\alpha^{\lambda-1}) = x^{\lambda-1}+x^{\lambda-2}+\ldots+x+1,\]
putting \(x=1\) gives
\[(1-\alpha)(1-\alpha^2)(1-\alpha^3)\ldots(1-\alpha^{\lambda-1}) = \lambda.\]
\NFolio{K27}{349}Thus \(1-\alpha\), \(1-\alpha^2\), etc. are factors of \(\lambda\), and prime factors at that: for if we set \(1-\alpha=f(\alpha)\varphi(\alpha)\), we must also have \(Nf(\alpha)\cdot N\varphi(\alpha)=\lambda\). It follows that one of the two integer factors \(Nf(\alpha)\) or \(N\varphi(\alpha)\) must equal one, and hence that one of the two complex numbers \(f(\alpha)\) or \(\varphi(\alpha)\) must be a complex unit. These prime factors of \(\lambda\) have the peculiarity that they are equal to one another once we set aside the units by which they are multiplied; for \(1-\alpha^{n}=(1-\alpha)(1+\alpha+\alpha^2+\ldots+\alpha^{n-1})\), and \(1+\alpha+\alpha^2+\ldots+\alpha^{n-1}\) is a complex unit. So here the question is never which prime factors of \(\lambda\) a complex number contains, but only how many of them it contains. If \(f(\alpha)\) is any complex number, then obviously
\[(f(\alpha))^{\lambda} \equiv f(1), \mo{\lambda}.\]
Now if \(f(\alpha)\) contains a prime factor of \(\lambda\), then \((f(\alpha))^{\lambda}\), since it has \(\lambda\) of them, is divisible by \(\lambda\). Hence \(f(1)\), that is, the sum of all the coefficients of \(f(\alpha)\), must also be divisible by \(\lambda\). But if this condition is satisfied, we can make the sum of the coefficients equal to zero by repeatedly adding or subtracting the equation \(1+\alpha+\alpha^2+\ldots+\alpha^{\lambda-1}=0\); the complex number is then obviously divisible by \(1-\alpha\), even if \(\alpha\) denotes an arbitrary variable quantity. Thus, if we want to know how many prime factors of \(\lambda\) a complex number contains, we need only see how many times in succession it can be divided by \(1-\alpha\).

\Head{\SecMark{7-s8}{§ 8}§. 8.}
Now that we have found in the preceding section the simple rules for calculating with the prime factors of complex numbers (which are always the same, whether the prime factors can be represented on their own as complex numbers or are only ideal), we will make some further investigations into the actuality or ideality of complex numbers given by their prime factors. In these, everything will turn chiefly on a single main question: \emph{Which ideal prime factors compose to form actual complex numbers, and which do not?}

The product of all the conjugate ideal prime factors of a given real prime \(q\) is always an actual complex number, namely the number \(q\) itself, which may also have a complex unit as a factor. For by our definition the number \(q\) really does contain all the conjugate prime factors of \(q\), and their number is \(e\) if \(q\) belongs to the exponent \(f\), \(\mo{\lambda}\), and \(ef=\lambda-1\).

\NFolio{K27}{350}Further, if \(I(\alpha)\) is any (ideal) complex number containing arbitrary given prime factors, its norm
\[NI(\alpha) = I(\alpha)\cdot I(\alpha^{\gamma})\cdot I(\alpha^{\gamma^2})\ldots I(\alpha^{\gamma^{\lambda-2}})\]
is always an \emph{actual} number. More precisely, if \(I(\alpha)\) contains, \(\mu\) times, the prime factor belonging to \(u=\eta_r\) of the prime \(q\) belonging to the exponent \(f\), and further, \(\mu'\) times, the prime factor belonging to \(u'=\eta_{r'}'\) of the prime \(q'\) belonging to the exponent \(f'\), etc., then
\[NI(\alpha) = q^{\mu f}q'^{\mu'f'}\ldots;\]
for \(q^{\mu f}q'^{\mu'f'}\ldots\) does indeed contain all the prime factors occurring in \(I(\alpha)I(\alpha^{\gamma})I(\alpha^{\gamma^2})\ldots I(\alpha^{\gamma^{\lambda-2}})\), each exactly as often as it occurs in this product, and no others. But this is also the only general way of composing ideal complex numbers into actual ones that suggests itself.

Given any ideal complex number \(I(\alpha)\), we can always solve, in infinitely many different ways, the problem of finding other ideal numbers that give \emph{actual} complex numbers when multiplied by \(I(\alpha)\). Indeed, the problem can also be put this way: find actual complex numbers that have given (ideal) prime factors and may contain any others besides the given ones. To solve it we need only satisfy a certain number of congruences of the first degree that must hold for the coefficients of an actual complex number, and these never contradict one another but always admit infinitely many different solutions. So there are also always infinitely many ideal numbers that produce an actual complex number when multiplied by a given ideal number. Now if we always choose from among all these only those whose norms are as small as possible, we find the very remarkable result \emph{that a definite finite number of ideal multipliers always suffices to make all ideal complex numbers actual.} We will now prove this first main theorem.

As above, let the ideal complex number \(I(\alpha)\) contain the prime factor belonging to \(u=\eta_r\) of the prime \(q\) belonging to the exponent \(f\), \(\mu\) times, and the prime factor belonging to \(u'=\eta_{r'}'\) of the prime \(q'\) belonging to the exponent \(f'\), \(\mu'\) times, etc. Let
\[F(\alpha) = a_1\alpha+a_2\alpha^2+a_3\alpha^3+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\]
\NFolio{K27}{351}be an actual complex number that is to contain all the prime factors of \(I(\alpha)\), and so the ideal factor \(I(\alpha)\) itself as well. Now, for \(F(\alpha)\) to contain \(\mu\) times the prime factor of \(q\) belonging to \(u=\eta_r\), we have to satisfy \(f\) congruences for the modulus \(q^{\mu}\). Let them be
\[\Phi \equiv 0, \quad \Phi_1 \equiv 0, \quad \Phi_2 \equiv 0, \quad \ldots \quad \Phi_{f-1} \equiv 0, \mo{q^{\mu}}.\]
Further, for \(F(\alpha)\) to contain \(\mu'\) times the prime factor of \(q'\) belonging to \(u'=\eta_{r'}'\), we have to satisfy a further \(f'\) congruences for the modulus \(q'^{\mu'}\); let them be
\[\Phi' \equiv 0, \quad \Phi_1' \equiv 0, \quad \Phi_2' \equiv 0, \quad \ldots \quad \Phi_{f'-1}' \equiv 0, \mo{q'^{\mu'}};\]
and so on. And, as shown, all these congruences are only linear in the coefficients \(a_1\), \(a_2\), \(a_3\), \(\ldots\) \(a_{\lambda-1}\) that we are to determine.

We now give each of the \(\lambda-1\) coefficients of the complex number \(F(\alpha)\) all the values \(0\), \(1\), \(2\), \(3\), \(\ldots\) \(k-1\), so that in all there are \(k^{\lambda-1}\) combinations of values, giving as many different complex numbers. For these different combinations of values, each of the quantities \(\Phi\), \(\Phi_1\), \(\Phi_2\), \(\ldots\) \(\Phi_{f-1}\) can give only \(q^{\mu}\) different residues for the modulus \(q^{\mu}\); likewise each of the \(f'\) quantities \(\Phi'\), \(\Phi_1'\), \(\Phi_2'\), \(\ldots\) \(\Phi_{f'-1}'\) can give only \(q'^{\mu'}\) different residues for the modulus \(q'^{\mu'}\), etc. Thus the number of all the different combinations of residues that can occur at all is \(q^{\mu f}q'^{\mu'f'}\ldots\). If we now take \(k\) large enough that \(k^{\lambda-1}>q^{\mu f}q'^{\mu'f'}\ldots\), so that the number of combinations of values of the coefficients is greater than the number of all combinations of residues of the quantities denoted by \(\Phi\), then there must always be some combinations of residues that recur. Suppose that for the particular values \(a_1=m_1\), \(a_2=m_2\), \(a_3=m_3\), \(\ldots\) \(a_{\lambda-1}=m_{\lambda-1}\) the quantities \(\Phi\), \(\Phi_1\), \(\ldots\) \(\Phi_{f-1}\), modulo \(q^{\mu}\), and \(\Phi'\), \(\Phi_1'\), \(\ldots\) \(\Phi_{f'-1}'\), modulo \(q'^{\mu'}\), etc., each give the same residues as for the values \(a_1=n_1\), \(a_2=n_2\), \(a_3=n_3\), \(\ldots\) \(a_{\lambda-1}=n_{\lambda-1}\). It follows that the quantities \(a_1\), \(a_2\), \(a_3\), \(\ldots\) \(a_{\lambda-1}\), since they occur only linearly in all these expressions, must all become congruent to zero for \(a_1=m_1-n_1\), \(a_2=m_2-n_2\), \(a_3=m_3-n_3\), \(\ldots\) \(a_{\lambda-1}=m_{\lambda-1}-n_{\lambda-1}\). So all the congruences necessary and sufficient for \(F(\alpha)\) to have the required ideal prime factors can always be satisfied if we give the coefficients only positive or negative values that, apart from their sign, are no greater than \(k-1\), where \(k\) is determined only by the condition \(k^{\lambda-1}>q^{\mu f}q'^{\mu'f'}\ldots\).

Now that we have found a certain limit of size that the coefficients of the complex number \(F(\alpha)\) need not exceed \NFolio{K27}{352}to satisfy the conditions of the problem, we will now see how large the norm of such a complex number can be at most.

If we multiply the two reciprocal complex numbers \(F(\alpha)\) and \(F(\alpha^{-1})\) together, then change \(\alpha\) to \(\alpha^2\), \(\alpha^3\), \(\ldots\) \(\alpha^{\frac{1}{2}(\lambda-1)}\) and add, we get the following equation very easily:
\[\begin{aligned} &F(\alpha)F(\alpha^{-1})+F(\alpha^2)F(\alpha^{-2})+F(\alpha^3)F(\alpha^{-3})+\ldots+F(\alpha^{\frac{1}{2}(\lambda-1)})F(\alpha^{\frac{1}{2}(\lambda+1)})\\ &= \frac{1}{2}\lambda(a_1^2+a_2^2+a_3^2+\ldots+a_{\lambda-1}^2)-\frac{1}{2}(a_1+a_2+a_3+\ldots+a_{\lambda-1})^2. \end{aligned}\]
Now if the coefficients \(a_1\), \(a_2\), \(\ldots\) \(a_{\lambda-1}\) are all no greater in absolute value than \(k-1\), it follows that
\[F(\alpha)F(\alpha^{-1})+F(\alpha^2)F(\alpha^{-2})+\ldots+F(\alpha^{\frac{1}{2}(\lambda-1)})F(\alpha^{\frac{1}{2}(\lambda+1)}) \leqq \frac{1}{2}\lambda(\lambda-1)(k-1)^2.\]
But from the greatest possible value the sum of all these always positive quantities can have, it is very easy to infer the greatest possible value of their product, which is the norm \(NF(\alpha)\). For such a product of positive quantities with a given sum takes its greatest possible value when its individual factors are all taken equal to one another: in the present case, then, when each factor is taken to be the \(\frac{1}{2}(\lambda-1)\)th part of the greatest possible sum of all the equal factors, and thus equal to \(\lambda(k-1)^2\). This makes the greatest possible product of them all equal to \(\lambda^{\frac{1}{2}(\lambda-1)}(k-1)^{\lambda-1}\). Thus we get
\[NF(\alpha) \leqq \lambda^{\frac{1}{2}(\lambda-1)}(k-1)^{\lambda-1}.\]
If we now take the number \(k\) so that, as required above, \(k^{\lambda-1}>q^{\mu f}\cdot q'^{\mu'f'}\ldots\) but \((k-1)^{\lambda-1}<q^{\mu f}\cdot q'^{\mu'f'}\ldots\), then we get
\[NF(\alpha) < \lambda^{\frac{1}{2}(\lambda-1)}\cdot q^{\mu f}\cdot q'^{\mu'f'}\ldots.\]
By assumption, the actual complex number \(F(\alpha)\) contains the ideal factor \(I(\alpha)\). So if we set \(F(\alpha)=M(\alpha)\cdot I(\alpha)\), then \(NF(\alpha)=NM(\alpha)\cdot NI(\alpha)\); and since \(NI(\alpha)=q^{\mu f}\cdot q'^{\mu'f'}\ldots\), we have
\[NM(\alpha) < \lambda^{\frac{1}{2}(\lambda-1)}.\]
Thus the multipliers that make arbitrary ideal complex numbers actual can always be chosen so that their norms are smaller than the definite number \(\lambda^{\frac{1}{2}(\lambda-1)}\); and since the number of such ideal numbers can only be finite and bounded, we have proved the following theorem:

\emph{There is always a definite finite number of ideal complex multipliers that are necessary and sufficient to make all ideal complex numbers actual.}

\NFolio{K27}{353}\Head{\SecMark{7-s9}{§ 9}§. 9.}
We now use the main theorem proved in the preceding section as the basis for a classification of ideal complex numbers, stipulating the following:

\emph{All the (ideal) complex numbers that become actual complex numbers when multiplied by one and the same (ideal) number are to be called \Sp{equivalent} and together make up a \Sp{class}.}

An \emph{actual} complex number, multiplied by an \emph{ideal} one, can only ever give an \emph{ideal} product, never an actual one. This is an immediate consequence of the theorem proved in \Go{en-7-s7}{§ 7}, according to which an actual complex number is divisible by another actual one if all the ideal prime factors of the divisor are also contained in the dividend, and the quotient is then again an actual complex number. For if an actual number multiplied by an ideal one gave an actual number as its product, then an actual number divided by another actual one that has no ideal prime factors other than those of the first would also have to give an ideal number as its quotient. This contradicts the theorem just cited.

Let \(f(\alpha)\) and \(\varphi(\alpha)\) now be two \emph{equivalent} ideal numbers; specifically, let both become actual when multiplied by the same ideal number \(M(\alpha)\). Let \(f(\alpha)\) also become an actual number when multiplied by \(\psi(\alpha)\). Then I claim that \(\varphi(\alpha)\) too, when multiplied by \(\psi(\alpha)\), must give an actual number. Since \(f(\alpha)\cdot M(\alpha)\) is actual, it follows that \(f(\alpha^2)f(\alpha^3)\ldots f(\alpha^{\lambda-1})\cdot M(\alpha^2)\cdot M(\alpha^3)\ldots M(\alpha^{\lambda-1})\) must be actual too. Multiplying this by the actual number \(\varphi(\alpha)M(\alpha)\), we find further that \(\varphi(\alpha)f(\alpha^2)f(\alpha^3)\ldots f(\alpha^{\lambda-1})\cdot NM(\alpha)\) must be an actual number. And since the factor \(NM(\alpha)\) is actual, the other factor \(\varphi(\alpha)f(\alpha^2)f(\alpha^3)\ldots f(\alpha^{\lambda-1})\) must be actual too. Finally, if we multiply by the actual number \(f(\alpha)\psi(\alpha)\) and note that \(Nf(\alpha)\) is actual, it follows that \(\varphi(\alpha)\psi(\alpha)\) must be actual as well, as claimed. Thus:

\emph{If two ideal complex numbers are \Sp{equivalent}, then every multiplier that makes one of them an actual number also makes the other an actual number.}

\noindent This theorem also gives the following one at once:

\emph{If two ideal numbers are \Sp{equivalent} to one and the same third number, then they are also \Sp{equivalent} to each other.} \NFolio{K27}{354}For by the preceding theorem, all three of these numbers must have one and the same multiplier that makes them actual complex numbers.

Only with these theorems does the concept of \emph{equivalence} of ideal complex numbers attain its true perfection. They show that equivalence is a relation of ideal numbers to one another independent of the arbitrary choice of multipliers, and that the classification by equivalence and the finite number of different classes are both uniquely determined, for each value of \(\lambda\).

We also include actual complex numbers in the classification of ideal complex numbers. For the expression \emph{ideal complex number} has two different meanings, a broader and a narrower one. In the broader meaning of the ideal, the actual is only a special case of it; in the narrower meaning, the actual is the opposite of the ideal. The ideal and the actual are related here as the imaginary and the real. We must treat all the actual complex numbers as equivalent to one another; thus they make up a class of their own, which we take as the first class and call the \emph{principal class}. We cannot give definite rules for ordering the remaining classes until we have dealt with the composition of the different classes of equivalent numbers, about which we note the following:

\emph{Equivalent numbers multiplied by equivalent numbers always give equivalent products.}

Indeed, let \(f(\alpha)\) and \(f_1(\alpha)\) be two equivalent numbers, and let \(m(\alpha)\) be a multiplier that makes both actual. Further, let \(\varphi(\alpha)\) and \(\varphi_1(\alpha)\) be two other equivalent numbers, and let \(M(\alpha)\) be the multiplier that makes both actual. Then \(m(\alpha)M(\alpha)\) is obviously a multiplier that makes both the product \(f(\alpha)\cdot\varphi(\alpha)\) and the product \(f_1(\alpha)\cdot\varphi_1(\alpha)\) actual complex numbers; hence \(f(\alpha)\cdot\varphi(\alpha)\) and \(f_1(\alpha)\cdot\varphi_1(\alpha)\) are equivalent. This theorem can also be expressed as follows:

\emph{If we multiply any two ideal numbers together, the class to which the product belongs is completely determined by the classes to which the factors belong.}

If we multiply any ideal number by a number from each class, we get as many products as there are classes, and none of them can be equivalent to any other; in other words, each of these products belongs to a different class. Among them there must therefore always be \NFolio{K27}{355}one product, and \emph{only} one, that is actual or belongs to the principal class. Thus:

\emph{For every class of ideal numbers there is a definite class that gives the principal class when composed with it.}

There are also classes here that give the principal class when composed with themselves (classes ancipites); in particular, the principal class itself is always such a class. Besides it, however, there are also other classes with this property for particular values of \(\lambda\).

If we raise any ideal number \(f(\alpha)\) to powers, it is clear that the sequence of ideal numbers
\[f(\alpha), \quad f(\alpha)^2, \quad f(\alpha)^3, \quad f(\alpha)^4, \quad \text{etc.}\]
must contain equivalent numbers, for the number of non-equivalent numbers is finite. Now let \(f(\alpha)^r\) and \(f(\alpha)^s\) be equivalent, and let \(m(\alpha)\) be a multiplier that makes both actual numbers. Then \(f(\alpha)^r\cdot m(\alpha)\) is actual, and \(f(\alpha)^s\cdot m(\alpha)\) is actual too. If now \(s>r\), we can give the latter the form \(f(\alpha)^{s-r}\cdot f(\alpha)^r\cdot m(\alpha)\), and since \(f(\alpha)^r m(\alpha)\) is actual, the other factor \(f(\alpha)^{s-r}\) must also be actual. This gives us the following important theorem:

\emph{Every ideal complex number has the property that certain integer powers of it are actual complex numbers. All ideal complex numbers can therefore be represented as roots of actual complex numbers.}

Now let the \(h\)th power of the ideal number \(f(\alpha)\) be the lowest for which \(f(\alpha)^h\) becomes an actual complex number. Then all the numbers
\[1, \quad f(\alpha), \quad f(\alpha)^2, \quad f(\alpha)^3, \quad \ldots \quad f(\alpha)^{h-1}\]
must belong to different classes; for if \(f(\alpha)^r\) were equivalent to \(f(\alpha)^s\), where \(s>r\) and \(s\) and \(r\) are both less than \(h\), then it would follow as above that \(f(\alpha)^{s-r}\) is an actual number, contrary to the assumption, since \(s-r<h\). Now these \(h\) complex numbers may just exhaust all the classes there are, in which case the total number of classes is \(h\), or there may be other, non-equivalent ideal numbers. Let \(\varphi(\alpha)\) be such an ideal number, equivalent to none of those above. Then I claim that the ideal numbers
\[\varphi(\alpha), \quad \varphi(\alpha)f(\alpha), \quad \varphi(\alpha)f(\alpha)^2, \quad \ldots \quad \varphi(\alpha)f(\alpha)^{h-1}\]
\NFolio{K27}{356}are all non-equivalent, both to one another and to those above. Indeed, if \(\varphi(\alpha)f(\alpha)^r\) were equivalent to \(\varphi(\alpha)f(\alpha)^s\), where \(r\) and \(s\) are both less than \(h\), then \(f(\alpha)^r\) would also be equivalent to \(f(\alpha)^s\), which is impossible. And if \(\varphi(\alpha)f(\alpha)^r\) were equivalent to \(f(\alpha)^s\), then multiplying by \(f(\alpha)^{h-r}\) would imply that \(\varphi(\alpha)\) was equivalent to \(f(\alpha)^{s+h-r}\) or equivalent to \(f(\alpha)^{s-r}\), which likewise contradicts the assumption about \(\varphi(\alpha)\). It may now happen that these ideal numbers, together with the previous ones, exhaust all the non-equivalent numbers, in which case the total number of classes would be \(2h\); but there may also be other non-equivalent numbers besides these. In the latter case we prove in just the same way that a number \(\psi(\alpha)\) not equivalent to any of those above always brings with it the whole group
\[\psi(\alpha), \quad \psi(\alpha)f(\alpha), \quad \psi(\alpha)f(\alpha)^2, \quad \ldots \quad \psi(\alpha)f(\alpha)^{h-1},\]
whose numbers are non-equivalent both to one another and to those above. All the non-equivalent ideal numbers thus always arrange themselves in groups of \(h\) numbers each, from which it follows that their total number must always be a multiple of \(h\). We state this result as follows:

\emph{The total number of all the classes is always a multiple of the exponent of the lowest power to which an ideal number must be raised to become an actual one.}

Now if there really is an \emph{ideal} number \(f(\alpha)\) of such a kind that \(f(\alpha)^h\), but no lower power of \(f(\alpha)\), is an \emph{actual} complex number, and that \(1\), \(f(\alpha)\), \(f(\alpha)^2\), \(f(\alpha)^3\), \(\ldots\) \(f(\alpha)^{h-1}\) exhaust all the non-equivalent ideal numbers, then we get a suitable ordering of all the classes by taking the actual numbers as the first class, the class containing \(f(\alpha)\) as the second, the one containing \(f(\alpha)^2\) as the third, etc. The class to which the product of two or more factors belongs can then be determined directly from the classes to which the factors belong, since the sum of the numbers of the classes of all the factors, each reduced by one, is then obviously congruent to the number of the class of the product reduced by one, for the modulus \(h\). But if there is no such ideal number \(f(\alpha)\) whose powers exhaust all the classes of non-equivalent numbers, then by this principle we can only divide the classes into groups and order the classes belonging to the individual groups; to order the groups among themselves, we then need another principle.

\NFolio{K27}{357}\Head{\SecMark{7-s10}{§ 10}§. 10.}
We have already noted above that ideal prime factors are always prime factors of real prime integers, and that their nature depends chiefly on the exponents (divisors of \(\lambda-1\)) to which these real primes belong for the modulus \(\lambda\). Among all these ideal prime factors, the simplest are those of the real primes belonging to the exponent \emph{one}, that is, the primes of the form \(2m\lambda+1\). They stand out from the rest and therefore deserve special attention. We will now show that ideal numbers composed only of such ideal prime factors exhaust all the classes of ideal numbers given above on their own, and that the remaining ideal numbers, which contain other prime factors belonging to higher exponents, give no new classes of their own but simply fall into these \Fn{Instead of ``ideal prime factor of a real prime belonging to the exponent \(f\),'' we will write more briefly, here and in what follows, ``\emph{ideal prime factor belonging to the exponent \(f\)}.''}. To this end we first prove the following theorem:

\emph{Every ideal prime factor belonging to an exponent greater than one is equivalent to an ideal number whose ideal prime factors all belong to lower exponents.}

To prove this theorem, we start from the equation whose roots are all the roots of the equation \(\alpha^{\lambda}=1\) contained in one and the same period of \(f\) terms. We have already used this equation above (\Go{en-7-s4}{§ 4}), namely
\[\EqKey{en-eq-270-1}\alpha^{f}+P_1(\eta)\alpha^{f-1}+P_2(\eta)\alpha^{f-2}+\ldots+P_f(\eta) = 0 \tag{1.}\]
where the coefficients \(P_1(\eta)\), \(P_2(\eta)\), etc. are complex integers formed from the periods of \(f\) terms each. Further, let \(P_1(u)\), \(P_2(u)\), \(P_3(u)\), etc. be the integers we get by replacing the periods \(\eta\), \(\eta_1\), \(\eta_2\), etc. in those coefficients by the corresponding congruence roots \(u\), \(u_1\), \(u_2\), etc. for the modulus \(q\), which belongs to the exponent \(f\). If we now put
\[\EqKey{en-eq-270-2}F(\alpha) = \alpha^{f}+P_1(u)\alpha^{f-1}+P_2(u)\alpha^{f-2}+\ldots+P_{f-1}(u)\alpha+P_f(u)+q \tag{2.}\]
then, on subtracting equation \Go{en-eq-270-1}{(1.)} and bearing in mind that \(P_f(\eta)=\pm 1\), so that \(P_f(u)=P_f(\eta)\), we get:
\[\EqKey{en-eq-270-3}\begin{aligned} F(\alpha) = (P_1(u)-P_1(\eta))\alpha^{f-1}+(P_2(u)-P_2(\eta))\alpha^{f-2}+\ldots&\\ \ldots+(P_{f-1}(u)-P_{f-1}(\eta))\alpha+q.& \end{aligned}. \tag{3.}\]

\NFolio{K27}{358}Now this complex number \(F(\alpha)\) has, \emph{first}, no ideal prime factor belonging to an exponent higher than the exponent \(f\). For if \(f'\) is a divisor of \(\lambda-1\) greater than \(f\), then, by \Go{en-7-s4}{§ 4}, to see whether an actual complex number can have an ideal prime factor belonging to the exponent \(f'\), or, what amounts to the same thing, whether its norm can be divisible by a real prime belonging to the exponent \(f'\), we must use the equation whose roots are all the roots forming a period of \(f'\) terms to eliminate from the number under examination every power of \(\alpha\) higher than \(\alpha^{f'-1}\). Then each term must contain this ideal factor individually. In the present case \(F(\alpha)\) already contains no higher powers of \(\alpha\): it already has the required form, which in general must be brought about by eliminating the higher powers of \(\alpha\). Thus, in the expression for \(F(\alpha)\) given by equation \Go{en-eq-270-2}{(2.)}, if \(F(\alpha)\) were to have an ideal prime factor belonging to the exponent \(f'\), all the coefficients of the individual terms, including the first coefficient, \emph{one}, would have to contain that factor. This is impossible.

\emph{Second}, \(F(\alpha)\) also has no ideal prime factor of any other prime belonging to the exponent \(f\) than the prime \(q\); for by \Go{en-7-s4}{§ 4} every such prime factor would also have to be a common factor of all the terms of the complex number \(F(\alpha)\) in the form \Go{en-eq-270-3}{(3.)}, and thus in particular an ideal prime factor of the last term \(q\).

\emph{Third}, \(F(\alpha)\) contains only a single ideal prime factor of \(q\), namely the factor belonging to \(u=\eta\), and contains it only once. That it does contain the stated ideal prime factor is clear, since \(F(\alpha)\equiv 0, \mo{q}\) for \(u=\eta\); and if it contained the factor more than once, each of the terms in the form \Go{en-eq-270-3}{(3.)}, including the last term \(q\), would have to contain it more than once, which is not the case. If we further form the following complex numbers:
\[\begin{aligned} F(\alpha) &= \alpha^{f}+P_1(u)\alpha^{f-1}+P_2(u)\alpha^{f-2}+\ldots+P_f(u)+q,\\ F_1(\alpha) &= \alpha^{f}+P_1(u_1)\alpha^{f-1}+P_2(u_1)\alpha^{f-2}+\ldots+P_f(u_1)+q,\\ F_2(\alpha) &= \alpha^{f}+P_1(u_2)\alpha^{f-1}+P_2(u_2)\alpha^{f-2}+\ldots+P_f(u_2)+q,\\ \hdotsfor{2}\\ F_{e-1}(\alpha) &= \alpha^{f}+P_1(u_{e-1})\alpha^{f-1}+P_2(u_{e-1})\alpha^{f-2}+\ldots+P_f(u_{e-1})+q, \end{aligned}\]
then \(F(\alpha)\) contains the ideal prime factor of \(q\) belonging to \(u=\eta\), \(F_1(\alpha)\) the one belonging to \(u_1=\eta\), \(F_2(\alpha)\) the one belonging to \(u_2=\eta\), and so on; \NFolio{K27}{359}the product of all these complex numbers, since it contains all the ideal prime factors of \(q\), is therefore divisible by \(q\). But if, besides the prime factor belonging to \(u=\eta\), \(F(\alpha)\) contained another, say the one belonging to \(u_r=\eta\), then the product of these complex numbers would have to be divisible by \(q\) even with the number \(F_r(\alpha)\) left out, since even without \(F_r(\alpha)\) it would contain all the ideal prime factors of \(q\). This product would have the following form:
\[\alpha^{(e-1)f}+C_1\alpha^{(e-1)f-1}+C_2\alpha^{(e-1)f-2}+\ldots+C_{(e-1)f}\]
where \(C_1\), \(C_2\), etc. are integers. So again every term would have to be divisible by \(q\), including the first, whose coefficient is one. This is not the case.

We conclude that there are always actual complex numbers containing only a single ideal prime factor belonging to the exponent \(f\), with all their other prime factors belonging to lower exponents. The case \(f=1\) is clearly an exception. Now denote by \(f(\alpha)\) the one ideal prime factor belonging to the exponent \(f\) that is contained in \(F(\alpha)\), and by \(\varphi(\alpha)\) the product of all the others, which belong only to lower exponents, so that \(F(\alpha)=f(\alpha)\cdot\varphi(\alpha)\) is an actual complex number. It follows that \(f(\alpha)\) is equivalent to \(\varphi(\alpha^2)\varphi(\alpha^3)\ldots\varphi(\alpha^{\lambda-1})\), for both give \emph{actual} numbers when multiplied by \(\varphi(\alpha)\). And this completes the proof of the theorem above.

The theorem just proved immediately gives the general theorem:

\emph{Every ideal number is equivalent to another whose ideal prime factors all belong only to the exponent \Sp{one}.}

\noindent For if \(\varphi(\alpha)\), and consequently also \(\varphi(\alpha^2)\varphi(\alpha^3)\ldots\varphi(\alpha^{\lambda-1})\), still contains prime factors that do not belong to the exponent one, we can always replace them by equivalent ideal numbers whose prime factors belong to lower and lower exponents. If we go on in this way, we necessarily reach an equivalent number all of whose prime factors belong only to the exponent \emph{one}. Once every prime factor is equivalent to such an ideal number, the same follows at once for every composite ideal number.

\Sp{Remark.} I cannot leave the general theory of the decomposition of complex numbers here, unfinished though it is, to give a few more applications in the sections that follow, without drawing attention to its close analogy with \emph{chemistry}. \NFolio{K27}{360}Chemical combination corresponds to multiplication for complex numbers; the elements, or rather their atomic weights, correspond to the prime factors; and the chemical formulas for the decomposition of substances are exactly the same as the formulas for the decomposition of numbers. Even the ideal numbers of our theory are found in chemistry, perhaps only too often, as hypothetical radicals that have not yet been prepared, but which, like ideal numbers, have their actuality in compounds. Fluorine, which as yet cannot be prepared by itself and is still counted among the elements, can serve as an analogue of an ideal prime factor. But ideality in chemistry differs essentially from ideality in complex numbers in this respect: ideal chemical substances, when combined with actual ones, also produce actual substances, which is not the case with ideal numbers. Moreover, to test for the substances contained in an unknown body in solution, chemists have reagents that give precipitates from which they can tell which substances are present. Exactly the same thing happens with complex numbers: the complex numbers denoted above by \(\Psi\) are likewise the reagents for the ideal prime factors, and the real prime \(q\) that emerges as a factor from the product after multiplication by one of them is exactly the same as the insoluble precipitate that falls to the bottom after the reagent is applied. The concept of equivalence, too, is almost the same in chemistry as in the theory of complex numbers. Just as two amounts by weight of different substances are called equivalent there when they can take each other's place, either for neutralization or to produce isomorphism, so two ideal numbers are equivalent when they can take each other's place in making another ideal number actual. --- The analogies sketched here are not to be taken for mere plays of wit. They have a sound basis in the fact that chemistry and the part of number theory treated here both take the same fundamental concept, namely \emph{composition}, as their principle, though in different spheres of being. It follows that concepts akin to it and necessarily given with it must also appear in both in a similar way. We should see both the chemistry of natural substances and the chemistry of complex numbers treated here as realizations of the concept of composition and of the sphere of concepts that depends on it: the former \NFolio{K27}{361}as a physical realization, bound up with the contingencies of external existence and therefore richer; the latter as a mathematical one, perfectly pure in its inner necessity, but also poorer for it than the former.

\Head{\SecMark{7-s11}{§ 11}§. 11.}
The chief difficulties in the theory of cyclotomy are known to lie in certain complex numbers that arise in it. On the purely theoretical side we still want a closer insight into the nature of these complex numbers; on the practical side, an easier method of forming them. It should now be possible to remove both shortcomings completely by means of the theory of complex numbers given here.

If \(p\) is a prime of the form \(p=\mu\lambda+1\), \(g\) a primitive root of \(p\), \(\alpha\) an imaginary root of the equation \(\alpha^{\lambda}=1\), and \(x\) an imaginary root of the equation \(x^p=1\), then the main task of cyclotomy is to form the \(\lambda\)th power of the expression
\[(\alpha, x) = x+\alpha x^{g}+\alpha^2x^{g^2}+\ldots+\alpha^{p-2}x^{g^{p-2}}.\]
This power is independent of \(x\) and is a complex number formed from the roots \(\alpha\), \(\alpha^2\), \(\alpha^3\), etc. \Name{Jacobi} (see the Monatsberichte of the Berlin Academy for 1837, reprinted in this journal, vol. XXX, p. 166) writes this complex number as a product of complex numbers, also independent of \(x\), which are defined by the equation
\[\psi_k(\alpha) = \frac{(\alpha, x)(\alpha^{k}, x)}{(\alpha^{k+1}, x)}.\]
In fact,
\[(\alpha, x)^{\lambda} = p\psi_1(\alpha)\psi_2(\alpha)\psi_3(\alpha)\ldots\psi_{\lambda-2}(\alpha).\]
\Name{Jacobi} also shows in the place cited that if \(r\) is a primitive root of the equation \(r^{p-1}=1\) and \(g\) is the same primitive root of the congruence \(g^{p-1}\equiv 1\) that already occurs in \((\alpha, x)\), and if in the expression
\[\psi(r) = \frac{(r^{-m}, x)(r^{-n}, x)}{(r^{-m-n}, x)},\]
which is independent of \(x\), we replace the primitive root \(r\) by the primitive congruence root \(g\), then
\[\psi(g) \equiv 0, \mo{p}\]
whenever \(m+n>p-1\), provided \(m\) and \(n\) are each less than \(p-1\) and positive. \NFolio{K27}{362}If we now put
\[\begin{gathered} r^{-\mu} = \alpha, \quad g^{p-1-\mu} \equiv u, \mo{p},\\ n \equiv km, \mo{p-1}, \quad m \equiv h\mu, \mo{p-1}, \end{gathered}\]
it follows that
\[\psi(r) = \psi_k(\alpha^{h}), \text{ and hence also } \psi(g) \equiv \psi_k(u^{h}).\]
Thus \(\psi_k(u^{h})\equiv 0, \mo{p}\) if \(m+n>p-1\); with the values fixed for \(m\) and \(n\), this condition reduces to requiring that the positive residues of \(hk\) and of \(h\), for the modulus \(\lambda\), add up to more than \(\lambda\).

This result of \Name{Jacobi}'s gives the ideal prime factors of the complex number \(\psi_k(\alpha)\) at once. In our terms it says: \emph{\(\psi_k(\alpha)\) contains the ideal prime factor of \(p\) belonging to \(\alpha=u^{h}\) if \(h\) and the positive residue of \(hk, \mo{\lambda}\), together exceed \(\lambda\).} The number of values of \(h\) that satisfy this condition is obviously \(\frac{1}{2}(\lambda-1)\), for of any two values of \(h\) whose sum is \(\lambda\), one always satisfies it, and \emph{only} one. This gives us \(\frac{1}{2}(\lambda-1)\) prime factors of the complex number \(\psi_k(\alpha)\), and there can be no others: \(\psi_k(\alpha^{-1})\) must contain exactly as many prime factors as \(\psi_k(\alpha)\), and since \(\psi_k(\alpha)\psi_k(\alpha^{-1})=p\), while \(p\) contains only \(\lambda-1\) (ideal) prime factors, \(\psi_k(\alpha)\) must contain exactly \(\frac{1}{2}(\lambda-1)\) prime factors, which are the ones found above. If \(f(\alpha)\) denotes an ideal prime factor of \(p\), specifically the one belonging to \(\alpha=u\), and if \(m_h\) denotes the positive number less than \(\lambda\) that satisfies the congruence \(hm_h\equiv 1, \mo{\lambda}\), then
\[\psi_k(\alpha) = \pm\alpha^{r}\prod f(\alpha^{m_h})\]
where the product sign \(\prod\) ranges over all the \(\frac{1}{2}(\lambda-1)\) values of \(h\) for which \(h\) and the positive residue of \(hk, \mo{\lambda}\), together exceed \(\lambda\). By the next-to-last theorem in \Go{en-7-s7}{§ 7}, some complex unit \(E(\alpha)\) must be attached as a factor to this product, which is determined only by its ideal prime factor. But by the equation \(\psi_k(\alpha)\psi_k(\alpha^{-1})=p\), this unit must be such that \(E(\alpha)E(\alpha^{-1})=1\); and no other unit, or indeed any other complex number, satisfies this equation except \(\pm\alpha^{r}\), which is why we have included this unit as a factor in the product.

Once we have the prime factors of \(\psi_k(\alpha)\), we also have those of the power \((\alpha, x)^{\lambda}\). For the particular ideal \NFolio{K27}{363}prime factor of \(p\) belonging to \(\alpha=u^{h}\) occurs in the product \(\psi_1(\alpha)\psi_2(\alpha)\psi_3(\alpha)\ldots\psi_{\lambda-2}(\alpha)\) exactly as many times as there are numbers \(k\) for which the positive residue of \(kh\), with \(h\) added to it, exceeds \(\lambda\), that is, for which the positive residue of \(kh, \mo{\lambda}\), exceeds \(\lambda-h\). Now for \(k=1\), \(2\), \(3\), \(\ldots\) \(\lambda-2\), the product \(hk\) takes all the residues \(1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\) except \(\lambda-h\). Thus there are \(h-1\) residues greater than \(\lambda-h\), so the ideal prime factor of \(p\) belonging to \(\alpha=u^{h}\), which in the notation above is \(f(\alpha^{m_h})\), occurs \(h-1\) times in this product. We therefore get
\[\psi_1(\alpha)\psi_2(\alpha)\ldots\psi_{\lambda-2}(\alpha) = \pm\alpha^{s}f(\alpha^{m_2})^1\cdot f(\alpha^{m_3})^2\cdot f(\alpha^{m_4})^3\ldots f(\alpha^{m_{\lambda-1}})^{\lambda-2}\]
and on multiplying by \(p=f(\alpha)\cdot f(\alpha^2)\cdot f(\alpha^3)\ldots f(\alpha^{\lambda-1})\), or, what amounts to the same thing, by \(p=f(\alpha^{m_1})\cdot f(\alpha^{m_2})\cdot f(\alpha^{m_3})\ldots f(\alpha^{m_{\lambda-1}})\):
\[(\alpha, x)^{\lambda} = \pm\alpha^{s}f(\alpha^{m_1})^1\cdot f(\alpha^{m_2})^2\cdot f(\alpha^{m_3})^3\ldots f(\alpha^{m_{\lambda-1}})^{\lambda-1}.\]
With the factors arranged differently, this can also be written as follows:
\[(\alpha, x)^{\lambda} = \pm\alpha^{s}f(\alpha)^{m_1}\cdot f(\alpha^2)^{m_2}\ldots f(\alpha^{\lambda-1})^{m_{\lambda-1}}.\]
(Compare the Breslau program for the jubilee of the University of Königsberg, in which I first gave this expression for \((\alpha, x)^{\lambda}\) and proved it by another simple method, for the case where \(f(\alpha)\) is an actual (not ideal) complex prime factor of \(p\).)

To determine the one factor still left undetermined, \(\pm\alpha^{s}\), note that \((\alpha,\penalty300  x)^{\lambda}\equiv(1,\penalty300  x^{\lambda})\equiv -1,\penalty300  \mo{\lambda}\). We must therefore choose this factor so that the other side of this equation is also congruent to \(-1\) for the modulus \(\lambda\) \Fn{I owe this observation to a private communication from Dr. \Name{Eisenstein}. Author's note.}.

As far as understanding the inner nature of these complex numbers of cyclotomy goes, the decompositions into prime factors given here leave nothing to be desired. As for actually calculating them for particular values of \(p\) and \(\lambda\), these decompositions reduce the whole task to a single point: finding a complex prime factor of \(p\), which can always be represented either as an actual complex number or at least as a root of such a number. In the first case such a prime factor can always be found very easily by the indirect methods I developed \NFolio{K27}{364}in the program just mentioned. If it is ideal, we must first find what power it has to be raised to in order to become an actual factor. We can then find that power by the same methods, and the corresponding root gives the desired ideal factor. In this last case there are, incidentally, other ways of actually calculating \((\alpha, x)^{\lambda}\), which I will pass over here. If we had a complete table of all the complex prime factors of the real primes (for example up to \(p=997\), as far as \Name{Jacobi}'s ``Canon arithmeticus'' goes), not only for the case where \(\lambda\) is a prime but also for the case where it is a power of a prime, we would have the solutions of all divisions of the circle throughout the range of the table, without any further calculation. I made a start on such a table of complex prime factors in the program just mentioned.

\Head{\SecMark{7-s12}{§ 12}§. 12.}
The product of ideal prime factors by which we expressed the complex numbers occurring in cyclotomy and denoted by \(\psi_k(\alpha)\), namely
\[\pm\alpha^{r}\prod f(\alpha^{m_h}) = \psi_k(\alpha)\]
where \(h\) takes the \(\frac{1}{2}(\lambda-1)\) values that satisfy the condition that the least positive residue of \(kh, \mo{\lambda}\), increased by \(h\), exceeds \(\lambda\), and where \(m_h\) denotes a number satisfying the congruence \(hm_h\equiv 1, \mo{\lambda}\), has the remarkable property of always giving an \emph{actual} complex number. This is true not only when, as in the preceding section, \(f(\alpha)\) is an ideal prime factor of a prime \(p\) of the form \(\mu\lambda+1\), but also when \(f(\alpha)\) is any ideal complex number. For if \(f(\alpha)\) is any ideal number, then by \Go{en-7-s10}{§ 10} it is always equivalent to ideal numbers whose ideal prime factors belong only to the exponent \emph{one}. So whatever holds for the actuality of the product above in the case of such an ideal number also holds for any ideal number. But if \(f(\alpha)\) is a product of ideal prime factors all belonging to the exponent \emph{one}, that is, all ideal prime factors of real primes of the form \(\mu\lambda+1\), then the product above breaks up into a product of similar products, each of which, by the preceding section, is an actual complex number. Thus \(\prod f(\alpha^{m_h})\) really is always an actual complex number when \(f(\alpha)\) denotes any ideal number. The same now holds \NFolio{K27}{365}for the product
\[f(\alpha^{m_1})^1\cdot f(\alpha^{m_2})^2\cdot f(\alpha^{m_3})^3\ldots f(\alpha^{m_{\lambda-1}})^{\lambda-1} = P(\alpha)\]
since, as we showed in the preceding section, it is composed solely of the products above.

For \(f(\alpha)\) we now take an ideal number formed from periods of \(f\) terms each, that is, one which, denoted by \(\varphi(\eta)\), satisfies the condition that
\[\varphi(\eta)\varphi(\eta_1)\varphi(\eta_2)\ldots\varphi(\eta_{e-1}) = N\varphi(\eta) = M\]
is a real integer. By \Go{en-7-s7}{§ 7}, every number \(M\) with the property that all its divisors, raised to the \(f\)th power, are congruent to \emph{one} for the modulus \(\lambda\) also admits such an ideal decomposition into complex factors. Further, let \(\gamma\) be a primitive root of the congruence \(\gamma^{\lambda-1}\equiv 1, \mo{\lambda}\), and in general let \(\gamma_r\) be the least positive residue left by \(\gamma^r\) for the modulus \(\lambda\). Then, if
\[\begin{aligned} 1+\gamma_e+\gamma_{2e}+\ldots+\gamma_{(f-1)e} &= \lambda s_0,\\ \gamma_1+\gamma_{e+1}+\gamma_{2e+1}+\ldots+\gamma_{(f-1)e+1} &= \lambda s_1,\\ \gamma_2+\gamma_{e+2}+\gamma_{2e+2}+\ldots+\gamma_{(f-1)e+2} &= \lambda s_2,\\ \hdotsfor{2}\\ \gamma_{e-1}+\gamma_{2e-1}+\gamma_{3e-1}+\ldots+\gamma_{fe-1} &= \lambda s_{e-1}: \end{aligned}\]
the numbers \(s_0\), \(s_1\), \(s_2\), \(\ldots\) \(s_{e-1}\) are integers, since these sums are all known to be divisible by \(\lambda\). If we now write the product \(P(\alpha)\) in the form
\[P(\alpha) = f(\alpha)^1\cdot f(\alpha^{\gamma^{-1}})^{\gamma_1}\cdot f(\alpha^{\gamma^{-2}})^{\gamma_2}\ldots f(\alpha^{\gamma^{2-\lambda}})^{\gamma_{\lambda-2}}\]
and put \(\varphi(\eta)\) in place of \(f(\alpha)\), we get
\[P(\alpha) = \varphi(\eta)^{\lambda s_0}\cdot\varphi(\eta_{-1})^{\lambda s_1}\cdot\varphi(\eta_{-2})^{\lambda s_2}\ldots\varphi(\eta_1)^{\lambda s_{e-1}}. \tag{1.}\]
But it is easy to show that in the present case not only is \(P(\alpha)\) an actual complex number, but so is its \(\lambda\)th root. For in general
\[\frac{P(\alpha)P(\alpha^{k})}{P(\alpha^{k+1})} = (\psi_k(\alpha))^{\lambda}\]
and if \(k+1\) is taken equal to one of the numbers \(\gamma_e\), \(\gamma_{2e}\), \(\ldots\) \(\gamma_{(f-1)e}\), then \(P(\alpha)=P(\alpha^{k+1})\) for \(f(\alpha)=\varphi(\eta)\), and hence also
\[P(\alpha^{k}) = (\psi_k(\alpha))^{\lambda}.\]
That is, \(P(\alpha^{k})\), and consequently \(P(\alpha)\) itself, is the \(\lambda\)th power of an \emph{actual} \NFolio{K27}{366}complex number. Hence
\[\varphi(\eta)^{s_0}\cdot\varphi(\eta_{-1})^{s_1}\cdot\varphi(\eta_{-2})^{s_2}\ldots\varphi(\eta_1)^{s_{e-1}}\]
is also an \emph{actual} complex number. Now let \(s_r\) be the least of the numbers \(s_0\), \(s_1\), \(s_2\), \(\ldots\) \(s_{e-1}\); this actual complex number is further divisible by the actual number \([\varphi(\eta)\varphi(\eta_{-1})\varphi(\eta_{-2})\ldots\varphi(\eta_1)]^{s_r}\), and
\[\varphi(\eta)^{s_0-s_r}\cdot\varphi(\eta_{-1})^{s_1-s_r}\cdot\varphi(\eta_{-2})^{s_2-s_r}\ldots\varphi(\eta_1)^{s_{e-1}-s_r} = \Phi(\eta) \tag{2.}\]
is equal to an \emph{actual} complex number. This result tells us nothing when \(f\) (the number of roots contained in a period) is \emph{even}: for then the numbers \(s_0\), \(s_1\), \(s_2\), \(\ldots\) \(s_{e-1}\) are all equal, and all we learn is that \emph{one} is an actual number. But if \(f\) is odd, the numbers \(s_0\), \(s_1\), \(s_2\), \(\ldots\) \(s_{e-1}\) are not all equal; all we have is \(s_0+s_{\frac{1}{2}e}=s_1+s_{\frac{1}{2}e+1}=s_2+s_{\frac{1}{2}e+2}=\ldots=f\). So if we multiply \(\Phi(\eta)\) by its reciprocal complex number, which is \(\Phi(\eta_{\frac{1}{2}e})\), we get
\[\EqKey{en-eq-288-3}\Phi(\eta)\cdot\Phi(\eta_{\frac{1}{2}e}) = M^{f-2s_r}. \tag{3.}\]

This is the analogue of the result \(\psi_k(\alpha)\cdot\psi_k(\alpha^{-1})=p\) found by \Name{Jacobi}. The most remarkable special case is undoubtedly the one in which \(e=2\), \(f=\frac{1}{2}(\lambda-1)\), and, since \(f\) must be odd, \(\lambda\) is of the form \(4n+3\). Here only the two periods \(\eta\) and \(\eta_1\) occur, and their values are known to be \(\frac{1}{2}(-1\pm\sqrt{-\lambda})\). Further, \(\Phi(\eta)=x+y\eta\), \(\Phi(\eta_{\frac{1}{2}e})=x+y\eta_1\), and \((x+y\eta)(x+y\eta_1)=x^2-xy+\frac{1}{4}(\lambda+1)y^2\); also, here \(\lambda s_0\) equals the sum of the quadratic residues, and \(\lambda s_1\) equals the sum of the quadratic non-residues. If we denote these sums by \(\sum a\) and \(\sum b\), we get
\[M^{\frac{1}{\lambda}(\sum b-\sum a)} = x^2-xy+\frac{1}{4}(\lambda+1)y^2. \tag{4.}\]
That is, the power with exponent \(\frac{1}{\lambda}(\sum b-\sum a)\) of any number that can be represented at all by quadratic forms of determinant \(-\lambda\) can always be represented by the principal form \(x^2-xy+\frac{1}{4}(\lambda+1)y^2\). The same thing can be said another way: every class of quadratic forms of determinant \(-\lambda\) gives the principal class when composed with itself \(\frac{1}{\lambda}(\sum b-\sum a)\) times. This is the very result from which, taken together with the theorem in § 305 of Gauss's Disqu. arithm., \Name{Jacobi} was the first to conjecture that the number \(\frac{1}{\lambda}(\sum b-\sum a)\) might be equal to the number of non-equivalent classes of quadratic forms of determinant \(-\lambda\). \NFolio{K27}{367}(See this journal, vol. IX, p. 189.) The more general formula \Go{en-eq-288-3}{(3.)} suggests similar conjectures about a connection between the numbers \(s_0\), \(s_1\), \(s_2\), \(\ldots\) \(s_{e-1}\), especially the number \(f-2s_r\), and the number of non-equivalent complex numbers for every value of \(\lambda\).

The actuality of the product \(P(\alpha)\) for every ideal number \(f(\alpha)\) provides another way to find which power of an ideal number becomes actual. If in the expression for \(P(\alpha)\) we give \(\alpha\) the values \(\alpha\), \(\alpha^2\), \(\alpha^3\), \(\ldots\) \(\alpha^{\lambda-1}\), we get \(\lambda-1\) equations in which we can treat \(f(\alpha)\), \(f(\alpha^2)\), etc. as unknowns. Since these equations, which are only linear in the logarithms of the unknown factors, are not quite independent of one another, we cannot find \(f(\alpha)\) itself from them, but we can always find the quotient \(\frac{f(\alpha)}{f(\alpha^{-1})}\), or rather a certain power of it, which, expressed in terms of \(P(\alpha)\), \(P(\alpha^2)\), etc., is an actual complex number. Now suppose \(\varphi(\alpha)\) is an ideal complex number such that for some choice of the ideal number \(f(\alpha)\) it satisfies the condition that \(f(\alpha)\) is equivalent to \(f(\alpha^{-1})\varphi(\alpha)\). Then by solving a system of linear equations, or rather simply by calculating its determinant, we can always find a number \(n\) such that \((\varphi(\alpha))^n\) is an actual complex number. The actual calculation has given the following definite values of \(n\): \(n=1\) for \(\lambda=5\), \(7\), \(11\), \(13\), \(17\), and \(19\), \(n=3\) for \(\lambda=23\), \(n=2\) for \(\lambda=29\), \(n=9\) for \(\lambda=31\), \(n=37\) for \(\lambda=37\), \(n=11\) for \(\lambda=41\), \(n=211\) for \(\lambda=43\), \(n=5\cdot 139\) for \(\lambda=47\).

But to determine completely which powers of ideal numbers become actual, and to determine the number of non-equivalent ideal numbers, we still need principles essentially different from those contained in this paper. A further reason not to pursue this important question now is that, as already mentioned, a paper by \Name{Dirichlet} is about to appear in which he has completely solved the same question for a very closely related subject.

Breslau, September 1846.

\selectlanguage{english}\frenchspacing
\UnitStart{8}{PAPER 8}{8. Quadrilaterals with rational sides (1848)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 37 (1848), no.~1, pp.~1--20}
\PaperTitle{On Quadrilaterals Whose Sides and Diagonals Are Rational.}
\NFolio{K30}{1}\Center{(By Dr. E. E. Kummer, Professor in Breslau.)}
\noindent The problem of forming quadrilaterals whose sides and diagonals can be expressed by rational numbers is already treated in the works of the Indians, especially in those of \Name{Brahmagupta}, who, by \Name{Colebrooke's} reckoning, lived about six hundred years after the birth of Christ. The Indian mathematician's propositions on this subject have a very mysterious air, so that their true meaning is hard to make out, though \Name{Chasles} has successfully unraveled it in the twelfth note to his history of geometry. There, too, we find many very valuable explanations of the whole section on plane figures. But this ingenious geometer does not seem to have recognized just what \emph{method} \Name{Brahmagupta} used to arrive at the propositions on the quadrilateral. We will give a short account of that method here.

In the fourth section of \Name{Colebrooke's} ``Algebra with Arithmetic and Mensuration, translated from the Sanscrit of \Name{Brahmegupta} and \Name{Bhascara},'' headed ``Plane figure. Triangle and quadrilateral.'' and dealing with the triangle and the quadrilateral in eighteen propositions, §§ 21 to 38, the first twelve propositions give only rules for calculating the parts of these figures: the sides, the area, the perpendiculars, the segments these cut off on the base, the diagonals and their parts, and the radius of the circumscribed circle.

Some of these propositions hold in the full generality in which they are stated, while others hold only under certain conditions that the text does not give. In particular, for the propositions on quadrilaterals to be correct, we must always add the condition that the quadrilaterals can be inscribed in a circle, and in some cases the further condition that the diagonals are perpendicular to each other. Then come the six propositions, §§ 33 to 38, which are more arithmetical in nature, since they deal with forming \NFolio{K30}{2}triangles and quadrilaterals whose parts can be expressed by rational numbers or integers. These, then, are the propositions that chiefly concern us here, so we give them word for word as they stand in the English translation.

33. The sum of the squares of two unalike quantities are the sides of an isosceles triangle; twice the product of the same two quantities is the perpendicular, and twice the difference of their squares is the base.

34. The square of an assumed quantity being twice set down and divided by two other assumed quantities and the quotients being severally added to the quantity first put, the moieties of the sums are the sides of a scalene triangle: from the same quotients the two assumed quantities being subtracted, the sum of the moieties of the differences is the base.

35. The square of the side assumed at pleasure, being divided and then lessened by an assumed quantity, the half of the remainder is the upright of an oblong tetragon; and this, added to the same assumed quantity, is the diagonal.

36. Let the diagonals of an oblong be the flanks of a tetragon, having two equal sides. The square of the side of the oblong, being divided by an assumed quantity, and then lessened by it, and divided by two, the quotient increased by the upright of the oblong, is the base, and lessened by it, is the summit.

37. The three equal sides of a tetragon, that has three sides equal, are the squares of the diagonal (of the oblong). The fourth is found by subtracting the square of the upright from thrice the square of the (oblong's) side. If it be greatest, it is the base; if least, it is the summit.

38. The uprights and sides of two rectangular triangles, reciprocally multiplied by the diagonals, are four dissimilar sides of a trapezium. The greatest is the base; the least is the summit, and the two others are the flanks.

We first put these propositions into ordinary mathematical language, at the same time supplying everything essential that is left out of the text.

33. If we take each of the two equal sides of an isosceles triangle to be \(a^2+b^2\) and its base to be \(2(a^2-b^2)\), where \(a\) and \(b\) are arbitrary rational numbers, then the altitude and area of this triangle are rational as well.

\NFolio{K30}{3}34. If the three sides of an oblique triangle have the following values: \(\frac{1}{2}\left(\frac{a^2}{b}+b\right)\), \(\frac{1}{2}\left(\frac{a^2}{c}+c\right)\), and \(\frac{1}{2}\left(\frac{a^2}{b}-b\right)+\frac{1}{2}\left(\frac{a^2}{c}-c\right)\), where \(a\), \(b\), and \(c\) are arbitrary rational numbers, then its altitudes and area are rational as well.

35. If we take one side of a rectangle to be \(a\) and the other to be \(\frac{1}{2}\left(\frac{a^2}{b}-b\right)\), where \(a\) and \(b\) are rational numbers, then the diagonal of this rectangle is rational as well.

36. If we take one of the two parallel sides of a trapezoid to be \(\frac{1}{2}\left(\frac{a^2}{b}-b\right)+\frac{1}{2}\left(\frac{a^2}{c}-c\right)\), the other to be \(\frac{1}{2}\left(\frac{a^2}{b}-b\right)-\frac{1}{2}\left(\frac{a^2}{c}-c\right)\), and each of the two remaining sides, which are equal and not parallel, to be \(\frac{1}{2}\left(\frac{a^2}{c}+c\right)\), then, when \(a\), \(b\), and \(c\) are rational, we get a trapezoid whose sides, altitude, diagonals, and area are rational.

37. We get a trapezoid with three equal sides, whose sides, altitude, area, and both (equal) diagonals are rational, by taking each of the three equal sides to be \((a^2+b^2)^2\) and the fourth side to be \(3(a^2-b^2)^2-4a^2b^2\), where \(a\) and \(b\) denote rational quantities.

38. If the four sides of a quadrilateral that can be inscribed in a circle have the values \((a^2+b^2)(c^2-d^2)\), \((a^2-b^2)(c^2+d^2)\), \(2cd(a^2+b^2)\), and \(2ab(c^2+d^2)\), where \(a\), \(b\), \(c\), and \(d\) denote arbitrary rational numbers, then both diagonals, their segments, the area of the quadrilateral, and the diameter of the circumscribed circle are also rational.

All these propositions can be found in the simplest way just by putting together Pythagorean right triangles. The Indians knew perfectly well how to form these triangles, which rests on solving the arithmetical problem of finding two squares whose sum is again a square. Let us now show, proposition by proposition, how they all flow almost directly from this source.

To form the isosceles triangle with rational sides and area, as proposition 33 teaches, we need only put two congruent Pythagorean right triangles together so that two equal legs, laid against each other, form the altitude and the other two form the base.

\NFolio{K30}{4}The oblique triangle with rational sides and area in proposition 34 is formed by putting together two different Pythagorean right triangles after making one leg the same in both.

The rectangle in proposition 35 is formed by doubling a Pythagorean triangle.

To form the trapezoid with two equal, nonparallel sides, first put the two congruent Pythagorean triangles \(BED\) and \(BGD\) (Plate I, \Go{en-fig-1}{Fig. 1}) together into a rectangle \(EBGD\) whose sides and diagonals are rational. Then if we add to the rectangle a second Pythagorean triangle \(BEA\), one of whose legs has been made equal to a side of the rectangle, and cut off the congruent triangle \(CGD\) from the other side of the rectangle, we get the trapezoid \(ABCD\) with rational sides, diagonals, altitude, and area. If \(BE=a\), \(DE=\frac{1}{2}\left(\frac{a^2}{b}-b\right)\), then \(BD=AC=\frac{1}{2}\left(\frac{a^2}{b}+b\right)\); if we further take \(AE=GC=\frac{1}{2}\left(\frac{a^2}{c}-c\right)\), then \(AB=CD=\frac{1}{2}\left(\frac{a^2}{c}+c\right)\), so that \(AD=\frac{1}{2}\left(\frac{a^2}{b}-b\right)+\frac{1}{2}\left(\frac{a^2}{c}-c\right)\) and \(BC=\frac{1}{2}\left(\frac{a^2}{b}-b\right)-\frac{1}{2}\left(\frac{a^2}{c}-c\right)\), as the proposition prescribes.

We get the trapezoid with three equal sides constructed in the next proposition, 37, as follows. First put the two congruent Pythagorean right triangles \(AEB\) and \(AED\) (\Go{en-fig-2}{Fig. 2}) together into an isosceles triangle \(ABD\) whose sides and altitudes are rational. This makes the altitude \(BF\) rational, then, and likewise the two segments \(AF\) and \(FD\) of the base \(AD\). If we now put the triangle \(BGD\), congruent to the triangle \(BFD\), together with it to form a rectangle \(BFDG\) and cut off the triangle \(CGD\), which is congruent to \(AFB\), we have the required trapezoid \(ABCD\). If \(AE=2ab\), \(BE=DE=a^2-b^2\), then \(BA=AD=DC=a^2+b^2\); further, in the triangle \(ABD\) we have \(AE\cdot BD=BF\cdot AD\), so \(BF=\frac{AE\cdot BD}{AD}=\frac{4ab(a^2-b^2)}{a^2+b^2}\). By the Pythagorean theorem it follows that \(DF=\frac{2(a^2-b^2)^2}{a^2+b^2}\), so that \(AF=CG=a^2+b^2-\frac{2(a^2-b^2)^2}{a^2+b^2}\), and hence \(DF-AF=\frac{4(a^2-b^2)^2}{a^2+b^2}-a^2-b^2=BC\), or \(BC=\frac{3(a^2-b^2)^2-4a^2b^2}{a^2+b^2}\). Multiply all these parts by \(a^2+b^2\) and we have the rule given in the proposition.

\FigLine{1}{}
\FigLine{2}{}
\NFolio{K30}{5}We come now to the last proposition, 38, the most remarkable of \Name{Brahmagupta}'s six propositions, because it tells us how to form a somewhat more general quadrilateral whose parts are rational. First (\Go{en-fig-3}{Fig. 3}) join the two Pythagorean right triangles \(AEB\) and \(CEB\) along the leg \(BE\), which has been made equal in both. Then add to \(CE\) the triangle \(CED\), which has been made similar to the triangle \(AEB\) by suitably multiplying and dividing its three sides so that the leg corresponding to \(BE\) is equal to \(CE\). Likewise, add to \(AE\) the triangle \(AED\), which has been made similar to the triangle \(BEC\) so that its leg corresponding to the leg \(BE\) is equal to \(AE\). Then the leg \(DE\) is also the same in these two new triangles, and we have the required quadrilateral \(ABCD\). The point \(D\) can also be found simply by drawing a circle about the triangle \(ABC\) and extending the triangle's altitude \(BE\) until it meets the circumference at \(D\). Take the two Pythagorean right triangles whose sides are \(2ab\), \(a^2-b^2\), \(a^2+b^2\) and \(2cd\), \(c^2-d^2\), \(c^2+d^2\), and multiply the three sides of the first by \(2cd\) and those of the second by \(2ab\) to make one leg the same in both. Once the triangles are put together to form the triangle \(ABC\), we get \(AE=2cd(a^2-b^2)\), \(BE=4abcd\), \(CE=2ab(c^2-d^2)\), \(AB=2cd(a^2+b^2)\), \(BC=2ab(c^2+d^2)\); and by the similarity of the opposite triangles we also get \(DE=(a^2-b^2)(c^2-d^2)\), \(CD=(a^2+b^2)(c^2-d^2)\), \(DA=(a^2-b^2)(c^2+d^2)\), as the proposition requires.

\FigLine{3}{}
All \Name{Brahmagupta}'s propositions on forming triangles and quadrilaterals with rational parts thus rest chiefly on nothing more than forming right triangles with rational sides. As we can see, the geometry needed for this goes no further than the Pythagorean theorem, unless we also count the theorem that the four segments into which two chords of a circle divide each other form a proportion. But even with these limited means \Name{Brahmagupta} could have gone much further: they suffice not only to form the particular quadrilaterals in proposition 38, in which the diagonals are perpendicular to each other, but even to solve, in full generality, the problem of a quadrilateral with rational parts that can be inscribed in a circle. Here is how to find the most general solution.

\NFolio{K30}{6}Take three right triangles with rational sides, make one leg the same in all three, and then lay them against and on top of one another along this leg, so that the other legs lie on a straight line. By putting the three triangles \(BFA\), \(BFE\), and \(BFC\) (\Go{en-fig-4}{Fig. 4}) together we then get the two adjoining oblique triangles \(BEA\) and \(BEC\), which together form the triangle \(ABC\). Draw a circle about this triangle \(ABC\), extend \(BE\) to its circumference at \(D\), and draw \(DA\) and \(DC\). Then \(ABCD\) is the required quadrilateral, whose sides, diagonals, segments of the diagonals, radius of the circumscribed circle, and area are rational. If we take the following sides for the three Pythagorean triangles we started with: \emph{first}, \(2ab\), \(a^{2}-b^{2}\), \(a^{2}+b^{2}\); \emph{second}, \(2cd\), \(c^{2}-d^{2}\), \(c^{2}+d^{2}\); \emph{third}, \(2ef\), \(e^{2}-f^{2}\), \(e^{2}+f^{2}\), we readily get the following expressions for the four sides of the quadrilateral:
\[\begin{aligned} AB &= (a^{2}+b^{2})(e^{2}+f^{2})cd, \\ BC &= ab(c^{2}+d^{2})(e^{2}+f^{2}), \\ CD &= (a^{2}+b^{2})(ef(c^{2}-d^{2})-cd(e^{2}-f^{2})), \\ DA &= (c^{2}+d^{2})(ef(a^{2}-b^{2})+ab(e^{2}-f^{2})). \end{aligned}\]
As we will see later, these expressions give, in full generality, all quadrilaterals that can be inscribed in a circle and have rational sides, diagonals, and area. \Name{Brahmagupta} did not reach this complete solution of the problem he was treating, although, as we saw, it was possible with the same simple means as those more limited solutions.

\FigLine{4}{ {\sffamily\footnotesize\color{Sea}[The plate does not have the line \textbf{DC}.]}}
On one main point, the complete account given here of \Name{Brahmagupta}'s six propositions goes against the view that \Name{Chasles} has put forward about them and about the whole section to which they belong. \Name{Chasles} takes the preceding twelve propositions, 21 to 32, as preliminaries intended chiefly to prepare the way for these six arithmetical propositions, especially the last. He thinks that all these earlier propositions are used in solving the problem of the quadrilateral with rational parts, so that none of them is extraneous or superfluous to the problem. As we showed, this is not so. A detailed treatment of the remaining purely geometrical propositions in this section would take us too far from our purpose; it would considerably lower the unduly high expectations \Name{Chasles} has of lost Indian geometrical methods, and give fresh evidence for \Name{Colebrooke}'s assertion \NFolio{K30}{7}that the geometry of the Indians at that time was at only a very low level of development, while their knowledge of arithmetic was much more considerable. For, to judge from the examples before us, the geometrical method of the Indians in \Name{Brahmagupta's} time seems to have consisted chiefly in a very unscientific kind of induction. This was how they found their propositions, which they then took as rules and no longer thought needed proof. They constructed their figures, especially triangles and quadrilaterals, so that the individual parts were expressed by numbers, always by rational numbers or integers where possible. It was chiefly from these numbers that they abstracted their general rules for calculating the parts; and if the rules held in several of the cases before them, they credited them with general validity without hesitation. This, I believe, explains why \Name{Brahmagupta} gives many propositions that hold only under particular conditions as if they were generally valid. In particular, many of the propositions on the quadrilateral hold only on condition that the diagonals are perpendicular to each other, probably because \Name{Brahmagupta} hardly knew how to form any but quadrilaterals of this kind, and so abstracted his rules chiefly from them. In my view these necessary conditions, which \Name{Chasles} supposes were always understood even if not stated, were left out, at least for the most part, out of genuine ignorance. As external evidence for this we can also cite the view of the Indian mathematician \Name{Bhaskara}, who lived nearly six hundred years after \Name{Brahmagupta} and, though no great mind, knew the work of the earlier mathematicians of his country. He reproaches \Name{Brahmagupta} for just these omissions concerning the quadrilateral when he says: ``Yet though indeterminate diagonals have been sought as determinate by \Name{Brahmegupta} and others,'' and elsewhere he calls anyone who does this a stupid devil (blundering devil).

\ShortRule
We will now give our own solution of the more general problem of finding quadrilaterals whose sides and diagonals are rational, first proving that in any such quadrilateral the segments into which the two diagonals \NFolio{K30}{8}divide each other must also be rational. Let \(ABCD\) (\Go{en-fig-5}{Fig. 5}) be the quadrilateral whose sides \(AB\), \(BC\), \(CD\), \(DA\), as well as its two diagonals \(AC\), \(BD\), are rational, and write the angles as \(BAC=u\), \(DAC=v\), and \(AEB=w\). Then the three cosines \(\cos u\), \(\cos v\), and \(\cos(u+v)\) are rational numbers: for these three angles, \(u\), \(v\), and \(u+v\), are angles in triangles whose three sides are rational, and the cosine of an angle of a triangle is a rational function of its three sides. It follows from the formula \(\cos(u+v)=\cos u\cos v-\sin u\sin v\) that the product \(\sin u\sin v\) is rational. Since \(\sin v^{2}=1-\cos v^{2}\) is also rational, division by \(\sin v^{2}\) shows that \(\frac{\sin u}{\sin v}\) is rational as well. Now the triangles \(AEB\) and \(AED\) give the equations \(BE\sin w=AB\sin u\) and \(DE\sin w=DA\sin v\), hence \(\frac{BE}{DE}=\frac{AB\sin u}{AD\sin v}\), so \(\frac{BE}{DE}\) must be rational. If we add \emph{one} to this quotient, then \(\frac{BE+DE}{DE}\), that is, \(\frac{BD}{DE}\), is rational as well. Since the diagonal \(BD\) is also rational, it follows that \(DE\) is rational, and so is \(BE\). Exactly the same proof applies to the two segments \(AE\) and \(CE\) of the other diagonal \(AC\). We therefore have the following

\FigLine{5}{}
\Sp{Theorem}. \emph{In every quadrilateral with rational sides and diagonals, the four segments into which the diagonals divide each other are also rational.}

The required quadrilateral is thus always composed of four triangles with rational sides, in each of which one angle is fixed as an angle formed by the two diagonals. So we now solve the simpler problem of forming triangles with rational sides that have a given angle \(w\). For the problem to be solvable at all, this angle \(w\) must always be chosen so that its cosine is a rational number. Accordingly, let \(\cos w=\frac{m}{n}\), \(AE=\alpha\), \(BE=\beta\), and \(AB=a\) in the triangle \(AEB\) (\Go{en-fig-5}{Fig. 5}). Then
\[a^{2}=\alpha^{2}+\beta^{2}-\frac{2m}{n}\alpha\beta. \tag*{1.}\]

If we assume that the three sides \(\alpha\), \(\beta\), and \(a\) are to be \emph{integers} with no factor common to all three (which is just as general as assuming rational numbers), and that the fraction \(\frac{m}{n}\) is expressed \NFolio{K30}{9}in lowest terms, then \(2\alpha\beta\) must be divisible by \(n\), and we now have to distinguish the two cases in which \(n\) is \emph{odd} and in which \(n\) is \emph{even}. Let us first examine the first of these cases: \(n\) \emph{odd}. In this case \(\alpha\cdot\beta\) is divisible by \(n\), so \(\alpha\) and \(\beta\) must each contain one of a pair of factors of \(n\). Accordingly, if we put \(n=r\cdot s\), we must put \(\alpha=r\cdot\alpha'\), \(\beta=s\cdot\beta'\), and consequently
\[\EqKey{en-eq-324-2}a^{2}=r^{2}\alpha'^{2}+s^{2}\beta'^{2}-2m\alpha'\beta'. \tag*{2.}\]
Now \(\alpha'\) and \(\beta'\) have no common factor, since otherwise \(\alpha\), \(\beta\), and also \(a\) would have to contain it, contrary to our assumption. So at least one of the numbers \(\alpha'\) and \(\beta'\) is odd, say \(\beta'\). On multiplying by \(r^{2}\), we can also give equation \Go{en-eq-324-2}{(2.)} the following form:
\[r^{2}a^{2}=(r^{2}\alpha'-m\beta')^{2}+(n^{2}-m^{2})\beta'^{2} \tag*{3.}\]
or the form:
\[(ra+r^{2}\alpha'-m\beta')(ra-r^{2}\alpha'+m\beta')=(n^{2}-m^{2})\beta'^{2}. \tag*{4.}\]
Now no prime factor of \(\beta'\) is common to both factors \(ra+r^{2}\alpha'-m\beta'\) and \(ra-r^{2}\alpha'+m\beta'\), since otherwise their sum and difference, namely \(2ra\) and \(2(r^{2}\alpha'-m\beta')\), and therefore also \(r^{2}\alpha'\) and consequently \(a^{2}\), or \(a\), would have to contain the same prime factor. If, then, we split \(n^{2}-m^{2}\) into any two factors \(p\) and \(q\), so that \(n^{2}-m^{2}=pq\), we must have
\[\left\{\begin{aligned} ra+r^{2}\alpha'-m\beta' &= py^{2}, \\ ra-r^{2}\alpha'+m\beta' &= qz^{2} \text{ and } \\ \beta' &= yz \end{aligned}\right.. \tag*{5.}\]
From these three equations it follows that
\[\frac{2r^{2}\alpha'}{\beta'}=\frac{py}{z}+2m-\frac{qz}{y} \tag*{6.}\]
and since \(\alpha=r\alpha'\), \(\beta=s\beta'\), \(rs=n\), so that \(\frac{2r^{2}\alpha'}{\beta'}=\frac{2n\alpha}{\beta}\), we have:
\[\EqKey{en-eq-324-7}\frac{2n\alpha}{\beta}=\frac{py}{z}+2m-\frac{qz}{y}. \tag*{7.}\]
If we now put \(\frac{py}{z}=n\xi\), where \(\xi\) denotes an arbitrary rational (fractional) number, then \(\frac{qz}{y}=\frac{pq}{n\xi}=\frac{n^{2}-m^{2}}{n\xi}\), so that if we finally also put \(\frac{m}{n}=c\),
\[\frac{2\alpha}{\beta}=\xi+2c-\frac{(1-c^{2})}{\xi} \text{ or }\]
\[\frac{\alpha}{\beta}=\frac{(\xi+c)^{2}-1}{2\xi}=\frac{(\xi+c+1)(\xi+c-1)}{2\xi}. \tag*{7\(a\).}\]
\NFolio{K30}{10}This equation \Go{en-eq-324-7}{(7.)} is not only necessary but also sufficient for constructing the required triangle, for by it we have
\[\EqKey{en-eq-324-8}a=\sqrt{(\alpha^{2}+\beta^{2}-2c\alpha\beta)}=\frac{\beta(\xi^{2}+1-c^{2})}{2\xi}. \tag*{8.}\]

Strictly speaking, we still have to treat the second case, where \(n\) is \emph{even}, in the same way. But since the same method leads to exactly the same results (7. and 8.), we will not write it out separately. The theorem we have reached is as follows:

\Sp{Theorem}. \emph{If an angle in a triangle whose sides are to be rational is given in such a way that its cosine is rational and equal to \(c\), then the ratio of the two sides enclosing the angle must be expressible as \(\frac{(\xi+c)^{2}-1}{2\xi}\), where \(\xi\) denotes some rational number; and conversely, if the ratio of these two rational sides can be expressed in this form, the third side is rational as well.}

To apply this theorem to the \emph{quadrilateral}, denote the parts into which the diagonals divide each other, and which, as we showed above, must be rational, by \(\alpha\), \(\beta\), \(\gamma\), and \(\delta\), so that (in \Go{en-fig-5}{Fig. 5}) \(AE=\alpha\), \(BE=\beta\), \(CE=\gamma\), and \(DE=\delta\), and construct the quadrilateral from these four parts and the angle the two diagonals form, whose cosine is rational and equal to \(c\). Since, moreover, only the ratios of these four segments of the diagonals matter, and not their absolute lengths, we can choose one of these quantities arbitrarily or, simplest of all, set it equal to one. Setting \(\beta=1\), then, we get the following necessary and sufficient conditions for the four sides of the quadrilateral \(ABCD\) to be rational in addition to the parts \(\alpha\), \(\beta\), \(\gamma\), and \(\delta\):
\[\EqKey{en-eq-327-9}\left\{\begin{aligned} \alpha &= \frac{(\xi+c)^{2}-1}{2\xi}, & \gamma &= \frac{(\eta-c)^{2}-1}{2\eta}, \\ \frac{\delta}{\alpha} &= \frac{(x-c)^{2}-1}{2x}, & \frac{\delta}{\gamma} &= \frac{(y+c)^{2}-1}{2y}. \end{aligned}\right. \tag*{9.}\]

Since the three quantities \(\alpha\), \(\gamma\), \(\delta\) must satisfy these four equations, the five rational numbers \(\xi\), \(\eta\), \(x\), \(y\), and \(c\) cannot be chosen quite arbitrarily, but must satisfy the following equation, which comes from eliminating \(\alpha\), \(\gamma\), and \(\delta\):
\[\EqKey{en-eq-328-10}\left(\frac{(\eta-c)^{2}-1}{2\eta}\right)\left(\frac{(y+c)^{2}-1}{2y}\right)=\left(\frac{(\xi+c)^{2}-1}{2\xi}\right)\left(\frac{(x-c)^{2}-1}{2x}\right). \tag*{10.}\]

\NFolio{K30}{11}Conversely, however, any rational choice of these five quantities that satisfies equation \Go{en-eq-328-10}{(10.)}, with \(c\), as the cosine of a real angle, necessarily less than one, gives a suitable choice of the three quantities \(\alpha\), \(\gamma\), \(\delta\) for which the sides of the quadrilateral are rational as well. For if, for brevity, we further write \(k^{2}\) for \(1-c^{2}\), so that \(k\) denotes the sine of the angle between the two diagonals, which is not necessarily rational \emph{itself} but whose \emph{square} always is, then equation \Go{en-eq-324-8}{(8.)} gives the following expressions for the four sides:
\[\left\{\begin{aligned} AB &= \frac{\xi^{2}+k^{2}}{2\xi}, & BC &= \frac{\eta^{2}+k^{2}}{2\eta}, \\ CD &= \left(\frac{(\eta-c)^{2}-1}{2\eta}\right)\left(\frac{y^{2}+k^{2}}{2y}\right), & DA &= \left(\frac{(\xi+c)^{2}-1}{2\xi}\right)\left(\frac{x^{2}+k^{2}}{2x}\right). \end{aligned}\right. \tag*{11.}\]

The complete solution of the problem of finding all quadrilaterals whose four sides and two diagonals are rational thus depends solely on solving equation \Go{en-eq-328-10}{(10.)} in rational numbers. If we also want to add the second condition that the \emph{area} of the quadrilateral be rational, this poses no special difficulty. For this area, made up of the areas of the four triangles, is expressed as follows: \(\frac{1}{2}(\alpha\beta+\beta\gamma+\gamma\delta+\delta\alpha)\sin w\). The only necessary and sufficient condition for it too to be rational, then, is that in addition to \(\cos w=c\), \(\sin w=k\) be rational as well. The most general way to satisfy this condition is to give \(c\) the form \(c=\frac{r^{2}-1}{r^{2}+1}\), which makes \(k=\frac{2r}{r^{2}+1}\). Of the five quantities in equation \Go{en-eq-328-10}{(10.)}, now take the three \(\xi\), \(\eta\), and \(c\) to be rational numbers chosen arbitrarily, and only \(x\) and \(y\) to be unknowns. Once the others are given, these two are always to be found as rational numbers satisfying equation \Go{en-eq-328-10}{(10.)}. This equation is of the second degree in each of the unknowns, and if for brevity we keep the symbols \(\alpha\) and \(\gamma\) for the expressions \(\frac{(\xi+c)^{2}-1}{2\xi}\) and \(\frac{(\eta-c)^{2}-1}{2\eta}\), we can write it as follows:
\[\gamma\cdot\left(\frac{(y+c)^{2}-1}{2y}\right)=\alpha\cdot\left(\frac{(x-c)^{2}-1}{2x}\right) \tag*{12.}\]
or, arranged in powers of the unknowns, as:
\[\EqKey{en-eq-330-13}\left\{\begin{aligned} \gamma xy^{2}-(\alpha x^{2}-2c(\alpha+\gamma)x-\alpha k^{2})y-k^{2}\gamma x &= 0 \text{ and } \\ \alpha yx^{2}-(\gamma y^{2}+2c(\alpha+\gamma)y-\gamma k^{2})x-k^{2}\alpha y &= 0. \end{aligned}\right. \tag*{13.}\]
\NFolio{K30}{12}Solving this equation for \(y\) gives
\[y=\frac{\alpha x^{2}-2c(\alpha+\gamma)x-\alpha k^{2}\pm\sqrt{[(\alpha x^{2}-2c(\alpha+\gamma)x-\alpha k^{2})^{2}+4k^{2}\gamma^{2}x^{2}]}}{2\gamma x}. \tag*{14.}\]
The whole problem now comes down to finding the rational values of \(x\) for which the radical
\[\sqrt{[(\alpha x^{2}-2c(\alpha+\gamma)x-\alpha k^{2})^{2}+4k^{2}\gamma^{2}x^{2}]}\]
is rational too. This problem, as is well known, was treated several times by \Name{Euler}, most recently in a paper from 1780 that did not appear until 1830, in the eleventh volume of the ``Mémoires de l'Académie de St. Petersbourg.'' \Name{Jacobi}, too, solved the problem with the help of elliptic functions in his paper ``De usu theoriae integralium ellipticorum et Abelianorum in analysi Diophantea,''\Qm{5}\Qt{5}{``On the Use of the Theory of Elliptic and Abelian Integrals in Diophantine Analysis''} in the thirteenth volume of this journal, p. 353, and remarked that this method agrees in substance with \Name{Euler}'s. For the methods just mentioned to succeed in solving the problem at all, a certain number of fundamental solutions, and at least \emph{one}, must always be known; from these, infinitely many new ones are then derived. But finding the fundamental solutions directly, and exhausting all possible solutions with those derived from them, is still an unsolved problem, and one that seems to present considerable difficulties. We must therefore give up here on writing completely general expressions for the parts of the quadrilateral with rational sides and diagonals in explicit form, that is, in such a way that the required equation \Go{en-eq-328-10}{(10.)} is satisfied automatically. But \Name{Euler}'s method does let us give infinitely many such expressions, which are very general since they contain the three arbitrary rational numbers \(\xi\), \(\eta\), and \(c\): every rational value of \(x\) that makes the radical above rational gives such a formula.

The simplest rational values of \(x\) that satisfy equation \Go{en-eq-328-10}{(10.)} with \(y\) rational as well, and that suggest themselves at once and will therefore serve here as fundamental solutions, are \(x=0\), \(x=1+c\), and \(x=\eta\). The corresponding values are \(y=0\), \(y=1-c\), and \(y=\xi\). The first of these values, \(x=0\) and \(y=0\), gives no genuine quadrilateral in its own right, but only one with a vertex at infinity. Likewise, \(x=1+c\), \(y=1-c\) gives only a quadrilateral in which two vertices coincide, and which is therefore a \emph{triangle}. \NFolio{K30}{13}But the value \(x=\eta\), \(y=\xi\) does give a \emph{genuine quadrilateral}, namely the one inscribed in a circle. Indeed, for these values \(x=\eta\) and \(y=\xi\), equations (9. and 11.) give the following expressions:
\[\alpha=\frac{(\xi+c)^{2}-1}{2\xi}, \quad \beta=1, \quad \gamma=\frac{(\eta-c)^{2}-1}{2\eta}, \quad \delta=\frac{((\xi+c)^{2}-1)((\eta-c)^{2}-1)}{4\xi\eta} \tag*{15.}\]
and
\[\left\{\begin{aligned} AB &= \frac{\xi^{2}+k^{2}}{2\xi}, & BC &= \frac{\eta^{2}+k^{2}}{2\eta}, \\ CD &= \frac{((\eta-c)^{2}-1)(\xi^{2}+k^{2})}{4\xi\eta}, & DA &= \frac{((\xi+c)^{2}-1)(\eta^{2}+k^{2})}{4\xi\eta}. \end{aligned}\right. \tag*{16.}\]

These formulas also give the most general expression for all quadrilaterals with rational sides and diagonals that can be inscribed in a circle; for since these must satisfy the condition \(\alpha\gamma=\beta\delta\), no other value of \(\delta\) is possible. If the \emph{area} as well as the sides and diagonals is to be rational, it is sufficient and necessary, as shown above, that \(c\) be a rational number of the form \(\frac{r^{2}-1}{r^{2}+1}\); this makes \(k\) rational as well. For such a value of \(c\), the formulas given here for the quadrilateral to be inscribed in a circle are, as is easy to see, essentially identical to the formulas we found above simply by putting together right Pythagorean triangles by \Name{Brahmagupta}'s method.

To illustrate these formulas for the quadrilateral inscribed in a circle with numerical examples, let us set \(c=\frac{1}{2}\), so that \(w=60^{0}\), and take \(\xi=\frac{3}{4}\), \(\eta=3\). Then \(\alpha=\frac{3}{8}\), \(\beta=1\), \(\gamma=\frac{7}{8}\), \(\delta=\frac{21}{64}\), or in integers: \(\alpha=24\), \(\beta=64\), \(\gamma=56\), \(\delta=21\); the sides are \(AB=56\), \(BC=104\), \(CD=49\), \(DA=39\), and the diagonals \(AC=80\), \(BD=85\). Another example, this time with rational \emph{area} as well, is \(c=\frac{3}{5}\), \(\xi=\frac{8}{15}\), \(\eta=\frac{12}{5}\). This gives the segments of the diagonals \(\alpha=\frac{4}{15}\), \(\beta=1\), \(\gamma=\frac{7}{15}\), \(\delta=\frac{28}{225}\), or in integers: \(\alpha=60\), \(\beta=225\), \(\gamma=105\), \(\delta=28\); the sides are then \(AB=195\), \(BC=300\), \(CD=91\), \(DA=80\), the diagonals \(AC=165\), \(BD=253\), and the area is 16698.

\Name{Euler}'s method, which we will now use to derive from the three known values of \(x\) others that likewise make the radical above rational and so give rational values of \(y\), rests chiefly on putting the expression under the radical sign, which is of degree four in \(x\), into the form \(P^{2}+QR\), where \NFolio{K30}{14}\(P\), \(Q\), and \(R\) are polynomials of degree two with rational coefficients. We then form from these the quadratic equation
\[Qz^{2}+2Pz-R=0, \tag*{17.}\]
which is also quadratic in \(x\) and can therefore also be put in the form
\[\EqKey{en-eq-334-18}Sx^{2}+2Tx-U=0. \tag*{18.}\]
Now if for some value of \(x\) the given radical, represented by \(\sqrt{(P^{2}+QR)}\), is rational, then \(z\) is rational too; in fact, it has two rational values. If we put one of them into \(S\), \(T\), and \(U\) in equation \Go{en-eq-334-18}{(18.)}, the equation gives two rational values of \(x\), one the value originally known and the other a new value that also makes the radical \(\sqrt{(P^{2}+QR)}\) rational, since it gives a rational value of \(z\). Starting in turn from this new value of \(x\), we find yet another value in the same way; and we can go on indefinitely, unless a value that has already occurred happens to recur, in which case we get only a finite period of distinct values.

The first operation this method requires, namely finding a quadratic equation whose root \(z\) can be expressed in terms of the radical to be made rational and which is also of degree two in \(x\) itself, has in a way already been carried out in our case. For equation \Go{en-eq-328-10}{(10.)}, which takes the forms \Go{en-eq-330-13}{(13.)} when arranged in powers of \(y\) on the one hand and of \(x\) on the other, is an equation of this kind. But this particular equation does very little, for, as is easy to see, it never gives an infinite series of values of \(x\), but always only a period of two. Indeed, if \(x\) is any value that satisfies the equation and also makes \(y\) rational, the only second value we get is \(-\frac{k^{2}}{x}\), and that takes us back to the value of \(x\). But the value \(-\frac{k^{2}}{x}\) never gives a different quadrilateral from \(x\) itself, since the expression for \(\delta\) stays the same if \(x\) is changed to \(-\frac{k^{2}}{x}\). Likewise, \(\alpha\) is unchanged if \(\xi\) is changed to \(-\frac{k^{2}}{\xi}\), and \(\gamma\) if \(\eta\) is changed to \(-\frac{k^{2}}{\eta}\). We need to bear this in mind to recognize when different values of \(x\) do not give essentially different formulas for quadrilaterals with rational sides and diagonals.

\NFolio{K30}{15}Although equations \Go{en-eq-330-13}{(13.)} themselves do not give an infinite series of rational values of \(x\) for which \(y\) would also be rational, a slight change is enough to make them do so. Indeed, if we set \(xy=z\), we get
\[\EqKey{en-eq-336-19}\gamma z^{2}-(\alpha x^{2}-2c(\alpha+\gamma)x-\alpha k^{2})z-k^{2}\gamma x^{2}=0, \tag*{19.}\]
or, arranged in powers of \(x\),
\[(\alpha z+k^{2}\gamma)x^{2}-2c(\alpha+\gamma)zx-z(\gamma z+k^{2}\alpha)=0. \tag*{20.}\]
Now if \(z\) and \(z'\) are the two roots of the first equation, and \(x\) and \(x'\) the two roots of the other, we have, as is well known,
\[\EqKey{en-eq-336-21}zz'=-k^{2}x^{2}, \quad z+z'=\frac{\alpha x^{2}-2c(\alpha+\gamma)x-k^{2}\alpha}{\gamma} \tag*{21.}\]
\[\EqKey{en-eq-336-22}xx'=-\frac{z(\gamma z+k^{2}\alpha)}{\alpha z+k^{2}\gamma}, \quad x+x'=\frac{2c(\alpha+\gamma)z}{\alpha z+k^{2}\gamma}. \tag*{22.}\]
If we now start from the known value 0 of \(x\), the two values of \(z\) for it are \(z=0\) and \(z=-\frac{k^{2}\alpha}{\gamma}\). The first, \(z=0\), must be discarded because it only gives back \(x=0\); but the two values \(z=-\frac{k^{2}\alpha}{\gamma}\) and \(x=0\) give, by equation \Go{en-eq-336-22}{(22.)},
\[x'=\frac{2c\alpha}{\alpha-\gamma}, \tag*{23.}\]
which is a \emph{new} value of \(x\) that makes \(z\), and hence \(y\) as well, rational. By one of equations \Go{en-eq-336-21}{(21.)} we then find the second value of \(z\) corresponding to this value \(x'\):
\[z'=\frac{4c^{2}\alpha\gamma}{(\alpha-\gamma)^{2}},\]
and from this, in turn, by one of the two equations \Go{en-eq-336-22}{(22.)}, the second value of \(x\) corresponding to this value of \(z\):
\[x''=-\frac{2c\alpha(4c^{2}\gamma^{2}+k^{2}(\alpha-\gamma)^{2})}{(\alpha-\gamma)(4c^{2}\alpha^{2}+k^{2}(\alpha-\gamma)^{2})}. \tag*{24.}\]
To this there corresponds in turn the following new value of \(z\):
\[z''=-\frac{k^{2}\alpha(4c^{2}\gamma^{2}+k^{2}(\alpha-\gamma)^{2})^{2}}{\gamma(4c^{2}\alpha^{2}+k^{2}(\alpha-\gamma)^{2})^{2}},\]
which again gives the following new value of \(x\):
\[x'''=-\frac{4ck^{2}\alpha(\alpha-\gamma)(4c^{2}\gamma^{2}+k^{2}(\alpha-\gamma)^{2})(2c^{2}(\alpha^{2}+\gamma^{2})+k^{2}(\alpha-\gamma)^{2})}{(4c^{2}\alpha^{2}+k^{2}(\alpha-\gamma)^{2})(4c^{2}\alpha\gamma+k^{2}(\alpha-\gamma)^{2})(4c^{2}\alpha\gamma-k^{2}(\alpha-\gamma)^{2})}; \tag*{25.}\]
and so we can easily carry the series of values of \(x\) further, although they \NFolio{K30}{16}grow more and more complicated. We get the corresponding values of \(y\) without any calculation by interchanging the letters, since equation \Go{en-eq-328-10}{(10.)} or \Go{en-eq-330-13}{(13.)} stays unchanged if we interchange \(\xi\) and \(\eta\), \(c\) and \(-c\), and \(x\) and \(y\), which also interchanges \(\alpha\) and \(\gamma\). We thus get the first series of general formulas for quadrilaterals with rational sides and diagonals, which can be stated as follows:

\emph{If in the quadrilateral \(ABCD\) we fix the angle between the diagonals so that its cosine is a rational number \(c\), and choose the four segments \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) into which the diagonals divide each other so that}
\[\begin{gathered} \alpha=\frac{(\xi+c)^{2}-1}{2\xi}, \quad \beta=1, \quad \gamma=\frac{(\eta-c)^{2}-1}{2\eta}, \\ \delta=\left(\frac{(\xi+c)^{2}-1}{2\xi}\right)\cdot\left(\frac{(x-c)^{2}-1}{2x}\right) \end{gathered}, \tag*{26.}\]
\emph{where \(\xi\) and \(\eta\) are arbitrary rational numbers and \(x\) takes any one of the values}
\[\begin{aligned} x' &= \frac{2c\alpha}{\alpha-\gamma}, \\ x'' &= -\frac{2c\alpha(4c^{2}\gamma^{2}+k^{2}(\alpha-\gamma)^{2})}{(\alpha-\gamma)(4c^{2}\alpha^{2}+k^{2}(\alpha-\gamma)^{2})}, \\ x''' &= -\frac{4ck^{2}\alpha(\alpha-\gamma)(4c^{2}\gamma^{2}+k^{2}(\alpha-\gamma)^{2})(2c^{2}(\alpha^{2}+\gamma^{2})+k^{2}(\alpha-\gamma)^{2})}{(4c^{2}\alpha^{2}+k^{2}(\alpha-\gamma)^{2})(4c^{2}\alpha\gamma+k^{2}(\alpha-\gamma)^{2})(4c^{2}\alpha\gamma-k^{2}(\alpha-\gamma)^{2})} \\ & \text{etc.} \quad \text{etc.} \end{aligned},\]
\emph{then, besides the two diagonals, all four sides of the quadrilateral are rational. The expressions for the four sides are:}
\[\left\{\begin{aligned} AB &= \frac{\xi^{2}+k^{2}}{2\xi}; & BC &= \frac{\eta^{2}+k^{2}}{2\eta}; \\ CD &= \left(\frac{(\eta-c)^{2}-1}{2\eta}\right)\cdot\left(\frac{y^{2}+k^{2}}{2y}\right); & DA &= \left(\frac{(\xi+c)^{2}-1}{2\xi}\right)\cdot\left(\frac{x^{2}+k^{2}}{2x}\right), \end{aligned}\right. \tag*{27.}\]
\emph{where \(y\), according to the particular value of \(x\), has one of the following values:}
\[\begin{aligned} y' &= \frac{2c\gamma}{\alpha-\gamma}, \\ y'' &= -\frac{2c\gamma(4c^{2}\alpha^{2}+k^{2}(\alpha-\gamma)^{2})}{(\alpha-\gamma)(4c^{2}\gamma^{2}+k^{2}(\alpha-\gamma)^{2})}, \\ y''' &= -\frac{4ck^{2}\gamma(\alpha-\gamma)(4c^{2}\alpha^{2}+k^{2}(\alpha-\gamma)^{2})(2c^{2}(\alpha^{2}+\gamma^{2})+k^{2}(\alpha-\gamma)^{2})}{(4c^{2}\gamma^{2}+k^{2}(\alpha-\gamma)^{2})(4c^{2}\alpha\gamma+k^{2}(\alpha-\gamma)^{2})(4c^{2}\alpha\gamma-k^{2}(\alpha-\gamma)^{2})} \\ & \text{etc.} \quad \text{etc.} \end{aligned}.\]

\NFolio{K30}{17}For a numerical example, let \(c=\frac{1}{2}\), so that \(w=60^{0}\), and let \(\xi=\frac{3}{2}\), \(\eta=3\). Then \(\alpha=1\), \(\beta=1\), \(\gamma=\frac{7}{8}\); also \(x'=8\), so that \(\delta=\frac{221}{64}\), or in integers, \(\alpha=64\), \(\beta=64\), \(\gamma=56\), \(\delta=221\); then \(AB=64\), \(BC=104\), \(CD=199\), \(DA=259\), and the diagonals are \(AC=120\), \(BD=285\). For another example, let \(c=\frac{4}{5}\), \(\xi=1\), \(\eta=3\). This gives \(\alpha=\frac{28}{25}\), \(\beta=1\), \(\gamma=\frac{16}{25}\), and hence \(x'=\frac{56}{15}\) and \(\delta=\frac{1711}{1500}\), or in integers: \(\alpha=1680\), \(\beta=1500\), \(\gamma=960\), \(\delta=1711\). The sides are then \(AB=1020\), \(BC=2340\), \(CD=1105\), \(DA=3217\), the diagonals \(AC=2640\), \(BD=3211\), and the area is 2543112.

If we go on to look for a new series of suitable values of \(x\), the value \(x=1+c\) is the first to suggest itself as a fundamental value to start from. Equations (19. and 20.) do in fact give a new series of values of \(x\) from it, and from these a series of general formulas for the quadrilaterals. But all the quadrilaterals expressed by these formulas can be derived from the ones just found simply by putting \(-\frac{\alpha\gamma}{\delta}\) everywhere in place of \(\delta\). It is easy to show that this transformation can be carried out on any quadrilateral whose sides and diagonals are rational without the sides and diagonals ceasing to be rational. For if we draw a circle about the triangle \(CDA\) (\Go{en-fig-6}{Fig. 6}.) that meets \(BD\) at \(D'\), then \(ABCD'\) is also a quadrilateral with rational sides and diagonals, and \(ED'=-\frac{\alpha\gamma}{\delta}\). Since the transformation can be applied to each of the four segments of the diagonals, we get four more quadrilaterals from a quadrilateral with rational sides and diagonals, and two more if we carry out the transformation at two opposite vertices. All the other quadrilaterals that arise from repeated transformations of this kind are similar to the six just described, and so give nothing new.

\FigLine{6}{}
A doubly infinite series of genuinely usable values of \(x\) comes from \(x=\eta\). By \Go{en-eq-336-19}{(19.)}, this value of \(x\) gives the two values \(z=\xi\eta\) and \(z=-\frac{k^{2}\eta}{\xi}\) for \(z\). From these, using one of equations \Go{en-eq-336-22}{(22.)}, we get the following two values of \(x\):
\[x'=-\frac{\eta(\xi\eta-2c\xi+k^{2})}{\xi\eta+2c\eta+k^{2}} \text{ and } x'=-\frac{k^{2}\eta(\xi-\eta+2c)}{2c\xi\eta+k^{2}\xi-k^{2}\eta}. \tag*{28.}\]
Each of these values leads to an infinite series of others, which \NFolio{K30}{18}we will not work out any further here. Moreover, since one of these two values again comes from the other by putting \(-\frac{k^{2}}{\xi}\) in place of \(\xi\), the two give no essentially different formulas for quadrilaterals with rational parts. We can therefore leave one of these values aside. By equation \Go{en-eq-327-9}{(9.)}, the first gives:
\[\delta=-\frac{\alpha\gamma(\xi\eta+(1+c)^{2})(\xi\eta+(1-c)^{2})}{(\xi\eta-2c\xi+k^{2})(\xi\eta+2c\eta+k^{2})}.\]
But if we put \(-\frac{\alpha\gamma}{\delta}\) in place of \(\delta\), which is permitted, as we have shown, we get the simpler value of \(\delta\):
\[\delta=\frac{(\xi\eta-2c\xi+k^{2})(\xi\eta+2c\eta+k^{2})}{(\xi\eta+(1+c)^{2})(\xi\eta+(1-c)^{2})}.\]
This gives the following theorem:

\emph{If we choose the angle between the diagonals of the quadrilateral \(ABCD\) so that its cosine \(c\) is rational, and give the four segments into which the diagonals divide each other the values}
\[\begin{gathered} \alpha=\frac{(\xi+c)^{2}-1}{2\xi}, \quad \beta=1, \quad \gamma=\frac{(\eta-c)^{2}-1}{2\eta}, \\ \delta=\frac{(\xi\eta-2c\xi+k^{2})(\xi\eta+2c\eta+k^{2})}{(\xi\eta+(1+c)^{2})(\xi\eta+(1-c)^{2})} \end{gathered}, \tag*{29.}\]
\emph{where \(\xi\) and \(\eta\) are arbitrary rational numbers, then the sides of the quadrilateral are rational as well as the diagonals, and we have:}
\[\left\{\begin{aligned} AB &= \frac{\xi^{2}+k^{2}}{2\xi}, \quad BC=\frac{\eta^{2}+k^{2}}{2\eta}, \\ CD &= \frac{\eta^{2}(\xi\eta-2c\xi+k^{2})^{2}+k^{2}(\xi\eta+2c\eta+k^{2})^{2}}{2\eta(\xi\eta+(1+c)^{2})(\xi\eta+(1-c)^{2})}, \\ DA &= \frac{\xi^{2}(\xi\eta+2c\eta+k^{2})^{2}+k^{2}(\xi\eta-2c\xi+k^{2})^{2}}{2\xi(\xi\eta+(1+c)^{2})(\xi\eta+(1-c)^{2})}. \end{aligned}\right. \tag*{30.}\]

For a numerical example, let \(c=\frac{1}{2}\), \(w=60^{0}\), \(\xi=\frac{3}{2}\), \(\eta=3\). Clearing the fractions gives \(\alpha=456\), \(\beta=456\), \(\gamma=399\), \(\delta=440\); also \(AB=456\), \(BC=741\), \(CD=421\), \(DA=776\), and for the diagonals \(AC=855\), \(BD=896\). A second example, \(c=\frac{3}{5}\), \(\xi=\frac{6}{5}\), \(\eta=\frac{12}{5}\), gives, after clearing the fractions, \(\alpha=4522\), \(\beta=4845\), \(\gamma=2261\), \(\delta=3900\), \(AB=4199\), \(BC=6460\), \(CD=3121\), \(DA=7538\), \(AC=6783\), \(BD=8745\), and an area of 23726934.

\NFolio{K30}{19}Of the infinitely many similar general theorems, we will now develop just one more, and one that applies also to the case \(c=0\), that is, when the diagonals are perpendicular to each other; for it is precisely in this case that the general theorems given so far for irregular quadrilaterals that cannot be inscribed in a circle tell us nothing.

If we put \(y=\frac{\alpha}{\gamma}(\eta-x)z+\xi\) in the fundamental equation \Go{en-eq-330-13}{(13.)}, we get the following transformed equation:
\[\alpha x(\eta-x)z^{2}+(\alpha k^{2}+2(\xi\gamma+c\alpha+c\gamma)x-\alpha x^{2})z+\frac{\gamma\xi}{\eta}(k^{2}+\eta x)=0, \tag*{31.}\]
which, arranged in powers of \(x\), can also be written as follows:
\[\EqKey{en-eq-344-32}\alpha z(1+z)x^{2}-[\gamma\xi+2(\xi\gamma+c\alpha+c\gamma)z+\alpha\eta z^{2}]x-\frac{k^{2}}{\eta}(\gamma\xi+\alpha\eta z)=0. \tag*{32.}\]
If we now take \(x=\eta\), we get for \(z\) the value
\[z=-\frac{\xi^{2}(\eta^{2}+k^{2})}{\eta^{2}(\xi^{2}+k^{2})}.\]
For this value, the quadratic equation \Go{en-eq-344-32}{(32.)} gives for \(x\), besides the value \(\eta\), the further value
\[x=\frac{2\eta(c\xi\eta+ck^{2}+k^{2}\xi-k^{2}\eta)(\xi^{2}+k^{2})}{((\xi+c)^{2}-1)(\xi-\eta)(\eta^{2}+k^{2})}. \tag*{33.}\]

Passing over the infinite series of new values that in turn follow from this one, we get the following new general rule:

\emph{If we choose the four segments \(\alpha\), \(\beta\), \(\gamma\), \(\delta\) of the diagonals of a quadrilateral and their angle \(w\) so that}
\[\begin{gathered} \cos w=c, \quad \alpha=\frac{(\xi+c)^{2}-1}{2\xi}, \quad \beta=1, \quad \gamma=\frac{(\eta-c)^{2}-1}{2\eta}, \\ \delta=\left(\frac{(\xi+c)^{2}-1}{2\xi}\right)\cdot\left(\frac{(x-c)^{2}-1}{2x}\right), \end{gathered} \tag*{34.}\]
\emph{where}
\[x=\frac{2\eta(c\xi\eta+ck^{2}+k^{2}\xi-k^{2}\eta)(\xi^{2}+k^{2})}{((\xi+c)^{2}-1)(\xi-\eta)(\eta^{2}+k^{2})}\]
\emph{and \(\xi\), \(\eta\), and \(c\) are arbitrary rational numbers, then in this quadrilateral the four sides are rational as well as the two diagonals. In fact, the sides are:}
\[\left\{\begin{aligned} AB &= \frac{\xi^{2}+k^{2}}{2\xi}, & BC &= \frac{\eta^{2}+k^{2}}{2\eta}, \\ CD &= \left(\frac{(\eta-c)^{2}-1}{2\eta}\right)\cdot\left(\frac{y^{2}+k^{2}}{2y}\right), & DA &= \left(\frac{(\xi+c)^{2}-1}{2\xi}\right)\cdot\left(\frac{x^{2}+k^{2}}{2x}\right), \end{aligned}\right. \tag*{35.}\]
\NFolio{K30}{20}\emph{where}
\[y=\frac{2\xi(c\xi\eta+ck^{2}+k^{2}\xi-k^{2}\eta)(\eta^{2}+k^{2})}{((\eta-c)^{2}-1)(\xi-\eta)(\xi^{2}+k^{2})}.\]

For a numerical example, let \(w=60^{0}\), \(c=\frac{1}{2}\), \(\xi=-\frac{1}{4}\), \(\eta=3\). Clearing the fractions gives \(\alpha=240\), \(\beta=128\), \(\gamma=112\), \(\delta=57\), \(AB=208\), \(BC=208\), \(CD=97\), \(DA=273\), \(AC=352\), and \(BD=185\).

In the special case in which the diagonals are perpendicular to each other, so that \(c=0\) and \(k=1\), the theorem can be stated as follows:

\emph{If in a quadrilateral whose two diagonals are perpendicular to each other the four segments of the diagonals have the values}
\[\left\{\begin{gathered} \alpha=\frac{\xi^{2}-1}{2\xi}, \quad \beta=1, \quad \gamma=\frac{\eta^{2}-1}{2\eta}, \\ \delta=\frac{(\xi\eta+\xi+\eta-1)(\xi\eta+\xi-\eta+1)(\xi\eta-\xi+\eta+1)(-\xi\eta+\xi+\eta+1)}{8\xi\eta(\xi^{2}+1)(\eta^{2}+1)} \end{gathered}\right., \tag*{36.}\]
\emph{where \(\xi\) and \(\eta\) are arbitrary rational numbers, then the sides of the quadrilateral are rational as well, and their expressions are:}
\[\left\{\begin{aligned} AB &= \frac{\xi^{2}+1}{2\xi}, \quad BC=\frac{\eta^{2}+1}{2\eta}, \\ CD &= \frac{4\xi^{2}(\eta^{2}+1)^{2}+(\eta^{2}-1)^{2}(\xi^{2}+1)^{2}}{8\xi\eta(\xi^{2}+1)(\eta^{2}+1)}, \\ DA &= \frac{4\eta^{2}(\xi^{2}+1)^{2}+(\xi^{2}-1)^{2}(\eta^{2}+1)^{2}}{8\xi\eta(\xi^{2}+1)(\eta^{2}+1)}. \end{aligned}\right. \tag*{37.}\]

For a numerical example in this case, where \(w=90^{0}\), let \(\xi=2\), \(\eta=\frac{3}{2}\). Then \(\alpha=\frac{3}{4}\), \(\beta=1\), \(\gamma=\frac{5}{12}\), \(\delta=\frac{693}{2080}\), or in integers: \(\alpha=4680\), \(\beta=6240\), \(\gamma=2600\), \(\delta=2079\), \(AB=7800\), \(BC=6760\), \(CD=3329\), \(DA=5121\), \(AC=7280\), \(BD=8319\), and the area \(=30281160\).

Breslau, December 1846.

\selectlanguage{english}\frenchspacing
\UnitStart{9}{PAPER 9}{9. Proof of Fermat’s theorem (1847)}
\Source{\emph{Bericht über die zur Bekanntmachung geeigneten Verhandlungen der Königl. Preuß. Akademie der Wissenschaften zu Berlin} (1847), pp.~132--141, 305--319}
\OurTitle{Proof of Fermat's Theorem of the Impossibility of \(x^{\lambda}-y^{\lambda}=z^{\lambda}\) for an Infinite Number of Primes \(\lambda\)}
\NFolio{K24a}{132}Mr. \Name{Lejeune Dirichlet} communicated the following extract from a letter addressed to him by Mr. \Name{Kummer} of Breslau, a corresponding member of the Academy.

I recently succeeded in proving Fermat's theorem on the impossibility of \(x^{\lambda}-y^{\lambda}=z^{\lambda}\) for infinitely many primes \(\lambda\), only I am not quite sure yet for which ones; for the proof rests on two assumptions about the prime \(\lambda\), and to settle them in general requires a \NFolio{K24a}{133}more exact knowledge of the complex units and the numbers of forms for the complex numbers formed from \(\lambda\)th roots of unity. I do not yet have that knowledge at my disposal, but you may find it easy to come by, which is just why I take the liberty of telling you about it\Fn{See the remark on this at the end of this communication.}.

When \(\lambda\) is a prime, the complex numbers formed from \(\lambda\)th roots of unity have the property, as I have proved with complete rigor in a paper now being printed in Crelle's Journal, that each can be decomposed in just one way into a product of prime factors (actual or ideal). This immediately gives the theorem:

If a complex number is a power and can be decomposed into factors that have no common divisor, then the factors themselves are also powers of the same exponent, except that they may be multiplied by complex units.

I now make the following two further assumptions about the prime \(\lambda\):

(\emph{A.}) Let \(\lambda\) be a prime such that the number of non-equivalent forms belonging to it is not divisible by \(\lambda\) itself, or, as I see it, such that the total number of non-equivalent ideal complex numbers is not divisible by \(\lambda\), or, to put it yet another way, such that the \(\lambda\)th power of an \Sp{ideal} complex number never becomes an \Sp{actual} one.

\noindent Further:

(\emph{B.}) Let \(\lambda\) be a prime such that every complex unit that is congruent to a real integer for the modulus \(\lambda\) is none other than a \(\lambda\)th power of another unit; in other words, if \(\alpha^{\lambda}=1\) and \(E(\alpha)\), \(e(\alpha)\) denote complex units, the congruence \(E(\alpha)\equiv c, \mo{\lambda}\) (\(c\) a real integer) must imply the equation \(E(\alpha)=(e(\alpha))^{\lambda}\). \NFolio{K24a}{134}The converse of this last assertion holds quite generally, as goes without saying. For the numbers 3, 5, and 7 the assumptions do in fact hold, as I have proved rigorously. My work on the matter so far also makes it highly probable that they hold, if not for all primes, at least for infinitely many of them.

I first prove that the equation \(x^{\lambda}-y^{\lambda}=z^{\lambda}\) cannot hold unless one of the three numbers \(x\), \(y\), \(z\) is divisible by \(\lambda\). Suppose that none of these three numbers were divisible by \(\lambda\). The equation \(x^{\lambda}-y^{\lambda}=z^{\lambda}\) would then imply
\[x-\alpha^{\varkappa}y=E(\alpha^{\varkappa})f(\alpha^{\varkappa})^{\lambda},\]
for the factors of \(x^{\lambda}-y^{\lambda}\), namely \(x-y\), \(x-\alpha y\), \(x-\alpha^{2}y\), etc., have no common divisor. I turn this equation into a congruence for the modulus \(\lambda\), noting that \(f(\alpha^{\varkappa})^{\lambda}\) is an \Sp{actual} complex number, so that by assumption (\emph{A.}) \(f(\alpha^{\varkappa})\) is also actual, and therefore \(f(\alpha^{\varkappa})^{\lambda}\equiv c, \mo{\lambda}\), where \(c\) denotes a real integer. This gives the congruence \(x-\alpha^{\varkappa}y\equiv E(\alpha^{\varkappa})\cdot c, \mo{\lambda}\), and on setting \(\varkappa=+1\) and \(\varkappa=-1\),
\[x-\alpha y\equiv E(\alpha)\cdot c, \quad x-\alpha^{-1}y\equiv E(\alpha^{-1})c, \mo{\lambda}.\]
But by a familiar property of units we have
\[E(\alpha^{-1})=\alpha^{r}E(\alpha),\]
so eliminating \(E(\alpha)\) and \(E(\alpha^{-1})\) gives the congruence
\[x(\alpha^{r}-1)+y(\alpha^{-1}-\alpha^{r+1})\equiv 0, \mo{\lambda}.\]
Now since by assumption none of the three numbers \(x\), \(y\), \(z\) is divisible by \(\lambda\), this congruence cannot be satisfied (except in the special case \(\lambda=3\)) unless we take \(r=-1\), which gives
\[x+y\equiv 0, \mo{\lambda}.\]
If we put the original equation in the form \(x^{\lambda}-z^{\lambda}= y^{\lambda}\) and treat the factors of \(x^{\lambda}-z^{\lambda}\) likewise, we get in exactly the same way
\[x+z\equiv 0, \mo{\lambda},\]
\NFolio{K24a}{135}and these two congruences, together with the equation \(x^{\lambda}=z^{\lambda}+y^{\lambda}\), or with the congruence \(x\equiv z+y, \mo{\lambda}\) that follows immediately from it, give \(3x\equiv 0\), \(3y\equiv 0\), \(3z\equiv 0, \mo{\lambda}\). This shows that the assumption contradicts itself, so that one of these three numbers really must be divisible by \(\lambda\).

With this subsidiary case disposed of, I turn to the proof of the main case. Instead of taking the equation \(x^{\lambda}-y^{\lambda}=z^{\lambda}\) here, in which \(z\) is to be divisible by \(\lambda\), I take the more general equation
\[\EqKey{en-eq-361-1}u^{\lambda}-v^{\lambda}=E(\alpha)(1-\alpha)^{m\lambda}\cdot w^{\lambda}, \tag{1}\]
in which \(u\), \(v\), \(w\) are \Sp{complex} numbers with no common factor, and \(E(\alpha)\) is a complex unit. I do, however, impose on the two complex numbers \(u\) and \(v\) the restriction that they must have the following form:
\[\EqKey{en-eq-361-2}u=c+(1-\alpha)^{(m-1)\lambda+1}\cdot \varphi, \quad v=c+(1-\alpha)^{(m-1)\lambda+1}\cdot \psi, \tag{2}\]
where \(c\) is a real integer and \(\varphi\) and \(\psi\) are arbitrary complex numbers. I further stipulate \Sp{that \(m>1\)}.

Now the factors of \(u^{\lambda}-v^{\lambda}\), namely \(u-v\), \(u-\alpha v\), \(u-\alpha^{2}v\), etc., all have the common factor \(1-\alpha\), for which we may also take \(1-\alpha^{2}\), \(1-\alpha^{3}\), etc.; but they have no other common factor, since otherwise \(u\) and \(v\) would have it too. Once the factors \(1-\alpha\) have been removed, the quantities that are left must therefore be \(\lambda\)th powers themselves, multiplied by some units. So we have
\[\EqKey{en-eq-362-3}u-v=e(\alpha)(1-\alpha)^{(m-1)\lambda+1}\cdot w_{\prime}^{\lambda} \tag{3}\]
\[\EqKey{en-eq-362-4}u-\alpha^{r}v=e_{r}(\alpha)(1-\alpha^{r})t_{r}^{\lambda}, \tag{4}\]
where \(e(\alpha)\), \(e_{r}(\alpha)\) are units and \(w_{\prime}\), \(t_{r}\) are complex numbers with no common factor, and are \Sp{actual} by assumption (\emph{A.}). Taking the values of \(u\) and \(v\) from \Go{en-eq-361-2}{(2)} and substituting them in \Go{en-eq-362-4}{(4)} gives
\[\EqKey{en-eq-362-5}c+(1-\alpha)^{(m-1)\lambda}\cdot \left(\frac{1-\alpha}{1-\alpha^{r}}\right)(\varphi-\alpha^{r}\psi)=e_{r}(\alpha)t_{r}^{\lambda}. \tag{5}\]
I turn this into a congruence \(\mo{\lambda}\), noting that \((1-\alpha)^{\lambda-1}\), and all the more so \((1-\alpha)^{(m-1)\lambda}\) (since \(m>1\)), is divisible by \(\lambda\). So we have
\[c\equiv e_{r}(\alpha)t_{r}^{\lambda}, \mo{\lambda},\]
\NFolio{K24a}{136}and since the \(\lambda\)th power of the actual complex number \(t_{r}\) is congruent to a real integer \(b\), we have
\[c\equiv e_{r}(\alpha)\cdot b, \mo{\lambda}.\]
Thus \(e_{r}(\alpha)\) itself is congruent to a real integer for the modulus \(\lambda\), so by assumption (\emph{B.}) \(e_{r}(\alpha)\) must be expressible as a \(\lambda\)th power of another unit, and we get
\[e_{r}(\alpha)t_{r}^{\lambda}=u_{\prime}^{\lambda}.\]
Equation \Go{en-eq-362-4}{(4)} now takes the form
\[\EqKey{en-eq-362-6}u-\alpha^{r}v=(1-\alpha^{r})u_{\prime}^{\lambda}, \tag{6}\]
and if we put another value \(s\) in place of \(r\), we likewise have
\[\EqKey{en-eq-362-7}u-\alpha^{s}v=(1-\alpha^{s})v_{\prime}^{\lambda}. \tag{7}\]
From \Go{en-eq-362-6}{(6)} and \Go{en-eq-362-7}{(7)} we have
\[u_{\prime}^{\lambda}-v_{\prime}^{\lambda}=\frac{u-\alpha^{r}v}{1-\alpha^{r}}-\frac{u-\alpha^{s}v}{1-\alpha^{s}}=\frac{(\alpha^{r}-\alpha^{s})(u-v)}{(1-\alpha^{r})(1-\alpha^{s})},\]
so that if we substitute the value of \(u-v\) from \Go{en-eq-362-3}{(3)}, we get
\[u_{\prime}^{\lambda}-v_{\prime}^{\lambda}=\frac{e(\alpha)(\alpha^{r}-\alpha^{s})(1-\alpha)}{(1-\alpha^{r})(1-\alpha^{s})}(1-\alpha)^{(m-1)\lambda}\cdot w_{\prime}^{\lambda};\]
and if we denote \(\frac{e(\alpha)(\alpha^{r}-\alpha^{s})(1-\alpha)}{(1-\alpha^{r})(1-\alpha^{s})}\), which is again a unit, by \(E_{\prime}(\alpha)\), we have
\[\EqKey{en-eq-362-8}u_{\prime}^{\lambda}-v_{\prime}^{\lambda}=E_{\prime}(\alpha)(1-\alpha)^{(m-1)\lambda}\cdot w_{\prime}^{\lambda}. \tag{8}\]
This is an equation of the same form as equation \Go{en-eq-361-1}{(1)}, the only difference being that \(m\) is smaller by one. For the same reasoning to apply in turn to this equation and for it likewise to yield a new equation of the same form, we need only prove that the two conditions
\[u_{\prime}=c_{\prime}+(1-\alpha)^{(m-2)\lambda+1}\cdot \varphi_{\prime}, \quad v_{\prime}=c_{\prime}+(1-\alpha)^{(m-2)\lambda+1}\cdot \psi_{\prime},\]
which correspond to conditions \Go{en-eq-361-2}{(2)}, also hold for it. To do this I take equation \Go{en-eq-362-5}{(5)}, in which we are to set \(e_{r}(\alpha)t_{r}^{\lambda}=u_{\prime}^{\lambda}\), and turn it into a congruence for the modulus \((1-\alpha)^{(m-1)\lambda}\). This gives
\[\EqKey{en-eq-362-9}c\equiv u_{\prime}^{\lambda}, \mo{(1-\alpha)^{(m-1)\lambda}}. \tag{9}\]
\NFolio{K24a}{137}I now put \(u_{\prime}\) in the form \(u_{\prime}=a+(1-\alpha)\theta\) (where \(a\) is real and \(\theta\) is complex), a form any complex number can take. The binomial theorem then gives
\[u_{\prime}^{\lambda}=a^{\lambda}+\lambda(1-\alpha)a^{\lambda-1}\theta+\lambda\left(\frac{\lambda-1}{2}\right)(1-\alpha)^{2}a^{\lambda-2}\theta^{2}+\ldots+(1-\alpha)^{\lambda}\theta^{\lambda},\]
and if we bear in mind that the binomial coefficients contain the factor \(\lambda\), which is itself divisible by \((1-\alpha)^{\lambda-1}\), we have at once
\[u_{\prime}^{\lambda}\equiv a^{\lambda}, \mo{(1-\alpha)^{\lambda}}. \tag{10}\]
This congruence, combined with \Go{en-eq-362-9}{(9)}, gives
\[c\equiv a^{\lambda}, \mo{(1-\alpha)^{\lambda}},\]
or, what amounts to the same thing,
\[c\equiv a^{\lambda}, \mo{\lambda(1-\alpha)}, \text{ or } \frac{c-a^{\lambda}}{\lambda}\equiv 0. \mo{(1-\alpha)}.\]
But this real integer cannot be divisible by \(1-\alpha\) without being divisible by \(\lambda\), so \(\frac{c-a^{\lambda}}{\lambda}\) is divisible by \(\lambda\), or
\[c\equiv a^{\lambda}, \mo{\lambda^{2}}.\]
Now if \(c\) is congruent to a \(\lambda\)th power for the modulus \(\lambda^{2}\), it is also congruent to a \(\lambda\)th power when we take an arbitrarily high power of \(\lambda\), say \(\lambda^{\mu}\), as the modulus. So we have \(c\equiv c_{\prime}^{\lambda} \mo{\lambda^{\mu}}\) for every value of \(\mu\), and hence also
\[c\equiv c_{\prime}^{\lambda}, \mo{(1-\alpha)^{(m-1)\lambda}}.\]
Congruence \Go{en-eq-362-9}{(9)} therefore becomes
\[u_{\prime}^{\lambda}-c_{\prime}^{\lambda}\equiv 0, \mo{(1-\alpha)^{(m-1)\lambda}}.\]
Each of the factors of \(u_{\prime}^{\lambda}-c_{\prime}^{\lambda}\) (namely \(u_{\prime}-c_{\prime}\), \(\alpha u_{\prime}-c_{\prime}\), \(\alpha^{2}u_{\prime}-c_{\prime}\), etc.) must now again contain the factor \(1-\alpha\) once, but one of them must contain it \((m-1)\lambda-\lambda+1\) times. And since \(u_{\prime}\) is undetermined to the extent that we could put \(\alpha^{\varkappa}u_{\prime}\) in its place, we can obviously choose the first factor \(u_{\prime}-c_{\prime}\) to be that factor. So we have \(u_{\prime}-c_{\prime}\equiv 0 \mo{(1-\alpha)^{(m-2)\lambda+1}}\), or
\[u_{\prime}=c_{\prime}+(1-\alpha)^{(m-2)\lambda+1}\cdot \varphi_{\prime}. \tag{11}\]
The same obviously holds for \(v_{\prime}\), so that likewise
\[v_{\prime}=c_{\prime}+(1-\alpha)^{(m-2)\lambda+1}\cdot \psi_{\prime}. \tag{12}\]
\NFolio{K24a}{138}Both conditions thus continue to hold for the new equation \Go{en-eq-362-8}{(8)}. We can therefore derive from it in just the same way yet another equation of the same form, with the two corresponding conditions, and continue like this until, since \(m\) decreases by one at each operation, we finally reach \(m=1\), where the operation can go no further. So we are left with the following equation, which must always be satisfied if equation \Go{en-eq-361-1}{(1)} is to hold:
\[\EqKey{en-eq-362-13}u^{\lambda}-v^{\lambda}=E(\alpha)(1-\alpha)^{\lambda}\cdot w^{\lambda}. \tag{13}\]
But the impossibility of this equation can be shown quite simply by showing \Sp{that the form \(u^{\lambda}-v^{\lambda}\), if it contains the factor \(1-\alpha\) at all, must always contain it at least \(\lambda+1\) times}. I prove this as follows. To begin with, each of the \(\lambda\) factors \(u-v\), \(u-\alpha v\), \(u-\alpha^{2}v\), etc., must contain the factor \(1-\alpha\), in particular \(u-v\). Expanding the complex numbers \(u\) and \(v\) in powers of \(1-\alpha\), with only the first two terms coming into consideration, we get
\[u=a+b(1-\alpha)+(1-\alpha)^{2}\varphi, \quad v=a+c(1-\alpha)+(1-\alpha)^{2}\psi;\]
further, we have \(\alpha^{r}=(1-(1-\alpha))^{r}=1-r(1-\alpha)+(1-\alpha)^{2}\cdot f\), so that
\[u-\alpha^{r}v=(b-c+ar)(1-\alpha)+(1-\alpha)^{2}F\]
for all values \(r=0, 1, 2\ldots\lambda-1\). But for \Sp{one} of these values we obviously also have \(b-c+ar\equiv 0 \mo{\lambda}\), so that \(b-c+ar\) is divisible by \(1-\alpha\), and thus \(u-\alpha^{r}v\) is divisible by \((1-\alpha)^{2}\). Now since the remaining \(\lambda-1\) factors each contain the factor \(1-\alpha\) once, it follows that \(u^{\lambda}-v^{\lambda}\) always contains this factor at least \(\lambda+1\) times, or that it must be divisible by \((1-\alpha)^{\lambda+1}\). Equation \Go{en-eq-362-13}{(13)} (in which \(w\) does not contain the factor \(1-\alpha\)) is therefore impossible, and so it is also impossible to satisfy equation \Go{en-eq-361-1}{(1)} with its two conditions \Go{en-eq-361-2}{(2)}.

The equation \(x^{\lambda}-y^{\lambda}=z^{\lambda}\) with \(z\) divisible by \(\lambda\) is included in equation \Go{en-eq-361-1}{(1)}, and the two conditions \Go{en-eq-361-2}{(2)} hold for it as well. So the equation \(x^{\lambda}-y^{\lambda}=z^{\lambda}\) is altogether impossible for all primes \(\lambda\) that satisfy assumptions (\emph{A.}) and (\emph{B.}) stated above.

\NFolio{K24a}{139}Fermat's theorem is more a curiosity than a central point of the subject, but for all that I think this way of proving it is worth noting, since it differs essentially from the methods used so far in that only a finite sequence of equations is derived, the last of which is impossible because of a simple congruence condition. But the two assumptions (\emph{A.}) and (\emph{B.}) seem to me much more worth knowing than Fermat's theorem itself; and unless I am much mistaken, or rather, if the number of forms of complex numbers in its connection with the complex units follows the analogy with quadratic forms, these two assumptions are essentially just one, or one is always satisfied along with the other. If this is confirmed, the proof of Fermat's theorem given here would need only the one assumption (\emph{A.}) to be valid. I am inclined to think that there really are primes \(\lambda\) whose number of forms is divisible by \(\lambda\), and I have reasons to suspect that, for example, the number \(\lambda=37\) is among them. In any event, settling the two assumptions (\emph{A.}) and (\emph{B.}) and whatever connection they may have would be of great value to me in completing my proof, which is why I strongly commend this investigation to your attention.

Breslau, April 11, 1847.

\ShortRule
Remark by Mr. \Name{Lejeune Dirichlet} on the Preceding Communication:

As for the second of the two assumptions on which Mr. \Name{Kummer}'s ingenious proof rests, its validity can be tested for each particular value of \(\lambda\) with the help of the general theory of complex units, some indications of which were given in the March report of 1846 and which will be published in one of the next issues of Crelle's Journal. Indeed, according to that theory, for each \(\lambda\) we can set up the general expression for all complex units composed of \(\lambda\)th roots of unity, and forming \NFolio{K24b}{140}this expression presents no difficulty other than that of a numerical calculation that rapidly grows more complicated as \(\lambda\) increases. Once this expression, which contains \(\frac{\lambda-3}{2}\) fundamental units raised to indeterminate powers, is known, one can soon decide without much trouble whether the condition stated in assumption (\emph{B.}) is satisfied, that is, whether the expression can be congruent to a real number for the modulus \(\lambda\) only if all the exponents are divisible by \(\lambda\).

Assumption (\emph{A.}) concerns a theory that bears the closest analogy to the theory of quadratic forms. For just as not every number \(m\) for which the congruence \(\xi^{2}\equiv D \Mod{m}\) is possible is necessarily of the form \(x^{2}-Dy^{2}\), but in general there are a limited number of essentially different quadratic forms that can represent all the numbers \(m\), so similar relations hold between higher congruences and the corresponding higher forms. Consider, for example, the congruence \(\frac{\xi^{\lambda}-1}{\xi-1}\equiv 0 \Mod{m}\), for which \Name{Euler} already determined all the moduli \(m\) for which it is possible. These numbers \(m\) are not always of the form \(\varphi(\alpha)\varphi(\alpha^{2})\ldots\varphi(\alpha^{\lambda-1})\), where \(\varphi(\alpha)=x_{0}+\alpha x_{1}+\alpha^{2}x_{2}+\ldots+\alpha^{\lambda-2}x_{\lambda-2}\) and \(x_{0}\), \(x_{1}\ldots x_{\lambda-2}\) denote indeterminate integers; but there are always finitely many forms that can be decomposed into linear factors like the preceding one, and that together with it express all the numbers \(m\) for which Euler's congruence is solvable. Once it was known that all units could be represented by \(\frac{\lambda-3}{2}\) fundamental units, which is the analogue here of the general solution of Fermat's equation \(x^{2}-Dy^{2}=1\), it was natural to try to carry the analogy between quadratic forms and these higher forms further, and in particular to determine the number of the latter by means like those that had already settled the same question in the theory of quadratic forms. This investigation, to which Mr. \Name{Kummer} refers at the beginning of his communication, was indeed successfully brought to a close about three years ago, with the help of a new principle that had not been needed in determining \NFolio{K24b}{141}the number of forms of degree \(2\). It led to a result that seems remarkable in form and is as simple as one could possibly have expected in a question that covers forms of every degree. The expression I found for the number of forms of degree \(\lambda-1\) contains, as the analogy with quadratic forms led one to expect, the \(\frac{\lambda-3}{2}\) fundamental units mentioned above; once these are known, the expression lets us test assumption (\emph{A.}) by a fairly simple numerical calculation. But whether it will be possible to deduce anything general about the connection between the two assumptions from the way the fundamental units enter the expression for the number of forms, and to test the conjecture Mr. \Name{Kummer} made at the end of his letter, that the first assumption always implies the second, I do not venture to decide for now. Such a decision can only come from a careful examination of the expression for the number of forms from the point of view just discussed.

\NFolio{K24c}{305}\Center{October 14. Plenary Session of the Academy.}
Mr. \Name{Lejeune Dirichlet} then presented the following communication received from Mr. \Name{Kummer}, a corresponding member of the Academy.

My proof of \Name{Fermat's} theorem, which Mr. \Name{Lejeune Dirichlet} communicated to the Royal Academy of Sciences, rests on two assumptions that I could not then decide, in general, which primes satisfy and which do not. What I was still missing for this, in particular, was the expression for the number of non-equivalent classes of all ideal complex numbers, or of their corresponding forms, on which Mr. \Name{Dirichlet} has long promised a paper. After waiting all this time for it to appear, I undertook to derive the required expression myself with the help of a few hints I had received in conversation from \Name{Dirichlet}, and I have succeeded not only in finding it \NFolio{K24c}{306}but also in using it to settle completely the two assumptions of my proof of Fermat's theorem. I give the expression for the number of non-equivalent classes of ideal complex numbers here only as a starting point, and for its proof I refer to the forthcoming paper by \Name{Dirichlet}, to whom this investigation indisputably belongs; but as for the consequences to be drawn from it to complete my proof of Fermat's theorem, I will take the liberty of briefly communicating the necessary derivations to the Academy of Sciences.

Let \(\lambda\) be an odd prime, \(\alpha\) an imaginary root of the equation \(\alpha^{\lambda}=1\), \(\beta\) a primitive root of the equation \(\beta^{\lambda-1}=1\), and \(g\) a primitive root of the congruence \(g^{\lambda-1}\equiv 1, \mo{\lambda}\). Let the least positive residues of \(g\), \(g^{2}\), \(g^{3}\), etc., for the modulus \(\lambda\) be denoted by \(g_{1}\), \(g_{2}\), \(g_{3}\), etc., and for brevity let \(\frac{\lambda-1}{2}=\mu\). Further, let
\[\varepsilon_{1}(\alpha), \varepsilon_{2}(\alpha)\ldots\varepsilon_{\mu-1}(\alpha)\]
be a system of fundamental units for the complex numbers formed from \(\lambda\)th roots of unity, and let \(\Delta\) be the determinant of the quantities:
\[\begin{array}{llll} l\varepsilon_{1}(\alpha), & l\varepsilon_{2}(\alpha), & \ldots & l\varepsilon_{\mu-1}(\alpha) \\ l\varepsilon_{1}(\alpha^{g}), & l\varepsilon_{2}(\alpha^{g}), & \ldots & l\varepsilon_{\mu-1}(\alpha^{g}) \\ \vdots & & & \vdots \\ l\varepsilon_{1}(\alpha^{g^{\mu-2}}), & l\varepsilon_{2}(\alpha^{g^{\mu-2}}), & \ldots & l\varepsilon_{\mu-1}(\alpha^{g^{\mu-2}}). \end{array}\]
Further, let
\[e(\alpha)=\sqrt{\frac{(1-\alpha^{g})(1-\alpha^{-g})}{(1-\alpha)(1-\alpha^{-1})}},\]
which is an integral complex unit, and let \(D\) be the determinant of the quantities:
\[\begin{array}{llll} le(\alpha), & le(\alpha^{g}) & \ldots & le(\alpha^{g^{\mu-2}}) \\ le(\alpha^{g}), & le(\alpha^{g^{2}}) & \ldots & le(\alpha^{g^{\mu-1}}) \\ \vdots & & & \vdots \\ le(\alpha^{g^{\mu-2}}), & le(\alpha^{g^{\mu-1}}) & \ldots & le(\alpha^{g^{2\mu-4}}). \end{array}\]
\NFolio{K24c}{307}Further, let
\[\varphi(\beta)=1+g_{1}\beta+g_{2}\beta^{2}+g_{3}\beta^{3}+\ldots+g_{\lambda-2}\beta^{\lambda-2}\]
and
\[P=\varphi(\beta)\cdot \varphi(\beta^{3})\varphi(\beta^{5})\ldots\varphi(\beta^{\lambda-2}).\]
Finally, let \(H\) denote the number of non-equivalent classes of all ideal complex numbers. Then
\[H=\frac{P}{(2\lambda)^{\mu-1}}\cdot \frac{D}{\Delta},\]
and each of \(\frac{P}{(2\lambda)^{\mu-1}}\) and \(\frac{D}{\Delta}\) is itself an integer.\Fn{I have found in full not only this class number but also the corresponding class numbers for all complex numbers formed not from the simple roots of the equation \(\alpha^{\lambda}=1\) but from their periods. From this I have proved that the factor \(\frac{D}{\Delta}\) by itself expresses exactly the number of non-equivalent classes of all complex numbers formed from the periods of two terms \(\alpha+\alpha^{-1}\), \(\alpha^{2}+\alpha^{-2}\), etc., and so is always an integer as well.}

Now the first of the two assumptions on which I based my proof of Fermat's theorem was \Sp{that the number of non-equivalent classes of all ideal complex numbers}, that is, \(H\), \Sp{must not be divisible by \(\lambda\)}. So I will examine the two factors of \(H\) separately, beginning with the first, \(\frac{P}{(2\lambda)^{\mu-1}}\). From
\[\varphi(\beta)=1+g_{1}\beta+g_{2}\beta^{2}+\ldots+g_{\lambda-2}\beta^{\lambda-2}\]
it follows that
\[\begin{aligned} (g\beta-1)\varphi(\beta)= & gg_{\lambda-2}-1+(gg_{\lambda-1}-g_{1})\beta+(gg_{1}-g_{2})\beta^{2} \\ & +\ldots+(gg_{\lambda-3}-g_{\lambda-2})\beta^{\lambda-2} \end{aligned},\]
and, as is clear, the coefficients of all the individual terms are divisible by \(\lambda\). So if we set
\[gg_{k-1}-g_{k}=\lambda b_{k}\]
\NFolio{K24c}{308}and
\[b_{0}+b_{1}\beta+b_{2}\beta^{2}+\ldots+b_{\lambda-2}\beta^{\lambda-2}=\psi(\beta),\]
we have
\[(g\beta-1)\varphi(\beta)=\lambda\psi(\beta),\]
and hence also
\[(g^{\mu}+1)P=\lambda^{\mu}\psi(\beta)\psi(\beta^{3})\psi(\beta^{5})\ldots\psi(\beta^{\lambda-2}).\]
Since \(\mu=\frac{\lambda-1}{2}\), the number \(g^{\mu}+1\) is, as is well known, divisible by \(\lambda\), so we can set \(g^{\mu}+1=\lambda G\) and then have
\[\frac{GP}{\lambda^{\mu-1}}=\psi(\beta)\psi(\beta^{3})\psi(\beta^{5})\ldots\psi(\beta^{\lambda-2}).\]
We can also always choose the primitive root \(g\) so that \(g^{\mu}+1\) is not divisible by \(\lambda^{2}\), and hence \(G\) is not further divisible by \(\lambda\). Thus \(\frac{P}{(2\lambda)^{\mu-1}}\) can be divisible by \(\lambda\) only if \(\psi(\beta)\psi(\beta^{3})\ldots\psi(\beta^{\lambda-2})\) is divisible by \(\lambda\), and conversely. But now if we put the primitive root \(g\) of the congruence \(g^{\lambda-1}\equiv 1, \mo{\lambda}\) in place of the primitive root \(\beta\) of the equation \(\beta^{\lambda-1}=1\), we evidently have
\[\psi(\beta)\psi(\beta^{3})\ldots\psi(\beta^{\lambda-2})\equiv\psi(g)\psi(g^{3})\ldots\psi(g^{\lambda-2}) \mo{\lambda}.\]
Thus the condition that \(\frac{P}{(2\lambda)^{\mu-1}}\) be divisible by \(\lambda\) is identical to the condition that one of the factors in the product \(\psi(g)\cdot \psi(g^{3})\ldots\psi(g^{\lambda-2})\) be divisible by \(\lambda\), that is,
\[b_{0}+b_{1}g^{2n-1}+b_{2}g^{2(2n-1)}+\ldots+b_{\lambda-2}g^{(\lambda-2)(2n-1)}\equiv 0, \mo{\lambda}.\]
for one of the values \(n=1,\penalty300  2,\penalty300  3,\penalty300  \ldots\mu\). If we divide this congruence by \(g^{2n-1}\) and turn some of the exponents of \(g\) into indices, it can also be written as follows:
\[b_{0}g_{\lambda-2}^{2n-1}+b_{1}+b_{2}g_{1}^{2n-1}+b_{3}g_{2}^{2n-1}+\ldots+b_{\lambda-2}g_{\lambda-3}^{2n-1}\equiv 0, \mo{\lambda}.\]
Now it follows immediately from the definition of the coefficients \(\lambda b_{k}=gg_{k-1}-g_{k}\) that, first, \(b_{k}=0\) for all values of \(g_{k-1}\) between \(0\) and \(\frac{\lambda}{g}\), and further that \(b_{k}=1\) for all \NFolio{K24c}{309}values of \(g_{k-1}\) between \(\frac{\lambda}{g}\) and \(\frac{2\lambda}{g}\), or in general that \(b_{k}=s\) for all values of \(g_{k-1}\) between \(\frac{s\lambda}{g}\) and \(\frac{(s+1)\lambda}{g}\). If \(t_{s}\) denotes the greatest integer contained in \(\frac{s\lambda}{g}\), then by collecting the terms for which the coefficients \(b_{k}\) have the same value, we can write the preceding congruence as follows:
\[\begin{aligned} & +1((t_{1}+1)^{2n-1}+(t_{1}+2)^{2n-1}+\ldots+t_{2}^{2n-1}) \\ & +2((t_{2}+1)^{2n-1}+(t_{2}+2)^{2n-1}+\ldots+t_{3}^{2n-1}) \\ & \vdots \\ & +(g-1)((t_{g-1}+1)^{2n-1}+(t_{g-1}+2)^{2n-1}+\ldots \\ & +(\lambda-1)^{2n-1})\equiv 0, \mo{\lambda}. \end{aligned}\]

I now make use of the following familiar polynomial:
\[X(x)=\frac{x^{2n}}{\Pi_{2n}}-\frac{x^{2n-1}}{2\Pi_{2n-1}\Pi_{1}}+\frac{B_{1}x^{2n-2}}{\Pi_{2n-2}\Pi_{2}}-\ldots+\frac{(-1)^{n}B_{n-1}x^{2}}{\Pi_{2}\Pi_{2n-2}},\]
in which \(B_{1}\), \(B_{2}\ldots B_{n-1}\) are the Bernoulli numbers and \(\Pi r=1\cdot 2\cdot 3\ldots r\). When \(x\) is an integer, this polynomial \(X(x)\) gives the sum of the series \(1^{2n-1}+2^{2n-1}+3^{2n-1}+\ldots+(x-1)^{2n-1}\) divided by \(\Pi_{2n-1}\), so it allows us to write the preceding congruence as follows:
\[X(t_{1}+1)+X(t_{2}+1)+\ldots+X(t_{g-1}+1)\equiv 0, \mo{\lambda}.\]
Since \(t_{s}\) is the greatest integer contained in \(\frac{s\lambda}{g}\), we can set
\[t_{s}=\frac{s\lambda-r_{s}}{g},\]
where \(r_{s}\) is positive and less than \(g\). This gives
\[\begin{gathered} X\left(\frac{\lambda-r_{1}+g}{g}\right)+X\left(\frac{2\lambda-r_{2}+g}{g}\right) \\ +\ldots+X\left(\frac{(g-1)\lambda-r_{g-1}+g}{g}\right)\equiv 0. \end{gathered}\]
\NFolio{K24c}{310}If we now drop the multiples of \(\lambda\), and note that \(r_{1}\), \(r_{2}\), \(\ldots\) \(r_{g-1}\) coincide, though in a different order, with the numbers \(1\), \(2\), \(3\), \(\ldots\) \(g-1\), we have
\[X\left(\frac{1}{g}\right)+X\left(\frac{2}{g}\right)+\ldots+X\left(\frac{g-1}{g}\right)\equiv 0, \mo{\lambda}.\]
This congruence does contain fractions, but since the modulus \(\lambda\) occurs in none of the denominators, the fractions can be cleared at once to give integers and so cause no trouble. Among the other remarkable properties of the function \(X(x)\) is that it can be expanded into the following infinite series:
\[\begin{gathered} X(x)=\frac{(-1)^{n}B_{n}}{\Pi_{2n}}-\frac{(-1)^{n}\cdot 2}{(2\pi)^{2n}}\left(\frac{\cos 2x\pi}{1^{2n}}+\frac{\cos 4x\pi}{2^{2n}}\right. \\ \left.+\frac{\cos 6x\pi}{3^{2n}}+\ldots\right) \end{gathered},\]
valid from \(x=0\) to \(x=1\). If we put \(x=0\), \(\frac{1}{g}\), \(\frac{2}{g}\), \(\ldots\) \(\frac{g-1}{g}\) into this expression in succession and add, noting that \(X(0)=0\), we have in general
\[1+\cos\frac{2k\pi}{g}+\cos\frac{4k\pi}{g}+\ldots+\cos\frac{2(g-1)k\pi}{g}=0.\]
Only when \(k\) is a multiple of \(g\) is this sum not zero but equal to \(g\), so we have
\[\begin{gathered} X\left(\frac{1}{g}\right)+X\left(\frac{2}{g}\right)+\ldots+X\left(\frac{g-1}{g}\right)=\frac{(-1)^{n}gB_{n}}{\Pi_{2n}} \\ -\frac{(-1)^{n}2g}{(2\pi)^{2n}}\left(\frac{1}{g^{2n}}+\frac{1}{(2g)^{2n}}+\frac{1}{(3g)^{2n}}+\ldots\text{to infinity}\right) \end{gathered}.\]
But as is well known,
\[1+\frac{1}{2^{2n}}+\frac{1}{3^{2n}}+\ldots\text{to infinity}=\frac{(2\pi)^{2n}B_{n}}{2\Pi_{2n}},\]
so \NFolio{K24c}{311}we get
\[\begin{gathered} X\left(\frac{1}{g}\right)+X\left(\frac{2}{g}\right)+\ldots+X\left(\frac{g-1}{g}\right)=\frac{(-1)^{n}gB_{n}}{\Pi_{2n}} \\ -\frac{(-1)^{n}gB_{n}}{g^{2n}\Pi_{2n}} \end{gathered},\]
and hence
\[X\left(\frac{1}{g}\right)+X\left(\frac{2}{g}\right)+\ldots+X\left(\frac{g-1}{g}\right)=\frac{(-1)^{n}(g^{2n}-1)B_{n}}{g^{2n-1}\Pi_{2n}}.\]
The congruence on whose being satisfied or not it depends whether the first factor of the class number, namely \(\frac{P}{(2\lambda)^{\mu-1}}\), is divisible by \(\lambda\) or not, has thus taken the following form:
\[\frac{(g^{2n}-1)B_{n}}{g^{2n-1}\Pi_{2n}}\equiv 0, \mo{\lambda}.\]
The denominator can be dropped at once, since it is not divisible by \(\lambda\). Nor is \(g^{2n}-1\) divisible by \(\lambda\) for the values \(n=1,\penalty300  2,\penalty300  3,\penalty300  \ldots\mu-1\), so for these the congruence condition simply becomes
\[B_{n}\equiv 0, \mo{\lambda}.\]
As for the case \(n=\mu\), in this case \(g^{2n}-1\) contains the factor \(\lambda\), and only once, since \(g^{\mu}+1\) contains it only once; but then \(B_{\mu}\) also has the factor \(2\mu+1=\lambda\) in its denominator, as follows from the familiar rules for forming the Bernoulli numbers. After canceling this factor from numerator and denominator, we see that for the case \(n=\mu\) the preceding congruence condition is never satisfied. So we have the following theorem as a result:

The first factor \(\frac{P}{(2\lambda)^{\mu-1}}\) of the class number \(H\) is divisible by \(\lambda\) if \(\lambda\) is a prime that occurs as a factor of the numerator of one of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers; for all other primes \(\lambda\), this factor is not divisible by \(\lambda\).

It remains to investigate the second factor of the class number, namely \(\frac{D}{\Delta}\), to see under what conditions \NFolio{K24c}{312}it is divisible by \(\lambda\) and under what conditions it is not. Fortunately, this does not require knowing the fundamental units in \(\Delta\), which in each particular case can be found only with the greatest effort; all we need is their definition. If we have a system of \(\mu-1\) \Sp{independent} units, which in general, however, are not the fundamental units themselves, we get all units from them by raising them to powers whose exponents may also be rational fractions and multiplying them together. Now such a system of independent units is the one above:
\[e(\alpha), e(\alpha^{g})\ldots e(\alpha^{g^{\mu-2}}).\]
If we now set
\[\begin{aligned} \varepsilon_{1}(\alpha) &= e(\alpha)^{r_{1}^{1}}\cdot e(\alpha^{g})^{r_{2}^{1}}\ldots e(\alpha^{g^{\mu-2}})^{r_{\mu-1}^{1}} \\ \varepsilon_{2}(\alpha) &= e(\alpha)^{r_{1}^{2}}\cdot e(\alpha^{g})^{r_{2}^{2}}\ldots e(\alpha^{g^{\mu-2}})^{r_{\mu-1}^{2}} \\ \vdots & \\ \varepsilon_{\mu-1}(\alpha) &= e(\alpha)^{r_{1}^{\mu-1}}\cdot e(\alpha^{g})^{r_{2}^{\mu-1}}\ldots e(\alpha^{g^{\mu-2}})^{r_{\mu-1}^{\mu-1}}, \end{aligned}\]
where the fractional exponents \(r_{h}^{k}\), each with two indices, are to be chosen so that \(\varepsilon_{1}(\alpha)\), \(\varepsilon_{2}(\alpha)\ldots\varepsilon_{\mu-1}(\alpha)\) really are \Sp{integral} complex units, then these units are fundamental units if the determinant of the fractional exponents, namely \(\sum\pm r_{1}^{1}r_{2}^{2}\ldots r_{\mu-1}^{\mu-1}\), has the smallest possible value without being zero. Suppose now that the exponents \(r_{h}^{k}\) actually are chosen to meet this condition, so that \(\varepsilon_{1}(\alpha)\), \(\varepsilon_{2}(\alpha)\ldots\varepsilon_{\mu-1}(\alpha)\) really are fundamental units. Then on taking logarithms we have
\[l\varepsilon_{k}(\alpha)=r_{1}^{k}le(\alpha)+r_{2}^{k}le(\alpha^{g})+\ldots+r_{\mu-1}^{k}le(\alpha^{g^{\mu-2}}),\]
and by a familiar theorem on determinants we now have
\[\Delta=D\cdot \sum\pm r_{1}^{1}r_{2}^{2}\ldots r_{\mu-1}^{\mu-1},\]
\NFolio{K24c}{313}so that
\[\frac{D}{\Delta}=\frac{1}{\sum\pm r_{1}^{1}r_{2}^{2}\ldots r_{\mu-1}^{\mu-1}}.\]
If we now put the rational fractions \(r_{1}^{k}\), \(r_{2}^{k}\), \(\ldots\) \(r_{\mu-1}^{k}\) that occur as exponents in a fundamental unit \(\varepsilon_{k}(\alpha)\) over a common denominator, and take the least possible one, say \(n_{k}\), we can in general write
\[r_{h}^{k}=\frac{m_{h}^{k}}{n_{k}},\]
where \(m_{h}^{k}\) and \(n_{k}\) are integers such that \(n_{k}\) has no factor in common with all the numbers \(m_{1}^{k}\), \(m_{2}^{k}\ldots m_{\mu-1}^{k}\). This gives
\[\frac{D}{\Delta}=\frac{n_{1}n_{2}\ldots n_{\mu-1}}{\sum\pm m_{1}^{1}m_{2}^{2}\ldots m_{\mu-1}^{\mu-1}}.\]
Thus \(\frac{D}{\Delta}\) can contain the factor \(\lambda\) only if one of the numbers \(n_{1}\), \(n_{2}\ldots n_{\mu-1}\) is divisible by \(\lambda\), and hence only if an equation of the following form holds:
\[\varepsilon(\alpha)^{n}=e(\alpha)^{m_{1}}\cdot e(\alpha^{g})^{m_{2}}\ldots e(\alpha^{g^{\mu-2}})^{m_{\mu-1}},\]
in which \(n\) is divisible by \(\lambda\) but \(m_{1}\), \(m_{2}\), \(\ldots\) \(m_{\mu-1}\) are not all divisible by \(\lambda\). But every \(\lambda\)th power of a complex integer is always congruent to a real integer for the modulus \(\lambda\), so we also have \(\varepsilon^{n}(\alpha)\equiv c, \mo{\lambda}\), where \(c\) denotes a real integer. We must therefore have
\[e(\alpha)^{m_{1}}\cdot e(\alpha^{g})^{m_{2}}\ldots e(\alpha^{g^{\mu-2}})^{m_{\mu-1}}\equiv c, \mo{\lambda}\]
if \(\frac{D}{\Delta}\) is to contain the factor \(\lambda\), where \(m_{1}\), \(m_{2}\ldots m_{\mu-1}\) are not all divisible by \(\lambda\). To find the condition under which such a congruence can hold, I turn it into the equation \NFolio{K24c}{314}\[e(\alpha)^{m_{1}}\cdot e(\alpha^{g})^{m_{2}}\ldots e(\alpha^{g^{\mu-2}})^{m_{\mu-1}}=c+\lambda\varphi(\alpha),\]
which by familiar principles implies the equation
\[\begin{gathered} e(x)^{m_{1}}\cdot e(x^{g})^{m_{2}}\ldots e(x^{g^{\mu-2}})^{m_{\mu-1}}=c+\lambda\varphi(x) \\ +(1+x+x^{2}+\ldots+x^{\lambda-1})\psi(x), \end{gathered}\]
valid for every value of the variable \(x\). I take the derivatives of the logarithms on both sides, denoting \(\frac{de(x)}{dx}\) by \(e'(x)\), multiply by \(x\), and then give \(x\) back its particular value \(x=\alpha\). This gives
\[\begin{gathered} m_{1}\frac{\alpha e'(\alpha)}{e(\alpha)}+m_{2}g\frac{\alpha^{g}e'(\alpha^{g})}{e(\alpha^{g})}+\ldots+m_{\mu-1}g^{\mu-2}\frac{\alpha^{g^{\mu-2}}e'(\alpha^{g^{\mu-2}})}{e(\alpha^{g^{\mu-2}})} \\ =\frac{\lambda\alpha\varphi'(\alpha)+(\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1})\psi(\alpha)}{c+\lambda\varphi(\alpha)}. \end{gathered}\]
This equation has only complex units in the denominators, so it contains essentially only complex integers. I turn it back into a congruence for the modulus \(\lambda\) by dropping the multiples of \(\lambda\). In doing so, I put the complex number \(\psi(\alpha)\) in the form \(a+(1-\alpha)f(\alpha)\), where \(a\) is a real integer, and note that \((1-\alpha)(\alpha+2\alpha^{2}+\ldots+(\lambda-1)\alpha^{\lambda-1})=-\lambda\). Finally, I choose the integer \(M\) so that \(2cM\equiv a, \mo{\lambda}\) and for brevity set \(\frac{2\alpha e'(\alpha)}{e(\alpha)}=F(\alpha)\). Then we have
\[\begin{gathered} m_{1}F(\alpha)+m_{2}gF(\alpha^{g})+\ldots+m_{\mu-1}g^{\mu-2}F(\alpha^{g^{\mu-2}}) \\ \equiv M(\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1}). \end{gathered}\]
I now expand the complex integer
\[F(\alpha)=\frac{2\alpha e'(\alpha)}{e(\alpha)}=\frac{1+\alpha}{1-\alpha}-\frac{g(1+\alpha^{g})}{1-\alpha^{g}}.\]
\NFolio{K24c}{315}From
\[(1-\alpha)(\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1})=-\lambda\]
it follows that
\[\frac{1}{1-\alpha}=\frac{-(\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1})}{\lambda},\]
and multiplying by \(1+\alpha\) gives
\[\frac{1+\alpha}{1-\alpha}=\frac{-(\lambda+2\alpha+4\alpha^{2}+6\alpha^{3}+\ldots+2(\lambda-1)\alpha^{\lambda-1})}{\lambda},\]
which can also be rearranged as follows:
\[\frac{1+\alpha}{1-\alpha}=\frac{-(\lambda+2\alpha+2g_{1}\alpha^{g}+2g_{2}\alpha^{g^{2}}+\ldots+2g_{\lambda-2}\alpha^{g^{\lambda-2}})}{\lambda}.\]
If we now change \(\alpha\) to \(\alpha^{g}\) and multiply by \(g\), we also have
\[\frac{g(1+\alpha^{g})}{1-\alpha^{g}}=\frac{-(g\lambda+2gg_{\lambda-2}\alpha+2g\alpha^{g}+\ldots+2gg_{\lambda-3}\alpha^{g^{\lambda-2}})}{\lambda},\]
and subtracting this equation from the preceding one gives
\[\begin{gathered} F(\alpha)=g-1+\frac{2(gg_{\lambda-2}-1)}{\lambda}\alpha+\frac{2(g-g_{1})}{\lambda}\alpha^{g} \\ +\ldots+\frac{2(gg_{\lambda-3}-g_{\lambda-2})}{\lambda}\alpha^{g^{\lambda-2}} \end{gathered}.\]
But these same coefficients have already occurred in the first part of our investigation. If we use the same symbols for them, then, we have
\[F(\alpha)=g-1+2b_{0}\alpha+2b_{1}\alpha^{g}+2b_{2}\alpha^{g^{2}}+\ldots+2b_{\lambda-2}\alpha^{g^{\lambda-2}},\]
where \(b_{0}\), \(b_{1}\), \(b_{2}\), \(\ldots\) \(b_{\lambda-2}\) are the same coefficients that occurred above in the first part of the investigation and are determined by the equation \(\lambda b_{k}=gg_{k-1}-g_{k}\). If we also set \(2b_{k}+1-g=c_{k}\) and note that
\[c_{k+\mu}=-c_{k},\]
\NFolio{K24c}{316}the expansion of \(F(\alpha)\) takes the following form:
\[F(\alpha)=c(\alpha-\alpha^{-1})+c_{1}(\alpha^{g}-\alpha^{-g})+\ldots+c_{\mu-1}(\alpha^{g^{\mu-1}}-\alpha^{-g^{\mu-1}}).\]
Substituting this expansion in the congruence we found and comparing the coefficients of the individual terms gives the following \(\mu\) congruences:
\[\begin{aligned} m_{1}c-m_{2}gc_{\mu-1}-m_{3}g^{2}c_{\mu-2}-\ldots-m_{\mu-1}g^{\mu-2}c_{2} &\equiv M. \\ m_{1}c_{1}+m_{2}gc-m_{3}g^{2}c_{\mu-1}-\ldots-m_{\mu-1}g^{\mu-2}c_{3} &\equiv gM \\ \vdots \quad \vdots & \\ m_{1}c_{\mu-1}+m_{2}gc_{\mu-2}+m_{3}g^{2}c_{\mu-3}+\ldots+m_{\mu-1}g^{\mu-2}c_{1} &\equiv g^{\mu-1}M. \end{aligned}\]
To eliminate \(M\), I multiply these congruences in order by \(1\), \(g^{2n-1}\), \(g^{2(2n-1)}\), \(\ldots\) \(g^{(\mu-1)(2n-1)}\) and add them. Then \(1+g^{2n}+g^{4n}+\ldots+g^{2(\mu-1)n}\equiv 0 \mo{\lambda}\) for each of the values \(n=1,\penalty300  2,\penalty300  3,\penalty300  \ldots\mu-1\), so the right side of the congruence vanishes, while the left side splits of its own accord into the product of two factors, and we get
\[\begin{gathered} (m_{1}+m_{2}g^{2n}+m_{3}g^{4n}+\ldots+m_{\mu-1}g^{2(\mu-2)n})(c+c_{1}g^{2n-1} \\ +c_{2}g^{2(2n-1)}+\ldots+c_{\mu-1}g^{(\mu-1)(2n-1)})\equiv 0 \end{gathered}\]
as the condition that must be satisfied for all values \(n=1, 2, \ldots\mu-1\) if \(\frac{D}{\Delta}\) is to be able to contain the factor \(\lambda\). Now if the factor \(c+c_{1}g^{2n-1}+\ldots+c_{\mu-1}g^{(\mu-1)(2n-1)}\) is not divisible by \(\lambda\) for any of these values of \(n\), then the other factor must be congruent to zero for all these values, so the following system of congruences must hold:
\[\begin{aligned} m_{1}+m_{2}g^{2}+m_{3}g^{4}+\ldots+m_{\mu-1}g^{2(\mu-2)} &\equiv 0 \\ m_{1}+m_{2}g^{4}+m_{3}g^{8}+\ldots+m_{\mu-1}g^{4(\mu-2)} &\equiv 0 \\ \vdots \quad \vdots & \\ m_{1}+m_{2}g^{2(\mu-1)}+m_{3}g^{4(\mu-1)}+\ldots+m_{\mu-1}g^{2(\mu-2)(\mu-1)} &\equiv 0. \end{aligned}\]
The determinant of this system of linear congruences is \Sp{not} congruent to zero, for, as is well known, it is equal to \((1-g^{2})(1-g^{4})\ldots(1-g^{2(\mu-2)})\). Hence all the quantities \(m_{1}\), \(m_{2}\), \(\ldots\) \(m_{\mu-1}\) must individually be congruent to zero, contrary to the assumption. So the other factor of the congruence must be congruent to zero for one of the values \(n=1,\penalty300  2,\penalty300  3,\penalty300  \ldots\mu-1\) if \(\frac{D}{\Delta}\) is to be divisible by \(\lambda\), that is, \NFolio{K24c}{317}\[c+c_{1}g^{2n-1}+c_{2}g^{2(2n-1)}+\ldots+c_{\mu-1}g^{(\mu-1)(2n-1)}\equiv 0 \mo{\lambda}.\]
By the equation \(c_{k+\mu}=-c_{k}\) and the congruence \(g^{\mu}\equiv -1, \mo{\lambda}\), we can also double the number of terms, so that
\[c+c_{1}g^{2n-1}+c_{2}g^{2(2n-1)}+\ldots+c_{\lambda-2}g^{(\lambda-2)(2n-1)}\equiv 0\]
can be taken as the congruence that must be satisfied if \(\frac{D}{\Delta}\) is to be divisible by \(\lambda\). If we add the congruence
\[(g-1)(1+g^{2n-1}+g^{2(2n-1)}+\ldots+g^{(\lambda-2)(2n-1)})\equiv 0\]
to this one and put back the symbol \(2b_{k}\) for \(c_{k}+g-1\), we finally have
\[b_{0}+b_{1}g^{2n-1}+b_{2}g^{2(2n-1)}+\ldots+b_{\lambda-2}g^{(\lambda-2)(2n-1)}\equiv 0,\]
and this is the congruence already fully investigated above; as we showed, it holds only if \(\lambda\) is a prime that occurs as a factor of the numerator of one of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers. \Sp{So the second factor \(\frac{D}{\Delta}\) of the number of forms \(H\) can be divisible by \(\lambda\) only if the first factor \(\frac{P}{(2\lambda)^{\mu-1}}\) is divisible by \(\lambda\) as well.} We sum up the result in the following theorem:

The total number of non-equivalent classes of ideal complex numbers formed from \(\lambda\)th roots of unity is divisible by \(\lambda\) if \(\lambda\) occurs as a factor in the numerator of one of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers; for all other primes \(\lambda\), this number of classes is not divisible by \(\lambda\).

This completely settles the first of the two assumptions on which my proof of Fermat's theorem rests, and I now turn to the second assumption, namely \Sp{that no unit is congruent to a real} \NFolio{K24c}{318}\Sp{integer for the modulus \(\lambda\) without being a \(\lambda\)th power of another unit.}

Let
\[E(\alpha)=\pm\alpha^{k}e(\alpha)^{\frac{m_{1}}{n}}\cdot e(\alpha^{g})^{\frac{m_{2}}{n}}\ldots e(\alpha^{g^{\mu-2}})^{\frac{m_{\mu-1}}{n}},\]
a form that includes all possible units. The condition \(E(\alpha)\equiv c, \mo{\lambda}\) first gives \(E(\alpha^{-1})\equiv c\), and hence \(E(\alpha^{-1})\equiv E(\alpha)\), from which \(\alpha^{-k}\equiv\alpha^{k}\) follows. Thus first we must have \(k=0\), and raising to the \(n\)th power gives
\[E(\alpha)^{n}=\pm e(\alpha)^{m_{1}}e(\alpha^{g})^{m_{2}}\ldots e(\alpha^{g^{\mu-2}})^{m_{\mu-1}},\]
and since \(E(\alpha)\equiv c\),
\[c^{n}\equiv\pm e(\alpha)^{m_{1}}\cdot e(\alpha^{g})^{m_{2}}\ldots e(\alpha^{g^{\mu-2}})^{m_{\mu-1}}, \mo{\lambda}.\]
Now if \(\lambda\) is a prime that does not occur as a factor in the numerators of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers, then, as we proved above, such a congruence cannot hold unless \(m_{1}\), \(m_{2}\ldots m_{\mu-1}\) are all divisible by \(\lambda\). In this case, therefore, \(E^{n}(\alpha)\) is equal to a \(\lambda\)th power of a unit, and \(n\) is not divisible by \(\lambda\), since the denominator \(n\) is to have no factor in common with all the numerators \(m_{1}\), \(m_{2}\), \(\ldots\) \(m_{\mu-1}\). But if \(E^{n}(\alpha)\) is equal to a \(\lambda\)th power and \(n\) is not divisible by \(\lambda\), it follows easily that \(E(\alpha)\) itself must be a \(\lambda\)th power. For if we choose the two numbers \(s\) and \(t\) so that \(ns-\lambda t=1\) and raise \(E^{n}(\alpha)\) to the \(s\)th power, then \(E^{ns}(\alpha)=E^{1+\lambda t}(\alpha)=E(\alpha)\cdot E^{\lambda t}(\alpha)\) is also equal to a \(\lambda\)th power of a unit, and hence \(E(\alpha)\) too is a \(\lambda\)th power of a unit. This proves the following theorem:

If \(\lambda\) is a prime that does not occur as a factor in the numerators of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers, then every \NFolio{K24c}{319}complex unit formed from \(\lambda\)th roots of unity that is congruent to a real integer for the modulus \(\lambda\) is a \(\lambda\)th power of another complex unit.

So my earlier conjecture really is fully justified: the second assumption for my proof of Fermat's theorem, the one about units, is always satisfied along with the first one about the class number. My conjecture about the prime 37 is also confirmed: the two assumptions do indeed fail to hold for it, because it occurs as a factor in the numerator of the \(16\)th Bernoulli number. In fact, 37 is also the smallest of all primes for which these assumptions do not hold. They hold for \(\lambda=3,\penalty300  5,\penalty300  7,\penalty300  11,\penalty300  13,\penalty300  17,\penalty300  19,\penalty300  23,\penalty300  29,\penalty300  31,\penalty300  41,\penalty300  43\), etc., and from the known values of the Bernoulli numbers, which have been calculated up to the \(31\)st, we can easily check all primes up to \(\lambda=61\) to see whether or not they satisfy the assumptions. Fermat's theorem, as far as it has been rigorously proved so far, now reads:

The equation \(x^{\lambda}-y^{\lambda}=z^{\lambda}\), in which \(\lambda\) is an odd prime that occurs as a factor of the numerator of none of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers, has no solution in integers.

As for my proof of this theorem as it appears in the April issue of the Monatsberichte, I note here that I have simplified it a little further, and that it can easily be extended to the more general case in which \(x\), \(y\), \(z\) can be not only real numbers but also complex numbers formed from \(\lambda\)th roots of unity.

Breslau, September 16, 1847

\selectlanguage{english}\frenchspacing
\UnitStart{10}{PAPER 10}{10. Letter to Mr. Liouville (1847)}
\Source{\emph{Journal de mathématiques pures et appliquées} 12 (1847), p.~136}
\PaperTitle{Extract from a Letter from Mr. Kummer to M. Liouville.}
\NFolio{K28}{136}\Right{``Breslau, April 28, 1847.}
``\(\ldots\) At the urging of my friend Mr. Lejeune Dirichlet, I take the liberty of sending you a few copies of a program I wrote three years ago for the centennial jubilee of the University of Königsberg, and of another program by one of my friends and pupils, Mr. Kronecker, a distinguished young mathematician. In these memoirs, which I ask you to accept as a sign of my deep esteem, you will find a treatment of several points in the theory of complex numbers composed of roots of unity, that is, of roots of the equation \(r^{n}=1\). These points have recently been the subject of some discussion in your illustrious Academy in connection with the attempt at a proof of Fermat's theorem proposed by M. Lamé. As for the elementary proposition about these complex numbers, \emph{that a composite complex number can be decomposed into prime factors in only one way}, whose absence you quite rightly regret in this proof, which is defective in a few other respects as well, I can assure you \emph{that it does not hold in general} as long as we are dealing with complex numbers of the form \(\alpha_0+\alpha_1 r+\alpha_2 r^{2}+\ldots+\alpha_{n-1}r^{n-1}\), but that it can be saved by introducing a new kind of complex number that I have called an \emph{ideal complex number}. The results of my investigations on this subject were communicated to the Berlin Academy and printed in the Comptes rendus (March 1846); a memoir on the same subject will soon appear in Crelle's Journal. The applications of this theory to the proof of Fermat's theorem have occupied me for a long time, and I have succeeded in making the impossibility of the equation \(x^{n}-y^{n}=z^{n}\) depend on two properties of the prime number \(n\), so that all that remains is to see whether they hold for every prime. Should these results seem to you to deserve any attention, you will find them set out in this month's Compte rendu of the Berlin Academy.''

\Name{Note by M. Liouville.} --- The memoir by Mr. Kummer that is mentioned first in this letter and bears the date 1844 is written in Latin, under the title \emph{De numeris complexis qui radicibus unitatis et numeris integris realibus constant}\Qm{6}\Qt{6}{``On Complex Numbers Composed of Roots of Unity and Real Integers''}. Mr. Kronecker's, which follows it and is entitled \emph{De unitatibus complexis}, deals specifically with the complex divisors of the number 1; it appeared in 1845, and the author announces that he will take up the question in more detail in Crelle's Journal. Mr. Kummer's memoir is of great interest and does not appear to have been known in France until now, so we will publish it in full in an upcoming issue, following a paper on the same subject by M. Lamé that was printed some time ago. One should also consult Crelle's Journal, the Comptes rendus of the Berlin Academy, and finally those of our Academy of Sciences, which contain extensive investigations by M. Cauchy. It is not for us here to examine where the authors we have cited agree or differ, or what claim each has to priority for this or that discovery. It is for time to determine the value of their work and put everything in its place.

\selectlanguage{english}\frenchspacing
\UnitStart{11}{PAPER 11}{11. The number of classes (1850)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 40 (1850), no.~6, pp.~93--116}
\PaperTitle{Determination of the Number of Non-Equivalent Classes for the Complex Numbers Formed from \(\lambda\)th Roots of Unity and for Their Ideal Factors}
\NFolio{K34}{93}\Center{(By Mr. \Name{E. E. Kummer}, Professor in Breslau.)}
The present investigation into the number of classes of the complex numbers formed from \(\lambda\)th roots of unity and of their ideal factors will follow closely on the work I have previously published on this kind of complex number, particularly paper No. 16 in vol. 35 of this journal. In that paper I first introduced and precisely defined ideal complex numbers, also defined the notion of equivalence for them, divided them into classes accordingly, and proved that for each prime \(\lambda\) there is only a definite finite number of non-equivalent classes. I did not, however, try to determine this class number exactly there, because I knew that \Name{Lejeune Dirichlet} had already done this some time before, not, to be sure, for ideal complex numbers, but for a particular kind of homogeneous form of degree \(\lambda-1\) in \(\lambda-1\) indeterminates, which agrees with them in substance (differing from them only in the way it is viewed). But when I turned to applying the theory of complex numbers to a general proof of \Name{Fermat}'s theorem that the equation \(x^{n}+y^{n}=z^{n}\) has no solution in integers when \(n>2\), I found it indispensable to determine this number of classes of non-equivalent ideal complex numbers. If I took as my starting point the principles that \Name{Dirichlet} had found for determining the classes of non-equivalent quadratic forms belonging to a given determinant, then, at the point to which I had already brought the theory of ideal complex numbers in paper No. 16 of vol. 35 of this journal, the work no longer presented any difficulties of principle, and I decided to do it myself. I published the result, so far as I needed it to get to the bottom of \Name{Fermat}'s theorem stated above, \NFolio{K34}{94}in the Monatsberichte of the Berlin Academy for September 1847; but only now, at the request of \Name{Dirichlet} himself, who has priority here, will I also set out in this paper the method that led me to that result. Then, in a second paper, as further preparation for my proof of that theorem of \Name{Fermat}'s, I will reproduce in a slightly altered form the separate investigation into the divisibility of this class number by \(\lambda\) and into certain complex units that I set out briefly in the Monatsberichte of the Berlin Academy for September 1847; and finally, in the same way, in a third paper, I will reproduce the proof of \Name{Fermat}'s theorem that rests on these results, the main lines of which I first communicated in a letter to \Name{Lejeune Dirichlet} printed in the April issue of the Monatsberichte of the Berlin Academy for 1847.

\ShortRule
Let \(q_d\) denote a prime belonging, for the modulus \(\lambda\), to the exponent \(d\), a divisor of \(\lambda-1\); it thus satisfies the condition that \(q_d^{d}\equiv 1 \mo{\lambda}\) but that no power of \(q_d\) lower than the \(d\)th is congruent to unity for the modulus \(\lambda\). Under this assumption the prime \(q_d\) always has exactly \(\frac{\lambda-1}{d}=\delta\) complex prime factors, which may be actual or ideal, as was shown in paper No. 16 in vol. 35 of this journal. Likewise, let \(q_{d'}'\) be a prime belonging to the exponent \(d'\) for the modulus \(\lambda\), which therefore contains \(\frac{\lambda-1}{d'}=\delta'\) (ideal) complex prime factors, etc. Further, let \(F(\alpha)\), where \(\alpha^{\lambda}=1\), stand for any ideal or actual complex number. Its norm \(NF(\alpha)\) always has the form \(\lambda^{n}\cdot q_{d}^{md}\cdot q_{d'}'^{m'd'}\cdot q_{d''}''^{m''d''}\ldots\), in which \(q\), \(q'\), \(q''\), \(\ldots\) and \(d\), \(d'\), \(d''\), \(\ldots\) have the meanings specified above, and \(n\), \(m\), \(m'\), \(m''\), \(\ldots\) are arbitrary non-negative integers.

Now let
\[R=\sum\frac{s-1}{(NF(\alpha))^{s}}, \tag*{1.}\]
where the summation sign \(\sum\) ranges over all \emph{distinct} ideal and actual complex numbers \(F(\alpha)\). We count as distinct those that contain different prime factors, but not those that, \NFolio{K34}{95}while containing the same ideal prime factors, are merely multiplied by different complex units. We take the indeterminate quantity \(s\) to be greater than one, and will later investigate the limit of the series \(R\) at \(s=1\). All the individual terms of the series \(R\) now have the form
\[\frac{s-1}{\left(\lambda^{n}\cdot q_{d}^{md}\cdot q_{d'}'^{m'd'}\cdot q_{d''}''^{m''d''}\ldots\right)^{s}}, \tag*{2.}\]
and the first question to settle is how many times a given term of this form occurs in the series \(R\), that is, how many distinct ideal or actual complex numbers \(F(\alpha)\) have norm equal to \(\lambda^{n}\cdot q_{d}^{md}\cdot q_{d'}'^{m'd'}\ldots\). This is done very simply as follows. First, since the norm contains the factor \(q_{d}^{md}\), the complex number \(F(\alpha)\) must contain exactly \(m\) of the \(\delta\) ideal factors of \(q_d\), and these may all be distinct, or some or all may be the same. But from \(\delta\) available elements one can choose \(m\), if repetitions are allowed, in
\[\frac{\delta(\delta+1)(\delta+2)\ldots(\delta+m-1)}{1\cdot 2\cdot 3\ldots m}\]
different ways. There are thus just as many different ways for the factor \(q_{d}^{md}\) of the norm to arise. In the same way we find that the factor \(q_{d'}'^{m'd'}\) of the norm can arise in
\[\frac{\delta'(\delta'+1)\ldots(\delta'+m'-1)}{1\cdot 2\ldots m'}\]
different ways, and so on. The special factor \(\lambda^{n}\) of the norm, however, can arise in only one way, namely, when \(F(\alpha)\) contains exactly \(n\) of the complex prime factors of \(\lambda\), which are all equal and are represented by \(1-\alpha\). It follows that if
\[NF(\alpha)=\lambda^{n}\cdot q_{d}^{md}\cdot q_{d'}'^{m'd'}\cdot q_{d''}''^{m''d''}\ldots, \tag*{3.}\]
there are exactly
\[\frac{\delta(\delta+1)\ldots(\delta+m-1)}{1\cdot 2\ldots m}\cdot \frac{\delta'(\delta'+1)\ldots(\delta'+m'-1)}{1\cdot 2\ldots m'}\cdot \frac{\delta''(\delta''+1)\ldots(\delta''+m''-1)}{1\cdot 2\ldots m''}\ldots\]
distinct complex numbers \(F(\alpha)\) with this particular norm. The series \(R\) can therefore now be written in the following form:
\[R=(s-1)\sum\frac{\frac{\delta(\delta+1)\ldots(\delta+m-1)}{1\cdot 2\ldots m}\cdot \frac{\delta'(\delta'+1)\ldots(\delta'+m'-1)}{1\cdot 2\ldots m'}\ldots}{\lambda^{ns}\cdot q_{d}^{mds}\cdot q_{d'}'^{m'd's}\ldots}, \tag*{4.}\]
where the summation sign ranges over all distinct primes \(q\), \(q'\), \(\ldots\), \NFolio{K34}{96}each of which also determines \(d\) and \(\delta\), \(d'\) and \(\delta'\), etc., and over all non-negative integer values of \(n\), \(m\), \(m'\), etc. One sees at a glance that this series is the product of the following binomial series:
\[\begin{aligned} &1+\frac{1}{\lambda^{s}}+\frac{1}{\lambda^{2s}}+\frac{1}{\lambda^{3s}}+\ldots\\ &1+\frac{\delta}{1}\cdot\frac{1}{q_{d}^{ds}}+\frac{\delta(\delta+1)}{1\cdot 2}\cdot\frac{1}{q_{d}^{2ds}}+\ldots\\ &1+\frac{\delta'}{1}\cdot\frac{1}{q_{d'}'^{d's}}+\frac{\delta'(\delta'+1)}{1\cdot 2}\cdot\frac{1}{q_{d'}'^{2d's}}+\ldots\\ &\text{u. s. w.} \end{aligned}.\]
Summing these individual binomial series gives \(R\) in the following product form:
\[\EqKey{en-eq-393-5}R=\frac{s-1}{1-\frac{1}{\lambda^{s}}}\cdot\prod\left(\frac{1}{1-\frac{1}{q_{d}^{ds}}}\right)^{\delta}\cdot\prod\left(\frac{1}{1-\frac{1}{q_{d'}'^{d's}}}\right)^{\delta'}\cdots, \tag*{5.}\]
where the first product sign ranges over all distinct primes \(q_d\) belonging to the exponent \(d\) for the modulus \(\lambda\), the second over all primes \(q_{d'}'\) belonging to the exponent \(d'\), etc., and where there are exactly as many separate products as \(\lambda-1\) has distinct divisors, namely \(d\), \(d'\), etc. Now let \(\beta\) be a primitive root of the equation \(\beta^{\lambda-1}=1\), and let \(r\) be any number whose greatest common divisor with \(\lambda-1\) is \(\delta\). Then
\[\left(1-\frac{1}{q_{d}^{ds}}\right)^{\delta}=\left(1-\frac{1}{q_{d}^{s}}\right)\left(1-\frac{\beta^{r}}{q_{d}^{s}}\right)\left(1-\frac{\beta^{2r}}{q_{d}^{s}}\right)\cdots\left(1-\frac{\beta^{(\lambda-2)r}}{q_{d}^{s}}\right),\]
so that
\[\EqKey{en-eq-393-6}\prod\left(\frac{1}{1-\frac{1}{q_{d}^{ds}}}\right)^{\delta}=\prod\prod\limits_{0}^{\lambda-2}{}_{k}\left(\frac{1}{1-\frac{\beta^{kr}}{q_{d}^{s}}}\right). \tag*{6.}\]

I now give \(r\) the value \(\operatorname{Ind.} q_d \Mod{\lambda}\), since \(\operatorname{Ind.} (q_d)\) and \(\lambda-1\) have greatest common factor \(\delta\), as required. Here is a short proof that this is indeed the case. Write \(q_d\equiv g^{h}, \mo{\lambda}\), where \(g\) denotes a primitive root of \(\lambda\). Then \(d\cdot h\) is divisible by \(\lambda-1\), but no multiple of \(h\) lower than the \(d\)th is divisible by \(\lambda-1\); and since \(\lambda-1=d\cdot \delta\), \(h=\operatorname{Ind.} q_d\) and \(\lambda-1\) have the common \NFolio{K34}{97}factor \(\delta\) but no greater one. If we substitute the expression found in equation \Go{en-eq-393-6}{(6.)}, in which \(r=\operatorname{Ind.} q_d, \mo{\lambda}\), and likewise the corresponding expressions for the other products into equation \Go{en-eq-393-5}{(5.)}, the latter, as is easy to see, takes the following simple form:
\[R=\frac{s-1}{1-\frac{1}{\lambda^{s}}}\prod\limits_{0}^{\lambda-2}{}_{k}\prod\frac{1}{1-\frac{\beta^{k\operatorname{Ind.} q}}{q^{s}}}, \tag*{7.}\]
where we no longer need to distinguish the primes \(q\) by the exponents to which they belong for the modulus \(\lambda\), and the second product sign \(\prod\) ranges over all primes \(q\) without distinction, with the sole exception of the prime \(\lambda\). For all the primes \(q_d\), \(q_{d'}'\), \(q_{d''}''\), etc., belonging to the individual exponents \(d\), \(d'\), \(d''\), etc., taken together, make up all the primes except \(\lambda\). If we now use the series expansion
\[\frac{1}{1-\frac{\beta^{k\operatorname{Ind.} q}}{q^{s}}}=1+\frac{\beta^{k\operatorname{Ind.} q}}{q^{s}}+\frac{\beta^{2k\operatorname{Ind.} q}}{q^{2s}}+\frac{\beta^{3k\operatorname{Ind.} q}}{q^{3s}}+\ldots\]
and imagine multiplying together all the infinitely many series of this form corresponding to the different values of \(q\), using the familiar formulas \(\operatorname{Ind.} q+\operatorname{Ind.} q'\equiv\operatorname{Ind.} qq', \mo{\lambda-1}\) and \(n\cdot \operatorname{Ind.} q\equiv\operatorname{Ind.} q^{n}, \mo{\lambda-1}\), it is very easy to see that
\[\prod\frac{1}{1-\frac{\beta^{k\operatorname{Ind.} q}}{q^{s}}}=\sum\frac{\beta^{k\operatorname{Ind.} n}}{n^{s}},\]
where the summation sign \(\sum\) ranges over all positive integer values of \(n\), except those divisible by \(\lambda\). Thus we have
\[\EqKey{en-eq-394-8}R=\frac{s-1}{1-\frac{1}{\lambda^{s}}}\sum\frac{1}{n^{s}}\cdot\sum\frac{\beta^{\operatorname{Ind.} n}}{n^{s}}\cdot\sum\frac{\beta^{2\operatorname{Ind.} n}}{n^{s}}\cdots\sum\frac{\beta^{(\lambda-2)\operatorname{Ind.} n}}{n^{s}}. \tag*{8.}\]
If we now let \(s\) decrease and approach the limit one indefinitely, we get, as is well known,
\[(s-1)\sum\frac{1}{n^{s}}=\frac{\lambda-1}{\lambda},\quad\text{at } s=1,\]
and the other infinite series in expression \Go{en-eq-394-8}{(8.)} are, as is well known, \NFolio{K34}{98}convergent at \(s=1\) and have definite finite values. Hence we have
\[\EqKey{en-eq-394-9}R=\sum\frac{\beta^{\operatorname{Ind.} n}}{n}\cdot\sum\frac{\beta^{2\operatorname{Ind.} n}}{n}\cdots\sum\frac{\beta^{(\lambda-2)\operatorname{Ind.} n}}{n},\quad\text{at } s=1. \tag*{9.}\]

The individual infinite series that occur as factors of this product can be summed in finite expressions. Since \Name{Dirichlet}, in his paper on arithmetic progressions, found these sums, which are essentially different according as \(k\) is odd or even, we confine ourselves here to giving only the results, which we put in the following form:
\[\sum\frac{\beta^{-(2r-1)\operatorname{Ind.} n}}{n}=\frac{\pi\sqrt{-1}}{\lambda(\beta^{2r-1},\alpha)}\left(1+g_1\beta^{2r-1}+g_2\beta^{2(2r-1)}+\ldots+g_{\lambda-2}\beta^{(\lambda-2)(2r-1)}\right),\]
where \(g_1\), \(g_2\), \(g_3\), \(\ldots\) \(g_{\lambda-2}\) denote the least positive residues given, for the modulus \(\lambda\), by the powers \(g\), \(g^{2}\), \(g^{3}\), \(\ldots\) \(g^{\lambda-2}\) of a primitive root \(g\), and where \((\beta^{2r-1},\alpha)\) denotes the expression familiar in cyclotomy:
\[(\beta^{2r-1},\alpha)=\alpha+\beta^{2r-1}\cdot \alpha^{g}+\beta^{2(2r-1)}\cdot \alpha^{g^{2}}+\ldots+\beta^{(\lambda-2)(2r-1)}\cdot \alpha^{g^{\lambda-2}}.\]
Further,
\[\sum\frac{\beta^{-2r\operatorname{Ind.} n}}{n}=\frac{2\left(l.e(\alpha)+\beta^{2r}l.e(\alpha^{g})+\beta^{4r}l.e(\alpha^{g^{2}})+\ldots+\beta^{(\lambda-3)r}l.e(\alpha^{g^{\frac{1}{2}(\lambda-3)}})\right)}{(1-\beta^{-2r})(\beta^{2r},\alpha)},\]
where \(e(\alpha)\) denotes a particular complex unit, namely
\[e(\alpha)=\sqrt{\left(\frac{(1-\alpha^{g})(1-\alpha^{-g})}{(1-\alpha)(1-\alpha^{-1})}\right)},\]
and
\[(\beta^{2r},\alpha)=\alpha+\beta^{2r}\cdot \alpha^{g}+\beta^{4r}\cdot \alpha^{g^{2}}+\ldots+\beta^{(\lambda-2)2r}\cdot \alpha^{g^{\lambda-2}}.\]

If we now substitute these sums in expression \Go{en-eq-394-9}{(9.)} for the series \(R\), writing for brevity
\[\prod\limits_{1}^{\frac{1}{2}(\lambda-1)}{}_{r}\left(1+g_1\cdot \beta^{2r-1}+g_2\cdot \beta^{2(2r-1)}+\ldots+g_{\lambda-2}\cdot \beta^{(\lambda-2)(2r-1)}\right)=P\]
and
\[\prod\limits_{1}^{\frac{1}{2}(\lambda-3)}{}_{r}\left(le(\alpha)+\beta^{2r}\cdot le(\alpha^{g})+\ldots+\beta^{(\lambda-3)r}\cdot le(\alpha^{g^{\frac{1}{2}(\lambda-3)}})\right)=Q\]
for the two products, and noting that \((\beta^{k},\alpha)(\beta^{-k},\alpha)=\pm\lambda\), \((-1,\alpha)=\pm\sqrt{\pm\lambda}\), and
\[(1-\beta^{-2})(1-\beta^{-4})\ldots(1-\beta^{-(\lambda-3)})=\frac{1}{2}(\lambda-1),\]
we have
\[R=\frac{\pm\pi^{\frac{1}{2}(\lambda-1)}\cdot 2^{\frac{1}{2}(\lambda-1)}\cdot P\cdot Q}{(\lambda-1)\cdot \lambda^{\lambda-\frac{3}{2}}},\quad\text{at } s=1. \tag*{10.}\]
\NFolio{K34}{99}The product \(Q\) can be simplified further. For if \(D\) denotes the determinant of the system of the following \(\left(\frac{\lambda-3}{2}\right)^{2}\) quantities:
\[\begin{array}{llll} le(\alpha), & le(\alpha^{g}), & \ldots & le(\alpha^{g^{\frac{1}{2}(\lambda-5)}}),\\ le(\alpha^{g}), & le(\alpha^{g^{2}}), & \ldots & le(\alpha^{g^{\frac{1}{2}(\lambda-3)}}),\\ \hdotsfor{4}\\ le(\alpha^{g^{\frac{1}{2}(\lambda-5)}}), & le(\alpha^{g^{\frac{1}{2}(\lambda-3)}}), & \ldots & le(\alpha^{g^{\lambda-5}}), \end{array}\]
it is very easy to see that \(Q=\frac{1}{2}(\lambda-1)\cdot D\), so that \(R\) at \(s=1\) can also be written as follows:
\[\EqKey{en-eq-396-11}R=\frac{\pm\pi^{\frac{1}{2}(\lambda-1)}2^{\frac{1}{2}(\lambda-3)}\cdot P\cdot D}{\lambda^{\lambda-\frac{3}{2}}},\quad\text{at } s=1. \tag*{11.}\]

We now turn to the second part of our investigation, namely, to summing the same series \(R\) on a different principle.

In the series
\[R=\sum\frac{s-1}{(NF(\alpha))^{s}},\]
\(F(\alpha)\) covers all ideal and actual complex numbers. Imagine them all divided into the non-equivalent classes, with the first class, which contains all the \emph{actual} complex numbers, denoted by \(f(\alpha)\), the second by \(f_1(\alpha)\), the third by \(f_2(\alpha)\), etc. Then, if \(H\) denotes the number of all non-equivalent classes, which it is the business of this whole paper to find, we have
\[\EqKey{en-eq-398-12}R=\sum\frac{s-1}{(Nf(\alpha))^{s}}+\sum\frac{s-1}{(Nf_1(\alpha))^{s}}+\ldots+\sum\frac{s-1}{(Nf_{H-1}(\alpha))^{s}}. \tag*{12.}\]
We must now find the limit that each of these sums reaches at \(s=1\). But this limit, as we will prove later, is exactly the same for all the different classes, that is, for all these different sums. We will therefore determine it in full here only for the first sum, which covers the first class of complex numbers and thus all \emph{actual} complex numbers.

All actual complex numbers are included in the form
\[f(\alpha)=x\alpha+x_1\alpha^{g}+x_2\alpha^{g^{2}}+\ldots+x_{\lambda-2}\alpha^{g^{\lambda-2}}, \tag*{13.}\]
in which \(x\), \(x_1\), \(x_2\), \(\ldots\) \(x_{\lambda-2}\) are arbitrary integers. But because they occur multiplied by units, each can be represented \NFolio{K34}{100}by this form in infinitely many different ways. We therefore first look for the conditions we must impose on \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\) so that each complex number is represented by this form only once. For this purpose we use a system of fundamental units from which all complex units are generated by raising them to powers and multiplying them together, with the simple unit \(\pm\alpha^{m}\) included as a further factor. We ask those of our esteemed readers who may not yet be familiar with the theory of complex units to consult an article on the subject by \Name{Dirichlet} in the Monatsberichte of the Berlin Academy for March 1846. Let \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\), \(\ldots\) \(\varepsilon_{\mu-1}(\alpha)\) be such a system of fundamental units, and let \(\mu\), here and in what follows, stand for \(\frac{1}{2}(\lambda-1)\) for short. The form
\[\EqKey{en-eq-399-14}\pm\alpha^{m}\cdot \varepsilon_1(\alpha)^{m_1}\cdot \varepsilon_2(\alpha)^{m_2}\ldots\varepsilon_{\mu-1}(\alpha)^{m_{\mu-1}}\cdot \varphi(\alpha)=f(\alpha) \tag*{14.}\]
then includes all possible representations of one and the same complex number \(f(\alpha)\) when the exponents \(m\), \(m_1\), \(m_2\), \(\ldots\) \(m_{\mu-1}\) are given all possible integer values. We now set aside the factor \(\pm\alpha^{m}\), which on its own makes each complex number appear in \(2\lambda\) different ways, and note that \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\), \(\ldots\) \(\varepsilon_{\mu-1}(\alpha)\) are all real quantities, which can and should always be taken to be positive; \(f(\alpha)\) and \(\varphi(\alpha)\), on the other hand, may be imaginary. If we now consider only the real parts of these complex numbers, which are equal to \(\sqrt{(f(\alpha)f(\alpha^{-1}))}\) and \(\sqrt{(\varphi(\alpha)\varphi(\alpha^{-1}))}\), then, after setting aside the factor \(\pm\alpha^{m}\) and taking natural logarithms on both sides, equation \Go{en-eq-399-14}{(14.)} gives
\[m_1l\varepsilon_1(\alpha)+m_2l\varepsilon_2(\alpha)+\ldots+m_{\mu-1}l\varepsilon_{\mu-1}(\alpha)+\frac{1}{2}l(r\varphi\alpha\varphi\alpha^{-1})=\frac{1}{2}l(rf\alpha f\alpha^{-1}),\]
where \(r\) is an entirely arbitrary quantity that we have introduced here to suit our purposes later. Replacing \(\alpha\) also by \(\alpha^{g}\), \(\alpha^{g^{2}}\), \(\ldots\) \(\alpha^{g^{\mu-2}}\) gives the following system of equations:
\[\left\{\begin{aligned} &m_1l\varepsilon_1(\alpha)+m_2l\varepsilon_2(\alpha)+\ldots+m_{\mu-1}l\varepsilon_{\mu-1}(\alpha)+\frac{1}{2}l(r\varphi\alpha\varphi\alpha^{-1})\\ &\quad=\frac{1}{2}l(rf\alpha f\alpha^{-1}),\\ &m_1l\varepsilon_1(\alpha^{g})+m_2l\varepsilon_2(\alpha^{g})+\ldots+m_{\mu-1}l\varepsilon_{\mu-1}(\alpha^{g})+\frac{1}{2}l(r\varphi\alpha^{g}\varphi\alpha^{-g})\\ &\quad=\frac{1}{2}l(rf\alpha^{g}f\alpha^{-g}),\\ \hdotsfor{2}\\ &m_1l\varepsilon_1(\alpha^{g^{\mu-2}})+m_2l\varepsilon_2(\alpha^{g^{\mu-2}})+\ldots+m_{\mu-1}l\varepsilon_{\mu-1}(\alpha^{g^{\mu-2}})+\frac{1}{2}l(r\varphi\alpha^{g^{\mu-2}}\varphi\alpha^{-g^{\mu-2}})\\ &\quad=\frac{1}{2}l(rf\alpha^{g^{\mu-2}}f\alpha^{-g^{\mu-2}}). \end{aligned}\right. \tag*{15.}\]
\NFolio{K34}{101}Let the solution of these equations, in which \(m_1\), \(m_2\), \(\ldots\) \(m_{\mu-1}\) are to be treated as unknowns, be
\[\EqKey{en-eq-399-16}\begin{aligned} m_k=&\frac{A_k^{1}l(rf\alpha f\alpha^{-1})+A_k^{2}l(rf\alpha^{g}f\alpha^{-g})+\ldots+A_k^{\mu-1}l(rf\alpha^{g^{\mu-2}}f\alpha^{-g^{\mu-2}})}{2\Delta}\\ &-\frac{A_k^{1}l(r\varphi\alpha\varphi\alpha^{-1})+A_k^{2}l(r\varphi\alpha^{g}\varphi\alpha^{-g})+\ldots+A_k^{\mu-1}l(r\varphi\alpha^{g^{\mu-2}}\varphi\alpha^{-g^{\mu-2}})}{2\Delta}, \end{aligned} \tag*{16.}\]
for \(k=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\). Now impose on the quantities \(f\alpha\cdot f\alpha^{-1}\), \(f\alpha^{g}\cdot f\alpha^{-g}\), \(\ldots\) \(f\alpha^{g^{\mu-2}}\cdot f\alpha^{-g^{\mu-2}}\), or on the coefficients \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\) contained in them, the \(\mu-1\) conditions that the expressions
\[\EqKey{en-eq-399-17}z_k=\frac{A_k^{1}l(rf\alpha f\alpha^{-1})+A_k^{2}l(rf\alpha^{g}f\alpha^{-g})+\ldots+A_k^{\mu-1}l(rf\alpha^{g^{\mu-2}}f\alpha^{-g^{\mu-2}})}{2\Delta}, \tag*{17.}\]
for \(k=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\), must all lie between the limits \(0\) and \(1\). Then, as is easy to see, for any given complex number \(\varphi(\alpha)\) there is only one system of integer values of \(m_1\), \(m_2\), \(\ldots\) \(m_{\mu-1}\) that satisfies these conditions and at the same time the equations in \Go{en-eq-399-16}{(16.)}. Thus, with the sole exception of the factor \(\pm\alpha^{m}\), the unit that a complex number carries if it is to satisfy these \(\mu-1\) conditions is fully determined. Since this factor alone has exactly \(2\lambda\) distinct values, we conclude that when the conditions requiring \(z_1\), \(z_2\), \(\ldots\) \(z_{\mu-1}\) all to lie between the limits \(0\) and \(1\) are satisfied, any given complex number \(f(\alpha)\) admits exactly \(2\lambda\) different representations by the form
\[f(\alpha)=x\alpha+x_1\alpha^{g}+\ldots+x_{\lambda-2}\alpha^{g^{\lambda-2}}.\]
If we now invert the system of equations contained in form \Go{en-eq-399-17}{(17.)} again, the \(\mu-1\) conditions can also be written in this way:
\[\EqKey{en-eq-399-18}\left\{\begin{aligned} l\varepsilon_1(\alpha)z_1+l\varepsilon_2(\alpha)z_2+\ldots+l\varepsilon_{\mu-1}(\alpha)z_{\mu-1}&=\frac{1}{2}l(rf\alpha f\alpha^{-1})\\ l\varepsilon_1(\alpha^{g})z_1+l\varepsilon_2(\alpha^{g})z_2+\ldots+l\varepsilon_{\mu-1}(\alpha^{g})z_{\mu-1}&=\frac{1}{2}l(rf\alpha^{g}f\alpha^{-g})\\ \hdotsfor{2}\\ l\varepsilon_1(\alpha^{g^{\mu-2}})z_1+l\varepsilon_2(\alpha^{g^{\mu-2}})z_2+\ldots+l\varepsilon_{\mu-1}(\alpha^{g^{\mu-2}})z_{\mu-1}&=\frac{1}{2}l(rf\alpha^{g^{\mu-2}}f\alpha^{-g^{\mu-2}}), \end{aligned}\right. \tag*{18.}\]
and if we give the quantities \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\) in the complex number \(f(\alpha)=x\alpha+x_1\alpha^{g}+\ldots+x_{\lambda-2}\alpha^{g^{\lambda-2}}\) all the integer values from \(-\infty\) to \(+\infty\) compatible with these conditions, we get all the distinct \emph{actual} complex numbers, each exactly \(2\lambda\) times.

\NFolio{K34}{102}Now according to the principles that \Name{Dirichlet} developed in his famous paper on arithmetic progressions, the limit of the sum
\[\sum\frac{s-1}{(Nf\alpha)^{s}},\quad\text{at } s=1\]
is equal to the number of terms of this series for which \(Nf(\alpha)<T\), divided by \(T\), in the limit \(T=\infty\). The total number of terms giving \(Nf(\alpha)<T\) is, however, the \(2\lambda\)th part of the number of all systems of values of \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\) that satisfy the above \(\mu-1\) conditions together with the condition \(Nf(\alpha)<T\). If we now substitute \(\frac{x}{t}\), \(\frac{x_1}{t}\), \(\ldots\) \(\frac{x_{\lambda-2}}{t}\) throughout for the quantities \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\), then \(f(\alpha)\) becomes \(\frac{f(\alpha)}{t}\) and \(Nf(\alpha)\) becomes \(\frac{Nf(\alpha)}{t^{\lambda-1}}\); and if we set \(r=t^{2}\) in the \(\mu-1\) equations expressing the conditions in \Go{en-eq-399-18}{(18.)}, the substitution gives
\[\EqKey{en-eq-400-19}\left\{\begin{aligned} l\varepsilon_1(\alpha)z_1+l\varepsilon_2(\alpha)z_2+\ldots+l\varepsilon_{\mu-1}(\alpha)z_{\mu-1}&=\frac{1}{2}l(f\alpha f\alpha^{-1})\\ l\varepsilon_1(\alpha^{g})z_1+l\varepsilon_2(\alpha^{g})z_2+\ldots+l\varepsilon_{\mu-1}(\alpha^{g})z_{\mu-1}&=\frac{1}{2}l(f\alpha^{g}f\alpha^{-g})\\ \hdotsfor{2}\\ l\varepsilon_1(\alpha^{g^{\mu-2}})z_1+l\varepsilon_2(\alpha^{g^{\mu-2}})z_2+\ldots+l\varepsilon_{\mu-1}(\alpha^{g^{\mu-2}})z_{\mu-1}&=\frac{1}{2}l(f\alpha^{g^{\mu-2}}f\alpha^{-g^{\mu-2}}), \end{aligned}\right. \tag*{19.}\]
where \(z_1\), \(z_2\), \(\ldots\) \(z_{\mu-1}\) are all quantities between the limits \(0\) and \(1\). The new quantities \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\), however, no longer take all integer values, but take all values from \(-\infty\) to \(+\infty\), in steps of \(t\) downward or upward, that are compatible with the conditions in \Go{en-eq-400-19}{(19.)}. If we now set \(T=\frac{1}{t^{\lambda-1}}\), the above condition \(Nf(\alpha)<T\) becomes, for the new values of \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\), \(Nf(\alpha)<1\). Finally we take \(t\) infinitely small, so that \(T\) becomes infinitely large and the quantities \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\) become continuously varying quantities. The number of values \(x\) can take becomes equal to \(\frac{1}{t}\int dx\); similarly the number of values \(x_1\) takes becomes equal to \(\frac{1}{t}\int dx_1\), etc., with the integrals taken between the limits given by the above conditions. The number of all systems of values is therefore
\[\frac{1}{t^{\lambda-1}}\int^{(\lambda-1)}dx\,dx_1\ldots dx_{\lambda-2},\]
and dividing it by \(T=\frac{1}{t^{\lambda-1}}\) gives
\[\int^{(\lambda-1)}dx\,dx_1\ldots dx_{\lambda-2}.\]
\NFolio{K34}{103}This \(\lambda-1\)-fold integral, divided by \(2\lambda\), thus expresses, according to the principles of \Name{Dirichlet} cited above, the sum of the series \(\sum\frac{s-1}{(Nf\alpha)^{s}}\) at \(s=1\); that is,
\[\EqKey{en-eq-400-20}\sum\frac{s-1}{(Nf\alpha)^{s}}=\frac{1}{2\lambda}\int^{(\lambda-1)}dx\,dx_1\ldots dx_{\lambda-2},\quad\text{at } s=1, \tag*{20.}\]
where \(f(\alpha)\) covers all the distinct \emph{actual} complex numbers, and the \(\lambda-1\)-fold integral is to be taken with respect to its \(\lambda-1\) variables over those ranges between \(-\infty\) and \(+\infty\) that satisfy conditions \Go{en-eq-400-19}{(19.)} and also the condition \(Nf(\alpha)<1\).

To find this integral, I replace the \(\lambda-1\) variables \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\) by the new variables \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{\lambda-2}\), which I define by the following equations:
\[\left\{\begin{aligned} f(\alpha)&=u+u_{\mu}i&\quad f(\alpha^{-1})&=u-u_{\mu}i\\ f(\alpha^{g})&=u_1+u_{\mu+1}i&\quad f(\alpha^{-g})&=u_1-u_{\mu+1}i\\ \hdotsfor{4}\\ f(\alpha^{g^{\mu-1}})&=u_{\mu-1}+u_{2\mu-1}i&\quad f(\alpha^{-g^{\mu-1}})&=u_{\mu-1}-u_{2\mu-1}i, \end{aligned}\right. \tag*{21.}\]
where, for brevity, \(\sqrt{-1}\) is denoted by \(i\). It follows that, in general,
\[\begin{aligned} u_k&=\frac{f(\alpha^{g^{k}})+f(\alpha^{-g^{k}})}{2},\quad\text{for } k=0,1,2,\ldots\mu-1,\\ u_k&=\frac{f(\alpha^{g^{k}})-f(\alpha^{-g^{k}})}{2i},\quad\text{for } k=\mu,\mu+1,\ldots 2\mu-1,\\ \frac{\partial u_k}{\partial x_h}&=\frac{\alpha^{g^{k+h}}+\alpha^{-g^{k+h}}}{2},\quad\text{for } k=0,1,2,\ldots\mu-1,\\ \frac{\partial u_k}{\partial x_h}&=\frac{\alpha^{g^{k+h}}-\alpha^{-g^{k+h}}}{2i},\quad\text{for } k=\mu,\mu+1,\ldots 2\mu-1. \end{aligned}\]
As is well known, the transformation of the \(\lambda-1\)-fold integral, in which the variables \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\) are to be changed to the new variables \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{2\mu-1}\), is determined by the functional determinant
\[\sum\pm\frac{\partial u}{\partial x}\cdot\frac{\partial u_1}{\partial x_1}\cdot\frac{\partial u_2}{\partial x_2}\ldots\frac{\partial u_{\lambda-2}}{\partial x_{\lambda-2}}, \tag*{22.}\]
which we must therefore work out first. For this purpose I form the expression
\[\EqKey{en-eq-401-23}c_k^{h}=\frac{\partial u_k}{\partial x}+\beta^{h}\frac{\partial u_k}{\partial x_1}+\beta^{2h}\frac{\partial u_k}{\partial x_2}+\ldots+\beta^{(\lambda-2)h}\frac{\partial u_k}{\partial x_{\lambda-2}} \tag*{23.}\]
and seek the determinant of the quantities \(c_k^{h}\), namely
\[\sum\pm c_0^{0}c_1^{1}c_2^{2}c_3^{3}\ldots c_{\lambda-2}^{\lambda-2},\]
\NFolio{K34}{104}which, by a familiar theorem on determinants, is equal to the product of the functional determinant we seek, formed from the quantities \(\frac{\partial u_k}{\partial x_h}\), and the determinant of the quantities \(\beta^{kh}\). The latter determinant, as is well known, is equal to the product of all the differences between any two of the quantities \(1\), \(\beta\), \(\beta^{2}\), \(\ldots\) \(\beta^{\lambda-2}\). By the formula
\[(1-\beta)(1-\beta^{2})(1-\beta^{3})\ldots(1-\beta^{\lambda-2})=\lambda-1,\]
the value of this product is found to be \((\lambda-1)^{\mu}\). We therefore have
\[\EqKey{en-eq-401-24}\sum\pm c_0^{0}c_1^{1}c_2^{2}\ldots c_{\lambda-2}^{\lambda-2}=(\lambda-1)^{\mu}\sum\pm\frac{\partial u}{\partial x}\frac{\partial u_1}{\partial x_1}\cdots\frac{\partial u_{\lambda-2}}{\partial x_{\lambda-2}}. \tag*{24.}\]
Now, to find \(c_k^{h}\), substitute in expression \Go{en-eq-401-23}{(23.)} the values of the partial derivatives \(\frac{\partial u_k}{\partial x}\), \(\frac{\partial u_k}{\partial x_1}\), etc., to get
\[\begin{aligned} c_k^{h}=&\frac{\alpha^{g^{k}}+\alpha^{-g^{k}}}{2}+\beta^{h}\left(\frac{\alpha^{g^{k+1}}+\alpha^{-g^{k+1}}}{2}\right)+\ldots+\beta^{(\lambda-2)h}\left(\frac{\alpha^{g^{k-1}}+\alpha^{-g^{k-1}}}{2}\right),\\ &\text{when } k=0,1,2,\ldots\mu-1;\text{ whereas }\\ c_k^{h}=&\frac{\alpha^{g^{k}}-\alpha^{-g^{k}}}{2i}+\beta^{h}\left(\frac{\alpha^{g^{k+1}}-\alpha^{-g^{k+1}}}{2i}\right)+\ldots+\beta^{(\lambda-2)h}\left(\frac{\alpha^{g^{k-1}}-\alpha^{-g^{k-1}}}{2i}\right),\\ &\text{when } k=\mu,\mu+1,\ldots 2\mu-1\text{ holds}; \end{aligned}\]
using the familiar expression from cyclotomy
\[(\beta,\alpha)=\alpha+\beta\alpha^{g}+\beta^{2}\alpha^{g^{2}}+\ldots+\beta^{\lambda-2}\alpha^{g^{\lambda-2}},\]
we can in turn write these values in the form
\[\begin{aligned} c_k^{h}&=\frac{(\beta^{h},\alpha^{g^{k}})+(\beta^{h},\alpha^{-g^{k}})}{2},\quad\text{when } k=0,1,2,\ldots\mu-1\text{ and }\\ c_k^{h}&=\frac{(\beta^{h},\alpha^{g^{k}})-(\beta^{h},\alpha^{-g^{k}})}{2i},\quad\text{when } k=\mu,\mu+1,\ldots 2\mu-1; \end{aligned}\]
and since
\[(\beta^{h},\alpha^{g^{k}})=\beta^{-kh}(\beta^{h},\alpha);\quad(\beta^{h},\alpha^{-g^{k}})=(-1)^{h}\beta^{-kh}(\beta^{h},\alpha),\]
these expressions take the following simple form:
\[\EqKey{en-eq-401-25}\left\{\begin{aligned} c_k^{h}&=\left(\frac{1+(-1)^{h}}{2}\right)\beta^{-kh}(\beta^{h},\alpha),\quad\text{for } k=0,1,2,\ldots\mu-1,\\ c_k^{h}&=\left(\frac{1-(-1)^{h}}{2i}\right)\beta^{-kh}(\beta^{h},\alpha),\quad\text{for } k=\mu,\mu+1,\ldots 2\mu-1. \end{aligned}\right. \tag*{25.}\]
We see from this that the quantities \(c_k^{h}\) vanish, first, when \(h\) is odd and \(k\) has one of the values \(0\), \(1\), \NFolio{K34}{105}\(2\), \(\ldots\) \(\mu-1\), and second, when \(h\) is even and \(k\) has one of the values \(\mu\), \(\mu+1\), \(\ldots\) \(2\mu-1\). Because of these two properties the determinant of the quantities \(c_k^{h}\) splits into a product of two determinants, and we have
\[\EqKey{en-eq-401-26}\sum\pm c_0^{0}c_1^{1}c_2^{2}\ldots c_{\lambda-2}^{\lambda-2}=\sum\pm c_0^{0}c_1^{2}c_2^{4}\ldots c_{\mu-1}^{2\mu-2}\cdot \sum\pm c_{\mu}^{1}c_{\mu+1}^{3}c_{\mu+2}^{5}\ldots c_{2\mu-1}^{2\mu-1}. \tag*{26.}\]

These two determinants are now very easy to evaluate using the expressions found for the quantities \(c_k^{h}\). Indeed, equations \Go{en-eq-401-25}{(25.)} give
\[\begin{aligned} c_k^{2h}&=\beta^{-2hk}(\beta^{2h},\alpha),&\quad&\text{when } k=0,1,2,\ldots\mu-1,\\ c_k^{2h+1}&=-i\beta^{-(2h+1)k}(\beta^{2h+1},\alpha),&\quad&\text{when } k=\mu,\mu+1,\ldots 2\mu-1, \end{aligned}\]
and since \((\beta^{2h},\alpha)\) and \(-i(\beta^{2h+1},\alpha)\) do not contain the lower index \(k\), all the terms of the first of these two determinants have the common factor \((1,\penalty300 \alpha)(\beta^{2},\penalty300 \alpha)(\beta^{4},\penalty300 \alpha)\ldots(\beta^{\lambda-3},\penalty300 \alpha)\), and the other factor is the determinant of the quantities \(\beta^{-2hk}\). Likewise, all the terms of the second of these determinants have the common factor \((\beta,\penalty300 \alpha),\penalty300 (\beta^{3},\penalty300 \alpha)\ldots(\beta^{\lambda-2},\penalty300 \alpha)\cdot i^{\mu}\), and the remaining factor is the determinant of the quantities \(\beta^{-(2h+1)k}\). Of the two determinants of the quantities \(\beta^{-2hk}\) and \(\beta^{-(2h+1)k}\), one is equal to the product of the differences between any two of the quantities \(1\), \(\beta^{-2}\), \(\beta^{-4}\), \(\ldots\) \(\beta^{-(\lambda-3)}\), and the other to the product of the differences between any two of the quantities \(\beta^{-1}\), \(\beta^{-3}\), \(\beta^{-5}\), \(\ldots\) \(\beta^{-(\lambda-2)}\). As is easy to show, the two are equal, each being equal to \(\mu^{\frac{1}{2}\mu}\). We therefore have
\[\begin{aligned} \sum\pm c_0^{0}c_1^{2}c_2^{4}\ldots c_{\mu-1}^{\lambda-3}&=\mu^{\frac{1}{2}\mu}(1,\alpha)(\beta^{2},\alpha)(\beta^{4},\alpha)\ldots(\beta^{\lambda-3},\alpha),\\ \sum\pm c_{\mu}^{1}c_{\mu+1}^{3}c_{\mu+2}^{5}\ldots c_{2\mu-1}^{\lambda-2}&=\mu^{\frac{1}{2}\mu}(\beta,\alpha)(\beta^{3},\alpha)\ldots(\beta^{\lambda-2},\alpha)\cdot i^{\mu}, \end{aligned}\]
and so by equation \Go{en-eq-401-26}{(26.)} we have
\[\sum\pm c_0^{0}c_1^{1}c_2^{2}\ldots c_{\lambda-2}^{\lambda-2}=\mu^{\mu}(1,\alpha)(\beta,\alpha)(\beta^{2},\alpha)\ldots(\beta^{\lambda-2},\alpha)\cdot i^{\mu};\]
and since
\[(1,\alpha)=-1,\quad(\beta^{k},\alpha)(\beta^{-k},\alpha)=\pm\lambda,\quad(\beta^{\mu},\alpha)=(-1,\alpha)=\pm\sqrt{\pm\lambda},\]
grouping the factors in pairs gives
\[\sum\pm c_0^{0}c_1^{1}c_2^{2}\ldots c_{\lambda-2}^{\lambda-2}=\pm\mu^{\mu}\lambda^{\mu-1}\cdot \sqrt{\pm\lambda}\cdot i^{\mu}.\]
As is well known, the sign under the radical \(\sqrt{\pm\lambda}\) is to be taken as \(+\) when \(\lambda\) is of the form \(4n+1\) and hence \(\frac{1}{2}(\lambda-1)=\mu\) is even, but as \(-\) when \(\lambda\) is of the form \(4n+3\) and hence \(\frac{1}{2}(\lambda-1)=\mu\) is odd. In the former case \(i^{\mu}=\pm 1\), in the latter \(i^{\mu}=\pm i\), so
\[\sum\pm c_0^{0}c_1^{1}c_2^{2}\ldots c_{\lambda-2}^{\lambda-2}=\pm\mu^{\mu}\lambda^{\mu-\frac{1}{2}}.\]
\NFolio{K34}{106}Finally, by equation \Go{en-eq-401-24}{(24.)}, since \(\lambda-1=2\mu\), we get
\[\sum\pm\frac{\partial u}{\partial x}\cdot\frac{\partial u_1}{\partial x_1}\cdot\frac{\partial u_2}{\partial x_2}\ldots\frac{\partial u_{\lambda-2}}{\partial x_{\lambda-2}}=\frac{\lambda^{\mu-\frac{1}{2}}}{2^{\mu}}.\]
The \(\lambda-1\)-fold integral in equation \Go{en-eq-400-20}{(20.)}, whose variables are \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\), is thus transformed, by division by this functional determinant, into another integral with variables \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{\lambda-2}\), and we get
\[\EqKey{en-eq-402-27}\sum\frac{s-1}{(Nf(\alpha))^{s}}=\frac{2^{\mu-1}}{\lambda^{\mu+\frac{1}{2}}}\int^{(\lambda-1)}du\,du_1\,du_2\ldots du_{\lambda-2}\quad(\text{at } s=1). \tag*{27.}\]

I now transform this integral once more, replacing the variables \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{\lambda-2}\) by the new variables \(v\), \(v_1\), \(v_2\), \(\ldots\) \(v_{\mu-1}\), \(w\), \(w_1\), \(w_2\), \(\ldots\) \(w_{\mu-1}\), which are defined by the equations
\[u_k=e^{v_k}\cdot \cos w_k,\quad u_{k+\mu}=e^{v_k}\cdot \sin w_k,\]
where \(k\) takes the values \(0\), \(1\), \(2\), \(\ldots\) \(\mu-1\). Here it is easier to find the functional determinant containing the partial derivatives of the variables \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{\lambda-2}\) with respect to the variables to be introduced, \(v\), \(v_1\), \(\ldots\) \(v_{\mu-1}\), \(w\), \(w_1\), \(\ldots\) \(w_{\mu-1}\), than to find the determinant for the inverse transformation, so we will use the former to transform the integral. The expressions
\[\begin{aligned} \frac{\partial u_k}{\partial v_k}&=+e^{v_k}\cos w_k,&\quad\frac{\partial u_{k+\mu}}{\partial v_k}&=+e^{v_k}\sin w_k,\\ \frac{\partial u_k}{\partial w_k}&=-e^{v_k}\sin w_k,&\quad\frac{\partial u_{k+\mu}}{\partial w_k}&=+e^{v_k}\cos w_k, \end{aligned}\]
which hold for all values \(k=0\), \(1\), \(2\), \(\ldots\) \(\mu-1\), together with the fact that in general \(\frac{\partial u_k}{\partial v_h}\) and \(\frac{\partial u_k}{\partial w_h}\) are zero except in the two cases \(h=k\) and \(h+\mu=k\), make it easy to find the value of this functional determinant by familiar theorems. We will therefore not stop to derive it, but merely state that the result
\[\sum\pm\frac{\partial u}{\partial v}\frac{\partial u_1}{\partial v_1}\ldots\frac{\partial u_{\mu}}{\partial w}\frac{\partial u_{\mu+1}}{\partial w_1}\ldots\frac{\partial u_{2\mu-1}}{\partial w_{\mu-1}}=e^{2v}\cdot e^{2v_1}\ldots e^{2v_{\mu-1}}\text{ holds.}\]
Using this functional determinant to transform the integral in equation \Go{en-eq-402-27}{(27.)} gives
\[\sum\frac{s-1}{(Nf\alpha)^{s}}=\frac{2^{\mu-1}}{\lambda^{\mu+\frac{1}{2}}}\int^{(\lambda-1)}e^{2v}\cdot e^{2v_1}\ldots e^{2v_{\mu-1}}dv\,dv_1\ldots dv_{\mu-1}dw\,dw_1\ldots dw_{\mu-1} \tag*{28.}\]
at \(s=1\). The restrictions that determine the limits of \NFolio{K34}{107}integration for the original variables \(x\), \(x_1\), \(x_2\), \(\ldots\) \(x_{\lambda-2}\), namely those contained in equations \Go{en-eq-400-19}{(19.)} together with the condition \(Nf(\alpha)<1\), now take the following form for the new variables, since in general \(f(\alpha^{g^{k}})\cdot f(\alpha^{-g^{k}})=e^{2v_k}\):
\[\EqKey{en-eq-403-29}\left\{\begin{aligned} l\varepsilon_1(\alpha)z_1+l\varepsilon_2(\alpha)z_2+\ldots+l\varepsilon_{\mu-1}(\alpha)z_{\mu-1}&=v\\ l\varepsilon_1(\alpha^{g})z_1+l\varepsilon_2(\alpha^{g})z_2+\ldots+l\varepsilon_{\mu-1}(\alpha^{g})z_{\mu-1}&=v_1\\ \hdotsfor{2}\\ l\varepsilon_1(\alpha^{g^{\mu-2}})z_1+l\varepsilon_2(\alpha^{g^{\mu-2}})z_2+\ldots+l\varepsilon_{\mu-1}(\alpha^{g^{\mu-2}})z_{\mu-1}&=v_{\mu-2}, \end{aligned}\right. \tag*{29.}\]
where \(z_1\), \(z_2\), \(\ldots\) \(z_{\mu-1}\) are arbitrary quantities between \(0\) and \(1\), and
\[e^{2v}\cdot e^{2v_1}\cdot e^{2v_2}\ldots e^{2v_{\mu-1}}<1\text{ holds.}\]
These conditions do not involve the quantities \(w\), \(w_1\), \(w_2\), \(\ldots\) \(w_{\mu-1}\) at all. Now
\[\operatorname{tang} w_k=\frac{u_{\mu+k}}{u_k}, \tag*{30.}\]
and this fraction itself varies from \(-\infty\) to \(+\infty\) because the values of \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\), subject only to \(\mu\) equations expressing the conditions, can vary from \(-\infty\) to \(+\infty\). Also, since the expressions for \(u_k\) and \(u_{k+\mu}\) can themselves be positive or negative, \(\sin w_k\) and \(\cos w_k\) must likewise take both positive and negative values. It follows that \(w_k\) is to be taken between the limits \(-\frac{1}{2}\pi\) and \(+\frac{3}{2}\pi\). Carrying out all the integrations with respect to the variables \(w\), \(w_1\), \(\ldots\) \(w_{\mu-1}\) between these limits now gives
\[\sum\frac{s-1}{(Nf\alpha)^{s}}=\frac{2^{2\mu-1}\cdot \pi^{\mu}}{\lambda^{\mu+\frac{1}{2}}}\int^{(\mu)}e^{2v}e^{2v_1}\ldots e^{2v_{\mu-1}}dv\,dv_1\ldots dv_{\mu-1}. \tag*{31.}\]

I next carry out the integration with respect to the particular variable \(v_{\mu-1}\). Since \(\int e^{2v_{\mu-1}}dv_{\mu-1}=\frac{1}{2}e^{2v_{\mu-1}}\), and since \(e^{2v}\cdot e^{2v_1}\ldots e^{2v_{\mu-1}}\) must lie between the limits \(0\) and \(1\), so that \(v_{\mu-1}\) is to be taken between the limits \(e^{2v_{\mu-1}}=0\) and \(e^{2v_{\mu-1}}=e^{-2v}\cdot e^{-2v_1}\ldots e^{-2v_{\mu-2}}\), we get
\[\sum\frac{s-1}{(Nf\alpha)^{s}}=\frac{2^{2\mu-2}\cdot \pi^{\mu}}{\lambda^{\mu+\frac{1}{2}}}\int^{(\mu-1)}dv\,dv_1\ldots dv_{\mu-2}. \tag*{32.}\]

Finally we replace the variables \(v\), \(v_1\), \(\ldots\) \(v_{\mu-2}\) by the variables \(z_1\), \(z_2\), \(\ldots\) \(z_{\mu-1}\), which are determined by equations \Go{en-eq-403-29}{(29.)} and for which all integrations are to be carried out between the limits \(0\) and \(1\). For this we need the determinant of the system of linear equations \Go{en-eq-403-29}{(29.)}, which I denote by \(\Delta\). Using it, we get at once \NFolio{K34}{108}\[\sum\frac{s-1}{(Nf\alpha)^{s}}=\frac{2^{2\mu-2}\pi^{\mu}\Delta}{\lambda^{\mu+\frac{1}{2}}}\int^{(\mu-1)}dz_1\,dz_2\ldots dz_{\mu-1};\]
and since all the integrations with respect to \(z_1\), \(z_2\), \(\ldots\) \(z_{\mu-1}\) are to be carried out between the limits \(0\) and \(1\), this \(\mu-1\)-fold integral itself has the value \(1\), and we have
\[\sum\frac{s-1}{(Nf\alpha)^{s}}=\frac{2^{2\mu-2}\cdot \pi^{\mu}\cdot \Delta}{\lambda^{\mu+\frac{1}{2}}},\quad\text{at } s=1. \tag*{33.}\]

It remains to show that the other terms of expression \Go{en-eq-398-12}{(12.)} also all have the same value as this first one at \(s=1\), that is, that in general
\[\sum\frac{s-1}{(Nf_k(\alpha))^{s}}=\sum\frac{s-1}{(Nf(\alpha))^{s}},\quad\text{at } s=1,\]
where \(f_k(\alpha)\) denotes all the ideal complex numbers of a particular class. Since these numbers \(f_k(\alpha)\) are equivalent, they all have one and the same ideal multiplier \(\varphi(\alpha)\), which turns them into \emph{actual} complex numbers when they are multiplied by it. If we set \(\varphi(\alpha)f_k(\alpha)=F_k(\alpha)\), we have
\[\EqKey{en-eq-406-34}\sum\frac{s-1}{(Nf_k(\alpha))^{s}}=N\varphi(\alpha)\sum\frac{s-1}{(NF_k(\alpha))^{s}},\quad\text{at } s=1, \tag*{34.}\]
where \(F_k(\alpha)\) denotes all the actual complex numbers that contain the given ideal factor \(\varphi(\alpha)\). The investigation of the value of the sum
\[\sum\frac{s-1}{(NF_k(\alpha))^{s}},\quad\text{at } s=1\]
is exactly the same as the earlier investigation of the corresponding sum for the complex numbers \(f(\alpha)\), except that there are now some further restrictions that the coefficients of the actual complex number \(F_k(\alpha)\) must satisfy if \(F_k(\alpha)\) is to contain the ideal complex factor \(\varphi(\alpha)\). But, as we showed in paper No. 16 in vol. 35 of this journal, the condition that an actual complex number contain a given ideal factor is always expressed by a number of congruence conditions that the coefficients of the actual complex number must satisfy and that are completely determined by the ideal prime factors of this ideal factor. Now suppose that \(\varphi(\alpha)\), when decomposed into its ideal prime factors, contains a particular prime factor of the real prime \(q_d\) belonging to the exponent \(d\) exactly \(m\) times, and a particular prime factor of the prime \(q_{d'}'\) belonging to the exponent \(d'\) exactly \(m'\) times, etc. Then, as we showed in the frequently cited \NFolio{K34}{109}paper, the condition that \(F_k(\alpha)\) contain the first of these prime factors \(m\) times is expressed by exactly \(d\) congruences for the modulus \(q_d^{m}\), which are linear in the coefficients of the actual complex number \(F_k(\alpha)=x\alpha+x_1\alpha^{g}+x_2\alpha^{g^{2}}+\ldots+x_{\lambda-2}\alpha^{g^{\lambda-2}}\). Likewise, the condition that \(F_k(\alpha)\) contain the other prime factor \(m'\) times is expressed by \(d'\) such congruences for the modulus \(q_{d'}'^{m'}\), etc. A single linear congruence among the quantities \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\) for the modulus \(q_d^{m}\), however, means that of all the systems of values of these quantities satisfying the other conditions only the \(q_d^{m}\)th part is to be taken, and \(d\) such congruence conditions together mean accordingly that only the \(q_d^{md}\)th part can count. Likewise the \(d'\) linear congruences, \(\mo{q_{d'}'^{m'}}\), mean that only the \(q_{d'}'^{m'd'}\)th part of the systems of values of \(x\), \(x_1\), \(\ldots\) \(x_{\lambda-2}\) is to be taken, and so on. The value of the sum \(\sum\frac{s-1}{(NF_k(\alpha))^{s}}\) is therefore exactly the \(q_{d}^{md}\cdot q_{d'}'^{m'd'}\ldots\)th part of the sum \(\sum\frac{s-1}{(Nf\alpha)^{s}}\), at \(s=1\), when \(F_k(\alpha)\) denotes all the actual complex numbers that contain the ideal factor \(\varphi(\alpha)\) and \(f(\alpha)\) denotes all the actual complex numbers without exception. Equation \Go{en-eq-406-34}{(34.)} therefore becomes
\[\sum\frac{s-1}{(Nf_k(\alpha))^{s}}=\frac{N\varphi(\alpha)}{q_{d}^{md}\cdot q_{d'}'^{m'd'}\ldots}\sum\frac{s-1}{(Nf(\alpha))^{s}},\quad\text{at } s=1, \tag*{35.}\]
and since, by the ideal prime factors that \(\varphi(\alpha)\) is assumed to contain, \(N\varphi(\alpha)=q_{d}^{md}\cdot q_{d'}'^{m'd'}\ldots\), we finally have
\[\sum\frac{s-1}{(Nf_k(\alpha))^{s}}=\sum\frac{s-1}{(Nf(\alpha))^{s}};\quad\text{at } s=1, \tag*{36.}\]
which was to be proved.

Since we have now found the value of the first term of equation \Go{en-eq-398-12}{(12.)} and proved that all these terms, whose number is \(H\), the number of all non-equivalent classes, are equal to one another, we have the following second expression for the value of the series \(R\) at \(s=1\):
\[R=\frac{2^{2\mu-2}\cdot \pi^{\mu}\cdot \Delta\cdot H}{\lambda^{\mu+\frac{1}{2}}},\quad\text{at } s=1; \tag*{37.}\]
and since, by equation \Go{en-eq-396-11}{(11.)}, the first expression for the same series was \NFolio{K34}{110}\[R=\pm\frac{\pi^{\frac{1}{2}(\lambda-1)}\cdot 2^{\frac{1}{2}(\lambda-3)}\cdot P\cdot D}{\lambda^{\lambda-\frac{3}{2}}}\quad\text{at } s=1,\]
we finally have, by equating the two expressions,
\[\frac{2^{2\mu-2}\cdot \pi^{\mu}\cdot \Delta\cdot H}{\lambda^{\mu+\frac{1}{2}}}=\frac{\pi^{\frac{1}{2}(\lambda-1)}\cdot 2^{\frac{1}{2}(\lambda-3)}\cdot P\cdot D}{\lambda^{\lambda-\frac{3}{2}}}.\]
Thus, after simplifying, since \(\mu=\frac{1}{2}(\lambda-1)\), we get the expression we sought for the number of all non-equivalent classes of ideal complex numbers formed from \(\lambda\)th roots of unity:
\[\EqKey{en-eq-407-38}H=\frac{P\cdot D}{(2\lambda)^{\mu-1}\cdot \Delta}. \tag*{38.}\]

For ease of reference I repeat here the meaning of the various symbols that occur in this formula. We have \(\mu=\frac{1}{2}(\lambda-1)\); further,
\[P=\varphi(\beta)\varphi(\beta^{3})\varphi(\beta^{5})\ldots\varphi(\beta^{2\mu-1}),\]
with
\[\varphi(\beta)=1+g_1\beta+g_2\beta^{2}+g_3\beta^{3}+\ldots+g_{\lambda-2}\beta^{\lambda-2},\]
where \(g_1\), \(g_2\), \(g_3\), \(\ldots\) \(g_{\lambda-2}\) are the least positive residues given, for the modulus \(\lambda\), by the powers \(g\), \(g^{2}\), \(g^{3}\), \(\ldots\) \(g^{\lambda-2}\) of a primitive root of the prime \(\lambda\), and \(\beta\) is a primitive root of the equation \(\beta^{\lambda-1}=1\). Further, \(D\) is the determinant of the system of the following quantities:
\[\begin{array}{llll} le(\alpha), & le(\alpha^{g}), & \ldots & le(\alpha^{g^{\mu-2}}),\\ le(\alpha^{g}), & le(\alpha^{g^{2}}), & \ldots & le(\alpha^{g^{\mu-1}}),\\ \hdotsfor{4}\\ le(\alpha^{g^{\mu-2}}), & le(\alpha^{g^{\mu-1}}), & \ldots & le(\alpha^{g^{2\mu-4}}). \end{array}\]
Next,
\[e(\alpha)=\sqrt{\left(\frac{(1-\alpha^{g})(1-\alpha^{-g})}{(1-\alpha)(1-\alpha^{-1})}\right)},\]
and \(\Delta\) is the determinant of the system
\[\begin{array}{llll} l\varepsilon_1(\alpha), & l\varepsilon_2(\alpha), & \ldots & l\varepsilon_{\mu-1}(\alpha),\\ l\varepsilon_1(\alpha^{g}), & l\varepsilon_2(\alpha^{g}), & \ldots & l\varepsilon_{\mu-1}(\alpha^{g}),\\ \hdotsfor{4}\\ l\varepsilon_1(\alpha^{g^{\mu-2}}), & l\varepsilon_2(\alpha^{g^{\mu-2}}), & \ldots & l\varepsilon_{\mu-1}(\alpha^{g^{\mu-2}}), \end{array}\]
where \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\), \(\ldots\) \(\varepsilon_{\mu-1}(\alpha)\) form a system of fundamental units.

\ShortRule
\NFolio{K34}{111}Since a complete theory of the complex numbers formed from \(\lambda\)th roots of unity must also include the theory of the complex numbers formed from the periods of those roots, and in many respects even rests on it, I have not neglected to work out in full the expressions for the number of non-equivalent classes of these ideal complex numbers formed from periods as well. But the principles to be applied, and the details of their application, agree so closely with those developed here that I pass over the derivation of these expressions here and confine myself to giving readers the results.

If we arrange the \(\lambda\)th roots of unity \(\alpha\), \(\alpha^{g}\), \(\alpha^{g^{2}}\), \(\ldots\) \(\alpha^{g^{\lambda-2}}\) in \emph{Gaussian} periods, specifically in \(e\) periods of \(f\) terms each, where \(e\cdot f=\lambda-1\), form the complex numbers composed of these periods, and divide them and all their ideal factors into all the non-equivalent classes that exist for them, taking their number to be \(H\), then in the expression for \(H\) we must distinguish the two cases in which \(f\) is \emph{even} and in which \(f\) is \emph{odd}, and we get the following results.

\emph{First}, if \(f\) is \emph{even}, that is, if the periods consist of an \emph{even} number of roots of the equation \(\alpha^{\lambda}=1\), then
\[\EqKey{en-eq-412-39}H=\frac{D}{\Delta}, \tag*{39.}\]
where \(D\) is the determinant of the following \((e-1)^{2}\) quantities:
\[\begin{array}{llll} lE(\alpha), & lE(\alpha^{g}), & \ldots & lE(\alpha^{g^{e-2}}),\\ lE(\alpha^{g}), & lE(\alpha^{g^{2}}) & \ldots & lE(\alpha^{g^{e-1}}),\\ \hdotsfor{4}\\ lE(\alpha^{g^{e-2}}), & lE(\alpha^{g^{e-1}}), & \ldots & lE(\alpha^{g^{2e-4}}) \end{array},\]
with the complex unit
\[E(\alpha)=\sqrt{\left(\frac{(1-\alpha^{g})(1-\alpha^{g^{e+1}})\ldots(1-\alpha^{g^{(f-1)e+1}})}{(1-\alpha)(1-\alpha^{g^{e}})\ldots(1-\alpha^{g^{(f-1)e}})}\right)}\]
formed from the \(e\) periods of \(f\) terms each, and where \(\Delta\) is the determinant of the following \((e-1)^{2}\) quantities: \NFolio{K34}{112}\[\begin{array}{llll} l\varepsilon_1(\alpha), & l\varepsilon_2(\alpha), & \ldots & l\varepsilon_{e-1}(\alpha),\\ l\varepsilon_1(\alpha^{g}), & l\varepsilon_2(\alpha^{g}), & \ldots & l\varepsilon_{e-1}(\alpha^{g}),\\ \hdotsfor{4}\\ l\varepsilon_1(\alpha^{g^{e-2}}), & l\varepsilon_2(\alpha^{g^{e-2}}), & \ldots & l\varepsilon_{e-1}(\alpha^{g^{e-2}}). \end{array}\]
Here \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\), \(\ldots\) \(\varepsilon_{e-1}(\alpha)\) form a system of fundamental units formed from the \(e\) periods of \(f\) terms each.

\emph{Second}, if \(f\) is \emph{odd}, that is, if the periods consist of an \emph{odd} number of roots of the equation \(\alpha^{\lambda}=1\), then
\[H=\frac{P\cdot D}{2^{\frac{1}{2}e-1}\Delta}, \tag*{40.}\]
where \(D\) is the determinant of the following \((\frac{1}{2}e-1)^{2}\) quantities:
\[\begin{array}{llll} lE(\alpha), & lE(\alpha^{g}), & \ldots & lE(\alpha^{g^{\frac{1}{2}e-2}}),\\ lE(\alpha^{g}), & lE(\alpha^{g^{2}}), & \ldots & lE(\alpha^{g^{\frac{1}{2}e-1}}),\\ \hdotsfor{4}\\ lE(\alpha^{g^{\frac{1}{2}e-2}}), & lE(\alpha^{g^{\frac{1}{2}e-1}}), & \ldots & lE(\alpha^{g^{e-4}}) \end{array},\]
with the complex unit
\[E(\alpha)=\sqrt{\left(\frac{(1-\alpha^{g})(1-\alpha^{g^{\frac{1}{2}e+1}})\ldots(1-\alpha^{g^{(2f-1)\frac{1}{2}e+1}})}{(1-\alpha)(1-\alpha^{g^{\frac{1}{2}e}})\ldots(1-\alpha^{g^{(2f-1)\frac{1}{2}e}})}\right)}\]
formed from \(\frac{1}{2}e\) periods of \(2f\) terms each. Further, \(\Delta\) is the determinant of the following \((\frac{1}{2}e-1)^{2}\) quantities:
\[\begin{array}{llll} l\varepsilon_1(\alpha), & l\varepsilon_2(\alpha), & \ldots & l\varepsilon_{\frac{1}{2}e-1}(\alpha)\\ l\varepsilon_1(\alpha^{g}), & l\varepsilon_2(\alpha^{g}), & \ldots & l\varepsilon_{\frac{1}{2}e-1}(\alpha^{g})\\ \hdotsfor{4}\\ l\varepsilon_1(\alpha^{g^{\frac{1}{2}e-2}}), & l\varepsilon_2(\alpha^{g^{\frac{1}{2}e-2}}), & \ldots & l\varepsilon_{\frac{1}{2}e-1}(\alpha^{g^{\frac{1}{2}e-2}}) \end{array},\]
and \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\), \(\ldots\) \(\varepsilon_{\frac{1}{2}e-1}(\alpha)\) form a system of fundamental units formed from the \(\frac{1}{2}e\) periods of \(2f\) terms each. Finally, \(P\) denotes the following product:
\[\begin{aligned} P&=\varphi(\beta)\varphi(\beta^{3})\varphi(\beta^{5})\ldots\varphi(\beta^{e-1})\\ \varphi(\beta)&=A+A_1\beta+A_2\beta^{2}+\ldots+A_{e-1}\beta^{e-1}\\ A&=\frac{1}{\lambda}(1+g_{e}+g_{2e}+\ldots+g_{(f-1)e})\\ A_1&=\frac{1}{\lambda}(g_1+g_{e+1}+g_{2e+1}+\ldots+g_{(f-1)e+1})\\ \hdotsfor{2}\\ A_{e-1}&=\frac{1}{\lambda}(g_{e-1}+g_{2e-1}+g_{3e-1}+\ldots+g_{fe-1}). \end{aligned}\]
\NFolio{K34}{113}Here \(g_1\), \(g_2\), \(\ldots\) \(g_{\lambda-2}\) denote, as above, the least positive residues given, for the modulus \(\lambda\), by the powers \(g\), \(g^{2}\), \(g^{3}\), \(\ldots\) \(g^{\lambda-2}\) of a primitive root \(g\), and \(\beta\) is a primitive root of the equation \(\beta^{e}=1\).

I add a few remarks on the results just given. The number \(H\) of non-equivalent classes of all the complex numbers formed from the individual roots \(\alpha\), \(\alpha^{g}\), \(\ldots\) \(\alpha^{g^{\lambda-2}}\) and of their ideal factors, as given in formula \Go{en-eq-407-38}{(38.)}, consists of two essentially different factors, namely the factor \(\frac{P}{(2\lambda)^{\mu-1}}\) and the factor \(\frac{D}{\Delta}\), each of which is itself an integer. For the factor \(\frac{D}{\Delta}\) this follows immediately from equation \Go{en-eq-412-39}{(39.)}, which shows that this same \(\frac{D}{\Delta}\) by itself gives the number of all non-equivalent classes for the ideal complex numbers formed from periods of two terms, and so is necessarily an integer. To show the same for the other factor of \(H\) in formula \Go{en-eq-407-38}{(38.)}, I transform the factors of the form \(\varphi(\beta^{2n-1})\) of which \(P\) is composed, namely
\[\varphi(\beta^{2n-1})=1+g_1\beta^{2n-1}+g_2\beta^{2(2n-1)}+\ldots+g_{\lambda-2}\beta^{(\lambda-2)(2n-1)},\]
with the help of the equation \(\beta^{\mu}=-1\) and of \(g_{k+\mu}=\lambda-g_k\), into the form
\[\begin{aligned} \varphi(\beta^{2n-1})=&2-\lambda+(2g_1-\lambda)\beta^{2n-1}+(2g_2-\lambda)\beta^{2(2n-1)}+\ldots\\ &+(2g_{\mu-1}-\lambda)\beta^{(\mu-1)(2n-1)}, \end{aligned}\]
in which the coefficients of the individual terms are all odd integers. What matters now is how many times \(\mu\) contains the factor \(2\). We therefore set \(\mu=2^{r}\cdot \nu\), where \(\nu\) is odd and \(r\) may also be zero, and add to the expression for \(\varphi(\beta^{2n-1})\) the equation
\[1-\beta^{2^{r}(2n-1)}+\beta^{2\cdot 2^{r}(2n-1)}-\ldots+\beta^{(\nu-1)2^{r}(2n-1)}=0,\]
as well as that same equation multiplied by \(\beta^{2n-1}\), \(\beta^{2(2n-1)}\), \(\ldots\) \(\beta^{(2^{r}-1)(2n-1)}\). This equation holds for every value of \(n\), with the sole exception of the case \(2n-1=\nu\). All the coefficients in \(\varphi(\beta^{2n-1})\) then become even; so \(\varphi(\beta^{2n-1})\), except in the case \(2n-1=\nu\), is always divisible by \(2\), and the product \(P\), which consists of \(\mu\) such factors, is divisible by \(2^{\mu-1}\). To show further that \(P\) is also divisible by \(\lambda^{\mu-1}\), I multiply \(\varphi(\beta^{2n-1})\) \NFolio{K34}{114}by \(g\beta^{2n-1}-1\), where \(g\) is a primitive root and so \(g^{\lambda-1}-1\) is divisible by \(\lambda\) and \(g^{\mu}+1\) is divisible by \(\lambda\). I also choose the primitive root, as is always possible, so that \(g^{\mu}+1\) contains the factor \(\lambda\) only \emph{once}. We then have
\[\begin{aligned} (g\beta^{2n-1}-1)\varphi(\beta^{2n-1})=&gg_{\lambda-2}-1+(gg_{\lambda-1}-g_1)\beta^{2n-1}+(gg_1-g_2)\beta^{2(2n-1)}+\ldots\\ &+(gg_{\lambda-3}-g_{\lambda-2})\beta^{(\lambda-2)(2n-1)}, \end{aligned}\]
and all the coefficients of this expression are now divisible by \(\lambda\), as is immediately clear from the congruence \(g_k\equiv g^{k}, \mo{\lambda}\). Now substitute \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu\) in turn in the expression \((g\beta^{2n-1}-1)\varphi(\beta^{2n-1})\) that is divisible by \(\lambda\), and form the product. We find that \((g^{\mu}+1)P\) is divisible by \(\lambda^{\mu}\), and since \(g^{\mu}+1\) contains the factor \(\lambda\) only once, \(P\) must contain the factor \(\lambda^{\mu-1}\). Now that we have proved that \(P\) is divisible by \(2^{\mu-1}\) and also by \(\lambda^{\mu-1}\), \(\frac{P}{(2\lambda)^{\mu-1}}\) really is an integer, as claimed.

In the class numbers of ideal complex numbers formed from periods, an essential difference appears between those whose periods contain an odd number of terms and those whose periods contain an even number. For when the periods contain an odd number of terms, the class number always consists of two integer factors of these different kinds, whereas in the expressions for the class number of ideal complex numbers formed from periods with an even number of terms, only one of these two factors occurs.

When there are only two periods, each consisting of \(\frac{1}{2}(\lambda-1)\) terms, formulas (39. and 40.) give the number of classes for the quadratic forms whose determinant is a prime equal to \(\lambda\), one for the positive determinant \(\lambda\), the other for that same determinant with a negative sign.

A very remarkable and simple relation between the class numbers of the ideal complex numbers formed from periods and the class number of those formed from the individual roots of the equation \(\alpha^{\lambda}=1\) is that the former are always exact divisors of the latter wherever they are not quite equal to it. It would be very difficult, in general, to derive this property from the expressions found for the class number; \NFolio{K34}{115}but it follows easily and directly from the definition of equivalence for ideal complex numbers. The only theorem we need is that the class number is always a definite finite number. Let \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{e-1}\) be \(e\) periods of \(f\) terms each, where \(ef=\lambda-1\), and let \(\varphi(\eta)\), \(\varphi_1(\eta)\), \(\varphi_2(\eta)\), \(\ldots\) \(\varphi_{h-1}(\eta)\) represent the \(h\) non-equivalent classes of the ideal complex numbers formed from these periods, with \(\varphi(\eta)\) denoting any such complex number of the first class, \(\varphi_1(\eta)\) any of the second class, and so on. Now since the ideal complex numbers formed from periods are all included among those formed from the individual roots of the equation \(\alpha^{\lambda}=1\), the classes represented by \(\varphi(\eta)\), \(\varphi_1(\eta)\), \(\ldots\) \(\varphi_{h-1}(\eta)\) must all occur among the different classes of these more general complex numbers, whose number we take to be \(H\). The first possibility is that apart from the \(h\) classes given by the ideal complex numbers formed from periods, there are no other classes at all for those formed from the individual roots of the equation \(\alpha^{\lambda}=1\), so that \(h=H\). But if this is not the case, let \(f(\alpha)\) be an ideal complex number that does not occur in the \(h\) classes in which \(\varphi(\eta)\), \(\varphi_1(\eta)\), \(\ldots\) \(\varphi_{h-1}(\eta)\) occur. Then, as is easy to show, \(f(\alpha)\varphi(\eta)\), \(f(\alpha)\varphi_1(\eta)\), \(f(\alpha)\varphi_2(\eta)\), \(\ldots\) \(f(\alpha)\varphi_{h-1}(\eta)\) belong only to classes that are equivalent neither to one another nor to the classes to which \(\varphi(\eta)\), \(\varphi_1(\eta)\), \(\varphi_2(\eta)\), \(\ldots\) \(\varphi_{h-1}(\eta)\) belong. First, if \(f(\alpha)\varphi_r(\eta)\) were equivalent to \(f(\alpha)\varphi_s(\eta)\), I would multiply both by the same multiplier \(F(\alpha)\), which makes \(F(\alpha)f(\alpha)\) an \emph{actual} complex number. It would then follow that \(\varphi_r(\eta)\) must be equivalent to \(\varphi_s(\eta)\), contrary to the assumption. If, further, \(f(\alpha)\varphi_r(\eta)\) were equivalent to \(\varphi_s(\eta)\), I would multiply both by a multiplier \(\Phi_r(\eta)\) that makes \(\Phi_r(\eta)\varphi_r(\eta)\) an actual complex number. It would then follow that \(f(\alpha)\) is equivalent to \(\Phi_r(\eta)\varphi_s(\eta)\), which is also contrary to the assumption, because if \(f(\alpha)\) were equivalent to an ideal complex number formed from the periods, it would already have to be included in the first \(h\) classes represented by \(\varphi(\eta)\), \(\varphi_1(\eta)\), \(\ldots\) \(\varphi_{h-1}(\eta)\). Thus a single ideal complex number not included in these \(h\) classes brings in a new group of \(h\) classes. In the same way a single ideal complex number not included in these \(2h\) classes brings in a whole third group of \(h\) classes, equivalent neither to one another nor to the preceding ones, so that there are \(3h\) classes; and this goes on \NFolio{K34}{116}until all \(H\) classes really have been exhausted. As we see from this, they can be exhausted only by an exact multiple of \(h\). Thus \(H\) is always a multiple of \(h\), or \(h\) is an exact divisor of \(H\), which was to be proved. In the same way we prove that if \(f'\) is a multiple of \(f\) and is also a divisor of \(\lambda-1\), the class number of the ideal complex numbers formed from periods of \(f'\) terms each is always an exact divisor of the class number for those formed from periods of \(f\) terms each.

Breslau, June 16, 1849.

\selectlanguage{english}\frenchspacing
\UnitStart{12}{PAPER 12}{12. Class number and units (1850)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 40 (1850), no.~7, pp.~117--129}
\PaperTitle{Two Special Investigations on the Class Number and on the Units of Complex Numbers Formed from \(\lambda\)th Roots of Unity.}
\NFolio{K35}{117}\Center{(By Dr. \Name{E. E. Kummer}, Professor in Breslau.)}
Having given the class number for the complex numbers formed from \(\lambda\)th roots of unity in the preceding paper, I now want to begin by answering the following question in full:

For which values of the prime \(\lambda\) is the class number of the ideal complex numbers formed from \(\lambda\)th roots of unity divisible by \(\lambda\), and for which is it not?

By equation \Go{en-eq-407-38}{(38.)} in the preceding paper, this class number is
\[H=\frac{P}{(2\lambda)^{\mu-1}}\cdot\frac{D}{\Delta}, \tag*{1.}\]
where the two factors of which it is composed, namely \(\frac{P}{(2\lambda)^{\mu-1}}\) and \(\frac{D}{\Delta}\), are each integers in their own right. We will therefore have to examine separately for the two factors whether \(H\) is divisible by \(\lambda\) or not. I begin with the factor \(\frac{P}{(2\lambda)^{\mu-1}}\), for which the equations
\[\begin{aligned} P&=\varphi(\beta)\varphi(\beta^{3})\varphi(\beta^{5})\ldots\varphi(\beta^{\lambda-2}),\\ \varphi(\beta)&=1+g_1\beta+g_2\beta^{2}+g_3\beta^{3}+\ldots+g_{\lambda-2}\beta^{\lambda-2}\text{ hold.} \end{aligned}\]
I multiply \(\varphi(\beta)\) by \(g\beta-1\), which gives
\[\begin{aligned} (g\beta-1)\varphi(\beta)=&gg_{\lambda-2}-1+(gg_{\lambda-1}-g_1)\beta+(gg_1-g_2)\beta^{2}+\ldots\\ &+(gg_{\lambda-3}-g_{\lambda-2})\beta^{\lambda-2}, \end{aligned}\]
and now, as already shown in the preceding paper, the coefficients of all the individual terms are divisible by \(\lambda\). So if we set
\[gg_{k-1}-g_k=\lambda b_k\]
and
\[b_0+b_1\beta+b_2\beta^{2}+\ldots+b_{\lambda-2}\beta^{\lambda-2}=\psi(\beta),\]
\NFolio{K35}{118}we get
\[(g\beta-1)\varphi(\beta)=\lambda\psi(\beta).\]
Replacing \(\beta\) by \(\beta^{3}\), \(\beta^{5}\), \(\ldots\) \(\beta^{\lambda-2}\) and forming the product, for which
\[(g\beta-1)(g\beta^{3}-1)(g\beta^{5}-1)\ldots(g\beta^{\lambda-2}-1)=g^{\mu}+1,\]
we get from this:
\[(g^{\mu}+1)P=\lambda^{\mu}\psi(\beta)\psi(\beta^{3})\psi(\beta^{5})\ldots\psi(\beta^{\lambda-2}).\]

It is well known that \(g^{\mu}+1\), since \(g\) is a primitive root for \(\lambda\) and \(\mu=\frac{1}{2}(\lambda-1)\), is divisible by \(\lambda\). So we can set \(g^{\mu}+1=\lambda G\), where \(G\) is an integer. It is also known that only in special cases, for particular values of the primitive root \(g\), can the expression \(g^{\mu}+1\) contain the factor \(\lambda\) twice or even more times. But if we choose the primitive root \(g\) so that this does not happen, as we always can, then \(G\) is not divisible by \(\lambda\). We thus get
\[2^{\mu-1}G\cdot\frac{P}{(2\lambda)^{\mu-1}}=\psi(\beta)\psi(\beta^{3})\psi(\beta^{5})\ldots\psi(\beta^{\lambda-2}). \tag*{2.}\]
Hence \(\frac{P}{(2\lambda)^{\mu-1}}\) can be divisible by \(\lambda\) only if the product \(\psi(\beta)\psi(\beta^{3})\ldots\psi(\beta^{\lambda-2})\) is divisible by \(\lambda\); conversely, if this product is divisible by \(\lambda\), then this first factor of the class number \(H\) really is divisible by \(\lambda\) as well. Now if, in place of the primitive root \(\beta\) of the equation \(\beta^{\lambda-1}=1\), we put the primitive congruence root \(g\) of the congruence \(g^{\lambda-1}\equiv 1, \mo{\lambda}\), then clearly
\[\psi(\beta)\psi(\beta^{3})\ldots\psi(\beta^{\lambda-2})\equiv\psi(g)\psi(g^{3})\ldots\psi(g^{\lambda-2}), \mo{\lambda}.\]
So if any one of the integer factors of the product \(\psi(g)\psi(g^{3})\ldots\psi(g^{\lambda-2})\) is divisible by \(\lambda\), then \(\frac{P}{(2\lambda)^{\mu-1}}\) must also be divisible by \(\lambda\); conversely, if none of the integer quantities \(\psi(g)\), \(\psi(g^{3})\), \(\ldots\) \(\psi(g^{\lambda-2})\) is divisible by \(\lambda\), then neither is \(\frac{P}{(2\lambda)^{\mu-1}}\) divisible by \(\lambda\). Thus for this first factor of the class number \(H\), everything depends on whether the congruence
\[b_0+b_1g^{2n-1}+b_2g^{2(2n-1)}+\ldots+b_{\lambda-2}g^{(\lambda-2)(2n-1)}\equiv 0, \mo{\lambda} \tag*{3.}\]
is satisfied for any one of the values \(n=1\), \(2\), \(\ldots\) \(\mu\), or for none of them. If we divide the congruence by \(g^{2n-1}\) and use the congruence \(g^{k}\equiv g_k, \mo{\lambda}\) to turn the exponents \(1\), \(2\), \(3\), \(\ldots\) \(\lambda-2\) into indices, \NFolio{K35}{119}the congruence takes the following equivalent form:
\[b_0g_{\lambda-2}^{2n-1}+b_1+b_2g_1^{2n-1}+b_3g_2^{2n-1}+\ldots+b_{\lambda-2}g_{\lambda-3}^{2n-1}\equiv 0, \mo{\lambda}.\]
Now from the definition of the coefficients \(b_k\), namely
\[\lambda b_k=gg_{k-1}-g_k,\]
it follows at once that, first, \(b_k=0\) for all values of \(g_{k-1}\) between \(0\) and \(\frac{\lambda}{g}\), and then \(b_k=1\) for all values of \(g_{k-1}\) between \(\frac{\lambda}{g}\) and \(\frac{2\lambda}{g}\), or, in general, \(b_k=s\) for all values of \(g_{k-1}\) between \(\frac{s\lambda}{g}\) and \(\frac{(s+1)\lambda}{g}\). If we let \(t_s\) denote the greatest integer contained in \(\frac{s\lambda}{g}\), then by collecting the terms for which the coefficients \(b_k\) have the same value, we can write the congruence above as follows:
\[\left\{\begin{aligned} &+1\left((t_1+1)^{2n-1}+(t_1+2)^{2n-1}+\ldots+t_2^{2n-1}\right)\\ &+2\left((t_2+1)^{2n-1}+(t_2+2)^{2n-1}+\ldots+t_3^{2n-1}\right)\\ \hdotsfor{2}\\ &+(g-1)\left((t_{g-1}+1)^{2n-1}+(t_{g-1}+2)^{2n-1}+\ldots+(\lambda-1)^{2n-1}\right)\equiv 0, \mo{\lambda}. \end{aligned}\right. \tag*{4.}\]
This in turn is easily put into the following form:
\[\left\{\begin{aligned} &(t_1+1)^{2n-1}+(t_1+2)^{2n-1}+\ldots+(\lambda-1)^{2n-1}\\ &+(t_2+1)^{2n-1}+(t_2+2)^{2n-1}+\ldots+(\lambda-1)^{2n-1}\\ \hdotsfor{2}\\ &+(t_{g-1}+1)^{2n-1}+(t_{g-1}+2)^{2n-1}+\ldots+(\lambda-1)^{2n-1}\equiv 0, \mo{\lambda}. \end{aligned}\right. \tag*{5.}\]
Finally, subtracting the congruence
\[1^{2n-1}+2^{2n-1}+3^{2n-1}+\ldots+(\lambda-1)^{2n-1}\equiv 0, \mo{\lambda}\]
from each line of this congruence and reversing all the signs gives
\[\EqKey{en-eq-423-6}\left\{\begin{aligned} &1^{2n-1}+2^{2n-1}+3^{2n-1}+\ldots+t_1^{2n-1}\\ &+1^{2n-1}+2^{2n-1}+3^{2n-1}+\ldots+t_2^{2n-1}\\ \hdotsfor{2}\\ &+1^{2n-1}+2^{2n-1}+3^{2n-1}+\ldots+t_{g-1}^{2n-1}\equiv 0, \mo{\lambda}. \end{aligned}\right. \tag*{6.}\]

I now use the following familiar polynomial:
\[X(x)=\frac{x^{2n}}{\Pi 2n}-\frac{x^{2n-1}}{2\Pi 2n-1\cdot \Pi 1}+\frac{B_1x^{2n-2}}{\Pi 2n-2\cdot \Pi 2}-\ldots\frac{(-1)^{n}B_{n-1}x^{2}}{\Pi 2\cdot \Pi 2n-2}, \tag*{7.}\]
\NFolio{K35}{120}in which \(B_1\), \(B_2\), \(\ldots\) \(B_{n-1}\) are the \Name{Bernoulli} numbers and \(\Pi r=1\cdot 2\cdot 3\ldots r\). This function \(X(x)\), when \(x\) is an integer, gives the sum of the series \(1^{2n-1}+2^{2n-1}+3^{2n-1}+\ldots+(x-1)^{2n-1}\) divided by \(\Pi(2n-1)\); we can therefore use it to write congruence \Go{en-eq-423-6}{(6.)} as follows:
\[\EqKey{en-eq-424-8}X(t_1+1)+X(t_2+1)+\ldots+X(t_{g-1}+1)\equiv 0, \mo{\lambda}. \tag*{8.}\]
Now since \(t_s\) is the greatest integer contained in \(\frac{s\lambda}{g}\), we can set
\[t_s=\frac{s\lambda-r_s}{g},\]
where \(r_s\) is positive and less than \(g\). This gives the following equivalent form of congruence \Go{en-eq-424-8}{(8.)}:
\[\EqKey{en-eq-424-9}X\left(\frac{\lambda-r_1+g}{g}\right)+X\left(\frac{2\lambda-r_2+g}{g}\right)+\ldots+X\left(\frac{(g-1)\lambda-r_{g-1}+g}{g}\right)\equiv 0, \mo{\lambda}. \tag*{9.}\]
The numbers \(r_1\), \(r_2\), \(\ldots\) \(r_{g-1}\) coincide, though not necessarily in the same order, with the numbers \(1\), \(2\), \(3\), \(\ldots\) \(g-1\). For they all lie between \(0\) and \(g\) and are all different from one another: if \(r_k=r_h\), we would also have \(t_k\equiv t_h, \mo{\lambda}\), which is impossible because \(t_k\) and \(t_h\) are both less than \(\lambda\). If we now drop the multiples of the modulus \(\lambda\) from congruence \Go{en-eq-424-9}{(9.)} and replace the numbers \(r_1\), \(r_2\), \(\ldots\) \(r_{g-1}\) by the numbers \(1\), \(2\), \(3\), \(\ldots\) \(g-1\), the congruence takes the following simpler form:
\[\EqKey{en-eq-424-10}X\left(\frac{1}{g}\right)+X\left(\frac{2}{g}\right)+\ldots+X\left(\frac{g-1}{g}\right)\equiv 0, \mo{\lambda}. \tag*{10.}\]
This congruence does contain fractions, but since the modulus \(\lambda\) occurs in none of the denominators, the fractions can at once be reduced to integers and so cause no trouble.

Among the other remarkable properties of the function \(X(x)\) is that it can be expanded in the following infinite series:
\[X(x)=\frac{(-1)^{n}B_n}{\Pi 2n}-\frac{(-1)^{n}2}{(2\pi)^{2n}}\left(\frac{\cos 2x\pi}{1^{2n}}+\frac{\cos 4x\pi}{2^{2n}}+\frac{\cos 6x\pi}{3^{2n}}+\ldots\right), \tag*{11.}\]
valid from \(x=0\) to \(x=1\). Substituting \(x=0\), \(\frac{1}{g}\), \(\frac{2}{g}\), \(\ldots\) \(\frac{g-1}{g}\) in this expression in turn and adding (bearing in mind that \(X(0)=0\), and also that the sum
\[1+\cos\frac{2k\pi}{g}+\cos\frac{4k\pi}{g}+\ldots+\cos\frac{2(g-1)k\pi}{g}\]
is in general zero and, when \(k\) is a multiple of \(g\), equals \(g\)), \NFolio{K35}{121}we get
\[\begin{aligned} &X\left(\frac{1}{g}\right)+X\left(\frac{2}{g}\right)+\ldots+X\left(\frac{g-1}{g}\right)\\ &=\frac{(-1)^{n}gB_n}{\Pi 2n}-\frac{(-1)^{n}2g}{(2\pi)^{2n}}\left(\frac{1}{g^{2n}}+\frac{1}{(2g)^{2n}}+\frac{1}{(3g)^{2n}}+\ldots\text{ in inf.}\right). \end{aligned}\]
But it is well known that
\[1+\frac{1}{2^{2n}}+\frac{1}{3^{2n}}+\ldots\text{ in inf.}=\frac{(2\pi)^{2n}B_n}{2\Pi 2n},\]
so we have
\[X\left(\frac{1}{g}\right)+X\left(\frac{2}{g}\right)+\ldots+X\left(\frac{g-1}{g}\right)=\frac{(-1)^{n}gB_n}{\Pi 2n}-\frac{(-1)^{n}gB_n}{g^{2n}\Pi 2n},\]
and finally
\[\EqKey{en-eq-425-12}X\left(\frac{1}{g}\right)+X\left(\frac{2}{g}\right)+\ldots+X\left(\frac{g-1}{g}\right)=\frac{(-1)^{n}(g^{2n}-1)B_n}{g^{2n-1}\Pi 2n}. \tag*{12.}\]

The congruence that determines, by whether it holds or fails, whether the first factor of the class number, namely \(\frac{P}{(2\lambda)^{\mu-1}}\), is divisible by \(\lambda\) or not has now taken the following form:
\[\EqKey{en-eq-426-13}\frac{(g^{2n}-1)B_n}{g^{2n-1}\Pi 2n}\equiv 0, \mo{\lambda}. \tag*{13.}\]
The denominator, not being divisible by the modulus \(\lambda\), can be dropped at once. Moreover, \(g^{2n}-1\) is not divisible by \(\lambda\) either for the values \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\); for these values, then, the congruence condition simply becomes
\[\EqKey{en-eq-426-14}B_n\equiv 0, \mo{\lambda}. \tag*{14.}\]
The case \(n=\mu\) requires separate consideration, because in this case congruence \Go{en-eq-426-13}{(13.)} takes the form \(\frac{0}{0}\), on account of the factor \(\lambda\) contained both in \(g^{2\mu}-1\) and in the denominator of the \(\mu\)th \Name{Bernoulli} number \(B_{\mu}\). For this case I express the \(\mu\)th \Name{Bernoulli} number in terms of the earlier ones by the familiar formula:
\[B_{\mu}=\frac{\Pi 2\mu B_{\mu-1}}{2^{2}\Pi 3\Pi 2\mu-2}-\frac{\Pi 2\mu B_{\mu-2}}{2^{4}\Pi 5\Pi 2\mu-4}+\ldots+\frac{(-1)^{\mu}}{2^{2\mu}(2\mu+1)}+\frac{(-1)^{\mu+1}}{2^{2\mu}}.\]
In this formula just one term, the next to last, contains the factor \(2\mu+1=\lambda\) in the denominator; all the other terms are fractions in whose denominators \(\lambda\) does not occur as a factor. If we imagine them all combined in a single fraction \(\frac{M}{N}\), where \(N\) is not divisible by \(\lambda\), we get
\[B_{\mu}=\frac{(-1)^{\mu}}{2^{2\mu}\lambda}+\frac{M}{N}.\]
\NFolio{K35}{122}If we further set \(g^{2\mu}-1=\lambda K\), where \(K\) is not itself divisible by \(\lambda\), because we have already decided always to choose \(g\) so that \(g^{\mu}+1\), and hence also \(g^{2\mu}-1\), contains the factor \(\lambda\) only once, then equation \Go{en-eq-425-12}{(12.)} gives, for the case \(n=\mu\):
\[X\left(\frac{1}{g}\right)+X\left(\frac{2}{g}\right)+\ldots+X\left(\frac{g-1}{g}\right)=\frac{(-1)^{\mu}K}{g^{2\mu-1}\Pi 2\mu}\left(\frac{(-1)^{\mu}}{2^{2\mu}}+\frac{\lambda M}{N}\right).\]
The congruence condition \Go{en-eq-424-10}{(10.)} thus gives in this case
\[\frac{K}{2^{2\mu}g^{2\mu-1}\Pi 2\mu}\equiv 0, \mo{\lambda};\]
and since \(K\) is not divisible by \(\lambda\), this congruence does not hold. The congruence condition above is therefore never satisfied in the case \(n=\mu\), and everything depends solely on whether or not congruence \Go{en-eq-426-14}{(14.)}, namely \(B_n\equiv 0, \mo{\lambda}\), holds for any one of the values \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\).

Our result, then, is the following proposition:

The first factor \(\frac{P}{(2\lambda)^{\mu-1}}\) of the class number \(H\) is divisible by \(\lambda\) if \(\lambda\) is a prime that occurs as a factor of the numerator of one of the first \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli} numbers; for all other primes \(\lambda\), this factor is not divisible by \(\lambda\).

It remains to examine under what conditions the second factor of the class number \(H\), namely \(\frac{D}{\Delta}\), is divisible by \(\lambda\) and under what conditions it is not. Fortunately, for this we do not need to know the fundamental units contained in \(\Delta\), which in each particular case can be found only with the greatest effort; we need only their definition. If we have a system of \(\mu-1\) \emph{independent} units, which in general are not the fundamental units themselves, we get all units by raising these to powers whose exponents may also be rational fractions and multiplying the resulting powers together. The system
\[e(\alpha), e(\alpha^{g}), e(\alpha^{g^{2}})\ldots e(\alpha^{g^{\mu-2}})\]
contained in \(D\) is just such a system of independent units. If, then, we set
\[\left\{\begin{aligned} \varepsilon_1(\alpha)&=e(\alpha)^{r_1^{1}}\cdot e(\alpha^{g})^{r_2^{1}}\ldots e(\alpha^{g^{\mu-2}})^{r_{\mu-1}^{1}}\\ \varepsilon_2(\alpha)&=e(\alpha)^{r_1^{2}}\cdot e(\alpha^{g})^{r_2^{2}}\ldots e(\alpha^{g^{\mu-2}})^{r_{\mu-1}^{2}}\\ \hdotsfor{2}\\ \varepsilon_{\mu-1}(\alpha)&=e(\alpha)^{r_1^{\mu-1}}\cdot e(\alpha^{g})^{r_2^{\mu-1}}\ldots e(\alpha^{g^{\mu-2}})^{r_{\mu-1}^{\mu-1}}, \end{aligned}\right. \tag*{15.}\]
\NFolio{K35}{123}with the fractional exponents \(r_h^{k}\) with two indices chosen so that \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\), \(\ldots\) \(\varepsilon_{\mu-1}(\alpha)\) really are integral complex units, then these units are fundamental units if the determinant of the fractional exponents, namely \(\sum\pm r_1^{1}r_2^{2}\ldots r_{\mu-1}^{\mu-1}\), has the least possible value without being zero. Now suppose that the exponents \(r_h^{k}\) have in fact been chosen to meet this condition, so that \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\), \(\ldots\) \(\varepsilon_{\mu-1}(\alpha)\) are genuine fundamental units. Taking logarithms, we have
\[l\varepsilon_k(\alpha)=r_1^{k}le(\alpha)+r_2^{k}le(\alpha^{g})+\ldots+r_{\mu-1}^{k}le(\alpha^{g^{\mu-2}}). \tag*{16.}\]
Now \(\Delta\) denotes the determinant of the quantities \(l\varepsilon_1(\alpha)\), \(l\varepsilon_2(\alpha)\), \(\ldots\) \(l\varepsilon_{\mu-1}(\alpha)\) and of those obtained from them by replacing \(\alpha\) by \(\alpha^{g}\), \(\alpha^{g^{2}}\), \(\ldots\) \(\alpha^{g^{\mu-2}}\). Likewise, \(D\) denotes the determinant of the quantities \(le(\alpha)\), \(le(\alpha^{g})\), \(\ldots\) \(le(\alpha^{g^{\mu-2}})\) and of those obtained from them by replacing \(\alpha\) by \(\alpha^{g}\), \(\alpha^{g^{2}}\), \(\ldots\) \(\alpha^{g^{\mu-2}}\). So by a familiar theorem on determinants we have
\[\Delta=D\cdot \sum\pm r_1^{1}r_2^{2}\ldots r_{\mu-1}^{\mu-1},\]
and hence
\[\frac{D}{\Delta}=\frac{1}{\sum\pm r_1^{1}r_2^{2}\ldots r_{\mu-1}^{\mu-1}}. \tag*{17.}\]
Now if we put the rational fractions \(r_1^{k}\), \(r_2^{k}\), \(\ldots\) \(r_{\mu-1}^{k}\) that occur as exponents in one and the same fundamental unit \(\varepsilon_k(\alpha)\) over a common denominator, choosing the least possible one, which we may call \(n_k\), then in general we can set
\[r_h^{k}=\frac{m_h^{k}}{n_k},\]
where \(m_h^{k}\) and \(n_k\) are integers such that \(n_k\) has no factor in common with all of \(m_1^{k}\), \(m_2^{k}\), \(\ldots\) \(m_{\mu-1}^{k}\). This gives
\[\frac{D}{\Delta}=\frac{n_1n_2\ldots n_{\mu-1}}{\sum\pm m_1^{1}m_2^{2}\ldots m_{\mu-1}^{\mu-1}}. \tag*{18.}\]
Thus \(\frac{D}{\Delta}\) can contain the factor \(\lambda\) only if one of the integers \(n_1\), \(n_2\), \(\ldots\) \(n_{\mu-1}\) is divisible by \(\lambda\), hence only if an equation of the following form holds:
\[\varepsilon(\alpha)^{n}=e(\alpha)^{m_1}\cdot e(\alpha^{g})^{m_2}\ldots e(\alpha^{g^{\mu-2}})^{m_{\mu-1}}, \tag*{19.}\]
\NFolio{K35}{124}in which \(n\) is divisible by \(\lambda\), but \(m_1\), \(m_2\), \(\ldots\) \(m_{\mu-1}\) are not all divisible by \(\lambda\). Now the \(\lambda\)th power of any complex integer is always congruent to a real integer for the modulus \(\lambda\), so we also have \(\varepsilon(\alpha)^{n}\equiv c, \mo{\lambda}\), where \(c\) denotes a real integer. Thus
\[\EqKey{en-eq-429-20}e(\alpha)^{m_1}\cdot e(\alpha^{g})^{m_2}\ldots e(\alpha^{g^{\mu-2}})^{m_{\mu-1}}\equiv c, \mo{\lambda} \tag*{20.}\]
must hold if \(\frac{D}{\Delta}\) is to contain the factor \(\lambda\), and \(m_1\), \(m_2\), \(\ldots\) \(m_{\mu-1}\) are not all divisible by \(\lambda\). To find the condition under which such a congruence can hold, I turn it into the equation
\[e(\alpha)^{m_1}\cdot e(\alpha^{g})^{m_2}\ldots e(\alpha^{g^{\mu-2}})^{m_{\mu-1}}=c+\lambda\varphi(\alpha), \tag*{21.}\]
in which \(\varphi(\alpha)\) denotes a complex integer. By familiar principles, an equation of this kind between complex integers, holding for every value of \(\alpha\) that satisfies the equation \(1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0\), always implies one holding for any value of \(x\) if we replace \(\alpha\) by \(x\) and add a term of the form \((1+x+x^{2}+\ldots+x^{\lambda-1})\psi(x)\). Accordingly, we get the following equation valid for any value of the variable \(x\):
\[\begin{aligned} &e(x)^{m_1}\cdot e(x^{g})^{m_2}\ldots e(x^{g^{\mu-2}})^{m_{\mu-1}}\\ &=c+\lambda\varphi(x)+(1+x+x^{2}+\ldots+x^{\lambda-1})\psi(x). \end{aligned} \tag*{22.}\]
I now take the logarithmic derivatives of both sides, denoting \(\frac{de(x)}{dx}\) by \(e'(x)\), multiply by \(x\), and then restore \(x\) to its particular value \(x=\alpha\). This gives
\[\begin{aligned} &m_1\frac{\alpha e'(\alpha)}{e(\alpha)}+m_2g\frac{\alpha^{g}e'(\alpha^{g})}{e(\alpha^{g})}+\ldots+m_{\mu-1}g^{\mu-2}\frac{\alpha^{g^{\mu-2}}e'(\alpha^{g^{\mu-2}})}{e(\alpha^{g^{\mu-2}})}\\ &=\frac{\lambda\alpha\varphi'(\alpha)+(\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1})\psi(\alpha)}{c+\lambda\varphi(\alpha)}. \end{aligned} \tag*{23.}\]
The denominators in this equation are all complex units, so it contains essentially only complex integers. I turn it back into a congruence for the modulus \(\lambda\) by dropping multiples of \(\lambda\). In doing so, I put the complex number \(\psi(\alpha)\) in the form \(a+(1-\alpha)f(\alpha)\), where \(a\) is a real integer, and note that
\[(1-\alpha)(\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1})=-\lambda,\]
so that
\[(\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1})\psi(\alpha)\equiv(\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1})a\]
\NFolio{K35}{125}for the modulus \(\lambda\). Finally, I choose the integer \(M\) so that \(2cM\equiv a, \mo{\lambda}\), and for brevity set
\[\frac{2\alpha e'(\alpha)}{e(\alpha)}=F(\alpha).\]
Then we have
\[\EqKey{en-eq-429-24}\begin{aligned} &m_1F(\alpha)+m_2gF(\alpha^{g})+\ldots+m_{\mu-1}g^{\mu-2}F(\alpha^{g^{\mu-2}})\\ &\equiv M(\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1}) \end{aligned} \tag*{24.}\]
for the modulus \(\lambda\). I now expand the complex integer \(F(\alpha)\). We have
\[e(x)=\sqrt{\left(\frac{(1-x^{g})(1-x^{-g})}{(1-x)(1-x^{-1})}\right)},\]
so
\[\frac{e'(x)}{e(x)}=\frac{x^{-1}(1+x)}{2(1-x)}-\frac{gx^{-1}(1+x^{g})}{2(1-x^{g})},\]
and hence
\[F(\alpha)=\frac{2\alpha e'(\alpha)}{e(\alpha)}=\frac{1+\alpha}{1-\alpha}-\frac{g(1+\alpha^{g})}{1-\alpha^{g}}.\]
From the equation already used above,
\[(1-\alpha)(\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1})=-\lambda,\]
we now have
\[\frac{1}{1-\alpha}=\frac{-(\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1})}{\lambda},\]
and on multiplying by \(1+\alpha\),
\[\frac{1+\alpha}{1-\alpha}=\frac{-(\lambda+2\alpha+4\alpha^{2}+6\alpha^{3}+\ldots+2(\lambda-1)\alpha^{\lambda-1})}{\lambda}.\]
If we replace the numbers \(1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\) in the coefficients by \(1\), \(g\), \(g_2\), \(\ldots\) \(g_{\lambda-2}\), which are the same numbers, though not necessarily in the same order, and replace them in the exponents by the powers \(1\), \(g\), \(g^{2}\), \(\ldots\) \(g^{\lambda-2}\), this can also be written as
\[\frac{1+\alpha}{1-\alpha}=\frac{-(\lambda+2\alpha+2g_1\alpha^{g}+2g_2\alpha^{g^{2}}+\ldots+2g_{\lambda-2}\alpha^{g^{\lambda-2}})}{\lambda}.\]
If we now replace \(\alpha\) by \(\alpha^{g}\) and multiply by \(g\), we also have
\[\frac{g(1+\alpha^{g})}{1-\alpha^{g}}=\frac{-(g\lambda+2g\alpha^{g}+2gg_1\alpha^{g^{2}}+\ldots+2gg_{\lambda-2}\alpha^{g^{\lambda-1}})}{\lambda}.\]
Subtracting this equation from the preceding one gives
\[F(\alpha)=g-1+\frac{2(gg_{\lambda-2}-1)}{\lambda}\alpha+\frac{2(g-g_1)}{\lambda}\alpha^{g}+\ldots+\frac{2(gg_{\lambda-3}-g_{\lambda-2})}{\lambda}\alpha^{g^{\lambda-2}}.\]
The same coefficients already occurred in the first part of our investigation, \NFolio{K35}{126}where we denoted them by \(b_0\), \(b_1\), \(b_2\), \(\ldots\) \(b_{\lambda-2}\). If we accordingly use the same symbols here, setting in general
\[gg_{k-1}-g_k=\lambda b_k,\]
then
\[F(\alpha)=g-1+2b_0\alpha+2b_1\alpha^{g}+2b_2\alpha^{g^{2}}+\ldots+2b_{\lambda-2}\alpha^{g^{\lambda-2}}. \tag*{25.}\]
If we further set
\[2b_k+1-g=c_k\]
and note that \(c_{k+\mu}=-c_k\), since \(b_{k+\mu}+b_k=g-1\), the expansion of \(F(\alpha)\) takes the following form:
\[F(\alpha)=c(\alpha-\alpha^{-1})+c_1(\alpha^{g}-\alpha^{-g})+\ldots+c_{\mu-1}(\alpha^{g^{\mu-1}}-\alpha^{-g^{\mu-1}}). \tag*{26.}\]
Substituting this expansion and the expansions for \(F(\alpha^{g})\), \(F(\alpha^{g^{2}})\), \(\ldots\) \(F(\alpha^{g^{\mu-2}})\) derived from it into congruence \Go{en-eq-429-24}{(24.)}, and comparing the coefficients of the individual terms, we get the following \(\mu\) congruences:
\[\left\{\begin{aligned} m_1c-m_2gc_{\mu-1}-m_3g^{2}c_{\mu-2}-\ldots-m_{\mu-1}g^{\mu-2}c_2&\equiv M\\ m_1c_1+m_2gc-m_3g^{2}c_{\mu-1}-\ldots-m_{\mu-1}g^{\mu-2}c_3&\equiv gM\\ \hdotsfor{2}\\ m_1c_{\mu-1}+m_2gc_{\mu-2}+m_3g^{2}c_{\mu-3}+\ldots+m_{\mu-1}g^{\mu-2}c_1&\equiv g^{\mu-1}M. \end{aligned}\right. \tag*{27.}\]
To eliminate \(M\), I multiply these congruences in turn by \(1\), \(g^{2n-1}\), \(g^{2(2n-1)}\), \(\ldots\) \(g^{(\mu-1)(2n-1)}\) and add them. The right-hand side then gives
\[1+g^{2n}+g^{4n}+\ldots+g^{2(\mu-1)n}\equiv 0, \mo{\lambda},\]
for each of the values \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\). So the right-hand side of this congruence vanishes for all those values of \(n\), while the left-hand side splits of its own accord into a product of two factors, and we get
\[\EqKey{en-eq-429-28}\begin{aligned} &(m_1+m_2g^{2n}+m_3g^{4n}+\ldots+m_{\mu-1}g^{2(\mu-2)n})\\ &\times(c+c_1g^{2n-1}+c_2g^{2(2n-1)}+\ldots+c_{\mu-1}g^{(\mu-1)(2n-1)})\equiv 0. \end{aligned} \tag*{28.}\]
This is the condition that must be satisfied for all values \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\) if \(\frac{D}{\Delta}\) is to contain the factor \(\lambda\). Now if the factor \(c+c_1g^{2n-1}+c_2g^{2(2n-1)}+\ldots+c_{\mu-1}g^{(\mu-1)(2n-1)}\) is divisible by \(\lambda\) for none of the values of \(n\), then the other factor must be congruent to zero for every value. So the following system of congruences must hold:
\[\left\{\begin{aligned} m_1+m_2g^{2}+m_3g^{4}+\ldots+m_{\mu-1}g^{2(\mu-2)}&\equiv 0\\ m_1+m_2g^{4}+m_3g^{8}+\ldots+m_{\mu-1}g^{4(\mu-2)}&\equiv 0\\ \hdotsfor{2}\\ m_1+m_2g^{2(\mu-1)}+m_3g^{4(\mu-1)}+\ldots+m_{\mu-1}g^{(\mu-2)(2\mu-2)}&\equiv 0 \end{aligned}\right\} \mo{\lambda}. \tag*{29.}\]
\NFolio{K35}{127}The determinant of this system of linear congruences is not congruent to zero, since, as we know, it is composed entirely of factors of the form \(g^{2k}-g^{2h}\), in which \(h\) and \(k\) are less than \(\mu-1\) and different from one another. Thus none of these congruences is identical with the others or already contained in them. So these congruences can be satisfied only if all the quantities \(m_1\), \(m_2\), \(\ldots\) \(m_{\mu-1}\) are individually congruent to zero for the modulus \(\lambda\), contrary to the assumption. So the other factor of congruence \Go{en-eq-429-28}{(28.)} must be congruent to zero for at least one of the values \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\) if \(\frac{D}{\Delta}\) is to be divisible by \(\lambda\). We must therefore have
\[c+c_1g^{2n-1}+c_2g^{2(2n-1)}+\ldots+c_{\mu-1}g^{(\mu-1)(2n-1)}\equiv 0, \mo{\lambda}. \tag*{30.}\]
Using the equation \(c_{k+\mu}=-c_k\) and the congruence \(g^{k+\mu}\equiv-g^{k}, \mo{\lambda}\), we can also double the number of terms, so that
\[c+c_1g^{2n-1}+c_2g^{2(2n-1)}+\ldots+c_{\lambda-2}g^{(\lambda-2)(2n-1)}\equiv 0\]
can be taken as the congruence that must be satisfied if \(\frac{D}{\Delta}\) is to be divisible by \(\lambda\). If we add to it the congruence
\[(g-1)(1+g^{2n-1}+g^{2(2n-1)}+\ldots+g^{(\lambda-2)(2n-1)})\equiv 0,\]
put back the symbol \(2b_k\) for \(c_k+g-1\), and divide by \(2\), we finally have the congruence in the form
\[b_0+b_1g^{2n-1}+b_2g^{2(2n-1)}+\ldots+b_{\lambda-2}g^{(\lambda-2)(2n-1)}\equiv 0, \mo{\lambda}. \tag*{31.}\]
But this is the congruence already examined in full above, which, as we showed, holds only if \(\lambda\) is one of the primes that occur as a factor of the numerator of one of the first \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli} numbers. The result of this second part of our investigation is therefore as follows:

The second factor \(\frac{D}{\Delta}\) of the class number \(H\) can be divisible by \(\lambda\) only if the first factor \(\frac{P}{(2\lambda)^{\mu-1}}\) is also divisible by \(\lambda\).

\noindent This does not prove the converse, and I suspect that the converse does not hold at all. Putting this result together with the previous one, we have the following theorem:

The number of all non-equivalent classes of the ideal complex numbers formed from \(\lambda\)th roots of unity is divisible by \(\lambda\) if \(\lambda\) is a prime that occurs as a factor in the numerator of one of the first \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli} numbers; for all other primes \(\lambda\) this class number is not divisible by \(\lambda\).

\ShortRule
\NFolio{K35}{128}The second investigation I want to carry out here is to examine the question:

Under what conditions can a complex unit be congruent to a real integer for the modulus \(\lambda\) without being a \(\lambda\)th power of another complex unit?

Let the unit to be examined be
\[E(\alpha)=\pm\alpha^{k}e(\alpha)^{\frac{m_1}{n}}\cdot e(\alpha^{g})^{\frac{m_2}{n}}\ldots e(\alpha^{g^{\mu-2}})^{\frac{m_{\mu-1}}{n}},\]
a form that includes all possible units. The condition \(E(\alpha)\equiv c, \mo{\lambda}\), where \(c\) is a real integer, also gives \(E(\alpha^{-1})\equiv c\), and thus also \(E(\alpha)\equiv E(\alpha^{-1})\), from which \(\alpha^{k}=\alpha^{-k}\) follows. So we must have \(\alpha^{k}=1\), and on raising to the \(n\)th power, since \(E(\alpha)\equiv c\), we get
\[c^{n}\equiv\pm e(\alpha)^{m_1}\cdot e(\alpha^{g})^{m_2}\ldots e(\alpha^{g^{\mu-2}})^{m_{\mu-1}}, \mo{\lambda}.\]
This congruence is exactly the same as congruence \Go{en-eq-429-20}{(20.)}, which we have already examined in full above, and we know that if \(\lambda\) is a prime that does not occur as a factor in the numerators of the first \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli} numbers, then such a congruence cannot hold without \(m_1\), \(m_2\), \(\ldots\) \(m_{\mu-1}\) all being divisible by \(\lambda\). In that case \(E(\alpha)^{n}\) is therefore equal to a \(\lambda\)th power of a unit, and \(n\) is not divisible by \(\lambda\), since the denominator \(n\) is to have no factor in common with all the numerators \(m_1\), \(m_2\), \(\ldots\) \(m_{\mu-1}\). But if \(E(\alpha)^{n}\) is equal to a \(\lambda\)th power and \(n\) is not divisible by \(\lambda\), it follows easily that \(E(\alpha)\) must itself be a \(\lambda\)th power. Indeed, choose the two numbers \(s\) and \(t\) so that \(ns-\lambda t=1\), and raise \(E(\alpha)^{n}\) to the \(s\)th power. Then \(E(\alpha)^{ns}=E(\alpha)^{\lambda t+1}=E(\alpha)^{\lambda t}\cdot E(\alpha)\) is likewise equal to a \(\lambda\)th power of a unit. This proves the following theorem:

If \(\lambda\) is a prime that does not occur as a factor of the numerator of any of the first \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli} numbers, then every complex unit formed from \(\lambda\)th roots of unity that is congruent to a real integer for the modulus \(\lambda\) is a \(\lambda\)th power of another complex unit.

\noindent This is enough to answer the question posed, for it is not our purpose to examine how far the converse of this theorem is also true.

\NFolio{K35}{129}These investigations show that the complex numbers formed from \(\lambda\)th roots of unity differ in their deeper properties in ways that are not insignificant, depending on whether or not \(\lambda\) is a prime that occurs as a factor in the numerator of one of the first \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli} numbers. I have had occasion to notice these differences in other investigations of these complex numbers as well. Using the known numerical values of the first \Name{Bernoulli} numbers, I have tested all primes up to \(\lambda=43\) in this respect, and found only one among them that occurs as a factor in the numerator of one of the first \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli} numbers, namely \(\lambda=37\), since \(37\) is a factor of the numerator of the 16th \Name{Bernoulli} number, whereas the primes \(\lambda=3\), \(5\), \(7\), \(11\), \(13\), \(17\), \(19\), \(23\), \(29\), \(31\), \(41\), \(43\) do not have this property. On the whole, this particular kind seems rather sparsely distributed in the sequence of all primes, so that it might reasonably be treated as merely an exception.

Breslau, June 18, 1849.

\selectlanguage{english}\frenchspacing
\UnitStart{13}{PAPER 13}{13. General proof of Fermat’s theorem (1850)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 40 (1850), no.~8, pp.~130--138}
\PaperTitle{General Proof of Fermat's Theorem That the Equation \(x^{\lambda}+y^{\lambda}=z^{\lambda}\) Has No Solution in Integers, for All Exponents \(\lambda\) That Are Odd Primes and Do Not Occur as Factors in the Numerators of the First \(\frac{1}{2}(\lambda-3)\) Bernoulli Numbers.}
\NFolio{K36}{130}\Center{(By Mr. \Name{E. E. Kummer}, Professor in Breslau.)}
In the preceding papers we have brought the theory of complex numbers to the point where, with its help, the proof of Fermat's theorem can be carried out easily and surely, if not yet in full generality, then at least for all the powers whose exponents satisfy the condition stated in the title. Since it makes little difference here whether we take \(x\), \(y\), \(z\) to be merely real integers or, more generally, complex numbers formed from \(\lambda\)th roots of unity, we will give the proof for complex numbers right away. Let the equation to be examined, then, be
\[\EqKey{en-eq-442-1}u^{\lambda}+v^{\lambda}+w^{\lambda}=0, \tag*{1.}\]
where \(u\), \(v\) and \(w\) denote actual complex numbers. Let \(\lambda\) further be a prime that does not occur as a factor of the numerator of any of the first \(\frac{1}{2}(\lambda-3)\) Bernoulli numbers. Under this assumption, the complex numbers that occur here have, by the theorems proved in the preceding paper, first, the property that the number of all non-equivalent classes is not divisible by \(\lambda\). From this we immediately draw the following consequence, which matters for the proof to come: a \(\lambda\)th power of an \emph{ideal} complex number can never become actual here, or, in other words, if a \(\lambda\)th power of a complex number is equal to an \emph{actual} one, then the complex number itself must be actual (see paper No. 16, vol. 35, p. \Go{en-f-K27-356}{356} of this journal). Second, under this assumption, by the last theorem of the preceding paper, every complex unit that is congruent to a real integer \NFolio{K36}{131}for the modulus \(\lambda\) is always a \(\lambda\)th power of another unit. That the complex numbers \(u\), \(v\) and \(w\) are taken so that the three do not have a common factor, and that therefore no two of them may have a common factor either, goes without saying.

The proof that equation \Go{en-eq-442-1}{(1.)} is impossible falls into two parts, the first dealing with the case in which none of the three complex numbers \(u\), \(v\) and \(w\) has the factor \(1-\alpha\), and the second with the case in which one of them is divisible by \(1-\alpha\).

First, suppose that in the equation
\[u^{\lambda}+v^{\lambda}+w^{\lambda}=0\]
none of the complex numbers \(u\), \(v\), \(w\) is divisible by \(1-\alpha\). Since only the \(\lambda\)th powers of \(u\), \(v\), \(w\) occur in the given equation, we can multiply these complex numbers by arbitrary \(\lambda\)th roots of unity. We can therefore put \(\alpha^{h}u\) in place of \(u\), where \(h\) is an arbitrary integer that, as is easy to show, can always be chosen so that \(\alpha^{h}u\) takes the form \(a+(1-\alpha)^{2}P\), with \(a\) a real integer and \(P\) a complex integer. We can give the same form to \(v\) and \(w\). Here, then, we will take \(u\), \(v\) and \(w\) throughout in the following forms:
\[\EqKey{en-eq-444-2}\left\{\begin{aligned} u&=a+(1-\alpha)^{2}P\\ v&=b+(1-\alpha)^{2}Q\\ w&=c+(1-\alpha)^{2}R. \end{aligned}\right. \tag*{2.}\]
The real integers \(a\), \(b\), \(c\), by the assumption that \(u\), \(v\), \(w\) are not divisible by \(1-\alpha\), are not divisible by \(\lambda\). I now decompose the form \(u^{\lambda}+v^{\lambda}\) into its factors and thus get the following equation from \(u^{\lambda}+v^{\lambda}+w^{\lambda}=0\):
\[\EqKey{en-eq-444-3}(u+v)(u+\alpha v)(u+\alpha^{2}v)\ldots(u+\alpha^{\lambda-1}v)=-w^{\lambda}. \tag*{3.}\]
These \(\lambda\) factors have no common divisor: for if \(u+\alpha^{r}v\) and \(u+\alpha^{s}v\) had one, then \((\alpha^{r}-\alpha^{s})u\) and \((\alpha^{r}-\alpha^{s})v\) would have the same divisor, and since \(u\) and \(v\) are relatively prime, only \(\alpha^{r}-\alpha^{s}\) could be the common divisor. But \(\alpha^{r}-\alpha^{s}\) is equal to \(1-\alpha\) multiplied by a complex unit, and this cannot be a divisor of any of those \(\lambda\) factors, since otherwise, contrary to the assumption, \(w^{\lambda}\), and hence \(w\), would also have to be divisible by \(1-\alpha\). Now since all these factors on the left-hand side of equation \Go{en-eq-444-3}{(3.)} are relatively prime and their \NFolio{K36}{132}product is equal to a \(\lambda\)th power, they must each be equal to a \(\lambda\)th power of some ideal complex number multiplied by a complex unit. This follows at once, just as for ordinary integers, from the theorem proved in paper No. 16, vol. 35, p. \Go{en-f-K27-348}{348}, that, apart from the units that may enter as factors, there is only one way to express a complex number as a product of its ideal prime factors. We thus have, in general, for all values \(r=0,\penalty300  1,\penalty300  2,\penalty300  \ldots \lambda-1\):
\[\EqKey{en-eq-444-4}u+\alpha^{r}v=\alpha^{\varrho}E_{r}(\alpha)\cdot t_{r}^{\lambda}, \tag*{4.}\]
where \(t_{r}\) is a complex number, a factor of \(w\), and \(\alpha^{\varrho}E_{r}(\alpha)\) is a unit such that \(E_{r}(\alpha)=E_{r}(\alpha^{-1})\). For any complex unit, as we know, can be decomposed into two factors, \(\alpha^{\varrho}\) and \(E_{r}(\alpha)\), one of which is simply a \(\lambda\)th root of unity, while the other has the property of remaining unchanged when \(\alpha\) is replaced by \(\alpha^{-1}\). Since by equation \Go{en-eq-444-4}{(4.)} \(t_{r}^{\lambda}\) is equal to an actual complex number, we conclude at once from what was shown above that \(t_{r}\) itself must also be an actual complex number; and since, as we know, every \(\lambda\)th power of an actual complex number is congruent to a real integer for the modulus \(\lambda\), I set \(t_{r}^{\lambda}\equiv m, \mo{\lambda}\), where \(m\) is a real integer. Equation \Go{en-eq-444-4}{(4.)} then becomes the congruence
\[u+\alpha^{r}v\equiv \alpha^{\varrho}\cdot E_{r}(\alpha)m, \mo{\lambda}. \tag*{5.}\]
If we now replace \(\alpha\) by \(\alpha^{-1}\), so that \(u\) goes into \(u'\), \(v\) into \(v'\), and \(w\) into \(w'\), we have
\[u'+\alpha^{-r}v'\equiv \alpha^{-\varrho}E_{r}(\alpha)m, \mo{\lambda}; \tag*{6.}\]
eliminating \(m\) from these two congruences gives
\[\EqKey{en-eq-444-7}\alpha^{-\varrho}(u+\alpha^{r}v)\equiv \alpha^{\varrho}(u'+\alpha^{-r}v'), \mo{\lambda}. \tag*{7.}\]
If, instead of the modulus \(\lambda\), we take the modulus \((1-\alpha)^{2}\), which is a divisor of \(\lambda\), and note that by equations \Go{en-eq-444-2}{(2.)} we have \(u\equiv a\), \(v\equiv b\), \(u'\equiv a\), \(v'\equiv b\), for the modulus \((1-\alpha)^{2}\), we get
\[\alpha^{-\varrho}(a+\alpha^{r}b)\equiv \alpha^{\varrho}(a+\alpha^{-r}b), \mo{(1-\alpha)^{2}}. \tag*{8.}\]
And since in general \(\alpha^{h}\equiv 1-h(1-\alpha), \mo{(1-\alpha)^{2}}\), this congruence becomes
\[2(a+b)\varrho\equiv 2br, \mo{(1-\alpha)}.\]
Now since real integers divisible by \(1-\alpha\) must also be divisible by \(\lambda\), \NFolio{K36}{133}we have
\[\EqKey{en-eq-444-9}(a+b)\varrho\equiv br, \mo{\lambda}. \tag*{9.}\]
If we now let \(k\) be the integer satisfying the congruence
\[\EqKey{en-eq-444-10}(a+b)k\equiv b, \mo{\lambda}, \tag*{10.}\]
then \(k\) is independent of \(r\) and \(\varrho\equiv k\cdot r\), so congruence \Go{en-eq-444-7}{(7.)} gives
\[\EqKey{en-eq-444-11}\alpha^{-kr}(u+\alpha^{r}v)\equiv \alpha^{+kr}(u'+\alpha^{-r}v'), \mo{\lambda}. \tag*{11.}\]
In the particular case \(r=0\), since \(a+b\) cannot be \(\equiv 0, \mo{\lambda}\), congruence \Go{en-eq-444-9}{(9.)} gives \(\varrho\equiv 0, \mo{\lambda}\), and hence
\[u+v\equiv u'+v', \mo{\lambda}. \tag*{12.}\]
And since \(u\), \(v\), \(w\) can be interchanged at will in the given equation \(u^{\lambda}+v^{\lambda}+w^{\lambda}=0\), we also have
\[\left\{\begin{aligned} u+w&\equiv u'+w'\\ v+w&\equiv v'+w' \end{aligned}\right\} \mo{\lambda}, \tag*{13.}\]
from which we get the three simpler congruences:
\[\left\{\begin{aligned} u&\equiv u'\\ v&\equiv v'\\ w&\equiv w' \end{aligned}\right\} \mo{\lambda}. \tag*{14.}\]
With this, congruence \Go{en-eq-444-11}{(11.)}, which holds for any value of \(r\), becomes
\[\alpha^{-kr}(u+\alpha^{r}v)\equiv \alpha^{kr}(u+\alpha^{-r}v), \mo{\lambda}, \tag*{15.}\]
or
\[u(\alpha^{kr}-\alpha^{-kr})+v(\alpha^{(k-1)r}-\alpha^{-(k-1)r})\equiv 0, \mo{\lambda}.\]
I set \(r=1\) and \(r=2\), which gives
\[\left\{\begin{aligned} u(\alpha^{k}-\alpha^{-k})+v(\alpha^{(k-1)}-\alpha^{-(k-1)})&\equiv 0,\\ u(\alpha^{2k}-\alpha^{-2k})+v(\alpha^{2(k-1)}-\alpha^{-2(k-1)})&\equiv 0, \end{aligned}\right\} \mo{\lambda}. \tag*{16.}\]
Multiplying the first of these two congruences by \(\alpha^{k}+\alpha^{-k}\) and subtracting the second from it, then canceling the common factor \(v\), which is not divisible by \(1-\alpha\) and is therefore prime to \(\lambda\), we get
\[(\alpha^{k}+\alpha^{-k})(\alpha^{(k-1)}-\alpha^{-(k-1)})-(\alpha^{2(k-1)}-\alpha^{-2(k-1)})\equiv 0, \mo{\lambda},\]
hence
\[(\alpha^{k-1}-\alpha^{-(k-1)})(\alpha^{k}+\alpha^{-k}-\alpha^{k-1}-\alpha^{-(k-1)})\equiv 0, \mo{\lambda},\]
and thus
\[\EqKey{en-eq-444-17}(\alpha^{k-1}-\alpha^{-(k-1)})(\alpha^{-k}-\alpha^{k-1})(1-\alpha)\equiv 0, \mo{\lambda}. \tag*{17.}\]

\NFolio{K36}{134}Now if none of these three factors is itself equal to zero, their product contains the factor \(1-\alpha\) three times. But for the congruence actually to hold, it would have to contain it just as many times as \(\lambda\) does, that is, \(\lambda-1\) times. Except in the single case \(\lambda=3\), then, congruence \Go{en-eq-444-17}{(17.)} cannot hold unless
\[\left\{\begin{aligned} &\text{either }& \alpha^{k-1}-\alpha^{-(k-1)}&=0,\\ &\text{or }& \alpha^{-k}-\alpha^{k-1}&=0 \end{aligned}\right.. \tag*{18.}\]
Thus we must have either \(k\equiv 1\) or \(2k\equiv 1, \mo{\lambda}\). But by congruence \Go{en-eq-444-10}{(10.)} the first case, \(k\equiv 1\), would give \(a\equiv 0, \mo{\lambda}\), so it cannot occur. The second case, \(2k\equiv 1\), gives \(a\equiv b, \mo{\lambda}\), by congruence \Go{en-eq-444-10}{(10.)}, from which it follows simply by interchanging the letters that we must also have \(a\equiv c\) and \(b\equiv c, \mo{\lambda}\). But from the equation \(u^{\lambda}+v^{\lambda}+w^{\lambda}=0\), by the expressions assumed for \(u\), \(v\) and \(w\) in \Go{en-eq-444-2}{(2.)}, we must also have \(a^{\lambda}+b^{\lambda}+c^{\lambda}\equiv 0, \mo{\lambda}\), and hence \(a+b+c\equiv 0, \mo{\lambda}\), and finally, since \(a\), \(b\) and \(c\) are congruent, \(3a\equiv 0, \mo{\lambda}\). Apart from the case \(\lambda=3\), already excluded above, this too is impossible, since by assumption \(u\) must not contain the factor \(1-\alpha\), so \(a\) cannot be divisible by \(\lambda\) either. This completes the first part of the proof: we have shown that the equation \(u^{\lambda}+v^{\lambda}+w^{\lambda}=0\), if none of the complex numbers \(u\), \(v\) and \(w\) contains the factor \(1-\alpha\), always leads to an impossible congruence for the modulus \(\lambda\), except in the case \(\lambda=3\), which we will not consider separately here.

Second, suppose that in the equation \(u^{\lambda}+v^{\lambda}+w^{\lambda}=0\) one of the three numbers \(u\), \(v\), \(w\) is divisible by \(1-\alpha\), and take that number to be \(w\). It can contain the factor \(1-\alpha\) more than once. Substituting \((1-\alpha)^{m}w\) for \(w\), so that \(w\) now has no further factor \(1-\alpha\), we have the following equation to examine:
\[u^{\lambda}+v^{\lambda}+(1-\alpha)^{m\lambda}\cdot w^{\lambda}=0.\]
But in its place I take the slightly more general equation
\[\EqKey{en-eq-446-19}u^{\lambda}+v^{\lambda}=E(\alpha)(1-\alpha)^{m\lambda}\cdot w^{\lambda}, \tag*{19.}\]
in which \(E(\alpha)\) denotes an arbitrary complex unit. Decomposing the expression \(u^{\lambda}+v^{\lambda}\) into its factors gives
\[\EqKey{en-eq-446-20}(u+v)(u+\alpha v)(u+\alpha^{2}v)\ldots(u+\alpha^{\lambda-1}v)=E(\alpha)(1-\alpha)^{m\lambda}\cdot w^{\lambda}. \tag*{20.}\]
\NFolio{K36}{135}Here the \(\lambda\) factors \(u+v\), \(u+\alpha v\), etc., all have the greatest common factor \(1-\alpha\); apart from this, no two of them have a common divisor. For if we again take \(u\) and \(v\) in the forms \(u=a+(1-\alpha)^{2}P\) and \(v=b+(1-\alpha)^{2}Q\), as above, we get
\[\EqKey{en-eq-446-21}u+\alpha^{r}v\equiv a+b-rb(1-\alpha), \mo{(1-\alpha)^{2}}. \tag*{21.}\]
But \(u+\alpha^{r}v\) must be divisible by \(1-\alpha\) for at least one value of \(r\), since the product of all these factors is divisible by \((1-\alpha)^{m\lambda}\). So \(a+b\) must be divisible by \(1-\alpha\), hence also by \(\lambda\), and congruence \Go{en-eq-446-21}{(21.)} becomes
\[u+\alpha^{r}v\equiv rb(1-\alpha), \mo{(1-\alpha)^{2}}. \tag*{22.}\]
From this it follows first that, for every value of \(r\), \(u+\alpha^{r}v\) must contain the factor \(1-\alpha\), in whose place we can also take the factor \(1-\alpha^{r}\), which differs from it only by a complex unit entering as a factor. It follows further that \(u+\alpha^{r}v\) can contain this factor \(1-\alpha^{r}\) or \(1-\alpha\) only once, except when \(r=0\). But the quantity \(u+v\) does in fact contain the factor \(1-\alpha\) more than once, namely, by equation \Go{en-eq-446-20}{(20.)}, exactly \(m\lambda-\lambda+1\) times, since the other \(\lambda-1\) factors each contain it once and the product of them all contains it \(m\lambda\) times. If we now set
\[u+v=(1-\alpha)^{m\lambda-\lambda+1}\cdot \varphi \tag*{23.}\]
and
\[u+\alpha^{r}v=(1-\alpha^{r})\varphi_{r}, \tag*{24.}\]
equation \Go{en-eq-446-20}{(20.)} becomes
\[\varphi\cdot \varphi_{1}\cdot \varphi_{2}\ldots\varphi_{\lambda-1}=E(\alpha)w^{\lambda}, \tag*{25.}\]
and the factors \(\varphi\), \(\varphi_{1}\), \(\varphi_{2}\), \(\ldots\) \(\varphi_{\lambda-1}\), which are all relatively prime to one another and whose product is equal to a \(\lambda\)th power multiplied by a unit, must likewise each be \(\lambda\)th powers multiplied by units. We may therefore set
\[\varphi=e(\alpha)w_{1}^{\lambda} \text{ and } \varphi_{r}=e_{r}(\alpha)t_{r}^{\lambda},\]
from which
\[u+v=e(\alpha)(1-\alpha)^{m\lambda-\lambda+1}\cdot w_{1}^{\lambda} \tag*{26.}\]
and
\[u+\alpha^{r}v=e_{r}(\alpha)(1-\alpha^{r})t_{r}^{\lambda} \tag*{27.}\]
follow for all values \(r=1,\penalty300  2,\penalty300  3,\penalty300  \ldots \lambda-1\). The complex numbers \(w_{1}\) and \(t_{r}\) here are likewise all actual complex numbers, since their \(\lambda\)th powers \NFolio{K36}{136}are actual complex numbers. Giving \(r\) a different value \(s\) similarly gives
\[u+\alpha^{s}v=e_{s}(\alpha)(1-\alpha^{s})\cdot t_{s}^{\lambda}, \tag*{28.}\]
and eliminating \(u\) and \(v\) from these three equations gives
\[e_{r}(\alpha)t_{r}^{\lambda}-e_{s}(\alpha)t_{s}^{\lambda}=\frac{e(\alpha)(\alpha^{r}-\alpha^{s})(1-\alpha)}{(1-\alpha^{r})(1-\alpha^{s})}(1-\alpha)^{(m-1)\lambda}\cdot w_{1}^{\lambda}. \tag*{29.}\]
Dividing by \(e_{r}(\alpha)\) and setting
\[\begin{gathered} \frac{-e_{s}(\alpha)}{e_{r}(\alpha)}=\varepsilon(\alpha) \text{ and }\\ \frac{e(\alpha)(\alpha^{r}-\alpha^{s})(1-\alpha)}{e_{r}(\alpha)(1-\alpha^{r})(1-\alpha^{s})}=E_{1}(\alpha), \end{gathered}\]
where \(\varepsilon(\alpha)\) and \(E_{1}(\alpha)\) are likewise just complex units, we get
\[\EqKey{en-eq-446-30}t_{r}^{\lambda}+\varepsilon(\alpha)t_{s}^{\lambda}=E_{1}(\alpha)(1-\alpha)^{(m-1)\lambda}\cdot w_{1}^{\lambda}. \tag*{30.}\]

Now if \(m>1\), it is well known that \((1-\alpha)^{(m-1)\lambda}\equiv 0, \mo{\lambda}\). Further, since \(t_{r}\) and \(t_{s}\) are actual complex numbers, their \(\lambda\)th powers must be congruent to real integers for the modulus \(\lambda\), so we must have \(t_{r}^{\lambda}\equiv c\) and \(t_{s}^{\lambda}\equiv k, \mo{\lambda}\). Equation \Go{en-eq-446-30}{(30.)} therefore gives the following congruence:
\[c+\varepsilon(\alpha)k\equiv 0, \mo{\lambda},\]
from which it follows that the unit \(\varepsilon(\alpha)\) is congruent to a real integer for the modulus \(\lambda\), so that \(\varepsilon(\alpha)\) must be a \(\lambda\)th power of another unit; hence \(\varepsilon(\alpha)=\varepsilon_{1}(\alpha)^{\lambda}\). Now if we set \(\varepsilon_{1}(\alpha)t_{s}=v_{1}\) and put the symbol \(u_{1}\) in place of \(t_{r}\), equation \Go{en-eq-446-30}{(30.)} becomes
\[\EqKey{en-eq-447-31}u_{1}^{\lambda}+v_{1}^{\lambda}=E_{1}(\alpha)(1-\alpha)^{(m-1)\lambda}\cdot w_{1}^{\lambda}. \tag*{31.}\]
This equation, however, is exactly the same in form as equation \Go{en-eq-446-19}{(19.)}, from which it was derived, and differs from it only in that \(m\) is smaller by one. If we apply the same method to equation \Go{en-eq-447-31}{(31.)}, we get another equation of the same form in which \(m\) is smaller by two than in equation \Go{en-eq-446-19}{(19.)}, and so on. By repeating this procedure we always reach an equation of the same form as \Go{en-eq-446-19}{(19.)} in which \(m=1\). But the method, which, as we explicitly noted above, presupposes \(m>1\), can no longer be applied to it. We are thus left with an equation of the form
\[\EqKey{en-eq-447-32}u^{\lambda}+v^{\lambda}=E(\alpha)\cdot (1-\alpha)^{\lambda}\cdot w^{\lambda}. \tag*{32.}\]
\NFolio{K36}{137}We can prove that this equation is impossible simply by showing that the form \(u^{\lambda}+v^{\lambda}\), if it contains the factor \(1-\alpha\) at all, must contain it at least \(\lambda+1\) times. To prove this, I again take \(u\) and \(v\) in the forms
\[u=a+(1-\alpha)^{2}P, \quad v=b+(1-\alpha)^{2}Q,\]
as above, giving once again
\[\EqKey{en-eq-447-33}u+\alpha^{r}v\equiv a+b-rb(1-\alpha), \mo{(1-\alpha)^{2}}. \tag*{33.}\]
Now since \(u^{\lambda}+v^{\lambda}\) is divisible by \(1-\alpha\), and consequently at least one of the factors of this expression, all of which have the form \(u+\alpha^{r}v\), must be divisible by \(1-\alpha\), it follows that \(a+b\) is divisible by \(1-\alpha\) and hence also by \(\lambda\). Congruence \Go{en-eq-447-33}{(33.)} therefore becomes, just as above,
\[u+\alpha^{r}v\equiv rb(1-\alpha), \mo{(1-\alpha)^{2}}. \tag*{34.}\]
In particular, for \(r=0\) we have
\[u+v\equiv 0, \mo{(1-\alpha)^{2}}. \tag*{35.}\]
So in the form
\[u^{\lambda}+v^{\lambda}=(u+v)(u+\alpha v)(u+\alpha^{2}v)\ldots(u+\alpha^{\lambda-1}v)\]
all the factors are divisible by \(1-\alpha\), but the factor \(u+v\) is divisible by \((1-\alpha)^{2}\). The total number of factors \(1-\alpha\) contained in \(u^{\lambda}+v^{\lambda}\) is therefore at least \(\lambda+1\), which was to be proved. Equation \Go{en-eq-447-32}{(32.)}, in which \(w\) is not divisible by \(1-\alpha\), thus contains this contradiction: its left-hand side is divisible by \((1-\alpha)^{\lambda+1}\), but its right-hand side is not. This equation is therefore impossible, and so is equation \Go{en-eq-446-19}{(19.)}, from which it was derived. That is, there is no way to satisfy it with complex integers.

The equation \(u^{\lambda}+v^{\lambda}+w^{\lambda}=0\) is thus impossible in both cases, whether none of the complex numbers \(u\), \(v\), \(w\) is divisible by \(1-\alpha\) or one of them is assumed to be divisible by \(1-\alpha\). \Name{Fermat}'s theorem is therefore proved not only for real integers but even for complex integers formed from \(\lambda\)th roots of unity, for all powers whose exponents \(\lambda\) are primes and satisfy the condition that they do not occur as factors of the numerator in any of the first \(\frac{1}{2}(\lambda-3)\) \NFolio{K36}{138}\Name{Bernoulli} numbers. Since \(\lambda=5,\penalty300  7,\penalty300  11,\penalty300  13,\penalty300  17,\penalty300  19,\penalty300  23,\penalty300  29,\penalty300  31,\penalty300  41,\penalty300  43\) satisfy this condition, \Name{Fermat}'s theorem is proved in particular for all these primes. But for \(\lambda=37\) the stated condition is not satisfied, so \Name{Fermat}'s theorem has not been proved for 37th powers. My present knowledge of the theory of complex numbers has not yet given me the means to determine, for \(\lambda=37\) and the other primes that do not meet the stated condition, whether \Name{Fermat}'s equation is insoluble or soluble.

Breslau, June 19, 1849.

\selectlanguage{english}\frenchspacing
\UnitStart{14}{PAPER 14}{14. General laws of reciprocity (1850)}
\Source{\emph{Bericht über die zur Bekanntmachung geeigneten Verhandlungen der Königl. Preuß. Akademie der Wissenschaften zu Berlin} (1850), pp.~154--165}
\OurTitle{General Laws of Reciprocity for Residues of Arbitrarily High Powers}
\NFolio{K33}{154}Mr. \Name{Dirichlet} presented the contents of the following article, submitted by Mr. \Name{Kummer} of Breslau, a corresponding member of the class:

In my investigations into the theory of complex numbers and its applications to the proof of \NFolio{K33}{155}Fermat's theorem, a proof I had the honor of communicating to the Academy of Sciences three years ago, I succeeded in discovering the general laws of reciprocity for power residues of arbitrarily high degree. At the present stage of number theory, these laws must count as its chief problem and its summit. Using special tables I drew up with the help of the \emph{Canon arithmeticus}, I then verified the laws I had found for fifth, seventh, and twenty-third power residues over fairly wide ranges of complex primes. I did not make the laws I had found public at the time, because I thought I was not far from finding a general proof of them. I communicated them only to Mr. \Name{Lejeune Dirichlet}, in a letter of January 20, 1848, and through him to Mr. \Name{Jacobi}, along with the tables I had calculated, which established their correctness as far as a fairly extensive induction can do so. My hope of finding the complete proofs has since gone unfulfilled, partly because other occupations drew me away from these studies, but chiefly, I suppose, on account of the difficulties inherent in the subject, which I have not been able to overcome. Yet since knowledge of these laws seems to be no small step toward finding a proof of them, I have decided, in the interest of science, to communicate them to this distinguished Academy of Sciences and so make them the common property of all mathematicians working to advance number theory. Besides the law of reciprocity for any two complex primes, I have not only found by general methods but also derived with complete rigor the laws for the character, with respect to the power in question, of the complex units, of the number that is the exponent of that power, and of the complex prime factors of that number. I will also take the liberty of briefly presenting these methods for working out the supplementary cases of the law of reciprocity, along with the main results.

\NFolio{K33}{156}In what follows I consider power residues only with respect to powers whose exponents are odd primes. Thus let \(\lambda\) denote an odd prime and \(\alpha\) a \(\lambda\)th root of unity, that is, an imaginary root of the equation \(\alpha^{\lambda}=1\). The laws of reciprocity for \(\lambda\)th power residues and non-residues take their simplest form for the complex primes formed from \(\lambda\)th roots of unity, some of which are actual and some ideal. The symbol formed on the analogy of Legendre's symbol for quadratic residues,
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\equiv \varphi(\alpha)^{\frac{Nf(\alpha)-1}{\lambda}}\equiv \alpha^{\varkappa}, \Mo{f(\alpha)},\]
in which \(Nf(\alpha)\) denotes the norm of \(f(\alpha)\), has a definite meaning, however, only when \(\varphi(\alpha)\) is an actual complex number; \(f(\alpha)\), which occurs here only as the modulus and in \(Nf(\alpha)\), can just as well be an ideal prime as an actual one. To give this symbol a definite meaning even when \(\varphi(\alpha)\) is ideal, I raise \(\varphi(\alpha)\) to the power that makes this ideal number actual. Let this be the \(h\)th power; I then define the symbol by setting
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\equiv \alpha^{\varkappa}, \Mo{f(\alpha)},\]
if \((\varphi(\alpha)^{h})^{\frac{Nf(\alpha)-1}{\lambda}}\equiv \alpha^{\overset{\prime}{\varkappa}}, \Mo{f(\alpha)}\), and \(\overset{\prime}{\varkappa}\equiv h\varkappa, \Mo{\lambda}\).

\noindent To reduce the character of the ideal number \(\varphi(\alpha)\) to that of the actual number \(\varphi(\alpha)^{h}\) in this way, we must have \(h\) not divisible by \(\lambda\); for if it were, \(\varkappa\) could not be determined from the congruence \(\overset{\prime}{\varkappa}\equiv h\varkappa, \Mo{\lambda}\). Accordingly, I will state the law of reciprocity here only for those \(\lambda\)th power residues for which \(\lambda\) has the property that no \(\lambda\)th power of an ideal complex number formed from \(\lambda\)th roots of unity becomes actual. This condition, as I showed in my proof of Fermat's theorem in the October issue of the Monatsberichte for 1847, is equivalent to the condition that the number of all non-equivalent classes of the ideal complex numbers formed from \(\lambda\)th roots of unity is not divisible by \(\lambda\). And as I showed in the same place, it is identical to \NFolio{K33}{157}the condition that \(\lambda\) \Sp{does not occur as a factor of any of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers}. In stating the law of reciprocity here, then, I exclude exactly the same exceptional numbers \(\lambda\) to which my proof of Fermat's theorem does not extend either.

The chief difficulty in finding the general law of reciprocity was that, owing to the units that go with them, the individual complex primes can be expressed in infinitely many different forms, and that their characters with respect to \(\lambda\)th powers also vary with these different forms. The task, then, was to find the \Sp{primary} form of the complex numbers in which the law of reciprocity takes its simplest expression. I was guided in this by the simple thought that those complex numbers that had not been made arbitrarily but had arisen in quite definite forms, notably the complex numbers produced by cyclotomy, might already have this favored primary form. In this spirit I took the complex number \(\psi(\alpha)\), in \Name{Jacobi}'s notation, as my model. I extended its fundamental property, that it is equal to an integer when multiplied by its reciprocal, so that the complex number \(\varphi(\alpha)\) in its primary form should have the property that when multiplied by its reciprocal \(\varphi(\alpha^{-1})\) it is \Sp{congruent} to an ordinary integer for the modulus \(\lambda\); that is, if \(c\) denotes a real integer,
\[\varphi(\alpha)\varphi(\alpha^{-1})\equiv c, \Mo{\lambda}.\]
Indeed, any given actual complex number can be prepared to satisfy this condition by multiplying it by units, except in the case already excluded above, where \(\lambda\) is one of the exceptional numbers that occur as a factor of one of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers. This assertion is easy to prove by the method I used on p. \Go{en-f-K24c-314}{314} of the Monatsberichte for 1847, and at the same time the method gives a simple procedure, easy to carry out, for finding in each particular case the appropriate units by which a given actual complex number \NFolio{K33}{158}must be multiplied to satisfy the condition \(\varphi(\alpha)\varphi(\alpha^{-1})\equiv c, \Mo{\lambda}\).

But this condition is not enough to determine the primary complex number, for one and the same complex number can be put into a form that satisfies the condition in several ways, and these different forms can also give it different characters with respect to \(\lambda\)th power residues. I therefore add a second peculiarity of the complex numbers of cyclotomy \(\psi(\alpha)\) to the general definition of the primary form, namely the property of the coefficients of
\[\psi(\alpha)=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\]
that
\[1a_{1}+2a_{2}+3a_{3}+\ldots+(\lambda-1)a_{\lambda-1}\equiv 0, \Mo{\lambda}.\]
This can also be expressed by saying that \(\psi(\alpha)\) is congruent to a real integer for the modulus \((1-\alpha)^{2}\). So as the second condition that every complex number must satisfy to be primary, I take this: \(\varphi(\alpha)\equiv b, \Mo{(1-\alpha)^{2}}\). Any given complex number can be put into a form satisfying this condition by multiplying it by an appropriate power of \(\alpha\), hence by one of the simple units.

Thus, for the complete definition of the primary form of complex numbers formed from \(\lambda\)th roots of unity, where \(\lambda\) is an odd prime that does not occur as a factor of any of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers, I take the following:

An actual complex number \(\varphi(\alpha)\) is to be called primary if it satisfies the two conditions
\[\begin{aligned} \text{that }&\varphi(\alpha)\varphi(\alpha^{-1})\equiv c, \Mo{\lambda},\\ \text{and }&\varphi(\alpha)\equiv b, \Mo{(1-\alpha)^{2}}, \end{aligned}\]
where \(b\) and \(c\) denote real integers.

\noindent Under this definition, to be sure, any given complex number can still be put into primary form in infinitely many ways, but in all these primary forms it really has just one definite character with respect \NFolio{K33}{159}to \(\lambda\)th power residues. The different forms of the primary complex number differ from one another only in that a \(\lambda\)th power of an arbitrary unit can enter as a factor, which makes no difference with respect to \(\lambda\)th power residues. This assertion follows very easily from the theorem I proved on p. \Go{en-f-K24c-318}{318} of the Monatsberichte for 1847: If \(\lambda\) is a prime that does not occur as a factor in the numerators of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers, then every complex unit formed from \(\lambda\)th roots of unity that is congruent to a real integer for the modulus \(\lambda\) is a \(\lambda\)th power of another complex unit.

Now if the meaning of the symbol \(\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\) for actual or ideal complex primes \(\varphi(\alpha)\) and \(f(\alpha)\) is fixed as stated above, and if we take as our basis the definition just given of a primary complex number, then the general law of reciprocity for those \(\lambda\)th power residues for which \(\lambda\) is not one of the exceptional numbers that occur as a factor in the first \(\frac{\lambda-3}{2}\) Bernoulli numbers, as I found it and verified it by induction within fairly wide limits, can be expressed quite simply by the equation
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{\varphi(\alpha)}\right),\]
provided that the complex primes \(\varphi(\alpha)\) and \(f(\alpha)\) are taken in primary form, or, if they are ideal, that the powers of them that become actual complex numbers are taken in primary form.

For \(\lambda=3\), \Name{Jacobi} gave a complete proof of this law of reciprocity by cyclotomy. For higher values of \(\lambda\), cyclotomy always gives a useful reciprocity equation, though one that is not enough by itself. I used it as well in the induction I carried out to test the law just stated. With tables I calculated, I thus verified this law of reciprocity for fifth power residues for any two among all the complex \NFolio{K33}{160}primes that are prime factors of the real integers up to 200. For seventh power residues I verified the same law for any two among all the complex prime factors of real integer primes of the form \(7n+1\) no greater than 200. On the other hand, for the prime factors belonging to real integer primes of the forms \(7n-1\); \(7n+3\), \(7n+5\); and \(7n+2\), \(7n+4\), I convinced myself of the law's correctness only so far as the equation from cyclotomy goes, because where the complex numbers are no longer congruent to real integers, the \emph{Canon arithmeticus} can no longer be used to good effect, and the calculations become too time-consuming. As an example for higher powers I chose \(\lambda=23\), because this is the first value for which the actual complex primes no longer suffice and ideal primes must therefore be used. My induction here extends to 44 complex primes, namely the 22 ideal prime factors of the real prime 47, whose third powers become actual complex numbers, and the 22 actual complex prime factors of the real prime 599. I found the law of reciprocity above confirmed in all 946 possible pairings of these 44 complex primes.

On the strength of all these results of my induction, I believe I am justified in assuming for the time being that the law I found and stated is correct, and that for all the powers to which it applies, the question from now on is no longer how to find the law of reciprocity but only how to prove it. The theorems concerning the character of the number \(\lambda\) itself, of its prime factors of the form \(1-\alpha^{r}\), and, in addition, of the complex units are also an essential part of the theory of \(\lambda\)th power residues. I have not only found these supplementary theorems but also worked them out and proved them in full, and I will take the liberty of developing them briefly here.

Let \(p\) be a real prime of the form \(\nu\lambda+1\), \(\lambda\) an odd prime, \(g\) a primitive root of the congruence \(g^{p-1}\equiv 1, \Mo{p}\), \(\gamma\) a primitive root of the congruence \(\gamma^{\lambda-1}\equiv 1, \Mo{\lambda}\), \NFolio{K33}{161}\(x\) an imaginary root of the equation \(x^{p}=1\), and \(\alpha\) an imaginary root of the equation \(\alpha^{\lambda}=1\). Further, let \(\eta\), \(\eta_{1}\), \(\eta_{2}\), \(\ldots\) \(\eta_{\lambda-1}\) be the \(\lambda\) periods, each formed from \(\nu\) roots of the equation \(x^{p}=1\), with \(\nu=\frac{p-1}{\lambda}\), so that
\[\begin{aligned} \eta&=x+x^{g^{\lambda}}+\ldots+x^{g^{p-1-\lambda}}\\ \eta_{1}&=x^{g}+x^{g^{\lambda+1}}+\ldots+x^{g^{p-\lambda}}\\ \vdots&\qquad\qquad\qquad\qquad\vdots\\ \eta_{\lambda-1}&=x^{g^{\lambda-1}}+x^{g^{2\lambda-1}}+\ldots+x^{g^{p-2}} \end{aligned}.\]
Also, let \(f(\alpha)\) be a complex prime factor of \(p\), and let \(\operatorname{Ind.} y\) be the index of \(y\) with respect to the primitive root \(g\) and for the modulus \(p\) when \(y\) is real, but for the modulus \(f(\alpha)\) when \(y\) is a complex number. As is well known, the product of two periods can be expressed as a linear function of all the periods, so that
\[\begin{aligned} \eta^{2}&=\nu+m\eta+m_{1}\eta_{1}+\ldots+m_{\lambda-1}\eta_{\lambda-1}\\ \eta\eta_{\varkappa}&=\overset{\varkappa}{m}\eta+\overset{\varkappa}{m}_{1}\eta_{1}+\ldots+\overset{\varkappa}{m}_{\lambda-1}\eta_{\lambda-1} \end{aligned},\]
where in general \(\overset{\varkappa}{m}_{h}\) is the number of values of \(r\) in the sequence \(r=0,\penalty300  1,\penalty300  2,\penalty300  \ldots \nu-1\) that satisfy the congruence
\[g^{r\lambda+\varkappa}+1\equiv g^{h}, \Mo{p}\]
or, what comes to the same thing, the congruence
\[\operatorname{Ind.}(g^{r\lambda+\varkappa}+1)\equiv h\]
for the modulus \(p-1\), and thus also for the modulus \(\lambda\). From this general determination of the numbers \(\overset{\varkappa}{m}_{h}\) we see at once that the following congruence is correct:
\[\begin{aligned} &\operatorname{Ind.}(g^{\varkappa}+1)+\operatorname{Ind.}(g^{\varkappa+\lambda}+1)+\ldots+\operatorname{Ind.}(g^{\varkappa+(\nu-1)\lambda}+1)\\ &\equiv 1\overset{\varkappa}{m}_{1}+2\overset{\varkappa}{m}_{2}+3\overset{\varkappa}{m}_{3}+\ldots+(\lambda-1)\overset{\varkappa}{m}_{\lambda-1}, \Mo{\lambda}. \end{aligned}\]
Now it is easy to show that the congruence
\[z^{\nu}-1\equiv(z-1)(z-g^{\lambda})(z-g^{2\lambda})\ldots(z-g^{(\nu-1)\lambda}), \Mo{p}\]
is satisfied for all integer values of \(z\). Thus if we put \(z\equiv -g^{p-1-\varkappa}, \Mo{p}\) in it and multiply both sides by \(g^{\nu\varkappa}\), we get
\[1-g^{\nu\varkappa}\equiv(1+g^{\varkappa})(1+g^{\varkappa+\lambda})\ldots(1+g^{\varkappa+(\nu-1)\lambda}), \Mo{p},\]
\NFolio{K33}{162}and hence also
\[\begin{aligned} \operatorname{Ind}(1-g^{\nu\varkappa})\equiv{}&\operatorname{Ind.}(1+g^{\varkappa})+\operatorname{Ind.}(1+g^{\varkappa+\lambda})\\ &+\ldots+\operatorname{Ind.}(1+g^{\varkappa+(\nu-1)\lambda}) \end{aligned}\]
for the modulus \(\lambda\), so by the equation above we have
\[\operatorname{Ind.}(1-g^{\nu\varkappa})\equiv 1\overset{\varkappa}{m}_{1}+2\overset{\varkappa}{m}_{2}+\ldots+(\lambda-1)\overset{\varkappa}{m}_{\lambda-1}, \Mo{\lambda}.\]
Now if \(f(\alpha)\) is a complex prime factor of \(p\), specifically the one of the \(\lambda-1\) conjugates that becomes congruent to zero for the modulus \(p\) when \(g^{\nu}\) is substituted for \(\alpha\), then in place of \(\operatorname{Ind.}(1-g^{\nu\varkappa})\) we can put \(\operatorname{Ind.}(1-\alpha^{\varkappa})\). But the symbol Ind. now denotes the index not with respect to \(p\) but with respect to the modulus \(f(\alpha)\). We therefore have
\[\operatorname{Ind.}(1-\alpha^{\varkappa})\equiv 1\overset{\varkappa}{m}_{1}+2\overset{\varkappa}{m}_{2}+\ldots+(\lambda-1)\overset{\varkappa}{m}_{\lambda-1}, \Mo{\lambda}.\]
This congruence gives the character of a prime factor \(1-\alpha^{\varkappa}\) of the number \(\lambda\) with respect to \(\lambda\)th power residues, expressed in terms of the numbers \(\overset{\varkappa}{m}_{h}\). These may be taken as known, since cyclotomy determines them completely and as simply as the numbers of cyclotomy can be determined at all.

Substituting \(\varkappa=1,\penalty300  2,\penalty300  3,\penalty300  \ldots \lambda-1\) in turn in this expression for \(\operatorname{Ind.}(1-\alpha^{\varkappa})\) and adding, using the familiar formula
\[m_{h}+\overset{1}{m}_{h}+\overset{2}{m}_{h}+\ldots+\overset{\lambda-1}{m}_{h}=\nu,\]
we get the character of the number \(\lambda\) itself, expressed by the following congruence:
\[\operatorname{Ind.}(\lambda)\equiv-(m_{1}+2m_{2}+3m_{3}+\ldots+(\lambda-1)m_{\lambda-1}), \Mo{\lambda}.\]

Finally, taking the unit
\[\sqrt[2]{\frac{(1-\alpha^{\gamma})(1-\alpha^{-\gamma})}{(1-\alpha)(1-\alpha^{-1})}}=\frac{\alpha^{\frac{1-\gamma}{2}}(1-\alpha^{\gamma})}{1-\alpha}=e(\alpha),\]
which I usually call the cyclotomic unit of the complex numbers, we get at once from the expression for \(\operatorname{Ind.}(1-\alpha^{\varkappa})\) the congruence
\[\begin{aligned} \operatorname{Ind.} e(\alpha^{\varkappa})\equiv\frac{\varkappa(1-\gamma)(p-1)}{2\lambda}&+1\overset{\varkappa\gamma}{m}_{1}+2\overset{\varkappa\gamma}{m}_{2}+\ldots+(\lambda-1)\overset{\varkappa\gamma}{m}_{\lambda-1}\\ &-1\overset{\varkappa}{m}_{1}-2\overset{\varkappa}{m}_{2}-\ldots-(\lambda-1)\overset{\varkappa}{m}_{\lambda-1} \end{aligned}\]
for the modulus \(\lambda\). \NFolio{K33}{163}A system of conjugate cyclotomic units is an independent system with the property that any unit at all can be written as a product of powers of the cyclotomic units, with exponents that are either integers or rational fractions. But these fractions, as I proved in the paper I have mentioned several times, can contain the factor \(\lambda\) in their denominators only if the class number of the ideal complex numbers is divisible by \(\lambda\), hence only if \(\lambda\) occurs as a factor of one of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers. If this case is excluded here as well, then once we know \(\operatorname{Ind.} e(\alpha^{\varkappa})\), we also know the indices of all complex units. For if \(E(\alpha)\) is an arbitrary unit, we can always put it in the form
\[E(\alpha)=e(\alpha)^{n}\cdot e(\alpha^{\gamma})^{n_{1}}\cdot e\left(\alpha^{\gamma^{2}}\right)^{n_{2}}\ldots e\left(\alpha^{\gamma^{\frac{\lambda-3}{2}}}\right)^{n_{\frac{\lambda-3}{2}}}.\]
We therefore have
\[\operatorname{Ind.} E(\alpha)\equiv n\operatorname{Ind.} e(\alpha)+n_{1}\operatorname{Ind.} e(\alpha^{\gamma})+\ldots+n_{\frac{\lambda-3}{2}}\operatorname{Ind.} e\left(\alpha^{\gamma^{\frac{\lambda-3}{2}}}\right)\]
for the modulus \(\lambda\), where the rational fractions \(n\), \(n_{1}\), \(n_{2}\), \(\ldots\) \(n_{\frac{\lambda-3}{2}}\), whose denominators do not contain \(\lambda\), can be replaced by the integers to which they are congruent.

The numbers \(\overset{\varkappa}{m}_{h}\), in terms of which the indices of \(1-\alpha^{\varkappa}\), \(\lambda\) and the units are expressed here, can be reduced in many ways to other numbers that occur in the theory of cyclotomy, in particular to the coefficients of Jacobi's complex numbers \(\psi\), which we have already mentioned above. In fact, if we take
\[F(\alpha,x)=x+\alpha x^{g}+\alpha^{2}x^{g^{2}}+\ldots+\alpha^{p-2}x^{g^{p-2}}\]
and
\[\frac{F(\alpha,x)F(\alpha^{r},x)}{F(\alpha^{r+1},x)}=\psi_{r}(\alpha)=\overset{r}{a}+\overset{r}{a}_{1}\alpha+\overset{r}{a}_{2}\alpha^{2}+\ldots+\overset{r}{a}_{\lambda-1}\alpha^{\lambda-1},\]
then in general
\[\overset{\varkappa}{m}_{h}=\frac{1}{\lambda}\left(\sum\limits_{1}^{\lambda-2}{}_{s}\overset{s}{a}_{h+s\varkappa}-\frac{(p-1)(\lambda-3)}{\lambda}+1\right),\]
but for the particular cases \(h=\varkappa\) and \(\varkappa=0\), \NFolio{K33}{164}we have
\[\begin{aligned} \overset{h}{m}_{h}&=\frac{1}{\lambda}\left(\sum\limits_{1}^{\lambda-2}{}_{s}\overset{s}{a}_{h(1+s)}-\frac{(p-1)(\lambda-3)}{\lambda}\right),\\ \overset{0}{m}_{h}&=\frac{1}{\lambda}\left(\sum\limits_{1}^{\lambda-2}{}_{s}\overset{s}{a}_{h}-\frac{(p-1)(\lambda-3)}{\lambda}\right). \end{aligned}\]
I do not intend to develop here in detail these and similar transformations that can be made on the expressions we found for \(\operatorname{Ind.}(1-\alpha^{\varkappa})\), \(\operatorname{Ind.}(\lambda)\) and \(\operatorname{Ind.} e(\alpha^{\varkappa})\), but only to give the most remarkable results that can be found in this way for the indices of the cyclotomic units. These take their simplest form for the compound cyclotomic unit
\[E_{n}(\alpha)=e(\alpha)\cdot e(\alpha^{\gamma})^{\gamma^{-2n}}\cdot e(\alpha^{\gamma^{2}})^{\gamma^{-4n}}\ldots e\left(\alpha^{\gamma^{\frac{\lambda-3}{2}}}\right)^{\gamma^{-(\lambda-3)n}},\]
which is also quite remarkable in other respects and from which, if desired, we can also pass straight back to the single unit \(e(\alpha)\) by means of the formula
\[\begin{aligned} \operatorname{Ind.} e\left(\alpha^{\gamma^{h}}\right)\equiv-2\Big(&\gamma^{2h}\operatorname{Ind.} E_{1}(\alpha)+\gamma^{4h}\operatorname{Ind.} E_{2}(\alpha)+\ldots\\ &\ldots+\gamma^{(\lambda-3)h}\operatorname{Ind.} E_{\frac{\lambda-3}{2}}(\alpha)\Big) \end{aligned}.\]
The index of this unit \(E_{n}(\alpha)\) is determined by the following very remarkable congruence:
\[\operatorname{Ind.} E_{n}(\alpha)\equiv\frac{(\gamma^{2n}-1)d_{0}^{\lambda-2n}l\psi_{r}(e^{v})}{2(1+r^{\lambda-2n}-(1+r)^{\lambda-2n})dv^{\lambda-2n}},\]
where \(l\psi_{r}(e^{v})\) denotes the natural logarithm of the complex number of cyclotomy \(\psi_{r}(\alpha)\), in which we substitute the variable exponential quantity \(e^{v}\) for \(\alpha\) and take \(v=0\) after differentiating \(\lambda-2n\) times.

The analogous expression for \(\operatorname{Ind.} E_{n}(\alpha)\) in terms of
\[F(\alpha,x)=x+\alpha x^{g}+\alpha^{2}x^{g^{2}}+\ldots+\alpha^{p-2}x^{g^{p-2}},\]
in which \(\alpha\) is again to be replaced by \(e^{v}\), becomes simpler still, namely
\[\operatorname{Ind.} E_{n}(\alpha)\equiv\frac{\gamma^{2n}-1}{2}\cdot \frac{d_{0}^{\lambda-2n}lF(e^{v},x)}{dv^{\lambda-2n}}.\]
The \(p\)th root of unity \(x\) disappears from this expression on its own once the differentiation has been carried out and \(v=0\) is substituted.

\NFolio{K33}{165}Finally, I add one more expression for \(\operatorname{Ind.} E_{n}(\alpha)\), in terms of the coefficients of the complex prime \(f(\alpha)\) that is to be taken as the modulus for the symbol Ind., or, if \(f(\alpha)\) is ideal, in terms of the coefficients of the power of this ideal number that is an actual complex number. Let this be the \(h\)th power, so that
\[f(\alpha)^{h}=b+b_{1}\alpha+b_{2}\alpha^{2}+\ldots+b_{\lambda-1}\alpha^{\lambda-1}\]
is an actual complex number, which is moreover to be chosen so that
\[b_{1}+2b_{2}+3b_{3}+\ldots+(\lambda-1)b_{\lambda-1}\equiv 0 \Mo{\lambda}.\]
We then have the following expression:
\[\operatorname{Ind.} E_{n}(\alpha)\equiv\frac{(-1)^{n}B_{n}(\gamma^{2n}-1)}{4nh}\cdot \frac{d_{0}^{\lambda-2n}l\left(f(e^{v})^{h}\right)}{dv^{\lambda-2n}},\]
where \(B_{n}\) denotes the \(n\)th Bernoulli number. If, in addition, we put \(f(\alpha)^{h}\) into primary form as fully defined above, we get \(\operatorname{Ind.} E_{n}(\alpha)\) expressed directly in terms of the coefficients of \(f(\alpha)^{h}\) by the congruence
\[\operatorname{Ind.} E_{n}(\alpha)\equiv\frac{(-1)^{n}B_{n}(\gamma^{2n}-1)\sum\limits_{0}^{\lambda-1}{}_{s}\sum\limits_{0}^{\lambda-1}{}_{t}s^{\lambda-2n-1}(s+t)b_{t}b_{s+t}}{4nh(b+b_{1}+b_{2}+\ldots+b_{\lambda-1})^{2}}.\]
I have found another method for deriving these and similar expressions for the indices of units, substantially different from the one briefly developed here. I intend to publish it another time, along with some preliminary work that is not without importance for the general proof of the law of reciprocity stated above.

Breslau, May 14, 1850.

\Right{\Name{Kummer}.}
\selectlanguage{english}\frenchspacing
\UnitStart{15}{PAPER 15}{15. Rational expansion coefficients (1851)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 41 (1851), no.~23, pp.~368--372}
\PaperTitle{On a General Property of the Rational Expansion Coefficients of a Certain Class of Analytic Functions.}
\NFolio{K38}{368}\Center{(By Dr. \Name{E. E. Kummer}, Professor in Breslau.)}
Some time ago I solved a particular problem in number theory by two different methods. Comparing the two solutions, I found a previously unknown property of the \emph{Bernoulli numbers}, expressed by the following congruence:
\[\frac{B_{\nu}}{\nu}\equiv(-1)^{\frac{1}{2}(\lambda-1)}\frac{B_{\nu+\frac{1}{2}(\lambda-1)}}{\nu+\frac{1}{2}(\lambda-1)}, \Mo{\lambda},\]
where \(B_{\nu}\) is the \(\nu\)th \Name{Bernoulli} number, \(\lambda\) is any odd prime, and \(\nu\) is any integer subject only to the condition that it not be a multiple of \(\frac{1}{2}(\lambda-1)\). Now, in looking for a direct proof of this theorem, I found that this property of the \Name{Bernoulli} numbers is only a special case of general properties of the rational expansion coefficients of a very broad class of analytic functions. The general result I found can be stated in the form of a theorem as follows:

\Sp{Theorem}. If \(\varphi(x)\) is a function of \(x\) that can be expanded in a series in ascending integral powers of the quantity \(z=e^{rx}-e^{sx}\), in such a way that the coefficients of the expansion are rational numbers whose denominators do not contain the prime \(\lambda\) as a factor, with \(r\) and \(s\) rational numbers whose denominators likewise do not contain the prime factor \(\lambda\); if, further, the same function \(\varphi(x)\), expanded in powers of \(x\), gives the series
\[\varphi(x)=A+\frac{A_{1}x}{1}+\frac{A_{2}x^{2}}{1\cdot 2}+\frac{A_{3}x^{3}}{1\cdot 2\cdot 3}+\cdots,\]
then the coefficients of this expansion satisfy the following congruence: \NFolio{K38}{369}\[A_{m}-\frac{n}{1}A_{m+\lambda-1}+\frac{n(n-1)}{1\cdot 2}A_{m+2\lambda-2}-\cdots(-1)^{n}A_{m+n\lambda-n}\equiv 0,\]
for the modulus \(\lambda^{n}\). The numbers \(m\) and \(n\) are arbitrary integers subject only to the condition that \(m\geqq n\). The special cases for \(n=1, 2, 3\) are:
\[\begin{aligned} &A_{m}-A_{m+\lambda-1}\equiv 0, \Mo{\lambda}, \text{ when } m\geqq 1,\\ &A_{m}-2A_{m+\lambda-1}+A_{m+2\lambda-2}\equiv 0, \Mo{\lambda^{2}}, \text{ when } m\geqq 2,\\ &A_{m}-3A_{m+\lambda-1}+3A_{m+2\lambda-2}-A_{m+3\lambda-3}\equiv 0, \Mo{\lambda^{3}}, \text{ when } m\geqq 3,\\ &\text{ u. s. w. } \end{aligned}.\]

\Sp{Proof}. By the hypothesis of the theorem,
\[\varphi(x)=a+a_{1}(e^{rx}-e^{sx})+a_{2}(e^{rx}-e^{sx})^{2}+a_{3}(e^{rx}-e^{sx})^{3}+\cdots,\]
or, using the summation sign \(\sum\),
\[\varphi(x)=\sum a_{k}(e^{rx}-e^{sx})^{k},\]
where \(a_{k}\), \(r\), and \(s\) are rational numbers whose denominators do not contain the factor \(\lambda\). If we now expand \((e^{rx}-e^{sx})^{k}\) by the binomial theorem, denoting the \(h\)th binomial coefficient of the \(k\)th power simply by \((k)_{h}\), we have
\[(e^{rx}-e^{sx})^{k}=\sum(-1)^{h}(k)_{h}e^{(r(k-h)+sh)x},\]
and hence
\[\varphi(x)=\sum\sum(-1)^{h}(k)_{h}a_{k}e^{(r(k-h)+sh)x}.\]

Take the \(m\)th derivative of this expression for \(\varphi(x)\) at the value \(x=0\). By \Name{Maclaurin}'s theorem this derivative equals the expansion coefficient \(A_{m}\), so we find
\[A_{m}=\sum\sum(-1)^{h}(k)_{h}a_{k}(r(k-h)+sh)^{m}.\]

If we now replace \(m\) by \(m+\lambda-1\), \(m+2\lambda-2\), \(\ldots\), \(m+n\lambda-n\), these expressions for the coefficients \(A_{m}\), \(A_{m+\lambda-1}\), \(A_{m+2\lambda-2}\), etc., give the equation
\[\begin{gathered} A_{m}-\frac{n}{1}A_{m+\lambda-1}+\frac{n(n-1)}{1\cdot 2}A_{m+2\lambda-2}-\cdots(-1)^{n}A_{m+n\lambda-n}=\\ \sum\sum(-1)^{h}(k)_{h}a_{k}(r(k-h)+sh)^{m}(1-(r(k-h)+sh)^{\lambda-1})^{n}. \end{gathered}\]

By \Name{Fermat}'s theorem the expression \(1-(r(k-h)+sh)^{\lambda-1}\) is divisible by \(\lambda\), with the sole exception of the case in which \(r(k-h)+sh\) is divisible by \(\lambda\). It follows that, if \(m\geqq n\), one or the other of the two factors of the product
\[(r(k-h)+sh)^{m}(1-(r(k-h)+sh)^{\lambda-1})^{n}\]
\NFolio{K38}{370}is always divisible by \(\lambda^{n}\), so that
\[A_{m}-\frac{n}{1}A_{m+\lambda-1}+\frac{n(n-1)}{1\cdot 2}A_{m+2\lambda-2}-\cdots(-1)^{n}A_{m+n\lambda-n}\equiv 0, \Mo{\lambda^{n}},\]
which was to be proved.

As a first application of the general theorem I have found and proved, I take the \Name{Bernoulli} numbers. I use the familiar series expansion
\[\frac{1}{e^{x}-1}=\frac{1}{x}-\frac{1}{2}+\frac{B_{1}x}{1\cdot 2}-\frac{B_{2}x^{3}}{1\cdot 2\cdot 3\cdot 4}+\frac{B_{3}x^{5}}{1\cdot 2\cdot 3\cdot 4\cdot 5\cdot 6}-\cdots,\]
in which \(B_{1}\), \(B_{2}\), \(B_{3}\), \(\ldots\) are the \Name{Bernoulli} numbers. I put \(\gamma x\) in place of \(x\), multiply by \(\gamma\), and subtract the unchanged equation from this new one. This gives
\[\frac{\gamma}{e^{\gamma x}-1}-\frac{1}{e^{x}-1}=-\frac{1}{2}(\gamma-1)+\frac{B_{1}(\gamma^{2}-1)x}{1\cdot 2}-\frac{B_{2}(\gamma^{4}-1)x^{3}}{1\cdot 2\cdot 3\cdot 4}+\cdots.\]

If we now set
\[\frac{\gamma}{e^{\gamma x}-1}-\frac{1}{e^{x}-1}=\varphi(x) \text{ and } e^{x}-1=z,\]
we get
\[\varphi(x)=\frac{\gamma}{(1+z)^{\gamma}-1}-\frac{1}{z},\]
which, as is easy to see, can be expanded in a series in positive integral powers of \(z=e^{x}-1\) so that the coefficients are rational and contain only powers of \(\gamma\) in their denominators, and hence no factor \(\lambda\) if \(\gamma\) is not divisible by \(\lambda\). The function \(\varphi(x)\) is therefore of the kind the theorem requires, with \(r=1\) and \(s=0\) in the theorem.

Further, in the present case we have
\[\begin{gathered} A_{2}=0, \quad A_{4}=0, \quad A_{6}=0 \text{ etc.},\\ A_{1}=+\frac{1}{2}(B_{1}(\gamma^{2}-1)), \quad A_{3}=-\frac{1}{4}(B_{2}(\gamma^{4}-1)), \quad A_{5}=+\frac{1}{6}(B_{3}(\gamma^{6}-1)) \text{ etc.}, \end{gathered}\]
and thus in general
\[A_{2\nu}=0, \quad A_{2\nu-1}=-\frac{(-1)^{\nu}B_{\nu}(\gamma^{2\nu}-1)}{2\nu}.\]
The first of the theorem's more specific congruences, namely \(A_{m}-A_{m+\lambda-1}\equiv 0, \Mo{\lambda}\), therefore gives, on taking \(m=2\nu-1\),
\[-\frac{(-1)^{\nu}B_{\nu}(\gamma^{2\nu}-1)}{2\nu}\equiv-\frac{(-1)^{\nu+\frac{1}{2}(\lambda-1)}B_{\nu+\frac{1}{2}(\lambda-1)}(\gamma^{2\nu+\lambda-1}-1)}{2\nu+\lambda-1}, \Mo{\lambda}.\]

\NFolio{K38}{371}Since by \Name{Fermat}'s theorem \(\gamma^{2\nu+\lambda-1}-1\equiv\gamma^{2\nu}-1, \Mo{\lambda}\), we can cancel \(\gamma^{2\nu}-1\) as a common factor as long as this quantity is not divisible by \(\lambda\). Now choose the number \(\gamma\), which has so far been left unspecified, to be a primitive root of the prime \(\lambda\), so that \(\gamma^{2\nu}-1\) is divisible by \(\lambda\) only if \(\nu\) is a multiple of \(\frac{1}{2}(\lambda-1)\). I exclude these values of \(\nu\). We can then cancel \(\gamma^{2\nu}-1\) as a common factor of the congruence, which becomes
\[\frac{B_{\nu}}{\nu}\equiv(-1)^{\frac{1}{2}(\lambda-1)}\frac{B_{\nu+\frac{1}{2}(\lambda-1)}}{\nu+\frac{1}{2}(\lambda-1)}, \Mo{\lambda}.\]
This holds for all positive integral values of \(\nu\) except those that are multiples of \(\frac{1}{2}(\lambda-1)\). Likewise, the congruence \(A_{m}-2A_{m+\lambda-1}+A_{m+2\lambda-2}\equiv 0, \Mo{\lambda^{2}}\) gives in the present case
\[\begin{gathered} -\frac{(-1)^{\nu}B_{\nu}(\gamma^{2\nu}-1)}{2\nu}+\frac{2(-1)^{\nu+\frac{1}{2}(\lambda-1)}B_{\nu+\frac{1}{2}(\lambda-1)}(\gamma^{2\nu+\lambda-1}-1)}{2\nu+\lambda-1}\\ -\frac{(-1)^{\nu}B_{\nu+\lambda-1}(\gamma^{2\nu+2\lambda-2}-1)}{2\nu+2\lambda-2}\equiv 0, \end{gathered}\]
for the modulus \(\lambda^{2}\). By \Name{Fermat}'s theorem and with the help of the preceding congruence, this can be put in the simpler form
\[\frac{B_{\nu}}{\nu}-\frac{(-1)^{\frac{1}{2}(\lambda-1)}2B_{\nu+\frac{1}{2}(\lambda-1)}}{\nu+\frac{1}{2}(\lambda-1)}+\frac{B_{\nu+\lambda-1}}{\nu+\lambda-1}\equiv 0, \Mo{\lambda^{2}}.\]
In this congruence, besides not being a multiple of \(\frac{1}{2}(\lambda-1)\), the number \(\nu\) must be greater than 1, as follows from the condition \(m\geqq 2\), and hence \(2\nu-1\geqq 2\). The congruence \(A_{m}-3A_{m+\lambda-1}+3A_{m+2\lambda-2}-A_{m+3\lambda-3}\equiv 0, \Mo{\lambda^{3}}\) gives in the same way
\[\frac{B_{\nu}}{\nu}-\frac{(-1)^{\frac{1}{2}(\lambda-1)}3B_{\nu+\frac{1}{2}(\lambda-1)}}{\nu+\frac{1}{2}(\lambda-1)}+\frac{3B_{\nu+\lambda-1}}{\nu+\lambda-1}-\frac{(-1)^{\frac{1}{2}(\lambda-1)}B_{\nu+\frac{3}{2}(\lambda-1)}}{\nu+\frac{3}{2}(\lambda-1)}\equiv 0, \Mo{\lambda^{3}},\]
where \(\nu\) must be greater than 1 and must not be a multiple of \(\frac{1}{2}(\lambda-1)\). Continuing in this way, we get the corresponding congruences for the \Name{Bernoulli} numbers for the moduli \(\lambda^{4}\), \(\lambda^{5}\), etc., and in general
\[\frac{B_{\nu}}{\nu}-(-1)^{\mu}\frac{n}{1}\frac{B_{\nu+\mu}}{\nu+\mu}+\frac{n(n-1)}{1\cdot 2}\frac{B_{\nu+2\mu}}{\nu+2\mu}-(-1)^{\mu}\frac{n(n-1)(n-2)}{1\cdot 2\cdot 3}\frac{B_{\nu+3\mu}}{\nu+3\mu}+\cdots\equiv 0,\]
for the modulus \(\lambda^{n}\), where \(\nu\geqq\frac{1}{2}(n+1)\) and \(\nu\) must not be a multiple of \(\frac{1}{2}(\lambda-1)\), and where, for brevity, \(\frac{1}{2}(\lambda-1)\) is denoted by \(\mu\).

\NFolio{K38}{372}For a second example of how the general theorem applies, I take the coefficients of the secant series
\[\sec(v)=1+\frac{C_{1}v^{2}}{1\cdot 2}+\frac{C_{2}v^{4}}{1\cdot 2\cdot 3\cdot 4}+\frac{C_{3}v^{6}}{1\cdot 2\cdot 3\cdot 4\cdot 5\cdot 6}+\cdots,\]
where \(C_{1}=1\), \(C_{2}=5\), \(C_{3}=61\), \(C_{4}=1385\), etc. Putting \(v=x\sqrt{-1}\) gives
\[\frac{2}{e^{x}+e^{-x}}=1-\frac{C_{1}x^{2}}{1\cdot 2}+\frac{C_{2}x^{4}}{1\cdot 2\cdot 3\cdot 4}-\frac{C_{3}x^{6}}{1\cdot 2\cdot 3\cdot 4\cdot 5\cdot 6}+\cdots.\]
If we now take
\[\varphi(x)=\frac{2}{e^{x}+e^{-x}}\]
and set \(e^{\frac{1}{2}x}-e^{-\frac{1}{2}x}=z\), then \(e^{x}+e^{-x}=z^{2}+2\), and so
\[\varphi(x)=\frac{1}{1+\frac{1}{2}z^{2}}.\]

From this it is clear that \(\varphi(x)\) can be expanded in a series in powers of \(z=e^{\frac{1}{2}x}-e^{-\frac{1}{2}x}\) whose rational coefficients contain only powers of the number 2, and hence no factor \(\lambda\), in their denominators. If we therefore take \(r=\frac{1}{2}\) and \(s=-\frac{1}{2}\) in the general theorem, we find that \(\varphi(x)\) is a function of \(x\) of the form the theorem requires. Comparing the present case with the general theorem also gives
\[A_{2\nu-1}=0 \text{ and } A_{2\nu}=(-1)^{\nu}C_{\nu}.\]
The congruences found there thus give, for the secant coefficients,
\[\begin{aligned} &C_{\nu}-(-1)^{\frac{1}{2}(\lambda-1)}C_{\nu+\frac{1}{2}(\lambda-1)}\equiv 0, \Mo{\lambda}, \text{ when } \nu\geqq 1,\\ &C_{\nu}-(-1)^{\frac{1}{2}(\lambda-1)}2C_{\nu+\frac{1}{2}(\lambda-1)}+C_{\nu+\lambda-1}\equiv 0, \Mo{\lambda^{2}}, \text{ when } \nu\geqq 1,\\ &C_{\nu}-(-1)^{\frac{1}{2}(\lambda-1)}3C_{\nu+\frac{1}{2}(\lambda-1)}+3C_{\nu+\lambda-1}-(-1)^{\frac{1}{2}(\lambda-1)}C_{\nu+\frac{3}{2}(\lambda-1)}\equiv 0, \Mo{\lambda^{3}},\\ &\text{ when } \nu\geqq 2 \end{aligned},\]
and in general
\[\begin{aligned} &C_{\nu}-(-1)^{\mu}\frac{n}{1}C_{\nu+\mu}+\frac{n(n-1)}{1\cdot 2}C_{\nu+2\mu}-(-1)^{\mu}\frac{n(n-1)(n-2)}{1\cdot 2\cdot 3}C_{\nu+3\mu}+\cdots\\ &\cdots\pm C_{\nu+n\mu}\equiv0, \end{aligned}\]
for the modulus \(\lambda^{n}\), when \(\nu\geqq\frac{1}{2}n\), where for brevity \(\frac{1}{2}(\lambda-1)\) is denoted by \(\mu\).

Breslau, July 30, 1850.

\selectlanguage{english}\frenchspacing
\UnitStart{16}{PAPER 16}{16. Theory of complex numbers (1851)}
\Source{\emph{Journal de mathématiques pures et appliquées} 16 (1851), pp.~377--498}
\PaperTitle{Memoir on the Theory of Complex Numbers Composed of Roots of Unity and Integers;}
\NFolio{K39}{377}\Center{\Name{By} Mr. E.-E. KUMMER,}
\Center{Professor of Mathematics at the University of Breslau, in Silesia.}
In the present state of the subject, a complex number is generally understood to be a polynomial with integer coefficients in the irrational roots of one or more algebraic equations whose coefficients are also integers. The product of all the complex numbers derived from one of them by changing the roots of the equations it contains is a symmetric function of these roots and so will always be free of all irrationality. This product, called the \emph{norm} of the complex number, will therefore be an integer; and consequently every complex number will be an irrational factor of an integer. Likewise, if we take the coefficients of the complex number as indeterminates, the norm will represent a homogeneous form of a certain degree, of the kind that is decomposable into linear factors. At bottom, the theory of complex numbers comes down to the theory of these forms, and in that respect it is part of one of the finest branches of higher arithmetic. It is from this point of view that Mr. Lejeune Dirichlet has carried out very general investigations of forms of arbitrary degree that depend on the norms of complex numbers. He laid the foundations of this theory by discovering the general properties of these forms; but unfortunately he has so far published only a few of his main results and has given only a general idea of the new principles he used to reach them. On the other hand, the theory of complex numbers can be viewed \NFolio{K39}{378}as the theory of the decomposition of numbers into irrational factors, and from this point of view it is of great interest, both in itself and for the many important applications that have been made of it to various questions in arithmetic and higher algebra.

In this memoir I will deal only with complex numbers whose irrationalities are the imaginary roots of unity, or of the binomial equation
\[\alpha^{\lambda}=1,\]
a special kind of complex number, but one whose importance for the general theory is comparable to the importance we must attach to the solution of the binomial equation in the theory of the most general algebraic equations. The theory of these complex numbers has long been the subject of my investigations, which I have published in the \emph{Comptes rendus de l'Académie de Berlin} and in Crelle's Journal \Fn{Let us also recall the early attempts, already very interesting, that Mr. Kummer recorded in a memoir first printed in Breslau in 1844 and since included in vol. XII of this Journal. (J. \Name{Liouville}.)}. In taking up this subject again here, I mean to complete and bring together the main substance of these various memoirs and make of it a full, continuous treatise that can serve as a firm basis for further investigations in this part of number theory. I will also add two applications of complex numbers, one to the theory of the division of the circle, the other to the proof of Fermat's last theorem.

\Head{\SecMark{16-sI}{§ I. Definitions and Preliminary Theorems}§ I.\NL Definitions and Preliminary Theorems.}
The complex numbers we will be dealing with in this memoir are polynomials, with integer coefficients, in an imaginary root of the equation
\[\alpha^{\lambda}=1,\]
where \(\lambda\) is an odd prime. By means of the equation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0,\]
\NFolio{K39}{379}which contains all the imaginary roots of the equation \(\alpha^{\lambda}=1\), a complex number \(f(\alpha)\) can always be reduced to the form
\[f(\alpha)=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-2}\alpha^{\lambda-2},\]
where \(a\), \(a_{1}\), \(a_{2}\), \(\ldots\), \(a_{\lambda-2}\) are integers. It is easy to prove that this reduction can be carried out in only one way; for if we had
\[f(\alpha)=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-2}\alpha^{\lambda-2}\]
and
\[f(\alpha)=b+b_{1}\alpha+b_{2}\alpha^{2}+\ldots+b_{\lambda-2}\alpha^{\lambda-2},\]
we would conclude that
\[a-b+(a_{1}-b_{1})\alpha+(a_{2}-b_{2})\alpha^{2}+\ldots+(a_{\lambda-2}-b_{\lambda-2})\alpha^{\lambda-2}=0,\]
an equation that cannot hold because of the irreducibility of the equation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0.\]

Taking for \(\alpha\), in turn, all the different roots, which we will represent as powers of one of them by \(\alpha\), \(\alpha^{2}\), \(\alpha^{3}\), \(\ldots\), \(\alpha^{\lambda-1}\), we get the \(\lambda-1\) complex numbers
\[f(\alpha), \quad f(\alpha^{2}), \quad f(\alpha^{3}), \ldots, \quad f(\alpha^{\lambda-1}),\]
which we will call \emph{conjugate complex numbers}. Two conjugate numbers, such as \(f(\alpha^{n})\) and \(f(\alpha^{-n})\), whose roots are reciprocal, will be called \emph{reciprocal complex numbers}.

The product of all the conjugate numbers
\[f(\alpha), \quad f(\alpha^{2}), \quad f(\alpha^{3}), \ldots, \quad f(\alpha^{\lambda-1}),\]
being a symmetric function of all the roots of the equation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0,\]
reduces to a rational integer which, following Mr. Lejeune Dirichlet, we will call the \emph{norm} of the complex number \(f(\alpha)\) and \NFolio{K39}{380}denote by the letter \(N\), so that
\[N f(\alpha)=f(\alpha)\cdot f(\alpha^{2})\cdot f(\alpha^{3})\ldots f(\alpha^{\lambda-1}).\]
It follows immediately from the definition:

1°. That the conjugate numbers all have the same norm:
\[N f(\alpha^{k})=N f(\alpha);\]

2°. That the norm of the product of two or more complex numbers is equal to the product of the norms of the factors:
\[N[f(\alpha)\cdot \varphi(\alpha)]=N f(\alpha)\cdot N\varphi(\alpha).\]

The norm of the complex number
\[f(\alpha)=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-2}\alpha^{\lambda-2}\]
is a homogeneous function of degree \(\lambda-1\) in the \(\lambda-1\) indeterminates \(a\), \(a_{1}\), \(a_{2}\), \(\ldots\), \(a_{\lambda-2}\). Thus, at bottom, the theory of complex numbers is the same as the theory of these forms, and for this reason it gives rise to questions like those familiar from the theory of quadratic forms. Actually expanding the norm as a form of degree \(\lambda-1\) is very laborious, so we can spare ourselves the work by always representing it as a product of conjugate factors; besides, the discussion of these forms seems to us less simple than that of the complex numbers themselves, which are their factors, their elements, so to speak, and whose analogy with integers is striking, as we will see in what follows.

Adding and subtracting complex numbers present no difficulty, for the two complex numbers
\[f(\alpha)=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-2}\alpha^{\lambda-2}\]
and
\[\varphi(\alpha)=b+b_{1}\alpha+b_{2}\alpha^{2}+\ldots+b_{\lambda-2}\alpha^{\lambda-2}\]
immediately give the sum and the difference
\[\begin{aligned} f(\alpha)\pm\varphi(\alpha)=a\pm b&+(a_{1}\pm b_{1})\alpha+(a_{2}\pm b_{2})\alpha^{2}+\ldots\\ &+(a_{\lambda-2}\pm b_{\lambda-2})\alpha^{\lambda-2}. \end{aligned}\]

\NFolio{K39}{381}The result of multiplying the numbers \(f(\alpha)\) and \(\varphi(\alpha)\) will always be a number \(\psi(\alpha)\) of the form
\[\psi(\alpha)=c+c_{1}\alpha+c_{2}\alpha^{2}+\ldots+c_{\lambda-1}\alpha^{\lambda-1},\]
which, by means of the equation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0,\]
reduces to
\[\begin{aligned} \psi(\alpha)=c-c_{\lambda-1}&+(c_{1}-c_{\lambda-1})\alpha+(c_{2}-c_{\lambda-1})\alpha^{2}+\ldots\\ &+(c_{\lambda-2}-c_{\lambda-1})\alpha^{\lambda-2}, \end{aligned}\]
and we will have
\[\begin{aligned} c&=ab+a_{\lambda-2}b_{2}+a_{\lambda-3}b_{3}+\ldots+a_{2}b_{\lambda-2},\\ c_{1}&=a_{1}b+ab_{1}+a_{\lambda-2}b_{3}+\ldots+a_{3}b_{\lambda-2},\\ c_{2}&=a_{2}b+a_{1}b_{1}+ab_{2}+\ldots+a_{4}b_{\lambda-2},\\ \hdotsfor{2}\\ c_{\lambda-1}&=a_{\lambda-2}b_{1}+a_{\lambda-3}b_{2}+\ldots+a_{1}b_{\lambda-2}. \end{aligned}\]

Adding these equations gives
\[\begin{gathered} c+c_{1}+c_{2}+\ldots+c_{\lambda-1}\\ =(a+a_{1}+a_{2}+\ldots+a_{\lambda-2})(b+b_{1}+b_{2}+\ldots+b_{\lambda-2}), \end{gathered}\]
and since the sum of the coefficients of the product \(\psi(\alpha)\) in its reduced form is equal to
\[c+c_{1}+c_{2}+\ldots+c_{\lambda-1}-\lambda c_{\lambda-1},\]
we get the following theorem:

\emph{The sum of the coefficients of the product of two complex numbers is congruent to the product of the sums of the coefficients of the factors for the modulus \(\lambda\).}

It is clear that this theorem holds just as well for any number of factors. Applying it to the conjugate factors that make up the norm of the number
\[f(\alpha)=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-2}\alpha^{\lambda-2},\]
for which the sums of the coefficients are all equal, we have
\[N f(\alpha)\equiv(a+a_{1}+a_{2}+\ldots+a_{\lambda-2})^{\lambda-1} \Mod{\lambda}.\]

\NFolio{K39}{382}We conclude:

\emph{For the norm of a complex number to be divisible by \(\lambda\), it is necessary and sufficient that the sum of the coefficients of that number be divisible by \(\lambda\).}

But if this sum is not divisible by \(\lambda\), then by Fermat's theorem we have
\[(a+a_{1}+a_{2}+\ldots+a_{\lambda-2})^{\lambda-1}\equiv 1 \Mod{\lambda},\]
and consequently
\[N f(\alpha)\equiv 1 \Mod{\lambda}.\]

This gives us another theorem:

\emph{The norm of every complex number whose sum of coefficients is not divisible by \(\lambda\) is of the linear form \(m\lambda+1\).}

The division of complex numbers reduces at once to the case where the divisor is a noncomplex integer. Indeed, with \(\varphi(\alpha)\) as dividend and \(f(\alpha)\) as divisor, we multiply both by \(f(\alpha^{2})\cdot f(\alpha^{3})\ldots f(\alpha^{\lambda-1})\) and have the divisor \(N f(\alpha)\), which is an integer. For \(\varphi(\alpha)\) to be divisible by \(f(\alpha)\), the quotient must equal a complex integer \(\psi(\alpha)\). The equation
\[\frac{\varphi(\alpha)}{f(\alpha)}=\psi(\alpha)\]
gives
\[\frac{\varphi(\alpha)f(\alpha^{2})f(\alpha^{3})\ldots f(\alpha^{\lambda-1})}{N f(\alpha)}=\psi(\alpha),\]
from which we conclude that when the product
\[\varphi(\alpha)\cdot f(\alpha^{2})\cdot f(\alpha^{3})\ldots f(\alpha^{\lambda-1})\]
is expanded and reduced to the form
\[c+c_{1}\alpha+c_{2}\alpha^{2}+\ldots+c_{\lambda-2}\alpha^{\lambda-2},\]
all the coefficients \(c\), \(c_{1}\), \(c_{2}\), \(\ldots\), \(c_{\lambda-2}\) must be divisible by \(N f(\alpha)\); and when this condition is met, \(\varphi(\alpha)\) will indeed be divisible by \(f(\alpha)\).

\NFolio{K39}{383}\Head{\SecMark{16-sII}{§ II. Theory of Complex Units}§ II.\NL Theory of Complex Units.}
Complex numbers whose norm equals one are called \emph{complex units}. These units, always infinite in number except in the single case \(\lambda=3\), play a principal role in all questions about complex numbers, and for that reason the discussion of units must stand at the head of this theory.

First, it is plain that
\[\pm 1, \quad \pm\alpha, \quad \pm\alpha^{2}, \ldots, \quad \pm\alpha^{\lambda-1}\]
satisfy the definition of units; we will call them \emph{simple units}. It is also easy to see that the complex number
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{r-1}=\frac{1-\alpha^{r}}{1-\alpha},\]
where \(r\) denotes any integer not divisible by \(\lambda\), has as its norm the fraction
\[\frac{(1-\alpha^{r})(1-\alpha^{2r})(1-\alpha^{3r})\ldots[1-\alpha^{(\lambda-1)r}]}{(1-\alpha)(1-\alpha^{2})(1-\alpha^{3})\ldots(1-\alpha^{\lambda-1})},\]
which reduces to one. Thus \(\frac{1-\alpha^{r}}{1-\alpha}\) is a complex unit too, and since any integral power of a unit and the product of several units are always a unit, it is clear that
\[\pm\alpha^{k}\left(\frac{1-\alpha^{r}}{1-\alpha}\right)^{m}\left(\frac{1-\alpha^{s}}{1-\alpha}\right)^{n}\left(\frac{1-\alpha^{t}}{1-\alpha}\right)^{p}\ldots\]
is a unit for all integral values of the exponents \(m\), \(n\), \(p\), etc. Thus, in general, we have infinitely many different units. But the most important question in this theory, and at the same time the most delicate, is how to represent \emph{all} the units in the simplest form.

\NFolio{K39}{384}We will take up this question by proving the theorem:

\emph{Every complex unit, when divided by its reciprocal, gives a simple unit as the quotient.}

That is, if \(E(\alpha)\) is any unit, we always have
\[\frac{E(\alpha)}{E(\alpha^{-1})}=\pm\alpha^{k}.\]
First, it is clear that this quotient is a complex integer. We may therefore set
\[\frac{E(\alpha)}{E(\alpha^{-1})}=\varphi(\alpha)=a+a_{1}\alpha+a_{2}\alpha^{2}+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\]
and we will have
\[\varphi(\alpha)\varphi(\alpha^{-1})=1.\]

Carrying out the multiplication, we find
\[\begin{aligned} \varphi(\alpha)\varphi(\alpha^{-1})&=A+A_{1}\alpha+A_{2}\alpha^{2}+\ldots+A_{\lambda-1}\alpha^{\lambda-1},\\ A&=a^{2}+a_{1}^{2}+a_{2}^{2}+\ldots+a_{\lambda-1}^{2},\\ A_{1}&=aa_{1}+a_{1}a_{2}+a_{2}a_{3}+\ldots+a_{\lambda-1}a,\\ A_{2}&=aa_{2}+a_{1}a_{3}+a_{2}a_{4}+\ldots+a_{\lambda-1}a_{1},\\ \hdotsfor{2}\\ A_{\lambda-1}&=aa_{\lambda-1}+a_{1}a+a_{2}a_{1}+\ldots+a_{\lambda-1}a_{\lambda-2}, \end{aligned}\]
and taking the sum of these coefficients,
\[A+A_{1}+A_{2}+\ldots+A_{\lambda-1}=(a+a_{1}+a_{2}+\ldots+a_{\lambda-1})^{2}.\]
From the equation
\[\varphi(\alpha)\varphi(\alpha^{-1})=A+A_{1}\alpha+A_{2}\alpha^{2}+\ldots+A_{\lambda-1}\alpha^{\lambda-1}=1\]
it also follows that
\[A_{1}=A_{2}=A_{3}=\ldots=A_{\lambda-1} \text{ and } A=A_{1}+1\]
and hence that
\[1+\lambda A_{1}=(a+a_{1}+a_{2}+\ldots+a_{\lambda-1})^{2}\]
\NFolio{K39}{385}or
\[\pm 1\equiv a+a_{1}+a_{2}+\ldots+a_{\lambda-1} \Mod{\lambda}.\]
Since the complex number \(\varphi(\alpha)\) does not change in value when we increase or decrease all its coefficients by the same amount, we can plainly take
\[a+a_{1}+a_{2}+\ldots+a_{\lambda-1}=\pm 1,\]
and from this we have
\[\begin{gathered} A_{1}=0, \quad A_{2}=0, \quad A_{3}=0, \ldots, \quad A_{\lambda-1}=0,\\ A=a^{2}+a_{1}^{2}+a_{2}^{2}+\ldots+a_{\lambda-1}^{2}=1. \end{gathered}\]
But the sum of the squares of the integers \(a\), \(a_{1}\), \(a_{2}\), \(\ldots\), \(a_{\lambda-1}\) can never equal one unless one of them equals one and all the others equal zero. So we do indeed have
\[\frac{E(\alpha)}{E(\alpha^{-1})}=\varphi(\alpha)=\pm\alpha^{k}.\]

It follows easily from this theorem that all complex units can be decomposed into two factors, one a simple unit \(\alpha^{h}\) and the other a function of the periods of two terms \(\alpha+\alpha^{-1}\), \(\alpha^{2}+\alpha^{-2}\), \(\alpha^{3}+\alpha^{-3}\), etc., so that we always have
\[E(\alpha)=\alpha^{h}[c+c_{1}(\alpha+\alpha^{-1})+c_{2}(\alpha^{2}+\alpha^{-2})+\ldots+c_{\mu}(\alpha^{\mu}+\alpha^{-\mu})],\]
where for brevity we have set
\[\frac{\lambda-1}{2}=\mu.\]

Thus, in the case \(\lambda=3\), we have
\[E(\alpha)=\alpha^{h}[c+c_{1}(\alpha+\alpha^{-1})],\]
and on reducing by means of the equation \(1+\alpha+\alpha^{2}=0\), we have
\[E(\alpha)=\alpha^{h}(c-c_{1}),\]
from which
\[c-c_{1}=\pm 1\]
follows; \NFolio{K39}{386}so in this case there are no units other than
\[\pm 1, \quad \pm\alpha, \quad \pm\alpha^{2}.\]

In the case \(\lambda=5\), we have
\[E(\alpha)=\alpha^{h}[c+c_{1}(\alpha+\alpha^{-1})+c_{2}(\alpha^{2}+\alpha^{-2})],\]
and on reducing and setting \(c-c_{2}=t\), \(c_{1}-c_{2}=u\) for brevity, we have
\[E(\alpha)=\alpha^{h}[t+(\alpha+\alpha^{4})u],\]
and from this
\[E(\alpha)E(\alpha^{2})=\alpha^{3h}(t^{2}-tu-u^{2}).\]
We conclude that the quadratic form \(t^{2}-tu-u^{2}\) must equal one, and, knowing the general solution of the equation
\[t^{2}-tu-u^{2}=1,\]
we can find all the values of the complex units in the case \(\lambda=5\), which can be represented in the simple form
\[E(\alpha)=\pm\alpha^{h}(\alpha+\alpha^{4})^{m},\]
where \(m\) is any positive or negative integer.

The example given for \(\lambda=5\) is enough to show what we must look for for any value of the prime number \(\lambda\). But as we go further, we soon meet with great difficulties that we can hardly overcome without new principles. The principles we will use in the theory of complex units are due to Mr. Lejeune Dirichlet, who pointed them out in a note published in the \emph{Comptes rendus de l'Académie de Berlin} for March 30, 1846. We will also reproduce several of the fine results Mr. Kronecker found and published in 1845 in a memoir on complex units.

Let us take a system of \(\frac{\lambda-3}{2}\) complex units
\[c_{1}(\alpha), \quad c_{2}(\alpha), \quad c_{3}(\alpha), \ldots, \quad c_{\mu-1}(\alpha),\]
where
\[\mu=\frac{\lambda-1}{2},\]
\NFolio{K39}{387}all stripped of the factor \(\pm\alpha^{h}\), so that they contain only the periods of two terms \(\alpha+\alpha^{-1}\), \(\alpha^{2}+\alpha^{-2}\), etc. These units will obviously be real quantities, which we will always take to be positive. With this understood, we compose from them the form
\[c_{1}(\alpha)^{m_{1}}\cdot c_{2}(\alpha)^{m_{2}}\cdot c_{3}(\alpha)^{m_{3}}\ldots c_{\mu-1}(\alpha)^{m_{\mu-1}},\]
where the exponents \(m_{1}\), \(m_{2}\), \(m_{3}\), etc., are integers.

If this form has the property that different values of the integral exponents \(m_{1}\), \(m_{2}\), \(m_{3}\), etc., give only genuinely different units, or, what amounts to the same thing, that it never gives the ordinary unit 1 unless these exponents are all zero, then the system of units
\[c_{1}(\alpha), \quad c_{2}(\alpha), \quad c_{3}(\alpha), \ldots, \quad c_{\mu-1}(\alpha)\]
is called, following Mr. Dirichlet, \emph{an independent system}.

The condition we have just stated for an independent system amounts to saying that the determinant \(D\) of the logarithmic quantities
\[\begin{array}{llll} l c_{1}(\alpha), & l c_{2}(\alpha), & l c_{3}(\alpha), \ldots, & l c_{\mu-1}(\alpha),\\ l c_{1}(\alpha^{\gamma}), & l c_{2}(\alpha^{\gamma}), & l c_{3}(\alpha^{\gamma}), \ldots, & l c_{\mu-1}(\alpha^{\gamma}),\\ l c_{1}(\alpha^{\gamma^{2}}), & l c_{2}(\alpha^{\gamma^{2}}), & l c_{3}(\alpha^{\gamma^{2}}), \ldots, & l c_{\mu-1}(\alpha^{\gamma^{2}}),\\ \hdotsfor{4}\\ l c_{1}\left(\alpha^{\gamma^{\mu-2}}\right), & l c_{2}\left(\alpha^{\gamma^{\mu-2}}\right), & l c_{3}\left(\alpha^{\gamma^{\mu-2}}\right), \ldots, & l c_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}\right), \end{array}\]
is nonzero. (Here, as in the formulas that follow, the letter \(\gamma\) denotes a primitive root of the congruence \(\gamma^{\lambda-1}\equiv 1 \Mod{\lambda}\), and we always set \(\mu=\frac{\lambda-1}{2}\).)

To prove it, let us set
\[c_{1}(\alpha)^{m_{1}}c_{2}(\alpha)^{m_{2}}\ldots c_{\mu-1}(\alpha)^{m_{\mu-1}}=c_{1}(\alpha)^{n_{1}}c_{2}(\alpha)^{n_{2}}\ldots c_{\mu-1}(\alpha)^{n_{\mu-1}};\]
\NFolio{K39}{388}on dividing by the right-hand side of this equation and setting
\[m_{1}-n_{1}=x_{1}, \quad m_{2}-n_{2}=x_{2}, \ldots,\]
we would have
\[c_{1}(\alpha)^{x_{1}}c_{2}(\alpha)^{x_{2}}\ldots c_{\mu-1}(\alpha)^{x_{\mu-1}}=1,\]
and on changing the root \(\alpha\) to \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), \(\ldots\), \(\alpha^{\gamma^{\mu-1}}\), we would likewise have
\[\begin{gathered} c_{1}(\alpha^{\gamma})^{x_{1}}\cdot c_{2}(\alpha^{\gamma})^{x_{2}}\ldots c_{\mu-1}(\alpha^{\gamma})^{x_{\mu-1}}=1,\\ c_{1}(\alpha^{\gamma^{2}})^{x_{1}}\cdot c_{2}(\alpha^{\gamma^{2}})^{x_{2}}\ldots c_{\mu-1}(\alpha^{\gamma^{2}})^{x_{\mu-1}}=1,\\ \hdotsfor{1}\\ c_{1}\left(\alpha^{\gamma^{\mu-1}}\right)^{x_{1}}\cdot c_{2}\left(\alpha^{\gamma^{\mu-1}}\right)^{x_{2}}\ldots c_{\mu-1}\left(\alpha^{\gamma^{\mu-1}}\right)^{x_{\mu-1}}=1, \end{gathered}\]
and on taking logarithms,
\[\begin{gathered} x_{1}l c_{1}(\alpha)+x_{2}l c_{2}(\alpha)+\ldots+x_{\mu-1}l c_{\mu-1}(\alpha)=0,\\ x_{1}l c_{1}(\alpha^{\gamma})+x_{2}l c_{2}(\alpha^{\gamma})+\ldots+x_{\mu-1}l c_{\mu-1}(\alpha^{\gamma})=0,\\ \hdotsfor{1}\\ x_{1}l c_{1}\left(\alpha^{\gamma^{\mu-1}}\right)+x_{2}l c_{2}\left(\alpha^{\gamma^{\mu-1}}\right)+\ldots+x_{\mu-1}l c_{\mu-1}\left(\alpha^{\gamma^{\mu-1}}\right)=0. \end{gathered}\]
Adding these equations and noting that we have
\[c_{k}(\alpha)\cdot c_{k}\left(\alpha^{\gamma}\right)\cdot c_{k}\left(\alpha^{\gamma^{2}}\right)\ldots c_{k}\left(\alpha^{\gamma^{\mu-1}}\right)=1\]
and hence
\[l c_{k}(\alpha)+l c_{k}\left(\alpha^{\gamma}\right)+l c_{k}\left(\alpha^{\gamma^{2}}\right)+\ldots+l c_{k}\left(\alpha^{\gamma^{\mu-1}}\right)=0,\]
we get the identity
\[0=0.\]
We see from this that one of these \(\mu\) equations, the last for example, can be dropped as already contained in the others; we will then have only \(\mu-1\) different equations in as many unknowns \(x_{1}\), \(x_{2}\), \(\ldots\), \(x_{\mu-1}\). We know that if the determinant of this system is nonzero, there is only the one solution
\[x_{1}=0, \quad x_{2}=0, \ldots, \quad x_{\mu-1}=0,\]
\NFolio{K39}{389}which gives
\[m_{1}=n_{1}, \quad m_{2}=n_{2}, \ldots, \quad m_{\mu-1}=n_{\mu-1};\]
but we also know that the system has infinitely many different solutions if the determinant is zero. Thus the system of units
\[c_{1}(\alpha), \quad c_{2}(\alpha), \ldots, \quad c_{\mu-1}(\alpha)\]
will be an independent system if the determinant \(D\) is nonzero, and it will never be an independent system if \(D=0\).

A principal point of the general theory of complex units is to prove that independent systems of \(\mu-1\) units really do exist. To this end we propose the system of \(\mu-1\) conjugate units
\[c(\alpha), \quad c\left(\alpha^{\gamma}\right), \quad c\left(\alpha^{\gamma^{2}}\right), \ldots, \quad c\left(\alpha^{\gamma^{\mu-2}}\right),\]
in which \(c(\alpha)\) denotes the special unit
\[c(\alpha)=\sqrt{\frac{(1-\alpha^{\gamma})(1-\alpha^{-\gamma})}{(1-\alpha)(1-\alpha^{-1})}}=\pm\frac{\alpha^{\frac{(\lambda-1)(\gamma-1)}{2}}(1-\alpha^{\gamma})}{1-\alpha}.\]
By the method set out above, this system will be independent if the determinant \(D\) of the quantities
\[\begin{array}{llll} l c(\alpha), & l c\left(\alpha^{\gamma}\right), & l c\left(\alpha^{\gamma^{2}}\right), \ldots, & l c\left(\alpha^{\gamma^{\mu-2}}\right),\\ l c\left(\alpha^{\gamma}\right), & l c\left(\alpha^{\gamma^{2}}\right), & l c\left(\alpha^{\gamma^{3}}\right), \ldots, & l c\left(\alpha^{\gamma^{\mu-1}}\right),\\ \hdotsfor{4}\\ l c\left(\alpha^{\gamma^{\mu-2}}\right), & l c\left(\alpha^{\gamma^{\mu-1}}\right), & l c\left(\alpha^{\gamma^{\mu}}\right), \ldots, & l c\left(\alpha^{\gamma^{\mu-4}}\right), \end{array}\]
is nonzero. We will find this determinant by explicitly solving the system of linear equations
\[\begin{gathered} x l c(\alpha)+x_{1}l c\left(\alpha^{\gamma}\right)+\ldots+x_{\mu-2}l c\left(\alpha^{\gamma^{\mu-2}}\right)=A,\\ x l c\left(\alpha^{\gamma}\right)+x_{1}l c\left(\alpha^{\gamma^{2}}\right)+\ldots+x_{\mu-2}l c\left(\alpha^{\gamma^{\mu-1}}\right)=A_{1},\\ \hdotsfor{1}\\ x l c\left(\alpha^{\gamma^{\mu-2}}\right)+x_{1}l c\left(\alpha^{\gamma^{\mu-1}}\right)+\ldots+x_{\mu-2}l c\left(\alpha^{\gamma^{\mu-4}}\right)=A_{\mu-2}. \end{gathered}\]
\NFolio{K39}{390}Adding them and setting
\[A+A_{1}+\ldots+A_{\mu-2}=-A_{\mu-1},\]
we deduce, by means of the equation
\[l c(\alpha)+l c\left(\alpha^{\gamma}\right)+l c\left(\alpha^{\gamma^{2}}\right)+\ldots+l c\left(\alpha^{\gamma^{\mu-1}}\right)=0,\]
the following further equation, which we can regard as complementary:
\[x l c\left(\alpha^{\gamma^{\mu-1}}\right)+x_{1}l c(\alpha)+\ldots+x_{\mu-2}l c\left(\alpha^{\gamma^{\mu-3}}\right)=A_{\mu-1}.\]
Multiplying these equations in order by 1, \(\beta^{2k}\), \(\beta^{4k}\), \(\ldots\), \(\beta^{2(\mu-1)k}\), where \(\beta\) is a primitive root of the equation
\[\beta^{\lambda-1}=1,\]
and adding, we readily see that the left-hand side of this sum decomposes into two factors, giving
\[\begin{gathered} (x+\beta^{-2k}x_{1}+\beta^{-4k}x_{2}+\ldots+\beta^{-2(\mu-2)k}x_{\mu-2})\\ \times\left[l c(\alpha)+\beta^{2k}l c\left(\alpha^{\gamma}\right)+\beta^{4k}l c\left(\alpha^{\gamma^{2}}\right)+\ldots+\beta^{2(\mu-1)k}l c\left(\alpha^{\gamma^{\mu-1}}\right)\right]\\ =A+\beta^{2k}A_{1}+\beta^{4k}A_{2}+\ldots+\beta^{2(\mu-1)k}A_{\mu-1}. \end{gathered}\]
Hence, writing for brevity
\[\begin{aligned} l c(\alpha)+\beta^{2k}l c\left(\alpha^{\gamma}\right)&+\beta^{4k}l c\left(\alpha^{\gamma^{2}}\right)+\ldots\\ &+\beta^{2(\mu-1)k}l c\left(\alpha^{\gamma^{\mu-1}}\right)=L(\beta^{2k}) \end{aligned}\]
and
\[A+\beta^{2k}A_{1}+\beta^{4k}A_{2}+\ldots+\beta^{2(\mu-1)k}A_{\mu-1}=\psi(\beta^{2k}),\]
we have
\[x+\beta^{-2k}x_{1}+\beta^{-4k}x_{2}+\ldots+\beta^{-2(\mu-2)k}x_{\mu-2}=\frac{\psi(\beta^{2k})}{L(\beta^{2k})};\]
and from this, on multiplying by \(\beta^{2kh}-\beta^{-2k}\), taking
\[k=1, 2, 3, \ldots, \mu-1,\]
and adding, we find the complete solution of the proposed system of \NFolio{K39}{391}linear equations:
\[\begin{aligned} \mu x_{h}=\frac{(\beta^{2h}-\beta^{-2})\psi(\beta^{2})}{L(\beta^{2})}&+\frac{(\beta^{4h}-\beta^{-4})\psi(\beta^{4})}{L(\beta^{4})}+\ldots\\ &+\frac{[\beta^{2(\mu-1)h}-\beta^{-2(\mu-1)}]\psi[\beta^{2(\mu-1)}]}{L[\beta^{2(\mu-1)}]}. \end{aligned}\]
We conclude that the common denominator of all the unknowns \(x\), \(x_{1}\), \(\ldots\), \(x_{\mu-2}\) is given by the product
\[L(\beta^{2})\cdot L(\beta^{4})\ldots L(\beta^{2\mu-2}),\]
which, after the extraneous factor \(\mu\) is removed, gives the determinant we sought:
\[D=\frac{L(\beta^{2})\cdot L(\beta^{4})\cdot L(\beta^{6})\ldots L(\beta^{2\mu-2})}{\mu}.\]
Thus the proof of the independence of the proposed system of conjugate units
\[c(\alpha), \quad c\left(\alpha^{\gamma}\right), \ldots, \quad c\left(\alpha^{\gamma^{\mu-2}}\right)\]
reduces to proving that the expression
\[L(\beta^{2k})=l c(\alpha)+\beta^{2k}l c\left(\alpha^{\gamma}\right)+\beta^{4k}l c\left(\alpha^{\gamma^{2}}\right)+\ldots+\beta^{2(\mu-1)k}l c\left(\alpha^{\gamma^{\mu-1}}\right)\]
is nonzero for every one of the values
\[k=1, 2, 3, \ldots, \mu-1.\]
For this we refer the reader to Mr. Lejeune Dirichlet's celebrated memoir, published in the \emph{Actes de l'Académie de Berlin} for 1837, in which he first proved that every arithmetic progression whose first term and common difference have no common factor contains infinitely many prime numbers \Fn{A French translation of this memoir, by M. Terquem, appeared in vol. IV of this Journal. (J. \Name{Liouville}.)}. The ingenious method of this great mathematician rests likewise on the proposition we need here, and he gave a rigorous proof of it in the memoir cited. It is thus proved that the system of \(\mu-1\) conjugate units
\[c(\alpha), \quad c\left(\alpha^{\gamma}\right), \quad c\left(\alpha^{\gamma^{2}}\right), \ldots, \quad c\left(\alpha^{\gamma^{\mu-2}}\right)\]
\NFolio{K39}{392}is an independent system and, consequently, that all the general properties of independent systems we are about to explain will always hold for this remarkable system.

Let us return to the general system of \(\mu-1\) units
\[c_{1}(\alpha), \quad c_{2}(\alpha), \quad c_{3}(\alpha), \ldots, \quad c_{\mu-1}(\alpha),\]
and let us continue to assume that it is independent, that is, that the determinant \(D\) of the logarithms of these units and their conjugates is nonzero. Then we know that all the units contained in the form
\[c_{1}(\alpha)^{m_{1}}\cdot c_{2}(\alpha)^{m_{2}}\cdot c_{3}(\alpha)^{m_{3}}\ldots c_{\mu-1}(\alpha)^{m_{\mu-1}}\]
are different from one another; but in general, as the numbers \(m_{1}\), \(m_{2}\), \(\ldots\), \(m_{\mu-1}\) run through all positive and negative integer values, this form, multiplied by the simple unit \(\pm\alpha^{h}\), does not contain all possible units. To remedy this shortcoming, we will set aside the restriction that the exponents must be integers and try to express all the units, with the simple units \(\pm\alpha^{k}\) removed, by the form
\[E(\alpha)=c_{1}(\alpha)^{x_{1}}\cdot c_{2}(\alpha)^{x_{2}}\cdot c_{3}(\alpha)^{x_{3}}\ldots c_{\mu-1}(\alpha)^{x_{\mu-1}},\]
in which \(x_{1}\), \(x_{2}\), \(x_{3}\), \(\ldots\), \(x_{\mu-1}\) denote arbitrary numerical quantities. Taking the logarithms of both sides of the proposed equation and changing \(\alpha\) to \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), \(\ldots\), \(\alpha^{\gamma^{\mu-1}}\), we get the system of linear equations
\[\begin{gathered} x_{1}l c_{1}(\alpha)+x_{2}l c_{2}(\alpha)+\ldots+x_{\mu-1}l c_{\mu-1}(\alpha)=l E(\alpha),\\ x_{1}l c_{1}\left(\alpha^{\gamma}\right)+x_{2}l c_{2}\left(\alpha^{\gamma}\right)+\ldots+x_{\mu-1}l c_{\mu-1}\left(\alpha^{\gamma}\right)=l E\left(\alpha^{\gamma}\right),\\ \hdotsfor{1}\\ x_{1}l c_{1}\left(\alpha^{\gamma^{\mu-1}}\right)+x_{2}l c_{2}\left(\alpha^{\gamma^{\mu-1}}\right)+\ldots+x_{\mu-1}l c_{\mu-1}\left(\alpha^{\gamma^{\mu-1}}\right)=l E\left(\alpha^{\gamma^{\mu-1}}\right), \end{gathered}\]
one of which, say the last, can be dropped because it is already contained in the others. Solving these linear equations, whose determinant by hypothesis is nonzero, \NFolio{K39}{393}always gives finite and determinate values of the unknowns \(x_1\), \(x_2\), \(\ldots\), \(x_{\mu-1}\), independent of the root \(\alpha\), because the system remains the same when we change \(\alpha\) to \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), etc. Thus:

\emph{All complex units without exception can be represented as products of powers of \(\mu-1\) independent units, together with the simple units \(\pm\alpha^{h}\), if we allow arbitrary numerical exponents for these powers.}

If in the expression
\[E(\alpha)=c_1(\alpha)^{x_1}\cdot c_2(\alpha)^{x_2}\cdot c_3(\alpha)^{x_3}\ldots c_{\mu-1}(\alpha)^{x_{\mu-1}}\]
we separate off the greatest integers contained in the exponents and set
\[x_1=m_1+\delta_1, \quad x_2=m_2+\delta_2,\ldots, \quad x_{\mu-1}=m_{\mu-1}+\delta_{\mu-1},\]
where \(\delta_1\), \(\delta_2\), \(\ldots\), \(\delta_{\mu-1}\) lie between the limits 0 and 1, we have
\[E(\alpha)=c_1(\alpha)^{m_1}\cdot c_2(\alpha)^{m_2}\ldots c_{\mu-1}(\alpha)^{m_{\mu-1}}\cdot c_1(\alpha)^{\delta_1}\cdot c_2(\alpha)^{\delta_2}\ldots c_{\mu-1}(\alpha)^{\delta_{\mu-1}}.\]
The second factor \(c_1(\alpha)^{\delta_1}\cdot c_2(\alpha)^{\delta_2}\ldots c_{\mu-1}(\alpha)^{\delta_{\mu-1}}\), which for brevity we denote by \(F(\alpha)\), must be an integral complex unit just as \(E(\alpha)\) is. Let us then write
\[F(\alpha)=a(\alpha+\alpha^{-1})+a_1\left(\alpha^{\gamma}+\alpha^{-\gamma}\right)+\ldots+a_{\mu-1}\left(\alpha^{\gamma^{\mu-1}}+\alpha^{-\gamma^{\mu-1}}\right),\]
and hence
\[\begin{aligned} F\left(\alpha^{\gamma}\right)&=a\left(\alpha^{\gamma}+\alpha^{-\gamma}\right)+a_1\left(\alpha^{\gamma^{2}}+\alpha^{-\gamma^{2}}\right)+\ldots+a_{\mu-1}(\alpha+\alpha^{-1}), \\ F\left(\alpha^{\gamma^{2}}\right)&=a\left(\alpha^{\gamma^{2}}+\alpha^{-\gamma^{2}}\right)+a_1\left(\alpha^{\gamma^{3}}+\alpha^{-\gamma^{3}}\right)+\ldots+a_{\mu-1}\left(\alpha^{\gamma}+\alpha^{-\gamma}\right), \\ \hdotsfor{2} \\ F\left(\alpha^{\gamma^{\mu-1}}\right)&=a\left(\alpha^{\gamma^{\mu-1}}+\alpha^{-\gamma^{\mu-1}}\right)+a_1(\alpha+\alpha^{-1})+\ldots+a_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}+\alpha^{-\gamma^{\mu-2}}\right). \end{aligned}\]
Solving this system of equations for the coefficients \(a\), \NFolio{K39}{394}\(a_1\), \(a_2\), \(\ldots\), \(a_{\mu-1}\), we readily find
\[\begin{aligned} -\lambda a&=(2-\alpha-\alpha^{-1})F(\alpha)+\left(2-\alpha^{\gamma}-\alpha^{-\gamma}\right)F\left(\alpha^{\gamma}\right)+\ldots \\ &\quad +\left(2-\alpha^{\gamma^{\mu-1}}-\alpha^{-\gamma^{\mu-1}}\right)F\left(\alpha^{\gamma^{\mu-1}}\right), \\ -\lambda a_1&=\left(2-\alpha^{\gamma}-\alpha^{-\gamma}\right)F(\alpha)+\left(2-\alpha^{\gamma^{2}}-\alpha^{-\gamma^{2}}\right)F\left(\alpha^{\gamma}\right)+\ldots \\ &\quad +(2-\alpha-\alpha^{-1})F\left(\alpha^{\gamma^{\mu-1}}\right), \\ \hdotsfor{2} \\ -\lambda a_{\mu-1}&=\left(2-\alpha^{\gamma^{\mu-1}}-\alpha^{-\gamma^{\mu-1}}\right)F(\alpha)+(2-\alpha-\alpha^{-1})F\left(\alpha^{\gamma}\right)+\ldots \\ &\quad +\left(2-\alpha^{\gamma^{\mu-2}}-\alpha^{-\gamma^{\mu-2}}\right)F\left(\alpha^{\gamma^{\mu-1}}\right) \end{aligned}.\]
The quantities \(2-\alpha-\alpha^{-1}\), \(2-\alpha^{\gamma}-\alpha^{-\gamma}\), etc., are all positive and lie between the limits 0 and 4, for we have
\[\alpha+\alpha^{-1}=2\cos\frac{2k\pi}{\lambda}\]
and
\[2-\alpha-\alpha^{-1}=\left(2\sin\frac{k\pi}{\lambda}\right)^{2}.\]
Since the exponents \(\delta_1\), \(\delta_2\), \(\ldots\), \(\delta_{\mu-1}\) lie between the limits 0 and 1, we also see that for each given system of independent units the quantities \(F(\alpha)\), \(F\left(\alpha^{\gamma}\right)\), etc., cannot exceed certain limits that we can fix in each particular case. It follows that the coefficients \(a\), \(a_1\), \(a_2\), \(\ldots\), \(a_{\mu-1}\) are all negative and lie between fixed limits; and since these coefficients are integers as well, we conclude that there are only a finite and limited number of admissible values for these coefficients and, consequently, only finitely many units such as \(F(\alpha)\).

We can state the result as follows:

\emph{If \(c_1(\alpha)\), \(c_2(\alpha)\), \(\ldots\), \(c_{\mu-1}(\alpha)\) are \(\mu-1\) independent units and \(m_1\), \(m_2\), \(m_3\), \(\ldots\), \(m_{\mu-1}\) run through all the positive and negative integers, there are always \NFolio{K39}{395}finitely many units that, when multiplied by the units contained in the form}
\[\pm\alpha^{h}c_1(\alpha)^{m_1}\cdot c_2(\alpha)^{m_2}\ldots c_{\mu-1}(\alpha)^{m_{\mu-1}},\]
\emph{produce all possible units.}

Let us now return to the form
\[E(\alpha)=c_1(\alpha)^{x_1}\cdot c_2(\alpha)^{x_2}\cdot c_3(\alpha)^{x_3}\ldots c_{\mu-1}(\alpha)^{x_{\mu-1}},\]
and suppose the exponents \(x_1\), \(x_2\), \(\ldots\), \(x_{\mu-1}\) are chosen so as to make \(E(\alpha)\) an integral complex unit. Let us raise it to an indeterminate integral power \(n\) and separate off the greatest integers in
\[nx_1=m_1+\delta_1, \quad nx_2=m_2+\delta_2,\ldots, \quad nx_{\mu-1}=m_{\mu-1}+\delta_{\mu-1},\]
so that \(\delta_1\), \(\delta_2\), \(\ldots\), \(\delta_{\mu-1}\) are all between the limits 0 and 1; then we have
\[E(\alpha)^{n}=c_1(\alpha)^{m_1}\cdot c_2(\alpha)^{m_2}\ldots c_{\mu-1}(\alpha)^{m_{\mu-1}}\cdot c_1(\alpha)^{\delta_1}\cdot c_2(\alpha)^{\delta_2}\ldots c_{\mu-1}(\alpha)^{\delta_{\mu-1}}.\]
Now, as we give the exponent \(n\) the values 1, 2, 3, 4, \(\ldots\), and so on, the integers \(m_1\), \(m_2\), \(\ldots\), \(m_{\mu-1}\) and the fractional parts \(\delta_1\), \(\delta_2\), \(\ldots\), \(\delta_{\mu-1}\) will change in value. But since we have proved that the form
\[c_1(\alpha)^{\delta_1}\cdot c_2(\alpha)^{\delta_2}\ldots c_{\mu-1}(\alpha)^{\delta_{\mu-1}},\]
with \(\delta_1\), \(\delta_2\), \(\ldots\), \(\delta_{\mu-1}\) always between 0 and 1, can contain only finitely many different units, this second factor must recur and remain the same for a certain sequence of values of the exponent \(n\). Let \(n\) and \(n'\) be two exponents with the same second factor, and let \(m_1'\), \(m_2'\), \(\ldots\), \(m_{\mu-1}'\) be the integral exponents in the expression for \(E(\alpha)^{n'}\); then we have
\[\begin{aligned} E(\alpha)^{n}&=c_1(\alpha)^{m_1}\cdot c_2(\alpha)^{m_2}\ldots c_{\mu-1}(\alpha)^{m_{\mu-1}}\cdot c_1(\alpha)^{\delta_1}\cdot c_2(\alpha)^{\delta_2}\ldots c_{\mu-1}(\alpha)^{\delta_{\mu-1}}, \\ E(\alpha)^{n'}&=c_1(\alpha)^{m_1'}\cdot c_2(\alpha)^{m_2'}\ldots c_{\mu-1}(\alpha)^{m_{\mu-1}'}\cdot c_1(\alpha)^{\delta_1}\cdot c_2(\alpha)^{\delta_2}\ldots c_{\mu-1}(\alpha)^{\delta_{\mu-1}} \end{aligned},\]
\NFolio{K39}{396}and on dividing,
\[E(\alpha)^{n-n'}=c_1(\alpha)^{m_1-m_1'}\cdot c_2(\alpha)^{m_2-m_2'}\ldots c_{\mu-1}(\alpha)^{m_{\mu-1}-m_{\mu-1}'}.\]

We therefore have the following theorem:

\emph{For every complex unit there is always a certain integral power that can be expressed as a product of integral powers of a given system of \(\mu-1\) independent units.}

The same result can also be stated as follows:

\emph{The form}
\[\pm\alpha^{h}c_1(\alpha)^{x_1}\cdot c_2(\alpha)^{x_2}\cdot c_3(\alpha)^{x_3}\ldots c_{\mu-1}(\alpha)^{x_{\mu-1}}\]
\emph{contains integral complex units only for rational values of the exponents \(x_1\), \(x_2\), \(\ldots\), \(x_{\mu-1}\) whose denominators do not exceed a certain fixed bound, but for such values it represents all possible units.}

Thus, for example, the system of units
\[c(\alpha), \quad c\left(\alpha^{\gamma}\right), \quad c\left(\alpha^{\gamma^{2}}\right),\ldots, \quad c\left(\alpha^{\gamma^{\mu-2}}\right),\]
where
\[c(\alpha)=\sqrt{\frac{(1-\alpha^{\gamma})(1-\alpha^{-\gamma})}{(1-\alpha)(1-\alpha^{-1})}},\]
which we have proved to be independent, suffices to represent all complex units. But this representation has the disadvantage that it generally requires fractional powers or radicals, and gives rational and integral units only for sets of values of these fractional exponents that cannot be specified a priori. We will therefore deduce from it another system of independent units such that the product of its \emph{integral} powers contains all possible units.

Let us take a system of \(\mu-1\) independent units
\[\varepsilon_1(\alpha), \quad \varepsilon_2(\alpha), \quad \varepsilon_3(\alpha),\ldots, \quad \varepsilon_{\mu-1}(\alpha).\]
\NFolio{K39}{397}By the theorem we have just proved, certain integral powers of these units can be expressed in integral powers of the units
\[c(\alpha), \quad c\left(\alpha^{\gamma}\right), \quad c\left(\alpha^{\gamma^{2}}\right),\ldots, \quad c\left(\alpha^{\gamma^{\mu-2}}\right);\]
so we can set
\[\begin{aligned} \varepsilon_1(\alpha)^{n_1}&=c(\alpha)^{r_1^1}\cdot c\left(\alpha^{\gamma}\right)^{r_2^1}\ldots c\left(\alpha^{\gamma^{\mu-2}}\right)^{r_{\mu-1}^1}, \\ \varepsilon_2(\alpha)^{n_2}&=c(\alpha)^{r_1^2}\cdot c\left(\alpha^{\gamma}\right)^{r_2^2}\ldots c\left(\alpha^{\gamma^{\mu-2}}\right)^{r_{\mu-1}^2}, \\ \hdotsfor{2} \\ \varepsilon_{\mu-1}(\alpha)^{n_{\mu-1}}&=c(\alpha)^{r_1^{\mu-1}}\cdot c\left(\alpha^{\gamma}\right)^{r_2^{\mu-1}}\ldots c\left(\alpha^{\gamma^{\mu-2}}\right)^{r_{\mu-1}^{\mu-1}}, \end{aligned}\]
where the exponents \(n_1\), \(n_2\), \(\ldots\), \(n_{\mu-1}\) are integers that do not exceed finite, determinate bounds, and the exponents \(r_1^1\), \(r_2^1\), etc., are integers as well. Taking the logarithms of these equations, we have
\[\begin{aligned} n_1l\varepsilon_1(\alpha)&=r_1^1lc(\alpha)+r_2^1lc\left(\alpha^{\gamma}\right)+\ldots+r_{\mu-1}^1lc\left(\alpha^{\gamma^{\mu-2}}\right), \\ n_2l\varepsilon_2(\alpha)&=r_1^2lc(\alpha)+r_2^2lc\left(\alpha^{\gamma}\right)+\ldots+r_{\mu-1}^2lc\left(\alpha^{\gamma^{\mu-2}}\right), \\ \hdotsfor{2} \\ n_{\mu-1}l\varepsilon_{\mu-1}(\alpha)&=r_1^{\mu-1}lc(\alpha)+r_2^{\mu-1}lc\left(\alpha^{\gamma}\right)+\ldots+r_{\mu-1}^{\mu-1}lc\left(\alpha^{\gamma^{\mu-2}}\right). \end{aligned}\]
Let \(\Delta\) denote the determinant of the quantities
\[\begin{array}{lll} l\varepsilon_1(\alpha), & l\varepsilon_2(\alpha),\ldots, & l\varepsilon_{\mu-1}(\alpha), \\ l\varepsilon_1\left(\alpha^{\gamma}\right), & l\varepsilon_2\left(\alpha^{\gamma}\right),\ldots, & l\varepsilon_{\mu-1}\left(\alpha^{\gamma}\right), \\ \hdotsfor{3} \\ l\varepsilon_1\left(\alpha^{\gamma^{\mu-2}}\right), & l\varepsilon_2\left(\alpha^{\gamma^{\mu-2}}\right),\ldots, & l\varepsilon_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}\right). \end{array}\]
\NFolio{K39}{398}Similarly, let \(D\) be the determinant of the quantities
\[\begin{array}{lll} lc(\alpha), & lc\left(\alpha^{\gamma}\right),\ldots, & lc\left(\alpha^{\gamma^{\mu-2}}\right), \\ lc\left(\alpha^{\gamma}\right), & lc\left(\alpha^{\gamma^{2}}\right),\ldots, & lc\left(\alpha^{\gamma^{\mu-1}}\right), \\ \hdotsfor{3} \\ lc\left(\alpha^{\gamma^{\mu-2}}\right), & lc\left(\alpha^{\gamma^{\mu-1}}\right),\ldots, & lc\left(\alpha^{\gamma^{\mu-4}}\right), \end{array}\]
and \(R\) the determinant of the system of numbers
\[\begin{array}{lll} r_1^1, & r_2^1,\ldots, & r_{\mu-1}^1, \\ r_1^2, & r_2^2,\ldots, & r_{\mu-1}^2, \\ \hdotsfor{3} \\ r_1^{\mu-1}, & r_2^{\mu-1},\ldots, & r_{\mu-1}^{\mu-1}. \end{array}\]
Looking at the expressions for the quantities \(l\varepsilon_1(\alpha)\), \(l\varepsilon_2(\alpha)\), etc., and the expressions we get from them by changing the root \(\alpha\) to \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), etc., we readily see that the determinant \(\Delta\) is composed of the two determinants \(D\) and \(R\); in fact, we have
\[\Delta=\frac{R\cdot D}{n_1\cdot n_2\ldots n_{\mu-1}}.\]
If we exclude all sets of values of the integers \(r_k^h\) that would give
\[R=0,\]
and consequently also
\[\Delta=0,\]
the smallest value of \(R\), which is an integer, will be
\[R=1.\]
Moreover, we know that the determinant \(D\) has a finite, determinate, nonzero value, and that the numbers \(n_1\), \(n_2\), \(\ldots\), \(n_{\mu-1}\) do not exceed a fixed bound; we conclude that there will always be a finite, determinate \emph{minimum} value of \(\Delta\), that is, \NFolio{K39}{399}among the infinitely many systems of \(\mu-1\) independent units, there will never be one whose determinant \(\Delta\) is below a certain finite bound.

We call \emph{a fundamental system} any independent system of \(\mu-1\) units for which the determinant \(\Delta\) has the \emph{minimum} value we have just proved to exist. Let us also suppose that the units
\[\varepsilon_1(\alpha), \quad \varepsilon_2(\alpha),\ldots, \quad \varepsilon_{\mu-1}(\alpha)\]
represent such a fundamental system, whose determinant \(\Delta\) has the least possible value. With this understood, we will prove that the form
\[\pm\alpha^{h}\varepsilon_1(\alpha)^{m_1}\cdot \varepsilon_2(\alpha)^{m_2}\cdot \varepsilon_3(\alpha)^{m_3}\ldots\varepsilon_{\mu-1}(\alpha)^{m_{\mu-1}},\]
for \emph{integral} values of the exponents \(m_1\), \(m_2\), \(m_3\), \(\ldots\), \(m_{\mu-1}\), gives all the units without exception. Indeed, suppose there were a unit not included in this form. We know that it could always be represented by the form
\[\pm\alpha^{h}\varepsilon_1(\alpha)^{x_1}\cdot \varepsilon_2(\alpha)^{x_2}\cdot \varepsilon_3(\alpha)^{x_3}\ldots\varepsilon_{\mu-1}(\alpha)^{x_{\mu-1}}\]
for fractional values of \(x_1\), \(x_2\), \(\ldots\), \(x_{\mu-1}\); so, separating off the greatest integers contained in these exponents and setting, as above,
\[x_1=m_1+\delta_1, \quad x_2=m_2+\delta_2,\ldots, \quad x_{\mu-1}=m_{\mu-1}+\delta_{\mu-1},\]
where \(m_1\), \(m_2\), \(\ldots\), \(m_{\mu-1}\) are integers and \(\delta_1\), \(\delta_2\), \(\ldots\), \(\delta_{\mu-1}\) lie between 0 and 1, this complex unit would take the form
\[\pm\alpha^{h}\varepsilon_1(\alpha)^{m_1}\cdot \varepsilon_2(\alpha)^{m_2}\ldots\varepsilon_{\mu-1}(\alpha)^{m_{\mu-1}}\cdot \varepsilon_1(\alpha)^{\delta_1}\cdot \varepsilon_2(\alpha)^{\delta_2}\ldots\varepsilon_{\mu-1}(\alpha)^{\delta_{\mu-1}},\]
and it would follow that
\[\varepsilon_1(\alpha)^{\delta_1}\cdot \varepsilon_2(\alpha)^{\delta_2}\ldots\varepsilon_{\mu-1}(\alpha)^{\delta_{\mu-1}}=E(\alpha)\]
would again be an integral complex unit. The quantities \(\delta_1\), \(\delta_2\), \(\ldots\), \(\delta_{\mu-1}\), which are less than one, could not all be zero; let us suppose, then, that \(\delta_1\) is nonzero and take the \NFolio{K39}{400}new system of \(\mu-1\) units
\[E(\alpha), \quad \varepsilon_2(\alpha), \quad \varepsilon_3(\alpha),\ldots, \quad \varepsilon_{\mu-1}(\alpha).\]
The determinant of the logarithms of this system,
\[\begin{array}{llll} lE(\alpha), & l\varepsilon_2(\alpha), & l\varepsilon_3(\alpha),\ldots, & l\varepsilon_{\mu-1}(\alpha), \\ lE\left(\alpha^{\gamma}\right), & l\varepsilon_2\left(\alpha^{\gamma}\right), & l\varepsilon_3\left(\alpha^{\gamma}\right),\ldots, & l\varepsilon_{\mu-1}\left(\alpha^{\gamma}\right), \\ \hdotsfor{4} \\ lE\left(\alpha^{\gamma^{\mu-2}}\right), & l\varepsilon_2\left(\alpha^{\gamma^{\mu-2}}\right), & l\varepsilon_3\left(\alpha^{\gamma^{\mu-2}}\right),\ldots, & l\varepsilon_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}\right), \end{array}\]
which we will denote by \(\Delta'\), reduces at once to the determinant \(\Delta\); for by means of the equation
\[lE(\alpha)=\delta_1l\varepsilon_1(\alpha)+\delta_2l\varepsilon_2(\alpha)+\ldots+\delta_{\mu-1}l\varepsilon_{\mu-1}(\alpha)\]
and the equations we get from it by changing \(\alpha\) to \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), \(\ldots\), \(\alpha^{\gamma^{\mu-1}}\), we find
\[\Delta'=\delta_1\Delta.\]
But since \(\delta_1\) is less than 1 and nonzero, there would be a system of \(\mu-1\) independent units with a determinant \(\Delta'\) less than \(\Delta\), that is, less than the least of them all, which is absurd. So we have this important theorem:

\emph{There always exist systems of \(\mu-1\) fundamental units such that, by raising them to integral powers, multiplying, and adjoining the factor \(\pm\alpha^{h}\), we produce all possible units, and such that by taking different combinations of the exponents we produce only genuinely different units.}

Actually computing systems of fundamental units is always very laborious, so we will not stop to explain the methods for doing so; instead, we will end this outline of the principal properties of complex units by proving that there are always infinitely many different systems of fundamental units and by showing how they are related.

\NFolio{K39}{401}To do this we take the \(\mu-1\) units
\[E_1(\alpha), \quad E_2(\alpha), \quad E_3(\alpha),\ldots, \quad E_{\mu-1}(\alpha),\]
expressed in terms of the fundamental units
\[\varepsilon_1(\alpha), \quad \varepsilon_2(\alpha),\ldots, \quad \varepsilon_{\mu-1}(\alpha)\]
as follows:
\[\begin{aligned} E_1(\alpha)&=\varepsilon_1(\alpha)^{r_1^1}\cdot \varepsilon_2(\alpha)^{r_2^1}\ldots\varepsilon_{\mu-1}(\alpha)^{r_{\mu-1}^1}, \\ E_2(\alpha)&=\varepsilon_1(\alpha)^{r_1^2}\cdot \varepsilon_2(\alpha)^{r_2^2}\ldots\varepsilon_{\mu-1}(\alpha)^{r_{\mu-1}^2}, \\ \hdotsfor{2} \\ E_{\mu-1}(\alpha)&=\varepsilon_1(\alpha)^{r_1^{\mu-1}}\cdot \varepsilon_2(\alpha)^{r_2^{\mu-1}}\ldots\varepsilon_{\mu-1}(\alpha)^{r_{\mu-1}^{\mu-1}}, \end{aligned}\]
where all the exponents \(r_k^h\) are integers. Taking logarithms, we have
\[\begin{aligned} lE_1(\alpha)&=r_1^1l\varepsilon_1(\alpha)+r_2^1l\varepsilon_2(\alpha)+\ldots+r_{\mu-1}^1l\varepsilon_{\mu-1}(\alpha), \\ lE_2(\alpha)&=r_1^2l\varepsilon_1(\alpha)+r_2^2l\varepsilon_2(\alpha)+\ldots+r_{\mu-1}^2l\varepsilon_{\mu-1}(\alpha), \\ \hdotsfor{2} \\ lE_{\mu-1}(\alpha)&=r_1^{\mu-1}l\varepsilon_1(\alpha)+r_2^{\mu-1}l\varepsilon_2(\alpha)+\ldots+r_{\mu-1}^{\mu-1}l\varepsilon_{\mu-1}(\alpha). \end{aligned}\]
Thus, if as above we denote by \(R\) the determinant of the integers \(r_1^1\), \(r_2^1\), etc., by \(\Delta\) the determinant of the system of fundamental units
\[\varepsilon_1(\alpha), \quad \varepsilon_2(\alpha),\ldots, \quad \varepsilon_{\mu-1}(\alpha),\]
and by \(\Delta_1\) the analogous determinant of the logarithms of the system \(E_1(\alpha)\), \(E_2(\alpha)\), etc., then for the same reason as above we will have
\[\Delta_1=R\Delta.\]
So whenever the determinant \(R\) equals one, we will have
\[\Delta_1=\Delta,\]
and consequently the system of units
\[E_1(\alpha), \quad E_2(\alpha),\ldots, \quad E_{\mu-1}(\alpha)\]
\NFolio{K39}{402}will be a fundamental system. Thus from a single fundamental system we will deduce all the infinitely many others, without exception.

Since the determinant \(R\) is an integer, we also see that the quotient we get by dividing the determinant of any independent system by the determinant of the fundamental system is an integer.

\Head{\SecMark{16-sIII}{§ III. On the Periods of the Roots of the Equation 1+α+α\string^2+…+α\string^λ-1=0 and Their Correspondence with the Roots of Analogous Congruences}§ III.\NL On the Periods of the Roots of the Equation \(1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0\) and Their Correspondence with the Roots of Analogous Congruences.}
After dealing with the case where the norm of a complex number is equal to one, we turn to the general discussion of complex numbers whose norms are arbitrary integers. But to approach the question in all the generality it requires, we will not confine ourselves to the case in which the complex numbers are composed of the individual roots of the equation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0,\]
but will also allow them to contain periods of these roots. At first sight, complex numbers composed of periods seem less general than those that contain the individual roots; but since periods consisting of only one term are the individual roots, we see that the discussion of complex numbers composed of periods will cover all the complex numbers as we set them out at the beginning.

We begin by setting out the principles for calculating with periods that we will use in the rest of this memoir. Let \(e\) and \(f\) be two factors of the number \(\lambda-1\), so that
\[\lambda-1=e\cdot f;\]
and, as above, let \(\gamma\) be a primitive root of the congruence
\[\gamma^{\lambda-1}\equiv 1 \Mod{\lambda}.\]
\NFolio{K39}{403}Then the imaginary roots of the equation
\[\alpha^{\lambda}=1\]
can be arranged in \(e\) periods of \(f\) terms, as follows:
\[\begin{aligned} \eta&=\alpha+\alpha^{\gamma^{e}}+\alpha^{\gamma^{2e}}+\ldots+\alpha^{\gamma^{(f-1)e}}, \\ \eta_1&=\alpha^{\gamma}+\alpha^{\gamma^{e+1}}+\alpha^{\gamma^{2e+1}}+\ldots+\alpha^{\gamma^{(f-1)e+1}}, \\ \eta_2&=\alpha^{\gamma^{2}}+\alpha^{\gamma^{e+2}}+\alpha^{\gamma^{2e+2}}+\ldots+\alpha^{\gamma^{(f-1)e+2}}, \\ \hdotsfor{2} \\ \eta_{e-1}&=\alpha^{\gamma^{e-1}}+\alpha^{\gamma^{2e-1}}+\alpha^{\gamma^{3e-1}}+\ldots+\alpha^{\gamma^{fe-1}}. \end{aligned}\]
These periods form a cycle such that if we continue the sequence
\[\eta, \quad \eta_1, \quad \eta_2,\ldots, \quad \eta_{e-1},\]
we have
\[\eta_e=\eta, \quad \eta_{e+1}=\eta_1,\]
and in general
\[\eta_{ke+h}=\eta_h.\]
Changing \(\alpha\) to \(\alpha^{\gamma^{k}}\) will not alter the cyclic order of the periods, for in place of the sequence
\[\eta, \quad \eta_1, \quad \eta_2,\ldots, \quad \eta_{e-1}\]
we will have, in the same order,
\[\eta_k, \quad \eta_{k+1}, \quad \eta_{k+2},\ldots, \quad \eta_{k-1}.\]

The sum of all the periods, being the same as the sum of all the roots of the equation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0,\]
is equal to negative one:
\[\eta+\eta_1+\eta_2+\ldots+\eta_{e-1}=-1.\]

The product of two periods is always a linear function of all the periods of the same rank. When we multiply the \NFolio{K39}{404}two periods \(\eta\) and \(\eta_k\), we find
\[\eta\eta_k=n^{k}f+m^{k}\eta+m_1^{k}\eta_1+m_2^{k}\eta_2+\ldots+m_{e-1}^{k}\eta_{e-1}.\]
Changing the periods \(\eta\) to \(\eta_r\), \(\eta_1\) to \(\eta_{r+1}\), \(\eta_2\) to \(\eta_{r+2}\), etc., we also have
\[\eta_r\eta_{r+k}=n^{k}f+m^{k}\eta_r+m_1^{k}\eta_{r+1}+m_2^{k}\eta_{r+2}+\ldots+m_{e-1}^{k}\eta_{r-1},\]
and setting
\[k=0, 1, 2,\ldots, e-1,\]
we have the system of equations
\[\EqKey{en-eq-543-A}\left\{\begin{aligned} \eta^{2}&=nf+m\eta+m_1\eta_1+m_2\eta_2+\ldots+m_{e-1}\eta_{e-1}, \\ \eta\eta_1&=n^{1}f+m^{1}\eta+m_1^{1}\eta_1+m_2^{1}\eta_2+\ldots+m_{e-1}^{1}\eta_{e-1}, \\ \eta\eta_2&=n^{2}f+m^{2}\eta+m_1^{2}\eta_1+m_2^{2}\eta_2+\ldots+m_{e-1}^{2}\eta_{e-1}, \\ \hdotsfor{2} \\ \eta\eta_{e-1}&=n^{e-1}f+m^{e-1}\eta+m_1^{e-1}\eta_1+m_2^{e-1}\eta_2+\ldots+m_{e-1}^{e-1}\eta_{e-1}. \end{aligned}\right. \tag{A}\]
In these fundamental equations for calculating with periods, the coefficients \(n^{k}\) are always zero, except: 1° when \(f\) is even and \(k=0\); 2° when \(f\) is odd and \(k=\frac{1}{2}e\); in these two cases we have \(n^{k}=1\). The other coefficients \(m_h^{k}\) are integers such that \(m_h^{k}\) equals the number of pairs of values of \(x\) and \(y\) that are positive (including zero), less than \(f\), and satisfy the congruence
\[\gamma^{k+xe}+1\equiv\gamma^{h+ye} \Mod{\lambda}.\]
If we consider the individual roots \(\alpha\), \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), etc., of which each period contains \(f\), we see that the product of two periods will contain \(f^{2}\) of them, and from this we readily conclude that we always have
\[n^{k}+m^{k}+m_1^{k}+m_2^{k}+\ldots+m_{e-1}^{k}=f.\]
If, in the formula for the product of the two periods \(\eta_r\), \(\eta_{r+k}\), we set successively
\[r=0, 1, 2,\ldots, e-1.\]
\NFolio{K39}{405}and add, we find
\[\begin{aligned} &\eta\eta_k+\eta_1\eta_{k+1}+\eta_2\eta_{k+2}+\ldots+\eta_{e-1}\eta_{k-1} \\ &=n^{k}ef-m^{k}-m_1^{k}-m_2^{k}-\ldots-m_{e-1}^{k}, \end{aligned}\]
and from this
\[\eta\eta_k+\eta_1\eta_{k+1}+\eta_2\eta_{k+2}+\ldots+\eta_{e-1}\eta_{k-1}=n^{k}\lambda-f.\]
So, by the given value of \(n^{k}\), this sum is equal to \(-f\) except in the cases: 1° when \(f\) is even and \(k=0\); 2° when \(f\) is odd and \(k=\frac{1}{2}e\), in which this sum equals \(\lambda-f\).

Multiplying the given expression for the product of the two periods \(\eta_r\), \(\eta_{r+k}\) by \(\eta_{r+h}\), then taking
\[r=0, 1, 2,\ldots, e-1,\]
adding, and reducing with the aid of the formulas given above, we find
\[\begin{aligned} &\eta\eta_k\eta_h+\eta_1\eta_{k+1}\eta_{h+1}+\eta_2\eta_{k+2}\eta_{h+2}+\ldots+\eta_{e-1}\eta_{k-1}\eta_{h-1} \\ &=-f^{2}+\lambda m_h^{k}, \end{aligned}\]
if \(f\) is even;
\[\begin{aligned} &\eta\eta_k\eta_h+\eta_1\eta_{k+1}\eta_{h+1}+\eta_2\eta_{k+2}\eta_{h+2}+\ldots+\eta_{e-1}\eta_{k-1}\eta_{h-1} \\ &=-f^{2}+\lambda m_{h+\frac{1}{2}e}^{k}, \end{aligned}\]
if \(f\) is odd.

Since in these formulas the letters \(k\) and \(h\) can be interchanged, we derive this remarkable property of the coefficients of the system of equations \Go{en-eq-543-A}{(A)}:
\[m_h^{k}=m_k^{h}\]
if \(f\) is even;
\[m_{h+\frac{1}{2}e}^{k}=m_{k+\frac{1}{2}e}^{h}\]
if \(f\) is odd.

Another relation of the same kind comes from the expression for the product \(\eta_r\eta_{r+k}\): changing \(k\) to \(e-k\) and \(r\) to \(r+k\) and comparing with the original expression, we find
\[m_h^{k}=m_{h-k}^{e-k}.\]

\NFolio{K39}{406}In the system of equations \Go{en-eq-543-A}{(A)} we can take the \(e\) periods as the unknowns, and these equations will always suffice to find them completely. Indeed, eliminating the periods
\[\eta_1, \quad \eta_2, \quad \eta_3,\ldots, \quad \eta_{e-1}\]
gives an equation of degree \(e\) with integer coefficients to determine the first period \(\eta\); and since any period can obviously be taken as the first, this equation must have all \(e\) periods
\[\eta, \quad \eta_1, \quad \eta_2,\ldots, \quad \eta_{e-1}.\]
as roots. In this way we get the equation
\[y^{e}-A_1y^{e-1}+A_2y^{e-2}-A_3y^{e-3}+\ldots\pm A_e=0,\]
whose roots are all \(e\) periods and whose coefficients \(A_1\), \(A_2\), \(\ldots\), \(A_e\) are integers. Moreover, if in the system \Go{en-eq-543-A}{(A)} we take the first period \(\eta\) as known and the others as unknowns, all these equations are only linear in the unknowns \(\eta_1\), \(\eta_2\), \(\ldots\), \(\eta_{e-1}\); so, by solving these equations after dropping any one of them as superfluous, we find the periods \(\eta_1\), \(\eta_2\), \(\ldots\), \(\eta_{e-1}\) expressed rationally in terms of the first, \(\eta\). The result of solving the equations \Go{en-eq-543-A}{(A)} can always be reduced to the form
\[D\eta_k=B+B_1\eta+B_2\eta^{2}+B_3\eta^{3}+\ldots+B_{e-1}\eta^{e-1},\]
where \(B\), \(B_1\), \(B_2\), \(\ldots\), \(B_{e-1}\) and \(D\) are integers.

We add this further important theorem: every polynomial in the periods can be represented as a \emph{linear} function of these periods. Indeed, by means of equations \Go{en-eq-543-A}{(A)} we have the product of any two periods expressed as a linear function of all the periods; it follows that by repeating this reduction we will be able to reduce products of several periods to linear form, and hence also every polynomial in the periods. Moreover, it is easy to prove that such a function can be brought to the form
\[a\eta+a_1\eta_1+a_2\eta_2+\ldots+a_{e-1}\eta_{e-1}\]
\NFolio{K39}{407}in only one way. For if we also had
\[b\eta+b_1\eta_1+b_2\eta_2+\ldots+b_{e-1}\eta_{e-1}\]
equal to the same rational function, it would follow that
\[a\eta+a_1\eta_1+\ldots+a_{e-1}\eta_{e-1}=b\eta+b_1\eta_1+\ldots+b_{e-1}\eta_{e-1},\]
and from this,
\[(a-b)\eta+(a_1-b_1)\eta_1+\ldots+(a_{e-1}-b_{e-1})\eta_{e-1}=0.\]
Expressing the periods in terms of the roots of the equation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0\]
and dividing by \(\alpha\), we would have an equation of degree \(\lambda-2\) with integer coefficients, with \(\alpha\) as a root, which we know to be impossible.

A very important property of all rational equations among the periods
\[\eta, \quad \eta_1, \quad \eta_2,\ldots, \quad \eta_{e-1}\]
is that they always yield real solutions when viewed as congruences for a certain class of moduli, so that a certain integer corresponds to each period. This close correspondence between the periods as roots of the proposed equations and the roots of the analogous congruences will serve as the basis for finding the factors, and especially the prime factors, of complex numbers; for that reason we will give the necessary details here.

First we will explain an extension of the definition of congruences that we will use in the rest of this memoir, namely that we also allow the periods
\[\eta, \quad \eta_1, \quad \eta_2,\ldots, \quad \eta_{e-1}.\]
in them. The meaning of such congruences is fixed as follows:

\emph{Two polynomials in the periods with integer coefficients are deemed congruent for a given integer modulus if, in their difference reduced to the linear form}
\[a\eta+a_1\eta_1+\ldots+a_{e-1}\eta_{e-1},\]
\emph{all the coefficients \(a\), \(a_1\), \(a_2\), \(\ldots\), \(a_{e-1}\) are divisible by the modulus.}

\NFolio{K39}{408}A congruence containing periods of \(f\) terms is thus always equivalent to \(e\) congruences for integers, which are completely determined because a polynomial in the periods can be reduced to this linear form in only one way. Under this definition, we can work with congruences that contain periods in the same way as with ordinary congruences.

With this understood, we start from the familiar proposition that in the expanded product of \(q\) factors
\[z(z-1)(z-2)\ldots(z-q+1)=z^{q}-b_1z^{q-1}+b_2z^{q-2}-\ldots+b_{q-1}z,\]
where \(q\) is a prime, all the coefficients \(b_1\), \(b_2\), \(b_3\), \(\ldots\), \(b_{q-2}\) are divisible by \(q\), the only exception being the last, \(b_{q-1}\), which leaves the residue \(-1\). So, setting
\[z=y-\eta_k,\]
where \(y\) is an integer, and disregarding terms divisible by the modulus \(q\), we have the congruence
\[\begin{aligned} &(y-\eta_k)(y-1-\eta_k)(y-2-\eta_k)\ldots(y-q+1-\eta_k) \\ &\quad \equiv(y-\eta_k)^{q}-(y-\eta_k) \Mod{q}. \end{aligned}\]
Note also that in the expansion of the power of the binomial \((y-\eta_k)^{q}\), since \(q\) is a prime, all terms are divisible by \(q\) except the first and the last, so that
\[(y-\eta_k)^{q}\equiv y^{q}-\eta_k^{q} \Mod{q}.\]
Similarly, by raising the polynomial
\[\eta_k=\alpha^{\gamma^{k}}+\alpha^{\gamma^{k+e}}+\alpha^{\gamma^{k+2e}}+\ldots+\alpha^{\gamma^{k+(f-1)e}}\]
to the power \(q\) and discarding all terms divisible by \(q\), we have
\[\eta_k^{q}\equiv\alpha^{q\gamma^{k}}+\alpha^{q\gamma^{k+e}}+\alpha^{q\gamma^{k+2e}}+\ldots+\alpha^{q\gamma^{k+(f-1)e}} \Mod{q};\]
and hence, on setting \(q\equiv\gamma^{r} \Mod{\lambda}\),
\[\eta_k^{q}\equiv\eta_{k+r} \Mod{q}.\]
\NFolio{K39}{409}Finally, by Fermat's theorem, we have
\[y^{q}\equiv y \Mod{q},\]
whence
\[\begin{aligned} &(y-\eta_k)(y-1-\eta_k)(y-2-\eta_k)\ldots(y-q+1-\eta_k) \\ &\quad \equiv\eta_k-\eta_{k+r} \Mod{q}. \end{aligned}\]
Now suppose that \(r\) is a multiple of \(e\), so that
\[q\equiv\gamma^{re} \Mod{\lambda},\]
or, what amounts to the same thing,
\[q^{f}\equiv 1 \Mod{\lambda}.\]
Then, as the right-hand side of the congruence reduces to zero, we have
\[(y-\eta_k)(y-1-\eta_k)(y-2-\eta_k)\ldots(y-q+1-\eta_k)\equiv 0 \Mod{q}.\]
Multiplying the \(e\) congruences contained in this one for the values
\[k=0, 1, 2,\ldots, e-1\]
and using \(\varphi(y)\) for short to denote the product
\[(y-\eta)(y-\eta_1)(y-\eta_2)\ldots(y-\eta_{e-1}),\]
we have this congruence for the modulus \(q^{e}\):
\[\varphi(y)\varphi(y-1)\varphi(y-2)\ldots\varphi(y-q+1)\equiv 0 \Mod{q^{e}}.\]
From this we easily conclude that the congruence
\[\varphi(y)\equiv 0 \Mod{q}\]
will always have \(e\) real roots; noting further that the product denoted by \(\varphi(y)\) is exactly the left-hand side of the equation
\[y^{e}-A_1y^{e-1}+A_2y^{e-2}-\ldots\pm A_e=0,\]
whose roots are the \(e\) periods, we have this result:

\emph{The equation of degree \(e\) whose roots are the periods of \(f\) terms, taken as a congruence for a prime modulus \(q\) that} \NFolio{K39}{410}\emph{satisfies the condition}
\[q^{f}\equiv 1 \Mod{\lambda},\]
\emph{always has \(e\) real roots.}

With this established, we set up the following system of congruences, exactly analogous to the system of equations \Go{en-eq-543-A}{(A)}:
\[\EqKey{en-eq-555-B}\left\{\begin{aligned} uu&\equiv nf+mu+m_1u_1+\ldots+m_{e-1}u_{e-1} \\ uu_1&\equiv n^{1}f+m^{1}u+m_1^{1}u_1+\ldots+m_{e-1}^{1}u_{e-1} \\ uu_2&\equiv n^{2}f+m^{2}u+m_1^{2}u_1+\ldots+m_{e-1}^{2}u_{e-1} \\ \hdotsfor{2} \\ uu_{e-1}&\equiv n^{e-1}f+m^{e-1}u+m_1^{e-1}u_1+\ldots+m_{e-1}^{e-1}u_{e-1} \end{aligned}\right\} \Mod{q}, \tag{B}\]
where the modulus \(q\) is a prime such that
\[q^{f}\equiv 1 \Mod{\lambda}.\]
Eliminating \(e-1\) of the unknowns
\[u, \quad u_1, \quad u_2,\ldots, \quad u_{e-1}\]
necessarily gives a congruence of degree \(e\) in exact agreement with the equation whose \(e\) roots are the periods, namely,
\[y^{e}-A_1y^{e-1}+A_2y^{e-2}-\ldots\pm A_e\equiv 0 \Mod{q};\]
and since this congruence has all its roots real, we can find from it the real values of the unknowns
\[u, \quad u_1, \quad u_2,\ldots, \quad u_{e-1}.\]
Thus the system of congruences \Go{en-eq-555-B}{(B)} can always be solved in real integers. Note also that for the first unknown \(u\) we can choose any one of the roots of this congruence; but once this one is determined, we can no longer choose the second, third, and the rest arbitrarily, since the order of these roots depends on the congruences \Go{en-eq-555-B}{(B)}.

The agreement of equations \Go{en-eq-543-A}{(A)} with congruences \Go{en-eq-555-B}{(B)} leads us to conclude that all the reductions and transformations \NFolio{K39}{411}of polynomials in the periods that we can carry out by means of equations \Go{en-eq-543-A}{(A)} will be exactly the same for the integers we get by replacing the periods
\[\eta, \quad \eta_1, \quad \eta_2,\ldots, \quad \eta_{e-1}\]
by the numbers
\[u, \quad u_1, \quad u_2,\ldots, \quad u_{e-1};\]
and since all polynomial equations among the periods reduce to simple identities, the same will always be true of the analogous congruences. We therefore have the following theorem:

\emph{Every equation containing only polynomials in the periods yields a congruence at once when the periods are replaced by the corresponding integers that satisfy congruences} \Go{en-eq-555-B}{(B)}.

For example, from the equations given above we derive the congruences
\[u+u_1+u_2+\ldots+u_{e-1}\equiv -1 \Mod{q}\]
and
\[uu_k+u_1u_{k+1}+u_2u_{k+2}+\ldots+u_{e-1}u_{k-1}\equiv -f, \Mod{q},\]
except in the cases where \(f\) is even and \(k=0\), or where \(f\) is odd and \(k=\frac{1}{2}e\), in which this sum is congruent to \(\lambda-f\).

\Head{\SecMark{16-sIV}{§ IV. On the Prime Factors of the Norm of Any Complex Number}§ IV.\NL On the Prime Factors of the Norm of Any Complex Number.}
A polynomial in the periods with integer coefficients, that is, a complex number containing the periods, can be viewed as a function of a single period, say the first, \(\eta\), and for that reason we will denote it simply by \(F(\eta)\). Likewise, the integer we get if we replace the periods
\[\eta, \quad \eta_1, \quad \eta_2,\ldots, \quad \eta_{e-1}\]
by the roots of analogous congruences
\[u, \quad u_1, \quad u_2,\ldots, \quad u_{e-1}\]
\NFolio{K39}{412}will be denoted by \(F(u)\); or, if we take the periods
\[\eta, \quad \eta_1, \quad \eta_2,\ldots, \quad \eta_{e-1}\]
to correspond in order to the roots of the congruences
\[u_r, \quad u_{r+1}, \quad u_{r+2},\ldots, \quad u_{r-1},\]
the integer corresponding to \(F(\eta)\) will be denoted by \(F(u_r)\).

For a complex number \(F(\eta)\) containing only the periods to be divisible by a noncomplex integer \(q\), it is necessary and sufficient that, in the linear form of this number,
\[F(\eta)=a\eta+a_1\eta_1+a_2\eta_2+\ldots+a_{e-1}\eta_{e-1},\]
all the coefficients \(a\), \(a_1\), \(a_2\), \(\ldots\), \(a_{e-1}\) have the common factor \(q\). But this method of finding the noncomplex integer factors of complex numbers is not well suited to the case of a complex number given as a product of several factors that would be very laborious to multiply out. For this purpose we will use the following theorem:

\emph{If a polynomial in the periods with integer coefficients is divisible by the noncomplex prime factor \(q\), which satisfies the congruence}
\[q^{f}\equiv 1 \Mod{\lambda},\]
\emph{all the integers derived from this complex number by replacing the periods with roots of analogous congruences will be divisible by \(q\). Conversely, if all these \(e\) integers are divisible by \(q\), the function of the periods from which they are derived will be divisible by it as well.}

With the notation we have adopted, this theorem can be expressed as follows:

\emph{If we have}
\[F(\eta)\equiv 0 \Mod{q},\]
\emph{where \(q\) satisfies the congruence}
\[q^{f}\equiv 1 \Mod{\lambda},\]
\emph{it follows that}
\[F(u)\equiv 0, \quad F(u_1)\equiv 0, \quad F(u_2)\equiv 0,\ldots, \quad F(u_{e-1})\equiv 0 \Mod{q};\]
\NFolio{K39}{413}\emph{and conversely, if}
\[F(u)\equiv 0, \quad F(u_1)\equiv 0,\ldots, \quad F(u_{e-1})\equiv 0 \Mod{q},\]
\emph{it follows that}
\[F(\eta)\equiv 0 \Mod{q}.\]

Indeed, suppose \(F(\eta)\) has been reduced to the linear form
\[F(\eta)=a\eta+a_1\eta_1+a_2\eta_2+\ldots+a_{e-1}\eta_{e-1}.\]
Changing the initial period, we have at the same time
\[\begin{aligned} F(\eta_1)&=a\eta_1+a_1\eta_2+a_2\eta_3+\ldots+a_{e-1}\eta, \\ F(\eta_2)&=a\eta_2+a_1\eta_3+a_2\eta_4+\ldots+a_{e-1}\eta_1, \\ \hdotsfor{2} \\ F(\eta_{e-1})&=a\eta_{e-1}+a_1\eta+a_2\eta_1+\ldots+a_{e-1}\eta_{e-2}. \end{aligned}\]
Solving these \(e\) equations, which are linear in the coefficients, gives without difficulty
\[\lambda a_k=(\eta_k-f)F(\eta)+(\eta_{k+1}-f)F(\eta_1)+\ldots+(\eta_{k-1}-f)F(\eta_{e-1})\]
if \(f\) is even, and
\[\lambda a_{k+\frac{e}{2}}=(\eta_k-f)F(\eta)+(\eta_{k+1}-f)F(\eta_1)+\ldots+(\eta_{k-1}-f)F(\eta_{e-1})\]
if \(f\) is odd.

Now, if we replace the periods by the roots of the congruences, we have
\[F(u_r)\equiv au_r+a_1u_{r+1}+a_2u_{r+2}+\ldots+a_{e-1}u_{r-1} \Mod{q},\]
and since \(F(\eta)\) is divisible by \(q\), so are the coefficients \(a\), \(a_1\), \(a_2\), \(\ldots\), \(a_{e-1}\), and we conclude that the number \(F(u_r)\) will be divisible by \(q\) for all the values
\[r=0, 1, 2,\ldots, e-1.\]
Likewise, we have
\[\begin{aligned} \lambda a_k&\equiv(u_k-f)F(u)+(u_{k+1}-f)F(u_1)+\ldots \\ &\quad +(u_{k-1}-f)F(u_{e-1}) \Mod{q}, \end{aligned}\]
\NFolio{K39}{414}if \(f\) is even, and the same expression is congruent to \(\lambda a_{k+\frac{e}{2}}\) if \(f\) is odd. So if we have
\[F(u)\equiv 0, \quad F(u_1)\equiv 0,\ldots, \quad F(u_{e-1})\equiv 0 \Mod{q},\]
we also have
\[a_k\equiv 0 \quad (\text{mod }q)\]
for all the values
\[k=0, 1, 2,\ldots, e-1\]
and, consequently,
\[F(\eta)\equiv 0 \Mod{q},\]
as was to be proved.

The norm of a complex number \(F(\eta)\) that does not contain the individual roots \(\alpha\), \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), etc., but only the periods of \(f\) terms of these roots, taken with respect to the periods, is the product of the \(e\) factors
\[F(\eta), \quad F(\eta_1), \quad F(\eta_2),\ldots, \quad F(\eta_{e-1}),\]
which is always an integer. The norm of the same number \(F(\eta)\), taken with respect to the various values of the root \(\alpha\) contained in the periods, will be composed of \(\lambda-1=e\cdot f\) factors, which fall into groups of \(f\) factors, the \(f\) factors of a group being equal; it will therefore be the \(f\)th power of the norm taken with respect to the periods. We need not fear any confusion in denoting the norm taken with respect to the periods by the letter \(N\), just as we do the norm taken with respect to the roots of the equation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0.\]
So, setting
\[NF(\eta)=F(\eta)\cdot F(\eta_1)\cdot F(\eta_2)\ldots F(\eta_{e-1})\]
and substituting the roots of the congruences for the periods, we have
\[NF(\eta)\equiv F(u)\cdot F(u_1)\cdot F(u_2)\ldots F(u_{e-1}) \Mod{q}.\]
This congruence immediately gives the following theorem:

\emph{If the norm of a complex number \(F(\eta)\) composed of periods} \NFolio{K39}{415}\emph{alone is divisible by \(q\), one of the numbers}
\[F(u), \quad F(u_1), \quad F(u_2),\ldots, \quad F(u_{e-1})\]
\emph{will likewise be divisible by \(q\); and conversely, if one of these numbers is divisible by \(q\), then \(q\) is necessarily a factor of the norm.}

We will now discuss the conditions necessary for the norm of any complex number composed of the roots of the equation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0\]
to have a given prime factor. As for the number \(\lambda\), we found this condition in § \(\text{I}\) of this memoir, namely that the sum of the coefficients of a complex number must be divisible by \(\lambda\) for the norm to have the factor \(\lambda\), and conversely. All other prime numbers can be arranged according to the exponents to which they belong for the modulus \(\lambda\) (\emph{see} Mr. Gauss, \emph{Disquisitiones arithmeticæ}, § LII), and this classification is perfectly suited to the various divisors of the norm, whose characters are closely tied to the least exponents of their powers that are congruent to one for the modulus \(\lambda\). We therefore suppose, as above, that \(q\) is a prime such that
\[q^{f}\equiv 1 \Mod{\lambda};\]
but from now on we add the condition that \(q\) belongs to the exponent \(f\), so that no power of \(q\) below the \(f\)th is congruent to one. The power of a primitive root \(\gamma\) congruent to a number \(q\) that belongs to the exponent \(f\) will be
\[q\equiv\gamma^{re} \Mod{\lambda},\]
where \(r\) has no factor in common with \(f\); for if we take
\[q\equiv\gamma^{k},\]
the condition
\[q^{f}\equiv 1\]
gives
\[\gamma^{kf}\equiv 1;\]
from this it follows that
\[kf\equiv 0 \Mod{\lambda-1},\]
\NFolio{K39}{416}and since
\[\lambda-1=ef,\]
we have
\[k\equiv 0 \Mod{e},\]
or
\[k=re\]
and
\[q\equiv\gamma^{re} \Mod{\lambda}.\]
We also see that, because of the condition that \(q\) \emph{belongs} to the exponent \(f\), the number \(r\) must be prime to \(f\); for if \(r\) and \(f\) had a common factor \(n\), we could set
\[r=nr' \text{ and } f=nf'\]
and so we would have
\[q^{f'}\equiv\gamma^{nr'ef'}\equiv\gamma^{r'(\lambda-1)}\equiv 1 \Mod{\lambda},\]
and the power \(q^{f'}\), lower than \(q^{f}\), would be congruent to one, contrary to the hypothesis.

With this understood, we raise the complex number
\[f(\alpha)=a+a_1\alpha+a_2\alpha^{2}+a_3\alpha^{3}+\ldots+a_{\lambda-2}\alpha^{\lambda-2}\]
to the power \(q\). Discarding all terms divisible by \(q\), we have
\[f(\alpha)^{q}\equiv a^{q}+a_1^{q}\alpha^{q}+a_2^{q}\alpha^{2q}+\ldots+a_{\lambda-2}^{q}\alpha^{(\lambda-2)q} \Mod{q}.\]
So, since
\[a_k^{q}\equiv a_k \Mod{q},\]
we have the congruence
\[f(\alpha)^{q}\equiv f(\alpha^{q}) \Mod{q},\]
and by repeating the same operation we have, more generally,
\[f(\alpha)^{q^{h}}\equiv f(\alpha^{q^{h}}) \Mod{q}.\]
Now, setting
\[h=0, 1, 2,\ldots, f-1\]
and multiplying all these congruences, we have
\[f(\alpha)^{1+q+q^{2}+\ldots+q^{f-1}}\equiv f(\alpha)f(\alpha^{q})f(\alpha^{q^{2}})\ldots f(\alpha^{q^{f-1}}) \Mod{q};\]
\NFolio{K39}{417}and on taking
\[q\equiv\gamma^{re} \Mod{\lambda}\]
and changing \(\alpha\) to \(\alpha^{\gamma^{m}}\), this congruence becomes
\[f\left(\alpha^{\gamma^{m}}\right)^{1+q+q^{2}+\ldots+q^{f-1}}\equiv f\left(\alpha^{\gamma^{m}}\right)\cdot f\left(\alpha^{\gamma^{m+re}}\right)\cdot f\left(\alpha^{\gamma^{m+2re}}\right)\ldots f\left(\alpha^{\gamma^{m+(f-1)re}}\right).\]
Now take \(e\) values of \(m\) that are incongruent for the modulus \(e\), and multiply these \(e\) congruences. We have
\[\left[\prod f\left(\alpha^{\gamma^{m}}\right)\right]^{1+q+q^{2}+\ldots+q^{f-1}}\equiv Nf(\alpha) \Mod{q},\]
where the product sign \(\prod\) runs over all the given values of the number \(m\), mutually incongruent for the modulus \(e\). From this, if we suppose \(Nf(\alpha)\) divisible by \(q\), we have
\[\left[\prod f\left(\alpha^{\gamma^{m}}\right)\right]^{1+q+q^{2}+\ldots+q^{f-1}}\equiv 0 \Mod{q}.\]
Raising to the power \(q-1\), multiplying by \(\prod f\left(\alpha^{\gamma^{m}}\right)\), and noting that for every complex number we have
\[\varphi(\alpha)^{q^{f}}\equiv\varphi(\alpha) \Mod{q},\]
we finally get
\[\prod f\left(\alpha^{\gamma^{m}}\right)\equiv 0 \Mod{q},\]
and from this the following theorem:

\emph{If the norm of a complex number \(f(\alpha)\) is divisible by \(q\) (a prime that belongs to the exponent \(f\)), then whenever we take \(e\) of the \(\lambda-1\) conjugate numbers represented by \(f\left(\alpha^{\gamma^{m}}\right)\), with no two values of \(m\) congruent for the modulus \(e\), the product of these \(e\) numbers must be divisible by \(q\).}

From this theorem it also follows, as a corollary:

\emph{If the norm of a complex number \(f(\alpha)\) is divisible by a prime number \(q\) that belongs to the exponent \(f\), it must contain this factor \(f\) times, so that it is always divisible by \(q^{f}\).}

Let us now look for the conditions that must hold among \NFolio{K39}{418}the coefficients of the complex number \(f(\alpha)\) for its norm to be divisible by \(q\). We know that all the \(f\) roots of the equation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0\]
contained in a single period of \(f\) terms are at the same time the roots of an equation of degree \(f\) of the form
\[\alpha^{f}+P_1\alpha^{f-1}+P_2\alpha^{f-2}+\ldots+P_f=0,\]
whose coefficients \(P_1\), \(P_2\), etc., are polynomials in the periods
\[\eta, \quad \eta_1, \quad \eta_2,\ldots, \quad \eta_{e-1}.\]
By means of this equation we can eliminate all powers of \(\alpha\) higher than \(\alpha^{f-1}\) from the expression for the complex number
\[f(\alpha)=a+a_1\alpha+a_2\alpha^{2}+a_3\alpha^{3}+\ldots+a_{\lambda-2}\alpha^{\lambda-2};\]
so we have this form:
\[f(\alpha)=\varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^{2}\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta),\]
where
\[\varphi(\eta), \quad \varphi_1(\eta), \quad \varphi_2(\eta),\ldots, \quad \varphi_{f-1}(\eta)\]
denote complex integers containing only the periods. We also see that a given complex number will never have two different representations in this form.

With this understood, we consider the product of the \(e\) factors:
\[\begin{aligned} &\left[cf(\alpha)+c_1f\left(\alpha^{\gamma^{e}}\right)+c_2f\left(\alpha^{\gamma^{2e}}\right)+\ldots+c_{f-1}f\left(\alpha^{\gamma^{(f-1)e}}\right)\right] \\ \times&\left[cf\left(\alpha^{\gamma}\right)+c_1f\left(\alpha^{\gamma^{e+1}}\right)+c_2f\left(\alpha^{\gamma^{2e+1}}\right)+\ldots+c_{f-1}f\left(\alpha^{\gamma^{(f-1)e+1}}\right)\right] \\ \hdotsfor{2} \\ \times&\left[cf\left(\alpha^{\gamma^{e-1}}\right)+c_1f\left(\alpha^{\gamma^{2e-1}}\right)+c_2f\left(\alpha^{\gamma^{3e-1}}\right)+\ldots+c_{f-1}f\left(\alpha^{\gamma^{fe-1}}\right)\right]. \end{aligned}\]
On multiplying out, we see that every term contains one of the products \(\prod f\left(\alpha^{\gamma^{m}}\right)\) where \(m\) has \(e\) values incongruent for the modulus \(e\); therefore, by the theorem we have just proved, the proposed product will be divisible by \(q\) whenever \NFolio{K39}{419}\(Nf(\alpha)\) is, whatever the quantities
\[c, \quad c_1, \quad c_2,\ldots, \quad c_{f-1}.\]
For \(f(\alpha)\) take the form
\[f(\alpha)=\varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^{2}\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta),\]
and for \(f\left(\alpha^{\gamma}\right)\), \(f\left(\alpha^{\gamma^{2}}\right)\), etc., the expressions we derive from it by changing \(\alpha\) to \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), etc. Let us also set
\[\begin{aligned} c+c_1+c_2+\ldots+c_{f-1}&=C, \\ \alpha c+\alpha^{\gamma^{e}}c_1+\alpha^{\gamma^{2e}}c_2+\ldots+\alpha^{\gamma^{(f-1)e}}c_{f-1}&=C_1, \\ \alpha^{2}c+\alpha^{2\gamma^{e}}c_1+\alpha^{2\gamma^{2e}}c_2+\ldots+\alpha^{2\gamma^{(f-1)e}}c_{f-1}&=C_2, \\ \hdotsfor{2} \\ \alpha^{f-1}c+\alpha^{(f-1)\gamma^{e}}c_1+\alpha^{(f-1)\gamma^{2e}}c_2+\ldots+\alpha^{(f-1)\gamma^{(f-1)e}}c_{f-1}&=C_{f-1}. \end{aligned}\]
We then have this transformation of the proposed product:
\[\begin{aligned} &[C\varphi(\eta)+C_1\varphi_1(\eta)+C_2\varphi_2(\eta)+\ldots+C_{f-1}\varphi_{f-1}(\eta)] \\ \times&[C\varphi(\eta_1)+C_1\varphi_1(\eta_1)+C_2\varphi_2(\eta_1)+\ldots+C_{f-1}\varphi_{f-1}(\eta_1)] \\ \hdotsfor{2} \\ \times&[C\varphi(\eta_{e-1})+C_1\varphi_1(\eta_{e-1})+C_2\varphi_2(\eta_{e-1})+\ldots+C_{f-1}\varphi_{f-1}(\eta_{e-1})], \end{aligned}\]
which will be divisible by \(q\) whenever \(Nf(\alpha)\) is, for all values of the quantities
\[C, \quad C_1, \quad C_2,\ldots, \quad C_{f-1},\]
which are just as arbitrary as
\[c, \quad c_1, \quad c_2,\ldots, \quad c_{f-1}.\]
This product is a norm taken with respect to the periods, so for it to be divisible by \(q\) it is necessary and sufficient that we have
\[C\varphi(u_r)+C_1\varphi_1(u_r)+C_2\varphi_2(u_r)+\ldots+C_{f-1}\varphi_{f-1}(u_r)\equiv 0 \Mod{q}\]
\NFolio{K39}{420}for some one of the values
\[r=0, 1, 2,\ldots, e-1,\]
and since the coefficients
\[C, \quad C_1, \quad C_2,\ldots, \quad C_{f-1}\]
are arbitrary, we must have the \(f\) congruences separately:
\[\varphi(u_r)\equiv 0, \quad \varphi_1(u_r)\equiv 0,\ldots, \quad \varphi_{f-1}(u_r)\equiv 0 \Mod{q}.\]
Thus we have this theorem:

\emph{If the norm of a complex number \(f(\alpha)\) is divisible by a prime number \(q\) that belongs to the exponent \(f\) for the modulus \(\lambda\), then the \(f\) congruences}
\[\varphi(u_r)\equiv 0, \quad \varphi_1(u_r)\equiv 0, \quad \varphi_2(u_r)\equiv 0,\ldots, \quad \varphi_{f-1}(u_r)\equiv 0 \Mod{q},\]
\emph{found by putting the number \(f(\alpha)\) in the form}
\[f(\alpha)=\varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^{2}\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta)\]
\emph{and replacing the \(e\) periods of \(f\) terms by the roots of the corresponding congruences, must hold for a certain value of \(r\). Conversely, if these \(f\) congruences hold, the norm of \(f(\alpha)\) will be divisible by \(q\).}

We can also determine the condition for the norm of a complex number \(f(\alpha)\) to be divisible by \(q\) by setting
\[f(\alpha)\cdot f\left(\alpha^{\gamma^{e}}\right)\cdot f\left(\alpha^{\gamma^{2e}}\right)\ldots f\left(\alpha^{\gamma^{(f-1)e}}\right)=F(\eta).\]
This product, being a symmetric function of all the roots contained in one of the periods, is a function only of the periods, which is why we have denoted it by \(F(\eta)\). It follows that
\[Nf(\alpha)=F(\eta)\cdot F(\eta_1)\cdot F(\eta_2)\ldots F(\eta_{e-1}),\]
and consequently the necessary and sufficient condition for \(Nf(\alpha)\) to be divisible by \(q\) comes down simply to \(F(u_r)\) being divisible by \(q\) for a certain value of \(r\). Thus the same condition \NFolio{K39}{421}for which we have found the \(f\) congruences
\[\varphi(u_r)\equiv 0, \quad \varphi_1(u_r)\equiv 0, \quad \text{etc.},\]
linear in the coefficients of the complex number \(f(\alpha)\), is expressed by the single congruence of degree \(f\):
\[F(u_r)\equiv 0 \Mod{q}.\]

If for any complex number
\[f(\alpha)=\varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^{2}\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta)\]
the \(f\) congruences
\[\varphi(u_r)\equiv 0, \quad \varphi_1(u_r)\equiv 0,\ldots, \quad \varphi_{f-1}(u_r)\equiv 0 \Mod{q}\]
hold, we will simply say that this complex number \(f(\alpha)\) is congruent to zero, for the modulus \(q\), for
\[\eta=u_r, \quad \eta_1=u_{r+1}, \quad \eta_2=u_{r+2},\ldots, \quad \eta_{e-1}=u_{r-1},\]
and it will suffice to write just the condition
\[\eta=u_r,\]
which implies the others.

With this understood, it is obvious that if one of the factors in a product of two or more complex numbers is congruent to zero for \(\eta=u_r\), the same is true of the expanded product; but the converse theorem needs a separate proof. Let
\[f(\alpha)\cdot \varphi(\alpha)=\chi(\alpha),\]
then, and by hypothesis let
\[\chi(\alpha)\equiv 0 \Mod{q} \text{ for } \eta=u_r;\]
we will prove that one of the two factors \(f(\alpha)\) or \(\varphi(\alpha)\) must also be congruent to zero for \(\eta=u_r\). Indeed, setting
\[\begin{aligned} f(\alpha)\cdot f\left(\alpha^{\gamma^{e}}\right)\cdot f\left(\alpha^{\gamma^{2e}}\right)\ldots f\left(\alpha^{\gamma^{(f-1)e}}\right)&=F(\eta), \\ \varphi(\alpha)\cdot \varphi\left(\alpha^{\gamma^{e}}\right)\cdot \varphi\left(\alpha^{\gamma^{2e}}\right)\ldots\varphi\left(\alpha^{\gamma^{(f-1)e}}\right)&=\Phi(\eta), \\ \chi(\alpha)\cdot \chi\left(\alpha^{\gamma^{e}}\right)\cdot \chi\left(\alpha^{\gamma^{2e}}\right)\ldots\chi\left(\alpha^{\gamma^{(f-1)e}}\right)&=X(\eta), \end{aligned}\]
\NFolio{K39}{422}we have
\[F(\eta)\Phi(\eta)=X(\eta),\]
and since by hypothesis \(\chi(\alpha)\) is congruent to zero for \(\eta=u_r\), we also have
\[X(u_r)\equiv 0 \Mod{q}.\]
It follows that one of the numbers \(F(u_r)\) or \(\Phi(u_r)\) must likewise be congruent to zero; and if we replace the congruence
\[F(u_r)\equiv 0 \Mod{q}\]
by the \(f\) equivalent congruences that we have agreed to express by
\[f(\alpha)\equiv 0 \Mod{q} \text{ for } \eta=u_r,\]
we arrive at this theorem:

\emph{The condition}
\[f(\alpha)\equiv 0 \Mod{q}\]
\emph{for \(\eta=u_r\) is always the same for a complex number, whether it consists of factors or is in expanded form.}

From this follows another theorem, which we may regard as a generalization of the first theorem of this section, because it gives, for arbitrary complex numbers \(f(\alpha)\), the same condition that the other gives for complex numbers composed of periods:

\emph{For an arbitrary complex number represented as a product of several factors to be divisible by \(q\), it is necessary and sufficient that for every one of the substitutions}
\[\eta=u, \quad \eta=u_1, \quad \eta=u_2,\ldots, \quad \eta=u_{e-1},\]
\emph{one of its factors be congruent to zero for the modulus \(q\).}

We will finish this discussion of the prime factors of the norm of any complex number by showing another very simple and very useful way to express the \(f\) congruences contained in the statement
\[f(\alpha)\equiv 0 \Mod{q} \text{ for } \eta=u_r.\]
\NFolio{K39}{423}To do this, we need a complex number containing only the periods whose norm, taken with respect to the periods, is divisible by \(q\) without being divisible by \(q^{2}\). Such numbers always exist, and usually they present themselves; for example, among the simple numbers
\[u-\eta, \quad u_1-\eta, \quad u_2-\eta,\ldots, \quad u_{e-1}-\eta,\]
whose norms are all divisible by \(q\), there will almost always be several that meet the required condition; but in certain cases the norms of all these numbers might also be divisible by \(q^{2}\). Then we will use the complex number
\[\psi(\eta)=\lambda-f-u\eta-u_1\eta_1-u_2\eta_2-\ldots-u_{e-1}\eta_{e-1}.\]
Replacing the periods by the roots of the congruences, we always have
\[\psi(u_r)\equiv\lambda \Mod{q},\]
except in two cases: 1° when \(f\) is even and \(r=0\), where we have
\[\psi(u)\equiv 0;\]
2° when \(f\) is odd and \(r=\frac{1}{2}e\), where we have
\[\psi\left(u_{\frac{e}{2}}\right)\equiv 0.\]
From this, applying the first and second theorems of this section, we conclude that \(N\psi(\eta)\) is always divisible by \(q\), but that the product
\[\Psi(\eta)=\psi(\eta_1)\cdot \psi(\eta_2)\cdot \psi(\eta_3)\ldots\psi(\eta_{e-1})\]
is not divisible by \(q\). Note also that the product \(\Psi(\eta_r)\Psi(\eta_s)\), as long as \(r\) and \(s\) are not equal, always contains all the factors of the norm \(N\psi(\eta)\) and is consequently divisible by \(q\). With this understood, let us expand the norm of \(\psi(\eta)+q\) and discard all terms divisible by \(q^{2}\). This gives
\[\begin{aligned} &N[\psi(\eta)+q] \\ &\equiv N\psi(\eta)+q[\Psi(\eta)+\Psi(\eta_1)+\ldots+\Psi(\eta_{e-1})] \Mod{q^{2}}. \end{aligned}\]
\NFolio{K39}{424}Multiplying again by \(\Psi(\eta)\) and discarding the terms divisible by \(q^{2}\), we have
\[\Psi(\eta)N[\psi(\eta)+q]\equiv\Psi(\eta)N\psi(\eta)+q[\Psi(\eta)]^{2} \Mod{q^{2}}.\]
Now if \(N\psi(\eta)\) is not divisible by \(q^{2}\) but only by \(q\), then \(\psi(\eta)\) is the sort of complex number we want. But if it happened that \(N\psi(\eta)\) contained the factor \(q^{2}\), we would have
\[\Psi(\eta)N[\psi(\eta)+q]\equiv q[\Psi(\eta)]^{2} \Mod{q^{2}}.\]
We see that the norm of the complex number \(\psi(\eta)+q\) could not be divisible by \(q^{2}\). Thus one of the two complex numbers \(\psi(\eta)\) or \(\psi(\eta)+q\) always satisfies the required condition.

Let \(\psi(\eta)\), then, be a complex number such that
\[N\psi(\eta)\equiv 0 \Mod{q}\]
but not
\[N\psi(\eta)\equiv 0 \Mod{q^{2}};\]
suppose also that
\[\psi(u)\equiv 0 \Mod{q},\]
and set, for brevity,
\[\psi(\eta_1)\cdot \psi(\eta_2)\cdot \psi(\eta_3)\ldots\psi(\eta_{e-1})=\Psi(\eta).\]
I say that \emph{the \(f\) congruences included in the statement}
\[f(\alpha)\equiv 0 \Mod{q}\]
\emph{for \(\eta=u_r\) are equivalent to the congruence}
\[f(\alpha)\Psi(\eta_{e-r})\equiv 0 \Mod{q}.\]
Indeed, using the principles established in \Go{en-16-sIII}{§ III}, we conclude from the expression for \(\Psi(\eta)\) that
\[\Psi(u_r)\equiv\psi(u_{r+1})\cdot \psi(u_{r+2})\ldots\psi(u_{r-1}) \Mod{q};\]
and since we have
\[\psi(u)\equiv 0 \Mod{q},\]
we see that we will always have
\[\Psi(u_r)\equiv 0,\]
except in the single case \(r=0\). Now we know that to have
\[f(\alpha)\Psi(\eta_{e-r})\equiv 0 \Mod{q},\]
\NFolio{K39}{425}it is necessary and sufficient that for each of the suppositions
\[\eta=u, \quad \eta=u_1, \quad \eta=u_2,\ldots, \quad \eta=u_{e-1}\]
we have either
\[f(\alpha)\equiv 0 \Mod{q}\]
or
\[\Psi(\eta_{e-r})\equiv 0 \Mod{q};\]
and since for \(\eta=u_r\) the second factor, which becomes \(\Psi(u)\), is not congruent to zero, it follows necessarily that
\[f(\alpha)\equiv 0\]
for \(\eta=u_r\). Conversely, if we have
\[f(\alpha)\equiv 0 \Mod{q}\]
for \(\eta=u_r\), the product \(f(\alpha)\Psi(\eta_{e-r})\) is divisible by \(q\), because for \(\eta=u_r\) the first factor \(f(\alpha)\), and for all the other substitutions
\[\eta=u, \quad \eta=u_1,\ldots, \quad \eta=u_{r-1}, \quad \eta=u_{r+1},\ldots, \quad \eta=u_{e-1}\]
the second factor \(\Psi(\eta_{e-r})\), is congruent to zero.

\Head{\SecMark{16-sV}{§ V. Definition and General Properties of the Ideal Factors of a Complex Number}§ V.\NL Definition and General Properties of the Ideal Factors of a Complex Number.}
With the results of the preceding section, we will be able to specify all the complex numbers whose norms have a given prime factor. Let us now see whether, among all these complex numbers, there are one or more whose norms are \emph{equal} to that very prime. First, we know that when the norm of a complex number \(f(\alpha)\), taken over the roots \(\alpha\), is divisible by the prime \(q\) that belongs to the exponent \(f\), it cannot equal \(q\) unless
\[f=1,\]
that is, unless \(q\), belonging to the exponent 1, has the linear \NFolio{K39}{426}form
\[q=m\lambda+1.\]
This is because every norm has the linear form \(m\lambda+1\), or because every norm divisible by \(q\) must have the factor \(q^{f}\). But among the complex numbers containing the periods of \(f\) terms, there may be some whose norms, taken over the periods, equal the prime \(q\). Thus a prime \(q\) belonging to the exponent \(f\) may be decomposable into \(e\) conjugate factors containing the periods of \(f\) terms, so that
\[\varphi(\eta)\cdot \varphi(\eta_1)\cdot \varphi(\eta_2)\ldots\varphi(\eta_{e-1})=N\varphi(\eta)=q.\]
In particular, in the case \(f=1\), a prime \(p\) of the form \(m\lambda+1\) may equal the norm of a complex number \(f(\alpha)\), so that
\[f(\alpha)\cdot f(\alpha^{2})\cdot f(\alpha^{3})\ldots f(\alpha^{\lambda-1})=Nf(\alpha)=p.\]
But it is far from true that every prime belonging to the exponent \(f\) is decomposable into \(e\) complex prime factors. We will instead distinguish two classes of primes: those that can be represented as norms, as we have just explained, and those that do not admit such a decomposition into conjugate factors.

Still assuming that \(q\) is prime and belongs to the exponent \(f\), without excluding the case \(f=1\), we will have, for a number \(q\) of the first class,
\[\varphi(\eta)\cdot \varphi(\eta_1)\cdot \varphi(\eta_2)\ldots\varphi(\eta_{e-1})=N\varphi(\eta)=q.\]
The complex number \(\varphi(\eta)\), whose norm is a prime, admits no further decomposition into two factors without one of them being a complex unit. Indeed, if we had
\[\varphi(\eta)=F(\alpha)\cdot G(\alpha),\]
then on taking the norm over the roots \(\alpha\) we would have
\[N\varphi(\eta)=q^{f}=NF(\alpha)\cdot NG(\alpha).\]
\NFolio{K39}{427}Since one of these two norms, say \(NF(\alpha)\), is divisible by \(q\) and must therefore be divisible by \(q^{f}\), we must have
\[NF(\alpha)=q^{f},\quad\text{ hence }\quad NG(\alpha)=1,\]
or, in other words, \(G(\alpha)\) will be a complex unit. For this reason, any complex number \(\varphi(\eta)\) whose norm is a prime will be called a \emph{complex prime}. Thus every noncomplex prime \(q\) of our first class is composed of \(e\) \emph{complex prime} factors.

To distinguish the prime factors of the number \(q\), we will use the numbers
\[u,\quad u_{1},\quad u_{2},\ldots,\quad u_{e-1}\]
corresponding to the periods. On substituting them, we will have, for a certain value of \(r\),
\[\varphi(u_{r})\equiv 0 \Mod{q},\]
a necessary condition for the norm of \(\varphi(\eta)\) to be divisible by \(q\). We see from this that for all the different prime factors of \(q\) we have
\[\begin{aligned}\varphi(\eta)&\equiv 0\quad\text{ for }\quad \eta=u_{r},\\ \varphi(\eta_{1})&\equiv 0\quad\text{ for }\quad \eta=u_{r-1},\\ \varphi(\eta_{2})&\equiv 0\quad\text{ for }\quad \eta=u_{r-2},\end{aligned}\]
and in general
\[\varphi(\eta_{k})\equiv 0\quad\text{ for }\quad \eta=u_{r-k}.\]
We will therefore distinguish the \(e\) conjugate prime factors of the number \(q\) by which congruence roots must be chosen to correspond to the periods for each of these complex prime factors to be congruent to zero for the modulus \(q\).

When we multiply a complex prime \(\varphi(\eta)\) for which
\[\varphi(\eta)\equiv 0 \Mod{q}\quad\text{ for }\quad \eta=u_{r}\]
by any complex number \(f(\alpha)\), the expanded product
\[\varphi(\eta)f(\alpha)=F(\alpha)\]
will always satisfy
\[F(\alpha)\equiv 0\quad\text{ for }\quad \eta=u_{r}.\]
\NFolio{K39}{428}Conversely, if a complex number \(F(\alpha)\) satisfies
\[F(\alpha)\equiv 0 \Mod{q} \text{ for } \eta=u_r,\]
I say that it must contain the prime factor \(\varphi(\eta)\). Indeed, the number \(\varphi(\eta_r)\), whose norm equals \(q\) and which is congruent to zero for \(\eta=u\), is one of those complex numbers we denoted by \(\psi(\eta)\) in the preceding section, with the help of which the condition
\[F(\alpha)\equiv 0 \Mod{q} \text{ for } \eta=u_r\]
is expressed by the single congruence
\[F(\alpha)\Psi(\eta_{e-r})\equiv 0 \Mod{q}.\]
Taking, then,
\[\varphi(\eta_r)=\psi(\eta)\]
and
\[\Psi(\eta)=\varphi(\eta_{r+1})\cdot \varphi(\eta_{r+2})\ldots\varphi(\eta_{r-1}),\]
and consequently
\[\Psi(\eta_{e-r})=\varphi(\eta_1)\cdot \varphi(\eta_2)\cdot \varphi(\eta_3)\ldots\varphi(\eta_{e-1}),\]
we conclude from the hypothesis
\[F(\alpha)\equiv 0 \Mod{q} \text{ for } \eta=u_r\]
that
\[F(\alpha)\cdot \varphi(\eta_1)\cdot \varphi(\eta_2)\ldots\varphi(\eta_{e-1})\equiv 0 \Mod{q}.\]
We can therefore set
\[F(\alpha)\cdot \varphi(\eta_1)\cdot \varphi(\eta_2)\ldots\varphi(\eta_{e-1})=qf(\alpha).\]
Finally, multiplying by \(\varphi(\eta)\) and dividing by
\[\varphi(\eta)\cdot \varphi(\eta_1)\cdot \varphi(\eta_2)\ldots\varphi(\eta_{e-1})=q,\]
we have
\[F(\alpha)=\varphi(\eta)f(\alpha).\]
Thus \(F(\alpha)\) does indeed have the factor \(\varphi(\eta)\). We see from this that the condition
\[F(\alpha)\equiv 0 \Mod{q} \text{ for } \eta=u_r\]
completely defines a complex prime factor \(\varphi(\eta)\) contained in the number \(F(\alpha)\) whenever the prime \(\varphi(\eta)\) really \NFolio{K39}{429}exists, that is, whenever \(q\) is decomposable into \(e\) conjugate prime factors.

Suppose now that \(q\) is a prime that does not admit a decomposition into \(e\) conjugate factors, or that cannot be represented as the norm of a complex number containing the periods of \(f\) terms. Then we will no longer be able to isolate a prime factor of a complex number \(f(\alpha)\) satisfying the condition
\[f(\alpha)\equiv 0 \Mod{q} \text{ for } \eta=u_r,\]
but we will nevertheless say that this complex number contains a complex prime factor of the number \(q\), which we will call an \emph{ideal prime factor} of the prime \(q\). And since we have seen that the \(e\) prime factors of the number \(q\), if they do exist, are distinguished by the fact that each becomes congruent to zero under a particular substitution of congruence roots for the periods, we will describe this ideal prime factor of \(q\) as \emph{belonging to the substitution \(\eta=u_r\)}. Such an ideal factor, which does not subsist by itself but has an actual existence in combination with the other factors of the complex number that contains it, will therefore be completely defined as follows:

\emph{If a complex number \(f(\alpha)\) satisfies the condition}
\[f(\alpha)\equiv 0 \Mod{q} \text{ \emph{for} } \eta=u_r,\]
\emph{we will say that it contains the ideal prime factor of the prime \(q\) that belongs to the substitution \(\eta=u_r\).}

Although there is nothing obscure in the definition, we will briefly explain why we have given this congruence condition on \(f(\alpha)\) the name of an \emph{ideal factor} of this complex number, noting at the same time that only the development of the theory can justify such an innovation. Because of the striking analogy between ideal prime factors and ordinary complex factors, the name will make the statements of the theorems much simpler. But this is not the main advantage of the new theory. We believe above all that \NFolio{K39}{430}ideal factors make visible, so to speak, the inner constitution of numbers, so that their essential properties can be seen in their true light. A complex number that satisfies several of the conditions we regard as its ideal factors behaves exactly like a composite number, although it is not decomposable into complex factors. That is why we consider it, in a way, a product of factors. Algebra, arithmetic, and geometry offer many analogies to our theory. For example, we decompose polynomials in a single variable into linear factors, although these factors exist on their own only in particular cases. Imaginary quantities were created for this purpose. In geometry we speak of a straight line passing through the points of intersection of two circles even when the points of intersection do not exist. In this example, the permanent property that the tangents drawn from any point on this line to the two circles are equal to one another is the analogue of the permanent property of the complex number
\[f(\alpha)\equiv 0 \Mod{q} \text{ for } \eta=u_r,\]
and the accidental property of the line, that it passes through the points of intersection of the two circles, is likewise analogous to the accidental property of the complex number \(f(\alpha)\), that it has an existing prime factor \(\varphi(\eta)\). Finally, the idea of considering ideal factors of complex numbers is, at bottom, the same idea that gave birth to complex numbers themselves. We know, indeed, that Mr. Gauss, on observing in his investigation of the laws of reciprocity between biquadratic residues that primes of the form \(4n+1\) behaved like composite numbers, decomposed them into imaginary factors of the form \(a+b\sqrt{-1}\) and thus laid the foundations of the general theory of complex numbers.

We have fixed the meaning of an ideal prime factor of a complex number \(f(\alpha)\) by the condition
\[f(\alpha)\equiv 0 \Mod{q} \text{ for } \eta=u_r,\]
which in itself is only a concise way of saying that the \(f\) \NFolio{K39}{431}congruences
\[\varphi(u_r)\equiv 0, \quad \varphi_1(u_r)\equiv 0, \quad \varphi_2(u_r)\equiv 0,\ldots, \quad \varphi_{f-1}(u_r)\equiv 0 \Mod{q}\]
hold at the same time. We get these congruences by writing the number \(f(\alpha)\) in the form
\[f(\alpha)=\varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^{2}\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta)\]
and replacing the periods by the corresponding congruence roots. We also know that these \(f\) congruences are contained in this single one,
\[f(\alpha)\Psi(\eta_{e-r})\equiv 0 \Mod{q},\]
where \(\Psi(\eta)\) denotes the product of \(e-1\) factors
\[\Psi(\eta)=\psi(\eta_1)\cdot \psi(\eta_2)\ldots\psi(\eta_{e-1}),\]
with \(\psi(\eta)\) a complex number that gives
\[\psi(u)\equiv 0 \quad (\text{mod }q)\]
and whose norm is divisible by \(q\) but not by \(q^{2}\). We can therefore state the definition of ideal prime factors as follows:

\emph{If the complex number \(f(\alpha)\) satisfies the congruence}
\[f(\alpha)\Psi(\eta_{e-r})\equiv 0 \Mod{q},\]
\emph{where \(\Psi(\eta)\) denotes the product of the \(e-1\) factors}
\[\Psi(\eta)=\psi(\eta_1)\cdot \psi(\eta_2)\ldots\psi(\eta_{e-1}),\]
\emph{and \(\psi(\eta)\) denotes a complex number for which}
\[\psi(u)\equiv 0 \Mod{q}\]
\emph{and whose norm is divisible by \(q\) but not by \(q^{2}\), we will say that \(f(\alpha)\) contains the ideal prime factor of the number \(q\) that belongs to the substitution \(\eta=u_r\).}

To introduce the multiplicity of an ideal prime factor, we generalize the preceding definition as follows:

\emph{The complex number \(f(\alpha)\) is said to contain} \NFolio{K39}{432}\emph{the ideal prime factor of the number \(q\) that belongs to the substitution \(\eta=u_r\) exactly \(n\) times when it satisfies the congruence}
\[f(\alpha)[\Psi(\eta_{e-r})]^{n}\equiv 0 \Mod{q^{n}},\]
\emph{without the congruence}
\[f(\alpha)[\Psi(\eta_{e-r})]^{n+1}\equiv 0 \Mod{q^{n+1}}\]
\emph{holding.}

We note also that we will use the notion of an ideal complex number or factor both in the broader sense, in which \emph{existing} complex numbers are included as special cases among \emph{ideal} complex numbers, and in the narrower sense, in which \emph{ideal} numbers mean the opposite of \emph{existing} complex numbers, just as in algebra the word \emph{imaginary} is used in these two senses.

The condition that an ideal prime factor occur with a given multiplicity in a complex number can also be expressed by congruences linear in the coefficients of that complex number. Writing \(f(\alpha)\) in the form
\[f(\alpha)=\varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^{2}\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta),\]
and assuming that \(f(\alpha)\) contains the ideal prime factor of \(q\) belonging to the substitution \(\eta=u_r\) with multiplicity \(n\), we will have
\[[\Psi(\eta_{e-r})]^{n}[\varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^{2}\varphi_2(\eta)+\ldots+\alpha^{f-1}\varphi_{f-1}(\eta)]\equiv 0\]
for the modulus \(q^{n}\). It is easy to conclude that the \(f\) congruences contained in the formula
\[[\Psi(\eta_{e-r})]^{n}\varphi_k(\eta)\equiv 0 \Mod{q^{n}}\]
must hold separately for
\[k=0, 1, 2,\ldots, f-1.\]
Reducing to linear form, we will have
\[[\Psi(\eta_{e-r})]^{n}\varphi_k(\eta)=C\eta+C_1\eta_1+C_2\eta_2+\ldots+C_{e-1}\eta_{e-1},\]
which gives
\[\begin{aligned} &(\Psi\eta_{e-r})^{n}\varphi_k(\eta)+(\Psi\eta_{e-r+1})^{n}\varphi_k(\eta_1)+\ldots+(\Psi\eta_{e-r-1})^{n}\varphi_k(\eta_{e-1}) \\ &\quad =-(C+C_1+C_2+\ldots+C_{e-1}). \end{aligned}\]
\NFolio{K39}{433}Multiplying again by \([\Psi(\eta_{e-r})]^{n}\), and noting that the product \(\Psi(\eta_r)\Psi(\eta_s)\) is always divisible by \(q\), except in the one case where \(r=s\), we will have the congruence
\[(\Psi\eta_{e-r})^{2n}\varphi_k(\eta)\equiv -(C+C_1+C_2+\ldots+C_{e-1})(\Psi\eta_{e-r})^{n} \Mod{q^{n}}.\]
It follows that the condition
\[(\Psi\eta_{e-r})^{n}\varphi_k(\eta)\equiv 0 \Mod{q^{n}}\]
is equivalent to the congruence
\[C+C_1+C_2+\ldots+C_{e-1}\equiv 0 \Mod{q^{n}},\]
which is linear in the coefficients of \(f(\alpha)\). Thus the condition that a prime factor of \(q\) occur \(n\) times in a complex number is expressed by \(f\) congruences linear in the coefficients of the number \(f(\alpha)\) for the modulus \(q^{n}\).

We will now prove the elementary theorems for calculating with ideal factors, which will be exactly the same as for existing factors. To begin, we propose this theorem:

\emph{The product of two or more complex numbers has exactly the same ideal or existing prime factors as the factors taken together.}

Let \(f(\alpha)\) and \(g(\alpha)\) be two complex numbers and \(h(\alpha)\) their product, so that
\[f(\alpha)\cdot g(\alpha)=h(\alpha).\]
If the ideal prime factor of \(q\) that belongs to the substitution \(\eta=u_r\) occurs exactly \(n\) times in \(f(\alpha)\) and \(\nu\) times in \(g(\alpha)\), I say that it will occur exactly \(n+\nu\) times in \(h(\alpha)\). By hypothesis we have
\[f(\alpha)[\Psi(\eta_{e-r})]^{n}=q^{n}F(\alpha)\]
and
\[g(\alpha)[\Psi(\eta_{e-r})]^{\nu}=q^{\nu}G(\alpha),\]
where \(F(\alpha)\) and \(G(\alpha)\) are not congruent to zero for \(\eta=u_r\), since we would \NFolio{K39}{434}then have
\[f(\alpha)[\Psi(\eta_{e-r})]^{n+1}\equiv 0 \Mod{q^{n+1}}\]
and
\[g(\alpha)[\Psi(\eta_{e-r})]^{\nu+1}\equiv 0 \Mod{q^{\nu+1}}.\]
From these two equations it follows that
\[f(\alpha)\cdot g(\alpha)[\Psi(\eta_{e-r})]^{n+\nu}=h(\alpha)[\Psi(\eta_{e-r})]^{n+\nu}=q^{n+\nu}F(\alpha)\cdot G(\alpha).\]
Multiplying once more by \(\Psi(\eta_{e-r})\), we also have
\[h(\alpha)[\Psi(\eta_{e-r})]^{n+\nu+1}=q^{n+\nu}F(\alpha)\cdot G(\alpha)\cdot \Psi(\eta_{e-r}),\]
and since none of the three factors of the product \(F(\alpha)\cdot G(\alpha)\cdot \Psi(\eta_{e-r})\) is congruent to zero for \(\eta=u_r\), this product is not divisible by \(q\). Thus we have
\[h(\alpha)[\Psi(\eta_{e-r})]^{n+\nu}\equiv 0 \Mod{q^{n+\nu}}\]
without having
\[h(\alpha)[\Psi(\eta_{e-r})]^{n+\nu+1}\equiv 0 \Mod{q^{n+\nu+1}};\]
that is, the product \(h(\alpha)\) contains the ideal prime factor of \(q\) that belongs to the substitution \(\eta=u_r\) exactly \(n+\nu\) times. This result gives the proof of the proposed theorem without difficulty, for everything we have proved for the ideal prime factor of \(q\) that belongs to the substitution \(\eta=u_r\) holds just as well for all ideal prime factors. And since we can consider the two factors themselves as composed of factors, and so on, we see that it holds equally for a product of any number of factors.

Using the new name of ideal prime factors, we can state the theorem of the preceding section on the condition for a complex number \(f(\alpha)\) to be divisible by \(q\) as follows:

\emph{For any complex number, represented as a product} \NFolio{K39}{435}\emph{of several factors, to be divisible by \(q\), it is necessary and sufficient that it contain all \(e\) ideal prime factors of the number \(q\)}\Fn{Let us note here that this theorem lets us see why we use the multipliers denoted by \(\Psi(\eta)\), which consist of the \(e-1\) factors
\[\psi(\eta_1)\cdot \psi(\eta_2)\ldots\psi(\eta_{e-1}).\]
Indeed, the condition
\[\psi(u)\equiv 0 \Mod{q}\]
shows that \(\psi(\eta)\) contains the ideal prime factor of \(q\) that belongs to the substitution \(\eta=u\), and the condition that \(N\psi(\eta)\) not be divisible by \(q^{2}\) excludes all the other ideal prime factors of the prime \(q\) that might interfere with the result. It follows that \(\Psi(\eta_{e-r})\) contains all the ideal factors of \(q\) with just one exception, the one that belongs to the substitution \(\eta=u_r\). If, then, we multiply by \(\Psi(\eta_{e-r})\) a given number \(f(\alpha)\) containing the ideal factor of \(q\) that belongs to the substitution \(\eta=u_r\), we will get a product divisible by \(q\), because it contains all the ideal factors of \(q\). But if the number \(f(\alpha)\) does not contain this ideal factor, the product will never be divisible by \(q\), since it does not contain one of the ideal factors of the number \(q\).}.

Suppose that each of the ideal prime factors of \(q\) occurs in the number \(f(\alpha)\) at least \(n\) times. We will then have the congruences
\[\left.\begin{aligned} &f(\alpha)[\Psi(\eta)]^{n}\equiv 0,\\ &f(\alpha)[\Psi(\eta_1)]^{n}\equiv 0,\ldots,\\ &f(\alpha)[\Psi(\eta_{e-1})]^{n}\equiv 0, \end{aligned}\right\} \Mod{q^{n}},\]
and, on adding these congruences,
\[f(\alpha)\left\{[\Psi(\eta)]^{n}+[\Psi(\eta_1)]^{n}+\ldots+[\Psi(\eta_{e-1})]^{n}\right\}\equiv 0 \Mod{q^{n}}.\]
The second factor of this product, being a symmetric function of all the periods, will be a noncomplex integer. Moreover, it is not divisible by \(q\), since it contains none of the ideal factors of \(q\). The first factor must therefore be divisible by \(q^{n}\), which gives this generalization of the preceding theorem:

\emph{A complex number that contains all the ideal prime factors of \(q\), each at least \(n\) times, is divisible by \(q^{n}\).}

Suppose now that \(f(\alpha)\) contains \(n\) ideal prime factors of \(q\), whether they are all distinct or not. Then each of the \NFolio{K39}{436}conjugate numbers
\[f(\alpha),\quad f\left(\alpha^{\gamma}\right),\quad f\left(\alpha^{\gamma^{2}}\right),\ldots,\quad f\left(\alpha^{\gamma^{\lambda-2}}\right)\]
will likewise contain \(n\) ideal factors of \(q\), and the product of these \(\lambda-1\) conjugate numbers, that is, the norm \(N f(\alpha)\), will contain \((\lambda-1)n\) of them. Moreover, it is easy to see that all these ideal factors occur the same number of times in the norm \(N f(\alpha)\). Each of them therefore occurs \(\frac{n(\lambda-1)}{e}\) times, which is exactly \(nf\) times. Thus, by the preceding proposition, we have this very important theorem:

\emph{If the complex number \(f(\alpha)\) contains \(n\) ideal prime factors of the number \(q\) (belonging to the exponent \(f\)), whether all these factors are distinct or not, the norm \(N f(\alpha)\) will always contain the factor \(q^{nf}\) but will never contain a higher power of \(q\).}

The prime \(\lambda\), the only one not included among the numbers denoted by \(q\), decomposes into \(\lambda-1\) conjugate prime factors as follows:
\[(1-\alpha)(1-\alpha^{2})(1-\alpha^{3})\ldots(1-\alpha^{\lambda-1})=N(1-\alpha)=\lambda.\]
To see that \(1-\alpha^{k}\) is a prime, set
\[1-\alpha^{k}=f(\alpha)\cdot \varphi(\alpha).\]
Taking norms then gives
\[\lambda=N f(\alpha)\cdot N\varphi(\alpha).\]
It follows that one of the two factors \(N f(\alpha)\) and \(N\varphi(\alpha)\) must equal \(\lambda\) and the other must equal unity. Thus \(1-\alpha^{k}\), which cannot be decomposed into two factors without one of them being a complex unit, satisfies the condition for a complex prime. The prime factors of \(\lambda\) are distinguished from the complex prime factors of all the other primes in that, when stripped of their complex units, they are all equal. Indeed, we have
\[1-\alpha^{k}=(1-\alpha)\cdot (1+\alpha+\alpha^{2}+\ldots+\alpha^{k-1}),\]
\NFolio{K39}{437}and \(1+\alpha+\alpha^{2}+\ldots+\alpha^{k-1}\) is only a complex unit. For this reason, we will never have to ask \emph{which} factors of \(\lambda\) a given complex number contains, but only \emph{how many}. For this we need only find how many times the norm of the given number contains the factor \(\lambda\), for the number of prime factors \(1-\alpha\) contained in a complex number is obviously the same as the number of factors \(\lambda\) contained in its norm.

From the preceding theorem and from what we have noted about the prime factors of the number \(\lambda\), we conclude:

\emph{The norm of a complex number \(f(\alpha)\) is always of the form}
\[N f(\alpha)=\lambda^{n}q^{mf}\cdot q'^{m'f'}\cdot q''^{m''f''}\ldots,\]
\emph{where \(q\), \(q'\), \(q''\), etc., are primes belonging respectively to the exponents \(f\), \(f'\), \(f''\), etc., and \(n\), \(m\), \(m'\), \(m''\), etc., are positive integers or zero.}

Since the norm \(N f(\alpha)\) contains only finitely many prime factors \(\lambda\), \(q\), \(q'\), \(q''\ldots\), we see that the number \(f(\alpha)\) itself can contain only finitely many ideal prime factors, which will also be fully determined by the definitions given above. This gives the important theorem:

\emph{Any given complex number contains only finitely many ideal prime factors, all fully determined.}

It is this theorem above all that justifies the notion of ideal prime factors, by showing that the rules for calculating with ideal factors are identical to those for calculating with prime factors in elementary arithmetic, where the analogous theorem, that a composite number can be decomposed into prime factors in only one way, plays the same leading role.

The converse theorem can be stated as follows:

\emph{Two complex numbers containing the same ideal prime factors differ only by complex units by which they can be multiplied.}

Indeed, suppose that \(f(\alpha)\) and \(\varphi(\alpha)\) have the same \NFolio{K39}{438}ideal prime factors, and let
\[N f(\alpha)=N\varphi(\alpha)=\lambda^{n}\cdot q^{mf}\cdot q'^{m'f'}\ldots.\]
Then the product
\[f(\alpha)\cdot \varphi\left(\alpha^{\gamma}\right)\cdot \varphi\left(\alpha^{\gamma^{2}}\right)\ldots\varphi\left(\alpha^{\gamma^{\lambda-2}}\right)\]
must contain all the ideal prime factors of \(N\varphi(\alpha)\): it will contain the prime factor \(1-\alpha\) a total of \(n(\lambda-1)\) times, and consequently it will be divisible by \(\lambda^{n}\). It will likewise contain all the ideal prime factors of \(q\), each \(mf\) times, all the ideal prime factors of \(q'\), each \(m'f'\) times, and so on. But since a complex number containing all the prime factors of \(q\), \(n\) times each, is divisible by \(q^{n}\), it follows that the product
\[f(\alpha)\cdot \varphi\left(\alpha^{\gamma}\right)\cdot \varphi\left(\alpha^{\gamma^{2}}\right)\ldots\varphi\left(\alpha^{\gamma^{\lambda-2}}\right)\]
is divisible by \(q^{mf}\), \(q'^{m'f'}\), etc. It will therefore be divisible by \(N\varphi(\alpha)\). From this we have
\[\frac{f(\alpha)\cdot \varphi\left(\alpha^{\gamma}\right)\cdot \varphi\left(\alpha^{\gamma^{2}}\right)\ldots\varphi\left(\alpha^{\gamma^{\lambda-2}}\right)}{N\varphi(\alpha)}=\frac{f(\alpha)}{\varphi(\alpha)}=E(\alpha),\]
where \(E(\alpha)\) is a complex integer, and it follows that
\[f(\alpha)=\varphi(\alpha)E(\alpha)\text{ and }N f(\alpha)=N\varphi(\alpha)N E(\alpha),\]
whence
\[N E(\alpha)=1.\quad\text{\emph{C. Q. F. D.}}.\]

\emph{For a complex number \(f(\alpha)\) to be divisible by \(\varphi(\alpha)\), it is necessary and sufficient that all the ideal prime factors of the divisor \(\varphi(\alpha)\) be contained in the dividend \(f(\alpha)\).}

First, it is clear that \(f(\alpha)\) will never be divisible by \(\varphi(\alpha)\) unless it contains all the ideal prime factors of \(\varphi(\alpha)\). For if we have
\[\frac{f(\alpha)}{\varphi(\alpha)}=Q(\alpha),\]
where \(Q(\alpha)\) is an integer, it follows that
\[f(\alpha)=Q(\alpha)\cdot \varphi(\alpha).\]
\NFolio{K39}{439}Since the expanded product \(f(\alpha)\) has all the ideal prime factors of the factors \(Q(\alpha)\) and \(\varphi(\alpha)\) taken together, \(f(\alpha)\) must contain all the ideal factors of \(\varphi(\alpha)\). To prove that this condition is sufficient, we note that, for the same reason as in the proof of the preceding theorem, the product
\[f(\alpha)\varphi\left(\alpha^{\gamma}\right)\cdot \varphi\left(\alpha^{\gamma^{2}}\right)\ldots\varphi\left(\alpha^{\gamma^{\lambda-2}}\right)\]
will be divisible by \(N\varphi(\alpha)\), whence
\[\frac{f(\alpha)\cdot \varphi\left(\alpha^{\gamma}\right)\cdot \varphi\left(\alpha^{\gamma^{2}}\right)\ldots\varphi\left(\alpha^{\gamma^{\lambda-2}}\right)}{N\varphi(\alpha)}=\frac{f(\alpha)}{\varphi(\alpha)}=Q(\alpha),\]
with \(Q(\alpha)\) an integer.

For the applications we will make later, we add one more theorem, which follows immediately from the main theorem:

\emph{When a power of a complex number is decomposed into several relatively prime factors, each of these factors will be a power with the same exponent, multiplied by a complex unit.}

\Head{\SecMark{16-sVI}{§ VI. On the Composition of Ideal Complex Numbers}§ VI.\NL On the Composition of Ideal Complex Numbers.}
Since ideal complex numbers, as factors of complex numbers, play the same role as existing factors, we will henceforth denote them in the same way, by \(f(\alpha)\), \(\varphi(\alpha)\), etc. Thus \(f(\alpha)\), for example, will be a complex number satisfying a definite number of conditions characteristic of ideal prime factors, whether or not the number \(f(\alpha)\) exists.

With this understood, the norm of an ideal complex number will always be an existing complex number. For suppose that \(f(\alpha)\) contains \(m\) ideal factors, distinct or not, of the number \(q\) belonging to the exponent \(f\), and likewise \(m'\) ideal factors of the number \(q'\) belonging to the exponent \(f'\), and so on. The norm \(N f(\alpha)\), which contains all the ideal factors \NFolio{K39}{440}of \(q\), \(mf\) times each, will be divisible by \(q^{mf}\), and likewise it will be divisible by \(q'^{m'f'}\), etc. And since the norm contains no other ideal factors, it will equal \(q^{mf}\cdot q'^{m'f'}\ldots\), up to a unit.

The problem of finding an existing complex number \(F(\alpha)\) that has the ideal factor \(f(\alpha)\) will always have infinitely many different solutions; that is, there are always infinitely many ideal numbers that give existing complex numbers when multiplied by the given ideal number \(f(\alpha)\). By choosing these ideal multipliers so that the norm of the product is as small as possible, we will arrive at the remarkable result that a definite finite number of ideal multipliers is enough to make existing numbers out of all the infinitely many ideal numbers.

As above, let \(q\) be a prime belonging to the exponent \(f\), \(q'\) a prime belonging to the exponent \(f'\), and so on. Let \(f(\alpha)\) be an ideal complex number in which the ideal prime factor of \(q\) belonging to the substitution \(\eta=u_r\) occurs \(m\) times, the ideal prime factor of \(q'\) belonging to the substitution \(\eta'=u_{r'}'\) occurs \(m'\) times, and so on. Finally, let
\[F(\alpha)=x_1\alpha+x_2\alpha^{2}+x_3\alpha^{3}+\ldots+x_{\lambda-1}\alpha^{\lambda-1}\]
be an existing complex number containing all the ideal prime factors of \(f(\alpha)\), that is, the ideal number \(f(\alpha)\) itself. The condition that the prime factor of \(q\) belonging to the substitution \(\eta=u_r\) occur \(m\) times in \(F(\alpha)\) is expressed by a congruence of the form
\[[\Psi(\eta_{e-r})]^{m}F(\alpha)\equiv 0 \Mod{q^{m}},\]
equivalent to \(f\) congruences linear in the coefficients of \(F(\alpha)\) for the same modulus \(q^{m}\). Let
\[\Phi\equiv 0,\quad\Phi_1\equiv 0,\ldots,\quad\Phi_{f-1}\equiv 0 \Mod{q^{m}}\]
be these \(f\) linear congruences. Likewise, let
\[\Phi'\equiv 0,\quad\Phi_1'\equiv 0,\ldots,\quad\Phi_{f'-1}'\equiv 0 \Mod{q'^{m'}}\]
be the \(f'\) congruences necessary and sufficient for \(F(\alpha)\) to contain \NFolio{K39}{441}the prime factor of \(q'\) belonging to the substitution \(\eta'=u_{r'}'\) with multiplicity \(m'\), and so on. Now if we give the \(\lambda-1\) coefficients \(x_1\), \(x_2\), \(x_3\), \(\ldots\), \(x_{\lambda-1}\) all the values \(0\), \(1\), \(2\), \(\ldots\), \(k-1\), so that there are \(k^{\lambda-1}\) different combinations of values of these coefficients, we see that each of the \(f\) quantities \(\Phi\), \(\Phi_1\), \(\ldots\), \(\Phi_{f-1}\) can give only \(q^{m}\) different residues for the modulus \(q^{m}\). Likewise, each of the \(f'\) quantities \(\Phi'\), \(\Phi_1'\), \(\ldots\), \(\Phi_{f'-1}'\) can give only \(q'^{m'}\) different residues for the modulus \(q'^{m'}\), and so on. The number of all the different combinations of residues of the \(f+f'+\ldots\) quantities denoted by \(\Phi\) will therefore be \(q^{mf}\cdot q'^{m'f'}\ldots\). Now if we take the number \(k\) large enough that the number of combinations of all possible residues is smaller than the number of combinations of values of the coefficients, that is, \(q^{mf}\cdot q'^{m'f'}\ldots<k^{\lambda-1}\), we see that the different combinations of values of the coefficients cannot all correspond to different combinations of residues, and that combinations of residues must recur. Let
\[x_1=a_1,\quad x_2=a_2,\quad x_3=a_3,\ldots,\quad x_{\lambda-1}=a_{\lambda-1}\]
be a combination of values of the coefficients for which all the quantities denoted by \(\Phi\) give the same residues as for the combination
\[x_1=b_1,\quad x_2=b_2,\quad x_3=b_3,\ldots,\quad x_{\lambda-1}=b_{\lambda-1}.\]
When we subtract the results of these two substitutions, the equal residues cancel. And since the quantities denoted by \(\Phi\) are linear in the coefficients \(x_1\), \(x_2\), \(x_3\), \(\ldots\), \(x_{\lambda-1}\), we see that the combination of values
\[x_1=a_1-b_1,\quad x_2=a_2-b_2,\quad x_3=a_3-b_3,\ldots,\quad x_{\lambda-1}=a_{\lambda-1}-b_{\lambda-1}\]
will satisfy all the congruences necessary for \(F(\alpha)\) to contain the ideal factor \(f(\alpha)\). Thus, among the complex numbers whose positive or negative integer coefficients do not exceed \(k-1\) in magnitude, where \(k\) satisfies the condition \(k^{\lambda-1}>N f(\alpha)\), there will always be some that contain the ideal factor \(f(\alpha)\).

\NFolio{K39}{442}Multiplying out the product of the two reciprocal numbers \(F(\alpha)\) and \(F(\alpha^{-1})\), then replacing \(\alpha\) by \(\alpha^{2}\), \(\alpha^{3}\), \(\ldots\), \(\alpha^{\frac{\lambda-1}{2}}\), and adding, we get
\[\begin{aligned} &F(\alpha)\cdot F(\alpha^{-1})+F(\alpha^{2})\cdot F(\alpha^{-2})+\ldots+F\left(\alpha^{\frac{\lambda-1}{2}}\right)\cdot F\left(\alpha^{-\frac{\lambda-1}{2}}\right)\\ &=\frac{1}{2}\lambda(x_1^{2}+x_2^{2}+x_3^{2}+\ldots+x_{\lambda-1}^{2})-\frac{1}{2}(x_1+x_2+x_3+\ldots+x_{\lambda-1})^{2}. \end{aligned}\]
Since the coefficients \(x_1\), \(x_2\), \(x_3\), \(\ldots\), \(x_{\lambda-1}\), regardless of sign, are no greater than \(k-1\), we readily deduce the inequality
\[\begin{aligned} &F(\alpha)\cdot F(\alpha^{-1})+F(\alpha^{2})\cdot F(\alpha^{-2})+\ldots\\ &+F\left(\alpha^{\frac{\lambda-1}{2}}\right)\cdot F\left(\alpha^{-\frac{\lambda-1}{2}}\right)\leqq\frac{1}{2}\lambda(\lambda-1)\cdot (k-1)^{2}. \end{aligned}\]
And using the familiar proposition that the product of \(n\) positive quantities is less than the \(n\)th power of the arithmetic mean of these quantities, we conclude without difficulty that
\[N F(\alpha)\leqq\lambda^{\frac{\lambda-1}{2}}(k-1)^{\lambda-1}.\]
The number \(k\), which must satisfy the condition \(k^{\lambda-1}>N f(\alpha)\), can always be chosen so that \((k-1)^{\lambda-1}<N f(\alpha)\). With this choice we have
\[N F(\alpha)<\lambda^{\frac{\lambda-1}{2}}N f(\alpha).\]
Now, representing the complex number \(F(\alpha)\) as the product of the two ideal factors \(\varphi(\alpha)\) and \(f(\alpha)\), we will have
\[F(\alpha)=\varphi(\alpha)\cdot f(\alpha),\]
whence
\[N F(\alpha)=N\varphi(\alpha)\cdot N f(\alpha),\]
and the inequality we found gives
\[N\varphi(\alpha)<\lambda^{\frac{\lambda-1}{2}}.\]
\NFolio{K39}{443}Thus the ideal multipliers that give existing complex numbers when composed with all the ideal complex numbers can always be chosen to have norms less than \(\lambda^{\frac{\lambda-1}{2}}\). And since only finitely many ideal factors have norms not exceeding this fixed bound, we have this theorem:

\emph{There are always finitely many ideal multipliers that, when composed with the infinitely many ideal numbers, make them all existing complex numbers.}

The multipliers that make ideal complex numbers into existing numbers when composed with them give rise to the classification of ideal complex numbers, which we establish by the following definition:

\emph{All ideal complex numbers that give existing products when multiplied by the same ideal number will be called} \Name{equivalent ideal numbers}, \emph{and will be assigned to the same} \Name{class} \emph{of ideal complex numbers.}

We include the existing numbers themselves in this classification. They form one of these classes, which we will call \emph{the principal class.}

First we note that an ideal number multiplied by an existing number will never give an existing product, since the quotient of two existing numbers would then be an ideal number.

Now let \(f(\alpha)\) and \(\varphi(\alpha)\) be two equivalent ideal numbers, and \(\psi(\alpha)\) the multiplier that makes them existing numbers. Let \(\chi(\alpha)\) also be a multiplier of \(f(\alpha)\) such that \(\chi(\alpha)\cdot f(\alpha)\) is an existing number. I say that \(\chi(\alpha)\cdot \varphi(\alpha)\) will likewise be an existing number. Indeed, since \(\psi(\alpha)\cdot f(\alpha)\) is an existing number, the same will be true of the product
\[\psi(\alpha^{2})\cdot \psi(\alpha^{3})\ldots\psi(\alpha^{\lambda-1})\cdot f(\alpha^{2})\cdot f(\alpha^{3})\ldots f(\alpha^{\lambda-1}).\]
Multiplying, then, by the two existing numbers \(\psi(\alpha)\cdot \varphi(\alpha)\) and \(\chi(\alpha)\cdot f(\alpha)\), we will have the existing number
\[\varphi(\alpha)\cdot \chi(\alpha)\cdot N\psi(\alpha)\cdot N f(\alpha).\]
\NFolio{K39}{444}Canceling the existing factor \(N\psi(\alpha)\cdot N f(\alpha)\), we see that \(\varphi(\alpha)\cdot \chi(\alpha)\) is an existing number. We conclude:

\emph{The classes of equivalent numbers are always the same, whatever multipliers we may choose.}

Now let \(f(\alpha)\) be equivalent to \(\psi(\alpha)\), and likewise let \(\varphi(\alpha)\) be equivalent to \(\psi(\alpha)\). I say that \(f(\alpha)\) will be equivalent to \(\varphi(\alpha)\). Indeed, any multiplier of \(\psi(\alpha)\) that gives an existing product will likewise be a multiplier of \(f(\alpha)\) and of \(\varphi(\alpha)\). Hence:

\emph{Two ideal numbers equivalent to the same third ideal number are equivalent to each other.}

Bringing these results together with the first theorem of this section, we conclude:

\emph{The different classes into which all ideal numbers fall are finite in number and completely determined, so that any given ideal number belongs to only one class.}

Let \(f(\alpha)\) and \(f_1(\alpha)\) be two equivalent ideal numbers and \(\psi(\alpha)\) the multiplier that makes them existing numbers. Likewise, let \(\varphi(\alpha)\) and \(\varphi_1(\alpha)\) be two equivalent numbers and \(\chi(\alpha)\) their multiplier. Then \(\psi(\alpha)\cdot \chi(\alpha)\) will obviously be a multiplier that makes the product \(f(\alpha)\cdot \varphi(\alpha)\) an existing number, and likewise the product \(f_1(\alpha)\cdot \varphi_1(\alpha)\). These products will therefore be equivalent. This gives the following theorem:

\emph{Equivalent numbers multiplied by equivalent numbers always give equivalent products.}

It follows that when we multiply ideal numbers of a certain class by ideal numbers of another class, all these products will belong to one and the same fixed class. Thus:

\emph{The class of the product of two ideal numbers is completely determined by the classes of the factors.}

When we multiply a given ideal number by one of the numbers of each class, we will have as many products as there are classes, and it is easy to see that all these products belong to \NFolio{K39}{445}different classes. Among these products there will necessarily be one, and only one, that belongs to the principal class. Hence:

\emph{To each class there corresponds a certain class such that the two classes, when composed, give the principal class; that is, the product of any number from one class with any number from the other is an existing complex number.}

The classes that give the principal class when composed with themselves will be called \emph{ambiguous classes.} The principal class is always an ambiguous class; other ambiguous classes exist only for particular values of the number \(\lambda\).

Let us now consider the various integer powers of an ideal number \(f(\alpha)\). In the sequence
\[f(\alpha),\quad f(\alpha)^{2},\quad f(\alpha)^{3},\quad f(\alpha)^{4},\ldots\]
there must be equivalent ideal numbers, for the number of those belonging to distinct classes is finite, as is the number of the classes themselves.

Let, then, \(f(\alpha)^{r}\) and \(f(\alpha)^{s}\) be two equivalent ideal numbers in this sequence, where \(s>r\). Let \(\Psi(\alpha)\) also be a multiplier that makes \(f(\alpha)^{r}\Psi(\alpha)\) and \(f(\alpha)^{s}\Psi(\alpha)\) existing numbers. The quotient of these two numbers, that is, \(f(\alpha)^{s-r}\), will likewise be an existing number. We thus have this important theorem:

\emph{Every ideal complex number, raised to a certain integer power, gives an existing complex number.}

In other words:

\emph{Every ideal complex number can be represented as a certain root of an existing complex number.}

If the exponent \(h\) is the least for which \(f(\alpha)^{h}\) is an existing number, the numbers in the sequence of \(h\) terms
\[1, f(\alpha),\quad f(\alpha)^{2},\quad f(\alpha)^{3},\ldots,\quad f(\alpha)^{h-1}\]
will belong to distinct classes. For if \(f(\alpha)^{r}\) were equivalent to \(f(\alpha)^{s}\), with \(r\) and \(s\) positive and less than \(h\), we would conclude, as above, that \(f(\alpha)^{s-r}\) was an existing number. There would then be an exponent \NFolio{K39}{446}\(s-r\), smaller than \(h\), for which the power of the ideal number \(f(\alpha)\) was an existing number, contrary to the hypothesis. Now it may be that the \(h\) classes represented by the ideal numbers in the given sequence of \(h\) terms cover all the classes of ideal numbers. Then the number of all the distinct classes will be \(h\). If not, we choose arbitrarily an ideal number \(\varphi(\alpha)\) not equivalent to any of the \(h\) given ideal numbers, and from it form this second group of \(h\) ideal numbers:
\[\varphi(\alpha), \varphi(\alpha)\cdot f(\alpha), \varphi(\alpha)\cdot f(\alpha)^{2},\ldots, \varphi(\alpha)\cdot f(\alpha)^{h-1}.\]
The \(h\) terms of this group are not equivalent to one another or to the terms of the first group. Indeed, if \(\varphi(\alpha)\cdot f(\alpha)^{r}\) were equivalent to \(\varphi(\alpha)\cdot f(\alpha)^{s}\), with \(r\) and \(s\) less than \(h\), it would follow that \(f(\alpha)^{r}\) was equivalent to \(f(\alpha)^{s}\), contrary to the hypothesis. And if \(\varphi(\alpha)\cdot f(\alpha)^{r}\) were equivalent to \(f(\alpha)^{s}\), then on multiplying by \(f(\alpha)^{h-r}\) we would also have \(\varphi(\alpha)\cdot f(\alpha)^{h}\) equivalent to \(f(\alpha)^{h-r+s}\), or \(\varphi(\alpha)\) equivalent to \(f(\alpha)^{s-r}\), which is also contrary to the hypothesis. Now it may be that the \(2h\) classes of ideal numbers represented by the first and second groups cover all the classes of ideal numbers. In that case the number of classes will be \(2h\). But if not, we choose arbitrarily an ideal number \(\psi(\alpha)\) not equivalent to any number in these two groups, and from it form this third group of \(h\) terms,
\[\psi(\alpha),\quad\psi(\alpha)\cdot f(\alpha),\quad\psi(\alpha)\cdot f(\alpha)^{2},\ldots,\quad\psi(\alpha)\cdot f(\alpha)^{h-1}.\]
It is easy to prove that these ideal numbers are not equivalent to one another or to the terms of the first and second groups, and we conclude, if these three groups cover all the classes, that the number of classes is \(3h\). If not, we can continue in the same way, and we see clearly that we will thus arrange all the classes of ideal numbers in groups of \(h\) terms. This gives the following theorem:

\emph{The total number of all classes of ideal numbers is a multiple of the least exponent for which a power of any given ideal number becomes an existing complex number.}

\NFolio{K39}{447}All the other powers of the ideal number \(f(\alpha)\) that give existing complex numbers will necessarily be of the form \(f(\alpha)^{mh}\), from which we deduce this corollary:

\emph{If a power of an ideal complex number gives an existing complex number, the exponent of that power must have a factor in common with the number of classes of all ideal complex numbers.}

Here a delicate question arises: can the ideal number \(f(\alpha)\) always be chosen so that the ideal numbers in a single group
\[1,\quad f(\alpha),\quad f(\alpha)^{2},\quad f(\alpha)^{3},\ldots,\quad f(\alpha)^{h-1}\]
cover all the classes of ideal numbers? It seems to us that this does not happen in every case, but that there really are primes \(\lambda\) for which the powers of a single ideal number can never represent all the classes of ideal complex numbers. Leaving this to mathematicians for further investigation, we note that the analogous question for the composition of quadratic forms was treated by Mr. Gauss in the fifth section, no. 306, of the \emph{Disquisitiones Arithmeticæ.}

\emph{Remark.} Allow me to point out briefly here the analogy between this theory of the composition of ideal numbers and the fundamental principles of chemistry. The composition of complex numbers can be seen as the analogue of chemical combination; the prime factors correspond to the elements, or rather to the equivalents of these elements. Ideal complex numbers are comparable to hypothetical radicals that do not exist by themselves but only in combinations. Fluorine, in particular, as an element that we do not know how to isolate, can be compared to an ideal prime factor. The notion of equivalence of ideal numbers is, at bottom, the same as that of chemical equivalence. For just as equivalent quantities by weight of natural substances can be substituted for one another to make neutral salts or isomorphous substances, so ideal numbers, when replaced by equivalent factors, produce only ideal numbers of the same class. Comparing the methods of \NFolio{K39}{448}chemical analysis with those for decomposing complex numbers, we find still more surprising analogies. For just as chemical reagents, added to a substance in solution, give precipitates by which we recognize the elements contained in the substance at hand, so the numbers we have denoted by \(\Psi(\eta)\), as reagents for complex numbers, reveal the prime factors contained in complex numbers by bringing to light a prime factor \(q\) analogous to the chemical precipitate. All these analogies, which we can pursue and extend at will, are not the product of an idle play of wit. They are well founded in the fact that the same fundamental ideas of composition and decomposition of elements govern the chemistry of natural substances as well as that of complex numbers.

\Head{\SecMark{16-sVII}{§ VII. Application to the Theory of the Division of the Circle}§ VII.\NL Application to the Theory of the Division of the Circle.}
It is well known that all the difficulties of the theory of the division of the circle, that is, of solving the binomial equation \(x^{p}=1\) algebraically, come down to finding certain complex numbers of the kind discussed above. On the theoretical side, we want a thorough understanding of the inner constitution of these complex numbers; on the practical side, we still have to reduce their calculation to the solution of a single elementary and general problem. We will complete this work with the help of our theory of complex numbers.

Let \(p\) be a prime of the form \(m\lambda+1\), \(g\) a primitive root of the congruence \(g^{p-1}\equiv 1 \Mod{p}\), and \(x\) an imaginary root of the equation \(x^{p}=1\). And, as above, let \(\alpha\) be an imaginary root of the equation \(\alpha^{\lambda}=1\) and \(\lambda\) a prime. Now the most difficult part of solving the equation \(x^{p}=1\) algebraically is to find the \(\lambda\)th power of the resolvent proposed by Lagrange,
\[x+\alpha x^{g}+\alpha^{2}x^{g^{2}}+\alpha^{3}x^{g^{3}}+\ldots+\alpha^{p-2}x^{g^{p-2}},\]
\NFolio{K39}{449}which we denote simply by \((\alpha, x)\). This power, independent of \(x\), is only a complex number composed of the roots \(\alpha\), \(\alpha^{2}\), \(\alpha^{3}\), \(\ldots\), \(\alpha^{\lambda-1}\). Using the expression
\[\frac{(\alpha, x)(\alpha^{k}, x)}{(\alpha^{k+1}, x)}=\psi_k(\alpha),\]
which is likewise independent of \(x\), and noting that
\[(\alpha, x)\cdot (\alpha^{-1}, x)=p,\]
we will have
\[(\alpha, x)^{\lambda}=p\psi_1(\alpha)\cdot \psi_2(\alpha)\cdot \psi_3(\alpha)\ldots\psi_{\lambda-2}(\alpha).\]
We see from this that everything comes down to finding the complex numbers denoted by \(\psi_k(\alpha)\), for
\[k=1, 2, 3,\ldots, \lambda-2.\]
We will determine these complex numbers by specifying the ideal prime factors they contain, using some results found at the same time by M. Cauchy and Mr. Jacobi and published in the \emph{Mémoires de l'Académie des Sciences de Paris} for 1840 and in the \emph{Comptes rendus mensuels de l'Académie de Berlin} for 1837. These two great mathematicians found that if we denote by \(r\) a primitive root of the equation \(r^{p-1}=1\) and set
\[\begin{gathered} x+rx^{g}+r^{2}x^{g^{2}}+\ldots+r^{p-2}x^{g^{p-2}}=(r, x),\\ \frac{(r^{-m}, x)\cdot (r^{-n}, x)}{(r^{-m-n}, x)}=\psi(r), \end{gathered}\]
substituting the primitive root \(g\) of the congruence
\[g^{p-1}\equiv 1 \Mod{p}\]
for the root \(r\) of the equation \(r^{p-1}=1\) gives
\[\psi(g)\equiv -\frac{\Pi(m+n)}{\Pi(m)\Pi(n)} \Mod{p},\]
where \(\Pi(n)\) denotes the product \(1\cdot 2\cdot 3\ldots n\), from which it follows that
\[\psi(g)\equiv 0 \Mod{p},\text{ if }m<p-1,\quad n<p-1,\quad m+n>p-1.\]
\NFolio{K39}{450}To apply this to the complex number \(\psi_k(\alpha)\), we set
\[m=\frac{h(p-1)}{\lambda},\quad n=\frac{i(p-1)}{\lambda},\quad r^{-\frac{p-1}{\lambda}}=\alpha,\]
which gives
\[\psi(r)=\frac{(\alpha^{h}, x)\cdot (\alpha^{i}, x)}{(\alpha^{h+i}, x)}.\]
Then, setting \(i\equiv hk \Mod{\lambda}\), we get
\[\psi(r)=\frac{(\alpha^{h}, x)\cdot (\alpha^{hk}, x)}{(\alpha^{h(k+1)}, x)}=\psi_k(\alpha^{h}).\]
Finally, substituting the primitive root \(g\) for \(r\) and writing, for short,
\[g^{\frac{p-1}{\lambda}}\equiv u \Mod{p},\]
we will have
\[\psi_k(u^{-h})\equiv 0 \Mod{p}\text{ if }h<\lambda,\quad i<\lambda,\quad h+i>\lambda.\]
If we consider the roots \(\alpha\), \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), \(\ldots\), \(\alpha^{\gamma^{\lambda-2}}\) as monomial periods, the corresponding congruence roots will be \(u\), \(u^{\gamma}\), \(u^{\gamma^{2}}\), \(\ldots\), \(u^{\gamma^{\lambda-2}}\). The result can therefore be stated as follows:

\emph{If the sum of the number \(h\), positive and less than \(\lambda\), and the least positive residue of \(hk \Mod{\lambda}\) is greater than \(\lambda\), the complex number \(\psi_k(\alpha)\) contains the ideal prime factor of \(p\) that belongs to the substitution \(\alpha=u^{-h}\).}

The number of values of \(h\) that satisfy this condition is \(\frac{\lambda-1}{2}\), for it is easy to see that of two values of \(h\) whose sum equals \(\lambda\), one always satisfies it, but both never satisfy it at the same time. The theorem thus identifies \(\frac{\lambda-1}{2}\) ideal prime factors contained in the complex number \(\psi_k(\alpha)\), and it is easy to see that there are no other prime factors in \(\psi_k(\alpha)\). Indeed, the known equation
\[\psi_k(\alpha)\cdot \psi_k(\alpha^{-1})=p\]
shows that \(\psi_k(\alpha)\) and \(\psi_k(\alpha^{-1})\) taken together contain all \(\lambda-1\) \NFolio{K39}{451}prime factors of \(p\), and since \(\psi_k(\alpha^{-1})\) necessarily contains as many prime factors as \(\psi_k(\alpha)\), this complex number will contain exactly the \(\frac{\lambda-1}{2}\) prime factors specified in the theorem.

Denoting by \(f(\alpha)\) the (ideal) prime factor of \(p\) belonging to the substitution \(\alpha=u\), and by \(\left|\frac{k}{h}\right|\) the positive root less than \(\lambda\) of the congruence \(hx\equiv k \Mod{\lambda}\), we will have
\[\psi_k(\alpha)=E(\alpha)\prod f(\alpha^{-h}),\]
where the product sign \(\prod\) extends over all values of \(h\) less than \(\lambda\) that satisfy the condition \(\left|\frac{1}{h}\right|+\left|\frac{k}{h}\right|>\lambda\). The complex unit \(E(\alpha)\), which must always be attached to the product of all the prime factors of a given complex number, reduces in this case to the simple unit \(\pm\alpha^{r}\). For by the formula
\[\psi_k(\alpha)\psi_k(\alpha^{-1})=p\]
we have
\[E(\alpha)E(\alpha^{-1})=1,\]
an equation satisfied only by simple units of the form \(\pm\alpha^{r}\). The expression for \(\psi_k(\alpha)\) therefore becomes
\[\psi_k(\alpha)=\pm\alpha^{r}\prod f(\alpha^{-h}),\]
for all positive values of \(h<\lambda\) satisfying the condition \(\left|\frac{1}{h}\right|+\left|\frac{k}{h}\right|>\lambda\). To determine the sign and the exponent \(r\) of the simple unit \(\pm\alpha^{r}\) completely, we will use the known property of these complex numbers that
\[\psi_k(\alpha)\equiv -1\quad [\text{mod }(1-\alpha)^{2}].\]
From the prime factors found for \(\psi_k(\alpha)\) we deduce those of the power
\[(\alpha, x)^{\lambda}=p\psi_1(\alpha)\cdot \psi_2(\alpha)\cdot \psi_3(\alpha)\ldots\psi_{\lambda-2}(\alpha).\]
The particular ideal prime factor \(f(\alpha^{-h})\) will occur in the product \NFolio{K39}{452}\(\psi_1(\alpha)\cdot \psi_2(\alpha)\cdot \psi_3(\alpha)\ldots\psi_{\lambda-2}(\alpha)\) exactly as many times as there are values of \(k\) for which
\[\left|\frac{1}{h}\right|+\left|\frac{k}{h}\right|>\lambda.\]
And since \(\left|\frac{k}{h}\right|\), for \(k=1,\penalty300  2,\penalty300  3,\penalty300 \ldots,\penalty300  \lambda-2\), obviously takes all the values \(\left|\frac{k}{h}\right|=1,\penalty300  2,\penalty300  3,\penalty300 \ldots,\penalty300  \lambda-1\), with the sole exception of \(\left|\frac{\lambda-1}{h}\right|=\lambda-\left|\frac{1}{h}\right|\), the number of values of \(k\) that give
\[\left|\frac{1}{h}\right|+\left|\frac{k}{h}\right|>\lambda,\text{ or }\left|\frac{k}{h}\right|>\lambda-\left|\frac{1}{h}\right|,\]
that is, the number of factors \(f(\alpha^{-h})\) contained in the product \(\psi_1(\alpha)\cdot \psi_2(\alpha)\ldots\psi_{\lambda-2}(\alpha)\), will equal \(\left|\frac{1}{h}\right|-1\). Adding one factor \(f(\alpha^{-h})\) contained in \(p\), we see that the prime factor \(f(\alpha^{-h})\) occurs exactly \(\left|\frac{1}{h}\right|\) times in the power \((\alpha, x)^{\lambda}\). Thus, taking
\[h=1, 2, 3,\ldots, \lambda-1,\]
we have the expression
\[(\alpha, x)^{\lambda}=\pm\alpha^{s}f(\alpha^{-1})^{\left|\frac{1}{1}\right|}\cdot f(\alpha^{-2})^{\left|\frac{1}{2}\right|}\cdot f(\alpha^{-3})^{\left|\frac{1}{3}\right|}\ldots f[\alpha^{-(\lambda-1)}]^{\left|\frac{1}{\lambda-1}\right|},\]
or, what comes to the same thing,
\[(\alpha, x)^{\lambda}=\pm\alpha^{s}f(\alpha)^{\left|\frac{1}{\lambda-1}\right|}\cdot f(\alpha^{2})^{\left|\frac{1}{\lambda-2}\right|}\cdot f(\alpha^{3})^{\left|\frac{1}{\lambda-3}\right|}\ldots f(\alpha^{\lambda-1})^{\left|\frac{1}{1}\right|}.\]
Here the simple unit \(\pm\alpha^{s}\) will in each case be completely determined by the known condition
\[(\alpha, x)^{\lambda}\equiv -1 \Mod{\lambda}.\]

The decomposition into prime factors gives us both complete knowledge of the complex numbers that occur in the theory of the division of the circle and the simplest means of calculating them. For we see that everything comes down to the single problem of finding \NFolio{K39}{453}a complex prime factor of the number \(p\), a factor that can be represented as a complex integer if it exists by itself, or as a root of some degree of an existing complex number if it is ideal. These prime factors can be found fairly easily by indirect methods that suggest themselves. It would not be too laborious, and it would be very useful for this theory, to construct a table of all the existing and ideal prime factors of the primes up to one thousand. This table would give all the numbers needed to solve the equation \(x^{p}=1\) algebraically for all primes \(p\) within the same bounds. Part of this table was given in the program \emph{de numeris complexis,} etc., published in 1844 and reprinted in this Journal in 1847.

To give a better sense of how the formulas in this section can be used, we recall the ingenious method Mr. Gauss used to find the equation of the third degree whose roots are the three periods of \(\frac{p-1}{3}\) terms (see \emph{Disq. Arithm.,} sect. VII, no. 358). His method comes down to this: the number \(4p\) must be put in the quadratic form
\[4p=M^{2}+27N^{2}.\]
Our method gives the same reduction for the general problem, which concerns \(\lambda\) periods of \(\frac{p-1}{\lambda}\) terms. For the problem of finding a complex prime factor of a prime \(p\) is essentially the same as representing the number \(p\) by a certain form of degree \(\lambda-1\) in the same number of indeterminates. And we see that the coefficients of the complex prime, or, what comes to the same thing, the values of the indeterminates in the form of degree \(\lambda-1\), play the same role in the general problem as the two numbers \(M\) and \(N\) in the form
\[4p=M^{2}+27N^{2}\]
in the case \(\lambda=3\).

\NFolio{K39}{454}\Head{\SecMark{16-sVIII}{§ VIII. Finding the Number of Distinct Classes of Ideal Complex Numbers}§ VIII.\NL Finding the Number of Distinct Classes of Ideal Complex Numbers.}
The new principles Mr. Lejeune Dirichlet used to find the number of quadratic forms corresponding to a given determinant, together with the results set out above, will suffice to complete the analogous investigation of the number of classes of ideal complex numbers. To apply these principles, we consider the infinite series
\[R=\sum\frac{s-1}{[N F(\alpha)]^{s}},\]
where the summation sign \(\sum\) ranges over all distinct complex numbers, existing or ideal, and two complex numbers count as distinct if they are not composed of the same ideal prime factors. For the proposed series to converge, the number \(s\) is assumed positive and greater than one, but below we will let it decrease to the limit \(1\).

Since the norm of a complex number, existing or ideal, always has the form
\[N F(\alpha)=\lambda^{n}\cdot q^{mf}\cdot q'^{m'f'}\cdot q''^{m''f''}\ldots,\]
where \(q\), \(q'\), \(q''\), \(\ldots\) are prime numbers belonging to the exponents \(f\), \(f'\), \(f''\), \(\ldots\), in that order, we can substitute this expression in the series \(R\). But since the same norm always corresponds to several distinct complex numbers, we will first ask how many complex numbers give the same norm, that is, how many times the term
\[\frac{s-1}{(\lambda^{n}\cdot q^{mf}\cdot q'^{m'f'}\cdot q''^{m''f''}\ldots)^{s}}\]
occurs in the series \(R\). From the factor \(q^{mf}\) in the norm, we conclude that the complex number \(F(\alpha)\) must contain \(m\) prime factors of \(q\), whether distinct or not. Since there are \(\frac{\lambda-1}{f}=e\) \NFolio{K39}{455}prime factors of \(q\), we see that by taking all combinations of \(m\) at a time of the \(e\) ideal prime factors, allowing repetitions, we get every way of producing the factor \(q^{mf}\) of the norm. As we know, this can be done in
\[\frac{e(e+1)\cdot (e+2)\ldots(e+m-1)}{1\cdot 2\cdot 3\ldots m}\]
different ways. Similarly, the factor \(q'^{m'f'}\) of the norm can be produced in
\[\frac{e'(e'+1)\cdot (e'+2)\ldots(e'+m'-1)}{1\cdot 2\cdot 3\ldots m'}\]
different ways if
\[e'=\frac{\lambda-1}{f'},\]
and so on. Let us also observe that the factor \(\lambda^{n}\) can be produced in only one way, namely by the factor \((1-\alpha)^{n}\), which must occur in \(F(\alpha)\). Combining these individual results, we see that the term
\[\frac{s-1}{[N F(\alpha)]^{s}}=\frac{s-1}{(\lambda^{n}\cdot q^{mf}\cdot q'^{m'f'}\cdot q''^{m''f''}\ldots)^{s}},\]
for given values of the prime numbers \(q\), \(q'\), \(q''\), \(\ldots\) and the numbers \(n\), \(m\), \(m'\), \(m''\), \(\ldots\), will occur exactly
\[\frac{e(e+1)\ldots(e+m-1)}{1\cdot 2\ldots m}\cdot \frac{e'(e'+1)\ldots(e'+m'-1)}{1\cdot 2\ldots m'}\cdot \frac{e''(e''+1)\ldots(e''+m''-1)}{1\cdot 2\ldots m''}\ldots\]
times in the series \(R\). Thus the series can be written as
\[R=(s-1)\sum\frac{\frac{e(e+1)\ldots(e+m-1)}{1\cdot 2\ldots m}\cdot \frac{e'(e'+1)\ldots(e'+m'-1)}{1\cdot 2\ldots m'}\ldots}{\lambda^{ns}\cdot q^{mfs}\cdot q'^{m'f's}\ldots},\]
where the summation is over all positive integer values, including zero, of the numbers \(n\), \(m\), \(m'\), \(m''\ldots\). All these summations are easily carried out by means of the binomial series \NFolio{K39}{456}\[\begin{array}{l} 1+\frac{1}{\lambda^{s}}+\frac{1}{\lambda^{2s}}+\frac{1}{\lambda^{3s}}+\ldots=\frac{1}{1-\frac{1}{\lambda^{s}}},\\ 1+\frac{e}{1}\frac{1}{q^{fs}}+\frac{e(e+1)}{1\cdot 2}\cdot\frac{1}{q^{2fs}}+\ldots=\left(\frac{1}{1-\frac{1}{q^{fs}}}\right)^{e},\\ 1+\frac{e'}{1}\frac{1}{q'^{f's}}+\frac{e'(e'+1)}{1\cdot 2}\cdot\frac{1}{q'^{2f's}}+\ldots=\left(\frac{1}{1-\frac{1}{q'^{f's}}}\right)^{e'},\\ \hdotsfor{1} \end{array}.\]
We thus have the series \(R\) expressed as a product of infinitely many factors,
\[R=\frac{s-1}{1-\frac{1}{\lambda^{s}}}\left(\frac{1}{1-\frac{1}{q^{fs}}}\right)^{e}\cdot\left(\frac{1}{1-\frac{1}{q'^{f's}}}\right)^{e'}\ldots..\]
If we separate the primes \(q\) according to the exponents to which they belong, we get as many infinite products as there are distinct divisors of \(\lambda-1\). The full product gives
\[R=\frac{s-1}{1-\frac{1}{\lambda^{s}}}\prod\left(\frac{1}{1-\frac{1}{q^{fs}}}\right)^{e}\cdot\prod\left(\frac{1}{1-\frac{1}{q'^{f's}}}\right)^{e'}\ldots,\]
where the first product sign \(\prod\) ranges over all primes \(q\) that belong to the exponent \(f\), the second over those that belong to the exponent \(f'\), and so on.

Now let \(\beta\) be a primitive root of the equation \(\beta^{\lambda-1}=1\), and let \(r\) be an integer such that the greatest common divisor of \(r\) and \(\lambda-1\) is \(e\). We obviously have
\[1-\frac{1}{q^{fs}}=\left(1-\frac{1}{q^{s}}\right)\cdot\left(1-\frac{\beta^{r}}{q^{s}}\right)\cdot\left(1-\frac{\beta^{2r}}{q^{s}}\right)\ldots\left(1-\frac{\beta^{(f-1)r}}{q^{s}}\right).\]
Raising this to the power \(-e\) and observing that in general
\[\beta^{kr}=\beta^{(k+f)r}=\beta^{(k+2f)r},\ldots,\]
\NFolio{K39}{457}we conclude that
\[\left(\frac{1}{1-\frac{1}{q^{fs}}}\right)^{e}=\left(\frac{1}{1-\frac{1}{q^{s}}}\right)\cdot\left(\frac{1}{1-\frac{\beta^{r}}{q^{s}}}\right)\cdot\left(\frac{1}{1-\frac{\beta^{2r}}{q^{s}}}\right)\cdots\left(\frac{1}{1-\frac{\beta^{(\lambda-2)r}}{q^{s}}}\right).\]
The number \(r\), whose greatest common divisor with \(\lambda-1\) must be \(e\), can always be taken equal to the index of \(q\); for if we put
\[r\equiv\operatorname{ind} q\quad [\text{mod }(\lambda-1)],\]
we have
\[q\equiv\gamma^{r} \Mod{\lambda},\]
and since \(q\) belongs to the exponent \(f\), we have
\[q^{f}\equiv\gamma^{rf}\equiv 1.\]
We conclude that \(r=\operatorname{ind} q\) is a multiple of \(e\); but if \(r=\operatorname{ind} q\) and \(\lambda-1\) had a greater common divisor, \(f\) would not be the least exponent for which \(q^{f}\equiv 1 \Mod{\lambda}\). Substituting the appropriate value \(r=\operatorname{ind} q\) gives
\[\left(\frac{1}{1-\frac{1}{q^{fs}}}\right)^{e}=\left(\frac{1}{1-\frac{1}{q^{s}}}\right)\cdot\left(\frac{1}{1-\frac{\beta^{\operatorname{ind} q}}{q^{s}}}\right)\cdot\left(\frac{1}{1-\frac{\beta^{2\operatorname{ind} q}}{q^{s}}}\right)\cdots\left(\frac{1}{1-\frac{\beta^{(\lambda-2)\operatorname{ind} q}}{q^{s}}}\right).\]
Since the numbers \(f\) and \(e\) no longer occur in this expression, we see that the same result holds not only for the primes \(q\) that belong to the exponent \(f\), but also for all the other primes \(q'\), \(q''\), etc., belonging to the exponents \(f'\), \(f''\), etc. So if we make the same transformations in all the other factors of the product we found, we get this new expression for \(R\),
\[R=\frac{s-1}{1-\frac{1}{\lambda^{s}}}\prod\left(\frac{1}{1-\frac{1}{q^{s}}}\right)\cdot \prod\left(\frac{1}{1-\frac{\beta^{\operatorname{ind} q}}{q^{s}}}\right)\cdot \prod\left(\frac{1}{1-\frac{\beta^{2\operatorname{ind} q}}{q^{s}}}\right)\ldots\prod\left(\frac{1}{1-\frac{\beta^{(\lambda-2)\operatorname{ind} q}}{q^{s}}}\right),\]
where all \(\lambda-1\) product signs range over every prime except \(\lambda\).

The infinite products in this formula are known from Mr. Lejeune Dirichlet's celebrated memoir on the arithmetic progression, read to \NFolio{K39}{458}the Berlin Academy on July 27, 1837. We will not stop here to explain how they are transformed into very simple infinite series or how those series are summed for \(s=1\); both are treated in the first and fourth sections of the memoir just cited. Using an elegant method due to Euler, Mr. Dirichlet found
\[\prod\frac{1}{1-\frac{\beta^{k\operatorname{ind} q}}{q^{s}}}=\sum\frac{\beta^{k\operatorname{ind} n}}{n^{s}},\]
where the summation sign ranges over all positive integers \(n\) not divisible by \(\lambda\). Substituting the series for the products gives
\[R=\frac{s-1}{1-\frac{1}{\lambda^{s}}}\sum\frac{1}{n^{s}}\cdot\sum\frac{\beta^{\operatorname{ind} n}}{n^{s}}\cdot\sum\frac{\beta^{2\operatorname{ind} n}}{n^{s}}\cdots\sum\frac{\beta^{(\lambda-2)\operatorname{ind} n}}{n^{s}}.\]
Now if we let \(s\) approach the limit \(s=1\) indefinitely, a theorem of Mr. Dirichlet gives
\[(s-1)\sum\frac{1}{n^{s}}=1-\frac{1}{\lambda}\text{ for }s=1,\]
and since the other series in the expression for \(R\) still converge for \(s=1\), we have
\[R=\sum\frac{\beta^{\operatorname{ind} n}}{n}\cdot\sum\frac{\beta^{2\operatorname{ind} n}}{n}\cdots\sum\frac{\beta^{(\lambda-2)\operatorname{ind} n}}{n}\text{ for }s=1.\]
The finite expressions for the sums of these series, which Mr. Dirichlet found in § IV of the memoir cited, can be written as follows:

1°. If \(k\) is odd,
\[\sum\frac{\beta^{-k\operatorname{ind} n}}{n}=\frac{\pi\sqrt{-1}}{\lambda(\beta^{k}, \alpha)}\left[1+\gamma_1\beta^{k}+\gamma_2\beta^{2k}+\gamma_3\beta^{3k}+\ldots+\gamma_{\lambda-2}\beta^{(\lambda-2)k}\right],\]
where \(\gamma_1\), \(\gamma_2\), \(\gamma_3\), \(\ldots\), \(\gamma_{\lambda-2}\) denote the least positive residues of the corresponding powers of the primitive root, \(\gamma\), \(\gamma^{2}\), \(\gamma^{3}\), \(\ldots\), \(\gamma^{\lambda-2}\), for the modulus \(\lambda\), and \((\beta^{k}, \alpha)\) denotes the familiar expression from cyclotomy
\[(\beta^{k}, \alpha)=\alpha+\beta^{k}\alpha^{\gamma}+\beta^{2k}\alpha^{\gamma^{2}}+\beta^{3k}\alpha^{\gamma^{3}}+\ldots+\beta^{(\lambda-2)k}\alpha^{\gamma^{(\lambda-2)}}.\]

\NFolio{K39}{459}2°. If \(k\) is even,
\[\sum\frac{\beta^{-k\operatorname{ind} n}}{n}=\frac{2\left[l e(\alpha)+\beta^{k}l e(\alpha^{\gamma})+\beta^{2k}l e(\alpha^{\gamma^{2}})+\ldots+\beta^{(\mu-1)k}l e\left(\alpha^{\gamma^{\mu-1}}\right)\right]}{(1-\beta^{-k})\cdot (\beta^{k}, \alpha)},\]
where, for brevity, we have put
\[\mu=\frac{\lambda-1}{2},\]
and where \(e(\alpha)\) denotes the complex unit
\[e(\alpha)=\sqrt{\frac{(1-\alpha^{\gamma})\cdot (1-\alpha^{-\gamma})}{(1-\alpha)\cdot (1-\alpha^{-1})}}=\pm\frac{\alpha^{\mu(\gamma-1)}(1-\alpha^{\gamma})}{1-\alpha},\]
the same one that gave us a system of independent units in the second section of this memoir.

Let us substitute these sums in the expression we found for \(R\), writing, for brevity,
\[\begin{gathered} 1+\gamma_1\beta+\gamma_2\beta^{2}+\gamma_3\beta^{3}+\ldots+\gamma_{\lambda-2}\beta^{\lambda-2}=\varphi(\beta),\\ \varphi(\beta)\cdot \varphi(\beta^{3})\cdot \varphi(\beta^{5})\ldots\varphi(\beta^{\lambda-2})=P, \end{gathered}\]
and, as above in \Go{en-16-sII}{§ II},
\[l e(\alpha)+\beta^{2}l e(\alpha^{\gamma})+\beta^{4}l e(\alpha^{\gamma^{2}})+\ldots+\beta^{2\mu-2}l e\left(\alpha^{\gamma^{\mu-1}}\right)=L(\beta^{2}).\]
We then have
\[R=\frac{2^{\mu-1}\pi^{\mu}(-1)^{\frac{\mu}{2}}P L(\beta^{2})\cdot L(\beta^{4})\cdot L(\beta^{6})\ldots L(\beta^{2\mu-2})}{\lambda^{\mu}(\beta, \alpha)\cdot (\beta^{2}, \alpha)\ldots(\beta^{\lambda-2}, \alpha)\cdot (1-\beta^{-2})\cdot (1-\beta^{-4})\ldots(1-\beta^{-(2\mu-2)})}.\]
Now we found in \Go{en-16-sII}{§ II} that if \(D\) denotes the determinant of the quantities
\[\begin{array}{l} l e(\alpha),\quad l e\left(\alpha^{\gamma}\right),\ldots,\quad l e\left(\alpha^{\gamma^{\mu-2}}\right),\\ l e\left(\alpha^{\gamma}\right),\quad l e\left(\alpha^{\gamma^{2}}\right),\ldots,\quad l e\left(\alpha^{\gamma^{\mu-1}}\right),\\ \hdotsfor{1}\\ l e\left(\alpha^{\gamma^{\mu-2}}\right),\quad l e\left(\alpha^{\gamma^{\mu-1}}\right),\ldots,\quad l e\left(\alpha^{\gamma^{\mu-4}}\right), \end{array}\]
\NFolio{K39}{460}we have
\[L(\beta^{2})\cdot L(\beta^{4})\cdot L(\beta^{6})\ldots L(\beta^{2\mu-2})=\mu D.\]
In addition, the equations
\[(\beta^{k}, \alpha)\cdot (\beta^{-k}, \alpha)=\pm\lambda\text{ and }(\beta^{\mu}, \alpha)=(-1, \alpha)=\pm\sqrt{(-1)^{\mu}\lambda}\]
give
\[(\beta, \alpha)\cdot (\beta^{2}, \alpha)\ldots(\beta^{\lambda-2}, \alpha)=\pm\lambda^{\mu-\frac{1}{2}}\sqrt{(-1)^{\mu}},\]
and we have
\[(1-\beta^{-2})\cdot (1-\beta^{-4})\ldots(1-\beta^{-(2\mu-2)})=\mu.\]
So we finally get the simplified expression
\[R=\frac{2^{\mu-1}\pi^{\mu}P D}{\lambda^{2\mu-\frac{1}{2}}}\text{ for }s=1.\]

Having found this sum of the series \(R\) for the limiting case \(s=1\), we come to the second part of our investigation. Our aim will be to find a new expression for the same series \(R\), so that comparing the two results gives us the number of classes of ideal numbers we seek.

In the proposed series
\[R=\sum\frac{s-1}{[N F(\alpha)]^{s}},\]
where \(F(\alpha)\) represents all distinct complex numbers, existing and ideal, we separate the terms according to the classes to which the complex numbers \(F(\alpha)\) belong. Letting \(f(\alpha)\) denote all the numbers of the first class, that is, the existing complex numbers, \(f_1(\alpha)\) the ideal numbers of the second class, \(f_2(\alpha)\) those of the third class, and so on, and calling the number of all the distinct classes \(H\), we have
\[R=\sum\frac{s-1}{[N f(\alpha)]^{s}}+\sum\frac{s-1}{[N f_1(\alpha)]^{s}}+\ldots+\sum\frac{s-1}{[N f_{H-1}(\alpha)]^{s}}.\]
We must therefore find the sums of these \(H\) individual series for the limiting case \(s=1\). We will prove below that all these sums, taken over the various classes of ideal numbers, \NFolio{K39}{461}are equal to one another. That is why we will confine ourselves here to finding the first sum, which contains only existing complex numbers.

All existing complex numbers are contained in the form
\[f(\alpha)=x\alpha+x_1\alpha^{\gamma}+x_2\alpha^{\gamma^{2}}+\ldots+x_{\lambda-2}\alpha^{\gamma^{\lambda-2}},\]
in which the coefficients
\[x,\quad x_1,\quad x_2,\ldots,\quad x_{\lambda-2}\]
range over all integers. But these different values of the coefficients do not all give distinct complex numbers, for, as we know, the complex units allow us to represent the same complex number in the proposed form in infinitely many different ways. We must therefore first find what conditions the coefficients
\[x,\quad x_1,\quad x_2,\ldots,\quad x_{\lambda-2}\]
must satisfy if \(f(\alpha)\) is to occur only once in this form. To this end, I observe that if \(f'(\alpha)\) is a particular expression for the complex number in question, we get all the other expressions for the same number by multiplying it by any unit. Since all units are contained in the form
\[\varepsilon(\alpha)=\pm\alpha^{n}\varepsilon_1(\alpha)^{m_1}\varepsilon_2(\alpha)^{m_2}\ldots\varepsilon_{\mu-1}(\alpha)^{m_{\mu-1}},\]
where \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\), \(\ldots\), \(\varepsilon_{\mu-1}(\alpha)\) are \(\mu-1\) fundamental units, the form
\[f(\alpha)=\pm\alpha^{n}\varepsilon_1(\alpha)^{m_1}\cdot \varepsilon_2(\alpha)^{m_2}\ldots\varepsilon_{\mu-1}(\alpha)^{m_{\mu-1}}f'(\alpha),\]
taken for all integer values of the exponents \(n\), \(m_1\), \(m_2\), \(\ldots\), \(m_{\mu-1}\), will contain every possible expression for the same complex number. Replacing \(\alpha\) by \(\alpha^{-1}\) and multiplying, we get
\[f(\alpha)\cdot f(\alpha^{-1})=\varepsilon_1(\alpha)^{2m_1}\cdot \varepsilon_2(\alpha)^{2m_2}\ldots\varepsilon_{\mu-1}(\alpha)^{2m_{\mu-1}}f'(\alpha)\cdot f'(\alpha^{-1}).\]
Taking logarithms and changing \(\alpha\) to \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), \(\ldots\), \(\alpha^{\gamma^{\mu-2}}\), \NFolio{K39}{462}we get the following system of equations,
\[\begin{array}{l} \frac{1}{2}l[rf(\alpha)\cdot f(\alpha^{-1})]=m_1 l\varepsilon_1(\alpha)+m_2 l\varepsilon_2(\alpha)+\ldots\\ \quad+m_{\mu-1}l\varepsilon_{\mu-1}(\alpha)+\frac{1}{2}l[rf'(\alpha)\cdot f'(\alpha^{-1})],\\ \frac{1}{2}l[rf(\alpha^{\gamma})\cdot f(\alpha^{-\gamma})]=m_1 l\varepsilon_1(\alpha^{\gamma})+m_2 l\varepsilon_2(\alpha^{\gamma})+\ldots\\ \quad+m_{\mu-1}l\varepsilon_{\mu-1}(\alpha^{\gamma})+\frac{1}{2}l[rf'(\alpha^{\gamma})\cdot f'(\alpha^{-\gamma})],\\ \hdotsfor{1}\\ \frac{1}{2}l\left[rf\left(\alpha^{\gamma^{\mu-2}}\right)\cdot f\left(\alpha^{-\gamma^{\mu-2}}\right)\right]=m_1 l\varepsilon_1\left(\alpha^{\gamma^{\mu-2}}\right)+m_2 l\varepsilon_2\left(\alpha^{\gamma^{\mu-2}}\right)+\ldots\\ \quad+m_{\mu-1}l\varepsilon_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}\right)+\frac{1}{2}l\left[rf'\left(\alpha^{\gamma^{\mu-2}}\right)\cdot f'\left(\alpha^{-\gamma^{\mu-2}}\right)\right], \end{array}\]
in which the number \(r\) is entirely arbitrary.

Let us now put
\[\begin{array}{l} \frac{1}{2}l[rf'(\alpha)\cdot f'(\alpha^{-1})]=y_1 l\varepsilon_1(\alpha)+y_2 l\varepsilon_2(\alpha)+\ldots+y_{\mu-1}l\varepsilon_{\mu-1}(\alpha),\\ \frac{1}{2}l[rf'(\alpha^{\gamma})\cdot f'(\alpha^{-\gamma})]=y_1 l\varepsilon_1(\alpha^{\gamma})+y_2 l\varepsilon_2(\alpha^{\gamma})+\ldots+y_{\mu-1}l\varepsilon_{\mu-1}(\alpha^{\gamma}),\\ \hdotsfor{1}\\ \frac{1}{2}l\left[rf'\left(\alpha^{\gamma^{\mu-2}}\right)\cdot f'\left(\alpha^{-\gamma^{\mu-2}}\right)\right]=y_1 l\varepsilon_1\left(\alpha^{\gamma^{\mu-2}}\right)+y_2 l\varepsilon_2\left(\alpha^{\gamma^{\mu-2}}\right)+\ldots\\ \quad+y_{\mu-1}l\varepsilon_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}\right). \end{array}\]
The unknowns \(y_1\), \(y_2\), \(\ldots\), \(y_{\mu-1}\) of this system of linear equations will always have finite, determinate values, because the determinant of the system, that is, the determinant \(\Delta\) of \Go{en-16-sII}{§ II} of this memoir, is not zero. This system of equations, taken together with the preceding one, also gives
\[\begin{array}{l} \frac{1}{2}l[rf(\alpha)\cdot f(\alpha^{-1})]=(m_1+y_1)l\varepsilon_1(\alpha)+(m_2+y_2)l\varepsilon_2(\alpha)+\ldots\\ \quad+(m_{\mu-1}+y_{\mu-1})l\varepsilon_{\mu-1}(\alpha),\\ \frac{1}{2}l[rf(\alpha^{\gamma})\cdot f(\alpha^{-\gamma})]=(m_1+y_1)l\varepsilon_1(\alpha^{\gamma})+(m_2+y_2)l\varepsilon_2(\alpha^{\gamma})+\ldots\\ \quad+(m_{\mu-1}+y_{\mu-1})l\varepsilon_{\mu-1}(\alpha^{\gamma}),\\ \hdotsfor{1}\\ \frac{1}{2}l\left[rf\left(\alpha^{\gamma^{\mu-2}}\right)\cdot f\left(\alpha^{-\gamma^{\mu-2}}\right)\right]=(m_1+y_1)l\varepsilon_1\left(\alpha^{\gamma^{\mu-2}}\right)\\ \quad+(m_2+y_2)l\varepsilon_2\left(\alpha^{\gamma^{\mu-2}}\right)+\ldots+(m_{\mu-1}+y_{\mu-1})l\varepsilon_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}\right). \end{array}\]
\NFolio{K39}{463}We see from this that the expressions for
\[\frac{1}{2}l[rf'(\alpha)\cdot f'(\alpha^{-1})]\text{ and }\frac{1}{2}l[rf(\alpha)\cdot f(\alpha^{-1})],\]
and those we get from them by replacing \(\alpha\) by \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), \(\ldots\), \(\alpha^{\gamma^{\mu-2}}\), differ only in that the quantities \(y_1\), \(y_2\), \(\ldots\), \(y_{\mu-1}\) are increased by the positive or negative integers \(m_1\), \(m_2\), \(\ldots\), \(m_{\mu-1}\). We can therefore always choose the integers \(m_1\), \(m_2\), \(\ldots\), \(m_{\mu-1}\) so that the quantities \(m_1+y_1\), \(m_2+y_2\), \(\ldots\), \(m_{\mu-1}+y_{\mu-1}\) all lie between the limits \(0\) and \(1\), and this condition determines the integers \(m_1\), \(m_2\), \(\ldots\), \(m_{\mu-1}\) completely. Putting, then, for brevity,
\[m_1+y_1=z_1,\quad m_2+y_2=z_2,\ldots, m_{\mu-1}+y_{\mu-1}=z_{\mu-1},\]
we conclude that among all the complex numbers contained in the form
\[f(\alpha)=\varepsilon_1(\alpha)^{m_1}\cdot \varepsilon_2(\alpha)^{m_2}\ldots\varepsilon_{\mu-1}(\alpha)^{m_{\mu-1}}f'(\alpha),\]
there is always one, and never more than one, that satisfies the conditions
\[\begin{array}{l} \frac{1}{2}l[rf(\alpha)f(\alpha^{-1})]=z_1 l\varepsilon_1(\alpha)+z_2 l\varepsilon_2(\alpha)+\ldots+z_{\mu-1}l\varepsilon_{\mu-1}(\alpha),\\ \frac{1}{2}l\left[rf\left(\alpha^{\gamma}\right)f\left(\alpha^{-\gamma}\right)\right]=z_1 l\varepsilon_1\left(\alpha^{\gamma}\right)+z_2 l\varepsilon_2\left(\alpha^{\gamma}\right)+\ldots+z_{\mu-1}l\varepsilon_{\mu-1}\left(\alpha^{\gamma}\right),\\ \hdotsfor{1}\\ \frac{1}{2}l\left[rf\left(\alpha^{\gamma^{\mu-2}}\right)f\left(\alpha^{-\gamma^{\mu-2}}\right)\right]=z_1 l\varepsilon_1\left(\alpha^{\gamma^{\mu-2}}\right)+z_2 l\varepsilon_2\left(\alpha^{\gamma^{\mu-2}}\right)+\ldots\\ \quad+z_{\mu-1}l\varepsilon_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}\right), \end{array}\]
where \(z_1\), \(z_2\), \(\ldots\), \(z_{\mu-1}\) denote quantities lying between the limits \(0\) and \(1\). Because of the factor \(\pm\alpha^{n}\), which we must still include to get all the expressions for \(f(\alpha)\) and which gives \(2\lambda\) distinct values, there will always be \(2\lambda\) representations of the number \(f(\alpha)\) that satisfy the stated conditions. It would be easy to impose a further condition on the coefficients so that the number \(f(\alpha)\) would have only one representation; but it is enough to know that the number of representations of \(f(\alpha)\) is exactly \(2\lambda\).

\NFolio{K39}{464}According to the principles Mr. Lejeune Dirichlet established in his investigations of various applications of infinitesimal analysis to the theory of numbers, the value of the sum
\[\sum\frac{s-1}{[N f(\alpha)]^{s}},\text{ for }s=1\]
is equal to the number of terms of this series for which \(N f(\alpha)\) is less than \(T\), divided by \(T\), as we let the quantity \(T\) increase to infinity. To find the number of terms for which \(N f(\alpha)<T\), we count the sets of values of the coefficients \(x\), \(x_1\), \(\ldots\), \(x_{\lambda-2}\) compatible with the \(\mu-1\) conditions already given together with the condition \(N f(\alpha)<T\), and then divide this count by \(2\lambda\). To do this, we replace the quantities \(x\), \(x_1\), \(\ldots\), \(x_{\lambda-2}\) by \(\frac{x}{t}\), \(\frac{x_1}{t}\), \(\ldots\), \(\frac{x_{\lambda-2}}{t}\). Thus \(f(\alpha)\) becomes \(\frac{f(\alpha)}{t}\), and \(N f(\alpha)\) becomes \(\frac{N f(\alpha)}{t^{\lambda-1}}\). The new quantities \(x\), \(x_1\), \(\ldots\), \(x_{\lambda-2}\) will then no longer take all the integer values compatible with the stated conditions, but rather the values of an arithmetic progression infinite in both directions, with common difference \(t\). The \(\mu-1\) conditions on the new quantities \(x\), \(x_1\), \(\ldots\), \(x_{\lambda-2}\) are changed only in that \(\frac{r}{t^{2}}\) takes the place of \(r\). Since \(r\) is entirely arbitrary, we take \(r=t^{2}\), which amounts to setting \(r=1\) in the conditions given above. Moreover, taking \(T=\frac{1}{t^{\lambda-1}}\), we have the condition \(N f(\alpha)<1\) on the new coefficients of the number \(f(\alpha)\) in place of \(N f(\alpha)<T\). Now if we take \(t\) infinitely small, the quantities \(x\), \(x_1\), \(\ldots\), \(x_{\lambda-2}\) become continuous variables. The number of values of \(x\) can be represented in the form \(\frac{1}{t}\int dx\), the number of values of \(x_1\) in the form \(\frac{1}{t}\int dx_1\), etc. Thus the number of all combinations of values of \(x\), \(x_1\), \(\ldots\), \(x_{\lambda-2}\) is given by the multiple integral
\[\frac{1}{t^{\lambda-1}}\int^{(\lambda-1)}dx\cdot dx_1\cdot dx_2\ldots dx_{\lambda-2},\]
\NFolio{K39}{465}which, on dividing by \(T=\frac{1}{t^{\lambda-1}}\), gives
\[\int^{(\lambda-1)}dx\cdot dx_1\cdot dx_2\ldots dx_{\lambda-2}.\]
We conclude that the value of the proposed sum for \(s=1\) is given by the formula
\[\sum\frac{s-1}{[N f(\alpha)]^{s}}=\frac{1}{2\lambda}\int^{(\lambda-1)}dx\cdot dx_1\cdot dx_2\ldots dx_{\lambda-2},\]
where the integrations extend over all values of the variables \(x\), \(x_1\), \(\ldots\), \(x_{\lambda-2}\) between the limits \(-\infty\) and \(+\infty\) that satisfy the condition \(N f(\alpha)<1\) and the equations
\[\begin{array}{l} \frac{1}{2}l[rf(\alpha)\cdot f(\alpha^{-1})]=z_1 l\varepsilon_1(\alpha)+z_2 l\varepsilon_2(\alpha)+\ldots+z_{\mu-1}l\varepsilon_{\mu-1}(\alpha),\\ \frac{1}{2}l\left[rf\left(\alpha^{\gamma}\right)\cdot f\left(\alpha^{-\gamma}\right)\right]=z_1 l\varepsilon_1\left(\alpha^{\gamma}\right)+z_2 l\varepsilon_2\left(\alpha^{\gamma}\right)+\ldots+z_{\mu-1}l\varepsilon_{\mu-1}\left(\alpha^{\gamma}\right),\\ \hdotsfor{1}\\ \frac{1}{2}l\left[rf\left(\alpha^{\gamma^{\mu-2}}\right)\cdot f\left(\alpha^{-\gamma^{\mu-2}}\right)\right]=z_1 l\varepsilon_1\left(\alpha^{\gamma^{\mu-2}}\right)+z_2 l\varepsilon_2\left(\alpha^{\gamma^{\mu-2}}\right)+\ldots\\ \quad+z_{\mu-1}l\varepsilon_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}\right), \end{array}\]
in which the quantities \(z_1\), \(z_2\), \(\ldots\), \(z_{\mu-1}\) lie between the limits \(0\) and \(1\).

To find the value of the integral
\[\int^{(\lambda-1)}dx\cdot dx_1\cdot dx_2\ldots dx_{\lambda-2}=I,\]
we will make a few transformations in succession, following the familiar rules for transforming multiple integrals.

First we introduce the new variables \(y\), \(y_1\), \(y_2\), \(\ldots\), \(y_{\lambda-2}\), related to the variables \(x\), \(x_1\), \(x_2\), \(\ldots\), \(x_{\lambda-2}\) by the equations
\[y=f(\alpha),\quad y_1=f\left(\alpha^{\gamma}\right),\quad y_2=f\left(\alpha^{\gamma^{2}}\right),\ldots,\quad y_{\lambda-2}=f\left(\alpha^{\gamma^{\lambda-2}}\right).\]
\NFolio{K39}{466}The partial derivatives of the new variables with respect to the variables \(x\), \(x_1\), \(\ldots\), \(x_{\lambda-2}\) are given by the formula
\[\frac{dy_k}{dx_h}=\alpha^{\gamma^{k+h}}.\]
It follows that the determinant
\[\sum\left(\pm\frac{dy}{dx}\cdot\frac{dy_1}{dx_1}\cdots\frac{dy_{\lambda-2}}{dx_{\lambda-2}}\right)\]
is the determinant of the quantities
\[\begin{array}{llll} \alpha, & \alpha^{\gamma}, & \alpha^{\gamma^{2}},\ldots, & \alpha^{\gamma^{\lambda-2}},\\ \alpha^{\gamma}, & \alpha^{\gamma^{2}}, & \alpha^{\gamma^{3}},\ldots, & \alpha,\\ \hdotsfor{4}\\ \alpha^{\gamma^{\lambda-2}}, & \alpha, & \alpha^{\gamma},\ldots, & \alpha^{\gamma^{\lambda-3}}, \end{array}\]
which is known to equal the product of the differences of all these quantities taken in pairs,
\[\begin{array}{r} \left(\alpha-\alpha^{\gamma}\right)\cdot \left(\alpha-\alpha^{\gamma^{2}}\right)\ldots\left(\alpha-\alpha^{\gamma^{\lambda-2}}\right),\\ \left(\alpha^{\gamma}-\alpha^{\gamma^{2}}\right)\ldots\left(\alpha^{\gamma}-\alpha^{\gamma^{\lambda-2}}\right),\\ \hdotsfor{1}\\ \left(\alpha^{\gamma^{\lambda-3}}-\alpha^{\gamma^{\lambda-2}}\right). \end{array}\]
This product, which contains \(\frac{(\lambda-1)(\lambda-2)}{2}\) prime factors of \(\lambda\), is equal to the power \(\lambda^{\frac{\lambda-2}{2}}\), so that
\[\sum\left(\pm\frac{dy}{dx}\cdot\frac{dy_1}{dx_1}\cdots\frac{dy_{\lambda-2}}{dx_{\lambda-2}}\right)=\lambda^{\frac{\lambda-2}{2}}.\]
Since we transform the multiple integral by dividing by this determinant, the first transformed expression is
\[I=\frac{1}{\lambda^{\frac{\lambda-2}{2}}}\int^{(\lambda-1)}dy dy_1\ldots dy_{\lambda-2}.\]
\NFolio{K39}{467}Let us transform it again by the substitutions
\[\begin{array}{r} l y=\upsilon+\omega\sqrt{-1}, l y_1=\upsilon_1+\omega_1\sqrt{-1},\ldots, l y_{\mu-1}=\upsilon_{\mu-1}+\omega_{\mu-1}\sqrt{-1},\\ l y_{\mu}=\upsilon-\omega\sqrt{-1},\quad l y_{\mu+1}=\upsilon_1-\omega_1\sqrt{-1},\ldots,\\ l y_{2\mu-1}=\upsilon_{\mu-1}-\omega_{\mu-1}\sqrt{-1}. \end{array}\]
In general, we will have
\[\frac{dy_k}{y_k}=d\upsilon_k+\sqrt{-1}d\omega_k,\quad\frac{dy_{k+\mu}}{y_{k+\mu}}=d\upsilon_k-\sqrt{-1}d\omega_k.\]
In the multiple integral we must then put the expression
\[\left(\frac{dy_k}{d\upsilon_k}\cdot\frac{dy_{k+\mu}}{d\omega_k}-\frac{dy_k}{d\omega_k}\cdot\frac{dy_{k+\mu}}{d\upsilon_k}\right)d\upsilon_k d\omega_k\]
in place of \(dy_k dy_{k+\mu}\). This reduces to
\[-2\sqrt{-1}e^{2\upsilon_k}d\upsilon_k\cdot d\omega_k,\]
and the transformed integral is
\[I=\frac{2^{\mu}}{\lambda^{\frac{\lambda-2}{2}}}\int^{(\lambda-1)}e^{2\upsilon}\cdot e^{2\upsilon_1}\ldots e^{2\upsilon_{\mu-1}}d\upsilon d\upsilon_1\ldots d\upsilon_{\mu-1}d\omega d\omega_1\ldots d\omega_{\mu-1}.\]
Having set
\[f\left(\alpha^{\gamma^{k}}\right)=y_k=e^{\upsilon_k+\omega_k\sqrt{-1}},\quad f\left(\alpha^{-\gamma^{k}}\right)=y_{k+\mu}=e^{\upsilon_k-\omega_k\sqrt{-1}},\]
we have
\[f\left(\alpha^{\gamma^{k}}\right)\cdot f\left(\alpha^{-\gamma^{k}}\right)=e^{2\upsilon_k},\quad\upsilon_k=\frac{1}{2}l\left[f\left(\alpha^{\gamma^{k}}\right)\cdot f\left(\alpha^{-\gamma^{k}}\right)\right].\]
The limits of the new variables will therefore be determined by the equations
\[\begin{array}{l} \upsilon=z_1 l\varepsilon_1(\alpha)+z_2 l\varepsilon_2(\alpha)+\ldots+z_{\mu-1}l\varepsilon_{\mu-1}(\alpha),\\ \upsilon_1=z_1 l\varepsilon_1\left(\alpha^{\gamma}\right)+z_2 l\varepsilon_2\left(\alpha^{\gamma}\right)+\ldots+z_{\mu-1}l\varepsilon_{\mu-1}\left(\alpha^{\gamma}\right),\\ \hdotsfor{1}\\ \upsilon_{\mu-2}=z_1 l\varepsilon_1\left(\alpha^{\gamma^{\mu-2}}\right)+z_2 l\varepsilon_2\left(\alpha^{\gamma^{\mu-2}}\right)+\ldots+z_{\mu-1}l\varepsilon_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}\right), \end{array}\]
\NFolio{K39}{468}where \(z_1\), \(z_2\), \(\ldots\), \(z_{\mu-1}\) lie between the limits \(0\) and \(1\). The condition \(N f(\alpha)<1\) further puts
\[e^{2\upsilon}\cdot e^{2\upsilon_1}\ldots e^{2\upsilon_{\mu-1}}\]
between the limits \(0\) and \(1\).

The \(\mu\) variables \(\omega\), \(\omega_1\), \(\ldots\), \(\omega_{\mu-1}\), which are not restricted by these conditions, are given as functions of the original variables \(x\), \(x_1\), \(\ldots\), \(x_{\lambda-2}\) by the equation
\[\operatorname{tang}(\omega_k)=\frac{f\left(\alpha^{\gamma^{k}}\right)-f\left(\alpha^{-\gamma^{k}}\right)}{\sqrt{-1}\left[f\left(\alpha^{\gamma^{k}}\right)+f\left(\alpha^{-\gamma^{k}}\right)\right]},\]
an expression in which the imaginary quantities drop out on their own. Since the quantities \(x\), \(x_1\), \(\ldots\), \(x_{\lambda-2}\) can vary between the limits \(-\infty\) and \(+\infty\), we see that the same holds for \(\operatorname{tang}(\omega_k)\). Considering also that \(\sin\omega_k\) and \(\cos\omega_k\) can take all values between the limits \(-1\) and \(+1\), we conclude that the limits of the variables \(\omega\), \(\omega_1\), \(\omega_2\), \(\ldots\), \(\omega_{\mu-1}\) are \(-\frac{\pi}{2}\) and \(+\frac{3\pi}{2}\), or the endpoints of any other interval of \(2\pi\). Carrying out the integrations with respect to these variables between the limits \(-\frac{\pi}{2}\) and \(+\frac{3\pi}{2}\), we have
\[I=\frac{2^{2\mu}\pi^{\mu}}{\lambda^{\frac{\lambda-2}{2}}}\int^{(\mu)}e^{2\upsilon}\cdot e^{2\upsilon_1}\ldots e^{2\upsilon_{\mu-1}}d\upsilon\cdot d\upsilon_1\ldots d\upsilon_{\mu-1}.\]
Let us now integrate with respect to the variable \(\upsilon_{\mu-1}\). We have
\[\int e^{2\upsilon_{\mu-1}}d\upsilon_{\mu-1}=\frac{1}{2}e^{2\upsilon_{\mu-1}},\]
with the limits of integration given by the condition \(e^{2\upsilon}\cdot e^{2\upsilon_1}\ldots e^{2\upsilon_{\mu-1}}\begin{smallmatrix}>0\\<1\end{smallmatrix}\) and the limits of \(e^{2\upsilon_{\mu-1}}\) being \(0\) and \(e^{-2\upsilon}\cdot e^{-2\upsilon_1}\ldots e^{-2\upsilon_{\mu-2}}\). Integrating between these limits gives the very simple result
\[\frac{2^{2\mu-1}\pi^{\mu}}{\lambda^{\frac{\lambda-2}{2}}}\int^{(\mu-1)}d\upsilon\cdot d\upsilon_1\ldots d\upsilon_{\mu-2}.\]

All that remains is to make the last transformation of this \NFolio{K39}{469}integral, which consists in substituting the variables \(z_1\), \(z_2\), \(\ldots\), \(z_{\mu-1}\), given by the equations
\[\begin{array}{rl} \upsilon&=z_1 l\varepsilon_1(\alpha)+z_2 l\varepsilon_2(\alpha)+\ldots+z_{\mu-1} l\varepsilon_{\mu-1}(\alpha), \\ \upsilon_1&=z_1 l\varepsilon_1\left(\alpha^{\gamma}\right)+z_2 l\varepsilon_2\left(\alpha^{\gamma}\right)+\ldots+z_{\mu-1} l\varepsilon_{\mu-1}\left(\alpha^{\gamma}\right), \\ \hdotsfor{2} \\ \upsilon_{\mu-2}&=z_1 l\varepsilon_1\left(\alpha^{\gamma^{\mu-2}}\right)+z_2 l\varepsilon_2\left(\alpha^{\gamma^{\mu-2}}\right)+\ldots+z_{\mu-1} l\varepsilon_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}\right), \end{array}\]
for the variables \(\upsilon\), \(\upsilon_1\), \(\ldots\), \(\upsilon_{\mu-2}\). Denoting, as above, the determinant of this system of linear equations by \(\Delta\), we have the transformed integral at once. Since all the integrations with respect to the variables \(z_1\), \(z_2\), \(\ldots\), \(z_{\mu-1}\) are to be taken between the limits \(0\) and \(1\), the new integral is obviously equal to one. So the value we sought for the integral \(I\) is
\[I=\frac{2^{2\mu-1}\pi^{\mu}\Delta}{\lambda^{\frac{\lambda-2}{2}}}.\]
This gives the following expression for the proposed sum,
\[\sum\frac{s-1}{[N f(\alpha)]^{s}}=\frac{2^{2\mu-2}\pi^{\mu}\Delta}{\lambda^{\frac{\lambda}{2}}}, \text{ for } s=1.\]

We will now prove that all the other partial sums in the expression
\[\sum\frac{s-1}{[N F(\alpha)]^{s}}=\sum\frac{s-1}{[N f(\alpha)]^{s}}+\sum\frac{s-1}{[N f_1(\alpha)]^{s}}+\ldots+\sum\frac{s-1}{[N f_{H-1}(\alpha)]^{s}}\]
have the same value as the first, which we have just found. To do this, let \(\varphi(\alpha)\) be an ideal multiplier that turns all the ideal numbers of the class \(f_k(\alpha)\) into existing ones when it is multiplied by them, and put
\[\varphi(\alpha) f_k(\alpha)=F_k(\alpha).\]
We will have
\[\sum\frac{s-1}{[N f_k(\alpha)]^{s}}=N\varphi(\alpha)\sum\frac{s-1}{[N F_k(\alpha)]^{s}}, \text{ for } s=1,\]
\NFolio{K39}{470}where \(F_k(\alpha)\) denotes all existing complex numbers that have the ideal factor \(\varphi(\alpha)\). We find the value of the sum
\[\sum\frac{s-1}{[N F_k(\alpha)]^{s}}, \text{ for } s=1\]
in the same way as for the sum found above, with the sole difference that there are a few additional conditions on the coefficients of the numbers \(F_k(\alpha)\) expressing that \(F_k(\alpha)\) must contain the ideal factor \(\varphi(\alpha)\). Suppose that \(\varphi(\alpha)\) contains a certain ideal prime factor of \(q\) exactly \(m\) times, as well as an ideal prime factor of \(q'\) exactly \(m'\) times, etc., where \(q\), \(q'\), etc., belong to the exponents \(f\), \(f'\), etc., in that order. The condition that \(F_k(\alpha)\) be divisible by \(\varphi(\alpha)\) will be expressed by \(f\) linear congruences on the coefficients of \(F_k(\alpha)\) for the modulus \(q^{m}\), a further \(f'\) linear congruences for the modulus \(q'^{m'}\), etc. Now it is clear that \(f\) linear congruences on the coefficients of the number \(F_k(\alpha)\) for the modulus \(q^{m}\) will reduce the number of admissible sets of values of these coefficients to a \(q^{mf}\)th of what it was. Likewise, the \(f'\) congruences for the modulus \(q'^{m'}\) reduce this number to a \(q'^{m'f'}\)th of what it was, and so on. We conclude that the value of the proposed sum is a \(q^{mf}\cdot q'^{m'f'}\ldots\)th of the value of the sum found above. Since the product \(q^{mf}\cdot q'^{m'f'}\ldots\) is equal to the norm \(N\varphi(\alpha)\), we have
\[\sum\frac{s-1}{[N F_k(\alpha)]^{s}}=\frac{1}{N\varphi(\alpha)}\sum\frac{s-1}{[N f(\alpha)]^{s}}, \text{ for } s=1.\]
Finally, combining this equation with the preceding one gives
\[\sum\frac{s-1}{[N f_k(\alpha)]^{s}}=\sum\frac{s-1}{[N f(\alpha)]^{s}}, \text{ for } s=1,\]
as we were to prove.

Since the number of partial sums that make up the total sum \(R\) is \(H\), we have
\[R=H\sum\frac{s-1}{[N f(\alpha)]^{s}}, \text{ for } s=1.\]
Substituting the value we found for this sum gives the \NFolio{K39}{471}new expression
\[R=\frac{2^{2\mu-2}\pi^{\mu}\Delta H}{\lambda^{\frac{\lambda}{2}}}.\]
Comparing it with the value of the same series \(R\) found in the first part of this investigation,
\[R=\frac{2^{\mu-1}\pi^{\mu}P\cdot D}{\lambda^{2\mu-\frac{1}{2}}},\]
gives the expression we sought for the number of classes of ideal complex numbers,
\[H=\frac{P\cdot D}{(2\lambda)^{\mu-1}\cdot \Delta}.\]
I repeat that in this formula the letter \(P\) denotes the product
\[P=\varphi(\beta)\cdot \varphi(\beta^{3})\cdot \varphi(\beta^{5})\ldots\varphi(\beta^{\lambda-2}),\]
where \(\beta\) is a primitive root of the equation \(\beta^{\lambda-1}=1\), and where
\[\varphi(\beta)=1+\gamma_1\beta+\gamma_2\beta^{2}+\gamma_3\beta^{3}+\ldots+\gamma_{\lambda-2}\beta^{\lambda-2},\]
with \(\gamma_1\), \(\gamma_2\), \(\gamma_3\), \(\ldots\), \(\gamma_{\lambda-2}\) being the least positive residues of the powers \(\gamma\), \(\gamma^{2}\), \(\gamma^{3}\), \(\ldots\), \(\gamma^{\lambda-2}\) of a primitive root \(\gamma\) for the modulus \(\lambda\). The letter \(\mu\) is only an abbreviation for \(\frac{\lambda-1}{2}\). \(D\) denotes the determinant of the quantities
\[\begin{array}{lll} l e(\alpha), & l e\left(\alpha^{\gamma}\right),\ldots, & l e\left(\alpha^{\gamma^{\mu-2}}\right), \\ l e\left(\alpha^{\gamma}\right), & l e\left(\alpha^{\gamma^{2}}\right),\ldots, & l e\left(\alpha^{\gamma^{\mu-1}}\right), \\ \hdotsfor{3} \\ l e\left(\alpha^{\gamma^{\mu-2}}\right), & l e\left(\alpha^{\gamma^{\mu-1}}\right),\ldots, & l e\left(\alpha^{\gamma^{\mu-4}}\right), \end{array}\]
where
\[e(\alpha)=\sqrt{\frac{(1-\alpha^{\gamma})\cdot (1-\alpha^{-\gamma})}{(1-\alpha)(1-\alpha^{-1})}}=\pm\frac{\alpha^{\mu(\gamma-1)}(1-\alpha^{\gamma})}{1-\alpha}.\]
\NFolio{K39}{472}\(\Delta\) denotes the determinant of the quantities
\[\begin{array}{lll} l\varepsilon_1(\alpha), & l\varepsilon_2(\alpha),\ldots, & l\varepsilon_{\mu-1}(\alpha), \\ l\varepsilon_1(\alpha^{\gamma}), & l\varepsilon_2(\alpha^{\gamma}),\ldots, & l\varepsilon_{\mu-1}(\alpha^{\gamma}), \\ \hdotsfor{3} \\ l\varepsilon_1\left(\alpha^{\gamma^{\mu-2}}\right), & l\varepsilon_2\left(\alpha^{\gamma^{\mu-2}}\right),\ldots, & l\varepsilon_{\mu-1}\left(\alpha^{\gamma^{\mu-2}}\right), \end{array}\]
where \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\), \(\ldots\), \(\varepsilon_{\mu-1}(\alpha)\) represent a system of \(\mu-1\) fundamental units.

Let us end this section with a few remarks on the formula we found for the number \(H\) of classes of ideal complex numbers. First we observe that the number \(H\) consists of two quite distinct integer factors, the first equal to \(\frac{P}{(2\lambda)^{\mu-1}}\), the second to \(\frac{D}{\Delta}\). It is easy to prove that the first is an integer by showing that the product \(P\) contains \((\mu-1)\) times the factor \(2\) and just as many times the factor \(\lambda\). For the second factor, this follows immediately from the observation at the end of \Go{en-16-sII}{§ II} of this memoir. For \(\lambda=5\), we found that the unit \(e(\alpha)\) is a fundamental unit, so that \(D=\Delta\). Thus we have
\[\frac{D}{\Delta}=1, \text{ for } \lambda=5.\]
For \(\lambda=7\), we readily find that \(e(\alpha)\) and \(e(\alpha^{\gamma})\) are again two fundamental units, so we likewise have
\[D=\Delta \text{ and } \frac{D}{\Delta}=1, \text{ for } \lambda=7.\]
But if \(\lambda\) is larger, actually calculating this second factor is very laborious, because we must first find a system of fundamental units. The calculation of the first factor \(\frac{P}{(2\lambda)^{\mu-1}}\), which we will denote simply as a function of \(\lambda\) by \(P'(\lambda)\), presents no such difficulty. I have calculated it for every prime value of \(\lambda\) \NFolio{K39}{473}in the first hundred. Here are the results of the calculation:
\[\begin{array}{ll} P'(3)=1, & P'(43)=211, \\ P'(5)=1, & P'(47)=695=5\cdot 139, \\ P'(7)=1, & P'(53)=4889, \\ P'(11)=1, & P'(59)=41241=3\cdot 59\cdot 233, \\ P'(13)=1, & P'(61)=76301=41\cdot 1861, \\ P'(17)=1, & P'(67)=853513=67\cdot 12739, \\ P'(19)=1, & P'(71)=5472271=7\cdot 7\cdot 29\cdot 3851, \\ P'(23)=3, & P'(73)=11957417=89\cdot 134353, \\ P'(29)=8, & P'(79)=60087849=5\cdot 53\cdot 377911, \\ P'(31)=9, & P'(83)=838216959=3\cdot 279405653, \\ P'(37)=37, & P'(89)=13379363737=113\cdot 118401449, \\ P'(41)=121, & P'(97)=411322824001=3457\cdot 118982593. \end{array}\]

We see that these numbers grow with extraordinary speed. The asymptotic law for the values of this first factor of the class number \(H\) is expressed by the formula
\[P'(\lambda)=\frac{P}{(2\lambda)^{\mu-1}}=\frac{\lambda^{\frac{\lambda+3}{4}}}{2^{\frac{\lambda-3}{2}}\cdot \pi^{\frac{\lambda-1}{2}}},\]
whose proof and further development I reserve for another occasion.

\Head{\SecMark{16-sIX}{§ IX. Two Special Investigations on the Class Number of Ideal Complex Numbers and on Complex Units}§ IX.\NL Two Special Investigations on the Class Number of Ideal Complex Numbers and on Complex Units.}
Examining the values of the first factor of the number \(H\) given in the preceding section, we see that for the three primes in the first hundred
\[\lambda=37, \quad \lambda=59 \text{ and } \lambda=67,\]
\NFolio{K39}{474}the number \(H\) is divisible by \(\lambda\). For such values of \(\lambda\), the complex numbers have some singular properties, so that these values of \(\lambda\) appear in several general investigations as exceptional cases that call for special methods. That is why we set ourselves the problem here \emph{of finding all prime numbers \(\lambda\) for which the number \(H\) of classes of ideal complex numbers is divisible by \(\lambda\).}

We begin by discussing the first factor \(\frac{P}{(2\lambda)^{\mu-1}}\) of the number
\[H=\frac{P}{(2\lambda)^{\mu-1}}\cdot\frac{D}{\Delta},\]
where we have put
\[\begin{aligned} P&=\varphi(\beta)\cdot \varphi(\beta^{3})\cdot \varphi(\beta^{5})\ldots\varphi(\beta^{\lambda-2}), \\ \varphi(\beta)&=1+\gamma_1\beta+\gamma_2\beta^{2}+\gamma_3\beta^{3}+\ldots+\gamma_{\lambda-2}\beta^{\lambda-2}. \end{aligned}\]
Multiplying by \(\gamma\beta-1\), we have the formula
\[\begin{aligned} (\gamma\beta-1)\varphi(\beta)=(\gamma\gamma_{\lambda-2}-1)&+(\gamma-\gamma_1)\beta+(\gamma\gamma_1-\gamma_2)\beta^{2}+\ldots \\ &+(\gamma\gamma_{\lambda-3}-\gamma_{\lambda-2})\beta^{\lambda-2}, \end{aligned}\]
in which all the coefficients are divisible by \(\lambda\). For, on substituting
\[\gamma_{k-1}\equiv\gamma^{k-1} \text{ and } \gamma_k\equiv\gamma^{k} \Mod{\lambda},\]
we have
\[\gamma\gamma_{k-1}-\gamma_k\equiv\gamma\gamma^{k-1}-\gamma^{k}\equiv 0 \Mod{\lambda}.\]
So, putting
\[\gamma\gamma_{k-1}-\gamma_k=\lambda b_k\]
and
\[b_0+b_1\beta+b_2\beta^{2}+\ldots+b_{\lambda-2}\beta^{\lambda-2}=\psi(\beta),\]
the preceding equation gives
\[(\gamma\beta-1)\varphi(\beta)=\lambda\psi(\beta).\]
Replacing \(\beta\) by \(\beta^{3}\), \(\beta^{5}\), \(\ldots\), \(\beta^{\lambda-2}\) and multiplying, we find
\[(\gamma\beta-1)\cdot (\gamma\beta^{3}-1)\ldots(\gamma\beta^{\lambda-2}-1)P=\lambda^{\mu}\psi(\beta)\cdot \psi(\beta^{3})\ldots\psi(\beta^{\lambda-2}),\]
\NFolio{K39}{475}and since we have
\[(\gamma\beta-1)\cdot (\gamma\beta^{3}-1)\cdot (\gamma\beta^{5}-1)\ldots(\gamma\beta^{\lambda-2}-1)=\gamma^{\mu}+1,\]
this equation becomes
\[(\gamma^{\mu}+1)P=\lambda^{\mu}\psi(\beta)\cdot \psi(\beta^{3})\ldots\psi(\beta^{\lambda-2}).\]
The number \(\gamma^{\mu}+1\), with \(\gamma\) a primitive root and \(\mu=\frac{\lambda-1}{2}\), is always divisible by \(\lambda\), so we can put \(\gamma^{\mu}+1=\lambda G\), where \(G\) is an integer. We can also always choose the primitive root \(\gamma\) so that \(\gamma^{\mu}+1\) is not divisible by \(\lambda^{2}\), that is, so that \(G\) is not divisible by \(\lambda\). With this choice we have
\[2^{\mu-1}G\cdot\frac{P}{(2\lambda)^{\mu-1}}=\psi(\beta)\cdot \psi(\beta^{3})\ldots\psi(\beta^{\lambda-2}),\]
and since substituting the primitive root \(\gamma\) of the congruence
\[\gamma^{\lambda-1}\equiv 1 \Mod{\lambda}\]
for the root of the equation
\[\beta^{\lambda-1}=1\]
plainly gives
\[\psi(\beta)\cdot \psi(\beta^{3})\ldots\psi(\beta^{\lambda-2})\equiv\psi(\gamma)\cdot \psi(\gamma^{3})\ldots\psi(\gamma^{\lambda-2}) \Mod{\lambda},\]
this equation gives the congruence
\[2^{\mu-1}G\cdot\frac{P}{(2\lambda)^{\mu-1}}\equiv\psi(\gamma)\cdot \psi(\gamma^{3})\ldots\psi(\gamma^{\lambda-2}) \Mod{\lambda}.\]
It follows that the first factor \(\frac{P}{(2\lambda)^{\mu-1}}\) of the class number \(H\) is or is not divisible by \(\lambda\) according as at least one or none of the factors of the product \(\psi(\gamma)\cdot \psi(\gamma^{3})\ldots\psi(\gamma^{\lambda-2})\) is divisible by \(\lambda\). Thus it all comes down to whether the congruence
\[\begin{aligned} \psi(\gamma^{2n-1})=b_0+b_1\gamma^{2n-1}&+b_2\gamma^{2(2n-1)}+\ldots \\ &+b_{\lambda-2}\gamma^{(\lambda-2)(2n-1)}\equiv 0 \Mod{\lambda} \end{aligned}\]
holds for any one of the values \(n=1\), \(2\), \(3\), \(\ldots\), \(\mu\).

\NFolio{K39}{476}By dividing by \(\gamma^{2n-1}\) and then turning the exponents \(1\), \(2\), \(3\), \(\ldots\), \(\lambda-1\) into subscripts by means of the congruence \(\gamma^{k}\equiv\gamma_k \Mod{\lambda}\), we get the equivalent congruence
\[b_0\gamma_{\lambda-2}^{2n-1}+b_1+b_2\gamma_1^{2n-1}+b_3\gamma_2^{2n-1}+\ldots+b_{\lambda-2}\gamma_{\lambda-3}^{2n-1}\equiv 0 \Mod{\lambda}.\]
Now it follows from the very definition of the coefficients \(\lambda b_k=\gamma\gamma_{k-1}-\gamma_k\) that \(b_k=0\) for all values of \(\gamma_{k-1}\) between the limits \(0\) and \(\frac{\lambda}{\gamma}\), \(b_k=1\) for all values of \(\gamma_{k-1}\) between the limits \(\frac{\lambda}{\gamma}\) and \(\frac{2\lambda}{\gamma}\), and in general \(b_k=s\) for all values between the limits \(\frac{s\lambda}{\gamma}\) and \(\frac{(s+1)\lambda}{\gamma}\). Thus, grouping all the terms of the congruence for which the coefficients \(b_k\) have the same value, and letting \(t_s\) denote in general the greatest integer contained in \(\frac{s\lambda}{\gamma}\), we can put it in the form
\[\begin{array}{l} 1[(t_1+1)^{2n-1}+(t_1+2)^{2n-1}+\ldots+t_2^{2n-1}], \\ +2[(t_2+1)^{2n-1}+(t_2+2)^{2n-1}+\ldots+t_3^{2n-1}], \\ \hdotsfor{1} \\ +(\gamma-1)[(t_{\gamma-1}+1)^{2n-1}+(t_{\gamma-1}+2)^{2n-1}+\ldots \\ +(\lambda-1)^{2n-1}]\equiv 0 \Mod{\lambda}. \end{array}\]

We will use here the polynomial in the variable \(x\),
\[\chi(x)=\frac{x^{2n}}{\Pi_{2n}}-\frac{x^{2n-1}}{2\Pi_{2n-1}}+\frac{B_1 x^{2n-2}}{\Pi_{2n-2}\Pi_2}-\frac{B_2 x^{2n-4}}{\Pi_{2n-4}\Pi_4}+\ldots+\frac{(-1)^{n}B_{n-1}x^{2}}{\Pi_2\Pi_{2n-2}},\]
in which \(B_1\), \(B_2\), \(\ldots\), \(B_{n-1}\) denote the Bernoulli numbers, and \(\Pi_r\) the product \(1\cdot 2\cdot 3\ldots r\). When \(x\) is a positive integer, the function \(\chi(x)\) gives the sum of the \((2n-1)\)th powers of the natural numbers, for we have the familiar formula
\[1^{2n-1}+2^{2n-1}+3^{2n-1}+\ldots+(x-1)^{2n-1}=\Pi_{2n-1}\chi(x).\]
\NFolio{K39}{477}With this formula we can write the proposed congruence as follows:
\[\begin{array}{l} \chi(t_2+1)-\chi(t_1+1) \\ +2[\chi(t_3+1)-\chi(t_2+1)]+3[\chi(t_4+1)-\chi(t_3+1)]+\ldots \\ +(\gamma-1)[\chi(\lambda)-\chi(t_{\gamma-1}+1)]\equiv 0 \Mod{\lambda}, \end{array}\]
or, more simply,
\[\chi(t_1+1)+\chi(t_2+1)+\chi(t_3+1)+\ldots+\chi(t_{\gamma-1}+1)\equiv 0 \Mod{\lambda}.\]
Since the number \(t_s\) is the greatest integer contained in the fraction \(\frac{s\lambda}{\gamma}\), it can be written in the form
\[t_s=\frac{s\lambda-r_s}{\gamma},\]
where \(r_s\) is a positive number less than \(\gamma\), and the proposed congruence takes the form
\[\begin{aligned} \chi\left(\frac{\lambda-r_1+\gamma}{\gamma}\right)&+\chi\left(\frac{2\lambda-r_2+\gamma}{\gamma}\right)+\ldots \\ &+\chi\left(\frac{(\gamma-1)\lambda-r_{\gamma-1}+\gamma}{\gamma}\right)\equiv 0 \Mod{\lambda}. \end{aligned}\]
Discarding multiples of the modulus \(\lambda\) gives the simpler congruence
\[\chi\left(\frac{\gamma-r_1}{\gamma}\right)+\chi\left(\frac{\gamma-r_2}{\gamma}\right)+\ldots+\chi\left(\frac{\gamma-r_{\gamma-1}}{\gamma}\right)\equiv 0 \Mod{\lambda},\]
in which we can clear the fractions by multiplying by the denominators, none of which contains the factor \(\lambda\). The numbers \(r_1\), \(r_2\), \(\ldots\), \(r_{\gamma-1}\) are the numbers \(1\), \(2\), \(3\), \(\ldots\), \(\gamma-1\) taken in a suitable order: we know that they are all positive and less than \(\gamma\), and it is easy to prove that they are all distinct. So if we put \(1\), \(2\), \(\ldots\), \(\gamma-1\) in place of \(r_1\), \(r_2\), \(\ldots\), \(r_{\gamma-1}\), we get the congruence
\[\chi\left(\frac{1}{\gamma}\right)+\chi\left(\frac{2}{\gamma}\right)+\chi\left(\frac{3}{\gamma}\right)+\ldots+\chi\left(\frac{\gamma-1}{\gamma}\right)\equiv 0 \Mod{\lambda}.\]

To get the simplest expression for this congruence, we will \NFolio{K39}{478}develop a new formula here that expresses a curious property of the function \(\chi(x)\). To do this, we start from the series expansion in cosines of multiples of \(2x\pi\),
\[\chi(x)=\frac{(-1)^{n}B_n}{\Pi_{2n}}-\frac{(-1)^{n}2}{(2\pi)^{2n}}\left(\frac{\cos 2x\pi}{1^{2n}}+\frac{\cos 4x\pi}{2^{2n}}+\frac{\cos 6x\pi}{3^{2n}}+\ldots\right),\]
in which \(x\) must be taken between the limits \(0\) and \(1\). Taking in succession \(x=0\), \(\frac{1}{\gamma}\), \(\frac{2}{\gamma}\), \(\ldots\), \(\frac{\gamma-1}{\gamma}\), and adding the resulting equations, we observe that the sum
\[1+\cos\frac{2k\pi}{\gamma}+\cos\frac{4k\pi}{\gamma}+\ldots+\cos\frac{2(\gamma-1)k\pi}{\gamma}\]
equals \(\gamma\) if \(k\) is a multiple of \(\gamma\), and zero in all other cases. We thus get
\[\begin{aligned} &\chi\left(\frac{1}{\gamma}\right)+\chi\left(\frac{2}{\gamma}\right)+\chi\left(\frac{3}{\gamma}\right)+\ldots+\chi\left(\frac{\gamma-1}{\gamma}\right) \\ &=\frac{(-1)^{n}\gamma B_n}{\Pi_{2n}}-\frac{(-1)^{n}2\gamma}{(2\pi)^{2n}}\left[\frac{1}{\gamma^{2n}}+\frac{1}{(2\gamma)^{2n}}+\frac{1}{(3\gamma)^{2n}}+\ldots\right], \end{aligned}\]
and since we have
\[1+\frac{1}{2^{2n}}+\frac{1}{3^{2n}}+\ldots=\frac{(2\pi)^{2n}B_n}{2\Pi_{2n}},\]
the preceding equation reduces to
\[\chi\left(\frac{1}{\gamma}\right)+\chi\left(\frac{2}{\gamma}\right)+\ldots+\chi\left(\frac{\gamma-1}{\gamma}\right)=\frac{(-1)^{n}(\gamma^{2n}-1)B_n}{\gamma^{2n-1}\Pi_{2n}}.\]

Because of this property of the function \(\chi(x)\), the congruence on which the divisibility of the first factor of the class number \(H\) by \(\lambda\) depends takes the form
\[\frac{(\gamma^{2n}-1)B_n}{\gamma^{2n-1}\Pi_{2n}}\equiv 0 \Mod{\lambda}.\]

The denominator \(\gamma^{2n-1}\Pi_{2n}\) can be dropped because it does not contain the factor \(\lambda\). Likewise, the factor \(\gamma^{2n}-1\), which is not divisible by \(\lambda\) for the values \(n=1\), \(2\), \(3\), \(\ldots\), \(\mu-1\), can be dropped in all these cases, so that we have simply
\[B_n\equiv 0 \Mod{\lambda}.\]
\NFolio{K39}{479}The case \(n=\mu\), in which \(\gamma^{2\mu}-1\) is divisible by \(\lambda\) and \(B_\mu\) then contains the factor \(\lambda\) in its denominator, calls for a separate discussion. By a known formula, the Bernoulli number \(B_\mu\) is expressed in terms of the preceding Bernoulli numbers as follows:
\[B_\mu=\frac{\Pi_{2\mu}B_{\mu-1}}{2^{2}\Pi_3\Pi_{2\mu-2}}-\frac{\Pi_{2\mu}B_{\mu-2}}{2^{4}\Pi_5\Pi_{2\mu-4}}+\ldots+\frac{(-1)^{\mu}}{2^{2\mu}(2\mu+1)}+\frac{(-1)^{\mu+1}}{2^{2\mu}},\]
where the next-to-last term is the only one that contains the factor \(2\mu+1=\lambda\) in its denominator. We therefore have
\[B_\mu=\frac{(-1)^{\mu}}{2^{2\mu}\cdot \lambda}+\frac{M}{N},\]
where \(N\) is not divisible by \(\lambda\), and on multiplying by
\[\gamma^{2\mu}-1=(\gamma^{\mu}-1)(\gamma^{\mu}+1)=(\gamma^{\mu}-1)\lambda G,\]
we get the equation
\[\chi\left(\frac{1}{\gamma}\right)+\chi\left(\frac{2}{\gamma}\right)+\cdots+\chi\left(\frac{\gamma-1}{\gamma}\right)=\frac{(-1)^{\mu}G(\gamma^{\mu}-1)}{\gamma^{2\mu-1}\Pi_{2\mu}}\left[\frac{(-1)^{\mu}}{2^{2\mu}}+\frac{\lambda M}{N}\right].\]
The congruence condition stated above thus becomes, in the case \(n=\mu\),
\[\frac{G(\gamma^{\mu}-1)}{2^{2\mu}\gamma^{2\mu-1}\Pi_{2\mu}}\equiv 0 \Mod{\lambda}.\]
Since we assumed that \(G\) is not divisible by \(\lambda\), we see that this condition is not satisfied for any value of the prime number \(\lambda\). Thus the divisibility of the first factor of the number \(H\) by \(\lambda\) depends on whether the congruence \(B_n\equiv 0 \Mod{\lambda}\) holds for any one of the values \(n=1\), \(2\), \(3\), \(\ldots\), \(\mu-1\). This gives the theorem:

\emph{The necessary and sufficient condition for the first factor \(\frac{P}{(2\lambda)^{\mu-1}}\) of the class number \(H\) to be divisible by \(\lambda\) is that one of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers be divisible by \(\lambda\).}

\NFolio{K39}{480}Let us turn to the second factor \(\frac{D}{\Delta}\) of the number \(H\). By a theorem proved in \Go{en-16-sII}{§ II} of this memoir, a certain power of every complex unit can be expressed as a product of integer powers of the independent units \(e(\alpha)\), \(e\left(\alpha^{\gamma}\right)\), \(\ldots\), \(e\left(\alpha^{\gamma^{\mu-2}}\right)\). We may therefore put, as we did there,
\[\begin{array}{l} \varepsilon_1(\alpha)^{n_1}=e(\alpha)^{r_1'}\cdot e\left(\alpha^{\gamma}\right)^{r_2'}\ldots e\left(\alpha^{\gamma^{\mu-2}}\right)^{r_{\mu-1}'}, \\ \varepsilon_2(\alpha)^{n_2}=e(\alpha)^{r_1^{2}}\cdot e\left(\alpha^{\gamma}\right)^{r_2^{2}}\ldots e\left(\alpha^{\gamma^{\mu-2}}\right)^{r_{\mu-1}^{2}}, \\ \hdotsfor{1} \\ \varepsilon_{\mu-1}(\alpha)^{n_{\mu-1}}=e(\alpha)^{r_1^{\mu-1}}\cdot e\left(\alpha^{\gamma}\right)^{r_2^{\mu-1}}\ldots e\left(\alpha^{\gamma^{\mu-2}}\right)^{r_{\mu-1}^{\mu-1}}, \end{array}\]
supposing that \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\), \(\ldots\), \(\varepsilon_{\mu-1}(\alpha)\) denote a system of fundamental units and that the exponent \(n_h\) has no factor in common with all the exponents \(r_1^{h}\), \(r_2^{h}\), \(\ldots\), \(r_{\mu-1}^{h}\). From this we get, as in \Go{en-16-sII}{§ II},
\[\frac{D}{\Delta}=\frac{n_1\cdot n_2\ldots n_{\mu-1}}{R}.\]
It follows that \(\frac{D}{\Delta}\) cannot be divisible by \(\lambda\) unless one of the numbers \(n_1\), \(n_2\), \(\ldots\), \(n_{\mu-1}\) is divisible by \(\lambda\), that is, unless we have an equation of the form
\[\varepsilon(\alpha)^{n}=e(\alpha)^{r_1}\cdot e\left(\alpha^{\gamma}\right)^{r_2}\ldots e\left(\alpha^{\gamma^{\mu-2}}\right)^{r_{\mu-1}}\]
in which \(n\) is divisible by \(\lambda\) without all the exponents \(r_1\), \(r_2\), \(\ldots\), \(r_{\mu-1}\) being divisible by \(\lambda\).

Now it is easy to prove that the \(\lambda\)th power of any existing complex number is congruent to a non-complex integer for the modulus \(\lambda\). Indeed, if we raise the polynomial
\[f(\alpha)=a+a_1\alpha+a_2\alpha^{2}+\ldots+a_{\lambda-2}\alpha^{\lambda-2}\]
to the \(\lambda\)th power and discard all terms divisible by \(\lambda\), only the \(\lambda\)th \NFolio{K39}{481}powers of the terms of the polynomial remain, and in general we have
\[\begin{aligned} f(\alpha)^{\lambda}&\equiv a^{\lambda}+a_1^{\lambda}+a_2^{\lambda}+\ldots+a_{\lambda-2}^{\lambda} \\ &\equiv a+a_1+a_2+\ldots+a_{\lambda-2} \Mod{\lambda}. \end{aligned}\]
The power \(\varepsilon(\alpha)^{n}\), since \(n\) is divisible by \(\lambda\), will therefore be congruent to a non-complex integer \(c\). Substituting it in the preceding equation gives a necessary condition for the factor \(\frac{D}{\Delta}\) to be divisible by \(\lambda\), expressed by the congruence
\[e(\alpha)^{r_1}\cdot e(\alpha^{\gamma})^{r_2}\ldots e\left(\alpha^{\gamma^{\mu-2}}\right)^{r_{\mu-1}}\equiv c \Mod{\lambda},\]
which must hold for integer values of the exponents \(r_1\), \(r_2\), \(\ldots\), \(r_{\mu-1}\) that are not all divisible by \(\lambda\).

We find the values of the prime number \(\lambda\) for which this congruence can hold by a general method whose main step is to introduce a continuous variable \(x\) in place of the root \(\alpha\) in an equation containing complex numbers. Given an equation
\[f(\alpha)=\varphi(\alpha) \text{ or } f(\alpha)-\varphi(\alpha)=0\]
that holds for all values of \(\alpha\) satisfying the equation
\[1+\alpha+\alpha^{2}+\ldots+\alpha^{\lambda-1}=0,\]
the polynomial \(f(x)-\varphi(x)\) in the variable \(x\) will be zero at all the values \(x=\alpha\), \(x=\alpha^{2}\), \(\ldots\), \(x=\alpha^{\lambda-1}\). We conclude that it is divisible by
\[(x-\alpha)\cdot (x-\alpha^{2})\ldots(x-\alpha^{\lambda-1})=1+x+x^{2}+\ldots+x^{\lambda-1}.\]
We can therefore put
\[f(x)-\varphi(x)=(1+x+x^{2}+\ldots+x^{\lambda-1})\psi(x),\]
or
\[f(x)=\varphi(x)+(1+x+x^{2}+\ldots+x^{\lambda-1})\psi(x),\]
with \(\psi(x)\) a polynomial in the variable \(x\).

\NFolio{K39}{482}To apply this method to the proposed congruence, we first reduce it to the equation
\[e(\alpha)^{r_1}\cdot e(\alpha^{\gamma})^{r_2}\ldots e\left(\alpha^{\gamma^{\mu-2}}\right)^{r_{\mu-1}}= c+\lambda\varphi(\alpha),\]
in which \(\varphi(\alpha)\) denotes a complex integer. Substituting the variable \(x\) for the root \(\alpha\), we have
\[\begin{aligned} &e(x)^{r_1}\cdot e(x^{\gamma})^{r_2}\ldots e\left(x^{\gamma^{\mu-2}}\right)^{r_{\mu-1}} \\ &= c+\lambda\varphi(x)+(1+x+x^{2}+\ldots+x^{\lambda-1})\psi(x). \end{aligned}\]
If we now take the differentials of the logarithms of both sides of this equation and, after multiplying by \(x\), restore the particular value \(x=\alpha\), we get the equation
\[\begin{aligned} &r_1\frac{\alpha e'(\alpha)}{e(\alpha)}+r_2\gamma\frac{\alpha^{\gamma}e'(\alpha^{\gamma})}{e(\alpha^{\gamma})}+\ldots+r_{\mu-1}\gamma^{\mu-2}\frac{\alpha^{\gamma^{\mu-2}}e'\left(\alpha^{\gamma^{\mu-2}}\right)}{e\left(\alpha^{\gamma^{\mu-2}}\right)} \\ &=\frac{\lambda\alpha\varphi'(\alpha)+[\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1}]\psi(\alpha)}{c+\lambda\varphi(\alpha)}, \end{aligned}\]
where, in Lagrange's notation, \(e'(x)\) and \(\varphi'(x)\) denote the first derivatives of \(e(x)\) and \(\varphi(x)\). From this, discarding multiples of \(\lambda\) and writing, for brevity,
\[\frac{2\alpha e'(\alpha)}{e(\alpha)}=F(\alpha),\]
we get the congruence
\[\begin{aligned} &r_1F(\alpha)+r_2\gamma F(\alpha^{\gamma})+\ldots+r_{\mu-1}\gamma^{\mu-2}F\left(\alpha^{\gamma^{\mu-2}}\right) \\ &\equiv\frac{2}{c}[\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1}]\psi(\alpha) \Mod{\lambda}. \end{aligned}\]
Putting the complex number \(\psi(\alpha)\) in the form
\[\psi(\alpha)=a+(1-\alpha)\psi_1(\alpha),\]
where \(a\) is a non-complex integer, observing that
\[(1-\alpha)[\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1}]=-\lambda,\]
and finally setting
\[M\equiv\frac{2a}{c} \Mod{\lambda},\]
\NFolio{K39}{483}we have
\[\begin{aligned} &r_1F(\alpha)+r_2\gamma F(\alpha^{\gamma})+\ldots+r_{\mu-1}\gamma^{\mu-2}F\left(\alpha^{\gamma^{\mu-2}}\right) \\ &\equiv M[\alpha+2\alpha^{2}+\ldots+(\lambda-1)\alpha^{\lambda-1}]. \end{aligned}\]

Let us now expand the complex integer \(F(\alpha)\). Taking the logarithmic differential of the expression
\[e(x)=\sqrt{\frac{(1-x^{\gamma})(1-x^{-\gamma})}{(1-x)(1-x^{-1})}}\]
gives
\[\frac{2xe'(x)}{e(x)}=\frac{1+x}{1-x}-\frac{\gamma(1+x^{\gamma})}{1-x^{\gamma}},\]
so that on restoring the particular value \(x=\alpha\) we have
\[F(\alpha)=\frac{1+\alpha}{1-\alpha}-\frac{\gamma(1+\alpha^{\gamma})}{1-\alpha^{\gamma}}.\]
We carry the expansion further by using the equation
\[(1-\alpha)[\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1}]=-\lambda,\]
from which we get
\[\frac{1}{1-\alpha}=-\frac{[\alpha+2\alpha^{2}+3\alpha^{3}+\ldots+(\lambda-1)\alpha^{\lambda-1}]}{\lambda},\]
and, on multiplying by \(1+\alpha\),
\[\frac{1+\alpha}{1-\alpha}=-\frac{[\lambda+2\alpha+4\alpha^{2}+6\alpha^{3}+\ldots+2(\lambda-1)\alpha^{\lambda-1}]}{\lambda}.\]
If we replace the coefficients \(1\), \(2\), \(3\), \(\ldots\), \(\lambda-1\) by the numbers \(1\), \(\gamma_1\), \(\gamma_2\), \(\ldots\), \(\gamma_{\lambda-2}\), which are exactly the same apart from their order, and at the same time put \(1\), \(\gamma\), \(\gamma^{2}\), \(\ldots\), \(\gamma^{\lambda-2}\) in place of the corresponding exponents, this equation takes the form
\[\frac{1+\alpha}{1-\alpha}=-\frac{\left(\lambda+2\alpha+2\gamma_1\alpha^{\gamma}+2\gamma_2\alpha^{\gamma^{2}}+\ldots+2\gamma_{\lambda-2}\alpha^{\gamma^{\lambda-2}}\right)}{\lambda}.\]
\NFolio{K39}{484}If we change \(\alpha\) to \(\alpha^{\gamma}\) and multiply by \(\gamma\), we also have
\[\frac{\gamma(1+\alpha^{\gamma})}{1-\alpha^{\gamma}}=-\frac{\left(\gamma\lambda+2\gamma\gamma_{\lambda-2}\alpha+2\gamma\alpha^{\gamma}+2\gamma\gamma_1\alpha^{\gamma^{2}}+\ldots+2\gamma\gamma_{\lambda-3}\alpha^{\gamma^{\lambda-2}}\right)}{\lambda}.\]
Finally, subtracting this equation from the preceding one gives the expansion
\[\begin{aligned} F(\alpha)=\gamma-1+\frac{2(\gamma\gamma_{\lambda-2}-1)}{\lambda}\alpha&+\frac{2(\gamma-\gamma_1)}{\lambda}\alpha^{\gamma}+\ldots \\ &+\frac{2(\gamma\gamma_{\lambda-3}-\gamma_{\lambda-2})}{\lambda}\alpha^{\gamma^{\lambda-2}}, \end{aligned}\]
in which the coefficients are the same as those we denoted by \(b_k\) in the first part of this investigation. Using the same notation, we have
\[F(\alpha)=\gamma-1+2b_0\alpha+2b_1\alpha^{\gamma}+2b_2\alpha^{\gamma^{2}}+\ldots+2b_{\lambda-2}\alpha^{\gamma^{\lambda-2}}.\]

Let us substitute the expansion found for \(F(\alpha)\), along with those for \(F(\alpha^{\gamma})\), \(F(\alpha^{\gamma^{2}})\), etc., which we get from it by changing \(\alpha\) to \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), etc., in the proposed congruence, whose right-hand side can be put in the form
\[M\left(\alpha+\gamma\alpha^{\gamma}+\gamma^{2}\alpha^{\gamma^{2}}+\ldots+\gamma^{\lambda-2}\alpha^{\gamma^{\lambda-2}}\right).\]
Comparing separately the coefficients of the terms multiplied by \(\alpha\), \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), \(\ldots\), \(\alpha^{\gamma^{\lambda-2}}\), we get the following system of congruences:
\[\left.\begin{array}{l} r_1b_0+\gamma r_2b_{\lambda-2}+\gamma^{2}r_3b_{\lambda-3}+\ldots+\gamma^{\mu-2}r_{\mu-1}b_{\lambda-\mu+1}-R\equiv M \\ r_1b_1+\gamma r_2b_0+\gamma^{2}r_3b_{\lambda-2}+\ldots+\gamma^{\mu-2}r_{\mu-1}b_{\lambda-\mu+2}-R\equiv\gamma M \\ r_1b_2+\gamma r_2b_1+\gamma^{2}r_3b_0+\ldots+\gamma^{\mu-2}r_{\mu-1}b_{\lambda-\mu+3}-R\equiv\gamma^{2}M \\ \hdotsfor{1} \\ r_1b_{\lambda-2}+\gamma r_2b_{\lambda-3}+\gamma^{2}r_3b_{\lambda-4}+\ldots+\gamma^{\mu-2}r_{\mu-1}b_{\lambda-\mu}-R\equiv\gamma^{\lambda-2}M \end{array}\right\} \Mod{\lambda},\]
where, for brevity, we have put
\[r_1+\gamma r_2+\gamma^{2}r_3+\ldots+\gamma^{\mu-2}r_{\mu-1}=R.\]

\NFolio{K39}{485}Multiplying these congruences by \(1\), \(\gamma^{2n-1}\), \(\gamma^{2(2n-1)}\), \(\ldots\), \(\gamma^{(\lambda-2)(2n-1)}\), respectively, and adding gives a sum that is easily decomposed into two factors,
\[\left(\begin{aligned} &r_1+\gamma^{2n}r_2+\gamma^{4n}r_3+\ldots \\ &+\gamma^{2(\mu-2)n}r_{\mu-1} \end{aligned}\right)\cdot \left(\begin{aligned} &b_0+b_1\gamma^{2n-1}+b_2\gamma^{2(2n-1)}+\ldots \\ &+b_{\lambda-2}\gamma^{(\lambda-2)(2n-1)} \end{aligned}\right)\equiv 0,\]
for the modulus \(\lambda\) and for the values \(n=1\), \(2\), \(3\), \(\ldots\), \(\mu-1\). It follows from this congruence that whenever the second factor
\[b_0+b_1\gamma^{2n-1}+b_2\gamma^{2(2n-1)}+\ldots+b_{\lambda-2}\gamma^{(\lambda-2)(2n-1)}\]
is not divisible by \(\lambda\) for any of the values \(n=1\), \(2\), \(3\), \(\ldots\), \(\mu-1\), the first factor is necessarily congruent to zero for all these values of \(n\). In that case we have the system of congruences
\[\left.\begin{array}{l} r_1+\gamma^{2}r_2+\gamma^{4}r_3+\ldots+\gamma^{2(\mu-2)}r_{\mu-1}\equiv 0, \\ r_1+\gamma^{4}r_2+\gamma^{8}r_3+\ldots+\gamma^{4(\mu-2)}r_{\mu-1}\equiv 0, \\ \hdotsfor{1} \\ r_1+\gamma^{2(\mu-1)}r_2+\gamma^{4(\mu-1)}r_3+\ldots+\gamma^{2(\mu-2)(\mu-1)}r_{\mu-1}\equiv 0, \end{array}\right\} \Mod{\lambda}.\]
The determinant of this system of linear congruences is not congruent to zero, for it is known to be composed of factors of the form \(\gamma^{2k}-\gamma^{2h}\), where \(k\) and \(h\) are distinct and less than \(\mu-1\). Thus the only values of the unknowns in this system are
\[r_1\equiv 0, \quad r_2\equiv 0, \quad r_3\equiv 0,\ldots, \quad r_{\mu-1}\equiv 0 \Mod{\lambda},\]
and since these exponents must not all be divisible by \(\lambda\), we conclude that if
\[b_0+b_1\gamma^{2n-1}+b_2\gamma^{2(2n-1)}+\ldots+b_{\lambda-2}\gamma^{(\lambda-2)(2n-1)}\]
is not divisible by \(\lambda\) for any of the values \(n=1\), \(2\), \(3\), \(\ldots\), \(\mu-1\), the second factor \(\frac{D}{\Delta}\) of the class number \(H\) will not be divisible by \(\lambda\). The condition
\[b_0+b_1\gamma^{2n-1}+b_2\gamma^{2(2n-1)}+\ldots+b_{\lambda-2}\gamma^{(\lambda-2)(2n-1)}\equiv 0 \Mod{\lambda},\]
\NFolio{K39}{486}necessary for the factor \(\frac{D}{\Delta}\) to be divisible by \(\lambda\), is the same one we found to be necessary and sufficient for the first factor \(\frac{P}{(2\lambda)^{\mu-1}}\) to be divisible by \(\lambda\). We see, then, that the second factor of the class number \(H\) is never divisible by \(\lambda\) unless the first factor is divisible by it too. This brings us to the following result:

\emph{For the number \(H\) of distinct classes of ideal complex numbers to be divisible by \(\lambda\), it is necessary and sufficient that the prime number \(\lambda\) be a factor of the numerator of one of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers.}

We turn to the second problem of this section: to find the values of the prime number \(\lambda\) for which a complex unit can be congruent to a non-complex integer without being a power of degree \(\lambda\).

Let \(E(\alpha)\) be a complex unit satisfying the condition
\[E(\alpha)\equiv c \Mod{\lambda},\]
where \(c\) is a non-complex integer. Expressed by means of the independent units
\[e(\alpha), \quad e\left(\alpha^{\gamma}\right),\ldots, \quad e\left(\alpha^{\gamma^{\mu-2}}\right),\]
this unit takes the form
\[E(\alpha)=\pm\alpha^{k}e(\alpha)^{\frac{r_1}{n}}\cdot e\left(\alpha^{\gamma}\right)^{\frac{r_2}{n}}\ldots e\left(\alpha^{\gamma^{\mu-2}}\right)^{\frac{r_{\mu-1}}{n}},\]
where the rational exponents \(\frac{r_1}{n}\), \(\frac{r_2}{n}\), \(\ldots\), \(\frac{r_{\mu-1}}{n}\) have been brought to the smallest possible common denominator, so that the numerators and the denominator \(n\) have no factor common to them all. Changing \(\alpha\) to \(\alpha^{-1}\) in the stated congruence, we also have
\[E(\alpha^{-1})\equiv c \Mod{\lambda},\]
from which we get
\[E(\alpha)\equiv E(\alpha^{-1}) \Mod{\lambda},\]
and consequently \NFolio{K39}{487}\[\alpha^{k}=\alpha^{-k}, \quad \alpha^{k}=1, \quad k\equiv 0 \Mod{\lambda}.\]
Substituting this value \(\alpha^{k}=1\), raising to the power \(n\), and using \(E(\alpha)\equiv c\), we have
\[\pm c^{n}\equiv e(\alpha)^{r_1}\cdot e\left(\alpha^{\gamma}\right)^{r_2}\ldots e\left(\alpha^{\gamma^{\mu-2}}\right)^{r_{\mu-1}} \Mod{\lambda}.\]
This is the same congruence that we discussed in the preceding investigation. We found there that, except in the cases in which \(\lambda\) occurs as a factor of the numerator of one of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers, this congruence necessarily requires all the exponents to be divisible by \(\lambda\). In that case \(E(\alpha)^{n}\) will equal a power of degree \(\lambda\); we can therefore put
\[E(\alpha)^{n}=F(\alpha)^{\lambda},\]
and since the numbers \(r_1\), \(r_2\), \(\ldots\), \(r_{\mu-1}\) have no factor common to them all and to \(n\), the exponent \(n\) will not be divisible by \(\lambda\). For this reason we can always find two integers \(s\) and \(t\) such that
\[ns-\lambda t=1 \text{ or } ns=\lambda t+1.\]
Raising the preceding equation to the power \(s\), we have
\[E(\alpha)^{ns}=E(\alpha)^{\lambda t+1}=F(\alpha)^{\lambda s},\]
and dividing by \(E(\alpha)^{\lambda t}\) gives
\[E(\alpha)=\left[\frac{F(\alpha)^{s}}{E(\alpha)^{t}}\right]^{\lambda}.\]
Thus \(E(\alpha)\) is a \(\lambda\)th power, and we have the theorem:

\emph{If the prime number \(\lambda\) is not a factor of the numerator of any of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers, every complex unit congruent to a non-complex number for the modulus \(\lambda\) is a \(\lambda\)th power of another complex unit.}

\NFolio{K39}{488}\Head{\SecMark{16-sX}{§ X. Application to the Proof of Fermat’s Last Theorem}§ X.\NL Application to the Proof of Fermat's Last Theorem.}
In all that precedes, the theory of complex numbers has been carried far enough that the famous theorem of Fermat is easily proved for all powers whose exponents satisfy the condition in the theorems of the preceding section: that the number \(\lambda\) not occur as a factor in any of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers. Since the proof is as easy for complex numbers as for non-complex integers, we will assume that in the equation
\[u^{\lambda}+v^{\lambda}+w^{\lambda}=0,\]
\(u\), \(v\), \(w\) are existing complex numbers of the form
\[a+a_1\alpha+a_2\alpha^{2}+\ldots+a_{\lambda-2}\alpha^{\lambda-2},\]
with no common factor in any pair. We will also assume that \(\lambda\) is a prime number that does not occur as a factor of the numerator of any of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers.

With these assumptions, we know from a theorem of the preceding section that the number \(H\) of classes of ideal complex numbers is not divisible by \(\lambda\). In addition, we found in \Go{en-16-sVI}{§ VI} that if \(f(\alpha)\) is ideal, \(f(\alpha)^{\lambda}\) cannot be existing unless \(\lambda\) and \(H\) have a common factor other than one, which they do not. Thus if \(\lambda\) is a number of the kind we have assumed, \emph{the \(\lambda\)th power of an ideal complex number will not be equal to an existing complex number, and if \(f(\alpha)^{\lambda}\) is an existing complex number, it necessarily follows that \(f(\alpha)\) is an existing number.}

Let us also recall explicitly the theorem proved at the end of the preceding section: for the values of \(\lambda\) we are considering here, \emph{every complex unit congruent to a non-complex number for the modulus \(\lambda\) is equal to a \(\lambda\)th power of another unit.}

\NFolio{K39}{489}The proof that the proposed equation is impossible will consist of two distinct parts. The first will treat the case in which none of the three numbers \(u\), \(v\), \(w\) is divisible by \(1-\alpha\), and the other the case in which one of these numbers has the factor \(1-\alpha\).

Let us first take the equation
\[u^{\lambda}+v^{\lambda}+w^{\lambda}=0,\]
in which none of the three complex numbers \(u\), \(v\), \(w\) is divisible by \(1-\alpha\). First observe that the numbers \(u\), \(v\), \(w\) can be multiplied by simple units of the form \(\alpha^{k}\) without changing the form of the proposed equation. Thus, if we put \(\alpha^{k}u\) in place of \(u\), we can always choose the number \(k\) so that \(\alpha^{k}u\) takes the form
\[a+(1-\alpha)^{2}P,\]
in which \(a\) is a non-complex integer and \(P\) a complex integer. Indeed, the complex number \(u\), arranged in powers of \(1-\alpha\), takes the form
\[u=A+A_1(1-\alpha)+A_2(1-\alpha)^{2}+\ldots+A_{\lambda-2}(1-\alpha)^{\lambda-2}.\]
Likewise, on taking
\[\alpha=1-(1-\alpha),\]
we have
\[\alpha^{k}=1-k(1-\alpha)+\frac{k(k-1)}{1\cdot 2}(1-\alpha)^{2}-\ldots,\]
so that on multiplying and collecting into a single term all the terms multiplied by \((1-\alpha)^{2}\), we get
\[\alpha^{k}u=A+(A_1-Ak)(1-\alpha)+(1-\alpha)^{2}P.\]
Finally, choosing the number \(k\) so that
\[Ak\equiv A_1 \Mod{\lambda},\]
which is always possible since \(A\) is not divisible by \(\lambda\), we see that \(\alpha^{k}u\) takes the proposed form. Doing the same with the \NFolio{K39}{490}numbers \(v\) and \(w\), we can put
\[\begin{aligned} u&=a+(1-\alpha)^{2}P, \\ v&=b+(1-\alpha)^{2}Q, \\ w&=c+(1-\alpha)^{2}R, \end{aligned}\]
where the numbers \(a\), \(b\), \(c\) are not divisible by \(\lambda\), since we assumed that \(u\), \(v\), \(w\) are not divisible by \(1-\alpha\).

Now, decomposing the form \(u^{\lambda}+v^{\lambda}\), we get the equation
\[(u+v)\cdot (u+\alpha v)\cdot (u+\alpha^{2}v)\ldots(u+\alpha^{\lambda-1}v)=-w^{\lambda},\]
and I say that any two of these factors are relatively prime. Indeed, if \(u+\alpha^{r}v\) and \(u+\alpha^{s}v\) had a common factor, it is clear that \((\alpha^{r}-\alpha^{s})u\) and \((\alpha^{r}-\alpha^{s})v\) would have the same common factor. And since \(u\) and \(v\) are relatively prime, and \(\alpha^{r}-\alpha^{s}\), or what amounts to the same thing, \(1-\alpha\), cannot divide one of these factors without also dividing the number \(w\), we see that these factors are relatively prime.

Let us now use the theorem proved at the end of \Go{en-16-sV}{§ V}: when a power of a complex number is decomposed into relatively prime factors, the individual factors must be powers of the same degree multiplied by complex units. We conclude that in general, for every value \(r=0\), \(1\), \(2\), \(\ldots\), \(\lambda-1\), we must have
\[u+\alpha^{r}v=\alpha^{\varrho}E_r(\alpha)t_r^{\lambda},\]
with \(t_r\) a complex number that is a factor of \(w\), and \(\alpha^{\varrho}E_r(\alpha)\) some complex unit in which \(E_r(\alpha)\) is equal to \(E_r(\alpha^{-1})\). Recall that every complex unit consists of two factors of the kind we have just specified. In this equation, \(t_r^{\lambda}\) is given as an existing complex number, from which we conclude that \(t_r\) is also an existing number. The \(\lambda\)th power \(t_r^{\lambda}\) is therefore congruent to a non-complex integer for the modulus \(\lambda\), and we have the congruence
\[u+\alpha^{r}v\equiv\alpha^{\varrho}E_r(\alpha)\cdot m \Mod{\lambda}.\]
\NFolio{K39}{491}Denoting by \(u'\), \(v'\), \(w'\) the reciprocal complex numbers of \(u\), \(v\), \(w\), which we get by changing \(\alpha\) to \(\alpha^{-1}\), we likewise have
\[u'+\alpha^{-r}v'\equiv\alpha^{-\varrho}E_r(\alpha)\cdot m \Mod{\lambda},\]
and eliminating \(E_r(\alpha)\cdot m\) gives
\[\alpha^{-\varrho}(u+\alpha^{r}v)\equiv\alpha^{\varrho}(u'+\alpha^{-r}v') \Mod{\lambda}.\]
Taking this congruence for the modulus \((1-\alpha)^{2}\), which divides the modulus \(\lambda\), gives
\[\alpha^{-\varrho}(a+\alpha^{r}b)\equiv\alpha^{\varrho}(a+\alpha^{-r}b) [\mo{(1-\alpha)^{2}}],\]
for the expressions for \(u\), \(v\), \(w\) given above yield
\[u\equiv a, \quad v\equiv b, \quad u'\equiv a, \quad v'\equiv b [\mo{(1-\alpha)^{2}}].\]
And since in general
\[\alpha^{h}\equiv 1-h(1-\alpha) [\mo{(1-\alpha)^{2}}],\]
this congruence gives
\[(a+b)\varrho\equiv br [\mo{(1-\alpha)}].\]
Now we know that a non-complex integer divisible by \(1-\alpha\) is always divisible by \(\lambda\). It follows that two non-complex integers congruent for the modulus \(1-\alpha\) are also congruent for the modulus \(\lambda\). We therefore have
\[(a+b)\varrho\equiv br \Mod{\lambda},\]
which shows that \(a+b\) is not divisible by \(\lambda\). Determining the number \(k\) by the congruence
\[(a+b)k\equiv b \Mod{\lambda},\]
we have
\[\varrho\equiv kr \Mod{\lambda},\]
and substituting this value of \(\varrho\) in the more general congruence given above yields
\[\alpha^{-kr}(u+\alpha^{r}v)\equiv\alpha^{kr}(u'+\alpha^{-r}v') \Mod{\lambda},\]
which holds for all values \(r=0\), \(1\), \(2\), \(\ldots\), \(\lambda-1\). If we \NFolio{K39}{492}put \(r=0\) in it, we find
\[u+v\equiv u'+v' \Mod{\lambda}.\]
Since the letters \(u\), \(v\), \(w\) can be interchanged, along with the letters \(u'\), \(v'\), \(w'\), we also have
\[\left.\begin{aligned} u+w&\equiv u'+w' \\ v+w&\equiv v'+w' \end{aligned}\right\} \Mod{\lambda}.\]
Finally, from these three congruences we deduce the simpler congruences
\[\left.\begin{aligned} u&\equiv u' \\ v&\equiv v' \\ w&\equiv w' \end{aligned}\right\} \Mod{\lambda}.\]
Substituting these congruent values \(u\), \(v\), \(w\) in place of \(u'\), \(v'\), \(w'\), we have
\[\alpha^{-kr}(u+\alpha^{r}v)\equiv\alpha^{kr}(u+\alpha^{-r}v) \Mod{\lambda},\]
or, what is the same thing,
\[(\alpha^{-kr}-\alpha^{kr})u+[\alpha^{-(k-1)r}-\alpha^{(k-1)r}]v\equiv 0 \Mod{\lambda}.\]
Now if we take the two particular values \(r=1\) and \(r=2\), we have
\[\left.\begin{aligned} (\alpha^{-k}-\alpha^{k})u+[\alpha^{-(k-1)}-\alpha^{k-1}]v&\equiv 0 \\ (\alpha^{-2k}-\alpha^{2k})u+[\alpha^{-2(k-1)}-\alpha^{2(k-1)}]v&\equiv 0 \end{aligned}\right\} \Mod{\lambda}.\]
Multiplying the first by \(\alpha^{-k}+\alpha^{k}\), subtracting the second, and dividing by \(v\), which is prime to the modulus, we get the congruence
\[(\alpha^{-k}+\alpha^{k})[\alpha^{-(k-1)}-\alpha^{k-1}]-[\alpha^{-2(k-1)}-\alpha^{2(k-1)}]\equiv 0 \Mod{\lambda},\]
which can be put in the form
\[(\alpha^{k-1}-\alpha^{-k+1})(\alpha^{-k}-\alpha^{k-1})(\alpha-1)\equiv 0 \Mod{\lambda}.\]
Now if none of these three factors is zero, their product contains the factor \(1-\alpha\) three times. But to be divisible by \(\lambda\), it would have to contain this factor \((\lambda-1)\) times. Thus apart from the \NFolio{K39}{493}single case \(\lambda=3\), which we exclude from our discussion, this congruence cannot hold unless one or the other of the two factors \(\alpha^{k-1}-\alpha^{-k+1}\) and \(\alpha^{-k}-\alpha^{k-1}\) is zero, which amounts to
\[k\equiv 1 \text{ or } 2k\equiv 1 \Mod{\lambda}.\]
The first of these two cases cannot occur, for the congruence \((a+b)k\equiv b\) would then imply
\[a\equiv 0 \Mod{\lambda},\]
contrary to our assumption. The second case \(2k\equiv 1\) gives, by the same congruence,
\[a\equiv b \Mod{\lambda}\]
as a necessary consequence of the equation
\[u^{\lambda}+v^{\lambda}+w^{\lambda}=0,\]
on the assumption that none of the three numbers \(u\), \(v\), \(w\) is divisible by \(1-\alpha\). Interchanging the numbers \(u\), \(v\), \(w\), which interchanges the numbers \(a\), \(b\), \(c\) at the same time, gives
\[a\equiv c \text{ and } b\equiv c \Mod{\lambda}.\]
Now expanding the \(\lambda\)th power of the binomial
\[u=a+(1-\alpha)^{2}P\]
and discarding all terms divisible by \(\lambda\), we get
\[u^{\lambda}\equiv a^{\lambda}\equiv a \Mod{\lambda}.\]
In the same way, we also have
\[\left.\begin{aligned} v^{\lambda}&\equiv b^{\lambda}\equiv b \\ w^{\lambda}&\equiv c^{\lambda}\equiv c \end{aligned}\right\} \Mod{\lambda},\]
and adding gives
\[u^{\lambda}+v^{\lambda}+w^{\lambda}\equiv a+b+c \Mod{\lambda}.\]
We must therefore have
\[a+b+c\equiv 0 \Mod{\lambda},\]
and since these three numbers \(a\), \(b\), \(c\) are congruent to one another, we finally get \NFolio{K39}{494}the congruences
\[3a\equiv 0, \quad 3b\equiv 0, \quad 3c\equiv 0 \Mod{\lambda},\]
which can hold only in the single case \(\lambda=3\).

Thus the proposed equation
\[u^{\lambda}+v^{\lambda}+w^{\lambda}=0\]
cannot be satisfied by complex numbers \(u\), \(v\), \(w\) none of which has the factor \(1-\alpha\).

Let us now turn to the second part of our proof, in which we assume that one of the three numbers \(u\), \(v\), \(w\) is divisible by \(1-\alpha\). Let \(w\) be the number divisible by \(1-\alpha\); it may contain this factor more than once. We put \((1-\alpha)^{m}w\) in place of \(w\), so that the proposed equation is
\[u^{\lambda}+v^{\lambda}+(1-\alpha)^{m\lambda}w^{\lambda}=0.\]
But we prefer to discuss the more general equation
\[u^{\lambda}+v^{\lambda}=E(\alpha)(1-\alpha)^{m\lambda}w^{\lambda},\]
in which the complex numbers \(u\), \(v\), \(w\) are relatively prime and are not divisible by \(1-\alpha\), and \(E(\alpha)\) denotes an arbitrary complex unit.

Decomposing the expression \(u^{\lambda}+v^{\lambda}\), we have
\[(u+v)\cdot (u+\alpha v)\cdot (u+\alpha^{2}v)\ldots(u+\alpha^{\lambda-1}v)=E(\alpha)(1-\alpha)^{m\lambda}w^{\lambda}.\]
Here the factors of this product all have the common factor \(1-\alpha\); for, putting, as above,
\[\begin{aligned} u&=a+(1-\alpha)^{2}P, \\ v&=b+(1-\alpha)^{2}Q, \end{aligned}\]
we have
\[u+\alpha^{r}v\equiv a+b-rb(1-\alpha) [\mo{(1-\alpha)^{2}}],\]
and since the factor \(u+\alpha^{r}v\) must be divisible by \(1-\alpha\) for at least one value of \(r\), we see that \(a+b\) must be divisible \NFolio{K39}{495}by \(1-\alpha\), and consequently by \(\lambda\). This congruence thus becomes
\[u+\alpha^{r}v\equiv-rb(1-\alpha) [\mo{(1-\alpha)^{2}}],\]
which shows that all these factors have the common factor \(1-\alpha\), and that they contain it only once except in the case \(r=0\), where we have
\[u+v\equiv 0 [\mo{(1-\alpha)^{2}}].\]
It follows immediately from the preceding equation that \(u+v\) contains the factor \((1-\alpha)\) exactly \((m\lambda-\lambda+1)\) times. We can therefore put
\[u+v=(1-\alpha)^{m\lambda-\lambda+1}\cdot \varphi\]
and
\[u+\alpha^{r}v=(1-\alpha^{r})\varphi_r,\]
and substituting these expressions in the equation in which \(u^{\lambda}+v^{\lambda}\) is decomposed into \(\lambda\) factors gives
\[\varphi\cdot \varphi_1\cdot \varphi_2\ldots\varphi_{\lambda-1}=E(\alpha)w^{\lambda}.\]

The complex numbers \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\), \(\varphi_{\lambda-1}\) are relatively prime. For any common factor of \(\varphi_r\) and \(\varphi_s\), or of \(u+\alpha^{r}v\) and \(u+\alpha^{s}v\), would also divide the numbers \((\alpha^{r}-\alpha^{s})u\) and \((\alpha^{r}-\alpha^{s})v\), whose greatest common divisor is \(1-\alpha\). From this we conclude, for the same reason as in the first part of our proof, that the relatively prime factors \(\varphi\), \(\varphi_1\), \(\varphi_2\), \(\ldots\), \(\varphi_{\lambda-1}\), whose product is a \(\lambda\)th power multiplied by a unit, must individually be powers of degree \(\lambda\) multiplied by units. So we can put
\[\begin{aligned} \varphi&=e_0(\alpha)w_1^{\lambda}, \\ \varphi_r&=e_r(\alpha)t_r^{\lambda}, \end{aligned}\]
which gives
\[\begin{aligned} u+v&=e_0(\alpha)(1-\alpha)^{m\lambda-\lambda+1}\cdot w_1^{\lambda}, \\ u+\alpha^{r}v&=e_r(\alpha)(1-\alpha^{r})t_r^{\lambda}, \end{aligned}\]
\NFolio{K39}{496}for every value \(r=1\), \(2\), \(3\), \(\ldots\), \((\lambda-1)\). Changing the value of \(r\) to \(s\), we also have
\[u+\alpha^{s}v=e_s(\alpha)(1-\alpha^{s})t_s^{\lambda},\]
and eliminating \(u\) and \(v\) from these three equations, we find
\[t_r^{\lambda}-\frac{e_s(\alpha)}{e_r(\alpha)}t_s^{\lambda}=\frac{e_0(\alpha)(\alpha^{r}-\alpha^{s})(1-\alpha)}{e_r(\alpha)(1-\alpha^{r})(1-\alpha^{s})}(1-\alpha)^{(m-1)\lambda}\cdot w_1^{\lambda}.\]
Writing, for brevity,
\[\begin{aligned} \frac{e_s(\alpha)}{e_r(\alpha)}&=-\varepsilon(\alpha), \\ \frac{e_0(\alpha)(\alpha^{r}-\alpha^{s})(1-\alpha)}{e_r(\alpha)(1-\alpha^{r})(1-\alpha^{s})}&=E_1(\alpha), \end{aligned}\]
where \(\varepsilon(\alpha)\) and \(E_1(\alpha)\) are also complex units, we have
\[t_r^{\lambda}+\varepsilon(\alpha)t_s^{\lambda}=E_1(\alpha)(1-\alpha)^{(m-1)\lambda}w_1^{\lambda}.\]
The complex numbers \(t_r\), \(t_s\) and \(w_1\), whose \(\lambda\)th powers are given as existing complex numbers, must themselves be existing numbers. The \(\lambda\)th powers of these existing numbers are therefore congruent to non-complex integers for the modulus \(\lambda\), and we have
\[t_r^{\lambda}\equiv k, \quad t_s^{\lambda}\equiv k' \Mod{\lambda}.\]
Since the power \((1-\alpha)^{(m-1)\lambda}\) is divisible by \(\lambda\) if the integer \(m\) is greater than one, the equation gives the congruence
\[k+\varepsilon(\alpha)k'\equiv 0 \Mod{\lambda}.\]
Determining the number \(c\) by the congruence
\[k+ck'\equiv 0 \Mod{\lambda},\]
we have
\[\varepsilon(\alpha)\equiv c \Mod{\lambda},\]
and the unit \(\varepsilon(\alpha)\), being congruent to a non-complex integer for the modulus \(\lambda\), must be equal to a \(\lambda\)th power of another unit. Thus, \NFolio{K39}{497}on setting
\[\varepsilon(\alpha)=\varepsilon_1(\alpha)^{\lambda}, \quad \varepsilon_1(\alpha)t_s=v_1 \text{ and } t_r=u_1,\]
the preceding equation becomes
\[u_1^{\lambda}+v_1^{\lambda}=E_1(\alpha)(1-\alpha)^{(m-1)\lambda}w_1^{\lambda}.\]

Here is an equation that differs from the proposed equation, from which it was derived, only in that the number \(m\) has been reduced by one. Applying the same method to the new equation, we get an equation of exactly the same kind in which the number \(m\) has been reduced by two. Continuing this reduction, we must arrive at a similar equation in which \(m\) is reduced to the value \(m=1\). The same method of reduction, in which \(m\) was assumed greater than one, no longer applies to the equation
\[u^{\lambda}+v^{\lambda}=E(\alpha)(1-\alpha)^{\lambda}w^{\lambda},\]
but it is easy to prove that this equation can never hold. For this it is enough to prove that \emph{if the form \(u^{\lambda}+v^{\lambda}\) is divisible by \(1-\alpha\), it must contain this factor at least \((\lambda+1)\) times.}

Indeed, taking, as above,
\[u=a+(1-\alpha)^{2}P, \quad v=b+(1-\alpha)^{2}Q,\]
we have
\[u+\alpha^{r}v\equiv a+b-rb(1-\alpha) [\mo{(1-\alpha)^{2}}],\]
and since for some value of \(r\) the factor \(u+\alpha^{r}v\) of the form \(u^{\lambda}+v^{\lambda}\) must be divisible by \(1-\alpha\), necessarily \(a+b\) is divisible by \(1-\alpha\) and consequently by \(\lambda\). This gives
\[u+\alpha^{r}v\equiv-rb(1-\alpha) [\mo{(1-\alpha)^{2}}],\]
and for the case \(r=0\),
\[u+v\equiv 0 [\mo{(1-\alpha)^{2}}].\]
We see, then, that all the factors of the product
\[u^{\lambda}+v^{\lambda}=(u+v)\cdot (u+\alpha v)\cdot (u+\alpha^{2}v)\ldots(u+\alpha^{\lambda-1}v)\]
\NFolio{K39}{498}are divisible by \(1-\alpha\), and that the first factor \(u+v\) is divisible by \((1-\alpha)^{2}\). Thus the number of factors \(1-\alpha\) contained in the form \(u^{\lambda}+v^{\lambda}\) is at least \(\lambda+1\).

It follows that the equation
\[u^{\lambda}+v^{\lambda}=E(\alpha)\cdot (1-\alpha)^{\lambda}w^{\lambda},\]
in which the form \(u^{\lambda}+v^{\lambda}\) is divisible by \((1-\alpha)^{\lambda}\) but not by \((1-\alpha)^{\lambda+1}\), can never hold. We conclude that the equation
\[u^{\lambda}+v^{\lambda}=E(\alpha)\cdot (1-\alpha)^{m\lambda}\cdot w^{\lambda}\]
from which it is derived is also impossible.

Fermat's theorem, to the extent that it has been rigorously proved above, can therefore be stated as follows:

\emph{If \(\lambda\) is a prime number that does not occur as a factor of the numerator of any of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers, the equation}
\[u^{\lambda}+v^{\lambda}+w^{\lambda}=0\]
\emph{cannot hold either for non-complex integer values of the numbers \(u\), \(v\), \(w\), or for complex values of these numbers formed from the roots of the equation \(\alpha^{\lambda}=1\).}

From the values we calculated for the first factor of the class number \(H\), given at the end of \Go{en-16-sVIII}{§ VIII} of this memoir, we see that in the first hundred the only primes excepted from our proof are \(\lambda=37\), \(\lambda=59\) and \(\lambda=67\), because they occur as factors of the sixteenth, twenty-second, and twenty-ninth Bernoulli numbers, in that order. For the powers that are exceptional cases of our proof, it remains to prove that Fermat's theorem actually holds, or to find the solutions of the equation
\[u^{\lambda}+v^{\lambda}+w^{\lambda}=0.\]

\selectlanguage{english}\frenchspacing
\UnitStart{17}{PAPER 17}{17. Supplementary theorems (1852)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 44 (1852), no.~10, pp.~93--146}
\PaperTitle{On the Supplementary Theorems to the General Laws of Reciprocity.}
\NFolio{K40}{93}\Center{(By Mr. \Name{E. E. Kummer}, Professor at the University of Breslau.)}
As is well known, the law of reciprocity for quadratic residues does not extend to the prime \(2\), for which a separate theorem tells us whether it is a quadratic residue of a given prime or a non-residue. Likewise, the law of reciprocity for cubic residues excludes the prime \(3\) along with its two complex prime factors \(1-\alpha\), \(1-\alpha^{2}\), where \(\alpha\) denotes a third root of unity. For higher power residues, which I will consider here only when the exponent \(\lambda\) is a \emph{prime}, supplementary theorems are likewise needed in addition to the general law of reciprocity. These decide whether the exponent \(\lambda\) and its prime factors \(1-\alpha\), \(1-\alpha^{2}\), \(\ldots\), \(1-\alpha^{\lambda-1}\), formed from \(\lambda\)th roots of unity, are \(\lambda\)th power residues for a given complex prime, or to which class of non-residues they belong. For these higher power residues the complex units come in as well, and these too must be investigated separately. The problem whose complete solution I will give below is therefore to find the values of the symbols
\[\left(\frac{\lambda}{f(\alpha)}\right), \quad \left(\frac{1-\alpha^{k}}{f(\alpha)}\right) \text{ and } \left(\frac{\varepsilon(\alpha)}{f(\alpha)}\right),\]
which refer to \(\lambda\)th power residues, where \(\alpha\) is a \(\lambda\)th root of unity, \(\varepsilon(\alpha)\) an arbitrary complex unit, and \(f(\alpha)\) a complex prime, which can be actual or ideal. The meaning of the symbol \(\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\) is defined by the congruence
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\equiv\varphi(\alpha)^{\frac{N f(\alpha)-1}{\lambda}}\equiv\alpha^{i}, \Mo{f(\alpha)},\]
in which \(N f(\alpha)\) denotes the \emph{norm} of \(f(\alpha)\). If \(\varphi(\alpha)\) is \emph{ideal}---a case that does not come up for the moment, since \(\varphi(\alpha)\) is to take only one of the three values \(\lambda\), \(1-\alpha^{k}\), or \(\varepsilon(\alpha)\)---this definition is extended \NFolio{K40}{94}by taking, in place of \(\varphi(\alpha)\), the power of \(\varphi(\alpha)\) that becomes an actual complex number; let this be the \(H\)th power. The symbol \(\left(\frac{\varphi(\alpha)^{H}}{f(\alpha)}\right)\) then has an entirely definite meaning by the definition above, and \(\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\) is defined by the equation
\[\left(\frac{\varphi(\alpha)^{H}}{f(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)^{H},\]
which always gives it a definite value if \(H\) is not divisible by \(\lambda\). In the other case, however, which, as I have shown elsewhere, can occur only if \(\lambda\) is one of the exceptional numbers for which one of the first \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli} numbers contains \(\lambda\) itself as a factor in its numerator, the definition given is insufficient. The exponent of the power of \(\alpha\) to which \(\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\) is equal is called the \emph{index} of \(\varphi(\alpha)\) for the \(\Mo{f(\alpha)}\) and will be denoted below by \(\operatorname{Ind.}\varphi(\alpha)\). The present problem can therefore also be stated as follows: find the values of
\[\operatorname{Ind.}\lambda, \quad \operatorname{Ind.}(1-\alpha^{k}) \text{ and } \operatorname{Ind.}\varepsilon(\alpha)\]
for the \(\Mo{f(\alpha)}\).

Two cases must be distinguished and treated separately: \emph{first}, the case in which \(f(\alpha)\) is a complex prime whose norm \(N f(\alpha)=p\) is a prime of the form \(\nu\lambda+1=p\), in which case I call \(f(\alpha)\) a \emph{complex} prime belonging to the exponent \emph{one}; and \emph{second}, the case in which \(f(\alpha)\) is a complex prime belonging to any other exponent, that is, where \(N f(\alpha)=q^{t}\) and \(q\) is a \emph{non-complex} prime belonging to the exponent \(t\) for the modulus \(\lambda\). In the first case, for which I reported a simple method and the main results to the Royal Academy of Sciences in Berlin last year (see the Monatsberichte for May 1850), the theory of \emph{cyclotomy} alone suffices to solve the problem at hand. In the second case, a further extension or generalization of the theory of cyclotomy is needed, one not without importance in other respects either, which I will also develop below. Finally, I intend to give here an application of the results I have found to the \emph{general} law of reciprocity. It consists in solving the following problem: if the law of reciprocity between two complex \NFolio{K40}{95}primes is given under special conditions that determine the units that can occur as factors of these complex numbers, to find from it the law of reciprocity for the same complex prime factors when they are no longer subject to those conditions.

\Head{\SecMark{17-s1}{§ 1. Derivation of the Indices of λ, 1-α\string^k, and ε(α) for the Case in Which the Modulus to Which the Indices Refer Is a Complex Prime Factor Belonging to the Exponent One}§ 1.\NL Derivation of the Indices of \(\lambda\), \(1-\alpha^{k}\), and \(\varepsilon(\alpha)\) for the Case in Which the Modulus to Which the Indices Refer Is a Complex Prime Factor Belonging to the Exponent One.}
Let \(f(\alpha)\) be a complex prime factor, ideal or actual, of the real prime \(p\) of the form \(\nu\lambda+1\); let \(\lambda\) be an \emph{odd} prime, \(g\) a primitive root of the congruence \(g^{p-1}\equiv 1, \Mo{p}\), \(\gamma\) a primitive root of the congruence \(\gamma^{\lambda-1}\equiv 1, \Mo{\lambda}\), \(x\) an imaginary root of the equation \(x^{p}=1\), and \(\alpha\) an imaginary root of the equation \(\alpha^{\lambda}=1\). Further, let \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\), \(\eta_{\lambda-1}\) be the \(\lambda\) periods that can be formed from \(\nu=\frac{p-1}{\lambda}\) roots of the equation \(x^{p}=1\) each, so that
\[\begin{aligned} \eta&=x+x^{g^{\lambda}}+x^{g^{2\lambda}}+\cdots+x^{g^{(\nu-1)\lambda}}, \\ \eta_1&=x^{g}+x^{g^{\lambda+1}}+x^{g^{2\lambda+1}}+\cdots+x^{g^{(\nu-1)\lambda+1}} \text{ is,} \\ &\text{u. s. w.} \end{aligned}\]

As is well known, the products of any two periods can always be expressed as linear functions of all similar periods. In the present case, in which \(\lambda\) is \emph{odd}, these expressions take the following form:
\[\begin{array}{rl} \eta^{2}&=\nu+m\eta+m_1\eta_1+m_2\eta_2+\cdots+m_{\lambda-1}\eta_{\lambda-1}, \\ \eta\eta_1&=\overset{1}{m}\eta+\overset{1}{m}_{1}\eta_1+\overset{1}{m}_{2}\eta_2+\cdots+\overset{1}{m}_{\lambda-1}\eta_{\lambda-1}, \\ \eta\eta_2&=\overset{2}{m}\eta+\overset{2}{m}_{1}\eta_1+\overset{2}{m}_{2}\eta_2+\cdots+\overset{2}{m}_{\lambda-1}\eta_{\lambda-1}, \\ \hdotsfor{2} \\ \eta\eta_{\lambda-1}&=\overset{\lambda-1}{m}\eta+\overset{\lambda-1}{m}_{1}\eta_1+\overset{\lambda-1}{m}_{2}\eta_2+\cdots+\overset{\lambda-1}{m}_{\lambda-1}\eta_{\lambda-1}. \end{array}\]
In these expressions the coefficient \(\overset{k}{m}_{h}\) is in general equal to the number of combinations of values of \(r\) and \(s\), drawn from the numbers \(r=0\), \(1\), \(2\), \(\ldots\), \(\nu-1\) and \(s=0\), \(1\), \(2\), \(\ldots\), \(\nu-1\), that satisfy the congruence
\[g^{k+r\lambda}+1\equiv g^{h+s\lambda}, \Mo{p},\]
or, what amounts to the same thing, to the number of values of \(r\) from \NFolio{K40}{96}the sequence \(r=0\), \(1\), \(2\), \(\ldots\), \(\nu-1\) that satisfy the congruence
\[\operatorname{Ind.}(g^{k+r\lambda}+1)\equiv h, \Mo{\lambda},\]
when the index sign (Ind.) refers to the prime \(p\) and its primitive root \(g\). For use below, I collect here once more the main properties of these numbers \(\overset{k}{m}_{h}\), which I derived in my paper Über die Zerlegung der aus Wurzeln der Einheit gebildeten complexen Zahlen in ihre Primfactoren (vol. 35, p. \Go{en-f-K27-327}{327} of this journal). In the present case, where \(\lambda\), the number of periods, is \emph{odd}, they are:
\[\begin{array}{c} \overset{k+r\lambda}{m}_{h}=\overset{k}{m}_{h}, \quad \overset{k}{m}_{h+s\lambda}=\overset{k}{m}_{h}, \\ \overset{k}{m}_{h}=\overset{h}{m}_{k}, \quad \overset{k}{m}_{h}=\overset{\lambda-k}{m}_{h-k}, \\ \overset{k}{m}+\overset{k}{m}_{1}+\overset{k}{m}_{2}+\cdots+\overset{k}{m}_{\lambda-1}=\nu; \end{array}\]
but for \(k=0\),
\[m+m_1+m_2+\cdots+m_{\lambda-1}=\nu-1.\]

Now consider the sum
\[\sum\operatorname{Ind.}(g^{k+r\lambda}+1)\]
for all the values \(0\), \(1\), \(2\), \(\ldots\), \(\nu-1\) of \(r\). It contains \(\overset{k}{m}_{0}\) terms that are congruent to zero for the modulus \(\lambda\); further, there are \(\overset{k}{m}_{1}\) terms congruent to \(1\), \(\overset{k}{m}_{2}\) terms congruent to \(2\), and so on. It follows that
\[\sum\operatorname{Ind.}(g^{k+r\lambda}+1)\equiv 1\overset{k}{m}_{1}+2\overset{k}{m}_{2}+3\overset{k}{m}_{3}+\cdots+(\lambda-1)\overset{k}{m}_{\lambda-1}, \Mo{\lambda}.\]
Now, as is easy to show, for \(\nu=\frac{p-1}{\lambda}\) the congruence
\[z^{\nu}-1\equiv(z-1)(z-g^{\lambda})(z-g^{2\lambda})\ldots(z-g^{(\nu-1)\lambda}), \Mo{p}\]
holds identically for every value of \(z\). If we therefore set \(z\equiv-g^{p-1-k}, \Mo{p}\) in it and multiply both sides by \(g^{\nu k}\), we get
\[1-g^{\nu k}\equiv(g^{k}+1)(g^{k+\lambda}+1)(g^{k+2\lambda}+1)\ldots(g^{k+(\nu-1)\lambda}+1), \Mo{p}.\]
Taking indices on both sides thus gives
\[\operatorname{Ind.}(1-g^{\nu k})\equiv\sum\operatorname{Ind.}(g^{k+r\lambda}+1), \Mo{\lambda},\]
and comparing this congruence with the one above gives
\[\operatorname{Ind.}(1-g^{\nu k})\equiv 1\overset{k}{m}_{1}+2\overset{k}{m}_{2}+3\overset{k}{m}_{3}+\cdots+(\lambda-1)\overset{k}{m}_{\lambda-1}, \Mo{\lambda}.\]

Now if \(f(\alpha)\) is a complex prime factor of \(p\), specifically the one corresponding to \(\alpha=g^{\nu}\), then \(g^{\nu}\equiv\alpha, \Mo{f(\alpha)}\). Further, by the \NFolio{K40}{97}definition given above of the sign Ind., which refers to the \(\Mo{f(\alpha)}\), we have
\[\varphi(\alpha)^{\frac{N f(\alpha)-1}{\lambda}}\equiv\alpha^{\operatorname{Ind.}\varphi(\alpha)}, \Mo{f(\alpha)},\]
or, since \(N f(\alpha)=p\), \(\frac{p-1}{\lambda}=\nu\), and \(\alpha\equiv g^{\nu}, \Mo{f(\alpha)}\), we have
\[\varphi(g^{\nu})^{\nu}\equiv g^{\nu\operatorname{Ind.}\varphi(\alpha)}\]
for the modulus \(f(\alpha)\) and, since this congruence contains only non-complex numbers, also for the \(\Mo{p}\). It follows, on setting \(\varphi(\alpha)=1-\alpha^{k}\), that
\[\nu\operatorname{Ind.}(1-g^{\nu k})\equiv\nu\operatorname{Ind.}(1-\alpha^{k}), \Mo{p-1},\]
and so, on dividing by \(\nu\),
\[\operatorname{Ind.}(1-g^{\nu k})\equiv\operatorname{Ind.}(1-\alpha^{k}), \Mo{\lambda}.\]
Thus we also have
\[\operatorname{Ind.}(1-\alpha^{k})\equiv 1\overset{k}{m}_{1}+2\overset{k}{m}_{2}+3\overset{k}{m}_{3}+\cdots+(\lambda-1)\overset{k}{m}_{\lambda-1}, \Mo{\lambda},\]
a congruence that gives a very simple solution to one of the problems above. The corresponding expression for \(\operatorname{Ind.}(\lambda)\) can be derived very easily from this one by setting in turn \(k=1\), \(2\), \(3\), \(\ldots\), \(\lambda-1\), bearing in mind that
\[(1-\alpha)(1-\alpha^{2})(1-\alpha^{3})\ldots(1-\alpha^{\lambda-1})=\lambda\]
and that
\[m_h+\overset{1}{m}_{h}+\overset{2}{m}_{h}+\cdots+\overset{\lambda-1}{m}_{h}=\nu.\]
This gives
\[\operatorname{Ind.}(\lambda)\equiv-(m_1+2m_2+3m_3+\cdots+(\lambda-1)m_{\lambda-1}), \Mo{\lambda}.\]
Finally, the indices of the complex units come from the same source. If we take the unit
\[e(\alpha)=\sqrt[2]{\left(\frac{(1-\alpha^{\gamma})(1-\alpha^{-\gamma})}{(1-\alpha)(1-\alpha^{-1})}\right)}=\pm\frac{\alpha^{\frac{1}{2}(1-\gamma)}(1-\alpha^{\gamma})}{1-\alpha},\]
which I call a \emph{cyclotomic unit}, we have
\[\operatorname{Ind.}e(\alpha^{k})\equiv\frac{1}{2}k(1-\gamma)\operatorname{Ind.}\alpha+\operatorname{Ind.}(1-\alpha^{k\gamma})-\operatorname{Ind.}(1-\alpha^{k}), \Mo{\lambda},\]
and hence
\[\begin{aligned} \operatorname{Ind.}e(\alpha^{k})\equiv\frac{1}{2}k(1-\gamma)\nu&+1\overset{k\gamma}{m}_{1}+2\overset{k\gamma}{m}_{2}+3\overset{k\gamma}{m}_{3}+\cdots+(\lambda-1)\overset{k\gamma}{m}_{\lambda-1} \\ &-1\overset{k}{m}_{1}-2\overset{k}{m}_{2}-3\overset{k}{m}_{3}-\cdots-(\lambda-1)\overset{k}{m}_{\lambda-1}, \end{aligned} \Mo{\lambda}.\]

A system of conjugate cyclotomic units is an independent system of units with the property that every unit, without exception, can be written as a product of powers of the conjugate cyclotomic units, with only rational fractions as the exponents \NFolio{K40}{98}of the powers. That is, if \(\varepsilon(\alpha)\) is an arbitrary complex unit, we always have
\[\varepsilon(\alpha)=\pm\alpha^{k}e(\alpha)^{n}\cdot e(\alpha^{\gamma})^{n_1}\cdot e(\alpha^{\gamma^{2}})^{n_2}\ldots e(\alpha^{\gamma^{\mu-1}})^{n_{\mu-1}},\]
where for brevity we have set \(\frac{1}{2}(\lambda-1)=\mu\), and where \(n\), \(n_1\), \(n_2\), \(\ldots\), \(n_{\mu-1}\) are rational fractions. The index of any unit \(\varepsilon(\alpha)\) is therefore also expressed in terms of the indices of the cyclotomic units, namely:
\[\operatorname{Ind.}\varepsilon(\alpha)\equiv k\nu+n\operatorname{Ind.}e(\alpha)+n_1\operatorname{Ind.}e(\alpha^{\gamma})+\cdots+n_{\mu-1}\operatorname{Ind.}e(\alpha^{\gamma^{\mu-1}}), \Mo{\lambda}.\]

As I showed in my paper (vol. 40, p. \Go{en-f-K35-117}{117} of this journal), the factor \(\lambda\) can occur in the denominators of the rational fractions \(n\), \(n_1\), \(\ldots\), \(n_{\mu-1}\) only if the class number of all ideal complex numbers is divisible by \(\lambda\), and thus only if \(\lambda\) occurs as a factor of the numerator of one of the first \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli} numbers. If we exclude these exceptional numbers \(\lambda\) here as well, the indices of the cyclotomic units \(e(\alpha^{k})\) give us the indices of all possible units at once. For we can replace every fraction occurring in the expression for \(\operatorname{Ind.}\varepsilon(\alpha)\) by an integer to which it is congruent for the modulus \(\lambda\).

This gives, in a very simple way, the first solution to the problem of finding the indices of the numbers \(1-\alpha^{k}\) and \(\lambda\), and of the complex units, in the case in which the complex prime to which the indices refer belongs to the exponent \emph{one} for the modulus \(\lambda\). The numbers \(\overset{k}{m}_{h}\) that give the solution to this problem can be reduced in many ways to other numbers that occur in the theory of cyclotomy, notably to the coefficients of the complex numbers \(\psi_r(\alpha)\), which, if we set
\[F(\alpha, x)=x+\alpha x^{g}+\alpha^{2}x^{g^{2}}+\cdots+\alpha^{p-2}x^{g^{p-2}},\]
are determined by the equation
\[\frac{F(\alpha, x)F(\alpha^{r}, x)}{F(\alpha^{r+1}, x)}=\psi_r(\alpha)=\overset{r}{a}+\overset{r}{a}_{1}\alpha+\overset{r}{a}_{2}\alpha^{2}+\cdots+\overset{r}{a}_{\lambda-1}\alpha^{\lambda-1}.\]
In terms of these coefficients the numbers \(\overset{k}{m}_{h}\) can be expressed as follows:
\[\lambda\overset{k}{m}_{h}=\sum\limits_{1}^{\lambda-2}{}_{r}\overset{r}{a}_{h+kr}-(\lambda-3)\nu+1,\]
where in the special cases \(h=k\), \(h=0\), or \(k=0\) the \emph{one} on the right-hand side must be dropped. Further, since, as I have \NFolio{K40}{99}shown in earlier papers, all numbers that occur in cyclotomy can be expressed in terms of the coefficients of a complex prime factor of \(p\), we will also be able to express the indices of \(\lambda\), \(1-\alpha^{k}\), and \(\varepsilon(\alpha)\) in terms of the coefficients of \(f(\alpha)\) itself. I do not, however, intend actually to carry out all these transformations of the formulas here. For \(\operatorname{Ind.}\lambda\) and \(\operatorname{Ind.}(1-\alpha^{k})\) the expressions we have found are also so simple and elegant that they can serve perfectly well. For the indices of the units, on the other hand, there are also some remarkable and simple expressions, which I want to derive because they are also important for other investigations. They take their simplest form for the compound cyclotomic unit
\[E_n(\alpha)=e(\alpha)e(\alpha^{\gamma})^{\gamma^{-2n}}\cdot e(\alpha^{\gamma^{2}})^{\gamma^{-4n}}\ldots e\left(\alpha^{\gamma^{\mu-1}}\right)^{\gamma^{-2(\mu-1)n}},\]
which in several respects has an advantage over the other units in any case. For this unit we have
\[\operatorname{Ind.}E_n(\alpha)\equiv\operatorname{Ind.}e(\alpha)+\gamma^{-2n}\operatorname{Ind.}e(\alpha^{\gamma})+\cdots+\gamma^{-2(\mu-1)n}\operatorname{Ind.}e(\alpha^{\gamma^{\mu-1}}), \Mo{\lambda},\]
and conversely, by means of the formula
\[\begin{aligned} \operatorname{Ind.}e(\alpha^{\gamma^{h}})\equiv-2(\gamma^{2h}\operatorname{Ind.}E_1(\alpha)&+\gamma^{4h}\operatorname{Ind.}E_2(\alpha)+\cdots \\ &\cdots+\gamma^{2(\mu-1)h}\operatorname{Ind.}E_{\mu-1}(\alpha)), \Mo{\lambda}, \end{aligned}\]
which is easy to derive from the preceding one, we can express \(\operatorname{Ind.}e\left(\alpha^{\gamma^{h}}\right)\) in terms of the indices of \(E_1(\alpha)\), \(E_2(\alpha)\), \(\ldots\), \(E_{\mu-1}(\alpha)\).

If we substitute in this expression for \(\operatorname{Ind.}E_n(\alpha)\) the values of \(e(\alpha)\), \(e(\alpha^{\gamma})\), and so on, from the expression for these cyclotomic units given above, a few easy simplifications give
\[2\operatorname{Ind.}E_n(\alpha)\equiv(\gamma^{2n}-1)(\operatorname{Ind.}(1-\alpha)+\gamma^{-2n}\operatorname{Ind.}(1-\alpha^{\gamma})+\cdots+\gamma^{-(\lambda-2)2n}\operatorname{Ind.}(1-\alpha^{\gamma^{\lambda-2}})).\]
If we then set \(\gamma^{h}\equiv k, \Mo{\lambda}\), which gives \(\gamma^{-2hn}\equiv k^{\lambda-1-2n}\), we can write, using the summation sign,
\[2\operatorname{Ind.}E_n(\alpha)\equiv(\gamma^{2n}-1)\sum k^{\lambda-2n-1}\operatorname{Ind.}(1-\alpha^{k}),\]
for \(k=1\), \(2\), \(3\), \(\ldots\), \(\lambda-1\). If \(\lambda-2n-1\) is \emph{positive}, as I will assume here, we can also include the value \(k=0\). Now since we found above that
\[\operatorname{Ind.}(1-\alpha^{k})\equiv 1\overset{k}{m}_{1}+2\overset{k}{m}_{2}+\cdots+(\lambda-1)\overset{k}{m}_{\lambda-1}\equiv\sum\limits_{0}^{\lambda-1}{}_{h}h\overset{k}{m}_{h},\]
we have
\[2\operatorname{Ind.}E_n(\alpha)\equiv(\gamma^{2n}-1)\sum\limits_{0}^{\lambda-1}{}_{k}\sum\limits_{0}^{\lambda-1}{}_{h}hk^{\lambda-2n-1}\overset{k}{m}_{h}.\]

\NFolio{K40}{100}In this expression I now want to bring in the \emph{periods} \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\), \(\eta_{\lambda-1}\) in place of the numbers \(\overset{k}{m}_{h}\). We do this by means of the equation
\[\eta\eta_k=\overset{k}{m}\eta+\overset{k}{m}_{1}\eta_1+\overset{k}{m}_{2}\eta_2+\cdots+\overset{k}{m}_{\lambda-1}\eta_{\lambda-1}=\sum\limits_{0}^{\lambda-1}{}_{h}\overset{k}{m}_{h}\eta_h,\]
from which it follows that
\[\eta_i\eta_{i+k}=\sum\limits_{0}^{\lambda-1}{}_{h}\overset{k}{m}_{h}\eta_{i+h}.\]
Multiplying by \(i\) and taking the sum for \(i=0\), \(1\), \(2\), \(3\), \(\ldots\), \(\lambda-1\) gives
\[\sum\limits_{0}^{\lambda-1}{}_{i}i\eta_i\eta_{i+k}=\sum\limits_{0}^{\lambda-1}{}_{i}\sum\limits_{0}^{\lambda-1}{}_{h}i\overset{k}{m}_{h}\eta_{i+h},\]
or, what amounts to the same thing,
\[\sum\limits_{0}^{\lambda-1}{}_{i}i\eta_i\eta_{i+k}=\sum\limits_{0}^{\lambda-1}{}_{i}\sum\limits_{0}^{\lambda-1}{}_{h}(i+h)\overset{k}{m}_{h}\eta_{i+h}-\sum\limits_{0}^{\lambda-1}{}_{i}\sum\limits_{0}^{\lambda-1}{}_{h}h\overset{k}{m}_{h}\eta_{i+h}.\]
Since \(\sum\nolimits_{i}\eta_{i+h}=-1\), \(\sum\limits_{0}^{\lambda-1}{}_{i}(i+h)\eta_{i+h}\equiv\sum\limits_{0}^{\lambda-1}{}_{i}i\eta_i, \Mo{\lambda}\), and \(\sum\limits_{0}^{\lambda-1}{}_{h}\overset{k}{m}_{h}=\nu\), we get
\[\sum\limits_{0}^{\lambda-1}{}_{i}i\eta_i\eta_{i+k}\equiv\nu\sum\limits_{0}^{\lambda-1}{}_{i}i\eta_i+\sum\limits_{0}^{\lambda-1}{}_{h}h\overset{k}{m}_{h}, \Mo{\lambda}.\]
Now multiply by \(k^{\lambda-2n-1}\), take the sum for \(k=0\), \(1\), \(2\), \(\ldots\), \(\lambda-1\), and observe that \(\sum k^{\lambda-2n-1}\equiv 0, \Mo{\lambda}\) for \(k=0\), \(1\), \(2\), \(\ldots\), \(\lambda-1\). This gives
\[\sum\limits_{0}^{\lambda-1}{}_{k}\sum\limits_{0}^{\lambda-1}{}_{i}ik^{\lambda-2n-1}\cdot \eta_i\eta_{i+k}\equiv\sum\limits_{0}^{\lambda-1}{}_{k}\sum\limits_{0}^{\lambda-1}{}_{h}hk^{\lambda-2n-1}\cdot \overset{k}{m}_{h}, \Mo{\lambda}.\]
The expression for \(2\operatorname{Ind.}E_n(\alpha)\) therefore becomes
\[2\operatorname{Ind.}E_n(\alpha)\equiv(\gamma^{2n}-1)\sum\limits_{0}^{\lambda-1}{}_{k}\sum\limits_{0}^{\lambda-1}{}_{i}ik^{\lambda-2n-1}\eta_i\eta_{i+k}, \Mo{\lambda}.\]

Instead of giving \(k\) the values \(0\), \(1\), \(2\), \(\ldots\), \(\lambda-1\) in this double sum, we can give it the values \(-i\), \(-i+1\), \(-i+2\), \(\ldots\), \(-i+\lambda-1\) without changing the value of the sum for the modulus \(\lambda\). Putting \(k-i\) in place of \(k\) thus gives
\[2\operatorname{Ind.}E_n(\alpha)\equiv(\gamma^{2n}-1)\sum\limits_{0}^{\lambda-1}{}_{k}\sum\limits_{0}^{\lambda-1}{}_{i}i(k-i)^{\lambda-2n-1}\cdot \eta_i\eta_k.\]
If we now expand \((k-i)^{\lambda-2n-1}=(i-k)^{\lambda-2n-1}\) by the binomial theorem, then in each term the sums over \(i\) separate from those over \(k\). If for brevity we set \NFolio{K40}{101}\[\sum\limits_{0}^{\lambda-1}{}_{k}k^{r}\eta_k=\sum\limits_{0}^{\lambda-1}{}_{i}i^{r}\eta_i=D_r,\]
and for the moment denote \(\lambda-2n-1\) simply by \(m\), we get
\[2\operatorname{Ind.}E_n(\alpha)\equiv(\gamma^{2n}-1)\left(D_{m+1}D_0-\frac{m}{1}D_mD_1+\frac{m(m-1)}{1\cdot 2}D_{m-1}D_2-\cdots\right).\]

To determine the quantities denoted by \(D_0\), \(D_1\), \(D_2\), \(\ldots\) in yet another way, I give the expression of cyclotomy
\[F(\alpha, x)=x+\alpha x^{g}+\alpha^{2}x^{g^{2}}+\cdots+\alpha^{p-2}x^{g^{p-2}}\]
the form
\[F(\alpha, x)=\eta+\alpha\eta_1+\alpha^{2}\eta_2+\cdots+\alpha^{\lambda-1}\eta_{\lambda-1}\]
and replace \(\alpha\) by \(e^{v}\), where \(v\) is a \emph{continuous variable}. This gives
\[\frac{d_0^{r}F(e^{v}, x)}{dv^{r}}\equiv 1^{r}\eta_1+2^{r}\eta_2+3^{r}\eta_3+\cdots+(\lambda-1)^{r}\eta_{\lambda-1}\equiv D_r,\]
where the zero appended to the differential sign \(d\) means that \(v=0\) is to be set after differentiation. Replacing \(v\) by \(-v\) gives, in the same way,
\[\frac{d_0^{r}F(e^{-v}, x)}{dv^{r}}\equiv(-1)^{r}D_r.\]

From these values of the quantities \(D_r\) as derivatives, it follows by a familiar theorem of differential calculus for differentiating a product of two factors that
\[D_{m+1}D_0-\frac{m}{1}D_mD_1+\frac{m(m-1)}{1\cdot 2}D_{m-1}D_2-\cdots=\frac{d_0^{m}\left(\frac{dF(e^{v}, x)}{dv}\cdot F(e^{-v}, x)\right)}{dv^{m}}.\]
From the familiar equation of cyclotomy
\[F(\alpha, x)F(\alpha^{-1}, x)=p,\]
however, we get by familiar principles the equation
\[F(e^{v}, x)F(e^{-v}, x)=p+V\cdot W,\]
which holds for every value of the variable \(v\). In it, \(V=1+e^{v}+e^{2v}+\cdots+e^{(\lambda-1)v}\) and \(W\) is some polynomial in \(e^{v}\) whose coefficients are complex integers containing the root \(x\). Consequently we also have
\[F(e^{-v}, x)=\frac{p}{F(e^{v}, x)}+\frac{VW}{F(e^{v}, x)}\]
\NFolio{K40}{102}and
\[\frac{dF(e^{v}, x)}{dv}F(e^{-v}, x)=\frac{dlF(e^{v}, x)}{dv}(p+VW).\]

We differentiate this expression \(m\) times in succession and set \(v=0\), noting that at \(v=0\), \(V\) and all its derivatives up to and including the \(\lambda-2\)nd are divisible by \(\lambda\), since \(1^{r}+2^{r}+3^{r}+\cdots+(\lambda-1)^{r}\equiv 0, \Mo{\lambda}\) for \(r=1\), \(2\), \(3\), \(\ldots\), \(\lambda-2\), and noting further that \(p\equiv 1, \Mo{\lambda}\). This gives
\[\frac{d_0^{m}\left(\frac{dF(e^{v}, x)}{dv}F(e^{-v}, x)\right)}{dv^{m}}\equiv\frac{d_0^{m+1}lF(e^{v}, x)}{dv^{m+1}}, \Mo{\lambda},\]
and hence
\[D_{m+1}D_0-\frac{m}{1}D_mD_1+\frac{m(m-1)}{1\cdot 2}D_{m-1}D_2-\cdots\equiv\frac{d_0^{m+1}lF(e^{v}, x)}{dv^{m+1}}, \Mo{\lambda}.\]
Using this simple expression and at the same time restoring the value \(\lambda-2n-1\) in place of \(m\), we get the following remarkable expression for the index of \(E_n(\alpha)\):
\[\operatorname{Ind.}E_n(\alpha)\equiv\frac{1}{2}(\gamma^{2n}-1)\frac{d_0^{\lambda-2n}lF(e^{v}, x)}{dv^{\lambda-2n}}, \Mo{\lambda}.\]

The root \(x\) that occurs in this expression is only apparently present. Once we set \(v=0\) after differentiating and leave out all terms that contain the factor \(\lambda\), it drops out of its own accord.

From this way of expressing \(\operatorname{Ind.}E_n(\alpha)\) it is very easy to get another, likewise very remarkable, in which the expression \(F(\alpha, x)\), which depends on \(\alpha\) and \(x\), is replaced by the complex number \(\psi_r(\alpha)\) defined above, which depends on \(\alpha\) alone. For if we replace \(\alpha\) by \(e^{v}\) in the equation
\[F(\alpha, x)F(\alpha^{r}, x)=\psi_r(\alpha)F(\alpha^{r+1}, x),\]
the same principles as above give the equation
\[F(e^{v}, x)F(e^{rv}, x)=\psi_r(e^{v})F(e^{(r+1)v}, x)+V\cdot W,\]
valid for every value of the variable \(v\). Now \(V=1+e^{v}+e^{2v}+\cdots+e^{(\lambda-1)v}\) has the property that it and its derivatives up to and including the \((\lambda-2)\)nd are congruent to zero for the modulus \(\lambda\) at the value \(v=0\). By virtue of this property the equation gives
\[\frac{d_0^{\lambda-2n}lF(e^{v}, x)}{dv^{\lambda-2n}}+\frac{d_0^{\lambda-2n}lF(e^{rv}, x)}{dv^{\lambda-2n}}\equiv\frac{d_0^{\lambda-2n}lF(e^{(r+1)v}, x)}{dv^{\lambda-2n}}+\frac{d_0^{\lambda-2n}l\psi_r(e^{v})}{dv^{\lambda-2n}},\]
or, more simply: \NFolio{K40}{103}\[(1+r^{\lambda-2n}-(r+1)^{\lambda-2n})\frac{d_0^{\lambda-2n} l F(e^{v}, x)}{dv^{\lambda-2n}}\equiv\frac{d_0^{\lambda-2n} l\psi_r(e^{v})}{dv^{\lambda-2n}}, \Mo{\lambda}.\]
This congruence turns the expression above for \(\operatorname{Ind.} E_n(\alpha)\) into
\[\operatorname{Ind.} E_n(\alpha)\equiv\frac{\gamma^{2n}-1}{2(1+r^{\lambda-2n}-(r+1)^{\lambda-2n})}\cdot\frac{d_0^{\lambda-2n} l\psi_r(e^{v})}{dv^{\lambda-2n}}, \Mo{\lambda}.\]

Finally, I derive from this yet another expression for \(\operatorname{Ind.} E_n(\alpha)\), which seems to me the most important of all, because it expresses this index of the unit \(E_n(\alpha)\) in terms of the complex prime \(f(\alpha)\) itself, to which the sign Ind. is to refer. For this we need the decomposition of the complex number \(\psi_r(\alpha)\) into its complex ideal or actual prime factors, which I gave in vol. 35 of this journal, p. \Go{en-f-K27-362}{362}, and which can be written as follows:
\[\psi_r(\alpha)=\pm\alpha^{k}\prod f(\alpha^{\gamma^{h}}),\]
where the product sign \(\prod\) extends over all values of \(h\) that are non-negative but less than \(\lambda-1\) and satisfy the condition
\[\gamma_{\mu-h}+\gamma_{\mu-h+\operatorname{ind.} r}>\lambda.\]
Here \(\gamma_k\) denotes the least positive residue of \(\gamma^{k}\) for the modulus \(\lambda\), \(\operatorname{ind.} r\) denotes the index of \(r\) for the primitive root \(\gamma\) and the modulus \(\lambda\), and \(\mu=\frac{1}{2}(\lambda-1)\). To make the prime factors in this product, which in general will be ideal, into actual complex numbers, I raise both sides of this equation to the \(H\)th power and choose \(H\) so that \(f(\alpha)^{H}\) is an actual complex number. I also assume that this complex number has been prepared, through multiplication by a suitable simple unit \(\alpha^{m}\), so that it is congruent to a non-complex integer for the modulus \((1-\alpha)^{2}\). The simple unit \(\alpha^{k}\) then drops out of the expression above for \(\psi_r(\alpha)\), and we have
\[\psi_r(\alpha)^{H}=\pm\prod f(\alpha^{\gamma^{h}})^{H}.\]
As above, this equation is turned into the following one, valid for every value of the variable \(v\):
\[\psi_r(e^{v})^{H}=\pm\prod f(e^{v\gamma^{h}})^{H}+V\cdot W.\]
It then gives in the same way
\[H\cdot\frac{d_0^{\lambda-2n} l\psi_r(e^{v})}{dv^{\lambda-2n}}=\sum\nolimits_{h}\frac{d_0^{\lambda-2n} l(f(e^{v\gamma^{h}})^{H})}{dv^{\lambda-2n}},\]
\NFolio{K40}{104}or, more simply,
\[H\cdot\frac{d_0^{\lambda-2n} l\psi_r(e^{v})}{dv^{\lambda-2n}}=\frac{d_0^{\lambda-2n} l(f(e^{v})^{H})}{dv^{\lambda-2n}}\sum\nolimits_{h}\gamma^{(\lambda-2n)h}.\]

We must now find the sum \(\sum\nolimits_{h}\gamma^{(\lambda-2n)h}\), in which \(h\) is to take all values from \(h=0\) to \(h=\lambda-2\) that satisfy the condition \(\gamma_{\mu-h}+\gamma_{\mu-h+\operatorname{ind.} r}>\lambda\). For this purpose I note that, as is easy to prove, the expression
\[\frac{1}{\lambda}(\gamma_{\mu-i}+\gamma_{\mu-i+\operatorname{ind.} r}-\gamma_{\mu-i+\operatorname{ind.}(r+1)})\]
is equal to \emph{one} whenever \(i\) has one of the values denoted by \(h\) for which \(\gamma_{\mu-i}+\gamma_{\mu-i+\operatorname{ind.} r}>\lambda\), and is equal to zero for all other values of \(i\). It follows that
\[\sum\nolimits_{h}\gamma^{(\lambda-2n)h}=\sum\nolimits_{i}\frac{1}{\lambda}(\gamma_{\mu-i}+\gamma_{\mu-i+\operatorname{ind.} r}-\gamma_{\mu-i+\operatorname{ind.}(r+1)})\gamma^{(\lambda-2n)i},\]
where \(h\) is to take only the values specified above, but \(i\) is to take all values \(0\), \(1\), \(2\), \(\ldots\), \(\lambda-2\). To use convenient congruences for the modulus \(\lambda^{2}\), as we need to do because \(\lambda\) occurs here as a divisor, I put \(\gamma^{\lambda(\lambda-2n)i}\) in place of \(\gamma^{(\lambda-2n)i}\), which makes no difference for the modulus \(\lambda\). I further denote the sum we are looking for, \(\sum\nolimits_{h}\gamma^{(\lambda-2n)h}\), by the letter \(T\), multiply by \(\lambda\), and thus get the following congruence for the modulus \(\lambda^{2}\):
\[\lambda T\equiv\sum(\gamma_{\mu-i}+\gamma_{\mu-i+\operatorname{ind.} r}-\gamma_{\mu-i+\operatorname{ind.}(r+1)})\gamma^{\lambda(\lambda-2n)i}, \Mo{\lambda^{2}},\]
or
\[\lambda T\equiv\sum\gamma_{\mu-i}\gamma^{\lambda(\lambda-2n)i}+\sum\gamma_{\mu-i+\operatorname{ind.} r}\gamma^{\lambda(\lambda-2n)i}-\sum\gamma_{\mu-i+\operatorname{ind.}(r+1)}\gamma^{\lambda(\lambda-2n)i}.\]

I consider first only the second of these three sums, namely
\[\sum\limits_{0}^{\lambda-2}{}_{i}\gamma_{\mu-i+\operatorname{ind.} r}\gamma^{\lambda(\lambda-2n)i},\]
which gives the first if we set \(r=1\) and the third if we replace \(r\) by \(r+1\). I replace \(i\) by \(i+\mu+\operatorname{ind.} r\) and note that after this change \(i\) still takes the same values \(0\), \(1\), \(2\), \(\ldots\), \(\lambda-2\) in the sum. This follows because the terms of the sum form a cycle for the modulus \(\lambda^{2}\). The sum is therefore congruent for the modulus \(\lambda^{2}\) to
\[\sum\limits_{0}^{\lambda-2}{}_{i}\gamma_{-i}\gamma^{\lambda(\lambda-2n)(i+\mu+\operatorname{ind.} r)},\]
and since \(\gamma^{\lambda(\lambda-2n)\mu}\equiv-1\) and \(\gamma^{\lambda(\lambda-2n)\operatorname{ind.} r}\equiv r^{\lambda(\lambda-2n)}\) for the modulus \(\lambda^{2}\), it takes \NFolio{K40}{105}the form
\[-r^{\lambda(\lambda-2n)}\sum\limits_{0}^{\lambda-2}{}_{i}\gamma_{-i}\gamma^{\lambda(\lambda-2n)i}.\]
Using this value and the corresponding values we get by setting \(r=1\) and by putting \(r+1\) in place of \(r\), we get the following expression for the sum \(T\):
\[\lambda T\equiv-(1+r^{\lambda(\lambda-2n)}-(r+1)^{\lambda(\lambda-2n)})\sum\limits_{0}^{\lambda-2}{}_{i}\gamma_{-i}\gamma^{\lambda(\lambda-2n)i}, \Mo{\lambda^{2}}.\]

Now set \(\gamma_{-i}=k\). Then \(\gamma^{-i}\equiv k\) and \(\gamma^{i}\equiv k^{\lambda-2}\) for the modulus \(\lambda\), from which it follows that \(\gamma^{i\lambda}\equiv k^{\lambda(\lambda-2)}, \Mo{\lambda^{2}}\), and hence that
\[\sum\limits_{0}^{\lambda-2}{}_{i}\gamma_{-i}\gamma^{\lambda(\lambda-2n)i}\equiv\sum\limits_{0}^{\lambda-1}{}_{k}k^{\lambda(\lambda-2n)(\lambda-2)+1}, \Mo{\lambda^{2}},\]
or, more simply, with the help of the congruence \(k^{\lambda(\lambda-1)}\equiv 1, \Mo{\lambda^{2}}\),
\[\sum\limits_{0}^{\lambda-2}{}_{i}\gamma_{-i}\gamma^{\lambda(\lambda-2n)i}\equiv\sum\limits_{0}^{\lambda-1}{}_{k}k^{\lambda(2n-1)+1}, \Mo{\lambda^{2}}.\]

Now, from the familiar formulas for sums of powers of the natural numbers, it follows that
\[\sum\limits_{0}^{\lambda-1}k^{\lambda(2n-1)+1}\equiv(-1)^{m-1}B_m\lambda, \Mo{\lambda^{2}},\]
where \(B_m\) denotes the \(m\)th \Name{Bernoulli} number and where, for brevity, \(\frac{1}{2}(\lambda(2n-1)+1)\) is for the moment denoted simply by \(m\). Accordingly,
\[\lambda T\equiv(-1)^{m}(1+r^{\lambda(\lambda-2n)}-(r+1)^{\lambda(\lambda-2n)})B_m\lambda, \Mo{\lambda^{2}}.\]
Dividing by \(\lambda\) and replacing \(r^{\lambda(\lambda-2n)}\) and \((r+1)^{\lambda(\lambda-2n)}\) by the simpler powers \(r^{\lambda-2n}\) and \((r+1)^{\lambda-2n}\), which are congruent to them for the modulus \(\lambda\), gives
\[T\equiv(-1)^{m}(1+r^{\lambda-2n}-(r+1)^{\lambda-2n})B_m, \Mo{\lambda}.\]

The \Name{Bernoulli} number \(B_m\) that occurs here can be simplified further by reducing it to a \Name{Bernoulli} number of the lowest possible index. For this we use the property of the \Name{Bernoulli} numbers that I proved in a short paper (vol. 41, p. \Go{en-f-K38-371}{371} of this journal), namely that
\[\frac{B_n}{n}\equiv\frac{(-1)^{\mu}B_{n+\mu}}{n+\mu}, \Mo{\lambda},\]
for \(\mu=\frac{1}{2}(\lambda-1)\) and for all values of \(n\) that are not multiples of \(\mu\). This congruence immediately gives the more general one
\[\frac{B_n}{n}\equiv\frac{(-1)^{s\mu}B_{n+s\mu}}{n+s\mu}, \Mo{\lambda},\]
\NFolio{K40}{106}which holds for all integral values of \(s\). Setting \(s=2n-1\) in it, we get, for \(m=\frac{1}{2}(\lambda(2n-1)+1)\),
\[B_m\equiv(-1)^{\mu}\frac{B_n}{2n}, \Mo{\lambda}.\]

Using this simpler value of \(B_m\) and bearing in mind that \((-1)^{m+\mu}=(-1)^{n}\), we get
\[T\equiv(-1)^{n}(1+r^{\lambda-2n}-(r+1)^{\lambda-2n})\frac{B_n}{2n}, \Mo{\lambda},\]
and accordingly
\[H\frac{d_0^{\lambda-2n} l\psi_r(e^{v})}{dv^{\lambda-2n}}\equiv(-1)^{n}(1+r^{\lambda-2n}-(r+1)^{\lambda-2n})\frac{B_n}{2n}\frac{d_0^{\lambda-2n} l(f(e^{v})^{H})}{dv^{\lambda-2n}}, \Mo{\lambda}.\]
By virtue of this congruence, the last expression given for \(\operatorname{Ind.} E_n(\alpha)\) becomes
\[\operatorname{Ind.} E_n(\alpha)\equiv(-1)^{n}(\gamma^{2n}-1)\frac{B_n}{4nH}\frac{d_0^{\lambda-2n} l(f(e^{v})^{H})}{dv^{\lambda-2n}}, \Mo{\lambda}.\]

This expression, in which the numbers of cyclotomy no longer occur, and which instead gives the index of the unit \(E_n(\alpha)\) in terms of the complex prime \(f(\alpha)\) itself, to which the sign Ind. is to refer, tells us nothing when \(H\) is a multiple of \(\lambda\). Thus, in applying this formula too, we must exclude those exceptional values of \(\lambda\) for which \(\lambda\) is a factor of the numerator of one of the first \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli} numbers. If \(f(\alpha)\) is an actual complex prime, we simply set \(H=1\). But even if \(f(\alpha)\) is an ideal complex prime, we can give the expression for \(\operatorname{Ind.} E_n(\alpha)\) simply as
\[\operatorname{Ind.} E_n(\alpha)\equiv(-1)^{n}(\gamma^{2n}-1)\frac{B_n}{4n}\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}, \Mo{\lambda},\]
if we stipulate once and for all that when \(f(\alpha)\) is ideal, it is to be expressed as the \(H\)th root of the actual complex number \(f(\alpha)^{H}\).

\Head{\SecMark{17-s2}{§ 2. An Extension of the Theory of Cyclotomy}§ 2.\NL An Extension of the Theory of Cyclotomy.}
In the preceding section we found the indices of \(\lambda\), \(1-\alpha^{k}\), and \(e(\alpha)\) or \(E_n(\alpha)\) when the modulus \(f(\alpha)\) is a prime factor of a non-complex integer prime \(p\) of the form \(\nu\lambda+1\). We must now solve the same problem for the more general case in which \NFolio{K40}{107}the modulus \(f(\alpha)\) is a complex prime belonging to any exponent \(t\) (a divisor of \(\lambda-1\)). Before we can solve this problem, we need an extension of the theory of \emph{cyclotomy}, which I will briefly develop here.

Let \(f(\alpha)\), then, be an ideal complex prime factor of the non-complex prime \(q\), which belongs to the exponent \(t\) (a divisor of \(\lambda-1\)) for the modulus \(\lambda\), so that \(q^{t}\equiv 1, \Mo{\lambda}\), but no lower power of \(q\) is congruent to unity for the modulus \(\lambda\). If such a complex prime \(f(\alpha)\) is taken as modulus, a complete system of residues for this modulus is given by the form
\[a+a_1\alpha+a_2\alpha^{2}+\cdots+a_{t-1}\alpha^{t-1},\]
in which each of the numbers \(a\), \(a_1\), \(a_2\), \(\ldots\), \(a_{t-1}\) can take all integral values from \(0\) to \(q-1\) inclusive. Thus the number of distinct residues is \(q^{t}\), the number of all combinations of the \(q\) values of \(a\) with the \(q\) values of \(a_1\), with the \(q\) values of \(a_2\), and so on. To see that this is true, note, \emph{first}, that every actual complex number \(F(\alpha)\) can be put in the form
\[F(\alpha)=\varphi(\eta)+\alpha\varphi_1(\eta)+\alpha^{2}\varphi_2(\eta)+\cdots+\alpha^{t-1}\varphi_{t-1}(\eta),\]
where \(\varphi(\eta)\), \(\varphi_1(\eta)\), etc., are complex numbers containing only the periods, each of \(t\) terms, formed from the roots \(\alpha\), \(\alpha^{2}\), \(\ldots\), \(\alpha^{\lambda-1}\) (see my paper, vol. 35, p. \Go{en-f-K27-337}{337} of this journal); \emph{second}, that for such a modulus \(f(\alpha)\) these periods, and hence the complex numbers \(\varphi(\eta)\), \(\varphi_1(\eta)\), etc., are always congruent to non-complex integers; and finally, \emph{third}, that a complex number of the form
\[(a-b)+(a_1-b_1)\alpha+(a_2-b_2)\alpha^{2}+\cdots+(a_{t-1}-b_{t-1})\alpha^{t-1}\]
cannot be divisible by \(f(\alpha)\) unless \(a\equiv b\), \(a_1\equiv b_1\), \(a_2\equiv b_2\), \(\ldots\), \(a_{t-1}\equiv b_{t-1}\) all hold for the modulus \(q\).

Further, there are always primitive roots \(g(\alpha)\) for the modulus \(f(\alpha)\), with the property that the different powers of such a primitive root
\[1,g(\alpha), g(\alpha)^{2}, g(\alpha)^{3}, \ldots g(\alpha)^{q^{t}-2} \tag{1.}\]
exhaust all the distinct residues for the modulus \(f(\alpha)\), with the sole exception of the residue \(0\). This assertion can be proved just as easily and by the same method used in elementary number theory to prove the existence of primitive roots for ordinary primes. I therefore omit the proof.

\NFolio{K40}{108}If \(F(\alpha)\) denotes an arbitrary complex number not divisible by the modulus \(f(\alpha)\), then
\[F(\alpha)^{q^{t}-1}\equiv 1, \Mo{f(\alpha)}.\]
Further, if \(g(\alpha)\) is a primitive root, then
\[g(\alpha)^{\frac{1}{2}(q^{t}-1)}\equiv-1,\quad g(\alpha)^{\frac{q^{t}-1}{\lambda}}\equiv\alpha^{k}, \Mo{f(\alpha)},\]
where \(k\) is never congruent to zero for the modulus \(\lambda\). We can always choose the primitive root \(g(\alpha)\), which I will denote below simply by \(g\), so that \(k=1\) and we therefore have
\[g^{\frac{q^{t}-1}{\lambda}}\equiv\alpha, \Mo{f(\alpha)}.\]
Let us stipulate once and for all that the primitive root \(g\) is \emph{always} to be chosen to satisfy this condition. The theorems contained in these congruences are easy to prove by the methods used in the theory of complex numbers, and I think I can omit these proofs as well. Note also that the primitive root \(g\) can never be a non-complex number except in the case \(t=1\), in which the primitive roots for the modulus \(f(\alpha)\) are exactly the same as those of the ordinary prime \(p=N f(\alpha)\).

If \(g^{i}\equiv\varphi(\alpha), \Mo{f(\alpha)}\), then here too \(i\) will be called the index of \(\varphi(\alpha)\) for the \(\Mo{f(\alpha)}\) and will be denoted by \(\operatorname{Ind.}\varphi(\alpha)\). The indices then likewise satisfy the equations
\[\begin{aligned}\operatorname{Ind.}\varphi(\alpha)+\operatorname{Ind.} F(\alpha)&\equiv\operatorname{Ind.}(\varphi(\alpha)F(\alpha)), \Mo{q^{t}-1}\text{ and }\\ n\operatorname{Ind.}\varphi(\alpha)&\equiv\operatorname{Ind.}(\varphi(\alpha)^{n}), \Mo{q^{t}-1}.\end{aligned}\]

With this much in place, I turn to the main subject of this section, the extension of the theory of \emph{cyclotomy}. I start from the complex number \(\psi_r(\alpha)\) of cyclotomy, already defined above, for which the theory of cyclotomy gives the following six expressions:
\[\begin{aligned}\psi_r(\alpha)&=\sum\alpha^{h-(r+1)\operatorname{Ind.}(g^{h}+1)},\\ \psi_r(\alpha)&=\sum\alpha^{h+r\operatorname{Ind.}(g^{h}+1)},\\ \psi_r(\alpha)&=\sum\alpha^{rh-(r+1)\operatorname{Ind.}(g^{h}+1)},\\ \psi_r(\alpha)&=\sum\alpha^{-(r+1)h+r\operatorname{Ind.}(g^{h}+1)},\\ \psi_r(\alpha)&=\sum\alpha^{rh+\operatorname{Ind.}(g^{h}+1)},\\ \psi_r(\alpha)&=\sum\alpha^{-(r+1)h+\operatorname{Ind.}(g^{h}+1)},\end{aligned}\]
\NFolio{K40}{109}where the summation signs extend over the values \(h=0\), \(1\), \(2\), \(\ldots\), \(p-2\), except for the value \(h=\frac{1}{2}(p-1)\), for which we would have \(g^{h}+1\equiv 0, \Mo{p}\).

The extension of the theory of cyclotomy to be carried out here consists in taking the primitive root \(g\) of the prime \(p\) in these expressions for \(\psi_r(\alpha)\) as a primitive root for the complex modulus \(f(\alpha)\), and accordingly referring the sign Ind. to the same modulus \(f(\alpha)\). The sums are then to be taken over the values \(h=0\), \(1\), \(2\), \(3\), \(\ldots\), \(q^{t}-2\), except for the value \(h=\frac{1}{2}(q^{t}-1)\), for which we would have \(g^{h}+1\equiv 0, \Mo{f(\alpha)}\) and consequently \(\operatorname{Ind.}(g^{h}+1)\) would have no meaning. The complex numbers \(\psi_r(\alpha)\), taken in this new sense, will be denoted by \(\Psi_r(\alpha)\) to distinguish them from those of cyclotomy. The six expressions for \(\psi_r(\alpha)\) given above still agree completely when the signs \(g\) and Ind. are understood in this new sense, so that they are all simply different expressions for one and the same complex number. It will therefore suffice to investigate just one of these expressions, and I choose the last. I set, then,
\[\Psi_r(\alpha)=\sum\alpha^{-(r+1)h+\operatorname{Ind.}(g^{h}+1)},\]
where the summation sign extends over the values \(h=0\), \(1\), \(2\), \(3\), \(\ldots\), \(q^{t}-2\), except for \(h=\frac{1}{2}(q^{t}-1)\), and where \(g\) denotes a primitive root for the modulus \(f(\alpha)\) and the sign Ind. also refers to that modulus and that primitive root. The modulus \(f(\alpha)\) itself is a complex ideal prime factor of the ordinary prime \(q\) belonging to the exponent \(t\).

From this definition of the complex number \(\Psi_r(\alpha)\) it follows immediately, first of all, that
\[\Psi_{r+\lambda}(\alpha)=\Psi_r(\alpha),\quad\Psi_{0}(\alpha)=-1,\quad\Psi_{\lambda-1}(\alpha)=-1.\]
Further, putting \(\alpha^{q}\) in place of \(\alpha\) gives
\[\Psi_r(\alpha^{q})=\sum\alpha^{-(r+1)qh+q\operatorname{Ind.}(g^{h}+1)}.\]
But \((g^{h}+1)^{q}\equiv g^{hq}+1\) for the modulus \(q\), and hence also for the modulus \(f(\alpha)\), which is a factor of \(q\). Accordingly, \(q\operatorname{Ind.}(g^{h}+1)\equiv\operatorname{Ind.}(g^{qh}+1), \Mo{(q^{t}-1)}\). If we substitute this in the expression above for \(\Psi_r(\alpha^{q})\) and set \(k\equiv qh, \Mo{(q^{t}-1)}\), then to the values \(h=0\), \(1\), \(2\), \(\ldots\), \(q^{t}-2\), except for \(h=\frac{1}{2}(q^{t}-1)\), correspond exactly the values \(k=0\), \(1\), \(2\), \(3\), \(\ldots\), \(q^{t}-2\), except for \(k=\frac{1}{2}(q^{t}-1)\), though taken in a different order. \NFolio{K40}{110}Thus
\[\Psi_r(\alpha^{q})=\sum\alpha^{-(r+1)k+\operatorname{Ind.}(g^{k}+1)},\]
and hence
\[\Psi_r(\alpha^{q})=\Psi_r(\alpha),\]
from which the more general equation
\[\Psi_r(\alpha^{q^{h}})=\Psi_r(\alpha)\]
follows at once for any value of \(h\). We see from this that the complex number \(\Psi_r(\alpha)\) does not contain the individual roots \(\alpha\), \(\alpha^{2}\), \(\alpha^{3}\), \(\ldots\), \(\alpha^{\lambda-1}\), but only their \emph{periods}, each of \(t\) terms. This is the \emph{first essential fundamental property} of the complex number \(\Psi_r(\alpha)\).

If we multiply the two reciprocal complex numbers \(\Psi_r(\alpha)\) and \(\Psi_r(\alpha^{-1})\) together, their product is expressed by the double sum
\[\Psi_r(\alpha)\Psi_r(\alpha^{-1})=\sum\sum\alpha^{-(r+1)(h-k)+\operatorname{Ind.}(g^{h}+1)-\operatorname{Ind.}(g^{k}+1)},\]
for \(h=0\), \(1\), \(2\), \(3\), \(\ldots\), \(q^{t}-2\) and \(k=0\), \(1\), \(2\), \(\ldots\), \(q^{t}-2\), except for \(h=\frac{1}{2}(q^{t}-1)\) and \(k=\frac{1}{2}(q^{t}-1)\). From this double sum I first separate out all combinations of values of \(h\) and \(k\) for which \(h=k\). There are evidently \(q^{t}-2\) of them, and for these the power of \(\alpha\) under the double summation sign is simply \emph{one}. We therefore have
\[\Psi_r(\alpha)\Psi_r(\alpha^{-1})=q^{t}-2+\sum\sum\alpha^{-(r+1)(h-k)+\operatorname{Ind.}(g^{h}+1)-\operatorname{Ind.}(g^{k}+1)}\]
for all integral values of \(h\) and \(k\) from \(0\) to \(q^{t}-2\) inclusive, except for the values \(\frac{1}{2}(q^{t}-1)\) and the combinations for which \(h=k\). Now transform this double sum by setting
\[g^{k-h}\equiv g^{k'},\quad\frac{g^{k}+1}{g^{h}+1}\equiv g^{h'}, \Mo{f(\alpha)},\]
to get
\[\Psi_r(\alpha)\Psi_r(\alpha^{-1})=q^{t}-2+\sum\sum\alpha^{(r+1)k'-h'}.\]

The summation signs here refer to the different values of \(k'\) and \(h'\), which are to take all values from \(1\) to \(q^{t}-2\) inclusive, except for the combinations for which \(h'=k'\). Indeed, by the congruences expressing the new indeterminates \(k'\) and \(h'\) in terms of the old ones \(k\) and \(h\), each combination of values of \(h\) and \(k\) corresponds to one and only one combination of the indicated values of \(h'\) and \(k'\); and likewise, conversely, any combination of values of \(h'\) and \(k'\) corresponds, under the stated conditions, to one and no more than one of the combinations of values of \(h\) and \(k\). I \NFolio{K40}{111}now make one more small change to this double sum and extend it to include the combinations that give \(h'=k'\). We can do this without affecting the validity of the equation above if we subtract the sum of all the terms corresponding to the combination \(h'=k'\), namely \(\sum\alpha^{rk'}\). We therefore have
\[\Psi_r(\alpha)\Psi_r(\alpha^{-1})=q^{t}-2-\sum\alpha^{rk'}+\sum\sum\alpha^{(r+1)k'-h'},\]
for \(h'=1\), \(2\), \(3\), \(\ldots\), \(q^{t}-2\) and \(k'=1\), \(2\), \(3\), \(\ldots\), \(q^{t}-2\). The values of \(h'\) and \(k'\) are now entirely independent of one another, so we can sum over them separately.

Summing first over \(h'\) gives
\[\sum\alpha^{-h'}=\alpha^{-1}+\alpha^{-2}+\alpha^{-3}+\cdots+\alpha^{-(q^{t}-2)}=-1,\]
and hence
\[\Psi_r(\alpha)\Psi_r(\alpha^{-1})=q^{t}-2-\sum\alpha^{rk'}-\sum\alpha^{(r+1)k'}.\]
If we exclude the two special cases where \(r\equiv 0\) or \(r+1\equiv 0, \Mo{\lambda}\), each of these two sums is again equal to \(-1\), and the final result is
\[\Psi_r(\alpha)\Psi_r(\alpha^{-1})=q^{t}.\]
This is the \emph{second fundamental property} of the complex number \(\Psi_r(\alpha)\), and its analogy with the corresponding property of the complex numbers \(\psi_r(\alpha)\) of cyclotomy is plain.

In the two special cases \(r\equiv 0\) or \(r+1\equiv 0, \Mo{\lambda}\), one of the two sums \(\sum\alpha^{k'r}\) or \(\sum\alpha^{(r+1)k'}\), being made up entirely of \emph{ones}, is always equal to \(q^{t}-2\), and the other to \(-1\). We therefore get
\[\Psi_0(\alpha)\Psi_0(\alpha^{-1})=1,\quad\Psi_{-1}(\alpha)\Psi_{-1}(\alpha^{-1})=1.\]
This agrees with the values \(\Psi_0(\alpha)=-1\) and \(\Psi_{-1}(\alpha)=-1\) given above, which follow immediately from the definition, but tells us nothing new.

By the \emph{first} fundamental property of the complex numbers considered here,
\[\Psi_r(\alpha^{q^{h}})=\Psi_r(\alpha).\]
Now if \(t\) is an \emph{even} number, then, since \(q\) belongs to the exponent \(t\), we have \(q^{t}\equiv 1\) and \(q^{\frac{1}{2}t}\equiv-1, \Mo{\lambda}\). Thus, on setting \(h=\frac{1}{2}t\), we get
\[\Psi_r(\alpha^{-1})=\Psi_r(\alpha),\]
\NFolio{K40}{112}from which, by virtue of the \emph{second} fundamental property of these complex numbers, it follows that
\[\Psi_r(\alpha)=q^{\frac{1}{2}t}.\]
Thus when \(t\) is an \emph{even} number, \(\Psi_r(\alpha)\) is not in fact a complex number but is equal to a power of the ordinary prime \(q\). The main interest of the present investigation therefore lies only in the case where \(t\) is \emph{odd}, in which \(\Psi_r(\alpha)\) is not just apparently but \emph{really} a complex number.

To understand the complex numbers \(\Psi_r(\alpha)\) completely, particularly when \(t\) is \emph{odd}, we still need to decompose them into their complex prime factors, ideal or actual. Since by the \emph{second} fundamental property of these complex numbers the product of two reciprocal numbers equals a power of \(q\), these can only be the ideal prime factors of \(q\), that is, the prime factors \(f(\alpha)\), \(f(\alpha^{\gamma})\), \(f(\alpha^{\gamma^{2}})\), \(\ldots\), etc. As is well known, since \(q\) belongs to the exponent \(t\), these are equal in sets of \(t\), so that there are only \(\frac{\lambda-1}{t}\) essentially different prime factors. If we set \(\frac{\lambda-1}{t}=\tau\) (which will be the meaning of the letter \(\tau\) everywhere below), we can take these to be the prime factors
\[f(\alpha), f(\alpha^{\gamma}), f(\alpha^{\gamma^{2}}), \ldots f(\alpha^{\gamma^{\tau-1}}).\]
We therefore have
\[\Psi_r(\alpha)=E(\alpha)f(\alpha)^{m}\cdot f(\alpha^{\gamma})^{m_1}\ldots f(\alpha^{\gamma^{\tau-1}})^{m_{\tau-1}},\]
where \(E(\alpha)\) is a \emph{unit} and \(m\), \(m_1\), \(\ldots\), \(m_{\tau-1}\) are the exponents still to be determined, which tell us how many times \(\Psi_r(\alpha)\) contains each of the different prime factors of \(q\).

By means of the second fundamental property of the complex number \(\Psi_r(\alpha)\) we can at once express one half of these exponents in terms of the other. For if, as assumed here, \(t\) is an \emph{odd} number, then \(\tau\) is an \emph{even} number, since \(\lambda-1=t\tau\). If we replace \(\alpha\) by \(\alpha^{-1}\) and bear in mind that \(f(\alpha^{\gamma^{h}})=f(\alpha^{\gamma^{h+\tau}})=f(\alpha^{\gamma^{h+2\tau}})\), etc., we get
\[\Psi_r(\alpha^{-1})=E(\alpha^{-1})\cdot f(\alpha)^{m_{\frac{1}{2}\tau}}\cdot f(\alpha^{\gamma})^{m_{\frac{1}{2}\tau+1}}\ldots f(\alpha^{\gamma^{\tau-1}})^{m_{\frac{1}{2}\tau-1}}.\]
Multiplying this expression by the preceding one and using the equation \(\Psi_r(\alpha)\Psi_r(\alpha^{-1})=q^{t}\) gives the following equations for the exponents \(m\), \(m_1\), \(m_2\), \(\ldots\), \(m_{\tau-1}\):
\[m+m_{\frac{1}{2}\tau}=t, m_1+m_{\frac{1}{2}\tau+1}=t, \ldots m_{\frac{1}{2}\tau-1}+m_{\tau-1}=t.\]
\NFolio{K40}{113}Thus the sum of any two of these exponents whose subscripts differ by \(\frac{1}{2}\tau\) is always equal to \(t\).

Finding these exponents in full is somewhat laborious, but leads, as we will see, to a fairly simple and very elegant result. For this we need congruences whose modulus is a power of the complex prime \(f(\alpha)\), and the main point is to replace the root \(\alpha\) by a power of the primitive root \(g\) to which it is congruent for the modulus \(f(\alpha)^{n}\). This is done as follows. If for brevity we set \(\nu=\frac{q^{t}-1}{\lambda}\) (which will be the meaning of the letter \(\nu\) everywhere below), then, as shown above,
\[g^{\nu}\equiv\alpha, \Mo{f(\alpha)},\]
or, if we write this congruence as an equation,
\[g^{\nu}=\alpha+wf(\alpha).\]
Raising this to the power \(q\) gives
\[g^{\nu q}=\alpha^{q}+q\alpha^{q-1}wf(\alpha)+\frac{q(q-1)}{1\cdot 2}\alpha^{q-2}w^{2}f(\alpha)^{2}+\cdots,\]
and, since \(q\) contains the prime factor \(f(\alpha)\) once,
\[g^{\nu q}\equiv\alpha^{q}, \Mo{f(\alpha)^{2}}.\]
Continuing in the same way, we find that in general, for every value of \(k\), the congruence
\[g^{\nu q^{k}}\equiv\alpha^{q^{k}}, \Mo{f(\alpha)^{k+1}}\]
holds. If we take \(k\) to be a multiple of \(t\), then, since \(q^{nt}\equiv 1, \Mo{\lambda}\), it follows that
\[g^{\nu q^{nt}}\equiv\alpha, \Mo{f(\alpha)^{nt+1}},\]
where \(n\) is an arbitrary positive integer.

Having made these preparations, I replace \(\alpha\) by \(\alpha^{\gamma^{-i}}\) in the original expression defining \(\Psi_r(\alpha)\). Then
\[\Psi_r(\alpha^{\gamma^{-i}})=\sum\alpha^{-(r+1)\gamma^{-i}h+\gamma^{-i}\operatorname{Ind.}(g^{h}+1)}.\]
Further, set \(r+1\equiv\gamma^{\varrho}, \Mo{\lambda}\), so that \((r+1)\gamma^{-i}\equiv\gamma^{\varrho-i}\). If again \(\gamma_k\) denotes the least positive residue of \(\gamma^{k}\) for the modulus \(\lambda\), then \((r+1)\gamma^{-i}\equiv\gamma_{\varrho-i}\) and \(\gamma^{-i}\equiv\gamma_{-i}, \Mo{\lambda}\). Finally, put \(\operatorname{Ind.}(g^{hq^{nt}}+1)\) in place of \(\operatorname{Ind.}(g^{h}+1)\); the two mean exactly the same thing, since \(g^{q^{nt}}\equiv g\) for the modulus \(f(\alpha)\). This gives
\[\Psi_r(\alpha^{\gamma^{-i}})=\sum\alpha^{-\gamma_{\varrho-i}h+\gamma_{-i}\operatorname{Ind.}(g^{hq^{nt}}+1)}.\]

\NFolio{K40}{114}Applying the congruence \(g^{\nu q^{nt}}\equiv\alpha, \Mo{f(\alpha)^{nt+1}}\) now turns this equation into the congruence
\[\Psi_r(\alpha^{\gamma^{-i}})\equiv\sum g^{-\gamma_{\varrho-i}\nu q^{nt}h}\cdot g^{\gamma_{-i}\nu q^{nt}\operatorname{Ind.}(g^{hq^{nt}}+1)}, \Mo{f(\alpha)^{nt+1}}.\]
But
\[g^{\operatorname{Ind.}(g^{hq^{nt}}+1)}\equiv g^{hq^{nt}}+1, \Mo{f(\alpha)},\]
from which it follows that
\[g^{q^{nt}\operatorname{Ind.}(g^{hq^{nt}}+1)}\equiv(g^{hq^{nt}}+1)^{q^{nt}}, \Mo{f(\alpha)^{nt+1}},\]
and hence
\[\Psi_r(\alpha^{\gamma^{-i}})\equiv\sum g^{-\gamma_{\varrho-i}\nu q^{nt}h}(g^{hq^{nt}}+1)^{\gamma_{-i}\nu q^{nt}}, \Mo{f(\alpha)^{nt+1}}.\]
The summation sign extends over the values \(0\), \(1\), \(2\), \(\ldots\), \(q^{t}-2\) of \(h\), and here it is no longer necessary to exclude the value \(h=\frac{1}{2}(q^{t}-1)\), because for this value the expression under the summation sign is congruent to zero for the \(\Mo{f(\alpha)^{nt+1}}\).

We now expand the power of the binomial \(g^{hq^{nt}}+1\) under the summation sign by the binomial theorem. Denoting the product of the numbers \(1\cdot 2\cdot 3\cdot 4\ldots m\) by \(\Pi(m)\), we get the resulting double sum in the form
\[\Psi_r(\alpha^{\gamma^{-i}})\equiv\sum\sum\frac{\Pi(\gamma_{-i}\nu q^{nt})}{\Pi(k)\Pi(\gamma_{-i}\nu q^{nt}-k)}g^{(-\gamma_{\varrho-i}\nu+k)hq^{nt}}, \Mo{f(\alpha)^{nt+1}},\]
for \(h=0\), \(1\), \(2\), \(3\), \(\ldots\), \(q^{t}-2\) and \(k=0\), \(1\), \(2\), \(3\), \(\ldots\), \(\gamma_{-i}\nu q^{nt}\). If we set \(-\gamma_{\varrho-i}\nu+k=l\) for a moment and sum over \(h\), we have in general
\[\sum g^{lhq^{nt}}=\frac{1-g^{l(q^{t}-1)q^{nt}}}{1-g^{lq^{nt}}},\]
which is always congruent to zero for the modulus \(f(\alpha)^{nt+1}\) except when \(l\) is a multiple of \(q^{t}-1\). Let, then,
\[l=-\gamma_{\varrho-i}\nu+k=s(q^{t}-1)=s\lambda\nu.\]
We have
\[\Psi_r(\alpha^{\gamma^{-i}})\equiv\sum\frac{(q^{t}-1)\Pi(\gamma_{-i}\nu q^{nt})}{\Pi(\gamma_{\varrho-i}\nu+s\lambda\nu)\Pi(\gamma_{-i}\nu q^{nt}-\gamma_{\varrho-i}\nu-s\lambda\nu)}, \Mo{f(\alpha)^{nt+1}},\]
where the summation sign extends over all integral values of \(s\) for which neither \(\gamma_{\varrho-i}\nu+s\lambda\nu\) nor \(\gamma_{-i}\nu q^{nt}-\gamma_{\varrho-i}\nu-s\lambda\nu\) is negative. Finally, if we also set \(s=\frac{\gamma_{\varrho-i}(q^{nt}-1)}{\lambda}-z\) and replace \(\alpha\) by \(\alpha^{\gamma^{i}}\), we get
\[\Psi_r(\alpha)\equiv\sum\frac{(q^{t}-1)\Pi(\gamma_{-i}\nu q^{nt})}{\Pi(\gamma_{\varrho-i}\nu q^{nt}-\lambda\nu z)\Pi((\gamma_{-i}-\gamma_{\varrho-i})\nu q^{nt}+\lambda\nu z)},\]
\NFolio{K40}{115}for the modulus \(f(\alpha^{\gamma^{i}})^{nt+1}\), where the summation sign extends over all integral values of \(z\) for which neither \(\gamma_{\varrho-i}q^{nt}-\lambda z\) nor \((\gamma_{-i}-\gamma_{\varrho-i})q^{nt}+\lambda z\) is negative.

In this congruence \(n\) can be taken as large as we please. The congruence thus reduces the question of how many times \(\Psi_r(\alpha)\) contains the complex prime factor \(f(\alpha^{\gamma^{i}})\) to that of how many times the sum, which \(\Psi_r(\alpha)\) is congruent to and which is a non-complex number, contains the factor \(q\). For it is clear that, if \(n\) is taken sufficiently large, the sum must contain the factor \(q\) exactly as many times as \(\Psi_r(\alpha)\) contains the factor \(f(\alpha^{\gamma^{i}})\), which is a prime factor of \(q\) and whose \((nt+1)\)st power is the modulus of this congruence.

For this purpose I will first prove that, on the assumption that \(\gamma_{-i}-\gamma_{\varrho-i}\) is positive, of all the terms of this sum, the one corresponding to the value \(z=0\) contains the lowest power of \(q\) as a factor, in the sense that every other term must contain a higher power of \(q\) as a factor. The question of how many times the whole sum contains the factor \(q\) will then reduce to finding how many times the single term corresponding to the value \(z=0\) contains the factor \(q\).

I use here the following theorem, which, if not already known, is at least easy to prove:

\Sp{Theorem}: If \(q\) is a prime and the number \(A\) is put in the form
\[A=a+a_1q+a_2q^{2}+\cdots+a_{k-1}q^{k-1},\]
in such a way that the numbers \(a\), \(a_1\), \(a_2\), \(\ldots\), \(a_{k-1}\) are non-negative and all less than \(q\) (which is nothing other than the number \(A\) written in the base-\(q\) numeral system), then the number of factors \(q\) contained in the product
\[1\cdot 2\cdot 3\cdot 4\ldots A=\Pi(A)\]
is equal to
\[\frac{A-(a+a_1+a_2+\cdots+a_{k-1})}{q-1}.\]

With this theorem we can now find as follows how many times the factor \(q\) is contained in the binomial coefficient \(\frac{\Pi(A+B)}{\Pi(A)\Pi(B)}\). Give both numbers \(A\) and \(B\) this form, namely \NFolio{K40}{116}\[\begin{aligned}A&=a+a_1q+a_2q^{2}+\cdots+a_{k-1}q^{k-1}\text{ and }\\ B&=b+b_1q+b_2q^{2}+\cdots+b_{k-1}q^{k-1},\end{aligned}\]
so that the numbers \(a\), \(a_1\), \(a_2\), \(\ldots\), \(a_{k-1}\), \(b\), \(b_1\), \(b_2\), \(\ldots\), \(b_{k-1}\) are all less than \(q\) and non-negative, and form the following series of equations:
\[\begin{array}{rcl}a+b&=&\varepsilon q+c,\\ \varepsilon+a_1+b_1&=&\varepsilon_1q+c_1,\\ \varepsilon_1+a_2+b_2&=&\varepsilon_2q+c_2,\\ \hdotsfor{3}\\ \varepsilon_{k-2}+a_{k-1}+b_{k-1}&=&\varepsilon_{k-1}q+c_{k-1}.\end{array}\]
In these, the numbers \(c\), \(c_1\), \(c_2\), \(\ldots\), \(c_{k-1}\) are to satisfy the same condition of being non-negative and less than \(q\), so that the numbers \(\varepsilon\), \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_{k-1}\) can take only the values \emph{zero} or \emph{one}. Multiply the first equation by \(1\), the second by \(q\), the third by \(q^{2}\), and so on, then add them all to get
\[A+B=c+c_1q+c_2q^{2}+\cdots+c_{k-1}q^{k-1}+\varepsilon_{k-1}q^{k}.\]

Let \(N\) denote the number of times the binomial coefficient \(\frac{\Pi(A+B)}{\Pi(A)\Pi(B)}\) contains the factor \(q\). Then by the theorem above,
\[\begin{aligned}N=\frac{A+B-(c+c_1+\cdots+c_{k-1}+\varepsilon_{k-1})}{q-1}&-\frac{(A-(a+a_1+\cdots+a_{k-1}))}{q-1}\\ &-\frac{(B-(b+b_1+\cdots+b_{k-1}))}{q-1},\end{aligned}\]
or, more simply,
\[N=\frac{a+a_1+\cdots+a_{k-1}+b+b_1+\cdots+b_{k-1}-c-c_1-\cdots-c_{k-1}-\varepsilon_{k-1}}{q-1}.\]
Since adding the equations of the system we set up gives
\[\begin{gathered}a+a_1+\cdots+a_{k-1}+b+b_1+\cdots+b_{k-1}-c-c_1-\cdots-c_{k-1}-\varepsilon_{k-1}\\ =(q-1)(\varepsilon+\varepsilon_1+\varepsilon_2+\cdots+\varepsilon_{k-1})\end{gathered},\]
we get
\[N=\varepsilon+\varepsilon_1+\varepsilon_2+\cdots+\varepsilon_{k-1}.\]

To apply this to the sum to which \(\Psi_r(\alpha)\) is congruent and whose individual terms are binomial coefficients, set
\[\begin{gathered}A=\gamma_{\varrho-i}\nu q^{nt}-\lambda\nu z,\quad B=(\gamma_{-i}-\gamma_{\varrho-i})\nu q^{nt}+\lambda\nu z,\\ A+B=\gamma_{-i}\nu q^{nt}.\end{gathered}\]
Then
\[\gamma_{-i}\nu q^{nt}=c+c_1q+c_2q^{2}+\cdots+c_{k-1}q^{k-1}+\varepsilon_{k-1}q^{k},\]
\NFolio{K40}{117}from which we see that the numbers \(c\), \(c_1\), \(c_2\), \(\ldots\), through \(c_{nt-1}\) inclusive, must be \emph{zero}. If we also have \(a=a_1=a_2=\ldots=a_{nt-1}=0\) and \(b=b_1=b_2=\ldots=b_{nt-1}=0\), it follows from the system of equations connecting the numbers \(a\), \(b\), \(c\), and \(\varepsilon\) that the numbers \(\varepsilon\), \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_{nt-1}\) are also \emph{zero}. These choices do not in general change the values of any of the remaining numbers \(\varepsilon_{nt}\), \(\varepsilon_{nt+1}\), \(\ldots\), \(\varepsilon_{k-1}\) either. Only in the very special case in which, in the equation
\[\varepsilon_{nt-1}+a_{nt}+b_{nt}=\varepsilon_{nt}q+c_{nt},\]
we had \(a_{nt}+b_{nt}=q-1\) would \(\varepsilon_{nt}\) depend on \(\varepsilon_{nt-1}\), since if \(\varepsilon_{nt-1}\) were not \emph{zero} but \emph{one}, then \(\varepsilon_{nt}\) too would take the value \emph{one} rather than \emph{zero}. Other choices than those assumed for \(\varepsilon\), \(\varepsilon_1\), \(\varepsilon_2\), \(\ldots\), \(\varepsilon_{nt-1}\) can therefore in a special case \emph{increase} the values of the numbers that follow, but can never \emph{decrease} them. Thus for the terms of the sum of binomial coefficients under investigation for which the conditions \(a=a_1=a_2=\cdots=a_{nt-1}=0\) and \(b=b_1=b_2=\cdots=b_{nt-1}=0\) are satisfied, the total sum of all the \(\varepsilon\), namely \(\varepsilon+\varepsilon_1+\cdots+\varepsilon_{k-1}\), must necessarily be smaller than for all the others. That is, the number of factors \(q\) in such terms must necessarily be smaller than the number in any other term of the sum.

By virtue of the conditions \(a=a_1=\cdots=a_{nt-1}=0\) and \(b=b_1=\cdots=b_{nt-1}=0\), we have
\[\begin{aligned}\gamma_{\varrho-i}\nu q^{nt}-\lambda\nu z&=q^{nt}(a_{nt}+a_{nt+1}q+\cdots+a_{k-1}q^{k-nt-1})\text{ and }\\ (\gamma_{-i}-\gamma_{\varrho-i})\nu q^{nt}+\lambda\nu z&=q^{nt}(b_{nt}+b_{nt+1}q+\cdots+b_{k-1}q^{k-nt-1}),\end{aligned}\]
from which it follows that \(z\) must be divisible by \(q^{nt}\). If we therefore set \(z=q^{nt}z'\) and note that \(\gamma_{\varrho-i}<\lambda\) and, by the assumption above, \(\gamma_{-i}-\gamma_{\varrho-i}\) is positive and also \(<\lambda\), then the conditions that neither \(\gamma_{\varrho-i}q^{nt}-\lambda z\) nor \((\gamma_{-i}-\gamma_{\varrho-i})q^{nt}+\lambda z\) may be negative show that \(z'=0\), and hence \(z=0\), is the only value of \(z\) satisfying these conditions. Further, since every other term of the sum under investigation contains the factor \(q\) more often than the term belonging to the value \(z=0\), the whole sum must contain the factor \(q\) exactly as often as this one term. Thus, finally, the complex number \(\Psi_r(\alpha)\) contains the complex factor \(f(\alpha^{\gamma^{i}})\) exactly as many times as the binomial coefficient \NFolio{K40}{118}\[\frac{\Pi(\gamma_{-i}\nu q^{nt})}{\Pi(\gamma_{\varrho-i}\nu q^{nt})\Pi((\gamma_{-i}-\gamma_{\varrho-i})\nu q^{nt})}\]
contains the factor \(q\).

To find this number by means of the theorem above, I put the number \(\gamma_h\nu\), in which \(\nu=\frac{q^{t}-1}{\lambda}\), in the form
\[\gamma_h\nu=d+d_1q+d_2q^{2}+\cdots+d_{t-1}q^{t-1},\]
where \(d\), \(d_1\), \(\ldots\), \(d_{t-1}\) are all less than \(q\) and non-negative. The number of factors \(q\) contained in the product \(\Pi(\gamma_h\nu q^{nt})\) is then equal to
\[\frac{\gamma_h\nu q^{nt}-(d+d_1+d_2+\cdots+d_{t-1})}{q-1}.\]
Multiplying the expression for \(\gamma_h\nu\) by \(\lambda\) gives
\[\gamma_hq^{t}=\gamma_h+\lambda d+\lambda d_1q+\lambda d_2q^{2}+\cdots+\lambda d_{t-1}q^{t-1}.\]

It follows first of all that \(\gamma_h+\lambda d\) is divisible by \(q\). If we set \(\gamma_h+\lambda d=\delta q\), it follows in turn that \(\delta+\lambda d_1\) must also be divisible by \(q\), and so on. We therefore get the following series of equations:
\[\begin{array}{rcl}\gamma_h+\lambda d&=&\delta q,\\ \delta+\lambda d_1&=&\delta_1q,\\ \delta_1+\lambda d_2&=&\delta_2q,\\ \hdotsfor{3}\\ \delta_{t-2}+\lambda d_{t-1}&=&\delta_{t-1}q,\end{array}\]
in which the numbers \(\delta\), \(\delta_1\), \(\delta_2\), \(\ldots\), \(\delta_{t-1}\) must all be less than \(\lambda\) and positive. Turn these equations into congruences for the modulus \(\lambda\) and replace \(q\) by a power of the primitive root \(\gamma\). Since \(q\) belongs to the exponent \(t\) and \(\tau=\frac{\lambda-1}{t}\), we must have \(q\equiv\gamma^{m\tau}\), with \(m\) relatively prime to \(t\). We then get
\[\gamma^{h}\equiv\delta\gamma^{m\tau},\quad\delta\equiv\delta_1\gamma^{m\tau}, \ldots \delta_{t-2}\equiv\delta_{t-1}\gamma^{m\tau},\]
and hence
\[\delta\equiv\gamma^{h-m\tau}, \delta_1\equiv\gamma^{h-2m\tau}, \ldots \delta_{t-1}\equiv\gamma^{h}.\]
Since all these numbers are positive and less than \(\lambda\),
\[\delta=\gamma_{h-m\tau}, \delta_1=\gamma_{h-2m\tau}, \ldots \delta_{t-1}=\gamma_h.\]
If we add all the equations that determine the numbers \(d\), \(d_1\), \(\ldots\), \(d_{t-1}\) in terms of \(\delta\), \(\delta_1\), \(\ldots\), \(\delta_{t-1}\), and substitute the values we have found for the latter, we get
\[\lambda(d+d_1+\cdots+d_{t-1})=(q-1)(\gamma_{h-m\tau}+\gamma_{h-2m\tau}+\cdots+\gamma_h).\]

\NFolio{K40}{119}The sequence of residues forming a period
\[\gamma_{h-m\tau}+\gamma_{h-2m\tau}+\gamma_{h-3m\tau}+\cdots+\gamma_{h-tm\tau}\]
is, since \(m\) is relatively prime to \(t\), the same as
\[\gamma_h+\gamma_{h+\tau}+\gamma_{h+2\tau}+\cdots+\gamma_{h+(t-1)\tau}.\]
if we disregard the particular order of the terms. As is well known, this sum is always divisible by \(\lambda\) except when \(t=1\), so I will denote it by \(\lambda S_h\), with
\[\lambda S_h=\gamma_h+\gamma_{h+\tau}+\gamma_{h+2\tau}+\cdots+\gamma_{h+(t-1)\tau}.\]
The preceding equation then gives
\[d+d_1+d_2+\cdots+d_{t-1}=(q-1)S_h,\]
and the number of factors \(q\) in the product \(\Pi(\gamma_h\nu q^{nt})\) is expressed by
\[\frac{\gamma_h\nu q^{nt}}{q-1}-S_h.\]
Now set \(\gamma_{-i}-\gamma_{\varrho-i}\), which by assumption is positive and is necessarily less than \(\lambda\), equal to \(\gamma_\sigma\), and take in turn \(h=-i\), \(h=\varrho-i\), and \(h=\sigma\). We then get, for the number of factors \(q\) in the binomial coefficient
\[\frac{\Pi(\gamma_{-i}\nu q^{nt})}{\Pi(\gamma_{\varrho-i}\nu q^{nt})\Pi((\gamma_{-i}-\gamma_{\varrho-i})\nu q^{nt})},\]
the value
\[S_{\varrho-i}+S_\sigma-S_{-i}.\]

By what was proved above, this is exactly how many times the complex number \(\Psi_r(\alpha)\) contains the complex prime factor \(f(\alpha^{\gamma^{i}})\). That is, in the expression
\[\Psi_r(\alpha)=E(\alpha)f(\alpha)^{m}f(\alpha^{\gamma})^{m_1}\ldots f(\alpha^{\gamma^{\tau-1}})^{m_{\tau-1}},\]
those exponents \(m_i\) for which \(\gamma_{-i}-\gamma_{\varrho-i}\) is a positive number are determined by the equation
\[m_i=S_{\varrho-i}+S_\sigma-S_{-i}.\]

From the equation \(\gamma_{-i}-\gamma_{\varrho-i}=\gamma_\sigma\) we get the congruence \(\gamma^{-i}-\gamma^{\varrho-i}\equiv\gamma^{\sigma}\), or \(1-\gamma^{\varrho}\equiv\gamma^{\sigma+i}, \Mo{\lambda}\). Since \(\gamma^{\varrho}\equiv r+1\), it follows further that \(-r\equiv\gamma^{\sigma+i}\), or \(r\equiv\gamma^{\sigma+i-\mu}\). Thus \(\sigma+i-\mu\equiv\operatorname{ind.} r\), or \(\sigma\equiv\mu-i+\operatorname{ind.} r, \Mo{\lambda-1}\), if the sign ind., as above, refers to the \(\Mo{\lambda}\) and its primitive root \(\gamma\). Since likewise \(\varrho\equiv\operatorname{ind.}(r+1)\), we have
\[m_i=S_{-i+\operatorname{ind.}(r+1)}+S_{-i+\mu+\operatorname{ind.} r}-S_{-i}.\]

\NFolio{K40}{120}But the numbers denoted by \(S_h\), as is well known, have the property that \(S_{h+\mu}=t-S_h\). The expression for \(m_i\) can thus also be given either of the following two forms:
\[m_i=t-S_{-i}-S_{-i+\operatorname{ind.} r}+S_{-i+\operatorname{ind.}(r+1)},\]
or
\[m_i=S_{\mu-i}+S_{\mu-i+\operatorname{ind.} r}-S_{\mu-i+\operatorname{ind.}(r+1)}.\]

It is now not hard to show that the formula for the exponents \(m_i\), which has so far been proved only for those values of \(i\) for which \(\gamma_{-i}-\gamma_{\varrho-i}\) is positive, remains valid for all other values of \(i\) as well.

From the equation \(\gamma_{\mu+h}=\lambda-\gamma_h\) it follows that
\[\gamma_{-i}-\gamma_{\varrho-i}=-(\gamma_{-i-\mu}-\gamma_{\varrho-i-\mu}).\]
So if \(i\) has a value that fails to satisfy the condition that \(\gamma_{-i}-\gamma_{\varrho-i}\) be positive, the value \(i+\mu\) always satisfies it instead. Further, since \(m_i=m_{i+\tau}=m_{i+2\tau}\) etc. and \(t\cdot \frac{1}{2}\tau=\mu=\frac{1}{2}(\lambda-1)\), the result found above, that \(m_i+m_{i+\frac{1}{2}\tau}=t\), can also be written as \(m_i+m_{i+\mu}=t\). Now let \(i\) be a number that fails to satisfy the condition above. Then \(\mu+i\) is a number for which the expression found for \(m_{i+\mu}\) is correct. But if we substitute this expression into the equation \(m_i=t-m_{i+\mu}\), the relation \(S_{h+\mu}=t-S_h\) gives the same expression for \(m_i\) again. It is therefore correct for all values of \(i\).

The decomposition of the complex number \(\Psi_r(\alpha)\) into its complex prime factors, all of which are complex prime factors of \(q\), is therefore given by the following formula:
\[\Psi_r(\alpha)=E(\alpha)f(\alpha)^{m}f(\alpha^{\gamma})^{m_1}f(\alpha^{\gamma^{2}})^{m_2}\ldots f(\alpha^{\gamma^{\tau-1}})^{m_{\tau-1}}.\]
Here \(E(\alpha)\) is a complex unit and \(f(\alpha)\) is a complex ideal prime factor of the prime \(q\), which belongs to the exponent \(t\) for the modulus \(\lambda\); further, \(\tau=\frac{\lambda-1}{t}\) and
\[\begin{aligned}m_i&=S_{\mu-i}+S_{\mu-i+\operatorname{ind.} r}-S_{\mu-i+\operatorname{ind.}(r+1)}\text{ and }\\ \lambda S_h&=\gamma_h+\gamma_{h+\tau}+\gamma_{h+2\tau}+\cdots+\gamma_{h+(t-1)\tau}.\end{aligned}\]

The complex unit \(E(\alpha)\) that occurs as a factor in this expression must remain undetermined as long as the complex prime factor \(f(\alpha)\), which in general will be ideal, is not specified more closely. But suppose we raise this expression to the \(H\)th power, \NFolio{K40}{121}where \(H\) is to be the exponent of the power for which \(f(\alpha)^{H}\) becomes an actual complex number. We can always write that power so that it contains not the individual roots \(\alpha\), \(\alpha^{2}\), \(\ldots\) \(\alpha^{\lambda-1}\) but only their periods, namely the \(\tau\) periods of \(t\) terms each. Then, since \(\Psi_r(\alpha)\) too contains only these periods, as was proved above, the unit \(E(\alpha)\) must likewise be composed only of these periods. It follows further from the equation \(\Psi_r(\alpha)\Psi_r(\alpha^{-1})=q^{t}\) that we must have \(E(\alpha)E(\alpha^{-1})=1\). By a known property of all units, \(E(\alpha)\) can therefore only be equal to \(\pm\alpha^{k}\). But since \(E(\alpha)\) cannot contain such an individual root \(\alpha^{k}\), it follows finally that \(E(\alpha)=\pm 1\), provided, that is, that \(f(\alpha)^{H}\) is written as an actual complex number containing only the periods. We will call this decomposition of the complex number \(\Psi_r(\alpha)\) its \emph{third fundamental property}.

Finally, I note that for \(t=1\) this expression of the complex number \(\Psi_r(\alpha)\) in terms of its prime factors gives the corresponding expression for the cyclotomic number \(\psi_r(\alpha)\), which I used in the preceding section of this paper and gave first in the program of the University of \emph{Breslau} for the jubilee of the University of \emph{Königsberg} in 1844, and later in this journal (vol. 35, p. \Go{en-f-K27-362}{362}). In the same place (p. \Go{en-f-K27-364}{364}) one will also find an application of the complex number \(\Psi_r(\alpha)\). At that time I knew only its decomposition into prime factors and that it was an actual complex number; I did not yet know the expression
\[\Psi_r(\alpha)=\sum\alpha^{-(r+1)h+\operatorname{Ind.}(g^{h}+1)},\]
which corresponds exactly to the complex cyclotomic number \(\psi_r(\alpha)\) and which I have taken as the basis of the present investigation.

\Head{\SecMark{17-s3}{§ 3. Derivation of the Indices of Complex Units and of the Numbers λ and 1-α\string^k, with a Complex Prime Belonging to an Arbitrary Exponent as Modulus}§ 3.\NL Derivation of the Indices of Complex Units and of the Numbers \(\lambda\) and \(1-\alpha^{k}\), with a Complex Prime Belonging to an Arbitrary Exponent as Modulus.}
With the properties of the complex number \(\Psi_r(\alpha)\) developed in the preceding section, we can now find the indices of the complex units and of the numbers \(\lambda\) and \(1-\alpha^{k}\) also when the modulus \(f(\alpha)\) to which the indices refer is a \emph{complex} \NFolio{K40}{122}\emph{ideal prime factor} of a \emph{non-complex} prime \(q\) belonging to the exponent \(t\). The expressions for these indices correspond exactly to those found in the first section for the special case \(t=1\), particularly to the last two. I therefore go straight to the \((\lambda-2n)\)th derivative of the logarithm of the complex number \(\Psi_r(\alpha)\), with the root \(\alpha\) replaced by the variable exponential \(e^{v}\), at the value \(v=0\).

Let
\[\Psi_r(e^{v})=\sum e^{v(-(r+1)h+\operatorname{Ind.}(g^{h}+1))}\]
for \(h=0\), \(1\), \(2\), \(\ldots\) \(q^{t}-2\), with \(h=\frac{1}{2}(q^{t}-1)\) excluded. Then first of all
\[\frac{d^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}=\frac{d^{\lambda-2n-1}\Big(\frac{d\Psi_r(e^{v})}{dv}\cdot\frac{1}{\Psi_r(e^{v})}\Big)}{dv^{\lambda-2n-1}},\]
and if, to shorten the notation for a moment, we set \(\lambda-2n-1=m\) and \(\frac{1}{\Psi_r(e^{v})}=U\), the rule for differentiating a product of two factors gives
\[\frac{d^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}=\frac{d^{m+1}\Psi_r(e^{v})}{dv^{m+1}}U+\frac{m}{1}\frac{d^{m}\Psi_r(e^{v})}{dv^{m}}\frac{dU}{dv}+\cdots.\]
Now use the \emph{second} fundamental property of the complex number \(\Psi_r(\alpha)\), namely that \(\Psi_r(\alpha)\Psi_r(\alpha^{-1})=q^{t}\). This gives the following equation, valid for any value of the variable \(v\):
\[\Psi_r(e^{v})\Psi_r(e^{-v})=q^{t}+V\cdot W,\]
where \(V=1+e^{v}+e^{2v}+\cdots+ e^{(\lambda-1)v}\) and \(W\) is a polynomial in \(e^{v}\). It follows that
\[\Psi_r(e^{-v})=\frac{q^{t}+VW}{\Psi_r(e^{v})}=(q^{t}+VW)U,\]
and on taking the \(i\)th derivative we have
\[\frac{d^{i}\Psi_r(e^{-v})}{dv^{i}}=\frac{d^{i}U}{dv^{i}}(q^{t}+VW)+\frac{i}{1}\frac{d^{i-1}U}{dv^{i-1}}\frac{d(VW)}{dv}+\cdots.\]

If we now set \(v=0\) and turn this equation into a congruence for the modulus \(\lambda\), then \(V\) and all its derivatives through the \((\lambda-2)\)nd vanish because they are divisible by \(\lambda\). Noting also that \(q^{t}\equiv 1, \Mo{\lambda}\), we get
\[\frac{d_0^{i}\Psi_r(e^{-v})}{dv^{i}}\equiv\frac{d_0^{i}U}{dv^{i}}, \Mo{\lambda}\]
\NFolio{K40}{123}for all the values \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\) of \(i\), or, what amounts to the same thing,
\[\frac{d_0^{i}U}{dv^{i}}\equiv(-1)^{i}\frac{d_0^{i}\Psi_r(e^{v})}{dv^{i}}\equiv(-1)^{i}\mathrm{D}_i, \Mo{\lambda},\]
where, for brevity, \(\mathrm{D}_i\) denotes the \(i\)th derivative of \(\Psi_r(e^{v})\) at \(v=0\). The expression above for the \((\lambda-2n)\)th derivative of \(l\Psi_r(e^{v})\) therefore takes the following form at \(v=0\):
\[\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\equiv\mathrm{D}_{m+1}\mathrm{D}_0-\frac{m}{1}\mathrm{D}_m\mathrm{D}_1+\frac{m(m-1)}{1\cdot 2}\mathrm{D}_{m-1}\mathrm{D}_2-\cdots, \Mo{\lambda}.\]

Differentiating the expression given above for \(\Psi_r(e^{v})\), we now get, at \(v=0\),
\[\mathrm{D}_i=\sum(-(r+1)h+\operatorname{Ind.}(g^{h}+1))^{i}\]
for \(h=0\), \(1\), \(2\), \(\ldots\) \(q^{t}-2\), with \(h=\frac{1}{2}(q^{t}-1)\) excluded. If, for brevity, we set for a moment
\[-(r+1)h+\operatorname{Ind.}(g^{h}+1)=C_h\text{ and }-(r+1)k+\operatorname{Ind.}(g^{k}+1)=C_k,\]
we get
\[\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\equiv\sum\sum\left(C_h^{m+1}C_k^{0}-\frac{m}{1}C_h^{m}C_k+\frac{m(m-1)}{1\cdot 2}C_h^{m-1}C_k^{2}-\cdots\right),\]
where the double sum extends over all integer values of \(h\) and \(k\) from \(0\) through \(q^{t}-2\), excluding the values \(h=\frac{1}{2}(q^{t}-1)\) and \(k=\frac{1}{2}(q^{t}-1)\). Summing the binomial series under the two summation signs gives
\[\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\equiv\sum\sum C_h(C_h-C_k)^{m},\]
and on putting back the values of \(C_h\), \(C_k\), and \(m\), we get
\[\begin{aligned}\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\equiv{}&\sum\sum(-(r+1)h+\operatorname{Ind.}(g^{h}+1))\\ &\times(-(r+1)(h-k)+\operatorname{Ind.}(g^{h}+1)-\operatorname{Ind.}(g^{k}+1))^{\lambda-2n-1},\end{aligned}\]
for \(h=0\), \(1\), \(2\), \(\ldots\) \(q^{t}-2\) and \(k=0\), \(1\), \(2\), \(\ldots\) \(q^{t}-2\), with \(h=\frac{1}{2}(q^{t}-1)\), \(k=\frac{1}{2}(q^{t}-1)\) excluded.

Now transform this double sum, in which all terms belonging to equal values of \(h\) and \(k\) drop out of their own accord because they are congruent to zero, by the same substitution used above in the second section to transform a similar double sum, namely
\[g^{k-h}\equiv g^{k'},\quad\frac{g^{k}+1}{g^{h}+1}\equiv g^{h'}, \Mo{f(\alpha)}.\]
This expresses the \((\lambda-2n)\)th derivative by the double sum
\[\sum\sum(-(r+1)\operatorname{Ind.}(g^{h'}-1)+\operatorname{Ind.}(g^{k'}-1)+r\operatorname{Ind.}(g^{k'}-g^{h'}))((r+1)k'-h')^{\lambda-2n-1},\]
\NFolio{K40}{124}in which \(h'\) and \(k'\) must take all the values \(1\), \(2\), \(3\), \(\ldots\) \(q^{t}-2\), but the combination of values \(h'=k'\) is excluded. Split this double sum into the following three parts:
\[\begin{aligned}-(r+1)\sum\sum\operatorname{Ind.}(g^{h'}-1)&((r+1)k'-h')^{\lambda-2n-1},\\ \sum\sum\operatorname{Ind.}(g^{k'}-1)&((r+1)k'-h')^{\lambda-2n-1},\\ r\sum\sum\operatorname{Ind.}(g^{k'}-g^{h'})&((r+1)k'-h')^{\lambda-2n-1},\end{aligned}\]
and find their values separately, beginning with the first part. To avoid having to exclude the combination of values \(k'=h'\) any longer in this part, add the portion corresponding to that combination with the opposite sign. The first part is
\[+r^{\lambda-2n-1}(r+1)\sum h'^{\lambda-2n-1}\operatorname{Ind.}(g^{h'}-1)-(r+1)\sum\sum\operatorname{Ind.}(g^{h'}-1)((r+1)k'-h')^{\lambda-2n-1},\]
where \(k'\) and \(h'\) are now to take all values from \(1\) through \(q^{t}-2\), without exception. I now sum over \(k'\), noting that \(q^{t}-1\equiv 0, \Mo{\lambda}\) and that the sum \(\sum k'^{i}\) is likewise congruent to zero for each of the values \(1\), \(2\), \(3\), \(\ldots\) \(\lambda-2\) of \(i\). This gives, first,
\[\sum((r+1)k'-h')^{\lambda-2n-1}\equiv(q^{t}-2)h'^{\lambda-2n-1}\equiv-h'^{\lambda-2n-1}.\]
Hence the first part is congruent to the following expression:
\[(r+1)(1+r^{\lambda-2n-1})\sum h'^{\lambda-2n-1}\operatorname{Ind.}(g^{h'}-1).\]

In exactly the same way, we find that the second part is congruent to
\[-(r^{\lambda-2n-1}+(r+1)^{\lambda-2n-1})\sum h'^{\lambda-2n-1}\operatorname{Ind.}(g^{h'}-1).\]

To reduce the third part to a similar single sum, extend the ranges of \(h'\) and \(k'\) to include the values \(h'=0\) and \(k'=0\). We can do this at once if we subtract the terms corresponding to these values,
\[r\sum k'^{\lambda-2n-1}\operatorname{Ind.}(g^{k'}-1)\text{ and }r(r+1)^{\lambda-2n-1}\sum h'^{\lambda-2n-1}\operatorname{Ind.}(g^{h'}-1).\]

I now transform this double sum, in which \(h'\) and \(k'\) take all values from \(0\) through \(q^{t}-2\) (except for the combination of values \(h'=k'\)), by substituting \(h'+k'\) for \(h'\). It takes the following form:
\[r\sum\sum(\operatorname{Ind.}(g^{h'}-1)+k')(rk'-h')^{\lambda-2n-1},\]
for \(k'=0\), \(1\), \(2\), \(3\), \(\ldots\) \(q^{t}-2\) and \(h'=1\), \(2\), \(3\), \(\ldots\) \(q^{t}-2\). Summing over \(k'\) is again straightforward and shows that the double sum is simply congruent to zero for the modulus \(\lambda\). The third part is therefore congruent to the two single sums that had to be \NFolio{K40}{125}subtracted to extend the ranges of \(h'\) and \(k'\) to include \(h'=0\) and \(k'=0\) as well. Taken together, they give the third part as congruent to
\[-r(1+(r+1)^{\lambda-2n-1})\sum h'^{\lambda-2n-1}\operatorname{Ind.}(g^{h'}-1).\]
Putting all three parts back together, we get, after a few easy simplifications,
\[\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\equiv(1+r^{\lambda-2n}-(r+1)^{\lambda-2n})\sum h'^{\lambda-2n-1}\operatorname{Ind.}(g^{h'}-1)\]
for \(h'=1\), \(2\), \(3\), \(\ldots\) \(q^{t}-2\).

The single sum in this expression can now easily be written as an index of the complex unit \(E_n(\alpha)\) in the following way. First omit all terms for which \(h'\) is divisible by \(\lambda\), since they are congruent to zero. Then set \(h'=i+\lambda k\) and give \(i\) the values \(1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\), and \(k\) the values \(0\), \(1\), \(2\), \(\ldots\) \(\nu-1\) (where \(\nu=\frac{q^{t}-1}{\lambda}\)). Then
\[\sum h'^{\lambda-2n-1}\operatorname{Ind.}(g^{h'}-1)\equiv\sum\sum i^{\lambda-2n-1}\operatorname{Ind.}(g^{i+k\lambda}-1)\]
for \(i=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\), \(k=0\), \(1\), \(2\), \(\ldots\) \(\nu-1\). But, as is easy to prove,
\[(g^{i}-1)(g^{i+\lambda}-1)(g^{i+2\lambda}-1)\ldots(g^{i+(\nu-1)\lambda}-1)\equiv 1-g^{\nu i}, \Mo{f(\alpha)},\]
so that also
\[\sum\operatorname{Ind.}(g^{i+k\lambda}-1)\equiv\operatorname{Ind.}(1-g^{\nu i})\equiv\operatorname{Ind.}(1-\alpha^{i}), \Mo{\lambda},\]
since \(g^{\nu}\equiv\alpha, \Mo{f(\alpha)}\). Summing over \(k\) therefore gives
\[\sum h'^{\lambda-2n-1}\operatorname{Ind.}(g^{h'}-1)\equiv\sum i^{\lambda-2n-1}\operatorname{Ind.}(1-\alpha^{i})\]
for \(i=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\). Substitute \(i\gamma\) for \(i\), multiply by \(\gamma^{2n}\), and subtract the original congruence from the one so obtained. This gives
\[(\gamma^{2n}-1)\sum h'^{\lambda-2n-1}\operatorname{Ind.}(g^{h'}-1)\equiv\sum i^{\lambda-2n-1}\operatorname{Ind.}\left(\frac{1-\alpha^{\gamma i}}{1-\alpha^{i}}\right), \Mo{\lambda}.\]
Finally, replacing \(i\) by \(\gamma^{h}\) shows at once that the sum on the right of this congruence is congruent to twice the index of the unit
\[E_n(\alpha)=e(\alpha)\cdot e(\alpha^{\gamma})^{\gamma^{-2n}}\cdot e(\alpha^{\gamma^{2}})^{\gamma^{-4n}}\ldots e(\alpha^{\gamma^{\mu-1}})^{\gamma^{-2(\mu-1)n}},\]
so that
\[(\gamma^{2n}-1)\sum h'^{\lambda-2n-1}\operatorname{Ind.}(g^{h'}-1)\equiv 2\operatorname{Ind.} E_n(\alpha).\]
We now have the following expression for the index of this unit:
\[\operatorname{Ind.} E_n(\alpha)\equiv\frac{(\gamma^{2n}-1)}{2(1+r^{\lambda-2n}-(r+1)^{\lambda-2n})}\cdot\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}, \Mo{\lambda}.\]

\NFolio{K40}{126}This formula, which is exactly the same as the corresponding one proved in the first section for the special case \(t=1\), gives the indices of the units \(E_1(\alpha)\), \(E_2(\alpha)\), etc., and thus also the indices of all units that can be expressed in terms of them. But there is no need to calculate separately from the formula the indices of all these units \(E_1(\alpha)\), \(E_2(\alpha)\), \(\ldots\) \(E_{\mu-1}(\alpha)\), for it is easy to show once and for all that for every value of \(n\) for which \(\lambda-2n\) is not divisible by \(t\), the index \(\operatorname{Ind.} E_n(\alpha)\) can only be congruent to zero. We can deduce this from the expression found for \(\operatorname{Ind.} E_n(\alpha)\) itself, as follows. By the first fundamental property of the complex number \(\Psi_r(\alpha)\), it contains only the \(\tau\) periods of \(t\) terms each, and not the individual roots \(\alpha\), \(\alpha^{2}\), \(\ldots\) \(\alpha^{\lambda-1}\). Hence
\[\Psi_r(\alpha)=\Psi_r(\alpha^{\gamma^{\tau}}),\]
from which, by the principles already used several times, we get
\[\Psi_r(e^{v})=\Psi_r(e^{v\gamma^{\tau}})+V\cdot W\]
and then
\[\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\equiv\frac{d_0^{\lambda-2n} l\Psi_r(e^{v\gamma^{\tau}})}{dv^{\lambda-2n}},\]
or
\[\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\equiv\gamma^{(\lambda-2n)\tau}\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}.\]
Thus we must have either
\[\gamma^{(\lambda-2n)\tau}-1\equiv 0,\text{ or }\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\equiv 0,\]
\(\Mo{\lambda}\). In the latter case, however, \(\operatorname{Ind.} E_n(\alpha)\equiv 0, \Mo{\lambda}\), and only if \(\gamma^{(\lambda-2n)\tau}\equiv 1, \Mo{\lambda}\) can \(\operatorname{Ind.} E_n(\alpha)\) have a value other than zero. This can happen, then, only if \((\lambda-2n)\tau\) is a multiple of \(\lambda-1=t\tau\) or, what amounts to the same thing, if \(\lambda-2n\) is a multiple of \(t\), as claimed. The same fact can also easily be proved by elementary means, without the help of the general formula for \(\operatorname{Ind.} E_n(\alpha)\).

From the expression found for \(\operatorname{Ind.} E_n(\alpha)\) we now derive another that contains not the complex number \(\Psi_r(\alpha)\) but the prime factor \(f(\alpha)\) itself. We do this as follows, using the third fundamental property of \(\Psi_r(\alpha)\), which gives its decomposition into prime factors. Suppose the prime factor \(f(\alpha)\), which in general is ideal, is written as the \(H\)th root of the power \(f(\alpha)^{H}\), and \(H\) is chosen so that \(f(\alpha)^{H}\) is an actual complex number. Then, as already noted above, this actual complex number \(f(\alpha)^{H}\) \NFolio{K40}{127}can always be chosen to contain only the \(\tau\) periods of \(t\) terms each. With this choice we have
\[\begin{gathered}\Psi_r(\alpha)=\pm f(\alpha)^{m}f(\alpha^{\gamma})^{m_1}f(\alpha^{\gamma^{2}})^{m_2}\ldots f(\alpha^{\gamma^{\tau-1}})^{m_{\tau-1}}\text{ and }\\ m_i=S_{\mu-i}+S_{\mu-i+\operatorname{ind.} r}-S_{\mu-i+\operatorname{Ind.}(r+1)}.\end{gathered}\]
It follows at once that
\[\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\equiv m\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}+m_1\frac{d_0^{\lambda-2n} l f(e^{\gamma v})}{dv^{\lambda-2n}}+\cdots+m_{\tau-1}\frac{d_0^{\lambda-2n} l f(e^{\gamma^{\tau-1}v})}{dv^{\lambda-2n}},\]
or, on simplifying,
\[\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\equiv(m+\gamma^{\lambda-2n}m_1+\gamma^{2(\lambda-2n)}m_2+\cdots+\gamma^{(\tau-1)(\lambda-2n)}m_{\tau-1})\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}.\]

We now have to find the sum on the right of this congruence. Let \(R\) denote it, so that
\[R=m+\gamma^{\lambda-2n}m_1+\gamma^{2(\lambda-2n)}m_2+\cdots+\gamma^{(\tau-1)(\lambda-2n)}m_{\tau-1}.\]
It will be enough to find this value of \(R\) only for the values of \(n\) for which \(\lambda-2n\) is a multiple of \(t\). Otherwise, as shown above, the congruence gives only the identity \(0\equiv 0, \Mo{\lambda}\). To simplify the notation, use the summation sign and substitute the value of \(m_i\). Then
\[R=\sum\gamma^{i(\lambda-2n)}(S_{\mu-i}+S_{\mu-i+\operatorname{ind.} r}-S_{\mu-i+\operatorname{ind.}(r+1)})\]
for \(i=0\), \(1\), \(2\), \(\ldots\) \(\tau-1\). We are now to substitute for the three quantities \(S_{\mu-i}\), \(S_{\mu-i+\operatorname{ind.} r}\), and \(S_{\mu-i+\operatorname{ind.}(r+1)}\) their values from the formula
\[S_h=\frac{1}{\lambda}(\gamma_h+\gamma_{h+\tau}+\gamma_{h+2\tau}+\cdots+\gamma_{h+(t-1)\tau})=\frac{1}{\lambda}\sum\gamma_{h+k\tau}.\]
Because \(\lambda\) occurs in the denominator, we again need congruences for the modulus \(\lambda^{2}\) to determine \(R\). For this reason we take \(\gamma^{i\lambda(\lambda-2n)}\) in place of \(\gamma^{i(\lambda-2n)}\), to which it is congruent \(\Mo{\lambda}\). Multiplying by \(\lambda\) then gives the following congruence \(\Mo{\lambda^{2}}\):
\[\lambda R\equiv\sum\sum\gamma^{i\lambda(\lambda-2n)}(\gamma_{\mu-i+k\tau}+\gamma_{\mu-i+k\tau+\operatorname{ind.} r}-\gamma_{\mu-i+k\tau+\operatorname{ind.}(r+1)}),\]
where the two summation signs extend over the values \(i=0\), \(1\), \(2\), \(\ldots\) \(\tau-1\) and \(k=0\), \(1\), \(2\), \(\ldots\) \(t-1\). Substitute \(i+k\tau\) for \(i\) and note that under this change \(\gamma^{i\lambda(\lambda-2n)}\) is unchanged \(\Mo{\lambda^{2}}\), because by hypothesis \(\lambda-2n\) is divisible by \(t\), and \(t\tau=\lambda-1\). The double sum then becomes the single sum
\[\lambda R\equiv\sum\gamma^{i\lambda(\lambda-2n)}(\gamma_{\mu-i}+\gamma_{\mu-i+\operatorname{ind.} r}-\gamma_{\mu-i+\operatorname{ind.}(r+1)}), \Mo{\lambda^{2}}\]
for \(i=0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\).

\NFolio{K40}{128}Comparing this result with the expression found in the similar investigation in the first section of this paper for the sum denoted there by \(T\), we find \(\lambda R\equiv\lambda T, \Mo{\lambda^{2}}\), and hence \(R\equiv T, \Mo{\lambda}\). Using the value of \(T\) found above, we therefore get
\[R\equiv(-1)^{n}(1+r^{\lambda-2n}-(r+1)^{\lambda-2n})\frac{B_n}{2n}, \Mo{\lambda},\]
and thus
\[\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\equiv(-1)^{n}(1+r^{\lambda-2n}-(r+1)^{\lambda-2n})\frac{B_n}{2n}\cdot\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}.\]
The expression found for \(\operatorname{Ind.} E_n(\alpha)\) now gives the following new expression for the index of this unit:
\[\operatorname{Ind.} E_n(\alpha)\equiv\frac{(-1)^{n}(\gamma^{2n}-1)B_n}{4n}\cdot\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}, \Mo{\lambda}.\]

Comparing this expression with the corresponding one found in the first section for the special case \(t=1\), we see that it is exactly the same. Thus the same expression holds in all cases without distinction, that is, for all complex ideal prime factors \(f(\alpha)\) taken as moduli.

It remains to find, also for prime factors \(f(\alpha)\) belonging to an arbitrary exponent \(t\) and taken as moduli, the index of \(\lambda\) and the indices of the prime factors of \(\lambda\) of the form \(1-\alpha^{k}\). First, it is easy to show that \(\operatorname{Ind.}(\lambda)\) is always congruent to zero if \(t\) is not equal to one, and thus for all moduli except those treated in the first section. In fact, for these moduli it is not just \(\operatorname{Ind.}(\lambda)\) but the index of every non-complex integer that is congruent to zero. For in the congruence
\[c^{\frac{q^{t}-1}{\lambda}}\equiv\alpha^{\operatorname{Ind.} c}, \Mo{f(\alpha)},\]
let \(c\) denote an arbitrary non-complex number (not, however, divisible by \(f(\alpha)\)). On replacing \(\alpha\) by \(\alpha^{\gamma^{\tau}}\), since \(f(\alpha)=f(\alpha^{\gamma^{\tau}})\), we get
\[c^{\frac{q^{t}-1}{\lambda}}\equiv\alpha^{\gamma^{\tau}\operatorname{Ind.} c}, \Mo{f(\alpha)},\]
and hence \(\alpha^{\operatorname{Ind.} c}\equiv\alpha^{\gamma^{\tau}\operatorname{Ind.} c}, \Mo{f(\alpha)}\). Consequently \(\operatorname{Ind.} c\equiv\gamma^{\tau}\operatorname{Ind.} c, \Mo{\lambda}\) and \(\operatorname{Ind.}(c)\equiv 0, \Mo{\lambda}\), with the single exception in which \(\gamma^{\tau}\equiv 1\), and thus \(\tau=\lambda-1\) and \(t=1\).

To find \(\operatorname{Ind.}(1-\alpha^{k})\) also for the moduli \NFolio{K40}{129}treated in this section, start with
\[\lambda=(1-\alpha)(1-\alpha^{\gamma})(1-\alpha^{\gamma^{2}})\ldots(1-\alpha^{\gamma^{\lambda-2}})\]
and put this equation in the form
\[\lambda=(1-\alpha)^{\lambda-1}\left(\frac{1-\alpha^{\gamma}}{1-\alpha}\right)\left(\frac{1-\alpha^{\gamma^{2}}}{1-\alpha}\right)\cdots\left(\frac{1-\alpha^{\gamma^{\lambda-2}}}{1-\alpha}\right).\]
Express all the units that occur here in terms of the cyclotomic units \(e(\alpha)\), \(e(\alpha^{\gamma})\), etc. This gives
\[\lambda=(1-\alpha)^{\lambda-1}\alpha^{-\mu}\cdot e(\alpha)^{\lambda-1}\cdot e(\alpha^{\gamma})^{\lambda-2}\cdot e(\alpha^{\gamma^{2}})^{\lambda-3}\ldots e(\alpha^{\gamma^{\lambda-2}})^{1},\]
and on replacing \(\alpha\) by \(\alpha^{k}\) we get
\[\lambda=(1-\alpha^{k})^{\lambda-1}\alpha^{-\mu k}\cdot e(\alpha^{k})^{\lambda-1}\cdot e(\alpha^{k\gamma})^{\lambda-2}\cdot e(\alpha^{k\gamma^{2}})^{\lambda-3}\ldots e(\alpha^{k\gamma^{\lambda-2}})^{1}.\]
Now take the indices for the modulus \(f(\alpha)\) on both sides. Since \(\operatorname{Ind.}(\lambda)\equiv 0\), this gives
\[0\equiv-\operatorname{Ind.}(1-\alpha^{k})-\mu k\nu-\operatorname{Ind.} e(\alpha^{k})-2\operatorname{Ind.} e(\alpha^{k\gamma})-\cdots-(\lambda-1)\operatorname{Ind.} e(\alpha^{k\gamma^{\lambda-2}}),\]
where \(\lambda\nu=q^{t}-1\), or, using the summation sign,
\[\operatorname{Ind.}(1-\alpha^{k})\equiv-\mu k\nu-\sum h\operatorname{Ind.} e(\alpha^{k\gamma^{h-1}})\]
for \(h=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\). Next express \(\operatorname{Ind.} e(\alpha^{k\gamma^{h-1}})\) in terms of the indices of the units \(E_1(\alpha)\), \(E_2(\alpha)\), \(\ldots\) \(E_{\mu-1}(\alpha)\) by means of the formula
\[\operatorname{Ind.} e(\alpha^{\gamma^{h-1}})\equiv-2\sum\gamma^{2n(h-1)}\operatorname{Ind.} E_n(\alpha)\]
for \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\). This gives
\[\operatorname{Ind.}(1-\alpha^{k})\equiv-\mu k\nu+2\sum\sum h\gamma^{2n(h-1)}\operatorname{Ind.} E_n(\alpha^{k})\]
for \(h=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\) and \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\). The sum over \(h\) is evaluated by the easily proved formula
\[\sum h\gamma^{2n(h-1)}\equiv\frac{1}{1-\gamma^{2n}}\]
and gives
\[\operatorname{Ind.}(1-\alpha^{k})\equiv-\mu k\nu+2\sum\frac{\operatorname{Ind.} E_n(\alpha^{k})}{1-\gamma^{2n}}\]
for \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\). Finally, we can use the property of the unit \(E_n(\alpha)\) according to which
\[\operatorname{Ind.} E_n(\alpha^{k})\equiv k^{2n}\operatorname{Ind.} E_n(\alpha), \Mo{\lambda}.\]
With it we get
\[\operatorname{Ind.}(1-\alpha^{k})\equiv-\mu k\nu+2\sum\frac{k^{2n}\operatorname{Ind.} E_n(\alpha)}{1-\gamma^{2n}}, \Mo{\lambda}\]
for \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\). But this expression rests on the fact that \(\operatorname{Ind.}(\lambda)\equiv 0\) and does not hold for \(t=1\). For that case we must use the expressions for \(\operatorname{Ind.}(\lambda)\) and \(\operatorname{Ind.}(1-\alpha^{k})\) given in the \NFolio{K40}{130}first section. We could also substitute here the expressions found for \(\operatorname{Ind.} E_n(\alpha)\), but as that gives no particularly elegant formulas, it may suffice to have expressed \(\operatorname{Ind.}(1-\alpha^{k})\) in terms of the indices found above for the units \(E_1(\alpha)\), \(E_2(\alpha)\), \(\ldots\) \(E_{\mu-1}(\alpha)\).

\Head{\SecMark{17-s4}{§ 4. On Applying Logarithmic Expressions for Complex Numbers to Congruences Whose Modulus Is λ or a Power of λ}§ 4.\NL On Applying Logarithmic Expressions for Complex Numbers to Congruences Whose Modulus Is \(\lambda\) or a Power of \(\lambda\).}
To apply the results found in the preceding section to the general laws of reciprocity, as I intend to do in what follows, I must first give a general method for treating congruences for the modulus \(\lambda\), or a power of \(\lambda\), in the simplest way, particularly when they contain products of several complex numbers and powers of those numbers, just as expressions of this kind are treated in analysis with the help of logarithms. A hint of such a method, which I have often used for several years in the form in which I will develop it here but have not yet published, can be found in a paper by Mr. \Name{Eisenstein} (in vol. 39 of this journal, p. 351), to which I will return once more below.

I give the following definition of the \emph{logarithm} of a complex number taken for the modulus \(\lambda^{n+1}\):

If \(\varphi(\alpha)\) is a complex number not containing the factor \(1-\alpha\), so that \(\varphi(1)\) is not \(\equiv 0, \Mo{\lambda}\) either, then by the expression
\[l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)\text{ for the modulus }\lambda^{n+1}\]
we mean the finitely many terms of the series
\[\frac{\varphi(\alpha)-\varphi(1)}{\varphi(1)}-\frac{1}{2}\left(\frac{\varphi(\alpha)-\varphi(1)}{\varphi(1)}\right)^{2}+\frac{1}{3}\left(\frac{\varphi(\alpha)-\varphi(1)}{\varphi(1)}\right)^{3}-\cdots\]
that are not congruent to zero for the modulus \(\lambda^{n+1}\).

That the terms of this series really do all become congruent to zero from a certain term onward, for the modulus \(\lambda^{n+1}\), is clear from the fact that \(\varphi(\alpha)-\varphi(1)\) contains the factor \(1-\alpha\) and that \((1-\alpha)^{\lambda-1}\) is divisible by \(\lambda\). For if, in the general term of the series
\[\pm\frac{1}{k}\left(\frac{\varphi(\alpha)-\varphi(1)}{\varphi(1)}\right)^{k},\]
\NFolio{K40}{131}\(k\) is not divisible by \(\lambda\), the term is always congruent to zero for the modulus \(\lambda^{n+1}\) as soon as \(k>(\lambda-1)(n+1)\). But if \(k\) contains the factor \(\lambda\) and we set \(k=c\lambda^{a}\), where \(c\) is not itself divisible by \(\lambda\), then the \(a\) factors \(\lambda\) in the denominator must be canceled by \((\lambda-1)a\) factors \(1-\alpha\) in the numerator. Thus if we take \(k>(\lambda-1)(n+a+1)\), all the terms are congruent to zero for the modulus \(\lambda^{n+1}\). For this modulus, then, the series necessarily terminates. The logarithms of complex numbers for the modulus \(\lambda^{n+1}\) are therefore only finite expressions, that is, they are themselves only ordinary complex numbers. The definition also shows that \(l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)\) has just one definite value for the modulus \(\lambda^{n+1}\), provided that \(\varphi(\alpha)\) and \(\varphi(1)\) each have just one definite value. The known properties of the series representing \(l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)\) further give us at once the fundamental properties of these expressions:
\[\begin{aligned}l\left(\frac{f(\alpha)}{f(1)}\right)+l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)&\equiv l\left(\frac{f(\alpha)\varphi(\alpha)}{f(1)\varphi(1)}\right)\\ ml\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)&\equiv l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)^{m}\end{aligned}\ldots \Mo{\lambda^{n+1}}.\]

We now have to find the simplest expression for \(l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right), \Mo{\lambda^{n+1}}\). To this end, put the complex number \(\varphi(\alpha)-\varphi(1)\), which is divisible by \(1-\alpha\), in the following form:
\[\varphi(\alpha)-\varphi(1)=A_1(1-\alpha)+A_2(1-\alpha)^{2}+\cdots+A_{\lambda-1}(1-\alpha)^{\lambda-1}.\]
Imagine substituting this value in the series above, which need only be carried as far as the terms do not drop out of their own accord by becoming congruent to zero, and then expanding each term in powers of \(1-\alpha\). This gives a series of the following form:
\[l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)\equiv\frac{C_1(1-\alpha)}{1\cdot \varphi(1)}+\frac{C_2(1-\alpha)^{2}}{2\cdot \varphi(1)^{2}}+\frac{C_3(1-\alpha)^{3}}{3\cdot \varphi(1)^{3}}+\cdots, \Mo{\lambda^{n+1}},\]
which likewise need only be carried as far as there are terms not congruent to zero. Using the summation sign and replacing \(\alpha\) by \(\alpha^{\gamma^{h}}\) gives
\[l\left(\frac{\varphi(\alpha^{\gamma^{h}})}{\varphi(1)}\right)\equiv\sum\frac{C_i(1-\alpha^{\gamma^{h}})^{i}}{i\varphi(1)^{i}}, \Mo{\lambda^{n+1}},\]
and if we multiply by \(\gamma^{-hk\lambda^{n}}\) and take the sum for \(h=0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\), \NFolio{K40}{132}we get
\[\sum\limits_{0}^{\lambda-2}{}_{h}\gamma^{-hk\lambda^{n}}l\left(\frac{\varphi(\alpha^{\gamma^{h}})}{\varphi(1)}\right)\equiv\sum\limits_{0}^{\lambda-2}{}_{h}\sum\nolimits_{i}\frac{C_i\gamma^{-hk\lambda^{n}}(1-\alpha^{\gamma^{h}})^{i}}{i\varphi(1)^{i}}.\]
Now expand the \(i\)th power of \(1-\alpha^{\gamma^{h}}\) by the binomial theorem. This gives
\[(1-\alpha^{\gamma^{h}})^{i}=\sum\limits_{0}^{i}{}_{s}\frac{(-1)^{s}\Pi(i)\alpha^{s\gamma^{h}}}{\Pi(s)\Pi(i-s)},\]
and consequently
\[\sum\limits_{0}^{\lambda-2}{}_{h}\frac{\gamma^{-hk\lambda^{n}}(1-\alpha^{\gamma^{h}})^{i}}{i}=\sum\limits_{0}^{\lambda-2}{}_{h}\sum\limits_{0}^{i}{}_{s}\frac{(-1)^{s}\Pi(i)\gamma^{-hk\lambda^{n}}\alpha^{s\gamma^{h}}}{i\Pi(s)\Pi(i-s)}.\]

I now introduce the following complex number, which is particularly important for the logarithmic expressions we are to consider here:
\[X_k(\alpha)=\alpha+\gamma^{-k\lambda^{n}}\alpha^{\gamma}+\gamma^{-2k\lambda^{n}}\alpha^{\gamma^{2}}+\cdots+\gamma^{-(\lambda-2)k\lambda^{n}}\alpha^{\gamma^{\lambda-2}}.\]
The complex numbers denoted by \(X_k(\alpha)\) have several special properties exactly analogous to those of the corresponding expression of cyclotomy
\[F(\beta, \alpha)=\alpha+\beta\alpha^{\gamma}+\beta^{2}\alpha^{\gamma^{2}}+\cdots+\beta^{\lambda-2}\alpha^{\gamma^{\lambda-2}},\]
where \(\alpha\) is a root of the equation \(\alpha^{\lambda}=1\) and \(\beta\) a root of the equation \(\beta^{\lambda-1}=1\). For the present purpose, however, we will use only one of their properties, namely
\[X_k(\alpha^{m})\equiv m^{k\lambda^{n}}X_k(\alpha), \Mo{\lambda^{n+1}}.\]
This is easy to prove from the definition itself, and as a special case for \(m=-1\), the congruence
\[X_k(\alpha^{-1})\equiv(-1)^{k}X_k(\alpha), \Mo{\lambda^{n+1}}\]
deserves particular mention.

Introducing the symbol \(X_k(\alpha)\), we can write the equation above as follows:
\[\sum\limits_{0}^{\lambda-2}{}_{h}\frac{\gamma^{-hk\lambda^{n}}(1-\alpha^{\gamma^{h}})^{i}}{i}=\sum\limits_{0}^{i}{}_{s}\frac{(-1)^{s}\Pi(i)}{i\Pi(s)\Pi(i-s)}X_k(\alpha^{s}).\]
Now split the sum on the right into \(\lambda\) subsums by separating the cases in which \(s\equiv 0\), \(s\equiv 1\), \(s\equiv 2\), \(\ldots\) \(s\equiv\lambda-1\) for the modulus \(\lambda\). Let \(P_t\) denote the following sum of binomial coefficients:
\[P_t=(-1)^{t}\left(\frac{\Pi(i)}{\Pi(t)\Pi(i-t)}-\frac{\Pi(i)}{\Pi(t+\lambda)\Pi(i-t-\lambda)}+\frac{\Pi(i)}{\Pi(t+2\lambda)\Pi(i-t-2\lambda)}-\cdots\right).\]
Then
\[\sum\limits_{0}^{\lambda-2}{}_{h}\frac{\gamma^{-hk\lambda^{n}}(1-\alpha^{\gamma^{h}})^{i}}{i}=\frac{1}{i}(P_0X_k(1)+P_1X_k(\alpha)+P_2X_k(\alpha^{2})+\cdots+P_{\lambda-1}X_k(\alpha^{\lambda-1})).\]

\NFolio{K40}{133}To turn this equation into a congruence for the modulus \(\lambda^{n+1}\), I will first prove that even if \(i\) contains the factor \(\lambda\), the denominator of \(\frac{P_t}{i}\) can never contain that factor; in other words, \(P_t\) always contains this factor \(\lambda\) just as many times as \(i\) does. Let \(i=c\lambda^{a}\) again. In all cases in which \(t\) is not \(=0\), the individual binomial coefficients in \(P_t\) are all divisible by \(\lambda^{a}\). This is easy to prove with the help of the theorem used in (\Go{en-17-s2}{§ 2}) on the number of prime factors of a given kind in the product \(\Pi(A)\). To show that \(P_0\) is also divisible by \(\lambda^{a}\) in the case \(t=0\), I note that \(P_0+P_1+P_2+\cdots+P_{\lambda-1}\) equals the sum of all the binomial coefficients of the \(i\)th power taken with alternating signs, and so equals \((1-1)^{i}=0\). Since \(P_1\), \(P_2\), \(\ldots\) \(P_{\lambda-1}\) all contain the factor \(\lambda^{a}\), as we have shown, \(P_0\) must be divisible by that factor too. So \(\frac{P_t}{i}\), in whose denominator every factor \(\lambda\) cancels against the numerator, can be treated as an integer \(\Mo{\lambda^{n+1}}\). Now apply the congruence
\[X_k(\alpha^{m})\equiv m^{k\lambda^{n}}X_k(\alpha), \Mo{\lambda^{n+1}}\]
to the equation above and note that \(X_k(1)\equiv 0, \Mo{\lambda^{n+1}}\). This gives
\[\sum\limits_{0}^{\lambda-2}{}_{h}\frac{\gamma^{-hk\lambda^{n}}(1-\alpha^{\gamma^{h}})^{i}}{i}\equiv\frac{1}{i}(1^{k\lambda^{n}}P_1+2^{k\lambda^{n}}P_2+\cdots+(\lambda-1)^{k\lambda^{n}}P_{\lambda-1})X_k(\alpha),\]
\(\Mo{\lambda^{n+1}}\), a congruence that remains valid even when \(i\) is divisible by \(\lambda\).

Now expand the power \((1-e^{v})^{i}\) by the binomial theorem and take the \(k\lambda^{n}\)th derivative at \(v=0\). This gives
\[\frac{d_0^{k\lambda^{n}}(1-e^{v})^{i}}{idv^{k\lambda^{n}}}=\frac{1}{i}\sum\limits_{0}^{i}{}_{s}\frac{(-1)^{s}\Pi(i)s^{k\lambda^{n}}}{\Pi(s)\Pi(i-s)}.\]
Next split this sum into subsums in exactly the same way as the one above, using the congruence
\[(s+m\lambda)^{k\lambda^{n}}\equiv s^{k\lambda^{n}}, \Mo{\lambda^{n+1}}.\]
We get
\[\frac{d_0^{k\lambda^{n}}(1-e^{v})^{i}}{idv^{k\lambda^{n}}}\equiv\frac{1}{i}(1^{k\lambda^{n}}P_1+2^{k\lambda^{n}}P_2+\cdots+(\lambda-1)^{k\lambda^{n}}P_{\lambda-1}), \Mo{\lambda^{n+1}},\]
\NFolio{K40}{134}and hence
\[\sum\limits_{0}^{\lambda-2}{}_{h}\frac{\gamma^{-hk\lambda^{n}}(1-\alpha^{\gamma^{h}})^{i}}{i}\equiv\frac{d_0^{k\lambda^{n}}(1-e^{v})^{i}}{idv^{k\lambda^{n}}}\cdot X_k(\alpha), \Mo{\lambda^{n+1}},\]
from which it also follows that
\[\sum\limits_{0}^{\lambda-2}{}_{h}\gamma^{-hk\lambda^{n}}l\left(\frac{\varphi(\alpha^{\gamma^{h}})}{\varphi(1)}\right)\equiv\sum\nolimits_{i}\frac{C_id_0^{k\lambda^{n}}(1-e^{v})^{i}}{i\varphi(1)^{i}dv^{k\lambda^{n}}}\cdot X_k(\alpha).\]
But the sum
\[\sum\frac{C_i(1-e^{v})^{i}}{i\varphi(1)^{i}}\]
is nothing other than the expansion of the logarithm of \(\frac{\varphi(e^{v})}{\varphi(1)}\) in powers of \(1-e^{v}\), so that
\[\sum\frac{C_i(1-e^{v})^{i}}{i\varphi(1)^{i}}=l\left(\frac{\varphi(e^{v})}{\varphi(1)}\right)=l\varphi(e^{v})-l\varphi(1).\]
Consequently, on taking the \(k\lambda^{n}\)th derivative and setting \(v=0\), we get
\[\sum\frac{C_id_0^{k\lambda^{n}}(1-e^{v})^{i}}{i\varphi(1)^{i}dv^{k\lambda^{n}}}=\frac{d_0^{k\lambda^{n}} l\varphi(e^{v})}{dv^{k\lambda^{n}}},\]
and hence
\[\sum\limits_{0}^{\lambda-2}{}_{h}\gamma^{-hk\lambda^{n}}l\left(\frac{\varphi(\alpha^{\gamma^{h}})}{\varphi(1)}\right)\equiv\frac{d_0^{k\lambda^{n}} l\varphi(e^{v})}{dv^{k\lambda^{n}}}\cdot X_k(\alpha), \Mo{\lambda^{n+1}}.\]
Finally, set \(k=1\), \(2\), \(3\), \(\ldots\) \(\lambda-2\) and take the sum, separating the value \(h=0\) from the others. This gives the following expression for the logarithm of a complex number \(\Mo{\lambda^{n+1}}\):
\[\begin{aligned}(\lambda-1)l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)\equiv{}&l\left(\frac{N\varphi(\alpha)}{\varphi(1)^{\lambda-1}}\right)+\frac{d_0^{\lambda^{n}} l\varphi(e^{v})}{dv^{\lambda^{n}}}X_1(\alpha)+\frac{d_0^{2\lambda^{n}} l\varphi(e^{v})}{dv^{2\lambda^{n}}}X_2(\alpha)+\cdots\\ &\cdots+\frac{d_0^{(\lambda-2)\lambda^{n}} l\varphi(e^{v})}{dv^{(\lambda-2)\lambda^{n}}}X_{\lambda-2}(\alpha), \Mo{\lambda^{n+1}}.\end{aligned}\]

The case \(n=0\), which occurs most often in applications, deserves separate attention. In this case, since \(N\varphi(\alpha)\equiv 1\) and \(\varphi(1)^{\lambda-1}\equiv 1, \Mo{\lambda}\), we have
\[\sum\limits_{0}^{\lambda-2}{}_{h}\gamma^{-hk}l\left(\frac{\varphi(\alpha^{\gamma^{h}})}{\varphi(1)}\right)\equiv\frac{d_0^{k} l\varphi(e^{v})}{dv^{k}}\cdot X_k(\alpha)\]
and
\[-l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)\equiv\frac{d_0 l\varphi(e^{v})}{dv}X_1(\alpha)+\frac{d_0^{2} l\varphi(e^{v})}{dv^{2}}X_2(\alpha)+\cdots+\frac{d_0^{\lambda-2} l\varphi(e^{v})}{dv^{\lambda-2}}X_{\lambda-2}(\alpha), \Mo{\lambda}.\]
\NFolio{K40}{135}In this case
\[X_k(\alpha)=\alpha+\gamma^{-k}\alpha^{\gamma}+\gamma^{-2k}\alpha^{\gamma^{2}}+\cdots+\gamma^{-(\lambda-2)k}\alpha^{\gamma^{\lambda-2}},\]
for which we can also substitute the congruent expression
\[X_k(\alpha)\equiv\alpha+2^{\lambda-1-k}\alpha^{2}+3^{\lambda-1-k}\alpha^{3}+\cdots+(\lambda-1)^{\lambda-1-k}\alpha^{\lambda-1}.\]

Before we can use these logarithms of complex numbers and the expansions found for them with complete assurance wherever the calculation involves congruences \(\Mo{\lambda^{n+1}}\) or for the modulus \(\lambda\), we still need two theorems. We will state and prove them here. They are as follows:

\Sp{Theorem}. If two complex numbers are congruent for the modulus \(\lambda^{n+1}\), and if the two integers found by setting \(\alpha=1\) in them are also congruent for the same modulus, then the logarithms of these complex numbers are congruent for that modulus as well.

Let the two complex numbers be \(f(\alpha)\) and \(\varphi(\alpha)\). By hypothesis, then, \(f(\alpha)\equiv\varphi(\alpha)\) and \(f(1)\equiv\varphi(1), \Mo{\lambda^{n+1}}\). If for brevity we set
\[\frac{f(\alpha)-f(1)}{f(1)}=x,\quad\frac{\varphi(\alpha)-\varphi(1)}{\varphi(1)}=y,\]
we get
\[\begin{aligned}l\left(\frac{f(\alpha)}{f(1)}\right)&\equiv x-\frac{1}{2}x^{2}+\frac{1}{3}x^{3}-\frac{1}{4}x^{4}+\cdots,\\ l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)&\equiv y-\frac{1}{2}y^{2}+\frac{1}{3}y^{3}-\frac{1}{4}y^{4}+\cdots\end{aligned},\]
\(\Mo{\lambda^{n+1}}\). These series terminate of their own accord because from a certain term onward all the following terms become congruent to zero; but we can take the series as far beyond that point as we please. From the two hypotheses of the theorem it follows that \(x\equiv y, \Mo{\lambda^{n+1}}\), so it is clear at once that \(\frac{1}{k}x^{k}\equiv\frac{1}{k}y^{k}, \Mo{\lambda^{n+1}}\) too, for all values of \(k\) that are not multiples of \(\lambda\). To show that the same holds for all values of \(k\) divisible by \(\lambda\), thus in general for \(k=c\lambda^{a}\), where \(c\) is not itself divisible by \(\lambda\), I set \(y=x+\lambda^{n+1}z\). The binomial expansion then gives
\[y^{c\lambda^{a}}\equiv x^{c\lambda^{a}}+c\lambda^{n+a+1}x^{c\lambda^{a}-1}z+\cdots,\]
\NFolio{K40}{136}and consequently
\[y^{c\lambda^{a}}\equiv x^{c\lambda^{a}}, \Mo{\lambda^{n+a+1}},\]
from which it follows that
\[\frac{y^{c\lambda^{a}}}{c\lambda^{a}}\equiv\frac{x^{c\lambda^{a}}}{c\lambda^{a}}, \Mo{\lambda^{n+1}}.\]
Since every term of the one expansion is congruent to the corresponding term of the other, we must have
\[l\left(\frac{f(\alpha)}{f(1)}\right)\equiv l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right), \Mo{\lambda^{n+1}},\]
which was to be proved.

The second theorem, which we are now to prove, is the converse of the first. It is true only with an additional condition and reads as follows:

\Sp{Theorem}. If the logarithms of two complex numbers, namely \(l\left(\frac{f(\alpha)}{f(1)}\right)\) and \(l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)\), are congruent for the modulus \(\lambda^{n+1}\), if \(f(1)\equiv\varphi(1), \Mo{\lambda^{n+1}}\) also holds, and if, in addition, the complex numbers \(f(\alpha)\) and \(\varphi(\alpha)\) are such that \(f(\alpha)-f(1)\) and \(\varphi(\alpha)-\varphi(1)\) are both divisible by \((1-\alpha)^{2}\), then the complex numbers \(f(\alpha)\) and \(\varphi(\alpha)\) themselves are congruent \(\Mo{\lambda^{n+1}}\).

Let
\[\frac{f(\alpha)-f(1)}{f(1)}=x,\quad\frac{\varphi(\alpha)-\varphi(1)}{\varphi(1)}=y\]
and
\[l\left(\frac{f(\alpha)}{f(1)}\right)=u,\quad l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)=v\]
again. Then
\[u\equiv x-\frac{1}{2}x^{2}+\frac{1}{3}x^{3}-\frac{1}{4}x^{4}+\cdots, \Mo{\lambda^{n+1}}.\]

We can now invert this series by the usual methods, expanding \(x\) in a series arranged in powers of \(u\). The first \(N\) terms of the given series thus determine the first \(N\) terms of the inverse series. If we take \(N\) large enough that in both series, the given one as well as its inverse, all terms beyond the \(N\)th are congruent to zero \(\Mo{\lambda^{n+1}}\), we have the complete expression for \(x\) in terms of \(u\) for the modulus \(\lambda^{n+1}\). The result of inverting this series is known from analysis. It is
\[x\equiv\frac{u}{1}+\frac{u^{2}}{1\cdot 2}+\frac{u^{3}}{1\cdot 2\cdot 3}+\frac{u^{4}}{1\cdot 2\cdot 3\cdot 4}+\cdots.\]

We must now prove that in this series too the number \(N\) of initial \NFolio{K40}{137}terms can always be taken large enough for all subsequent terms to become congruent to zero. For this purpose I examine the general term of the series, namely
\[\frac{u^{k}}{\Pi(k)}.\]

From the theorem given in the second section on how many times a given prime factor occurs in the product \(\Pi(A)\), it follows first of all that the number of factors \(\lambda\) in the product \(\Pi(k)\) is always less than \(\frac{k}{\lambda-1}\). Further, by hypothesis \(f(\alpha)-f(1)\), and therefore \(x\) too, contains the factor \((1-\alpha)^{2}\), from which it follows at once that \(u\) must also contain the factor \((1-\alpha)^{2}\). The numerator \(u^{k}\) therefore contains the factor \(1-\alpha\) exactly \(2k\) times. Since one factor \(\lambda\) gives exactly \(\lambda-1\) factors \(1-\alpha\), we know that the denominator \(\Pi(k)\) always contains fewer than \(k\) factors \(1-\alpha\). After canceling the factors \(\lambda\) in the denominator against those in the numerator, more than \(k\) factors \(1-\alpha\) are therefore left in the numerator. Thus if we take \(k>(n+1)(\lambda-1)\), then \(\frac{u^{k}}{\Pi(k)}\) contains the factor \((1-\alpha)^{(\lambda-1)(n+1)}\), that is, the factor \(\lambda^{n+1}\). From such a term onward all the following terms are therefore \(\equiv 0\). But without the condition that \(f(\alpha)-f(1)\) be divisible by \((1-\alpha)^{2}\), we see from this that the series would not give a finite expression \(\Mo{\lambda^{n+1}}\).

In exactly the same way we now have
\[y\equiv\frac{v}{1}+\frac{v^{2}}{1\cdot 2}+\frac{v^{3}}{1\cdot 2\cdot 3}+\frac{v^{4}}{1\cdot 2\cdot 3\cdot 4}+\cdots, \Mo{\lambda^{n+1}}.\]

But by the hypothesis of the theorem we are to prove, \(u\equiv v, \Mo{\lambda^{n+1}}\). Writing this congruence as the equation \(u=v+\lambda^{n+1}w\) and expanding the power of the binomial gives
\[\frac{u^{k}}{\Pi(k)}=\frac{(v+\lambda^{n+1}w)^{k}}{\Pi(k)}=\frac{v^{k}}{\Pi(k)}+\frac{\lambda^{n+1}v^{k-1}w}{\Pi(1)\Pi(k-1)}+\frac{\lambda^{2n+2}v^{k-2}w^{2}}{\Pi(2)\Pi(k-2)}+\cdots.\]
Now, by what we have just shown, all the factors \(\lambda\) in \(\Pi(k-1)\) cancel completely against those in \(v^{k-1}\), just as those in \(\Pi(k-2)\) cancel against those in \(v^{k-2}\), etc. For the modulus \(\lambda^{n+1}\), then, only the first term of this binomial expansion remains; all the others vanish as multiples of \(\lambda^{n+1}\). Consequently
\[\frac{u^{k}}{\Pi(k)}\equiv\frac{v^{k}}{\Pi(k)}, \Mo{\lambda^{n+1}}.\]
Since, then, all the terms in the expansion of \(x\) are individually congruent to those in the expansion \NFolio{K40}{138}of \(y\), we must have \(x\equiv y, \Mo{\lambda^{n+1}}\), that is,
\[\frac{f(\alpha)-f(1)}{f(1)}\equiv\frac{\varphi(\alpha)-\varphi(1)}{\varphi(1)}, \Mo{\lambda^{n+1}}.\]
Since, further, \(f(1)\equiv\varphi(1)\) by hypothesis, it follows that
\[f(\alpha)\equiv\varphi(\alpha), \Mo{\lambda^{n+1}},\]
which was to be proved.

To show by an example how to use the method developed here, I apply it to the following problem, which is very important in the theory of complex numbers.

\Sp{Problem}. By multiplying a given \emph{complex} number by units, put it in a form in which its product with its reciprocal is congruent to a \emph{non-complex} integer \(\Mo{\lambda}\).

As we will see, the problem can always be solved unless \(\lambda\) is one of the exceptional numbers, that is, unless \(\lambda\) occurs as a factor of the numerator of one of the first \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli} numbers. To solve it I again use the units of the form
\[E_n(\alpha)=e(\alpha)\cdot e(\alpha^{\gamma})^{\gamma^{-2n}}\cdot e(\alpha^{\gamma^{2}})^{\gamma^{-4n}}\ldots e(\alpha^{\gamma^{\mu-1}})^{\gamma^{-2(\mu-1)n}},\]
namely those whose indices had the simplest expressions.

Using logarithms gives
\[l\left(\frac{E_n(\alpha)}{E_n(1)}\right)\equiv l\left(\frac{e(\alpha)}{e(1)}\right)+\gamma^{-2n}l\left(\frac{e(\alpha^{\gamma})}{e(1)}\right)+\cdots+ \gamma^{-2(\mu-1)n}l\left(\frac{e(\alpha^{\gamma^{\mu-1}})}{e(1)}\right),\]
or, with the summation sign,
\[l\left(\frac{E_n(\alpha)}{E_n(1)}\right)\equiv\sum\limits_{0}^{\mu-1}{}_{h}\gamma^{-2hn}l\left(\frac{e(\alpha^{\gamma^{h}})}{e(1)}\right), \Mo{\lambda}.\]
If we go on to give \(h\) the values \(h=\mu\), \(\mu+1\), \(\mu+2\), \(\ldots\) \(\lambda-2\), the same terms recur \(\Mo{\lambda}\). Thus if we take the sum for all the values \(h=0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\), it doubles, and we get
\[2l\left(\frac{E_n(\alpha)}{E_n(1)}\right)\equiv\sum\gamma^{-2hn}l\left(\frac{e(\alpha^{\gamma^{h}})}{e(1)}\right), \Mo{\lambda}.\]
Now set \(\varphi(\alpha)=e(\alpha)\) in one of the general formulas given in this section for congruences \(\Mo{\lambda}\). This gives
\[2l\left(\frac{E_n(\alpha)}{E_n(1)}\right)\equiv\frac{d_0^{2n} l e(e^{v})}{dv^{2n}}X_{2n}(\alpha), \Mo{\lambda}.\]
\NFolio{K40}{139}Now
\[e(\alpha)=\pm\frac{\alpha^{\frac{1}{2}(1-\gamma)}(1-\alpha^{\gamma})}{1-\alpha},\]
so that
\[e(e^{v})=\pm\frac{e^{\frac{1}{2}v(1-\gamma)}(1-e^{\gamma v})}{1-e^{v}}=\pm\frac{e^{\frac{1}{2}\gamma v}-e^{-\frac{1}{2}\gamma v}}{e^{\frac{1}{2}v}-e^{-\frac{1}{2}v}}.\]

The expansion of the logarithm of this quantity in powers of \(v\) is, as is well known,
\[l e(e^{v})=l\gamma+\frac{(\gamma^{2}-1)B_1v^{2}}{1\cdot 2\cdot 2}-\frac{(\gamma^{4}-1)B_2v^{4}}{1\cdot 2\cdot 3\cdot 4\cdot 4}+\cdots,\]
where \(B_1\), \(B_2\), etc. are the \Name{Bernoulli} numbers. This immediately gives the \(2n\)th derivative at \(v=0\), namely
\[\frac{d_0^{2n} l e(e^{v})}{dv^{2n}}=(-1)^{n+1}\frac{(\gamma^{2n}-1)B_n}{2n},\]
and thus
\[l\left(\frac{E_n(\alpha)}{E_n(1)}\right)\equiv(-1)^{n+1}\frac{(\gamma^{2n}-1)B_n}{4n}X_{2n}(\alpha), \Mon{\lambda}.\]

Now let \(F(\alpha)\) be an arbitrary complex number not divisible by \(1-\alpha\), and take it so that \(F(\alpha)-F(1)\) is divisible by \((1-\alpha)^{2}\). Every such complex number can be put in this form by multiplying it by a suitable simple unit \(\alpha^{k}\). We then have the following expansion for its logarithm:
\[-l\left(\frac{F(\alpha)}{F(1)}\right)\equiv\frac{d_0 l F(e^{v})}{dv}X_1(\alpha)+\frac{d_0^{2} l F(e^{v})}{dv^{2}}X_2(\alpha)+\cdots+\frac{d_0^{\lambda-2} l F(e^{v})}{dv^{\lambda-2}}X_{\lambda-2}(\alpha), \Mo{\lambda}.\]

Now let the number \(M_n\) be determined by the following congruence:
\[\frac{(-1)^{n+1}(\gamma^{2n}-1)B_n}{4n}M_n\equiv\frac{d_0^{2n} l F(e^{v})}{dv^{2n}}, \Mo{\lambda}.\]
The value of \(M_n\) will always be completely determined by this congruence unless the coefficient of \(M_n\) in it happens to be divisible by \(\lambda\). As long as \(n\) has one of the values \(1\), \(2\), \(3\), \(\ldots\) \(\mu-1\), \(\gamma^{2n}-1\) is never divisible by \(\lambda\). All that matters, then, is that the \Name{Bernoulli} number \(B_n\) not be divisible by \(\lambda\), whichever of the values \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\) we take. I therefore assume that \(\lambda\) is not one of these exceptional numbers, which had to be excluded in several of the preceding investigations as well, and for which, in general, the present problem is always insoluble. Combining the congruence set up for \(M_n\) with the expression found for the logarithm of the unit \(E_n(\alpha)\), we \NFolio{K40}{140}get
\[M_nl\left(\frac{E_n(\alpha)}{E_n(1)}\right)\equiv\frac{d_0^{2n} l F(e^{v})}{dv^{2n}}\cdot X_{2n}(\alpha), \Mo{\lambda}.\]
If we now replace all the terms with even subscripts in the expansion of \(-l\left(\frac{F(\alpha)}{F(1)}\right)\) by the expressions given by this congruence for \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\), we get
\[\begin{aligned}-l\left(\frac{F(\alpha)}{F(1)}\right)\equiv{}&M_1l\left(\frac{E_1(\alpha)}{E_1(1)}\right)+M_2l\left(\frac{E_2(\alpha)}{E_2(1)}\right)+\cdots+M_{\mu-1}l\left(\frac{E_{\mu-1}(\alpha)}{E_{\mu-1}(1)}\right)\\ &+\frac{d_0 l F(e^{v})}{dv}X_1(\alpha)+\frac{d_0^{3} l F(e^{v})}{dv^{3}}X_3(\alpha)+\cdots+\frac{d_0^{\lambda-2} l F(e^{v})}{dv^{\lambda-2}}X_{\lambda-2}(\alpha).\end{aligned}\]

Now let
\[F(\alpha)\cdot E_1(\alpha)^{M_1}\cdot E_2(\alpha)^{M_2}\ldots E_{\mu-1}(\alpha)^{M_{\mu-1}}=F_1(\alpha).\]
By this congruence we have
\[-l\left(\frac{F_1(\alpha)}{F_1(1)}\right)\equiv\frac{d_0 l F(e^{v})}{dv}X_1(\alpha)+\frac{d_0^{3} l F(e^{v})}{dv^{3}}X_3(\alpha)+\cdots+\frac{d_0^{\lambda-2} l F(e^{v})}{dv^{\lambda-2}}X_{\lambda-2}(\alpha),\]
\(\Mo{\lambda}\). If we replace \(\alpha\) by \(\alpha^{-1}\), then for every odd value of \(k\) we have
\[X_k(\alpha^{-1})\equiv-X_k(\alpha).\]
This change therefore merely reverses the sign of \(l\left(\frac{F_1(\alpha)}{F_1(1)}\right)\), and we get
\[l\left(\frac{F_1(\alpha)}{F_1(1)}\right)\equiv-l\left(\frac{F_1(\alpha^{-1})}{F_1(1)}\right)\text{ or }l\left(\frac{F_1(\alpha)F_1(\alpha^{-1})}{F_1(1)F_1(1)}\right)\equiv 0,\]
from which it follows at last that
\[F_1(\alpha)F_1(\alpha^{-1})\equiv F_1(1)^{2}, \Mo{\lambda}.\]
The complex number
\[F_1(\alpha)=F(\alpha)\cdot E_1(\alpha)^{M_1}\cdot E_2(\alpha)^{M_2}\ldots E_{\mu-1}(\alpha)^{M_{\mu-1}},\]
in which the exponents of the units are determined by the congruence
\[\frac{(-1)^{n+1}(\gamma^{2n}-1)B_n}{4n}M_n\equiv\frac{d_0^{2n} l F(e^{v})}{dv^{2n}}, \Mo{\lambda},\]
thus meets the requirements of the proposed problem.

I add that in the logarithmic expansion of an arbitrary complex number
\[-l\left(\frac{F(\alpha)}{F(1)}\right)\equiv\frac{d_0 l F(e^{v})}{dv}X_1(\alpha)+\frac{d_0^{2} l F(e^{v})}{dv^{2}}X_2(\alpha)+\cdots+\frac{d_0^{\lambda-2} l F(e^{v})}{dv^{\lambda-2}}X_{\lambda-2}(\alpha), \Mo{\lambda},\]
the terms with odd subscripts are entirely independent of the complex units in the \NFolio{K40}{141}complex number \(F(\alpha)\). That is, they remain unchanged if we replace \(F(\alpha)\) by \(F(\alpha)\cdot \varepsilon(\alpha)\), where \(\varepsilon(\alpha)\) denotes an arbitrary unit. Only the first term depends on the simple unit \(\alpha^{k}\) by which \(F(\alpha)\) may have been multiplied. It is congruent to zero if \(F(\alpha)\) satisfies the condition that \(F(\alpha)-F(1)\) be divisible by \((1-\alpha)^{2}\).

\Head{\SecMark{17-s5}{§ 5. Solution of a Problem Concerning the General Laws of Reciprocity}§ 5.\NL Solution of a Problem Concerning the General Laws of Reciprocity.}
In the Monatsberichte of the Royal Academy of Sciences in Berlin for May 1850, I first published the general law of reciprocity for complex primes, which I had found several years earlier and communicated in a letter of January 20, 1848, to Mr. \Name{Lejeune Dirichlet} and through him to \Name{Jacobi}. This law, which I found by certain inferences that were, so to speak, metaphysical, and afterward verified by calculating rather extensive tables, rests on the problem solved at the end of the preceding section: to multiply a \emph{complex} number by suitable units so as to put it in a form in which its product with its reciprocal is congruent, \(\Mo{\lambda}\), to a \emph{non-complex} integer. If a complex number has been prepared in this way by multiplication by units and also meets the condition that it be congruent to a non-complex integer \(\Mo{(1-\alpha)^{2}}\), I call the complex number \emph{primary}, or a complex number in \emph{primary form}. The primary form of the complex number \(\varphi(\alpha)\) is therefore defined by the following two congruences:
\[\begin{aligned}\varphi(\alpha)\varphi(\alpha^{-1})&\equiv\varphi(1)^{2}, \Mo{\lambda},\\ \varphi(\alpha)&\equiv\varphi(1), \Mo{(1-\alpha)^{2}}.\end{aligned}\]
Any given complex number (not divisible by \(1-\alpha\)) can be put in this primary form by multiplying it by suitable units, provided that \(\lambda\) is not one of the exceptional numbers that occur as factors in one of the first \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli} numbers. The general law of reciprocity I found, based on this definition of the primary form of complex numbers, can now be stated simply as follows:

If the two complex primes \(f_1(\alpha)\) and \(\varphi_1(\alpha)\) are taken in primary form, or, if they are ideal, if their powers that become \emph{actual} complex numbers are taken in primary \NFolio{K40}{142}form, then
\[\left(\frac{f_1(\alpha)}{\varphi_1(\alpha)}\right)=\left(\frac{\varphi_1(\alpha)}{f_1(\alpha)}\right).\]

Both because of the definition of the symbol \(\left(\frac{f_1(\alpha)}{\varphi_1(\alpha)}\right)\) given at the beginning of this paper and because of the requirement that \(f_1(\alpha)\) and \(\varphi_1(\alpha)\) be complex numbers in primary form, this law does not extend to the exceptional cases in which \(\lambda\) is a factor of one of the first \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli} numbers.

I have not yet found a rigorous and general proof of the law, since the new tools I sought out for this purpose, which I intend to publish another time, have sufficed to prove only a few special cases not previously proved anywhere (for example, the case in which \(f_1(\alpha)\) and \(\varphi_1(\alpha)\) are conjugate complex numbers, or \(\varphi_1(\alpha)=f_1(\alpha^{k})\)). So although the general validity of this simple law of reciprocity remains open to question until a rigorous proof is found, one thing is clear: the \emph{primary} form of complex numbers that I have defined, for which in many cases at least the laws of reciprocity take their simplest form, has a special significance for those laws. It will therefore not be without interest to compare the law of reciprocity for \emph{primary complex} primes with the law of reciprocity for those \emph{complex} primes that are not subject to the conditions for primary numbers. To say at once, and with complete precision, what is at issue here, I put it as follows:

\Sp{Problem}. Assuming the law of reciprocity for two complex primes in their primary form to be given, derive from it the law of reciprocity for complex primes that are not required to be primary.

Let \(f(\alpha)\) and \(\varphi(\alpha)\) be two arbitrary complex primes. For simplicity I assume only that they have been prepared by multiplication by a suitable power of the simple unit \(\alpha\) so that they satisfy the conditions
\[f(\alpha)\equiv f(1)\text{ and }\varphi(\alpha)\equiv\varphi(1), \Mo{(1-\alpha)^{2}}.\]
Further, let \(f_1(\alpha)\) and \(\varphi_1(\alpha)\) be the same complex primes in \emph{primary} form, that is, stripped of whatever complex units occur in the numbers \(f(\alpha)\) and \(\varphi(\alpha)\). \NFolio{K40}{143}Then, as shown in the preceding section,
\[f(\alpha) E_1(\alpha)^{M_1}\cdot E_2(\alpha)^{M_2} \ldots E_{\mu-1}(\alpha)^{M_{\mu-1}} = f_1(\alpha),\]
where the exponents \(M_1\), \(M_2\), \(\ldots\) \(M_{\mu-1}\) are determined by the congruence
\[\frac{(-1)^{n+1}(\gamma^{2n}-1)B_n}{4n} M_n \equiv \frac{d_0^{2n} l f(e^{v})}{dv^{2n}}, \Mo{\lambda}.\]
Similarly, we have
\[\varphi(\alpha) E_1(\alpha)^{N_1}\cdot E_2(\alpha)^{N_2} \ldots E_{\mu-1}(\alpha)^{N_{\mu-1}} = \varphi_1(\alpha),\]
where the exponents \(N_1\), \(N_2\), \(\ldots\) \(N_{\mu-1}\) are determined by the congruence
\[\frac{(-1)^{n+1}(\gamma^{2n}-1)B_n}{4n} N_n \equiv \frac{d_0^{2n} l \varphi(e^{v})}{dv^{2n}}, \Mo{\lambda}.\]
The index notation Ind. is now to refer to the modulus \(f(\alpha)\), or, what amounts to the same thing, \(f_1(\alpha)\), and the notation ind. to the modulus \(\varphi(\alpha)\) or \(\varphi_1(\alpha)\), so that, if \(F(\alpha)\) denotes an arbitrary complex number, the congruences
\[\begin{aligned} F(\alpha)^{\frac{N f(\alpha)-1}{\lambda}} &\equiv \alpha^{\operatorname{Ind.} F(\alpha)}, \Mo{f(\alpha)},\\ F(\alpha)^{\frac{N \varphi(\alpha)-1}{\lambda}} &\equiv \alpha^{\operatorname{ind.} F(\alpha)}, \Mo{\varphi(\alpha)} \text{ hold.} \end{aligned}\]

Now take the indices for the modulus \(\varphi(\alpha)\) on both sides of the equation expressing \(f_1(\alpha)\) in terms of \(f(\alpha)\). This gives
\[\operatorname{ind.} f(\alpha) + M_1 \operatorname{ind.} E_1(\alpha) + M_2 \operatorname{ind.} E_2(\alpha) + \cdots + M_{\mu-1} \operatorname{ind.} E_{\mu-1}(\alpha) \equiv \operatorname{ind.} f_1(\alpha)\]
for the modulus \(\lambda\). Likewise, taking the indices for the modulus \(f(\alpha)\) on both sides of the equation expressing \(\varphi_1(\alpha)\) in terms of \(\varphi(\alpha)\) gives
\[\operatorname{Ind.} \varphi(\alpha) + N_1 \operatorname{Ind.} E_1(\alpha) + N_2 \operatorname{Ind.} E_2(\alpha) + \cdots + N_{\mu-1} \operatorname{Ind.} E_{\mu-1}(\alpha) \equiv \operatorname{Ind.} \varphi_1(\alpha).\]

I now use the expressions for the indices of the units \(E_n(\alpha)\) found in the first and third sections of this paper, specifically those that contain only the complex prime itself to which the index refers. They are the same in every case, whether the modulus is a complex prime belonging to the exponent one or to some other exponent, namely
\[\begin{aligned} \operatorname{Ind.} E_n(\alpha) &\equiv \frac{(-1)^{n}(\gamma^{2n}-1)B_n}{4n} \cdot \frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}},\\ \operatorname{ind.} E_n(\alpha) &\equiv \frac{(-1)^{n}(\gamma^{2n}-1)B_n}{4n} \cdot \frac{d_0^{\lambda-2n} l \varphi(e^{v})}{dv^{\lambda-2n}}, \end{aligned} \ldots \Mo{\lambda}.\]
These expressions, combined with the congruences determining \(M_n\) and \(N_n\), \NFolio{K40}{144}give
\[\begin{aligned} M_n \operatorname{ind.} E_n(\alpha) &\equiv -\frac{d_0^{2n} l f(e^{v})}{dv^{2n}} \cdot \frac{d_0^{\lambda-2n} l \varphi(e^{v})}{dv^{\lambda-2n}},\\ N_n \operatorname{Ind.} E_n(\alpha) &\equiv -\frac{d_0^{2n} l \varphi(e^{v})}{dv^{2n}} \cdot \frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}, \end{aligned} \ldots \Mo{\lambda}.\]
With these expressions the congruences above become
\[\begin{aligned} \operatorname{ind.} f(\alpha) &\equiv \operatorname{ind.} f_1(\alpha) + \sum\limits_{1}^{\mu-1}{}_{n} \frac{d_0^{2n} l f(e^{v})}{dv^{2n}} \cdot \frac{d_0^{\lambda-2n} l \varphi(e^{v})}{dv^{\lambda-2n}},\\ \operatorname{Ind.} \varphi(\alpha) &\equiv \operatorname{Ind.} \varphi_1(\alpha) + \sum\limits_{1}^{\mu-1}{}_{n} \frac{d_0^{2n} l \varphi(e^{v})}{dv^{2n}} \cdot \frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}, \end{aligned} \ldots \Mo{\lambda}.\]
Taking the terms of the sum in the second of these congruences in reverse order, we can also write that congruence as follows:
\[\operatorname{Ind.} \varphi(\alpha) \equiv \operatorname{Ind.} \varphi_1(\alpha) + \sum\limits_{1}^{\mu-1}{}_{n} \frac{d_0^{2n+1} l f(e^{v})}{dv^{2n+1}} \cdot \frac{d_0^{\lambda-2n-1} l \varphi(e^{v})}{dv^{\lambda-2n-1}}.\]
Subtracting it from the first gives
\[\operatorname{ind.} f(\alpha) - \operatorname{Ind.} \varphi(\alpha) \equiv \operatorname{ind.} f_1(\alpha) - \operatorname{Ind.} \varphi_1(\alpha) + \sum,\]
where the single letter \(\sum\) is used as an abbreviation for the series
\[\sum = \sum\limits_{2}^{\lambda-2}{}_{h} (-1)^{h} \frac{d_0^{h} l f(e^{v})}{dv^{h}} \cdot \frac{d_0^{\lambda-h} l \varphi(e^{v})}{dv^{\lambda-h}}.\]

This congruence contains the complete solution of the stated problem. If we use the symbols for higher power residues analogous to \Name{Legendre}'s symbol for quadratic residues, which are related to the notations ind. and Ind. by
\[\left(\frac{F(\alpha)}{\varphi(\alpha)}\right) = \alpha^{\operatorname{ind.} F(\alpha)}, \quad \left(\frac{F(\alpha)}{f(\alpha)}\right) = \alpha^{\operatorname{Ind.} F(\alpha)},\]
the result takes the following form:
\[\frac{\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)}{\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)} = \frac{\left(\frac{f_1(\alpha)}{\varphi_1(\alpha)}\right)}{\left(\frac{\varphi_1(\alpha)}{f_1(\alpha)}\right)} \cdot \alpha^{\sum}.\]
The expression for \(\sum\), which in expanded form is written as
\[\begin{aligned} \sum = \frac{d_0^{2} l f(e^{v})}{dv^{2}} \cdot \frac{d_0^{\lambda-2} l \varphi(e^{v})}{dv^{\lambda-2}} - \frac{d_0^{3} l f(e^{v})}{dv^{3}} \cdot \frac{d_0^{\lambda-3} l \varphi(e^{v})}{dv^{\lambda-3}} + \cdots\\ \cdots - \frac{d_0^{\lambda-2} l f(e^{v})}{dv^{\lambda-2}} \cdot \frac{d_0^{2} l \varphi(e^{v})}{dv^{2}}, \end{aligned}\]
\NFolio{K40}{145}contains only given quantities, since the complex numbers \(f(\alpha)\) and \(\varphi(\alpha)\) are taken as given. If the law of reciprocity for the primary complex numbers \(f_1(\alpha)\) and \(\varphi_1(\alpha)\) is also taken as given, that is, if the ratio \(\left(\frac{f_1(\alpha)}{\varphi_1(\alpha)}\right) : \left(\frac{\varphi_1(\alpha)}{f_1(\alpha)}\right)\) is known, then this equation also gives the reciprocity ratio \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right) : \left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\) of the complex primes \(f(\alpha)\) and \(\varphi(\alpha)\).

Assume that the law of reciprocity I found and stated above, according to which
\[\left(\frac{f_1(\alpha)}{\varphi_1(\alpha)}\right) = \left(\frac{\varphi_1(\alpha)}{f_1(\alpha)}\right),\]
is correct. Then for the non-primary complex primes \(f(\alpha)\) and \(\varphi(\alpha)\), which need satisfy only the one condition that \(f(\alpha)-f(1)\equiv 0\) and \(\varphi(\alpha)-\varphi(1)\equiv 0\) for the modulus \((1-\alpha)^{2}\), we have the law of reciprocity
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right) = \left(\frac{\varphi(\alpha)}{f(\alpha)}\right) \cdot \alpha^{\sum}.\]
The law of reciprocity for the \emph{primary complex} primes therefore gives at the same time the law of reciprocity for arbitrary \emph{non-primary complex} primes.

In the paper already mentioned above (in vol. 39, p. 351 of this journal), Mr. \Name{Eisenstein} developed a very ingenious method, though it rests on an unproved assumption, for finding the power of \(\alpha\) equal to the ratio \(\left(\frac{A}{B}\right) : \left(\frac{B}{A}\right)\) when \(A\) and \(B\) are complex numbers. It seems to me that the expression he gives there for this power of \(\alpha\), which he calls the \emph{inversion factor}, could, if properly expanded and simplified, be put in the same form as the expression for the inversion factor \(\alpha^{\sum}\) in the reciprocity equation given here, in which \(\sum\) is given by the derivatives of the logarithms of the complex numbers \(f(\alpha)\) and \(\varphi(\alpha)\), with \(\alpha = e^{v}\). If the result of the paper mentioned really does agree, as I suspect, with the one stated here, then Mr. \Name{Eisenstein} could also have found from it the simple law of reciprocity I found for primary complex primes; for this \NFolio{K40}{146}law follows from his result just as his result follows from this law. But he did not succeed, although he does in fact try (p. 361) to use his method to arrive at a law of reciprocity of the simplest form \(\left(\frac{A}{B}\right) = \left(\frac{B}{A}\right)\) by a suitable choice of the units in the complex numbers \(A\) and \(B\). For the conditions he sets for this cannot in general be met, as is easy to show.

Breslau, November 30, 1851.

\ShortRule
\Center{Corrections.}
\noindent p. \Go{en-f-K40-103}{103}, line 17 from the bottom, to p. \Go{en-f-K40-104}{104}, line 1 from the bottom, and p. \Go{en-f-K40-119}{119}, line 4 from the bottom, to p. \Go{en-f-K40-120}{120}, line 6 from the bottom: read ind. for Ind.

\noindent p. \Go{en-f-K40-123}{123}, line 9 from the top: read \(D_i\) for \(D^i\).

\selectlanguage{english}\frenchspacing
\UnitStart{18}{PAPER 18}{18. Irregularity of determinants (1853)}
\Source{\emph{Bericht über die zur Bekanntmachung geeigneten Verhandlungen der Königl. Preuß. Akademie der Wissenschaften zu Berlin} (1853), pp.~194--200}
\OurTitle{On the Irregularity of Determinants}
\NFolio{K40a}{194}Mr. \Name{Lejeune Dirichlet} communicated the following extract from a letter addressed to him by Mr. \Name{Kummer} of Breslau, a correspondent of the Academy.

I recently found, in the course of my investigations in number theory, the key to the very mysterious irregularity of determinants. Gauss gives a few hints of it for quadratic forms in \emph{disqu. arith.}, p. 529 etc., and speaks of it as follows: \emph{Hoc argumentum, quod ad arithmeticae sublimioris mysteria maxime recondita pertinere, disquisitionibusque difficillimis locum relinquere videtur, paucis tantum observationibus hic illustrare possumus.}\Qm{7}\Qt{7}{``This subject, which seems to belong to the most deeply hidden mysteries of higher arithmetic and to leave room for the most difficult investigations, we can illustrate here with only a few observations.''} Since I believe this problem will be of special interest to you too, I want to tell you briefly about it. I should be very glad to have this communication included in the monthly report, if the Academy thinks it suitable. I take as the basis of my investigation not quadratic forms but norm forms, or, as I look at the matter, the various classes of ideal complex numbers formed from \(\lambda\)th roots of unity. Here the prime \(\lambda\) plays the role of the determinant. It is a regular determinant if there is an ideal number whose different powers represent all classes of ideal numbers, and an irregular one if there is no such ideal number. I call an \NFolio{K40a}{195}ideal number \(f(\alpha)\) whose \(d\)th power \(f(\alpha)^{d}\), but no lower power, is an actual complex number, one belonging to the exponent \(d\). I denote the largest of all the exponents to which ideal numbers belong by \(h\), the total number of classes by \(H\), and, following Gauss, I call the quotient \(\frac{H}{h}\), which is always an integer, the exponent of irregularity.

First, the following propositions can be proved without difficulty, by elementary means, from the very notion of equivalence:

1) If there is an ideal number belonging to the exponent \(d\) and another belonging to the exponent \(d'\), and if \(t\) is the least number divisible by both \(d\) and \(d'\), then there are always ideal numbers belonging to the exponent \(t\).

\noindent The following propositions follow immediately:

2) The largest of all the exponents to which ideal numbers belong, \(h\), is a multiple of every such exponent.

3) The exponent of irregularity \(\frac{H}{h}\) contains no prime factors other than those also contained in \(h\).

4) Only if the class number \(H\) contains some prime factors more than once can the determinant \(\lambda\) be irregular, and only the prime factors that occur more than once in \(H\) can be prime factors of the exponent of irregularity.

\noindent These propositions, which Gauss also gave for quadratic forms, hold quite generally for any system of non-equivalent ideal numbers one can form, even when the complex numbers are formed not from the roots of the equation \(\alpha^{\lambda} = 1\) but from the roots of any other algebraic equation whatever. Now to get to the bottom of this question for the complex numbers formed from \(\lambda\)th roots of unity, I use the expression found for their class number, \NFolio{K40a}{196}namely
\[H = \frac{P}{(2\lambda)^{\mu-1}} \cdot \frac{D}{\Delta},\]
where \(\mu = \frac{\lambda-1}{2}\), \(P = \varphi(\beta)\varphi(\beta^{3})\varphi(\beta^{5}) \ldots \varphi(\beta^{\lambda-2})\), and
\[\varphi(\beta) = 1 + \gamma_1\beta + \gamma_2\beta^{2} + \gamma_3\beta^{3} + \ldots + \gamma_{\lambda-2}\beta^{\lambda-2}.\]
Here \(\beta\) is a primitive root of the equation \(\beta^{\lambda-1} = 1\), \(\gamma\) a primitive root of the congruence \(\gamma^{\lambda-1} \equiv 1, \Mo{\lambda}\), and \(\gamma_{\varkappa}\) the least positive residue of \(\gamma^{\varkappa}\) for the modulus \(\lambda\). Further, \(D\) is the determinant of the system of logarithms of the cyclotomic units, and \(\Delta\) the corresponding determinant for the system of fundamental units. As I have noted before, the two factors of which the class number \(H\) consists are both integers in their own right, and each has its own significance as a class number. The second factor \(\frac{D}{\Delta}\) by itself equals the number of classes of the ideal numbers formed from the periods of two terms \(\alpha+\alpha^{-1}\), \(\alpha^{2}+\alpha^{-2}\) etc. or, what amounts to the same thing, of those whose reciprocals (formed by replacing \(\alpha\) by \(\alpha^{-1}\)) are always in the same class. The first factor \(\frac{P}{(2\lambda)^{\mu-1}}\) by itself equals the number of classes of ideal numbers that give actual complex numbers when multiplied by their reciprocal ideal numbers. I will confine my investigation here to this class number, represented by the first factor \(\frac{P}{(2\lambda)^{\mu-1}}\).

Let \(p\) be a prime of the form \(\nu\lambda+1\), \(x\) a primitive root of the equation \(x^{p} = 1\), \(f(\alpha)\) an ideal prime factor of \(p\), \(g\) a primitive root modulo \(p\), and
\[F(\alpha, x) = x + \alpha x^{g} + \alpha^{2} x^{g^{2}} + \ldots + \alpha^{p-2} x^{g^{p-2}}.\]
Then, as I have proved before,
\[F(\alpha^{-1}, x)^{\lambda} = \pm f(\alpha)\cdot f(\alpha^{\gamma})^{\gamma_{-1}}\cdot f(\alpha^{\gamma^{2}})^{\gamma_{-2}} \ldots f(\alpha^{\gamma^{\lambda-2}})^{\gamma_1}.\]
Taking logarithms and replacing \(\alpha\) by \(\alpha^{\gamma^{\varkappa}}\), we therefore have, with the summation sign \(\sum\), \NFolio{K40a}{197}\[\lambda l F(\alpha^{-\gamma^{\varkappa}}, x) = \sum\limits_{0}^{\lambda-2}{}_{h} \gamma_{-h} l f(\alpha^{\gamma^{\varkappa+h}}).\]
Multiply this equation by \(\beta^{(2m+1)\varkappa}\) and take the sum for \(\varkappa = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots \lambda-2\). This gives
\[\lambda \sum\limits_{0}^{\lambda-2}{}_{\varkappa} \beta^{(2m+1)\varkappa} l F(\alpha^{-\gamma^{\varkappa}}, x) = \sum\limits_{0}^{\lambda-2}{}_{\varkappa} \sum\limits_{0}^{\lambda-2}{}_{h} \gamma_{-h} \beta^{(2m+1)\varkappa} l f(\alpha^{\gamma^{\varkappa+h}}).\]
If we substitute \(\varkappa-h\) for \(\varkappa\) on the right, the double sum separates into the product of two single sums, and we get
\[\lambda \sum\limits_{0}^{\lambda-2}{}_{\varkappa} \beta^{(2m+1)\varkappa} l F(\alpha^{-\gamma^{\varkappa}}, x) = \sum\limits_{0}^{\lambda-2}{}_{h} \gamma_{-h} \beta^{-(2m+1)h}\cdot \sum\limits_{0}^{\lambda-2}{}_{\varkappa} \beta^{(2m+1)\varkappa} l f(\alpha^{\gamma^{\varkappa}}).\]

But \(\sum\limits_{0}^{\lambda-2}{}_{h} \gamma_{-h} \beta^{-(2m+1)h}\) is exactly the quantity that occurs in the expression for \(\frac{P}{(2\lambda)^{\mu-1}}\) and was denoted above by \(\varphi(\beta^{2m+1})\). So we use the same notation here and divide by \(\varphi(\beta^{2m+1})\), giving
\[\frac{\lambda \sum\limits_{0}^{\lambda-2}{}_{\varkappa} \beta^{(2m+1)\varkappa} l F(\alpha^{-\gamma^{\varkappa}}, x)}{\varphi(\beta^{2m+1})} = \sum\limits_{0}^{\lambda-2}{}_{\varkappa} \beta^{(2m+1)\varkappa} l f(\alpha^{\gamma^{\varkappa}}).\]
Finally, taking the sum on both sides over \(m = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots \mu-1\) gives
\[\sum\limits_{0}^{\mu-1}{}_{m} \frac{\lambda}{\varphi(\beta^{2m+1})}\cdot \sum\limits_{0}^{\lambda-2}{}_{\varkappa} \beta^{(2m+1)\varkappa} l F(\alpha^{-\gamma^{\varkappa}}, x) = \mu l \left(\frac{f(\alpha)}{f(\alpha^{-1})}\right).\]
I now use the \Sp{least non-complex integer that is divisible without remainder by all the complex numbers \(\varphi(\beta)\), \(\varphi(\beta^{3})\), \(\varphi(\beta^{5}) \ldots \varphi(\beta^{\lambda-2})\)}. As is easy to see, it is always a multiple of 2 and also of \(\lambda\), and for that reason I will denote it by \(2\lambda Q\). Since \(2\lambda Q\) is divisible without remainder by each complex number of the form \(\varphi(\beta^{2m+1})\), every fraction of the form \(\frac{\lambda}{\varphi(\beta^{2m+1})}\) can be written as a fraction with denominator \(2Q\) and with a complex integer numerator (containing \(\beta\)). If all the fractions on the left-hand side \NFolio{K40a}{198}of the equation above are given the common denominator \(2Q\) and we carry out the summation over \(m\), then \(\beta\) necessarily disappears from the equation, and we get an equation of the form
\[\frac{\sum\limits_{0}^{\lambda-2}{}_{\varkappa} A_{\varkappa} l F(\alpha^{-\gamma^{\varkappa}}, x)}{2Q} = \mu l \left(\frac{f(\alpha)}{f(\alpha^{-1})}\right),\]
in which the coefficients \(A_{\varkappa}\) are integers. Now multiply by \(2Q\) and go back from logarithms to numbers. This gives
\[{\prod}_{\varkappa} F(\alpha^{-\gamma^{\varkappa}}, x)^{A_{\varkappa}} = \left(\frac{f(\alpha)}{f(\alpha^{-1})}\right)^{(\lambda-1)Q}.\]
The root \(x\) necessarily drops out of the product on the left of this equation of its own accord; that product is \Sp{an actual complex number containing only \(\alpha\).} On the other hand, \(\frac{f(\alpha)}{f(\alpha^{-1})}\) is an ideal complex number that becomes actual when multiplied by its reciprocal. It is also the representative of all ideal complex numbers of this kind, even though it involves only ideal prime factors of primes of the form \(p = \nu\lambda+1\). For according to a theorem I proved in Crelle's Journal, vol. 35, p. \Go{en-f-K27-357}{357}, the ideal prime factors of primes belonging to the other linear forms give rise to no separate classes of ideal numbers. Thus:

The \((\lambda-1)Q\)th power of every ideal number of the kind at issue here is an actual complex number.

\noindent The factor \(\lambda-1\) in this exponent drops out of its own accord whenever the class number \(\frac{P}{(2\lambda)^{\mu-1}}\) is prime to \(\lambda-1\); in any case, it can be replaced by just the greatest common divisor of the class number and \(\lambda-1\). Calling this \(c\), we can see that every determinant \(\lambda\) for which \(cQ\) is less than the class number is irregular. The number of all classes of ideal numbers, apart from the divisor \((2\lambda)^{\mu-1}\), equals the \Sp{product} of all the complex numbers \(\varphi(\beta)\), \(\varphi(\beta^{3}) \ldots \varphi(\beta^{\lambda-2})\); \NFolio{K40a}{199}but the exponent that suffices to make all ideal numbers actual contains, apart from \(c\), only \Sp{the integer that is divisible without remainder by all those same complex numbers}. Since in general the least number divisible without remainder by a number of given numbers is less than their product, we can see that irregularity of the determinants must be the rule for the complex numbers at issue here, and regular determinants, by contrast, only the exceptions. Even if this does not seem to be borne out for a certain number of small determinants that can be calculated as examples, it follows incontrovertibly from what I have proved here that irregularity must become more and more frequent for larger determinants. Gauss made the same observation about the determinants of quadratic forms with negative determinant, by induction from his very extensive tables of calculated class numbers.

For the primes \(\lambda\) within the first hundred, I calculated the class numbers, not without considerable effort, and published them in Liouville's Journal. Among these, only the determinants 29, 31, 41, and 71 can be irregular, since their class numbers contain repeated factors. I tested them by the method given here and used it to prove rigorously that the determinant 29, whose class number is 8, is an irregular determinant with exponent of irregularity 4, so that already the square of every ideal complex number formed from \(29\)th roots of unity becomes actual. The determinant 31, on the other hand, whose class number is 9, is regular, or in other words, there are always ideal numbers for it whose ninth power, but no lower power, is actual. The determinant 41, whose class number is 121, is irregular, and its exponent of irregularity is 11. Finally, the determinant 71, whose class number is \(7\cdot 7\cdot 79241\) (not \(7\cdot 7\cdot 29\cdot 3851\), as Liouville's Journal, through an oversight, \NFolio{K40a}{200}has it), is regular despite the factor 7 that occurs twice in this number.

\selectlanguage{english}\frenchspacing
\UnitStart{19}{PAPER 19}{19. Expressions formed from complex units (1855)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 50 (1855), no.~13, pp.~212--232}
\PaperTitle{On a Special Kind of Expression Formed from Complex Units.}
\NFolio{K42}{212}\Center{(By Dr. \Name{E. E. Kummer}, Professor at the University of Breslau.)}
\Head{\SecMark{19-sI}{I}I.}
In a paper in this journal (vol. 44, p. \Go{en-f-K40-106}{106}) on the supplementary theorems of the general law of reciprocity for power residues, I gave a generalization of the theory of \emph{cyclotomy} that starts from the familiar complex numbers of cyclotomy denoted by \(\psi(\alpha)\) by \Name{Jacobi} and goes just far enough to solve the problem treated in that paper. A substantially different generalization of the theory of cyclotomy, which I devised some time ago to use in proving the general laws of reciprocity, starts from the familiar \emph{resolvent of Lagrange in cyclotomy}. Although it did not fully meet my expectations for the laws of reciprocity, it is nevertheless remarkable in its own right and sheds unexpected light on several difficult points in the general theory of complex numbers. I will therefore develop it briefly below.

The expressions formed from complex units that are analogous to the \emph{resolvent of Lagrange in cyclotomy} and are to be treated here are all included in the following form:
\[1 + \varepsilon(x) + \varepsilon(x)\varepsilon(x^{g}) + \varepsilon(x)\varepsilon(x^{g})\varepsilon(x^{g^{2}}) + \cdots + \varepsilon(x)\varepsilon(x^{g}) \ldots \varepsilon\left(x^{g^{p-3}}\right),\]
where \(p\) denotes a \emph{prime number}, \(x\) an \emph{imaginary} root of the equation \(x^{p} = 1\), \(g\) a \emph{primitive} root of the congruence \(g^{p-1} \equiv 1, \Mo{p}\), and \(\varepsilon(x)\) a \emph{complex unit} whose \emph{norm}, taken with respect to the different values of \(x\), is to be \emph{one}. To give the investigation the necessary generality from the outset, we will not assume here that the coefficients in the complex unit \(\varepsilon(x)\) are \emph{integers}; instead we will leave them entirely unspecified for now, \NFolio{K42}{213}so that they may themselves be irrational, but always in such a way that
\[N\varepsilon(x) = \varepsilon(x)\varepsilon(x^{g})\varepsilon(x^{g^{2}}) \ldots \varepsilon\left(x^{g^{p-2}}\right) = 1\]
and \(\varepsilon(x)\) is a rational function of \(x\) alone.

Since the expression given above is completely determined by the unit \(\varepsilon(x)\) on which it is based, we will treat it as a function of this unit and denote it by \(P\varepsilon(x)\), so that
\[P\varepsilon(x) = 1 + \varepsilon(x) + \varepsilon(x)\varepsilon(x^{g}) + \cdots + \varepsilon(x)\varepsilon(x^{g}) \ldots \varepsilon\left(x^{g^{p-3}}\right).\]
The \(p-1\) terms of this expression form a complete period. For if we imagine continuing them according to the same rule, then by the condition
\[N\varepsilon(x) = 1\]
the \(p\)th term equals the first, the \(p+1\)st term equals the second, and so on. It follows that if we change \(x\) to \(x^{g}\) in this expression and then multiply by \(\varepsilon(x)\), the expression stays entirely unchanged: all that happens is that the first term becomes the second, the second becomes the third, and so on, and the last becomes the first. Thus the first fundamental property of these expressions is
\[\EqKey{en-eq-872-1}\varepsilon(x)P\varepsilon(x^{g}) = P\varepsilon(x), \tag{1.}\]
which at once gives the more general property
\[\EqKey{en-eq-872-2}\varepsilon(x)\varepsilon(x^{g}) \ldots \varepsilon\left(x^{g^{h-1}}\right) P\varepsilon\left(x^{g^{h}}\right) = P\varepsilon(x). \tag{2.}\]

When \(x\) is changed to \(x^{g^{h}}\), then, this expression changes only by acquiring a certain complex unit as a factor. The expressions
\[P\varepsilon(x), P\varepsilon(x^{g}), P\varepsilon(x^{g^{2}}), \ldots P\varepsilon\left(x^{g^{p-2}}\right)\]
are all to be counted as equal apart from the units that accompany them.

If in equation \Go{en-eq-872-2}{(2.)} we set \(h = 1, 2, 3 \ldots p-1\) in turn and multiply the resulting equations together, we get
\[\varepsilon(x)^{p-1}\cdot \varepsilon(x^{g})^{p-2}\cdot \varepsilon(x^{g^{2}})^{p-3} \ldots \varepsilon\left(x^{g^{p-2}}\right)^{1}\cdot NP\varepsilon(x) = (P\varepsilon(x))^{p-1}, \tag{3.}\]
from which
\[NP\varepsilon(x) = \varepsilon(x^{g})^{1} \varepsilon(x^{g^{2}})^{2} \ldots \varepsilon\left(x^{g^{p-2}}\right)^{p-2} (P\varepsilon(x))^{p-1} \tag{4.}\]
follows at once.

\NFolio{K42}{214}Let \(e(x)\) now be a second, entirely arbitrary complex unit. For it too we have
\[e(x)Pe(x^{g}) = Pe(x),\]
and multiplying this equation by the corresponding equation \Go{en-eq-872-1}{(1.)} gives
\[\varepsilon(x)e(x)P\varepsilon(x^{g})Pe(x^{g}) = P\varepsilon(x)Pe(x).\]
Since the product of the two units \(\varepsilon(x)e(x)\) is itself a unit, we also have
\[\varepsilon(x)e(x)P(\varepsilon(x^{g})e(x^{g})) = P(\varepsilon(x)e(x))\]
for this product, and dividing the preceding equation by this one gives
\[\frac{P\varepsilon(x^{g})Pe(x^{g})}{P(\varepsilon(x^{g})e(x^{g}))} = \frac{P\varepsilon(x)Pe(x)}{P(\varepsilon(x)e(x))}.\]
In the same way, equation \Go{en-eq-872-2}{(2.)} shows that, more generally,
\[\frac{P\varepsilon(x^{g^{h}})Pe(x^{g^{h}})}{P(\varepsilon(x^{g^{h}})e(x^{g^{h}}))} = \frac{P\varepsilon(x)Pe(x)}{P(\varepsilon(x)e(x))} \text{ holds.}\]

As we can see from this, the expression on both sides of the equation stays completely unchanged when any other imaginary root of the equation \(x^{p} = 1\) is substituted for \(x\). It follows immediately that the expression does not really contain the root \(x\) at all, but only the quantities that occur in the coefficients of the units \(\varepsilon(x)\) and \(e(x)\). Thus we have
\[\frac{P\varepsilon(x)Pe(x)}{P(\varepsilon(x)e(x))} = A,\]
or
\[\EqKey{en-eq-876-5}P\varepsilon(x)Pe(x) = AP(\varepsilon(x)e(x)), \tag{5.}\]
where \(A\) is a quantity that does \emph{not} contain the root \(x\). This is the \emph{second} general fundamental property of these expressions.

One special result in particular should be noted. If we take \(e(x) = \frac{1}{\varepsilon(x)}\), we find
\[P\varepsilon(x)\cdot P\left(\frac{1}{\varepsilon(x)}\right) = B, \tag{6.}\]
where \(B\) is a quantity independent of \(x\).

For certain choices of the units \(\varepsilon(x)\) and \(e(x)\), the expressions \(P\varepsilon(x)\) and \(Pe(x)\) can be zero, \NFolio{K42}{215}and really are zero. In these cases their fundamental properties just stated are not incorrect, but they tell us nothing. We can now, however, easily avoid these unfavorable cases by making slight changes in the units \(\varepsilon(x)\) or \(e(x)\).

The fundamental properties we have found for the expressions \(P\varepsilon(x)\) show at once their analogy with the expression of \Name{Lagrange} in cyclotomy,
\[F(\alpha, x) = x + \alpha x^{g} + \alpha^{2}x^{g^{2}} + \cdots + \alpha^{p-2}x^{g^{p-2}},\]
in which \(\alpha\) denotes any root of the equation \(\alpha^{p-1} = 1\). Its familiar properties, namely
\[\begin{gathered} \alpha^{h}F(\alpha, x^{g^{h}}) = F(\alpha, x), \quad \frac{F(\alpha, x)F(\alpha^{r}, x)}{F(\alpha^{r+1}, x)} = \Psi_r(\alpha),\\ F(\alpha, x)F(\alpha^{-1}, x) = \pm p \end{gathered},\]
are obviously completely analogous to the general properties of the expressions \(P\varepsilon(x)\) stated in equations (2, 5, and 6.). The agreement in their fundamental properties is due simply to the fact that the resolvent \(F(\alpha, x)\) of \Name{Lagrange} for the cyclotomic equation is in fact only a special case of the more general expression \(P\varepsilon(x)\). For if we take the unit \(\varepsilon(x) = \alpha x^{g-1}\), whose norm with respect to \(x\) is \(\alpha^{p-1}\) and hence \emph{one}, we have
\[xP(\alpha x^{g-1}) = x + \alpha x^{g} + \alpha^{2}x^{g^{2}} + \cdots + \alpha^{p-2}x^{g^{p-2}} = F(\alpha, x).\]

\Head{\SecMark{19-sII}{II}II.}
For the purposes of this article, we will now specify the units on which we base our expressions a little more closely: their coefficients are to be \emph{complex} \emph{integers} formed from the roots of the equation \(\alpha^{\lambda} = 1\), where \(\lambda\) is a \emph{prime number}, and specifically a factor of \(p-1\), so that the prime number \(p\) has the form \(p = \nu\lambda+1\). Accordingly, I now denote the complex units we will use by \(\varepsilon(\alpha, x)\) and \(e(\alpha, x)\) and, to prevent misunderstandings, repeat that they are to be \emph{polynomials} in the two roots \(\alpha\) and \(x\) with integer coefficients, and that the norms of these units taken with respect to \(x\) alone must be \emph{one}.

\NFolio{K42}{216}The expression \(P\varepsilon(\alpha, x)\), which may be viewed as a complex integer with integer coefficients containing the two different roots of unity \(\alpha\) and \(x\), is now to be decomposed into its ideal or actual prime factors. For this more general kind of complex number, and in fact for complex numbers formed from the \(n\)th roots of unity (where \(n\) is composite), there are definite ideal prime factors, just as there are for those for which \(n = \lambda\), a prime number, whose theory I have worked out in full and published. The same main theorems also hold for them: every given complex number contains only a finite number of fixed, determinate ideal prime factors; two complex numbers that contain exactly the same ideal prime factors differ only by a unit that may appear as a factor; and a certain power of every ideal number equals an actual complex number. Besides these general theorems, all we need for the present investigation is a closer knowledge of the ideal prime factors of the number \(p\) itself for complex numbers formed from both \(p\)th and \(\lambda\)th roots of unity.

If \(p\) is a prime number of the form \(p = \nu\lambda+1\), as we have assumed, then for the complex numbers that contain the root \(x\) alone, \(1-x\) is, as we know, the only prime factor of \(p\). For the complex numbers that contain only \(\alpha\) and not \(x\), there are \(\lambda-1\) distinct ideal prime factors of \(p\), which we will denote by
\[f(\alpha), f(\alpha^{\gamma}), f(\alpha^{\gamma^{2}}), \ldots f(\alpha^{\gamma^{\lambda-2}}),\]
where \(\gamma\) is a \emph{primitive root} of the congruence \(\gamma^{\lambda-1} \equiv 1, \Mo{\lambda}\). If we now denote an ideal prime factor of \(p\) for the complex numbers that contain both \(\alpha\) and \(x\) by \(f(\alpha, x)\), we have
\[\begin{aligned} f(\alpha, x)f(\alpha, x^{g})f(\alpha, x^{g^{2}}) \ldots f(\alpha, x^{g^{p-2}}) &= E(\alpha)f(\alpha),\\ f(\alpha, x)f(\alpha^{\gamma}, x)f(\alpha^{\gamma^{2}}, x) \ldots f(\alpha^{\gamma^{\lambda-2}}, x) &= E(x)(1-x). \end{aligned}\]

The prime factors \(f(\alpha, x)\), \(f(\alpha, x^{g})\), \(f(\alpha, x^{g^{2}})\), etc., which differ only in the values of \(x\), are all to be counted as equal, just as the factors \(1-x\), \(1-x^{g}\), \(1-x^{g^{2}}\), etc., are equal to one another apart from units. Thus there are only \(\lambda-1\) truly distinct ideal prime factors of the form \(f(\alpha^{\gamma^{i}}, x^{g^{h}})\) \NFolio{K42}{217}in \(p\), namely
\[f(\alpha, x), f(\alpha^{\gamma}, x), f(\alpha^{\gamma^{2}}, x), \ldots f(\alpha^{\gamma^{\lambda-2}}, x).\]
Accordingly, we also have
\[f(\alpha, x)^{p-1} = E(\alpha, x)f(\alpha),\]
where \(E(\alpha, x)\) denotes a unit.

To find whether a given complex number \(\varphi(\alpha, x)\) contains a particular one of the \(\lambda-1\) distinct ideal prime factors of \(p\), for example the ideal prime factor \(f(\alpha^{\gamma^{h}}, x)\), we need only see whether the same complex number, with \emph{one} substituted for \(x\), contains the prime factor \(f(\alpha^{\gamma^{h}})\). For if \(\varphi(\alpha, 1)\) contains the prime factor \(f(\alpha^{\gamma^{h}})\), then \(\varphi(\alpha, x)\) also contains the ideal prime factor \(f(\alpha^{\gamma^{h}}, x)\); and if \(\varphi(\alpha, 1)\) does not contain the prime factor \(f(\alpha^{\gamma^{h}})\), then \(\varphi(\alpha, x)\) does not contain the prime factor \(f(\alpha^{\gamma^{h}}, x)\) either.

These general and special theorems about the ideal prime factors of complex numbers that contain both roots of unity \(\alpha\) and \(x\) can be proved by the same principles that I developed in full for complex numbers containing only the root \(\alpha\) in this journal (vol. 35, p. \Go{en-f-K27-327}{327} ff.). For this reason I think I may dispense for now with working out the proofs of the auxiliary theorems stated here, and I will apply them at once to the decomposition of the complex number \(P\varepsilon(\alpha, x)\).

By the first fundamental property of the expressions above, we have
\[\varepsilon(\alpha, x)P\varepsilon(\alpha, x^{g}) = P\varepsilon(\alpha, x).\]
If we take the \emph{norm} on both sides with respect to \(\alpha\) alone, that is, the product for all the values \(\alpha\), \(\alpha^{\gamma}\), \(\alpha^{\gamma^{2}}\), \(\ldots\) \(\alpha^{\gamma^{\lambda-2}}\), then, denoting this partial norm by \(N_{\alpha}\), we have
\[N_{\alpha}\varepsilon(\alpha, x)\cdot N_{\alpha}P\varepsilon(\alpha, x^{g}) = N_{\alpha}P\varepsilon(\alpha, x),\]
and if we set
\[N_{\alpha}\varepsilon(\alpha, x) = E(x), \quad N_{\alpha}P\varepsilon(\alpha, x) = F(x),\]
then
\[E(x)F(x^{g}) = F(x).\]

But by the familiar theory \NFolio{K42}{218}of complex numbers that contain \(x\) alone and no other irrationality, the only number \(F(x)\) that can satisfy such an equation is one of the form
\[F(x) = C\cdot E(x)(1-x)^{r},\]
in which \(C\) is a non-complex integer, \(E(x)\) a complex unit, and \(r\) an integer. We therefore have
\[N_{\alpha}P\varepsilon(\alpha, x) = C\cdot E(x)(1-x)^{r}.\]

It follows that the complex number \(P\varepsilon(\alpha, x)\) itself can contain only factors of one of the following three kinds: \emph{first}, those whose norms with respect to \(\alpha\) alone are non-complex integers, so that the factors contain no \(x\) and can only have the form \(\varphi(\alpha)\); \emph{second}, those whose norms with respect to \(\alpha\) are units, so that the factors themselves can only be units of the form \(E(\alpha, x)\); and finally, \emph{third}, those whose norms with respect to \(\alpha\) equal \(1-x\) or a power of \(1-x\), so that the only such factors are the ideal prime factors of \(1-x\), or, what amounts to the same thing, of \(p\), namely
\[f(\alpha, x), f(\alpha^{\gamma}, x), f(\alpha^{\gamma^{2}}, x), \ldots f(\alpha^{\gamma^{\lambda-2}}, x).\]
The expression \(P\varepsilon(\alpha, x)\) can therefore always be given the following form:
\[P\varepsilon(\alpha, x) = \varphi(\alpha)E(\alpha, x)f(\alpha, x)^{m}\cdot f(\alpha^{\gamma}, x)^{m_1}\cdot f(\alpha^{\gamma^{2}}, x)^{m_2} \ldots f(\alpha^{\gamma^{\lambda-2}}, x)^{m_{\lambda-2}}.\]

To determine the exponents \(m\), \(m_1\), \(m_2\), \(\ldots\) \(m_{\lambda-2}\), which we will now do in general, it is essential to note that all multiples of \(p-1\) they may contain can be disregarded entirely. For by the property of the ideal complex prime factors of \(p\),
\[f(\alpha^{\gamma^{h}}, x)^{p-1} = f(\alpha^{\gamma^{h}})E(\alpha^{\gamma^{h}}, x),\]
the \((p-1)\)st power of such a prime factor equals a complex number containing only \(\alpha\), multiplied by a unit. We can therefore always take these as included in the factor \(\varphi(\alpha)\) and the unit \(E(\alpha, x)\). With this in mind, the easiest way to determine the exponents \(m\), \(m_1\), \(\ldots\) \(m_{\lambda-2}\) is to consider the expression
\[P\left(\frac{1-x^{g^{r}}}{1-x}\varepsilon(\alpha, x)\right)\]
and ask under what condition it does not contain one of the ideal prime factors of \(p\), for example \(f(\alpha^{\gamma^{h}}, x)\). By what we noted above, the necessary \NFolio{K42}{219}and sufficient condition is that this expression at \(x = 1\), namely
\[1 + g^{r}\varepsilon(\alpha, 1) + g^{2r}\varepsilon(\alpha, 1)^{2} + \cdots + g^{(p-2)r}\varepsilon(\alpha, 1)^{p-2},\]
does not contain the factor \(f\left(\alpha^{\gamma^{h}}\right)\). But, as is well known, every complex number containing only the one root of unity \(\alpha\) is congruent for the modulus \(f\left(\alpha^{\gamma^{h}}\right)\), an ideal prime factor of \(p\), to a non-complex integer, which in turn can be written as a power of the primitive root \(g\) if it is not congruent to zero. If we therefore set
\[\varepsilon(\alpha, 1) \equiv g^{s}, \Mo{f\left(\alpha^{\gamma^{h}}\right)},\]
the condition above becomes
\[1 + g^{r+s} + g^{2r+2s} + \cdots + g^{(p-2)(r+s)} \text{ not } \equiv 0,\]
for the modulus \(f\left(\alpha^{\gamma^{h}}\right)\) and hence also for the modulus \(p\). It follows immediately that we must have
\[r+s \equiv 0, \Mo{p-1}.\]
Now by the fundamental property we have
\[A \cdot P\left(\frac{1-x^{g^{r}}}{1-x}\varepsilon(\alpha, x)\right) = P\left(\frac{1-x^{g^{r}}}{1-x}\right)\cdot P\varepsilon(\alpha, x),\]
where \(A\) is independent of the root of unity \(x\). Further, from the very definition of the expressions denoted by \(P\varepsilon(x)\), it is easy to show that
\[P\left(\frac{1-x^{g^{r}}}{1-x}\right) = \frac{C}{(1-x)(1-x^{g}) \ldots (1-x^{g^{r-1}})} = \frac{CE(x)}{(1-x)^{r}},\]
where \(C\) is an integer and \(E(x)\) a unit. Thus the ideal prime factor \(f(\alpha^{\gamma^{h}}, x)\) of \(p\) occurs in \(P\left(\frac{1-x^{g^{r}}}{1-x}\right)\) exactly \((p-1-r)\) times, and since it occurs in \(P\varepsilon(\alpha, x)\) exactly \(m_h\) times according to the form set out above, it follows that
\[P\left(\frac{1-x^{g^{r}}}{1-x}\varepsilon(\alpha, x)\right)\]
contains this ideal prime factor \((p-1-r+m_h)\) times, with \(p-1\), or any multiple of \(p-1\), allowed to be added or dropped. The condition that this expression not contain the ideal prime factor \(f(\alpha^{\gamma^{h}}, x)\) is therefore
\[m_h - r \equiv 0, \Mo{p-1},\]
\NFolio{K42}{220}and since we found above that the same condition is
\[r+s \equiv 0, \Mo{p-1},\]
we get
\[s \equiv -m_h, \Mo{p-1},\]
and hence
\[\varepsilon(\alpha, 1) \equiv g^{-m_h}, \Mo{f(\alpha^{\gamma^{h}})}.\]
This congruence determines the exponents \(m\), \(m_1\), \(\ldots\) \(m_{\lambda-2}\) as required.

To write this congruence in its simplest form, I change \(\alpha\) to \(\alpha^{\gamma^{-h}}\). This gives
\[\varepsilon(\alpha^{\gamma^{-h}}, 1) \equiv g^{-m_h}, \Mo{f(\alpha)}.\]
Further, I use \(\operatorname{Ind.} \varphi(\alpha)\) in general to denote the index of the complex number \(\varphi(\alpha)\) for the modulus \(f(\alpha)\) and the primitive root \(g\). Then
\[\EqKey{en-eq-891-7}m_h \equiv -\operatorname{Ind.} \varepsilon(\alpha^{\gamma^{-h}}, 1), \Mo{p-1} \tag{7.}\]
determines the exponents in the expression
\[P\varepsilon(\alpha, x) = \varphi(\alpha)E(\alpha, x)\cdot f(\alpha, x)^{m}\cdot f(\alpha^{\gamma}, x)^{m_1}\cdot f(\alpha^{\gamma^{2}}, x)^{m_2} \ldots f(\alpha^{\gamma^{\lambda-2}}, x)^{m_{\lambda-2}}. \tag{8.}\]
as required.

This general formula includes, among other things, the decomposition of the resolvent of \Name{Lagrange} in cyclotomy, denoted above by \(F(\alpha, x)\), into its ideal prime factors. For this resolvent, with the aid of the equation \(F(\alpha, x)F(\alpha^{-1}, x) = p\), the exponents \(m\), \(m_1\), \(\ldots\) \(m_{\lambda-2}\) are determined completely, not just by congruences for the modulus \(p-1\). For if we take \(\varepsilon(\alpha, x) = \alpha^{-1}x^{g-1}\), we get
\[F(\alpha^{-1}, x) = E(\alpha, x)f(\alpha, x)^{\nu}\cdot f(\alpha^{\gamma}, x)^{\nu\gamma_{-1}} f(\alpha^{\gamma^{2}}, x)^{\nu\gamma_{-2}} \ldots f(\alpha^{\gamma^{\lambda-2}}, x)^{\nu\gamma_{-(\lambda-2)}},\]
where \(E(\alpha, x)\) denotes a unit and \(\gamma_{-h}\) denotes the least positive number congruent to the power \(\gamma^{-h}\) for the modulus \(\lambda\), with \(\nu = \frac{p-1}{\lambda}\). This expression agrees completely with the one I gave earlier for the \(\lambda\)th power of this resolvent of \Name{Lagrange}.

For the application we are to make here of the decomposition of the expression \(P\varepsilon(\alpha, x)\) into its ideal prime factors, let us take for \(\varepsilon(\alpha, x)\) a particular unit that contains not the roots \(x\), \(x^{g}\), etc., themselves, but only their \(\lambda\) periods, each of \(\nu\) terms. \NFolio{K42}{221}If we denote any one of these periods by \(\eta_r\), so that
\[\eta_r = x^{g^{r}} + x^{g^{\lambda+r}} + x^{g^{2\lambda+r}} + \cdots + x^{g^{(\nu-1)\lambda+r}},\]
then
\[(1-\alpha x)(1-\alpha x^{g^{\lambda}})(1-\alpha x^{g^{2\lambda}}) \ldots (1-\alpha x^{g^{(\nu-1)\lambda}}) = e(\alpha, \eta)\]
is a unit that contains only the periods \(\eta\), \(\eta_1\), \(\ldots\) \(\eta_{\lambda-1}\) and whose norm, taken with respect to these periods alone, is \emph{one}. From this unit let us now compose the following one:
\[E_n(\alpha, \eta) = e(\alpha, \eta)e(\alpha^{\gamma}, \eta)^{\gamma^{-2n}} e(\alpha^{\gamma^{2}}, \eta)^{\gamma^{-4n}} \ldots e(\alpha^{\gamma^{\lambda-2}}, \eta)^{\gamma^{-2(\lambda-2)n}},\]
and form the expression
\[PE_n(\alpha, \eta) = \varphi(\alpha)E(\alpha, x)f(\alpha, x)^{m} f(\alpha^{\gamma}, x)^{m_1} \ldots f(\alpha^{\gamma^{\lambda-2}}, x)^{m_{\lambda-2}}.\]

To determine the exponent \(m_h\) in general, we must give \(x\) the value \emph{one} in the unit \(E_n(\alpha^{\gamma^{-h}}, \eta)\), which then becomes
\[\left(1-\alpha^{\gamma^{-h}}\right)^{\nu} \left(1-\alpha^{\gamma^{1-h}}\right)^{\nu\gamma^{-2n}} \left(1-\alpha^{\gamma^{2-h}}\right)^{\nu\gamma^{-4n}} \ldots \left(1-\alpha^{\gamma^{\lambda-2-h}}\right)^{\nu\gamma^{-2(\lambda-2)n}}.\]
From this, by congruence \Go{en-eq-891-7}{(7.)}, it follows at once that
\[m_h \equiv -\nu \sum\limits_{0}^{\lambda-2}{}_{i} \gamma^{-2ni} \operatorname{Ind.}(1-\alpha^{\gamma^{i-h}}), \Mo{p-1},\]
and if we change \(i\) to \(i+h\) in this sum, we get
\[m_h \equiv -\nu\gamma^{-2nh} \sum\limits_{0}^{\lambda-2}{}_{i} \gamma^{-2ni} \operatorname{Ind.}(1-\alpha^{\gamma^{i}}), \Mo{p-1}.\]
If now, for brevity, we set
\[\sum\limits_{0}^{\lambda-2}{}_{i} \gamma^{-2ni} \operatorname{Ind.}(1-\alpha^{\gamma^{i}}) \equiv -s, \Mo{\lambda},\]
then
\[m_h \equiv \nu s\gamma^{-2nh},\]
and accordingly
\[PE_n(\alpha, \eta) = \varphi(\alpha)E(\alpha, x)\{f(\alpha, x)f(\alpha^{\gamma}, x)^{\gamma^{-2n}} \ldots f(\alpha^{\gamma^{\lambda-2}}, x)^{\gamma^{-2(\lambda-2)n}}\}^{\nu s}.\]

The right-hand side of this equation can also easily be written as a function of the \(\lambda\) periods \(\eta\), \(\eta_1\), \(\ldots\) \(\eta_{\lambda-1}\). For if we set
\[f(\alpha, x)f(\alpha, x^{g^{\lambda}})f(\alpha, x^{g^{2\lambda}}) \ldots f(\alpha, x^{g^{(\nu-1)\lambda}}) = f(\alpha, \eta),\]
then, since \(f(\alpha, x)\), \(f(\alpha, x^{g^{\lambda}})\), etc., are equal to one another apart from units, we also have
\[f(\alpha, \eta)^{\lambda} = f(\alpha) \text{ and } f(\alpha, \eta) = f(\alpha, x)^{\nu},\]
\NFolio{K42}{222}and using these expressions we get
\[\EqKey{en-eq-895-9}PE_n(\alpha, \eta) = \varphi(\alpha)E(\alpha, \eta)\{f(\alpha, \eta)f(\alpha^{\gamma}, \eta)^{\gamma^{-2n}} \ldots f(\alpha^{\gamma^{\lambda-2}}, \eta)^{\gamma^{-2(\lambda-2)n}}\}^{s}. \tag{9.}\]

Taking the \emph{norm} on both sides with respect to the \(\lambda\) periods and bearing in mind that \(Nf(\alpha, \eta) = f(\alpha)\), we have
\[NPE_n(\alpha, \eta) = \varphi(\alpha)^{\lambda}E(\alpha)\{f(\alpha)f(\alpha^{\gamma})^{\gamma^{-2n}} \ldots f(\alpha^{\gamma^{\lambda-2}})^{\gamma^{-2(\lambda-2)n}}\}^{s}. \tag{10.}\]

To make this expression still better suited to the use we will make of it below, let us use a unit that contains only the periods \(\eta\), \(\eta_1\), \(\ldots\) \(\eta_{\lambda-1}\) and is entirely independent of \(\alpha\), namely
\[\frac{(1-x^{g})(1-x^{g^{\lambda+1}})(1-x^{g^{2\lambda+1}}) \ldots (1-x^{g^{(\nu-1)\lambda+1}})}{(1-x)(1-x^{g^{\lambda}})(1-x^{g^{2\lambda}}) \ldots (1-x^{g^{(\nu-1)\lambda}})} = e(\eta).\]
For this unit the general rules given above make it very easy to find
\[P(e(\eta)^{s}) = C\cdot E(\eta)\{f(\alpha, \eta)f(\alpha^{\gamma}, \eta)f(\alpha^{\gamma^{2}}, \eta) \ldots f(\alpha^{\gamma^{\lambda-2}}, \eta)\}^{-s},\]
and multiplying this expression by \Go{en-eq-895-9}{(9.)} above and using the fundamental property \Go{en-eq-876-5}{(5.)}, we get the following result:
\[\begin{gathered} P(e(\eta)^{s}E_n(\alpha, \eta))\\ = \varphi(\alpha)E(\alpha, \eta)\{f(\alpha^{\gamma}, \eta)^{\gamma^{-2n}-1}\cdot f(\alpha^{\gamma^{2}}, \eta)^{\gamma^{-4n}-1} \ldots f(\alpha^{\gamma^{\lambda-2}}, \eta)^{\gamma^{-2(\lambda-2)n}-1}\}^{s}. \end{gathered} \tag{11.}\]
Finally, taking the norm with respect to the periods \(\eta\), \(\eta_1\), \(\ldots\) \(\eta_{\lambda-1}\), we also find
\[\EqKey{en-eq-897-12}\begin{gathered} NP(e(\eta)^{s}E_n(\alpha, \eta))\\ = \varphi(\alpha)^{\lambda}E(\alpha)\{f(\alpha^{\gamma})^{\gamma^{-2n}-1} f(\alpha^{\gamma^{2}})^{\gamma^{-4n}-1} \ldots f(\alpha^{\gamma^{\lambda-2}})^{\gamma^{-2(\lambda-2)n}-1}\}^{s}, \end{gathered} \tag{12.}\]
where
\[s \equiv -\sum\limits_{0}^{\lambda-2}{}_{i} \gamma^{-2ni} \operatorname{Ind}(1-\alpha^{\gamma^{i}}), \Mo{\lambda} \text{ holds.}\]

More is known about the quantity \(s\) from my paper on the supplementary theorems to the general laws of reciprocity (vol. 44 of this journal). As shown there (p. \Go{en-f-K40-99}{99}), it can be written in the following form:
\[s \equiv \frac{-2\operatorname{Ind} E_n(\alpha)}{\gamma^{2n}-1}, \tag{13.}\]
where \(E_n(\alpha)\) denotes the compound cyclotomic unit whose index is found in that paper, namely the unit
\[E_n(\alpha) = e(\alpha)e(\alpha^{\gamma})^{\gamma^{-2n}} e(\alpha^{\gamma^{2}})^{\gamma^{-4n}} \ldots e(\alpha^{\gamma^{\mu-1}})^{\gamma^{-2(\mu-1)n}},\]
\NFolio{K42}{223}for
\[\mu = \frac{1}{2}(\lambda-1) \text{ and } e(\alpha) = \sqrt{\frac{(1-\alpha^{\gamma})(1-\alpha^{-\gamma})}{(1-\alpha)(1-\alpha^{-1})}}.\]

\Head{\SecMark{19-sIII}{III}III.}
We will now apply the results we have found to the case of the general laws of reciprocity in which two conjugate complex primes are to be compared.

For this purpose we must first specify more closely the ideal or actual complex prime factors of \(p\) that occur in formula \Go{en-eq-897-12}{(12.)}, namely \(f(\alpha)\), \(f(\alpha^{\gamma})\), \(f(\alpha^{\gamma^{2}})\), etc., as to the units by which they may be multiplied. If they are ideal, we first raise them to a power with exponent \(H\), which makes them actual complex numbers. We then multiply these actual complex numbers by suitable units to bring them into the form I call \emph{primary}, in which the complex number must meet two conditions: \emph{first}, it must be congruent to a non-complex integer for the modulus \((1-\alpha)^{2}\); \emph{second}, when multiplied by its reciprocal, it must give a product congruent to a non-complex integer for the modulus \(\lambda\). As I proved earlier, every complex number formed from \(\lambda\)th roots of unity can be brought into this primary form, except when \(\lambda\) is one of those exceptional numbers that occur as factors of the numerator in one of the first \(\frac{1}{2}(\lambda-3)\) \Name{Bernoulli} numbers (see this journal, vol. 44, p. \Go{en-f-K40-138}{138} and p. \Go{en-f-K40-141}{141}). For these exceptional numbers even the least exponent \(H\) for which the power of \(f(\alpha)\) becomes \emph{actual} can be divisible by \(\lambda\), and for this reason we will exclude them from the present investigation.

Now if the prime factors \(f(\alpha)\), \(f(\alpha^{\gamma})\), etc., of \(p\) are taken in primary form, it is easy to see that the \(H\)th power of the product
\[f\left(\alpha^{\gamma}\right)^{\gamma^{-2n}-1}\cdot f\left(\alpha^{\gamma^{2}}\right)^{\gamma^{-4n}-1} \ldots f\left(\alpha^{\gamma^{\lambda-2}}\right)^{\gamma^{-2(\lambda-2)n}-1}\]
is congruent to a non-complex integer \(c\) for the modulus \(\lambda\). If we therefore raise both sides of equation \Go{en-eq-897-12}{(12.)} to the \(H\)th power and form a congruence for the modulus \(\lambda\), we get
\[[NP(e(\eta)^{s}\mathrm{E}_n(\alpha, \eta))]^{H} \equiv cE(\alpha)^{H}, \Mo{\lambda}.\]

\NFolio{K42}{224}By the fundamental properties of the expressions \(P\varepsilon(x)\) proved above in \Go{en-19-sI}{§ I}, the norm of such an expression can now be written in terms of a power of the expression itself, as follows:
\[NP(e(\eta)^{s}\mathrm{E}_n(\alpha, \eta)) = \prod\limits_{0}^{\lambda-1}{}_{i} e(\eta_i)^{si}\mathrm{E}_n(\alpha, \eta_i)^{i}\cdot (Pe(\eta)^{s}\mathrm{E}_n(\alpha, \eta))^{\lambda}.\]
If we note that for the modulus \(\lambda\) every \(\lambda\)th power of a complex number containing \(\alpha\) is congruent to a number independent of \(\alpha\), we find
\[NP(e(\eta)^{s}\mathrm{E}_n(\alpha, \eta)) \equiv C \prod\limits_{0}^{\lambda-1}{}_{i} \mathrm{E}_n(\alpha, \eta_i)^{i}, \Mo{\lambda},\]
where \(C\) is a complex number that contains the periods \(\eta\), \(\eta_1\), etc., but not the root of unity \(\alpha\). Comparing this congruence with the preceding one gives
\[cE(\alpha)^{H} \equiv C^{H} \prod\limits_{0}^{\lambda-1}{}_{i} \mathrm{E}_n(\alpha, \eta_i)^{iH}, \Mo{\lambda}.\]

From this we will now specify the unit \(E(\alpha)\), which has so far been left unspecified, more closely. For this purpose I take the \emph{logarithms} on both sides of the congruence, in the sense in which I developed the theory of logarithmic expressions for complex numbers in the paper cited several times above (this journal, vol. 44, p. \Go{en-f-K40-130}{130} etc.). If we also divide by \(H\), which by assumption is not divisible by \(\lambda\), this gives
\[l\left(\frac{E(\alpha)}{E(1)}\right) \equiv \sum\limits_{0}^{\lambda-1}{}_{i} i l\left(\frac{E_n(\alpha, \eta_i)}{E_n(1, \eta_i)}\right), \Mo{\lambda},\]
and since we have
\[\begin{aligned} E_n(\alpha, \eta) &= e(\alpha, \eta)e(\alpha^{\gamma}, \eta)^{\gamma^{-2n}} \ldots e(\alpha^{\gamma^{\lambda-2}}, \eta)^{\gamma^{-2(\lambda-2)n}},\\ e(\alpha, \eta) &= (1-\alpha x)(1-\alpha x^{g^{\lambda}}) \ldots (1-\alpha x^{g^{(\nu-1)\lambda}}) \end{aligned},\]
the expression easily takes the following form:
\[l\left(\frac{E(\alpha)}{E(1)}\right) \equiv \sum\limits_{0}^{p-2}{}_{i} \sum\limits_{0}^{\lambda-2}{}_{h} i\gamma^{-2nh} l\left(\frac{1-\alpha^{\gamma^{h}}x^{g^{i}}}{1-x^{g^{i}}}\right), \Mo{\lambda}.\]

I now use the general formula from my paper (vol. 44, p. \Go{en-f-K40-134}{134}), namely
\[\sum\limits_{0}^{\lambda-2}{}_{h} \gamma^{-kh} l\left(\frac{\varphi(\alpha^{\gamma^{h}})}{\varphi(1)}\right) \equiv \frac{d_0^{k} l \varphi(e^{v})}{dv^{k}} X_k(\alpha), \Mo{\lambda},\]
\NFolio{K42}{225}in which
\[X_k(\alpha) = \alpha + \gamma^{-k}\alpha^{\gamma} + \gamma^{-2k}\alpha^{\gamma^{2}} + \cdots + \gamma^{-(\lambda-2)k}\alpha^{\gamma^{\lambda-2}}.\]
By this formula, if \(\varphi(\alpha)\) is taken here to be \(1-\alpha x^{g^{i}}\), the expression we found becomes
\[l\left(\frac{E(\alpha)}{E(1)}\right) \equiv \sum\limits_{0}^{p-2}{}_{i} \frac{i d_0^{2n} l(1-e^{v}x^{g^{i}})}{dv^{2n}} X_{2n}(\alpha), \Mo{\lambda},\]
or, if for brevity we set
\[\sum\limits_{0}^{p-2}{}_{i} \frac{i d_0^{2n} l(1-e^{v}x^{g^{i}})}{dv^{2n}} \equiv D_n, \Mo{\lambda}, \tag{14.}\]
it becomes
\[l\left(\frac{E(\alpha)}{E(1)}\right) \equiv D_n X_{2n}(\alpha), \Mo{\lambda}.\]

But for the compound cyclotomic unit \(E_n(\alpha)\), the same one that was fully defined above in \Go{en-19-sII}{§ II}, we have, by p. \Go{en-f-K40-139}{139} of the paper cited,
\[l\left(\frac{E_n(\alpha)}{E_n(1)}\right) \equiv \frac{(-1)^{n+1}(\gamma^{2n}-1)B_n}{4n} X_{2n}(\alpha), \Mo{\lambda},\]
where \(B_n\) denotes the \(n\)th \Name{Bernoulli} number. So if \(M_n\) is determined by the congruence
\[\EqKey{en-eq-906-15}\frac{(-1)^{n+1}(\gamma^{2n}-1)B_n}{4n} \cdot M_n \equiv D_n, \Mo{\lambda}, \tag{15.}\]
we have
\[l\left(\frac{E(\alpha)}{E(1)}\right) \equiv M_n\cdot l\left(\frac{E_n(\alpha)}{E_n(1)}\right),\]
from which, by the familiar theory of these logarithmic expressions and of units, we readily get
\[E(\alpha) = \mathrm{E}_n(\alpha)^{M_n}. \tag{16.}\]
This determines the unit \(E(\alpha)\) in equation \Go{en-eq-897-12}{(12.)} as required.

The particular law of reciprocity to be developed here lies entirely in congruence \Go{en-eq-906-15}{(15.)}, which connects \(M_n\) and \(D_n\). Both quantities can in fact be expressed in terms of the indices of the complex primes \(f(\alpha^{\gamma})\), \(f(\alpha^{\gamma^{2}})\), \(\ldots\) \(f(\alpha^{\gamma^{\lambda-2}})\), taken for the modulus \(f(\alpha)\), so that this congruence gives as many reciprocity equations as there are values \(1\), \(2\), \(3\), \(\ldots\) \(\frac{1}{2}(\lambda-3)\) of \(n\). From these equations \NFolio{K42}{226}the simple law, in the form in which I found it long ago by induction, follows easily. I begin by working out the quantity
\[D_n \equiv \sum\limits_{0}^{p-2}{}_{i} \frac{i d_0^{2n} l(1-e^{v}x^{g^{i}})}{dv^{2n}}, \Mo{\lambda}.\]

First we have
\[\frac{dl(1-e^{v}x)}{dv} = \frac{-e^{v}x}{1-e^{v}x},\]
which can be put in the following form:
\[\frac{-e^{v}x}{1-e^{v}x} = \frac{x + (1+e^{v})x^{2} + (1+e^{v}+e^{2v})x^{3} + \cdots + (1+e^{v}+\cdots+e^{(p-1)v})x^{p}}{1+e^{v}+e^{2v}+\cdots+e^{(p-1)v}}.\]
Multiplication by the denominator \(1-e^{v}x\) shows at once that this is correct. If we now take the \((2n-1)\)st derivative of this fraction and set \(v = 0\), all the derivatives of the denominator \(1+e^{v}+\cdots+e^{(p-1)v}\), from the first through the \((2n-1)\)st, are congruent to \emph{zero} for the modulus \(\lambda\), while the denominator itself is congruent to \emph{one}. The derivatives of this fraction at \(v = 0\) are therefore congruent simply to the derivatives of its numerator at \(v = 0\). Thus we get
\[\begin{aligned} \frac{d_0^{2n} l(1-e^{v}x)}{dv^{2n}} \equiv 1^{2n-1}x^{2} &+ (1^{2n-1}+2^{2n-1})x^{3} + \cdots\\ &+ (1^{2n-1}+2^{2n-1}+\cdots+(p-1)^{2n-1})x^{p}, \end{aligned}\]
or, if for brevity we set
\[1^{2n-1}+2^{2n-1}+3^{2n-1}+\cdots+(k-1)^{2n-1} = S_{2n-1}(k)\]
and note that \(S_{2n-1}(p) \equiv 0\) for the modulus \(\lambda\), we have
\[\frac{d_0^{2n} l(1-e^{v}x)}{dv^{2n}} \equiv \sum\limits_{2}^{p-1}{}_{k} S_{2n-1}(k)x^{k}, \Mo{\lambda},\]
and accordingly
\[D_n \equiv \sum\limits_{0}^{p-2}{}_{i} \sum\limits_{2}^{p-1}{}_{k} i S_{2n-1}(k)x^{kg^{i}}, \Mo{\lambda}.\]

If we put \(g^{\operatorname{Ind.} k}\) for \(k\) in the exponent of \(x\) and change \(i\) to \(i-\operatorname{Ind.} k\), we can still let the new \(i\) take exactly the same values \(i = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots p-2\), and we get
\[D_n \equiv \sum\limits_{0}^{p-2}{}_{i} \sum\limits_{2}^{p-1}{}_{k} (i-\operatorname{Ind.} k)S_{2n-1}(k)x^{g^{i}}.\]
Since \(\sum\limits_{2}^{p-1}{}_{k} S_{2n-1}(k) \equiv 0, \Mo{\lambda}\) and \(\sum\limits_{0}^{p-2}{}_{i} x^{g^{i}} = -1\), the \(x\) drops out of this congruence \NFolio{K42}{227}altogether, and we get
\[D_n \equiv \sum\limits_{2}^{p-1}{}_{k} S_{2n-1}(k)\operatorname{Ind.} k, \Mo{\lambda}.\]

To suit our present purpose, we rewrite this expression further as follows. First, putting \(k+h\lambda\) instead of \(k\) changes the single sum into the following double sum:
\[D_n \equiv \sum\limits_{1}^{\lambda-1}{}_{k} \sum\limits_{0}^{\nu-1}{}_{h} S_{2n-1}(k)\operatorname{Ind.}(k+h\lambda).\]
Next, we have
\[\operatorname{Ind.}(k+h\lambda) \equiv \operatorname{Ind.}(k\nu+h\lambda\nu) - \operatorname{Ind.} \nu,\]
and since \(\lambda\nu = p-1\) and multiples of \(p\) can be dropped inside the indices, we have
\[\operatorname{Ind.}(k+h\lambda) \equiv \operatorname{Ind.}(k\nu-h) - \operatorname{Ind.} \nu,\]
and hence
\[\sum\limits_{0}^{\nu-1}{}_{h} \operatorname{Ind.}(k+h\lambda) \equiv \operatorname{Ind.}\left(\frac{\Pi k\nu}{\Pi(k-1)\nu}\right) - \nu\operatorname{Ind.} \nu,\]
if \(\Pi(r) = 1\cdot 2\cdot 3 \ldots r\), or, equivalently,
\[\sum\limits_{0}^{\nu-1}{}_{h} \operatorname{Ind.}(k+h\lambda) \equiv \operatorname{Ind.}\left(\frac{\Pi k\nu}{\Pi(k-1)\nu \Pi\nu}\right) - \nu\operatorname{Ind.} \nu + \operatorname{Ind.} \Pi\nu \text{ holds.}\]
Now if we bear in mind that \(\sum\limits_{1}^{\lambda-1}{}_{k} S_{2n-1}(k) \equiv 0\), it follows that
\[D_n \equiv \sum\limits_{1}^{\lambda-1}{}_{k} S_{2n-1}(k)\operatorname{Ind.}\left(\frac{\Pi k\nu}{\Pi(k-1)\nu \Pi\nu}\right), \Mo{\lambda}.\]

The binomial coefficient that occurs in this expression can be replaced by one of the complex numbers of cyclotomy denoted by \(\Psi_k(\alpha)\) by \Name{Jacobi}. For from the theory of cyclotomy (see a note by \Name{Jacobi} on cyclotomy and its application to number theory in the Monatsberichte of the Berlin Academy for 1837, reprinted in this journal, vol. 30, p. 166 etc.) we have
\[\begin{gathered} F(\alpha, x) = x + \alpha x^{g} + \alpha^{2}x^{g^{2}} + \cdots + \alpha^{p-2}x^{g^{p-2}},\\ \frac{F(\alpha^{-1}, x)F(\alpha^{-k}, x)}{F(\alpha^{-(k+1)}, x)} = \Psi_k(\alpha^{-1}), \end{gathered}\]
and if \(g^{\nu}\) is substituted for \(\alpha\), we get
\[\Psi_{k-1}(g^{-\nu}) \equiv -\frac{\Pi k\nu}{\Pi(k-1)\nu \Pi\nu}, \Mo{p}.\]
\NFolio{K42}{228}Now let \(f(\alpha)\) be the ideal prime factor of \(p\) contained in \(g^{\nu}-\alpha\), so that
\[g^{\nu} \equiv \alpha, \Mo{f(\alpha)}.\]
Then
\[\Psi_{k-1}(\alpha^{-1}) \equiv -\frac{\Pi k\nu}{\Pi(k-1)\nu \Pi\nu}, \Mo{f(\alpha)}.\]
Thus if the sign Ind. is no longer taken for the modulus \(p\) but only for the modulus \(f(\alpha)\), a factor of \(p\), we can write \(D_n\) as follows:
\[D_n \equiv \sum\limits_{2}^{\lambda-1}{}_{k} S_{2n-1}(k)\operatorname{Ind.} \Psi_{k-1}(\alpha^{-1}), \Mo{\lambda}.\]

We still have to decompose the complex number \(\Psi_{k-1}(\alpha^{-1})\) into its prime factors, which are also prime factors of \(p\). The decomposition I gave for the \(\lambda\)th power of the expression \(F(\alpha, x)\) of \Name{Lagrange} in cyclotomy can be written as follows, if we use \(\left|\frac{b}{a}\right|\) in general to denote the least positive number satisfying the congruence \(ax \equiv b, \Mo{\lambda}\):
\[F(\alpha^{-1}, x)^{\lambda} = \pm\alpha^{s}f(\alpha)^{\left|\frac{1}{1}\right|}\cdot f(\alpha^{2})^{\left|\frac{1}{2}\right|}\cdot f(\alpha^{3})^{\left|\frac{1}{3}\right|} \ldots f(\alpha^{\lambda-1})^{\left|\frac{1}{\lambda-1}\right|}.\]
From this we get very easily
\[\Psi_{k-1}(\alpha^{-1}) = \pm\prod\limits_{1}^{\lambda-1}{}_{h} f(\alpha^{h})^{\left(\frac{\left|\frac{1}{h}\right|+\left|\frac{k-1}{h}\right|-\left|\frac{k}{h}\right|}{\lambda}\right)},\]
and hence
\[D_n \equiv \sum\limits_{2}^{\lambda-1}{}_{k} \sum\limits_{1}^{\lambda-1}{}_{h} S_{2n-1}(k)\left(\frac{\left|\frac{1}{h}\right|+\left|\frac{k-1}{h}\right|-\left|\frac{k}{h}\right|}{\lambda}\right)\operatorname{Ind.} f(\alpha^{h}), \Mo{\lambda}.\]
Here, if \(f\left(\alpha^{\gamma^{h}}\right)\) is ideal and \(H\) is the least exponent for which \(f\left(\alpha^{\gamma^{h}}\right)^{H}\) becomes \emph{actual}, \(\operatorname{Ind.} f\left(\alpha^{\gamma^{h}}\right)\) is to be understood as equal to \(\frac{1}{H} \operatorname{Ind.} f\left(\alpha^{\gamma^{h}}\right)^{H}\).

Now substitute for \(S_{2n-1}(k)\) the series \(S_{(2n-1)\lambda}(k)\), which is congruent for the modulus \(\lambda\), and multiply by \(\lambda\). This gives
\[\lambda D_n \equiv \sum\limits_{2}^{\lambda-1}{}_{k} \sum\limits_{1}^{\lambda-1}{}_{h} S_{(2n-1)\lambda}(k)\left(\left|\frac{1}{h}\right|+\left|\frac{k-1}{h}\right|-\left|\frac{k}{h}\right|\right)\operatorname{Ind.} f(\alpha^{h}), \Mo{\lambda^{2}}.\]

Now the familiar formulas for the sums of powers of the natural numbers make it easy to show that
\[\sum\limits_{2}^{\lambda-1}{}_{k} S_{(2n-1)\lambda}(k) \equiv -\sum\limits_{1}^{\lambda-1}{}_{k} k^{(2n-1)\lambda+1} \text{ and}\]
\NFolio{K42}{229}\[\begin{gathered} \sum\limits_{2}^{\lambda-1}{}_{k} S_{(2n-1)\lambda}(k)\left(\left|\frac{k-1}{h}\right|-\left|\frac{k}{h}\right|\right) \equiv \sum\limits_{1}^{\lambda-1}{}_{k} k^{(2n-1)\lambda}\left|\frac{k}{h}\right| \equiv h^{(2n-1)\lambda}\cdot \sum\limits_{1}^{\lambda-1}{}_{k} k^{(2n-1)\lambda+1},\\ \sum\limits_{1}^{\lambda-1}{}_{k} k^{(2n-1)\lambda+1} \equiv \frac{(-1)^{n+1}B_n\lambda}{2n} \end{gathered}\]
hold for the modulus \(\lambda^{2}\). Substituting these values, we can cancel the common factor \(\lambda\) and so get a congruence again for the single modulus \(\lambda\). If we then put the simpler \(h^{2n-1}\) back in place of \(h^{(2n-1)\lambda}\), we finally get
\[D_n \equiv \frac{(-1)^{n+1}B_n}{2n} \sum\limits_{2}^{\lambda-1}{}_{h} \frac{h^{2n}-1}{h}\operatorname{Ind.} f(\alpha^{h}), \Mo{\lambda}. \tag{17.}\]

Having thus completed the most difficult part of the present investigation, I turn to the quantity \(M_n\), which must be worked out from equation \Go{en-eq-897-12}{(12.)} found above,
\[\begin{gathered} NP(e(\eta)^{s}\mathrm{E}_n(\alpha, \eta))\\ = \varphi(\alpha)^{\lambda}E(\alpha)\left\{f\left(\alpha^{\gamma}\right)^{\gamma^{-2n}-1} f\left(\alpha^{\gamma^{2}}\right)^{\gamma^{-4n}-1} \ldots f\left(\alpha^{\gamma^{\lambda-2}}\right)^{\gamma^{-2(\lambda-2)n}-1}\right\}^{s} \end{gathered},\]
in which
\[E(\alpha) = \mathrm{E}_n(\alpha)^{M_n} \text{ and } s \equiv \frac{-2\operatorname{Ind.} \mathrm{E}_n(\alpha)}{\gamma^{2n}-1}, \Mo{\lambda} \text{ hold.}\]

Raise both sides of this equation to the power \(p\) and form a congruence for the modulus \(p\). For this modulus, as is well known, the \(p\)th power of every complex number containing \(\alpha\) and \(x\), or the periods \(\eta\), \(\eta_1\), \(\ldots\) \(\eta_{\lambda-1}\), is congruent to a complex number containing only \(\alpha\). Thus the \(p\)th power of \(P(e(\eta)^{s}\mathrm{E}_n(\alpha, \eta))\) is congruent to a complex number \(F(\alpha)\), and hence
\[N(Pe(\eta)^{s}\mathrm{E}_n(\alpha, \eta))^{p} \equiv F(\alpha)^{\lambda}, \Mo{p}.\]

But the \(p\)th power of a complex number containing only \(\alpha\) is congruent to the complex number itself if, as here, \(p = \nu\lambda+1\). The equation above therefore gives the following congruence:
\[F(\alpha)^{\lambda} \equiv \varphi(\alpha)^{\lambda}\mathrm{E}_n(\alpha)^{M_n}\left\{f\left(\alpha^{\gamma}\right)^{\gamma^{-2n}-1}\cdot f\left(\alpha^{\gamma^{2}}\right)^{\gamma^{-4n}-1} \ldots f\left(\alpha^{\gamma^{\lambda-2}}\right)^{\gamma^{-2(\lambda-2)n}-1}\right\}^{s},\]
for the modulus \(p\), and hence also for the modulus \(f(\alpha)\), which is a prime factor of \(p\). Now taking indices on both sides of this congruence for the modulus \(f(\alpha)\) and substituting for \(s\) the value found above, we get: \NFolio{K42}{230}\[0 \equiv M_n\operatorname{Ind.} \mathrm{E}_n(\alpha) - \frac{2\operatorname{Ind.} \mathrm{E}_n(\alpha)}{\gamma^{2n}-1} \cdot \sum\limits_{1}^{\lambda-2}{}_{i} (\gamma^{-2ni}-1)\operatorname{Ind.} f(\alpha^{\gamma^{i}}), \Mo{\lambda}.\]
On the assumption that \(\operatorname{Ind.} \mathrm{E}_n(\alpha)\) is not congruent to zero for the modulus \(\lambda\), we can cancel \(\operatorname{Ind.} \mathrm{E}_n(\alpha)\) and find the following expression for \(M_n\):
\[M_n \equiv \frac{2}{\gamma^{2n}-1} \sum\limits_{1}^{\lambda-2}{}_{i} (\gamma^{-2ni}-1)\operatorname{Ind.} f(\alpha^{\gamma^{i}}), \Mo{\lambda}. \tag{18.}\]

The expressions we found for \(D_n\) and \(M_n\) are now to be substituted in the congruence
\[\frac{(-1)^{n+1}(\gamma^{2n}-1)B_n}{4n} \cdot M_n \equiv D_n, \Mo{\lambda},\]
which, after we cancel the common factors, takes the following form:
\[\sum\limits_{1}^{\lambda-2}{}_{i} (\gamma^{-2ni}-1)\operatorname{Ind.} f(\alpha^{\gamma^{i}}) \equiv \sum\limits_{2}^{\lambda-1}{}_{h} \frac{h^{2n}-1}{h} \operatorname{Ind.} f(\alpha^{h}).\]
If we put \(h \equiv \gamma^{-i}\), this becomes
\[\sum\limits_{1}^{\lambda-2}{}_{i} (\gamma^{-2ni}-1)(\operatorname{Ind.} f(\alpha^{\gamma^{i}}) - \gamma^{i}\operatorname{Ind.} f(\alpha^{\gamma^{-i}})) \equiv 0.\]
If we multiply by \(\gamma^{2nk}\), where \(k\) can be any of the numbers \(1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\) except \(k = \frac{1}{2}(\lambda-1)\), and sum over \(n = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots \frac{1}{2}(\lambda-3)\), the sum is always congruent to zero, with the sole exception of the case \(i = k\), for which we get
\[\operatorname{Ind.} f(\alpha^{\gamma^{k}}) \equiv \gamma^{k}\operatorname{Ind.} f(\alpha^{\gamma^{-k}}), \Mo{\lambda}. \tag{19.}\]

This congruence gives the simple law of reciprocity we were looking for between any two complex prime factors of one and the same prime number \(p\). In the notation for \(\lambda\)th power residues modeled on \Name{Legendre}'s for quadratic residues, it can be written as follows:
\[\left(\frac{f(\alpha^{\gamma^{k}})}{f(\alpha)}\right) = \left(\frac{f(\alpha)}{f(\alpha^{\gamma^{k}})}\right). \tag{20.}\]
For by the definition of \Name{Legendre}'s symbol we have
\[\left(\frac{f(\alpha^{\gamma^{k}})}{f(\alpha)}\right) = \alpha^{\operatorname{Ind.} f(\alpha^{\gamma^{k}})},\]
and thus also
\[\left(\frac{f(\alpha^{\gamma^{-k}})}{f(\alpha)}\right) = \alpha^{\operatorname{Ind.} f(\alpha^{\gamma^{-k}})}.\]
\NFolio{K42}{231}Changing \(\alpha\) to \(\alpha^{\gamma^{k}}\) gives
\[\left(\frac{f(\alpha)}{f(\alpha^{\gamma^{k}})}\right) = \alpha^{\gamma^{k}\operatorname{Ind.} f(\alpha^{\gamma^{-k}})},\]
which shows that the two forms of this law of reciprocity agree.

Since we had to exclude the case \(k = \frac{1}{2}(\lambda-1)\) above, this law of reciprocity says nothing about the index of the one complex prime factor \(f(\alpha^{-1})\). This gap is easily filled by the reciprocity equation given by the formula of cyclotomy I found. For from the expression
\[F(\alpha^{-1}, x)^{\lambda} = \pm\alpha^{s}f(\alpha)^{1}f(\alpha^{\gamma})^{\gamma_{-1}}f(\alpha^{\gamma^{2}})^{\gamma_{-2}} \ldots f(\alpha^{\gamma^{\lambda-2}})^{\gamma_{-(\lambda-2)}},\]
in which the unit \(\alpha^{s}\) becomes one for primary values of \(f(\alpha)\), we get, by dividing both sides by \(p = f(\alpha)\cdot f(\alpha^{\gamma}) \ldots f(\alpha^{\gamma^{\lambda-2}})\) and taking indices for the modulus \(f(\alpha)\),
\[0 \equiv \sum\limits_{1}^{\lambda-2}{}_{h} (\gamma^{-h}-1)\operatorname{Ind.} f(\alpha^{\gamma^{h}}), \Mo{\lambda}.\]
If we pair the terms in this sum that are equally far from the beginning and the end, the sum of each pair is congruent to zero by the law of reciprocity proved above, and only the middle term, namely \(-2\operatorname{Ind.} f(\alpha^{-1})\), is left. Thus we get
\[\operatorname{Ind.} f(\alpha^{-1}) \equiv 0, \Mo{\lambda}, \tag{21.}\]
or, in \Name{Legendre}'s notation,
\[\left(\frac{f(\alpha^{-1})}{f(\alpha)}\right) = 1. \tag{22.}\]

By similar methods, though not without using some other aids that require fairly substantial preliminary work, I have also sought a proof of the general law of reciprocity for two distinct non-congruent complex primes. But this more general proof suffers from the same defect as the one given here: even for power residues of a given exponent \(\lambda\), \emph{not all} complex primes are covered by it, because not every prime \(f(\alpha)\) meets the assumption above that \(\operatorname{Ind.} \mathrm{E}_n(\alpha)\) must not be congruent to zero for the modulus \(\lambda\), for any of the values \(n = 1,\penalty300  2,\penalty300  3,\penalty300  \ldots \frac{1}{2}(\lambda-3)\). For \(\lambda = 5\), and thus for \emph{fifth} power residues, there are the following eight primes \NFolio{K42}{232}below a thousand for whose complex prime factors \(\operatorname{Ind.} \mathrm{E}_n(\alpha) \equiv 0, \Mo{5}\): namely, \(p = 211\), \(281\), \(421\), \(461\), \(521\), \(691\), \(881\), and \(991\). The foregoing proof of the law of reciprocity between conjugate primes therefore does not extend to these either, although direct calculation with the help of \Name{Jacobi}'s tables in the Canon arithmeticus readily shows that it is entirely correct for them too. If I cannot remedy this incompleteness in the proofs of the laws of reciprocity based on the expressions \(P\varepsilon(\alpha, x)\), I will have to abandon altogether the path I have pursued so persistently for several years and look for another.

Breslau, August 31, 1854.

\selectlanguage{english}\frenchspacing
\UnitStart{20}{PAPER 20}{20. Lagrange’s resolvent (1855)}
\Source{\emph{Atti dell'Accademia pontificia de' Nuovi Lincei} 6 (1855), pp.~237--241}
\PaperTitle{Note on an Expression Analogous to Lagrange's Resolvent for the Equation \(z^{p} = 1\)\Fn{Comunicata dal Segretario, nella sessione del 3 giugno 1855.\Qm{8}}\Qt{8}{``Communicated by the Secretary at the session of June 3, 1855.''}}
\noindent \NFolio{K41}{237}Consider the expression
\[(\beta, z) = z + \beta z^{g} + \beta^{2} z^{g^{2}} + \beta^{3} z^{g^{3}} + \ldots + \beta^{p^{a-1}(p-1)-1} z^{g^{p^{a-1}(p-1)-1}},\]
where \(z\) denotes a primitive root of the equation \(z^{p^{a}} = 1\), \(p\) an odd prime number, \(g\) a primitive root of the congruence \(g^{p^{a-1}(p-1)} \equiv 1, \mo{p^{a}}\), and \(\beta\) any root of the equation \(\beta^{p^{a-1}(p-1)} = 1\). The root \(\beta\) can be composed of any root \(\omega\) of the equation \(\omega^{p-1} = 1\) and a \emph{\(p\)th} power of the root \(z\). We can therefore put \(\beta = \omega z^{rp}\), with \(r\) denoting an arbitrary integer. Thus the proposed expression can be put in the form
\[(\beta, z) = (\omega z^{rp}, z) = \sum \omega^{h} z^{rph+g^{h}},\]
where the sum indicated by the sign \(\sum\) extends over the values \(h = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p^{a-1}(p-1)-1\). Excluding from this discussion the case \(a = 1\), in which the proposed expression gives Lagrange's resolvent itself, let us put \(h + p^{a-2}(p-1)i\) in place of \(h\) and turn the single sum into a double sum. We will have
\[(\omega z^{rp}, z) = \sum\sum \omega^{h} z^{rph+rp^{a-1}(p-1)i+g^{h+p^{a-2}(p-1)i}},\]
for \(h = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p^{a-2}(p-1)-1\), \(i = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p-1\). To carry out the summation over \(i\), we determine the number \(e'\) by the equation
\[g^{p-1} = 1 + e'p,\]
from which, on raising to the power with exponent \(p^{a-2}i\) and discarding multiples of \(p^{a}\), we get
\[g^{p^{a-2}(p-1)i} \equiv 1 + e'p^{a-1}i, \mo{p^{a}}.\]
Substituting this in the double sum gives \NFolio{K41}{238}\[(\omega z^{rp}, z) = \sum\sum \omega^{h} z^{rph+g^{h}+(e'g^{h}-r)p^{a-1}i}.\]
Now we see that the sum over \(i\) is always zero except when \(e'g^{h}-r \equiv 0, \mo{p}\), in which case the sum is equal to \(p\). We conclude first:

\emph{If \(r\) is a multiple of \(p\), the expression \((\omega z^{rp}, z)\) is equal to zero;} for then the condition \(e'g^{h} \equiv r, \mo{p}\) cannot be satisfied for any value of \(h\): with \(g\) a primitive root for the modulus \(p^{a}\), \(e'\) is not divisible by \(p\).

Let \(r\) then be a number prime to \(p\), and let \(\varrho\) be a number satisfying the congruence \(e'g^{\varrho} \equiv r, \mo{p}\). All the values of \(h\) for which the sum over \(i\) is not zero but equal to \(p\) are given by the formula \(\varrho + (p-1)k\), and so the double sum reduces to
\[(\omega z^{rp}, z) = p\omega^{\varrho} \sum z^{rp\varrho+rp(p-1)k+g^{\varrho+(p-1)k}},\]
for \(k = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p^{a-2}-1\).

If we set \(\omega = 1\), we have as a special case
\[(z^{rp}, z) = p \sum z^{rp\varrho+rp(p-1)k+g^{\varrho+(p-1)k}},\]
and substituting this sum in the general expression gives
\[(\omega z^{rp}, z) = \omega^{\varrho}(z^{rp}, z),\]
which shows \emph{that the root \(\omega\) enters the expression \((\omega z^{rp}, z)\) only as the factor \(\omega^{\varrho}\), and does not enter it at all if \(\varrho \equiv 0, \mo{p-1}\), that is, if \(r \equiv e', \mo{p}\).}

The expression we found for \((\omega z^{rp}, z)\) can be simplified still further by putting \(k + p^{a-3}i\) in place of \(k\). Assuming \(a > 3\), this gives
\[(\omega z^{rp}, z) = p\omega^{\varrho} \sum\sum z^{rp\varrho+rp(p-1)k+rp^{a-2}(p-1)i+g^{\varrho+(p-1)k+p^{a-3}(p-1)i}},\]
for \(k = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p^{a-3}-1\), \(i = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p-1\). Having already put \(g^{p-1} = 1 + e'p\), we have, on raising to the power with exponent \(p^{a-3}i\) and discarding multiples of \(p^{a}\), \NFolio{K41}{239}\[g^{p^{a-3}(p-1)i} \equiv 1 + e'p^{a-2}i - \frac{e'^{2}p^{a-1}i}{2} \mo{p^{a}}.\]
Substituting this in the preceding sum gives
\[(\omega z^{rp}, z) = p\omega^{\varrho} \sum\sum z^{rp\varrho+rp(p-1)k+rp^{a-2}(p-1)i+g^{\varrho+(p-1)k}\left(1+e'p^{a-2}i-\frac{e'^{2}p^{a-1}i}{2}\right)}.\]
Here too the sum over the values \(i = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p-1\) is zero, except when
\[r(p-1) + g^{\varrho+(p-1)k} \left(e' - \frac{e'^{2}p}{2}\right) \equiv 0, \mo{p^{2}},\]
in which case the sum is equal to \(p\). So let \(\varrho'\) be a value of \(\varrho + (p-1)k\) satisfying the condition
\[r(p-1) + g^{\varrho'} \left(e' - \frac{e'^{2}p}{2}\right) \equiv 0, \mo{p^{2}}.\]
All other admissible values of \(\varrho + (p-1)k\) are given by the form \(\varrho' + p(p-1)h\), so the given expression reduces to
\[(\omega z^{rp}, z) = p^{2}\omega^{\varrho} \sum z^{rp\varrho'+rp^{2}(p-1)h+g^{\varrho'+p(p-1)h}},\]
for \(h = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p^{a-4}-1\).

If \(a\) is greater than 5, we turn this single sum into a double sum once again, taking \(h + p^{a-5}i\) in place of \(h\), where the sums extend over the values \(h = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p^{a-5}-1\), \(i = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p-1\). Then, carrying out the summation over \(i\), we find
\[(\omega z^{rp}, z) = p^{3}\omega^{\varrho} \sum z^{rp\varrho''+rp^{3}(p-1)k+g^{\varrho''+p^{2}(p-1)k}},\]
for \(k = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p^{a-6}-1\), where the number \(\varrho''\) is determined by the congruence
\[r(p-1) + g^{\varrho''} \left(e' - \frac{e'^{2}p}{2} + \frac{e'^{3}p^{2}}{3}\right) \equiv 0, \mo{p^{3}}.\]
Repeating the same reduction indefinitely gives the more general result
\[(\omega z^{rp}, z) = p^{n}\omega^{\varrho} \sum z^{rp\varrho+rp^{n}(p-1)k+g^{\varrho+p^{n-1}(p-1)k}},\]
where the number \(n\) is assumed \(\leqq \frac{a}{2}\), the number \(\varrho\) must satisfy the condition \NFolio{K41}{240}\[r(p-1) + g^{\varrho} \left(e' - \frac{e'^{2}p}{2} + \frac{e'^{3}p^{2}}{3} - \ldots \frac{(-1)^{n-1}e'^{n}p^{n-1}}{n})\right.\equiv 0, \mo{p^{n}},\]
and the sum extends over the values \(k = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p^{a-2n}-1\).

We must now distinguish the two cases, according as \(a\) is even or odd. 1°. Let \(a\) be even. We take \(n = \frac{a}{2}\). The sum over \(k\) then has only one term, from the value \(k = 0\), and we have
\[(\omega z^{rp}, z) = p^{\frac{a}{2}}\omega^{\varrho}z^{rp\varrho+g^{\varrho}},\]
where the number \(\varrho\) is determined by the congruence
\[r(p-1) + g^{\varrho} \left(e' - \frac{e'^{2}p}{2} + \frac{e'^{3}p^{2}}{3} - \ldots - \frac{(-1)^{\frac{a}{2}}e'^{\frac{a}{2}}p^{\frac{a}{2}-1}}{\frac{a}{2}}\right)\equiv 0, \mo{p^{\frac{a}{2}}}.\]
2°. Let \(a\) be odd. We set \(n = \frac{a-1}{2}\) and have
\[(\omega z^{rp}, z) = p^{\frac{a-1}{2}}\omega^{\varrho} \sum z^{rp\varrho+rp^{\frac{a-1}{2}}(p-1)k+g^{\varrho+p^{\frac{a-3}{2}}(p-1)k}},\]
where the summation is over \(k = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots,\penalty300  p-1\). Although the number \(\varrho\) need satisfy only the condition given above for \(n = \frac{a-1}{2}\), it is convenient here to restrict it a little further, so that it satisfies the congruence
\[r(p-1) + g^{\varrho} \left(e' - \frac{e'^{2}p}{2} + \frac{e'^{3}p^{2}}{3} - \ldots \frac{(-1)^{\frac{a-1}{2}}e'^{\frac{a+1}{2}}p^{\frac{a-1}{2}}}{\frac{a+1}{2}}\right)\equiv 0, \mo{p^{\frac{a+1}{2}}}.\]
Then if we expand the power \(g^{p^{\frac{a-3}{2}}(p-1)k}\) and discard multiples of \(p^{a}\), we have
\[g^{p^{\frac{a-3}{2}}(p-1)k} \equiv 1 + \frac{e'p^{a-1}k^{2}}{2} + p^{\frac{a-1}{2}}k\left(e' - \frac{e'^{2}p}{2} + \frac{e'^{3}p^{2}}{3} - \ldots \frac{(-1)^{\frac{a-1}{2}}e'^{\frac{a+1}{2}}p^{\frac{a-1}{2}}}{\frac{a+1}{2}}\right),\]
\NFolio{K41}{241}for the modulus \(p^{a}\). Multiplying by \(g^{\varrho}\) and using the condition imposed on \(g^{\varrho}\), we deduce
\[g^{\varrho+p^{\frac{a-3}{2}}(p-1)k} \equiv g^{\varrho} + \frac{rp^{a-1}k^{2}}{2} - rp^{\frac{a-1}{2}}(p-1)k, \mo{p^{a}},\]
which, on substitution into the expression found for \((\omega z^{rp}, z)\), gives
\[(\omega z^{rp}, z) = p^{\frac{a-1}{2}}\omega^{\varrho} z^{rp\varrho+g^{\varrho}} \sum z^{\frac{rp^{a-1}k^{2}}{2}}.\]
The sum in this formula is well known. To put it in a simpler, more recognizable form, we need only set \(z^{\frac{rp^{a-1}}{2}} = x\), where \(x\) is an imaginary root of the equation \(x^{p} = 1\). The sum then becomes
\[\sum z^{\frac{rp^{a-1}k^{2}}{2}} = 1 + x^{1} + x^{4} + x^{9} + \ldots + x^{(p-1)^{2}} = \pm(-1)^{\frac{p-1}{4}}\cdot \sqrt{p}.\]
Substituting this value for the sum gives
\[(\omega z^{rp}, z) = \pm(-1)^{\frac{p-1}{4}}\cdot p^{\frac{a}{2}}\omega^{\varrho}z^{rp\varrho+g^{\varrho}}.\]
Thus \emph{the proposed expression \((\omega z^{rp}, z)\) always reduces to the \(a\)th} \emph{power of the square root of the prime number \(p\), multiplied by a certain power of the root \(\omega\) and a power of the root \(z\); when \(a\) is odd and \(p\) is a number of the form \(4m+3\), there is also the factor \(\pm\sqrt{-1}\).}

Let us also observe that the results we found immediately give the noteworthy formula
\[(\omega z^{rp}, z)(\omega^{-1}z^{-rp}, z^{-1}) = p^{a}.\]

\selectlanguage{english}\frenchspacing
\UnitStart{21}{PAPER 21}{21. Periods and congruence roots (1857)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 53 (1857), no.~6, pp.~142--148}
\PaperTitle{On the Congruence Roots Corresponding to the Gaussian Periods of Cyclotomy.}
\NFolio{K46}{142}\Center{(By Mr. \Name{E. E. Kummer}, Professor in Berlin.)}
The theory of the ideal prime factors of those complex numbers that contain, as their only irrationalities, the roots of the equation \(\alpha^{\lambda} = 1\), where \(\lambda\) is an odd prime number, rests chiefly on the fact that certain integers correspond to all the periods that can be formed from the roots of the equation
\[\alpha^{\lambda-1} + \alpha^{\lambda-2} + \alpha^{\lambda-3} + \cdots + \alpha^{2} + \alpha + 1 = 0.\]
These integers are found from the equations that determine the periods when those equations are treated as congruences for particular moduli. If \(e\) is a divisor of \(\lambda-1\), \(e\cdot f = \lambda-1\), and \(\gamma\) is a primitive root for the modulus \(\lambda\), then the expression
\[\eta_k = \alpha^{\gamma^{k}} + \alpha^{\gamma^{k+e}} + \alpha^{\gamma^{k+2e}} + \cdots + \alpha^{\gamma^{k+(f-1)e}}\]
gives, for \(k = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots e-1\), the \(e\) periods of \(f\) terms each. These are the roots of an equation of degree \(e\) with integer coefficients,
\[\EqKey{en-eq-932-1}y^{e} + A_1y^{e-1} + A_2y^{e-2} + \cdots + A_e = 0, \tag{1.}\]
and in addition there is a system of \(e^{2}\) equations of the form
\[\eta_r\eta_{r+k} = \overset{k}{\mu}f + \overset{k}{m}\eta_r + \overset{k}{m}_{1}\eta_{r+1} + \overset{k}{m}_{2}\eta_{r+2} + \cdots + \overset{k}{m}_{e-1}\eta_{r-1} \tag{2.}\]
for \(r = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots e-1\) and \(k = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots e-1\), on which calculation with the periods is based. Now if \(q\) is a prime number whose \(f\)th power is congruent to one for the modulus \(\lambda\), so that
\[q^{f} \equiv 1, \mo{\lambda},\]
the congruence
\[y^{e} + A_1y^{e-1} + A_2y^{e-2} + \cdots + A_e \equiv 0, \mo{q} \tag{3.}\]
always has the \(e\) real congruence roots
\[y = u, u_1, u_2, \ldots u_{e-1},\]
some of which, however, may be equal to one another. I \NFolio{K46}{143}first proved this rigorously in the paper ``Über die Divisoren gewisser Formen u. s. w.'' in this journal, vol. 30, p. \Go{en-f-K23-107}{107}. In the paper ``Über die Zerlegung der aus Wurzeln der Einheit gebildeten complexen Zahlen in ihre Primfactoren,'' vol. 35, p. \Go{en-f-K27-327}{327}, I then showed that the same congruence roots \(u\), \(u_1\), \(u_2\), \(\ldots\) \(u_{e-1}\) also satisfy the system of \(e^{2}\) congruences
\[u_ru_{r+k} \equiv \overset{k}{\mu}f + \overset{k}{m}u_r + \overset{k}{m}_{1}u_{r+1} + \overset{k}{m}_{2}u_{r+2} + \cdots+ \overset{k}{m}_{e-1}u_{r-1}, \mo{q}, \tag{4.}\]
for \(r = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots e-1\), \(k = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots e-1\), when taken in the proper order, fully determined up to cyclic shift. I also showed that, quite generally, every rational equation among the periods is satisfied as a congruence for the modulus \(q\) when the corresponding congruence roots are substituted for the periods. This important point seems to me to call for a closer explanation and a fuller proof, which I will give here by a very simple method that can also be used for more general complex numbers.

For this purpose I start again from the congruence I also used in my earlier investigations:
\[x(x-1)(x-2)(x-3) \ldots (x-q+1) \equiv x^{q}-x, \mo{q}.\]
It holds identically for every value of \(x\), in the sense that when the product on one side is expanded in powers of \(x\), the coefficients of equal powers on the two sides are congruent for the modulus \(q\). Put \(x = \eta_k\) in this congruence and note that for every prime number \(q\) satisfying the congruence \(q^{f} \equiv 1, \mo{\lambda}\), the \(q\)th power of any period of \(f\) terms is congruent to the period itself for the modulus \(q\), so that
\[\eta_k^{q} \equiv \eta_k, \mo{q}.\]
This congruence, like the following congruences in which periods occur, is to be understood in the sense that when we put both sides into the linear form \(a\eta + a_1\eta_1 + \cdots + a_{e-1}\eta_{e-1}\), the coefficients of the same periods on the two sides are individually congruent for the modulus \(q\). We thus get the congruence
\[\EqKey{en-eq-933-5}\eta_k(\eta_k-1)(\eta_k-2) \ldots (\eta_k-q+1) \equiv 0, \mo{q}. \tag{5.}\]
If, for brevity, the product
\[(y-\eta)(y-\eta_1)(y-\eta_2) \ldots (y-\eta_{e-1}),\]
or equivalently the left-hand side of equation \Go{en-eq-932-1}{(1.)}, is denoted by \(\varphi(y)\), \NFolio{K46}{144}then by setting \(k = 0,\penalty300  1,\penalty300  2,\penalty300  \ldots e-1\) in turn in this congruence and forming the product of all the resulting congruences, we get
\[\varphi(0)\cdot \varphi(1)\cdot \varphi(2) \ldots \varphi(q-1) \equiv 0, \mo{q^{e}}.\]
It follows that the congruence \(\varphi(y) \equiv 0, \mo{q}\) of degree \(e\) always has actual congruence roots. We will now consider only the \emph{distinct} roots of this congruence: let their number be \(h\), and let them be denoted by \(a\), \(a_1\), \(a_2\), \(\ldots\) \(a_{h-1}\). If these \(h\) numbers exhaust all those that satisfy the congruence \(\varphi(y) \equiv 0, \mo{q}\), then among the numbers \(0\), \(1\), \(2\), \(3\), \(\ldots\) \(q-1\) there are also \(q-h\) numbers that do not satisfy it, which we will denote by \(b\), \(b_1\), \(b_2\), \(\ldots\) \(b_{q-h-1}\). The numbers \(a\), \(a_1\), \(\ldots\) \(a_{h-1}\) together with the numbers \(b\), \(b_1\), \(\ldots\) \(b_{q-h-1}\) thus exhaust all the numbers \(0\), \(1\), \(2\), \(\ldots\) \(q-1\), so that congruence \Go{en-eq-933-5}{(5.)} can also be written as follows:
\[(a-\eta_k)(a_1-\eta_k) \ldots (a_{h-1}-\eta_k)(b-\eta_k)(b_1-\eta_k) \ldots (b_{q-h-1}-\eta_k) \equiv 0, \mo{q}.\]
If we multiply this congruence by the product of all the factors conjugate to \(b-\eta_k\), then likewise by the product of all the factors conjugate to \(b_1-\eta_k\), and so on, it becomes
\[(a-\eta_k)(a_1-\eta_k) \ldots (a_{h-1}-\eta_k)\cdot \varphi(b)\cdot \varphi(b_1) \ldots \varphi(b_{q-h-1}) \equiv 0, \mo{q}.\]
The factors \(\varphi(b)\), \(\varphi(b_1)\), \(\ldots\) are only integers, none of them divisible by \(q\), because the numbers \(b\), \(b_1\), \(\ldots\) \(b_{q-h-1}\) do not satisfy the congruence \(\varphi(y) \equiv 0, \mo{q}\). We can now divide them out, giving this congruence the simpler form
\[\EqKey{en-eq-933-6}(a-\eta_k)(a_1-\eta_k)(a_2-\eta_k) \ldots (a_{h-1}-\eta_k) \equiv 0, \mo{q}. \tag{6.}\]

From a certain number of the factors in this product and their conjugates, namely from the factors
\[\begin{array}{lllll} a-\eta, & a_1-\eta, & a_2-\eta, & \ldots & a_{h-1}-\eta,\\ a-\eta_1, & a_1-\eta_1, & a_2-\eta_1, & \ldots & a_{h-1}-\eta_1,\\ \hdotsfor{5}\\ a-\eta_{e-1}, & a_1-\eta_{e-1}, & a_2-\eta_{e-1}, & \ldots & a_{h-1}-\eta_{e-1}, \end{array}\]
of which there are \(h\cdot e\), I now form a product \(\Psi(\eta)\) that contains as many of these \(h\cdot e\) factors as possible, none more than once, without being divisible by \(q\), but becomes divisible by \NFolio{K46}{145}\(q\) when any one of the factors not yet in it is added. To form such a product, take any one of these factors and multiply it by a second. If the product is not divisible by \(q\), multiply it by a third, and so on. If adding a new factor gives a product divisible by \(q\), discard that factor and take another of those still available, adding it to the product or discarding it according as it makes the product not divisible or divisible by \(q\). Once all \(h\cdot e\) factors have been tried in this way and either added to the product or discarded, we have found the product \(\Psi(\eta)\) we were looking for, which satisfies the stated conditions.

The \(h\) factors that belong together because they contain the same period \(\eta_k\), namely
\[a-\eta_k,\quad a_1-\eta_k,\quad a_2-\eta_k,\quad \ldots\quad a_{h-1}-\eta_k,\]
cannot all be contained at once in this product \(\Psi(\eta)\), for otherwise, by congruence \Go{en-eq-933-6}{(6.)}, \(\Psi(\eta)\) would be divisible by \(q\). Thus for each of the periods \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{e-1}\), or, what amounts to the same thing, for every value of \(k\), there must be at least one of these factors that is not contained in \(\Psi(\eta)\) and that therefore gives a product divisible by \(q\) when multiplied by \(\Psi(\eta)\). If we denote the congruence root \(a\) occurring in this factor by \(u_k\), so that the factor is \(u_k-\eta_k\), we have the congruence
\[\EqKey{en-eq-935-7}\left\{\begin{aligned} &\Psi(\eta)(u_k-\eta_k)\equiv 0, \mo{q},\\ &\text{or}\\ &\Psi(\eta)\eta_k\equiv \Psi(\eta)u_k, \mo{q}, \end{aligned}\right. \tag{7.}\]
which holds for any value of \(k=0\), \(1\), \(2\), \(\ldots\) \(e-1\) and hence represents a system of \(e\) congruences. In this congruence there is also only a single congruence root \(u_k\) for each given period \(\eta_k\). For if a number \(v_k\) different from \(u_k\) also satisfied it, it would follow that
\[\Psi(\eta)(u_k-v_k)\equiv 0, \mo{q},\]
which is impossible.

Now let \(F(\eta)\) denote any polynomial in the periods with integer coefficients, so that it consists only of terms of the form \(c\cdot \eta_r\eta_s\eta_t\ldots\), where the indices of the periods may be equal to one another. Then by \NFolio{K46}{146}applying congruence \Go{en-eq-935-7}{(7.)} repeatedly we have
\[\Psi(\eta)\cdot \eta_r\cdot \eta_s\cdot \eta_t\cdots\equiv \Psi(\eta)\cdot u_r\cdot u_s\cdot u_t\ldots \mo{q},\]
and hence, if \(F(u)\) denotes the integer we get from \(F(\eta)\) by replacing the periods \(\eta\), \(\eta_1\), \(\ldots\) \(\eta_{e-1}\) with the corresponding congruence roots \(u\), \(u_1\), \(\ldots\) \(u_{e-1}\), we have
\[\EqKey{en-eq-936-8}\Psi(\eta)F(\eta)\equiv \Psi(\eta)F(u), \mo{q}. \tag{8.}\]
Now if we have any rational equation among the periods that contains nothing besides the periods but integers, we can always put it in the form \(F(\eta)=0\) by clearing any fractions it may contain by multiplication and bringing all the terms to one side. But from \(F(\eta)=0\), congruence \Go{en-eq-936-8}{(8.)} gives the congruence \(F(u)\equiv 0, \mo{q}\), and this completes the proof of the theorem \emph{that every rational equation among the periods that contains only integers besides them is satisfied as a congruence for the modulus \(q\) when the corresponding congruence roots \(u\), \(u_1\), \(\ldots\) \(u_{e-1}\) are substituted for the periods \(\eta\), \(\eta_1\), \(\ldots\) \(\eta_{e-1}\).} Thus from the system of \(e^2\) fundamental equations for calculation with the periods, namely
\[\eta_r\eta_{r+k}=\overset{k}{\mu}f+\overset{k}{m}\eta_r+\overset{k}{m}_1\eta_{r+1}+\cdots+\overset{k}{m}_{e-1}\eta_{r-1},\]
we also get the system of \(e^2\) congruences among the numbers \(u\), \(u_1\), \(\ldots\) \(u_{e-1}\):
\[u_ru_{r+k}\equiv \overset{k}{\mu}f+\overset{k}{m}u_r+\overset{k}{m}_1u_{r+1}+\cdots+\overset{k}{m}_{e-1}u_{r-1}, \mo{q}.\]

The complex numbers conjugate to \(\Psi(\eta)\), as we see at once from the rule for forming the number \(\Psi(\eta)\), are also complex numbers that satisfy the same conditions. If, then, in congruence \Go{en-eq-935-7}{(7.)} we change the root \(\alpha\) on which the periods are based to \(\alpha^{\gamma^r}\), increasing the indices of all the periods by \(r\), we have
\[\EqKey{en-eq-937-9}\Psi(\eta_r)(u_k-\eta_{k+r})\equiv 0, \mo{q}, \tag{9.}\]
or, if we change \(k\) to \(k-r\),
\[\Psi(\eta_r)(u_{k-r}-\eta_k)\equiv 0, \mo{q}. \tag{10.}\]
It follows that the congruence roots \(u\), \(u_1\), \(\ldots\) \(u_{e-1}\) corresponding to the periods \(\eta\), \(\eta_1\), \(\ldots\) \(\eta_{e-1}\) can be assigned to them in \(e\) different ways without changing their cyclic order: for \NFolio{K46}{147}every value of \(k\), the period \(\eta_k\) is assigned the congruence root \(u_{k-r}\), where \(r\) may take any of the values \(r=0\), \(1\), \(2\), \(\ldots\) \(e-1\).

The complex numbers \(\Psi(\eta)\) formed by the rule given above can be used with great success as a foundation for the theory of complex numbers formed from the roots of the equation \(\alpha^\lambda=1\), especially for decomposing them into their ideal prime factors. For this reason I will briefly develop their most essential properties here, showing first \emph{that the conjugate complex numbers \(\Psi(\eta)\), \(\Psi(\eta_1)\), \(\ldots\) \(\Psi(\eta_{e-1})\) really are all distinct,} and second \emph{that these \(e\) conjugate complex numbers exhaust all those that can be formed by the given rule.}

Suppose two of these conjugate numbers were equal, for example \(\Psi(\eta_s)=\Psi(\eta_t)\). Then by decreasing the indices of the periods by \(s\) and setting \(t-s=r\), we would find that
\[\Psi(\eta)=\Psi(\eta_r)\]
must also hold. But by congruences \Go{en-eq-935-7}{(7.)} and \Go{en-eq-937-9}{(9.)} we have
\[\Psi(\eta)(u_k-\eta_k)\equiv 0 \text{ and } \Psi(\eta_r)(u_k-\eta_{k+r})\equiv 0, \mo{q},\]
so we would also have to have
\[\Psi(\eta)(\eta_k-\eta_{k+r})\equiv 0, \mo{q}.\]
Multiplying now by \(\alpha^{-\gamma^k}\) and summing over \(k=0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\), we have first
\[\begin{aligned} \alpha^{-\gamma^k}\eta_k&=1+\alpha^{\gamma^k(\gamma^e-1)}+\alpha^{\gamma^k(\gamma^{2e}-1)}+\cdots+\alpha^{\gamma^k(\gamma^{(f-1)e}-1)}\\ \alpha^{-\gamma^k}\eta_{k+r}&=\alpha^{\gamma^k(\gamma^r-1)}+\alpha^{\gamma^k(\gamma^{r+e}-1)}+\alpha^{\gamma^k(\gamma^{r+2e}-1)}+\cdots+\alpha^{\gamma^k(\gamma^{r+(f-1)e}-1)} \end{aligned},\]
and thus
\[\sum\limits_{0}^{\lambda-2}{}_{k}\alpha^{-\gamma^k}\eta_k=\lambda-f \text{ and } \sum\limits_{0}^{\lambda-2}{}_{k}\alpha^{-\gamma^k}\eta_{k+r}=-f,\]
which would imply
\[\Psi(\eta)\lambda\equiv 0, \mo{q}.\]
But this is impossible, so the conjugate complex numbers \(\Psi(\eta)\), \(\Psi(\eta_1)\), \(\ldots\) \(\Psi(\eta_{e-1})\) really are all distinct.

\NFolio{K46}{148}If we consider any two of these conjugate numbers, we see that since they really are distinct they cannot be composed of exactly the same factors of the form \(a-\eta\). One must instead contain some of these factors that the other does not, from which it follows immediately that the products of any two of them must all be divisible by \(q\).

The sum of these \(e\) conjugate numbers, namely
\[\Psi(\eta)+\Psi(\eta_1)+\cdots+ \Psi(\eta_{e-1})=M,\]
is a non-complex integer, since it is a symmetric function of all the periods. Nor is it divisible by \(q\), for since the products of any two distinct conjugate numbers are all divisible by \(q\), we have
\[\Psi(\eta)\cdot M\equiv \Psi(\eta)^2, \mo{q}.\]
If \(M\) were divisible by \(q\), then \(\Psi(\eta)^2\) and consequently \(\Psi(\eta)\) itself would also have to be divisible by \(q\), which is not the case.

Now suppose that by the rule given above one could form, from the factors of the form \(a-\eta\), a number \(\Phi(\eta)\) distinct from \(\Psi(\eta)\) and its conjugates. Then for every \(r\) the congruence
\[\Phi(\eta)\Psi(\eta_r)\equiv 0, \mo{q}\]
would hold, for \(\Phi(\eta)\) would necessarily contain some factors of the form \(a-\eta\) that \(\Psi(\eta_r)\) does not contain, and likewise \(\Psi(\eta_r)\) would contain some not contained in \(\Phi(\eta)\). If we now take \(r=0\), \(1\), \(2\), \(\ldots\) \(e-1\) in turn, adding these \(e\) congruences would give
\[\Phi(\eta)M\equiv 0, \mo{q},\]
and since \(M\) is a non-complex integer not divisible by \(q\), we would have to have
\[\Phi(\eta)\equiv 0, \mo{q},\]
which is impossible. The \(e\) conjugate complex numbers
\[\Psi(\eta), \Psi(\eta_1), \ldots \Psi(\eta_{e-1})\]
are therefore the only ones that satisfy the conditions set for this kind of complex number.

Berlin, June 5, 1856.

\selectlanguage{english}\frenchspacing
\UnitStart{22}{PAPER 22}{22. Ideal prime factors, n composite (1857)}
\Source{\emph{Abhandlungen der Königlichen Akademie der Wissenschaften zu Berlin} 1856 (printed 1857), pp.~1--47}
\PaperTitle{Theory of the Ideal Prime Factors of Complex Numbers Formed from the Roots of the Equation \(\omega^n=1\) When \(n\) Is a Composite Number.}
\NFolio{K44}{1}\Center{By Mr. Kummer.}
\Center{[Read at the Academy of Sciences on December 18, 1856.]}
\noindent In several earlier papers I treated in full the theory of complex numbers formed from \(\lambda\)th roots of unity when \(\lambda\) is a prime number, and showed how it applies to the general laws of reciprocity, to Fermat's last theorem, and to the theory of cyclotomy. Since then the central idea of this theory, namely the decomposition of complex numbers into their true ideal prime factors, has also found an application in algebra. For example, the result that Mr. \Name{Kronecker} discovered and communicated to the Academy on April 14 of this year, that the roots of every Abelian equation with integer coefficients are merely rational functions of roots of unity, was found and proved by him only with the help of ideal prime factors. So that the applications of this theory need not be confined to cases involving roots of unity whose exponent is prime, I have extended it below to roots of unity with arbitrary composite exponents. By choosing suitable methods, I have been able to avoid throughout the complications that the study of composite numbers in number theory usually brings with it and that consist chiefly in distinguishing many individual cases. And since in this general investigation the proofs of the theorems could by the nature of the subject rest only on the properties that persist in all cases and are therefore essential, I have managed to present it even more simply than the more special theory treated earlier.

\NFolio{K44}{2}\Head{\SecMark{22-s1}{§ 1}§. 1.}
The number of all the \Sp{primitive} roots of the equation
\[\omega^n=1,\]
where \(n\) denotes an arbitrary composite number, is known to equal the number of integers less than \(n\) and relatively prime to \(n\), hence \(\varphi(n)\) in the notation introduced by Gauss. These roots are the roots of a familiar equation of degree \(\varphi(n)\) with integer coefficients, in which the coefficient of the highest power is one. It follows that every complex integer, as a polynomial with integer coefficients in a primitive root \(\omega\), can be put in the form
\[F(\omega)=a+a_1\omega+a_2\omega^2+\ldots+a_{\varphi(n)-1}\omega^{\varphi(n)-1};\]
for all higher powers of \(\omega\) can be eliminated with the help of the equation of degree \(\varphi(n)\). Kronecker was the first to prove the irreducibility of this equation, whose roots are all the \Sp{primitive} roots of the equation \(\omega^n=1\), in Liouville's Journal, 1854, p. 177 ff. From its irreducibility it also follows at once that a given complex number \(F(\omega)\) can be put into the above form in only one way. It follows further that if \(F(\omega)\) is to be divisible by a non-complex integer \(c\), each of its \(\varphi(n)\) coefficients, \(a\), \(a_1\), \(a_2\), etc., must be divisible by \(c\). The congruence \(F(\omega)\equiv 0, \mo{c}\) therefore contains \(\varphi(n)\) congruences among non-complex integers and is fully equivalent to them.

Substituting all the primitive roots of the equation \(\omega^n=1\) in turn for \(\omega\) in a complex number \(F(\omega)\) gives \(\varphi(n)\) related complex numbers, which we will call \Sp{conjugate}. These conjugate complex numbers are thus all of the form \(F(\omega^k)\), where \(k\) is relatively prime to \(n\). But if \(k\) has a factor in common with \(n\), so that \(\omega^k\) is not a primitive root, we will not count \(F(\omega^k)\) as a conjugate of \(F(\omega)\); in this case the general form given above for \(F(\omega)\) or \(F(\omega^k)\) is no longer uniquely determined.

The product of all \(\varphi(n)\) complex numbers conjugate to \(F(\omega)\) is necessarily a non-complex integer, since it is a symmetric function of all the primitive roots of the equation \NFolio{K44}{3}\(\omega^n=1\). It will be called the \Sp{norm} of \(F(\omega)\) and denoted by \(NF(\omega)\).

Since every complex number \(F(\omega)\) is a factor of its norm and hence a factor of a non-complex integer, it follows that all the complex factors of \(F(\omega)\) can also be counted as factors of non-complex integers. For this reason we will always treat the ideal prime factors of complex numbers that we are to investigate as prime factors of non-complex integers and, since these in turn are composed only of non-complex prime numbers, as ideal prime factors of non-complex \Sp{prime numbers}. These ordinary primes either are not contained in \(n\) or are factors of \(n\). Accordingly, we will consider separately two different kinds of ideal prime factors: first, the ideal prime factors of the ordinary primes not contained in \(n\), and second, the ideal prime factors of the ordinary primes contained in \(n\). The ideal prime factors of the second kind, which always belong to only a limited, finite number of ordinary primes, will be treated here simply as exceptions to those of the first kind. Their distinctive features will be dealt with after the general investigation of the ideal prime factors of the first kind and with its help.

\Head{\SecMark{22-s2}{§ 2}§. 2.}
Let \(q\) be a prime number not contained in \(n\), and let \(t\) be the exponent to which \(q\) belongs for the modulus \(n\), so that
\[q^t\equiv 1, \mo{n},\]
but there is no exponent smaller than \(t\) for which the congruence holds. The powers
\[1, q, q^2, q^3 \ldots q^{t-1}\]
are then all distinct for the modulus \(n\). Further, by familiar principles,
\[F(\omega)^q\equiv F(\omega^q), \mo{q},\]
and in general, for every integer value of \(h\),
\[F(\omega)^{q^h}\equiv F(\omega^{q^h}), \mo{q}.\]
Thus when \(h\) is taken to be a multiple of \(t\), \(h=kt\), since \NFolio{K44}{4}\(q^{kt}\equiv 1, \mo{n}\), we have
\[F(\omega)^{q^{kt}}\equiv F(\omega), \mo{q}.\]
It follows that \Sp{if \(F(\omega)\) is not divisible by \(q\), then no power of \(F(\omega)\) is divisible by \(q\) either.} For if \(F(\omega)^m\) were divisible by \(q\), every higher power would have to be divisible by \(q\) as well. Thus, if we take \(k\) large enough that \(q^{kt}>m\), then \(F(\omega)^{q^{kt}}\) would have to be divisible by \(q\), and by the congruence above \(F(\omega)\) would be divisible by \(q\) too.

Taking \(h=0\), \(1\), \(2\), \(\ldots\) \(t-1\) in turn and multiplying all these congruences together, we also get
\[F(\omega)^{1+q+q^2+\ldots+q^{t-1}}\equiv F(\omega)F(\omega^q)F(\omega^{q^2})\ldots F(\omega^{q^{t-1}}), \mon{q}.\]

The expression formed from the roots of the equation \(\omega^n=1\),
\[\varpi=\omega+\omega^q+\omega^{q^2}+\ldots+\omega^{q^{t-1}},\]
or more generally
\[\varpi_k=\omega^k+\omega^{kq}+\omega^{kq^2}+\ldots+\omega^{kq^{t-1}},\]
in which \(\omega\) denotes a primitive root of this equation and the index \(k\) can take all possible integer values, plays exactly the same role in the more general case where \(n\) is composite as the Gaussian periods do in the special case where, in the equation \(\omega^n=1\), \(n\) is a prime number. It too will now be called a \Sp{period}.

From the definition of these periods it follows immediately that
\[\varpi_{k+hn}=\varpi_k,\]
so we need consider only the periods
\[\varpi_1, \varpi_2, \varpi_3, \ldots \varpi_n.\]
By their nature, these fall into as many groups as \(n\) has divisors. If \(d\) is any divisor of \(n\), and \(s\), \(s_1\), \(s_2\), \(\ldots\) denote all the numbers less than \(n\) whose greatest common factor with \(n\) is \(d\), then the periods
\[\varpi_s, \varpi_{s_1}, \varpi_{s_2}, \varpi_{s_3}, \ldots\]
form a group of their own, which we will say belongs to the divisor \(d\). If the \NFolio{K44}{5}group belongs to the divisor \(d\), it contains \(\varphi(\frac{n}{d})\) periods. These are not all distinct, for we plainly have
\[\varpi_s=\varpi_{sq}=\varpi_{sq^2}=\ldots.\]
If \(sq^\tau\) is now the first index in this sequence congruent to \(s\) for the modulus \(n\), then, since the greatest common factor of \(s\) and \(n\) is \(d\), we have \(q^\tau\equiv 1, \mo{\frac{n}{d}}\), and \(\tau\) is the least exponent satisfying this congruence. Thus if \(q\) belongs to the exponent \(\tau\) for the modulus \(\frac{n}{d}\), then in the group belonging to the divisor \(d\) the periods are equal in sets of \(\tau\), so the number of distinct periods is no greater than \(\frac{\varphi(\frac{n}{d})}{\tau}\). It can also be proved that these are in fact always distinct from one another, except when they are all zero. The case in which all the periods of a group are zero occurs always and only when \(n\) is not composed entirely of distinct prime factors but contains some square factors. For our present purpose, however, we need not prove that a group really contains the reduced number of distinct periods given above when they are not all zero, nor need we investigate in which groups all the periods are zero. For neither the method we will use nor the results we will reach with it presuppose that the periods are actually distinct, and both apply just as well when certain periods are zero.

\Sp{All the periods of a group are always the roots of an equation of degree equal to the number of periods in the group, with integer coefficients, in which the coefficient of the highest power of the unknown is one.}

To see this, form the product
\[(z-\varpi_s)(z-\varpi_{s_1})(z-\varpi_{s_2})\ldots=P(z)\]
for all the periods of the group belonging to the divisor \(d\). We may also restrict ourselves to the \(\frac{\varphi(\frac{n}{d})}{\tau}\) periods that can be seen at a glance to be at least formally distinct. The symmetric \NFolio{K44}{6}functions of the periods \(\varpi_s\), \(\varpi_{s_1}\), \(\varpi_{s_2}\), \(\ldots\) are then also symmetric functions of all the primitive roots of the equation \(\omega^n=1\), and hence are just integers. When all the periods of the group are zero, \(P(z)\) becomes a mere power of \(z\).

\Sp{The product of two periods, whether they belong to the same group or to different groups, can always be written as a linear function of the periods.}

Multiply the two periods
\[\begin{aligned} \varpi_h&=\omega^h+\omega^{hq}+\omega^{hq^2}+\ldots+\omega^{hq^{t-1}}\\ \varpi_k&=\omega^k+\omega^{kq}+\omega^{kq^2}+\ldots+\omega^{kq^{t-1}} \end{aligned}\]
by pairing each term of the multiplier first with the term in the same position in the multiplicand, then with the term in the next position, then with the term two positions further on, and so forth. This gives
\[\varpi_k\varpi_h=\varpi_{k+h}+\varpi_{k+hq}+\varpi_{k+hq^2}+\ldots+\varpi_{k+hq^{t-1}}.\]
This equation, in which \(k\) and \(h\) can each denote any of the numbers \(1\), \(2\), \(3\), \(\ldots\) \(n\), represents a system of \(n^2\) equations on which calculation with these periods and with the complex numbers that contain them is based. With this system of equations any polynomial in the periods can be written as a \Sp{linear} function of them, and we can also use it to form the equations whose roots are all the periods of a group.

For a complex number that contains only the periods \(\varpi_1\), \(\varpi_2\), \(\varpi_3\), \(\ldots\) \(\varpi_n\), and no roots of the equation \(\omega^n=1\) besides them, and can therefore always be written as a linear function of these periods, I will generally write \(F(\varpi_1)\) for short instead of \(F(\varpi_1, \varpi_2, \ldots \varpi_n)\), so that
\[F(\varpi_1)=a+a_1\varpi_1+a_2\varpi_2+\ldots+a_n\varpi_n,\]
where the first period \(\varpi_1\) is the representative of all the periods. The conjugate complex number that results from \(F(\varpi_1)\) when the primitive root \(\omega\) is changed to \(\omega^r\) will accordingly be denoted by \(F(\varpi_r)\), so that in general \NFolio{K44}{7}we have
\[F(\varpi_r)=a+a_1\varpi_r+a_2\varpi_{2r}+\ldots+a_n\varpi_{nr}.\]
The number of \Sp{distinct} complex numbers conjugate to \(F(\varpi_1)\) is here not \(\varphi(n)\), but only \(\frac{\varphi(n)}{t}\), since of the \(\varphi(n)\) complex numbers we get from \(F(\varpi_1)\) by substituting all the primitive roots of the equation \(\omega^n=1\) in turn for \(\omega\), clearly each one occurs \(t\) times. I now set
\[\frac{\varphi(n)}{t}=\nu\]
and will use this abbreviation throughout what follows. Further, I denote by
\[r_1, r_2, r_3, \ldots r_\nu\]
those \(\nu\) integers less than \(n\) and relatively prime to \(n\) for which the quotient of any two is never congruent to a power of \(q\) for the modulus \(n\). Then
\[\omega^{r_1}, \omega^{r_2}, \omega^{r_3}, \ldots \omega^{r_\nu}\]
are all the primitive roots that, when substituted for \(\omega\) in the complex number \(F(\varpi_1)\), give all the distinct complex numbers conjugate to \(F(\varpi_1)\), namely
\[F\left(\varpi_{r_1}\right), F\left(\varpi_{r_2}\right), F\left(\varpi_{r_3}\right)\ldots F\left(\varpi_{r_\nu}\right).\]

\Head{\SecMark{22-s3}{§ 3}§. 3.}
We are now to show how certain integer congruence roots for the modulus \(q\) always correspond to the periods set out in the preceding section, in such a way that every rational equation among the periods, taken as a congruence for the modulus \(q\), is satisfied when these corresponding congruence roots are substituted for the periods. To this end we first prove \Sp{that the equations of higher degree whose roots are the distinct periods of one and the same group always have real congruence roots when taken as congruences for the modulus \(q\).}

Indeed, take the congruence
\[y(y-1)(y-2)\ldots(y-q+1)\equiv y^q-y, \mo{q},\]
which holds identically for any value of \(y\), in the sense \NFolio{K44}{8}that if the product on the left is expanded in powers of \(y\), the coefficients of like powers of \(y\) on the two sides are individually congruent. If we put \(y=\varpi_i\) in this congruence, where \(i\) is an entirely arbitrary index, so that \(\varpi_i\) denotes an arbitrary period, we have, as is well known,
\[\varpi_i^q\equiv \varpi_i, \mo{q},\]
and hence
\[\varpi_i(\varpi_i-1)(\varpi_i-2)\ldots(\varpi_i-q+1)\equiv 0, \mo{q}.\]
Now let \(i\) run through all the indices of one and the same group of periods, say \(s\), \(s_1\), \(s_2\), \(\ldots\). If we put
\[(z-\varpi_s)(z-\varpi_{s_1})(z-\varpi_{s_2})\ldots=P(z)\]
as in the preceding section, then multiplying all these congruences gives
\[P(0)P(1)P(2)\ldots P(q-1)\equiv 0, \mo{q^\mu},\]
where \(\mu\) denotes the number of periods in this group. So some of the integers \(P(0)\), \(P(1)\), \(P(2)\), \(\ldots\), at least one, must always be divisible by \(q\); that is, the congruence
\[P(z)\equiv 0, \mo{q}\]
always has at least one real congruence root.

Let \(a^i\), \(a_1^i\), \(a_2^i\), \(\ldots\), \(a_{h-1}^i\) now be all the distinct roots of the congruence \(P(z)\equiv 0, \mo{q}\), and let \(\varpi_i\) be a root of the equation \(P(z)=0\). Let \(b^i\), \(b_1^i\), \(b_2^i\), \(\ldots\), \(b_{q-h-1}^i\), on the other hand, be all the nonroots of the same congruence, so that the numbers \(a^i\), \(a_1^i\), \(\ldots\), \(a_{h-1}^i\), \(b^i\), \(b_1^i\), \(\ldots\), \(b_{q-h-1}^i\) are exactly the numbers \(0\), \(1\), \(2\), \(\ldots\), \(q-1\), though possibly in a different order. Then the congruence
\[\varpi_i(\varpi_i-1)(\varpi_i-2)\ldots(\varpi_i-q+1)\equiv 0, \mon{q}\]
can be written as follows:
\[(a^i-\varpi_i)(a_1^i-\varpi_i)\ldots(a_{h-1}^i-\varpi_i)\cdot(b^i-\varpi_i)(b_1^i-\varpi_i)\ldots(b_{q-h-1}^i-\varpi_i)\equiv 0, \mo{q}.\]
Now since \(b^i-\varpi_i\), \(b_1^i-\varpi_i\), etc., are factors of \(P(b^i)\), \(P(b_1^i)\), etc., it follows that
\[(a^i-\varpi_i)(a_1^i-\varpi_i)\ldots(a_{h-1}^i-\varpi_i)\cdot P(b^i)P(b_1^i)\ldots P(b_{q-h-1}^i)\equiv 0, \mo{q};\]
and since \(b^i\), \(b_1^i\), \(\ldots\), \(b_{q-h-1}^i\) are nonroots of the congruence \(P(z)\equiv 0, \mo{q}\), the values \(P(b^i)\), \(P(b_1^i)\), \(\ldots\), \(P(b_{q-h-1}^i)\) are integers not divisible by \(q\), and we can divide the congruence by them. We thus have
\[(a^i-\varpi_i)(a_1^i-\varpi_i)\ldots(a_{h-1}^i-\varpi_i)\equiv 0, \mo{q}.\]

\NFolio{K44}{9}I now form a product from a selection of the distinct factors among the \(h\cdot n\) factors that arise when we give \(i\) the values \(1\), \(2\), \(3\), \(\ldots\), \(n\) in
\[a^i-\varpi_i, a_1^i-\varpi_i, \ldots (a_{h-1}^i-\varpi_i).\]
The product is to contain as many distinct factors of this kind as possible without being divisible by \(q\): it is therefore to become divisible by \(q\) as soon as any of these factors that it does not already contain is added. In forming this product, we must first discard from the \(h\cdot n\) factors listed any that may themselves be congruent to zero for the modulus \(q\), which is obviously always the case when the period \(\varpi_i\) is equal to zero. Further, whenever factors are equal because the periods \(\varpi_i\) and the congruence roots \(a^i\) are equal for different values of \(i\), we must keep only one of them. We take any one of the remaining factors and multiply it by a second; if the product is not divisible by \(q\), we add a third, and so on. If adding a new factor makes the product divisible by \(q\), we discard that factor and take another of those that remain. When all the distinct factors have had their turn and have thus either been added to the product or discarded, we have found the product with the required property: it is not divisible by \(q\), but multiplying it by any of the factors above not already in it gives a product divisible by \(q\). In the special case where \Sp{all} the factors from which this product is to be formed are themselves divisible by \(q\) (which actually happens when \(n\) is prime and \(t=n-1\)), the product, which may contain none of these factors, is simply to be taken as one. I denote the product formed by these rules, which plays the most important part in the whole of the present theory, by \(\Psi(\varpi_1)\).

Now let \(\varpi_i\) be any period of any group, and let \(P(z)=0\) be the equation whose roots are all the periods of the group to which \(\varpi_i\) belongs. If \(a^i\), \(a_1^i\), \(\ldots\), \(a_{h-1}^i\) are all the distinct roots of the congruence \(P(z)\equiv 0, \mo{q}\), then the factors
\[a^i-\varpi_i, a_1^i-\varpi_i, \ldots a_{h-1}^i-\varpi_i\]
\NFolio{K44}{10}cannot all be contained in the product \(\Psi(\varpi_1)\) at once, since otherwise, by the congruence
\[(a^i-\varpi_i)(a_1^i-\varpi_i)\ldots(a_{h-1}^i-\varpi_i)\equiv 0, \mo{q},\]
\(\Psi(\varpi_1)\) would be divisible by \(q\). So at least one of these factors must not be contained in \(\Psi(\varpi_1)\). I denote it by \(u_i-\varpi_i\), where \(u_i\) stands for one of the numbers \(a^i\), \(a_1^i\), \(\ldots\), \(a_{h-1}^i\), that is, one of the distinct roots of the congruence \(P(z)\equiv 0, \mo{q}\). Multiplying by this factor \(u_i-\varpi_i\) must now make \(\Psi(\varpi_1)\) divisible by \(q\), so we have
\[\Psi(\varpi_1)(u_i-\varpi_i)\equiv 0, \mo{q},\]
or
\[\Psi(\varpi_1)\varpi_i\equiv \Psi(\varpi_1)\cdot u_i, \mo{q}.\]
This congruence holds for any value of the index \(i=1\), \(2\), \(3\), \(\ldots\), \(n\), and so in effect represents a system of \(n\) congruences. From this system of congruences, which forms the main basis of the investigations that follow, we first get the important theorem:

\Sp{Every rational equation among the periods \(\varpi_i\) that contains only integers besides those periods is satisfied as a congruence for the modulus \(q\) when we substitute for the periods \(\varpi_i\) the corresponding congruence roots \(u_i\).}

Indeed, clear the given equation among the periods of any fractions it may contain, bring all the terms to one side so that it takes the form \(F(\varpi_1)=0\), and multiply by \(\Psi(\varpi_1)\). In place of \(\Psi(\varpi_1)\varpi_i\) we can then substitute throughout the expressions \(\Psi(\varpi_1)u_i\), which are congruent to them for the modulus \(q\), and so we get
\[\Psi(\varpi_1)F(\varpi_1)\equiv \Psi(\varpi_1)F(u_1), \mo{q},\]
where \(F(u_1)\) denotes the integer expression we get from \(F(\varpi_1)\) by substituting the integers \(u_i\) for the corresponding periods \(\varpi_i\). Now since \(F(\varpi_1)=0\) and \(\Psi(\varpi_1)\) is not \(\equiv 0, \text{ mod } q\), we must have \(F(u_1)\equiv 0, \mo{q}\) for the integer expression, which was to be proved.

For example, from the system of \(n^2\) fundamental equations for the periods, namely
\[\varpi_k\varpi_h=\varpi_{k+h}+\varpi_{k+hq}+\varpi_{k+hq^2}+\ldots+\varpi_{k+hq^{t-1}},\]
\NFolio{K44}{11}for \(k=1\), \(2\), \(3\), \(\ldots\), \(n\), \(h=1\), \(2\), \(3\), \(\ldots\), \(n\), the theorem gives at once the corresponding system of \(n^2\) congruences that the numbers \(u_1\), \(u_2\), \(u_3\), \(\ldots\), \(u_n\) must satisfy:
\[u_ku_h\equiv u_{k+h}+u_{k+hq}+u_{k+hq^2}+\ldots+u_{k+hq^{t-1}}, \mo{q},\]
for \(k=1\), \(2\), \(3\), \(\ldots\), \(n\), \(h=1\), \(2\), \(3\), \(\ldots\), \(n\). This system can be used to good effect to calculate the congruence roots \(u_1\), \(u_2\), \(u_3\), \(\ldots\), \(u_n\) directly.

The congruence roots \(u_i\) can always be assigned to the periods \(\varpi_i\) in several different ways. Indeed, if in the system of congruences
\[\Psi(\varpi_1)\varpi_i\equiv \Psi(\varpi_1)u_i \mo{q}\]
we change the primitive root \(\omega\) of the equation \(\omega^n=1\) on which the periods are based to another, for example to \(\omega^r\), where \(r\) is relatively prime to \(n\), the system becomes
\[\Psi(\varpi_r)\varpi_{ri}\equiv \Psi(\varpi_r)u_i \mo{q}.\]
Now there are \(\varphi(n)\) distinct primitive roots \(\omega^r\), or, what amounts to the same thing, \(\varphi(n)\) distinct values of \(r\) for which \(\omega^r\) is a primitive root; but of these, as was shown above (\Go{en-22-s2}{§ 2}), each set of \(t\) gives exactly the same periods. The number of distinct congruences of this kind is thus no greater than \(\nu=\frac{\varphi(n)}{t}\), and there are just as many corresponding ways, namely \(\nu\) distinct ways, in which the congruence roots \(u_i\) can be assigned to the periods \(\varpi_{ri}\) and substituted for them when equations among the periods are to be turned into congruences among the numbers \(u_i\). I denote the substitution in which the periods \(\varpi_r\), \(\varpi_{2r}\), \(\varpi_{3r}\), \(\ldots\), \(\varpi_{nr}\) are replaced, respectively, by the numbers \(u_1\), \(u_2\), \(u_3\), \(\ldots\), \(u_n\) simply as the substitution \(\varpi_{ri}=u_i\), with \(i\) standing for each of the numbers \(1\), \(2\), \(3\), \(\ldots\), \(n\). The very same substitution can accordingly also be denoted by \(\varpi_i=u_{\varrho i}\), where \(\varrho\) is determined by the congruence \(r\varrho\equiv 1 \mo{n}\); we see at once that this is the same as the other substitution if we put \(ir\) in place of \(i\) in this form. If we make the substitution \(\varpi_{ri}=u_i\) in a complex number \(F(\varpi_1)\), or, what amounts to the same thing, the substitution \(\varpi_i=u_{\varrho i}\), the resulting non-complex integer is henceforth to be denoted by \(F(u_\varrho)\); the same substitution in \(F(\varpi_r)\) will accordingly give \(F(u_{\varrho r})\).

\NFolio{K44}{12}\Head{\SecMark{22-s4}{§ 4}§. 4.}
We are now to show the properties of the complex number \(\Psi(\varpi_1)\) that are essential for the present purpose, beginning with the following:

\Sp{The complex numbers conjugate to \(\Psi(\varpi_1)\), which are \(\nu\) in number, are all actually distinct.}

If any two of these conjugate numbers were equal, for example
\[\Psi(\varpi_k)=\Psi(\varpi_h),\]
where \(k\) and \(h\) denote any two distinct ones of the numbers \(r_1\), \(r_2\), \(r_3\), \(\ldots\), \(r_\nu\) precisely specified above (\Go{en-22-s2}{§ 2}), then by a suitable change of the primitive root \(\omega\) we would get an equation
\[\Psi(\varpi_1)=\Psi(\varpi_r)\]
in which \(r\) would be relatively prime to \(n\) and not congruent to any power of \(q\) for the modulus \(n\). But since by the main result of the preceding section
\[\begin{aligned} \Psi(\varpi_1)\varpi_i&\equiv \Psi(\varpi_1)u_i\\ \Psi(\varpi_r)\varpi_{ri}&\equiv \Psi(\varpi_r)u_i \end{aligned} \mo{q},\]
we would also have
\[\Psi(\varpi_1)\varpi_i\equiv \Psi(\varpi_1)\varpi_{ri}, \mo{q}\]
for all values of \(i=1\), \(2\), \(3\), \(\ldots\), \(n\). Multiplying both sides of this congruence by \(\omega^{-i}\) and summing for \(i=1\), \(2\), \(3\), \(\ldots\), \(n\) gives
\[\Psi(\varpi_1)\sum\limits_{1}^{n}{}_{i}\omega^{-i}\varpi_i\equiv \Psi(\varpi_1)\sum\limits_{1}^{n}{}_{i}\omega^{-i}\varpi_{ri}, \mo{q}.\]
If we now replace the periods by their expressions in terms of the root \(\omega\), we have
\[\begin{aligned} \omega^{-i}\varpi_i&=1+\omega^{i(q-1)}+\omega^{i(q^2-1)}+\ldots+\omega^{i(q^{t-1}-1)}\\ \omega^{-i}\varpi_{ri}&=\omega^{i(r-1)}+\omega^{i(rq-1)}+\omega^{i(rq^2-1)}+\ldots+\omega^{i(rq^{t-1}-1)} \end{aligned}.\]

Now take the sums over \(i=1\), \(2\), \(3\), \(\ldots\), \(n\), and note that \(\sum\limits_{1}^{n}{}_{i}\omega^{mi}\) is always zero except in the one case where \(m\) is divisible by \(n\), but that \(q-1\), \(q^2-1\), \(\ldots\), \(q^{t-1}-1\) and \(r-1\), \(rq-1\), \(rq^2-1\), \(\ldots\), \(rq^{t-1}-1\) are not divisible by \(n\). We then have \NFolio{K44}{13}\[\begin{aligned} \sum\limits_{1}^{n}{}_{i}\omega^{-i}\varpi_i&=n,\\ \sum\limits_{1}^{n}{}_{i}\omega^{-i}\varpi_{ri}&=0. \end{aligned}\]
The congruence above therefore gives
\[\Psi(\varpi_1)\cdot n\equiv 0, \mo{q},\]
which is impossible, since neither the integer \(n\) nor the complex number \(\Psi(\varpi_1)\) is divisible by \(q\). The assumption that two of the \(\nu\) complex numbers conjugate to \(\Psi(\varpi_1)\) might be equal is therefore false.

\Sp{The product of any two distinct complex numbers conjugate to \(\Psi(\varpi_1)\) is always divisible by \(q\).}

This theorem follows immediately from the way these complex numbers are formed. As we showed above, they are composed of factors of the form \(a_s^i-\varpi_i\) in such a way that none occurs more than once and adding any of these factors not already contained in \(\Psi(\varpi_1)\) makes the product divisible by \(q\). Now if two such complex numbers are distinct, they do not contain exactly the same factors of this form: one must contain some that do not occur in the other, and so their product must necessarily be divisible by \(q\).

Under the rule we set out above for forming the products denoted by \(\Psi\), it looks as though several essentially different products of this kind might belong to one and the same prime \(q\). That this is in fact not so is shown as follows.

Let \(\Psi(\varpi_1)\) be any one of the products that can be formed from factors of the form \(a_s^i-\varpi_i\) by the rule given in the preceding section. Then the complex numbers conjugate to \(\Psi(\varpi_1)\) will obviously also be products that can be formed from these factors and satisfy the given conditions. Now let the sum of these complex numbers conjugate to \(\Psi(\varpi_1)\) be \(M\), so that
\[M=\Psi(\varpi_{r_1})+\Psi(\varpi_{r_2})+\Psi(\varpi_{r_3})+\ldots+\Psi(\varpi_{r_\nu}).\]
Then \(M\), as a symmetric function of these periods, or alternatively as a symmetric function of all the primitive roots of the equation \(\omega^n=1\), is a non-complex integer. Nor is the number \(M\) divisible by \(q\), for \NFolio{K44}{14}if we multiply it by \(\Psi(\varpi_{r_1})\) and note that the product of any two distinct conjugate \(\Psi\) is divisible by \(q\), we have
\[\Psi(\varpi_{r_1})M\equiv \Psi(\varpi_{r_1})^2, \mo{q}.\]
Since \(\Psi(\varpi_{r_1})\) is not divisible by \(q\), neither is the square of this complex number, and so neither is \(M\). Now if \(\Psi'(\varpi_1)\) were any complex number distinct from \(\Psi(\varpi_1)\) and from all its conjugates, yet also composed of factors of the form \(a_s^i-\varpi_i\) by the stated rule, then \(\Psi'(\varpi_1)\Psi(\varpi_r)\) would necessarily be divisible by \(q\) for all values of \(r=r_1\), \(r_2\), \(\ldots\), \(r_\nu\). For the difference between \(\Psi'(\varpi_1)\) and \(\Psi(\varpi_r)\) cannot be that one of these two products contains any factor of the form \(a_s^i-\varpi_i\) more times than the other, since by assumption none of these factors can occur more than once in such a product. This difference could therefore arise only because one of the two complex numbers \(\Psi'(\varpi_1)\) and \(\Psi(\varpi_r)\) contains a factor of the form \(a_s^i-\varpi_i\) that does not occur in the other, which would mean that their product must be divisible by \(q\). Thus, since all the individual parts that make up \(M\) would be divisible by \(q\) after multiplication by \(\Psi'(\varpi_1)\), \(\Psi'(\varpi_1)M\) too would be divisible by \(q\). This is impossible, since neither the non-complex number \(M\) nor the complex number \(\Psi'(\varpi_1)\) is divisible by \(q\). The result can now be stated as follows:

\Sp{The number of all the distinct products that can be formed by the prescribed rule from factors of the form \(a_s^i-\varpi_i\) is \(\nu=\frac{\varphi(n)}{t}\), and they are conjugate complex numbers. Thus, apart from the underlying primitive root \(\omega\), the complex number \(\Psi(\varpi_1)\) is completely determined for each prime \(q\).}

Another important property of the complex number \(\Psi(\varpi_1)\) comes from the congruence
\[\Psi(\varpi_1)\Psi(\varpi_r)\equiv \Psi(\varpi_1)\Psi(u_r), \mo{q},\]
which follows immediately from the system of congruences
\[\Psi(\varpi_1)\varpi_i\equiv \Psi(\varpi_1)u_i, \mo{q}.\]
\NFolio{K44}{15}Indeed, since \(\Psi(\varpi_1)\Psi(\varpi_r)\equiv 0, \mo{q}\) as soon as \(r\) is congruent neither to one nor to a power of \(q\) for the modulus \(n\), the congruence above gives
\[\Psi(\varpi_1)\Psi(u_r)\equiv 0, \mo{q},\]
from which it follows that
\[\Psi(u_r)\equiv 0, \mo{q}.\]
But in the case \(r=1\), where \(\Psi(\varpi_1)\cdot\Psi(\varpi_1)\) is not divisible by \(q\), it follows in just the same way that
\[\Psi(u_1) \text{ not } \equiv 0, \mo{q}.\]
These results give the following theorem:

\Sp{The complex number \(\Psi(\varpi_1)\) always becomes an integer divisible by \(q\) under the substitution \(\varpi_{ri}=u_i\) when \(r\) is congruent neither to one nor to a power of \(q\) for the modulus \(n\), but becomes an integer not divisible by \(q\) under the substitution \(\varpi_i=u_i\).}

From this theorem the next follows almost immediately:

\Sp{If, for a complex number \(F(\varpi_1)\) that contains only the periods, the congruence}
\[\Psi(\varpi_r)F(\varpi_1)\equiv 0, \mo{q}\]
\Sp{holds, then}
\[F(u_\varrho)\equiv 0, \mo{q},\]
\Sp{where \(\varrho\) is determined by the congruence \(r\varrho\equiv 1, \mo{n}\); and conversely, if \(F(u_\varrho)\equiv 0, \mo{q}\), then \(\Psi(\varpi_r)F(\varpi_1)\equiv 0 \mo{q}\).}

Indeed, by making the substitution \(\varpi_{ri}=u_i\), or, what amounts to the same thing, \(\varpi_i=u_{\varrho i}\), we get at once from the congruence assumed in the theorem \(\Psi(u_1)F(u_\varrho)\equiv 0, \mo{q}\); and since \(\Psi(u_1)\) is not divisible by \(q\), we must have \(F(u_\varrho)\equiv 0, \mo{q}\). But if we multiply \(F(u_\varrho)\) by \(\Psi(\varpi_r)\) and in reverse replace the congruence roots by the periods according to the substitution \(\varpi_i=u_{\varrho i}\), we get \(\Psi(\varpi_r)F(\varpi_1)\equiv 0 \mo{q}\) at once from \(F(u_\varrho)\equiv 0, \mo{q}\).

The congruence roots \(u_1\), \(u_2\), \(u_3\), \(\ldots\), \(u_n\), which correspond to the periods \(\varpi_1\), \(\varpi_2\), \(\varpi_3\), \(\ldots\), \(\varpi_n\) in \(\nu\) distinct ways, can always be chosen, by adding suitable multiples of \(q\), so that when they are substituted in a rational equation among the periods, \NFolio{K44}{16}they give a congruence that holds not just for the modulus \(q\) itself, but even for an arbitrarily high power of \(q\). Indeed, if we write the congruence
\[\Psi(\varpi_1)(u_i-\varpi_i)\equiv 0, \mo{q}\]
in the form of an equation
\[\Psi(\varpi_1)(u_i-\varpi_i)=q\cdot Q(\varpi_1)\]
and add \(\Psi(\varpi_1)\cdot q\cdot h\) to both sides, where \(h\) denotes an integer, then multiply once more by \(\Psi(\varpi_1)\), we get
\[\Psi(\varpi_1)^2(u_i+hq-\varpi_i)=q\Psi(\varpi_1)(Q(\varpi_1)+h\Psi(\varpi_1));\]
and since
\[\begin{aligned} \Psi(\varpi_1)Q(\varpi_1)&\equiv \Psi(\varpi_1)Q(u_1)\\ \Psi(\varpi_1)\Psi(\varpi_1)&\equiv \Psi(\varpi_1)\Psi(u_1) \end{aligned} \mo{q},\]
we have
\[\Psi(\varpi_1)^2(u_i+hq-\varpi_i)\equiv q\Psi(\varpi_1)(Q(u_1)+h\Psi(u_1)) \mo{q^2}.\]
Now since \(\Psi(u_1)\) is not divisible by \(q\), there is always a value of \(h\) for which the congruence
\[Q(u_1)+h\Psi(u_1)\equiv 0, \mo{q}\]
is satisfied, and hence for which
\[\Psi(\varpi_1)^2(u_i+hq-\varpi_i)\equiv 0, \mo{q^2}\]
holds. Thus, if we denote \(u_i+hq\) by \(\overset{2}{u}_i\), we have
\[\Psi(\varpi_1)^2(\overset{2}{u}_i-\varpi_i)\equiv 0, \mo{q^2}.\]
In just the same way we can go on from this to derive the congruence
\[\Psi(\varpi_1)^3(\overset{3}{u}_i-\varpi_i)\equiv 0, \mo{q^3},\]
and continuing in the same way we find, in general, for every integer value of \(m\),
\[\Psi(\varpi_1)^m(\overset{m}{u}_i-\varpi_i)\equiv 0, \mon{q^m}.\]
This can also be written
\[\Psi(\varpi_1)^m\varpi_i\equiv \Psi(\varpi_1)^m\overset{m}{u}_i, \mo{q^m},\]
or, if we change the primitive root \(\omega\) to \(\omega^r\),
\[\Psi(\varpi_r)^m\varpi_{ri}\equiv \Psi(\varpi_r)^m\cdot \overset{m}{u}_i, \mon{q^m}.\]
This congruence represents a system of \(n\) congruences because it holds for all values of \(i=1\), \(2\), \(3\), \(\ldots\), \(n\). From it, in just the same way as was shown above (\Go{en-22-s3}{§ 3}) for the case \(m=1\), follows the general theorem:

\NFolio{K44}{17}\Sp{Every rational equation among the periods \(\varpi_i\) that contains only integers besides those periods is satisfied as a congruence for the modulus \(q^m\) when the periods \(\varpi_r\), \(\varpi_{2r}\), \(\varpi_{3r}\), \(\ldots\), \(\varpi_{nr}\) are replaced, respectively, by the integers \(\overset{m}{u}_1\), \(\overset{m}{u}_2\), \(\overset{m}{u}_3\), \(\ldots\), \(\overset{m}{u}_n\), that is, under the substitution \(\varpi_{ri}=\overset{m}{u}_i\).}

Further, for the numbers \(\overset{m}{u}_i\) and the modulus \(q^m\) we have just the same theorem:

\Sp{The condition \(\Psi(\varpi_r)^mF(\varpi_1)\equiv 0, \mo{q^m}\) is equivalent to \(F(\overset{m}{u}_\varrho)\equiv 0, \mo{q^m}\), where \(r\varrho\equiv 1, \mo{n}\).}

As for the periods \(\varpi_i\) in which \(i\) has a common factor with \(n\), and which therefore contain, properly speaking, not the \(n\)th roots of unity but roots of lower order, we should note here that in some cases they must be considered separately, even though, as we have shown, they follow exactly the same general rules as the periods containing only primitive roots of the equation \(\omega^n=1\). If in the expression for the period
\[\varpi_i=\omega^i+\omega^{iq}+\omega^{iq^2}+\ldots+\omega^{iq^{t-1}}\]
the greatest common divisor of \(i\) and \(n\) is \(\nu\), and we put \(i=\nu i'\), \(n=\nu n'\), where \(i'\) and \(n'\) are relatively prime, and if \(q\) belongs to the exponent \(\tau\) for the modulus \(n'\), then \(\tau\) is necessarily a divisor of \(t\). Thus if we put \(t=d\tau\), only the first \(\tau\) terms of this period are distinct, and they are repeated \(d\) times, so that
\[\varpi_i=d(\omega^i+\omega^{iq}+\omega^{iq^2}+\ldots+\omega^{iq^{\tau-1}}).\]
We can now either keep this integer factor \(d\) throughout in the lower periods or leave it out, both when finding the congruence roots corresponding to the periods and when forming the complex numbers denoted by \(\Psi\), without changing anything in the methods and theorems we have developed. But in the special case in which \(d\) is divisible by the prime \(q\), we must leave out this integer factor altogether and take the period to consist, not of \(t\) terms equal in sets of \(d\), but only of the \(\tau\) distinct terms. In this case, which incidentally can occur only for certain \NFolio{K44}{18}particular, and indeed small, values of \(q\), keeping the integer factor \(d\) would introduce an indeterminacy. As is easy to see, this would arise because the congruences for the modulus \(q\) for the periods and the corresponding congruence roots would contain the factor \(q\) itself, and by giving only \(0\equiv 0, \mo{q}\), would say nothing. But to avoid having to consider any of these special values of \(q\) separately, we may also define the period \(\varpi_i\) in general \Sp{as the sum}
\[\omega^i+\omega^{iq}+\omega^{iq^2}+\omega^{iq^3}+\ldots\]
\Sp{continued up to but not including the term that becomes equal to the first.} Since this definition differs from the one given above only in leaving out everywhere the integer factor attached to the lower periods, it is clear that if we put it in place of the definition given in \Go{en-22-s2}{§ 2}, the methods and the results we have developed remain the same throughout.

\Head{\SecMark{22-s5}{§ 5}§. 5.}
The guiding idea in introducing the ideal prime factors of the complex numbers formed from the roots of the equation \(\omega^n=1\) is the same one I set out at length in my earlier papers on the more special kind of complex numbers. It is essentially this: because the simplest actual factors of complex numbers do not always have the true nature of prime factors, by which every given number must contain a finite number of them in a way fixed once and for all, the prime factors are replaced by certain congruence conditions. These express all the essential properties of genuine prime factors and agree with actual prime factors completely in all cases in which such factors exist. Thus we are to take these congruence conditions as the \Sp{permanent} properties of complex numbers, and the possibility of actually representing them in the form of complex integer factors in their own right as only an \Sp{accidental} property. I believe I may forgo any further account of this guiding idea here and proceed at once to give the definition of the ideal prime factors of the complex numbers formed from the roots of the equation \(\omega^n=1\).

\NFolio{K44}{19}\Sp{If a complex number \(F(\omega)\) has the property that}
\[\Psi(\varpi_r)F(\omega)\equiv 0, \mo{q},\]
\Sp{then this number \(F(\omega)\) is said to contain an ideal prime factor of \(q\), namely the one belonging to the substitution \(\varpi_{ri}=u_i\). If the complex number \(F(\omega)\) also has the property that}
\[\Psi(\varpi_r)^mF(\omega)\equiv 0, \mo{q^m}\]
\Sp{but}
\[\Psi(\varpi_r)^{m+1}F(\omega) \text{ \Sp{not} } \equiv 0, \mo{q^{m+1}},\]
\Sp{then it is said to contain the ideal prime factor of \(q\) belonging to the substitution \(\varpi_{ri}=u_i\) exactly \(m\) times.}

Since, as was shown above, the number of distinct complex numbers \(\Psi(\varpi_r)\) for the different values of \(r\), and hence the number of distinct substitutions \(\varpi_{ri}=u_i\), is \(\nu\), it follows:

\Sp{The number of distinct ideal prime factors of the non-complex prime \(q\) belonging to the exponent \(t\) for the modulus \(n\) is \(\frac{\varphi(n)}{t}=\nu\).}

We must now show that the ideal prime factors of \(q\) defined here have all the essential properties of genuine prime factors. To this end we first prove the following theorem:

\Sp{If two or more complex numbers all fail to contain a certain ideal prime factor of \(q\), their expanded product does not contain that ideal prime factor either.}

Let \(f(\omega)\) and \(f_1(\omega)\) be two complex numbers, neither of which contains the ideal prime factor of \(q\) belonging to the substitution \(\varpi_{ri}=u_i\). Then by definition
\[\begin{aligned} &\Psi(\varpi_r)f(\omega) \text{ not } \equiv 0,\\ &\Psi(\varpi_r)f_1(\omega) \text{ not } \equiv 0, \end{aligned} \mo{q}.\]
Since neither of these two complex expressions is divisible by \(q\), no power of either is divisible by \(q\). If we therefore raise them to the power with exponent \(1+q+q^2+\ldots+q^{t-1}\) and note that in general
\[F(\omega)^{1+q+q^2+\ldots+q^{t-1}}\equiv F(\omega)F(\omega^q)F(\omega^{q^2})\ldots F(\omega^{q^{t-1}}), \mo{q},\]
\NFolio{K44}{20}then, putting \(1+q+q^2+\ldots+q^{t-1}=Q\) for short, we have
\[\begin{aligned} &\Psi(\varpi_r)^{Q}\cdot f(\omega)f(\omega^q)f(\omega^{q^2})\ldots f(\omega^{q^{t-1}}) \text{ not } \equiv 0.\\ &\Psi(\varpi_r)^{Q}\cdot f_1(\omega)f_1(\omega^q)f_1(\omega^{q^2})\ldots f_1(\omega^{q^{t-1}}) \text{ not } \equiv 0. \end{aligned} \mo{q}.\]
Now put
\[\begin{aligned} f(\omega)f(\omega^q)f(\omega^{q^2})\ldots f(\omega^{q^{t-1}})&=F(\varpi_1)\\ f_1(\omega)f_1(\omega^q)f_1(\omega^{q^2})\ldots f_1(\omega^{q^{t-1}})&=F_1(\varpi_1). \end{aligned}\]
We are indeed entitled to write these products as complex numbers containing only the periods, since as symmetric functions of all the roots \(\omega\), \(\omega^q\), \(\ldots\), \(\omega^{q^{t-1}}\) occurring in a period, they can contain only the periods, and not the root \(\omega\) besides them. Here the periods are to be understood in the sense given to them at the end of the preceding section, that is, with any integer factors that may be attached to them removed. We then have
\[\begin{aligned} &\Psi(\varpi_r)^{Q}F(\varpi_1) \text{ not } \equiv 0,\\ &\Psi(\varpi_r)^{Q}F_1(\varpi_1) \text{ not } \equiv 0, \end{aligned} \mo{q}.\]
It follows further that the non-complex integers \(F(u_\varrho)\) and \(F_1(u_\varrho)\) obtained from \(F(\varpi_1)\) and \(F_1(\varpi_1)\) by the substitution \(\varpi_{ri}=u_i\) are also not divisible by \(q\), and so neither is their product \(F(u_\varrho)\cdot F_1(u_\varrho)\). If we further multiply this product by \(\Psi(\varpi_r)\) and substitute back the periods for the congruence roots according to the substitution \(\varpi_{ri}=u_i\), we have
\[\Psi(\varpi_r)F(\varpi_1)F_1(\varpi_1) \text{ not } \equiv 0, \mo{q},\]
and hence also
\[\Psi(\varpi_r)\cdot f(\omega)\cdot f_1(\omega) \text{ not } \equiv 0, \mo{q},\]
since this expression is only a divisor of the preceding one. The product of the two complex numbers \(f(\omega)\) and \(f_1(\omega)\) therefore does not contain the ideal prime factor of \(q\) belonging to the substitution \(\varpi_{ri}=u_i\). Now that the theorem has been proved for a product of two factors, it follows immediately that it must hold just as well for a product of arbitrarily many factors.

This theorem serves to prove the following more general one:

\Sp{The expanded product of two or more complex} \NFolio{K44}{21}\Sp{numbers contains exactly the same ideal prime factors of \(q\) as the factors taken together, and each exactly as many times.}

Let \(f(\omega)\) contain the ideal prime factor of \(q\) belonging to the substitution \(\varpi_{ri}=u_i\) exactly \(m\) times, and let \(f_1(\omega)\) contain it exactly \(m'\) times. Then by definition
\[\begin{aligned} \Psi(\varpi_r)^mf(\omega)&\equiv 0, \mo{q^m}\\ \Psi(\varpi_r)^{m'}f_1(\omega)&\equiv 0, \mo{q^{m'}}. \end{aligned}\]
Accordingly, if we put
\[\begin{aligned} \Psi(\varpi_r)^mf(\omega)&=q^mP(\omega),\\ \Psi(\varpi_r)^{m'}f_1(\omega)&=q^{m'}P_1(\omega), \end{aligned}\]
then
\[\Psi(\varpi_r)^{m+m'}f(\omega)f_1(\omega)=q^{m+m'}P(\omega)P_1(\omega).\]
Since, moreover, \(f(\omega)\) does not contain the ideal prime factor of \(q\) belonging to the substitution \(\varpi_{ri}=u_i\) more than \(m\) times, and \(f_1(\omega)\) does not contain it more than \(m'\) times, it follows that \(P(\omega)\) and \(P_1(\omega)\) do not contain this ideal prime factor. Hence by the preceding theorem the product \(P(\omega)P_1(\omega)\) does not contain it either, and so \(\Psi(\varpi_r)P(\omega)P_1(\omega)\) is not \(\equiv 0\) \(\mo{q}\). Thus
\[\Psi(\varpi_r)^{m+m'}f(\omega)f_1(\omega)\equiv 0, \mo{q^{m+m'}}\]
but
\[\Psi(\varpi_r)^{m+m'+1}f(\omega)f_1(\omega) \text{ not } \equiv 0, \mo{q^{m+m'+1}},\]
that is, the product \(f(\omega)f_1(\omega)\) contains this ideal prime factor exactly \(m+m'\) times. What has now been proved for this one ideal prime factor obviously holds just as well for all the ideal prime factors of the primes not contained in the number \(n\), and of course the theorem also remains valid for a product of arbitrarily many factors.

\Sp{If a complex number contains all the distinct ideal prime factors of \(q\), each at least \(m\) times, then it is divisible by \(q^m\). If it contains each of the distinct ideal prime factors of \(q\) exactly \(m\) times, then \(q^m\) exhausts all the ideal prime factors of \(q\) contained in it.}

The condition that \(F(\omega)\) contain all the ideal prime factors of \(q\), each at least \(m\) times, is expressed by the following equations: \NFolio{K44}{22}\[\begin{aligned} \Psi(\varpi_{r_1})^mF(\omega)&=q^mP_1(\omega)\\ \Psi(\varpi_{r_2})^mF(\omega)&=q^mP_2(\omega)\\ \vdots\quad&\\ \Psi(\varpi_{r_\nu})^mF(\omega)&=q^mP_\nu(\omega). \end{aligned}\]
Adding all these equations and putting
\[\Psi(\varpi_{r_1})^m+\Psi(\varpi_{r_2})^m+\ldots+\Psi(\varpi_{r_\nu})^m=M\]
for short, we have
\[MF(\omega)=q^m(P_1(\omega)+P_2(\omega)+\ldots+P_\nu(\omega)).\]
Now \(M\), as a symmetric function of all the primitive roots of the equation \(\omega^n=1\), is a non-complex integer, and just as in the preceding section for the special case \(m=1\), we can show that it is not divisible by \(q\). So \(F(\omega)\) must be divisible by \(q^m\). Thus if we put \(F(\omega)=q^mf(\omega)\), we have
\[\begin{aligned} \Psi(\varpi_{r_1})^mf(\omega)&=P_1(\omega)\\ \Psi(\varpi_{r_2})^mf(\omega)&=P_2(\omega)\\ \vdots\quad&\\ \Psi(\varpi_{r_\nu})^mf(\omega)&=P_\nu(\omega) \end{aligned}.\]
Now if, as assumed in the second part of the theorem to be proved, \(F(\omega)\) contains each ideal prime factor of \(q\) exactly \(m\) times, then none of the numbers \(P_1(\omega)\), \(P_2(\omega)\), \(\ldots\), \(P_\nu(\omega)\) is divisible by \(q\), so that \(f(\omega)\) contains no ideal prime factor of \(q\). This proves the second part of the theorem as well.

\Sp{If a complex number contains exactly \(m\) ideal prime factors of \(q\), whether they are distinct or some or all of them are equal, then its norm contains the factor \(q\) exactly \(mt\) times.}

Suppose \(F(\omega)\) contains exactly \(m\) ideal prime factors of \(q\). Then the norm \(NF(\omega)\), which is composed of the \(\varphi(n)\) conjugate complex numbers, contains exactly \(m\varphi(n)\) of them. It is easy to see that each of the \(\nu\) distinct ideal prime factors of \(q\) must occur in the norm the same number of times, hence each \(\frac{m\varphi(n)}{\nu}\) times, or, since \NFolio{K44}{23}\(\nu=\frac{\varphi(n)}{t}\), each \(mt\) times. By the preceding theorem the norm is therefore divisible by \(q^{mt}\), but by no higher power of \(q\).

\Head{\SecMark{22-s6}{§ 6}§. 6.}
We must now treat in a similar way the special kind of ideal prime factors that belong to the primes contained in the composite number \(n\). Let \(p\) be a prime that is a factor of \(n\), and that occurs \(a\) times in \(n\), so that \(n=p^an'\) and \(n'\) is no longer divisible by \(p\). Let also \(\omega=z\omega'\), where \(z\) denotes a primitive root of the equation \(z^{p^a}=1\) and \(\omega'\) a primitive root of the equation \(\omega'^{n'}=1\). Let the prime \(p\) belong to the exponent \(\Theta\) for the modulus \(n'\), so that \(p^\Theta\equiv 1, \mo{n'}\), but no power of lower exponent than \(\Theta\) satisfies this congruence. Let also
\[\varpi_r'=\omega'^r+\omega'^{rp}+\omega'^{rp^2}+\ldots+\omega'^{rp^{\Theta-1}},\]
and likewise let \(\Psi(\varpi_1')\) denote the same complex number for the root \(\omega'\) and the prime \(p\) as \(\Psi(\varpi_1)\) above did for the root \(\omega\) and the prime \(q\). Then here, too, definite congruence roots \(u_i'\) correspond to the periods \(\varpi_i'\) in such a way that the congruence
\[\Psi(\varpi_1')(\varpi_i'-u_i')\equiv 0, \mo{p}.\]
holds for all values of \(i=1\), \(2\), \(3\), \(\ldots\), \(n'\).

If in a complex number \(F(\omega)\) or \(F(z\omega')\) we take for \(z\) all the distinct primitive roots of the equation \(z^{p^a}=1\) and form the product of these different complex numbers, this product is to be called the partial norm of the complex number \(F(z\omega')\) taken with respect to the root \(z\), and is to be denoted by \(N_zF(z\omega')\). This partial norm, as a symmetric function of all the primitive roots of the equation \(z^{p^a}=1\), no longer contains the root \(z\) itself and is therefore a complex number containing only the root \(\omega'\). In the same way, the partial norm taken with respect to the root \(\omega'\), to be denoted by \(N_{\omega'}F(z\omega')\), is the product of all the complex numbers we get by taking for \(\omega'\) all the distinct primitive roots of the equation \(\omega'^{n'}=1\), and is a complex number containing only the root \(z\). The full norm of \NFolio{K44}{24}\(F(z\omega')\) is obviously found by taking the norm with respect to the root \(\omega'\) of the norm taken with respect to the root \(z\), or conversely by first taking the partial norm with respect to the root \(\omega'\) and then taking its norm with respect to \(z\). This can be written as follows:
\[NF(z\omega')=N_{\omega'}N_zF(z\omega')=N_zN_{\omega'}F(z\omega').\]

The prime \(p\) can always be decomposed into actual complex factors of the form \(f(z)\), for, as is well known,
\[p=\prod\nolimits_{h}(1-z^h),\]
where the product \(\prod\nolimits_{h}\) is to be taken over all integer values of \(h\) that are less than \(p^a\) and relatively prime to \(p\), so that this product consists of \(p^{a-1}(p-1)\) factors.

\noindent Since, moreover,
\[1-z^h=(1-z)(1+z+z^2+\ldots+z^{h-1}),\]
and \(1+z+z^2+\ldots+z^{h-1}\) is only a complex unit when \(h\) is not divisible by \(p\), we also have
\[p=(1-z)^{p^{a-1}(p-1)}E(z),\]
where \(E(z)\) denotes a complex unit.

\Sp{A complex number \(F(\omega')\) that contains only the root \(\omega'\) and not the root \(z\) cannot be divisible by \(1-z\) without also being divisible by \(p\).}

Indeed, if \(F(\omega')\) is divisible by \(1-z\), then its \(p^{a-1}(p-1)\)th power must be divisible by \((1-z)^{p^{a-1}(p-1)}\), and hence also by \(p\). But it was proved above in \Go{en-22-s2}{§ 2} that a power of a complex number formed from the root \(\omega\) of the equation \(\omega^n=1\) cannot be divisible by a prime \(q\) not contained in \(n\) unless the complex number itself is divisible by \(q\). It follows in the present case that a power of the complex number \(F(\omega')\) formed from the root \(\omega'\) of the equation \(\omega'^{n'}=1\) cannot be divisible by the prime \(p\) not contained in \(n'\) unless \(F(\omega')\) itself is divisible by \(p\). Thus \(F(\omega')\equiv 0, \mo{(1-z)}\) necessarily implies \(F(\omega')\equiv 0, \mo{p}\).

If the complex number \(F(z\omega')\) is divisible by \(1-z\), then its partial norm taken with respect to \(z\) is obviously divisible by \(p\), since \(N_z(1-z)=p\). The converse of this theorem, namely

\NFolio{K44}{25}\Sp{if the partial norm of a complex number \(F(z\omega')\) taken with respect to \(z\) is divisible by \(p\), then \(F(z\omega')\) itself is divisible by \(1-z\),}

\noindent is proved as follows. Since \(z=1-(1-z)\), every complex number \(F(z\omega')\) satisfies the congruence
\[F(z\omega')\equiv F(\omega'), \mo{(1-z)};\]
and if we take the norm with respect to \(z\) on both sides, it follows that
\[N_zF(z\omega')\equiv F(\omega')^{p^{a-1}(p-1)}, \mo{(1-z)}.\]
Thus, since by the hypothesis of the theorem \(N_zF(z\omega')\) is divisible by \(p\), and therefore by \(1-z\), we have
\[F(\omega')^{p^{a-1}(p-1)}\equiv 0, \mo{(1-z)},\]
from which it follows, by the argument in the preceding theorem, that \(F(\omega')\equiv 0, \mo{p}\), and hence that the same holds \(\mo{(1-z)}\), and so finally that \(F(z\omega')\equiv 0, \mo{(1-z)}\).

Since, apart from a unit, the prime \(p\) is equal to a power of \(1-z\), we can also treat all the ideal prime factors of \(p\) as ideal prime factors of \(1-z\). They are now to be defined as follows:

\Sp{If \(p\) is a prime contained in \(n\) and \(a\), \(n'\), \(z\), \(\omega'\), \(\varpi_r'\), \(u_i'\), \(\Psi(\varpi_1')\) have the meanings given, then a complex number \(F(z\omega')\) with the property that}
\[\Psi(\varpi_r')F(z\omega')\equiv 0, \mo{(1-z)}\]
\Sp{is said to contain an ideal prime factor of \(p\), namely the one belonging to the substitution \(\varpi_{ri}'=u_i'\). If the complex number \(F(z\omega')\) also has the property that}
\[\Psi(\varpi_r')^kF(z\omega')\equiv 0, \mo{(1-z)^\mu}\]
\Sp{but}
\[\Psi(\varpi_r')^kF(z\omega') \text{ not } \equiv 0, \mo{(1-z)^{\mu+1}},\]
\Sp{where}
\[kp^{a-1}(p-1)>\mu,\]
\Sp{then this complex number is said to contain the ideal prime factor of \(p\) belonging to the substitution \(\varpi_{ri}'=u_i'\) exactly \(\mu\) times.}

\NFolio{K44}{26}Thus the number of all the distinct ideal prime factors of \(p\) for complex numbers formed from the root \(\omega=z\omega'\) is equal to the number of all the distinct substitutions of the form \(\varpi_{ri}'=u_i'\), or, what amounts to the same thing, to the number of all the distinct complex numbers \(\Psi(\varpi_r')\). By what was shown above (\Go{en-22-s4}{§ 4}) about the number of distinct complex numbers \(\Psi(\varpi_r)\), this number in the present case, where \(p\) belongs to the exponent \(\Theta\) for the modulus \(n'\), is therefore \(\frac{\varphi(n')}{\Theta}\).

The condition that the complex number \(F(z\omega')\) contain the ideal prime factor of \(p\) belonging to the substitution \(\varpi_{ri}'=u_i'\) exactly \(\mu\) times can obviously also be written in the form of an equation as follows:
\[\Psi(\varpi_r')^kF(z\omega')=(1-z)^\mu\chi(z\omega'),\]
where \(\chi(z\omega')\) is not further divisible by \(1-z\) and \(kp^{a-1}(p-1)>\mu\). If we now take the norm with respect to \(z\) on both sides, we get
\[\Psi(\varpi_r')^{kp^{a-1}(p-1)}N_zF(z\omega')=p^\mu N_z\chi(z\omega'),\]
and since \(\chi(z\omega')\) is not divisible by \(1-z\), neither is \(N_z\chi(z\omega')\) divisible by \(p\). This gives the theorem:

\Sp{The complex number \(F(z\omega')\) contains the ideal prime factor of \(p\) belonging to the substitution \(\varpi_{ri}'=u_i'\) for complex numbers formed from the root \(\omega=z\omega'\) exactly as many times as \(N_zF(z\omega')\) contains the ideal prime factor of \(p\) belonging to the substitution \(\varpi_{ri}'=u_i'\) for complex numbers formed from the root \(\omega'\).}

Since \(N_zF(z^h\omega')=N_zF(z\omega')\) whenever \(h\) is not divisible by \(p\), this immediately gives the theorem:

\Sp{The ideal prime factors of \(p\) contained in the complex number \(F(z\omega')\) are always the same for all the distinct primitive roots of the equation \(z^{p^a}=1\) that we may take for \(z\).}

The following theorem also holds for the ideal prime factors of \(p\):

\Sp{The product of two or more complex numbers formed from the root \(\omega=z\omega'\) contains exactly the same ideal prime factors of \(p\) as all the factors taken together;}

\noindent indeed, if
\[F(z\omega')=f(z\omega')\cdot f_1(z\omega')\cdot f_2(z\omega')\ldots,\]
\NFolio{K44}{27}then also
\[N_zF(z\omega')=N_zf(z\omega')\cdot N_zf_1(z\omega')\cdot N_zf_2(z\omega')\ldots.\]
The norms with respect to \(z\) occurring in this equation are complex numbers containing only \(\omega'\). For the ideal prime factors of the prime \(p\), which is not contained in the exponent \(n'\) of the root, the theorem proved in the preceding section therefore applies: the ideal prime factors of the product are the same as those of the individual factors taken together. By the theorem showing how the ideal prime factors of \(p\) contained in \(F(z\omega')\) agree with those contained in \(N_zF(z\omega')\), we see that the stated theorem is true.

\Sp{If a complex number \(F(z\omega')\) contains all the distinct ideal prime factors of \(p\), each at least \(\mu\) times, then it is divisible by \((1-z)^\mu\).}

\noindent By the hypothesis of this theorem the congruence
\[\Psi(\varpi_r')^kF(z\omega')\equiv 0, \mo{(1-z)^\mu}\]
holds for all values of \(r\) that give distinct conjugate complex numbers \(\Psi(\varpi_r')\). Now if we denote by \(M'\) the sum of the \(k\)th powers of these distinct conjugate complex numbers, adding these congruences gives
\[M'F(z\omega')\equiv 0, \mo{(1-z)^\mu},\]
and since \(M'\) is a non-complex integer not divisible by \(p\), and consequently not divisible by \(1-z\) either, we have
\[F(z\omega')\equiv 0, \mo{(1-z)^\mu},\]
as asserted in the theorem. I further note that in the special case where \(\mu\) is a multiple of \(p^{a-1}(p-1)\), so that \(\mu=cp^{a-1}(p-1)\), \(F(z\omega')\) is divisible by \(p^c\).

\Sp{If a complex number \(F(\omega)\) contains exactly \(\mu\) ideal prime factors of \(p\), whether they are distinct or some or all of them are equal, then its full norm contains the factor \(p\) exactly \(\mu\Theta\) times.}

\noindent For
\[NF(\omega)=N_{\omega'}N_zF(z\omega'),\]
and if \(F(z\omega')\) contains \(\mu\) ideal prime factors of \(p\) for complex numbers formed from the root \(\omega=z\omega'\), then \(N_zF(z\omega')\) contains exactly as many ideal prime factors of \(p\) for complex numbers formed from the root \(\omega'\). Thus, by the corresponding \NFolio{K44}{28}theorem of the preceding section, \(N_{\omega'}N_zF(z\omega')\) contains the factor \(p\) exactly \(\mu\Theta\) times.

\Head{\SecMark{22-s7}{§ 7}§. 7.}
Now that the properties of the two different kinds of ideal prime factors have been treated separately in the preceding two sections, namely the more general kind, belonging to the primes not contained in the exponent \(n\) of the root and denoted by \(q\), and the special kind, belonging to the primes contained in \(n\) and denoted by \(p\), we are to bring the results together.

If the norm of a complex number \(F(\omega)\) is divisible by any of the primes \(q\) or \(p\), that is, by a prime not contained in the exponent \(n\) of the root or by one contained in it, then \(F(\omega)\) necessarily contains some ideal prime factor of that prime. For if the norm, expanded as an integer, is a multiple of \(q\) or \(p\), it contains all the ideal prime factors of \(q\) or \(p\); so the complex numbers conjugate to \(F(\omega)\) that form the norm must likewise contain some ideal prime factors of \(q\) or \(p\), by the theorem that holds for both kinds of ideal prime factors: the expanded product contains exactly the same ideal prime factors as the factors taken together. On the other hand, it was proved in the preceding two sections that if a complex number contains \(m\) ideal prime factors of \(q\), its norm must contain the factor \(q^{mt}\), and likewise that if it contains \(\mu\) ideal prime factors of \(p\), its norm must contain the factor \(p^{\mu\Theta}\). Bringing these results together, and denoting any other primes of the same kind as \(q\) or \(p\) by \(q'\), \(q''\), \(\ldots\), \(p'\), \(p''\), \(\ldots\), and the exponents to which the former belong for the modulus \(n\) and the latter for the modulus \(n'\) by \(t'\), \(t''\), \(\ldots\), and \(\Theta'\), \(\Theta''\), \(\ldots\), respectively, we have the theorem:

\Sp{The norm of every complex number \(F(\omega)\) is a number of the form}
\[NF(\omega)=p^{\mu\Theta}\cdot p'^{\mu'\Theta'}\ldots q^{mt}\cdot q'^{m't'}\cdot q''^{m''t''}\ldots.\]

Since the sum of the numbers \(\mu+\mu'+\ldots+m+m'+m''+\ldots\), which is finite for any given number \(F(\omega)\), is equal to the number of all the ideal prime factors contained in \(F(\omega)\), and since the definitions themselves determine unambiguously whether and how many times \NFolio{K44}{29}a given complex number contains a particular ideal prime factor, we have the main theorem:

\Sp{Every given complex number contains only a finite number of ideal prime factors, fixed once and for all.}

If, conversely, it is not the complex number itself that is given, but only all the ideal prime factors it contains, then it is not yet completely determined, since the complex units by which it may be multiplied remain undetermined. Let \(F(\omega)\) and \(F_1(\omega)\) be two complex numbers that both contain exactly the same ideal prime factors. Then for these numbers we have
\[NF(\omega)=NF_1(\omega).\]
Now if we put
\[\frac{NF(\omega)}{F(\omega)}=\Phi(\omega),\]
then
\[\frac{F_1(\omega)}{F(\omega)}=\frac{F_1(\omega)\Phi(\omega)}{NF(\omega)}.\]
If, then, \(F(\omega)\) as well as \(F_1(\omega)\) contains \(\mu\) ideal prime factors of \(p\), \(\mu'\) ideal prime factors of \(p'\), \(m\) ideal prime factors of \(q\), \(m'\) of \(q'\), etc., then
\[NF(\omega)=NF_1(\omega)=p^{\mu\Theta}\cdot p'^{\mu'\Theta'}\ldots q^{mt}\cdot q'^{m't'}q''^{m''t''}\ldots,\]
and therefore
\[\frac{F_1(\omega)}{F(\omega)}=\frac{F_1(\omega)\Phi(\omega)}{p^{\mu\Theta}\cdot p'^{\mu'\Theta'}\ldots q^{mt}\cdot q'^{m't'}\ldots}.\]
Now since \(F_1(\omega)\) contains exactly the same ideal prime factors as \(F(\omega)\), \(F_1(\omega)\Phi(\omega)\) also contains exactly the same ones as \(F(\omega)\Phi(\omega)=NF(\omega)\). This product therefore contains all the ideal prime factors of \(p\), each \(\mu\Theta p^{a-1}(p-1)\) times, and so is divisible by \(p^{\mu\Theta}\); it contains all the ideal prime factors of \(p'\), each \(\mu'\Theta'p'^{a'-1}(p'-1)\) times, and so is divisible by \(p'^{\mu'\Theta'}\); it contains all the ideal prime factors of \(q\), each \(mt\) times, and so is divisible by \(q^{mt}\); it contains all the ideal prime factors of \(q'\), each \(m't'\) times, and so is divisible by \(q'^{m't'}\), etc. Thus the product \(F_1(\omega)\Phi(\omega)\) is divisible by \(NF(\omega)\), so that
\[\frac{F_1(\omega)}{F(\omega)}=E(\omega),\]
where \(E(\omega)\) is a complex integer, or
\[F_1(\omega)=E(\omega)F(\omega).\]
\NFolio{K44}{30}Finally, taking the norm on both sides and using \(NF_1(\omega)=NF(\omega)\), we have
\[NE(\omega)=1.\]
Thus \(E(\omega)\) is only a complex unit. This gives the theorem:

\Sp{Two complex numbers that contain exactly the same ideal prime factors differ only by the complex units by which they may be multiplied.}

If the complex number \(F_1(\omega)\) contains all the ideal prime factors of \(F(\omega)\), but perhaps others besides, then all the steps in the proof of the preceding theorem apply up to the point where \(\frac{F_1(\omega)}{F(\omega)}\) must be equal to a complex integer. But since in this case \(NF_1(\omega)\) is not equal to \(NF(\omega)\), this quotient is not a complex unit: instead, it contains exactly all the ideal prime factors that \(F_1(\omega)\) contains in excess of those in \(F(\omega)\). Thus we have the theorem:

\Sp{A complex number is divisible by another if all the ideal prime factors of the divisor are also contained in the dividend. The quotient then contains exactly the excess of the dividend's ideal prime factors over those of the divisor.}

If there is an actual complex number \(f(\omega)\) of such a kind that it contains only a single ideal prime factor, and that only once, and if, further, \(F(\omega)\) is any complex number containing the same ideal prime factor, then by the theorem just proved \(F(\omega)\) is divisible by \(f(\omega)\). If we denote the quotient by \(Q(\omega)\), then
\[F(\omega)=f(\omega)\cdot Q(\omega).\]
But in this case \(f(\omega)\) is no longer an ideal prime factor, but an actual complex prime factor. It follows:

\Sp{The ideal prime factors of non-complex primes specified by the definitions given agree completely with actual complex primes wherever these exist.}

For ideal prime factors, as we have shown, the rules of calculation are exactly the same as for ordinary primes: the product of several factors contains exactly the same ones \NFolio{K44}{31}as the factors taken together, and every given complex number contains a finite number of such ideal prime factors, fixed once and for all. They also agree completely with actual complex prime factors in all cases in which actual complex prime factors exist. The ideal prime factors thus have all the essential properties of genuine prime factors.

\Head{\SecMark{22-s8}{§ 8}§. 8.}
For the classification of ideal complex numbers to be given below, it is important to examine a little more closely the congruence conditions that determine the ideal prime factors. A congruence among complex numbers formed from the root \(\omega\), whose modulus is a non-complex integer, is, as was shown above (\Go{en-22-s1}{§ 1}), equivalent to \(\varphi(n)\) congruences among non-complex integers for the same modulus, and in special cases these may be reduced to a smaller number.

One such special case is the congruence
\[\Psi(\varpi_r)^mF(\omega)\equiv 0, \mo{q^m},\]
which expresses that the complex number \(F(\omega)\) contains \(m\) times the ideal prime factor of \(q\) belonging to the substitution \(\varpi_{ri}=u_i\). The number of congruence conditions among the coefficients of \(F(\omega)\) needed to be equivalent to this one congruence for complex numbers always reduces to \(t\). To show this, I consider the equation of degree \(t\) whose roots are the roots \(\omega\), \(\omega^q\), \(\omega^{q^2}\), \(\ldots\), \(\omega^{q^{t-1}}\) contained in the period \(\varpi_1\), and write it as follows:
\[\omega^t+P_1\omega^{t-1}+P_2\omega^{t-2}+\ldots+P_t=0.\]
The coefficients of this equation, \(P_1\), \(P_2\), \(\ldots\), \(P_t\), as symmetric functions of all the roots contained in a period, can obviously be functions only of the periods \(\varpi_1\), \(\varpi_2\), \(\ldots\), \(\varpi_n\). Now if \(F(\omega)\) is any complex number, we have
\[F(\omega)=a+a_1\omega+a_2\omega^2+\ldots+a_{\varphi(n)-1}\omega^{\varphi(n)-1},\]
and using the equation of degree \(t\) we can eliminate all powers of \(\omega\) above the \((t-1)\)st and so put every complex number \(F(\omega)\) in the form
\[F(\omega)=\Phi(\varpi_1)+\Phi_1(\varpi_1)\omega+\Phi_2(\varpi_1)\omega^2+\ldots+\Phi_{t-1}(\varpi_1)\omega^{t-1},\]
\NFolio{K44}{32}in which \(\Phi(\varpi_1)\), \(\Phi_1(\varpi_1)\), \(\ldots\), \(\Phi_{t-1}(\varpi_1)\) contain only the periods and are linear functions of the coefficients \(a\), \(a_1\), \(a_2\), \(\ldots\) of the complex number \(F(\omega)\). It follows at once that if
\[\Psi(\varpi_r)^m\Phi_k(\varpi_1)\equiv 0, \mo{q^m}\]
holds for all values \(k=0\), \(1\), \(2\), \(\ldots\), \(t-1\), then
\[\Psi(\varpi_r)^mF(\omega)\equiv 0, \mo{q^m}\]
holds as well. To prove that, conversely, these \(t\) congruences necessarily follow from this one congruence condition, I change \(\omega\) in the expression for \(F(\omega)\) in turn to \(\omega^q\), \(\omega^{q^2}\), \(\ldots\), \(\omega^{q^{t-1}}\), leaving all the periods \(\varpi_1\), \(\varpi_2\), \(\ldots\), \(\varpi_n\) unchanged. This gives the following system of \(t\) equations:
\[\begin{aligned} F(\omega)&=\Phi(\varpi_1)+\omega\Phi_1(\varpi_1)+\omega^2\Phi_2(\varpi_1)+\ldots+\omega^{t-1}\Phi_{t-1}(\varpi_1)\\ F(\omega^q)&=\Phi(\varpi_1)+\omega^q\Phi_1(\varpi_1)+\omega^{2q}\Phi_2(\varpi_1)+\ldots+\omega^{(t-1)q}\Phi_{t-1}(\varpi_1)\\ \vdots\quad&\quad\vdots\\ F(\omega^{q^{t-1}})&=\Phi(\varpi_1)+\omega^{q^{t-1}}\Phi_1(\varpi_1)+\omega^{2q^{t-1}}\Phi_2(\varpi_1)+\ldots+\\ &\quad\omega^{(t-1)q^{t-1}}\Phi_{t-1}(\varpi_1). \end{aligned}\]
If we take \(\Phi(\varpi_1)\), \(\Phi_1(\varpi_1)\), \(\ldots\), \(\Phi_{t-1}(\varpi_1)\) as the unknowns of this system and solve it, we get in general
\[D(\omega)\Phi_k(\varpi_1)=\overset{k}{A}F(\omega)+\overset{k}{A}_1F(\omega^q)+\overset{k}{A}_2F(\omega^{q^2})+\ldots+\overset{k}{A}_{t-1}F(\omega^{q^{t-1}}),\]
where by the familiar rules of algebra the determinant \(D(\omega)\) is equal to the product of all factors of the form \(\omega^{q^r}-\omega^{q^s}\) for \(r=0\), \(1\), \(2\), \(\ldots\), \(t-1\), \(s=0\), \(1\), \(2\), \(\ldots\), \(t-1\), excluding the values \(r=s\), and where \(\overset{k}{A}\), \(\overset{k}{A}_1\), \(\ldots\), \(\overset{k}{A}_{t-1}\) are complex integers formed from the root \(\omega\). Now if
\[\Psi(\varpi_r)^mF(\omega)\equiv 0, \mo{q^m},\]
then in general also
\[\Psi(\varpi_r)^mF(\omega^{q^h})\equiv 0, \mo{q^m}\]
for all values \(h=0\), \(1\), \(2\), \(\ldots\), \(t-1\). The equation we found therefore gives
\[D(\omega)\cdot \Psi(\varpi_r)^m\cdot \Phi_k(\varpi_1)\equiv 0, \mo{q^m}\]
for all values of \(k=0\), \(1\), \(2\), \(\ldots\), \(t-1\). If we further multiply this congruence by all the complex numbers conjugate to \(D(\omega)\), we have \NFolio{K44}{33}\[ND(\omega)\cdot \Psi(\varpi_r)^m\Phi_k(\varpi_1)\equiv 0, \mo{q^m}.\]
The norm \(ND(\omega)\), which is a non-complex integer, never contains the factor \(q\), as is easy to show. For since \(D(\omega)\) is composed only of factors of the form \(\omega^{q^r}-\omega^{q^s}\), \(ND(\omega)\) can contain no prime factors other than those that occur in \(n\), and so can never contain the prime factor \(q\). We can therefore cancel \(ND(\omega)\) from this congruence, which then shows that if
\[\Psi(\varpi_r)^mF(\omega)\equiv 0, \mo{q^m},\]
then necessarily also
\[\Psi(\varpi_r)^m\Phi_k(\varpi_1)\equiv 0, \mo{q^m}\]
for each of the values \(k=0\), \(1\), \(2\), \(\ldots\), \(t-1\). Since, further, as was shown above (\Go{en-22-s4}{§ 4}), under the substitution \(\varpi_{ri}=\overset{m}{u}_i\) these congruences are equivalent to
\[\Phi_k(\overset{m}{u}_\varrho)\equiv 0, \mo{q^m}\]
for \(k=0\), \(1\), \(2\), \(\ldots\), \(t-1\), where \(r\varrho\equiv 1, \mo{n}\), we have the following theorem:

\Sp{The condition that the complex number \(F(\omega)\) contain \(m\) times the ideal prime factor of \(q\) belonging to the substitution \(\varpi_{ri}=u_i\), or, what amounts to the same thing, the congruence}
\[\Psi(\varpi_r)^mF(\omega)\equiv 0, \mo{q^m},\]
\Sp{is equivalent to the \(t\) congruences}
\[\Phi(\overset{m}{u}_\varrho)\equiv 0, \Phi_1(\overset{m}{u}_\varrho)\equiv 0, \ldots \Phi_{t-1}(\overset{m}{u}_\varrho)\equiv 0, \mo{q^m},\]
\Sp{which we get by putting \(F(\omega)\) in the form}
\[F(\omega)=\Phi(\varpi_1)+\omega\Phi_1(\varpi_1)+\omega^2\Phi_2(\varpi_1)+\ldots+\omega^{t-1}\Phi_{t-1}(\varpi_1)\]
\Sp{and replacing the periods in these coefficients of the individual powers of \(\omega\) by the congruence roots \(\overset{m}{u}_i\) that correspond to them for the modulus \(q^m\).}

Thus \(t\) congruences for the modulus \(q^m\), which are only linear in the coefficients of a complex number \(F(\omega)\), are necessary and sufficient for \(F(\omega)\) to contain \(m\) times an ideal prime factor of \(q\).

In a similar way we are now to derive the congruence conditions for the special kind of ideal prime factors that belong to the primes contained in \(n\).

\NFolio{K44}{34}If we arrange the complex number \(F(z\omega')\) in powers of \(z\) alone, we can put it in the following form:
\[F(z\omega')=A(\omega')+A_1(\omega')z+A_2(\omega')z^2+\ldots+A_{\varphi-1}(\omega')z^{\varphi-1},\]
where, for brevity, \(\varphi(p^a)=p^{a-1}(p-1)\) is denoted simply by \(\varphi\). This is possible because all higher powers of \(z\) can be eliminated using the equation
\[z^{p^{a-1}(p-1)}+z^{p^{a-1}(p-2)}+z^{p^{a-1}(p-3)}+\ldots+1=0.\]
If we then put \(1-(1-z)\) in place of \(z\) and arrange in powers of \(1-z\), we get
\[\begin{aligned} F(z\omega')=B(\omega')+B_1(\omega')(1-z)&+B_2(\omega')(1-z)^2+\ldots+\\ &B_{\varphi-1}(\omega')(1-z)^{\varphi-1} \end{aligned}.\]

The condition that \(F(z\omega')\) contain \(\mu\) times the ideal prime factor of \(p\) belonging to the substitution \(\varpi_{ri}'=u_i'\), namely
\[\Psi(\varpi_r')^kF(z\omega')\equiv 0, \mo{(1-z)^\mu},\]
where \(k\varphi>\mu\), therefore gives, if we put
\[\Psi(\varpi_r')^kB_h(\omega')=C_h\]
for short,
\[C+C_1(1-z)+C_2(1-z)^2+\ldots+C_{\varphi-1}(1-z)^{\varphi-1}\equiv 0, \mo{(1-z)^\mu}.\]
It follows first that \(C\) must be divisible by \(1-z\). Since \(C\) contains only the root \(\omega'\) and not \(z\), this can happen only if \(C\) is divisible by \(p\), so that it contains \(\varphi\) times the factor \(1-z\). If we now cancel the factor \(1-z\) once from this congruence and its modulus, we see further that \(C_1\) must also be divisible by \(1-z\) and hence by \(p\), etc. Now if \(\mu\leqq\varphi\), then, as this argument shows, the first \(\mu\) coefficients \(C\), \(C_1\), \(C_2\), \(\ldots\), \(C_{\mu-1}\) must be divisible by \(p\); and if they are divisible by \(p\), this congruence is satisfied. But if \(\mu>\varphi\), then, to begin with, the coefficients \(C\), \(C_1\), \(\ldots\), \(C_{\varphi-1}\) must all be divisible by \(p\). We can therefore cancel this common factor \(p\), or, what amounts to the same thing, \((1-z)^\varphi\), from the congruence and its modulus. We thus get a congruence of the same form for the modulus \((1-z)^{\mu-\varphi}\), to which we can apply the same reasoning again. If in this congruence \(\mu\leqq 2\varphi\), then the first \(\mu-\varphi\) coefficients must be divisible once more by \(p\), so that \(C\), \(C_1\), \(\ldots\), \(C_{\mu-\varphi-1}\) are divisible by \(p^2\), and \(C_{\mu-\varphi}\), \(C_{\mu-\varphi+1}\), \(\ldots\), \(C_{\varphi-1}\) by \(p\). If \(\mu>2\varphi\) and we continue reasoning in the same way, we see readily that, in general, if \(\mu\) lies between the bounds \(c\varphi\) and \((c+1)\varphi\), \NFolio{K44}{35}so that \(\mu=c\varphi+\mu_1\), where \(\mu_1<\varphi\), then the first \(\mu_1\) coefficients \(C\), \(C_1\), \(\ldots\), \(C_{\mu_1-1}\) must be divisible by \(p^{c+1}\), and the rest, \(C_{\mu_1}\), \(C_{\mu_1+1}\), \(\ldots\), \(C_{\varphi-1}\), by \(p^c\), for this congruence to be satisfied. Conversely, it is self-evident that the congruence really is satisfied if these conditions are met, since \(p\) contains \(\varphi\) times the factor \(1-z\). If we also note that the condition \(C_h\equiv 0, \mo{p^k}\) expresses nothing other than that \(B_h(\omega')\) contains the ideal prime factor of \(p\) belonging to the substitution \(\varpi'_{ri}=u'_i\), for complex numbers formed from the root \(\omega'\), \(k\) times, we have the following result.

\Sp{The condition that the complex number \(F(z\omega')\) contain the ideal prime factor of \(p\) belonging to the substitution \(\varpi'_{ri}=u'_i\), for complex numbers formed from the root \(\omega=z\omega'\), \(\mu\) times, where \(\mu=c\varphi+\mu_1\), \(\mu_1<\varphi\), \(\varphi=p^{a-1}(p-1)\), is equivalent to the following: of the complex numbers}
\[B(\omega'), B_1(\omega'), B_2(\omega') \ldots B_{\varphi-1}(\omega')\]
\Sp{that we get by putting \(F(z\omega')\) in the form}
\[F(z\omega')=B(\omega')+B_1(\omega')(1-z)+B_2(\omega')(1-z)^2+\ldots+B_{\varphi-1}(\omega')(1-z)^{\varphi-1},\]
\Sp{the first \(\mu_1\) contain the ideal prime factor of \(p\) belonging to the substitution \(\varpi'_{ri}=u'_i\), for complex numbers formed from the root \(\omega'\), \(c+1\) times, while the remaining \(\varphi-\mu_1\) contain the same ideal prime factor \(c\) times.}

But the condition that \(B_h(\omega')\) contain \(c+1\) times or \(c\) times a particular ideal prime factor of \(p\) can, as was shown above, be expressed by \(\Theta\) congruences for the modulus \(p^{c+1}\) or \(p^c\), which are only linear in the integer coefficients of the complex number \(B_h(\omega')\), since the prime \(p\) is not contained in the exponent \(n'\) of the root \(\omega'\) and \(p\) belongs to the exponent \(\Theta\), \(\mo{n'}\). Now since \(B_h(\omega')\) depends only linearly on the coefficients of the complex number \(F(z\omega')\) originally given, we conclude:

\Sp{The condition that the complex number \(F(z\omega')\) contain \(\mu\) times a particular ideal prime factor of \(p\) is expressed, when \(\mu=c\varphi+\mu_1\) and \(\mu_1<\varphi\), \(\varphi=p^{a-1}(p-1)\), by \(\mu_1\Theta\) linear congruences for the modulus \(p^{c+1}\) and by \((\varphi-\mu_1)\Theta\) linear congruences for the modulus \(p^c\) among the coefficients of the complex number \(F(z\omega')\).}

\NFolio{K44}{36}\Head{\SecMark{22-s9}{§ 9}§. 9.}
We will now use the same notation for the ideal prime factors and the ideal complex numbers composed or to be composed of them as for the actual ones. Thus in what follows \(f(\omega)\) or \(F(\omega)\) will denote complex numbers containing certain given ideal prime factors, regardless of whether such complex numbers actually exist or not. For in general the problem of finding an actual complex number that contains certain given ideal prime factors, and these alone, cannot be solved; but if we allow it to contain other ideal prime factors besides those given, it always has infinitely many solutions. We can also put this as follows: for every \Sp{ideal} complex number \(F(\omega)\) there are infinitely many different ideal multipliers \(F_1(\omega)\) such that the product \(F(\omega)F_1(\omega)\) is an \Sp{actual} complex number. If we choose these ideal multipliers so that their norms, which are always actual non-complex numbers, are as small as possible, we find \Sp{that a definite finite number of ideal multipliers suffices to make all ideal complex numbers actual.}

To prove this main point in the theory of the complex numbers treated here, I write the ideal complex number \(F(\omega)\) as the product of the ideal prime factors it contains, namely
\[F(\omega)=\varphi(\omega)^{\mu}\cdot \varphi'(\omega)^{\mu'}\ldots f(\omega)^{m}\cdot f'(\omega)^{m'}\cdot f''(\omega)^{m''}\ldots,\]
where \(\varphi(\omega)\) is a particular ideal prime factor of the prime \(p\), which is contained in \(n\) and belongs to the exponent \(\Theta\) for the modulus \(n'\); \(\varphi'(\omega)\) is an ideal prime factor of the prime \(p'\), which is also contained in \(n\) and belongs to the exponent \(\Theta'\), etc. Further, \(f(\omega)\) is an ideal prime factor of the prime \(q\), which is not contained in \(n\) and belongs to the exponent \(t\); \(f'(\omega)\) is a prime factor of \(q'\), which belongs to the exponent \(t'\), etc. Next, let
\[\Phi(\omega)=x+x_1\omega+x_2\omega^2+\ldots+x_{\varphi(n)-1}\omega^{\varphi(n)-1}\]
be an actual complex number that contains all the ideal prime factors of \(F(\omega)\) and hence this ideal complex number itself as a factor, so that
\[\Phi(\omega)=F(\omega)F_1(\omega),\]
\NFolio{K44}{37}where \(F_1(\omega)\) is also an ideal complex number. The coefficients of the actual complex number \(\Phi(\omega)\) we are looking for are denoted here by \(x\), \(x_1\), \(x_2\), \(\ldots\), as the unknowns to be determined. Now, as was shown in the preceding section, the condition that \(\Phi(\omega)\) contain \(\mu\) times the ideal prime factor \(\varphi(\omega)\) of \(p\), when \(\mu=cp^{a-1}(p-1)+\mu_1\), \(\mu_1<p^{a-1}(p-1)\), is expressed by \(\mu_1\Theta\) congruences \(\mo{p^{c+1}}\) and by \((p^{a-1}(p-1)-\mu_1)\Theta\) congruences \(\mo{p^c}\), which are merely linear in the coefficients \(x\), \(x_1\), \(x_2\), \(\ldots\) of the complex number \(\Phi(\omega)\). The conditions for the ideal prime factor \(\varphi'(\omega)\) to be contained \(\mu'\) times in \(\Phi(\omega)\) are of the same kind, etc. Further, as was also shown in the preceding section, the condition that \(\Phi(\omega)\) contain the ideal prime factor \(f(\omega)\) of the prime \(q\), which is not contained in \(n\), \(m\) times is expressed by \(t\) congruences for the modulus \(q^m\); likewise, the condition that \(\Phi(\omega)\) contain \(m'\) times the ideal prime factor \(f'(\omega)\) of \(q'\) is expressed by \(t'\) congruences for the modulus \(q'^{m'}\), etc. Thus \(\Phi(\omega)\) will contain the whole ideal factor \(F(\omega)\) if certain
\[\begin{array}{lclclccl} \mu_1\Theta & \text{congruences} & \mo{p^{c+1}} & \text{and} & (p^{a-1}(p-1)-\mu_1)\Theta & \text{congruences} & \text{mod} & p^c \\ \mu'_1\Theta' & \text{-} & \mo{p'^{c'+1}} & \text{-} & (p'^{a'-1}(p'-1)-\mu'_1)\Theta' & \text{-} & \text{-} & p'^{c'} \end{array}\]
etc., and
\[\begin{array}{lccl} t & \text{congruences} & \text{mod} & q^m \\ t' & \text{-} & \text{-} & q'^{m'} \\ t'' & \text{-} & \text{-} & q''^{m''} \end{array}\]
etc., are satisfied. All these congruences are merely linear in the coefficients \(x\), \(x_1\), \(x_2\), \(\ldots\) of the complex number \(\Phi(\omega)\). Suppose we put all these congruences in the form \(X\equiv 0\), where \(X\) denotes a linear function of \(x\), \(x_1\), \(x_2\), \(\ldots\). If we give these coefficients arbitrary integer values, the quantities \(X\) will in general not be congruent to zero for their respective moduli, but will give some residues, which can be taken smaller than those moduli. The greatest possible number of distinct residues that such a congruence can give is therefore just the modulus itself. The total number of distinct systems of residues that can be given by all the congruences expressing the condition that \(\Phi(\omega)\) contain the ideal factor \(F(\omega)\) is therefore at most the product \NFolio{K44}{38}of all the moduli, that is, as we can easily see from the number and moduli of these congruences, only
\[p^{\mu\Theta}\cdot p'^{\mu'\Theta'}\ldots q^{mt}\cdot q'^{m't'}q''^{m''t''}\ldots,\]
a number equal to the norm of the ideal complex number \(F(\omega)\). Thus there are no more distinct systems of residues of the quantities \(X\) than \(NF(\omega)\). Now give each of the \(\varphi(n)\) coefficients \(x\), \(x_1\), \(x_2\), \(\ldots\) all the values \(0\), \(1\), \(2\), \(\ldots\), \(k-1\). There are then \(k^{\varphi(n)}\) distinct combinations of values of these coefficients, and to each there corresponds a definite system of residues of the quantities \(X\). If we now take \(k\) large enough that
\[k^{\varphi(n)}>NF(\omega),\]
we have more systems of values of the coefficients than systems of residues of the quantities \(X\). The systems of residues corresponding to those systems of values cannot therefore all be distinct: for some two different systems of values of the coefficients \(x\), \(x_1\), \(x_2\), \(\ldots\), all the quantities \(X\) must give the same residues for their moduli. Now let
\[x=a, x_1=a_1, x_2=a_2, \ldots\]
and
\[x=b, x_1=b_1, x_2=b_2, \ldots\]
be two systems of values of the coefficients that give exactly the same system of residues for the quantities \(X\). Then, since these quantities \(X\) are merely linear functions of \(x\), \(x_1\), \(x_2\), \(\ldots\), the system of values
\[x=a-b, x_1=a_1-b_1, x_2=a_2-b_2 \ldots\]
is obviously one for which all the residues of the \(X\) are zero, so that all the congruences above are satisfied. Since the quantities \(a\), \(a_1\), \(a_2\), \(\ldots\) as well as \(b\), \(b_1\), \(b_2\), \(\ldots\) are all less than \(k\) and are non-negative, it follows that the differences \(a-b\), \(a_1-b_1\), \(a_2-b_2\), \(\ldots\) must all be less than \(k\), apart from their signs. Thus, if \(k\) is taken large enough that \(k^{\varphi(n)}>NF(\omega)\), the condition that an actual complex number \(\Phi(\omega)\) contain the ideal factor \(F(\omega)\) can always be met by values of the coefficients of \(\Phi(\omega)\) that are all less than \(k\), apart from their signs.

If we now multiply the complex number
\[\Phi(\omega)=x+x_1\omega+x_2\omega^2+\ldots+x_{\varphi(n)-1}\omega^{\varphi(n)-1}\]
by its reciprocal \(\Phi(\omega^{-1})\) and sum these products over \NFolio{K44}{39}all the roots of the equation \(\omega^n=1\) (not just the primitive roots), we find without difficulty
\[\sum\limits_{1}^{n}{}_{h} \Phi(\omega^h)\Phi(\omega^{-h})=n(x^2+x_1^2+x_2^2+\ldots+x_{\varphi(n)-1}^2).\]
Now since all terms of the form \(\Phi(\omega^h)\Phi(\omega^{-h})\) can only be positive, it is clear that if the sum is taken over all the primitive roots \(\omega\) alone, it must be smaller than the sum taken over \Sp{all} the roots of the equation \(\omega^n=1\). We therefore have
\[\sum \Phi(\omega)\Phi(\omega^{-1})<n(x^2+x_1^2+x_2^2+\ldots+x_{\varphi(n)-1}^2),\]
where the sum \(\sum\) is to be taken over all the primitive roots \(\omega\) only. If we now apply the well-known theorem that the product of \(m\) positive quantities is always less than the \(m\)th power of their arithmetic mean, and note that the product of the \(\varphi(n)\) quantities of the form \(\Phi(\omega)\Phi(\omega^{-1})\) is the square of the norm \(N\Phi(\omega)\), we have
\[(N\Phi(\omega))^2<n^{\varphi(n)}\left(\frac{x^2+x_1^2+x_2^2+\ldots+x_{\varphi(n)-1}^2}{\varphi(n)}\right)^{\varphi(n)}.\]
If we now take for all the coefficients \(x\), \(x_1\), \(x_2\), \(\ldots\) the greatest values they can have, namely \(k-1\), and take the square root of both sides, we have
\[N\Phi(\omega)<n^{\frac{1}{2}\varphi(n)}\cdot (k-1)^{\varphi(n)}.\]
By hypothesis, the number \(k\) is to be chosen large enough that
\[k^{\varphi(n)}>NF(\omega),\]
which determines its lower limit. If we also determine its upper limit by requiring that
\[(k-1)^{\varphi(n)}<NF(\omega),\]
then
\[N\Phi(\omega)<n^{\frac{1}{2}\varphi(n)}\cdot NF(\omega),\]
and since \(\Phi(\omega)=F(\omega)F_1(\omega)\), and thus \(N\Phi(\omega)=NF(\omega)NF_1(\omega)\), we have finally
\[NF_1(\omega)<n^{\frac{1}{2}\varphi(n)};\]
that is, the ideal multipliers that give actual complex numbers as products when composed with a given ideal complex number can always be chosen so that their norms are less than \(n^{\frac{1}{2}\varphi(n)}\). But obviously only a finite number of ideal multipliers can satisfy this condition, so we have the theorem:

\Sp{All ideal complex numbers, of which there are infinitely many, can be made into actual complex numbers by composition with a finite} \NFolio{K44}{40}\Sp{number of ideal multipliers.}

\Head{\SecMark{22-s10}{§ 10}§. 10.}
The multipliers, of which a finite number suffice to make all ideal complex numbers actual, now provide the basis for dividing ideal numbers into different classes, as follows:

\Sp{All ideal numbers that give actual complex numbers as products when composed with one and the same ideal multiplier are to be called \emph{equivalent} ideal numbers and assigned to one and the same \emph{class} of ideal numbers.}

The actual complex numbers are included in this classification, in which they form a class of their own called the \Sp{principal class}.

\Sp{Every multiplier that makes an ideal number actual also makes all the ideal numbers equivalent to it actual. The classification of ideal numbers is independent of the particular choice of multipliers.}

\noindent For if \(F(\omega)\) and \(G(\omega)\) are two equivalent ideal numbers, there must be a multiplier \(M(\omega)\) that makes both actual. Now let \(M_1(\omega)\) be another multiplier that makes \(F(\omega)\) an actual complex number. Then the products \(F(\omega)M(\omega)\), \(G(\omega)M(\omega)\), and \(F(\omega)M_1(\omega)\) are \Sp{actual} complex numbers. If we now multiply the second and third of these products together and divide by the first, we get the quotient \(G(\omega)M_1(\omega)\), which is therefore also an \Sp{actual} complex number. So every multiplier that makes one of two equivalent ideal numbers actual also makes the other actual.

\Sp{Two ideal numbers equivalent to one and the same third are also equivalent to each other.}

\noindent For a particular ideal multiplier that makes the first and third of these ideal numbers actual must also make the second actual, since the second, too, is equivalent to the third.

\NFolio{K44}{41}\Sp{Equivalent ideal numbers composed with equivalent ones give equivalent products.}

For if \(F(\omega)\) and \(G(\omega)\) are two equivalent ideal numbers with \(M(\omega)\) as their common multiplier, and if \(F_1(\omega)\) and \(G_1(\omega)\) are also equivalent with \(M_1(\omega)\) as their common multiplier, then \(M(\omega)M_1(\omega)\) is obviously a multiplier that makes both \(F(\omega)F_1(\omega)\) and \(G(\omega)G_1(\omega)\) actual complex numbers, so these products are equivalent.

If we put these results together with the fact that a finite number of multipliers suffices to make all ideal numbers actual, we conclude:

\Sp{The classes into which all ideal numbers fall are finite in number and completely determined, so that each ideal number belongs to only one definite class.}

If \(F(\omega)\) is any ideal number, the ideal numbers in the series
\[F(\omega), F(\omega)^2, F(\omega)^3, F(\omega)^4 \ldots,\]
which can be continued indefinitely, cannot all belong to different classes, because the number of classes is only finite. Some distinct terms of this series must therefore be equivalent; that is, \(F(\omega)^r\) is equivalent to \(F(\omega)^s\) for certain distinct values of \(r\) and \(s\). Now if \(M(\omega)\) is a multiplier for these two equivalent numbers, then \(F(\omega)^r M(\omega)\) and \(F(\omega)^s M(\omega)\) are both \Sp{actual}, and so their quotient, namely \(F(\omega)^{r-s}\), is also an \Sp{actual} complex number. We thus have the important theorem:

\Sp{Every ideal number becomes actual when raised to a certain power.}

\noindent It follows further:

\Sp{Every ideal number can be represented as a root of an actual one.}

If \(h\) is the lowest exponent for which the power \(F(\omega)^h\) becomes an actual complex number, then, as is easy to see, the \(h\) numbers
\[1, F(\omega), F(\omega)^2, F(\omega)^3, \ldots F(\omega)^{h-1}\]
all belong to different classes. These \(h\) classes may exhaust all the existing classes of ideal numbers, \NFolio{K44}{42}or they may not. In the latter case, let \(G(\omega)\) be an ideal number that is not equivalent to any of these \(h\) classes. Then, as is easy to show, the following \(h\) ideal numbers
\[G(\omega), G(\omega)F(\omega), G(\omega)F(\omega)^2, \ldots G(\omega)F(\omega)^{h-1}\]
are neither equivalent to one another nor to the preceding ones. If these \(2h\) classes still do not exhaust all the existing classes, and \(H(\omega)\) is an ideal number that is not equivalent to any of them, then it is just as easy to show that the following \(h\) ideal numbers
\[H(\omega), H(\omega)F(\omega), H(\omega)F(\omega)^2 \ldots H(\omega)F(\omega)^{h-1}\]
can be equivalent neither to one another nor to any of the preceding ones. If we continue in this way until all the classes of ideal numbers have been exhausted, we see that they can be arranged in groups of \(h\) classes each, and we have the theorem:

\Sp{The exponent of the lowest power of any ideal number that becomes actual is always an exact divisor of the total number of classes of ideal numbers.}

\Head{\SecMark{22-s11}{§ 11}§. 11.}
I will now also apply the theory given above for decomposing complex numbers into their ideal prime factors to the complex numbers of cyclotomy, because it gives more general results than my earlier work in this field, which was confined to the case in which the exponent of the root of unity taken as a basis was a prime.

Let \(x\) be an imaginary root of the equation \(x^p=1\), with \(p\) a prime and \(g\) a primitive root of that prime, and let \(\omega\) be a primitive root of the equation \(\omega^n=1\), with \(n\) any divisor of \(p-1\). If we put
\[(\omega, x)=x+\omega x^{g}+\omega^{2}x^{g^{2}}+\ldots+\omega^{p-2}x^{g^{p-2}},\]
we have, as is well known,
\[\begin{gathered} (\omega, x)(\omega^{-1}, x)=\omega^{\frac{p-1}{2}}p \\ \frac{(\omega, x)(\omega^s, x)}{(\omega^{s+1}, x)}=\psi_s(\omega) \end{gathered},\]
where \(\psi_s(\omega)\) is a complex integer containing only the root \(\omega\), and not \(x\), and can be written as follows: \NFolio{K44}{43}\[\psi_s(\omega)=\sum \omega^{h+s \operatorname{Ind.}(g^h+1)},\]
where the summation sign is to be taken over all the values \(h=0\), \(1\), \(2\), \(\ldots\), \(p-2\), except for the value \(h=\frac{p-1}{2}\), and the sign \(\operatorname{Ind.}\) denotes the index for the primitive root \(g\) and the modulus \(p\). We also have
\[\psi_s(\omega)\psi_s(\omega^{-1})=p\]
and
\[(\omega, x)^n=\omega^{\frac{p-1}{2}}p\psi_1(\omega)\psi_2(\omega)\psi_3(\omega)\ldots\psi_{n-2}(\omega).\]

I now examine first the ideal prime factors of the complex number \(\psi_s(\omega)\). Since \(\psi_s(\omega)\) is a factor of \(p\), these can only be ideal prime factors of \(p\), a prime not contained in the exponent \(n\) of the root \(\omega\). Since \(n\) is a divisor of \(p-1\), this prime \(p\) belongs to the exponent one for the modulus \(n\), so that in this case \(t=1\). The periods \(\varpi_i\) thus have only one term each and are equal to the roots \(\omega^i\) themselves; the corresponding congruence roots \(u_i\) are just the roots of the congruence \(u^n\equiv 1, \mo{p}\). If for brevity we put \(\frac{p-1}{n}=m\), then \(u\equiv g^m\) is a primitive root of this congruence; and if we stipulate that it correspond to the period \(\varpi_1\), or equivalently to the root \(\omega\), then clearly in general the congruence root \(g^{mi}\) corresponds to the root \(\omega^i\). Now let \(f(\omega)\) be an ideal prime factor of \(p\), namely the one belonging to the substitution \(\omega^i=g^{mi}\). Then the one belonging to the substitution \(\omega^{ri}=g^{mi}\), where \(r\) is to be relatively prime to \(n\), will be denoted by \(f(\omega^r)\). If \(\varrho\) denotes the number satisfying the congruence \(r\varrho\equiv 1, \mo{n}\), then the substitution \(\omega^{ri}=g^{mi}\) is equivalent to \(\omega^i=g^{m\varrho i}\); and since \(\omega^i-g^{m\varrho i}\) obviously contains the ideal prime factor \(f(\omega^r)\), we have the congruence
\[\omega^i\equiv g^{m\varrho i}, \mo{f(\omega^r)}\]
for all values \(i=1\), \(2\), \(3\), \(\ldots\), \(n\). Now if we substitute these congruence roots for the roots \(\omega^i\) in the expression for \(\psi_s(\omega)\) given above, we have
\[\psi_s(\omega)\equiv\sum\nolimits_{h} g^{m\varrho(h+s \operatorname{Ind.}(g^h+1))}, \mo{f(\omega^r)},\]
and since
\[g^{\operatorname{Ind.}(g^h+1)}\equiv g^h+1\]
for the modulus \(p\), and hence also for the modulus \(f(\omega^r)\), we have \NFolio{K44}{44}\[\psi_s(\omega)\equiv\sum\nolimits_{h} g^{m\varrho h}(g^h+1)^{m\varrho s}, \mo{f(\omega^r)},\]
for \(h=0\), \(1\), \(2\), \(\ldots\), \(p-2\). Here it is no longer necessary to exclude the value \(h=\frac{p-1}{2}\), since the corresponding term of this sum is congruent to zero. We can now replace the exponent \(m\varrho s\) by its least positive residue for the modulus \(p-1\). If \(\sigma\) denotes the least positive residue of \(\varrho s\) for the modulus \(n\), this residue is \(m\sigma\), so that we have
\[\psi_s(\omega)\equiv\sum\limits_{0}^{p-2}{}_{h} g^{m\varrho h}(g^h+1)^{m\sigma}, \mo{f(\omega^r)}.\]
Expanding the power of \(g^h+1\) by the binomial theorem now gives
\[(g^h+1)^{m\sigma}=\sum\limits_{0}^{m\sigma}{}_{k} \frac{\Pi(m\sigma)}{\Pi(k)\Pi(m\sigma-k)}g^{hk},\]
where \(\Pi(k)\) denotes the product \(1\cdot 2\cdot 3\cdot \ldots k\). Thus we have
\[\psi_s(\omega)\equiv\sum\limits_{0}^{m\sigma}{}_{k}\sum\limits_{0}^{p-2}{}_{h} \frac{\Pi(m\sigma)}{\Pi(k)\Pi(m\sigma-k)}g^{(m\varrho+k)h}, \mo{f(\omega^r)}.\]
If we now sum over all values of \(h\), this sum is always congruent to zero for the modulus \(p\), and hence also for the modulus \(f(\omega^r)\), with the single exception of the case where \(m\varrho+k\) is a multiple of \(p-1\). But since the greatest value of \(k\), namely \(m\sigma\), is less than \(p-1\), and since \(m\varrho<p-1\) as well, this case can occur only when \(m\varrho+k=p-1\). Since \(k\leqq m\sigma\) and \(p-1=mn\), this condition can also be written as \(\varrho+\sigma\geqq n\). If the condition \(\varrho+\sigma\geqq n\) is not satisfied, we have
\[\psi_s(\omega)\equiv 0, \mo{f(\omega^r)};\]
but if it is satisfied, then for the value \(k=p-1-m\varrho\) we have
\[\sum\limits_{0}^{p-2}{}_{h} g^{(m\varrho+k)h}\equiv -1, \mo{p},\]
and thus
\[\psi_s(\omega)\equiv\frac{-\Pi(m\sigma)}{\Pi m(n-\varrho)\Pi m(\varrho+\sigma-n)}, \mo{f(\omega^r)},\]
where the binomial coefficient is not divisible by \(p\), and hence not by \(f(\omega^r)\) either. So in the case where \(\varrho+\sigma\geqq n\), we have
\[\psi_s(\omega) \text{ not } \equiv 0, \mo{f(\omega^r)}.\]
I now use \(\left|\frac{b}{a}\right|\) in general to denote the least positive value of \(z\) satisfying the congruence \(az\equiv b, \mo{n}\). Thus the numbers \(\varrho\) and \NFolio{K44}{45}\(\sigma\) are written as \(\varrho=\left|\frac{1}{r}\right|\), \(\sigma=\left|\frac{s}{r}\right|\), and the condition \(\varrho+\sigma<n\) as \(\left|\frac{1}{r}\right|+\left|\frac{s}{r}\right|<n\). I note that by the equation \(\psi_s(\omega)\psi_s(\omega^{-1})=p\), \(\psi_s(\omega)\) cannot contain any ideal prime factor of \(p\) more than once. We can therefore state the result as follows:

\Sp{The complex number \(\psi_s(\omega)\) contains all the ideal prime factors of \(p\) of the form \(f(\omega^r)\) for which \(r\), relatively prime to \(n\) and \(<n\), satisfies the condition}
\[\left|\frac{1}{r}\right|+\left|\frac{s}{r}\right|<n,\]
\Sp{each of them only once, and no others.}

Accordingly, the decomposition of \(\psi_s(\omega)\) into its prime factors can also be written as
\[\psi_s(\omega)=E(\omega)\prod f(\omega^r),\]
where the product denoted by \(\prod\) is to be taken over all values of \(r\) satisfying the condition
\[\left|\frac{1}{r}\right|+\left|\frac{s}{r}\right|<n,\]
and \(E(\omega)\) represents a complex unit.

From the decomposition found for the complex number \(\psi_s(\omega)\), it is now also easy to put together the decomposition of \((\omega, x)^n\) using the formula
\[(\omega, x)^n=\omega^{\frac{p-1}{2}}p\cdot \psi_1(\omega)\psi_2(\omega)\psi_3(\omega)\ldots\psi_{n-2}(\omega).\]

By what precedes, the number of times the ideal prime factor \(f(\omega^r)\) is contained in this product is the number of values of \(s\) in the sequence \(s=1\), \(2\), \(3\), \(\ldots\), \(n-2\) for which \(\left|\frac{1}{r}\right|+\left|\frac{s}{r}\right|<n\), increased by one because the factor \(p\) in this expression contains the ideal prime factor \(f(\omega^r)\) once. Now \(\left|\frac{1}{r}\right|+\left|\frac{n-1}{r}\right|=n\), so all the values of \(\left|\frac{s}{r}\right|\) smaller than \(\left|\frac{n-1}{r}\right|\) must satisfy the condition \(\left|\frac{1}{r}\right|+\left|\frac{s}{r}\right|<n\), and no other values do. But the number of these values of \(\left|\frac{s}{r}\right|\), and hence the number of values of \(s\), is \(\left|\frac{n-1}{r}\right|-1\). Increasing it by one gives \(\left|\frac{n-1}{r}\right|\) \NFolio{K44}{46}as the number of times the ideal prime factor \(f(\omega^r)\) is contained in \((\omega, x)^n\). The result we have found can now be written in the following form:
\[(\omega, x)^n=E(\omega)\prod f(\omega^r)^{\left|\frac{n-1}{r}\right|},\]
where the product is to be taken over all integer values of \(r\) that are less than \(n\) and relatively prime to \(n\), and \(E(\omega)\) denotes a complex unit.

If we change \(\omega\) to \(\omega^{-1}\) and put \(n-r\) in place of \(r\), the same formula can also be written as
\[(\omega^{-1}, x)^n=E(\omega^{-1})\prod f(\omega^r)^{\left|\frac{1}{r}\right|}.\]

We can also ask here how to decompose the expression of Lagrange \((\omega, x)\) itself into ideal prime factors, and not only its \(n\)th power, which is independent of \(x\). For this expression is a complex number of the root \(x\omega\) of the equation \((x\omega)^{pn}=1\), and thus belongs to the complex numbers treated in the present theory. It can contain only ideal prime factors of \(p\), because \((\omega, x)(\omega^{-1}, x)=\omega^{\frac{p-1}{2}}p\); but here \(p\) is a prime contained in the exponent \(pn\) of the root, so in this case we are dealing only with ideal prime factors of the special kind whose properties were developed in \Go{en-22-s6}{§ 6}. The norm of \((\omega, x)\) taken with respect to \(x\) alone is, as follows from the property
\[(\omega, x^{g^h})=\omega^{-h}(\omega, x)\]
of this expression, equal to its \((p-1)\)th power; that is,
\[N_x(\omega, x)=(\omega, x)^{p-1}.\]
The decomposition of \((\omega, x)^n\) into its ideal prime factors found above therefore gives the following decomposition of the norm:
\[N_x(\omega, x)=E(\omega)^m\prod f(\omega^r)^{m\left|\frac{n-1}{r}\right|},\]
where \(m=\frac{p-1}{n}\). Now apply to the complex number \((\omega, x)\) the theorem that such a complex number contains the ideal prime factors of \(p\) for complex numbers of the root \(x\omega\) exactly as many times as its norm taken with respect to \(x\) alone contains the corresponding ideal prime factors of \(p\) belonging to the same substitution for complex numbers of the root \NFolio{K44}{47}\(\omega\). Write \(f(x\omega^r)\) for the ideal prime factor of \(p\) belonging to the substitution \(\omega^{ri}=g^{mi}\) and hence corresponding to the ideal prime factor \(f(\omega^r)\) for complex numbers of the root \(\omega\). We see at once from the decomposition of \(N_x(\omega, x)\) that \((\omega, x)\) must contain the ideal prime factor \(f(x\omega^r)\) exactly \(m\left|\frac{n-1}{r}\right|\) times, and we have the following decomposition:
\[(\omega, x)=E(x\omega)\prod f(x\omega^r)^{m\left|\frac{n-1}{r}\right|},\]
where again the product sign is to be taken over all values of \(r\) that are less than \(n\) and relatively prime to \(n\), and \(E(x\omega)\) denotes a complex unit.

\selectlanguage{english}\frenchspacing
\UnitStart{23}{PAPER 23}{23. Notice of a work by Reuschle (1857)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 53 (1857), p.~379}
\OurTitle{Notice of a Work by Mr. Reuschle in Stuttgart}
\NFolio{K47}{379}Mathematicians engaged in number-theoretic investigations may be glad to hear of a work by Professor Dr. \Name{Reuschle} in Stuttgart, which he published as the program of the local secondary school at Michaelmas 1856 and of which separate copies are available from the antiquarian booksellers \Name{Liesching} et Comp. in Stuttgart. This work contains very valuable tables, calculated with care and expertise, for use in number theory, namely: 1) The decomposition of the numbers \(10^n-1\) into their prime factors for a certain number of values of \(n\), up to \(n=242\), for which the factors have been verified as actual prime factors. 2) A number of similar decompositions into prime factors of numbers of the form \(a^n-1\), for a range of values of \(a\) and \(n\) for which the prime factors occurring in them could be verified as such. 3) A table of the decomposition of the primes \(p=6n+1\) into the forms \(p=A^2+3B^2\) and \(4p=C^2+27M^2\), which is of great service to the theory of cubic residues as well as to cyclotomy. This table is complete for both forms up to \(p=5743\), then extends for the form \(p=A^2+3B^2\) alone up to 13669, and finally, for those values of \(p\) for which the number 10 is a cubic residue, up to \(p=49999\). 4) A table of the decomposition of the primes \(p=4n+1\) into the form \(a^2+b^2\), together with the decomposition of the primes \(p=8n+1\) into the form \(c^2+2d^2\), up to \(p=12377\). This is followed by the decomposition of those primes \(p=4n+1\) for which the number 10 is a quadratic residue into the form \(a^2+b^2\), up to \(p=24917\), together with the decomposition of those primes for which the number 10 is a biquadratic residue into the form \(p=c^2+2d^2\), up to \(p=24889\). The use of these decompositions, especially for the theory of biquadratic residues and also for cyclotomy, will be clear to those familiar with these theories. 5) Finally there is a series of tables giving the least exponents to which given numbers belong for specified moduli, or, in other words, the least number \(e\) satisfying the congruence \(a^e\equiv 1, \mo{p}\). The first part of this table covers the six values \(a=2\), \(3\), \(5\), \(6\), \(7\), \(10\), with all primes up to \(p=997\) as moduli. From there to \(p=4999\), the table covers only the two bases \(a=2\) and \(a=10\), and finally from there up to \(p=14983\) only the single base 10. Besides answering, among other things, the question of how many digits there are in the period of a decimal fraction formed from a common fraction, these tables give rise to a number of interesting remarks, statistical so to speak, which are made in the introduction to the tables.

It will be clear from the contents just described that the whole work was undertaken and carried out in the interest of science and to its real benefit. This is further vouched for by the part the late \Name{Jacobi} played in bringing the work about and by the value this great mathematician attached to the tables that were calculated. Professor \Name{Reuschle}, in fact, got in touch with \Name{Jacobi} about this work, both in writing and in person. Their correspondence on the subject, consisting of two letters from \Name{Jacobi} and two from Professor \Name{Reuschle}, discusses several questions about power residues and forms an interesting part of the introduction Professor \Name{Reuschle} placed before his tables.

\Right{\Name{Kummer.}}
\selectlanguage{english}\frenchspacing
\UnitStart{24}{PAPER 24}{24. Fermat’s last theorem, abstract (1857)}
\Source{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} (1857), pp.~275--282}
\OurTitle{Some Theorems on the Complex Numbers Formed from the Roots of the Equation \(\alpha^{\lambda}=1\) for the Case That the Number of Classes Is Divisible by \(\lambda\), with an Application to a Further Proof of Fermat's Last Theorem}
\NFolio{K45}{275}\Center{May 4. Session of the Physical-Mathematical Class.}
Mr. \Name{Kummer} read: \Sp{Some Theorems on the Complex Numbers Formed from the Roots of the Equation \(\alpha^{\lambda}=1\) When the Class Number Is Divisible by \(\lambda\), and Their Application to a Further Proof of Fermat's Last Theorem.}

\Head{\SecMark{24-h1093}{Extract}Extract.}
The proof of Fermat's theorem that the equation
\[x^{\lambda}+y^{\lambda}=z^{\lambda}\]
has no solution in integers, which I first communicated to the Royal Academy on April 11, 1847, and later worked out in full in my Mémoire sur la théorie des nombres complexes in Liouville's Journal, vol. 16, p. \Go{en-f-K39-377}{377} ff., does not extend to those values of the prime \(\lambda\) for which the number of non-equivalent classes of all ideal complex numbers is divisible by \(\lambda\). For at these particular values of \(\lambda\) the general properties of complex numbers on \NFolio{K45}{276}which the proof rests do not hold. I have now tried to establish the truth of Fermat's theorem for these values of the exponent \(\lambda\) as well by investigating the particular properties of complex numbers when the class number is divisible by \(\lambda\). But since this investigation in its full generality presents great difficulties that I have not yet been able to overcome completely, I will confine myself here to the simplest case of this kind and prove Fermat's theorem for a new range of values of \(\lambda\) completely characterized by three definite assumptions. This range includes in particular the three numbers \(\lambda=37\), \(\lambda=59\), and \(\lambda=67\), the only ones among the first hundred for which the truth of Fermat's theorem has until now remained in doubt.

Broadly speaking, the numbers \(\lambda\) for which the new proof of Fermat's theorem is to be given can be described as those for which the number of non-equivalent classes of ideal numbers contains the factor \(\lambda\) \Sp{once}. If, then, as in my earlier proof, we consider the first and second factors of the class number separately, the theorem proved there---that the second factor of the class number can be divisible by \(\lambda\) only if the first factor is divisible by \(\lambda\)---shows that this first factor is divisible by \(\lambda\) and only once, while the second factor is not divisible by \(\lambda\). In that case only \Sp{one} of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers is divisible by \(\lambda\); it will be denoted by \(B_{\nu}\). I now prove that the question of whether the second factor of the class number is also divisible by \(\lambda\) is completely settled by the following unit
\[E_{\nu}(\alpha)=e(\alpha)e(\alpha^{\gamma})^{\gamma^{-2\nu}}e(\alpha^{\gamma^{2}})^{\gamma^{-4\nu}}\ldots e(\alpha^{\gamma^{\mu-1}})^{\gamma^{-2(\mu-1)\nu}},\]
in which \(e(\alpha)\) is the well-known cyclotomic unit, \(\gamma\) a primitive root of \(\lambda\), \(\mu=\frac{\lambda-1}{2}\), and \(\nu\) the number for which the Bernoulli number satisfies \(B_{\nu}\equiv 0, \mo{\lambda}\). If \(E_{\nu}(\alpha)\) is a \(\lambda\)th power \NFolio{K45}{277}of a unit, the second factor of the class number must be divisible by \(\lambda\); but if \(E_{\nu}(\alpha)\) is not a \(\lambda\)th power, the second factor cannot be divisible by \(\lambda\). Now if \(E_{\nu}(\alpha)\) is not congruent to a \(\lambda\)th power for some modulus, it cannot itself be a \(\lambda\)th power; in that case, then, the second factor of the class number cannot be divisible by \(\lambda\) either. I now state in the following form the three assumptions on the numbers \(\lambda\) for which the following theorems about complex numbers and the proof of Fermat's theorem to be based on them are to hold:

Assumption I. \Sp{The first of the two factors of the class number is to contain the factor \(\lambda\) once and only once.}

Assumption II. \Sp{There is to be some modulus for which the unit \(E_{\nu}(\alpha)\) is not congruent to a \(\lambda\)th power.}

Assumption III. \Sp{The \(\nu\lambda\)th Bernoulli number is not to be congruent to zero for the modulus \(\lambda^3\).}

The following theorems are proved for the complex numbers that meet these assumptions:

Theorem 1. \Sp{Every unit that is congruent to a non-complex integer for the modulus \(\lambda^2\) is a \(\lambda\)th power of another unit.}

Theorem 2. \Sp{If \(F(\alpha)\) is a complex number containing only periods of two terms, so that \(F(\alpha)=F(\alpha^{-1})\), and if}
\[\frac{d_0^{2\nu} l F(e^{v})}{dv^{2\nu}}\equiv 0, \mo{\lambda},\]
\Sp{then by multiplying the complex number \(F(\alpha)\) by a suitable unit we can put it in a form in which it is congruent to a non-complex number for the modulus \(\lambda\).}

Theorem 3. \Sp{Any unit \(E(\alpha)\) has the property that}
\[\frac{d_0^{2\nu} l E(e^{v})}{dv^{2\nu}}\equiv 0, \mo{\lambda}.\]

Theorem 4. \Sp{If the \(\lambda\)th power of a complex} \NFolio{K45}{278}\Sp{number containing only periods of two terms is an actual complex number, then this complex number is itself actual.}

Theorem 5. \Sp{Any complex number \(f(\alpha)\) whose \(\lambda\)th power \(f(\alpha)^{\lambda}=F(\alpha)\) is an actual complex number is itself an actual complex number if}
\[\frac{d_0^{\lambda-2\nu} l F(e^{v})}{dv^{\lambda-2\nu}}\equiv 0, \mo{\lambda},\]
\Sp{and it is an ideal complex number if this \((\lambda-2\nu)\)th derivative is not congruent to zero for the modulus \(\lambda\).}

I note that Theorems 2, 3, 4, and 5 hold independently of Assumption III as well, and Theorem 2 even independently of both Assumptions II and III. The first theorem is proved using the method of logarithmic expansions of complex numbers for the modulus \(\lambda\) or a power of \(\lambda\), which I treated in full in \Go{en-17-s4}{§ 4} of my paper on the supplementary theorems to the general laws of reciprocity, in Crelle's Journal, vol. 44, p. \Go{en-f-K40-130}{130} ff. Theorems 2 and 3 also flow from the same source. Theorem 4, as is easy to see, is really contained in the more general Theorem 5 and can therefore be deduced from it as a corollary. The proof of this last theorem, however, goes fairly deep: besides the method just mentioned for expanding complex numbers, it requires the formal representation of a complete system of all non-equivalent ideal numbers, as well as the supplementary theorems to the general laws of reciprocity that concern units. These last theorems, which I gave in the paper cited, must be modified to hold in the present case, since they were developed there to hold only for those \(\lambda\)th powers for which the class number of the corresponding complex numbers is not divisible by \(\lambda\).

The proof of Fermat's theorem for the exponents \(\lambda\) that meet the three stated assumptions now begins with the case in which, in the equation \NFolio{K45}{279}\[x^{\lambda}+y^{\lambda}=z^{\lambda},\]
none of the three numbers \(x\), \(y\), \(z\) is divisible by \(\lambda\). I show that if the equation is to have any solution at all in integers in this case, both the \(\frac{\lambda-3}{2}\)th and the \(\frac{\lambda-5}{2}\)th Bernoulli numbers must be congruent to zero for the modulus \(\lambda\). Thus this case cannot occur here, where by Assumption I only \Sp{one} of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers is congruent to zero.

To prove now that this Fermat equation is impossible also in the case where one of the three numbers \(x\), \(y\), \(z\) is divisible by \(\lambda\), I start from the more general equation
\[\EqKey{en-eq-1107-1}U^{\lambda}+V^{\lambda}=E(\alpha)(2-\alpha-\alpha^{-1})^{m\lambda}W^{\lambda}, \tag{1.}\]
in which \(U\), \(V\), and \(W\) may be complex numbers, but only such as are formed from the periods of two terms \(\alpha+\alpha^{-1}\), \(\alpha^{\gamma}+\alpha^{-\gamma}\), \(\ldots\), and thus remain unchanged when \(\alpha\) is changed to \(\alpha^{-1}\). Further, \(E(\alpha)\) denotes an arbitrary complex unit, and \((2-\alpha-\alpha^{-1})^{m\lambda}\), with \(m\) to be greater than one, takes the place of a power of \(\lambda\). The impossibility of this equation implies that of the equation
\[x^{\lambda}+y^{\lambda}=\lambda^{k\lambda}z^{\lambda},\]
since the latter is only a special case of the former.

From the given equation \Go{en-eq-1107-1}{(1.)} the following two equations follow by familiar principles:
\[\EqKey{en-eq-1108-2}U+\alpha^{r}V=\varepsilon_{r}(\alpha)(1-\alpha^{r})\Theta_{r}(\alpha)^{\lambda} \tag{2.}\]
and
\[\EqKey{en-eq-1108-3}U+V=\varepsilon(\alpha)(2-\alpha-\alpha^{-1})^{m\lambda-\mu}T(\alpha)^{\lambda}. \tag{3.}\]
Applying Theorems 4 and 5, we prove here that \(\Theta_{r}(\alpha)\) and \(T(\alpha)\), whose \(\lambda\)th powers are actual complex numbers, must themselves be actual complex numbers as well. Now change \(\alpha\) to \(\alpha^{-1}\) in equation \Go{en-eq-1108-2}{(2.)} and eliminate the complex numbers \(U\) and \(V\) from the resulting equation and the two unchanged equations \Go{en-eq-1108-2}{(2.)} and \Go{en-eq-1108-3}{(3.)}. After a few simple reductions we get: \NFolio{K45}{280}\[\Theta_{r}(\alpha)^{\lambda}-\Theta_{r}(\alpha^{-1})^{\lambda}=E_{r}(\alpha)(1-\alpha)^{(2m-1)\lambda}T(\alpha)^{\lambda}. \tag{4.}\]
From this we again get in the usual way the equations
\[\Theta_{r}(\alpha)-\alpha\Theta_{r}(\alpha^{-1})=\mathfrak{E}_{1}(\alpha)(1-\alpha)P(\alpha)^{\lambda} \tag{5.}\]
and
\[\Theta_{r}(\alpha)-\Theta_{r}(\alpha^{-1})=\mathfrak{E}(\alpha)(1-\alpha)^{2(m-1)\lambda+1}Q(\alpha)^{\lambda}; \tag{6.}\]
and since \(m>1\), so that the \((2(m-1)\lambda+1)\)th power of \(1-\alpha\) contains the factor \(\lambda\) several times over, the following congruence follows easily from them:
\[\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1})\equiv\mathfrak{E}_{1}(\alpha)\mathfrak{E}_{1}(\alpha^{-1})(P(\alpha)P(\alpha^{-1}))^{\lambda}, \mo{\lambda}.\]

Theorem 4 now shows at once that \(P(\alpha)P(\alpha^{-1})\) is an \Sp{actual} complex number, and Theorem 3 therefore gives
\[\frac{d_0^{2\nu} l(\Theta_{r}(e^{v})\Theta_{r}(e^{-v}))}{dv^{2\nu}}\equiv 0, \mo{\lambda}.\]
It follows in turn by Theorem 2 that \(\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1})\) can be changed by multiplying it by a suitable unit so that it becomes congruent to a non-complex number for the modulus \(\lambda\).

Having established this property of the complex number \(\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1})\), which is important for what follows, I return to equations \Go{en-eq-1108-2}{(2.)} and \Go{en-eq-1108-3}{(3.)}. If we take these together with the equation found by changing the arbitrary number \(r\) to another number \(s\), and with the equations found by changing \(\alpha\) to \(\alpha^{-1}\), we get without difficulty the following equation:
\[\EqKey{en-eq-1110-7}\begin{gathered} \varepsilon_{r}(\alpha)\varepsilon_{r}(\alpha^{-1})(\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1}))^{\lambda}-\varepsilon_{s}(\alpha)\varepsilon_{s}(\alpha^{-1})(\Theta_{s}(\alpha)\Theta_{s}(\alpha^{-1}))^{\lambda}= \\ \frac{\varepsilon(\alpha)^{2}(2-\alpha-\alpha^{-1})^{(2m-1)\lambda+1}(\alpha^{r}+\alpha^{-r}-\alpha^{s}-\alpha^{-s})T(\alpha)^{2\lambda}}{(2-\alpha^{r}-\alpha^{-r})(2-\alpha^{s}-\alpha^{-s})} \end{gathered}. \tag{7.}\]

Now let \(A_{r}(\alpha)\) be a unit that makes \(A_{r}(\alpha)\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1})\) congruent to a non-complex number for the modulus \(\lambda\), and similarly let \(A_{s}(\alpha)\) be a unit that does the same for the complex number \(\Theta_{s}(\alpha)\Theta_{s}(\alpha^{-1})\), and let \NFolio{K45}{281}\[\begin{gathered} A_{r}(\alpha)\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1})=T_{r}(\alpha), \\ A_{s}(\alpha)\Theta_{s}(\alpha)\Theta_{s}(\alpha^{-1})=T_{s}(\alpha). \end{gathered}\]
Introducing these complex numbers \(T_{r}(\alpha)\) and \(T_{s}(\alpha)\) then easily puts equation \Go{en-eq-1110-7}{(7.)} in the following form:
\[\EqKey{en-eq-1111-8}T_{r}(\alpha)^{\lambda}+\mathfrak{E}_{s}(\alpha)T_{s}(\alpha)^{\lambda}=E_{1}(\alpha)(2-\alpha-\alpha^{-1})^{(2m-1)\lambda}T(\alpha)^{2\lambda}. \tag{8.}\]

Now since \(T_{r}(\alpha)\) and \(T_{s}(\alpha)\) are congruent to non-complex integers for the modulus \(\lambda\), we see at once that their \(\lambda\)th powers \(T_{r}(\alpha)^{\lambda}\) and \(T_{s}(\alpha)^{\lambda}\) are congruent to non-complex numbers for the modulus \(\lambda^2\). And since the right-hand side of equation \Go{en-eq-1111-8}{(8.)} is in addition divisible by \(\lambda^2\), it is easy to conclude that the unit \(\mathfrak{E}_{s}(\alpha)\) is congruent to a non-complex number for the modulus \(\lambda^2\). By Theorem 1 this unit is therefore a \(\lambda\)th power of a unit. We can consequently put
\[\mathfrak{E}_{s}(\alpha)T_{s}(\alpha)^{\lambda}=V_{1}^{\lambda},\]
and if we also put
\[T_{r}(\alpha)=U_{1}, T(\alpha)^{2}=W_{1},\]
we have at last
\[U_{1}^{\lambda}+V_{1}^{\lambda}=E_{1}(\alpha)(2-\alpha-\alpha^{-1})^{(2m-1)\lambda}W_{1}^{\lambda}, \tag{9.}\]
an equation of exactly the same form as the given equation \Go{en-eq-1107-1}{(1)}. It is clear that by repeatedly applying the same method we must get from this equation a third equation of the same form, from that a fourth, a fifth, and so on to infinity. Here we show that an infinite series of such equations would give an infinite series of absolute integers, in which, starting from a finite number, each successive one would necessarily be smaller than the preceding one. We do this by considering the number of all the distinct ideal prime factors that the complex numbers \(W\), \(W_{1}\), \(W_{2}\), \(\ldots\) contain, and proving that each successive complex number in this series must contain fewer distinct ideal prime factors than the one before it.

Having thus proved Fermat's last theorem for all those powers whose exponents meet the three assumptions above, I examine in this respect the three numbers \(\lambda=37\), \(\lambda=59\), \NFolio{K45}{282}and \(\lambda=67\), the only ones among the first hundred for which the class number is divisible by \(\lambda\). By exact calculations for each case, whose numerical results I give, I show that these three numbers fully meet all three assumptions above.

\selectlanguage{english}\frenchspacing
\UnitStart{25}{PAPER 25}{25. Fermat’s last theorem (1858)}
\Source{\emph{Abhandlungen der Königlichen Akademie der Wissenschaften zu Berlin} 1857 (printed 1858), pp.~41--74}
\PaperTitle{Some Theorems on the Complex Numbers Formed from the Roots of the Equation \(\alpha^{\lambda}=1\) When the Class Number Is Divisible by \(\lambda\), and Their Application to a Further Proof of Fermat's Last Theorem.}
\NFolio{K48}{41}\Center{By Mr. Kummer.}
\Center{[Read at the Academy of Sciences on May 4, 1857].}
\noindent In the theory of complex numbers formed from \(\lambda\)th roots of unity, where \(\lambda\) is prime, it is essential, once we go into somewhat deeper investigations, to distinguish two cases: first, when the number of non-equivalent classes of ideal numbers is not divisible by \(\lambda\), and second, when this class number is divisible by \(\lambda\). As I showed earlier, these two cases can also be distinguished as follows: first, when none of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers is divisible by \(\lambda\), and second, when among these first \(\frac{\lambda-3}{2}\) Bernoulli numbers some are divisible by \(\lambda\). The first case is the simpler and easier to handle, because certain simple, important theorems hold for it that always admit exceptions or fail altogether when \(\lambda\) is a prime belonging to the second case. For this reason my proof of Fermat's theorem that the sum of two \(\lambda\)th powers cannot equal a \(\lambda\)th power extends only to those primes \(\lambda\) that belong to the first case, where none of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers is divisible by \(\lambda\). Since then I have tried, by examining more closely the particular properties of complex numbers when \(\lambda\) belongs to the second case, to find a way of establishing the truth of this theorem of Fermat's in the cases to which that proof does not extend. And although I have not yet found by this route a complete proof that covers all cases, I have nevertheless \NFolio{K48}{42}succeeded in proving Fermat's theorem also for a whole range of exponents \(\lambda\) belonging to the second case. This range includes in particular the three numbers \(\lambda=37\), \(\lambda=59\), and \(\lambda=67\), the only ones among the first hundred for which the truth of the theorem has until now remained in doubt. I will first develop the new theorems from the theory of complex numbers needed for this purpose and then apply them to Fermat's theorem.

\Head{\SecMark{25-s1}{§ 1}§. 1.}
In the expression for the number of all the non-equivalent classes of complex numbers formed from the roots of the equation \(\alpha^{\lambda}=1\), as I gave it in Crelle's Journal, vol. 40, pp. \Go{en-f-K34-110}{110} and \Go{en-f-K35-117}{117}, and in Liouville's Journal, vol. 16, p. \Go{en-f-K39-471}{471}, namely
\[H=\frac{P}{(2\lambda)^{\mu-1}}\cdot\frac{D}{\Delta},\]
the two factors separated by the dot, which I call the first and second factors of the class number, are each integers in their own right, and their properties are very different. That is why it is necessary here, as in most investigations concerning the class number, to consider these two factors separately. The investigation that follows will be confined for the most part to complex numbers of the kind for which the class number is divisible by \(\lambda\), and even among these to the simplest kind alone, characterized by two assumptions about them that I will now state and examine more closely.

First, it is to be assumed throughout what follows \Sp{that the first of the two factors of the class number contains the factor \(\lambda\) once and only once.}

It follows at once from this assumption that one of the first Bernoulli numbers, and only one, must be divisible by \(\lambda\). For as follows directly from my investigation of the divisibility of the class number by \(\lambda\) (Liouville's Journal, vol. 16, p. \Go{en-f-K39-473}{473} ff.), the first factor of the class number must contain the factor \(\lambda\) at least as many times as there are numbers among the first \(\frac{\lambda-3}{2}\) Bernoulli numbers that are divisible by \(\lambda\). I will \NFolio{K48}{43}therefore take the \(\nu\)th Bernoulli number, which I denote by \(B_{\nu}\), to be the one divisible by \(\lambda\).

In the investigation just cited I showed further that if the second factor of the class number is to be divisible by \(\lambda\), there must be a unit \(\varepsilon(\alpha)\) such that
\[\varepsilon(\alpha)^{h\lambda}=e(\alpha)^{r_1}\cdot e(\alpha^{\gamma})^{r_2}e(\alpha^{\gamma^2})^{r_3}\ldots e(\alpha^{\gamma^{\mu-2}})^{r_{\mu-1}},\]
where \(e(\alpha)\) is the well-known cyclotomic unit, \(\mu=\frac{\lambda-1}{2}\), and \(\gamma\) is a primitive root of the prime \(\lambda\) (see Liouville's Journal, vol. 16, p. \Go{en-f-K39-480}{480}). In this equation the numbers \(r_1\), \(r_2\), \(\ldots\), \(r_{\mu-1}\) must not all be divisible by \(\lambda\), but must satisfy the system of congruences
\[r_1+\gamma^{2n}r_2+\gamma^{4n}r_3+\ldots+\gamma^{2(\mu-2)n}r_{\mu-1}\equiv 0, \mo{\lambda}\]
for all those values of \(n\) in the sequence \(1\), \(2\), \(3\), \(\ldots\), \(\mu-1\) for which the \(n\)th Bernoulli number \(B_n\) is not divisible by \(\lambda\). Thus in the present case, where only the one Bernoulli number \(B_{\nu}\) is divisible by \(\lambda\), this congruence must hold for all values \(n=1\), \(2\), \(3\), \(\ldots\), \(\mu-1\) except \(n=\nu\), so that there are only \(\mu-2\) congruences to determine the \(\mu-1\) numbers \(r_1\), \(r_2\), \(\ldots\), \(r_{\mu-1}\). Now put
\[r_1+\gamma^{2\nu}r_2+\gamma^{4\nu}r_3+\ldots+\gamma^{2(\mu-2)\nu}r_{\mu-1}\equiv\mu m, \mo{\lambda},\]
take this congruence together with the other \(\mu-2\) congruences, and solve the system of \(\mu-1\) congruences in as many unknowns. This is done very simply by multiplying the congruences for \(n=1\), \(2\), \(3\), \(\ldots\), \(\mu-1\) in order by \(\gamma^{-2k}\), \(\gamma^{-4k}\), \(\gamma^{-6k}\), \(\ldots\), \(\gamma^{-2(\mu-1)k}\) and adding. We find
\[r_{k+1}\equiv m\gamma^{-2k\nu}-m\gamma^{2\nu}, \mo{\lambda},\]
or, if we turn this congruence into an equation by adding a multiple of \(\lambda\),
\[r_{k+1}=m\gamma^{-2k\nu}-m\gamma^{2\nu}+\lambda s_{k+1}.\]
Substituting the values of the exponents determined by this equation into the expression above for \(\varepsilon(\alpha)^{h\lambda}\) and using the equation \(Ne(\alpha)=1\), we get \NFolio{K48}{44}\[\varepsilon(\alpha)^{h\lambda}=\left(e(\alpha)e(\alpha^{\gamma})^{\gamma^{-2\nu}}e(\alpha^{\gamma^2})^{\gamma^{-4\nu}}\ldots e(\alpha^{\gamma^{\mu-1}})^{\gamma^{-2(\mu-1)\nu}}\right)^{m}U(\alpha)^{\lambda},\]
where for brevity we have put
\[e(\alpha)^{s_1}\cdot e(\alpha^{\gamma})^{s_2}\ldots e(\alpha^{\gamma^{\mu-2}})^{s_{\mu-1}}=U(\alpha).\]
The unit in parentheses is one of those that I used repeatedly in my paper on the supplementary theorems to the general laws of reciprocity, Crelle's Journal, vol. 44. I therefore denote it by the symbol chosen there, putting in general for each value of \(n\)
\[E_n(\alpha)=e(\alpha)e(\alpha^{\gamma})^{\gamma^{-2n}}e(\alpha^{\gamma^2})^{\gamma^{-4n}}\ldots e(\alpha^{\gamma^{\mu-1}})^{\gamma^{-2(\mu-1)n}}.\]
In the equation
\[\varepsilon(\alpha)^{h\lambda}=E_{\nu}(\alpha)^{m}U(\alpha)^{\lambda},\]
\(m\) must not be divisible by \(\lambda\), because otherwise all the exponents \(r_1\), \(r_2\), \(\ldots\), \(r_{\mu-1}\) would be divisible by \(\lambda\). We can therefore always find a number \(c\) such that \(mc\equiv 1, \mo{\lambda}\), or \(mc=1+d\lambda\). So if we raise to the \(c\)th power, use \(mc=1+d\lambda\), divide by \(E_{\nu}(\alpha)^{d\lambda}U(\alpha)^{\lambda}\), and put for simplicity
\[\frac{\varepsilon(\alpha)^{h}}{E_{\nu}(\alpha)^{d}U(\alpha)}=\mathfrak{E}(\alpha),\]
we have at last
\[E_{\nu}(\alpha)=\mathfrak{E}(\alpha)^{\lambda}.\]
This result is stated as a theorem in the following form:

\Sp{If the Bernoulli number satisfies \(B_{\nu}\equiv 0, \mo{\lambda}\), then the second factor \(\frac{D}{\Delta}\) of the class number can be divisible by \(\lambda\) only if the unit \(E_{\nu}(\alpha)\) is a \(\lambda\)th power of a unit.}

The converse holds as well: if \(E_{\nu}(\alpha)\) is a \(\lambda\)th power of a unit, then the second factor of the class number is necessarily divisible by \(\lambda\), as can be shown without difficulty. But in what follows the theorem will be used only to the extent that it has been proved here.

To the first general assumption made above about the complex numbers to be considered here I will now add a second. It amounts essentially to requiring that \(E_{\nu}(\alpha)\) \NFolio{K48}{45}not be a \(\lambda\)th power and hence that the second factor of the class number not be divisible by \(\lambda\), but I state it in the following, different form:

\Sp{Second, it is to be assumed throughout what follows that there is some ideal complex number such that, with this number as modulus, the unit \(E_{\nu}(\alpha)\) is not a \(\lambda\)th power residue, that is, is not congruent to a \(\lambda\)th power.}

It is clear that this assumption includes the assumption that \(E_{\nu}(\alpha)\) is not equal to a \(\lambda\)th power, and so also that the second factor of the class number is not divisible by \(\lambda\).

\Head{\SecMark{25-s2}{§ 2}§. 2.}
Since by the first assumption the \(\nu\)th Bernoulli number is divisible by \(\lambda\), one of the principal theorems on which my earlier proof of Fermat's theorem rests no longer holds here: namely, that every unit congruent to a non-complex number for the modulus \(\lambda\) must be a \(\lambda\)th power of a unit. To put a corresponding theorem in its place, I examine in the present case the units that are congruent to non-complex integers for the modulus \(\lambda^2\). For this purpose I use the logarithmic expansions of complex numbers for the modulus \(\lambda\) or a power of \(\lambda\), whose theory I developed in full in the paper already cited (Crelle's Journal, vol. 44, \Go{en-17-s4}{§ 4}).

If \(E(\alpha)\) is any unit, a certain power of it can be expressed in terms of the independent system of conjugate cyclotomic units, and we have
\[E(\alpha)^{t}=\pm\alpha^{s}e(\alpha)^{m}e(\alpha^{\gamma})^{m_1}e(\alpha^{\gamma^2})^{m_2}\ldots e(\alpha^{\gamma^{\mu-1}})^{m_{\mu-1}},\]
where \(s\), \(m\), \(m_1\), \(\ldots\), \(m_{\mu-1}\), and \(t\) are integers. The last of these, being the least exponent of the power to which a unit must be raised to be expressible in integer powers of the cyclotomic units, is necessarily a divisor of the second factor of the class number and hence is not divisible by \(\lambda\) in the present investigation. Now if \(E(\alpha)\equiv c, \mo{\lambda^2}\) is to hold, then on changing \(\alpha\) to \(\alpha^{-1}\) we see easily that \(\alpha^{s}=1\) must hold, and so \NFolio{K48}{46}\[E(\alpha)^{t}=\pm e(\alpha)^{m}e(\alpha^{\gamma})^{m_1}e(\alpha^{\gamma^2})^{m_2}\ldots e(\alpha^{\gamma^{\mu-1}})^{m_{\mu-1}}.\]
If we now take logarithms for the modulus \(\lambda^2\), we have, since we require \(E(\alpha)\equiv c, \mo{\lambda^2}\):
\[l\left(\frac{E(\alpha)}{E(1)}\right)\equiv 0, \mo{\lambda^2};\]
hence
\[ml\left(\frac{e(\alpha)}{e(1)}\right)+m_1 l\left(\frac{e(\alpha^{\gamma})}{e(1)}\right)+\ldots+m_{\mu-1}l\left(\frac{e(\alpha^{\gamma^{\mu-1}})}{e(1)}\right)\equiv 0, \mo{\lambda^2}.\]
If in the general formula for logarithmic expansions that I gave on p. \Go{en-f-K40-134}{134} of the paper cited in Crelle's Journal, vol. 44, we put \(\varphi(\alpha)=e(\alpha^{\gamma^h})\), \(n=1\), and note that, because the cyclotomic units have the property \(e(\alpha)=e(\alpha^{-1})\), all the derivatives of \(le(e^{v})\) with odd indices are zero when we set \(v=0\) in them, we have, using the summation sign,
\[(\lambda-1)l\left(\frac{e(\alpha^{\gamma^h})}{e(1)}\right)\equiv -l(e(1)^{\lambda-1})+\sum\limits_{1}^{\mu-1}{}_{n}\gamma^{2hn\lambda}\frac{d_0^{2n\lambda} l e(e^{v})}{dv^{2n\lambda}}X_{2n}(\alpha), \mo{\lambda^2}.\]
Now multiply by \(m_h\) and sum for \(h=0\), \(1\), \(2\), \(\ldots\), \(\mu-1\). If for brevity we put
\[\sum\limits_{0}^{\mu-1}{}_{h} m_h\gamma^{2hn\lambda}=m+m_1\gamma^{2n\lambda}+m_2\gamma^{4n\lambda}+\ldots+m_{\mu-1}\gamma^{2(\mu-1)n\lambda}=M_n,\]
we then have
\[0\equiv -M_0 l(e(1)^{\lambda-1})+\sum\limits_{1}^{\mu-1}{}_{n} M_n\frac{d_0^{2n\lambda} l e(e^{v})}{dv^{2n\lambda}}X_{2n}(\alpha), \mo{\lambda^2}.\]
The coefficients of all the terms multiplied by \(X_2(\alpha)\), \(X_4(\alpha)\), \(\ldots\), \(X_{2\mu-2}(\alpha)\) must now each be congruent to zero for the modulus \(\lambda^2\), and in general for every value \(n=1\), \(2\), \(3\), \(\ldots\), \((\mu-1)\) we have
\[M_n\frac{d_0^{2n\lambda} l e(e^{v})}{dv^{2n\lambda}}\equiv 0, \mo{\lambda^2}.\]
Now from the expansion of \(le(e^{v})\) in powers of the variable \(v\) that I gave in Crelle's Journal, vol. 44, p. \Go{en-f-K40-139}{139}, namely
\[le(e^{v})=l(\gamma)+\frac{(\gamma^2-1)B_1}{1\cdot 2\cdot 2}v^2-\frac{(\gamma^4-1)B_2}{1\cdot 2\cdot 3\cdot 4\cdot 4}v^4+\ldots,\]
it follows that \NFolio{K48}{47}\[\begin{gathered} \frac{d_0^{2n\lambda} l e(e^{v})}{dv^{2n\lambda}}=\frac{(-1)^{n+1}(\gamma^{2n\lambda}-1)B_{n\lambda}}{2n\lambda}, \\ \frac{d_0^{2n} l e(e^{v})}{dv^{2n}}=\frac{(-1)^{n+1}(\gamma^{2n}-1)B_n}{2n}. \end{gathered}\]
And since, quite generally, for every actual complex number \(\varphi(\alpha)\) not divisible by \(1-\alpha\), the congruence
\[\frac{d_0^{k\lambda} l\varphi(e^{v})}{dv^{k\lambda}}\equiv\frac{d_0^{k} l\varphi(e^{v})}{dv^{k}}, \mo{\lambda}\]
holds, as follows directly by comparing the logarithmic expansion of \(l\left(\frac{\varphi(\alpha)}{\varphi(1)}\right)\) for the modulus \(\lambda\) with the one for the modulus \(\lambda^2\), we see that the derivative
\[\frac{d_0^{2n\lambda} l e(e^{v})}{dv^{2n\lambda}}\]
can be divisible by \(\lambda\) only if \(B_n\equiv 0, \mo{\lambda}\), and is indeed divisible by \(\lambda\) in that case, hence here only for the one value \(n=\nu\). This factor can therefore be dropped from the congruence above for all values of \(n\) except the one value \(n=\nu\). We therefore have
\[M_n\equiv 0, \mo{\lambda^2}\]
for the \(\mu-2\) values \(n=1\), \(2\), \(3\), \(\ldots\), \(\mu-1\), except for \(n=\nu\). For this particular value \(n=\nu\) we have, since \(B_{\nu}\equiv 0, \mo{\lambda}\),
\[\frac{d_0^{2\nu\lambda} l e(e^{v})}{dv^{2\nu\lambda}}\equiv 0, \mo{\lambda}.\]
Let us now assume that this \(2\nu\lambda\)th derivative contains the factor \(\lambda\) no more than once, or, what amounts to the same thing, that
\[\frac{B_{\nu\lambda}}{\nu\lambda} \text{ not } \equiv 0 \mo{\lambda^2}, \text{ hence } B_{\nu\lambda} \text{ not } \equiv 0, \mo{\lambda^3}.\]
Then we must have \(M_{\nu}\equiv 0, \mo{\lambda}\), so we can put
\[M_{\nu}\equiv\mu a\lambda, \mo{\lambda^2}.\]
If in addition we put
\[M_0\equiv\mu b, \mo{\lambda^2},\]
then multiplying \(M_n\) by \(\gamma^{-2nk\lambda}\) and summing for \(n=0\), \(1\), \(2\), \(\ldots\), \(\mu-1\) gives
\[\mu m_k\equiv\mu b+\mu a\lambda\gamma^{-2\nu k\lambda}, \mo{\lambda^2},\]
\NFolio{K48}{48}or, on canceling the common factor \(\mu\) and writing the congruence as an equation,
\[m_k=b+a\lambda\gamma^{-2\nu k\lambda}+s_k\lambda^2.\]
Finally, substitute the values found for the exponents \(m_k\) into the expression for \(E(\alpha)^{t}\) in terms of cyclotomic units, and note that by the equation \(Ne(\alpha)=1\) the number \(b\) disappears altogether. We then have
\[E(\alpha)^{t}=\left(e(\alpha)e(\alpha^{\gamma})^{\gamma^{-2\nu\lambda}}e(\alpha^{\gamma^2})^{\gamma^{-4\nu\lambda}}\ldots e(\alpha^{\gamma^{\mu-1}})^{\gamma^{-2(\mu-1)\nu\lambda}}\right)^{a\lambda}\varepsilon(\alpha)^{\lambda^2},\]
where \(\varepsilon(\alpha)\) is a unit composed of cyclotomic units. Thus \(E(\alpha)^{t}\) is a \(\lambda\)th power of a unit, or
\[E(\alpha)^{t}=E_1(\alpha)^{\lambda}.\]
The exponent \(t\), as was shown above, is not divisible by \(\lambda\), so we can choose the two numbers \(c\) and \(d\) such that \(tc=1+d\lambda\). If we therefore raise \(E(\alpha)^{t}\) to the power \(c\), use \(tc=1+d\lambda\), and divide by \(E(\alpha)^{d\lambda}\), we have
\[E(\alpha)=\left(\frac{E_1(\alpha)^{c}}{E(\alpha)^{d}}\right)^{\lambda},\]
so \(E(\alpha)\) itself is equal to the \(\lambda\)th power of a unit. The result we have found can now be stated as a theorem in the following form:

\Sp{If \(B_{\nu}\equiv 0, \mo{\lambda}\) but \(B_{\nu\lambda}\) is not \(\equiv 0, \mo{\lambda^3}\), then every unit congruent to a non-complex number for the modulus \(\lambda^2\) is a \(\lambda\)th power of a unit.}

\Head{\SecMark{25-s3}{§ 3}§. 3.}
If \(F(\alpha)\) is an actual complex number not divisible by \(1-\alpha\), containing only the periods of two terms \(\alpha+\alpha^{-1}\), \(\alpha^{\gamma}+\alpha^{-\gamma}\), etc., and not the individual roots \(\alpha\), \(\alpha^{\gamma}\), \(\alpha^{\gamma^2}\), etc., so that it satisfies the condition \(F(\alpha)=F(\alpha^{-1})\), then we have the following expansion for its logarithm taken for the modulus \(\lambda\):
\[-l\left(\frac{F(\alpha)}{F(1)}\right)\equiv\frac{d_0^{2} l F(e^{v})}{dv^{2}}X_2(\alpha)+\frac{d_0^{4} l F(e^{v})}{dv^{4}}X_4(\alpha)+\ldots+\frac{d_0^{\lambda-3} l F(e^{v})}{dv^{\lambda-3}}X_{\lambda-3}(\alpha)\]
for the modulus \(\lambda\). For all terms that would contain derivatives of odd index vanish because the \NFolio{K48}{49}complex number \(F(\alpha)\) has the property that \(F(\alpha)=F(\alpha^{-1})\). Now use the composite cyclotomic units \(E_n(\alpha)\), for which we have the following logarithmic expansions, as I showed in Crelle's Journal, vol. 44, p. \Go{en-f-K40-139}{139}:
\[l\left(\frac{E_n(\alpha)}{E_n(1)}\right)\equiv\frac{(-1)^{n+1}(\gamma^{2n}-1)B_n}{4n}X_{2n}(\alpha), \mo{\lambda}.\]
If we determine the numbers \(N_n\) for \(n=1\), \(2\), \(3\), \(\ldots\), \(\mu-1\), with the exception of \(n=\nu\), by the congruence
\[\frac{(-1)^{n+1}(\gamma^{2n}-1)B_n}{4n}\cdot N_n\equiv\frac{d_0^{2n} l F(e^{v})}{dv^{2n}}, \mo{\lambda},\]
we have
\[N_n l\left(\frac{E_n(\alpha)}{E_n(1)}\right)\equiv\frac{d_0^{2n} l F(e^{v})}{dv^{2n}}\cdot X_{2n}(\alpha), \mo{\lambda}.\]
And since for the particular value \(n=\nu\) we have
\[l\left(\frac{E_{\nu}(\alpha)}{E_{\nu}(1)}\right)\equiv 0, \mon{\lambda},\]
and hence also
\[N_{\nu} l\left(\frac{E_{\nu}(\alpha)}{E_{\nu}(1)}\right)\equiv 0, \mo{\lambda}\]
for any integer value of \(N_{\nu}\), the expansion of the logarithm of \(F(\alpha)\) takes the following form:
\[\begin{gathered} -l\left(\frac{F(\alpha)}{F(1)}\right)\equiv N_1 l\left(\frac{E_1(\alpha)}{E_1(1)}\right)+N_2 l\left(\frac{E_2(\alpha)}{E_2(1)}\right)+\ldots+N_{\mu-1} l\left(\frac{E_{\mu-1}(\alpha)}{E_{\mu-1}(1)}\right)+ \\ +\frac{d_0^{2\nu} l F(e^{v})}{dv^{2\nu}}X_{2\nu}(\alpha), \mo{\lambda}. \end{gathered}\]
If for brevity we put
\[E_1(\alpha)^{N_1}\cdot E_2(\alpha)^{N_2}\ldots E_{\mu-1}(\alpha)^{N_{\mu-1}}=E(\alpha),\]
we have
\[l\left(\frac{E(\alpha)F(\alpha)}{E(1)F(1)}\right)\equiv -\frac{d_0^{2\nu} l F(e^{v})}{dv^{2\nu}}X_{2\nu}(\alpha), \mo{\lambda}.\]
Thus if the complex number \(F(\alpha)\) has the property that this \(2\nu\)th derivative of its logarithm is congruent to zero, we have
\[l\left(\frac{E(\alpha)F(\alpha)}{E(1)F(1)}\right)\equiv 0 \mo{\lambda},\]
and consequently also \NFolio{K48}{50}\[E(\alpha)F(\alpha)\equiv E(1)F(1), \mo{\lambda}.\]
Under this condition, then, \(F(\alpha)\) can be changed by multiplying it by a unit so that it becomes congruent to a non-complex number for the modulus \(\lambda\). Thus for the complex numbers characterized by the two general assumptions we have the following theorem:

\Sp{If \(F(\alpha)\) is a complex number containing only periods of two terms, so that \(F(\alpha)=F(\alpha^{-1})\), and if}
\[\frac{d_0^{2\nu} l F(e^{v})}{dv^{2\nu}}\equiv 0, \mo{\lambda},\]
\Sp{then by multiplying \(F(\alpha)\) by a suitable unit we can put it in a form in which it is congruent to a non-complex number for the modulus \(\lambda\).}

Connected with this theorem is a remarkable property of all units that will also be used in the proof of Fermat's theorem to be given here: namely, \Sp{if \(E(\alpha)\) is an arbitrary unit, then the \(2\nu\)th derivative of the logarithm of \(E(e^{v})\) at \(v=0\) is congruent to zero for the modulus \(\lambda\), for all values of \(\lambda\) that meet the two assumptions of \Go{en-25-s1}{§ 1}.} For if, as in \Go{en-25-s2}{§ 2}, we express the \(t\)th power of the unit \(E(\alpha)\) in terms of cyclotomic units, we have
\[E(\alpha)^{t}=\pm\alpha^{s}e(\alpha)^{m_1}e(\alpha^{\gamma})^{m_2}e(\alpha^{\gamma^2})^{m_3}\ldots e(\alpha^{\gamma^{\mu-1}})^{m_{\mu}},\]
where \(t\) is not divisible by \(\lambda\), and the stated property of the unit \(E(\alpha)\) follows immediately from the congruence
\[\frac{d_0^{2\nu} l e(e^{v})}{dv^{2\nu}}\equiv\frac{(-1)^{\nu+1}(\gamma^{2\nu}-1)B_{\nu}}{2\nu}\equiv 0, \mo{\lambda}.\]

\Head{\SecMark{25-s4}{§ 4}§. 4.}
For the purpose at hand we still need to find a criterion by which we can decide easily and without doubt whether a complex number whose \(\lambda\)th power is actual is itself \Sp{actual} or \Sp{ideal}. This criterion lies somewhat deeper than the theorems above, and to justify it fully we need some theorems that cannot be drawn directly from the work done so far on the theory of complex numbers. For this we must first \NFolio{K48}{51}consider how to represent a complete system of all the non-equivalent classes of ideal numbers. In doing so I will use a shorthand that I have used before, as set out in the following definition: An \Sp{ideal} number \(f(\alpha)\) that must be raised to the \(h\)th power to become \Sp{actual}, so that \(f(\alpha)^{h}\), but no lower power of \(f(\alpha)\), is an actual complex number, will be called an ideal number belonging to the exponent \(h\).

Now let \(\varphi(\alpha)\) be an ideal number belonging to the exponent \(h\). Then the \(h\) complex numbers of the form
\[\varphi(\alpha)^{m}, \text{ for } m=0, 1, 2 \ldots h-1\]
all belong to different classes; for if \(\varphi(\alpha)^{r}\) were equivalent to \(\varphi(\alpha)^{s}\), where \(r\) and \(s\) denote two distinct numbers in the sequence \(0\), \(1\), \(2\), \(\ldots\) \(h-1\), then \(\varphi(\alpha)^{r-s}\) would have to be actual, which, since \(r-s<h\), contradicts the assumption. Now if these \(h\) ideal numbers do not exhaust all the classes of ideal numbers, let \(\varphi_1(\alpha)\) be an ideal number not equivalent to any of those of the form \(\varphi(\alpha)^{m}\), and let \(h_1\) be the least exponent for which \(\varphi_1(\alpha)^{h_1}\) becomes equivalent to a number of this form. Then no two of the ideal numbers of the form
\[\varphi(\alpha)^{m}\varphi_1(\alpha)^{m_1} \text{ for } \left\{\begin{aligned} m&=0, 1, 2, \ldots h-1 \\ m_1&=0, 1, 2, \ldots h_1-1 \end{aligned}\right.\]
are equivalent; for if \(\varphi(\alpha)^{r}\varphi_1(\alpha)^{r_1}\) were equivalent to \(\varphi(\alpha)^{s}\varphi_1(\alpha)^{s_1}\), then \(\varphi(\alpha)^{r-s}\) would also have to be equivalent to \(\varphi_1(\alpha)^{s_1-r_1}\), and since \(s_1-r_1<h_1\) if \(s_1\) is taken to be the larger of the two numbers \(s_1\) and \(r_1\), a power of \(\varphi_1(\alpha)\) lower than the \(h_1\)th would be equivalent to a power of \(\varphi(\alpha)\), contrary to the assumption. Now if the ideal numbers of this form still do not exhaust all the classes, let \(\varphi_2(\alpha)\) be an ideal number not equivalent to any of them, and let the \(h_2\)th power \(\varphi_2(\alpha)^{h_2}\) be the lowest power of \(\varphi_2(\alpha)\) that becomes equivalent to one of the numbers of that form. In the same way we can then show that the ideal numbers of the form
\[\varphi(\alpha)^{m}\varphi_1(\alpha)^{m_1}\varphi_2(\alpha)^{m_2}, \text{ for } \left\{\begin{aligned} m&=0, 1, 2, \ldots h-1 \\ m_1&=0, 1, 2, \ldots h_1-1 \\ m_2&=0, 1, 2, \ldots h_2-1 \end{aligned}\right.,\]
of which there are \(hh_1h_2\), all belong to different \NFolio{K48}{52}classes. If we continue in this way until all the classes of ideal numbers have been exhausted, we have the complete system of all the non-equivalent classes of ideal numbers in the form
\[\varphi(\alpha)^{m}\varphi_1(\alpha)^{m_1}\varphi_2(\alpha)^{m_2}\varphi_3(\alpha)^{m_3}\ldots\]
for \(m=0\), \(1\), \(2\), \(\ldots\) \(h-1\), \(m_1=0\), \(1\), \(2\), \(\ldots\) \(h_1-1\), \(m_2=0\), \(1\), \(2\), \(\ldots\) \(h_2-1\), etc., and if \(H\) denotes the class number, then
\[H=hh_1h_2h_3\ldots.\]

The numbers \(h_1\), \(h_2\), \(h_3\) \(\ldots\) necessarily divide exactly the exponents to which the basic ideal numbers \(\varphi_1(\alpha)\), \(\varphi_2(\alpha)\), \(\varphi_3(\alpha)\) \(\ldots\) belong; or, if these exponents are denoted respectively by \(k_1\), \(k_2\), \(k_3\) \(\ldots\), then \(h_1\) is a divisor of \(k_1\), \(h_2\) a divisor of \(k_2\), etc. To prove this in general, let \(\varphi_r(\alpha)\) be the basic ideal number that must be raised to the power \(h_r\) to become equivalent to one of the ideal numbers of the form \(\varphi(\alpha)^{m}\varphi_1(\alpha)^{m_1}\ldots\varphi_{r-1}(\alpha)^{m_{r-1}}\), and let \(k_r\) be the exponent to which the ideal number \(\varphi_r(\alpha)\) belongs. Since \(\varphi_r(\alpha)^{h_r}\) is equivalent to one of the ideal numbers of the indicated form, the same clearly holds for \(\varphi_r(\alpha)^{ih_r}\), for any value whatever of the number \(i\); and since \(\varphi_r(\alpha)^{k_r}\) is an \Sp{actual} complex number and hence \(\varphi_r(\alpha)^{jk_r}\) is actual too, \(\varphi_r(\alpha)^{ih_r-jk_r}\) must also be equivalent to one of the ideal numbers of the indicated form, for arbitrary integer values of \(i\) and \(j\). Now if \(d_r\) is the greatest common factor of \(h_r\) and \(k_r\), we can choose the numbers \(i\) and \(j\) so that \(ih_r-jk_r=d_r\), and so \(\varphi_r(\alpha)^{d_r}\) must also be equivalent to one of the ideal numbers of the indicated form. But the power \(\varphi_r(\alpha)^{h_r}\) is the lowest for which this holds, so \(d_r\) cannot be less than \(h_r\); and since \(d_r\) is the greatest common divisor of \(h_r\) and \(k_r\), we must have \(d_r=h_r\), and \(k_r\) must be a multiple of \(h_r\), which was to be proved.

By the assumptions of \Go{en-25-s1}{§ 1}, the class number \(H\) contains the factor \(\lambda\), so one of the numbers \(h\), \(h_1\), \(h_2\) \(\ldots\) must be divisible by \(\lambda\). It follows that one of the basic ideal numbers \(\varphi(\alpha)\), \(\varphi_1(\alpha)\), \(\varphi_2(\alpha)\) \(\ldots\) must likewise belong to an exponent divisible by \(\lambda\), for this exponent, as we have shown, is a multiple of the corresponding \(h\). Thus there are ideal numbers belonging to an exponent divisible by \(\lambda\), and so there are also some belonging to the exponent \(\lambda\) itself. We can now choose the \NFolio{K48}{53}first of the basic numbers, namely \(\varphi(\alpha)\), to be one belonging to the exponent \(\lambda\), so that \(h=\lambda\). Now suppose there were some other ideal number belonging to the exponent \(\lambda\) that was not equivalent to any of the ideal numbers of the form \(\varphi(\alpha)^{m}\) for \(m=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\). We could then choose it as the second basic number \(\varphi_1(\alpha)\), and we would have to have \(h_1=\lambda\). But since \(H=hh_1h_2h_3\ldots\) and by assumption contains the factor \(\lambda\) only once, we cannot have \(h_1=\lambda\) when \(h=\lambda\), and we have the result \Sp{that if \(\varphi(\alpha)\) is one of the ideal numbers belonging to the exponent \(\lambda\), the \(\lambda\) ideal numbers}
\[1, \varphi(\alpha), \varphi(\alpha)^2, \varphi(\alpha)^3 \ldots \varphi(\alpha)^{\lambda-1}\]
\Sp{exhaust all the classes of those ideal numbers whose \(\lambda\)th powers become actual.}

\Head{\SecMark{25-s4b}{§ 4}§. 4.}
I now start from the expression for the index of the unit \(E_n(\alpha)\) that I gave in the paper Über die Ergänzungssätze zu den allgemeinen Reciprocitätsgesetzen, Crelle's Journal, vol. 44, p. \Go{en-f-K40-103}{103}:
\[\operatorname{Ind.} E_n(\alpha)\equiv\frac{\gamma^{2n}-1}{2(1+r^{\lambda-2n}-(r+1)^{\lambda-2n})}\cdot\frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}, \mo{\lambda}. \tag{A}\]
Here \(f(\alpha)\) is the ideal complex prime to which the symbol \(\operatorname{Ind.}\) refers, and \(\Psi_r(\alpha)\) is the complex number known from cyclotomy that contains \(\frac{\lambda-1}{2}\) of the prime factors conjugate to \(f(\alpha)\) and is represented as their product as follows:
\[\Psi_r(\alpha)=\pm\alpha^{k}\prod f(\alpha^{\gamma^h}).\]
The product is to be taken over all those values of \(h\) in the sequence \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\) for which
\[\gamma_{\mu-h}+\gamma_{\mu-h+\operatorname{ind} r}>\lambda,\]
where \(\gamma_{\varkappa}\) denotes the least positive number congruent to \(\gamma^{\varkappa}\) for the modulus \(\lambda\), \(\mu\) here as throughout stands for \(\frac{\lambda-1}{2}\), \(\gamma\) is a primitive root of the prime \(\lambda\), and the index \(\operatorname{ind.}\) is to be taken for the modulus \(\lambda\). In the place cited I derived from this formula the expression
\[\operatorname{Ind.} E_n(\alpha)\equiv\frac{(-1)^{n}(\gamma^{2n}-1)B_n}{4nh}\frac{d_0^{\lambda-2n} l(f(e^{v})^{h})}{dv^{\lambda-2n}}, \mo{\lambda},\]
on the assumption that the exponent \(h\) of the power to \NFolio{K48}{54}which \(f(\alpha)\) must be raised to become actual is not divisible by \(\lambda\). For the present purpose, however, we are concerned precisely with ideal numbers whose exponent is divisible by \(\lambda\), so the corresponding expression for \(\operatorname{Ind.} E_n(\alpha)\) must here be derived from the one above by a different method.

First, in place of the \((\lambda-2n)\)th derivative in formula (\(A\)) I will take the \((\lambda-2n)\lambda\)th derivative, which is congruent to it for the modulus \(\lambda\). Further, if we put the class number in the form \(H=H_1\lambda\), where \(H_1\) is not itself divisible by \(\lambda\), then the \(H_1\lambda\)th power of every ideal number is an actual complex number. Thus if we put
\[f(\alpha)^{H_1\lambda}=F(\alpha),\]
then \(F(\alpha)\) is \Sp{actual}, and we have
\[\Psi_r(\alpha)^{H_1\lambda}=\pm\prod F(\alpha^{\gamma^h}),\]
and hence also
\[H_1\lambda\frac{d_0^{(\lambda-2n)\lambda} l\Psi_r(e^{v})}{dv^{(\lambda-2n)\lambda}}\equiv\sum\frac{d_0^{(\lambda-2n)\lambda} l F(e^{v\gamma^h})}{dv^{(\lambda-2n)\lambda}}, \mon{\lambda^2},\]
where the sum \(\sum\) is to be taken over the same values of \(h\) indicated above as the product \(\prod\). For in general, for all values of \(m\) not divisible by \(\lambda-1\), we have
\[\frac{d_0^{m\lambda^r} l\varphi(e^{v})}{dv^{m\lambda^r}}\equiv\frac{d_0^{m\lambda^r} l\varphi_1(e^{v})}{dv^{m\lambda^r}}, \mo{\lambda^{r+1}}\]
if \(\varphi(\alpha)=\varphi_1(\alpha)\), or even if we merely have \(\varphi(\alpha)\equiv\varphi_1(\alpha), \mo{\lambda^{r+1}}\). Now if we multiply congruence (\(A\)) by \(H_1\lambda\) and transform the derivative of the logarithm of \(\Psi_r(e^{v})\) in it as indicated here, replacing at the same time
\[\frac{d_0^{(\lambda-2n)\lambda} l F(e^{v\gamma^h})}{dv^{(\lambda-2n)\lambda}} \text{ with } \gamma^{(\lambda-2n)\lambda h}\frac{d_0^{(\lambda-2n)\lambda} l F(e^{v})}{dv^{(\lambda-2n)\lambda}},\]
which is exactly equal to it, we get the congruence
\[H_1\lambda \operatorname{Ind} E_n(\alpha)\equiv\frac{\gamma^{2n}-1}{2(1+r^{\lambda-2n}-(r+1)^{\lambda-2n})}\cdot\frac{d_0^{(\lambda-2n)\lambda} l F(e^{v})}{dv^{(\lambda-2n)\lambda}}\cdot\sum\gamma^{(\lambda-2n)\lambda h}\]
for the modulus \(\lambda^2\). It remains to find the sum on the right-hand side of this congruence, which extends over all those values of \(h\) in \NFolio{K48}{55}the sequence \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\) for which \(\gamma_{\mu-h}+\gamma_{\mu-h+\operatorname{ind} r}>\lambda\). It is very easy to see that the expression
\[\frac{1}{\lambda}(\gamma_{\mu-h}+\gamma_{\mu-h+\operatorname{ind} r}-\gamma_{\mu-h+\operatorname{ind}(r+1)})\]
takes only the two values \(1\) and \(0\): the value \(1\) when the inequality is satisfied, and the value \(0\) when it is not (cf. Crelle's Journal, vol. 44, p. \Go{en-f-K40-104}{104}). Hence we have
\[\sum\gamma^{(\lambda-2n)\lambda h}=\sum\limits_{0}^{\lambda-2}{}_{h}\frac{1}{\lambda}(\gamma_{\mu-h}+\gamma_{\mu-h+\operatorname{ind} r}-\gamma_{\mu-h+\operatorname{ind}(r+1)})\gamma^{(\lambda-2n)\lambda h}.\]
To find this sum more easily, now that it has been transformed into a sum over all values \(h=0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\), I replace \(\gamma^{(\lambda-2n)\lambda h}\) by \(\gamma^{(\lambda-2n)\lambda^2 h}\), which changes nothing for the modulus \(\lambda^2\). I then multiply by \(\lambda\) and so have the following congruence:
\[\begin{gathered} \lambda\sum\gamma^{(\lambda-2n)\lambda h}\equiv\sum\limits_{0}^{\lambda-2}{}_{h}\gamma_{\mu-h}\gamma^{(\lambda-2n)\lambda^2 h}+\sum\limits_{0}^{\lambda-2}{}_{h}\gamma_{\mu-h+\operatorname{ind} r}\gamma^{(\lambda-2n)\lambda^2 h} \\ -\sum\limits_{0}^{\lambda-2}{}_{h}\gamma_{\mu-h+\operatorname{ind}(r+1)}\gamma^{(\lambda-2n)\lambda^2 h}, \mo{\lambda^3}. \end{gathered}\]
Of the three sums on the right-hand side of this congruence it is enough to consider only the second, since the first comes from it by taking \(r=1\) and the third by replacing \(r\) by \(r+1\). In this second sum I put
\[\gamma_{\mu-h+\operatorname{ind} r}=k,\]
so that as \(h\) runs through all the values \(h=0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\), \(k\) takes all the values \(k=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\). Further, we have
\[\gamma^{\mu-h+\operatorname{ind} r}\equiv k \text{ so } \gamma^{h}\equiv -\frac{r}{k}, \mo{\lambda},\]
from which the usual rules give
\[\gamma^{(\lambda-2n)\lambda^2 h}\equiv -\frac{r^{(\lambda-2n)\lambda^2}}{k^{(\lambda-2n)\lambda^2}}, \mon{\lambda^3},\]
and since \(k^{(\lambda-1)\lambda^2}\equiv 1, \mo{\lambda^3}\), we have
\[\gamma^{(\lambda-2n)\lambda^2 h}\equiv -r^{(\lambda-2n)\lambda^2}k^{(2n-1)\lambda^2}, \mo{\lambda^3}.\]
Thus we have
\[\sum\limits_{0}^{\lambda-2}{}_{h}\gamma_{\mu-h+\operatorname{ind} r}\gamma^{(\lambda-2n)\lambda^2 h}\equiv -r^{(\lambda-2n)\lambda^2}\sum\limits_{1}^{\lambda-1}{}_{k}k^{(2n-1)\lambda^2+1}, \mo{\lambda^3},\]
\NFolio{K48}{56}and therefore, if we set \(r=1\) and add on the one hand, and replace \(r\) by \(r+1\) and subtract on the other, we have
\[\lambda\sum\gamma^{(\lambda-2n)\lambda h}\equiv -\left(1+r^{(\lambda-2n)\lambda^2}-(r+1)^{(\lambda-2n)\lambda^2}\right)\sum\limits_{1}^{\lambda-1}{}_{k}k^{(2n-1)\lambda^2+1}, \mo{\lambda^3}.\]
From the familiar expressions for the sums of powers of the natural numbers, whose coefficients contain the Bernoulli numbers, we now have
\[\sum\limits_{1}^{\lambda-1}{}_{k}k^{(2n-1)\lambda^2+1}\equiv(-1)^{n+1}B_{\frac{(2n-1)\lambda^2+1}{2}}\cdot\lambda, \mo{\lambda^3}.\]
Substituting the value we have found and dividing by \(\lambda\) gives the congruence
\[\sum\gamma^{(\lambda-2n)\lambda h}\equiv(1+r^{(\lambda-2n)\lambda}-(r+1)^{(\lambda-2n)\lambda})(-1)^{n}B_{\frac{(2n-1)\lambda^2+1}{2}}, \mo{\lambda^2}.\]
If, for brevity, we also put
\[1+r^{(\lambda-2n)\lambda^2}-(r+1)^{(\lambda-2n)\lambda^2}=R', 1+r^{\lambda-2n}-(r+1)^{\lambda-2n}=R,\]
the expression above for \(H_1\lambda \operatorname{Ind.} E_n(\alpha)\) takes the following form:
\[H_1\lambda \operatorname{Ind} E_n(\alpha)\equiv\frac{(-1)^{n}(\gamma^{2n}-1)R'}{2R}\cdot B_{\frac{(2n-1)\lambda^2+1}{2}}\cdot\frac{d_0^{(\lambda-2n)\lambda} l F(e^{v})}{dv^{(\lambda-2n)\lambda}}, \mo{\lambda^2}.\]
The Bernoulli number in this expression can be reduced further to one with a smaller subscript by means of the congruence
\[\frac{B_m}{m}\equiv\frac{(-1)^{s\mu}B_{m+s\lambda\mu}}{m+s\lambda\mu}, \mo{\lambda^2},\]
which follows easily from the two congruences
\[\begin{gathered} \frac{B_m}{m}\equiv(-1)^{\mu}\frac{B_{m+\mu}}{m+\mu} \mo{\lambda} \\ \frac{B_m}{m}-(-1)^{\mu}\frac{2B_{m+\mu}}{m+\mu}+\frac{B_{m+2\mu}}{m+2\mu}\equiv 0 \mo{\lambda^2} \end{gathered}\]
that I derived in my paper Über eine allgemeine Eigenschaft der Entwickelungs-Coefficienten einer bestimmten Gattung analytischer Funktionen (Crelle's Journal, vol. 41, p. \Go{en-f-K38-371}{371}), and holds for all values of \(m\) greater than \(1\) and not divisible by \(\mu\), and for all positive values of \(s\). For if we put \(m=\frac{(2n-1)\lambda+1}{2}=n\lambda-\mu\) and \(s=2n-1\), we have
\[B_{\frac{(2n-1)\lambda^2+1}{2}}\equiv\frac{(-1)^{\mu}B_{n\lambda-\mu}}{2(n\lambda-\mu)}, \mo{\lambda^2}.\]
\NFolio{K48}{57}For the particular value \(n=\nu\), where \(B_{\nu}\equiv 0 \mo{\lambda}\) and hence also \(B_{n\lambda-\mu}\equiv 0, \mo{\lambda}\), we have more simply
\[B_{\frac{(2\nu-1)\lambda^2+1}{2}}\equiv(-1)^{\mu}B_{\nu\lambda-\mu}, \mo{\lambda^2}.\]
Now if in the expression for \(H_1\lambda \operatorname{Ind.} E_n(\alpha)\) we give \(n\) the particular value \(n=\nu\), we can cancel the common factor \(\lambda\), since the Bernoulli number on the other side of the congruence is divisible by \(\lambda\), and so we have
\[H_1 \operatorname{Ind} E_{\nu}(\alpha)\equiv\frac{(-1)^{\nu+\mu}(\gamma^{2\nu}-1)R'}{2R}\cdot\frac{B_{\nu\lambda-\mu}}{\lambda}\frac{d_0^{(\lambda-2\nu)\lambda} l F(e^{v})}{dv^{(\lambda-2\nu)\lambda}}, \mo{\lambda}.\]
If we further note that \(R'\equiv R, \mo{\lambda}\), and that
\[\frac{d_0^{(\lambda-2\nu)\lambda} l F(e^{v})}{dv^{(\lambda-2\nu)\lambda}}\equiv\frac{d_0^{\lambda-2\nu} l F(e^{v})}{dv^{\lambda-2\nu}}, \mon{\lambda},\]
we finally have
\[\operatorname{Ind} E_{\nu}(\alpha)\equiv\frac{(-1)^{\nu+\mu}(\gamma^{2\nu}-1)B_{\nu\lambda-\mu}}{2H_1\lambda}\cdot\frac{d_0^{\lambda-2\nu} l F(e^{v})}{dv^{\lambda-2\nu}}, \text{ mod., } \lambda,\]
where \(F(\alpha)=f(\alpha)^{H_1\lambda}\) and \(f(\alpha)\) is the complex prime with respect to which the index is taken.

\Head{\SecMark{25-s5}{§ 5}§. 5.}
I will now generalize the formula for \(\operatorname{Ind} E_{\nu}(\alpha)\) derived in the preceding section so that the ideal complex number \(f(\alpha)\) to which the symbol \(\operatorname{Ind.}\) refers, and from whose \(H_1\lambda\)th power \(F(\alpha)\) we form the derivative of the logarithm, need no longer be a complex \Sp{prime}; a \Sp{composite} complex number may take its place. The extension of the meaning of the symbol \(\operatorname{Ind.}\) that I will use for this purpose agrees in essence with \Name{Jacobi}'s extension of the Legendre symbol for quadratic residues. In fact, when using the symbol corresponding to Legendre's \(\left(\frac{p}{q}\right)\) in the present case, which concerns \(\lambda\)th power residues, we have, if \(f(\alpha)\) is a complex prime and \(\Phi(\alpha)\) is an actual complex number not divisible by \(f(\alpha)\),
\[\begin{gathered} \Phi(\alpha)^{\frac{1}{\lambda}(Nf(\alpha)-1)}\equiv\alpha^{i}, \mo{f(\alpha)} \\ \alpha^{i}=\left(\frac{\Phi(\alpha)}{f(\alpha)}\right) \text{ and } i\equiv\operatorname{Ind} \Phi(\alpha), \mo{\lambda}. \end{gathered}\]

\NFolio{K48}{58}Now let \(\varphi(\alpha)\) be a composite complex number formed from the prime factors \(f(\alpha)\), \(f_1(\alpha)\), \(f_2(\alpha)\) \(\ldots\), some of which may be the same, so that \(\varphi(\alpha)=f(\alpha)\) \(f_1(\alpha)\) \(f_2(\alpha)\) \(\ldots\). Then the Legendre symbol for the composite modulus \(\varphi(\alpha)\) is to be defined by the equation
\[\left(\frac{\Phi(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\Phi(\alpha)}{f(\alpha)}\right)\cdot\left(\frac{\Phi(\alpha)}{f_1(\alpha)}\right)\cdot\left(\frac{\Phi(\alpha)}{f_2(\alpha)}\right)\ldots.\]
Thus the index \(\operatorname{Ind} \Phi(\alpha)\) with respect to the composite number \(\varphi(\alpha)\) is simply the sum of the indices taken with respect to all the prime factors of \(\varphi(\alpha)\).

If in the formula for \(\operatorname{Ind} E_{\nu}(\alpha)\) we replace \(f(\alpha)\) in turn by \(f_1(\alpha)\), \(f_2(\alpha)\), etc., where \(f(\alpha)\), \(f_1(\alpha)\), \(f_2(\alpha)\) \(\ldots\) are the prime factors of \(\varphi(\alpha)\), and add the resulting congruences, we have on one side the sum of the indices of \(E_{\nu}(\alpha)\) taken with respect to each of the prime factors of \(\varphi(\alpha)\), and so the index of \(E_{\nu}(\alpha)\) taken with respect to the composite complex number \(\varphi(\alpha)\). On the other side, in place of the logarithm \(lF(e^{v})\), where \(F(e^{v})=f(e^{v})^{H_1\lambda}\), we have the sum of the logarithms of \(f(e^{v})^{H_1\lambda}\), \(f_1(e^{v})^{H_1\lambda}\), \(f_2(e^{v})^{H_1\lambda}\) \(\ldots\), and so the logarithm of their product, that is, the logarithm of \(\varphi(e^{v})^{H_1\lambda}\). It follows that the formula
\[\operatorname{Ind} E_{\nu}(\alpha)\equiv\frac{(-1)^{\nu+\mu}(\gamma^{2\nu}-1)B_{\nu\lambda-\mu}}{2H_1\lambda}\cdot\frac{d_0^{\lambda-2\nu} l F(e^{v})}{dv^{\lambda-2\nu}}, \mo{\lambda}\]
still holds unchanged if \(F(\alpha)=\varphi(\alpha)^{H_1\lambda}\) and \(\varphi(\alpha)\) is a composite complex number with respect to which the index is to be taken.

As the first consequence of this generalized formula, I note \Sp{that if the complex number \(\varphi(\alpha)\) is actual, or even if it is only an ideal number belonging to an exponent not divisible by \(\lambda\), the corresponding index of the unit \(E_{\nu}(\alpha)\) is always congruent to zero for the modulus \(\lambda\)}, or, what amounts to the same thing, that for all such complex numbers \(\varphi(\alpha)\) we have
\[\left(\frac{E_{\nu}(\alpha)}{\varphi(\alpha)}\right)=1.\]
Indeed, if \(\varphi(\alpha)^{h}\) is \Sp{actual} and \(h\) is a divisor of \(H_1\), and hence not divisible by \(\lambda\), and we put \(H_1=hh_1\), then we have \NFolio{K48}{59}\[\varphi(\alpha)^{H_1\lambda}=(\varphi(\alpha)^{h})^{h_1\lambda},\]
and so also
\[lF(e^{v})=h_1\lambda l(\varphi(e^{v})^{h}),\]
and therefore
\[\frac{d_0^{\lambda-2\nu} l F(e^{v})}{dv^{\lambda-2\nu}}\equiv 0 \text{ and } \operatorname{Ind} E_{\nu}(\alpha)\equiv 0, \mo{\lambda}.\]

It follows further \Sp{that if \(\varphi(\alpha)\) and \(\varphi_1(\alpha)\) are two equivalent ideal numbers, the indices of the unit \(E_{\nu}(\alpha)\) taken with respect to the one and the other are equal,} or, what amounts to the same thing, that if \(\varphi(\alpha)\) is equivalent to \(\varphi_1(\alpha)\), then also
\[\left(\frac{E_{\nu}(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{E_{\nu}(\alpha)}{\varphi_1(\alpha)}\right).\]
For if \(\varphi(\alpha)\) and \(\varphi_1(\alpha)\) are equivalent, there is an ideal multiplier, \(M(\alpha)\), that makes both of them \Sp{actual} complex numbers, so that \(M(\alpha)\varphi(\alpha)\) and \(M(\alpha)\varphi_1(\alpha)\) are actual complex numbers. For these we therefore have
\[\left(\frac{E_{\nu}(\alpha)}{M(\alpha)\varphi(\alpha)}\right)=1 \text{ and } \left(\frac{E_{\nu}(\alpha)}{M(\alpha)\varphi_1(\alpha)}\right)=1,\]
and hence, by the definition of this symbol for composite moduli, also
\[\left(\frac{E_{\nu}(\alpha)}{M(\alpha)}\right)\left(\frac{E_{\nu}(\alpha)}{\varphi(\alpha)}\right)=1, \quad \left(\frac{E_{\nu}(\alpha)}{M(\alpha)}\right)\left(\frac{E_{\nu}(\alpha)}{\varphi_1(\alpha)}\right)=1,\]
from which
\[\left(\frac{E_{\nu}(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{E_{\nu}(\alpha)}{\varphi_1(\alpha)}\right)\]
follows immediately, which was to be proved.

\Head{\SecMark{25-s6}{§ 6}§. 6.}
By the second general assumption of \Go{en-25-s1}{§ 1}, there is some complex modulus with respect to which \(E_{\nu}(\alpha)\) is not a \(\lambda\)th power residue, so that \(\operatorname{Ind} E_{\nu}(\alpha)\) is not \(\equiv 0\) either. If we denote such a modulus by \(\chi(\alpha)\), we have
\[\left(\frac{E_{\nu}(\alpha)}{\chi(\alpha)}\right)=\alpha^{i}, \text{ where } i \text{ not } \equiv 0, \mo{\lambda}.\]
By the first of the theorems proved in \Go{en-25-s5}{§ 5}, this ideal complex number \(\chi(\alpha)\) must moreover belong to an exponent divisible by \(\lambda\). If we take it to be \(h\lambda\), then \(h\) is not divisible by \(\lambda\), because \(h\lambda\) must be \NFolio{K48}{60}a divisor of the class number \(H\), which by the assumptions of \Go{en-25-s1}{§ 1} contains the factor \(\lambda\) only once. Since the ideal number \(\chi(\alpha)\) belongs to the exponent \(h\lambda\), \(\chi(\alpha)^{h}\) must belong to the exponent \(\lambda\). So if we put \(\varphi(\alpha)=\chi(\alpha)^{h}\), we have
\[\left(\frac{E_{\nu}(\alpha)}{\chi(\alpha)^{h}}\right)=\left(\frac{E_{\nu}(\alpha)}{\varphi(\alpha)}\right)=\alpha^{hi}\]
and
\[\left(\frac{E_{\nu}(\alpha)}{\varphi(\alpha)^{m}}\right)=\alpha^{him}, \operatorname{Ind} E_{\nu}(\alpha)\equiv him, \mo{\lambda},\]
where the index is to be taken with respect to the modulus \(\varphi(\alpha)^{m}\), and \(m\) can take any integer value. Now if \(f(\alpha)\) is any complex number whose \(\lambda\)th power is actual, then by the theorem proved in \Go{en-25-s3}{§ 3} it is equivalent to one of the \(\lambda\) ideal numbers
\[1, \varphi(\alpha), \varphi(\alpha)^{2}, \varphi(\alpha)^{3}, \ldots \varphi(\alpha)^{\lambda-1}.\]
So let \(f(\alpha)\) be equivalent to \(\varphi(\alpha)^{m}\). Then by the second theorem of \Go{en-25-s5}{§ 5} we have
\[\left(\frac{E_{\nu}(\alpha)}{f(\alpha)}\right)=\left(\frac{E_{\nu}(\alpha)}{\varphi(\alpha)^{m}}\right),\]
and hence also
\[\left(\frac{E_{\nu}(\alpha)}{f(\alpha)}\right)=\alpha^{him} \text{ or } \operatorname{Ind} E_{\nu}(\alpha)\equiv him, \mo{\lambda},\]
where the index is to be taken with respect to the modulus \(f(\alpha)\). Since \(hi\) is not divisible by \(\lambda\), this index of \(E_{\nu}(\alpha)\) is necessarily congruent to zero or not according as \(m\) is congruent to zero or not, a condition that, since \(f(\alpha)\) is equivalent to \(\varphi(\alpha)^{m}\) and \(\varphi(\alpha)\) belongs to the exponent \(\lambda\), can also be stated this way: according as \(f(\alpha)\) is an \Sp{actual} or an \Sp{ideal} complex number. If we now use the expression for the index of \(E_{\nu}(\alpha)\) given in \Go{en-25-s5}{§ 5}, which in the case where \(f(\alpha)^{\lambda}=F(\alpha)\) is an actual complex number can be written as follows:
\[\operatorname{Ind} E_{\nu}(\alpha)\equiv \frac{(-1)^{\nu+\mu}(\gamma^{2\nu}-1)B_{\nu\lambda-\mu}}{2\lambda}\cdot\frac{d_0^{\lambda-2\nu} l F(e^{v})}{dv^{\lambda-2\nu}}, \mo{\lambda},\]
and note that the first factor on the right-hand side, which is quite independent of the modulus \(f(\alpha)\), cannot be congruent to zero \(\mo{\lambda}\), since otherwise we would have \(\operatorname{Ind} E_{\nu}(\alpha)\equiv 0, \mo{\lambda}\) for every modulus, contrary to the second assumption of \Go{en-25-s1}{§ 1}, then we see that \(\operatorname{Ind} E_{\nu}(\alpha)\) is congruent to zero or not, \(\mo{\lambda}\), according as the derivative \NFolio{K48}{61}\(\frac{d_0^{\lambda-2\nu} l F(e^{v})}{dv^{\lambda-2\nu}}\) is congruent to zero or not for the modulus \(\lambda\). If we finally compare this necessary and sufficient condition for \(\operatorname{Ind} E_{\nu}(\alpha)\equiv 0, \mo{\lambda}\) with the other one, we have the criterion we were looking for, by which we can decide whether a complex number whose \(\lambda\)th power is actual is itself actual or ideal. The criterion is as follows:

\Sp{If the \(\lambda\)th power of a complex number, \(f(\alpha)^{\lambda}=F(\alpha)\), is an actual complex number, and \(\nu\) is the number for which \(B_{\nu}\equiv 0, \mo{\lambda}\), then \(f(\alpha)\) is itself an actual complex number if}
\[\frac{d_0^{\lambda-2\nu} l F(e^{v})}{dv^{\lambda-2\nu}}\equiv 0, \mo{\lambda},\]
\Sp{and \(f(\alpha)\) is an ideal complex number if}
\[\frac{d_0^{\lambda-2\nu} l F(e^{v})}{dv^{\lambda-2\nu}} \text{ \Sp{not} } \equiv 0, \mo{\lambda}.\]

In the particular case where \(f(\alpha)\), and hence also \(F(\alpha)\), is a complex number containing only the periods of two terms \(\alpha+\alpha^{-1}\), \(\alpha^{\gamma}+\alpha^{-\gamma}\), \(\ldots\), so that \(F(\alpha)=F(\alpha^{-1})\), every odd derivative of \(l F(e^{v})\) at \(v=0\) must be congruent to zero, and so must the \((\lambda-2\nu)\)th derivative. We therefore have the following addendum:

\Sp{If the \(\lambda\)th power of a complex number containing only the periods of two terms \(\alpha+\alpha^{-1}\), \(\alpha^{\gamma}+\alpha^{-\gamma}\), \(\ldots\) is an actual complex number, then this complex number itself can only be actual.}

\Head{\SecMark{25-s7}{§ 7}§. 7.}
Now that all the theorems that will be used in the further proof of Fermat's theorem have been developed above, I turn to the proof itself and first show that the equation
\[x^{\lambda}+y^{\lambda}+z^{\lambda}=0,\]
where \(x\), \(y\), \(z\) are non-complex integers that are to be free of any common factor, cannot hold, even in the present case where one of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers is congruent to zero for the modulus \(\lambda\), unless one of the three numbers \(x\), \(y\), \(z\) is \NFolio{K48}{62}divisible by \(\lambda\). Let us therefore begin by assuming that none of the three numbers \(x\), \(y\), \(z\) is divisible by \(\lambda\).

If we decompose \(x^{\lambda}+y^{\lambda}\) into its \(\lambda\) factors of the first degree, we have
\[(x+y)(x+\alpha y)(x+\alpha^{2}y)\ldots(x+\alpha^{\lambda-1}y)=-z^{\lambda}.\]
For this product of \(\lambda\) complex factors, which as one easily sees cannot have any factors in common, to equal a \(\lambda\)th power, each individual factor must itself be a \(\lambda\)th power of a complex number, possibly multiplied by a complex unit. Thus we have
\[x+\alpha y=\varepsilon(\alpha)f(\alpha)^{\lambda},\]
where \(\varepsilon(\alpha)\) is a unit and \(f(\alpha)\) is a complex number, which may be ideal but whose \(\lambda\)th power must be actual. If we replace \(\alpha\) by \(\alpha^{\gamma^{h}}\), we also have
\[x+\alpha^{\gamma^{h}}y=\varepsilon(\alpha^{\gamma^{h}})f(\alpha^{\gamma^{h}})^{\lambda}.\]

I now give \(h\) all those values among \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\) for which
\[\gamma_{\mu-h}+\gamma_{\mu-h+\operatorname{ind} r}>\lambda\]
and form the product corresponding to the product treated in \Go{en-25-s4b}{§ 4}. Then
\[\prod(x+\alpha^{\gamma^{h}}y)=\prod\varepsilon(\alpha^{\gamma^{h}})\left(\prod f(\alpha^{\gamma^{h}})\right)^{\lambda}.\]
The product \(\prod f(\alpha^{\gamma^{h}})\), for all the indicated values of \(h\), has the remarkable property of always being an \Sp{actual} complex number, even if the complex number \(f(\alpha)\) from which it is formed is an arbitrary ideal number; see Crelle's Journal, vol. 35, p. \Go{en-f-K27-364}{364}. The product of the units \(\prod\varepsilon(\alpha^{\gamma^{h}})\), for the same values of \(h\), always gives one of the simple units \(\pm\alpha^{k}\). For, by the general property of all units according to which \(\varepsilon(\alpha)=\alpha^{s}\varepsilon(\alpha^{-1})\), and because exactly one of the two numbers \(h\) and \(\mu+h\) always satisfies the condition \(\gamma_{\mu-h}+\gamma_{\mu-h+\operatorname{ind} r}>\lambda\), it contains all the conjugate factors
\[\varepsilon(\alpha), \varepsilon(\alpha^{\gamma}), \varepsilon(\alpha^{\gamma^{2}})\ldots\varepsilon(\alpha^{\gamma^{\mu-1}}),\]
each just once, and these factors combine to give \(\pm 1\). So if we denote the \Sp{actual} complex number \(\prod f(\alpha^{\gamma^{h}})\) by \(\varphi(\alpha)\), we have \NFolio{K48}{63}\[\prod(x+\alpha^{\gamma^{h}}y)=\pm\alpha^{k}\varphi(\alpha)^{\lambda}.\]
If we now put \(e^{v}\) in place of \(\alpha\) and take the \((\lambda-2n)\)th derivative of the logarithm at \(v=0\), we have
\[\sum\frac{d_0^{\lambda-2n} l(x+e^{v\gamma^{h}}y)}{dv^{\lambda-2n}}\equiv 0, \mo{\lambda},\]
and hence
\[\frac{d_0^{\lambda-2n} l(x+e^{v}y)}{dv^{\lambda-2n}}\sum\gamma^{(\lambda-2n)h}\equiv 0, \mo{\lambda},\]
where the sum \(\sum\) is likewise to be taken over all those values of \(h\) in the sequence \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\) that satisfy the condition \(\gamma_{\mu-h}+\gamma_{\mu-h+\operatorname{ind} r}>\lambda\), and where \(n\) can take any of the values \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\). We now get the sum \(\sum\gamma^{(\lambda-2n)h}\) immediately from the sum found above in \Go{en-25-s4b}{§ 4}:
\[\sum\gamma^{(\lambda-2n)\lambda h}\equiv(-1)^{n}\left(1+r^{(\lambda-2n)\lambda}-(r+1)^{(\lambda-2n)\lambda}\right)B_{\frac{(2n-1)\lambda^{2}+1}{2}} \mo{\lambda^{2}},\]
which for the simple modulus \(\lambda\) becomes
\[\sum\gamma^{(\lambda-2n)h}\equiv(-1)^{n}\left(1+r^{\lambda-2n}-(r+1)^{\lambda-2n}\right)\frac{B_{n}}{2n}, \mo{\lambda}.\]
I also derived this value of the sum directly in the paper Über die Ergänzungssätze zu den allgemeinen Reciprocitätsgesetzen in Crelle's Journal, vol. 44, p. \Go{en-f-K40-106}{106}. Since we can always choose the arbitrary number \(r\) so that \(1+r^{\lambda-2n}-(r+1)^{\lambda-2n}\) is not congruent to zero for the modulus \(\lambda\), this sum can be congruent to zero only in the one case in which the Bernoulli number \(B_{n}\) is congruent to zero, and so only for the one value \(n=\nu\). For all other values of \(n\) we necessarily have
\[\frac{d_0^{\lambda-2n} l(x+e^{v}y)}{dv^{\lambda-2n}}\equiv 0, \mo{\lambda}.\]
The numbers \(x\) and \(y\) must therefore satisfy all the \(\mu-2\) congruences given by this form for \(n=1\), \(2\), \(3\), \(\ldots\) \(\mu-1\), with \(n=\nu\) excluded, if \(x^{\lambda}+y^{\lambda}+z^{\lambda}=0\) is to hold without any of the numbers \(x\), \(y\), \(z\) being divisible by \(\lambda\). It is also clear that they must satisfy the corresponding congruences that we get from these by interchanging \(x\), \(y\), and \(z\).

For the present purpose it is enough to consider only the two largest values of \(n\), namely \(n=\mu-1=\frac{\lambda-3}{2}\) and \(n=\mu-2=\frac{\lambda-5}{2}\). \NFolio{K48}{64}They correspond to the congruences
\[\begin{gathered}\frac{d_0^{3} l(x+e^{v}y)}{dv^{3}}\equiv 0, \mo{\lambda}\\ \frac{d_0^{5} l(x+e^{v}y)}{dv^{5}}\equiv 0, \mo{\lambda}\end{gathered},\]
of which the first must hold except possibly in the one case where \(\nu=\mu-1\), and the second except when \(\nu=\mu-2\). Carrying out the indicated differentiations and setting \(v=0\) gives
\[\begin{aligned}\frac{d_0^{3} l(x+e^{v}y)}{dv^{3}}&=\frac{xy(x-y)}{(x+y)^{3}}\\ \frac{d_0^{5} l(x+e^{v}y)}{dv^{5}}&=\frac{xy(x-y)(x^{2}-10xy+y^{2})}{(x+y)^{5}}\end{aligned}.\]
Now if \(\nu\) is not equal to \(\mu-1\), we must have \(xy(x-y)\equiv 0\), and since \(x\) and \(y\) are not divisible by \(\lambda\), it follows that \(x\equiv y\); by interchanging \(y\) and \(z\) we get \(x\equiv z\) as well. But since the equation \(x^{\lambda}+y^{\lambda}+z^{\lambda}=0\) immediately gives the congruence \(x+y+z\equiv 0, \mo{\lambda}\), we have \(3x\equiv 0\), and also \(3y\equiv 0\), \(3z\equiv 0\), which is impossible except in the case \(\lambda=3\), which does not concern us here. We must therefore have \(\nu=\mu-1\); that is, the \(\frac{\lambda-3}{2}\)th Bernoulli number must be the one congruent to zero \(\mo{\lambda}\) if the equation \(x^{\lambda}+y^{\lambda}+z^{\lambda}=0\) is to hold without any of the numbers \(x\), \(y\), \(z\) being divisible by \(\lambda\). This is essentially the same condition that \Name{Cauchy} first found in the Compte rendu of 1847, \(2\)nd half-year, p. 181, and expressed by saying that the sum of the series \(1+2^{\lambda-4}+3^{\lambda-4}+\ldots\left(\frac{\lambda-1}{2}\right)^{\lambda-4}\) must be divisible by \(\lambda\).

Now if indeed \(\nu=\mu-1\), a case that may occur, we must call on the \(5\)th derivative, which must then be congruent to zero, since we cannot have both \(\nu=\mu-1\) and \(\nu=\mu-2\). This gives
\[(x-y)(x^{2}-10xy+y^{2})\equiv 0\]
and, if we interchange \(y\) and \(z\), also
\[(x-z)(x^{2}-10xz+z^{2})\equiv 0.\]

First, we cannot have \(x\equiv y\), for by the congruence \(x+y+z\equiv 0\) it would follow that \(z\equiv -2x\), and substituting this value of \(z\) in the second congruence would give \(3\cdot 25\cdot x^{3}\equiv 0\), \NFolio{K48}{65}which is impossible if we exclude the two cases \(\lambda=3\) and \(\lambda=5\), which are not at issue here.

For exactly the same reason we cannot have \(x\equiv z\) either. So only the one case remains in which
\[x^{2}-10xy+y^{2}\equiv 0 \text{ and } x^{2}-10xz+z^{2}\equiv 0.\]
The second of these congruences, if we eliminate \(z\) by means of the congruence \(x+y+z\equiv 0\), gives
\[12x^{2}+12xy+y^{2}\equiv 0,\]
and if we subtract the first congruence from this one, we have \(11x^{2}+22xy\equiv 0\), and thus \(11x(x+2y)\equiv 0\). Leaving aside the case \(\lambda=11\), which likewise does not concern us here, we must have \(x\equiv -2y\), and substituting this value of \(x\) in \(x^{2}-10xy+y^{2}\equiv 0\) gives \(25\cdot y^{2}\equiv 0\), which is likewise impossible. Thus the necessary conditions for \(x^{\lambda}+y^{\lambda}+z^{\lambda}=0\) to hold without any of the numbers \(x\), \(y\), \(z\) being divisible by \(\lambda\) can never be met when only one of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers is congruent to zero for the modulus \(\lambda\). It therefore remains only to discuss the case where one of the three numbers \(x\), \(y\), \(z\) is divisible by \(\lambda\).

\Head{\SecMark{25-s8}{§ 8}§. 8.}
Instead of the equation
\[x^{\lambda}+y^{\lambda}+z^{\lambda}=0,\]
in which one of the numbers \(x\), \(y\), \(z\) is now assumed to be divisible by \(\lambda\), so that we are to take \(z=\lambda^{k}z_{1}\), I base the investigation on a more general equation for complex numbers, namely the following:
\[U^{\lambda}+V^{\lambda}=E(\alpha)(2-\alpha-\alpha^{-1})^{m\lambda}W^{\lambda}.\]
In this equation the three numbers \(U\), \(V\), \(W\) are to be actual complex numbers, and in fact numbers containing not the individual roots of the equation \(\alpha^{\lambda}=1\), but only their periods of two terms \(\alpha+\alpha^{-1}\), \(\alpha^{2}+\alpha^{-2}\), etc., so that they remain unchanged when \(\alpha\) is replaced by \(\alpha^{-1}\). Further, \(E(\alpha)\) denotes an arbitrary unit, and \(2-\alpha-\alpha^{-1}=(1-\alpha)(1-\alpha^{-1})\), one of the \(\mu=\frac{\lambda-1}{2}\) equal factors of \(\lambda\), has taken the place of \(\lambda\). It is clear that the equation \(x^{\lambda}+y^{\lambda}+\lambda^{k\lambda}z_{1}^{\lambda}=0\) is included in this equation as a special case, namely when we take \(U=x\), \(V=y\), \(W=-z_{1}\) and \(m=k\mu\), and choose the unit \(E(\alpha)\) \NFolio{K48}{66}so that
\[E(\alpha)(2-\alpha-\alpha^{-1})^{k\mu\lambda}=\lambda^{k\lambda},\]
which we can always do, because \((2-\alpha-\alpha^{-1})^{\mu}\), apart from a unit, is equal to \(\lambda\). Further, of the three complex numbers \(U\), \(V\), and \(W\) we must assume that none is divisible by \(1-\alpha\), the prime factor of \(\lambda\), and of the number \(m\) that it is greater than one. The proof that this more general equation is impossible will therefore necessarily apply to the more special one as well.

Now if we decompose \(U^{\lambda}+V^{\lambda}\) into its factors of the first degree, we have
\[(U+V)(U+\alpha V)(U+\alpha^{2}V)\ldots(U+\alpha^{\lambda-1}V)=E(\alpha)(2-\alpha-\alpha^{-1})^{m\lambda}W^{\lambda}.\]
The \(\lambda\) factors of the form \(U+\alpha^{r}V\) all have the common factor \(1-\alpha\) in this case. For since their product contains this factor, at least one of the complex numbers \(U+\alpha^{r}V\) must contain it, and from the identity
\[U+\alpha^{r}V=U+\alpha^{s}V+(\alpha^{r}-\alpha^{s})V\]
we see that if \(U+\alpha^{r}V\) is divisible by \(1-\alpha\), every other number \(U+\alpha^{s}V\) must be divisible by \(1-\alpha\) as well. The factor \(1-\alpha\) is also \Sp{the greatest} common factor of all these complex numbers; for from the two identities
\[\begin{aligned}(U+\alpha^{r}V)-(U+\alpha^{s}V)&=(\alpha^{r}-\alpha^{s})V\\ \text{and } \alpha^{r}(U+\alpha^{s}V)-\alpha^{s}(U+\alpha^{r}V)&=(\alpha^{r}-\alpha^{s})U\end{aligned}\]
it follows at once that the greatest common factor of \(U+\alpha^{r}V\) and \(U+\alpha^{s}V\) must also be a common factor of \((\alpha^{r}-\alpha^{s})V\) and \((\alpha^{r}-\alpha^{s})U\), and, since \(U\) and \(V\) have no common factor, that \(\alpha^{r}-\alpha^{s}\), or what amounts to the same thing, \(1-\alpha\) is the greatest common factor. It follows easily, too, that only \Sp{one} of the complex numbers \(U+\alpha^{r}V\) can contain the factor \(1-\alpha\) \Sp{more than once}, and that it can only be the first, namely \(U+V\). For if we put
\[U+\alpha^{r}V\equiv 0, \mo{(1-\alpha)^{2}},\]
then on replacing \(\alpha\) by \(\alpha^{-1}\), with \(U\) and \(V\) unchanged and with the modulus \((1-\alpha^{-1})^{2}\) also the same as \((1-\alpha)^{2}\), we have
\[U+\alpha^{-r}V\equiv 0, \mo{(1-\alpha)^{2}};\]
the two congruences can hold together only for the one value \(r=0\). Now the product of all \(\lambda\) factors of the form \(U+\alpha^{r}V\) contains the factor \(2-\alpha-\alpha^{-1}\) exactly \(m\lambda\) times, and hence the factor \(1-\alpha\) exactly \(2m\lambda\) times, \NFolio{K48}{67}and apart from the first factor \(U+V\), all the remaining \(\lambda-1\) factors contain the factor \(1-\alpha\) only once each. It follows that \(U+V\) must contain the factor \(1-\alpha\) exactly \((2m\lambda-\lambda+1)\) times, or, what amounts to the same thing, the factor \(2-\alpha-\alpha^{-1}\) exactly \((m\lambda-\mu)\) times, where \(\mu=\frac{\lambda-1}{2}\). Now since, apart from the factors \(1-\alpha\) or \(2-\alpha-\alpha^{-1}\), the \(\lambda\) factors \(U+V\), \(U+\alpha V\), \(U+\alpha^{2}V\), \(\ldots\) are relatively prime, and since their product, if we also leave aside the unit \(E(\alpha)\), is a \(\lambda\)th power, each of them must be a \(\lambda\)th power multiplied by some unit. Thus, if in place of the factor \(1-\alpha\) contained in \(U+\alpha^{r}V\) we take the factor \(1-\alpha^{r}\), which differs from it only by a unit, we have
\[U+\alpha^{r}V=\varepsilon_{r}(\alpha)(1-\alpha^{r})\Theta_{r}(\alpha)^{\lambda} \tag{\(A\)}\]
for all values of \(r=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\), and
\[U+V=\varepsilon(\alpha)(2-\alpha-\alpha^{-1})^{m\lambda-\mu}T(\alpha)^{\lambda}, \tag{\(B\)}\]
where \(\varepsilon_{r}(\alpha)\) and \(\varepsilon(\alpha)\) are units, \(\Theta_{r}(\alpha)\) is a complex number containing the individual roots of the equation \(\alpha^{\lambda}=1\), while \(T(\alpha)\), since it remains unchanged when \(\alpha\) is replaced by \(\alpha^{-1}\), is a complex number containing only periods of two terms of these roots of unity.

Eliminating \(U\) from the two equations (\(A\)) and (\(B\)) gives the following expression for \(V\):
\[V=-\varepsilon_{r}(\alpha)\Theta_{r}(\alpha)^{\lambda}+\frac{\varepsilon(\alpha)(2-\alpha-\alpha^{-1})^{m\lambda-\mu}T(\alpha)^{\lambda}}{1-\alpha^{r}}.\]
If in this equation we replace \(\alpha\) by \(e^{v}\), where \(v\) is a variable, and take the \((\lambda-2\nu)\)th derivative of the logarithm at \(v=0\), we get
\[\frac{d_0^{\lambda-2\nu} l V(e^{v})}{dv^{\lambda-2\nu}}\equiv\frac{d_0^{\lambda-2\nu} l\varepsilon_{r}(e^{v})}{dv^{\lambda-2\nu}}+\frac{d_0^{\lambda-2\nu} l\left(\Theta_{r}(e^{v})^{\lambda}\right)}{dv^{\lambda-2\nu}}, \mo{\lambda}.\]
But since \(\lambda-2\nu\) is odd and \(V(\alpha)=V(\alpha^{-1})\), the \((\lambda-2\nu)\)th derivative of \(l V(e^{v})\) at \(v=0\) must be congruent to zero for the modulus \(\lambda\). This derivative of \(l\varepsilon_{r}(e^{v})\) must likewise be congruent to zero, by the general property of units according to which \(\varepsilon_{r}(\alpha)=\alpha^{k}\varepsilon_{r}(\alpha^{-1})\). So this congruence gives
\[\frac{d_0^{\lambda-2\nu} l\left(\Theta_{r}(e^{v})^{\lambda}\right)}{dv^{\lambda-2\nu}}\equiv 0, \mo{\lambda},\]
and by the criterion proved in \Go{en-25-s6}{§ 6} it follows that the complex number \(\Theta_{r}(\alpha)\), whose \(\lambda\)th power is actual, is itself an \Sp{actual} complex \NFolio{K48}{68}number. That the complex number \(T(\alpha)\), which contains only periods of two terms, is also an \Sp{actual} complex number follows immediately from the addendum at the end of \Go{en-25-s6}{§ 6}.

If we now replace \(\alpha\) by \(\alpha^{-1}\) in the expression found for \(V\), and note that the unit \(\varepsilon(\alpha)\) must remain unchanged, as can be seen immediately from equation (\(B\)), then comparing the changed expression for \(V\) with the unchanged one gives
\[\varepsilon_{r}(\alpha)\Theta_{r}(\alpha)^{\lambda}-\varepsilon_{r}(\alpha^{-1})\Theta_{r}(\alpha^{-1})^{\lambda}=\frac{\varepsilon(\alpha)(2-\alpha-\alpha^{-1})^{m\lambda-\mu}(1+\alpha^{r})T(\alpha)^{\lambda}}{1-\alpha^{r}}.\]
Since \(\Theta_{r}(\alpha)\) is an \Sp{actual} complex number, its \(\lambda\)th power is congruent to a non-complex integer for the modulus \(\lambda\). Let this integer be \(c\), so that \(\Theta_{r}(\alpha)^{\lambda}\equiv c\), and likewise \(\Theta_{r}(\alpha^{-1})^{\lambda}\equiv c\). If we turn this equation into a congruence for the modulus \(\lambda\), then, on canceling the common factor \(c\), which is not divisible by \(\lambda\), we have
\[\varepsilon_{r}(\alpha)-\varepsilon_{r}(\alpha^{-1})\equiv 0, \mo{\lambda},\]
from which the general property of all units, according to which \(\varepsilon_{r}(\alpha)=\alpha^{k}\varepsilon_{r}(\alpha^{-1})\), immediately gives
\[\varepsilon_{r}(\alpha)=\varepsilon_{r}(\alpha^{-1}).\]
Now if we divide the equation above by \(\varepsilon_{r}(\alpha)\) and use \(2-\alpha-\alpha^{-1}=\alpha^{-1}(1-\alpha)^{2}\), we have
\[\Theta_{r}(\alpha)^{\lambda}-\Theta_{r}(\alpha^{-1})^{\lambda}=\varepsilon'(\alpha)(1-\alpha)^{(2m-1)\lambda}T(\alpha)^{\lambda}, \tag{\(C\)}\]
where \(\varepsilon'(\alpha)\) is a unit. Since \(\Theta_{r}(\alpha)\) occurs in this equation, as in the preceding ones, only raised to the \(\lambda\)th power, it is still undetermined in that this complex number may be taken to carry as a factor any \(\lambda\)th root of unity, \(\alpha^{k}\). We are now to choose this root \(\alpha^{k}\) so that \(\Theta_{r}(\alpha)\) is congruent to a non-complex integer for the modulus \((1-\alpha)^{2}\) (cf. Liouville's Journal, vol. 16, p. \Go{en-f-K39-489}{489}). If we now decompose the left-hand side of equation (\(C\)) into its linear factors of the form \(\Theta_{r}(\alpha)-\alpha^{t}\Theta_{r}(\alpha^{-1})\), we can show as above that any two of these \(\lambda\) factors have \(1-\alpha\) as their greatest common factor, so that \(\lambda-1\) of them contain the factor \(1-\alpha\) \Sp{once} each, and only a single one can contain it more than once. It is easy to see that, by our stipulation that \(\Theta_{r}(\alpha)\) is to be congruent to a non-complex number for the modulus \((1-\alpha)^{2}\), this single factor is \(\Theta_{r}(\alpha)-\Theta_{r}(\alpha^{-1})\), \NFolio{K48}{69}and that, by equation (\(C\)), it contains the factor \(1-\alpha\) exactly \((2m-1)\lambda-\lambda+1=(2m-2)\lambda+1\) times. Finally, since the \(\lambda\) linear factors into which the left-hand side of equation (\(C\)) decomposes are relatively prime apart from the factors \(1-\alpha\), and their product is to be a \(\lambda\)th power, they must each equal a \(\lambda\)th power multiplied by a unit, and we have
\[\Theta_{r}(\alpha)-\alpha^{t}\Theta_{r}(\alpha^{-1})=\varepsilon_{t}''(\alpha)(1-\alpha^{t})P_{t}(\alpha)^{\lambda}\]
for \(t=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\) and
\[\Theta_{r}(\alpha)-\Theta_{r}(\alpha^{-1})=\varepsilon''(\alpha)(1-\alpha)^{(2m-2)\lambda+1}Q(\alpha)^{\lambda}.\]
Eliminating \(\Theta_{r}(\alpha^{-1})\) from these two equations and writing the result as a congruence for the modulus \((1-\alpha)^{(2m-2)\lambda}\), we have
\[\Theta_{r}(\alpha)\equiv\varepsilon_{t}''(\alpha)P_{t}(\alpha)^{\lambda}, \mo{(1-\alpha)^{(2m-2)\lambda}},\]
and when \(\alpha\) is replaced by \(\alpha^{-1}\), we have
\[\Theta_{r}(\alpha^{-1})\equiv\varepsilon_{t}''(\alpha^{-1})P_{t}(\alpha^{-1})^{\lambda}, \mo{(1-\alpha)^{(2m-2)\lambda}},\]
so that by multiplying these two congruences we have
\[\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1})\equiv\varepsilon_{t}''(\alpha)\varepsilon_{t}''(\alpha^{-1})\left(P_{t}(\alpha)P_{t}(\alpha^{-1})\right)^{\lambda}, \mo{(1-\alpha)^{(2m-2)\lambda}}.\]
Since \(m>1\), and hence \((1-\alpha)^{(2m-2)\lambda}\) is a multiple of \(\lambda\), this congruence can also be taken for the simpler modulus \(\lambda\). By the addendum at the end of \Go{en-25-s6}{§ 6}, the complex number \(P_{t}(\alpha)P_{t}(\alpha^{-1})\), whose \(\lambda\)th power is actual, is itself \Sp{actual}. If we now replace the root \(\alpha\) by the variable \(e^{v}\) and take the \(2\nu\)th derivative of the logarithm at \(v=0\), we first have, since \(P_{t}(\alpha)P_{t}(\alpha^{-1})\) is actual,
\[\frac{d_0^{2\nu} l\left(P_{t}(e^{v})P_{t}(e^{-v})\right)^{\lambda}}{dv^{2\nu}}\equiv\lambda\frac{d_0^{2\nu} l\left(P_{t}(e^{v})P_{t}(e^{-v})\right)}{dv^{2\nu}}\equiv 0, \mo{\lambda},\]
and hence
\[\frac{d_0^{2\nu} l\left(\Theta_{r}(e^{v})\Theta_{r}(e^{-v})\right)}{dv^{2\nu}}\equiv\frac{d_0^{2\nu} l\left(\varepsilon_{t}''(e^{v})\varepsilon_{t}''(e^{-v})\right)}{dv^{2\nu}}, \mo{\lambda}.\]
And since, by the second of the two theorems proved in \Go{en-25-s3}{§ 3}, the \(2\nu\)th derivative of the logarithm of any unit in which \(\alpha\) has been replaced by \(e^{v}\) is congruent to zero at \(v=0\) for the modulus \(\lambda\), we have
\[\frac{d_0^{2\nu} l\left(\Theta_{r}(e^{v})\Theta_{r}(e^{-v})\right)}{dv^{2\nu}}\equiv 0, \mo{\lambda}.\]
\NFolio{K48}{70}From this it follows at last, by the first of the theorems proved in \Go{en-25-s3}{§ 3}, \Sp{that the complex number \(\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1})\) can be made congruent to a non-complex integer for the modulus \(\lambda\) by multiplication by a suitable unit.}

Now that this point, which is important for the proof that follows, is settled, I return to the two equations (\(A\)) and (\(B\)). If we replace \(\alpha\) by \(\alpha^{-1}\) in equation (\(A\)) and multiply the resulting equation by the one left unchanged, we get
\[U^{2}+(\alpha^{r}+\alpha^{-r})UV+V^{2}=\varepsilon_{r}(\alpha)\varepsilon_{r}(\alpha^{-1})(2-\alpha^{r}-\alpha^{-r})\left(\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1})\right)^{\lambda}.\]
If we replace \(r\) by \(s\), we likewise have
\[U^{2}+(\alpha^{s}+\alpha^{-s})UV+V^{2}=\varepsilon_{s}(\alpha)\varepsilon_{s}(\alpha^{-1})(2-\alpha^{s}-\alpha^{-s})\left(\Theta_{s}(\alpha)\Theta_{s}(\alpha^{-1})\right)^{\lambda},\]
and if we square equation (\(B\)),
\[U^{2}+2UV+V^{2}=\varepsilon(\alpha)^{2}(2-\alpha-\alpha^{-1})^{2m\lambda-2\mu}T(\alpha)^{2\lambda}.\]
If we now eliminate the two quantities \(U^{2}+V^{2}\) and \(UV\) from these three equations, a few easy simplifications give
\[\begin{gathered}\varepsilon_{r}(\alpha)\varepsilon_{r}(\alpha^{-1})\left(\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1})\right)^{\lambda}-\varepsilon_{s}(\alpha)\varepsilon_{s}(\alpha^{-1})\left(\Theta_{s}(\alpha)\Theta_{s}(\alpha^{-1})\right)^{\lambda}=\\ \frac{\varepsilon(\alpha)^{2}(2-\alpha-\alpha^{-1})^{2m\lambda-2\mu}(\alpha^{r}+\alpha^{-r}-\alpha^{s}-\alpha^{-s})T(\alpha)^{2\lambda}}{(2-\alpha^{r}-\alpha^{-r})(2-\alpha^{s}-\alpha^{-s})}.\end{gathered}\]
Now, as we have shown, \(\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1})\) and hence also \(\Theta_{s}(\alpha)\Theta_{s}(\alpha^{-1})\) can be made congruent to non-complex numbers for the modulus \(\lambda\) by multiplication by suitable units; let \(A_{r}(\alpha)\) and \(A_{s}(\alpha)\) be these suitable units. If, further, for brevity we put
\[A_{r}(\alpha)\Theta_{r}(\alpha)\Theta_{r}(\alpha^{-1})=T_{r}(\alpha), A_{s}(\alpha)\Theta_{s}(\alpha)\Theta_{s}(\alpha^{-1})=T_{s}(\alpha)\]
and
\[\frac{\varepsilon_{r}(\alpha)\varepsilon_{r}(\alpha^{-1})}{A_{r}(\alpha)^{\lambda}}=\mathfrak{e}_{r}(\alpha), \frac{\varepsilon_{s}(\alpha)\varepsilon_{s}(\alpha^{-1})}{A_{s}(\alpha)^{\lambda}}=\mathfrak{e}_{s}(\alpha),\]
the equation we found takes the following form:
\[\mathfrak{e}_{r}(\alpha)T_{r}(\alpha)^{\lambda}-\mathfrak{e}_{s}(\alpha)T_{s}(\alpha)^{\lambda}=\frac{\varepsilon(\alpha)^{2}(2-\alpha-\alpha^{-1})^{2m\lambda-2\mu}(\alpha^{r}+\alpha^{-r}-\alpha^{s}-\alpha^{-s})T(\alpha)^{2\lambda}}{(2-\alpha^{r}-\alpha^{-r})(2-\alpha^{s}-\alpha^{-s})}.\]
On the right-hand side of this equation the multiplier of \(T(\alpha)^{2\lambda}\) contains the factor \(2-\alpha-\alpha^{-1}\) exactly \((2m\lambda-2\mu-1)\) times, or, since \(2\mu+1=\lambda\), exactly \((2m-1)\lambda\) times, for \(\alpha^{r}+\alpha^{-r}-\alpha^{s}-\alpha^{-s}\), as well as \(2-\alpha^{r}-\alpha^{-r}\) and \(2-\alpha^{s}-\alpha^{-s}\), each contains this factor \(2-\alpha-\alpha^{-1}\) once. Apart from that this expression contains only units. Thus if we divide \NFolio{K48}{71}by the unit \(\mathfrak{e}_{r}(\alpha)\), we can also write the same equation as follows:
\[T_{r}(\alpha)^{\lambda}-\frac{\mathfrak{e}_{s}(\alpha)}{\mathfrak{e}_{r}(\alpha)}T_{s}(\alpha)^{\lambda}=E_{1}(\alpha)(2-\alpha-\alpha^{-1})^{(2m-1)\lambda}T(\alpha)^{2\lambda}.\]
Turning this equation into a congruence for the modulus \(\lambda^{2}\) gives
\[T_{r}(\alpha)^{\lambda}\equiv\frac{\mathfrak{e}_{s}(\alpha)}{\mathfrak{e}_{r}(\alpha)}T_{s}(\alpha)^{\lambda}, \mo{\lambda^{2}}.\]
Now, as shown above, \(T_{r}(\alpha)\) is congruent to a non-complex integer for the modulus \(\lambda\), so that \(T_{r}(\alpha)^{\lambda}\) must be congruent to a non-complex number for the modulus \(\lambda^{2}\). Let this non-complex number be \(a\), and let \(b\) be the corresponding number to which \(T_{s}(\alpha)^{\lambda}\) must be congruent for the modulus \(\lambda^{2}\). Then we have
\[a\equiv\frac{\mathfrak{e}_{s}(\alpha)}{\mathfrak{e}_{r}(\alpha)}b, \mo{\lambda^{2}},\]
so the unit \(\frac{\mathfrak{e}_{s}(\alpha)}{\mathfrak{e}_{r}(\alpha)}\) is congruent to a non-complex number for the modulus \(\lambda^{2}\). Now if, in addition to the two assumptions made in \Go{en-25-s1}{§ 1}, we take as a third assumption \Sp{that the \(\nu\lambda\)th Bernoulli number is not to be divisible by \(\lambda^{3}\)}, then by the theorem proved in \Go{en-25-s2}{§ 2} this unit must be a \(\lambda\)th power of another unit, so
\[\frac{\mathfrak{e}_{s}(\alpha)}{\mathfrak{e}_{r}(\alpha)}=\mathfrak{E}(\alpha)^{\lambda}.\]
Now if we put
\[T_{r}(\alpha)=U_{1}, -\mathfrak{E}(\alpha)T_{s}(\alpha)=V_{1}, T(\alpha)^{2}=W_{1},\]
we finally have
\[U_{1}^{\lambda}+V_{1}^{\lambda}=E_{1}(\alpha)(2-\alpha-\alpha^{-1})^{(2m-1)\lambda}W_{1}^{\lambda},\]
an equation of exactly the same form as the given one. The given equation now entails not just this one, but with it an infinite series of equations of the same form, since the same method can be applied again each time to the new equation. That this infinite series of equations leads to a contradiction is less easily shown here by comparing the sizes of the norms of the complex numbers \(U\), \(V\), \(W\) with the norms of \(U_{1}\), \(V_{1}\), \(W_{1}\) than by comparing the number of all the distinct ideal prime factors that the complex number \(W\) contains with the number \NFolio{K48}{72}of all the distinct prime factors contained in \(W_{1}\), and in fact simply by showing that \(W_{1}\) must contain fewer distinct ideal prime factors than \(W\). This follows very easily from the two equations (\(A\)) and (\(B\)), which first give
\[W=T(\alpha)\Theta_{1}(\alpha)\Theta_{2}(\alpha)\Theta_{3}(\alpha)\ldots\Theta_{\lambda-1}(\alpha).\]
Now since any two of the complex numbers \(T(\alpha)\), \(\Theta_{1}(\alpha)\), \(\Theta_{2}(\alpha)\) \(\ldots\) are relatively prime, it follows that \(T(\alpha)\) can contain all the distinct ideal prime factors of \(W\) only in the one case where the \(\lambda-1\) complex numbers \(\Theta_{1}(\alpha)\), \(\Theta_{2}(\alpha)\) \(\ldots\) \(\Theta_{\lambda-1}(\alpha)\) are all just complex units, or, what amounts to the same thing, where
\[\frac{U+\alpha^{r}V}{1-\alpha^{r}}\]
is a complex unit for all values of \(r=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\). Hence, by the general property of all complex units according to which \(E(\alpha)=\alpha^{k}E(\alpha^{-1})\), we would have to have
\[\frac{U+\alpha^{r}V}{1-\alpha^{r}}=\frac{\alpha^{k}(U+\alpha^{-r}V)}{1-\alpha^{-r}},\]
or, on simplifying this equation,
\[U(1+\alpha^{k+r})+V(\alpha^{k}+\alpha^{r})=0,\]
and since according to equation (\(B\)) we have \(U+V\equiv 0, \mo{\lambda}\), we would have to have
\[1+\alpha^{k+r}-(\alpha^{k}+\alpha^{r})\equiv 0, \mo{\lambda},\]
or
\[(1-\alpha^{k})(1-\alpha^{r})\equiv 0, \mo{\lambda},\]
which is impossible if we leave aside the one case \(\lambda=3\), for \(k=0\) cannot hold, since otherwise we would have \(U+V=0\). Thus \(T(\alpha)\) contains fewer distinct ideal prime factors than \(W\), and since \(W_{1}=T(\alpha)^{2}\), \(W_{1}\) contains all and only the distinct prime factors of \(T(\alpha)\), and therefore fewer than \(W\), which was to be proved. So in the infinite series of equations entailed by the given equation, in the sequence of complex numbers \(W\), \(W_{1}\), \(W_{2}\), \(W_{3}\) and so on without end, each term would have to contain fewer ideal prime factors than the preceding one. Since the number of ideal prime factors contained in \(W\) is finite, there would have to be an infinite sequence of absolute integers beginning with that number, each one smaller than the preceding one, which is impossible.

\NFolio{K48}{73}This proves the truth of Fermat's theorem for all \(\lambda\)th powers for which \(\lambda\) meets the following three conditions:

1. that the first factor of the class number of the ideal complex numbers formed from the \(\lambda\)th roots of unity contain the factor \(\lambda\) \Sp{once}, and hence that \Sp{one} of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers (the \(\nu\)th) be congruent to zero for the modulus \(\lambda\).

2. that there be some complex ideal modulus for which the particular unit \(E_{\nu}(\alpha)\) is not congruent to a \(\lambda\)th power.

3. that the \(\nu\lambda\)th Bernoulli number not be divisible by \(\lambda^{3}\).

It is not difficult, but takes some time, especially for larger values of \(\lambda\), to test those numbers \(\lambda\) for which any of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers are divisible by \(\lambda\) to see whether they meet these three conditions. I have actually made this test for the three numbers \(\lambda=37\), \(\lambda=59\), and \(\lambda=67\), and have found that all three conditions do hold for them. Thus the truth of Fermat's theorem is now proved for all powers whose exponents lie within the first hundred. That these three numbers meet the first condition, that of occurring \Sp{once} in the first factor of the class number, follows at once from the numerical values of this first factor of the class number that I calculated earlier for all primes \(\lambda\) within the first hundred and that are given in Liouville's Journal, vol. 16, p. \Go{en-f-K39-473}{473}. It remained only to examine the second and third conditions. For \(\lambda=37\), where the sixteenth Bernoulli number is divisible by \(37\), so that \(\nu=16\), the ideal prime factor of the number \(149\) is a modulus for which \(\operatorname{Ind} E_{16}(\alpha)\) is not congruent to zero. More precisely, \(\operatorname{Ind} E_{16}(\alpha)\equiv 24, \mo{37}\) with respect to the ideal prime factor of the number \(149\) belonging to the substitution \(\alpha=17\), if we choose \(\gamma=2\) as the primitive root of \(37\) occurring in \(E_{16}(\alpha)\). Further, the \(16\cdot 37\)th Bernoulli number is not congruent to zero but is congruent to \(35\cdot 37\cdot 37\) for the modulus \((37)^{3}\). For \(\lambda=59\), where \(\nu=22\), with respect to the ideal prime factor of the prime \(709\) belonging to the substitution \(\alpha=385\), and for \(\gamma=2\), we have \(\operatorname{Ind} E_{22}(\alpha)\equiv 50; \mo{59}\), and the \(22\cdot 59\)th Bernoulli number is congruent to \(41\cdot 59\cdot 59\) for the modulus \((59)^{3}\). Finally, for \(\lambda=67\), where \(\nu=29\), for the ideal prime factor of the prime \(269\) \NFolio{K48}{74}belonging to the substitution \(\alpha=47\), and for \(\gamma=2\), we have \(\operatorname{Ind} E_{29}(\alpha)\equiv 4 \mo{67}\), and the \(29\cdot 67\)th Bernoulli number is congruent to \(41\cdot 67\cdot 67\) for the modulus \((67)^{3}\). I calculated the indices of the unit \(E_{\nu}(\alpha)\) with the help of the \emph{Canon arithmeticus}, but examined the very high Bernoulli numbers by special devices that it would take too long to explain in more detail here. All these calculations were either arranged so as to provide their own check or carried out in two different ways, so that their correctness can be vouched for.

\selectlanguage{english}\frenchspacing
\UnitStart{26}{PAPER 26}{26. Laws of reciprocity, first report (1859)}
\Source{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1858 (printed 1859), pp.~158--171}
\OurTitle{On the General Laws of Reciprocity of the Residues of Powers}
\NFolio{K50}{158}\Center{February 18. Plenary Session of the Academy.}
Mr. \Name{Kummer} read the first part of a paper, ``\Sp{On the General Laws of Reciprocity for Power Residues.}''

In this paper he gives the first rigorous proof of the laws of reciprocity in the generality in which he had already communicated them to the Academy in May 1850 as having been found by induction: namely, for the residues and non-residues of \(\lambda\)th powers, where \(\lambda\) is prime and is subject only to the single condition that it not be a factor in the numerator of any of the first \(\frac{1}{2}(\lambda-3)\) Bernoulli numbers. This proof rests chiefly on the principles of Gauss's second proof of the quadratic law of reciprocity in the \emph{Disquisitiones arithmeticae, sectio quinta}, and can be seen as a generalization of it. Just as Gauss deduces the \emph{theorema fundamentale} from the theory of quadratic forms, and specifically by comparing the \emph{genera} that actually exist with those that might exist, so the proof of the law of reciprocity that holds among the residues and non-residues of \(\lambda\)th powers \NFolio{K50}{159}makes use of certain forms of degree \(\lambda\) in \(\lambda\) indeterminates, or rather of the actual and ideal complex numbers corresponding to such forms.

The theory of the complex numbers to be used for this purpose is based on the theory of those formed from the roots of the equation \(\alpha^{\lambda}=1\). The complex numbers in question contain, in addition, as higher irrationalities, the roots of an equation of degree \(\lambda\) whose coefficients are complex numbers of that lower theory, and specifically of an equation that can be reduced to the pure equation of degree \(\lambda\)
\[\EqKey{en-eq-1176-1}w^{\lambda}=D(\alpha). \tag*{1}\]
The number \(D(\alpha)\), which is taken to be an \Sp{actual} complex number of the lower theory satisfying the condition \(D(\alpha)\equiv 1, \mo{(1-\alpha)}\), is the determinant of the higher theory. From a root \(w\) of equation \Go{en-eq-1176-1}{(1)} we now form the following polynomial expression:
\[z=(1-\alpha)(1+w+w^{2}+\cdots+w^{\lambda-1}) \tag*{2}\]
or
\[z=\frac{(1-\alpha)\left(1-D(\alpha)\right)}{1-w},\]
which is itself a root of the following equation of degree \(\lambda\):
\[\EqKey{en-eq-1176-3}z^{\lambda}-\lambda\varrho z^{\lambda-1}+\frac{\lambda(\lambda-1)}{1\cdot 2}\varrho^{2}\left(1-D(\alpha)\right)z^{\lambda-2}-\ldots-\varrho^{\lambda}\left(1-D(\alpha)\right)^{\lambda-1}=0, \tag*{3}\]
where for brevity \(1-\alpha\) is denoted by \(\varrho\). The \(\lambda\) distinct roots of this equation are given by the following form:
\[z_{\varkappa}=\frac{\varrho\left(1-D(\alpha)\right)}{1-w\alpha^{\varkappa}} \tag*{4}\]
for \(\varkappa=0\), \(1\), \(2\) \(\ldots\) \((\lambda-1)\). It is now shown that every polynomial in the roots \(z\), \(z_{1}\), \(z_{2}\), \(\ldots\) \(z_{\lambda-1}\) can be written as a linear function of these roots. Accordingly, the complex numbers arising from equation \Go{en-eq-1176-3}{(3)}, which for short are called complex numbers in \(z\), are given the following form: \NFolio{K50}{160}\[F(z)=C+Az+A_{1}z_{1}+A_{2}z_{2}+\ldots+A_{\lambda-1}z_{\lambda-1}, \tag*{5}\]
where \(C\), \(A\), \(A_{1}\) \(\ldots\) \(A_{\lambda-1}\) contain no irrationality other than the root of unity \(\alpha\) and so are complex numbers in \(\alpha\).

Every complex integer \(F(z)\) can also, as is easy to see, be put in the following form:
\[F(w)=B+B_{1}w+B_{2}w^{2}+\ldots+B_{\lambda-1}w^{\lambda-1},\]
where \(B\), \(B_{1}\), \(\ldots\) \(B_{\lambda-1}\) are complex integers in \(\alpha\). If we now call an expression \(F(w)\) of this form a complex number in \(w\), then every complex integer in \(z\) is also a complex integer in \(w\). Conversely, every complex integer in \(w\) can also be written as a complex number in \(z\), but in general not as an \Sp{integer}, only as a fractional number, since the expressions for \(w\), \(w^{2}\) \(\ldots\) \(w^{\lambda-1}\) in terms of \(z\), \(z_{1}\), \(\ldots\) \(z_{\lambda-1}\) have the number \(\lambda\) in their denominators. For a complex integer in \(w\) to be a complex \Sp{integer} in \(z\) as well, its coefficients must satisfy a system of \(\lambda-1\) congruence conditions for the moduli \(\varrho\), \(\varrho^{2}\), \(\varrho^{3}\) \(\ldots\) \(\varrho^{\lambda-1}\). The complex integers in \(w\) are thus the more general ones, those in \(z\) the more special ones; every property of the former must belong to the latter too, but the latter have certain special properties of their own, and it is precisely these special properties of the complex numbers in \(z\) that are of the greatest importance in uncovering the general laws of reciprocity.

Among the properties that the complex numbers in \(z\) share with those in \(w\) are the ideal prime factors, which are the same in both theories. In studying them, therefore, we start from the simpler form of the complex numbers in \(w\). In asking how the primes in \(\alpha\) are to be decomposed further in the theory of complex numbers in \(w\) so as to find the true prime factors in this higher theory, we must first set aside those particular prime factors of the form \(f(\alpha)\) that are contained in \(\lambda D(\alpha)\), and then distinguish two kinds among the others, according as \(D(\alpha)\) is a non-residue or a residue of a \(\lambda\)th power for them. The complex primes of the first kind are denoted by \(\psi(\alpha)\); for these, then, if Legendre's symbol \NFolio{K50}{161}is applied to \(\lambda\)th power residues, \(\left(\frac{D(\alpha)}{\psi(\alpha)}\right)\) is not \(=1\). It is shown that they are always to be treated as primes in the theory of complex numbers in \(w\) as well. For the complex primes of the second kind, to be denoted by \(\varphi(\alpha)\), for which \(\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=1\), it is shown how they decompose into \(\lambda\) ideal prime factors in the theory of complex numbers in \(w\) and how each of these prime factors belongs to one of the \(\lambda\) roots of the congruence
\[\xi^{\lambda}\equiv D(\alpha), \mo{\varphi(\alpha)}; \tag*{6}\]
congruence conditions also determine, in every case and completely, the ideal prime factors contained in a given actual complex number \(F(w)\) or \(F(z)\).

No definition is given for the ideal prime factors of the complex primes of the form \(f(\alpha)\) contained in \(\lambda D(\alpha)\), not only because it can be dispensed with for the present purpose, but chiefly because in the higher theory of complex numbers in \(w\) or \(z\) these complex primes of the form \(f(\alpha)\) cannot in general be decomposed at all into true ideal prime factors that deserve the name in its full sense.

It is first in the equivalence of ideal numbers that the distinctive character of complex numbers in \(z\) comes into play. Suppose, in fact, that by ideal complex numbers in this higher theory we mean only numbers composed of the fully defined ideal prime factors, so that their norms taken with respect to \(w\) or \(z\) contain no factors of \(\lambda D(\alpha)\), and that we define two ideal complex numbers of the higher theory as equivalent if, when composed with one and the same third number, they give \Sp{actual} complex numbers as products. This condition is different when these products of the ideal numbers must be actual complex numbers in \(z\) from what it is when they need only be actual complex numbers in \(w\). Ideal numbers equivalent in \(z\) are necessarily also equivalent in \(w\), but not conversely. In the former theory there are more distinct classes of ideal numbers than in the \NFolio{K50}{162}latter, for all those actual numbers in \(w\) that can be expressed in \(z\) not as integers but only as fractional numbers with denominator \(\lambda\) or \(\varrho^{\varkappa}\) are merely \Sp{ideal} in the theory of numbers in \(z\). Indeed, the two theories of complex numbers in \(z\) and in \(w\) stand in exactly the same relation to one another as the \emph{ordo primitivus} to an \emph{ordo derivatus} in Gauss's theory of quadratic forms.

If all equivalent ideal numbers in \(z\) (composed only of the fully defined ideal prime factors) are now assigned to one and the same class and non-equivalent ones to different classes, then for each given determinant \(D(\alpha)\) we get a definite finite number of distinct classes. The further division of these classes into \emph{genera} is then based on the characters belonging to the various classes of ideal numbers both for the modulus \(\lambda\) and for all the distinct primes contained in the determinant \(D(\alpha)\). If \(\varphi(z)\) denotes an ideal complex number in \(z\), and if its norm, namely the product of the \(\lambda\) conjugates of \(\varphi(z)\), is denoted as a complex number in \(\alpha\) by \(\varphi(\alpha)\), then all equivalent ideal numbers \(\varphi(z)\), and hence all those belonging to one and the same class, have the following characters in common for the modulus \(\lambda\):
\[\begin{aligned}\frac{d_0^{3} l\varphi(e^{v})}{dv^{3}}&\equiv c_{3}\\ \frac{d_0^{5} l\varphi(e^{v})}{dv^{5}}&\equiv c_{5}\\ \frac{d_0^{\lambda-2} l\varphi(e^{v})}{dv^{\lambda-2}}&\equiv c_{\lambda-2}\\ \frac{1-N\varphi(\alpha)}{\lambda}&\equiv c_{\lambda-1}\end{aligned}\quad \mo{\lambda} \tag*{7}\]
and the following characters for all the distinct prime factors of the determinant \(D(\alpha)\), which we will denote by \(f(\alpha)\), \(f_{1}(\alpha)\), \(\ldots\):
\[\begin{gathered}\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\alpha^{\varkappa}\\ \left(\frac{\varphi(\alpha)}{f_{1}(\alpha)}\right)=\alpha^{\varkappa_{1}}\\ \text{etc.}\end{gathered};\tag*{8}\]
\NFolio{K50}{163}that is, for all ideal numbers in the same class, \(c_{3}\), \(c_{5}\), \(\ldots\) \(c_{\lambda-2}\), \(c_{\lambda-1}\) and \(\varkappa\), \(\varkappa_{1}\), \(\ldots\) have the same values for the modulus \(\lambda\). The characters \(c_{3}\), \(c_{5}\), \(\ldots\) \(c_{\lambda-2}\), \(c_{\lambda-1}\) are entirely independent of the units by which \(\varphi(\alpha)\), as the norm of the ideal complex number \(\varphi(z)\), may arbitrarily be multiplied. They are therefore fixed characters in their own right. But in general the characters \(\varkappa\), \(\varkappa_{1}\), \(\ldots\) change their values if \(\varphi(\alpha)\) is chosen with other units as factors. To make these fixed characters, we must lay down a further rule for \(\varphi(\alpha)\), namely that the norm of the ideal numbers \(\varphi(z)\) is always to be taken in the \Sp{primary} form, determined by the following two conditions: first, that \(\varphi(\alpha)\) be congruent to a non-complex integer for the modulus \((1-\alpha)^{2}=\varrho^{2}\); second, that \(\varphi(\alpha)\varphi(\alpha^{-1})\) be congruent to a non-complex integer for the modulus \(\lambda\). Note also that in cases where the norm \(\varphi(\alpha)\) is a number \Sp{ideal} in the theory of complex numbers in \(\alpha\) and its \(h\)th power is actual, we must take the expression \(\sqrt[h]{\varphi(\alpha)^{h}}\) for \(\varphi(\alpha)\); this gives all the characters unambiguously provided \(h\) is not divisible by \(\lambda\). Such divisibility does not occur under the assumption that \(\lambda\) is not contained in any of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers. The ideal number \(\varphi(\alpha)\) thus represented is called primary if \(\varphi(\alpha)^{h}\) is primary.

The number of individual characters is \(\frac{\lambda-1}{2}+r\), where \(r\) denotes the number of distinct complex primes contained in \(D(\alpha)\). The number of total characters is therefore the \(\left(\frac{\lambda-1}{2}+r\right)\)th power of \(\lambda\), and this is also the number of assignable \emph{genera} if all classes with the same characters are counted as one \emph{genus}. Since some of these assignable \emph{genera}, however, contain no classes of ideal numbers at all, we must be careful to distinguish them from the \emph{genera} that \Sp{actually exist}. Finding the number of \emph{genera} that actually exist, which is necessary for the proof of the general law of reciprocity to be given here, is the most difficult \NFolio{K50}{164}part of the present investigation. The count is made much as in Gauss, with the help of a special kind of class of ideal numbers, analogous to the \emph{Classes ancipites} and therefore called \Sp{ambiguous classes}.

A complex number in \(z\) is called \Sp{ambiguous} if it is equivalent to its conjugates, and a class is called ambiguous if it contains only ambiguous complex numbers. The study of these ambiguous numbers rests chiefly on the following theorem: Every ambiguous ideal number is contained in an actual complex number \(f(z)\) in such a way that \(f(z)\) contains all the ideal prime factors of which the ambiguous number is composed and no other defined ideal prime factors, though its norm may contain factors of \(\lambda D(\alpha)\) in addition to the norm of the ambiguous number. The ambiguous ideal numbers are now taken as contained in actual complex numbers in this sense. It is first shown that if an actual complex number \(f(z)\) contains an ambiguous number, and we write \(f(z)\) as a complex number in \(w\), taking out any power of \(\varrho\) that may be a common factor of all its terms, so that
\[f(z)=\varrho^{m}f(w), \tag*{9}\]
then the norm of \(f(w)\) cannot contain any further factor \(\varrho\). The complex number \(f(w)\) then also contains the ambiguous number contained in \(f(z)\) and is completely cleared of the extraneous complex factors \(\varrho\) of the number \(\lambda\).

To rid the number \(f(w)\) containing the ambiguous number of the extraneous factors of \(D(\alpha)\) as well, we must decompose this determinant into its prime factors. Let
\[D(\alpha)=f(\alpha)^{h}\cdot f_{1}(\alpha)^{h_{1}}\cdot f_{2}(\alpha)^{h_{2}}\ldots, \tag*{10}\]
where \(f(\alpha)\), \(f_{1}(\alpha)\), etc. denote the distinct prime factors contained in \(D(\alpha)\), and let
\[u^{\lambda}=f(\alpha)^{h}, u_{1}^{\lambda}=f_{1}(\alpha)^{h_{1}}, \text{ etc.}, \tag*{11}\]
so that
\[w=u\cdot u_{1}\cdot u_{2}\ldots.\]
It is now shown that if \(f(w)\) contains an ambiguous number, this complex number in \(w\) must be expressible in the following form:
\[f(w)=u^{n}u_{1}^{n_{1}}u_{2}^{n_{2}}\ldots f(u, u_{1}, u_{2}\ldots), \tag*{12}\]
\NFolio{K50}{165}where \(f(u, u_{1}, u_{2}\ldots)\) is a complex number in \(u\), \(u_{1}\), \(u_{2}\) \(\ldots\) which, apart from the additional factors \(\alpha^{\varkappa}\), takes only \(\lambda\) distinct values under all changes of these \(\lambda\)th roots, and whose norm, namely the product of these \(\lambda\) distinct conjugate values, contains no further factor of the determinant \(D(\alpha)\). The complex number \(f(u, u_{1}, u_{2}\ldots)\) is now the ambiguous ideal number itself that is contained in \(f(z)\) and in \(f(w)\), expressed as an actual complex number in the theory of complex numbers in \(u\), \(u_{1}\), \(u_{2}\) \(\ldots\), which may be viewed as a higher level of the complex numbers in \(w\). In the special case where \(D(\alpha)\) contains only \Sp{one} prime, we have \(u=w\) and \(u_{1}\), \(u_{2}\) \(\ldots\) do not occur at all; in this case, then, every ambiguous ideal number in \(z\) can be expressed as an actual complex number in \(w\).

Now that all the ambiguous ideal numbers in \(z\) can be expressed as actual complex numbers in \(u\), \(u_{1}\), \(u_{2}\) \(\ldots\), finding them presents no particular difficulty. It is not so easy, however, to study their equivalence and set out the complete system of non-equivalent classes of ambiguous numbers, or even just to find their number. For this we need to know the main theorems on the units of this theory of complex numbers. These are drawn from the results of Mr. \Name{Dirichlet}'s investigations into the units that occur in the general theory of decomposable forms, which he communicated to the Academy in March 1846. With the help of these theorems of Dirichlet's, the exact number of ambiguous classes is found to be \(\lambda^{\frac{\lambda-1}{2}+r-1}\), which is exactly the \(\lambda\)th part of the number of total characters, or, what amounts to the same thing, of the \Sp{assignable} \emph{genera}.

Once this main point has been established, it is shown that if \(A\) denotes the number of ambiguous classes in the theory of complex numbers in \(z\) and \(H\) the number of all classes, the \emph{principal genus}, namely the one whose characters are all congruent to zero for the modulus \(\lambda\), must contain at least \(\frac{H}{A}\) classes. Since it is also easy to show that all \emph{genera} that actually exist necessarily \NFolio{K50}{166}contain the same number of classes, and each therefore contains \Sp{at least} \(\frac{H}{A}\) classes, it follows that the number of \emph{genera} that actually exist can be \Sp{at most} \(A\), and hence at most the \(\lambda\)th part of all the assignable \emph{genera} or total characters.

The general law of reciprocity cannot be deduced from this theorem as simply as Gauss derives the \emph{theorema fundamentale} for quadratic residues from the corresponding theorem for quadratic forms. The chief reason is that here we must distinguish not only residues from non-residues but also \(\lambda-1\) different kinds of non-residues from one another. For this reason, too, the theorem we have found, that the number of actual \emph{genera} is no greater than the \(\lambda\)th part of the possible ones, is not enough here. The number of actual \emph{genera} must be found exactly, and that requires principles other than those Gauss used to get to the bottom of this important question for quadratic forms. Here again it is the relation of the complex numbers in \(z\) to the two levels above them, that of the complex numbers in \(w\) and that of the complex numbers in \(u\), \(u_{1}\), \(u_{2}\) \(\ldots\), that, together with the theorem already found, gives the exact number of \emph{genera} that actually exist.

The special case in which the determinant \(D(\alpha)\) is only a power of a single prime multiplied by an arbitrary unit, so that
\[D(\alpha)=E(\alpha)f(\alpha)^{h}, \tag*{13}\]
where the exponent \(h\), not divisible by \(\lambda\), is to be chosen so that if \(f(\alpha)\) is \Sp{ideal}, \(f(\alpha)^{h}\) and hence the determinant \(D(\alpha)\) are \Sp{actual}, is \Sp{almost entirely} sufficient for the proof of the general law of reciprocity. It is therefore treated first. In this case, where there are only the two levels of complex numbers in \(z\) and in \(w\), besides the \(\frac{\lambda-1}{2}\) characters denoted by \(c_{3}\), \(c_{5}\), \(\ldots\) \(c_{\lambda-2}\), \(c_{\lambda-1}\), there is only a single character of the form \NFolio{K50}{167}\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\alpha^{\varkappa}.\]
Here, then, the number of \emph{genera} that actually exist is at most \(\lambda^{\frac{\lambda-1}{2}}\), and it will be exactly \(\lambda^{\frac{\lambda-1}{2}}\) if for every arbitrary system of values of the characters \(c_{3}\), \(c_{5}\), \(\ldots\) \(c_{\lambda-2}\), \(c_{\lambda-1}\) we can find an ideal complex number with those characters. We now examine how far the complex numbers that are \Sp{actual} in \(w\) and are ideal numbers in \(z\) suffice to fill these \emph{genera} completely. But finding an actual complex number \(\varphi(w)\) in \(w\) whose norm, \(N\varphi(w)=\varphi(\alpha)\), satisfies the first \(\frac{\lambda-1}{2}\) conditions designated as characters of \(\varphi(w)\), namely
\[\begin{aligned}\frac{d_0^{3} l\varphi(e^{v})}{dv^{3}}&\equiv c_{3}\\ \frac{d_0^{5} l\varphi(e^{v})}{dv^{5}}&\equiv c_{5}\\ \frac{d_0^{\lambda-2} l\varphi(e^{v})}{dv^{\lambda-2}}&\equiv c_{\lambda-2}\\ \frac{1-N\varphi(\alpha)}{\lambda}&\equiv c_{\lambda-1}\end{aligned}, \tag*{14}\]
for the modulus \(\lambda\), for any arbitrarily given values of the numbers \(c_{3}\), \(c_{5}\), \(\ldots\) \(c_{\lambda-1}\), is in general a problem with infinitely many solutions. So the problem is narrowed further by requiring that the derivatives of the logarithms of \(\varphi(\alpha)\),
\[\begin{aligned}\frac{d_0 l\varphi(e^{v})}{dv}&\equiv c_{1}\\ \frac{d_0^{2} l\varphi(e^{v})}{dv^{2}}&\equiv c_{2}\\ \frac{d_0^{4} l\varphi(e^{v})}{dv^{4}}&\equiv c_{4}\\ \frac{d_0^{\lambda-3} l\varphi(e^{v})}{dv^{\lambda-3}}&\equiv c_{\lambda-3}\end{aligned}, \tag*{15}\]
also have given values for the modulus \(\lambda\). The necessary and sufficient condition for this problem to have a solution, on the assumption \NFolio{K50}{168}that the determinant does not have the property of being congruent to a non-complex integer for the modulus \((1-\alpha)^{2}\), is the following linear congruence for the numbers \(c_{3}\), \(c_{5}\) \(\ldots\) \(c_{\lambda-1}\) and \(c_{1}\), \(c_{2}\), \(c_{4}\) \(\ldots\) \(c_{\lambda-3}\):
\[\EqKey{en-eq-1188-16}\begin{aligned}&c_{1}d_{\lambda-1}-c_{2}d_{\lambda-2}+c_{3}d_{\lambda-3}-c_{4}d_{\lambda-4}+\ldots\\ &-c_{\lambda-1}d_{1}\equiv 0, \mo{\lambda}.\end{aligned} \tag*{16}\]
In it the coefficients \(d_{1}\), \(d_{2}\), \(d_{3}\) \(\ldots\) \(d_{\lambda-1}\) have the following values, determined by the determinant \(D(\alpha)\) alone and corresponding exactly to the quantities \(c_{1}\), \(c_{2}\) \(\ldots\) \(c_{\lambda-1}\):
\[\begin{gathered}d_{n}\equiv\frac{d_0^{n} l D(e^{v})}{dv^{n}} \mo{\lambda},\\ \text{for } n=1, 2, 3, \ldots \lambda-2, \text{ and }\\ d_{\lambda-1}\equiv\frac{1-ND(\alpha)}{\lambda}, \mo{\lambda}.\end{gathered} \tag*{17}\]

The assumption made, that \(D(\alpha)\) is not to be congruent to a non-complex number for the modulus \((1-\alpha)^{2}\), is the same as saying that \(d_{1}\) is not congruent to zero for the modulus \(\lambda\).

If now only the characters \(c_{3}\), \(c_{5}\), \(\ldots\) \(c_{\lambda-2}\), \(c_{\lambda-1}\) are given, the congruence condition \Go{en-eq-1188-16}{(16)} can always be satisfied by a suitable choice of the numbers \(c_{1}\), \(c_{2}\), \(c_{4}\), \(\ldots\) \(c_{\lambda-3}\), except in the one case where the determinant \(D(\alpha)\) is such that the \(\frac{\lambda-1}{2}\) numbers \(d_{3}\), \(d_{5}\), \(\ldots\) \(d_{\lambda-2}\), \(d_{\lambda-1}\) are all congruent to zero. In that case the characters \(c_{3}\), \(c_{5}\), \(\ldots\) \(c_{\lambda-1}\) must satisfy the congruence condition
\[c_{3}d_{\lambda-3}+c_{5}d_{\lambda-5}+\ldots-c_{\lambda-1}d_{1}\equiv 0, \mo{\lambda},\]
so that they cannot take all possible values for the modulus \(\lambda\). The condition that the numbers \(d_{3}\), \(d_{5}\), \(\ldots\) \(d_{\lambda-1}\) are all congruent to zero is, as follows from the theorems proved in the paper \Sp{Über die Ergänzungssätze zu den allgemeinen Reciprocitätsgesetzen} in Crelle's Journal, vol. 44, exactly the same as the condition that \(D(\alpha)\) is a power of a prime \(f(\alpha)\) for which all units without exception are \(\lambda\)th power residues. The result can therefore be stated as follows: Actual \emph{genera} exist for all arbitrary values of the characters \(c_{3}\), \(c_{5}\), \(\ldots\) \(c_{\lambda-1}\) if the determinant \NFolio{K50}{169}\(D(\alpha)\) does not have the property that all units are \(\lambda\)th power residues for the prime factor it contains. Since the number of these \emph{genera} is \(\lambda^{\frac{\lambda-1}{2}}\) and, as was shown, there cannot be any more actual \emph{genera}, it follows that the particular character \(\varkappa\) in the equation
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\alpha^{\varkappa}\]
is completely determined by the characters \(c_{3}\), \(c_{5}\), \(\ldots\) \(c_{\lambda-1}\).

Let \(\varphi(\alpha)\) now be any complex prime in \(\alpha\) for which the determinant \(D(\alpha)\) is a \(\lambda\)th power residue. It can therefore be taken as the norm of an ideal number \(\varphi(z)\) if it is taken to be \Sp{primary}, as was stipulated above for the norms of ideal numbers. Let us also exclude the special values of the determinant \(D(\alpha)\) that would give rise to an exception to the theorem on the number of \emph{genera} that actually exist, or rather only to the proof of it given here. Now let the ideal number \(\varphi(z)\), whose norm is \(\varphi(\alpha)\), have the arbitrarily specified characters \(c_{3}\), \(c_{5}\), \(\ldots\) \(c_{\lambda-2}\), \(c_{\lambda-1}\). Then, as was shown, there is a number \(F(w)\) that is actual in the theory of complex numbers in \(w\) and has exactly the same characters as \(\varphi(z)\) when taken as an ideal number in the theory of complex numbers in \(z\); it must therefore also have the last character \(\varkappa\) in common with it. But the norm of \(F(w)\), as it comes from the product of the \(\lambda\) conjugate complex numbers actual in \(w\), is in general not primary. Since \(F(w)\), in its capacity as an ideal number in \(z\), must have a primary norm, that norm must be multiplied by a suitable unit. We now have
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\left(\frac{\varepsilon(\alpha)NF(w)}{f(\alpha)}\right),\]
and since, as is easy to show, the norm of every actual complex number in \(w\) is a \(\lambda\)th power residue for every prime factor of the determinant, the theorems proved in the paper on the supplementary theorems, etc., give: \NFolio{K50}{170}\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\alpha^{\varkappa},\]
where
\[h\varkappa\equiv c_{1}d_{\lambda-1}-c_{2}d_{\lambda-2}-c_{4}d_{\lambda-4}-\ldots-c_{\lambda-3}d_{3}.\]
Furthermore, since \(\varphi(z)\) is one of the \(\lambda\) ideal prime factors of \(\varphi(\alpha)\), we have
\[\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=1,\]
and if by the same method we express this Legendre symbol for the non-primary \(D(\alpha)\) in terms of the one that refers to the prime factor \(f(\alpha)\), which is to be taken as primary, we have
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\alpha^{l},\]
where
\[hl\equiv d_{1}c_{\lambda-1}-d_{2}c_{\lambda-2}-d_{4}c_{\lambda-4}-\ldots-d_{\lambda-3}c_{3},\]
and so by congruence \Go{en-eq-1188-16}{(16)},
\[h\varkappa\equiv hl,\]
and therefore
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{\varphi(\alpha)}\right).\]
This equation gives the law of reciprocity for two primary primes \(f(\alpha)\) and \(\varphi(\alpha)\), under the condition that \(f(\alpha)\) not be a complex prime for which all complex units are \(\lambda\)th power residues and, further, that \(\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=1\). The latter condition can be met, by a suitable choice of the arbitrary unit \(E(\alpha)\) contained in the determinant \(D(\alpha)\), for every complex prime \(\varphi(\alpha)\) for which not all units are \(\lambda\)th power residues.

The proof of the law of reciprocity just given therefore applies in full to any two primary complex primes neither of which has the property that all units are \(\lambda\)th power residues for it. If, however, one of the primes being compared has the special property mentioned, or if both have it, the proof shows only that if one number is a residue of the other, the other must also be a residue of the first, and consequently that \NFolio{K50}{171}if one number is a non-residue of the other, the other must also be a non-residue of the first.

There are indeed such complex primes \(f(\alpha)\) for which all complex units are \(\lambda\)th power residues. They are, however, fairly rare, particularly among the complex prime factors of the primes \(p=2m\lambda+1\): for example, for \(\lambda=5\) none at all occur among the complex prime factors of the non-complex primes of the form \(10m+1\) in the first thousand.

To supply the little that is still lacking in the proof just given, we must use determinants that contain two distinct prime factors \(f(\alpha)\) and \(f_{1}(\alpha)\). In this proof the reciprocity relation among the residues follows directly, to be sure, but the one among the different kinds of non-residues is brought about only by the arbitrary unit introduced into the determinant. Thus, when all units are \(\lambda\)th power residues and so make no difference to the reciprocity character, other suitable numbers must be introduced into the determinant in place of these units. For determinants containing two distinct prime factors, then, we must use complex numbers in \(u\) and \(u_{1}\), as was shown above. If we apply to them, with the necessary modifications, the method developed above for the more special case, taking \(f(\alpha)\) to be a complex prime for which all units are \(\lambda\)th power residues and imposing suitable special conditions on \(f_{1}(\alpha)\), we get the law of reciprocity among the \(\lambda-1\) different kinds of non-residues for the complex primes \(f(\alpha)\) and \(\varphi(\alpha)\), both when \(f(\alpha)\) alone is a prime for which all units are residues and when \(f(\alpha)\) and \(\varphi(\alpha)\) both have this special property.

\selectlanguage{english}\frenchspacing
\UnitStart{27}{PAPER 27}{27. Supplementary theorems, second paper (1859)}
\Source{\emph{Journal für die reine und angewandte Mathematik} 56 (1859), pp.~270--279}
\PaperTitle{On the Supplementary Theorems for the General Laws of Reciprocity.}
\NFolio{K53}{270}\Center{(By Mr. \Name{E. E. Kummer}.)}
In the paper of the same title in this journal, vol. 44, p. \Go{en-f-K40-93}{93}, I showed that the indices of the numbers \(1-\alpha\), \(\lambda\), and the complex units, with respect to any ideal or actual prime \(f(\alpha)\) in the theory of complex numbers formed from \(\lambda\)th roots of unity, are determined in a simple way by the numbers of cyclotomy. But since that determination applies only to the ideal prime factors of the non-complex primes \(p\) of the form \(p=m\lambda+1\), I generalized the theory of cyclotomy and found the corresponding results for all those ideal primes \(f(\alpha)\) that are prime factors of non-complex primes of other linear forms as well. I also expressed the indices of a particular independent system of units, in terms of which all units can be expressed, in such a way that they are determined no longer by the numbers of cyclotomy, but by the complex prime \(f(\alpha)\) itself to which the index refers. Since then, in the course of proving the general laws of reciprocity for \(\lambda\)th power residues between any two complex primes, a proof I presented to the Royal Academy of Sciences in February 1858, I have also found some new and noteworthy expressions for their supplementary theorems, which I will develop briefly here.

\Head{\SecMark{27-s1}{1}1.}
If in the familiar cyclotomic resolvent of \Name{Lagrange}
\[F(\alpha, x)=x+\alpha x^{g}+\alpha^{2}x^{g^{2}}+\cdots+\alpha^{p-2}x^{g^{p-2}},\]
in which \(\alpha\) is a primitive root of the equation \(\alpha^{\lambda}=1\), \(x\) a primitive root of the equation \(x^{p}=1\), \(\lambda\) an odd prime, \(p\) a prime of the form \(p=m\lambda+1\), and \(g\) a primitive root of \(p\), we replace the \NFolio{K53}{271}root \(\alpha\) by the variable exponential quantity \(e^{v}\) and take the \(\lambda\)th derivative of the logarithm of \(F(e^{v}, x)\), then, on dropping the terms containing the factor \(\lambda\), we get the congruence:
\[\EqKey{en-eq-1198-1}\frac{d^{\lambda} l F(e^{v}, x)}{dv^{\lambda}}\equiv\frac{d^{\lambda} F(e^{v}, x)}{F(e^{v}, x)dv^{\lambda}}-\left(\frac{dF(e^{v}, x)}{F(e^{v}, x)dv}\right)^{\lambda}, \Mod{\lambda}. \tag{1.}\]
For by a familiar formula of differential calculus, if \(U\) is a function of \(u\) and \(u\) is a function of \(v\), we have
\[\EqKey{en-eq-1198-2}\frac{d^{\lambda}U}{dv^{\lambda}}=C_{1}\frac{dU}{du}+C_{2}\frac{d^{2}U}{du^{2}}+C_{3}\frac{d^{3}U}{du^{3}}+\cdots+C_{\lambda}\frac{d^{\lambda}U}{du^{\lambda}}, \tag{2.}\]
where \(C_{1}\), \(C_{2}\), \(C_{3}\), \(\ldots\) \(C_{\lambda}\) are formed from the derivatives of \(u\) with respect to \(v\), with
\[C_{1}=\frac{d^{\lambda}u}{dv^{\lambda}},\quad C_{\lambda}=\left(\frac{du}{dv}\right)^{\lambda}\]
in particular, and where, if \(\lambda\) is prime, the quantities \(C_{2}\), \(C_{3}\), \(\ldots\) \(C_{\lambda-1}\) all contain the numerical factor \(\lambda\). This equation gives the preceding congruence at once if we take \(u=F(e^{v}, x)\) and \(U=l F(e^{v}, x)=l(u)\) and note that \(1\cdot 2\cdot 3\ldots(\lambda-1)\equiv -1, \Mod{\lambda}\).

Setting \(v=0\) now gives:
\[\begin{aligned}F(1, x)&=x+x^{g}+x^{g^{2}}+\cdots+x^{g^{p-2}}=-1,\\ \frac{d_0 F(e^{v}, x)}{dv}&=x^{g}+2x^{g^{2}}+3x^{g^{3}}+\cdots+(p-2)x^{g^{p-2}}=\sum\limits_{0}^{p-2}{}_{h}hx^{g^{h}},\\ \frac{d_0^{\lambda} F(e^{v}, x)}{dv^{\lambda}}&=x^{g}+2^{\lambda}x^{g^{2}}+3^{\lambda}x^{g^{3}}+\cdots+(p-2)^{\lambda}x^{g^{p-2}}=\sum\limits_{0}^{p-2}{}_{h}h^{\lambda}x^{g^{h}},\end{aligned}\]
and hence, by the congruence \(h^{\lambda}\equiv h, \Mod{\lambda}\),
\[\frac{d_0^{\lambda} F(e^{v}, x)}{dv^{\lambda}}\equiv\frac{d_0 F(e^{v}, x)}{dv}\equiv\sum\limits_{0}^{p-2}{}_{h}hx^{g^{h}}, \Mod{\lambda}.\]
Congruence \Go{en-eq-1198-1}{(1.)} therefore gives:
\[\EqKey{en-eq-1199-3}\frac{d_0^{\lambda} l F(e^{v}, x)}{dv^{\lambda}}\equiv-\sum\limits_{0}^{p-2}{}_{h}hx^{g^{h}}+\left(\sum\limits_{0}^{p-2}{}_{h}hx^{g^{h}}\right)^{\lambda}, \Mod{\lambda}. \tag{3.}\]
But if \(\lambda\) is prime, the \(\lambda\)th power of a polynomial is congruent to the sum of the \(\lambda\)th powers of its individual terms; we therefore have
\[\left(\sum\limits_{0}^{p-2}{}_{h}hx^{g^{h}}\right)^{\lambda}\equiv\sum\limits_{0}^{p-2}{}_{h}h^{\lambda}x^{\lambda g^{h}}, \Mod{\lambda}.\]
Or, if writing \(\lambda\) as a power of the primitive root gives
\[\EqKey{en-eq-1199-4}\lambda\equiv g^{i}, \Mod{p}, \tag{4.}\]
\NFolio{K53}{272}and we put \(h\) in place of \(h^{\lambda}\), we have
\[\left(\sum\limits_{0}^{p-2}{}_{h}hx^{g^{h}}\right)^{\lambda}\equiv\sum\limits_{0}^{p-2}{}_{h}hx^{g^{h+i}}, \Mod{\lambda}.\]
Replacing \(h\) by \(h-i\) gives
\[\sum\limits_{0}^{p-2}{}_{h}hx^{g^{h+i}}=\sum\limits_{0}^{p-2}{}_{h}hx^{g^{h}}-i\sum\limits_{0}^{p-2}{}_{h}x^{g^{h}}=\sum\limits_{0}^{p-2}{}_{h}hx^{g^{h}}+i.\]
Congruence \Go{en-eq-1199-3}{(3.)} thus gives
\[\EqKey{en-eq-1199-5}\frac{d_0^{\lambda} l F(e^{v}, x)}{dv^{\lambda}}\equiv i, \Mod{\lambda}.\tag{5.}\]

Now let \(f(\alpha)\) be one of the \(\lambda-1\) conjugate ideal prime factors of \(p\), specifically the one belonging to the congruence root \(\alpha=g^{\frac{p-1}{\lambda}}\), and let Ind. denote the index with respect to the prime \(f(\alpha)\), so that
\[\left(\frac{\lambda}{f(\alpha)}\right)=\alpha^{\operatorname{Ind.}\lambda}\equiv\lambda^{\frac{Nf(\alpha)-1}{\lambda}}, \Mod{f(\alpha)}.\]
Then, since \(Nf(\alpha)=p\) and \(\alpha\equiv g^{\frac{p-1}{\lambda}}, \Mod{f(\alpha)}\), we have
\[\lambda^{\frac{p-1}{\lambda}}\equiv g^{\frac{p-1}{\lambda}\operatorname{Ind.}\lambda}\]
for the modulus \(f(\alpha)\) and hence also for the modulus \(p\). On the other hand, congruence \Go{en-eq-1199-4}{(4.)}, which determines the number \(i\), gives
\[\lambda^{\frac{p-1}{\lambda}}\equiv g^{\frac{p-1}{\lambda}i}, \Mod{p},\]
and comparing these two congruences gives
\[i\equiv\operatorname{Ind.}\lambda, \Mod{\lambda}.\]
Congruence \Go{en-eq-1199-5}{(5.)} therefore gives the following remarkable expression for the index of \(\lambda\) with respect to \(f(\alpha)\):
\[\EqKey{en-eq-1200-6}\operatorname{Ind.}\lambda\equiv\frac{d_0^{\lambda} l F(e^{v}, x)}{dv^{\lambda}}, \Mod{\lambda}. \tag{6.}\]

\Head{\SecMark{27-s2}{2}2.}
From the expression we have found for the index of \(\lambda\), which belongs to the domain of cyclotomy, we get a corresponding expression determined directly by the ideal prime \(f(\alpha)\) to which the index refers. We do so by decomposing the \(\lambda\)th power of \(F(\alpha, x)\) into its \NFolio{K53}{273}ideal prime factors, according to the formula
\[\EqKey{en-eq-1202-7}F(\alpha, x)^{\lambda}=\pm\alpha^{s}f(\alpha^{-1})^{m_{1}}f(\alpha^{-2})^{m_{2}}f(\alpha^{-3})^{m_{3}}\ldots f(\alpha^{-(\lambda-1)})^{m_{\lambda-1}}, \tag{7.}\]
in which the exponents \(m_{h}\) are determined as the least positive roots of the congruences of the form
\[hm_{h}\equiv 1, \Mod{\lambda}\]
and \(f(\alpha)\) is the ideal prime factor of \(p\) belonging to the congruence root \(\alpha=g^{\frac{p-1}{\lambda}}\). To make the ideal factors of this product actual, we raise both sides to the \(H\)th power, where \(H\) is to be the exponent of the power for which \(f(\alpha)^{H}=\varphi(\alpha)\) is an actual complex number. It is also to be assumed that \(H\) is not divisible by \(\lambda\), a condition that, as is well known, is always satisfied if \(\lambda\) is not a factor of the numerator of any of the first \(\frac{\lambda-3}{2}\) \Name{Bernoulli} numbers. If we then change the root \(\alpha\) into the variable exponential quantity \(e^{v}\), equation \Go{en-eq-1202-7}{(7.)} gives, in the usual way, an equation of the following form that holds for every arbitrary value of the variable \(e^{v}\):
\[F(e^{v}, x)^{H\lambda}=\pm e^{Hsv}\prod\limits_{1}^{\lambda-1}{}_{h}\varphi(e^{-hv})^{m_{h}}+V\cdot W, \tag{8.}\]
in which
\[V=1+e^{v}+e^{2v}+\cdots+e^{(\lambda-1)v}\]
and \(W\) is a polynomial in \(e^{v}\) and in the root \(x\). Taking logarithms on both sides gives
\[H\lambda l F(e^{v}, x)=l(\pm 1)+Hsv+\sum\limits_{1}^{\lambda-1}{}_{h}m_{h}l\varphi(e^{-hv})+l(1+VW_{1}),\]
where
\[W_{1}=\frac{W}{\pm e^{Hsv}\prod\nolimits_{h}\varphi(e^{-hv})^{m_{h}}},\]
and taking the \(\lambda\)th derivative with respect to \(v\) gives:
\[\EqKey{en-eq-1202-9}H\lambda\frac{d^{\lambda} l F(e^{v}, x)}{dv^{\lambda}}=\sum\limits_{1}^{\lambda-1}{}_{h}m_{h}\frac{d^{\lambda} l\varphi(e^{-hv})}{dv^{\lambda}}+\frac{d^{\lambda} l(1+VW_{1})}{dv^{\lambda}}. \tag{9.}\]
If we now set \(v=0\) and turn this equation into a congruence for the modulus \(\lambda^{2}\), we first have
\[\frac{d_0^{\lambda} l(1+VW_{1})}{dv^{\lambda}}\equiv 0, \Mod{\lambda^{2}} \tag{10.}\]
\NFolio{K53}{274}for any choice whatever of \(W_{1}\), which may be integral or fractional so long as its denominator for \(v=0\) does not contain the factor \(\lambda\), as is the case here. For if we expand this derivative of the logarithm by the general formula \Go{en-eq-1198-2}{(2.)}, we get
\[\frac{d^{\lambda} l(1+VW_{1})}{dv^{\lambda}}=\frac{\frac{d^{\lambda}(VW_{1})}{dv^{\lambda}}}{1+VW_{1}}-\frac{\lambda\frac{d^{\lambda-1}(VW_{1})}{dv^{\lambda-1}}\frac{d(VW_{1})}{dv}}{(1+VW_{1})^{2}}+\cdots,\]
where all the terms that follow contain products of at least two of the first \(\lambda-2\) derivatives of \(VW_{1}\) in their numerators. But these first \(\lambda-2\) derivatives are all divisible by \(\lambda\) at the value \(v=0\), since \(V\) and its first \(\lambda-2\) derivatives are divisible by \(\lambda\) at \(v=0\). It follows that for \(v=0\) each term of this expansion after the first contains the factor \(\lambda\) at least twice, and so
\[\frac{d_0^{\lambda} l(1+VW_{1})}{dv^{\lambda}}\equiv\frac{d_0^{\lambda}(VW_{1})}{dv^{\lambda}}\cdot\frac{1}{1+\lambda W_{1}}, \Mod{\lambda^{2}}.\]
Further, by a familiar formula for differentiating a product of two factors, we have:
\[\frac{d^{\lambda}(VW_{1})}{dv^{\lambda}}=\frac{d^{\lambda}V}{dv^{\lambda}}W_{1}+\lambda\frac{d^{\lambda-1}V}{dv^{\lambda-1}}\frac{dW_{1}}{dv}+\frac{\lambda(\lambda-1)}{1\cdot 2}\frac{d^{\lambda-2}V}{dv^{\lambda-2}}\frac{d^{2}W_{1}}{dv^{2}}+\cdots+V\frac{d^{\lambda}W_{1}}{dv^{\lambda}},\]
and since the derivatives of \(V\) up to and including order \(\lambda-2\) all contain the factor \(\lambda\) for \(v=0\), as do the binomial coefficients of the \(\lambda\)th power, we have
\[\frac{d_0^{\lambda}(VW_{1})}{dv^{\lambda}}\equiv\frac{d_0^{\lambda}V}{dv^{\lambda}}W_{1}+\lambda\frac{d_0^{\lambda-1}V}{dv^{\lambda-1}}\frac{d_0 W_{1}}{dv}+\lambda\frac{d_0^{\lambda}W_{1}}{dv^{\lambda}}, \Mod{\lambda^{2}}.\]
But
\[\begin{aligned}\frac{d_0^{\lambda}V}{dv^{\lambda}}&=1^{\lambda}+2^{\lambda}+3^{\lambda}+\cdots+(\lambda-1)^{\lambda}\equiv 0, \Mod{\lambda^{2}},\\ \frac{d_0^{\lambda-1}V}{dv^{\lambda-1}}&=1^{\lambda-1}+2^{\lambda-1}+3^{\lambda-1}+\cdots+(\lambda-1)^{\lambda-1}\equiv -1, \Mod{\lambda},\\ \frac{d_0^{\lambda}W_{1}}{dv^{\lambda}}&\equiv\frac{d_0 W_{1}}{dv}, \Mod{\lambda},\end{aligned}\]
and consequently
\[\frac{d_0^{\lambda}(VW_{1})}{dv^{\lambda}}\equiv 0, \Mod{\lambda^{2}},\]
and therefore also
\[\frac{d_0^{\lambda} l(1+VW_{1})}{dv^{\lambda}}\equiv 0, \Mod{\lambda^{2}},\]
as asserted.

\NFolio{K53}{275}If we now take the ideal number \(f(\alpha)\), represented as the \(H\)th root of the \emph{actual} number \(\varphi(\alpha)=f(\alpha)^{H}\), in the form \(f(\alpha)=\sqrt[H]{\varphi(\alpha)}\), we can simply write
\[\frac{1}{H}\frac{d_0^{\lambda} l\varphi(e^{-hv})}{dv^{\lambda}}=\frac{d_0^{\lambda} l f(e^{-hv})}{dv^{\lambda}},\]
and since
\[\frac{d_0^{\lambda} l f(e^{-hv})}{dv^{\lambda}}=-h^{\lambda}\frac{d_0^{\lambda} l f(e^{v})}{dv^{\lambda}},\]
equation \Go{en-eq-1202-9}{(9.)} gives the following congruence:
\[\frac{\lambda d_0^{\lambda} l F(e^{v}, x)}{dv^{\lambda}}\equiv-\frac{d_0^{\lambda} l f(e^{v})}{dv^{\lambda}}\sum\limits_{1}^{\lambda-1}{}_{h}h^{\lambda}m_{h}, \Mod{\lambda^{2}},\]
and hence by formula \Go{en-eq-1200-6}{(6.)},
\[\lambda\operatorname{Ind.}\lambda\equiv-\frac{d_0^{\lambda} l f(e^{v})}{dv^{\lambda}}\sum\limits_{1}^{\lambda-1}{}_{h}h^{\lambda}m_{h}, \Mod{\lambda^{2}}.\]
Since \(hm_{h}\equiv 1, \Mod{\lambda}\), we have
\[\sum\limits_{1}^{\lambda-1}{}_{h}h^{\lambda}m_{h}\equiv\sum\limits_{1}^{\lambda-1}{}_{h}h^{\lambda-1}\equiv -1, \Mod{\lambda}.\]
We first conclude from this that \(\frac{d_0^{\lambda} l f(e^{v})}{dv^{\lambda}}\) must be divisible by \(\lambda\), which is also easy to prove in another way. Dividing by \(\lambda\), then, we have the following new expression for the index of \(\lambda\):
\[\EqKey{en-eq-1203-11}\operatorname{Ind.}\lambda\equiv\frac{1}{\lambda}\frac{d_0^{\lambda} l f(e^{v})}{dv^{\lambda}}, \Mod{\lambda}. \tag{11.}\]

Although the method of deriving this expression assumes that \(f(\alpha)\) is a complex prime factor of a non-complex prime \(p\) of the linear form \(m\lambda+1\), the expression nevertheless holds for all other ideal primes as well. For whenever the primes \(f(\alpha)\) are complex prime factors of non-complex primes of other linear forms, both statements
\[\operatorname{Ind.}\lambda\equiv 0 \text{ and } \frac{1}{\lambda}\frac{d_0^{\lambda} l f(e^{v})}{dv^{\lambda}}\equiv 0, \Mod{\lambda} \tag{12.}\]
always hold. This follows from the fact that some of the conjugate complex prime factors of every non-complex prime \(q\) not of the form \(m\lambda+1\) are equal to one another, so that they satisfy an equation of the form
\[f(\alpha)=f(\alpha^{r}),\]
\NFolio{K53}{276}in which \(r\) is not congruent to one for the modulus \(\lambda\). By this equation we have
\[\frac{1}{\lambda}\frac{d_0^{\lambda} l f(e^{v})}{dv^{\lambda}}\equiv\frac{1}{\lambda}\frac{d_0^{\lambda} l f(e^{rv})}{dv^{\lambda}}\equiv r^{\lambda}\cdot\frac{1}{\lambda}\frac{d_0^{\lambda} l f(e^{v})}{dv^{\lambda}}, \Mod{\lambda},\]
so, since \(r^{\lambda}\equiv r\) and not \(\equiv 1\),
\[\frac{1}{\lambda}\frac{d_0^{\lambda} l f(e^{v})}{dv^{\lambda}}\equiv 0, \Mod{\lambda}.\]
Further, since \(f(\alpha)=f(\alpha^{r})\), we have
\[\left(\frac{\lambda}{f(\alpha)}\right)=\alpha^{\operatorname{Ind.}\lambda},\quad \left(\frac{\lambda}{f(\alpha^{r})}\right)=\alpha^{\operatorname{Ind.}\lambda},\]
and if we put \(\alpha^{r}\) in place of \(\alpha\) in the first of these two equations we have
\[\left(\frac{\lambda}{f(\alpha^{r})}\right)=\alpha^{r\operatorname{Ind.}\lambda},\]
and accordingly
\[\alpha^{r\operatorname{Ind.}\lambda}=\alpha^{\operatorname{Ind.}\lambda},\quad r\operatorname{Ind.}\lambda\equiv\operatorname{Ind.}\lambda, \Mod{\lambda},\]
from which, since \(r\) is not congruent to one, it follows that \(\operatorname{Ind.}\lambda\equiv 0\).

\Head{\SecMark{27-s3}{3}3.}
From the expression \Go{en-eq-1203-11}{(11.)} we found for the index of \(\lambda\), which has thus been shown to hold for all complex primes \(f(\alpha)\), we will now derive, with the help of the indices of units developed in the paper cited, a new expression for the index of \(1-\alpha^{\varkappa}\) that holds for all primes \(f(\alpha)\). This will be done in much the same way as in the place cited, p. \Go{en-f-K40-129}{129}, for the special case where \(\operatorname{Ind.}\lambda\equiv 0, \Mod{\lambda}\).

From the formula
\[\lambda=(1-\alpha)(1-\alpha^{\gamma})(1-\alpha^{\gamma^{2}})\ldots(1-\alpha^{\gamma^{\lambda-2}}),\]
in which \(\gamma\) denotes a primitive root of \(\lambda\), we have
\[\lambda=(1-\alpha)^{\lambda-1}\alpha^{-\mu}e(\alpha)^{\lambda-1}e(\alpha^{\gamma})^{\lambda-2}e(\alpha^{\gamma^{2}})^{\lambda-3}\ldots e(\alpha^{\gamma^{\lambda-2}})^{1},\]
where \(\mu=\frac{\lambda-1}{2}\) and \(e(\alpha)\) is the cyclotomic unit
\[e(\alpha)=\sqrt{\frac{(1-\alpha^{\gamma})(1-\alpha^{-\gamma})}{(1-\alpha)(1-\alpha^{-1})}}.\]
If we replace \(\alpha\) by \(\alpha^{\varkappa}\) and take the indices on both sides for \NFolio{K53}{277}the modulus \(f(\alpha)\), we have
\[\EqKey{en-eq-1207-13}\operatorname{Ind.}\lambda\equiv-\operatorname{Ind.}(1-\alpha^{\varkappa})-\mu\varkappa\operatorname{Ind.}\alpha-\sum\limits_{0}^{\lambda-1}{}_{h}h\operatorname{Ind.}e(\alpha^{\varkappa\gamma^{h-1}}), \Mod{\lambda}. \tag{13.}\]
If we now express the simple cyclotomic units \(e(\alpha)\), \(e(\alpha^{\gamma})\), \(\ldots\) in terms of the composite cyclotomic units \(\mathrm{E}_{1}(\alpha)\), \(\mathrm{E}_{2}(\alpha)\), \(\ldots\) \(\mathrm{E}_{\mu-1}(\alpha)\), which are determined by the equation
\[\mathrm{E}_{n}(\alpha)=e(\alpha)e(\alpha^{\gamma})^{\gamma^{-2n}}e(\alpha^{\gamma^{2}})^{\gamma^{-4n}}\ldots e(\alpha^{\gamma^{\mu-1}})^{\gamma^{-2(\mu-1)n}},\]
from which
\[\operatorname{Ind.}\mathrm{E}_{n}(\alpha)\equiv\sum\limits_{0}^{\mu-1}{}_{h}\gamma^{-2nh}\operatorname{Ind.}e(\alpha^{\gamma^{h}}), \Mod{\lambda}\]
and, by inversion,
\[\operatorname{Ind.}e(\alpha^{\gamma^{h}})\equiv-2\sum\limits_{1}^{\mu-1}{}_{n}\gamma^{2nh}\operatorname{Ind.}\mathrm{E}_{n}(\alpha), \Mod{\lambda}\]
follow, then congruence \Go{en-eq-1207-13}{(13.)} gives
\[\operatorname{Ind.}\lambda\equiv-\operatorname{Ind.}(1-\alpha^{\varkappa})-\mu\varkappa\operatorname{Ind.}\alpha+2\sum\limits_{1}^{\lambda-1}{}_{h}\sum\limits_{1}^{\mu-1}{}_{n}h\gamma^{2n(h-1)}\operatorname{Ind.}\mathrm{E}_{n}(\alpha^{\varkappa}). \tag{14.}\]
Carrying out the summation over \(h\) and putting \(\operatorname{Ind.}(1-\alpha^{\varkappa})\) alone on one side of the congruence, we have
\[\operatorname{Ind.}(1-\alpha^{\varkappa})\equiv-\operatorname{Ind.}\lambda-\mu\varkappa\operatorname{Ind.}\alpha-2\sum\limits_{1}^{\mu-1}{}_{n}\frac{\operatorname{Ind.}\mathrm{E}_{n}(\alpha^{\varkappa})}{\gamma^{2n}-1}, \Mod{\lambda}. \tag{15.}\]
If we now use the index of the unit \(\mathrm{E}_{n}(\alpha)\) given in the place cited, p. \Go{en-f-K40-128}{128},
\[\EqKey{en-eq-1207-16}\operatorname{Ind.}\mathrm{E}_{n}(\alpha^{\varkappa})\equiv(-1)^{n}(\gamma^{2n}-1)\frac{B_{n}\varkappa^{2n}}{4n}\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}, \Mod{\lambda}, \tag{16.}\]
in which \(B_{n}\) is the \(n\)th \Name{Bernoulli} number, and set, for brevity,
\[\frac{d_0^{\varkappa} l f(e^{v})}{dv^{\varkappa}}=D_{\varkappa},\]
then, on substituting for \(\operatorname{Ind.}\lambda\) the value found in \Go{en-eq-1203-11}{(11.)} and for \(\operatorname{Ind.}(\alpha)\) its value \(\frac{Nf(\alpha)-1}{\lambda}\), we get the following expression for the index of \(1-\alpha^{\varkappa}\):
\[\begin{gathered}\operatorname{Ind.}(1-\alpha^{\varkappa})\equiv\\ -\frac{D_{\lambda}}{\lambda}+\frac{1}{2}\frac{Nf(\alpha)-1}{\lambda}\varkappa+B_{1}D_{\lambda-2}\frac{\varkappa^{2}}{2}-B_{2}D_{\lambda-4}\frac{\varkappa^{4}}{4}+\cdots+(-1)^{\mu}B_{\mu-1}D_{3}\frac{\varkappa^{\lambda-3}}{\lambda-3},\end{gathered} \tag{17.}\]
for the modulus \(\lambda\).

\NFolio{K53}{278}\Head{\SecMark{27-s4}{4}4.}
From the indices of the particular units \(\mathrm{E}_{1}(\alpha)\), \(\mathrm{E}_{2}(\alpha)\), \(\ldots\) \(\mathrm{E}_{\mu-1}(\alpha)\) we can derive a general expression for the index of any unit \(E(\alpha)\) whatever as follows. Since the system of these \(\mu-1\) units is a complete independent system, any given unit \(E(\alpha)\) can be expressed in terms of it in the form
\[\EqKey{en-eq-1209-18}E(\alpha)=\alpha^{m}\mathrm{E}_{1}(\alpha)^{m_{1}}\mathrm{E}_{2}(\alpha)^{m_{2}}\ldots\mathrm{E}_{\mu-1}(\alpha)^{m_{\mu-1}}, \tag{18.}\]
from which we get
\[\operatorname{Ind.}E(\alpha)=m\operatorname{Ind.}\alpha+m_{1}\operatorname{Ind.}\mathrm{E}_{1}(\alpha)+m_{2}\operatorname{Ind.}\mathrm{E}_{2}(\alpha)+\cdots+m_{\mu-1}\operatorname{Ind.}\mathrm{E}_{\mu-1}(\alpha), \tag{19.}\]
where \(m_{1}\), \(m_{2}\), \(\ldots\) \(m_{\mu-1}\) can also be rational fractions, but not ones whose denominators contain \(\lambda\) if, that is, as we have assumed, \(\lambda\) is not a factor in the numerator of any of the first \(\frac{\lambda-3}{2}\) \Name{Bernoulli} numbers. If we now change the root \(\alpha\) in the form \Go{en-eq-1209-18}{(18.)} into the variable \(e^{v}\) and differentiate logarithmically, all the odd derivatives of the logarithm of \(\mathrm{E}_{n}(e^{v})\) are congruent to zero for the modulus \(\lambda\), because this unit has the property that \(\mathrm{E}_{n}(\alpha)=\mathrm{E}_{n}(\alpha^{-1})\). Further, we have
\[\frac{d_0^{2\varkappa} l\mathrm{E}_{n}(e^{v})}{dv^{2\varkappa}}\equiv\sum\limits_{0}^{\mu-1}{}_{h}\gamma^{-2nh}\frac{d_0^{2\varkappa} l e(e^{v\gamma^{h}})}{dv^{2\varkappa}}\equiv\frac{d_0^{2\varkappa} l e(e^{v})}{dv^{2\varkappa}}\sum\limits_{0}^{\mu-1}{}_{h}\gamma^{(2\varkappa-2n)h}, \Mod{\lambda},\]
and because this sum is always congruent to zero except in the case \(\varkappa=n\), when it is congruent to \(\mu\) for the modulus \(\lambda\), we have
\[\left\{\begin{aligned}&\frac{d_0^{2\varkappa} l\mathrm{E}_{n}(e^{v})}{dv^{2\varkappa}}\equiv 0, \Mod{\lambda}, \text{ when } \varkappa \text{ is not equal to } n,\\ &\frac{d_0^{2n} l\mathrm{E}_{n}(e^{v})}{dv^{2n}}\equiv\mu\frac{d_0^{2n} l e(e^{v})}{dv^{2n}}, \Mod{\lambda},\end{aligned}\right. \tag{20.}\]
and because
\[\frac{d_0^{2n} l e(e^{v})}{dv^{2n}}\equiv(-1)^{n+1}(\gamma^{2n}-1)\frac{B_{n}}{2n}, \Mod{\lambda},\]
as was shown in the paper cited, p. \Go{en-f-K40-139}{139}, we have
\[\frac{d_0^{2n} l\mathrm{E}_{n}(e^{v})}{dv^{2n}}\equiv(-1)^{n}(\gamma^{2n}-1)\frac{B_{n}}{4n}, \Mod{\lambda}. \tag{21.}\]
From equation \Go{en-eq-1209-18}{(18.)} we therefore get the following value for the \(2n\)th derivative of \(l E(e^{v})\):
\[\frac{d_0^{2n} l E(e^{v})}{dv^{2n}}\equiv m_{n}\frac{d_0^{2n} l\mathrm{E}_{n}(e^{v})}{dv^{2n}}\equiv m_{n}(-1)^{n}(\gamma^{2n}-1)\frac{B_{n}}{4n},\]
\NFolio{K53}{279}and multiplying by \(\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}\) gives:
\[\frac{d_0^{2n} l E(e^{v})}{dv^{2n}}\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}\equiv m_{n}(-1)^{n}(\gamma^{2n}-1)\frac{B_{n}}{4n}\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}},\]
and hence by formula \Go{en-eq-1207-16}{(16.)},
\[\frac{d_0^{2n} l E(e^{v})}{dv^{2n}}\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}\equiv m_{n}\operatorname{Ind.}\mathrm{E}_{n}(\alpha).\]
Since, moreover, \(\frac{d_0 l E(e^{v})}{dv}\equiv m\), the expression for the index of the arbitrary complex unit \(E(\alpha)\) is thus:
\[\operatorname{Ind.}E(\alpha)\equiv\frac{d_0 l E(e^{v})}{dv}\frac{Nf(\alpha)-1}{\lambda}+\sum\limits_{1}^{\mu-1}{}_{n}\frac{d_0^{2n} l E(e^{v})}{dv^{2n}}\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}, \Mod{\lambda}. \tag{22.}\]

\Right{Berlin, December 1858.}
\selectlanguage{english}\frenchspacing
\UnitStart{28}{PAPER 28}{28. General laws of reciprocity (1860)}
\Source{\emph{Abhandlungen der Königlichen Akademie der Wissenschaften zu Berlin} 1859 (printed 1860), pp.~19--159}
\PaperTitle{On the General Laws of Reciprocity among the Residues and Non-Residues of Powers of Prime Degree.}
\NFolio{K52}{19}\Center{By Mr. Kummer.}
\Center{[Read at the Academy on February 18, 1858, and May 5, 1859.]}
\noindent The laws of reciprocity that hold among the residues and non-residues of powers are in a sense the capstone of the theory of power residues, and at the same time they open the way to further and deeper arithmetical investigations. In these two respects they are of great importance to number theory, but what has given them still greater significance in the historical development of this mathematical discipline is that their proofs, so far as any have been found, have almost always had to be drawn from new fields, unexplored until then, which were thus opened up to science. Because the proofs are so difficult, knowledge of the laws of reciprocity has not so far gone much beyond the quadratic, cubic, and biquadratic laws, although several of the most distinguished mathematicians of recent times have made them the subject of their research.

The credit for first noticing the law of reciprocity for quadratic residues belongs to \Name{Euler}; see his \emph{Commentationes arithmeticae collectae}, vol. 1, p. 486. But no attempt by him to prove it is known. After him, \Name{Legendre}, independently of \Name{Euler}, also found the law and, recognizing its great importance, gave a very ingenious proof. It is incomplete only because it assumes that for every prime of the form \(4n+1\) a prime of the form \(4n+3\) can be found \NFolio{K52}{20}for which the former is a quadratic non-residue. This postulate follows readily from the more general theorem that every arithmetic progression in which the terms do not all have a common factor must contain primes. To remedy this defect in \Name{Legendre}'s proof, Mr. \Name{Dirichlet} later gave a rigorous proof of this property of arithmetic progressions, using the new and exceptionally fruitful methods with which he also found the class number of quadratic forms. These famous works of Mr. \Name{Dirichlet} may therefore be seen as owing their origin to the study of the laws of reciprocity.

The first complete and rigorous proof of the quadratic law of reciprocity was given by \Name{Gauss} in his \emph{Disquisitiones arithmeticae}, p. 124, sq. He showed that if the law holds for all primes up to a certain limit, it remains true when this limit is extended far enough to include one more prime, so that its general validity follows by the familiar inference used in proofs by induction. This proof, which stands out from all the others in using no aids foreign to the domain of congruences of the second degree, was later presented in simpler form by Mr. \Name{Dirichlet} in \Name{Crelle}'s Journal, vol. 47, p. 139.

The second proof of the \emph{theorema fundamentale,} as \Name{Gauss} calls this law of reciprocity for quadratic residues, is likewise in the \emph{Disquisitiones arithmeticae,} p. 414, sq., where it is derived from the theory of quadratic forms. I will have occasion below to develop its underlying ideas more fully, since they are the ones I have used in the first proof of the general law of reciprocity, the proof I intend to give in the present memoir.

Besides the two proofs in the \emph{Disquisitiones arithmeticae}, \Name{Gauss} later gave four other proofs of the same theorem in the Commentaries of the Göttingen Academy. Two of them, namely those \Name{Gauss} designates as the third and the fifth, are almost as elementary as the first proof, since they leave the domain of congruences of the second degree \NFolio{K52}{21}only to call upon a theorem about pure congruences of higher degrees. Both proofs also rest on the very same theorem, which is not hard to prove. By counting the least positive residues of an arithmetic progression that are greater than half the modulus, it gives a criterion for whether a given number is a quadratic residue or non-residue of that modulus. The main difference between them is only in how these residues are counted: in one proof they are considered by themselves, and in the other they are expressed by the greatest integers contained in certain fractional numbers. The proof \Name{Eisenstein} gave in \Name{Crelle}'s Journal, vol. 28, p. 246, can also be seen as a modification of these proofs of \Name{Gauss}. For it differs from Gauss's third proof only in calling on geometric intuition and representing the greatest integers contained in the fractions by the number of lattice points of a grid that lie within certain limits.

The other two proofs of Gauss have their source in the theory of cyclotomy. The theory shows how the square root of any given number can be expressed as a polynomial in roots of unity, leaving just one point undecided: whether this expression gives the value of the square root with the positive or the negative sign. Determining this sign is the chief subject of Gauss's paper that contains the fourth proof of the quadratic law of reciprocity and is entitled \emph{Summatio quarundam serierum singularium}. Finding this sign is interesting both for the simplicity of the result, which holds for primes and composite numbers alike, and for the difficulty of the proof. In a paper read before the Academy in 1835, Mr. \Name{Dirichlet} later determined the sign, and gave the proof of the law of reciprocity based on it, by a different method using definite integrals.

Gauss's sixth proof also rests on cyclotomy, and specifically on the same expression for the square root of \(p\) in terms of \(p\)th roots of unity. It differs essentially from the other in that it does not require the sign of the square root to be determined. The real core of this proof is \NFolio{K52}{22}somewhat veiled in \Name{Gauss}'s presentation, because he uses an indeterminate variable \(x\) in place of the \(p\)th root of unity. As a result, he has to use congruences among polynomials in \(x\) for the modulus \(1+x+x^2+\ldots+x^{p-1}\), whereas giving \(x\) the particular value of a primitive \(p\)th root of unity yields simple equations instead. This simplification of Gauss's sixth proof was first carried out by \Name{Jacobi}, who communicated it by letter to \Name{Legendre} in 1827; Legendre included it in the third edition of his théorie des nombres in 1830. A proof of the law of reciprocity given by \Name{Cauchy} in Férussac's bulletin in 1829 also agrees in substance with Jacobi's presentation of Gauss's proof. In 1844, \Name{Eisenstein}, who had remained unaware of \Name{Jacobi}'s and \Name{Cauchy}'s work on the subject, reproduced the same proof in \Name{Crelle}'s Journal, vol. 28, p. 41.

The other proofs of the quadratic law of reciprocity that remain to be mentioned are all connected with the theory of cyclotomy. The one closest to the proofs given by \Name{Jacobi} and \Name{Cauchy} is that given by Mr. \Name{Liouville} in vol. 12 of his journal, p. 95. It differs from them chiefly in that Mr. \Name{Liouville} expresses the square root of \(p\) not as a \Sp{sum} of \(p\)th roots of unity but as a \Sp{product} of differences of these roots of unity. If we do not wish to use the results already established in cyclotomy, the latter expression is much easier to construct directly, and it therefore has an advantage over the former. Mr. \Name{Lebesgue}'s proof, in Liouville's Journal, vol. 3, p. 134, rests on expanding in full a power of the expression for the square root of \(p\) in terms of roots of unity, so as to get the \(\frac{1}{2}(q-1)\)th power of \(p\) without dropping the multiples of \(q\). The coefficients of this expansion, which take only three distinct values, are defined in the familiar way by the number of solutions of certain congruences, and from the expression thus found for the \(\frac{1}{2}(q-1)\)th power of \(p\) the law of reciprocity for the two primes \(p\) and \(q\) follows without difficulty. The proof given by \Name{Eisenstein} in \Name{Crelle}'s Journal, vol. 27, p. 322, follows Mr. \Name{Lebesgue}'s very closely, although it \NFolio{K52}{23}seems to start from quite different principles. In it \Name{Eisenstein} uses certain numerical expressions put together combinatorially from the familiar Legendre symbols, whose values are only \(+1\) and \(-1\), according as one number is a residue or non-residue of the other. With these expressions he represents the \(\frac{1}{2}(q-1)\)th power of \(p\) so that dropping the multiples of \(q\) gives the law of reciprocity. But if we look more closely at these expressions of Eisenstein's, we can easily see that they come from cyclotomy, a fact \Name{Eisenstein} himself passed over in silence. We recognize that they are nothing more than the coefficients in the expansion of a power of the expression for \(\sqrt{p}\) in terms of the \(p\)th roots of unity, and that they agree in substance with the numbers Mr. \Name{Lebesgue} defined by the number of solutions of certain congruences. This, too, was shown by Mr. \Name{Lebesgue} in Liouville's Journal, vol. 12, p. 457.

But the proof \Name{Eisenstein} gave in \Name{Crelle}'s Journal, vol. 29, p. 177, is rightly held to be one of the finest proofs of this theorem, so often proved by the most distinguished mathematicians. In it Legendre's symbol \(\left(\frac{p}{q}\right)\) is expressed in terms of circular functions in such a way that, on interchanging \(p\) and \(q\), the expression remains unchanged apart from an easily determined change of sign. This proof too is connected with the theory of cyclotomy, in that the expression for \(\left(\frac{q}{p}\right)\) contains only the sines of multiples of \(\frac{2\pi}{p}\), which are on exactly the same footing as the \(p\)th roots of unity. Moreover, this expression is closely related to the product expression for the square root of \(p\) used by Mr. \Name{Liouville} in his proof. This proof of Eisenstein's is noteworthy for its exceptional elegance alone, but it gains still more in value because, as \Name{Eisenstein} himself showed, it can also be applied without any particular difficulty to the biquadratic and cubic laws of reciprocity if elliptic functions with certain moduli are used instead of circular functions.

What has been accomplished so far in the field of laws of reciprocity for residues and non-residues of higher powers is confined chiefly to complete proofs of these laws for \NFolio{K52}{24}biquadratic and cubic residues and non-residues, and beyond that only to certain very special cases. But it is precisely this work that has had the most significant consequences for all the subsequent development of number theory, because it has enlarged the domain of this mathematical discipline infinitely many times over, in \Name{Gauss}'s own words: \emph{ut campus Arithmeticae sublimioris infinities quasi promoveatur.}\Qm{9}\Qt{9}{``so that the domain of higher arithmetic may be extended, as it were, an infinite number of times.''} The idea behind this enlargement of number theory, as simple as it is far-reaching, was to introduce complex integers that can be looked at from the same points of view as ordinary integers. It was first set down in Gauss's paper on biquadratic residues, which appeared in 1828 but had already been submitted to the Göttingen Academy in 1825, and it was developed further in a second paper on the same subject from 1832. In \Name{Jacobi}'s opinion this idea did not grow out of arithmetic alone; the theory of elliptic functions played a part, particularly the lemniscatic functions, for which complex multiplication by numbers of the form \(a+b\sqrt{-1}\) and the corresponding division hold. \Name{Gauss} had already known about this on his own more than a quarter of a century before the work of \Name{Abel} and \Name{Jacobi} made it the common property of science. To be sure, in Gauss's presentation of the idea of complex numbers there is no trace of the origin \Name{Jacobi} conjectured. But since \Name{Gauss} in his papers was more concerned with building up mathematical truths according to the rules of the art than with showing how they arose, and since, as he himself put it, he took down the scaffolding once the building was finished, it is hard to tell whether the lemniscatic functions really were among the beams of the scaffolding with which he built this imperishable work. In the theory of biquadratic residues, what seems to prompt the introduction of complex numbers of the form \(a+b\sqrt{-1}\) is that the biquadratic laws of reciprocity are very complicated for ordinary primes, particularly for primes of the form \(4n+1\), which can be expressed as sums of two squares, but that these laws of reciprocity take their simplest form when we decompose the ordinary primes of the form \(p=a^2+b^2\) into the imaginary factors \(a+b\sqrt{-1}\) and \(a-b\sqrt{-1}\) and state the laws of reciprocity among these factors, taking them as the true primes for the present \NFolio{K52}{25}question. It is this new principle that raises the two papers of Gauss just mentioned to the status of documents of a significant epoch in the historical development of number theory, an epoch that also exerted a great influence on related mathematical disciplines. The new theorems on biquadratic residues contained in the papers, by contrast, recede into the background. For \Name{Gauss} proved in full only the theorems that must be called the supplementary theorems for the biquadratic law of reciprocity, since they give just the biquadratic characters of the numbers to which the general expression of that law does not extend. The complete law of reciprocity for the residues of fourth powers he only stated, and his proof of it, which was to follow in the third paper, never appeared.

The first of the two papers by Gauss just mentioned had not yet appeared. All that had appeared was a preliminary announcement in the Göttinger gelehrten Anzeigen, from which one could learn no more than that the answer to the question whether a number was a biquadratic residue of a given prime or not depended on the numerical values of the indeterminates in certain quadratic forms in which the modulus could be expressed. It was then that Mr. \Name{Dirichlet} published a paper on biquadratic residues in \Name{Crelle}'s Journal, vol. 3, p. 35. In it, without being able to make use of Gauss's new principle of complex numbers, which was not yet known, he had already gone very deep into the theory of biquadratic residues by applying the theory of quadratic forms and residues alone, though he was unable to find their law of reciprocity.

In that same year, 1827, \Name{Jacobi} found a rich source for the laws of reciprocity for power residues in the theory of cyclotomy, which he had greatly simplified and developed further. From it he was able to derive not only the proof of the quadratic law of reciprocity already mentioned above, but also the theorems on cubic residues that he set out in \Name{Crelle}'s Journal, vol. 2, p. 66; from it, too, by applying Gauss's new principle some time later, he derived and proved the complete laws of reciprocity for cubic and biquadratic \NFolio{K52}{26}residues in their simplest form. The only place where \Name{Jacobi} gave the full development of these theorems was in his lectures on number theory to his students in Königsberg, where the theory of cyclotomy formed the very core of the course. Their notebooks then carried the theorems further afield. \Name{Jacobi} also made two communications on the subject to the Academy here, in 1837 and 1839, which were published in the Monatsberichte. In the latter of these communications he also expresses the expectation that he will be able to derive the laws of reciprocity for fifth and eighth powers in the same way from the same source, an expectation that could not be fulfilled, as we will see in more detail shortly.

Apart from \Name{Gauss}, \Name{Jacobi}, and \Name{Dirichlet}, only \Name{Eisenstein} worked independently and successfully in this field of cubic and biquadratic residues. His first proofs, of the cubic law of reciprocity in \Name{Crelle}'s Journal, vol. 27, p. 289, and of the biquadratic law in the same journal, vol. 28, p. 53, are admittedly just the same as those \Name{Jacobi} had found more than ten years earlier. And his proof of the biquadratic law of reciprocity in \Name{Crelle}'s Journal, vol. 28, p. 223, which corresponds to the proof discussed above in the same journal, vol. 27, p. 322, and like it conceals its descent from cyclotomy, is ingenious, as all of \Name{Eisenstein}'s work is, but its originality is more apparent than real. Yet \Name{Eisenstein} did not stop there, and soon gave new proofs of these laws that rank among his finest achievements and rightly won the admiration of the foremost mathematicians. These are the proofs already mentioned in passing above. They cover the quadratic, cubic, and biquadratic laws of reciprocity in much the same way: the proof of the cubic law uses elliptic functions with modulus \(k=\sin\frac{\pi}{12}\), and the proof for biquadratic residues uses elliptic functions with modulus \(k=\sin\frac{\pi}{4}=\sqrt{\frac{1}{2}}\), the lemniscatic functions. Thus all these cases use \Sp{periodic} functions which, at the particular values of their variables corresponding to aliquot parts of their periods, become roots of algebraic equations with integer coefficients. It was quite natural that \Name{Eisenstein} \NFolio{K52}{27}should have believed that in this use of periodic functions he had found the true source for the laws of reciprocity for higher power residues as well, and he went so far as to announce a longer work on them. So far, however, neither he nor anyone else has succeeded with the help of these principles in proving, or even finding, any higher laws of reciprocity. His own efforts in this direction failed already at the eighth powers, for which he was able to find only special results on the reciprocity relation. Likewise, in a later paper on the general laws of reciprocity for the residues of powers whose exponent is an arbitrary prime, which \Name{Jacobi} communicated to the Academy in 1850 and which was published in its Monatsberichte, \Name{Eisenstein} was able to work out only a very restricted case, namely the one in which one of the two primes being compared is non-complex. Nor did he use for this the principles on which he had previously set his hopes. He used only the methods of cyclotomy, and specifically the expressions I had found that represent the complex numbers of cyclotomy decomposed into their actual or ideal prime factors. Finally, there is one more paper by \Name{Eisenstein} to mention, in \Name{Crelle}'s Journal, vol. 39, p. 351, in which he sets out to find the general laws of reciprocity by induction. But the path he took did not lead to his goal and yielded no result at all.

The real reason why all the very different and ingenious methods mentioned here, thoroughly suited as they are to quadratic, cubic, and biquadratic residues, have been either wholly inapplicable or applicable only within very narrow limits to the search for the higher laws of reciprocity lies in a peculiarity of the complex numbers on which these laws must be based. As soon as we go beyond fourth powers, there are infinitely many units. The complex primes have quite different characters as residues or non-residues depending on how we choose the units that can go with them. The simplest laws of reciprocity can therefore be stated only after we have specified these units in the right way, that is, after we have chosen the complex primes \NFolio{K52}{28}in question in the form best suited to the question at hand. Moreover, since the laws of reciprocity for \(\lambda\)th power residues, with \(\lambda\) taken to be a prime, must be stated for any two complex primes formed from \(\lambda\)th roots of unity, investigating these laws necessarily requires a complete theory of these complex numbers, especially of their prime factors and units. An essential part of this is the extension of Gauss's principle that I introduced into number theory through \Sp{ideal} numbers. Without them, complex numbers would in most cases have no true prime factors at all, that is, none that must be contained in a given complex number as its unchanging elements. We even need to know the class number of these ideal numbers, to distinguish the exponents \(\lambda\) for which this class number is not divisible by \(\lambda\) from those to which a class number divisible by \(\lambda\) belongs, and to know the special properties the units have according to whether the exponent \(\lambda\) of the root is of one kind or the other. Only after I had worked out in sufficient detail this whole theory of complex numbers formed from \(\lambda\)th roots of unity, with the intention, stated in my very first paper on the subject, of being able to use it for the higher laws of reciprocity, did I set about investigating the laws themselves. In 1847 I succeeded in finding them in their simplest form for residues of \(\lambda\)th powers when \(\lambda\) is a prime for which the class number of the ideal numbers is not divisible by \(\lambda\). After verifying them over a fairly wide range with computed tables, I communicated them in January 1848 to Messrs. \Name{Dirichlet} and \Name{Jacobi}, and later, in May 1850, to the Royal Academy as well; see the Monatsberichte. It now remained to prove the laws I had found. The means I first turned to for this purpose was the theory of cyclotomy, which had already furnished the simplest proofs of all the laws of reciprocity worked out so far, and from which I could expect all the more because my work on complex numbers had substantially advanced it. By this means I did indeed find simple proofs of the \NFolio{K52}{29}supplementary theorems to the general law of reciprocity, namely the characters or indices of the units and of the number \(1-\alpha\), the prime factor of \(\lambda\). I communicated these proofs to the Royal Academy at the same time as the general law of reciprocity, which was supported only by induction. But I soon realized that cyclotomy alone could not give the complete laws of reciprocity for \(\lambda\)th power residues between any two complex primes when \(\lambda\) is greater than three, or, what amounts to the same thing, when there are infinitely many units besides the simple units \(\pm 1\), \(\pm\alpha\), \(\ldots\) \(\pm\alpha^{\lambda-1}\). The reason is that in all the complex numbers of cyclotomy the conjugate prime factors, actual or ideal, occur only in such combinations that if one of them is multiplied by a unit \(E(\alpha)\) for which \(E(\alpha)=E(\alpha^{-1})\), and the prime factors conjugate to it by the corresponding conjugate units, these complex numbers of cyclotomy are left entirely unchanged. For this reason cyclotomy can give no laws of reciprocity in which a different choice of such units in the complex primes makes a difference in the power-residue character. This obstacle to finding the general laws of reciprocity, which the theory of cyclotomy cannot surmount, has not been overcome by other methods in the work of \Name{Jacobi} and \Name{Eisenstein}, not even in a single special case. I took the first step beyond this limit in a proof, in \Name{Crelle}'s Journal, vol. 50, p. \Go{en-f-K42-212}{212}, of the law of reciprocity for \(\lambda\)th power residues that holds between any two conjugate complex primes. I did so with the help of certain expressions formed from units that contain \Name{Lagrange}'s resolvent of cyclotomy as a special case and can therefore be seen as a generalization of cyclotomy. But even this new instrument, very useful for the theory of complex numbers in general and one I will also use often in the present investigation, did not give me the complete proofs of the laws of reciprocity. In the end I found myself obliged to give up the path I had followed until then, that of generalizing cyclotomy, and to look for other means and other ways forward. I turned my attention to the method of Gauss's second proof of the \emph{theorema fundamentale}, which is based on the theory of quadratic forms. Although the method of this proof had until then \NFolio{K52}{30}been confined to quadratic residues, its principles seemed to me to have the kind of generality that gave me hope they could also be applied successfully to the study of residues of higher powers, and this expectation of mine has indeed been fulfilled.

The heart of this second proof of Gauss lies in the division of the classes of quadratic forms of a given determinant into \emph{genera,} which are determined by the characters of the classes, and in particular in the fact that the number of \emph{genera} that actually exist is at most half the number of assignable ones, that is, of those that could possibly occur given the available characters of the classes. After establishing this point by examining the \emph{Classes ancipites}, \Name{Gauss} proves the law of reciprocity by showing that if it did not hold, the number of \emph{genera} that actually exist would have to be greater than half the number that are merely assignable. Now to work out, on these principles, the laws of reciprocity for the residues and non-residues of \(\lambda\)th powers, we must take as our basis, instead of forms of degree two with two indeterminates, forms of degree \(\lambda\) with \(\lambda\) indeterminates, and specifically forms whose coefficients are not ordinary integers but complex integers formed from \(\lambda\)th roots of unity. The theory of these forms of degree \(\lambda\) must also be worked out as far as the point corresponding to the place where Gauss's proof comes in the theory of quadratic forms, and indeed considerably further. For in the theory of \(\lambda\)th power residues we must distinguish not only residues from non-residues but also the \(\lambda-1\) different kinds of non-residues. This makes it necessary, at least in certain principal cases, to determine exactly the number of \emph{genera} that actually exist, and not merely to find a limit that this number can never exceed. This formidable task has evidently stood in the way until now of applying the principles of this proof of Gauss to the study of higher power residues. I myself would not have ventured to undertake it had I not been convinced that certain special forms of \NFolio{K52}{31}degree \(\lambda\) with complex coefficients, suitably chosen for the present purpose, might suffice, and had I not had in my principle of ideal factors of complex numbers a way to replace the study of decomposable forms of degree \(\lambda\) with the far simpler study of the complex numbers formed from the roots of an equation of degree \(\lambda\) and of their ideal factors.

For the present purpose I use two theories of complex numbers, one above the other. The lower, which contains only the roots of the equation \(\alpha^{\lambda}=1\), can be taken as known from my earlier work, while the higher contains, besides this \(\lambda\)th root of unity, the root of an equation of degree \(\lambda\). This higher theory of complex numbers is then divided further into three distinct levels, which stand to one another in the same relation as the \emph{Ordines derivati} to the \emph{Ordo primitivus,} a relation that has a peculiar meaning in the theory of complex numbers: certain complex numbers that cannot be represented at the lower level as actual \Sp{integers}, but only as actual \Sp{fractions}, and must therefore count as ideal, can be represented at the higher level as actual complex integers. The idea behind this use of different theories of complex numbers, one above another, is that what is difficult or perhaps impossible to find in the theory of ordinary numbers must be sought in a properly chosen complex theory, and that what even this theory fails to yield must in turn be sought in a suitable higher theory, and so on until the goal we set ourselves is fully reached. This idea, incidentally, should be seen merely as a simple consequence of Gauss's original idea of introducing complex integers in the first place. There are already examples, too, of ascending from one complex theory to a higher one. For example, when in Jacobi's proof of the cubic law of reciprocity \(\alpha^3=1\) and \(x^p=1\), and \(p\) is a prime of the form \(6n+1\), the use of Lagrange's resolvent of cyclotomy, which contains both roots \(\alpha\) and \(x\) at once, is nothing other than an ascent from complex numbers containing \(\alpha\) alone to complex numbers in the higher theory containing the roots \(\alpha\) and \(x\).

\NFolio{K52}{32}Now that I have set out where the theory of power residues stands, as well as the ideas that will guide its further development, I will develop in the present memoir the theory of the complex numbers on which the proof to be given here of the general laws of reciprocity is based, as far as is necessary for the present purpose. I will then give the proof of the laws of reciprocity themselves, establishing them completely and rigorously, with exactly the scope they had when I communicated them without proofs to the Royal Academy in May 1850.

\Head{\SecMark{28-s1}{§ 1. Definition and General Properties of the Complex Numbers on Which the Present Investigation Is Based}§ 1.\NL Definition and General Properties of the Complex Numbers on Which the Present Investigation Is Based.}
The complex numbers to be used in the following investigation are to contain not only the roots of the equation of degree \(\lambda-1\),
\[\alpha^{\lambda-1}+\alpha^{\lambda-2}+\alpha^{\lambda-3}+\ldots+\alpha+1=0,\tag{1.}\]
but also the roots of the equation of degree \(\lambda\),
\[\EqKey{en-eq-1231-2}w^{\lambda}=D(\alpha),\tag{2.}\]
in which \(D(\alpha)\) is a complex integer containing only the root \(\alpha\). If this number \(D(\alpha)\), which we will call the determinant of the complex numbers containing the roots \(\alpha\) and \(w\), is not a perfect \(\lambda\)th power, then equation \Go{en-eq-1231-2}{(2.)} is irreducible in the sense that it cannot be decomposed into factors whose coefficients are complex integers containing only the root \(\alpha\).

Every polynomial in the roots \(\alpha\) and \(w\) with integer coefficients is to count as a complex integer formed from these roots, and will be called, for short, a \Sp{complex number in \(w\)}. Since equation \Go{en-eq-1231-2}{(2.)} allows us to replace powers of \(w\) whose exponent is greater than \(\lambda-1\) by lower powers, every complex number in \(w\) can be put in the form
\[F(w)=A+A_1w+A_2w^2+\ldots+A_{\lambda-1}w^{\lambda-1},\tag{3.}\]
in which the coefficients \(A\), \(A_1\), \(A_2\), \(\ldots\) \(A_{\lambda-1}\) are complex integers containing only \NFolio{K52}{33}the root \(\alpha\). To distinguish them from those that contain \(w\) as well, we will call them, for short, \Sp{complex numbers in \(\alpha\)}. It also follows from the irreducibility of equation \Go{en-eq-1231-2}{(2.)} that any given complex number in \(w\) can be put in this form in only one way.

The numbers \Sp{conjugate} to a complex number \(F(w)\) are those we get by giving the root \(w\) its \(\lambda\) different values \(w\), \(w\alpha\), \(w\alpha^2\), \(\ldots\) \(w\alpha^{\lambda-1}\). The product of these \(\lambda\) conjugate numbers,
\[F(w)F(w\alpha)F(w\alpha^2)\ldots F(w\alpha^{\lambda-1})=NF(w),\]
is called the norm of any one of them, and is a complex number in \(\alpha\).

We will also consider separately one particular kind of complex number formed from the roots of equation \Go{en-eq-1231-2}{(2.)}, in which these roots occur not individually but only in the following specific combinations:
\[\EqKey{en-eq-1234-4}\begin{aligned} z_0&=\varrho(1+w+w^2+\ldots+w^{\lambda-1})\\ z_1&=\varrho(1+\alpha w+\alpha^2w^2+\ldots+\alpha^{\lambda-1}w^{\lambda-1})\\ z_2&=\varrho(1+\alpha^2w+\alpha^4w^2+\ldots+\alpha^{2\lambda-2}w^{\lambda-1})\\ \vdots&\\ z_{\lambda-1}&=\varrho(1+\alpha^{\lambda-1}w+\alpha^{2\lambda-2}w^2+\ldots+\alpha^{(\lambda-1)^2}w^{\lambda-1}). \end{aligned}\tag{4.}\]
Here \(\varrho\) is an abbreviation for the number \(1-\alpha\), which occurs very frequently, and this letter will retain that meaning throughout what follows.

The general expression
\[z_k=\varrho(1+\alpha^kw+\alpha^{2k}w^2+\ldots+\alpha^{(\lambda-1)k}w^{\lambda-1})\]
can also be put in the form
\[z_k=\frac{\varrho(1-D(\alpha))}{1-\alpha^kw},\]
and thus gives
\[\alpha^kw=1-\frac{\varrho(1-D(\alpha))}{z_k}.\]

Multiplying this equation by \(z_k\) and raising both sides to the \(\lambda\)th power gives the following equation of degree \(\lambda\):
\[D(\alpha)z_k^{\lambda}=\left(z_k-\varrho(1-D(\alpha))\right)^{\lambda}.\]
Since \(k\) does not occur in its coefficients, all \(\lambda\) values \(z_0\), \(z_1\), \NFolio{K52}{34}\(z_2\), \(\ldots\) \(z_{\lambda-1}\) must satisfy it as roots. Thus if we write \(z\) for \(z_k\) and expand in powers of \(z\), we get
\[\EqKey{en-eq-1236-5}z^{\lambda}-\lambda\varrho z^{\lambda-1}+\frac{\lambda(\lambda-1)}{1\cdot 2}\varrho^2(1-D(\alpha))z^{\lambda-2}-\ldots-\varrho^{\lambda}(1-D(\alpha))^{\lambda-1}=0.\tag{5.}\]
We take this as the equation on which this particular kind of complex number in \(w\) is based, in the sense that every polynomial in its roots with complex integers in \(\alpha\) as coefficients is to count as a complex number of this particular kind. To distinguish them from the more general complex numbers in \(w\), we will call those formed from the roots of equation \Go{en-eq-1236-5}{(5.)} \Sp{complex numbers in \(z\)}.

If we take two distinct roots of equation \Go{en-eq-1236-5}{(5.)},
\[z_k=\frac{\varrho(1-D(\alpha))}{1-\alpha^kw},\quad z_h=\frac{\varrho(1-D(\alpha))}{1-\alpha^hw},\]
and eliminate the quantity \(w\) from these expressions, we get
\[z_kz_h=\frac{\varrho(1-D(\alpha))}{\alpha^h-\alpha^k}(\alpha^hz_h-\alpha^kz_k).\tag{6.}\]

This formula shows how the product of any two distinct roots of equation \Go{en-eq-1236-5}{(5.)} is expressed as a linear function of those same roots, with coefficients that are complex integers in \(\alpha\), since the denominator \(\alpha^h-\alpha^k\) cancels against the factor \(\varrho=1-\alpha\) in the numerator. But the square of any root \(z_k\) can also be expressed as a linear function of all the roots. For equation \Go{en-eq-1236-5}{(5.)} gives the sum of all the roots,
\[\EqKey{en-eq-1238-7}z_0+z_1+z_2+\ldots+z_{\lambda-1}=\lambda\varrho,\tag{7.}\]
so if we multiply by \(z_k\) and express the products of two distinct roots as linear functions, we get \(z_k^2\) as a linear function of all the roots, again with \Sp{integral} complex coefficients. Thus, since the product of any two roots of equation \Go{en-eq-1236-5}{(5.)}, whether distinct or the same, can be expressed as a linear polynomial in all the roots with integral coefficients, it follows at once that the same holds for any product of arbitrarily many roots, and therefore for every polynomial in the roots. We thus have the following theorem:

(I.) \Sp{Every polynomial in the roots \(z_0\), \(z_1\), \(\ldots\) \(z_{\lambda-1}\) can be expressed as a linear function of these roots, and} \NFolio{K52}{35}\Sp{if the coefficients of this polynomial are complex integers in \(\alpha\), then the coefficients of its expression in linear form are likewise all complex integers in \(\alpha\).}

Thus the complex numbers in \(z\) can always be written in the following form:
\[F(z)=C+Bz+B_1z_1+B_2z_2+\ldots+B_{\lambda-1}z_{\lambda-1}.\tag{8.}\]
The coefficients \(C\), \(B\), \(B_1\), \(\ldots\) \(B_{\lambda-1}\) are complex integers in \(\alpha\). We can also use equation \Go{en-eq-1238-7}{(7.)} to simplify this form of \(\lambda+1\) terms so that it contains one term fewer. In general, the first term \(C\) cannot be eliminated in this way without making the coefficients of this form fractions with denominator \(\lambda\varrho\), but any other term can be eliminated without this drawback. Removing the last term gives the form
\[\EqKey{en-eq-1240-9}F(z)=C+Bz+B_1z_1+B_2z_2+\ldots+B_{\lambda-2}z_{\lambda-2}.\tag{9.}\]

\Sp{A given complex number \(F(z)\) can be put in this form in only \emph{one} way.} For if the number \(F(z)\) had two distinct representations in the same form, subtracting one from the other would give an equation of the form
\[\EqKey{en-eq-1241-10}0=c+bz+b_1z_1+b_2z_2+\ldots+b_{\lambda-2}z_{\lambda-2},\tag{10.}\]
whose coefficients \(c\), \(b\), \(b_1\), \(\ldots\) \(b_{\lambda-2}\) would not all be zero at once. If we now use the expressions \Go{en-eq-1234-4}{(4.)} to express all the roots \(z\), \(z_1\), \(\ldots\) \(z_{\lambda-2}\) in terms of \(w\), we get an equation of the form
\[\EqKey{en-eq-1241-11}0=c+\varrho m+\varrho m_1w+\varrho m_2w^2+\ldots+\varrho m_{\lambda-1}w^{\lambda-1},\tag{11.}\]
in which the quantities \(m\), \(m_1\), \(m_2\), \(\ldots\) \(m_{\lambda-1}\) have the following values:
\[\begin{aligned} m&=b+b_1+b_2+\ldots+b_{\lambda-2}\\ m_1&=b+\alpha b_1+\alpha^2b_2+\ldots+\alpha^{\lambda-2}b_{\lambda-2}\\ m_2&=b+\alpha^2b_1+\alpha^4b_2+\ldots+\alpha^{2\lambda-4}b_{\lambda-2}\\ \vdots&\\ m_{\lambda-1}&=b+\alpha^{\lambda-1}b_1+\alpha^{2\lambda-2}b_2+\ldots+\alpha^{(\lambda-1)(\lambda-2)}b_{\lambda-2} \end{aligned}.\]
But since the equation \(w^{\lambda}=D(\alpha)\) is irreducible, equation \Go{en-eq-1241-11}{(11.)} can hold only if the coefficients of the individual powers of \(w\) are all zero, so we have \NFolio{K52}{36}\[m_1=0,\quad m_2=0,\quad\ldots\quad m_{\lambda-1}=0\text{ and }c+\varrho m=0.\]
The first \(\lambda-1\) equations necessarily give
\[b=0,\quad b_1=0,\quad b_2=0,\quad\ldots\quad b_{\lambda-2}=0,\]
since the determinant of this system of linear equations is not zero. It then follows that \(m=0\) must also hold, and so \(c=0\) as well. Thus equation \Go{en-eq-1241-10}{(10.)} cannot hold unless each of its coefficients is zero, from which it follows that the complex number \(F(z)\) can be put in form \Go{en-eq-1240-9}{(9.)} in only one way.

We take the complex numbers \Sp{conjugate} to \(F(z)\) to be those we get by increasing the indices of all the roots \(z\), \(z_1\), \(z_2\), \(\ldots\) \(z_{\lambda-2}\) by one and the same number, with any indices greater than \(\lambda-1\) replaced by their least residues for the modulus \(\lambda\). We will denote the \(\lambda\) conjugate numbers we get in this way simply by \(F(z)\), \(F(z_1)\), \(F(z_2)\), \(\ldots\) \(F(z_{\lambda-1})\), so that in general
\[F(z_k)=C+Bz_k+B_1z_{k+1}+B_2z_{k+2}+\ldots+B_{\lambda-1}z_{k+\lambda-1}\]
represents any number conjugate to \(F(z)\). The product of all the conjugate numbers,
\[F(z)F(z_1)F(z_2)\ldots F(z_{\lambda-1})=NF(z),\]
which gives the norm of any one of them, is, as a symmetric function of all the roots of equation \Go{en-eq-1231-2}{(2.)}, just a complex number in \(\alpha\).

\Head{\SecMark{28-s2}{§ 2. The Relation Between Complex Numbers in z and in w}§ 2.\NL The Relation Between Complex Numbers in \(z\) and in \(w\).}
All complex integers in \(z\) are also complex integers in \(w\), for the roots \(z_0\), \(z_1\), \(z_2\) \(\ldots\) \(z_{\lambda-1}\) themselves are polynomials in \(w\) with integral coefficients. Conversely, every polynomial in \(w\) can also be expressed as a linear function of the roots \(z_0\), \(z_1\), \(z_2\) \(\ldots\) \(z_{\lambda-1}\), but in general only at the cost of fractions among the coefficients of this linear function. In fact, by inverting the system of equations that gives \(z_0\), \(z_1\) \(\ldots\) \(z_{\lambda-1}\) as functions of \(w\), we get \NFolio{K52}{37}\[\EqKey{en-eq-1244-1}\begin{aligned} \lambda\varrho&=z_0+z_1+z_2+\ldots+z_{\lambda-1}\\ \lambda\varrho w&=z_0+\alpha^{-1}z_1+\alpha^{-2}z_2+\ldots+\alpha^{-\lambda+1}z_{\lambda-1}\\ \lambda\varrho w^2&=z_0+\alpha^{-2}z_1+\alpha^{-4}z_2+\ldots+\alpha^{-2\lambda+2}z_{\lambda-1}\\ \vdots&\\ \lambda\varrho w^{\lambda-1}&=z_0+\alpha^{-(\lambda-1)}z_1+\alpha^{-(2\lambda-2)}z_2+\ldots+\alpha^{-(\lambda-1)(\lambda-1)}z_{\lambda-1} \end{aligned}.\tag{1.}\]
If we now multiply the general expression for a complex integer in \(w\),
\[F(w)=A+A_1w+A_2w^2+\ldots+A_{\lambda-1}w^{\lambda-1},\]
by \(\lambda\varrho\) and use these formulas to express the quantities \(\lambda\varrho\), \(\lambda\varrho w\), \(\lambda\varrho w^2\) \(\ldots\) \(\lambda\varrho w^{\lambda-1}\) in terms of the roots \(z_0\), \(z_1\) \(\ldots\) \(z_{\lambda-1}\), we get an expression for \(\lambda\varrho F(w)\) as a linear function of these roots with integral coefficients. With summation signs this can be written as follows:
\[\lambda\varrho F(w)=\sum\limits_{0}^{\lambda-1}{}_{k}\sum\limits_{0}^{\lambda-1}{}_{h}A_k\alpha^{-kh}z_h.\]
If we now eliminate \(z_{\lambda-1}\) using the first of equations \Go{en-eq-1244-1}{(1.)} and divide by \(\varrho\), we get
\[\EqKey{en-eq-1244-2}\lambda F(w)=\sum\limits_{0}^{\lambda-1}{}_{k}\sum\limits_{0}^{\lambda-2}{}_{h}\frac{A_k(\alpha^{-kh}-\alpha^k)}{1-\alpha}z_h+\lambda\sum\limits_{0}^{\lambda-1}{}_{k}A_k.\tag{2.}\]
Since the denominator \(1-\alpha\) cancels against the factor \(\alpha^{-kh}-\alpha^k\) in the numerator, all the coefficients of this linear expression are integral, and we therefore have the theorem:

\LineKey{en-eq-1245-I}(I.) \Sp{\(\lambda\) times any complex integer in \(w\) can always be expressed as a complex integer in \(z\).}

For the more specific complex number \((1-w)^n\), where \(n<\lambda\), we have
\[A=1,\quad A_1=-\frac{n}{1}\quad A_2=+\frac{n(n-1)}{2},\quad\ldots,\]
and consequently
\[\lambda(1-w)^n=\sum\limits_{0}^{\lambda-2}{}_{h}\frac{(1-\alpha^{-h})^n-(1-\alpha)^n}{1-\alpha}z_h.\]
Since the number \(\lambda\) contains the factor \(\varrho=1-\alpha\) exactly \(\lambda-1\) times and otherwise only units, we have \(\varrho^{\lambda-1}=\lambda E(\alpha)\), where \(E(\alpha)\) denotes a unit. Thus, multiplying by \(E(\alpha)\) and dividing by \(\varrho^{n-1}\), we get \NFolio{K52}{38}\[\varrho^{\lambda-n}(1-w)^n=E(\alpha)\sum\limits_{0}^{\lambda-2}{}_{h}\left(\left(\frac{1-\alpha^{-h}}{1-\alpha}\right)^n-1\right)z_h.\]
It follows \Sp{that \(\varrho^{\lambda-n}(1-w)^n\) can be expressed as a complex integer in \(z\) if \(n\) is a positive integer less than \(\lambda\).}

By equation \Go{en-eq-1244-2}{(2.)}, the necessary and sufficient conditions for the general complex number \(F(w)\) itself, and not merely \(\lambda\) times that number, to be expressible as a complex integer in \(z\) with integral coefficients are that the congruence
\[\sum\limits_{0}^{\lambda-1}{}_{k}A_k(\alpha^{-kh}-\alpha^k)\equiv 0, \mo{\lambda\varrho}\]
hold for all the values \(h=0\), \(1\), \(2\), \(\ldots\) \(\lambda-2\). If we replace \(h\) by \(h-1\) and divide by \(\alpha^k\), we can also write it as
\[\EqKey{en-eq-1247-3}\sum\limits_{1}^{\lambda-1}{}_{k}A_k(\alpha^{-hk}-1)\equiv 0, \mo{\lambda\varrho}\tag{3.}\]
for \(h=1\), \(2\), \(3\) \(\ldots\) \(\lambda-1\). Instead of the modulus \(\lambda\varrho\) we can also use the modulus \(\varrho^{\lambda}\), since \(\lambda\), apart from a unit, is the power of \(\varrho\) with exponent \(\lambda-1\). If we now expand
\[\alpha^{-kh}=(1-(1-\alpha^{-h}))^k\]
by the binomial theorem and put, for short,
\[\sum\limits_{1}^{\lambda-1}{}_{k}\frac{k(k-1)\ldots(k-n+1)}{1\cdot 2\ldots n}A_k=G_n,\]
congruence \Go{en-eq-1247-3}{(3.)} becomes
\[\EqKey{en-eq-1247-4}\begin{aligned} &-G_1(1-\alpha^{-h})+G_2(1-\alpha^{-h})^2-G_3(1-\alpha^{-h})^3+\ldots\\ &+G_{\lambda-1}(1-\alpha^{-h})^{\lambda-1}\equiv 0, \mo{\varrho^{\lambda}}. \end{aligned}\tag{4.}\]
If we cancel the common factor \(1-\alpha^{-h}\) from this congruence and its modulus, and then give \(h\) all the values \(h=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\), to which we may add the value \(h=0\), since for that value the congruence is identically satisfied, we get by addition
\[G_1\equiv 0, \mo{\varrho^{\lambda-1}}.\]
If we now drop the first term from congruence \Go{en-eq-1247-4}{(4.)}, since it is congruent to zero for the modulus \(\varrho^{\lambda}\), then cancel the common \NFolio{K52}{39}factor \((1-\alpha^{-h})^2\) from this congruence and its modulus, and form the sum for all the values \(h=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\), we get
\[G_2\equiv 0, \mo{\varrho^{\lambda-2}}.\]
Continuing in the same way gives, in general,
\[G_k\equiv 0, \mo{\varrho^{\lambda-k}},\]
for \(k=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\). These \(\lambda-1\) congruences must therefore hold if \(F(w)\) is to be expressible as a complex integer in \(z\). It is easy to show that satisfying these congruences is also sufficient: expanding \(F(w)\) in powers of \(1-w\) gives
\[F(w)=G+G_1(1-w)+G_2(1-w)^2+\ldots+G_{\lambda-1}(1-w)^{\lambda-1}.\]
For if \(G_k\equiv 0, \mo{\varrho^{\lambda-k}}\), then by the theorem proved above, that \(\varrho^{\lambda-k}(1-w)^k\) can be expressed as a complex integer in \(z\), each separate part of this expansion of \(F(w)\), and therefore \(F(w)\) itself, must be expressible as a complex integer in \(z\). This gives the following theorem:

\LineKey{en-eq-1248-II}(II.) \Sp{The necessary and sufficient conditions for a given complex integer in \(w\),}
\[F(w)=A+A_1w+A_2w^2+\ldots+A_{\lambda-1}w^{\lambda-1},\]
\Sp{to be expressible as a complex integer in \(z\) are contained in the following \(\lambda-1\) congruences:}
\[\begin{aligned} A_1+2A_2+3A_3+4A_4+\ldots+(\lambda-1)A_{\lambda-1}&\equiv 0, \mo{\varrho^{\lambda-1}},\\ A_2+3A_3+6A_4+\ldots+\frac{(\lambda-1)(\lambda-2)}{1\cdot 2}A_{\lambda-1}&\equiv 0, \mo{\varrho^{\lambda-2}},\\ A_3+4A_4+\ldots+\frac{(\lambda-1)(\lambda-2)(\lambda-3)}{1\cdot 2\cdot 3}A_{\lambda-1}&\equiv 0, \mo{\varrho^{\lambda-3}},\\ \vdots\quad&\\ A_{\lambda-1}&\equiv 0. \mo{\varrho}. \end{aligned}\]

\Head{\SecMark{28-s3}{§ 3. The Congruence Roots Corresponding to the Roots of the Equation for Complex Numbers in w}§ 3.\NL The Congruence Roots Corresponding to the Roots of the Equation for Complex Numbers in \(w\).}
First we must investigate the conditions under which a given complex prime in \(\alpha\), which in this lower theory \NFolio{K52}{40}may be actual or ideal, is a divisor of the norm of a complex number in the higher theory in \(w\). This investigation will also suffice for the norms of complex numbers in \(z\), since every complex integer in \(z\) can be expressed as a complex integer in \(w\).

Let \(\varphi(\alpha)\) be any actual or ideal complex prime in \(\alpha\), but not one of those contained in the determinant \(D(\alpha)\), and not the special prime \(\varrho=1-\alpha\) either. Let it be a prime factor of the non-complex prime \(q\), and let \(t\) be the exponent to which \(q\) belongs for the modulus \(\lambda\), so that \(q^t\equiv 1, \mo{\lambda}\) and \(t\) is the least exponent that satisfies this condition. Then, as we know from the theory of complex numbers in \(\alpha\), we have
\[N\varphi(\alpha)=\varphi(\alpha)\varphi(\alpha^2)\varphi(\alpha^3)\ldots\varphi(\alpha^{\lambda-1})=q^t.\]
Moreover, for every actual complex number \(D(\alpha)\) not divisible by \(\varphi(\alpha)\) we have
\[D(\alpha)^{\frac{1}{\lambda}(N\varphi(\alpha)-1)}=D(\alpha)^{\frac{1}{\lambda}(q^t-1)}\equiv\alpha^i, \mo{\varphi(\alpha)},\]
where \(i\) is one of the numbers \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\), and \(D(\alpha)\) is a \(\lambda\)th power residue of \(\varphi(\alpha)\) if \(i=0\), and a non-residue if \(i\) is not zero, specifically a non-residue of the \(i\)th class. Finally, let
\[F(w)=A+A_1w+A_2w^2+\ldots+A_{\lambda-1}w^{\lambda-1}\]
be an arbitrary complex number in \(w\).

To see whether \(\varphi(\alpha)\) is a divisor of \(NF(w)\), we raise \(F(w)\) to the \(q\)th power, dropping the terms of this \(q\)th power that contain the factor \(q\), so that we get a congruence for the modulus \(q\)\Fn{The congruence of two complex numbers in \(w\) for a modulus that is a non-complex number or a complex number in \(\alpha\) means that when both sides of the congruence are put in the normal form set out above, in which a given complex number in \(w\) can be written in only one way, the coefficients of all \(\lambda\) terms on one side must each be congruent to the corresponding coefficient on the other. The same holds for congruences among complex numbers in \(z\).}. Since, when a polynomial is raised to the \(q\)th power with \(q\) prime, all the terms except the \(q\)th powers of its individual parts contain the factor \(q\), we get
\[F(w)^q\equiv A^q+A_1^qw^q+A_2^qw^{2q}+\ldots+A_{\lambda-1}^qw^{(\lambda-1)q}, \mo{q}.\tag{1.}\]
\NFolio{K52}{41}Raising to the \(q\)th power \(t\) times in succession in the same way gives
\[\EqKey{en-eq-1252-2}F(w)^{q^t}\equiv A^{q^t}+A_1^{q^t}w^{q^t}+A_2^{q^t}w^{2q^t}+\ldots+A_{\lambda-1}^{q^t}w^{(\lambda-1)q^t}, \mo{q}.\tag{2.}\]
Since the coefficients \(A\), \(A_1\), \(A_2\) \(\ldots\) \(A_{\lambda-1}\) are complex numbers in \(\alpha\), and \(q^t\equiv 1, \mo{\lambda}\), we have, as we know from the theory of these complex numbers,
\[A_h^{q^t}\equiv A_h, \mo{q}.\]
Furthermore,
\[w^{q^t}=ww^{q^t-1}=wD(\alpha)^{\frac{1}{\lambda}(q^t-1)},\]
and since
\[D(\alpha)^{\frac{1}{\lambda}(q^t-1)}\equiv\alpha^i, \mo{\varphi(\alpha)},\]
we have
\[w^{q^t}\equiv w\alpha^i, \mo{\varphi(\alpha)}.\]
If we now replace the modulus \(q\) in congruence \Go{en-eq-1252-2}{(2.)} by the modulus \(\varphi(\alpha)\), which is a divisor of \(q\), and substitute the expressions we found for \(A_h^{q^t}\) and \(w^{q^t}\), we have
\[F(w)^{q^t}\equiv A+A_1w\alpha^i+A_2w^2\alpha^{2i}+\ldots+A_{\lambda-1}w^{\lambda-1}\alpha^{(\lambda-1)i}, \mo{\varphi(\alpha)}.\]
This congruence can also be written as
\[F(w)^{q^t}\equiv F(w\alpha^i), \mo{\varphi(\alpha)}.\tag{3.}\]

Raising both sides of this congruence repeatedly to the power \(q^t\) gives the generalized congruence
\[\EqKey{en-eq-1253-4}F(w)^{q^{ht}}\equiv F(w\alpha^{hi}), \mo{\varphi(\alpha)},\tag{4.}\]
and, if \(h\) is taken to be a multiple of \(\lambda\),
\[F(w)^{q^{k\lambda t}}\equiv F(w), \mo{\varphi(\alpha)}.\]
This last congruence immediately gives the following theorem:

(I.) \Sp{If any power of a complex number \(F(w)\) is divisible by an actual or ideal} \NFolio{K52}{42}\Sp{prime \(\varphi(\alpha)\) not contained in \(\varrho D(\alpha)\), then the number \(F(w)\) itself is divisible by \(\varphi(\alpha)\) as well.}

In congruence \Go{en-eq-1253-4}{(4.)} we will now consider separately the two cases: first, when \(i\) is not congruent to zero, and second, when \(i\) is congruent to zero, for the modulus \(\lambda\).

If, first, \(i\) is not \(\equiv 0, \mo{\lambda}\), so that the determinant \(D(\alpha)\) is a non-residue of \(\varphi(\alpha)\), give \(h\) in congruence \Go{en-eq-1253-4}{(4.)} the values \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\) in succession and multiply the resulting congruences. We then have
\[\begin{aligned} F(w)^{1+q^t+q^{2t}+\ldots+q^{(\lambda-1)t}}&\equiv F(w)F(w\alpha^i)F(w\alpha^{2i})\\ &\ldots F(w\alpha^{(\lambda-1)i}), \mo{\varphi(\alpha)}. \end{aligned}\tag{5.}\]
Writing, for short,
\[1+q^t+q^{2t}+\ldots+q^{(\lambda-1)t}=Q,\]
and denoting the product of the \(\lambda\) conjugate complex numbers in \(w\), the norm, by \(NF(w)\), we have
\[F(w)^Q\equiv NF(w), \mo{\varphi(\alpha)}.\]
It follows that the norm of \(F(w)\) can never be divisible by \(\varphi(\alpha)\) unless a power of \(F(w)\) is divisible by \(\varphi(\alpha)\); and since we have shown that a power of \(F(w)\) cannot be divisible by \(\varphi(\alpha)\) unless \(F(w)\) itself is divisible by \(\varphi(\alpha)\), we have the following theorem:

\LineKey{en-eq-1257-II}(II.) \Sp{If \(\varphi(\alpha)\) is a complex prime in \(\alpha\) for which the determinant \(D(\alpha)\) is a non-residue, then the norm of a complex number \(F(w)\) contains the factor \(\varphi(\alpha)\) only if \(F(w)\) itself is divisible by \(\varphi(\alpha)\).}

It follows further \Sp{that if the norm \(NF(w)\) contains a prime factor \(\varphi(\alpha)\) for which the determinant \(D(\alpha)\) is a non-residue, this norm must contain \(\lambda\) times, or \(k\lambda\) times, the prime factor \(\varphi(\alpha)\).}

Now let, secondly, \(i\equiv 0, \mo{\lambda}\), so that \(\varphi(\alpha)\) is a prime for which the determinant \(D(\alpha)\) is a \(\lambda\)th power residue. Then we have \NFolio{K52}{43}\[D(\alpha)\equiv\xi^{\lambda}, \mo{\varphi(\alpha)},\tag{6.}\]
where \(\xi\) is an actual complex number in \(\alpha\). If one root of this congruence of degree \(\lambda\) is denoted by \(\xi\), its \(\lambda\) roots are
\[\xi,\quad\xi\alpha,\quad\xi\alpha^2,\quad\ldots\quad\xi\alpha^{\lambda-1}.\]
These congruence roots correspond exactly to the roots
\[w,\quad w\alpha,\quad w\alpha^2,\quad\ldots\quad w\alpha^{\lambda-1}\]
of the equation
\[D(\alpha)=w^{\lambda},\]
and can be matched with them in \(\lambda\) different ways: if the particular root \(w\) of the equation is matched with the congruence root \(\xi\alpha^k\), then in general the root \(w\alpha^h\) of the equation is matched with the congruence root \(\xi\alpha^{k+h}\).

Take any polynomial equation among complex integers in \(w\). If we bring all the terms to one side, it always takes the form
\[\Phi(w)=0,\]
where \(\Phi(w)\) may be formed in any way from sums, differences, products, or powers of complex numbers in \(w\). If \(w\) is treated as an indeterminate quantity, \(\Phi(w)\) must contain the factor \(w^{\lambda}-D(\alpha)\), since the equation \(w^{\lambda}-D(\alpha)=0\) is irreducible. If we now substitute for \(w\) any one of the congruence roots \(\xi\), \(\xi\alpha\), \(\ldots\) \(\xi\alpha^{\lambda-1}\), then the factor \(w^{\lambda}-D(\alpha)\), and with it \(\Phi(w)\) itself, becomes congruent to zero for the modulus \(\varphi(\alpha)\). We thus have the following theorem:

(III.) \Sp{Every polynomial equation among complex numbers in \(w\) gives a valid congruence for a modulus \(\varphi(\alpha)\) for which the determinant is a \(\lambda\)th power residue if, in place of the root \(w\), any root of the congruence}
\[\xi^{\lambda}\equiv D(\alpha), \mo{\varphi(\alpha)}\]
\Sp{is substituted.}

If we apply this theorem to the norm of a complex number \(F(w)\), we get from the equation \NFolio{K52}{44}\[NF(w)=F(w)F(w\alpha)F(w\alpha^2)\ldots F(w\alpha^{\lambda-1})\]
the congruence
\[NF(w)\equiv F(\xi)F(\xi\alpha)F(\xi\alpha^2)\ldots F(\xi\alpha^{\lambda-1}), \mo{\varphi(\alpha)},\tag{7.}\]
and from it the following theorem:

(IV.) \Sp{If the norm of a complex number \(F(w)\) is divisible by the complex prime \(\varphi(\alpha)\) for which \(D(\alpha)\) is a \(\lambda\)th power residue, then one of the complex numbers \(F(\xi\alpha^h)\) containing only \(\alpha\), which we get by substituting one of the corresponding congruence roots for \(w\), must be divisible by \(\varphi(\alpha)\);}

\noindent and conversely:

\Sp{If a complex number \(F(w)\) has the property that substituting one of the corresponding congruence roots for \(w\) gives a complex number in \(\alpha\) that is divisible by \(\varphi(\alpha)\), then \(NF(w)\) is divisible by \(\varphi(\alpha)\).}

In the expression for an arbitrary complex number in \(w\),
\[F(w)=A+A_1w+A_2w^2+\ldots+A_{\lambda-1}w^{\lambda-1},\]
substitute for \(w\) in turn the \(\lambda\) values \(w\), \(w\alpha\), \(w\alpha^2\), \(\ldots\) \(w\alpha^{\lambda-1}\); multiply the resulting equations in order by \(1\), \(\alpha^{-h}\), \(\alpha^{-2h}\), \(\ldots\) \(\alpha^{-(\lambda-1)h}\), and add. This gives
\[F(w)+\alpha^{-h}F(w\alpha)+\alpha^{-2h}F(w\alpha^2)+\ldots+\alpha^{-(\lambda-1)h}F(w\alpha^{\lambda-1})=\lambda A_hw^h;\]
and if we substitute the congruence root \(\xi\) for \(w\) in this equation, we have the congruence
\[\begin{aligned} F(\xi)+\alpha^{-h}F(\xi\alpha)+\alpha^{-2h}F(\xi\alpha^2)+\ldots+\alpha^{-(\lambda-1)h}F(\xi\alpha^{\lambda-1})&\\ \equiv\lambda A_h\xi^h, \mo{\varphi(\alpha)}.& \end{aligned}.\]
Now if the complex numbers \(F(\xi)\), \(F(\xi\alpha)\), \(F(\xi\alpha^2)\) \(\ldots\) are all divisible by \(\varphi(\alpha)\), then necessarily \(A_h\equiv 0\) for the modulus \(\varphi(\alpha)\) for all the values \(h=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\). Thus all the coefficients of \(F(w)\) must be divisible by \(\varphi(\alpha)\). We therefore have the following theorem:

(V.) \Sp{If the complex number \(F(w)\) has the property that all the complex numbers in \(\alpha\) we get from it by substituting the \(\lambda\) corresponding congruence roots for \(w\) contain the factor \(\varphi(\alpha)\), then \(F(w)\) itself contains the factor \(\varphi(\alpha)\).}

\NFolio{K52}{45}\Head{\SecMark{28-s4}{§ 4. The Ideal Prime Factors of the Complex Numbers in w and in z}§ 4.\NL The Ideal Prime Factors of the Complex Numbers in \(w\) and in \(z\).}
To investigate the ideal prime factors of the complex numbers in \(w\), we must start from the complex primes in \(\alpha\), which may themselves be ideal or actual within this lower theory. Then we must use the roots of the equation \(w^{\lambda}=D(\alpha)\) to decompose these primes further into the factors that are to count as the true prime factors within this higher theory of complex numbers in \(w\). For the complex numbers in \(w\) stand in exactly the same relation to those in \(\alpha\) as the latter themselves stand to the ordinary integers: what must count as a prime in the lower theory can in general be decomposed further in the higher theory, whether in an actual or in an ideal way. Thus if \(\varphi(\alpha)\) is an actual or ideal complex prime in the theory of complex numbers in \(\alpha\), the question from the standpoint of the theory of complex numbers in \(w\) is how to decompose this number \(\varphi(\alpha)\) further into the ideal or actual factors that count as prime factors within this higher theory. If we consider only the primes \(\varphi(\alpha)\) not contained in \(\varrho D(\alpha)\), we must again consider them separately according to whether the determinant \(D(\alpha)\) is a \(\lambda\)th power non-residue or residue for them.

I will first lay down definitions of the ideal prime factors in the theory of complex numbers in \(w\) for these two different kinds of primes \(\varphi(\alpha)\). I will then show that the ideal prime factors thus defined have the essential property that fully characterizes true prime factors: they are always contained in any given complex number in a fixed way, and in all cases where \Sp{actual} prime factors exist, they coincide with them exactly.

Definition: \Sp{If \(\varphi(\alpha)\) is an ideal or actual complex prime within the theory of complex numbers in \(\alpha\) for which \(D(\alpha)\) is a \(\lambda\)th power non-residue, then \(\varphi(\alpha)\) is also to count as prime in the theory of complex numbers in \(w\).}

\NFolio{K52}{46}To decompose the complex primes of the other kind, for which \(D(\alpha)\) is a \(\lambda\)th power residue, I use the following complex number:
\[\Psi(w)=(w-\xi\alpha)(w-\xi\alpha^2)\ldots(w-\xi\alpha^{\lambda-1}),\tag{1.}\]
where \(\xi\), as above, denotes a root of the congruence \(\xi^{\lambda}\equiv D(\alpha), \mo{\varphi(\alpha)}\). This complex number can also be written as
\[\EqKey{en-eq-1272-2}\Psi(w)=w^{\lambda-1}+\xi w^{\lambda-2}+\xi^2w^{\lambda-3}+\ldots+\xi^{\lambda-1},\tag{2.}\]
or in the form of a fraction:
\[\Psi(w)=\frac{w^{\lambda}-\xi^{\lambda}}{w-\xi}.\]
With the help of this complex number \(\Psi(w)\), I now give the following definition of the ideal prime factors of \(\varphi(\alpha)\) in the theory of complex numbers in \(w\):

Definition: \Sp{If \(\varphi(\alpha)\) is an ideal or actual complex prime within the theory of complex numbers in \(\alpha\) for which \(D(\alpha)\) is a \(\lambda\)th power residue, and we have}
\[\Psi(w\alpha^{-k})F(w)\equiv 0, \mo{\varphi(\alpha)},\]
\Sp{then we say of \(F(w)\) that it contains an ideal prime factor of \(\varphi(\alpha)\), namely the one belonging to the congruence root \(\xi\alpha^k\). If further}
\[\Psi(w\alpha^{-k})^m\cdot F(w)\equiv 0, \mo{\varphi(\alpha)^m},\]
\Sp{but}
\[\Psi(w\alpha^{-k})^{m+1}\cdot F(w)\text{ not }\equiv 0, \mo{\varphi(\alpha)^{m+1}},\]
\Sp{then we say of the complex number \(F(w)\) that it contains the ideal prime factor of \(\varphi(\alpha)\) belonging to the congruence root \(\xi\alpha^k\) exactly \(m\) times.}

According to this definition there are, in the theory of complex numbers in \(w\), as many distinct ideal prime factors of a complex prime \(\varphi(\alpha)\) of the lower theory for which the determinant \(D(\alpha)\) is a \(\lambda\)th power residue as the congruence
\[\xi^{\lambda}\equiv D(\alpha), \mo{\varphi(\alpha)}\]
has distinct roots, that is, \(\lambda\). They are to be called the \Sp{conjugate} ideal prime factors of \(\varphi(\alpha)\), and their product, the norm of the \NFolio{K52}{47}ideal prime factor, is always to be taken as equal to the prime \(\varphi(\alpha)\) itself.

I will now prove first that the ideal prime factors thus defined satisfy the following first condition for true primes:

(I.) \Sp{If two or more complex numbers do not contain a given ideal prime factor, their product does not contain that prime factor either.}

Let \(F(w)\) and \(G(w)\) be two complex numbers and \(H(w)\) their product, so that \(F(w)\cdot G(w)=H(w)\). Suppose first that \(\varphi(\alpha)\) is a complex prime of the first kind, for which \(D(\alpha)\) is a non-residue, so that by definition \(\varphi(\alpha)\) itself is a prime in the theory of complex numbers in \(w\) as well. If \(F(w)\) and \(G(w)\) do not contain the factor \(\varphi(\alpha)\), then by the second theorem proved in \Go{en-28-s3}{§ 3} neither \(NF(w)\) nor \(NG(w)\) contains it. Since these norms are just complex numbers in \(\alpha\), their product \(NF(w)\cdot NG(w)=NH(w)\) does not contain this prime factor \(\varphi(\alpha)\) either. By the same theorem of \Go{en-28-s3}{§ 3}, it follows that \(H(w)\) does not contain it either. Suppose now, secondly, that \(\varphi(\alpha)\) is a prime of the second kind, for which \(D(\alpha)\) is a \(\lambda\)th power residue, and that neither \(F(w)\) nor \(G(w)\) contains the ideal prime factor of \(\varphi(\alpha)\) belonging to the congruence root \(\xi\alpha^k\). By definition we have
\[\begin{aligned} \Psi(w\alpha^{-k})F(w)\text{ not }&\equiv 0,\\ \Psi(w\alpha^{-k})G(w)\text{ not }&\equiv 0, \end{aligned}\mo{\varphi(\alpha)}.\]
If a complex number in \(w\) is not divisible by \(\varphi(\alpha)\), then by the last theorem of \Go{en-28-s3}{§ 3}, when we substitute the congruence roots \(\xi\), \(\xi\alpha\), \(\xi\alpha^2\), \(\ldots\) \(\xi\alpha^{\lambda-1}\) for \(w\), there must be at least one of these values for which it is not divisible by \(\varphi(\alpha)\). But as the product expression for \(\Psi(w)\) shows, this complex number becomes congruent to zero as soon as one of the congruence roots \(\xi\alpha\), \(\xi\alpha^2\), \(\ldots\) \(\xi\alpha^{\lambda-1}\) is substituted for \(w\), and it is only when the congruence root \(\xi\) is substituted that it is not congruent to zero for the modulus \(\varphi(\alpha)\). It follows that the two complex numbers
\[\Psi(w\alpha^{-k})F(w)\text{ and }\Psi(w\alpha^{-k})G(w)\]
do not become congruent to zero for the modulus \(\varphi(\alpha)\) when the congruence root \(\xi\alpha^k\) is substituted for \(w\). We therefore have \NFolio{K52}{48}\[\begin{aligned} \Psi(\xi)F(\xi\alpha^k)\text{ not }&\equiv 0,\\ \Psi(\xi)G(\xi\alpha^k)\text{ not }&\equiv 0, \end{aligned}\mo{\varphi(\alpha)},\]
and hence also
\[F(\xi\alpha^k)\text{ not }\equiv 0,\quad G(\xi\alpha^k)\text{ not }\equiv 0, \mo{\varphi(\alpha)};\]
and since these are just complex numbers in \(\alpha\), we also have
\[F(\xi\alpha^k)G(\xi\alpha^k)\text{ not }\equiv 0, \mo{\varphi(\alpha)}.\]
If, however, \(F(w)G(w)=H(w)\) contained the ideal prime factor of \(\varphi(\alpha)\) belonging to the congruence root \(\xi\alpha^k\), then by definition we would have
\[\Psi(w\alpha^{-k})F(w)G(w)\equiv 0, \mo{\varphi(\alpha)},\]
so that, on substituting the congruence root \(\xi\alpha^k\) for \(w\), we would also have
\[\Psi(\xi)F(\xi\alpha^k)G(\xi\alpha^k)\equiv 0, \mo{\varphi(\alpha)}.\]
Since \(\Psi(\xi)\) is not congruent to zero, we would then have
\[F(\xi\alpha^k)G(\xi\alpha^k)\equiv 0, \mo{\varphi(\alpha)},\]
which is not the case. Thus the product \(F(w)G(w)=H(w)\) contains no ideal prime factor that is not already contained in one of the two factors, and this theorem, proved for the product of two factors, extends without difficulty to every product of an arbitrary number of factors.

The proof of the following more general theorem rests on the more particular one just proved:

(II.) \Sp{The expanded product of two or more complex numbers in \(w\) contains exactly the same ideal prime factors as the factors of the product taken together, and contains each of them exactly as many times.}

Let \(F(w)G(w)=H(w)\) again, and suppose first that \(\varphi(\alpha)\) is a complex prime of the first kind, for which \(D(\alpha)\) is a \(\lambda\)th power non-residue, so that it is defined as a prime also in the theory of complex numbers in \(w\). Suppose that this prime \(\varphi(\alpha)\) is contained exactly \(m\) times in \(F(w)\) and exactly \(n\) times in \(G(w)\), so that we can write
\[F(w)=\varphi(\alpha)^mF_1(w),\quad G(w)=\varphi(\alpha)^nG_1(w).\]
Then
\[H(w)=\varphi(\alpha)^{m+n}F_1(w)G_1(w).\]
\NFolio{K52}{49}Thus \(H(w)\) contains \(m+n\) times the prime factor \(\varphi(\alpha)\). That it does not contain it more than \(m+n\) times follows because neither \(F_1(w)\) nor \(G_1(w)\) contains it, and consequently, by the preceding theorem, their product \(F_1(w)G_1(w)\) cannot contain it either.

Now suppose, secondly, that \(\varphi(\alpha)\) is a complex prime of the second kind, for which \(D(\alpha)\) is a \(\lambda\)th power residue, and that \(F(w)\) contains the ideal prime factor of \(\varphi(\alpha)\) belonging to the congruence root \(\xi\alpha^k\) exactly \(m\) times and \(G(w)\) contains it exactly \(n\) times. Then we have
\[\begin{aligned} \Psi(w\alpha^{-k})^mF(w)&\equiv 0 \mo{\varphi(\alpha)^m},\\ \Psi(w\alpha^{-k})^nG(w)&\equiv 0 \mo{\varphi(\alpha)^n}, \end{aligned}\]
so we can write
\[\begin{aligned} \Psi(w\alpha^{-k})^mF(w)&=\varphi(\alpha)^mP(w),\\ \Psi(w\alpha^{-k})^nG(w)&=\varphi(\alpha)^nQ(w), \end{aligned}\]
from which it follows that
\[\Psi(w\alpha^{-k})^{m+n}F(w)G(w)=\varphi(\alpha)^{m+n}P(w)Q(w).\]

This equation shows that the product \(F(w)G(w)=H(w)\) contains \(m+n\) times the ideal prime factor of \(\varphi(\alpha)\) belonging to the congruence root \(\xi\alpha^k\). That it does not contain it more than \(m+n\) times is proved as follows. By the assumption that \(F(w)\) contains the ideal prime factor in question no more than \(m\) times and \(G(w)\) contains it no more than \(n\) times, we have
\[\begin{aligned} \Psi(w\alpha^{-k})^{m+1}F(w)\text{ not }&\equiv 0, \mo{\varphi(\alpha)^{m+1}},\\ \Psi(w\alpha^{-k})^{n+1}G(w)\text{ not }&\equiv 0, \mo{\varphi(\alpha)^{n+1}}, \end{aligned}\]
hence
\[\begin{aligned} \Psi(w\alpha^{-k})\varphi(\alpha)^mP(w)\text{ not }&\equiv 0, \mo{\varphi(\alpha)^{m+1}},\\ \Psi(w\alpha^{-k})\varphi(\alpha)^nQ(w)\text{ not }&\equiv 0, \mo{\varphi(\alpha)^{n+1}}, \end{aligned}\]
and consequently also
\[\begin{aligned} \Psi(w\alpha^{-k})P(w)\text{ not }&\equiv 0, \mo{\varphi(\alpha)},\\ \Psi(w\alpha^{-k})Q(w)\text{ not }&\equiv 0, \mo{\varphi(\alpha)}, \end{aligned}\]
\NFolio{K52}{50}from which it follows that neither \(P(w)\) nor \(Q(w)\) contains this ideal prime factor, so their product cannot contain it either, or, what comes to the same thing, the product
\[\Psi(w\alpha^{-k})P(w)Q(w)\]
cannot contain the factor \(\varphi(\alpha)\). But from the equation
\[\Psi(w\alpha^{-k})^{m+n}F(w)G(w)=\varphi(\alpha)^{m+n}P(w)Q(w)\]
it follows that
\[\Psi(w\alpha^{-k})^{m+n+1}F(w)G(w)=\varphi(\alpha)^{m+n}\Psi(w\alpha^{-k})P(w)Q(w),\]
and from this that
\[\Psi(w\alpha^{-k})^{m+n+1}F(w)G(w)\text{ not }\equiv 0, \mo{\varphi(\alpha)^{m+n+1}}.\]
Thus the product \(F(w)G(w)\) does not contain the ideal prime factor of \(\varphi(\alpha)\) belonging to the congruence root \(\xi\alpha^k\) more than \(m+n\) times. Applying this theorem for two factors repeatedly shows that it holds just as well for a product of arbitrarily many factors.

\Head{\SecMark{28-s5}{§ 5. The Relation of Ideal Complex Numbers to Actual Ones}§ 5.\NL The Relation of Ideal Complex Numbers to Actual Ones.}
The main theorem proved in the preceding section shows that the ideal prime factors as defined above have the first fundamental property of true prime factors: they are contained in one and the same number in a fixed way, regardless of whether that number is given in expanded form or as a product. We must now develop the theorems that show how these ideal prime factors agree with the actual ones where such factors exist, and what use can be made of the ideal prime factors, especially in multiplying and dividing complex numbers in \(w\).

\LineKey{en-eq-1285-I}(I.) \Sp{If a complex number \(F(w)\) contains all \(\lambda\) ideal prime factors of a prime \(\varphi(\alpha)\) for which the determinant \(D(\alpha)\) is a \(\lambda\)th power residue, and contains each of them at least \(m\) times, then \(F(w)\) is divisible by \(\varphi(\alpha)^m\).}

\NFolio{K52}{51}For by the hypothesis of this theorem we have
\[\Psi(w\alpha^{-k})^mF(w)\equiv 0, \mo{\varphi(\alpha)^m}\]
for all the values \(k=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\). If we now give \(k\) all these \(\lambda\) values in turn and add, we get
\[\left(\Psi(w)^m+\Psi(w\alpha^{-1})^m+\ldots+\Psi(w\alpha^{-(\lambda-1)})^m\right)F(w)\equiv 0, \mo{\varphi(\alpha)^m}.\]
As a symmetric function of all the roots of the equation \(w^{\lambda}=D(\alpha)\), the sum in parentheses does not contain the root \(w\) itself and is just a complex number in \(\alpha\), which we may denote by \(\Phi(\alpha)\). Taking \(F(w)\) in the form
\[F(w)=A+A_1w+A_2w^2+\ldots+A_{\lambda-1}w^{\lambda-1},\]
we have
\[\Phi(\alpha)(A+A_1w+A_2w^2+\ldots+A_{\lambda-1}w^{\lambda-1})\equiv 0, \mo{\varphi(\alpha)^m}.\]
But because the equation \(w^{\lambda}=D(\alpha)\) is irreducible, this congruence can hold only if the following \(\lambda\) congruences hold individually:
\[\Phi(\alpha)A\equiv 0,\quad\Phi(\alpha)A_1\equiv 0,\quad\ldots,\quad\Phi(\alpha)A_{\lambda-1}\equiv 0, \mo{\varphi(\alpha)^m}.\]
Yet \(\Phi(\alpha)\) does not contain the factor \(\varphi(\alpha)\). For if we replace the root \(w\) in the equation
\[\Phi(\alpha)=\Psi(w)^m+\Psi(w\alpha^{-1})^m+\ldots+\Psi(w\alpha^{-(\lambda-1)})^m\]
by the congruence root \(\xi\), and note that the form of \(\Psi(w)\) given in equation \Go{en-eq-1272-2}{(2.)} of \Go{en-28-s4}{§ 4} yields
\[\Psi(\xi\alpha^{-h})\equiv\xi^{\lambda-1}(\alpha^h+\alpha^{2h}+\alpha^{3h}+\ldots+\alpha^{(\lambda-1)h}+1), \mo{\varphi(\alpha)},\]
so that in general
\[\Psi(\xi\alpha^{-h})\equiv 0, \mo{\varphi(\alpha)},\text{ when }h\text{ not }=0,\]
but for \(h=0\) we have
\[\Psi(\xi)\equiv\lambda\xi^{\lambda-1}, \mo{\varphi(\alpha)},\]
then we have
\[\Phi(\alpha)\equiv\lambda^m\xi^{(\lambda-1)m}, \mo{\varphi(\alpha)}.\]
Thus \(\Phi(\alpha)\) is not divisible by \(\varphi(\alpha)\). It follows that the coefficients \NFolio{K52}{52}\(A\), \(A_1\), \(A_2\), \(\ldots\) \(A_{\lambda-1}\) must each contain the factor \(\varphi(\alpha)^m\), so \(F(w)\) must be divisible by \(\varphi(\alpha)^m\), which was to be proved.

\LineKey{en-eq-1287-II}(II.) \Sp{If a complex number \(F(w)\) contains exactly \(m\) ideal prime factors of a prime \(\varphi(\alpha)\) for which the determinant \(D(\alpha)\) is a \(\lambda\)th power residue, whether those factors are distinct or not, then the norm of \(F(w)\) contains the factor \(\varphi(\alpha)\) exactly \(m\) times.}

The norm \(NF(w)\), as the product of the \(\lambda\) conjugate complex numbers, must by the hypothesis of the theorem contain each of the \(\lambda\) distinct ideal prime factors of \(\varphi(\alpha)\) exactly \(m\) times. By the preceding theorem it must therefore contain the factor \(\varphi(\alpha)^m\). It cannot contain a higher power of \(\varphi(\alpha)\) either, since it would then have to contain each of the \(\lambda\) ideal prime factors of \(\varphi(\alpha)\) more than \(m\) times.

This theorem, together with theorem \Go{en-eq-1257-II}{II} of \Go{en-28-s3}{§ 3}, shows not only \Sp{that the number of ideal prime factors contained in a given complex number \(F(w)\) is always finite and determinate}, but also gives an easy way to tell how many ideal prime factors it contains and from which primes of the lower theory of complex numbers in \(\alpha\) they come. For if we form the norm \(NF(w)\), decompose it as a complex number in \(\alpha\) into its prime factors belonging to this lower theory, and distinguish those prime factors for which the determinant is a \(\lambda\)th power non-residue from those for which it is a residue, we have the following. First, the number of times a prime of the first kind occurs in \(NF(w)\) must be a multiple of \(\lambda\), and if this number is \(k\lambda\), then this ideal prime factor, which is also a prime factor in the higher theory, is contained exactly \(k\) times in \(F(w)\). If, second, any prime of the second kind occurs exactly \(m\) times in the norm, then \(F(w)\) itself must contain \(m\) of its ideal prime factors in the higher theory of complex numbers in \(w\). The norm \(NF(w)\) may also contain prime factors of the determinant \(D(\alpha)\), or the prime factor \(1-\alpha\), but the corresponding ideal prime factors in the theory of complex numbers in \(w\) will not be discussed until later.

(III.) \Sp{If \(f(w)\) is an actual complex number in \(w\) whose norm has no factor in common with \(\varrho D(\alpha)\),} \NFolio{K52}{53}\Sp{and \(F(w)\) is another actual complex number in \(w\) that contains all the ideal prime factors of \(f(w)\), each at least as many times as \(f(w)\) itself contains it, then \(F(w)\) is divisible by \(f(w)\).}

We can put the quotient of the two numbers \(F(w)\) and \(f(w)\) in the following form:
\[\frac{F(w)}{f(w)}=\frac{F(w)\cdot f(w\alpha)f(w\alpha^2)\ldots f(w\alpha^{\lambda-1})}{Nf(w)}.\]
Suppose first that \(f(w)\) contains \(n\) times a prime factor \(\varphi(\alpha)\) for which \(D(\alpha)\) is a non-residue, so that this is a prime factor in both the lower and the higher theory. This factor must occur \(n\lambda\) times in the denominator \(Nf(w)\) and at least as many times in the numerator, because each of the complex numbers \(f(w\alpha)\), \(f(w\alpha^2)\), \(\ldots\) \(f(w\alpha^{\lambda-1})\) contains it exactly \(n\) times and, by the hypothesis of the theorem, \(F(w)\) contains it at least \(n\) times. Every such factor therefore cancels completely out of the denominator of the fraction. Suppose now, secondly, that \(f(w)\) contains some ideal prime factors of a prime \(\varphi(\alpha)\) of the lower theory for which \(D(\alpha)\) is a \(\lambda\)th power residue, and that the number of these ideal prime factors is \(m\). Then the denominator \(Nf(w)\) contains the factor \(\varphi(\alpha)\) exactly \(m\) times, but the numerator \(F(w)f(w\alpha)f(w\alpha^2)\ldots f(w\alpha^{\lambda-1})\) contains all the ideal prime factors of \(\varphi(\alpha)\), each at least \(m\) times, because \(F(w)\) contains all the ideal prime factors of \(f(w)\). So by theorem \Go{en-eq-1285-I}{(I.)} the numerator must contain \(m\) times the factor \(\varphi(\alpha)\), and thus every such factor too must cancel completely out of the denominator. Finally, by the hypothesis of the theorem, no factors occur in \(Nf(w)\) except those considered here, since those contained in \(\varrho D(\alpha)\) are excluded. It follows that the entire denominator \(Nf(w)\) must cancel against the numerator, and that the quotient \(\frac{F(w)}{f(w)}\) is a complex \Sp{integer}, which was to be proved.

(IV.) \Sp{If two actual complex numbers in \(w\) contain exactly the same ideal prime factors, and if their norms have no factor in common with \(\varrho D(\alpha)\), then these numbers differ only by units that may enter as factors.}

Let \(F(w)\) and \(f(w)\) be the two actual complex numbers referred to in the theorem. By the preceding theorem we have \NFolio{K52}{54}\[\frac{F(w)}{f(w)}=E(w),\quad F(w)=E(w)f(w),\]
where \(E(w)\) is a complex integer, and an actual one. Taking norms on both sides gives
\[NF(w)=NE(w)\cdot Nf(w).\]
Now the two norms \(NF(w)\) and \(Nf(w)\), which are complex numbers in \(\alpha\), contain exactly the same prime factors in this lower theory as well. They can therefore differ only by a unit \(E(\alpha)\), and we have
\[NF(w)=E(\alpha)Nf(w).\]
This equation, combined with the preceding one, gives
\[NE(w)=E(\alpha).\]
The complex integer \(E(w)\) thus has a norm that is a unit in \(\alpha\). It is therefore a unit in the theory of complex numbers in \(w\), because in this theory a unit is defined as any complex integer whose norm is a unit of the lower theory of complex numbers in \(\alpha\).

From the results taken here as established, it is now easy to derive the theorem still needed to justify the definitions we have given of ideal prime factors, namely:

(V.) \Sp{In every case where a prime factor of a prime \(\varphi(\alpha)\) of the lower theory for which \(D(\alpha)\) is a \(\lambda\)th power residue exists as an actual prime factor in the theory of complex numbers in \(w\), and can therefore be defined as a complex number in \(w\) whose norm, apart from a unit, equals \(\varphi(\alpha)\), the general definition given above agrees completely with this more restricted one.}

Let \(f(w)\) be an actual complex prime factor of the prime \(\varphi(\alpha)\) of the lower theory, so that \(Nf(w)=E(\alpha)\varphi(\alpha)\), where \(E(\alpha)\) is a unit. Then, as was proved above in \Go{en-28-s3}{§ 3}, for a particular root of the congruence \(\xi^{\lambda}\equiv D(\alpha), \mo{\varphi(\alpha)}\) substituted for \(w\), say for the root \(\xi\alpha^k\), we must have \(f(\xi\alpha^k)\equiv 0, \mo{\varphi(\alpha)}\), and we are then to call \(f(w)\) the prime factor of \(\varphi(\alpha)\) belonging to the congruence root \(\xi\alpha^k\). \NFolio{K52}{55}Now if an actual complex number \(F(w)\) contains all the ideal prime factors of \(f(w)\), in this case just the one belonging to the congruence root \(\xi\alpha^k\), then, as was shown above, \(F(w)\) is divisible by \(f(w)\), so that
\[\frac{F(w)}{f(w)}=G(w)\text{ or }F(w)=f(w)G(w),\]
where \(G(w)\) is an actual complex integer. In this case, then, the ideal prime factor contained in \(F(w)\) emerges as the actual one.

Strictly speaking, it would now remain to deal also with the ideal prime factors of those complex primes in \(\alpha\) that are contained in the determinant \(D(\alpha)\), and with the decomposition of \(1-\alpha=\varrho\) in the higher theory of complex numbers in \(w\). But quite peculiar circumstances arise when these primes are decomposed into simpler factors in the higher theory. In general they make it impossible to specify true ideal prime factors of the complex primes contained in \(\varrho D(\alpha)\) that deserve the name in the full sense in which those treated here do. In particular, these difficulties always arise when a prime factor is contained in the determinant more than once. For the present purpose, however, we need not look more closely at the decomposition of the factors of the lower theory contained in \(\varrho D(\alpha)\) into the ideal factors they may have within the higher theory of complex numbers in \(w\). The expression ``ideal prime factor'' or ``ideal prime'' in this higher theory will therefore always be used only for the ideal prime factors defined in \Go{en-28-s4}{§ 4}, whose norms are exclusively primes of the lower theory not contained in \(\varrho D(\alpha)\). Likewise, the expression ``ideal complex number'' in the higher theory is to be used only for a composition of the ideal prime factors just defined, that is, for the simultaneous fulfillment of arbitrarily many of the congruence conditions that characterize the ideal prime factors, or for the fulfillment of one of the congruence conditions that say that a complex number contains an ideal prime factor more than once. But we will never speak of \Sp{ideal} numbers whose norms might have any factors in common with \(\varrho D(\alpha)\). This, however, is not meant to rule out the use of \Sp{actual} complex numbers in \(w\) or \(z\) whose \NFolio{K52}{56}norms contain the factor \(\varrho\) or prime factors of the determinant \(D(\alpha)\); on the contrary, we will put them to very good use in what follows.

\Head{\SecMark{28-s6}{§ 6. Division of Ideal Complex Numbers into Classes and Determination of the Class Number}§ 6.\NL Division of Ideal Complex Numbers into Classes and Determination of the Class Number.}
The ideal prime factors of the complex numbers in \(w\), which were defined by congruence conditions in the preceding two sections, where we examined their essential fundamental properties, remain exactly the same if we take the more specialized theory of complex numbers in \(z\) as our basis, for every complex integer in \(z\) is also a complex integer in \(w\). The definition of equivalence, according to which two ideal numbers are called equivalent if they give actual complex numbers when composed with one and the same third ideal number, and the general theorems on the composition, equivalence, and classification of ideal numbers are in fact exactly the same not only for the two kinds of complex numbers in \(z\) and in \(w\), but also for the ideal numbers of every theory of complex numbers there is. These are the theorems I proved in full for complex numbers formed from \(\lambda\)th roots of unity in \Go{en-16-sVI}{§ 6} of my \emph{Memoire sur la théorie des nombres complexes} etc., in Liouville's Journal, vol. 16, p. 439 etc., and later also for complex numbers formed from arbitrary roots of unity whose exponents are not primes, in a memoir presented to the Royal Academy and printed in its memoirs for 1856. They are as follows:

(I.) There is always a definite finite number of ideal multipliers that suffice to make all ideal numbers actual when the numbers are composed with them; in other words, the number of all non-equivalent classes of ideal numbers is finite and definite.

(II.) The division of the non-equivalent ideal numbers into the different classes does not depend at all on which ideal multipliers happen to be chosen.

(III.) If two ideal numbers are equivalent to a third, they are equivalent to each other.

\NFolio{K52}{57}(IV.) Equivalent ideal numbers composed with equivalent ideal numbers give equivalent products.

(V.) Every ideal number becomes actual when raised to a certain power, and can therefore be represented as a root of an actual complex number.

(VI.) The exponent of the lowest power at which an ideal number becomes actual is an exact divisor of the number of all the different classes.

I will leave out the proofs of these theorems for the theory of complex numbers in \(w\) or \(z\), since for the most part they would agree almost word for word with those given in the places cited for the complex numbers formed from roots of unity. Only the proof of the first theorem, on the finite number of classes, needs certain changes, but these too present no new difficulties of principle. For these changes, and indeed for the general theorems common to all theories of complex numbers, I can also refer to a paper by Mr. \Name{Kronecker} that will appear shortly. In it he develops the theory of the most general complex numbers, in connection with the theory of decomposable forms of all degrees, in full and with magnificent simplicity.

Much as I did in full for the complex numbers formed from roots of unity in \Go{en-16-sVIII}{§ VIII} of the paper cited in Liouville's Journal, vol. 16, p. \Go{en-f-K39-454}{454} etc., we can also use \Name{Dirichlet}'s methods to derive an expression for the class number of the complex numbers in \(w\), and likewise the corresponding expression for the complex numbers in \(z\). Since this expression is important for one of the investigations that follow, I will derive it briefly here, confining myself to the main steps of the method and leaving out the details insofar as they present no difficulty at all.

We start from the following series:
\[R=(s-1)\sum\frac{1}{(NNF(w))^s}.\tag{1.}\]
In it \(F(w)\) represents all the different ideal numbers in \(w\), that is, all those with different decompositions into their prime factors. \NFolio{K52}{58}Here \(NNF(w)\) denotes the norm of \(F(w)\) taken first with respect to \(w\) and then with respect to \(\alpha\), and \(s\) is a number \(>1\). The norm of \(F(w)\) taken with respect to \(w\), when decomposed as a complex number in \(\alpha\) into its prime factors in this lower theory, always has the following form:
\[NF(w)=\varphi(\alpha)^m\varphi_1(\alpha)^{m_1}\ldots\psi(\alpha)^{n\lambda}\psi_1(\alpha)^{n_1\lambda}\ldots,\]
where \(\varphi(\alpha)\), \(\varphi_1(\alpha)\), \(\ldots\) are primes for which \(D(\alpha)\) is a \(\lambda\)th power residue, whereas \(\psi(\alpha)\), \(\psi_1(\alpha)\) are primes for which \(D(\alpha)\) is a non-residue. There are exactly
\[\frac{\lambda(\lambda+1)\ldots(\lambda+m-1)}{1\cdot 2\cdot \ldots m}\cdot\frac{\lambda(\lambda+1)\ldots(\lambda+m_1-1)}{1\cdot 2\cdot \ldots m_1}\ldots\]
different ideal numbers \(F(w)\) with this same norm, because each of the numbers \(\varphi(\alpha)\) has \(\lambda\) different ideal prime factors, whereas each of the numbers \(\psi(\alpha)\) is itself prime in the higher theory as well. Thus \(\varphi(\alpha)^m\) can arise in as many ways as the \(\lambda\) ideal prime factors of \(\varphi(\alpha)\) can be taken \(m\) at a time, with repetitions but without counting permutations, while \(\psi(\alpha)^n\) can arise in only \Sp{one} way. Thus
\[R=(s-1)\sum\frac{\frac{\lambda(\lambda+1)\ldots(\lambda+m-1)}{1\cdot 2\cdot \ldots m}\cdot\frac{\lambda(\lambda+1)\ldots(\lambda+m_1-1)}{1\cdot 2\cdot \ldots m_1}\ldots}{N\varphi(\alpha)^{ms}N\varphi_1(\alpha)^{m_1s}\ldots N\psi(\alpha)^{n\lambda s}N\psi_1(\alpha)^{n_1\lambda s}\ldots},\tag{2.}\]
where the sum is over all integer values of the quantities \(m\), \(m_1\), \(\ldots\), \(n\), \(n_1\), \(\ldots\) from zero to infinity. Carrying out these individual summations by the binomial theorem gives
\[R=(s-1)\left(1-\frac{1}{N\varphi(\alpha)^s}\right)^{-\lambda}\cdot\left(1-\frac{1}{N\varphi_1(\alpha)^s}\right)^{-\lambda}\ldots\left(1-\frac{1}{N\psi(\alpha)^{\lambda s}}\right)^{-1}\ldots.\tag{3.}\]
The two kinds of factors in this product are easily put into one and the same form with the help of the \Name{Legendre} symbol \(\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)\), for the product
\[\prod\limits_{0}^{\lambda-1}{}_{k}\left(1-\frac{\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)^k}{N\varphi(\alpha)^s}\right)^{-1}\]
gives a factor of the first kind if \(D(\alpha)\) is a residue modulo \(\varphi(\alpha)\), and a factor of the second kind if \(D(\alpha)\) is a non-residue modulo \(\varphi(\alpha)\). Thus, \NFolio{K52}{59}if for brevity we write the infinite product over all ideal primes in \(\alpha\), excluding those contained in \(\varrho D(\alpha)\), as
\[\prod\left(1-\frac{\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)^k}{N\varphi(\alpha)^s}\right)^{-1}=L_k,\tag{4.}\]
we have
\[R=(s-1)L_0L_1L_2\ldots L_{\lambda-1}.\tag{5.}\]
By expanding the \((-1)\)th power of the binomial and carrying out the indicated multiplication, we get from the product expression for \(L_k\), by the usual method, the following sum:
\[L_k=\sum\frac{\left(\frac{D(\alpha)}{F(\alpha)}\right)^k}{NF(\alpha)^s}.\tag{6.}\]
Here \(F(\alpha)\) denotes all the different ideal numbers in the theory of complex numbers in \(\alpha\) that have no factor in common with \(\varrho D(\alpha)\), \(\left(\frac{D(\alpha)}{F(\alpha)}\right)\) is the \Name{Legendre} symbol generalized in the usual way to composite moduli, and the summation sign ranges over all the different ideal numbers \(F(\alpha)\). The value of the series \((s-1)L_0\) at \(s=1\), but with the ideal numbers \(F(\alpha)\) that have factors in common with \(\varrho D(\alpha)\) included, is given in my paper in Liouville's Journal, vol. 16, p. \Go{en-f-K39-460}{460}. To exclude factors in common with \(\varrho D(\alpha)\) from the numbers \(F(\alpha)\), if \(D(\alpha)\) contains the different prime factors \(f(\alpha)\), \(f_1(\alpha)\), \(\ldots\), we need only multiply that value by
\[\EqKey{en-eq-1308-7}\left(1-\frac{1}{\lambda}\right)\left(1-\frac{1}{Nf(\alpha)}\right)\left(1-\frac{1}{Nf_1(\alpha)}\right)\ldots=C.\tag{7.}\]
We therefore have
\[\EqKey{en-eq-1308-8}(s-1)L_0=\frac{2^{\mu-1}\pi^{\mu}CPD}{\lambda^{2\mu-\frac{1}{2}}},\text{ for }s=1,\tag{8.}\]
where \(\mu=\frac{\lambda-1}{2}\) and \(P\) and \(D\) have the meanings given in the place cited; and if for simplicity we denote this value by \(K\), we have
\[\EqKey{en-eq-1308-9}R=KL_1L_2L_3\ldots L_{\lambda-1},\text{ for }s=1.\tag{9.}\]

\NFolio{K52}{60}The value of the series \(R\) for the limiting value \(s=1\) is now found by another method: we break the series up into as many separate series as there are different classes of the ideal numbers \(F(w)\). Let \(H\) be the number of these classes, and let \(F_0(w)\), \(F_1(w)\), \(\ldots\), \(F_{H-1}(w)\) denote all the ideal numbers in the first class, the second, and so on, respectively. Then
\[R=\sum\frac{s-1}{NNF_0(w)^{s}}+\sum\frac{s-1}{NNF_1(w)^{s}}+\ldots+\sum\frac{s-1}{NNF_{H-1}(w)^{s}}. \tag{10.}\]
First we show here, in the same way as on p. \Go{en-f-K39-469}{469} of the paper mentioned, that at \(s=1\) all these \(H\) different sums take the same value, so that it suffices to find the first of them, in which \(F_0(w)\) represents the first class, that of the actual complex numbers in \(w\). Now every actual complex number \(F_0(w)\) has \(\lambda\) complex numbers in \(\alpha\) as coefficients, each of which in turn contains \(\lambda-1\) non-complex coefficients. If we denote these indeterminate numbers by \(x_{h,k}\), we can write it as follows:
\[\EqKey{en-eq-1309-11}F_0(w)=\sum\limits_{0}^{\lambda-2}{}_{h}\sum\limits_{0}^{\lambda-1}{}_{k}x_{h,k}\alpha^{h}w^{k}. \tag{11.}\]
But if we take all possible values for the integer coefficients \(x_{h,k}\), we get not only \Sp{different} actual complex numbers \(F_0(w)\), but also all those that differ only by units. To have each complex number in this form only \Sp{once}, we must impose the necessary restrictions on the coefficients with the help of the fundamental units. Now according to Mr. \Name{Dirichlet}'s investigations of units in general, there are \(\frac{\lambda(\lambda-1)}{2}-1\) fundamental units for the complex numbers in \(w\), which will be treated in full below. If we denote them by \(\varepsilon_1(w)\), \(\varepsilon_2(w)\), etc., then \Sp{all} units are contained in the form
\[\alpha_1\varepsilon_1(w)^{m_1}\varepsilon_2(w)^{m_2}\ldots\varepsilon_{\nu-1}(w)^{m_{\nu-1}}, \tag{12.}\]
in which \(\alpha_1\) is one of the \(2\lambda^2\) roots of the equation \(\alpha_1^{2\lambda^2}=1\), \(\nu=\frac{\lambda(\lambda-1)}{2}\), and \(m_1\), \(m_2\), \(\ldots\), \(m_{\nu-1}\) may take all possible positive and negative integer values. If now \(MF(w)\) and \(M\varepsilon_k(w)\) denote the \Sp{analytic} moduli of the imaginary quantities \(F(w)\) and \(\varepsilon_k(w)\), we arrive, \NFolio{K52}{61}in much the same way as in the paper mentioned, at the following result: If we restrict the coefficients \(x_{h,k}\) in the complex number \(F_0(w)\) so that, in the system of equations formed from the equation
\[\EqKey{en-eq-1309-13}\operatorname{log.}MF_0(w)=y_1\operatorname{log.}M\varepsilon_1(w)+y_2\operatorname{log.}M\varepsilon_2(w)+\ldots+y_{\nu-1}\operatorname{log.}M\varepsilon_{\nu-1}(w) \tag{13.}\]
by taking the conjugates of the complex numbers it contains, the quantities \(y_1\), \(y_2\), \(\ldots\), \(y_{\nu-1}\) must all lie between the limits \(0\) and \(1\), then the form \(F_0(w)\) contains all the different actual complex numbers, each exactly \(2\lambda^2\) times. Here, however, by the conjugates we mean all those formed by giving \(w\) its \(\lambda\) values \(w\), \(w\alpha\), \(\ldots\), \(w\alpha^{\lambda-1}\), and then also giving \(\alpha\) (including where it occurs in \(w=\sqrt[\lambda]{D(\alpha)}\)) the values \(\alpha\), \(\alpha^2\), \(\ldots\), \(\alpha^{\lambda-1}\). One half of the \(\lambda(\lambda-1)\) equations thus formed is the same as the other and must therefore be discarded. Of the remaining \(\nu\) equations, any one is then to be dropped as identical with the others, so that exactly \(\nu-1\) equations remain, with just as many quantities \(y_1\), \(y_2\), \(\ldots\), \(y_{\nu-1}\).

Using \Name{Dirichlet}'s theorems, we can now determine the limit that the series \(R\) takes at \(s=1\) entirely by a \(\lambda(\lambda-1)\)-fold integral, namely
\[R=\frac{C\cdot H}{2\lambda^2}\int dx_{0,0}dx_{0,1}\ldots dx_{\lambda-2,\lambda-1}, \tag{14.}\]
in which the quantities \(x_{0,0}\) etc. are treated as continuous variables, and the integrations extend over all their values from \(-\infty\) to \(+\infty\) for which the variables \(y_1\), \(y_2\), \(\ldots\), \(y_{\nu-1}\) of the system above lie between the limits \(0\) and \(1\), and for which the norm \(NNF_0(w)\) also lies between the same limits \(0\) and \(1\). The factor \(C\), which is the same as in equation \Go{en-eq-1308-7}{(7.)}, comes from also excluding those values in \(F_0(w)\) for which \(NF_0(w)\) would be divisible by \(\varrho\) or by a prime factor of the determinant \(D(\alpha)\).

We first transform this \(\lambda(\lambda-1)\)-fold integral by introducing, in place of the variables \(x_{0,0}\) etc., the \(\lambda(\lambda-1)\) complex numbers conjugate to \(F_0(w)\) as the new variables. They are related to the old variables by the equations conjugate to equation \Go{en-eq-1309-11}{(11.)}. \NFolio{K52}{62}The functional determinant of this linear substitution has the simple value
\[\EqKey{en-eq-1311-15}\delta=(-1)^{\frac{\mu}{2}}\lambda^{\frac{2\lambda^2-3\lambda}{2}}(ND(\alpha))^{\mu}, \tag{15.}\]
which is not hard to find.

Next these \(\lambda(\lambda-1)\) variables, \(F_0(w)\) and all its conjugates, are replaced by the variables \(u_k\) and \(v_k\), which come from writing their logarithms in the form \(u+\sqrt{-1}v\), where \(u\) and \(v\) are real quantities. This new substitution gives
\[R=\frac{2^{\nu}C\cdot H}{2\lambda^2\delta}\int e^{2u_1}e^{2u_2}\ldots e^{2u_{\nu}}du_1du_2\ldots du_{\nu}dv_1dv_2\ldots dv_{\nu}. \tag{16.}\]
Since the integrations with respect to the variables \(v_1\), \(v_2\), \(\ldots\), \(v_{\nu}\) must all be carried out between the limits \(-\frac{\pi}{2}\) and \(+\frac{3\pi}{2}\), we get the \(\nu\)-fold integral
\[R=\frac{2^{2\nu}\pi^{\nu}C\cdot H}{2\lambda^2\delta}\int e^{2u_1}e^{2u_2}\ldots e^{2u_{\nu}}du_1du_2\ldots du_{\nu}. \tag{17.}\]
Carrying out the integration with respect to \(u_{\nu}\) between the limits set by the condition that \(NNF(w)\) must be positive and less than one gives
\[R=\frac{2^{2\nu}\pi^{\nu}C\cdot H}{4\lambda^2\delta}\int du_1du_2\ldots du_{\nu-1}. \tag{18.}\]
Finally, in place of these \(\nu-1\) variables we introduce the variables \(y_1\), \(y_2\), \(\ldots\), \(y_{\nu-1}\) from the system of equations arising from \Go{en-eq-1309-13}{(13.)}, and since these are to be integrated only between the limits \(0\) and \(1\), we get
\[R=\frac{2^{2\nu}\pi^{\nu}CH\Delta}{4\lambda^2\delta},\text{ for }s=1, \tag{19.}\]
where \(\Delta\) denotes the determinant formed from the logarithms of the analytic moduli of the fundamental units in \(w\) and their conjugates.

Comparing this result with \Go{en-eq-1308-9}{(9.)} gives the expression for the class number \(H\) of the theory of complex numbers in \(w\) considered here:
\[H=\frac{4\lambda^2\delta K}{2^{2\nu}\pi^{\nu}\Delta C}\cdot L_1L_2L_3\ldots L_{\lambda-1}, \tag{20.}\]
\NFolio{K52}{63}or, on substituting for \(K\) and \(\delta\) their values from \Go{en-eq-1308-8}{(8.)} and \Go{en-eq-1311-15}{(15.)},
\[H=\frac{\lambda^{2\nu-3\mu+2}(ND(\alpha))^{\mu}P\cdot D}{2^{2\nu-\mu-1}\pi^{\nu-\mu}\Delta}L_1L_2L_3\ldots L_{\lambda-1}. \tag{21.}\]
To complete this expression we would still have to sum the infinite series \(L_1\), \(L_2\), \(\ldots\); but this seems extremely difficult, and at any rate defies the usual methods. For the use we are to make of the result in what follows, however, all that matters is that the product \(L_1L_2\ldots L_{\lambda-1}\) has a finite, nonzero value. This follows at once from the fact that the class number \(H\) and the quantities \(\Delta\), \(P\), and \(D\) all have finite, nonzero values.

The class number of the ideal complex numbers in \(z\) is just a multiple of the class number we found for the ideal numbers in \(w\): it is found from the latter by multiplying by a power of \(\lambda\), which I will not determine more precisely here, since it is not needed for what follows.

\Head{\SecMark{28-s7}{§ 7. Division of the Different Classes of Ideal Numbers in z into Their Genera}§ 7.\NL Division of the Different Classes of Ideal Numbers in \(z\) into Their Genera.}
We now turn specifically to the theory of complex numbers in \(z\), and first to the division of the different classes of ideal numbers in this theory into their genera (\emph{Genera}). Here, as in all the following sections of this paper, I will assume that the prime \(\lambda\) is not one of those I called \Sp{exceptional numbers} in my investigations of complex numbers in \(\alpha\), that is, not one that occurs as a factor in the numerator of one of the first \(\frac{\lambda-3}{2}\) \Name{Bernoulli} numbers. Once these special values of the prime \(\lambda\) are excluded, the following theorems, which I proved in the \emph{Mémoire} in Liouville's Journal, vol. 16, \Go{en-16-sIX}{§ 9}, and in the paper on the supplementary theorems to the general laws of reciprocity in \Name{Crelle}'s Journal, vol. 44, p. \Go{en-f-K40-138}{138} etc., hold for the complex numbers and units of this lower theory:

The class number of the ideal numbers in \(\alpha\) is not divisible by \(\lambda\).

\NFolio{K52}{64}The least exponent to which an ideal number \(f(\alpha)\) must be raised to become \Sp{actual} is not divisible by \(\lambda\).

Every unit \(E(\alpha)\) that is congruent to a non-complex integer for the modulus \(\lambda\) is a \(\lambda\)th power of another unit \(\varepsilon(\alpha)\).

Every actual complex number \(F(\alpha)\) not divisible by \(1-\alpha\) can be brought into primary form by multiplying it by a suitable unit. In this form it satisfies two conditions: first, the product \(F(\alpha)F(\alpha^{-1})\) is congruent to a non-complex number for the modulus \(\lambda\), and second, \(F(\alpha)\) itself is congruent to a non-complex number for the modulus \((1-\alpha)^2\).

Now let
\[F(z)=C+Bz+B_1z_1+\ldots+B_{\lambda-1}z_{\lambda-1}\]
be an actual complex number in \(z\). Its norm, as the product of all its conjugates, is a symmetric function of all the roots \(z\), \(z_1\), \(\ldots\), \(z_{\lambda-1}\) of equation \Go{en-eq-1236-5}{(5.)}, \Go{en-28-s1}{§ 1}. In this norm \(C^{\lambda}\) is the only term that contains no \(z\); besides it there are symmetric functions of the first, second, and so on up to the \(\lambda\)th degree. All these symmetric functions, however, can be expressed as polynomials in the coefficients of the equation and must all contain the factor \(\lambda\varrho\), since all the coefficients of the equation contain it. Dropping the terms of the norm divisible by \(\lambda\varrho\) gives the congruence
\[NF(z)\equiv C^{\lambda}, \mo{\lambda\varrho}, \tag{1.}\]
where \(C\) is a complex integer in \(\alpha\). If we denote it by \(C(\alpha)\) and set \(NF(z)=F(\alpha)\), we have
\[\EqKey{en-eq-1321-2}F(\alpha)\equiv C(\alpha)^{\lambda}, \mo{\lambda\varrho}. \tag{2.}\]
Since the \(\lambda\)th power of a complex number in \(\alpha\) is congruent to a non-complex number for the modulus \(\lambda\), we see from this \Sp{that the norm of every actual complex number in \(z\) is congruent to a non-complex integer for the modulus \(\lambda\).}

If we give \(\alpha\) all its \(\lambda-1\) values in turn in congruence \Go{en-eq-1321-2}{(2.)} (the modulus \(\lambda\varrho\) remaining essentially the same) and multiply the \(\lambda-1\) congruences, we have
\[NF(\alpha)\equiv(NC(\alpha))^{\lambda}, \mo{\lambda\varrho}.\]
\NFolio{K52}{65}Now since \(NC(\alpha)\), as the norm of a complex number in \(\alpha\) not divisible by \(\varrho\), is of the form \(1+m\lambda\), so that its \(\lambda\)th power is of the form \(1+m\lambda^2\), and since, moreover, two non-complex integers congruent for the modulus \(\lambda\varrho\) must also be congruent for the modulus \(\lambda^2\), we have
\[NF(\alpha)\equiv 1, \mo{\lambda^2}. \tag{3.}\]

Now write the actual complex number \(F(z)\) in the form of a complex number in \(w\):
\[F(z)=A+A_1w+A_2w^2+\ldots+A_{\lambda-1}w^{\lambda-1}.\]
Its norm is then a polynomial in \(w^{\lambda}\), that is, in \(D(\alpha)\), and \(A^{\lambda}\) is the only term of the norm that does not contain \(w^{\lambda}\). Dropping all the terms that contain \(w^{\lambda}\) gives the congruence
\[NF(z)=F(\alpha)\equiv A^{\lambda}, \mo{D(\alpha)}. \tag{4.}\]
If the determinant \(D(\alpha)\) contains the distinct prime factors \(f(\alpha)\), \(f_1(\alpha)\), \(f_2(\alpha)\), \(\ldots\), which may be ideal, while \(D(\alpha)\) has been assumed to be an actual complex number in \(\alpha\), we see from this congruence that the norm of the actual complex number is congruent to a \(\lambda\)th power modulo each of these prime factors of the determinant, or that
\[\left(\frac{F(\alpha)}{f(\alpha)}\right)=1, \left(\frac{F(\alpha)}{f_1(\alpha)}\right)=1, \left(\frac{F(\alpha)}{f_2(\alpha)}\right)=1\ldots. \tag{5.}\]

From the properties just derived for the norms of actual complex numbers \(F(z)\) we can now find the particular characters of the norms of the \Sp{ideal} numbers of this theory. The norm of an \Sp{ideal} number \(F(z)\) is a complex number in \(\alpha\) that may itself still be ideal in this lower theory, and the choice of units in \(\alpha\) to attach to it is left entirely open. To remove this indeterminacy, I stipulate \Sp{that the norm of every ideal number in \(z\), as a complex number in \(\alpha\), is to be taken in primary form,} as defined above. This stipulation is justified by the fact that it is automatically satisfied for the norms of actual complex numbers in \(z\), since every such norm is congruent to a non-complex integer for the modulus \(\lambda\), as \NFolio{K52}{66}was shown above. If \(F(\alpha)\), as the norm of the ideal number \(F(z)\), is itself still ideal, then its lowest power that becomes actual is taken in primary form.

Now let \(F(z)\) denote an ideal number in \(z\) and \(F(\alpha)\) its norm, without ruling out the case where \(F(z)\) is also actual. Suppose further that \(f(\alpha)\), \(f_1(\alpha)\), \(\ldots\) are the different prime factors contained in the determinant \(D(\alpha)\), and that the determinant does not contain the factor \(\varrho=1-\alpha\), a stipulation that we will keep throughout what follows. Then the numerical values of the following \(\frac{\lambda-3}{2}\) derivatives of the logarithm of \(F(e^{v})\),
\[\begin{aligned}\frac{d_0^{3}lF(e^{v})}{dv^{3}}&\equiv C_3,\\ \frac{d_0^{5}lF(e^{v})}{dv^{5}}&\equiv C_5,\quad\mo{\lambda},\\ \vdots\quad&\quad\vdots\\ \frac{d_0^{\lambda-2}lF(e^{v})}{dv^{\lambda-2}}&\equiv C_{\lambda-2};\end{aligned} \tag{6.}\]
the number
\[\frac{1-NF(\alpha)}{\lambda}\equiv C_{\lambda-1}, \mo{\lambda}; \tag{7.}\]
and finally the numbers \(K\), \(K_1\), \(\ldots\) determined by the \Name{Legendre} symbols
\[\begin{gathered}\left(\frac{F(\alpha)}{f(\alpha)}\right)=\alpha^{K}\\ \left(\frac{F(\alpha)}{f_1(\alpha)}\right)=\alpha^{K_1}\end{gathered} \tag{8.}\]
etc., are to be called the \Sp{characters of the ideal number} \(F(z)\), or also the \Sp{characters of its norm} \(F(\alpha)\). This definition of the characters yields, first of all and almost immediately, the following theorem:

\LineKey{en-eq-1326-I}(I.) \Sp{The characters of the product of two or more ideal numbers are found by adding together the characters of the individual factors.}

For the characters expressed as derivatives of logarithms, the truth of this theorem follows from the analogous property of logarithms, and for those defined by the \Name{Legendre} symbols it follows from the property of those symbols that \NFolio{K52}{67}\[\left(\frac{F(\alpha)\cdot\varphi(\alpha)}{f(\alpha)}\right)=\left(\frac{F(\alpha)}{f(\alpha)}\right)\left(\frac{\varphi(\alpha)}{f(\alpha)}\right).\]
To prove it also for the character denoted by \(C_{\lambda-1}\), we can start from the congruence
\[(1-NF(\alpha))(1-N\varphi(\alpha))\equiv 0, \mo{\lambda^2},\]
which must hold since both \(1-NF(\alpha)\) and \(1-N\varphi(\alpha)\) are divisible by \(\lambda\). If we expand the product of these two factors, move \(NF(\alpha)N\varphi(\alpha)\) to the other side, add one to both sides, and divide by \(\lambda\), we have
\[\frac{1-NF(\alpha)}{\lambda}+\frac{1-N\varphi(\alpha)}{\lambda}\equiv\frac{1-N(F(\alpha)\varphi(\alpha))}{\lambda}, \mo{\lambda}. \tag{9.}\]
The proof thus given for two factors extends by simple repetition to any number of factors, and if the factors are taken equal it gives
\[\frac{k(1-NF(\alpha))}{\lambda}\equiv\frac{1-NF(\alpha)^{k}}{\lambda}, \mo{\lambda}. \tag{10.}\]

These numbers are called characters because they belong not only to individual ideal numbers, but remain the same for all ideal numbers in a class. To prove this, I first note that all these characters have the value zero for the class of \Sp{actual} complex numbers in \(z\). Indeed, first, the \(\frac{\lambda-3}{2}\) characters defined as derivatives of \(lF(e^{v})\) are all congruent to zero, since \(F(\alpha)\) is congruent to a \(\lambda\)th power for the modulus \(\lambda\); second, the character \(C_{\lambda-1}\) is congruent to zero because \(1-NF(\alpha)\) is divisible by \(\lambda^2\); and third, \(K\), \(K_1\), \(\ldots\) are likewise congruent to zero because \(F(\alpha)\) is congruent to a \(\lambda\)th power for the modulus \(D(\alpha)\), and hence also for the moduli \(f(\alpha)\), \(f_1(\alpha)\), \(\ldots\). Now let \(F_r(z)\) and \(F_s(z)\) be two \Sp{equivalent ideal} numbers, and let \(\Phi(z)\) be a multiplier that makes both actual, so that both \(\Phi(z)F_r(z)\) and \(\Phi(z)F_s(z)\) are actual. Let also \(NF_r(z)=F_r(\alpha)\), \(NF_s(z)=F_s(\alpha)\), and \(N\Phi(z)=\Phi(\alpha)\); then we have
\[\begin{gathered}\frac{d_0^{2n+1}l(\Phi(e^{v})\cdot F_r(e^{v}))}{dv^{2n+1}}\equiv 0, \mo{\lambda},\\ \frac{d_0^{2n+1}l(\Phi(e^{v})\cdot F_s(e^{v}))}{dv^{2n+1}}\equiv 0, \mo{\lambda},\end{gathered}\]
and thus \NFolio{K52}{68}\[\frac{d_0^{2n+1}lF_r(e^{v})}{dv^{2n+1}}\equiv\frac{d_0^{2n+1}lF_s(e^{v})}{dv^{2n+1}}, \mo{\lambda}. \tag{11.}\]
Further, for the norms of the \Sp{actual} numbers \(\Phi(z)F_r(z)\) and \(\Phi(z)F_s(z)\) we have
\[\begin{gathered}N(\Phi(\alpha)F_r(\alpha))\equiv 1, \mo{\lambda^2},\\ N(\Phi(\alpha)F_s(\alpha))\equiv 1, \mo{\lambda^2},\end{gathered}\]
from which it follows that
\[NF_r(\alpha)\equiv NF_s(\alpha), \mo{\lambda^2}\]
and
\[\frac{NF_r(\alpha)-1}{\lambda}\equiv\frac{NF_s(\alpha)-1}{\lambda}, \mo{\lambda}. \tag{12.}\]
Finally, for the norms of these \Sp{actual} numbers we also have
\[\left(\frac{\Phi(\alpha)F_r(\alpha)}{f(\alpha)}\right)=1, \left(\frac{\Phi(\alpha)F_s(\alpha)}{f(\alpha)}\right)=1,\]
so that
\[\left(\frac{\Phi(\alpha)}{f(\alpha)}\right)\cdot\left(\frac{F_r(\alpha)}{f(\alpha)}\right)=1, \left(\frac{\Phi(\alpha)}{f(\alpha)}\right)\cdot\left(\frac{F_s(\alpha)}{f(\alpha)}\right)=1\]
and hence
\[\left(\frac{F_r(\alpha)}{f(\alpha)}\right)=\left(\frac{F_s(\alpha)}{f(\alpha)}\right); \tag{13.}\]
the same holds for all the different prime factors \(f_1(\alpha)\), \(f_2(\alpha)\), \(\ldots\) of the determinant. We therefore have the theorem:

(II.) \Sp{All equivalent ideal numbers belonging to one and the same class have the same characters.}

The characters we have defined are therefore not merely characters of the individual ideal numbers, but characters of the classes. That is why we base the division of the classes into genera (\emph{Genera}) on them: all non-equivalent classes with exactly the same characters are assigned to one and the same genus, while those for which not all the characters are the same are assigned to different genera.

If the number of different prime factors contained in the determinant \(D(\alpha)\) is \(r\), every ideal number in \(z\) has \(\frac{\lambda-1}{2}+r\) separate characters, each of which can take one of the \(\lambda\) values \(0\), \(1\), \(2\), \(\ldots\) \NFolio{K52}{69}\(\lambda-1\). The number of all possible combinations of these values of the individual characters is the \((\frac{\lambda-1}{2}+r)\)th power of \(\lambda\), which is therefore the number of all total characters that could occur at all, or the number of all assignable genera. But it can happen, and as will be shown in what follows it actually does happen, that some of these assignable genera contain no classes of ideal numbers at all, so the genera that actually exist must be carefully distinguished from these merely assignable ones. The genus whose characters are all zero, to which the class of actual complex numbers belongs as shown above, and which therefore always actually exists, is to be called the \Sp{principal genus} (\emph{Genus principale}).

The first theorem to be proved about the distribution of the individual classes among the genera is the following:

(III.) \Sp{All genera that actually exist contain the same number of classes of ideal numbers.}

For if we compose all the classes of a given genus with a particular class, the different classes that arise all belong in turn to one and the same genus, because, as theorem \Go{en-eq-1326-I}{(I.)} shows, they all have the same characters. By choosing this one class suitably, however, we can produce from any given genus containing \(n\) classes just as many different classes of any other given genus. If now we take as the genus from which all the others are produced one that contains no fewer classes than any other, it follows that no other genus can contain more classes than this one, but none can contain fewer either, which proves the theorem.

Besides the division into genera, there is another division of the non-equivalent classes to consider, arising from the different classes of the ideal numbers in \(\alpha\). Let \(h\) be the number of non-equivalent classes of this lower theory, let the ideal numbers \(\varphi(\alpha)\), \(\varphi_1(\alpha)\), \(\varphi_2(\alpha)\), \(\ldots\), \(\varphi_{h-1}(\alpha)\) represent these different classes, and let \(F(z)\) be an ideal number in \(z\). Then
\[\varphi(\alpha)F(z), \varphi_1(\alpha)F(z), \ldots\varphi_{h-1}(\alpha)F(z)\]
\NFolio{K52}{70}represent \(h\) non-equivalent classes of this higher theory, which in a certain sense belong together and form a group. If \(F_1(z)\) is an ideal number not contained in this group, it gives us a second group of classes,
\[\varphi(\alpha)F_1(z), \varphi_1(\alpha)F_1(z), \ldots\varphi_{h-1}(\alpha)F_1(z),\]
which are equivalent neither to one another nor to the classes of the first group. Continuing in this way, we can gather all the classes of ideal numbers in \(z\) into groups like these of \(h\) classes each, from which it follows, incidentally, that the class number of the ideal numbers in \(z\) is divisible by the class number of the ideal numbers in \(\alpha\). We will use this division into groups in some of the main questions to be discussed, in which the difference between classes belonging to one and the same group will count only as inessential. For this reason, only those classes of the ideal numbers in \(z\) that belong to different groups are to be called \Sp{essentially different classes}. If we take a single ideal number from each class as the representative of the whole class, we can always choose it so that it contains no \Sp{actual} factor, in particular no actual factor that is merely a complex number in \(\alpha\), because leaving out an actual factor does not change the class to which an ideal number belongs. If, further, from each of the groups of \(h\) classes we take one of the ideal numbers representing these classes as a representative of the group, we can always choose it so that it never contains \Sp{all} \(\lambda\) conjugate ideal prime factors of any ideal prime \(\varphi(\alpha)\) of the lower theory, and thus never contains \(\varphi(\alpha)\) itself as a factor; for if we leave out the ideal factor \(\varphi(\alpha)\) from the ideal number, we get an ideal number of the same group. If, as is useful in certain investigations, we exclude altogether the ideal numbers in \(z\) that contain ideal factors \(\varphi(\alpha)\) of the lower theory, then all non-equivalent classes necessarily belong to different groups as well, and thus give all and only the classes we have called essentially different. Their number is the \(h\)th part of the number of all non-equivalent classes.

\NFolio{K52}{71}The division into groups is entirely subordinate to the division into genera, since all classes of one and the same group must also belong to one and the same genus. For the characters of the ideal numbers \(\varphi(\alpha)\), \(\varphi_1(\alpha)\), \(\ldots\), \(\varphi_{h-1}(\alpha)\) that appear here as ideal numbers in \(z\) are all zero, because the norms of these ideal numbers with respect to \(z\) are just their \(\lambda\)th powers, and hence their characters are all zero, so that composing with them changes none of the characters of an ideal number \(F(z)\).

Conjugate ideal numbers in general belong to different classes and different groups, but always to one and the same genus only, because the characters depend only on the norm, which is the same for all the conjugates. But if two conjugate numbers belong to the same class and are therefore equivalent, all \(\lambda\) conjugates are equivalent. For if \(\varphi(z)\) is an ideal number equivalent to one of its conjugates \(\varphi(z_k)\), there is a multiplier \(\psi(z)\) for which \(\psi(z)\varphi(z)\) and \(\psi(z)\varphi(z_k)\) are both actual. If we now replace \(z\) by \(z_k\), then \(\psi(z_k)\varphi(z_k)\) and \(\psi(z_k)\varphi(z_{2k})\) are also both actual, from which we infer that \(\varphi(z_k)\) is equivalent to \(\varphi(z_{2k})\). Continuing in this way, we see that all the conjugates are equivalent.

An ideal number with the property that it is equivalent to its conjugates is to be called an \Sp{ambiguous ideal number}, and the class to which it belongs an \Sp{ambiguous class}, much as in \Name{Gauss}'s theory of quadratic forms the class that contains a form equivalent to its opposite, and hence conjugate, form is called \emph{Classis anceps}. As for the groups of \(h\) members each, note that if one class of a group is ambiguous, then all \(h\) classes of that group must be ambiguous.

The number of ambiguous classes, and especially of the essentially different ones, is very closely connected with the number of genera that actually exist, a connection we will examine more closely in what follows. For now we will prove only the following main theorem on the subject:

\LineKey{en-eq-1340-IV}(IV.) \Sp{The number of all genera that actually exist is no greater than the number of all essentially different, non-equivalent ambiguous classes.}

\NFolio{K52}{72}If \(f(z)\) is any ideal number and \(f(z_1)\) its first conjugate, there is always an ideal number \(F(z)\) such that \(F(z)f(z_1)\) is equivalent to \(f(z)\), which I write as follows:
\[\EqKey{en-eq-1341-14}f(z)\text{ equiv. }F(z)f(z_1). \tag{14.}\]
To find the condition under which two different classes of ideal numbers represented by \(f(z)\) and \(g(z)\) give one and the same class \(F(z)\) in this equivalence, we combine this equivalence with the following one:
\[g(z)\text{ equiv. }F(z)g(z_1).\]
We can then replace the class \(g(z)\) by \(f(z)\varphi(z)\), where \(\varphi(z)\) can always be chosen so that \(g(z)\) is equivalent to \(f(z)\varphi(z)\), from which we infer that the conjugate number \(g(z_1)\) is also equivalent to the conjugate \(f(z_1)\varphi(z_1)\). We therefore have
\[f(z)\varphi(z)\text{ equiv. }F(z)f(z_1)\varphi(z_1),\]
and hence, by equivalence \Go{en-eq-1341-14}{(14.)},
\[\varphi(z)\text{ equiv. }\varphi(z_1).\]
It follows that \(\varphi(z)\) must be an ambiguous number; and conversely, if \(\varphi(z)\) is an ambiguous number, \(f(z)\) and \(f(z)\varphi(z)\) give the same class \(F(z)\) in equivalence \Go{en-eq-1341-14}{(14.)}. So all the different classes \(f(z)\) that arise from one of them by composing it with each of the ambiguous classes give one and the same class for \(F(z)\), but those that cannot be generated in this way from a single class give different classes for \(F(z)\). If we take into account only essentially different classes here, denoting their number by \(\mathfrak{H}\) and the number of essentially different ambiguous classes by \(\mathfrak{A}\), then the number of all essentially different classes \(F(z)\) that satisfy equivalence \Go{en-eq-1341-14}{(14.)}, when all different classes are taken for \(f(z)\), is \(\frac{\mathfrak{H}}{\mathfrak{A}}\).

But every class \(F(z)\) that can satisfy equivalence \Go{en-eq-1341-14}{(14.)} must belong to the \Sp{principal genus}, whose characters are all zero. For the characters of the product \(F(z)f(z_1)\) are found by adding the characters of \(F(z)\) to the corresponding ones of \(f(z_1)\), which \NFolio{K52}{73}are the same as those of \(f(z)\); and because the characters of \(F(z)f(z_1)\) are the same as those of \(f(z)\) by the equivalence of the two ideal numbers, it follows that the characters of \(F(z)\) must all be zero.

The principal genus therefore necessarily contains these \(\frac{\mathfrak{H}}{\mathfrak{A}}\) essentially different classes, without ruling out the possibility that it may contain others as well. But since all genera that actually exist contain the same number of classes, and consequently the same number of essentially different classes as well, each of the genera that exist contains \Sp{at least} \(\frac{\mathfrak{H}}{\mathfrak{A}}\) essentially different classes. This proves the theorem.

\Head{\SecMark{28-s8}{§ 8. Ambiguous Ideal Numbers, Insofar as They Are Contained in Certain Actual Complex Numbers in z}§ 8.\NL Ambiguous Ideal Numbers, Insofar as They Are Contained in Certain Actual Complex Numbers in \(z\).}
Let \(\varphi(z)\) be an ambiguous ideal number, and specifically one that contains neither all \(\lambda\) conjugate ideal prime factors of a prime \(\varphi(\alpha)\) of the lower theory nor a complex prime factor in \(\alpha\) that is a prime factor in the theory of complex numbers in \(z\), and so contains no ideal or actual factor of this lower theory at all. Let \(\psi(z)\) further be an ideal multiplier that, when composed with \(\varphi(z)\) and its conjugate \(\varphi(z_1)\), gives \Sp{actual} complex numbers, so that
\[G(z)=\psi(z)\varphi(z)\text{ and }G_1(z)=\psi(z)\varphi(z_1)\]
are actual complex numbers. Since \(G(z)\) and \(G_1(z)\) are determined solely by the ideal factors they contain, we may attach any units in \(z\) to them; but these can always be chosen so that the norms of the numbers \(G(z)\) and \(G_1(z)\) are equal. For, first, the norms \(NG(z)\) and \(NG_1(z)\) are composed of exactly the same ideal factors in \(z\) and so can differ only by a unit in \(z\); second, they are complex numbers of the lower theory in \(\alpha\), so the unit by which they differ can only be a unit \(E(\alpha)\), and we have \NFolio{K52}{74}\[NG(z)=E(\alpha)NG_1(z).\]
But the norms of all \Sp{actual} complex numbers in \(z\) are congruent to non-complex integers for the modulus \(\lambda\), so the unit \(E(\alpha)\) must likewise be congruent to a non-complex number for the modulus \(\lambda\). Hence by the theorem cited in \Go{en-28-s7}{§ 7} it must be a \(\lambda\)th power of a unit, so that
\[E(\alpha)=\varepsilon(\alpha)^{\lambda}.\]
If we take \(\varepsilon(\alpha)G_1(z)\) instead of \(G_1(z)\), as we are free to do because the choice of units attached to \(G(z)\) and \(G_1(z)\) is entirely arbitrary, we have
\[NG(z)=NG_1(z). \tag{1.}\]

Now when \(G(z)\) and \(G_1(z)\) have been chosen to satisfy this condition, I set
\[\EqKey{en-eq-1346-2}\frac{G(z)}{G_1(z)}=E(z). \tag{2.}\]
From this fractional complex number \(E(z)\), whose norm is one, I form one of the expressions whose theory I discussed in \Name{Crelle}'s Journal, vol. 50, p. \Go{en-f-K42-212}{212}, namely
\[\begin{gathered}P(E(z))=1+E(z)+E(z)E(z_1)+E(z)E(z_1)E(z_2)+\ldots\\ \ldots+E(z)E(z_1)\ldots E(z_{\lambda-2}).\end{gathered} \tag{3.}\]
This expression, which is itself an actual fractional complex number in \(z\), can be put into the following form by removing the roots \(z\) from the denominators of the fractions:
\[\EqKey{en-eq-1346-4}PE(z)=\frac{Af(z)}{B}, \tag{4.}\]
where \(A\) and \(B\) are actual complex numbers in \(\alpha\), and \(f(z)\) is an actual complex integer in \(z\). Now by the first general fundamental property of the expression denoted by \(PE(z)\), namely
\[E(z)P(E(z_1))=P(E(z)),\]
on substituting the form \Go{en-eq-1346-4}{(4.)} and canceling \(\frac{A}{B}\) as a common factor, we have
\[E(z)f(z_1)=f(z),\]
\NFolio{K52}{75}or, on substituting back for \(E(z)\) its value in \Go{en-eq-1346-2}{(2.)} and multiplying by \(G_1(z)\),
\[\EqKey{en-eq-1346-5}G(z)f(z_1)=G_1(z)f(z). \tag{5.}\]

Here we have to note that the common factor \(\frac{A}{B}\) we canceled can in some circumstances be zero, and that this can make the equations illusory, namely when \(PE(z)\) is zero. In this case, however, we can take the unit \(\alpha^{k}E(z)\) in place of the unit \(E(z)\), and choose the number \(k\) so that \(P(\alpha^{k}E(z))\) is not zero. That at least one of the \(\lambda\) values of this expression for \(k=0\), \(1\), \(2\), \(\ldots\), \(\lambda-1\) is not zero follows immediately from the fact that their sum is \(\lambda\). The same remark applies likewise to all the uses that may be made in what follows of these expressions composed of units.

The ambiguous ideal number \(\varphi(z)\) has the property that its \(h\lambda\)th power is actual, if \(h\) denotes the class number of the ideal complex numbers in \(\alpha\). For since the ambiguous number is equivalent to all its conjugates, we have
\[N\varphi(z)\text{ equiv. }\varphi(z)^{\lambda},\]
and on raising to the \(h\)th power, \((N\varphi(z))^{h}\) becomes actual, because \(N\varphi(z)\) is only an ideal complex number in \(\alpha\), whose \(h\)th power must be actual. Thus \(\varphi(z)^{h\lambda}\) is actual as well. Now setting
\[\varphi(z)^{h\lambda}=\Phi(z),\quad\psi(z)^{h\lambda}=\Psi(z),\]
where \(\Phi(z)\) and \(\Psi(z)\) are actual, we have
\[\begin{aligned}G(z)^{h\lambda}&=\Psi(z)\Phi(z)\varepsilon(z)\\ G_1(z)^{h\lambda}&=\Psi(z)\Phi(z_1)\varepsilon_1(z)\end{aligned}.\]
Thus we raise equation \Go{en-eq-1346-5}{(5.)} to the \(h\lambda\)th power, cancel the common actual factor \(\Psi(z)\), and denote the quotient of the two units \(\varepsilon(z)\) and \(\varepsilon_1(z)\) by \(e(z)\). This gives
\[\EqKey{en-eq-1348-6}e(z)\Phi(z)f(z_1)^{h\lambda}=\Phi(z_1)f(z)^{h\lambda}. \tag{6.}\]
The unit \(e(z)\) here is an integral unit, and in fact one whose norm is one. We now have: \NFolio{K52}{76}\[\EqKey{en-eq-1348-7}\frac{f(z)^{h\lambda}}{\Phi(z)}=\frac{f(z)^{h\lambda}\Phi(z_1)\Phi(z_2)\ldots\Phi(z_{\lambda-1})}{N\Phi(z)}=\frac{F(z)}{N\Phi(z)}, \tag{7.}\]
if for simplicity we denote this numerator by \(F(z)\), and so equation \Go{en-eq-1348-6}{(6.)} gives
\[\EqKey{en-eq-1348-8}e(z)F(z_1)=F(z). \tag{8.}\]

The complex number \(F(z)\) satisfying this equation \Go{en-eq-1348-8}{(8.)} has the property that for every ideal prime factor it contains, it must also contain all its conjugates. For if \(p(z)\) is an ideal prime factor contained in \(F(z)\), equation \Go{en-eq-1348-8}{(8.)} implies that it is also contained in \(F(z_1)\); and if we replace \(z\) by \(z_{\lambda-1}\), \(z_1\) by \(z\), and so on, so that \(F(z_1)\) becomes \(F(z)\), it follows that \(F(z)\) must also contain the prime factor \(p(z_{\lambda-1})\). Again by equation \Go{en-eq-1348-8}{(8.)}, it follows that \(F(z_1)\) must also contain the prime factor \(p(z_{\lambda-1})\), and on replacing \(z\) again by \(z_{\lambda-1}\), that \(F(z)\) must contain the factor \(p(z_{\lambda-2})\). Continuing in this way, we find that \(F(z)\) must contain all \(\lambda\) conjugate ideal prime factors, and therefore the complex prime \(p(\alpha)\) of the lower theory that they compose. Since the same holds for all the defined ideal prime factors, it follows that \(F(z)\) can be decomposed into two factors, one of which is merely a complex number in \(\alpha\), while the other is a complex number in \(z\) with the property that it contains none of the defined ideal prime factors. The first of these factors might also be an \Sp{ideal} number in \(\alpha\). To make sure it becomes actual, I raise \(F(z)\) to the \(h\)th power. Since \(h\) is the class number of the ideal numbers in \(\alpha\), this makes the first factor actual, so the second must also become actual, and we have
\[F(z)^{h}=C\Delta(z), \tag{9.}\]
where \(C\) is an actual complex number in \(\alpha\) and \(\Delta(z)\) is an actual complex number in \(z\) that contains none of the defined ideal prime factors, so that its norm can consist only of the factors of the determinant \(D(\alpha)\) and a power of \(\varrho\).

I now raise equation \Go{en-eq-1348-7}{(7.)} to the \(h\)th power and substitute the value found for \(F(z)^{h}\), giving
\[f(z)^{h^2\lambda}=\frac{C\Delta(z)\Phi(z)^{h}}{(N\Phi(z))^{h}}. \tag{10.}\]
\NFolio{K52}{77}Now let \(p(z)\) be an ideal prime factor of \(\varphi(z)\), hence also of \(\Phi(z)\). Then \(N\Phi(z)\) contains all its conjugates, which together form the prime factor \(p(\alpha)\) of the lower theory. In the numerator, \(\Phi(z)^{h}\) does not contain all the ideal prime factors conjugate to \(p(z)\) (by the assumption that \(\varphi(z)\) is to contain no ideal factor in \(\alpha\)), and \(\Delta(z)\) contains none of them. So \(C\) must contain one or some of them, since all these factors of the denominator must cancel against factors of the numerator. But \(C\), as a complex number in \(\alpha\), cannot contain ideal prime factors in \(z\) without containing all their conjugates at once, and hence \(p(\alpha)\). The factor \(p(\alpha)\) of the denominator \((N\Phi(z))^{h}\) thus cancels completely against the factor \(C\) of the numerator, and since the same holds for all factors of the denominator, it follows that \(C\) is divisible by \((N\Phi(z))^{h}\). Denoting this quotient by \(K\), we have
\[f(z)^{h^2\lambda}=K\Delta(z)\Phi(z)^{h}, \tag{11.}\]
and on dividing by \(\varphi(z)^{h^2\lambda}=\Phi(z)^{h}\),
\[\left(\frac{f(z)}{\varphi(z)}\right)^{h^2\lambda}=K\Delta(z). \tag{12.}\]
It follows that \(f(z)\) must contain all the ideal prime factors of \(\varphi(z)\), and further, that for every ideal prime factor in \(z\) that it might contain besides these, \(f(z)\) must also contain all its conjugates, which compose a complex number in \(\alpha\). If we compose this complex number in \(\alpha\) with the ambiguous number \(\varphi(z)\), turning it into another ambiguous number belonging to the same group and therefore not essentially different, we can state the result as follows:

(I.) \Sp{Every ambiguous ideal number \(\varphi(z)\), if taken to be free of the factors that compose into ideal or actual complex numbers in \(\alpha\), is contained in an actual complex number \(f(z)\) in such a way that this actual number \(f(z)\) contains the ambiguous ideal number \(\varphi(z)\) but none of the defined ideal prime factors besides it.}

When all the ideal prime factors contained in an actual complex number \(f(z)\) together compose an ambiguous number \(\varphi(z)\), we will say of the number \(f(z)\): \Sp{it contains the ambiguous number \(\varphi(z)\)}.

\NFolio{K52}{78}Now if \(f(z)\) contains the ambiguous number \(\varphi(z)\), then
\[Nf(z)=\Delta(\alpha)\cdot N\varphi(z), \tag{13.}\]
and \(\Delta(\alpha)\) contains only prime factors in \(\alpha\) that are contained in the determinant \(D(\alpha)\), together with a power of \(\varrho\).

We now seek the necessary and sufficient conditions for an actual complex number in \(z\) to contain an ambiguous ideal number. So let \(\varphi(z)\) be an ambiguous ideal number contained in the actual number \(f(z)\). Then the aggregate of all ideal factors contained in \(f(z)^{h\lambda-1}f(z_1)\) is equal to \(\varphi(z)^{h\lambda-1}\varphi(z_1)\), which, because of the condition \(\varphi(z)\text{ equiv. }\varphi(z_1)\), is equivalent to \(\varphi(z)^{h\lambda}\) and hence to an actual complex number, and is therefore itself actual. If we set, for brevity,
\[\varphi(z)^{h\lambda-1}\varphi(z_1)=\Phi(z), \tag{14.}\]
then
\[\EqKey{en-eq-1354-15}f(z)^{h\lambda-1}f(z_1)=\Delta(z)\Phi(z), \tag{15.}\]
where \(\Delta(z)\) and \(\Phi(z)\) are two actual complex numbers. The first contains no ideal prime factor in \(z\), so its norm can have only the prime factors contained in \(\varrho D(\alpha)\); the second, by contrast, is composed only of ideal prime factors in \(z\), so its norm is relatively prime to \(\varrho D(\alpha)\). Conversely, if the aggregate of all ideal prime factors contained in \(f(z)^{h\lambda-1}f(z_1)\) is an actual complex number in \(z\), and \(\varphi(z)\) represents the aggregate of all ideal prime factors contained in \(f(z)\), then \(\varphi(z)^{h\lambda-1}\varphi(z_1)\) is actual, and it follows that \(\varphi(z)\) is equivalent to \(\varphi(z_1)\) and is therefore an ambiguous number. We thus have the following theorem:

\LineKey{en-eq-1355-II}(II.) \Sp{If the actual complex number \(f(z)\) contains an ambiguous number, then \(f(z)^{h\lambda-1}f(z_1)\) can be decomposed into two actual factors such that the norm of one contains only the prime factors of \(\varrho D(\alpha)\), while the norm of the other contains none of these prime factors; and conversely, if this complex number admits such a decomposition into two factors, then \(f(z)\) contains an ambiguous number.}

The condition for \(f(z)\) to contain an ambiguous number can also be expressed in a somewhat simpler and more convenient way. Since \NFolio{K52}{79}the \(h\lambda\)th power of every ambiguous number becomes actual, it follows that if \(f(z)\) contains an ambiguous number \(\varphi(z)\), then \(f(z)^{h\lambda}\) can be decomposed into two actual factors, one of which contains none of the ideal prime factors, while the other contains only ideal prime factors; that is,
\[f(z)^{h\lambda}=d(z)\cdot\Psi(z), \tag{16.}\]
where \(\Psi(z)=\varphi(z)^{h\lambda}\) and \(Nd(z)\) contains no prime factors other than \(\varrho\) and the prime factors of the determinant. Combining this equation with \Go{en-eq-1354-15}{(15.)} gives
\[\EqKey{en-eq-1356-17}\Psi(z)f(z_1)=\frac{\Delta(z)}{d(z)}\Phi(z)f(z). \tag{17.}\]
Taking the norm on both sides and dividing by \(Nf(z)\), we have
\[N\Psi(z)=N\left(\frac{\Delta(z)}{d(z)}\right)N\Phi(z). \tag{18.}\]
But the norms of \(\Psi(z)\) and \(\Phi(z)\) are composed of exactly the same ideal factors, so they can differ only by a unit, which must be a unit in \(\alpha\). It must also be congruent to a non-complex number for the modulus \(\lambda\), since the norms of the actual numbers \(\Psi(z)\) and \(\Phi(z)\) have this property. From this we infer that the unit can only be a \(\lambda\)th power. Thus we have
\[N\left(\frac{\Delta(z)}{d(z)}\right)=e(\alpha)^{\lambda}, \tag{19.}\]
and consequently
\[N\left(\frac{\Delta(z)}{e(\alpha)d(z)}\right)=1. \tag{20.}\]
If we denote this fractional complex number, whose norm is one, by \(e(z)\) and form the expression
\[Pe(z)=1+e(z)+e(z)e(z_1)+\ldots+e(z)e(z_1)\ldots e(z_{\lambda-2}), \tag{21.}\]
which is itself a fractional number in \(z\) and can therefore be put in the form
\[Pe(z)=\frac{A\cdot\delta(z)}{B}, \tag{22.}\]
then by the fundamental property of this expression, namely that \NFolio{K52}{80}\[e(z)Pe(z_1)=Pe(z),\]
we have the equation
\[\EqKey{en-eq-1356-23}\Delta(z)\delta(z_1)=e(\alpha)d(z)\delta(z). \tag{23.}\]
We readily infer from this equation that if \(\delta(z)\) contains any ideal prime factor in \(z\), it must also contain all its conjugates, which compose a prime factor in \(\alpha\). For if \(p(z)\) is an ideal prime factor of \(\delta(z)\), then \(\delta(z_1)\) must contain it as well, since \(\Delta(z)\) contains no ideal prime factor in \(z\) at all. Since \(\delta(z_1)\) now contains the prime factor \(p(z)\), it follows that \(\delta(z)\) must also contain the prime factor \(p(z_{-1})\), so that \(\delta(z_1)\) must again contain it and \(\delta(z)\) must therefore also contain the prime factor \(p(z_{-2})\), and so on. Substituting the value of \(\Delta(z)\) from \Go{en-eq-1356-23}{(23.)} into \Go{en-eq-1356-17}{(17.)} gives
\[\Psi(z)f(z_1)\delta(z_1)=e(\alpha)\Phi(z)f(z)\delta(z). \tag{24.}\]
We can now combine \(\delta(z)\), which contains no ideal factors in \(z\) other than those that compose into factors of the lower theory in \(\alpha\), with \(f(z)\) without changing the ambiguous number contained in \(f(z)\) in any essential way. So if we simply write \(f(z)\) in place of \(f(z)\delta(z)\), we have
\[\Psi(z)f(z_1)=e(\alpha)\Phi(z)f(z),\]
and on multiplying by \(\Psi(z_1)\Psi(z_2)\ldots\Psi(z_{\lambda-1})\),
\[N\Psi(z)f(z_1)=e(\alpha)\Phi(z)\Psi(z_1)\Psi(z_2)\ldots\Psi(z_{\lambda-1})f(z).\]
This equation can be written in the simpler form
\[\EqKey{en-eq-1356-25}L(\alpha)f(z_1)=M(z)f(z), \tag{25.}\]
where \(M(z)\) is an actual complex number in \(z\) whose norm likewise has no factor in common with \(\varrho D(\alpha)\), and \(L(\alpha)\) is a complex number in \(\alpha\) whose \(\lambda\)th power is the norm of \(M(z)\).

Thus all actual complex numbers \(f(z)\) that contain ambiguous numbers must satisfy this simple equation \Go{en-eq-1356-25}{(25.)}; and conversely, every actual number \(f(z)\) that satisfies such an equation contains an ambiguous number, as we see at once by multiplying by \(f(z)^{h\lambda-1}\), which takes us back to the condition of theorem \Go{en-eq-1355-II}{(II.)}. Ambiguous numbers that differ only by ideal or actual factors of the lower \NFolio{K52}{81}theory are counted here as just one and the same. We therefore have the following theorem:

\LineKey{en-eq-1358-III}(III.) \Sp{If an actual complex number \(f(z)\) satisfies an equation}
\[L(\alpha)f(z_1)=M(z)f(z)\]
\Sp{in which \(L(\alpha)\) is an actual complex number in \(\alpha\) that has no factor in common with \(\varrho D(\alpha)\), and \(M(z)\) is an actual complex number in \(z\) whose norm has no factor in common with \(\varrho D(\alpha)\), then \(f(z)\) contains an ambiguous number. Conversely, if \(f(z)\) contains an ambiguous number, it always satisfies such an equation.}

\Head{\SecMark{28-s9}{§ 9. Representation of Ambiguous Ideal Numbers in z as Actual Complex Numbers in u, u1, u2, …}§ 9.\NL Representation of Ambiguous Ideal Numbers in \(z\) as Actual Complex Numbers in \(u\), \(u_1\), \(u_2\), \(\ldots\)}
We now write the actual complex number \(f(z)\) that is to contain an ambiguous ideal number as a complex number in \(w\). When it is written in this form, as a polynomial in \(w\) of degree \(\lambda-1\), a power of \(\varrho\) comes out as a common factor of all the terms if the norm of \(f(z)\) is divisible by \(\varrho\), even if \(f(z)\) does not contain the factor \(\varrho\) when written as a linear function of the roots \(z\), \(z_1\), \(\ldots\), \(z_{\lambda-1}\). Thus we have
\[f(z)=\varrho^{\nu}f(w),\]
and accordingly also
\[f(z_1)=\varrho^{\nu}f(w\alpha).\]
Substituting these expressions into the equation given in Theorem \Go{en-eq-1358-III}{(III.)} of the preceding section and canceling the factor \(\varrho^{\nu}\) gives
\[\EqKey{en-eq-1360-1}L(\alpha)f(w\alpha)=M(z)f(w). \tag{1.}\]
This equation can now be used in place of the earlier one to give all the ambiguous ideal numbers, as contained in those actual complex numbers \(f(w)\) that satisfy it. For the complex number \(f(w)\) contains exactly the same ideal prime factors as \(f(z)\), from which it differs only by a factor \(\varrho^{\nu}\).

\NFolio{K52}{82}In the investigations that follow, it is convenient to impose a new restriction on the determinant \(D(\alpha)\) on which the theory of complex numbers in \(w\) and in \(z\) is based, namely \Sp{that \((1-D(\alpha))\) be divisible by \(\varrho\) but not by \(\varrho^2\).} This assumption about the determinant is to be made here and throughout what follows.

Now let
\[f(w)=A+A_1w+A_2w^2+\ldots+A_{\lambda-1}w^{\lambda-1},\]
and write \(M(z)\) in the form of a complex number in \(w\):
\[M(z)=B+B_1w+B_2w^2+\ldots+B_{\lambda-1}w^{\lambda-1}.\]
If we now set
\[M(z)f(w)=C+C_1w+C_2w^2+\ldots+C_{\lambda-1}w^{\lambda-1}\]
and carry out the multiplication, we get as many equations as there are coefficients \(C\), \(C_1\), \(C_2\), \(\ldots\), \(C_{\lambda-1}\), namely \(\lambda\), all represented by the single equation
\[\begin{gathered}C_k=A_kB+A_{k-1}B_1+\ldots+AB_k+\\ w^{\lambda}(A_{\lambda-1}B_{k+1}+\ldots+A_{k+1}B_{\lambda-1}),\end{gathered} \tag{2.}\]
for \(k=0\), \(1\), \(2\), \(\ldots\), \(\lambda-1\). Equation \Go{en-eq-1360-1}{(1.)} thus gives a system of \(\lambda\) equations relating the coefficients of \(M(z)\) and \(f(w)\), represented by the following equation:
\[\EqKey{en-eq-1362-3}\begin{gathered}A_k(B-\alpha^{k}L(\alpha))+A_{k-1}B_1+\ldots+AB_k+\\ w^{\lambda}(A_{\lambda-1}B_{k+1}+\ldots+A_{k+1}B_{\lambda-1})=0,\end{gathered} \tag{3.}\]
for \(k=0\), \(1\), \(2\), \(\ldots\), \(\lambda-1\).

I now turn this system of \(\lambda\) equations into a system of congruences for the modulus \(\varrho^2\). The coefficients \(B\), \(B_1\), \(B_2\), \(\ldots\), \(B_{\lambda-1}\) are the coefficients of a complex number in \(w\) that is also a complex integer in \(z\), so they must satisfy the system of congruences in Theorem \Go{en-eq-1248-II}{(II.)} of \Go{en-28-s2}{§ 2}. It follows immediately from that system, first, that all but the first are divisible by \(\varrho\), and second, that all but the first are congruent to one another for the modulus \(\varrho^2\). Equation \Go{en-eq-1362-3}{(3.)} therefore first gives the congruence for the modulus \(\varrho\):
\[A_k(B-\alpha^{k}L(\alpha))\equiv 0, \mo{\varrho} \tag{4.}\]
\NFolio{K52}{83}for \(k=0\), \(1\), \(2\), \(\ldots\), \(\lambda-1\). Since the assumption is that \(A_k\) is not divisible by \(\varrho\) for at least one value of \(k\), it follows that we must have
\[B\equiv L(\alpha), \mo{\varrho}. \tag{5.}\]
For the modulus \(\varrho^2\), equation \Go{en-eq-1362-3}{(3.)} further gives, since
\[B_1\equiv B_2\equiv B_3\ldots\equiv B_{\lambda-1}, \mo{\varrho^2},\]
the congruence
\[\begin{gathered}A_k(B-\alpha^{k}L(\alpha))+\\ B_1(A_{k-1}+A_{k-2}+\ldots+A+A_{\lambda-1}+\ldots+A_{k+1})\equiv 0, \mo{\varrho^2},\end{gathered}\]
which can also be written as
\[A_k(B-\alpha^{k}L(\alpha)-B_1)+B_1(A+A_1+\ldots+A_{\lambda-1})\equiv 0, \mo{\varrho^2}.\]
if we add \(B_1A_k\) to the second part and subtract the same quantity from the first. Now since \(B-L(\alpha)\) and \(B_1\) are both divisible by \(\varrho\), we set
\[B-L(\alpha)\equiv c\varrho,\quad B_1\equiv b\varrho, \mo{\varrho^2}\]
and note that \(w^{\lambda}-1\) is divisible by \(\varrho\) and that
\[\alpha^{k}\equiv 1-k\varrho, \mo{\varrho^2}.\]
After canceling the common factor \(\varrho\), we have
\[\EqKey{en-eq-1363-6}A_k(kB+c-b)+b(A+A_1+\ldots+A_{\lambda-1})\equiv 0, \mo{\varrho}. \tag{6.}\]

I take first the case in which
\[A+A_1+A_2+\ldots+A_{\lambda-1}\equiv 0, \mo{\varrho}.\]
We would then also have
\[A_k(kB+c-b)\equiv 0, \mo{\varrho} \tag{7.}\]
for \(k=0\), \(1\), \(2\), \(\ldots\), \(\lambda-1\). Now since \(B\) is not divisible by \(\varrho\), the congruence \(kB+c-b\equiv 0, \mo{\varrho}\) can hold for only \Sp{one} value of \(k\). For every other value of \(k\), \(A_k\) would therefore have to be divisible by \(\varrho\); and since the sum of all the coefficients \(A\), \(A_1\), \(\ldots\), \(A_{\lambda-1}\) was assumed to be divisible by \(\varrho\), even this one coefficient would have to be divisible by \(\varrho\). Thus all the coefficients of \(f(w)\) would individually have to be divisible by \(\varrho\). This is not the case, since in changing the complex number \(f(z)\) into \(f(w)\) we took \(\varrho^{\nu}\) out of the latter as the highest power of \(\varrho\) it can contain. It follows that for a number \(f(w)\) that \NFolio{K52}{84}satisfies equation \Go{en-eq-1360-1}{(1.)}, the sum of its coefficients cannot be divisible by \(\varrho\).

But the congruence
\[A+A_1+A_2+\ldots+A_{\lambda-1}\equiv 0, \mo{\varrho}\]
expresses exactly the necessary and sufficient condition for the norm of \(f(w)\) to be divisible by \(\varrho\). Indeed, if we expand this norm as the product of the \(\lambda\) conjugate factors and discard all multiples of \(\lambda\), we get
\[Nf(w)\equiv A^{\lambda}+A_1^{\lambda}w^{\lambda}+A_2^{\lambda}w^{2\lambda}+\ldots+A_{\lambda-1}^{\lambda}w^{(\lambda-1)\lambda}, \mo{\lambda}. \tag{8.}\]
Now since \(w^{\lambda}\equiv 1, \mo{\varrho}\), and since the \(\lambda\)th power of every complex number in \(\alpha\) is congruent to the number itself for the modulus \(\varrho\), we get
\[Nf(w)\equiv A+A_1+A_2+\ldots+A_{\lambda-1}, \mo{\varrho}. \tag{9.}\]
Thus we can replace the condition that the sum of the coefficients of \(f(w)\) is not divisible by \(\varrho\) with the condition that the norm of \(f(w)\) is not divisible by \(\varrho\). We have the following theorem:

(I.) \Sp{An actual complex number \(f(w)\) whose norm is divisible by \(\varrho\) without \(f(w)\) itself being divisible by \(\varrho\) can never contain an ambiguous number.}

If, secondly, we assume in congruence \Go{en-eq-1363-6}{(6.)} that
\[A+A_1+A_2+\ldots+A_{\lambda-1}\text{ not }\equiv 0, \mo{\varrho}\]
and note that for one particular value among the \(\lambda\) values \(k=0\), \(1\), \(2\), \(\ldots\), \(\lambda-1\) we must have
\[kB+c-b\equiv 0, \mo{\varrho}, \tag{10.}\]
then congruence \Go{en-eq-1363-6}{(6.)} necessarily gives \(b\equiv 0, \mo{\varrho}\). It follows further that \(A_k\) must be divisible by \(\varrho\) for all values \(k= 0\), \(1\), \(2\), \(\ldots\), \(\lambda-1\) except the one value of \(k\) that gives \(kB+c-b\equiv 0, \mo{\varrho}\). We therefore have the following theorem:

\LineKey{en-eq-1368-II}(II.) \Sp{If the actual complex number \(f(w)\) contains an ambiguous number, all but a single one of its coefficients must be divisible by \(\varrho\).}

We now consider the distinct prime factors in \(\alpha\) contained in the determinant \(D(\alpha)\). We will denote them by \(f(\alpha)\), \(f_1(\alpha)\), \NFolio{K52}{85}\(f_2(\alpha)\), \(\ldots\), so that when the determinant is decomposed into its prime factors it has the following expression:
\[D(\alpha)=E(\alpha)f(\alpha)^{m}f_1(\alpha)^{m_1}f_2(\alpha)^{m_2}\cdots, \tag{11.}\]
in which \(E(\alpha)\) denotes a unit. We will also assume that in this expression the factors \(f(\alpha)^{m}\), \(f_1(\alpha)^{m_1}\), etc., are all \Sp{actual} complex numbers in \(\alpha\). This assumption places no restriction on the prime factors \(f(\alpha)\), \(f_1(\alpha)\), \(\ldots\), but only on the exponents \(m\), \(m_1\), \(\ldots\), since it can always be met, for example, by taking arbitrary multiples of the class number \(h\) for all these exponents.

If we now turn the system of \(\lambda\) equations in \Go{en-eq-1362-3}{(3.)} into a system of congruences for the modulus \(f(\alpha)^{m}\), noting that \(w^{\lambda}\) is congruent to zero for this modulus, we have
\[\EqKey{en-eq-1370-12}A_k(B-\alpha^{k}L(\alpha))+A_{k-1}B_1+\ldots+AB_k\equiv 0, \mo{f(\alpha)^{m}} \tag{12.}\]
for \(k=0\), \(1\), \(2\), \(\ldots\), \(\lambda-1\).

Now suppose that among the coefficients of \(f(w)\) the first \(n\) are divisible by \(f(\alpha)\) but the \((n+1)\)st is not, without excluding the case \(n=0\), in which the first coefficient \(A\) is not divisible by \(f(\alpha)\). Then, for \(k=n\), since \(A\), \(A_1\), \(\ldots\), \(A_{n-1}\) are congruent to zero, congruence \Go{en-eq-1370-12}{(12.)} gives
\[A_n(B-\alpha^{n}L(\alpha))\equiv 0, \mon{f(\alpha)}, \tag{13.}\]
and since \(A_n\) is not divisible by \(f(\alpha)\), it gives
\[B-\alpha^{n}L(\alpha)\equiv 0, \mo{f(\alpha)}.\]
But \(B-\alpha^{k}L(\alpha)\) can be divisible by \(f(\alpha)\) only for this one value \(k=n\); for if we also had
\[B-\alpha^{n}L(\alpha)\equiv 0,\text{ and }B-\alpha^{\nu}L(\alpha)\equiv 0,\]
it would follow that
\[(\alpha^{n}-\alpha^{\nu})L(\alpha)\equiv 0, \mo{f(\alpha)},\]
and hence that
\[L(\alpha)\equiv 0, \mo{f(\alpha)},\]
\NFolio{K52}{86}which is impossible, since \(L(\alpha)\) contains no factor of the determinant. Congruence \Go{en-eq-1370-12}{(12.)} now gives, for \(k=0\), \(1\), \(2\), \(\ldots\), \(n-1\),
\[\begin{aligned}&A(B-L(\alpha))\equiv 0,\\ &A_1(B-\alpha L(\alpha))+AB_1\equiv 0,\\ &A_2(B-\alpha^2L(\alpha))+A_1B_1+AB_2\equiv 0,\quad\mo{f(\alpha)^{m}}.\\ &\vdots\\ &A_{n-1}(B-\alpha^{n-1}L(\alpha))+A_{n-2}B_1+\ldots+AB_{n-1}\equiv 0.\end{aligned} \tag{13a.}\]
Since \(B-L(\alpha)\) is not divisible by \(f(\alpha)\), it follows from the first of these congruences that \(A\) must contain the factor \(f(\alpha)^{m}\). From this, and because \(B-\alpha L(\alpha)\) is not divisible by \(f(\alpha)\) either, the second congruence shows that \(A_1\) must be divisible by \(f(\alpha)^{m}\). Continuing in this way, we find
\[A\equiv 0, A_1\equiv 0, \ldots A_{n-1}\equiv 0, \mo{f(\alpha)^{m}}.\]
Thus if the first \(n\) coefficients are divisible by \(f(\alpha)\), they must also be divisible by \(f(\alpha)^{m}\), and this result, proved for one factor of the determinant, necessarily holds for all the others as well.

I now set
\[\begin{gathered}u^{\lambda}=e(\alpha)f(\alpha)^{m}, u_1^{\lambda}=e_1(\alpha)f_1(\alpha)^{m_1}, u_2^{\lambda}=e_2(\alpha)f_2(\alpha)^{m_2}\ldots\\ e(\alpha)e_1(\alpha)e_2(\alpha)\ldots=E(\alpha).\end{gathered} \tag{14.}\]
Then
\[D(\alpha)=u^{\lambda}\cdot u_1^{\lambda}\cdot u_2^{\lambda}\ldots,\]
so that
\[w=uu_1u_2\ldots.\]
Now if the first \(n\) coefficients of \(f(w)\) are divisible by \(f(\alpha)\), and hence also by \(f(\alpha)^{m}\), or equivalently by \(u^{\lambda}\), and if the first \(n_1\) coefficients are divisible by \(f_1(\alpha)\), and hence also by \(f_1(\alpha)^{m_1}\), or \(u_1^{\lambda}\), etc., then on substituting \(uu_1u_2\ldots\) for \(w\) we can take out the factor \(u^{n}\) from \(f(w)\), and likewise the factor \(u_1^{n_1}\), etc. Thus we have
\[f(w)=u^{n}u_1^{n_1}u_2^{n_2}\ldots f(u,u_1,u_2\ldots), \tag{15.}\]
where \(f(u,u_1,u_2\ldots)\) is a complex number formed from the irrational quantities \(u\), \(u_1\), \(u_2\), \(\ldots\) and has the following form: \NFolio{K52}{87}\[\EqKey{en-eq-1372-16}f(u,u_1,u_2\ldots)=\sum\nolimits_{k}A_ku^{|k-n|}u_1^{|k-n_1|}u_2^{|k-n_2|}\ldots, \tag{16.}\]
with \(|c|\) denoting, in general, the least non-negative residue of the number \(c\) for the modulus \(\lambda\). The condition that in the expression for \(f(w)\) the coefficient \(A_n\) is to be the first not divisible by \(f(\alpha)\), the coefficient \(A_{n_1}\) the first not divisible by \(f_1(\alpha)\), etc., means that in this expression for the complex number \(f(u,u_1,u_2\ldots)\), \(A_n\) must likewise not be divisible by \(f(\alpha)\), \(A_{n_1}\) by \(f_1(\alpha)\), \(A_{n_2}\) by \(f_2(\alpha)\), etc.

We find the complex numbers conjugate to \(f(u,\penalty300 u_1,\penalty300 u_2,\penalty300 \ldots)\) by letting just one of the radicals \(u\), \(u_1\), \(u_2\), \(\ldots\) take its \(\lambda\) values. The norm of \(f(u,u_1,u_2\ldots)\), as the product of these \(\lambda\) conjugates, is then a complex number in \(\alpha\) entirely free of the irrational quantities \(u\), \(u_1\), \(u_2\), \(\ldots\). Because \(A_n\) is not divisible by \(f(\alpha)\), \(A_{n_1}\) is not divisible by \(f_1(\alpha)\), etc., this norm of \(f(u,u_1,u_2\ldots)\) cannot contain any of the prime factors \(f(\alpha)\), \(f_1(\alpha)\), \(f_2(\alpha)\), \(\ldots\). To prove this, I note that in expression \Go{en-eq-1372-16}{(16.)} the \(n\)th term, which contains \(u^{|n-n|}\) and thus only \(u^{0}\), is the only term that does not contain \(u\). Accordingly, in the norm of \(f(u,u_1,u_2\ldots)\), in which \(u\) itself no longer occurs, but only \(u^{\lambda}\), the \(\lambda\)th power of this \(n\)th term must be the only term that does not contain \(u^{\lambda}\). Thus
\[Nf(u,u_1,u_2\ldots)\equiv A_n^{\lambda}u_1^{|n-n_1|\lambda}u_2^{|n-n_2|\lambda}\ldots\mo{u^{\lambda}},\]
and since \(A_n\), \(u_1^{\lambda}\), \(u_2^{\lambda}\), \(\ldots\) do not contain the factor \(f(\alpha)\), this norm does not contain the factor \(f(\alpha)\). In the same way we can show that it cannot contain any of the other factors of the determinant either.

Since, first, it was shown in \Go{en-28-s8}{§ 8} that every ambiguous ideal number is contained in an actual number \(f(z)\) as the aggregate of all its ideal prime factors, so that apart from the norm of the ambiguous number it contains, the norm of this number \(f(z)\) can contain only the prime factors of the determinant and a power of \(\varrho\); since, further, it has been shown in this section that writing the number \(f(z)\) that contains the ambiguous number as a complex number in \(w\) and removing a power of \(\varrho\) that can come out in this form as a common factor of all its coefficients gives a complex number \(f(w)\) whose \NFolio{K52}{88}norm no longer contains \(\varrho\); and since, finally, it has been shown that the number \(f(w)\) that contains the ambiguous number, when we introduce the roots \(u\), \(u_1\), \(u_2\), \(\ldots\) and remove the powers of \(u\), \(u_1\), \(u_2\), \(\ldots\) that then come out as common factors of all the terms, gives an actual complex number \(f(u,\penalty300 u_1,\penalty300 u_2,\penalty300 \ldots)\) whose norm no longer contains any factor of the determinant: it follows that \(f(u,u_1,u_2\ldots)\) not only contains the ambiguous number contained in \(f(z)\) but must be taken to be that ambiguous number itself. Thus this ideal number in \(z\) can be represented as an actual complex number in the theory of complex numbers in \(u\), \(u_1\), \(u_2\), \(\ldots\). Thus:

(III.) \Sp{Every ambiguous ideal number in \(z\) can be represented as an actual complex number of the form \(f(u,u_1,u_2\ldots)\) that becomes a complex number in \(w\) when multiplied by \(u^{n}u_1^{n_1}u_2^{n_2}\ldots\), provided the exponents \(n\), \(n_1\), \(n_2\), \(\ldots\) are suitably chosen.}

\Head{\SecMark{28-s10}{§ 10. Investigation of All Actual Complex Numbers in u, u1, u2, … That Represent Ambiguous Ideal Numbers in z}§ 10.\NL Investigation of All Actual Complex Numbers in \(u\), \(u_1\), \(u_2\), \(\ldots\) That Represent Ambiguous Ideal Numbers in \(z\).}
The theorems proved in the preceding sections give us the means to find all the ambiguous ideal numbers in the theory of complex numbers in \(z\), in the form of actual complex numbers formed from the roots \(u\), \(u_1\), \(u_2\), \(\ldots\). As the simplest way to reach this goal, I choose first to find all actual numbers \(f(w)\) that satisfy an equation of the form \Go{en-eq-1360-1}{(1.)} in \Go{en-28-s9}{§ 9}:
\[\EqKey{en-eq-1377-1}L(\alpha)f(w\alpha)=M(z)f(w). \tag{1.}\]
For now, the factors \(f(\alpha)\), \(f_1(\alpha)\), \(\ldots\) of the determinant are to be allowed in \(L(\alpha)\) and in \(NM(z)\) in this equation, but the factor \(\varrho\) is to be excluded. The problem can be stated as follows:

Find all actual complex numbers \(f(w)\) with the property that \(\frac{f(w\alpha)}{f(w)}\) can be written as an actual fractional complex number \NFolio{K52}{89}in \(z\) in such a way that the norm of the denominator is not divisible by \(\varrho\).

To begin with, it is clear that if \(f(w)\) satisfies this condition, then \(w^{k}f(w)\) must satisfy it too, for every value of \(k\). Now it was proved above, in Theorem \Go{en-eq-1368-II}{(II.)} of \Go{en-28-s9}{§ 9}, that in any number \(f(w)\) satisfying the conditions of the present problem all but a single one of the coefficients must be divisible by \(\varrho\). Thus by multiplying by a suitable power of \(w\), we can make the term with this coefficient the first term, that is, the term that does not contain the irrational root \(w\). This gives \(f(w)\) the form
\[f(w)=C+\varrho\psi(w), \tag{2.}\]
where \(C\) is a complex number in \(\alpha\) not divisible by \(\varrho\) and may also be taken to be a non-complex integer. It is therefore enough to find just the numbers \(f(w)\) of this form that satisfy the requirements of the problem.

It also follows immediately that if \(f(w)\) satisfies the requirements of the problem, so must \(f(w)F(z)\), provided \(F(z)\) is an actual complex number in \(z\) whose norm is not divisible by \(\varrho\).

Finally, it is also very easy to see that if \(f(w)\) satisfies the requirements of the problem, so must all complex numbers in \(w\) congruent to \(f(w)\) for the modulus \(\lambda\). For we have
\[f(w)+\lambda g(w)=f(w)\left(1+\frac{\lambda g(w)}{f(w)}\right),\]
and if we write the fraction \(\frac{g(w)}{f(w)}\) with a complex number in \(\alpha\) as its denominator, that is,
\[\frac{g(w)}{f(w)}=\frac{G(w)}{F(\alpha)},\]
and observe that by Theorem \Go{en-eq-1245-I}{(I.)} of \Go{en-28-s2}{§ 2}, \(\lambda G(w)\) is a complex integer in \(z\), we have
\[f(w)+\lambda g(w)=\frac{f(w)\Phi(z)}{F(\alpha)}, \tag{3.}\]
where \(N\Phi(z)\) is not divisible by \(\varrho\). Hence \NFolio{K52}{90}\[\frac{f(w\alpha)+\lambda g(w\alpha)}{f(w)+\lambda g(w)}=\frac{f(w\alpha)\Phi(z_1)}{f(w)\Phi(z)}, \tag{4.}\]
which shows that the claim is correct.

Since it is now enough to find all the numbers \(f(w)\) of the form \(C+\varrho\psi(w)\) that are mutually incongruent for the modulus \(\lambda\) and satisfy the conditions of the problem, it will be convenient in this investigation to use the logarithms of the complex numbers for the modulus \(\lambda\) in place of the complex numbers themselves, much as I have already used them successfully in the theory of complex numbers in \(\alpha\).

First, any number of the form \(C+\varrho\psi(w)\) can always be put in this form in several ways, since we may add any complex number in \(\alpha\) to \(\psi(w)\) if in return we subtract \(\varrho\) times that number from \(C\). To remove this arbitrariness I make the following convention: in this form \(\psi(w)\) is always to be chosen so that it is zero for \(w=1\), which can always be done by subtracting the sum of all its coefficients from \(\psi(w)\) and adding \(\varrho\) times that sum to \(C\).

I now expand the logarithm
\[l\left(\frac{f(w)}{C}\right)=l\left(1+\frac{\varrho\psi(w)}{C}\right) \tag{5.}\]
in powers of \(\varrho\) in such a way that all terms in the expansion that are multiples of \(\lambda\) are dropped. The \(k\)th term of the expansion of this logarithm is
\[\frac{-(-1)^{k}\varrho^{k}\psi(w)^{k}}{kC^{k}}.\]
Now since \(\varrho^{\lambda-1}\) is a multiple of \(\lambda\), the \(\lambda-1\)st term drops out, as do all the following terms, provided they do not contain \(\lambda\) in the denominator as well, that is, provided \(k\) is not divisible by \(\lambda\). But if \(k\) is a multiple of \(\lambda\), take \(k=m\lambda^{n}\), where \(m\) is not itself divisible by \(\lambda\). We then have \(\varrho^{m\lambda^{n}}=\varrho^{m\lambda^{n-1}(\lambda-1)}\varrho^{m\lambda^{n-1}}\), which is therefore divisible by \(\lambda^{m\lambda^{n-1}}\), so for such a value of \(k\), \(\frac{1}{k}\varrho^{k}\) must contain the factor \(\lambda\) at least \(m\lambda^{n-1}-n\) times. But this number is always greater than one, except in the one case where both \(n=1\) and \(m=1\), so that \(k=\lambda\). \NFolio{K52}{91}Of all the terms of this logarithmic expansion, then, only the first \(\lambda-2\) remain, along with the \(\lambda\)th term, which has the factor \(\frac{1}{\lambda}\varrho^{\lambda}\), known to be equal to \(\varrho\) times a unit. We therefore have
\[\EqKey{en-eq-1384-6}l\left(\frac{f(w)}{C}\right)\equiv\frac{\varrho\psi(w)}{1\cdot C}-\frac{\varrho^2\psi(w)^2}{2\cdot C^2}+\ldots+\frac{\varrho^{\lambda-2}\psi(w)^{\lambda-2}}{(\lambda-2)C^{\lambda-2}}+K, \mo{\lambda}, \tag{6.}\]
where for brevity we have set
\[K=\frac{\varrho E(\alpha)\psi(w)^{\lambda}}{C^{\lambda}}.\]
Now suppose we expand this whole expression in powers of \(w\) and write it as a polynomial in \(w\) of degree \(\lambda-1\); suppose further that we replace the fractions whose denominators are powers of \(C\) by the integers to which they are congruent for the modulus \(\lambda\); then substitute \(1-\varrho\) for \(\alpha\) throughout and collect by powers of \(\varrho\); finally substitute \(1-v\) for \(w\) and arrange the coefficient of each power of \(\varrho\) by powers of \(v\). We get an expansion of the following form:
\[\EqKey{en-eq-1384-7}l\left(\frac{f(w)}{C}\right)\equiv\varrho\psi_1(v)+\varrho^2\psi_2(v)+\ldots+\varrho^{\lambda-2}\psi_{\lambda-2}(v), \mo{\lambda}, \tag{7.}\]
in which \(\psi_1(v)\), \(\psi_2(v)\), etc., are polynomials in \(v\) of degree \(\lambda-1\), with non-complex integers as coefficients. There is one further point about the first of these, \(\psi_1(v)\): for \(v=0\) we must also have \(\psi_1(v)=0\), by the convention that in \(f(w)=C+\varrho\psi(w)\), \(\psi(w)=0\) for \(w=1\).

Once the logarithmic expansion of a complex number of the form \(C+\varrho\psi(w)\) has been formed by the rules just given, it is completely determined for the modulus \(\lambda\); that is, a given complex number has only \Sp{one} expansion of its logarithm for the modulus \(\lambda\). Conversely, however, if the logarithmic expansion is given, the question is how far it determines the complex number itself. To see this, I start from the very special case in which the logarithmic expansion is congruent to zero, so that
\[l\left(\frac{f(w)}{C}\right)\equiv l\left(\frac{C+\varrho\psi(w)}{C}\right)\equiv 0, \mo{\lambda}. \tag{8.}\]
\NFolio{K52}{92}In this case, if we first consider congruence \Go{en-eq-1384-6}{(6.)} only for the modulus \(\varrho^2\), it gives
\[0\equiv\varrho\psi(w), \mo{\varrho^2},\]
so that \(\psi(w)\) is divisible by \(\varrho\). If we now set \(\psi(w)=\varrho\chi(w)\) and consider congruence \Go{en-eq-1384-6}{(6.)} for the modulus \(\varrho^3\), it shows that \(\chi(w)\) must in turn be divisible by \(\varrho\), so that \(\psi(w)\) is divisible by \(\varrho^2\). Continuing in this way, we find at last that \(\psi(w)\) is divisible by \(\varrho^{\lambda-2}\), so that \(\varrho\psi(w)\) is a multiple of \(\lambda\). That is, the logarithmic expansion of \(f(w)\) is congruent to zero only if \(f(w)\) is congruent to a complex number in \(\alpha\) for the modulus \(\lambda\). Now if the logarithmic expansions of two numbers \(f(w)\) and \(f'(w)\) are congruent, so that their difference is congruent to zero, we have
\[l\left(\frac{f(w)}{C}\right)-l\left(\frac{f'(w)}{C'}\right)\equiv 0, \mo{\lambda},\]
and hence
\[l\left(\frac{C'f(w)}{Cf'(w)}\right)\equiv 0, \mo{\lambda},\]
from which it follows that \(\frac{C'f(w)}{Cf'(w)}\) must be congruent to a complex number in \(\alpha\) for the modulus \(\lambda\), or, what amounts to the same thing, \(Af(w)\equiv f'(w), \mo{\lambda}\), where \(A\) is a complex number in \(\alpha\).

Now that these general properties of the logarithmic expansions of complex numbers of the form \(C+\varrho\psi(w)\) are established, I apply them to solve the problem at hand. In congruence \Go{en-eq-1384-7}{(7.)} I change \(w\) to \(w\alpha\), so that \(v=1-w\) becomes \(1-w\alpha=v+\varrho(1-v)\), expand the rational functions of \(v+\varrho(1-v)\) in powers of \(\varrho\) by Taylor's theorem, and subtract the unchanged congruence \Go{en-eq-1384-7}{(7.)} from these expansions. This gives
\[\begin{aligned}l\left(\frac{f(w\alpha)}{f(w)}\right)\equiv\varrho^2(1-v)\psi_1'(v)+\frac{\varrho^3(1-v)^2\psi_1''(v)}{1\cdot 2}+\frac{\varrho^4(1-v)^3\psi_1'''(v)}{1\cdot 2\cdot 3}&+\ldots\\ +\varrho^3(1-v)\psi_2'(v)+\frac{\varrho^4(1-v)^2\psi_2''(v)}{1\cdot 2}&+\ldots\\ +\varrho^4(1-v)\psi_3'(v)&+\ldots\end{aligned}. \tag{9.}\]

I now expand the logarithm of the complex number \(\frac{M(z)}{L(\alpha)}\), which under the conditions of the problem is to equal \(\frac{f(w\alpha)}{f(w)}\). If \NFolio{K52}{93}we first write \(M(z)\) in the form of a complex number in \(w\), we have, as was shown in \Go{en-28-s2}{§ 2},
\[M(z)=G+G_1(1-w)+G_2(1-w)^2+\ldots+G_{\lambda-1}(1-w)^{\lambda-1}, \tag{10.}\]
where \(G_{\lambda-1}\) is divisible by \(\varrho\), \(G_{\lambda-2}\) by \(\varrho^2\), \(G_{\lambda-3}\) by \(\varrho^3\), etc. If we divide by \(L(\alpha)\), replace the fractions with denominator \(L(\alpha)\) by the complex integers to which they are congruent for the modulus \(\lambda\), take \(1-w=v\) and \(1-\alpha=\varrho\), and collect by powers of \(\varrho\), we have
\[\begin{gathered}\frac{M(z)}{L(\alpha)}\equiv 1+\mathfrak{b}_1v^{\lambda-1}\varrho+(\mathfrak{a}_2+\mathfrak{b}_2v^{\lambda-1}+\mathfrak{c}_2v^{\lambda-2})\varrho^2+\\ +(\mathfrak{a}_3+\mathfrak{b}_3v^{\lambda-1}+\mathfrak{c}_3v^{\lambda-2}+\mathfrak{d}_3v^{\lambda-3})\varrho^3+\ldots\end{gathered} \tag{11.}\]
for the modulus \(\lambda\), where \(\mathfrak{b}_1\), \(\mathfrak{a}_2\), \(\mathfrak{b}_2\), \(\mathfrak{a}_3\), etc., are non-complex integers. By the method above, this gives the following form for the expansion of the logarithm:
\[\EqKey{en-eq-1387-12}\begin{gathered}l\left(\frac{M(z)}{L(\alpha)}\right)\equiv\mathfrak{B}_1v^{\lambda-1}\varrho+(\mathfrak{A}_2+\mathfrak{B}_2v^{\lambda-1}+\mathfrak{C}_2v^{\lambda-2})\varrho^2+\\ +(\mathfrak{A}_3+\mathfrak{B}_3v^{\lambda-1}+\mathfrak{C}_3v^{\lambda-2}+\mathfrak{D}_3v^{\lambda-3})\varrho^3+\ldots\end{gathered} \tag{12.}\]
for the modulus \(\lambda\), where \(\mathfrak{B}_1\), \(\mathfrak{A}_2\), \(\mathfrak{B}_2\), etc., are also non-complex integers. Now since we are to have
\[\frac{f(w\alpha)}{f(w)}=\frac{M(z)}{L(\alpha)},\]
the logarithm of one of these complex numbers must be congruent to the logarithm of the other. Comparing the individual terms of the two expansions gives the following congruences:
\[\EqKey{en-eq-1387-13}\begin{aligned}&(1-v)\psi_1'(v)\equiv\mathfrak{A}_2+\mathfrak{B}_2v^{\lambda-1}+\mathfrak{C}_2v^{\lambda-2}\\ &(1-v)\psi_2'(v)+\frac{(1-v)^2\psi_1''(v)}{1\cdot 2}\equiv\mathfrak{A}_3+\mathfrak{B}_3v^{\lambda-1}+\mathfrak{C}_3v^{\lambda-2}+\mathfrak{D}_3v^{\lambda-3}\\ &(1-v)\psi_3'(v)+\frac{(1-v)^2\psi_2''(v)}{1\cdot 2}+\frac{(1-v)^3\psi_1'''(v)}{1\cdot 2\cdot 3}\\ &\quad\equiv\mathfrak{A}_4+\mathfrak{B}_4v^{\lambda-1}+\mathfrak{C}_4v^{\lambda-2}+\mathfrak{D}_4v^{\lambda-3}+\mathfrak{E}_4v^{\lambda-4}\end{aligned} \tag{13.}\]
etc., for the modulus \(\lambda\). Now if we set
\[\psi_1(v)=a_1v+a_2v^2+\ldots+a_{\lambda-1}v^{\lambda-1},\]
we have \NFolio{K52}{94}\[\begin{gathered}(1-v)\psi_1'(v)=a_1+(2a_2-a_1)v+(3a_3-2a_2)v^2+\\ \ldots-(\lambda-1)a_{\lambda-1}v^{\lambda-1},\end{gathered} \tag{14.}\]
and since by the first of congruences \Go{en-eq-1387-13}{(13.)} the terms of this expression containing \(v\), \(v^2\), \(\ldots\), \(v^{\lambda-3}\) must be congruent to zero, we have
\[2a_2-a_1\equiv 0, 3a_3-2a_2\equiv 0, \ldots(\lambda-2)a_{\lambda-2}-(\lambda-3)a_{\lambda-3}\equiv 0,\]
from which it follows at once that
\[a_1\equiv\frac{c_1}{1},\quad a_2\equiv\frac{c_1}{2},\quad a_3\equiv\frac{c_1}{3}\ldots a_{\lambda-2}\equiv\frac{c_1}{\lambda-2}.\]
This gives the following expression for \(\psi_1(v)\):
\[\psi_1(v)\equiv c_1\left(\frac{v}{1}+\frac{v^2}{2}+\frac{v^3}{3}+\ldots+\frac{v^{\lambda-1}}{\lambda-1}\right)+B_1v^{\lambda-1}, \tag{15.}\]
where \(c_1\) and \(B_1\) are arbitrary integers. With this expression for \(\psi_1(v)\), we find without difficulty from the second of congruences \Go{en-eq-1387-13}{(13.)} the following expression for \(\psi_2(v)\):
\[\psi_2(v)\equiv c_2\left(\frac{v}{1}+\frac{v^2}{2}+\ldots+\frac{v^{\lambda-1}}{\lambda-1}\right)+A_2+B_2v^{\lambda-1}+C_2v^{\lambda-2}, \tag{16.}\]
where \(c_2\), \(A_2\), \(B_2\), and \(C_2\) are arbitrary integers. In the same way the third of congruences \Go{en-eq-1387-13}{(13.)} gives
\[\begin{gathered}\psi_3(v)\equiv c_3\left(\frac{v}{1}+\frac{v^2}{2}+\ldots+\frac{v^{\lambda-1}}{\lambda-1}\right)\\ +A_3+B_3v^{\lambda-1}+C_3v^{\lambda-2}+D_3v^{\lambda-3}.\end{gathered} \tag{17.}\]
In general, congruences \Go{en-eq-1387-13}{(13.)} give an expression for \(\psi_k(v)\) that differs from those given here for \(k=1\), \(2\), \(3\) only in that the terms to be added to the first part go as far as the term with \(v^{\lambda-k}\), inclusive. If for brevity we now set
\[W\equiv\frac{v}{1}+\frac{v^2}{2}+\frac{v^3}{3}+\ldots+\frac{v^{\lambda-1}}{\lambda-1},\]
the expressions found for \(\psi_1(v)\), \(\psi_2(v)\), etc., give
\[\begin{gathered}l\left(\frac{f(w)}{C}\right)\equiv(c_1\varrho+c_2\varrho^2+\ldots+c_{\lambda-2}\varrho^{\lambda-2})W+B_1v^{\lambda-1}\varrho+\\ +(A_2+B_2v^{\lambda-1}+C_2v^{\lambda-2})\varrho^2+(A_3+B_3v^{\lambda-1}+C_3v^{\lambda-2}+D_3v^{\lambda-3})\varrho^3+\ldots\end{gathered}. \tag{18.}\]
Comparing the expression that follows the first term on the right-hand side of this congruence with congruence \Go{en-eq-1387-12}{(12.)}, we see \NFolio{K52}{95}that it represents the logarithm of a complex number in \(z\). We therefore have
\[\EqKey{en-eq-1387-19}l\left(\frac{f(w)}{C}\right)\equiv(c_1\varrho+c_2\varrho^2+\ldots+c_{\lambda-2}\varrho^{\lambda-2})W+l\left(\frac{F(z)}{F(\alpha)}\right), \mo{\lambda} \tag{19.}\]
as a necessary condition for the number \(f(w)\) to satisfy an equation of the form
\[L(\alpha)f(w\alpha)=M(z)f(w)\]
in which \(NM(z)\) and \(L(\alpha)\) are not divisible by \(\varrho\). To see that this condition is also sufficient, change \(w\) to \(w\alpha\), and so \(v\) to \(v+\varrho(1-v)\), and subtract the unchanged congruence \Go{en-eq-1387-19}{(19.)} from the one thus changed. We do indeed find that the logarithm of \(\frac{f(w\alpha)}{f(w)}\) is congruent to the logarithm of a complex number in \(z\). I note one more thing about the expression denoted by \(W\): if we set \(v=1-w\) and collect by powers of \(w\), it becomes an expression of the same form; that is,
\[W\equiv\frac{w}{1}+\frac{w^2}{2}+\frac{w^3}{3}+\ldots+\frac{w^{\lambda-1}}{\lambda-1}, \mo{\lambda}. \tag{20.}\]

If we compare expression \Go{en-eq-1387-19}{(19.)} for the logarithm of a number \(f(w)\) satisfying equation \Go{en-eq-1377-1}{(1.)} with expression \Go{en-eq-1387-12}{(12.)} for the logarithm of a complex number in \(z\), we see at once that if \(f(w)\) is to be a complex number in \(z\), the \(\lambda-2\) numbers \(c_1\), \(c_2\), \(\ldots\), \(c_{\lambda-2}\) must all be congruent to zero, \(\mo{\lambda}\); for the terms \(c_1\varrho v\), \(c_2\varrho^2v\), \(\ldots\), \(c_{\lambda-2}\varrho^{\lambda-2}v\), which the logarithm of \(f(w)\) contains, do not occur in the logarithm of a complex number in \(z\). Conversely, if \(c_1\), \(c_2\), \(\ldots\), \(c_{\lambda-2}\) are all congruent to zero, \(\mo{\lambda}\), then the logarithm of \(f(w)\) is the same as the logarithm of a complex number in \(z\), and so \(f(w)\equiv AF(z), \mo{\lambda}\), or \(f(w)=AF(z)+\lambda G(w)\). Since \(\lambda G(w)\) is a complex number in \(z\), \(f(w)\) must therefore be a complex number in \(z\).

Now if two numbers \(f(w)\) and \(f'(w)\) that both satisfy the conditions of the problem have the same values of the numbers \(c_1\), \(c_2\), \(\ldots\), \(c_{\lambda-2}\) in their logarithms for the modulus \(\lambda\), then the difference of their logarithms, that is, the logarithm of their quotient, gives the logarithm of a complex number in \(z\), and we have: \NFolio{K52}{96}\[l\left(\frac{Cf'(w)}{C'f(w)}\right)\equiv l\left(\frac{F(z)}{M}\right), \mo{\lambda}. \tag{21.}\]
It follows from this, as shown above, that one complex number must be congruent to the other multiplied by a complex number in \(\alpha\), so that
\[\frac{f'(w)}{f(w)}\equiv\frac{AF(z)}{M}, \mo{\lambda}. \tag{22.}\]
If we now turn this congruence into an equation by adding \(\lambda\) times a complex number in \(w\), a multiple that is also a complex number in \(z\), we find
\[\EqKey{en-eq-1389-23}f'(w)=\frac{f(w)F'(z)}{M'}, \tag{23.}\]
where \(F'(z)\) is a complex integer in \(z\) and \(M'\) is a complex integer in \(\alpha\) that does not contain the factor \(\varrho\). Thus one of these two numbers \(f(w)\) and \(f'(w)\) is obtained from the other by multiplying by a fractional complex number in \(z\) whose denominator does not contain \(\varrho\). Conversely, if \(f(w)\) and \(f'(w)\) stand in the relation expressed by equation \Go{en-eq-1389-23}{(23.)}, we have
\[l\left(\frac{f'(w)}{C'}\right)-l\left(\frac{f(w)}{C}\right)\equiv\frac{lF'(z)}{M'}, \mo{\lambda}, \tag{24.}\]
from which it follows that the logarithms of \(f(w)\) and \(f'(w)\) must have the same values of the numbers \(c_1\), \(c_2\), \(\ldots\), \(c_{\lambda-2}\) for the modulus \(\lambda\).

Now each of the \(\lambda-2\) numbers \(c_1\), \(c_2\), \(\ldots\), \(c_{\lambda-2}\) can take the \(\lambda\) different values \(0\), \(1\), \(2\), \(\ldots\), \(\lambda-1\), so the number of all distinct combinations of values of these numbers is \(\lambda^{\lambda-2}\); and it is all of these, and only these, that give numbers \(f(w)\) satisfying the requirements of the problem that cannot be obtained from one another by multiplying by complex numbers in \(z\). This result gives the following theorem:

\Sp{There are exactly \(\lambda^{\lambda-2}\) original complex numbers \(f(w)\) that satisfy the condition that \(\frac{f(w\alpha)}{f(w)}\) be equal to a fractional complex number in \(z\) whose denominator does not contain \(\varrho\), and that are independent of one another in the sense that none can be obtained from another by multiplying by a fractional complex number in \(z\) whose denominator does not contain \(\varrho\).}

\NFolio{K52}{97}\Head{\SecMark{28-s11}{§ 11. Number of Essentially Different Ambiguous Numbers}§ 11.\NL Number of Essentially Different Ambiguous Numbers.}
From the numbers \(f(w)\) that satisfy the requirements of the problem posed and solved in the preceding section, we must now derive the ambiguous numbers themselves, as actual complex numbers in \(u\), \(u_1\), \(u_2\), \(\ldots\).

Let
\[f(w)=C+\varrho C_1w+\varrho C_2w^2+\ldots+\varrho C_{\lambda-1}w^{\lambda-1} \tag{1.}\]
be any one of the \(\lambda^{\lambda-2}\) complex numbers designated as original solutions of the problem. Then \(f(w)+\lambda g(w)\) also satisfies the requirements of the problem, but it comes from the original \(f(w)\) by multiplication by an actual complex number in \(z\), and we have
\[f(w)+\lambda g(w)=C+\lambda B+(\varrho C_1+\lambda B_1)w+(\varrho C_2+\lambda B_2)w^2+\ldots. \tag{2.}\]
In this complex number we can, and will, choose the numbers \(B\), \(B_1\), \(B_2\), \(\ldots\) \(B_{\lambda-1}\) so that the first \(n\) terms are divisible by \(u^{\lambda}\), that is, by \(f(\alpha)^{m}\), but the \(n+1\)st term is not divisible by \(f(\alpha)\); further, so that the first \(n_1\) terms are divisible by \(u_1^{\lambda}\), that is, by \(f_1(\alpha)^{m_1}\), but the \(n_1+1\)st term is not divisible by \(f_1(\alpha)\); and further, so that the first \(n_2\) terms are divisible by \(u_2^{\lambda}\), that is, by \(f_2(\alpha)^{m_2}\), but the \(n_2+1\)st term is not divisible by \(f_2(\alpha)\), and so on. If we now substitute for \(w\) its value \(w=uu_1u_2\ldots\), we can take out the factors \(u^{n}\), \(u_1^{n_1}\), \(u_2^{n_2}\), \(\ldots\), and so we get
\[f(w)+\lambda g(w)=u^{n}u_1^{n_1}u_2^{n_2}\ldots f(u,u_1,u_2,\ldots). \tag{3.}\]
Now, as was shown in \Go{en-28-s9}{§ 9}, \(f(u,\penalty300 u_1,\penalty300 u_2,\penalty300 \ldots)\) is a complex number in \(u\), \(u_1\), \(u_2\), \(\ldots\) whose norm contains no factor of the determinant \(D(\alpha)\) and is not divisible by \(\varrho\) either. It therefore represents an ambiguous number itself, namely the ambiguous number contained in \(f(w)+\lambda g(w)\), and satisfies an equation of the form
\[\EqKey{en-eq-1394-4}L(\alpha)f(u\alpha,u_1,u_2\ldots)=M(z)f(u,u_1,u_2\ldots), \tag{4.}\]
in which neither \(L(\alpha)\) nor \(NM(z)\) contains any factor of the determinant or the factor \(\varrho\).

\NFolio{K52}{98}Now if the number of distinct prime factors \(f(\alpha)\), \(f_1(\alpha)\), etc. contained in the determinant \(D(\alpha)\) is \(r\), we have \(r\) numbers \(n\), \(n_1\), \(n_2\), \(\ldots\) \(n_{r-1}\), each of which can be given all the values \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\), so that they allow \(\lambda^{r}\) distinct combinations of values. Thus from each of the \(\lambda^{\lambda-2}\) original numbers \(f(w)\) we get exactly \(\lambda^{r}\) complex numbers \(f(u,u_1,u_2\ldots)\), representing just as many ambiguous numbers. The total number of ambiguous numbers we get in this way is therefore \(\lambda^{\lambda-2+r}\). These too can be considered original in the sense that none can be generated from any other by multiplication by an actual complex number in \(z\). All other ambiguous numbers, however, can be generated from these \(\lambda^{\lambda-2+r}\) by multiplication by actual complex numbers in \(z\).

We must now determine the non-equivalent ambiguous classes from the ambiguous numbers we have found. By the definition of equivalence, two ideal complex numbers in \(z\) are equivalent if composing them with one and the same third ideal number makes them actual complex numbers in \(z\). It follows first that all ambiguous numbers that arise from a single \(f(u,\penalty300 u_1,\penalty300 u_2,\penalty300 \ldots)\) by composing it with actual complex numbers in \(z\) are necessarily equivalent. For if \(F(u,u_1,u_2\ldots)\) is an ideal multiplier in the theory of complex numbers in \(z\) that gives an actual complex number in \(z\) when composed with \(f(u,u_1,u_2\ldots)\), then this same multiplier gives an actual complex number in \(z\) when composed with \(f(u,u_1,u_2\ldots)G(z)\) as well, if \(G(z)\) is actual. For this reason we need look for the non-equivalent classes of ambiguous numbers only among the \(\lambda^{\lambda-2+r}\) that cannot be generated from one another by multiplication by actual complex numbers in \(z\).

Now if \(f(u,u_1,u_2\ldots)\), as an actual complex number in the theory of complex numbers formed from the roots \(u\), \(u_1\), \(u_2\), represents an ideal number in the theory of complex numbers in \(z\), and if \(E(u,u_1,u_2\ldots)\) denotes a unit in \(u\), \(u_1\), \(u_2\), \(\ldots\), that is, an actual complex number of this theory whose norm is a unit in \(\alpha\), then \(E(u,\penalty300 u_1,\penalty300 u_2\ldots)f(u,\penalty300 u_1,\penalty300 u_2\ldots)\) must represent exactly the same ideal number in \(z\) as \(f(u,u_1,u_2\ldots)\), since the units that an ideal number may carry are left entirely undetermined. At the same time, \NFolio{K52}{99}it is clear that \(E(u,\penalty300 u_1,\penalty300 u_2\ldots)f(u,\penalty300 u_1,\penalty300 u_2\ldots)\) exhausts all the ways of representing one and the same ideal number as an actual complex number in \(u\), \(u_1\), \(u_2\), \(\ldots\), since actual complex numbers defined by their ideal prime factors can differ only by units. But if, as in the present case, we are concerned only with numbers \(f(u,u_1,u_2\ldots)\) that satisfy an equation of the form \Go{en-eq-1394-4}{(4.)}, then the unit \(E(u,u_1,u_2\ldots)\) that may be attached to \(f(u,u_1,u_2\ldots)\) must itself satisfy an equation of the same form. This condition can be expressed as follows: the quotient of the two conjugate units \(E(u\alpha,u_1,u_2\ldots)\) and \(E(u,u_1,u_2\ldots)\) must equal an actual complex number in \(z\). But the quotient of two units is itself a unit, so we must have
\[\frac{E(u\alpha,u_1,u_2\ldots)}{E(u,u_1,u_2\ldots)}=E(z), \tag{5.}\]
where \(E(z)\) is an integral unit in \(z\). In what follows, a unit \(E(u,u_1,u_2\ldots)\) that satisfies this condition will be called an \Sp{ambiguous unit}.

We now proceed as follows to see whether there are still any equivalent numbers among the \(\lambda^{\lambda-2+r}\) ambiguous numbers of the form \(f(u,u_1,u_2\ldots)\) and to reduce them to the system of non-equivalent ones. Let \(f(u,u_1,u_2\ldots)\) and \(f'(u,u_1,u_2\ldots)\) be any two of these \(\lambda^{\lambda-2+r}\) ambiguous numbers. Then
\[\frac{Nf(u,u_1,u_2\ldots)}{f(u,u_1,u_2\ldots)}=F(u,u_1,u_2\ldots) \tag{6.}\]
is a complex integer in \(u\), \(u_1\), \(u_2\), \(\ldots\) that, when multiplied by \(f(u,u_1,u_2\ldots)\), gives a product that is actual in the theory of complex numbers in \(z\). Now if \(f(u,u_1,u_2\ldots)\) is to be equivalent to \(f'(u,u_1,u_2\ldots)\), the same number \(F(u,u_1,u_2\ldots)\) must also give an \Sp{actual} complex number in \(z\) when composed with the other one. But since the number \(f'(u,u_1,u_2\ldots)\), insofar as it represents an ideal number in \(z\) and is to satisfy an equation of the form \Go{en-eq-1394-4}{(4.)}, may be taken multiplied by any ambiguous unit \(E(u,u_1,u_2\ldots)\), we have
\[F(u,u_1,u_2\ldots)E(u,u_1,u_2\ldots)f'(u,u_1,u_2\ldots)=G(z), \tag{7.}\]
with the product equal to a complex integer in \(z\). If we multiply this equation \NFolio{K52}{100}by \(f(u, u_1, u_2 \ldots)\) and divide by \(G(z)\), we can also state the condition as follows:

(I.) \Sp{All ambiguous numbers of the form \(f(u, u_1, u_2 \ldots)\) that come from one of them by multiplying it by an ambiguous unit and by an actual complex number in \(z\) (the latter may be fractional, but only if the norm of its denominator contains neither \(\varrho\) nor any of the factors of \(D(\alpha)\)) are equivalent to that ambiguous number; and conversely: all ambiguous numbers equivalent to one of them can be derived from that one in the stated way.}

Now let \(E(u, u_1, u_2 \ldots)\) and \(E_1(u, u_1, u_2 \ldots)\) be two distinct ambiguous units such that one cannot be obtained from the other by multiplication by a unit \(E(z)\), and let \(f(u, u_1, u_2 \ldots)\) be an ambiguous number. Then
\[E(u, u_1, u_2 \ldots) f(u, u_1, u_2 \ldots)\text{ and }E_1(u, u_1, u_2 \ldots) f(u, u_1, u_2 \ldots)\]
are two ambiguous numbers that cannot be reduced to one another by multiplication by a complex number in \(z\). They therefore belong to the system of \(\lambda^{\lambda-2+r}\) ambiguous numbers designated above as original, and yet they are equivalent. It follows that in this system of original ambiguous numbers each ambiguous number has exactly as many equivalents as there are ambiguous units that cannot be reduced to one another by multiplication by units in \(z\). So if the number of mutually independent ambiguous units in this sense is denoted by \(E\), these \(\lambda^{\lambda-2+r}\) ambiguous numbers fall into sets of exactly \(E\) equivalent ones, and the total number of non-equivalent ambiguous numbers is therefore the \(E\)th part of \(\lambda^{\lambda-2+r}\). It follows that \(E\) must be a power of \(\lambda\) and that we can set \(E=\lambda^{\varepsilon}\). This result gives the following theorem:

\LineKey{en-eq-1401-II}(II.) \Sp{If the number of ambiguous units that cannot be reduced to one another by multiplication by units in \(z\) is \(\lambda^{\varepsilon}\), and the number of distinct prime factors contained in the determinant \(D(\alpha)\) is \(r\), then the total number of non-equivalent classes of ambiguous numbers is \(\lambda^{\lambda-2+r-\varepsilon}\).}

\NFolio{K52}{101}\Head{\SecMark{28-s12}{§ 12. The Complex Units in w and in z}§ 12.\NL The Complex Units in \(w\) and in \(z\).}
To determine completely the total number of non-equivalent ambiguous classes in the theory of complex numbers in \(z\), we now need only find the number \(E=\lambda^{\varepsilon}\) of mutually independent ambiguous units. For this I use the results that Mr. \Name{Dirichlet} found in his investigations of the units occurring in the theory of general decomposable forms and communicated to the Royal Academy in March 1846; see the Monatsbericht.

If we start with an irreducible equation of degree \(2\nu\) with non-complex integer coefficients, all of whose roots are imaginary, then according to \Name{Dirichlet} there are, in the theory of complex numbers that are rational functions of a root of the given equation with integer coefficients, exactly \(\nu-1\) complex units forming a complete independent system of units of this theory. A system of units is called independent if a product of powers of these units cannot equal one unless the exponents of the powers are each zero, and such a system of independent units is also complete if no further unit can be added to it without the system losing its independence. An independent and complete system has the property that all complex units of this theory can be expressed as products of powers of the independent units if certain simple units that are merely roots of unity are included as factors as well. The exponents of the powers of the independent units whose products can represent all units never take any but \Sp{rational} values. An independent and complete system that allows all units to be represented using only \Sp{integer} exponents for the powers is called a system of fundamental units.

\NFolio{K52}{102}To apply these general results to the investigation of the units in \(w\) and in \(z\), which contain the root \(\alpha\) as well as the irrational quantities \(w\) or \(z\), we must set up an irreducible equation with non-complex integer coefficients such that both \(\alpha\) and \(w\), and hence \(z\) as well, can be expressed rationally in terms of a root of the equation. For this I choose the equation whose root is \(y=\alpha+w\). This gives first
\[(y-\alpha)^{\lambda}-D(\alpha)=0, \tag{1.}\]
and accordingly, if we substitute for \(\alpha\) its \(\lambda-1\) values \(\alpha\), \(\alpha^2\), \(\ldots\) \(\alpha^{\lambda-1}\) and form the product, we get
\[\EqKey{en-eq-1405-2}((y-\alpha)^{\lambda}-D(\alpha)) ((y-\alpha^2)^{\lambda}-D(\alpha^2)) \ldots ((y-\alpha^{\lambda-1})^{\lambda}-D(\alpha^{\lambda-1}))=0, \tag{2.}\]
an equation of degree \(\lambda(\lambda-1)\) which, when fully expanded, has non-complex integers for coefficients. That this equation is irreducible follows from the fact that the \(\lambda-1\) factors of which it is composed are each irreducible in the sense that they cannot be decomposed into factors of lower degree whose coefficients are rational in \(\alpha\), provided, as we assume throughout, that the determinant \(D(\alpha)\) is not a perfect \(\lambda\)th power. Any factor of equation \Go{en-eq-1405-2}{(2.)} whose coefficients were non-complex rational numbers would therefore have to be simply a product of some number of those \(\lambda-1\) factors of degree \(\lambda\). But if we expand such a product in powers of \(y\), we see just from looking at the coefficient of the second term that it cannot have rational coefficients unless it includes all these \(\lambda-1\) factors of equation \Go{en-eq-1405-2}{(2.)}.

To determine \(\alpha\) as a rational function of \(y\), we need only find the common root \(\alpha\) of the two equations
\[(y-\alpha)^{\lambda}-D(\alpha)=0\text{ and }1+\alpha+\alpha^2+\ldots+\alpha^{\lambda-1}=0.\]
These equations in fact have only the one common root \(\alpha\); for if they also had another root \(\alpha^{k}\) in common, then the root \(y=\alpha+w\) would have to equal the root \(y=\alpha^{k}+\sqrt[\lambda]{D(\alpha^{k})}\), and equation \Go{en-eq-1405-2}{(2.)} would not be irreducible. Since \(\alpha\) is thus a rational function of \(y\), we can give it the form \NFolio{K52}{103}\[\alpha=\frac{f(y)}{\delta},\]
where \(\delta\) is a non-complex integer denominator depending on the determinant \(D(\alpha)\), and \(f(y)\) is a polynomial in \(y\) of degree \(\lambda(\lambda-1)-1\) with integer coefficients. Then \(w=y-\alpha\) is a rational function of the same kind with the same denominator \(\delta\). Since the powers \(\alpha\), \(\alpha^2\), \(\alpha^3\), \(\ldots\) \(\alpha^{\lambda-1}\), as well as the powers \(w\), \(w^2\), \(w^3\), \(\ldots\) \(w^{\lambda-1}\), can accordingly also be expressed as rational functions of \(y\) whose denominators are only powers of \(\delta\), it follows that every polynomial in \(\alpha\) and \(w\) with integer coefficients, that is, every complex number in \(w\), can be expressed as a fractional rational function of \(y\) whose denominator is a fixed non-complex integer \(\Delta\) depending only on the determinant \(D(\alpha)\). Thus we have
\[\Delta F(w, \alpha)=F(y), \tag{3.}\]
where \(F(y)\), as a polynomial in \(y\) with integer coefficients, can also be called a complex number in \(y\). So \(\Delta\) times any complex integer in \(w\) can be expressed as a complex integer in \(y\).

A complex integer in \(w\) contains in all \(\lambda(\lambda-1)\) coefficients that are non-complex integers if we count separately all its terms containing distinct powers of \(\alpha\) and \(w\). For a given modulus \(\Delta\), each of these \(\lambda(\lambda-1)\) coefficients can give the \(\Delta\) distinct residues \(0\), \(1\), \(2\), \(\ldots\) \(\Delta-1\), so there are no more than \(\Delta^{\lambda(\lambda-1)}\) incongruent complex numbers in \(w\) for the modulus \(\Delta\). Now if we take the powers of a complex unit in \(w\), \(E(w)\), then the sequence
\[1, E(w), E(w)^2, E(w)^3, E(w)^4 \ldots,\]
if carried far enough to contain more than \(\Delta^{\lambda(\lambda-1)}\) terms, must contain terms congruent for the modulus \(\Delta\). So we have
\[E(w)^{m}\equiv E(w)^{n}, \mo{\Delta},\]
where \(m\) and \(n\) are distinct numbers no greater than \(\Delta^{\lambda(\lambda-1)}\). Now as a unit, \(E(w)\) has no factor in common with the modulus \(\Delta\), so if \(n<m\), we can divide this congruence by \(E(w)^{n}\) and get \NFolio{K52}{104}\[E(w)^{m-n}\equiv 1, \mo{\Delta},\]
or, written as an equation,
\[E(w)^{m-n}=1+\Delta F(w). \tag{4.}\]
Since \(\Delta F(w)\) is a complex integer in \(y\), as was shown above, we see that a certain power of every complex unit in \(w\) can be expressed as an integral complex unit in \(y\).

The definition of a complete system of units shows that it retains both properties when the individual units that make it up are raised to arbitrary integer powers. So if we raise the units of a complete independent system in \(w\) to the powers that make them integral complex units in \(y\), we must get an independent and complete system of units in \(y\). And since the number of units that make up this system is \(\frac{\lambda(\lambda-1)}{2}-1\) by \Name{Dirichlet}'s theorem, a complete independent system of units in \(w\) must contain exactly as many units. Furthermore, since the \(\lambda\)th power of every complex number in \(w\) is a complex number in \(z\), and so the \(\lambda\)th power of every unit in \(w\) is a unit in \(z\), it follows that a complete independent system of units in \(z\) must also contain exactly \(\frac{\lambda(\lambda-1)}{2}-1\) units.

The complex units of the lower theory in \(\alpha\) are included as particular cases among the units of the higher theory in \(w\) or in \(z\), so the independent units of this lower theory can also be used as independent units of the higher theory. If now, for brevity as in \Go{en-28-s6}{§ 6}, we set \(\mu=\frac{\lambda-1}{2}\), \(\nu=\frac{\lambda(\lambda-1)}{2}\), we have \(\mu-1\) independent units in \(\alpha\), and since the total number of independent units in \(w\) or in \(z\) is \(\nu-1\), we must add another \(\nu-\mu\) units in \(w\) or in \(z\) to these \(\mu-1\) units in \(\alpha\) to complete the system. We can always choose these \(\nu-\mu\) units of the higher theory so that their norms, which are just complex units in \(\alpha\), equal one itself. For if a unit \(E(w)\) does not meet this condition but has norm \(\varepsilon(\alpha)\), we take its \(\lambda\)th power divided by \(\varepsilon(\alpha)\) instead. This affects neither the completeness nor the independence of the system, \NFolio{K52}{105}but the unit that replaces \(E(w)\) has the required property. If we are dealing with a unit \(E(z)\), its norm is already a \(\lambda\)th power, equal to \(\varepsilon(\alpha)^{\lambda}\), so we have only to divide it by \(\varepsilon(\alpha)\). Thus:

(I.) \Sp{There are exactly \(\nu-\mu=\frac{(\lambda-1)(\lambda-1)}{2}\) independent complex units in \(w\) or in \(z\) whose norms equal one.}

To make the theorems that follow easier to prove and to present them more clearly, I use a special kind of notation that Mr. \Name{Kronecker} first introduced in his dissertation \emph{de unitatibus complexis.} Berol. 1845. It is extremely useful whenever we are dealing with products of powers of conjugate units. As Mr. \Name{Kronecker} did in a similar investigation, I write a product of the form
\[E(w)^{a} E(w\alpha)^{a_1} E(w\alpha^2)^{a_2} \ldots E(w\alpha^{\lambda-1})^{a_{\lambda-1}}\]
as though it were a power with a complex exponent, using
\[E(w)^{a+a_1\alpha+a_2\alpha^2+\ldots+a_{\lambda-1}\alpha^{\lambda-1}}\]
or, more briefly still, if we denote the exponent as a complex number in \(\alpha\) by \(a(\alpha)\),
\[E(w)^{a} E(w\alpha)^{a_1} E(w\alpha^2)^{a_2} \ldots E(w\alpha^{\lambda-1})^{a_{\lambda-1}}=E(w)^{a(\alpha)}. \tag{5.}\]
Likewise, for complex units in \(z\), we have
\[E(z)^{a} E(z_1)^{a_1} E(z_2)^{a_2} \ldots E(z_{\lambda-1})^{a_{\lambda-1}}=E(z)^{a(\alpha)}. \tag{6.}\]
Once powers of units with complex exponents are given this precise meaning, we can use the equation \(1+\alpha+\alpha^2+\ldots+\alpha^{\lambda-1}=0\) to change the complex exponent \(a(\alpha)\) at will without changing the value of the expression, for
\[E(w)^{1+\alpha+\alpha^2+\ldots+\alpha^{\lambda-1}}=E(w) E(w\alpha) E(w\alpha^2) \ldots E(w\alpha^{\lambda-1})=1. \tag{7.}\]
Moreover, exactly the same rule of multiplication holds for these powers with complex exponents as for ordinary powers, for we have
\[E(w)^{a(\alpha)} E(w)^{b(\alpha)}=E(w)^{a(\alpha)+b(\alpha)}, \tag{8.}\]
\NFolio{K52}{106}since either side represents nothing but the product
\[E(w)^{a+b} E(w\alpha)^{a_1+b_1} E(w\alpha^2)^{a_2+b_2} \ldots E(w\alpha^{\lambda-1})^{a_{\lambda-1}+b_{\lambda-1}}.\]
Likewise, the same rule for raising a power to a power holds for these powers with complex exponents as for ordinary powers, for we have the rule
\[\left(E(w)^{a(\alpha)}\right)^{b(\alpha)}=E(w)^{a(\alpha) b(\alpha)}, \tag{9.}\]
which we can verify at once by writing the powers of the unit with complex exponents on both sides of the equation as products of powers of the conjugate units.

I will now use such powers of units with complex exponents to show how a complete system of the \(\nu-\mu\) independent units in \(w\) or in \(z\) whose norms equal one can be represented by \(\mu\) distinct units of this kind together with their conjugates.

Let \(E(w)\) be any unit whose norm equals one. I will first show that the \(\lambda-1\) conjugate units
\[E(w), E(w\alpha), E(w\alpha^2), \ldots E(w\alpha^{\lambda-2})\]
are independent of one another, so that the equation
\[E(w)^{m} E(w\alpha)^{m_1} E(w\alpha^2)^{m_2} \ldots E(w\alpha^{\lambda-2})^{m_{\lambda-2}}=1, \tag{10.}\]
in which the exponents \(m\), \(m_1\), \(m_2\), \(\ldots\) \(m_{\lambda-2}\) are rational numbers, or, what comes to the same thing here, integers, cannot hold unless every one of them has the value zero. If we set
\[m+m_1\alpha+m_2\alpha^2+\ldots+m_{\lambda-2}\alpha^{\lambda-2}=m(\alpha)\]
and raise both sides of the equation
\[E(w)^{m(\alpha)}=1\]
to the power \(M(\alpha)\), where \(M(\alpha)\) is determined by the equation \(M(\alpha) m(\alpha)=N m(\alpha)\), we get
\[E(w)^{N m(\alpha)}=1. \tag{11.}\]
\NFolio{K52}{107}The exponent, the norm of \(m(\alpha)\), is a non-complex number, so this is a power in the ordinary sense. If \(E(w)\) is not a mere root of unity, this power cannot equal one unless \(N m(\alpha)=0\), so that \(m(\alpha)=0\) and consequently \(m=0\), \(m_1=0\), \(\ldots\) \(m_{\lambda-2}=0\), by the irreducibility of the equation \(1+\alpha+\alpha^2+\ldots+\alpha^{\lambda-1}=0\). So the \(\lambda-1\) conjugate units
\[E(w), E(w\alpha), E(w\alpha^2) \ldots, E(w\alpha^{\lambda-2})\]
do indeed form an independent but incomplete system. Now let \(E_1(w)\) be another unit of norm one that forms an independent system together with this one. I claim that the \(\lambda-1\) conjugate units
\[E_1(w), E_1(w\alpha), E_1(w\alpha^2) \ldots E_1(w\alpha^{\lambda-2})\]
together with those above form an independent system of \(2(\lambda-1)\) units, so that the equation
\[E(w)^{m(\alpha)} E_1(w)^{m_1(\alpha)}=1 \tag{12.}\]
cannot hold unless the complex exponents \(m(\alpha)\) and \(m_1(\alpha)\) are both zero. Indeed, if we raise this equation to the power \(M_1(\alpha)\), where \(M_1(\alpha)\) is determined by the equation \(M_1(\alpha) m_1(\alpha)=N m_1(\alpha)\), we have
\[E(w)^{M_1(\alpha) m(\alpha)} E_1(w)^{N m_1(\alpha)}=1. \tag{13.}\]
Since \(N m_1(\alpha)\) is a non-complex number and therefore \(E_1(w)^{N m_1(\alpha)}\) is a power in the ordinary sense of the word, this contradicts the assumption that \(E_1(w)\) is a unit that forms an independent system with the \(\lambda-1\) conjugates of \(E(w)\). Now if \(E_2(w)\) is another unit of norm one that forms an independent system with the \(2(\lambda-1)\) units already set down, we can prove in just the same way that the \(\lambda-1\) conjugate units
\[E_2(w), E_2(w\alpha), E_2(w\alpha^2), \ldots E_2(w\alpha^{\lambda-2})\]
together with those \(2(\lambda-1)\) units form an independent system of \(3(\lambda-1)\) units. We can go on in this way until we have a \Sp{complete} independent system of units whose norms equal \NFolio{K52}{108}one, which, as was shown above, consists of \(\nu-\mu\) units. Since \(\nu-\mu=\frac{\lambda(\lambda-1)}{2}-\frac{\lambda-1}{2}=\mu(\lambda-1)\), it follows that the number of units that form a complete system together with their conjugates is \(\mu\). What we have proved here for units in \(w\) must also hold for units of the more special theory in \(z\), so we have the following theorem:

(II.) \Sp{There are exactly \(\mu\) units in \(w\) or in \(z\) that, when we take \(\lambda-1\) conjugates of each, form a complete independent system of \(\mu(\lambda-1)\) units whose norms equal one.}

If the \(\mu\) units
\[E(w), E_1(w), E_2(w), \ldots E_{\mu-1}(w)\]
together with their conjugates form a complete and independent system of all the units whose norms equal one, we can always construct from this system another one whose \(\mu\) units
\[\varepsilon(w), \varepsilon_1(w), \varepsilon_2(w), \ldots \varepsilon_{\mu-1}(w)\]
have the property that no unit of the form
\[\varepsilon(w)^{M} \varepsilon_1(w)^{M_1} \varepsilon_2(w)^{M_2} \ldots \varepsilon_{\mu-1}(w)^{M_{\mu-1}}\]
can be a \(\varrho\)th power of a unit unless the integral complex exponents \(M\), \(M_1\), \(M_2\), \(\ldots\) \(M_{\mu-1}\) are each divisible by \(\varrho\). A system with this property may be called a relatively fundamental system, namely fundamental with respect to the exponent \(\varrho\). We derive it from the given system of units \(E(w)\), \(E_1(w)\), \(\ldots\) \(E_{\mu-1}(w)\) as follows.

Suppose that the given system of units can represent a \(\varrho^{k}\)th power of a unit with complex exponents that are not all divisible by \(\varrho\), but can no longer represent a \(\varrho^{k+1}\)th power of a unit in this way. Then we have
\[E(w)^{A} E_1(w)^{A_1} E_2(w)^{A_2} \ldots E_{\mu-1}(w)^{A_{\mu-1}}=\varepsilon(w)^{\varrho^{k}} \tag{14.}\]
for particular values of the complex exponents \(A\), \(A_1\), \(\ldots\) \(A_{\mu-1}\), and since at least one of them is not divisible by \(\varrho\), we can choose such an exponent as the first, \(A\). Suppose that the \(\mu-1\) units \(E_1(w)\), \NFolio{K52}{109}\(E_2(w)\), \(\ldots\) \(E_{\mu-1}(w)\), with \(E(w)\) excluded, can represent a \(\varrho^{k_1}\)th but not a \(\varrho^{k_1+1}\)th power of a unit in such a way that not all the complex exponents of these units are divisible by \(\varrho\). Then we have
\[E_1(w)^{B_1} E_2(w)^{B_2} \ldots E_{\mu-1}(w)^{B_{\mu-1}}=\varepsilon_1(w)^{\varrho^{k_1}}, \tag{15.}\]
and here too we can take the first exponent \(B_1\) to be one of those not divisible by \(\varrho\). Likewise, suppose that after we exclude the unit \(E_1(w)\) as well, these units can still represent a \(\varrho^{k_2}\)th power of a unit but not a \(\varrho^{k_2+1}\)th power. Then we have
\[E_2(w)^{C_2} E_3(w)^{C_3} \ldots E_{\mu-1}(w)^{C_{\mu-1}}=\varepsilon_2(w)^{\varrho^{k_2}}, \tag{16.}\]
where \(C_2\) can again be taken as one of the exponents not divisible by \(\varrho\). Continuing in this way, we get the \(\mu\) units \(\varepsilon(w)\), \(\varepsilon_1(w)\), \(\ldots\) \(\varepsilon_{\mu-1}(w)\), which we must now prove form a system with the required property.

Suppose that for some particular integral complex exponents \(M\), \(M_1\), \(\ldots\) \(M_{\mu-1}\), not all divisible by \(\varrho\), we had
\[\varepsilon(w)^{M} \varepsilon_1(w)^{M_1} \ldots \varepsilon_{\mu-1}(w)^{M_{\mu-1}}=e(w)^{\varrho} \tag{17.}\]
and that \(M_r\) were the first exponent not divisible by \(\varrho\). Then we would also have
\[\varepsilon_r(w)^{M_r} \varepsilon_{r+1}(w)^{M_{r+1}} \ldots \varepsilon_{\mu-1}(w)^{M_{\mu-1}}=e_1(w)^{\varrho}. \tag{18.}\]
If we now raise this to the \(\varrho^{k_r}\)th power, then, since none of the numbers \(k\), \(k_1\), \(k_2\), \(\ldots\) can be greater than the one before it, we can express all the \(\varrho^{k_r}\)th powers of the units \(\varepsilon_r(w)\), \(\varepsilon_{r+1}(w)\), \(\ldots\) \(\varepsilon_{\mu-1}(w)\) that occur in this expression in terms of the units \(E_r(w)\), \(E_{r+1}(w)\), \(\ldots\) \(E_{\mu-1}(w)\), and so we get an expression of the following form:
\[\EqKey{en-eq-1417-19}E_r(w)^{K_r} E_{r+1}(w)^{K_{r+1}} \ldots E_{\mu-1}(w)^{K_{\mu-1}}=e_1(w)^{\varrho^{k_r+1}}. \tag{19.}\]
Here the complex exponent \(K_r\) of the first unit is the product of the exponent \(M_r\) and the exponent \(H_r\) in the expression
\[E_r(w)^{H_r} E_{r+1}(w)^{H_{r+1}} \ldots E_{\mu-1}(w)^{H_{\mu-1}}=\varepsilon_r(w)^{\varrho^{k_r}}. \tag{20.}\]
\NFolio{K52}{110}And since by assumption \(M_r\) and \(H_r\) are not divisible by \(\varrho\), \(K_r=M_r H_r\) is not divisible by \(\varrho\) either. But by assumption it is impossible to express a \(\varrho^{k_r+1}\)th power of a unit in the form \Go{en-eq-1417-19}{(19.)} unless all the complex exponents \(K_r\), \(K_{r+1}\), \(\ldots\) \(K_{\mu-1}\) are divisible by \(\varrho\). So it is also impossible to use the units \(\varepsilon(w)\), \(\varepsilon_1(w)\), \(\ldots\) \(\varepsilon_{\mu-1}(w)\) to express a \(\varrho\)th power of any unit in this way. Exactly the same reasoning applies if we start with the more special units in \(z\) instead of the units in \(w\), so we have the following theorem:

\LineKey{en-eq-1418-III}(III.) \Sp{For units in \(w\) (or in \(z\)) whose norms equal one, there is a complete and independent system of \(\mu\) units together with their conjugates with the property that a product of powers of these \(\mu\) units with integral complex exponents cannot represent a \(\varrho\)th power of a unit in \(w\) (or in \(z\)) unless the complex exponents of the powers composing this product are each divisible by \(\varrho\).}

Since the system of the \(\mu\) units \(\varepsilon(w)\), \(\varepsilon_1(w)\), \(\ldots\) \(\varepsilon_{\mu-1}(w)\) together with their conjugates is a complete independent system for all units whose norms equal one, we can use this system to represent all units whose norms equal one if we allow rational fractions in the coefficients of the complex exponents \(M\), \(M_1\), \(\ldots\) \(M_{\mu-1}\) in the form
\[\EqKey{en-eq-1419-21}\varepsilon(w)^{M} \varepsilon_1(w)^{M_1} \ldots \varepsilon_{\mu-1}(w)^{M_{\mu-1}}, \tag{21.}\]
or, what comes to the same thing, if we choose these exponents suitably as fractional complex numbers in \(\alpha\). Now by the property of this system of independent units stated in theorem \Go{en-eq-1418-III}{(III.)}, these fractional exponents can never contain the factor \(\varrho\) in their denominators if their numerators and denominators have no factors in common. This is why such a system was called fundamental with respect to \(\varrho\) above. Suppose that an integral complex unit \(e(w)\) could be represented in the form \Go{en-eq-1419-21}{(21.)} with some of the fractional complex exponents \(M\), \(M_1\), \(\ldots\) \(M_{\mu-1}\) containing \(\varrho\) in their denominators but not in their numerators, and that \(\varrho^{h}\) were the highest power of \(\varrho\) that occurs \NFolio{K52}{111}in any of these denominators. Then the least common denominator we could give all these fractional exponents would be of the form \(\varrho^{h} N\), where \(N\) would be a complex number in \(\alpha\) not further divisible by \(\varrho\). If, then, we were to raise a unit expressed in the form \Go{en-eq-1419-21}{(21.)} to the \(\varrho^{h} N\)th power, we would have expressed this power, which is a \(\varrho\)th power of a unit, in the same form \Go{en-eq-1419-21}{(21.)} but with integral complex exponents not all divisible by \(\varrho\). Since this is not possible, it follows that the fractional exponents \(M\), \(M_1\), \(\ldots\) \(M_{\mu-1}\) can never contain the factor \(\varrho\) in their denominators.

Because of this property of the exponents \(M\), \(M_1\), \(\ldots\) \(M_{\mu-1}\), we can separate off from them the least non-negative non-complex integers to which they are congruent for the modulus \(\varrho\), and so we get
\[M=a+\varrho M', M_1=a_1+\varrho M_1', \ldots M_{\mu-1}=a_{\mu-1}+\varrho M_{\mu-1}', \tag{22.}\]
where the numbers \(a\), \(a_1\), \(\ldots\) \(a_{\mu-1}\) can take only the values \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\). The form \Go{en-eq-1419-21}{(21.)} thus gives the following form:
\[\varepsilon(w)^{a} \varepsilon_1(w)^{a_1} \ldots \varepsilon_{\mu-1}(w)^{a_{\mu-1}} \left(\varepsilon(w)^{M'} \varepsilon_1(w)^{M_1'} \ldots \varepsilon_{\mu-1}(w)^{M_{\mu-1}'}\right)^{\varrho}, \tag{23.}\]
which likewise represents all units whose norms equal one. Thus all units whose norms equal one come from the units of the form
\[\EqKey{en-eq-1420-24}\varepsilon(w)^{a} \varepsilon_1(w)^{a_1} \ldots \varepsilon_{\mu-1}(w)^{a_{\mu-1}}, \tag{24.}\]
in which \(a\), \(a_1\), \(\ldots\) \(a_{\mu-1}\) take all and only the values \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\), by multiplying them by \(\varrho\)th powers of units. But of two distinct units of this form \Go{en-eq-1420-24}{(24.)}, one can never be generated from the other by multiplication by a \(\varrho\)th power of a unit. For if we had
\[\varepsilon(w)^{a} \varepsilon_1(w)^{a_1} \ldots \varepsilon_{\mu-1}(w)^{a_{\mu-1}}=\varepsilon(w)^{b} \varepsilon_1(w)^{b_1} \ldots \varepsilon_{\mu-1}(w)^{b_{\mu-1}} E(w)^{\varrho},\]
we would also have
\[\varepsilon(w)^{a-b} \varepsilon_1(w)^{a_1-b_1} \ldots \varepsilon_{\mu-1}(w)^{a_{\mu-1}-b_{\mu-1}}=E(w)^{\varrho}, \tag{25.}\]
and since in this form no \(\varrho\)th power of a unit can be expressed \NFolio{K52}{112}unless all the exponents are individually divisible by \(\varrho\), \(a-b\), \(a_1-b_1\), \(\ldots\) \(a_{\mu-1}-b_{\mu-1}\) must all be divisible by \(\varrho\) and, since they are non-complex integers, must all be divisible by \(\lambda\). This is possible only if \(a=b\), \(a_1=b_1\), \(\ldots\) \(a_{\mu-1}=b_{\mu-1}\), and so only if the two units of the form \Go{en-eq-1420-24}{(24.)} are the same. Since the total number of distinct units of this form is \(\lambda^{\mu}\), as each of the \(\mu\) exponents \(a\), \(a_1\), \(\ldots\) \(a_{\mu-1}\) can take all \(\lambda\) values \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\), we have the following theorem:

\LineKey{en-eq-1421-IV}(IV.) \Sp{There are exactly \(\lambda^{\mu}\) complex units in \(w\) (or in \(z\)) whose norms equal one, none of which can be derived from another by multiplication by a \(\varrho\)th power of a unit, and all of which can be represented as products of powers of \(\mu\) units fundamental with respect to \(\varrho\), by giving the exponents of the powers all the values \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\).}

\Head{\SecMark{28-s13}{§ 13. Ambiguous Units and Non-Equivalent Ambiguous Numbers. Inference as to the Number of Genera That Actually Exist}§ 13.\NL Ambiguous Units and Non-Equivalent Ambiguous Numbers. Inference as to the Number of Genera That Actually Exist.}
We now derive the ambiguous units from the units in \(z\) whose norms are one. If \(E(z)\) is such a unit, form the expression
\[P E(z)=1+E(z)+E(z) E(z_1) +\ldots+E(z) E(z_1) \ldots E(z_{\lambda-2}),\]
which, as a complex integer in \(z\), will be denoted simply by \(F(z)\). By the fundamental property of the expression \(P E(z)\), according to which
\[E(z) P E(z_1)=P E(z),\]
we have
\[\EqKey{en-eq-1423-1}E(z) F(z_1)=F(z). \tag{1.}\]
Now the number \(F(z)\) that satisfies such an equation has the following property, as was shown in \Go{en-28-s8}{§ 8}: if \(h\) denotes the class number of the ideal numbers in \(\alpha\), its \(h\)th power can be decomposed into two factors
\[\EqKey{en-eq-1423-2}F(z)^{h}=C\cdot\Delta(z), \tag{2.}\]
\NFolio{K52}{113}one of which, \(C\), is an actual complex integer in \(\alpha\), while the other, \(\Delta(z)\), is an actual complex number in \(z\) whose norm contains no prime factors other than those that occur in \(\varrho D(\alpha)\). By equations \Go{en-eq-1423-1}{(1.)} and \Go{en-eq-1423-2}{(2.)}, this number \(\Delta(z)\) satisfies the equation
\[\EqKey{en-eq-1423-3}E(z)^{h} \Delta(z_1)=\Delta(z). \tag{3.}\]

It was shown above in \Go{en-28-s9}{§ 9} that any number \(f(z)\) satisfying an equation of the form
\[L(\alpha) f(z_1)=M(z) f(z)\]
takes the following form if we first express it as a complex number in \(w\) and then put \(w=u u_1 u_2 \ldots\):
\[f(z)=\varrho^{\nu} u^{n} u_1^{n_1} u_2^{n_2} \ldots f(u, u_1, u_2 \ldots), \tag{4.}\]
in which the norm of \(f(u, u_1, u_2 \ldots)\) has no factor in common with \(\varrho D(\alpha)\). Apply this result to the number \(\Delta(z)\), which satisfies an equation of the same form, namely for \(M(z)=E(z)^{-h}\) and \(L(\alpha)=1\). Since the norm of \(\Delta(z)\) contains no prime factors other than \(\varrho\) and the prime factors of the determinant \(D(\alpha)\), we have
\[\Delta(z)=\varrho^{\nu} u^{n} u_1^{n_1} u_2^{n_2} \ldots E(u, u_1, u_2 \ldots), \tag{5.}\]
where \(E(u, u_1, u_2 \ldots)\) is a unit, since its norm can contain neither the prime factors contained in \(\varrho D(\alpha)\) nor those not contained in \(\varrho D(\alpha)\). If we now replace \(u\) by \(u\alpha\), so that \(z\) becomes \(z_1\), we have
\[\Delta(z_1)=\varrho^{\nu} \alpha^{n} u^{n} u_1^{n_1} u_2^{n_2} \ldots E(u\alpha, u_1, u_2 \ldots), \tag{6.}\]
and thus by equation \Go{en-eq-1423-3}{(3.)}
\[\frac{E(u\alpha, u_1, u_2 \ldots)}{E(u, u_1, u_2 \ldots)}=\alpha^{-n} E(z)^{-h}. \tag{7.}\]
The unit \(E(u, u_1, u_2 \ldots)\) is therefore \Sp{an ambiguous unit}. An ambiguous unit can be produced in the same way from every unit in \(z\) whose norm is one.

The next question is under what conditions two different units \(E(z)\) and \(E_1(z)\) produce ambiguous units that differ in such a way that one cannot be derived from the other by multiplying by \NFolio{K52}{114}a unit in \(z\). Let the two units \(E(z)\) and \(E_1(z)\) give the ambiguous numbers \(E(u, u_1, u_2 \ldots)\) and \(E_1(u, u_1, u_2 \ldots)\). Then
\[\EqKey{en-eq-1425-8}\frac{E(u\alpha, u_1, u_2 \ldots)}{E(u, u_1, u_2 \ldots)}=\alpha^{-n} E(z)^{-h}, \tag{8.}\]
\[\EqKey{en-eq-1425-9}\frac{E_1(u\alpha, u_1, u_2 \ldots)}{E_1(u, u_1, u_2 \ldots)}=\alpha^{-n_1} E_1(z)^{-h}. \tag{9.}\]
If the two ambiguous units are such that
\[E_1(u, u_1, u_2 \ldots)=E(u, u_1, u_2 \ldots) e(z), \tag{10.}\]
the two preceding equations give
\[\EqKey{en-eq-1425-11}E_1(z)^{h}=\alpha^{n-n_1} E(z)^{h} e(z)^{\varrho}. \tag{11.}\]
Since \(h\) is not divisible by \(\lambda\), we can choose two integers \(b\) and \(c\) to satisfy the equation \(bh=1+c\lambda\). If we therefore raise equation \Go{en-eq-1425-11}{(11.)} to the \(b\)th power and use \(bh=1+c\lambda\), we have
\[E_1(z)=E(z) \alpha^{(n-n_1)b} E_1(z)^{-c\lambda} E(z)^{c\lambda} e(z)^{b\varrho}. \tag{12.}\]
And since a \(\lambda\)th power of a unit can also be regarded as a \(\varrho\)th power, it follows that, apart from a power of \(\alpha\), which may be included at will with any unit \(E(z)\), the unit \(E_1(z)\) comes from the unit \(E(z)\) by multiplying it by a \(\varrho\)th power of a unit. Conversely, if
\[E_1(z)=\alpha^{k} e(z)^{\varrho} E(z), \tag{13.}\]
the two equations \Go{en-eq-1425-8}{(8.)} and \Go{en-eq-1425-9}{(9.)} give
\[\frac{E_1(u\alpha, u_1, u_2 \ldots)}{E_1(u, u_1, u_2 \ldots)}=\alpha^{n-n_1-hk} \frac{E(u\alpha, u_1, u_2 \ldots) e(z_1)^{h}}{E(u, u_1, u_2 \ldots) e(z)^{h}}. \tag{14.}\]
Hence if we put
\[\frac{E_1(u, u_1, u_2 \ldots)}{E(u, u_1, u_2 \ldots) e(z)^{h}}=\varepsilon(u, u_1, u_2 \ldots), \tag{15.}\]
we have
\[\EqKey{en-eq-1425-16}\varepsilon(u\alpha, u_1, u_2 \ldots)=\alpha^{n-n_1-hk} \varepsilon(u, u_1, u_2 \ldots). \tag{16.}\]
\NFolio{K52}{115}Now multiply by a suitably chosen product of the form \(u^{m} u_1^{m_1} u_2^{m_2} \ldots\) to turn the complex unit \(\varepsilon(u, u_1, u_2 \ldots)\) into a complex number in \(w\), and put
\[u^{m} u_1^{m_1} u_2^{m_2} \ldots \varepsilon(u, u_1, u_2 \ldots)=f(w). \tag{17.}\]
Equation \Go{en-eq-1425-16}{(16.)} then gives an equation of the form
\[f(w\alpha)=\alpha^{s} f(w), \tag{18.}\]
from which it follows that \(f(w)\) can only be a power of \(w\) multiplied by a complex number in \(\alpha\). We therefore have
\[u^{m} u_1^{m_1} u_2^{m_2} \ldots \varepsilon(u, u_1, u_2 \ldots)=C w^{s},\]
and on substituting the value \(u u_1 u_2 \ldots\) for \(w\), we have
\[\varepsilon(u, u_1, u_2 \ldots)=C u^{s-m} u_1^{s-m_1} u_2^{s-m_2} \ldots. \tag{19.}\]
But since \(\varepsilon(u, u_1, u_2 \ldots)\) is a unit and therefore cannot contain any of the factors \(u\), \(u_1\), \(u_2\) \(\ldots\), it follows that we must have \(m=s\), \(m_1=s\), \(m_2=s\) \(\ldots\) and that \(C\) must be a complex unit in \(\alpha\), so that
\[\varepsilon(u, u_1, u_2 \ldots)=E(\alpha), \tag{20.}\]
and consequently
\[E_1(u, u_1, u_2 \ldots)=E(u, u_1, u_2 \ldots) E(\alpha) e(z)^{h}. \tag{21.}\]
One of these ambiguous units thus comes from the other by multiplication by a unit in \(z\). This result gives the following theorem:

(I.) \Sp{All the ambiguous units that cannot be reduced to one another by multiplying by units in \(z\), and only these, arise from all those units in \(z\) with norm one that cannot be reduced to one another by multiplying by \(\varrho\)th powers of units in \(z\).}

By theorem \Go{en-eq-1421-IV}{(IV.)} of \Go{en-28-s12}{§ 12}, the number of units in \(z\) of norm one that cannot be reduced to one another by multiplying by \(\varrho\)th powers of units in \(z\) is \(\lambda^{\mu}\); hence the theorem just proved also gives the following:

\NFolio{K52}{116}(II.) \Sp{The number of all ambiguous units that cannot be reduced to one another by multiplying by units in \(z\) is \(\lambda^{\mu}\).}

In \Go{en-28-s11}{§ 11} this number of ambiguous units was denoted by \(E=\lambda^{\varepsilon}\); we therefore have \(\varepsilon=\mu=\frac{\lambda-1}{2}\), \(\lambda-2+r-\varepsilon=\mu+r-1\), and theorem \Go{en-eq-1401-II}{(II.)} of \Go{en-28-s11}{§ 11} accordingly gives the following:

(III.) \Sp{If the number of distinct prime factors contained in the determinant \(D(\alpha)\) is \(r\), the total number of essentially different, non-equivalent classes of ambiguous numbers is \(\lambda^{\mu+r-1}\).}

As for the genera that actually exist among the different classes of ideal numbers in \(z\), theorem \Go{en-eq-1340-IV}{(IV.)} of \Go{en-28-s7}{§ 7} therefore gives:

\LineKey{en-eq-1432-IV}(IV.) \Sp{The number of genera of ideal classes that actually exist in the theory of complex numbers in \(z\) is no greater than \(\lambda^{\mu+r-1}\).}

Since the number of different characters of ideal numbers in \(z\) is \(\mu+r\), and hence the number of all total characters, or the number of all assignable genera, is \(\lambda^{\mu+r}\), we can also state this theorem as follows:

(V.) \Sp{The number of genera that actually exist is no greater than the \(\lambda\)th part of all merely assignable genera, or total characters.}

\Head{\SecMark{28-s14}{§ 14. Congruence Condition for Representing a Complex Number in α as the Norm of an Actual Complex Number in w}§ 14.\NL Congruence Condition for Representing a Complex Number in \(\alpha\) as the Norm of an Actual Complex Number in \(w\).}
To apply this theory of complex numbers to the proof of the general laws of reciprocity, the result we have found on the number of genera---that there are no more genera that actually exist than the \(\lambda\)th part of the assignable total characters---is not enough. For this purpose we must look more closely at whether the \(\lambda\)th part of the assignable total characters really does give genera that actually exist and, at least in certain special cases, \NFolio{K52}{117}settle the question completely. The complex numbers in \(w\) and the complex numbers in \(u\), \(u_1\), \(u_2\) \(\ldots\) give us a way to do this. For since the \Sp{actual} complex numbers in these theories appear as \Sp{ideal} numbers in the theory of complex numbers in \(z\), we can ask how far they let us fill the \(\lambda^{\mu+r-1}\) genera that may occur by the theorem just proved; that is, how far we can find, for each of the \(\lambda^{\mu+r-1}\) total characters, a corresponding actual complex number in \(w\) or in \(u\), \(u_1\), \(u_2\) \(\ldots\). The basis of this investigation is a congruence among the characters \(C_3\), \(C_5\), \(\ldots\) \(C_{\lambda-1}\) of every ideal number in \(z\) that can be represented as an actual complex number in \(w\). This is the congruence I will now derive.

To do this we must first express the character
\[C_{\lambda-1}=\frac{1-N F(\alpha)}{\lambda}\]
in terms of derivatives of a logarithm, as we did with the others. This can be done by means of a more general formula, which we find as follows. Take a polynomial \(\varphi(x)\) in the variable \(x\), of degree \(\lambda-1\), whose coefficients may be arbitrary constants, and form the product of \(\lambda\) factors
\[\prod\limits_{0}^{\lambda-1}{}_{r} \varphi(x+k(\alpha^{r}-1))=\Phi(x, k). \tag{1.}\]
As a function of \(k\), this product is a polynomial of degree \(\lambda(\lambda-1)\), with the property that all terms containing \(k^{\lambda}\) or higher powers of \(k\) are multiples of \(\lambda^2\). This is easy to see: each single \(k\) occurs with a factor \(\alpha^{r}-1\), and hence with a factor \(\varrho\), so \(k^{n}\) necessarily occurs with the factor \(\varrho^{n}\), in place of which we can also take \(\lambda\varrho^{n-\lambda+1}\) when \(n>\lambda-1\). Thus every term containing \(k^{n}\) is divisible by \(\lambda\varrho\) when \(n>\lambda-1\); and since the expanded product does not contain the root \(\alpha\), its term carrying \(k^{n}\) cannot be divisible by \(\lambda\varrho\) without being divisible by \(\lambda^2\). In examining the expression \(\Phi(x, k)\) for the modulus \(\lambda^2\), we can therefore disregard all terms containing \(k^{\lambda}\) or higher powers of \(k\), since they are divisible by \(\lambda^2\). I now expand the logarithm \NFolio{K52}{118}\[\begin{aligned} l\varphi(x+k(\alpha^{r}-1))=l\varphi(x)+\frac{(\alpha^{r}-1)k}{1} \frac{d l\varphi(x)}{dx}+\frac{(\alpha^{r}-1)^2 k^2}{1\cdot 2} \frac{d^2 l\varphi(x)}{dx^2}+ \\ +\ldots+k^{\lambda}A, \end{aligned}\]
where \(k^{\lambda}A\) represents the remainder of the series from the \(\lambda\)th term onward. Giving \(r\) the values \(0\), \(1\), \(2\) \(\ldots\) \(\lambda-1\) and adding, with the observation that
\[(\alpha-1)^{n}+(\alpha^2-1)^{n}+(\alpha^3-1)^{n}+\ldots+(\alpha^{\lambda-1}-1)^{n}=(-1)^{n}\lambda\]
holds for all values of \(n\) less than \(\lambda\), we have
\[\EqKey{en-eq-1437-2}\begin{aligned} l\Phi(x, k)=\lambda\left\{l\varphi(x)-\frac{k}{1} \frac{d l\varphi(x)}{dx}+\frac{k^2}{1\cdot 2} \frac{d^2 l\varphi(x)}{dx^2}-\ldots+\right. \\ \left.+\frac{k^{\lambda-1}}{1\cdot 2\cdot \ldots(\lambda-1)} \frac{d^{\lambda-1} l\varphi(x)}{dx^{\lambda-1}}\right\}+k^{\lambda}B \end{aligned}. \tag{2.}\]
Now expand the logarithm of \(\varphi(x+k(e^{v}-1))\) in a series in powers of \(k\) and take its \(\lambda-1\)st derivative with respect to \(v\) at the particular value \(v=0\). This gives
\[\begin{aligned} \frac{d_0^{\lambda-1} l\varphi(x+k(e^{v}-1))}{dv^{\lambda-1}}=\frac{k}{1} \frac{d l\varphi(x)}{dx}+\frac{(2^{\lambda-1}-2\cdot 1^{\lambda-1})k^2}{1\cdot 2} \frac{d^2 l\varphi(x)}{dx^2}+ \\ \frac{(3^{\lambda-1}-3\cdot 2^{\lambda-1}+3\cdot 1^{\lambda-1})k^3}{1\cdot 2\cdot 3} \frac{d^3 l\varphi(x)}{dx^3}+\ldots \end{aligned},\]
a finite series with only \(\lambda-1\) terms. The numerical coefficients, which are the \(\lambda-1\)st derivatives of \((e^{v}-1)^{n}\) at \(v=0\), are alternately congruent to \(+1\) and \(-1\) for the modulus \(\lambda\), so we have
\[\EqKey{en-eq-1437-3}\begin{aligned} \frac{d_0^{\lambda-1} l\varphi(x+k(e^{v}-1))}{dv^{\lambda-1}}=\frac{k}{1} \frac{d l\varphi(x)}{dx}-\frac{k^2}{1\cdot 2} \frac{d^2 l\varphi(x)}{dx^2}+ \\ +\ldots-\frac{k^{\lambda-1}}{1\cdot 2\cdot \ldots(\lambda-1)} \frac{d^{\lambda-1} l\varphi(x)}{dx^{\lambda-1}}+\lambda P, \end{aligned} \tag{3.}\]
where \(P\) is a polynomial in \(k\) of degree \(\lambda-1\) whose numerical coefficients, insofar as they are fractions, have no \(\lambda\) in their denominators. Comparing the two expressions \Go{en-eq-1437-2}{(2.)} and \Go{en-eq-1437-3}{(3.)} gives
\[l\Phi(x, k)=\lambda l\varphi(x)-\lambda \frac{d_0^{\lambda-1} l\varphi(x+k(e^{v}-1))}{dv^{\lambda-1}}+\lambda^2 P+k^{\lambda}B.\]
If we now take exponentials and expand, omitting the terms containing \(\lambda^2\) and those containing \(k^{\lambda}\) or higher powers of \(k\), we have \NFolio{K52}{119}\[\Phi(x, k)\equiv\varphi(x)^{\lambda}\left(1-\lambda \frac{d_0^{\lambda-1} l\varphi(x+k(e^{v}-1))}{dv^{\lambda-1}}\right), \mo{\lambda^2}, \tag{4.}\]
and hence for \(k=x\):
\[\varphi(x) \varphi(x\alpha) \ldots \varphi(x\alpha^{\lambda-1})\equiv\varphi(x)^{\lambda}\left(1-\lambda\frac{d_0^{\lambda-1} l\varphi(x e^{v})}{dv^{\lambda-1}}\right), \mo{\lambda^2}. \tag{5.}\]
If the coefficients of \(\varphi(x)\) are integers whose sum is not divisible by \(\lambda\), then by setting \(x=1\) and dividing by \(\varphi(1)\) we have
\[N\varphi(\alpha)\equiv\varphi(1)^{\lambda-1}\left(1-\lambda \frac{d_0^{\lambda-1} l\varphi(e^{v})}{dv^{\lambda-1}}\right), \mo{\lambda^2}, \tag{6.}\]
for every complex number in \(\alpha\) that does not contain the factor \(\varrho\). Since \(\varphi(1)^{\lambda-1}\equiv 1, \mo{\lambda}\), it further follows that
\[\EqKey{en-eq-1437-7}\frac{1-N\varphi(\alpha)}{\lambda}\equiv\frac{d_0^{\lambda-1} l\varphi(e^{v})}{dv^{\lambda-1}}-\frac{\varphi(1)^{\lambda-1}-1}{\lambda}, \mo{\lambda}, \tag{7.}\]
which gives the desired expression for the character denoted above by \(C_{\lambda-1}\) in terms of the derivative of the logarithm.

Now let \(F(w)\) be an actual complex number in \(w\), and let \(F(\alpha)\) be its norm, which is not to be divisible by \(\varrho\), so that if we put
\[F(w)=A+A_1 w+A_2 w^2+\ldots+A_{\lambda-1} w^{\lambda-1},\]
we have
\[A+A_1+A_2+\ldots+A_{\lambda-1}\text{ not }\equiv 0, \mo{\varrho}.\]
Let \(a\), \(a_1\), \(a_2\) \(\ldots\) \(a_{\lambda-1}\) be the non-complex integers to which the complex coefficients \(A\), \(A_1\), \(A_2\), \(\ldots\) \(A_{\lambda-1}\) are congruent for the modulus \(\varrho\), and put
\[\varphi(w)=a+a_1 w+a_2 w^2+\ldots+ a_{\lambda-1} w^{\lambda-1}.\]
Then we have
\[F(w)=\varphi(w)+\varrho\psi(w),\]
where \(\psi(w)\) is some complex number in \(w\). From this equation we can infer without difficulty the congruence
\[N F(w)\equiv N\varphi(w), \mo{\lambda\varrho}. \tag{8.}\]
Now expand the norm of \(\varphi(w)\), treating \(w\) for the moment as an arbitrary indeterminate quantity \NFolio{K52}{120}in the expansion. Using \Name{Fermat}'s theorem \(a^{\lambda}\equiv a, \mo{\lambda}\), we get the following form:
\[\EqKey{en-eq-1438-9}N\varphi(w)=a+a_1 w^{\lambda}+a_2 w^{2\lambda}+\ldots+ a_{\lambda-1} w^{(\lambda-1)\lambda}+\lambda R(w^{\lambda}), \tag{9.}\]
where all terms divisible by \(\lambda\) have been collected in \(\lambda R(w^{\lambda})\). If we now denote by \(g(\alpha)\) the complex integer
\[g(\alpha)=a+a_1\alpha+a_2\alpha^2+\ldots+a_{\lambda-1}\alpha^{\lambda-1}\]
and take \(w=1\), this equation gives
\[\EqKey{en-eq-1438-10}g(1) N g(\alpha)=g(1)+\lambda R(1). \tag{10.}\]
On the other hand, if in equation \Go{en-eq-1438-9}{(9.)} we give \(w\) its value as a root of the equation \(w^{\lambda}=D(\alpha)\) and turn it into a congruence for the modulus \(\lambda\varrho\), then, since \(w^{\lambda}\equiv 1, \mo{\varrho}\), replacing \(N\varphi(w)\) by the value \(N F(w)=F(\alpha)\) to which it is congruent for the modulus \(\lambda\varrho\) gives
\[\EqKey{en-eq-1438-11}\begin{aligned} F(\alpha)\equiv a+a_1 D(\alpha)+a_2 D(\alpha)^2+\ldots+a_{\lambda-1} D(\alpha)^{\lambda-1}+ \\ +\lambda R(1), \mo{\lambda\varrho}. \end{aligned} \tag{11.}\]
By assumption the determinant has the property \(D(\alpha)\equiv 1, \mo{\varrho}\), so that for \(\alpha=1\) we have \(D(1)\equiv 1, \mo{\lambda}\); we may therefore take \(D(1)=1\). With this choice, congruence \Go{en-eq-1438-11}{(11.)} gives
\[F(1)\equiv g(1)+\lambda R(1), \mo{\lambda^2},\]
and on raising to the \(\lambda-1\)st power we have
\[F(1)^{\lambda-1}\equiv g(1)^{\lambda-1}-\lambda g(1)^{\lambda-2} R(1), \mo{\lambda^2},\]
hence
\[\frac{F(1)^{\lambda-1}-1}{\lambda}\equiv\frac{g(1)^{\lambda-1}-1}{\lambda}-g(1)^{\lambda-2} R(1), \mo{\lambda},\]
or, if we substitute the value of \(R(1)\) from equation \Go{en-eq-1438-10}{(10.)}, since \(g(1)^{\lambda-1}\equiv 1, \mo{\lambda}\):
\[\frac{F(1)^{\lambda-1}-1}{\lambda}\equiv\frac{g(1)^{\lambda-1}-1}{\lambda}+\frac{1-N g(\alpha)}{\lambda}, \mo{\lambda}.\]
By congruence \Go{en-eq-1437-7}{(7.)} we get from this
\[\frac{F(1)^{\lambda-1}-1}{\lambda}\equiv\frac{d_0^{\lambda-1} l g(e^{v})}{dv^{\lambda-1}}, \mo{\lambda},\]
and since by the same congruence \Go{en-eq-1437-7}{(7.)} \NFolio{K52}{121}\[C_{\lambda-1}\equiv\frac{1-N F(\alpha)}{\lambda}\equiv\frac{d_0^{\lambda-1} l F(e^{v})}{dv^{\lambda-1}}-\frac{F(1)^{\lambda-1}-1}{\lambda}, \mo{\lambda},\]
we finally have
\[C_{\lambda-1}\equiv\frac{d_0^{\lambda-1} l F(e^{v})}{dv^{\lambda-1}}-\frac{d_0^{\lambda-1} l g(e^{v})}{dv^{\lambda-1}}. \tag{12.}\]

I now also denote those derivatives of the logarithm of \(F(e^{v})\) that do not occur as characters by \(C\) with the corresponding index, so that
\[C_n\equiv\frac{d_0^{n} l F(e^{v})}{dv^{n}}, \mo{\lambda}\]
for all values \(n=1\), \(2\), \(3\), \(\ldots\) \(\lambda-2\). I also denote the derivatives of the logarithm of the determinant \(D(\alpha)\) by the letter \(D\) with the corresponding index, so that
\[D_n\equiv\frac{d_0^{n} l D(e^{v})}{dv^{n}}, \mo{\lambda}\]
for all values \(n=1\), \(2\), \(3\), \(\ldots\) \(\lambda-2\), and
\[D_{\lambda-1}\equiv\frac{1-N D(\alpha)}{\lambda}, \mo{\lambda},\]
which, by congruence \Go{en-eq-1437-7}{(7.)}, since \(D(1)=1\), gives
\[D_{\lambda-1}\equiv\frac{d_0^{\lambda-1} l D(e^{v})}{dv^{\lambda-1}}, \mo{\lambda}.\]

I now use the familiar formulas of differential calculus that show how to find the derivatives of a function of a function. Let \(y\) be a function of \(x\), and \(x\) a function of \(v\). Then we have
\[\EqKey{en-eq-1440-13}\begin{aligned} \frac{dy}{dv}&=\frac{dx}{dv} \frac{dy}{dx} \\ \frac{d^2 y}{dv^2}&=\frac{d^2 x}{dv^2} \frac{dy}{dx}+\left(\frac{dx}{dv}\right)^2 \frac{d^2 y}{dx^2} \\ \frac{d^3 y}{dv^3}&=\frac{d^3 x}{dv^3} \frac{dy}{dx}+3\frac{dx}{dv} \frac{d^2 x}{dv^2} \frac{d^2 y}{dx^2}+\left(\frac{dx}{dv}\right)^3 \frac{d^3 y}{dx^3} \end{aligned}, \tag{13.}\]
and in general
\[\frac{d^{n} y}{dv^{n}}=V_1 \frac{dy}{dx}+V_2 \frac{d^2 y}{dx^2}+V_3 \frac{d^3 y}{dx^3}+\ldots+V_n \frac{d^{n} y}{dx^{n}}.\]
\NFolio{K52}{122}The quantities \(V_1\), \(V_2\), \(\ldots\) \(V_n\) can be found combinatorially by known rules for each value of \(n\). These rules also show what matters here: when \(n=\lambda\) is a prime, the expressions \(V_2\), \(V_3\), \(\ldots\) \(V_{\lambda-1}\) have the numerical factor \(\lambda\) in all their terms. Note also that for \(n=\lambda\) we have \(V_1=\frac{d^{\lambda} x}{dv^{\lambda}}\) and \(V_{\lambda}=\left(\frac{dx}{dv}\right)^{\lambda}\).

I now put \(y=l F(e^{v})\) and \(x=l D(e^{v})\). Then \(y\) is indeed a function of \(x\) if we use the expression from congruence \Go{en-eq-1438-11}{(11.)}:
\[F(\alpha)\equiv a+a_1 D(\alpha)+a_2 D(\alpha)^2+\ldots+a_{\lambda-1} D(\alpha)^{\lambda-1}, \mo{\lambda}.\]
For these values of \(y\) and \(x\), equations \Go{en-eq-1440-13}{(13.)} give the following when we set \(v=0\) after differentiating and also put, for brevity,
\[\frac{d_0^{n} l g(e^{v})}{dv^{n}}=g_n\]
for \(n=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\):
\[\EqKey{en-eq-1441-14}\begin{aligned} C_1&\equiv D_1 g_1 \\ C_2&\equiv D_2 g_1+D_1^2 g_2 \\ C_3&\equiv D_3 g_1+3 D_1 D_2 g_2+D_1^3 g_3 \\ \vdots& \\ C_{\lambda-1}+g_{\lambda-1}&\equiv D_{\lambda-1} g_1+V_2 g_2+V_3 g_3+\ldots+D_1^{\lambda-1} g_{\lambda-1}. \end{aligned}\tag{14.}\]
The condition imposed above, that \(D(\alpha)-1\) contain the factor \(\varrho\) once but no more than once, implies that \(D(e^{v})=1+(1-e^{v})\psi(e^{v})\), where \(\psi(e^{v})\) is not congruent to zero at \(v=0\). Clearly, then, \(D_1=\frac{d_0 l D(e^{v})}{dv}\) is not congruent to zero for the modulus \(\lambda\), and consequently \(D_1^{\lambda-1}\equiv 1, \mo{\lambda}\). By this congruence the quantity \(g_{\lambda-1}\) drops out of the last congruence on its own, and we have \(\lambda-1\) congruences from which to eliminate the \(\lambda-2\) quantities \(g_1\), \(g_2\), \(g_3\) \(\ldots\) \(g_{\lambda-2}\) to get the desired congruence among the quantities \(C_1\), \(C_2\), \(C_3\) \(\ldots\) \(C_{\lambda-1}\).

This elimination is most easily carried out as follows. In the general formula \Go{en-eq-1440-13}{(13.)} put
\[y=\int l F(e^{v}) \frac{dx}{dv}\cdot dv, \quad x=l D(e^{v}).\]
\NFolio{K52}{123}Then for \(n=\lambda\) and \(v=0\) we have
\[\begin{aligned} \frac{d_0^{\lambda-1}\left(l F(e^{v}) \frac{d l D(e^{v})}{dv}\right)}{dv^{\lambda-1}}=V_1 l F(1)+V_2 g_1+V_3 g_2+\ldots+ \\ +V_{\lambda} g_{\lambda-1}. \end{aligned} \tag{15.}\]
Now expand the same derivative by the familiar formula for differentiating a product of two factors. Using the notation established above for the derivatives of \(l F(e^{v})\) and \(l D(e^{v})\), we get for \(v=0\):
\[\begin{aligned} \frac{d_0^{\lambda-1}\left(l F(e^{v}) \frac{d l D(e^{v})}{dv}\right)}{dv^{\lambda-1}}=\frac{d_0^{\lambda} l D(e^{v})}{dv^{\lambda}} l F(1)+\frac{\lambda-1}{1} D_{\lambda-1} C_1+ \\ +\frac{(\lambda-1)(\lambda-2)}{1\cdot 2} D_{\lambda-2} C_2+\ldots+D_1(C_{\lambda-1}+g_{\lambda-1}). \end{aligned} \tag{16.}\]
Compare these two expressions, bearing in mind that
\[V_1=\frac{d_0^{\lambda} l D(e^{v})}{dv^{\lambda}}, \quad V_{\lambda}=D_1^{\lambda}\]
and that \(V_2\), \(V_3\), \(\ldots\) \(V_{\lambda-1}\) all contain the factor \(\lambda\). On omitting the multiples of \(\lambda\), we have the following congruence:
\[\EqKey{en-eq-1442-17}D_{\lambda-1} C_1-D_{\lambda-2} C_2+D_{\lambda-3} C_3-\ldots-D_1 C_{\lambda-1}\equiv 0, \mo{\lambda}, \tag{17.}\]
which is the one we were looking for.

It remains to show that this congruence also gives the only condition that these quantities \(C_1\), \(C_2\), \(\ldots\) \(C_{\lambda-1}\) must satisfy for there to be an actual number \(F(w)\) whose norm \(F(\alpha)\) has any given values of the quantities \(C_1\), \(C_2\), \(\ldots\) \(C_{\lambda-1}\).

If in the first \(\lambda-2\) congruences in \Go{en-eq-1441-14}{(14.)} we take the \(\lambda-2\) quantities \(C_1\), \(C_2\), \(\ldots\) \(C_{\lambda-2}\) as given, the congruences determine the \(\lambda-2\) quantities \(g_1\), \(g_2\), \(\ldots\) \(g_{\lambda-2}\) completely, since \(D_1\) is not congruent to zero. These quantities \(g_1\), \(g_2\), \(\ldots\) \(g_{\lambda-2}\) in turn determine the numbers \(a\), \(a_1\), \(a_2\), \(\ldots\) \(a_{\lambda-1}\) as follows. If \(u\) is any function of \(v\), we have the following equations between the derivatives of \(u\) and those of its logarithm: \NFolio{K52}{124}\[\begin{aligned} \frac{du}{dv}&=u\frac{d l u}{dv} \\ \frac{d^2 u}{dv^2}&=\frac{du}{dv} \frac{d l u}{dv}+u \frac{d^2 l u}{dv^2} \\ \frac{d^3 u}{dv^3}&=\frac{d^2 u}{dv^2} \frac{d l u}{dv}+2 \frac{du}{dv} \frac{d^2 l u}{dv^2}+u \frac{d^3 l u}{dv^3} \\ &\text{u. s. w.} \end{aligned}. \tag{18.}\]
Now take \(u=g(e^{v})\) and put \(v=0\) after differentiating. Using \(g_1\), \(g_2\), \(\ldots\) \(g_{\lambda-1}\) for the derivatives of the logarithm of \(g(e^{v})\), and putting in addition, for brevity,
\[\frac{d_0^{n} g(e^{v})}{dv^{n}}=b_n,\]
we have the following equations:
\[\begin{aligned} b_1&=b_0 g_1 \\ b_2&=b_1 g_1+b_0 g_2 \\ b_3&=b_2 g_1+2 b_1 g_2+b_0 g_3 \\ \vdots&\quad \vdots \\ b_{\lambda-2}&=b_{\lambda-3} g_1+\frac{\lambda-3}{1} b_{\lambda-4} g_2+\frac{(\lambda-3)(\lambda-4)}{1\cdot 2} b_{\lambda-5} g_3+\ldots \\ &\quad +b_0 g_{\lambda-2}. \end{aligned} \tag{19.}\]
By means of these equations, which we need only take as congruences for the modulus \(\lambda\), we can now, if \(g_1\), \(g_2\), \(\ldots\) \(g_{\lambda-2}\) are given, completely determine the quantities \(b_1\), \(b_2\), \(\ldots\) \(b_{\lambda-2}\), while the value of \(b_0\) remains undetermined. Finally, from the expression for \(g(\alpha)\),
\[g(e^{v})=a+a_1 e^{v}+a_2 e^{2v}+\ldots+a_{\lambda-1} e^{(\lambda-1)v},\]
we have the congruences
\[\begin{array}{rcrrrr} b_0-a&\equiv&a_1+&a_2+&a_3+\ldots+&a_{\lambda-1} \\ b_1&\equiv&1 a_1+&2 a_2+&3 a_3+\ldots+&(\lambda-1) a_{\lambda-1} \\ b_2&\equiv&1^2 a_1+&2^2 a_2+&3^2 a_3+\ldots+&(\lambda-1)^2 a_{\lambda-1} \\ \vdots& &\vdots& & & \\ b_{\lambda-2}&\equiv&1^{\lambda-2} a_1+&2^{\lambda-2} a_2+&3^{\lambda-2} a_3+\ldots+&(\lambda-1)^{\lambda-2} a_{\lambda-1}. \end{array} \tag{20.}\]
Since the determinant of this system is not divisible by \(\lambda\), these congruences let us determine the numbers \(a_1\), \(a_2\), \(\ldots\) \(a_{\lambda-1}\) from the given \(b_1\), \(b_2\), \(\ldots\) \(b_{\lambda-2}\), \NFolio{K52}{125}while \(a\) remains undetermined along with \(b_0\). Thus for any given values of \(C_1\), \(C_2\), \(C_3\) \(\ldots\) \(C_{\lambda-2}\) there are always corresponding values of the numbers \(a\), \(a_1\), \(a_2\), \(\ldots\) \(a_{\lambda-1}\), and hence also corresponding values of \(A\), \(A_1\), \(A_2\) \(\ldots\) \(A_{\lambda-1}\), which are determined only by the requirement that they be congruent to the numbers \(a\), \(a_1\), \(a_2\), \(\ldots\) \(a_{\lambda-1}\) for the modulus \(\varrho\). There are therefore actual complex numbers
\[F(w)=A+A_1 w+A_2 w^2+\ldots+A_{\lambda-1} w^{\lambda-1}\]
to which the quantities \(C_1\), \(C_2\), \(\ldots\) \(C_{\lambda-2}\) belong, for any values we may assign them; and if the last of these quantities \(C_{\lambda-1}\) is determined from the others by congruence \Go{en-eq-1442-17}{(17.)}, it too belongs to the complex number \(F(w)\). The result of this whole investigation is contained in the following theorem:

\LineKey{en-eq-1445-I}(I.) \Sp{If a complex number \(F(\alpha)\) is the norm of an actual complex number in \(w\) with determinant \(D(\alpha)\), it must satisfy the congruence}
\[D_{\lambda-1} C_1-D_{\lambda-2} C_2+D_{\lambda-3} C_3-\ldots-D_1 C_{\lambda-1}\equiv 0, \mo{\lambda},\]
\Sp{in which}
\[C_n=\frac{d_0^{n} l F(e^{v})}{dv^{n}}, \quad D_n=\frac{d_0^{n} l D(e^{v})}{dv^{n}}\]
\Sp{for \(n=1\), \(2\), \(3\), \(\ldots\)\(\lambda-2\) and}
\[C_{\lambda-1}=\frac{1-N F(\alpha)}{\lambda}, \quad D_{\lambda-1}=\frac{1-N D(\alpha)}{\lambda};\]
\Sp{and if the numerical values of the quantities \(C_1\), \(C_2\), \(C_3\), \(\ldots\) \(C_{\lambda-1}\) are given arbitrarily, subject only to the condition that they satisfy this congruence, we can always give an actual complex number \(F(w)\) with determinant \(D(\alpha)\) whose norm \(F(\alpha)\) has these given numerical values of the quantities \(C_1\), \(C_2\), \(C_3\), \(\ldots\) \(C_{\lambda-1}\).}

Congruence \Go{en-eq-1442-17}{(17.)}, which is of great importance for the theory of complex numbers in \(w\) and is particularly notable because the norm \(F(\alpha)\) and the determinant \(D(\alpha)\) occur in it quite symmetrically, can also be put in another very simple form. I will derive it here with the help of a theorem I proved in my paper \Sp{über die Ergänzungssätze zu den allgemeinen Reciprocitätsgesetzen}, \NFolio{K52}{126}\Name{Crelle}'s Journal, vol. 44. I proved there, on p. \Go{en-f-K40-144}{144}, the following formula:
\[\operatorname{Ind.} \varphi(\alpha)\equiv\operatorname{Ind.} \varphi_1(\alpha)+\sum\limits_{1}^{\mu-1}{}_{n} \frac{d_0^{2n} l\varphi(e^{v})}{dv^{2n}}\cdot\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}, \mo{\lambda},\]
in which \(\varphi(\alpha)\) is an arbitrary complex number subject only to the condition that it be congruent to a non-complex number different from zero for the modulus \(\varrho^2\), and \(\varphi_1(\alpha)\) represents the same number as \(\varphi(\alpha)\), but taken in primary form. The index notation Ind., with respect to the prime \(f(\alpha)\), is defined by the equation
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\alpha^{\operatorname{Ind.} \varphi(\alpha)}.\]
For the present purpose we must also free the complex number \(\varphi(\alpha)\) from the one restriction imposed on it, namely that it be congruent to a non-complex number for the modulus \(\varrho^2\). We do this by multiplying it by an arbitrary power of \(\alpha\). We have
\[\operatorname{Ind.} (\alpha^{k} \varphi(\alpha))\equiv\operatorname{Ind.} \varphi(\alpha)+k \operatorname{Ind.} (\alpha),\]
and also
\[\frac{d_0 l(e^{vk} \varphi(e^{v}))}{dv}\equiv k, \quad \frac{d_0^{2n} l(e^{vk} \varphi(e^{v}))}{dv^{2n}}\equiv\frac{d_0^{2n} l\varphi(e^{v})}{dv^{2n}}.\]
Since by the definition of the Legendre symbol or of the index we have
\[\operatorname{Ind.} (\alpha)\equiv\frac{N f(\alpha)-1}{\lambda},\]
writing simply \(\varphi(\alpha)\) in place of \(\alpha^{k} \varphi(\alpha)\) gives
\[\begin{aligned} \operatorname{Ind.} \varphi(\alpha)\equiv\operatorname{Ind.} \varphi_1(\alpha)-\frac{d_0 l\varphi(e^{v})}{dv} \left(\frac{1-N f(\alpha)}{\lambda}\right)+ \\ +\sum\limits_{1}^{\mu-1}{}_{n} \frac{d_0^{2n} l\varphi(e^{v})}{dv^{2n}} \frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}, \end{aligned} \tag{21.}\]
in which \(\varphi(\alpha)\) is any arbitrary complex number (not divisible by \(\varrho\)), and \(\varphi_1(\alpha)\) is the same number in primary form.

We now generalize the Legendre symbol so that it also applies to composite moduli, by defining it so that if \(\psi(\alpha)=E(\alpha) f(\alpha)^{m} f_1(\alpha)^{m_1} f_2(\alpha)^{m_2} \ldots\), where \(E(\alpha)\) denotes a unit, then \NFolio{K52}{127}\[\left(\frac{\varphi(\alpha)}{\psi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)^{m} \left(\frac{\varphi(\alpha)}{f_1(\alpha)}\right)^{m_1} \left(\frac{\varphi(\alpha)}{f_2(\alpha)}\right)^{m_2} \ldots.\]
We generalize the index notation Ind. accordingly, so that for the composite number \(\psi(\alpha)\) it too is defined by the equation
\[\left(\frac{\varphi(\alpha)}{\psi(\alpha)}\right)=\alpha^{\operatorname{Ind.} \varphi(\alpha)}.\]
Noting that for the stated value of \(\psi(\alpha)\) we have
\[\begin{aligned} \frac{d_0^{n} l\psi(e^{v})}{dv^{n}}\equiv m \frac{d_0^{n} l f(e^{v})}{dv^{n}}+m_1 \frac{d_0^{n} l f_1(e^{v})}{dv^{n}}+\ldots \\ \frac{1-N\psi(\alpha)}{\lambda}\equiv m \frac{1-N f(\alpha)}{\lambda}+m_1 \frac{1-N f_1(\alpha)}{\lambda}+\ldots \end{aligned},\]
we get the more general congruence, valid for any numbers \(\varphi(\alpha)\) and \(\psi(\alpha)\) not divisible by \(\varrho\):
\[\EqKey{en-eq-1447-22}\begin{aligned} \operatorname{Ind.} \varphi(\alpha)\equiv\operatorname{Ind.} \varphi_1(\alpha)-\frac{d_0 l\varphi(e^{v})}{dv}\cdot\frac{1-N\psi(\alpha)}{\lambda}+ \\ +\sum\limits_{1}^{\mu-1}{}_{n} \frac{d_0^{2n} l\varphi(e^{v})}{dv^{2n}}\cdot\frac{d_0^{\lambda-2n} l\psi(e^{v})}{dv^{\lambda-2n}}. \end{aligned} \tag{22.}\]
It can also be written as
\[\EqKey{en-eq-1447-23}\left(\frac{\varphi(\alpha)}{\psi(\alpha)}\right)=\left(\frac{\varphi_1(\alpha)}{\psi(\alpha)}\right) \alpha^{\Sigma}, \tag{23.}\]
where
\[\begin{aligned} \Sigma\equiv-\frac{d_0 l\varphi(e^{v})}{dv}\cdot\frac{1-N\psi(\alpha)}{\lambda}+ \\ +\sum\limits_{1}^{\mu-1}{}_{n} \frac{d_0^{2n} l\varphi(e^{v})}{dv^{2n}}\cdot\frac{d_0^{\lambda-2n} l\psi(e^{v})}{dv^{\lambda-2n}}, \mo{\lambda}. \end{aligned}\]

This formula also gives a new expression for the index of an arbitrary unit \(E(\alpha)\). For if we take \(\varphi_1(\alpha)=1\) in it, then \(\varphi(\alpha)\) is any unit \(E(\alpha)\), and we have
\[\EqKey{en-eq-1448-24}\begin{aligned} \operatorname{Ind.} E(\alpha)\equiv-\frac{d_0 l E(e^{v})}{dv}\cdot\frac{1-N\psi(\alpha)}{\lambda}+ \\ +\sum\limits_{1}^{\mu-1}{}_{n} \frac{d_0^{2n} l E(e^{v})}{dv^{2n}}\cdot\frac{d_0^{\lambda-2n} l\psi(e^{v})}{dv^{\lambda-2n}}, \end{aligned} \tag{24.}\]
or, what amounts to the same thing: \NFolio{K52}{128}\[\EqKey{en-eq-1448-25}\left(\frac{E(\alpha)}{\psi(\alpha)}\right)=\alpha^{\frac{-d_0 l E(e^{v})}{dv}\cdot\frac{1-N\psi(\alpha)}{\lambda}+\sum\limits_{1}^{\mu-1}{}_{n} \frac{d_0^{2n} l E(e^{v})}{dv^{2n}}\cdot\frac{d_0^{\lambda-2n} l\psi(e^{v})}{dv^{\lambda-2n}}}. \tag{25.}\]

To apply formula \Go{en-eq-1447-22}{(22.)} to the transformation of congruence \Go{en-eq-1442-17}{(17.)}, I first take \(\varphi(\alpha)=F(\alpha)\), \(\psi(\alpha)=D(\alpha)\), and put \(F(\alpha)=E(\alpha) F_1(\alpha)\), where \(F_1(\alpha)\) is to be primary and \(E(\alpha)\) is a unit. For these numbers \(F(\alpha)\) and \(D(\alpha)\), congruence \Go{en-eq-1447-22}{(22.)} gives, in the notation introduced for the derivatives of the logarithms of the complex numbers in question:
\[\operatorname{ind.} E(\alpha)\equiv-C_1 D_{\lambda-1}+C_2 D_{\lambda-2}+C_4 D_{\lambda-4}+\ldots+C_{\lambda-3} D_3, \tag{26.}\]
where the index notation ind. refers to the modulus \(D(\alpha)\). If we now put \(\varphi(\alpha)=D(\alpha)\), \(\psi(\alpha)=F(\alpha)\) and \(D(\alpha)=\varepsilon(\alpha) D_1(\alpha)\) in formula \Go{en-eq-1447-22}{(22.)}, where \(D_1(\alpha)\) is to be primary and \(\varepsilon(\alpha)\) is the unit that must be taken out of \(D(\alpha)\) to make it primary, we have
\[\operatorname{Ind.} \varepsilon(\alpha)\equiv-D_1 C_{\lambda-1}+D_2 C_{\lambda-2}+D_4 C_{\lambda-4}+\ldots+D_{\lambda-3} C_3, \tag{27.}\]
where the index Ind. refers to the modulus \(F(\alpha)\). Finally, comparing the two expressions for \(\operatorname{ind.} E(\alpha)\) and \(\operatorname{Ind.} \varepsilon(\alpha)\) with congruence \Go{en-eq-1442-17}{(17.)}, we have the desired transformation of that congruence, namely:
\[\operatorname{ind.} E(\alpha)\equiv\operatorname{Ind.} \varepsilon(\alpha), \mo{\lambda}, \tag{28.}\]
which in Legendre symbols is expressed as
\[\EqKey{en-eq-1449-29}\left(\frac{E(\alpha)}{D(\alpha)}\right)=\left(\frac{\varepsilon(\alpha)}{F(\alpha)}\right). \tag{29.}\]
This result can now be stated in full as follows:

(II.) \Sp{The congruence that every complex number \(F(\alpha)\) must satisfy if it can be represented as the norm of an actual complex number in \(w\) with determinant \(D(\alpha)\), namely}
\[D_{\lambda-1} C_1-D_{\lambda-2} C_2+D_{\lambda-3} C_3-\ldots-D_1 C_{\lambda-1}\equiv 0, \mo{\lambda},\]
\Sp{is equivalent to the equation}
\[\left(\frac{E(\alpha)}{D(\alpha)}\right)=\left(\frac{\varepsilon(\alpha)}{F(\alpha)}\right),\]
\Sp{in which \(E(\alpha)\) and \(\varepsilon(\alpha)\) denote the units determined by the equations}
\[F(\alpha)=E(\alpha) F_1(\alpha), \quad D(\alpha)=\varepsilon(\alpha) D_1(\alpha),\]
\Sp{in which \(F_1(\alpha)\) and \(D_1(\alpha)\) are primary.}

\NFolio{K52}{129}\Head{\SecMark{28-s15}{§ 15. Theorems on the Exact Number of Genera That Actually Exist for the Ideal Numbers in z}§ 15.\NL Theorems on the Exact Number of Genera That Actually Exist for the Ideal Numbers in \(z\).}
In the investigations that follow, we will encounter a particular kind of complex prime in \(\alpha\) that gives rise to exceptions in some general theorems, or at least requires separate treatment: the complex primes with the special property that all units are \(\lambda\)th power residues for them. If \(\psi(\alpha)\) is a complex prime of this particular kind, the expression given in \Go{en-eq-1448-24}{(24.)} of \Go{en-28-s14}{§ 14} for the index of an arbitrary unit shows that for this prime the expressions
\[\frac{d_0^3 l\psi(e^{v})}{dv^3}, \frac{d_0^5 l\psi(e^{v})}{dv^5}, \ldots \frac{d_0^{\lambda-2} l\psi(e^{v})}{dv^{\lambda-2}}, \frac{1-N\psi(\alpha)}{\lambda}\]
must each be congruent to zero for the modulus \(\lambda\); and conversely, if these expressions are all congruent to zero, every unit \(E(\alpha)\) is a \(\lambda\)th power residue for \(\psi(\alpha)\). It is on the basis of this behavior toward the units, then, that I distinguish two kinds of complex primes. I call those complex primes in \(\alpha\) with the special property that all units in \(\alpha\) are \(\lambda\)th power residues for them \Sp{complex primes of the second kind}, and those without this special property \Sp{complex primes of the first kind}.

In the theory of quadratic residues, where we are dealing only with ordinary integers, the primes of the form \(4n+3\) correspond to those called primes of the first kind here, whereas the primes of the form \(4n+1\) correspond to those called primes of the second kind. For in that theory there are just the two units \(+1\) and \(-1\), and both are quadratic residues for primes of the form \(4n+1\), whereas \(-1\) is a non-residue for primes of the form \(4n+3\).

I now apply theorem \Go{en-eq-1445-I}{(I.)} of the preceding section to finding the exact number of genera of ideal numbers in \(z\), \NFolio{K52}{130}first in the case in which the determinant \(D(\alpha)\) contains only \Sp{one} prime factor. If the quantities called characters,
\[C_3, C_5, C_7, \ldots C_{\lambda-2}, C_{\lambda-1},\]
each of which can take the values \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\) for the modulus \(\lambda\), are given arbitrarily, then, since the quantities \(C_1\), \(C_2\), \(C_4\), \(\ldots\) \(C_{\lambda-3}\) are still at our disposal, we can in general choose them so as to satisfy the congruence
\[D_{\lambda-1} C_1-D_{\lambda-2} C_2+D_{\lambda-3} C_3-\ldots-D_1 C_{\lambda-1}\equiv 0, \mo{\lambda}.\]
The only special case in which this is not possible is when none of the quantities \(C_1\), \(C_2\), \(C_4\), \(\ldots\) \(C_{\lambda-3}\) occurs in the congruence, that is, only when the determinant \(D(\alpha)\) is such that the quantities
\[D_3, D_5, D_7, \ldots D_{\lambda-2}, D_{\lambda-1}\]
are each congruent to zero. In this case the stated characters of an ideal number in \(z\) that can be represented as an actual complex number in \(w\) can no longer take arbitrary values, but only values satisfying the congruence
\[D_{\lambda-3} C_3+D_{\lambda-5} C_5+\ldots+D_2 C_{\lambda-2}-D_1 C_{\lambda-1}\equiv 0, \mo{\lambda}. \tag{1.}\]
But for all other determinants \(D(\alpha)\), which do not have this special property, we can always, no matter how the characters \(C_3\), \(C_5\), \(\ldots\) \(C_{\lambda-2}\), \(C_{\lambda-1}\) are given, find actual complex numbers in \(w\) that, when considered as ideal numbers in \(z\), have these given characters. Since the number of these individual characters is \(\mu=\frac{\lambda-1}{2}\), and each can take the \(\lambda\) values \(0\), \(1\), \(2\) \(\ldots\) \(\lambda-1\), the number of all their combinations of values is \(\lambda^{\mu}\). Thus \(\lambda^{\mu}\) genera actually exist, since for each we can give ideal numbers it contains. Further, by theorem \Go{en-eq-1432-IV}{(IV.)} of \Go{en-28-s13}{§ 13}, in the present case, where the determinant contains no more than \Sp{one} prime factor, no more than \(\lambda^{\mu}\) genera exist. It follows that the character denoted by \(K\) is completely determined by the characters \(C_3\), \(C_5\), \(\ldots\) \(C_{\lambda-1}\), so that all ideal numbers in \(z\) with the same values of these characters must also have the same value of the character \(K\). The exceptional case in which \(D_3\), \(D_5\), \(\ldots\) \(D_{\lambda-1}\) are all congruent to zero, \NFolio{K52}{131}\(\mo{\lambda}\), occurs always and only when the single prime contained in the determinant \(D(\alpha)\) is a complex prime of the second kind, since these conditions agree exactly with those given above for primes of the second kind. We therefore have the following two theorems:

\LineKey{en-eq-1455-I}(I.) \Sp{If the determinant contains only one prime factor, and that factor is a prime of the first kind, then the number of genera of ideal numbers in \(z\) that actually exist is exactly \(\lambda^{\mu}\), hence exactly the \(\lambda\)th part of all assignable total characters, and the character \(K\) is completely determined by the characters \(C_3\), \(C_5\), \(\ldots\) \(C_{\lambda-1}\).}

\LineKey{en-eq-1456-II}(II.) \Sp{Under the same assumption, every genus that actually exists contains ideal numbers in \(z\) that can be represented as actual complex numbers in \(w\).}

We must now also examine the case in which the determinant contains two distinct prime factors, to see how far we can fill all the \(\lambda^{\mu+1}\) genera still possible by theorem \Go{en-eq-1432-IV}{(IV.)} of \Go{en-28-s13}{§ 13} with ideal numbers in \(z\) that can be represented as actual complex numbers in \(u\), \(u_1\), and thus show that in this case the number of genera that actually exist is exactly \(\lambda^{\mu+1}\). In the notation introduced in \Go{en-28-s9}{§ 9}, let
\[\EqKey{en-eq-1457-2}\begin{gathered} u^{\lambda}=e(\alpha) f(\alpha)^{m}, \quad u_1^{\lambda}=e_1(\alpha) f_1(\alpha)^{m_1} \\ D(\alpha)=u^{\lambda} u_1^{\lambda}, \quad w=u u_1 \\ F(u, u_1)=\sum\limits_{0}^{\lambda-1}{}_{k} A_k u^{|k-n|} u_1^{|k-n_1|} \end{gathered}, \tag{2.}\]
where \(|k-n|\) and \(|k-n_1|\) denote the least non-negative residues of \(k-n\) and \(k-n_1\) for the modulus \(\lambda\). Let also
\[\begin{gathered} u^{n} u_1^{n_1} F(u, u_1)=F'(w) \\ N F'(w)=F'(\alpha), \quad N F(u, u_1)=F(\alpha), \\ e(\alpha) f(\alpha)^{m}=d(\alpha), \quad e_1(\alpha) f_1(\alpha)^{m_1}=\delta(\alpha). \end{gathered} \tag{3.}\]
\NFolio{K52}{132}Then
\[\EqKey{en-eq-1457-4}F'(\alpha)=d(\alpha)^{n} \delta(\alpha)^{n_1} F(\alpha). \tag{4.}\]

Since \(F'(w)\) is an actual complex number in \(w\) whose norm does not contain the factor \(\varrho\), the congruence of theorem \Go{en-eq-1445-I}{(I.)} of \Go{en-28-s14}{§ 14} holds for it:
\[\EqKey{en-eq-1458-5}D_{\lambda-1} C_1'-D_{\lambda-2} C_2'+D_{\lambda-3} C_3'-\ldots-D_1 C_{\lambda-1}'\equiv 0, \mo{\lambda}, \tag{5.}\]
in which we have put
\[C_k'=\frac{d_0^{k} l F'(e^{v})}{dv^{k}}, \quad C_{\lambda-1}'=\frac{1-N F'(\alpha)}{\lambda}.\]
Denoting the derivatives of the logarithms for the complex numbers \(d(\alpha)\) and \(\delta(\alpha)\) accordingly by
\[\begin{gathered} d_k=\frac{d_0^{k} l d(e^{v})}{dv^{k}}, \quad d_{\lambda-1}=\frac{1-N d(\alpha)}{\lambda}, \\ \delta_k=\frac{d_0^{k} l\delta(e^{v})}{dv^{k}}, \quad \delta_{\lambda-1}=\frac{1-N\delta(\alpha)}{\lambda}, \end{gathered}\]
we have by equation \Go{en-eq-1457-4}{(4.)}
\[C_k'\equiv n d_k+n_1\delta_k+C_k, \mo{\lambda}, \tag{6.}\]
and by the equation \(D(\alpha)=d(\alpha) \delta(\alpha)\)
\[D_k\equiv d_k+\delta_k, \mo{\lambda}, \tag{7.}\]
for all values \(k=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\). Substituting these expressions into congruence \Go{en-eq-1458-5}{(5.)} and using summation signs for simplicity, we have
\[\sum\limits_{1}^{\lambda-1}{}_{k} (-1)^{k} (d_{\lambda-k}+\delta_{\lambda-k}) (C_k+n d_k+n_1\delta_k)\equiv 0, \mo{\lambda}, \tag{8.}\]
and on carrying out the multiplication under the summation sign:
\[\begin{aligned} \sum (-1)^{k} (d_{\lambda-k}+\delta_{\lambda-k}) C_k+n\sum (-1)^{k} d_{\lambda-k} d_k+n\sum (-1)^{k} \delta_{\lambda-k} d_k \\ +n_1\sum (-1)^{k} d_{\lambda-k} \delta_k+n_1\sum (-1)^{k} \delta_{\lambda-k} \delta_k\equiv 0, \mo{\lambda}. \end{aligned}\]
The second and fifth sums vanish on their own, since in them terms equally far from the beginning and the end are equal and have opposite signs. The fourth sum equals the third with the opposite sign, as we see at once by putting \(\lambda-k\) for \(k\) in it. We therefore have the following congruence, \NFolio{K52}{133}which all complex numbers \(F(\alpha)\) representable as norms of actual complex numbers in \(u\), \(u_1\) must satisfy:
\[\EqKey{en-eq-1458-9}\sum (-1)^{k} (d_{\lambda-k}+\delta_{\lambda-k}) C_k+(n-n_1) \sum (-1)^{k} \delta_{\lambda-k} d_k\equiv 0, \mo{\lambda}. \tag{9.}\]
To put this congruence in a form that is easier to take in, I introduce the following abbreviations for expressions that will also recur several times below:
\[\EqKey{en-eq-1458-10}\begin{aligned} mS&\equiv-d_{\lambda-1} C_1+d_{\lambda-2} C_2+d_{\lambda-4} C_4+\ldots+d_3 C_{\lambda-3}, \\ m_1 S_1&\equiv-\delta_{\lambda-1} C_1+\delta_{\lambda-2} C_2+\delta_{\lambda-4} C_4+\ldots+\delta_3 C_{\lambda-3}, \\ ms&\equiv-d_{\lambda-1} \delta_1+d_{\lambda-2} \delta_2+d_{\lambda-4} \delta_4+\ldots+d_3 \delta_{\lambda-3}, \quad \mo{\lambda}. \\ m_1 s_1&\equiv-\delta_{\lambda-1} d_1+\delta_{\lambda-2} d_2+\delta_{\lambda-4} d_4+\ldots+\delta_3 d_{\lambda-3}, \\ T&\equiv-(d_1+\delta_1) C_{\lambda-1}+(d_2+\delta_2) C_{\lambda-2}+(d_4+\delta_4) C_{\lambda-4}+ \\ &\quad +\ldots+(d_{\lambda-3}+\delta_{\lambda-3}) C_3. \end{aligned} \tag{10.}\]
With this notation the congruence \Go{en-eq-1458-9}{(9.)} we have found takes the following form:
\[\EqKey{en-eq-1458-11}T-mS-m_1 S_1+(n-n_1) (ms-m_1 s_1)\equiv 0, \mo{\lambda}. \tag{11.}\]

Conversely, we must now show that if the values of the quantities \(C_1\), \(C_2\), \(C_3\), \(C_4\), \(\ldots\) \(C_{\lambda-1}\) and of the numbers \(n\) and \(n_1\) are given arbitrarily, subject only to this congruence \Go{en-eq-1458-11}{(11.)}, we can always find an actual complex number in \(u\), \(u_1\), \(F(u, u_1)\), to which these values belong. First, as was shown above, we can always find actual complex numbers \(F'(w)\) to which the values \(C_1'\), \(C_2'\), \(C_3'\), \(\ldots\) \(C_{\lambda-1}'\) belong, if they are given arbitrarily subject to congruence \Go{en-eq-1458-5}{(5.)}. Now if \(F'(w)\) is such a suitable number, then in general \(F'(w)+\varrho\psi(w)\) is a complex number that gives the same values of the quantities \(C_1'\), \(C_2'\), \(C_3'\), \(\ldots\) \(C_{\lambda-1}'\), where \(\psi(w)\) is entirely arbitrary; for the norm of \(F'(w)+\varrho\psi(w)\) is congruent to the norm of \(F'(w)\) for the modulus \(\lambda\varrho\). The arbitrary number \(\psi(w)\) can always be chosen so that in the complex number \(F'(w)+\varrho\psi(w)\) the first \(n\) coefficients are divisible by \(u^{\lambda}=d(\alpha)\) but the coefficient in position \(n+1\) is not divisible by \(f(\alpha)\), and the first \(n_1\) coefficients are divisible by \(u_1^{\lambda}=\delta(\alpha)\) but the coefficient in position \(n_1+1\) is not divisible by \(f_1(\alpha)\). This gives
\[F'(w)+\varrho\psi(w)=u^{n} u_1^{n_1} F(u, u_1),\]
\NFolio{K52}{134}and congruence \Go{en-eq-1458-5}{(5.)} passes into congruence \Go{en-eq-1458-11}{(11.)}, which therefore gives the necessary and sufficient condition for there to be actual complex numbers \(F(u, u_1)\) to which given values of \(C_1\), \(C_2\), \(C_3\), \(\ldots\) \(C_{\lambda-1}\), \(n\) and \(n_1\) belong.

I now also bring in one of the two characters denoted by \(K\) and \(K_1\) that occur in the present case, where the determinant contains the two distinct prime factors \(f(\alpha)\) and \(f_1(\alpha)\). The character \(K\) is defined by the equation
\[\EqKey{en-eq-1460-12}\left(\frac{F_1(\alpha)}{f(\alpha)}\right)=\alpha^{K}, \tag{12.}\]
in which \(F_1(\alpha)\) denotes the complex number \(F(\alpha)=N F(u, u_1)\) in its primary form. For the characters apply to the norms of the ideal numbers in \(z\), and it was stipulated that these norms are always to be taken in primary form. Thus in determining the character \(K\), we are not to take the norm of the ideal number in \(z\) in the usually non-primary form in which we get it as the norm of the actual number \(F(u, u_1)\), but must put it into primary form.

In the form given in \Go{en-eq-1457-2}{(2.)} for the complex number \(F(u, u_1)\), the term in position \(n+1\), \(A_n u_1^{|n-n_1|}\), is the only one that does not contain \(u\). It follows that in the norm \(N F(u, u_1)\) the term \(A_n^{\lambda} u_1^{|n-n_1|\lambda}\) must be the only one that does not contain \(u^{\lambda}\). We therefore have the congruence
\[F(\alpha)\equiv A_n^{\lambda} \delta(\alpha)^{|n-n_1|}, \mo{d(\alpha)},\]
which gives the equation
\[\left(\frac{F(\alpha)}{d(\alpha)}\right)=\left(\frac{\delta(\alpha)}{d(\alpha)}\right)^{n-n_1}. \tag{13.}\]
Now since \(d(\alpha)=e(\alpha) f(\alpha)^{m}\), we can also put equation \Go{en-eq-1460-12}{(12.)} in the following form:
\[\left(\frac{F_1(\alpha)}{d(\alpha)}\right)=\alpha^{mK}. \tag{14.}\]
Then, relating the Legendre symbols in these two equations for the non-primary \(F(\alpha)\) and the corresponding primary \(F_1(\alpha)\) by formula \Go{en-eq-1447-23}{(23.)} of \Go{en-28-s14}{§ 14}, we have
\[\left(\frac{\delta(\alpha)}{d(\alpha)}\right)^{n-n_1}=\alpha^{mK-d_{\lambda-1} C_1+d_{\lambda-2} C_2+d_{\lambda-4} C_4+\ldots+d_3 C_{\lambda-3}},\]
\NFolio{K52}{135}or, using the abbreviation given in \Go{en-eq-1458-10}{(10.)}:
\[\EqKey{en-eq-1461-15}\left(\frac{\delta(\alpha)}{d(\alpha)}\right)^{n-n_1}=\alpha^{mK+mS}. \tag{15.}\]
I now take the prime \(f_1(\alpha)\) contained in \(\delta(\alpha)\) in primary form, so that \(f_1(\alpha)^{m_1}\) is primary as well. Using formula \Go{en-eq-1447-23}{(23.)} of \Go{en-28-s14}{§ 14} again, I express the Legendre symbol in equation \Go{en-eq-1461-15}{(15.)} for the non-primary \(\delta(\alpha)\) in terms of the corresponding symbol for the primary number \(f_1(\alpha)^{m_1}\) that belongs to it. Thus
\[\left(\frac{\delta(\alpha)}{d(\alpha)}\right)=\left(\frac{f_1(\alpha)}{d(\alpha)}\right)^{m_1} \alpha^{-d_{\lambda-1} \delta_1+d_{\lambda-2} \delta_2+d_{\lambda-4} \delta_4+\ldots+d_3 \delta_{\lambda-3}},\]
or, using the abbreviation given in \Go{en-eq-1458-10}{(10.)}:
\[\EqKey{en-eq-1461-16}\left(\frac{\delta(\alpha)}{d(\alpha)}\right)=\left(\frac{f_1(\alpha)}{d(\alpha)}\right)^{m_1} \alpha^{ms}. \tag{16.}\]
Since \(d(\alpha)=e(\alpha) f(\alpha)^{m}\), we have
\[\left(\frac{f_1(\alpha)}{d(\alpha)}\right)=\left(\frac{f_1(\alpha)}{f(\alpha)}\right)^{m},\]
and if we put
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\alpha^{i},\]
equations \Go{en-eq-1461-15}{(15.)} and \Go{en-eq-1461-16}{(16.)} give the congruence
\[\EqKey{en-eq-1461-17}K+S\equiv(n-n_1) (m_1 i+s), \mo{\lambda}. \tag{17.}\]

With the two congruences \Go{en-eq-1458-11}{(11.)} and \Go{en-eq-1461-17}{(17.)} we can now settle the question completely: can we find, for each of the \(\lambda^{\mu+1}\) combinations of values that the characters \(C_3\), \(C_5\), \(\ldots\) \(C_{\lambda-1}\) and \(K\) can take, an ideal number in \(z\) that can be represented as an actual complex number in \(u\), \(u_1\)? For if, for all possible given values of the characters \(C_3\), \(C_5\), \(\ldots\) \(C_{\lambda-1}\) and \(K\), we can choose the values still at our disposal for the quantities \(C_1\), \(C_2\), \(C_4\), \(\ldots\) \(C_{\lambda-3}\) and the number \(n-n_1\) so as to satisfy both congruences, and only on this condition, there are actual complex numbers in \(u\), \(u_1\) for all combinations of values of these characters. Given how many quantities are still at our disposal, namely \(\mu+1\), with which to satisfy just two congruences, \NFolio{K52}{136}it is clear that in general the problem will always be solvable, and that here again only certain special values of the determinant \(D(\alpha)\) can give rise to exceptions. For the purpose of the present paper we need not discuss these exceptions one by one; it is enough to examine fully just the case in which of the two primes \(f(\alpha)\) and \(f_1(\alpha)\) contained in the determinant, one is of the first kind and the other of the second with respect to the units, and the prime of the first kind \(f_1(\alpha)\) is a non-residue for the prime of the second kind \(f(\alpha)\).

In this special case, since all units are \(\lambda\)th power residues for \(f(\alpha)\) and hence also for \(d(\alpha)\), we have
\[d_3\equiv 0, \quad d_5\equiv 0, \quad \ldots d_{\lambda-2}\equiv 0, \quad d_{\lambda-1}\equiv 0, \mo{\lambda},\]
and therefore
\[S\equiv 0\text{ and }s\equiv 0, \mo{\lambda}.\]
The two congruences \Go{en-eq-1458-11}{(11.)} and \Go{en-eq-1461-17}{(17.)} therefore take the following simpler forms:
\[\EqKey{en-eq-1463-18}\EqKey{en-eq-1463-19}\begin{array}{lr} \text{(18.)}&T-m_1 S_1-(n-n_1) m_1 s_1\equiv 0, \\ \text{(19.)}&K-(n-n_1) m_1 i\equiv 0, \end{array} \quad \mo{\lambda}.\]
Since by assumption \(f_1(\alpha)\) is a non-residue for \(f(\alpha)\), \(i\) is not \(\equiv 0, \mo{\lambda}\), and since \(m_1\) is not divisible by \(\lambda\) either, congruence \Go{en-eq-1463-19}{(19.)} can always be satisfied by choosing the number \(n-n_1\) suitably. Now in congruence \Go{en-eq-1463-18}{(18.)} the quantities still at our disposal, \(C_1\), \(C_2\), \(C_4\), \(\ldots\) \(C_{\lambda-3}\), all occur only linearly, so we can always use them to satisfy it, unless they all disappear from the congruence because the quantities multiplying them are each congruent to zero. The quantities by which they are multiplied are \(d_3+\delta_3\), \(d_5+\delta_5\), \(\ldots\) \(d_{\lambda-2}+\delta_{\lambda-2}\), \(d_{\lambda-1}+\delta_{\lambda-1}\), or, since \(d_3\), \(d_5\), \(\ldots\) \(d_{\lambda-2}\), \(d_{\lambda-1}\) are all congruent to zero, \(\delta_3\), \(\delta_5\), \(\ldots\) \(\delta_{\lambda-2}\), \(\delta_{\lambda-1}\). And since by assumption \(f_1(\alpha)\) is a prime of the first kind, these are not all congruent to zero, so congruence \Go{en-eq-1463-18}{(18.)} can always be satisfied too. Thus for each of the \(\lambda^{\mu+1}\) combinations of values that the characters \(C_3\), \(C_5\), \(\ldots\) \(C_{\lambda-1}\) and \(K\) can take, we can give corresponding ideal numbers in \(z\), and in fact ones \NFolio{K52}{137}that can be represented as actual complex numbers in \(u\), \(u_1\). There are therefore \(\lambda^{\mu+1}\) genera of ideal numbers in \(z\) that actually exist; and since by theorem \Go{en-eq-1432-IV}{(IV.)} of \Go{en-28-s13}{§ 13}, in the present case, where the determinant contains two distinct primes, no more than \(\lambda^{\mu+1}\) can actually exist, this is their exact number. We therefore have the following two theorems:

\LineKey{en-eq-1464-III}(III.) \Sp{If the determinant contains two distinct prime factors, one of the first kind \(f_1(\alpha)\) and one of the second kind \(f(\alpha)\), and if \(f_1(\alpha)\) in primary form is a non-residue for \(f(\alpha)\), then the number of genera of ideal numbers in \(z\) that actually exist is exactly \(\lambda^{\mu+1}\), hence exactly the \(\lambda\)th part of all assignable total characters, and the character \(K_1\) is completely determined by the characters \(C_3\), \(C_5\), \(\ldots\) \(C_{\lambda-1}\) and \(K\).}

\LineKey{en-eq-1465-IV}(IV.) \Sp{Under the same assumptions, every genus that actually exists contains ideal numbers in \(z\) that can be represented as actual complex numbers in \(u\), \(u_1\).}

\Head{\SecMark{28-s16}{§ 16. General Determination of the Exact Number of Genera That Actually Exist for the Ideal Numbers in z}§ 16.\NL General Determination of the Exact Number of Genera That Actually Exist for the Ideal Numbers in \(z\).}
The question of the true number of genera of ideal numbers in \(z\) that actually exist, in particular for the determinants that give rise to exceptions in the theorems of the preceding section, cannot be settled completely by the means used there, namely by using ideal numbers in \(z\) that can be represented as actual complex numbers in \(w\) or in \(u\), \(u_1\), \(u_2\) \(\ldots\). For with certain determinants there really are genera to which no ideal number in \(z\) belongs that can be represented as an actual number in \(w\) or in \(u\), \(u_1\), \(u_2\) \(\ldots\). Even in these cases the true number of genera that actually exist is always exactly the \(\lambda\)th part of all assignable total characters, but the method by which I established the truth of this theorem requires, for its \NFolio{K52}{138}proof, the laws of reciprocity themselves. Nevertheless, I will carry this investigation far enough here for the proof of the laws of reciprocity given later to complete it, chiefly because the principal theorem on which this method rests will also be used in proving the laws of reciprocity. The theorem now to be proved is the following:

\LineKey{en-eq-1468-I}(I.) \Sp{If \(F(\alpha)\), \(F_1(\alpha)\), \(F_2(\alpha)\) \(\ldots\) \(F_{n-1}(\alpha)\) are actual complex numbers satisfying the single condition that the product}
\[F(\alpha)^{m} F_1(\alpha)^{m_1} F_2(\alpha)^{m_2} \ldots F_{n-1}(\alpha)^{m_{n-1}},\]
\Sp{for integer values of the exponents \(m\), \(m_1\), \(m_2\) \(\ldots\) \(m_{n-1}\), can be a \(\lambda\)th power only if these exponents are all congruent to zero for the modulus \(\lambda\), then there are always infinitely many distinct primes \(\varphi(\alpha)\) with respect to which the indices of the complex numbers \(F(\alpha)\), \(F_1(\alpha)\), \(\ldots\) \(F_{n-1}(\alpha)\) are proportional to arbitrarily given numbers for the modulus \(\lambda\).}

To prove this theorem, I use Mr. \Name{Dirichlet}'s method of proving that every arithmetic progression whose terms do not all have a common factor contains infinitely many primes. I put
\[\EqKey{en-eq-1469-1}F(\alpha)^{b} F_1(\alpha)^{b_1} F_2(\alpha)^{b_2} \ldots F_{n-1}(\alpha)^{b_{n-1}}=D(\alpha) \tag{1.}\]
and form the infinite product
\[\prod \left(1-\frac{\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)^{k}}{(N\varphi(\alpha))^{s}}\right)^{-1}=L_k, \tag{2.}\]
in which the product sign \(\prod\) ranges over all the infinitely many distinct primes \(\varphi(\alpha)\), excluding those contained in \(\varrho D(\alpha)\). This product was already used in \Go{en-28-s6}{§ 6} in the investigation of the class number of ideal complex numbers in \(w\).

Expanding the logarithm of \(L_k\) gives: \NFolio{K52}{139}\[\EqKey{en-eq-1470-3}\begin{aligned} \operatorname{log.} L_k=\sum \frac{\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)^{k}}{(N\varphi(\alpha))^{s}}+\frac{1}{2} \sum \frac{\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)^{2k}}{(N\varphi(\alpha))^{2s}}+ \\ +\frac{1}{3} \sum \frac{\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)^{3k}}{(N\varphi(\alpha))^{3s}}+\ldots \end{aligned}, \tag{3.}\]
where the summation signs refer to all distinct primes \(\varphi(\alpha)\) not contained in \(D(\alpha)\). Except for the first, all these sums have the property that at \(s=1\) they take only finite, definite values, even when \(D(\alpha)\) is a \(\lambda\)th power, in which case \(\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)\) always has the value one. For only squares or cubes or higher powers of non-complex primes occur in the denominators of the fractions making up the sums, and each occurs only \(\lambda\) times, since there are no more than \(\lambda\) conjugate primes \(\varphi(\alpha)\) with the same norm. If, then, \(G(s)\) denotes an arbitrary single-valued function of \(s\) that is continuous within the limits \(s=1\) and \(s=\infty\) and retains a finite, definite value at \(s=1\) as well, equation \Go{en-eq-1470-3}{(3.)} can be written more simply as follows:
\[\EqKey{en-eq-1470-4}\operatorname{log.} L_k=\sum \frac{\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)^{k}}{(N\varphi(\alpha))^{s}}+G(s). \tag{4.}\]

Now, for brevity, let the following expression formed from the numbers \(b\), \(b_1\), \(b_2\), \(\ldots\) \(b_{n-1}\) contained in \(D(\alpha)\) and from \(n\) other numbers \(c\), \(c_1\), \(c_2\), \(\ldots\) \(c_{n-1}\), namely
\[bc+b_1 c_1+b_2 c_2+\ldots+ b_{n-1} c_{n-1}, \tag{5.}\]
be denoted by \(C\). If we multiply equation \Go{en-eq-1470-4}{(4.)} by \(\alpha^{-C}\) and then sum for all values \(b=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\), \(b_1=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\), etc., we see first, since
\[\begin{aligned} \alpha^{-C} \left(\frac{D(\alpha)}{\varphi(\alpha)}\right)^{k}=\alpha^{-bc} \left(\frac{F(\alpha)}{\varphi(\alpha)}\right)^{bk}\cdot\alpha^{-b_1 c_1} \left(\frac{F_1(\alpha)}{\varphi(\alpha)}\right)^{b_1 k} \ldots \\ \ldots \alpha^{-b_{n-1} c_{n-1}} \left(\frac{F_{n-1}(\alpha)}{\varphi(\alpha)}\right)^{b_{n-1} k}, \end{aligned}\]
that the sum of this expression over the stated values of the numbers \(b\), \(b_1\), \(b_2\), \NFolio{K52}{140}\(\ldots\) \(b_{n-1}\) is always zero unless all of
\[\EqKey{en-eq-1471-6}\left(\frac{F(\alpha)}{\varphi(\alpha)}\right)^{k}=\alpha^{c}, \quad \left(\frac{F_1(\alpha)}{\varphi(\alpha)}\right)^{k}=\alpha^{c_1} \ldots \left(\frac{F_{n-1}(\alpha)}{\varphi(\alpha)}\right)^{k}=\alpha^{c_{n-1}} \tag{6.}\]
hold at once, but that if these equations do hold at once, the sum is \(\lambda^{n}\). This follows immediately from the fact that the Legendre symbols are only powers of \(\alpha\) and that \(1+\alpha^{r}+\alpha^{2r}+\ldots+\alpha^{(\lambda-1)r}\) is zero when \(r\) is not divisible by \(\lambda\), but is \(\lambda\) when \(r\) is divisible by \(\lambda\). We therefore have
\[S\alpha^{-C} \operatorname{log.} L_k=\lambda^{n}\sum \frac{1}{(N\varphi(\alpha))^{s}}+G(s), \tag{7.}\]
where the summation sign \(S\) refers to all values of the numbers \(b=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\), \(b_1=0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\), etc., contained in \(C\) and \(L_k\), while the summation sign \(\sum\) refers to all primes \(\varphi(\alpha)\) that satisfy the conditions given in \Go{en-eq-1471-6}{(6.)}, and \(G(s)\) is a function of \(s\) of the same kind as the one denoted by the same symbol above. Finally, I give the undetermined number \(k\) the values \(1\), \(2\), \(3\) \(\ldots\) \(\lambda-1\) and add. This gives
\[S\alpha^{-C} \operatorname{log.} (L_1 L_2 L_3 \ldots L_{\lambda-1})=\lambda^{n}\sum \frac{1}{(N\varphi(\alpha))^{s}}+G(s), \tag{8.}\]
where the summation sign \(\sum\) extends over all complex primes \(\varphi(\alpha)\) that satisfy the conditions \Go{en-eq-1471-6}{(6.)} for some value among \(k=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\).

As was shown in \Go{en-28-s6}{§ 6}, the product \(L_1 L_2 L_3 \ldots L_{\lambda-1}\) at \(s=1\) is a factor of the class number of all ideal numbers in \(w\) with determinant \(D(\alpha)\) of the value given in \Go{en-eq-1469-1}{(1.)}. This product is therefore always finite at \(s=1\) as long as \(D(\alpha)\) satisfies the sole condition imposed in deriving that class number, namely that the determinant is not a perfect \(\lambda\)th power; if it were one, there could be no question of complex numbers in \(w\) at all. By the hypothesis of the theorem, however, \(D(\alpha)\) is never a \(\lambda\)th power unless the exponents \(b\), \(b_1\), \(b_2\), \(\ldots\) \(b_{n-1}\) are each congruent to zero for the modulus \(\lambda\). Hence the one term of the sum \(S\) for which \(b=0\), \(b_1=0\), \(b_2=0\), \(\ldots\)\(b_{n-1}=0\) is the only one that need not retain a finite value at \(s=1\). If we now move all \NFolio{K52}{141}the terms of this sum that are known to retain finite values at \(s=1\) to the other side of the equation and combine them there with the parts denoted by \(G(s)\), then, since the infinite product \(L_k\) for \(D(\alpha)=1\) is the same as \(L_0\), we have
\[(\lambda-1) \operatorname{log.} L_0=\lambda^{n}\sum \frac{1}{(N\varphi(\alpha))^{s}}+G(s). \tag{9.}\]
Now let \(s\) decrease to the limit \(s=1\). Then \(L_0\) grows without bound, as was shown in \Go{en-28-s6}{§ 6}, but \(G(s)\) remains finite. The sum \(\sum\) over the primes \(\varphi(\alpha)\) must therefore grow without bound, so there must be infinitely many primes \(\varphi(\alpha)\) that satisfy the conditions in \Go{en-eq-1471-6}{(6.)} for certain values among \(k=1\), \(2\), \(3\), \(\ldots\) \(\lambda-1\). Using the indices with respect to the prime \(\varphi(\alpha)\) as modulus in place of the Legendre symbols, we put these conditions in the form
\[k\operatorname{Ind.} F(\alpha)\equiv c, \quad k\operatorname{Ind.} F_1(\alpha)\equiv c_1, \ldots k\operatorname{Ind.} F_{n-1}(\alpha)\equiv c_{n-1}, \mon{\lambda}. \tag{10.}\]
Thus the indices of the complex numbers \(F(\alpha)\), \(F_1(\alpha)\) \(\ldots\) \(F_{n-1}(\alpha)\) are proportional to the arbitrarily given numbers \(c\), \(c_1\), \(\ldots\) \(c_{n-1}\) for the modulus \(\lambda\), which was to be proved.

To apply the theorem just proved to the question of the true number of genera of ideal numbers in \(z\) that actually exist, I take as the numbers \(F(\alpha)\), \(F_1(\alpha)\), \(F_2(\alpha)\) \(\ldots\) \(F_{n-1}(\alpha)\) the following \(\mu+r\) numbers:
\[\EqKey{en-eq-1473-11}\alpha,E_1(\alpha), E_2(\alpha), \ldots E_{\mu-1}(\alpha), f(\alpha)^{m}, f_1(\alpha)^{m_1}, \ldots f_{r-1}(\alpha)^{m_{r-1}}, \tag{11.}\]
where \(E_n(\alpha)\) denotes the following composite cyclotomic unit:
\[E_n(\alpha)=e(\alpha)e(\alpha^{\gamma})^{\gamma^{-2n}} e(\alpha^{\gamma^{2}})^{\gamma^{-4n}} \ldots e(\alpha^{\gamma^{\mu-1}})^{\gamma^{-2(\mu-1)n}}. \tag{12.}\]
For this unit I proved in the paper on the supplementary theorems to the general laws of reciprocity that its index with respect to the prime \(\varphi(\alpha)\) has the following value:
\[\EqKey{en-eq-1473-13}\operatorname{Ind.} E_n(\alpha)\equiv (-1)^{n}(\gamma^{2n}-1)\frac{B_n}{4n} \frac{d_0^{\lambda-2n}l\varphi(e^{v})}{dv^{\lambda-2n}}, \mo{\lambda}, \tag{13.}\]
where \(B_n\) is the \(n\)th Bernoulli number and \(\gamma\), which occurs in \(E_n(\alpha)\), is the primitive root of the prime \(\lambda\). Here, further, \(f(\alpha)\), \(f_1(\alpha)\), \(\ldots\) \(f_{r-1}(\alpha)\) are distinct \NFolio{K52}{142}primes, all to be taken in primary form, and the exponents \(m\), \(m_1\), \(\ldots\) \(m_{r-1}\) are such that these powers become actual if the complex numbers themselves are ideal. These \(\mu+r\) actual complex numbers satisfy the condition stated in the theorem, that a product of powers of them cannot be a \(\lambda\)th power unless the exponents of the powers are each divisible by \(\lambda\). For if the product
\[\begin{gathered}\alpha^{b} E_1(\alpha)^{b_1} E_2(\alpha)^{b_2} \ldots E_{\mu-1}(\alpha)^{b_{\mu-1}} f(\alpha)^{b_{\mu}m} f_1(\alpha)^{b_{\mu+1}m_1} \ldots \\ \ldots f_{r-1}(\alpha)^{b_{\mu+r-1}m_{r-1}}\end{gathered} \tag{14.}\]
is to be a \(\lambda\)th power, then first, since \(f(\alpha)\), \(f_1(\alpha)\), \(\ldots\) \(f_{r-1}(\alpha)\) are distinct primes, \(b_{\mu}\), \(b_{\mu+1}\), \(\ldots\) \(b_{\mu+r-1}\) must all be multiples of \(\lambda\), since \(m\), \(m_1\) \(\ldots\) \(m_{r-1}\) are not divisible by \(\lambda\). Further, \(b\) must be a multiple of \(\lambda\), since the \(\lambda\)th power of an actual complex number in \(\alpha\) is necessarily congruent to a non-complex number for the modulus \(\lambda\), whereas if \(b\) is not divisible by \(\lambda\), this product cannot itself be congruent to a non-complex number even for the modulus \(\varrho^{2}\). It therefore remains only to show that the product
\[E_1(\alpha)^{b_1} E_2(\alpha)^{b_2} \ldots E_{\mu-1}(\alpha)^{b_{\mu-1}}\]
likewise cannot be a \(\lambda\)th power unless \(b_1\), \(b_2\), \(\ldots\) \(b_{\mu-1}\) are all divisible by \(\lambda\). This is most easily shown with the help of the expression for the logarithm of the unit \(E_n(\alpha)\) given on p. \Go{en-f-K40-139}{139} of the paper just cited, according to which
\[\begin{gathered}l\left(\frac{E_n(\alpha)}{E_n(1)}\right)\equiv -(-1)^{n}(\gamma^{2n}-1)\frac{B_n}{4n}\chi_{2n}(\alpha), \mo{\lambda}, \\ \chi_{2n}(\alpha)=\alpha+\gamma^{-2n}\alpha^{\gamma}+\gamma^{-4n}\alpha^{\gamma^{2}}+\ldots+\gamma^{-2(\lambda-2)n}\alpha^{\gamma^{\lambda-2}}.\end{gathered} \tag{15.}\]
By this expression, the logarithm of the above product is congruent to
\[-b_1\beta_1\chi_2(\alpha)-b_2\beta_2\chi_4(\alpha)-\ldots-b_{\mu-1}\beta_{\mu-1}\chi_{2\mu-2}(\alpha) \tag{16.}\]
for the modulus \(\lambda\), where for brevity \NFolio{K52}{143}we have put
\[(-1)^{n}(\gamma^{2n}-1)\frac{B_n}{4n}=\beta_n.\]
This expression for the logarithm of the product must be congruent to zero if the product is a \(\lambda\)th power, and this can happen only if the terms are each congruent to zero, so that \(b_1\beta_1\equiv 0\), \(b_2\beta_2\equiv 0\), \(\ldots\)\(b_{\mu-1}\beta_{\mu-1}\equiv 0\). And since none of the numbers \(\beta_1\), \(\beta_2\), \(\ldots\) \(\beta_{\mu-1}\) is divisible by \(\lambda\), the numbers \(b_1\), \(b_2\), \(\ldots\) \(b_{\mu-1}\) must all be divisible by \(\lambda\).

Since the complex numbers chosen in \Go{en-eq-1473-11}{(11.)} satisfy the conditions of theorem \Go{en-eq-1468-I}{(I.)}, it follows that there are infinitely many primes \(\varphi(\alpha)\) for which
\[\begin{gathered}k\operatorname{Ind.} (\alpha)\equiv -C_{\lambda-1}, \quad k\operatorname{Ind.} E_1(\alpha)\equiv \beta_1 C_{\lambda-2}, \quad k\operatorname{Ind.} E_2(\alpha)\equiv \beta_2 C_{\lambda-4} \\ \ldots k\operatorname{Ind.} E_{\mu-1}(\alpha)\equiv \beta_{\mu-1}C_3, \quad k\operatorname{Ind.} f(\alpha)^{m}\equiv mK, \\ \ldots k\operatorname{Ind.} f_{r-1}(\alpha)^{m_{r-1}}\equiv m_{r-1}K_{r-1}\end{gathered}, \tag{17.}\]
for any given values of the numbers \(C_{\lambda-1}\), \(C_{\lambda-2}\), \(C_{\lambda-4}\) \(\ldots\) \(C_3\), \(K\), \(K_1\), \(\ldots\) \(K_{r-1}\). Using the expression given in \Go{en-eq-1473-13}{(13.)} for the index of the unit \(E_n(\alpha)\), and using the Legendre symbol, we can also write these congruences as follows:
\[\begin{gathered}k\frac{1-N\varphi(\alpha)}{\lambda}\equiv C_{\lambda-1}, \quad k\frac{d_0^{\lambda-2}l\varphi(e^{v})}{dv^{\lambda-2}}\equiv C_{\lambda-2}, \\ k\frac{d_0^{\lambda-4}l\varphi(e^{v})}{dv^{\lambda-4}}\equiv C_{\lambda-4} \ldots \quad k\frac{d_0^{3}l\varphi(e^{v})}{dv^{3}}\equiv C_3, \\ \left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{k}\equiv \alpha^{K} \ldots \left(\frac{f_{r-1}(\alpha)}{\varphi(\alpha)}\right)^{k}\equiv \alpha^{K_{r-1}}.\end{gathered} \tag{18.}\]

We must now introduce the condition that the prime \(\varphi(\alpha)\) be the norm of an ideal prime \(\varphi(z)\) with determinant
\[D(\alpha)=\varepsilon(\alpha)f(\alpha)^{m} f_1(\alpha)^{m_1} \ldots f_{r-1}(\alpha)^{m_{r-1}}.\]
This condition is that \(\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=1\). If we put, for brevity,
\[\frac{d_0^{n}l\varepsilon(e^{v})}{dv^{n}}=\varepsilon_n,\]
\NFolio{K52}{144}then first, by the formula given in \Go{en-eq-1448-25}{(25.)} of \Go{en-28-s14}{§ 14}, we have
\[\left(\frac{\varepsilon(\alpha)}{\varphi(\alpha)}\right)^{k}=\alpha^{-\varepsilon_1 C_{\lambda-1}+\varepsilon_2 C_{\lambda-2}+\varepsilon_4 C_{\lambda-4}+\ldots+\varepsilon_{\lambda-3}C_3}.\]
The condition \(\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=1\) therefore gives
\[\EqKey{en-eq-1475-19}\begin{gathered}-\varepsilon_1 C_{\lambda-1}+\varepsilon_2 C_{\lambda-2}+\varepsilon_4 C_{\lambda-4}+\ldots+\varepsilon_{\lambda-3}C_3+mK+m_1K_1 \\ +\ldots+m_{r-1}K_{r-1}\equiv 0, \mo{\lambda}.\end{gathered} \tag{19.}\]
By this congruence, one of the \(\mu+r\) quantities \(C_{\lambda-1}\), \(C_{\lambda-2}\), \(\ldots\) \(C_3\), \(K\), \(K_1\), \(\ldots\) \(K_{r-1}\), which may be taken to be the last, \(K_{r-1}\), is determined by the remaining \(\mu+r-1\), each of which can take all the values \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\). Thus in all there are \(\lambda^{\mu+r-1}\) combinations of values of the quantities \(C_{\lambda-1}\), \(C_{\lambda-2}\), \(\ldots\) \(C_3\), \(K\), \(K_1\), \(\ldots\) \(K_{r-1}\) for which \(\varphi(\alpha)\) is the norm of an ideal number \(\varphi(z)\).

Now if, as will be proved below, the law of reciprocity
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\]
holds between any two primary complex primes \(f(\alpha)\) and \(\varphi(\alpha)\), we can accordingly use, in place of
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right), \left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right), \ldots \left(\frac{f_{r-1}(\alpha)}{\varphi(\alpha)}\right),\]
the expressions
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right), \left(\frac{\varphi(\alpha)}{f_1(\alpha)}\right), \ldots\left(\frac{\varphi(\alpha)}{f_{r-1}(\alpha)}\right),\]
and write the congruences as follows:
\[\begin{gathered}\frac{1-N\varphi(\alpha)^{k}}{\lambda}\equiv C_{\lambda-1}, \quad \frac{d_0^{\lambda-2}l\varphi(e^{v})^{k}}{dv^{\lambda-2}}\equiv C_{\lambda-2}, \quad \frac{d_0^{\lambda-4}l\varphi(e^{v})^{k}}{dv^{\lambda-4}}\equiv C_{\lambda-4} \ldots \\ \frac{d_0^{3}l\varphi(e^{v})^{k}}{dv^{3}}\equiv C_3, \quad \left(\frac{\varphi(\alpha)^{k}}{f(\alpha)}\right)=\alpha^{K}, \ldots \left(\frac{\varphi(\alpha)^{k}}{f_{r-1}(\alpha)}\right)=\alpha^{K_{r-1}}.\end{gathered} \tag{20.}\]
The ideal number \(\varphi(z)^{k}\), whose norm is \(\varphi(\alpha)^{k}\), is thus one with the characters \(C_{\lambda-1}\), \(C_{\lambda-2}\), \(C_{\lambda-4}\), \(\ldots\) \(C_3\), \(K\), \(K_1\), \(\ldots\) \(K_{r-1}\), which are subject to the single condition \Go{en-eq-1475-19}{(19.)}. However the values of these characters are chosen, as long as they satisfy the condition given in congruence \Go{en-eq-1475-19}{(19.)}, there are always ideal numbers \NFolio{K52}{145}\(\varphi(z)^{k}\) to which these characters belong. The number of assignable total characters, which is \(\lambda^{\mu+r}\) because each of the \(\mu+r\) characters can take the \(\lambda\) values \(0\), \(1\), \(2\), \(\ldots\) \(\lambda-1\), is restricted by congruence \Go{en-eq-1475-19}{(19.)} to exactly its \(\lambda\)th part. But these \(\lambda^{\mu+r-1}\) total characters give just as many genera that actually exist, since ideal numbers in \(z\) belong to each of them.

This proves, on the assumption that the law of reciprocity \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\) holds between any two primary complex primes \(f(\alpha)\) and \(\varphi(\alpha)\), the theorem:

\LineKey{en-eq-1478-II}(II.) \Sp{The number of genera of ideal numbers in \(z\) that actually exist is exactly the \(\lambda\)th part of all assignable total characters.}

\Head{\SecMark{28-s17}{§ 17. Proof of the General Laws of Reciprocity}§ 17.\NL Proof of the General Laws of Reciprocity.}
The proof of the general laws of reciprocity between any two complex primes in \(\alpha\) rests on the theory of complex numbers in \(z\) developed above, and in particular on the division of the ideal numbers of this theory into genera. In this proof we must distinguish the complex primes in \(\alpha\) for which all units are \(\lambda\)th power residues, called complex primes of the second kind, from those that do not have this particular property, the complex primes of the first kind. In particular, the following three cases must be treated separately: first, when both complex primes to be compared are of the first kind; second, when one is of the first kind and the other of the second; and third, when both are of the second kind.

For the first of these three cases it is enough to use only complex numbers in \(z\) whose determinant contains at most \Sp{one} ideal prime factor. Let us then take
\[D(\alpha)=e(\alpha)f(\alpha)^{m},\]
where \(f(\alpha)\) is a complex prime of the first kind, to be taken as \Sp{primary}, \NFolio{K52}{146}\(m\) is an exponent not divisible by \(\lambda\), chosen to make \(f(\alpha)^{m}\) actual if \(f(\alpha)\) itself should be ideal, and \(e(\alpha)\) is an arbitrary unit, subject, however, to a certain restriction: \(D(\alpha)-1\) must be divisible by \(\varrho\) but not by \(\varrho^{2}\).

Under these assumptions, of the \(\mu+1\) characters \(C_3\), \(C_5\), \(\ldots\), \(C_{\lambda-1}\), and \(K\) that occur at all, the last is completely determined by the others: all ideal numbers in \(z\) that have the same values of the characters \(C_3\), \(C_5\), \(\ldots\), \(C_{\lambda-1}\) must also have the same value of the character \(K\) (Theorem \Go{en-eq-1455-I}{(I.)}, \Go{en-28-s15}{§ 15}). Further, if \(\varphi(z)\) is any ideal prime in \(z\), there is always an actual complex number in \(w\), \(F(w)\), which, considered as an ideal number in \(z\), has the same values of the characters \(C_3\), \(C_5\), \(\ldots\), \(C_{\lambda-1}\) as \(\varphi(z)\) (Theorem \Go{en-eq-1456-II}{(II.)}, \Go{en-28-s15}{§ 15}), and must therefore also have the same value of the last character \(K\) as that prime. Let the norm of the ideal prime \(\varphi(z)\) be denoted by \(\varphi(\alpha)\), where \(\varphi(\alpha)\) is primary by the general convention on the norms of ideal numbers in \(z\). If we further denote the norm of the actual complex number \(F(w)\) by \(F(\alpha)\) and write it in primary form as \(F_1(\alpha)\), we have
\[\left(\frac{F_1(\alpha)}{f(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\alpha^{K}, \tag{1.}\]
or, what amounts to the same thing by the definition of this Legendre symbol for composite moduli given in \Go{en-28-s14}{§ 14},
\[\EqKey{en-eq-1482-2}\left(\frac{F_1(\alpha)}{D(\alpha)}\right)=\alpha^{mK}. \tag{2.}\]
Now if we take
\[F(w)=A+A_1w+A_2w^{2}+\ldots+A_{\lambda-1}w^{\lambda-1}\]
and expand the norm of \(F(w)\), \(A^{\lambda}\) is the only term in this norm that does not contain \(w^{\lambda}\), so we have
\[NF(w)=F(\alpha)\equiv A^{\lambda}, \mo{D(\alpha)},\]
or, equivalently,
\[\EqKey{en-eq-1482-3}\left(\frac{F(\alpha)}{D(\alpha)}\right)=1. \tag{3.}\]
\NFolio{K52}{147}If we now use formula \Go{en-eq-1447-23}{(23.)} of \Go{en-28-s14}{§ 14} to express the Legendre symbol for the non-primary \(F(\alpha)\) in terms of the corresponding symbol for the primary \(F_1(\alpha)\), we have
\[\left(\frac{F(\alpha)}{D(\alpha)}\right)=\left(\frac{F_1(\alpha)}{D(\alpha)}\right)\alpha^{-C_1D_{\lambda-1}+C_2D_{\lambda-2}+C_4D_{\lambda-4}+\ldots+C_{\lambda-3}D_3},\]
so that by equations \Go{en-eq-1482-2}{(2.)} and \Go{en-eq-1482-3}{(3.)},
\[\EqKey{en-eq-1482-4}mK-C_1D_{\lambda-1}+C_2D_{\lambda-2}+C_4D_{\lambda-4}+\ldots+C_{\lambda-3}D_3\equiv 0, \mo{\lambda}. \tag{4.}\]
Further, the same formula \Go{en-eq-1447-23}{(23.)} of \Go{en-28-s14}{§ 14} gives us, since \(f(\alpha)^{m}\) represents the complex number \(D(\alpha)\) in its primary form,
\[\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{m}\alpha^{-D_1C_{\lambda-1}+D_2C_{\lambda-2}+D_4C_{\lambda-4}+\ldots+D_{\lambda-3}C_3}.\]
Now if we put
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\alpha^{K'}\]
and note that \(\varphi(\alpha)\), as the norm of an ideal number in \(z\) with determinant \(D(\alpha)\), must satisfy the condition
\[\EqKey{en-eq-1482-5}\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=1, \tag{5.}\]
we have
\[\EqKey{en-eq-1482-6}mK'-D_1C_{\lambda-1}+D_2C_{\lambda-2}+D_4C_{\lambda-4}+\ldots+D_{\lambda-3}C_3\equiv 0, \mo{\lambda}. \tag{6.}\]
If we now combine the two congruences \Go{en-eq-1482-4}{(4.)} and \Go{en-eq-1482-6}{(6.)} with the congruence
\[\begin{gathered}D_{\lambda-1}C_1-D_{\lambda-2}C_2+D_{\lambda-3}C_3-D_{\lambda-4}C_4+\ldots-D_1C_{\lambda-1}\equiv 0, \\ \mo{\lambda},\end{gathered} \tag{7.}\]
which must hold by Theorem \Go{en-eq-1445-I}{(I.)} of \Go{en-28-s14}{§ 14}, since \(F(\alpha)\) is the norm of the actual complex number \(F(w)\), we get
\[mK\equiv mK', \mo{\lambda},\]
and since \(m\) is not divisible by \(\lambda\),
\[K\equiv K', \mo{\lambda},\]
hence \NFolio{K52}{148}\[\EqKey{en-eq-1482-8}\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{\varphi(\alpha)}\right). \tag{8.}\]

This equation gives the law of reciprocity between the two primary primes \(f(\alpha)\) and \(\varphi(\alpha)\), the first of which is a complex prime of the first kind, while the other, \(\varphi(\alpha)\), is a prime subject to the one condition contained in equation \Go{en-eq-1482-5}{(5.)}, namely that
\[\EqKey{en-eq-1483-9}\left(\frac{e(\alpha)}{\varphi(\alpha)}\right)\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{m}=1 \tag{9.}\]
must hold.

Now if \(\varphi(\alpha)\) is also a complex prime of the first kind, so that there are units \(e(\alpha)\) for which \(\left(\frac{e(\alpha)}{\varphi(\alpha)}\right)\) is not equal to one, then whatever value \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)\) may have, we can as a rule choose the unit \(e(\alpha)\) so that condition \Go{en-eq-1483-9}{(9.)} is satisfied. It follows that in the reciprocity equation \Go{en-eq-1482-8}{(8.)} the prime \(\varphi(\alpha)\) stands for any primary prime of the first kind. In one very special case, however, an exception arises from the condition imposed on the determinant \(D(\alpha)\), that \(D(\alpha)-1\) must be divisible by \(\varrho\) but not by \(\varrho^{2}\). The primary factor of the determinant, \(f(\alpha)^{m}\), has as such the property of being congruent to a non-complex number for the modulus \(\varrho^{2}\). Further, if the unit \(e(\alpha)\) is put in the form \(\alpha^{k}\varepsilon(\alpha)\), where \(\varepsilon(\alpha)\) is a unit containing only the periods of two terms \(\alpha+\alpha^{-1}\), \(\alpha^{2}+\alpha^{-2}\), \(\ldots\), a form that can be given to any unit in \(\alpha\), then \(\varepsilon(\alpha)\) too has the property of being congruent to a non-complex number for the modulus \(\varrho^{2}\). But since \(D(\alpha)\) must not have this property, it follows that \(\alpha^{k}\) must not have it either. Now \(\alpha^{k}\equiv 1-k\varrho, \mo{\varrho^{2}}\), so \(k\) must not be divisible by \(\varrho\), or, what amounts to the same thing, \(k\) must not be zero. If the prime \(\varphi(\alpha)\) has the very special property that all the units \(\varepsilon(\alpha)\) formed from periods of two terms are \(\lambda\)th power residues for it, and if at the same time \(f(\alpha)\) is a \(\lambda\)th power residue of \(\varphi(\alpha)\), then condition \Go{en-eq-1483-9}{(9.)} cannot be satisfied, because in \(e(\alpha)=\alpha^{k}\varepsilon(\alpha)\) the number \(k\) must not be zero. But it also follows that this is the only exceptional case. It is easy, though, to infer that the reciprocity equation \Go{en-eq-1482-8}{(8.)} holds for these special primes \(\varphi(\alpha)\) as well. For this exceptional case never arises if \NFolio{K52}{149}\(f(\alpha)\) is a non-residue of \(\varphi(\alpha)\), so equation \Go{en-eq-1482-8}{(8.)} shows first that if either of the two primes of the first kind, \(f(\alpha)\) and \(\varphi(\alpha)\), is a non-residue of the other, then the other must also be a non-residue of the first. It then follows that if one is a residue of the other, the other must also be a residue of the first; for if the second were a non-residue of the first, the first would also have to be a non-residue of the second. Thus the restriction on the determinant, that \(D(\alpha)-1\) must not be divisible by \(\varrho^{2}\), creates no exception to the general validity of the law of reciprocity \Go{en-eq-1482-8}{(8.)} for any two complex primes of the first kind, and we have the result:

\LineKey{en-eq-1485-I}(I.) \Sp{If \(f(\alpha)\) and \(\varphi(\alpha)\) are two primary complex primes of the first kind, the following law of reciprocity holds between them:}
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{\varphi(\alpha)}\right).\]

Now, second, if the prime \(\varphi(\alpha)\) in equation \Go{en-eq-1482-8}{(8.)} is a complex prime of the second kind, for which all units are \(\lambda\)th power residues, then it follows from equation \Go{en-eq-1483-9}{(9.)} that \(\varphi(\alpha)\) must satisfy the condition \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=1\), and that when this condition is satisfied, the reciprocity equation \Go{en-eq-1482-8}{(8.)} holds. We thus have the following theorem:

\LineKey{en-eq-1487-II}(II.) \Sp{If a primary complex prime of the first kind, \(f(\alpha)\), is a \(\lambda\)th power residue of a primary complex prime of the second kind, \(\varphi(\alpha)\), then \(\varphi(\alpha)\) is also a \(\lambda\)th power residue of \(f(\alpha)\).}

We cannot yet infer from what precedes that the converse of this theorem is also true.

To develop the laws of reciprocity fully for the cases where one of the two primes to be compared is of the first kind and the other of the second, or both are of the second kind, I use complex numbers in \(z\) whose determinant contains two distinct prime factors \(f(\alpha)\) and \(f_1(\alpha)\), so that
\[D(\alpha)=e(\alpha)f(\alpha)^{m}\cdot e_1(\alpha)f_1(\alpha)^{m_1}.\]
Here too \(f(\alpha)\) and \(f_1(\alpha)\) are to be assumed primary, and \(m\) and \NFolio{K52}{150}\(m_1\) are to be chosen so that \(f(\alpha)^{m}\) and \(f_1(\alpha)^{m_1}\) become actual if \(f(\alpha)\) or \(f_1(\alpha)\) is ideal. Further, in keeping with the hypotheses of Theorem \Go{en-eq-1464-III}{(III)}, \Go{en-28-s15}{§ 15}, we stipulate that \(f(\alpha)\) is a prime of the second kind, but \(f_1(\alpha)\) a prime of the first kind, and that \(f_1(\alpha)\) is a non-residue of \(f(\alpha)\).

Under these assumptions, by Theorem \Go{en-eq-1464-III}{(III.)} of \Go{en-28-s15}{§ 15}, the characters \(C_3\), \(C_5\), \(\ldots\), \(C_{\lambda-1}\), \(K\), and \(K_1\) of any ideal number \(\varphi(z)\) are related in such a way that the character \(K_1\) is completely determined by the other characters. Thus all ideal numbers in \(z\) that have the same values of the characters \(C_3\), \(C_5\), \(\ldots\), \(C_{\lambda-1}\), and \(K\) must also have the same value of the character \(K_1\). For each ideal number \(\varphi(z)\) there is also an actual complex number \(F(u, u_1)\) which, considered as an ideal number in \(z\), has exactly the same values of the characters as \(\varphi(z)\). If we again take \(\varphi(z)\) to be an ideal prime, with \(\varphi(\alpha)\) its norm and therefore primary; if further \(F(\alpha)\) denotes the norm of \(F(u, u_1)\) and \(F_1(\alpha)\) is the primary form of the number \(F(\alpha)\); and if we also retain the other notation fixed in \Go{en-28-s15}{§ 15}, we have:
\[\left(\frac{F_1(\alpha)}{f(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\alpha^{K}, \tag{10.}\]
\[\left(\frac{F_1(\alpha)}{f_1(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f_1(\alpha)}\right)=\alpha^{K_1}. \tag{11.}\]
The expression for the complex number \(F(u, u_1)\) also gives, for its norm \(F(\alpha)\), besides the equation already derived in \Go{en-28-s15}{§ 15},
\[\left(\frac{F(\alpha)}{f(\alpha)}\right)=\left(\frac{\delta(\alpha)}{f(\alpha)}\right)^{n-n_1}, \tag{12.}\]
the equation
\[\left(\frac{F(\alpha)}{f_1(\alpha)}\right)=\left(\frac{d(\alpha)}{f_1(\alpha)}\right)^{n_1-n}. \tag{13.}\]
Now if, using formula \Go{en-eq-1447-23}{(23.)} of \Go{en-28-s14}{§ 14}, which we have already used several times, we express the Legendre symbols in these two equations for the non-primary numbers \(F(\alpha)\), \(\delta(\alpha)\), and \(d(\alpha)\) in terms of the corresponding symbols for the primary numbers \(F_1(\alpha)\), \(f_1(\alpha)^{m_1}\), and \(f(\alpha)^{m}\), and \NFolio{K52}{151}put
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\alpha^{i}, \quad \left(\frac{f(\alpha)}{f_1(\alpha)}\right)=\alpha^{i'},\]
we get the two congruences
\[\EqKey{en-eq-1490-14}\EqKey{en-eq-1490-15}\left.\begin{aligned}\text{(14.)}\quad & K\equiv (n-n_1)m_1i, \\ \text{(15.)}\quad & K_1+S_1\equiv (n_1-n)(mi'+s_1),\end{aligned}\right. \mo{\lambda},\]
the first of which was already derived in \Go{en-28-s15}{§ 15}.

The condition that \(\varphi(z)\) is an ideal prime factor of \(\varphi(\alpha)\) further gives
\[\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{e(\alpha)e_1(\alpha)}{\varphi(\alpha)}\right)\cdot\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{m}\cdot\left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right)^{m_1}=1.\]
And if we express the \Name{Legendre} symbol for the non-primary number \(D(\alpha)\) in terms of the corresponding symbol for the primary number \(f(\alpha)^{m}f_1(\alpha)^{m_1}\), and for brevity put
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\alpha^{K'}, \quad \left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right)=\alpha^{K_1'},\]
we get from the condition that \(D(\alpha)\) is a residue of \(\varphi(\alpha)\) the congruence
\[\EqKey{en-eq-1491-16}T+mK'+m_1K_1'\equiv 0, \mo{\lambda}. \tag{16.}\]

Finally, since \(F(\alpha)\) is the norm of the actual complex number \(F(u, u_1)\), we also have the congruence derived in \Go{en-28-s15}{§ 15} at \Go{en-eq-1463-18}{(18.)}:
\[\EqKey{en-eq-1492-17}T-m_1S_1-(n-n_1)m_1s_1\equiv 0, \mo{\lambda}. \tag{17.}\]

Now from the four congruences \Go{en-eq-1490-14}{(14.)}, \Go{en-eq-1490-15}{(15.)}, \Go{en-eq-1491-16}{(16.)}, and \Go{en-eq-1492-17}{(17.)}, by eliminating the three quantities \(T\), \(S_1\), and \(n-n_1\), with \(s_1\) dropping out on its own, we get the congruence
\[\EqKey{en-eq-1493-18}m(iK'-i'K)+m_1i(K_1'-K_1)\equiv 0, \mo{\lambda}, \tag{18.}\]
from which we are to derive the law of reciprocity in the two cases: first, when one of the two numbers \(f(\alpha)\) and \(\varphi(\alpha)\) is of the first kind and the other of the second, and second, when both are of the second kind.

I first take \(\varphi(\alpha)\) to be a prime of the first kind. Since \(f_1(\alpha)\) is also of the first kind, Theorem \Go{en-eq-1485-I}{(I.)} gives the following law of reciprocity for such a prime: \NFolio{K52}{152}\[\left(\frac{\varphi(\alpha)}{f_1(\alpha)}\right)=\left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right),\]
so that
\[K_1\equiv K_1', \mo{\lambda}.\]
Thus the second term in congruence \Go{en-eq-1493-18}{(18.)} drops out, and on dividing by \(m\), which does not contain the factor \(\lambda\), we get from it
\[iK'\equiv i'K, \mo{\lambda}, \tag{19.}\]
or
\[\EqKey{en-eq-1494-20}\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{i}=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)^{i'}. \tag{20.}\]

Here too we must first find out how far the prime of the first kind \(\varphi(\alpha)\) is independent of the two primes \(f(\alpha)\) and \(f_1(\alpha)\). It is subject to the single condition that \(\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=1\) must hold. Since \(\varphi(\alpha)\) is a prime of the first kind, this condition can always be satisfied by a suitable choice of the arbitrary unit \(e(\alpha)e_1(\alpha)\) contained in \(D(\alpha)\), unless, just as in the first case above, an exception arises from the condition that \(D(\alpha)-1\) must not be divisible by \(\varrho^{2}\). This can happen only if \(\varphi(\alpha)\) has the very special property that all the units formed from periods of two terms are \(\lambda\)th power residues of \(\varphi(\alpha)\) but the unit \(\alpha\) is a non-residue, and if in addition
\[\EqKey{en-eq-1495-21}\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{m}\cdot\left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right)^{m_1}=1. \tag{21.}\]
Further, the only requirements on the numbers \(m\) and \(m_1\) are that they must not be divisible by \(\lambda\) and that \(f(\alpha)^{m}\) and \(f_1(\alpha)^{m_1}\) are to be actual complex numbers. We can therefore also put \(km\) in place of \(m\), where \(k\) stands for any one of the numbers \(1\), \(2\), \(3\), \(\ldots\), \(\lambda-1\). It follows that we can always choose the numbers \(m\) and \(m_1\) so that equation \Go{en-eq-1495-21}{(21.)} does not hold, except in the case where \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)\) and \(\left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right)\) both have the value one individually. Thus in equation \Go{en-eq-1494-20}{(20.)} the prime of the first kind \(\varphi(\alpha)\) can in particular take, without exception, all the values for which \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)\) is not equal to one, and it will suffice to consider these alone.

\NFolio{K52}{153}The first conclusion I draw from equation \Go{en-eq-1494-20}{(20.)} is that if \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)\) is not equal to one, \(i'\) cannot be congruent to zero. For by hypothesis \(i\) is not congruent to zero, so \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{i}\) is not equal to one either, and hence \(i'\) is not congruent to zero. Thus if \(f_1(\alpha)\) is a non-residue of \(f(\alpha)\), then \(f(\alpha)\) is also a non-residue of \(f_1(\alpha)\). The validity of this inference, however, depends on our always being able to find a prime \(\varphi(\alpha)\) of the first kind for which an arbitrarily given prime \(f(\alpha)\) of the second kind is a non-residue. This postulate is exactly analogous to the one \Name{Legendre} made and left unproved in his proof of the law of quadratic reciprocity: that for every given prime of the form \(4n+1\), a prime of the form \(4n+3\) can be found for which the former is a quadratic non-residue. But it follows almost immediately from Theorem \Go{en-eq-1468-I}{(I.)} proved in \Go{en-28-s16}{§ 16} that there are always infinitely many primes \(\varphi(\alpha)\) that satisfy this requirement. Indeed, if in that theorem we consider only two given actual complex numbers and take a unit \(E(\alpha)\) for one and \(f(\alpha)^{m}\) for the other, the theorem shows that there are infinitely many primes \(\varphi(\alpha)\) such that
\[\left(\frac{E(\alpha)}{\varphi(\alpha)}\right)^{k}=\alpha^{c}, \quad \left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{mk}=\alpha^{c_1},\]
where \(c\) and \(c_1\) are arbitrarily given numbers and \(k\) is not divisible by \(\lambda\). If we then choose \(c\) and likewise \(c_1\) not divisible by \(\lambda\), \(\left(\frac{E(\alpha)}{\varphi(\alpha)}\right)\) is not equal to one, so \(\varphi(\alpha)\) is a prime of the first kind; nor is \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)\) equal to one. This proves the existence of infinitely many primes that meet the requirement. The inference thus rigorously proved, that if a prime of the first kind is a non-residue of a prime of the second kind, then the latter is also a non-residue of the former, completes Theorem \Go{en-eq-1487-II}{(II.)} and gives the following more complete theorem:

\LineKey{en-eq-1497-III}(III.) \Sp{If either of two primary complex primes, one of the first kind and the other of the second, is a \(\lambda\)th power residue of the other, then the other is also a \(\lambda\)th power residue of it.}

\NFolio{K52}{154}In the present case, one of the two numbers to be compared is of the first kind and the other of the second. To get the law of reciprocity in the same simple form as in the first case for the \(\lambda-1\) different classes of non-residues as well, I show that in equation \Go{en-eq-1494-20}{(20.)} we must have \(i=i'\). For this I use the one reciprocity equation that cyclotomy provides, namely the following:
\[\EqKey{en-eq-1498-22}\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\cdot\left(\frac{\varphi(\alpha)}{f(\alpha^{\gamma})}\right) \ldots \left(\frac{\varphi(\alpha)}{f(\alpha^{\gamma^{e-1}})}\right)=\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)\cdot\left(\frac{f(\alpha^{\gamma})}{\varphi(\alpha)}\right) \ldots \left(\frac{f(\alpha^{\gamma^{e-1}})}{\varphi(\alpha)}\right), \tag{22.}\]
in which \(\varphi(\alpha)\) is a complex prime factor of the prime \(p\) of the form \(n\lambda+1\), \(f(\alpha)\) is a complex prime factor of the prime \(q\) belonging to the exponent \(f\) for the modulus \(\lambda\), \(ef=\lambda-1\), and \(\gamma\) is a primitive root of \(\lambda\), so that \(f(\alpha)\), \(f(\alpha^{\gamma})\), \(\ldots\), \(f(\alpha^{\gamma^{e-1}})\) are the \(e\) distinct ideal prime factors of \(q\). See \Name{Eisenstein}'s memoir in the Academy's Monatsberichte for May 1850.

I now choose the prime \(\varphi(\alpha)\) in equation \Go{en-eq-1498-22}{(22.)} so that the \(e-1\) numbers \(f(\alpha^{\gamma})\), \(f(\alpha^{\gamma^{2}})\), \(\ldots\), \(f(\alpha^{\gamma^{e-1}})\) conjugate to \(f(\alpha)\) are \(\lambda\)th power residues for \(\varphi(\alpha)\), but the number \(f(\alpha)\) itself is a non-residue of \(\varphi(\alpha)\). That there are always primes \(\varphi(\alpha)\) satisfying these conditions follows immediately from Theorem \Go{en-eq-1468-I}{(I.)}, \Go{en-28-s16}{§ 16}, if for \(F(\alpha)\), \(F_1(\alpha)\), \(\ldots\) we take the \(e\) actual complex numbers \(f(\alpha)^{h}\), \(f(\alpha^{\gamma})^{h}\), \(\ldots\), \(f(\alpha^{\gamma^{e-1}})^{h}\) and any unit \(E(\alpha)\), and set the numbers to which their indices are to be proportional all equal to zero, except those for the index of \(f(\alpha)\) and the index of the unit \(E(\alpha)\). Once the prime \(\varphi(\alpha)\) has been determined in this way, it automatically satisfies the one condition that its norm be a non-complex prime \(p\) of the form \(n\lambda+1\). For the non-complex number \(q=f(\alpha)f(\alpha^{\gamma}) \ldots f(\alpha^{\gamma^{e-1}})\) is a non-residue of \(\varphi(\alpha)\), and a non-complex number can be a non-residue only for complex primes that belong to the exponent one, that is, whose norms are primes of the form \(n\lambda+1\).

Now if the complex primes \(f(\alpha^{\gamma})\), \(f(\alpha^{\gamma^{2}})\), \(\ldots\), \(f(\alpha^{\gamma^{e-1}})\) are \(\lambda\)th power residues of \(\varphi(\alpha)\), then conversely, by Theorem \Go{en-eq-1497-III}{(III.)}, \(\varphi(\alpha)\) is also a \(\lambda\)th power residue for them, and when we substitute one for the \NFolio{K52}{155}\Name{Legendre} symbols whose value is one, equation \Go{en-eq-1498-22}{(22.)} gives:
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{\varphi(\alpha)}\right). \tag{23.}\]
For a prime \(\varphi(\alpha)\) specified in this way, then, we have \(i\equiv i'\) in equation \Go{en-eq-1494-20}{(20.)}. Since \(i\) and \(i'\) must each have the same value for all complex primes \(\varphi(\alpha)\) of the first kind for which \(f(\alpha)\) is a non-residue, it follows that for all of them too \(i\equiv i'\), or
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{i}=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)^{i}.\]
It follows immediately that
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right), \tag{24.}\]
which proves this simple law of reciprocity for the \(\lambda-1\) different classes of non-residues. Since by Theorem \Go{en-eq-1497-III}{(III.)} it is already established for the residues, we have the more general theorem:

\LineKey{en-eq-1501-IV}(IV.) \Sp{If, of two primary complex primes \(\varphi(\alpha)\) and \(f(\alpha)\), one is of the first kind and the other of the second, the following law of reciprocity holds between them:}
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right).\]

It now only remains to derive the law of reciprocity for the third case too, where the primary primes \(f(\alpha)\) and \(\varphi(\alpha)\) to be compared are both of the second kind. For this purpose, if we take \(\varphi(\alpha)\) in congruence \Go{en-eq-1493-18}{(18.)} to be a primary prime of the second kind, we have, since the law of reciprocity holds for two primary complex primes of which one is of the first kind and the other of the second,
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_1(\alpha)}\right), \quad \left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f_1(\alpha)}\right), \tag{25.}\]
hence
\[i\equiv i', \quad K_1\equiv K_1' \mo{\lambda}. \tag{26.}\]
Thus, since \(i\) is not \(\equiv 0\), congruence \Go{en-eq-1493-18}{(18.)} gives
\[K'\equiv K, \mo{\lambda},\]
\NFolio{K52}{156}and hence
\[\EqKey{en-eq-1502-27}\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right). \tag{27.}\]
This result holds for every complex prime of the second kind \(\varphi(\alpha)\) that satisfies the condition \(\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=1\). Since every unit is a \(\lambda\)th power residue for \(\varphi(\alpha)\) as a prime of the second kind, this condition gives
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{m}\left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right)^{m_1}=1, \tag{28.}\]
which can always be satisfied by a suitable choice of the numbers \(m\) and \(m_1\) if neither of the two symbols \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)\) and \(\left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right)\) has the value one. So if we choose the prime of the first kind \(f_1(\alpha)\) so that \(\left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right)\) is not equal to one and \(\left(\frac{f_1(\alpha)}{f(\alpha)}\right)\) is not equal to one either, then the law of reciprocity \Go{en-eq-1502-27}{(27.)} holds between the two primes of the second kind \(f(\alpha)\) and \(\varphi(\alpha)\) in the case where one is a non-residue of the other. But if it holds for the non-residues, it follows at once that it must also hold when one prime is a residue of the other. All that remains, then, is to show that however the two primes of the second kind \(f(\alpha)\) and \(\varphi(\alpha)\) may be given, we can always find a prime of the first kind that is a non-residue of \(f(\alpha)\) and also a non-residue of \(\varphi(\alpha)\). If in Theorem \Go{en-eq-1468-I}{(I.)} of \Go{en-28-s16}{§ 16} we choose for \(F(\alpha)\), \(F_1(\alpha)\), \(\ldots\) the actual complex numbers \(f(\alpha)^{h}\), \(\varphi(\alpha)^{h}\), and a unit \(E(\alpha)\), the theorem shows immediately that there are primes of the first kind \(f_1(\alpha)\) for which \(f(\alpha)\) and \(\varphi(\alpha)\) are non-residues. By Theorem \Go{en-eq-1501-IV}{(IV.)} it follows that conversely these numbers \(f_1(\alpha)\) are non-residues for both \(f(\alpha)\) and \(\varphi(\alpha)\). This proves the simple law of reciprocity for any two primes of the second kind as well, and we have the theorem:

(V.) \Sp{If two primary complex primes \(f(\alpha)\) and \(\varphi(\alpha)\) are both of the second kind, the following law of reciprocity holds between them:}
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right).\]

\NFolio{K52}{157}Thus the same simple law of reciprocity holds in all three cases we have distinguished: when both primes are of the first kind, when one is of the first kind and the other of the second, and when both are of the second kind. The result of this investigation, or the general law of reciprocity insofar as it has been rigorously proved here, can therefore be stated in full as follows:

(VI.) \Sp{If \(\lambda\) is an odd prime that is not a factor of the numerator of any of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers, then the following law of reciprocity holds between any two actual or ideal primary complex primes \(f(\alpha)\) and \(\varphi(\alpha)\) formed from \(\lambda\)th roots of unity:}
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right);\]
\Sp{here the symbol for residues and non-residues of \(\lambda\)th powers, formed in analogy with the Legendre symbol, is determined by the following congruence:}
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\equiv \varphi(\alpha)^{\frac{Nf(\alpha)-1}{\lambda}}\equiv \alpha^{K}, \mo{f(\alpha)},\]
\Sp{or, if \(\varphi(\alpha)\) is ideal but \(\varphi(\alpha)^{h}\) is actual, by the congruence:}
\[\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)^{h}\equiv (\varphi(\alpha)^{h})^{\frac{Nf(\alpha)-1}{\lambda}}\equiv \alpha^{hK}, \mo{f(\alpha)};\]
\Sp{and the condition that a complex number \(\varphi(\alpha)\) be primary is determined by the two congruences:}
\[\begin{gathered}\varphi(\alpha)\varphi(\alpha^{-1})\equiv \varphi(1)^{2}, \mo{\lambda}, \\ \varphi(\alpha)\equiv \varphi(1), \mo{\varrho^{2}},\end{gathered}\]
\Sp{or, if \(\varphi(\alpha)\) is ideal but \(\varphi(\alpha)^{h}\) is actual, by the congruences:}
\[\begin{gathered}\varphi(\alpha)^{h}\varphi(\alpha^{-1})^{h}\equiv (\varphi(1)^{h})^{2}, \mo{\lambda}, \\ \varphi(\alpha)^{h}\equiv \varphi(1)^{h}, \mo{\varrho^{2}}.\end{gathered}\]

\NFolio{K52}{158}Finally, I note that besides the proof given here, I have found two other proofs of the general law of reciprocity, which are simpler in that they require considerably less preliminary work. They rely on the theory of complex numbers in \(w\) alone, so there is no need for the whole theory of complex numbers in \(z\), for the division of the ideal numbers of this theory into classes and genera, for the whole theory of ambiguous classes, or for the difficult task of finding the number of genera that actually exist. But even after I found the two shorter proofs I did not want to omit the one given here, because it brings out the general applicability of the principles of \Name{Gauss}'s corresponding proof for quadratic residues, and because, once the necessary theorems from the theory of complex numbers in \(z\) have been developed, it is just as simple as these two new proofs, which I intend to present to the Royal Academy on another occasion.

\ShortRule
\NFolio{K52}{159}\Head{\SecMark{28-h1508}{Table of Contents}Table of Contents.}
\Right{Page.}
Introduction 19

\Go{en-28-s1}{§ 1}. Definition and General Properties of the Complex Numbers on Which the Present Investigation Is Based 32

\Go{en-28-s2}{§ 2}. Relation between the Complex Numbers in \(z\) and in \(w\) 36

\Go{en-28-s3}{§ 3}. The Congruence Roots Corresponding to the Roots of the Equations for the Complex Numbers 39

\Go{en-28-s4}{§ 4}. The Ideal Prime Factors of the Complex Numbers in \(z\) and in \(w\). 45

\Go{en-28-s5}{§ 5}. Relation of the Ideal Complex Numbers to the Actual Ones. 50

\Go{en-28-s6}{§ 6}. Division of the Ideal Complex Numbers into Classes and Determination of the Class Number 56

\Go{en-28-s7}{§ 7}. Division of the Various Classes of Ideal Numbers in \(z\) into Their Genera 63

\Go{en-28-s8}{§ 8}. The Ambiguous Ideal Numbers Insofar as They Are Contained in Certain Actual Complex Numbers in \(z\). 73

\Go{en-28-s9}{§ 9}. Representation of the Ambiguous Ideal Numbers in \(z\) as Actual Complex Numbers in \(u\), \(u_1\), \(u_2\), \(\ldots\) 81

\Go{en-28-s10}{§ 10}. Investigation of All Actual Complex Numbers in \(u\), \(u_1\), \(u_2\), \(\ldots\) That Represent Ambiguous Ideal Numbers in \(z\). 88

\Go{en-28-s11}{§ 11}. Number of Essentially Different Ambiguous Ideal Numbers. 97

\Go{en-28-s12}{§ 12}. The Complex Units in \(w\) and in \(z\). 101

\Go{en-28-s13}{§ 13}. The Ambiguous Units and the Non-Equivalent Ambiguous Numbers. Deduction of the Number of Genera That Actually Exist. 112

\Go{en-28-s14}{§ 14}. Congruence Condition for a Complex Number in \(\alpha\) to Be Representable as the Norm of an Actual Complex Number in \(w\). 116

\Go{en-28-s15}{§ 15}. Theorems on the Exact Number of Genera That Actually Exist for the Ideal Numbers in \(z\). 129

\Go{en-28-s16}{§ 16}. General Determination of the Number of Genera That Actually Exist for the Ideal Numbers in \(z\). 137

\Go{en-28-s17}{§ 17}. Proof of the General Laws of Reciprocity. 145

\selectlanguage{english}\frenchspacing
\UnitStart{29}{PAPER 29}{29. 29th roots of unity (1861)}
\Source{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1860 (printed 1861), pp.~734--735}
\OurTitle{Remarks on the Complex Numbers Formed from 29th Roots of Unity}
\NFolio{K55}{734}To this Mr. \Name{Kummer} added the following remarks:

The complex numbers formed from \(29\)th roots of unity are of particular interest because this is the first case in which the irregularity occurs that the squares of all \Sp{ideal} numbers are already \Sp{actual}, while the class number is not two but eight, as I showed in an article in the Monatsberichte for June 1853. The ideal prime factors of the numbers \(59\), \(233\), \(349\), \(523\), \(929\) calculated by \NFolio{K55}{735}Professor \Name{Reuschle} have now enabled me to investigate how the twenty-eight conjugate ideal numbers in each case are distributed among the eight existing classes. Each of the seven classes containing the \Sp{ideal} numbers receives four of the twenty-eight conjugates, and always the four whose roots of unity together form a period of four terms:
\[f(\alpha^{\gamma^{k}}), f(\alpha^{\gamma^{k+7}}), f(\alpha^{\gamma^{k+14}}), f(\alpha^{\gamma^{k+21}}),\]
where \(\gamma\) is a primitive root of \(29\) and \(k\) is one of the seven numbers \(0\), \(1\), \(2\), \(3\), \(4\), \(5\), \(6\).

The methods by which Professor \Name{Reuschle} calculated these ideal prime factors, which he intends to publish elsewhere, did not lead him to the simplest expressions, particularly for \(p=349\) and \(p=523\). By a different method of calculation I have found the following simpler expressions for these ideal prime factors:
\[\begin{aligned}& p=349, \quad u=228, \quad (f(\alpha))^{2}=1+\alpha+\alpha^{2}+\alpha^{3}+\alpha^{4}+ \\ & +\alpha^{8}+\alpha^{10}+\alpha^{22}+\alpha^{25}, \\ & p=523, \quad u=226, \quad (f(\alpha))^{2}=1+\alpha^{3}+\alpha^{9}+\alpha^{16}+\alpha^{22}+ \\ & +\alpha^{24}-\alpha^{28},\end{aligned}\]
which could also be obtained from those given by Professor \Name{Reuschle} by multiplying by suitably chosen units.

\selectlanguage{english}\frenchspacing
\UnitStart{30}{PAPER 30}{30. Two new proofs of the laws of reciprocity (1862)}
\Source{\emph{Abhandlungen der Königlichen Akademie der Wissenschaften zu Berlin} 1861 (printed 1862), pp.~81--122}
\PaperTitle{Two New Proofs of the General Laws of Reciprocity for the Residues and Non-Residues of Powers of Prime Degree.}
\NFolio{K60}{81}\Center{By Mr. Kummer.}
\Center{[Read at the Academy of Sciences on July 11, 1861.]}
\Head{\SecMark{30-h1533}{Introduction}Introduction.}
\noindent The first proof of the general laws of reciprocity for power residues of prime degree \(\lambda\), which I gave in the Academy's memoirs for 1859, rests on the theory of certain forms of degree \(\lambda\) in \(\lambda\) indeterminates, in which both the coefficients and the indeterminates are complex numbers formed from \(\lambda\)th roots of unity. These forms of degree \(\lambda\), which I treat as norms of complex numbers of a higher order, are as closely connected with the general laws of reciprocity for \(\lambda\)th power residues as quadratic forms are with the laws of reciprocity for quadratic residues. The theory of these forms leads to the general laws of reciprocity not only along the path I took and followed to the end in the memoir cited, on the analogy of Gauss's second proof of the \emph{theorema fundamentale}, but also along other, shorter paths. Each of the two new proofs I will derive from this source, like the first proof, has its analogue in a proof of the laws of quadratic reciprocity that can be drawn from the theory of quadratic forms. I will briefly develop these proofs by way of introduction, to show in these simplest examples the line of thought of the more general investigation that follows.

\NFolio{K60}{82}The first of the proofs of the general laws of reciprocity to be given below rests essentially only on the theory of the units of the complex numbers formed from the roots of the equations \(\alpha^{\lambda}=1\) and \(w^{\lambda}=D(\alpha)\), so the analogous proof of the law of quadratic reciprocity rests on Pell's equation \(t^{2}-Du^{2}=1\). As is well known, it was with Pell's equation that \Name{Legendre} proved the one case in which both primes to be compared are of the form \(4n+3\), while for the other cases he uses other tools from the theory of quadratic forms. But the same principle can be carried through consistently in all cases if we use a few auxiliary theorems on the existence of primes that must satisfy certain conditions. These theorems can now be proved with complete rigor by Dirichlet's methods.

If in Pell's equation
\[t^{2}-Du^{2}=1\]
we take the determinant \(D\) to be a number of the form \(4n+1\), then \(t\) is necessarily odd and \(u\) even, and putting the equation in the form
\[(t+1)(t-1)=Du^{2}\]
gives
\[t+1=2m\varkappa^{2}, \quad t-1=2m'\lambda^{2},\]
where
\[mm'=D \text{ and } 2\varkappa\lambda=u.\]
From this we get
\[1=m\varkappa^{2}-m'\lambda^{2}.\]
There are now as many different cases to consider as there are different decompositions of the number \(D\) into two factors \(m\) and \(m'\). If for \(t\) and \(u\) we take the least positive numbers satisfying Pell's equation, exactly one of all these cases actually occurs. This also rules out the case where \(m=1\), \(m'=D\), since \(\varkappa\) and \(\lambda\) are smaller than \(t\) and \(u\). For the one equation of the form \(1=m\varkappa^{2}-m'\lambda^{2}\) that actually holds, \(m\) must be a quadratic residue of \(m'\), and thus of all the prime factors of \(m'\), and likewise \(-m'\) must be a quadratic residue of \(m\), and thus of all the prime factors of \(m\).

\NFolio{K60}{83}First, let \(D=pp'\), the product of two distinct primes of the form \(4n+3\). Then besides \(1=\varkappa^{2}-pp'\lambda^{2}\), the case \(1=pp'\varkappa^{2}-\lambda^{2}\) also drops out, and only the following two cases remain:
\[\begin{aligned}& 1=p\varkappa^{2}-p'\lambda^{2}, \text{ if } \left(\frac{p}{p'}\right)=+1, \quad \left(\frac{p'}{p}\right)=-1, \\ & 1=p'\varkappa^{2}-p\lambda^{2}, \text{ if } \left(\frac{p'}{p}\right)=+1, \quad \left(\frac{p}{p'}\right)=-1.\end{aligned}\]
We therefore have:
\[\begin{aligned}& \text{If } \left(\frac{p}{p'}\right)=+1, \text{ then } \left(\frac{p'}{p}\right)=-1. \\ & \text{If } \left(\frac{p}{p'}\right)=-1, \text{ then } \left(\frac{p'}{p}\right)=+1.\end{aligned}\]

Second, let \(D=pp'q\), where \(p\) and \(p'\) are primes of the form \(4n+3\), but \(q\) is a prime of the form \(4n+1\). There are eight decompositions of the determinant \(D\) into two factors, and accordingly eight different cases to consider separately. The first, \(m=1\), \(m'=pp'q\), drops out, since \(t\) and \(u\) are to be the least numbers satisfying Pell's equation. If we now choose the prime \(p'\) so that
\[\left(\frac{p'}{p}\right)=-1 \text{ and } \left(\frac{p'}{q}\right)=-1\]
holds, then by the case of the law of reciprocity already proved, \(\left(\frac{p}{p'}\right)=+1\), and on ruling out the cases that conflict with these conditions we are left with only the following three:
\[\begin{aligned}& 1=p\varkappa^{2}-p'q\lambda^{2}, \text{ if } \left(\frac{p}{q}\right)=+1, \quad \left(\frac{q}{p}\right)=+1, \\ & 1=q\varkappa^{2}-pp'\lambda^{2}, \text{ if } \left(\frac{q}{p}\right)=+1, \quad \left(\frac{q}{p'}\right)=+1, \quad \left(\frac{p}{q}\right)=-1, \\ & 1=pp'\varkappa^{2}-q\lambda^{2}, \text{ if } \left(\frac{q}{p}\right)=-1, \quad \left(\frac{q}{p'}\right)=-1, \quad \left(\frac{p}{q}\right)=-1.\end{aligned}\]
If \(\left(\frac{p}{q}\right)=+1\), then only the first of these three cases occurs, which also gives \(\left(\frac{q}{p}\right)=+1\); further, if \(\left(\frac{q}{p}\right)=-1\), then only the third occurs, which also gives \(\left(\frac{p}{q}\right)=-1\). Thus: \NFolio{K60}{84}\[\begin{aligned}& \text{If } \left(\frac{p}{q}\right)=+1, \text{ then } \left(\frac{q}{p}\right)=+1. \\ & \text{If } \left(\frac{q}{p}\right)=-1, \text{ then } \left(\frac{p}{q}\right)=-1.\end{aligned}\]
If we choose the prime \(p'\) in a different way, namely so that
\[\left(\frac{p}{p'}\right)=+1 \text{ and } \left(\frac{q}{p'}\right)=-1,\]
from which it follows by the cases of the law of reciprocity already proved that \(\left(\frac{p'}{p}\right)=-1\) and \(\left(\frac{p'}{q}\right)=-1\), then only the two cases
\[\begin{aligned}& 1=p\varkappa^{2}-p'q\lambda^{2}, \text{ if } \left(\frac{p}{q}\right)=+1, \quad \left(\frac{q}{p}\right)=+1, \\ & 1=pp'\varkappa^{2}-q\lambda^{2}, \text{ if } \left(\frac{p}{q}\right)=-1, \quad \left(\frac{q}{p}\right)=-1,\end{aligned}\]
remain, from which it follows that:
\[\begin{aligned}& \text{If } \left(\frac{p}{q}\right)=-1, \text{ then } \left(\frac{q}{p}\right)=-1. \\ & \text{If } \left(\frac{q}{p}\right)=+1, \text{ then } \left(\frac{p}{q}\right)=+1.\end{aligned}\]

Third, let \(D=pp'qq'\), where \(p\) and \(p'\) are primes of the form \(4n+3\) and \(q\) and \(q'\) are primes of the form \(4n+1\). Since \(D\) can now be decomposed into two factors in sixteen different ways, sixteen cases must be considered separately, though the first, \(m=1\), \(m'=pp'qq'\), drops out for the reason given above. If we now choose the primes \(p\) and \(p'\) so that
\[\left(\frac{p}{q}\right)=-1, \quad \left(\frac{p}{q'}\right)=+1, \quad \left(\frac{p'}{q}\right)=+1, \quad \left(\frac{p'}{q'}\right)=-1,\]
from which, by what we have already proved,
\[\left(\frac{q}{p}\right)=-1, \quad \left(\frac{q'}{p}\right)=+1, \quad \left(\frac{q}{p'}\right)=+1, \quad \left(\frac{q'}{p'}\right)=-1\]
follows, then on ruling out the cases that conflict with these conditions only the following three remain:
\[\begin{aligned}& 1=pq\varkappa^{2}-p'q'\lambda^{2}, \text{ if } \left(\frac{p}{p'}\right)=+1, \quad \left(\frac{q}{q'}\right)=+1, \quad \left(\frac{q'}{q}\right)=+1, \\ & 1=p'q\varkappa^{2}-pq'\lambda^{2}, \text{ if } \left(\frac{p'}{p}\right)=-1, \quad \left(\frac{q}{q'}\right)=-1, \quad \left(\frac{q'}{q}\right)=-1, \\ & 1=p'q'\varkappa^{2}-pq\lambda^{2}, \text{ if } \left(\frac{p'}{p}\right)=+1, \quad \left(\frac{q'}{q}\right)=+1, \quad \left(\frac{q}{q'}\right)=+1.\end{aligned}\]
\NFolio{K60}{85}Now if \(\left(\frac{q}{q'}\right)=-1\), only the second of these three cases occurs, and we have \(\left(\frac{q'}{q}\right)=-1\). But if \(\left(\frac{q}{q'}\right)=+1\), only the first or the third of these cases can occur, and each then also gives \(\left(\frac{q'}{q}\right)=+1\). Thus:
\[\begin{aligned}& \text{If } \left(\frac{q}{q'}\right)=-1, \text{ then } \left(\frac{q'}{q}\right)=-1. \\ & \text{If } \left(\frac{q}{q'}\right)=+1, \text{ then } \left(\frac{q'}{q}\right)=+1.\end{aligned}\]

To complete this proof, it would still be necessary to show that primes of the kind used here as auxiliary numbers always exist, just as completing the proof given by \Name{Legendre} would still require proving the theorem that for every prime of the form \(4n+1\), a prime of the form \(4n+3\) can be found for which the former is a quadratic non-residue. But since I do not intend to give a new proof of the laws of quadratic reciprocity here, only a simple and exact outline of the analogous proof of the general laws of reciprocity, it would be superfluous to go into the proof of these auxiliary theorems, which can be carried out by Dirichlet's methods.

The other new proof of the general laws of reciprocity corresponds to none of the proofs of the law of quadratic reciprocity known so far. But the principle on which it rests applies just as well to this special case and yields a new and very simple proof of this fundamental theorem. I will give it here too, to show in it, simply and clearly, the outlines of the corresponding more general investigation.

Let \(p\) and \(p'\) be primes of the form \(4n+3\), \(q\) and \(q'\) primes of the form \(4n+1\), and \(r\) a prime that can be represented by a quadratic form of determinant \(-p\), and so satisfies the condition
\[\left(\frac{-p}{r}\right)=1.\]
In general \(r\) will not be representable by the principal class, but by some other class of forms of this determinant. \NFolio{K60}{86}But then a power of \(r\) is necessarily representable by the principal form \(x^{2}+py^{2}\), and the exponent of the least power of \(r\) representable by the principal form is a divisor of the class number of the quadratic forms of determinant \(-p\); see \Name{Gauss}, \emph{disq. arithm. art.} 305. But this class number is necessarily odd, since for the determinant \(-p\) there is no \emph{classis anceps} apart from the principal class, and all classes other than this one principal class occur in pairs when each is taken with its opposite; see \Name{Gauss}, \emph{disq. arithm. art.} 303. Hence the exponent of the power to which \(r\) must be raised to be representable by the principal form is necessarily odd as well. Denoting it by \(2h+1\), we have
\[x^{2}+py^{2}=r^{2h}\cdot r,\]
and this equation, read as a congruence for the modulus \(p\), shows that \(\left(\frac{r}{p}\right)=1\) must hold. Thus:
\[\text{If } \left(\frac{-p}{r}\right)=+1, \text{ then } \left(\frac{r}{p}\right)=+1.\]
If we now take first \(r=p'\) of the form \(4n+3\) and second \(r=q\) of the form \(4n+1\), we have:
\[\begin{aligned}& \text{If } \left(\frac{p}{p'}\right)=-1, \text{ then } \left(\frac{p'}{p}\right)=+1. \\ & \text{If } \left(\frac{p}{q}\right)=+1, \text{ then } \left(\frac{q}{p}\right)=+1.\end{aligned}\]
Second, let \(r\) be any prime that can be represented by quadratic forms of determinant \(+q\), so that
\[\left(\frac{q}{r}\right)=+1.\]
Then a certain power of \(r\), whose exponent is a divisor of the class number of the quadratic forms of determinant \(+q\), is necessarily representable by the principal form \(x^{2}-qy^{2}\). And since for the determinant \(+q\) the principal class is again the only class that exists as a \emph{classis anceps}, the class number, and consequently the exponent of the power of \(r\) representable by the principal form, is odd. Denoting it by \(2h+1\), we have \NFolio{K60}{87}\[x^{2}-qy^{2}=r^{2h}\cdot r,\]
and this equation, read as a congruence for the modulus \(q\), gives \(\left(\frac{r}{q}\right)=1\). Thus:
\[\text{If } \left(\frac{q}{r}\right)=+1, \text{ then } \left(\frac{r}{q}\right)=+1.\]
If we now take \(r\) on the one hand as a prime \(p\) of the form \(4n+3\), and on the other as a prime \(q'\) of the form \(4n+1\), we have:
\[\begin{aligned}& \text{If } \left(\frac{q}{p}\right)=+1, \text{ then } \left(\frac{p}{q}\right)=+1. \\ & \text{If } \left(\frac{q}{q'}\right)=+1, \text{ then } \left(\frac{q'}{q}\right)=+1.\end{aligned}\]
The four cases proved here completely exhaust the laws of quadratic reciprocity between any two odd primes, for once these are established the four other cases, namely
\[\begin{aligned}& \text{If } \left(\frac{p}{p'}\right)=+1, \text{ then } \left(\frac{p'}{p}\right)=-1, \\ & \text{If } \left(\frac{p}{q}\right)=-1, \text{ then } \left(\frac{q}{p}\right)=-1, \\ & \text{If } \left(\frac{q}{p}\right)=-1, \text{ then } \left(\frac{p}{q}\right)=-1, \\ & \text{If } \left(\frac{q}{q'}\right)=-1, \text{ then } \left(\frac{q'}{q}\right)=-1,\end{aligned}\]
immediately follow.

The advantage this very simple proof has over the one above, that it needs no auxiliary theorems on the existence of primes satisfying certain conditions, is lost in the more general case of \(\lambda\)th power residues. It seems, in fact, that the general laws of reciprocity may not admit a complete proof from the theory of complex numbers I have taken as a basis without the use of such auxiliary primes. But at the same time this theory supplies the proof of the existence of all these auxiliary primes, so using them takes nothing away from the full rigor of the proofs.

\NFolio{K60}{88}One thing in particular that also makes the two new proofs of the general laws of reciprocity simpler than the first, given in the Academy's memoirs for 1859, is that they do not require us to consider the special kind of complex numbers I called complex numbers in \(z\) there. They rest solely on the theory of the complex numbers in \(w\) formed from the roots of the equations \(\alpha^{\lambda}=1\) and \(w^{\lambda}=D(\alpha)\). The results of the theory of complex numbers in \(w\) developed in that memoir will therefore be used throughout the present investigation. But since these results do not yet suffice for the present purpose, this theory is first to be completed and developed further, to the point where the general laws of reciprocity can then be deduced from it with ease.

\Head{\SecMark{30-s1}{§ 1. The Complex Numbers in w Whose Norms Contain Only Prime Factors of the Determinant D(α), the Factor 1-α, and Units in α}§ 1.\NL The Complex Numbers in \(w\) Whose Norms Contain Only Prime Factors of the Determinant \(D(\alpha)\), the Factor \(1-\alpha\), and Units in \(\alpha\).}
The complex numbers in \(w\) that contain none of the ideal prime factors defined in \Go{en-28-s4}{§ 4} of the first memoir on the general laws of reciprocity, from 1859, and whose norms are therefore composed solely of the prime factors of the determinant \(D(\alpha)\), the factor \(1-\alpha=\varrho\), and units in \(\alpha\), are very closely connected with the units in \(w\). They are derived from the system set out on p. \Go{en-f-K52-111}{111} of that memoir, consisting of the units included in the form
\[\EqKey{en-eq-1546-1}\varepsilon(w)^{a} \varepsilon_1(w)^{a_1} \ldots \varepsilon_{\mu-1}(w)^{a_{\mu-1}}, \tag{1.}\]
whose norms are equal to one and which are independent of one another in the sense that the quotient of any two of them can never be a \(\varrho\)th power of a unit.

The units included in this form \Go{en-eq-1546-1}{(1.)}, whose number is \(\lambda^{\mu}\), since each of the \(\mu\) exponents \(a\), \(a_1\), \(\ldots\), \(a_{\mu-1}\) can take all \(\lambda\) values \(0\), \(1\), \(2\), \(\ldots\), \(\lambda-1\), are still somewhat indeterminate, since they can be multiplied by arbitrary powers of the simple unit \(\alpha\). If \NFolio{K60}{89}\[E(w)=A+A_1w+A_2w^{2}+\ldots+A_{\lambda-1}w^{\lambda-1}\]
is any one of these \(\lambda^{\mu}\) units, we have
\[NE(w)=1\equiv A^{\lambda}, \mo{D(\alpha)},\]
hence
\[(A-1)(A\alpha-1)(A\alpha^{2}-1) \ldots (A\alpha^{\lambda-1}-1)\equiv 0, \mo{D(\alpha)}.\]
Now if \(f(\alpha)\) is an arbitrarily chosen prime factor of the determinant \(D(\alpha)\), one and only one of the factors of this product must be divisible by \(f(\alpha)\). We therefore have
\[A\alpha^{k}-1\equiv 0, \mo{f(\alpha)}\]
for a particular value of \(k\). If we now take the unit \(\alpha^{k}E(w)\) in place of \(E(w)\), \(A\alpha^{k}\) is the first coefficient in the expansion and is therefore congruent to one for the modulus \(f(\alpha)\). Thus we can adjust any unit whose norm is equal to one by multiplying it by a suitable unit \(\alpha^{k}\), so that in its representation as a polynomial in \(w\) the first term, which does not contain \(w\), is congruent to one when any one prime factor of the determinant, chosen at will, is taken as the modulus.

Let \(E(w)\) now be any unit included in the form \Go{en-eq-1546-1}{(1.)}, chosen so that in the expression
\[E(w)=A+A_1w+A_2w^{2}+\ldots+A_{\lambda-1}w^{\lambda-1}\]
the first term \(A\) is congruent to one for the modulus \(f(\alpha)\), which is contained in the determinant \(D(\alpha)\) as a prime factor. Then the expression
\[PE(w)=1+E(w)+E(w)E(w\alpha)+\ldots+E(w)E(w\alpha) \ldots E(w\alpha^{\lambda-2})\]
has the property that
\[E(w)PE(w\alpha)=PE(w).\]
If we denote this expression \(PE(w)\), as a polynomial in \(w\) or a complex number in \(w\), by \(F(w)\), we have
\[\EqKey{en-eq-1548-2}E(w)F(w\alpha)=F(w). \tag{2.}\]
This equation would say nothing if \(PE(w)\), that is, \(F(w)\), were equal to zero, but it is easy to show that this can never happen. Indeed, if we arrange the expression \(PE(w)\) in powers of \(w\) without using the equation \(w^{\lambda}=D(\alpha)\), we get
\[PE(w)=C+C_1w+C_2w^{2}+C_3w^{3}+\ldots,\]
where
\[C=1+A+A^{2}+A^{3}+\ldots+A^{\lambda-1},\]
\NFolio{K60}{90}and we have
\[NPE(w)\equiv C^{\lambda}, \mo{D(\alpha)}.\]
But for the modulus \(f(\alpha)\), a prime factor of \(D(\alpha)\),
\[A\equiv 1, \mo{f(\alpha)},\]
and consequently
\[C\equiv \lambda, \mo{f(\alpha)},\]
hence
\[NPE(w)\equiv \lambda^{\lambda}, \mo{f(\alpha)}.\]
Now since the norm of \(PE(w)\) is not congruent to zero for the modulus \(f(\alpha)\), it cannot be equal to zero, and so \(PE(w)\), that is, \(F(w)\) itself, cannot be equal to zero either.

Now if the complex number \(F(w)\) contains any of the defined ideal prime factors \(\varphi(w)\), equation \Go{en-eq-1548-2}{(2.)} shows that \(F(w\alpha)\) must contain it too, and, when \(w\) is changed to \(w\alpha\), \(w\alpha^{2}\), \(\ldots\), that all the complex numbers conjugate to \(F(w)\) must contain it as well. So besides the ideal prime factor \(\varphi(w)\), \(F(w)\) must also contain all the conjugates of that factor, which together compose a complex factor in \(\alpha\). Since in the same way all the defined ideal prime factors contained in \(F(w)\) compose complex factors in \(\alpha\), we have
\[\EqKey{en-eq-1549-3}F(w)=\Psi(\alpha)F_1(w), \tag{3.}\]
where \(F_1(w)\) no longer contains any defined ideal prime factor. Now if \(\Psi(\alpha)\) is an \Sp{actual} complex number in \(\alpha\), then \(F_1(w)\) must also be an actual complex number in \(w\). But if \(\Psi(\alpha)\) is \Sp{ideal} and \(h\) denotes the class number of the ideal numbers in \(\alpha\), then \(\Psi(\alpha)^{h}\) is actual, and so \(F_1(w)^{h}\) is also actual. Equations \Go{en-eq-1548-2}{(2.)} and \Go{en-eq-1549-3}{(3.)} then give
\[E(w)^{h}F_1(w\alpha)^{h}=F_1(w)^{h}.\]
If we choose the numbers \(i\) and \(k\) so that
\[hk=1+i\lambda,\]
which is always possible since \(h\) is not divisible by \(\lambda\), and raise the equation to the \(k\)th power, we get
\[E(w)^{1+i\lambda}F_1(w\alpha)^{hk}=F_1(w)^{hk}.\]
Now \(E(w)^{i\lambda}\), as the \(\lambda\)th power of a unit whose norm is equal to one, is also a \(\varrho\)th power of such a unit. We can therefore put
\[E(w)^{i\lambda}=E_1(w)^{\varrho}=\frac{E_1(w)}{E_1(w\alpha)}.\]
\NFolio{K60}{91}It follows that
\[E(w)\frac{F_1(w\alpha)^{hk}}{E_1(w\alpha)}=\frac{F_1(w)^{hk}}{E_1(w)},\]
and if we set
\[\frac{F_1(w)^{hk}}{E_1(w)}=\Delta(w),\]
then
\[\EqKey{en-eq-1549-4}E(w)\Delta(w\alpha)=\Delta(w), \quad E(w)=\frac{\Delta(w)}{\Delta(w\alpha)}, \tag{4.}\]
where \(\Delta(w)\) is an actual complex integer in \(w\) containing no defined prime factor, and is to be taken free of all factors in \(\alpha\), actual as well as ideal. We therefore have the following theorem:

I. \Sp{Every unit \(E(w)\) whose norm is equal to one can be represented as the quotient of two conjugate actual numbers \(\Delta(w)\) and \(\Delta(w\alpha)\), whose norms contain no factors other than those of the determinant \(D(\alpha)\) and, in addition, \(1-\alpha\) and units in \(\alpha\).}

\noindent Note also that if \(E(w)\) is one of the \(\lambda^{\mu}\) units included in the form \Go{en-eq-1546-1}{(1.)}, \(\Delta(w)\) can never be a unit whose norm is equal to one.

To determine the complex numbers \(\Delta(w)\) more precisely, I set
\[\begin{aligned}\Delta(w) & =B+B_1w+B_2w^{2}+\ldots+B_{\lambda-1}w^{\lambda-1}, \\ E(w) & =A+A_1w+A_2w^{2}+\ldots+A_{\lambda-1}w^{\lambda-1}, \\ E(w)\Delta(w\alpha) & =C+C_1w+C_2w^{2}+\ldots+C_{\lambda-1}w^{\lambda-1}.\end{aligned}\]
Multiplying out then gives
\[\begin{aligned}C & =AB+w^{\lambda}(A_1B_{\lambda-1}\alpha^{\lambda-1}+A_2B_{\lambda-2}\alpha^{\lambda-2}+\ldots+A_{\lambda-1}B_1\alpha), \\ C_1 & =AB_1\alpha+A_1B+w^{\lambda}(A_2B_{\lambda-1}\alpha^{\lambda-1}+\ldots+A_{\lambda-1}B_2\alpha^{2}), \\ C_2 & =AB_2\alpha^{2}+A_1B_1\alpha+A_2B+w^{\lambda}(A_3B_{\lambda-1}\alpha^{\lambda-1}+\ldots+A_{\lambda-1}B_3\alpha^{3}), \\ & \text{etc.} \quad \text{etc.}\end{aligned}.\]

Equation \Go{en-eq-1549-4}{(4.)} thus gives the following system of \(\lambda\) congruences for the modulus \(w^{\lambda}=D(\alpha)\): \NFolio{K60}{92}\[\EqKey{en-eq-1553-5}\left.\begin{aligned}& (A-1)B\equiv 0, \\ & (A\alpha-1)B_1+A_1B\equiv 0, \\ & (A\alpha^{2}-1)B_2+A_1B_1\alpha+A_2B\equiv 0, \\ & (A\alpha^{3}-1)B_3+A_1B_2\alpha^{2}+A_2B_1\alpha+A_3B\equiv 0, \\ & \text{etc.} \quad \text{etc.}\end{aligned}\right. \mo{D(\alpha)}. \tag{5.}\]
Now, just as in \Go{en-28-s9}{§ 9}, p. \Go{en-f-K52-86}{86} of the earlier memoir, let \(f(\alpha)\), \(f_1(\alpha)\), \(\ldots\), \(f_{r-1}(\alpha)\) be the distinct prime factors contained in the determinant \(D(\alpha)\), and let
\[D(\alpha)=E(\alpha)\cdot f(\alpha)^{m}\cdot f_1(\alpha)^{m_1} \ldots f_{r-1}(\alpha)^{m_{r-1}}.\]
Further, let
\[\begin{gathered}\begin{array}{lll}u^{\lambda} & =e(\alpha)f(\alpha)^{m} & =\delta(\alpha), \\ u_1^{\lambda} & =e_1(\alpha)f_1(\alpha)^{m_1} & =\delta_1(\alpha), \\ \vdots & \vdots & \vdots \\ u_{r-1}^{\lambda} & =e_{r-1}(\alpha)f_{r-1}(\alpha)^{m_{r-1}} & =\delta_{r-1}(\alpha),\end{array} \\ E(\alpha)=e(\alpha)e_1(\alpha) \ldots e_{r-1}(\alpha), \quad D(\alpha)=\delta(\alpha)\delta_1(\alpha) \ldots \delta_{r-1}(\alpha), \\ w=uu_1 \ldots u_{r-1},\end{gathered}\]
where the exponents \(m\), \(m_1\), \(\ldots\), \(m_{r-1}\) are not divisible by \(\lambda\) and take only such values that the factors \(\delta(\alpha)\), \(\delta_1(\alpha)\), \(\ldots\), \(\delta_{r-1}(\alpha)\) of the determinant are each actual, even for ideal prime factors \(f(\alpha)\), \(f_1(\alpha)\), \(\ldots\), \(f_{r-1}(\alpha)\).

If we consider the congruences \Go{en-eq-1553-5}{(5.)}, which hold for the modulus \(D(\alpha)\), for the factor \(\delta_s(\alpha)\) or the prime factor \(f_s(\alpha)\), then, as shown above, one and only one of the numbers \(A-1\), \(A\alpha-1\), \(\ldots\), \(A\alpha^{\lambda-1}-1\) must be divisible by \(f_s(\alpha)\). Let this one be \(A\alpha^{n_s}-1\). Then the congruences \Go{en-eq-1553-5}{(5.)} imply that the first \(n_s\) coefficients
\[B, B_1, \ldots B_{n_s-1}\]
must all be divisible by \(\delta_s(\alpha)\), but that the coefficient \(B_{n_s}\) cannot be divisible by \(f_s(\alpha)\), since otherwise all the coefficients of \(\Delta(w)\) would be divisible by \(f_s(\alpha)\) and hence \(\Delta(w)\) itself would contain this complex factor in \(\alpha\).

Since the first \(n\) coefficients of \(\Delta(w)\) are divisible by \(\delta(\alpha)=u^{\lambda}\) while the \(n+1\)th is not divisible by \(f(\alpha)\), and likewise the first \(n_1\) coefficients \NFolio{K60}{93}are divisible by \(\delta_1(\alpha)=u_1^{\lambda}\) while the \(n_1+1\)th is not divisible by \(f_1(\alpha)\), etc., we can take the factors \(u^{n}\), \(u_1^{n_1}\), etc., out of \(\Delta(w)\), and thus get
\[\Delta(w)=u^{n}\cdot u_1^{n_1} \ldots u_{r-1}^{n_{r-1}}f(u, u_1 \ldots u_{r-1}), \tag{6.}\]
where \(f(u, u_1, \ldots u_{r-1})\) is a complex number formed from the irrationalities \(u\), \(u_1\), \(\ldots\), \(u_{r-1}\), of the following form:
\[f(u, u_1 \ldots u_{r-1})=\sum\nolimits_{k} a_k u^{|k-n|} u_1^{|k-n_1|} \ldots u_{r-1}^{|k-n_{r-1}|}, \tag{7.}\]
for \(k=0\), \(1\), \(2\), \(\ldots\), \(\lambda-1\). Here \(|k-n|\), \(|k-n_1|\), \(\ldots\), \(|k-n_{r-1}|\) denote the least non-negative residues of the numbers \(k-n\), \(k-n_1\), \(\ldots\), \(k-n_{r-1}\) for the modulus \(\lambda\), and the norm of \(f(u, u_1 \ldots u_{r-1})\) no longer contains any of the prime factors \(f(\alpha)\), \(f_1(\alpha)\), \(\ldots\), \(f_{r-1}(\alpha)\) of the determinant, so that it can consist only of a power of \(\varrho\) and a unit \(E(\alpha)\). Compare pp. \Go{en-f-K52-86}{86} and \Go{en-f-K52-87}{87} of the earlier memoir.

By the choice made above for the unit \(E(w)\), \(A-1\) is divisible by \(f(\alpha)\) and hence \(n=0\). We therefore have
\[\Delta(w)=u_1^{n_1} u_2^{n_2} \ldots u_{r-1}^{n_{r-1}}f(u, u_1 \ldots u_{r-1}),\]
and
\[N\Delta(w)=\delta_1(\alpha)^{n_1} \ldots \delta_{r-1}(\alpha)^{n_{r-1}}\varrho^{k}\cdot \alpha^{c}\varepsilon_1(\alpha)^{c_1}\varepsilon_2(\alpha)^{c_2} \ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}},\]
where \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\), \(\ldots\), \(\varepsilon_{\mu-1}(\alpha)\) denote a complete system of fundamental units in \(\alpha\). If for each of the \(\lambda^{\mu}\) different units included in the form \Go{en-eq-1546-1}{(1.)} we find the corresponding complex number \(\Delta(w)\), we get \(\lambda^{\mu}\) such numbers \(\Delta(w)\), all essentially different from one another, in the sense that for any two of them the exponents \(n\), \(n_1\), \(\ldots\), \(n_{r-1}\), \(k\), \(c\), \(c_1\), \(\ldots\), \(c_{\mu-1}\) in their norms cannot all be equal or even all be congruent for the modulus \(\lambda\), or, what amounts to the same thing, the quotient of the norms of two such numbers cannot be a \(\lambda\)th power.

Let \(E(w)\) and \(E_1(w)\) be two different units of the form \Go{en-eq-1546-1}{(1.)}, and \(\Delta(w)\) and \(\Delta_1(w)\) their corresponding complex numbers, so that
\[E(w)=\frac{\Delta(w)}{\Delta(w\alpha)}, \quad E_1(w)=\frac{\Delta_1(w)}{\Delta_1(w\alpha)},\]
\NFolio{K60}{94}and let further
\[\frac{E(w)}{E_1(w)}=E_2(w).\]
Then \(E_2(w)\) is also a unit included in the form \Go{en-eq-1546-1}{(1.)}. Let it give
\[E_2(w)=\frac{\Delta_2(w)}{\Delta_2(w\alpha)};\]
we then have
\[\frac{\Delta_1(w\alpha)\Delta_2(w\alpha)}{\Delta(w\alpha)}=\frac{\Delta_1(w)\Delta_2(w)}{\Delta(w)}.\]
Since this expression is unchanged when \(w\) is replaced by \(w\alpha\), it follows from the irreducibility of the equation \(w^{\lambda}-D(\alpha)=0\) that it must be a symmetric function of all the roots of this equation, and thus a complex number in \(\alpha\), which, however, may be fractional. Accordingly
\[\frac{\Delta_1(w)\Delta_2(w)}{\Delta(w)}=\Psi(\alpha),\]
from which it follows that
\[N\Delta_1(w)N\Delta_2(w)=\Psi(\alpha)^{\lambda}N\Delta(w).\]

If the quotient of the norms \(N\Delta(w)\) and \(N\Delta_1(w)\) were equal to a \(\lambda\)th power, then \(N\Delta_2(w)\) too would have to be a \(\lambda\)th power, specifically the \(\lambda\)th power of a complex integer in \(\alpha\). And since \(N\Delta_2(w)\) has the same form as \(N\Delta(w)\), namely
\[N\Delta_2(w)=\delta_1(\alpha)^{n_1} \ldots \delta_{r-1}(\alpha)^{n_{r-1}}\varrho^{k}\alpha^{c}\varepsilon_1(\alpha)^{c_1} \ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}},\]
the exponents \(n_1\), \(\ldots\), \(n_{r-1}\), \(k\), \(c\), \(c_1\), \(\ldots\), \(c_{\mu-1}\) would all have to be individually divisible by \(\lambda\). Since the exponents \(n_1\), \(n_2\), \(\ldots\), \(n_{r-1}\) are less than \(\lambda\), they would necessarily be zero. The exponent \(k\) would likewise have to be zero. To prove this last point fully, I put the complex number \(\Delta_2(w)\) in the form
\[\Delta_2(w)=G+G_1(1-w)+G_2(1-w)^{2}+\ldots+G_{\lambda-1}(1-w)^{\lambda-1}.\]
Now if \(G_i\) is the first coefficient in this form not divisible by \(\varrho\), we have
\[\Delta_2(w)=(1-w)^{i}\Phi(w)+\varrho\Psi(w),\]
where
\[\Phi(w)=G_i+G_{i+1}(1-w)+\ldots+G_{\lambda-1}(1-w)^{\lambda-i-1},\]
so \(N\Phi(w)\) is not divisible by \(\varrho\). From this form of \(\Delta_2(w)\) it follows that
\[N\Delta_2(w)\equiv N(1-w)^{i}N\Phi(w), \mo{\varrho^{\lambda}},\]
\NFolio{K60}{95}so \(N\Delta_2(w)\) contains the factor \(\varrho\) exactly as many times as \(N(1-w)^{i}\), that is, exactly \(i\) times. And since \(i<\lambda\), it follows that \(N\Delta_2(w)\) can contain the factor \(\varrho\) more than \(\lambda-1\) times only if \(\Delta_2(w)\) itself contains the factor \(\varrho\). This case is ruled out by the condition that \(\Delta_2(w)\) is to contain no factor in \(\alpha\) at all. Hence \(k\), which must be divisible by \(\lambda\) and less than \(\lambda\), can take only the value zero. We therefore have
\[N\Delta_2(w)=E(\alpha)^{\lambda},\]
and if we denote \(\frac{\Delta_2(w)}{E(\alpha)}\), as a complex integer whose norm is equal to one, by \(\mathrm{E}(w)\), we have
\[E_2(w)=\frac{\Delta_2(w)}{\Delta_2(w\alpha)}=\frac{\mathrm{E}(w)}{\mathrm{E}(w\alpha)}=\mathrm{E}(w)^{\varrho}.\]
The unit \(E_2(w)\) is thus necessarily a \(\varrho\)th power of a unit. It follows that if the quotient of the norms \(N\Delta(w)\) and \(N\Delta_1(w)\) is a \(\lambda\)th power, then the quotient of the corresponding units \(E(w)\) and \(E_1(w)\) is a \(\varrho\)th power of a unit, and consequently \(E(w)\) and \(E_1(w)\) are not two different units of the form \Go{en-eq-1546-1}{(1.)}.

The \(\lambda^{\mu}\) essentially different complex numbers \(\Delta(w)\) obtained from the \(\lambda^{\mu}\) different units of the form \Go{en-eq-1546-1}{(1.)} all have the property that they do not contain the one prime factor \(f(\alpha)\) of the determinant \(D(\alpha)\). If we want to allow this prime factor in the norms as well, we need only multiply each of the \(\lambda^{\mu}\) numbers \(\Delta(w)\) by the quantities \(1\), \(w\), \(w^{2}\), \(\ldots\), \(w^{\lambda-1}\). This gives \(\lambda^{\mu+1}\) numbers \(\Delta(w)\) whose norms are of the form
\[\EqKey{en-eq-1559-8}N\Delta(w)=\delta(\alpha)^{n}\delta_1(\alpha)^{n_1} \ldots \delta_{r-1}(\alpha)^{n_{r-1}}\varrho^{k}\alpha^{c}\varepsilon_1(\alpha)^{c_1} \ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}}, \tag{8.}\]
with only distinct combinations of exponents \(n\), \(n_1\), \(\ldots\), \(n_{r-1}\), \(k\), \(c\), \(c_1\), \(\ldots\), \(c_{\mu-1}\), that is, combinations not congruent for the modulus \(\lambda\). These numbers also have the property that
\[\frac{\Delta(w)}{\Delta(w\alpha)}=E(w)\]
is equal to a unit whose norm is equal to one. Since there are only \(\lambda^{\mu+1}\) essentially different complex numbers \(\Delta(w)\) that can be generated from the units of the form \Go{en-eq-1546-1}{(1.)}, and since the \(\mu+1+r\) exponents \(n\), \(n_1\), \(\ldots\), \(n_{r-1}\), \(k\), \(c\), \(c_1\), \(\ldots\), \(c_{\mu-1}\) contained in \(N\Delta(w)\) admit \(\lambda^{\mu+1+r}\) different combinations of values, not congruent for the \NFolio{K60}{96}modulus \(\lambda\), it follows that not all these can occur, but that certain restrictions on these exponents must hold. We will now derive them.

If we multiply the number \(\Delta(w)\), whose norm has the expression given at \Go{en-eq-1559-8}{(8.)}, by \(w^{\lambda-n_s}\), where \(n_s\) is the exponent of the power \(\delta_s^{n_s}\) contained in the norm, then \(w^{\lambda-n_s}\Delta(w)\) will be divisible by \(\delta_s(\alpha)\). If we now put
\[\frac{w^{\lambda-n_s}\Delta(w)}{\delta_s(\alpha)}=\Delta'(w),\]
the factor \(\delta_s(\alpha)\) does not occur in the norm of \(\Delta'(w)\), and the exponents of the powers of \(\delta(\alpha)\), \(\delta_1(\alpha)\), \(\ldots\), \(\delta_{r-1}(\alpha)\), apart from \(\delta_s(\alpha)\), become \(\lambda+n-n_s\), \(\lambda+n_1-n_s\), \(\ldots\), \(\lambda+n_{r-1}-n_s\). Now take the index with respect to the prime factor \(f_s(\alpha)\) contained in \(\delta_s(\alpha)\). We will denote it by \(\operatorname{Ind}_s\), so that in general, for every complex number \(\varphi(\alpha)\),
\[\varphi(\alpha)^{\frac{Nf_s(\alpha)-1}{\lambda}}\equiv \left(\frac{\varphi(\alpha)}{f_s(\alpha)}\right)\equiv \alpha^{\operatorname{Ind}_s \varphi(\alpha)}, \mo{f_s(\alpha)}.\]
If we note that the norm of every complex number in \(w\) is congruent to a \(\lambda\)th power for each prime factor of the determinant \(D(\alpha)\), so that its index is congruent to zero \(\mo{\lambda}\), we get
\[\EqKey{en-eq-1560-9}\begin{gathered}0\equiv (n-n_s)\operatorname{Ind}_s \delta(\alpha)+(n_1-n_s)\operatorname{Ind}_s \delta_1(\alpha)+\ldots+(n_{r-1}-n_s)\operatorname{Ind}_s \delta_{r-1}(\alpha) \\ +k\operatorname{Ind}_s \varrho+c\operatorname{Ind}_s (\alpha)+c_1\operatorname{Ind}_s \varepsilon_1(\alpha)+\ldots+c_{\mu-1}\operatorname{Ind}_s \varepsilon_{\mu-1}(\alpha),\end{gathered} \tag{9.}\]
for the modulus \(\lambda\). Since \(s\) can take the values \(0\), \(1\), \(2\), \(\ldots\), \(r-1\), this congruence represents a system of \(r\) congruences.

If these \(r\) congruences are such that \(r\) of the numbers \(n\), \(n_1\), \(\ldots\), \(n_{r-1}\), \(k\), \(c\), \(c_1\), \(\ldots\), \(c_{\mu-1}\) are completely determined by the remaining \(\mu+1\), that is, if none of these \(r\) congruences is an identity and they are independent of one another, then only \(\mu+1\) of the \(\mu+r+1\) exponents remain arbitrary. The number of all the different norms of the form \Go{en-eq-1559-8}{(8.)} is then \(\lambda^{\mu+1}\), and as this is exactly the number of all the essentially different complex numbers \(\Delta(w)\) that can be generated from the units of the form \Go{en-eq-1546-1}{(1.)}, it follows that all these norms must in fact be representable as norms of complex numbers in \(w\).

\NFolio{K60}{97}We therefore have the following theorem:

\LineKey{en-eq-1563-II}II. \Sp{If the determinant \(D(\alpha)=\delta(\alpha)\cdot \delta_1(\alpha) \ldots \delta_{r-1}(\alpha)\) contains \(r\) distinct prime factors \(f(\alpha)\), \(f_1(\alpha)\), \(\ldots\), \(f_{r-1}(\alpha)\), and}
\[\delta(\alpha)=e(\alpha)f(\alpha)^{m}, \quad \delta_1(\alpha)=e_1(\alpha)f_1(\alpha)^{m_1}, \ldots,\]
\Sp{where the exponents \(m\), \(m_1\) \(\ldots\) \(m_{r-1}\) are not divisible by \(\lambda\) and are such that \(\delta(\alpha)\), \(\delta_1(\alpha)\), \(\ldots\) are actual, even for ideal primes \(f(\alpha)\), \(f_1(\alpha)\), \(\ldots\), then all complex numbers of the form}
\[\delta(\alpha)^{n}\cdot \delta_1(\alpha)^{n_1} \ldots \delta_{r-1}(\alpha)^{n_{r-1}}\varrho^{k}\alpha^{c}\varepsilon_1(\alpha)^{c_1} \ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}}\]
\Sp{in which the exponents \(n\), \(n_1\), \(\ldots\), \(n_{r-1}\), \(k\), \(c\), \(c_1\), \(\ldots\), \(c_{\mu-1}\) satisfy the system of \(r\) congruences}
\[\begin{gathered}0\equiv (n-n_s)\operatorname{Ind}_s \delta(\alpha)+(n_1-n_s)\operatorname{Ind}_s \delta_1(\alpha)+\ldots+(n_{r-1}-n_s)\operatorname{Ind}_s \delta_{r-1}(\alpha) \\ +k\operatorname{Ind}_s \varrho+c\operatorname{Ind}_s (\alpha)+c_1\operatorname{Ind}_s \varepsilon_1(\alpha)+\ldots+c_{\mu-1}\operatorname{Ind}_s \varepsilon_{\mu-1}(\alpha),\end{gathered}\]
\Sp{for the modulus \(\lambda\), for \(s=0\), \(1\), \(2\), \(\ldots\), \(r-1\), are representable as norms of actual complex numbers in \(w\), provided that none of these \(r\) congruences is an identity and that they are independent of one another, and these numbers can be put in the form}
\[\Delta(w)=u^{n} u_1^{n_1} \ldots u_{r-1}^{n_{r-1}}f(u, u_1 \ldots u_{r-1}),\]
\Sp{in which \(Nf(u, u_1 \ldots u_{r-1})\) contains only a power of \(\varrho\) and units in \(\alpha\).}

\Head{\SecMark{30-s2}{§ 2. The Ambiguous Ideal Numbers of the Complex Numbers in w}§ 2.\NL The Ambiguous Ideal Numbers of the Complex Numbers in \(w\).}
An ideal number in \(w\) that is equivalent to its conjugates will be called an ambiguous ideal number in this theory of the complex numbers in \(w\).

If \(\varphi(w)\) is an ambiguous number, so that \(\varphi(w)\) is equivalent to \(\varphi(w\alpha)\), and more generally \(\varphi(w)\) is equivalent to \(\varphi(w\alpha^{k})\), and if \(\psi(\alpha)\) is any ideal number in \(\alpha\), then \(\psi(\alpha)\varphi(w)\) is also an ambiguous number. If, then, the number of non-equivalent classes of ideal numbers in \(\alpha\) is \(h\), and
\[\psi(\alpha), \psi_1(\alpha), \psi_2(\alpha) \ldots \psi_{h-1}(\alpha)\]
\NFolio{K60}{98}are the representatives of the \(h\) different classes, then
\[\psi(\alpha)\varphi(w), \psi_1(\alpha)\varphi(w), \ldots \psi_{h-1}(\alpha)\varphi(w)\]
are \(h\) non-equivalent ambiguous numbers. We will count them all as belonging to one and the same group, since we need to know only one of them to have all the others in the group.

Now let \(\varphi(w)\) be an ambiguous ideal number, which we take to be free of every ideal factor in \(\alpha\). Then there is an ideal multiplier \(\psi(w)\) that makes both equivalent ideal numbers \(\varphi(w)\) and \(\varphi(w\alpha)\) actual, and we have
\[\begin{aligned}\psi(w)\varphi(w) & =G(w), \\ \psi(w)\varphi(w\alpha) & =G_1(w),\end{aligned}\]
where \(G(w)\) and \(G_1(w)\) denote actual complex numbers in \(w\). The units they may contain are left entirely undetermined, so that units can be attached to them at will. The norm of \(G(w)\) and the norm of \(G_1(w)\) contain exactly the same ideal factors in \(w\), so they can differ only by a unit, which must be a unit in \(\alpha\), since these norms are complex numbers in \(\alpha\). We therefore have
\[NG_1(w)=E(\alpha)NG(w)\]
and since the norms of actual complex numbers in \(w\) are congruent to \(\lambda\)th powers with respect to every factor of the determinant \(D(\alpha)\), it follows that \(E(\alpha)\) is congruent to a \(\lambda\)th power for the modulus \(f_s(\alpha)\). Taking the index with respect to the prime factor \(f_s(\alpha)\) gives
\[\operatorname{Ind}_s E(\alpha)\equiv 0, \mo{\lambda}.\]
If we express \(E(\alpha)\) in terms of the fundamental units,
\[E(\alpha)=\alpha^{c}\varepsilon_1(\alpha)^{c_1} \ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}},\]
this becomes
\[\EqKey{en-eq-1567-1}0\equiv c\operatorname{Ind}_s (\alpha)+c_1\operatorname{Ind}_s \varepsilon_1(\alpha)+\ldots+c_{\mu-1}\operatorname{Ind}_s \varepsilon_{\mu-1}(\alpha), \mo{\lambda} \tag{1.}\]
for \(s=0\), \(1\), \(2\), \(\ldots\) \(r-1\). We now assume that the determinant \(D(\alpha)\) is such that the system of \(r\) congruences \Go{en-eq-1560-9}{(9.)} in \Go{en-30-s1}{§ 1} is independent. Then, by the theorem proved there, all complex numbers of the form
\[\delta(\alpha)^{n}\cdot \delta_1(\alpha)^{n_1} \ldots \delta_{r-1}(\alpha)^{n_{r-1}}\varrho^{k}\alpha^{c}\varepsilon_1(\alpha)^{c_1} \ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}}\]
\NFolio{K60}{99}that satisfy these congruences can be represented as norms of actual complex numbers in \(w\). If we now take \(n=n_1=\ldots n_{r-1}=0\) and \(k=0\), the unit \(E(\alpha)\) satisfies those congruences \Go{en-eq-1560-9}{(9.)} in \Go{en-30-s1}{§ 1}, as the congruences \Go{en-eq-1567-1}{(1.)} show. Thus the unit \(E(\alpha)\) must be representable as the norm of an actual complex number in \(w\), which in this case can only be a unit in \(w\); we therefore have
\[E(\alpha)=N E(w).\]
If we now multiply the actual complex number \(G(w)\) by the unit \(E(w)\) and write simply \(G(w)\) in place of \(E(w) G(w)\), we have
\[N G(w)=N G_1(w) \tag{2.}\]
and hence
\[N\left(\frac{G(w)}{G_1(w)}\right)=1.\]
From this quotient, whose norm is one, we now form the expression
\[P\left(\frac{G(w)}{G_1(w)}\right)=1+\frac{G(w)}{G_1(w)}+\frac{G(w) G(w\alpha)}{G_1(w) G_1(w\alpha)}+\ldots+\frac{G(w) G(w\alpha)\ldots G(w\alpha^{\lambda-2})}{G_1(w) G_1(w\alpha)\ldots G_1(w\alpha^{\lambda-2})}\]
which, if we take \(N G_1(w)=B\) as the common denominator of all its terms, can be put in the form
\[P\left(\frac{G(w)}{G_1(w)}\right)=\frac{A F(w)}{B}\]
where \(A\) and \(B\) are actual complex integers in \(\alpha\), and \(F(w)\) is to be taken free of every factor involving only \(\alpha\). The identity
\[\frac{G(w)}{G_1(w)} P\left(\frac{G(w\alpha)}{G_1(w\alpha)}\right)=P\left(\frac{G(w)}{G_1(w)}\right)\]
then gives
\[\EqKey{en-eq-1567-3}G(w) F(w\alpha)=G_1(w) F(w). \tag{3.}\]
If we raise this equation to the \(h\lambda\)th power and set
\[\varphi(w)^{h\lambda}=\Phi(w), \quad \psi(w)^{h\lambda}=\Psi(w)\]
then \(\Phi(w)\) and \(\Psi(w)\) are actual complex numbers, and we have
\[\begin{aligned} G(w)^{h\lambda}&=\Psi(w) \Phi(w) \varepsilon(w),\\ G_1(w)^{h\lambda}&=\Psi(w) \Phi(w\alpha) \varepsilon_1(w), \end{aligned}\]
where \(\varepsilon(w)\) and \(\varepsilon_1(w)\) are arbitrary units. Thus equation \Go{en-eq-1567-3}{(3.)}, after we cancel the common actual factor \(\Psi(w)\) and \NFolio{K60}{100}set
\[\frac{\varepsilon_1(w)}{\varepsilon(w)}=e(w)\]
gives
\[\Phi(w) F(w\alpha)^{h\lambda}=\Phi(w\alpha) F(w)^{h\lambda} e(w).\]
Taking norms on both sides, we see that the unit \(e(w)\) is one whose norm is one. We therefore have
\[e(w)=\frac{\Delta(w)}{\Delta(w\alpha)}\]
where \(\Delta(w)\) contains no defined ideal factor, and substituting this expression for the unit gives
\[\frac{F(w\alpha)^{h\lambda} \Delta(w\alpha)}{\Phi(w\alpha)}=\frac{F(w)^{h\lambda} \Delta(w)}{\Phi(w)}.\]
Since the expression on the right side of this equation remains unchanged when \(w\) is changed to \(w\alpha\), it follows, just as in the analogous case in the preceding section, that it can only be a complex number in \(\alpha\). If we denote it by \(C\), we have
\[F(w)^{h\lambda} \Delta(w)=C\Phi(w).\]
Since the ambiguous number \(\varphi(w)\) was assumed free of every factor in \(\alpha\), even an ideal one, \(\Phi(w)=\varphi(w)^{h\lambda}\) likewise contains no complex factor in \(\alpha\). So \(C\) must be a complex \Sp{integer} in \(\alpha\): if it had a denominator, that denominator would have to cancel against \(\Phi(w)\), which is impossible. Moreover, since \(\Phi(w)\) contains only defined ideal prime factors, whereas \(\Delta(w)\) contains none, \(F(w)^{h\lambda}\) must be divisible by \(\Phi(w)\), and so \(F(w)\) must contain the ambiguous ideal number \(\varphi(w)\) as a factor. Setting
\[\frac{F(w)^{h\lambda}}{\Phi(w)}=F_1(w)\]
we have
\[F_1(w) \Delta(w)=C\]
from which it follows further that if \(F_1(w)\) still contained any defined ideal prime factors, these would have to compose complex numbers in \(\alpha\). So apart from the ambiguous number \(\varphi(w)\), \(F(w)\) can contain no defined ideal factors other than those that compose complex factors in \(\alpha\). If we now attach these to the ambiguous number \(\varphi(w)\), we get another ambiguous number in the same group. This ambiguous ideal number is \NFolio{K60}{101}contained in \(F(w)\), with no other defined ideal factor. We therefore have the theorem:

I. \Sp{If the determinant \(D(\alpha)\) is such that the \(r\) congruences \Go{en-eq-1560-9}{(9.)} of \Go{en-30-s1}{§ 1} are not identities and are independent of one another, then every ambiguous ideal number \(\varphi(w)\), with a suitable choice of the ideal number in \(\alpha\) that may be attached to it, is contained in an actual complex number \(F(w)\) that contains no defined ideal factors other than this ambiguous number.}

Once we have found an actual complex number \(F(w)\) that contains the ambiguous ideal number \(\varphi(w)\) and no defined ideal factors other than this one, we can at once derive a whole series of others with the same property by multiplying the number \(F(w)\) by the \(\lambda^{\mu+1}\) actual complex numbers \(\Delta(w)\) that contain no defined ideal prime factors. If the \(r\) congruences \Go{en-eq-1560-9}{(9.)} of \Go{en-30-s1}{§ 1} can be satisfied without requiring \(k=0\), then among the \(\lambda^{\mu+1}\) numbers \(\Delta(w)\) there are also some whose norms contain, between them, all the different powers of \(\varrho\). If, moreover, the norm of \(F(w)\) contains the factor \(\varrho\) exactly \(\nu\) times, and we multiply \(F(w)\) by a number \(\Delta(w)\) whose norm contains the factor \(\varrho\) exactly \(\lambda-\nu\) times, then the norm of \(\Delta(w) F(w)\) contains the factor \(\varrho\) exactly \(\lambda\) times. It follows that \(\Delta(w) F(w)\) must be divisible by \(\varrho\); after canceling this factor, we have a number that contains the ambiguous number \(\varphi(w)\) and whose norm does not contain the factor \(\varrho\).

Equation \Go{en-eq-1567-3}{(3.)},
\[G(w) F(w\alpha)=G_1(w) F(w)\]
which every actual number \(F(w)\) containing an ambiguous number satisfies, is brought into the following form by multiplying by
\[G_1(w\alpha) G_1(w\alpha^{2})\ldots G_1(w\alpha^{\lambda-1}):\]
\[\EqKey{en-eq-1570-4}H(w) F(w\alpha)=K F(w) \tag{4.}\]
where \(K=N G_1(w)\) is a complex number in \(\alpha\) that contains no factor of the determinant \(D(\alpha)\) and no factor \(\varrho\) either. If we now set \NFolio{K60}{102}\[\begin{aligned} H(w)&=A+A_1 w+A_2 w^{2}+\ldots+A_{\lambda-1} w^{\lambda-1},\\ F(w)&=B+B_1 w+B_2 w^{2}+\ldots+B_{\lambda-1} w^{\lambda-1}, \end{aligned}\]
then, just as above at \Go{en-eq-1553-5}{(5.)} in \Go{en-30-s1}{§ 1}, we get from equation \Go{en-eq-1570-4}{(4.)} the congruences
\[\begin{aligned} &(A-K) B\equiv 0,\\ &(A\alpha-K) B_1+A_1 B\equiv 0,\\ &(A\alpha^{2}-K) B_2+A_1 B_1\alpha+A_2 B\equiv 0,\\ &(A\alpha^{3}-K) B_3+A_1 B_2\alpha^{2}+A_2 B_1\alpha+A_3 B\equiv 0,\\ &\text{etc.}\quad \text{etc.} \end{aligned} \quad \mo{D(\alpha)}. \tag{5.}\]
from which, again as above, we conclude that \(F(w)\) has the form
\[F(w)=u^{n} u_1^{n_1}\ldots u_{r-1}^{n_{r-1}} f(u, u_1\ldots u_{r-1})\]
where the norm of \(f(u, u_1\ldots u_{r-1})\) contains no factor of the determinant \(D(\alpha)\). If we have now chosen \(F(w)\) so that its norm does not contain the factor \(\varrho\)---as we have shown can always be done if the system of congruences \Go{en-eq-1560-9}{(9.)} of \Go{en-30-s1}{§ 1} is independent and does not necessarily give \(k=0\)---then \(f(u, u_1\ldots u_{r-1})\) contains all and only the defined ideal factors contained in \(F(w)\), hence exactly the ambiguous number contained in \(F(w)\), which is thus represented as an actual complex number in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\). We therefore have the following theorem:

\LineKey{en-eq-1571-II}II. \Sp{If the \(r\) congruences \Go{en-eq-1560-9}{(9.)} of \Go{en-30-s1}{§ 1} are not identities and are independent, and if they can be satisfied without \(k=0\), then every ambiguous number, with a suitable choice of the ideal number in \(\alpha\) that may be attached to it, can be represented as an actual complex number in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\).}

\Head{\SecMark{30-s3}{§ 3. The Conditions Under Which the Exponents of the Powers to Which the Ideal Numbers in w Must Be Raised to Become Actual Numbers in u, u1 … ur-1 Are Not Divisible by λ}§ 3.\NL The Conditions Under Which the Exponents of the Powers to Which the Ideal Numbers in \(w\) Must Be Raised to Become Actual Numbers in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\) Are Not Divisible by \(\lambda\).}
If there is an ideal number in \(w\) that must be raised to a power whose exponent is divisible by \(\lambda\) to be representable as an actual complex number in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\), then there must also be an ideal number in \(w\) whose \(\lambda\)th power can in this way be represented \NFolio{K60}{103}as an actual number. For if \(f(w)\) is an ideal number whose \(k\lambda\)th power, but no lower one, can be represented as an actual number in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\), then \(f(w)^{k}\) is obviously an ideal number whose \(\lambda\)th power has this property.

Now let \(\varphi(w)\) be an ideal number whose \(\lambda\)th power can be represented as an actual number in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\), though it cannot itself be represented in this way. The conjugate numbers \(\varphi(w\alpha)\), \(\varphi(w\alpha^{2})\) \(\ldots\) obviously have the same property. If we form the following sequence of ideal numbers:
\[\EqKey{en-eq-1574-1}\begin{aligned} \varphi_1(w)&=\varphi(w)^{\lambda-1} \varphi(w\alpha),\\ \varphi_2(w)&=\varphi_1(w)^{\lambda-1} \varphi_1(w\alpha),\\ \varphi_3(w)&=\varphi_2(w)^{\lambda-1} \varphi_2(w\alpha),\\ \text{etc.}&\quad \text{etc.} \end{aligned} \tag{1.}\]
then we have, in general, for every value of \(n\):
\[\varphi_n(w)=\varphi(w)^{(\lambda-1)^{n}} \varphi(w\alpha)^{\frac{n}{1}(\lambda-1)^{n-1}} \varphi(w\alpha^{2})^{\frac{n(n-1)}{1\cdot 2}(\lambda-1)^{n-2}}\ldots \varphi(w\alpha^{n})\]
and if we take \(n=\lambda\), then \(\varphi_\lambda(w)\) is equal to a \(\lambda\)th power of a complex number composed only of the conjugate ideal numbers \(\varphi(w)\), \(\varphi(w\alpha)\), \(\varphi(w\alpha^{2})\ldots\). Hence \(\varphi_\lambda(w)\) can be represented as an actual number in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\).

Since the first number in the sequence of complex numbers
\[\varphi(w), \varphi_1(w), \varphi_2(w)\ldots \varphi_\lambda(w)\]
cannot be represented as an actual number in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\), while the last can, there must be a particular number in the sequence that is the first to have this property. Let it be \(\varphi_{s+1}(w)\). Then \(\varphi_s(w)\) cannot be represented as actual in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\), but \(\varphi_s(w)^{\lambda-1} \varphi_s(w\alpha)\) can. Moreover, since the \(\lambda\)th power of every actual complex number in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\) is an actual complex number in \(w\), it follows that \(\varphi_s(w)^{\lambda^{2}}\) is an actual number in \(w\). And since \(\varphi_s(w)^{\lambda(\lambda-1)}\), just like \(\varphi_s(w)^{\lambda-1} \varphi_s(w\alpha)\), can be represented as actual in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\), their product, namely \(\varphi_s(w)^{\lambda^{2}-1} \varphi_s(w\alpha)\), is also an actual complex number in \(u\), \(u_1\), \(\ldots\) \(u_{r-1}\). If we now write simply \(f(w)\) in place of \(\varphi_s(w)\), we have:
\[\EqKey{en-eq-1575-2}\begin{aligned} &f(w)^{\lambda^{2}}=G(w),\\ &f(w)^{\lambda^{2}-1} f(w\alpha)=G_1(u, u_1\ldots u_{r-1}), \end{aligned} \tag{2.}\]
\NFolio{K60}{104}where \(G(w)\) and \(G_1(u, u_1\ldots u_{r-1})\) are both actual. The norms of these two complex numbers, as equations \Go{en-eq-1575-2}{(2.)} show, are composed of exactly the same ideal factors. They can therefore differ only by units, which must be units in \(\alpha\), since these norms are themselves complex numbers in \(\alpha\). So we have
\[\EqKey{en-eq-1575-3}E(\alpha) N G(w)=N G_1(u, u_1\ldots u_{r-1}). \tag{3.}\]
If we now take
\[\begin{gathered} G(w)=A+A_1 w+A_2 w^{2}+\ldots+A_{\lambda-1} w^{\lambda-1},\\ G_1(u, u_1\ldots u_{r-1})=\sum\nolimits_{k} a_k u^{|k-n|} u_1^{|k-n_1|}\ldots u_{r-1}^{|k-n_{r-1}|}, \end{gathered}\]
then for the modulus \(\delta_s(\alpha)\) or \(f_s(\alpha)\) we have
\[\begin{gathered} N G(w)\equiv A^{\lambda},\\ N G_1(u, u_1\ldots u_{r-1})\equiv a_{n_s}^{\lambda} \delta(\alpha)^{|n_s-n|}\cdot \delta_1(\alpha)^{|n_s-n_1|}\ldots \delta_{r-1}(\alpha)^{|n_s-n_{r-1}|}, \end{gathered}\]
and hence
\[E(\alpha) A^{\lambda}\equiv a_{n_s}^{\lambda}\cdot \delta(\alpha)^{|n_s-n|} \delta_1(\alpha)^{|n_s-n_1|}\ldots \delta_{r-1}(\alpha)^{|n_s-n_{r-1}|}\]
and, taking the indices with respect to \(f_s(\alpha)\),
\[\begin{aligned} \operatorname{Ind}_s E(\alpha)&\equiv (n_s-n) \operatorname{Ind}_s \delta(\alpha)+(n_s-n_1) \operatorname{Ind}_s \delta_1(\alpha)+\ldots\\ &\quad +(n_s-n_{r-1}) \operatorname{Ind}_s \delta_{r-1}(\alpha), \end{aligned} \tag{4.}\]
for the modulus \(\lambda\), for \(s=0,\penalty300  1,\penalty300  2,\penalty300  \ldots r-1\). If we express the unit \(E(\alpha)\) in terms of the fundamental units,
\[E(\alpha)=\alpha^{c} \varepsilon_1(\alpha)^{c_1} \varepsilon_2(\alpha)^{c_2}\ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}}\]
this system of \(r\) congruences agrees exactly with the system \Go{en-eq-1560-9}{(9.)} of \Go{en-30-s1}{§ 1} for the particular value \(k=0\). So if the determinant \(D(\alpha)\) is such that this system is independent, there is a complex number \(\Delta(w)\) such that
\[\Delta(w)=u^{n} u_1^{n_1}\ldots u_{r-1}^{n_{r-1}} E(u, u_1\ldots u_{r-1})\]
and
\[N\Delta(w)=\delta(\alpha)^{n} \delta_1(\alpha)^{n_1}\ldots \delta_{r-1}(\alpha)^{n_{r-1}} E(\alpha).\]

The equation
\[N E(u, u_1\ldots u_{r-1})=E(\alpha)\]
combined with \Go{en-eq-1575-3}{(3.)} gives \NFolio{K60}{105}\[N G(w)=N\left(\frac{G_1(u, u_1\ldots u_{r-1})}{E(u, u_1\ldots u_{r-1})}\right).\]
Moreover, \(u^{n} u_1^{n_1}\ldots u_{r-1}^{n_{r-1}} G_1(u, u_1\ldots u_{r-1})\) is an actual complex number in \(w\). Dividing it by \(\Delta(w)\) shows that
\[\frac{G_1(u, u_1\ldots u_{r-1})}{E(u, u_1\ldots u_{r-1})}\]
is likewise an actual complex number in \(w\), and is integral, since the denominator of this fraction is only a unit. If we now set
\[\frac{G_1(u, u_1\ldots u_{r-1})}{E(u, u_1\ldots u_{r-1})}=G_1(w)\]
we have
\[N G(w)=N G_1(w)\]
and
\[f(w)^{\lambda^{2}-1} f(w\alpha)=E(u, u_1\ldots u_{r-1}) G_1(w).\]
Since \(f(w)^{\lambda^{2}-1} f(w\alpha)\), as an actual complex number in \(u\), \(u_1\), \(\ldots\) \(u_{r-1}\), is determined only by the ideal factors it contains, we can attach any units in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\) to it or remove them from it. We can therefore omit the unit \(E(u, u_1\ldots u_{r-1})\), so that in \(G_1(w)\) we have an actual complex number in \(w\) with exactly the same ideal factors as \(f(w)^{\lambda^{2}-1} f(w\alpha)\).

The two equations
\[\begin{aligned} f(w)^{\lambda^{2}}&=G(w),\\ f(w)^{\lambda^{2}-1} f(w\alpha)&=G_1(w), \end{aligned}\]
show that \(f(w)\) is equivalent to \(f(w\alpha)\), since both are actual when multiplied by \(f(w)^{\lambda^{2}-1}\), and hence that \(f(w)\) is an ambiguous number. By theorem \Go{en-eq-1571-II}{II} of \Go{en-30-s2}{§ 2}, then, under the conditions stated there, \(f(w)\) can be represented as an actual complex number in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\). It follows that there is no ideal number \(f(w)\) at all that can be represented as actual in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\) when raised to the \(\lambda\)th power without itself being an actual number in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\). Thus:

\Sp{If the \(r\) congruences \Go{en-eq-1560-9}{(9.)} of \Go{en-30-s1}{§ 1} are not identities and are independent, and if they can be satisfied} \NFolio{K60}{106}\Sp{without requiring \(k\) to be zero, then the exponents of the lowest powers to which the ideal numbers in \(w\) must be raised to become actual complex numbers in \(u\), \(u_1\) \(\ldots\) \(u_{r-1}\) are never divisible by \(\lambda\).}

\Head{\SecMark{30-s4}{§ 4. Second Proof of the General Laws of Reciprocity}§ 4.\NL Second Proof of the General Laws of Reciprocity.}
Let \(\Delta(w)\) be one of the \(\lambda^{\mu+1}\) different actual complex numbers treated in full in \Go{en-30-s1}{§ 1}, specifically one whose norm does not contain the factor \(\varrho\). Then
\[N\Delta(w)=\delta(\alpha)^{n} \delta_1(\alpha)^{n_1}\ldots \delta_{r-1}(\alpha)^{n_{r-1}} \alpha^{c} \varepsilon_1(\alpha)^{c_1}\ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}} \tag{1.}\]
and the exponents \(n\), \(n_1\) \(\ldots\) \(n_{r-1}\), \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\) satisfy the \(r\) congruences:
\[\EqKey{en-eq-1580-2}\begin{aligned} 0&\equiv (n-n_s) \operatorname{Ind}_s \delta(\alpha)+(n_1-n_s) \operatorname{Ind}_s \delta_1(\alpha)+\ldots+(n_{r-1}-n_s) \operatorname{Ind}_s \delta_{r-1}(\alpha)\\ &\quad +c \operatorname{Ind}_s (\alpha)+c_1 \operatorname{Ind}_s \varepsilon_1(\alpha)+\ldots+c_{\mu-1} \operatorname{Ind}_s \varepsilon_{\mu-1}(\alpha), \end{aligned} \tag{2.}\]
\(\mo{\lambda}\), for \(s=0,\penalty300  1,\penalty300  2,\penalty300  \ldots r-1\). By theorem \Go{en-eq-1563-II}{II} of \Go{en-30-s1}{§ 1}, these are also the only conditions to which these exponents are subject, provided this system of \(r\) congruences is independent.

If we substitute for \(\delta(\alpha)\), \(\delta_1(\alpha)\ldots\) their values \(e(\alpha) f(\alpha)^{m}\), \(e_1(\alpha) f_1(\alpha)^{m_1}\), \(\ldots\), in which the primes \(f(\alpha)\), \(f_1(\alpha)\) \(\ldots\) are to be taken \Sp{in primary form}, and if for brevity we also set
\[\alpha^{c} \varepsilon_1(\alpha)^{c_1}\ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}}=E(\alpha)\]
then the \(r\) congruences \Go{en-eq-1580-2}{(2.)} can also be written as follows:
\[\EqKey{en-eq-1581-3}0\equiv \sum (n_t-n_s) m_t \operatorname{Ind}_s f_t(\alpha)+\sum (n_t-n_s) \operatorname{Ind}_s e_t(\alpha)+\operatorname{Ind}_s E(\alpha) \tag{3.}\]
\(\mo{\lambda}\), for \(s=0,\penalty300  1,\penalty300  2,\penalty300  \ldots r-1\), where the summation signs \(\sum\) refer to the values \(t=0,\penalty300  1,\penalty300  2,\penalty300  \ldots r-1\).

On the other hand, \(\Delta(w)\), as an actual complex number in \(w\), satisfies the general equation \Go{en-eq-1449-29}{(29.)} derived in \Go{en-28-s14}{§ 14} of the 1859 memoir. Here \(f(\alpha)^{mn}\cdot f_1(\alpha)^{m_1 n_1}\ldots f_{r-1}(\alpha)^{m_{r-1} n_{r-1}}\) is the primary number for \(N\Delta(w)\) and \(e(\alpha)^{n} e_1(\alpha)^{n_1}\ldots e_{r-1}(\alpha)^{n_{r-1}} E(\alpha)\) is the accompanying unit, while the determinant \(D(\alpha)\) in primary form is \(f(\alpha)^{m} f_1(\alpha)^{m_1}\) \NFolio{K60}{107}\(\ldots f_{r-1}(\alpha)^{m_{r-1}}\), with the accompanying unit \(e(\alpha) e_1(\alpha)\ldots e_{r-1}(\alpha)\). In this case the equation is written with the generalized Legendre symbol as follows:
\[\left(\frac{e(\alpha)^{n} e_1(\alpha)^{n_1}\ldots e_{r-1}(\alpha)^{n_{r-1}} E(\alpha)}{f(\alpha)^{m} f_1(\alpha)^{m_1}\ldots f_{r-1}(\alpha)^{m_{r-1}}}\right)=\left(\frac{e(\alpha) e_1(\alpha)\ldots e_{r-1}(\alpha)}{f(\alpha)^{mn} f_1(\alpha)^{m_1 n_1}\ldots f_{r-1}(\alpha)^{m_{r-1} n_{r-1}}}\right). \tag{4.}\]
If we use indices instead of the generalized Legendre symbol, the equation becomes the following congruence:
\[\sum\sum m_s n_t \operatorname{Ind}_s e_t(\alpha)+\sum m_s \operatorname{Ind}_s E(\alpha)\equiv \sum\sum m_s n_s \operatorname{Ind}_s e_t(\alpha) \tag{5.}\]
\(\mo{\lambda}\), where the two summation signs refer to the values \(s=0,\penalty300  1,\penalty300  2,\penalty300  \ldots r-1\) and \(t=0,\penalty300  1,\penalty300  2,\penalty300  \ldots r-1\).

If we combine this congruence with congruence \Go{en-eq-1581-3}{(3.)}, substituting the value of \(\operatorname{Ind}_s E(\alpha)\) from the latter into the former, we get:
\[\begin{aligned} &\sum\sum m_s n_t \operatorname{Ind}_s e_t(\alpha)-\sum\sum (n_t-n_s) m_t m_s \operatorname{Ind}_s f_t(\alpha)-\\ &-\sum\sum (n_t-n_s) m_s \operatorname{Ind}_s e_t(\alpha)\equiv \sum\sum m_s n_s \operatorname{Ind}_s e_t(\alpha), \end{aligned}\]
where the two summation signs again refer to all the values \(s=0,\penalty300  1,\penalty300  2,\penalty300  \ldots r-1\) and \(t=0,\penalty300  1,\penalty300  2,\penalty300  \ldots r-1\). Removing the terms that cancel one another now leaves
\[\sum\sum (n_t-n_s) m_t m_s \operatorname{Ind}_s f_t(\alpha)\equiv 0, \mo{\lambda}\]
for \(t=0,\penalty300  1,\penalty300  2,\penalty300  \ldots r-1\), \(s=0,\penalty300  1,\penalty300  2,\penalty300  \ldots r-1\). Or, if we combine into one each pair of terms that turn into one another when \(s\) and \(t\) are interchanged, we arrive at:
\[\EqKey{en-eq-1583-6}\sum\sum (n_t-n_s) m_t m_s \left(\operatorname{Ind}_s f_t(\alpha)-\operatorname{Ind}_t f_s(\alpha)\right)\equiv 0 \tag{6.}\]
where the two summation signs are to be taken only over the values \(t=1,\penalty300  2,\penalty300  3,\penalty300  \ldots r-1\) and \(s=0,\penalty300  1,\penalty300  2,\penalty300  \ldots t-1\).

To derive the simple laws of reciprocity from this general congruence, we need not only to single out the complex primes of the first kind, for which not all units are \(\lambda\)th power residues (cf. p. \Go{en-f-K52-129}{129} of the 1859 memoir), but also to look separately at certain relations that can hold among primes of the first kind.

Two primes of the first kind \(f(\alpha)\) and \(f_1(\alpha)\) that stand in the particular relation that, for any unit \(E(\alpha)\), the indices \(\operatorname{Ind} E(\alpha)\) and \(\operatorname{Ind}_1 E(\alpha)\) have, for the modulus \(\lambda\), the same ratio to \NFolio{K60}{108}one another will be called \Sp{similar primes}. If, however, the ratios of these two indices are not the same for all units, they will be called \Sp{dissimilar primes}. Since all units can be expressed in terms of the \(\mu-1\) fundamental units \(\varepsilon_1(\alpha)\), \(\varepsilon_2(\alpha)\) \(\ldots\) \(\varepsilon_{\mu-1}(\alpha)\) and the simple unit \(\alpha\), similar and dissimilar primes can also be defined as follows: if the same value of \(z\) satisfies the \(\mu\) congruences
\[\begin{aligned} \operatorname{Ind} \alpha&\equiv z \operatorname{Ind}_1 (\alpha),\\ \operatorname{Ind} \varepsilon_1(\alpha)&\equiv z \operatorname{Ind}_1 \varepsilon_1(\alpha),\\ \vdots\quad &\quad \vdots\\ \operatorname{Ind} \varepsilon_{\mu-1}(\alpha)&\equiv z \operatorname{Ind}_1 \varepsilon_{\mu-1}(\alpha), \end{aligned} \quad \mo{\lambda}\]
then the two primes \(f(\alpha)\) and \(f_1(\alpha)\) to which the indices \(\operatorname{Ind}\) and \(\operatorname{Ind}_1\) refer are similar primes; otherwise they are dissimilar.

First suppose that the determinant \(D(\alpha)\) contains only two different prime factors \(f(\alpha)\) and \(f_1(\alpha)\), and that these are, moreover, primes of the first kind, and dissimilar ones at that. Then
\[N\Delta(w)=\delta(\alpha)^{n} \delta_1(\alpha)^{n_1} \alpha^{c} \varepsilon_1(\alpha)^{c_1}\ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}}\]
and the exponents \(n\), \(n_1\), \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\) satisfy the two congruences
\[\begin{aligned} 0&\equiv (n-n_1) \operatorname{Ind} \delta_1(\alpha)+c \operatorname{Ind} \alpha+c_1 \operatorname{Ind} \varepsilon_1(\alpha)+\ldots+c_{\mu-1} \operatorname{Ind} \varepsilon_{\mu-1}(\alpha),\\ 0&\equiv (n_1-n) \operatorname{Ind}_1 \delta(\alpha)+c \operatorname{Ind}_1 \alpha+c_1 \operatorname{Ind}_1 \varepsilon_1(\alpha)+\ldots+c_{\mu-1} \operatorname{Ind}_1 \varepsilon_{\mu-1}(\alpha). \end{aligned} \tag{7.}\]
These two congruences are not identities and are independent of one another. For if either were satisfied identically, the indices of all units would necessarily be zero, so that the prime in question, \(f(\alpha)\) or \(f_1(\alpha)\), would be a prime of the second kind. And if they were dependent on one another, multiplying one by a certain number would have to make it equal to the other, so that \(f(\alpha)\) and \(f_1(\alpha)\) would have to be similar primes. By theorem \Go{en-eq-1563-II}{II} of \Go{en-30-s1}{§ 1}, it follows from the independence of these two congruences that the exponents \(n\), \(n_1\), \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\) can take all values that satisfy them, including in particular values for which \(n\) is not equal to \(n_1\). Congruence \Go{en-eq-1583-6}{(6.)}, which in this case has only one term, namely
\[(n_1-n) m_1 m \left(\operatorname{Ind} f_1(\alpha)-\operatorname{Ind}_1 f(\alpha)\right)\equiv 0\]
now gives, since \(n_1-n\) is not congruent to zero and neither \(m_1\) nor \(m\) is congruent to zero: \NFolio{K60}{109}\[\operatorname{Ind} f_1(\alpha)\equiv \operatorname{Ind}_1 f(\alpha) \tag{8.}\]
or, in Legendre symbols:
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_1(\alpha)}\right).\]
Thus: \Sp{For any two dissimilar primes of the first kind \(f(\alpha)\) and \(f_1(\alpha)\) the law of reciprocity holds:}
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_1(\alpha)}\right).\]

To prove the law of reciprocity also between two similar primes of the first kind \(f(\alpha)\) and \(f_1(\alpha)\), we must bring in a third prime factor \(f_2(\alpha)\) of the determinant. So let
\[\begin{gathered} D(\alpha)=\delta(\alpha) \delta_1(\alpha) \delta_2(\alpha),\\ \delta(\alpha)=e(\alpha) f(\alpha)^{m}, \quad \delta_1(\alpha)=e_1(\alpha) f_1(\alpha)^{m_1}, \quad \delta_2(\alpha)=e_2(\alpha) f_2(\alpha)^{m_2}. \end{gathered}\]
There are then \(\lambda^{\mu}\) different numbers \(\Delta(w)\) for which
\[N\Delta(w)=\delta(\alpha)^{n} \delta_1(\alpha)^{n_1} \delta_2(\alpha)^{n_2} E(\alpha)\]
where
\[E(\alpha)=\alpha^{c} \varepsilon_1(\alpha)^{c_1}\ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}}\]
and in which the exponents \(n\), \(n_1\), \(n_2\), \(c\), \(c_1\), \(\ldots\) \(c_{\mu-1}\) must satisfy the following three congruences:
\[\EqKey{en-eq-1587-9}\begin{aligned} (n-n_1) \operatorname{Ind} \delta_1(\alpha)+(n-n_2) \operatorname{Ind} \delta_2(\alpha)+\operatorname{Ind} E(\alpha)&\equiv 0,\\ (n_1-n) \operatorname{Ind}_1 \delta(\alpha)+(n_1-n_2) \operatorname{Ind}_1 \delta_2(\alpha)+\operatorname{Ind}_1 E(\alpha)&\equiv 0,\\ (n_2-n) \operatorname{Ind}_2 \delta(\alpha)+(n_2-n_1) \operatorname{Ind}_2 \delta_1(\alpha)+\operatorname{Ind}_2 E(\alpha)&\equiv 0. \end{aligned} \tag{9.}\]
Since \(f(\alpha)\) and \(f_1(\alpha)\) are similar primes, there is a particular number \(z\) that satisfies the congruence
\[\operatorname{Ind} E(\alpha)\equiv z \operatorname{Ind}_1 E(\alpha), \mo{\lambda}\]
for all the different units \(E(\alpha)\), and thus for all possible values of the exponents \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\). If, then, we multiply the second congruence by \(z\) and subtract it from the first, we get
\[\EqKey{en-eq-1587-10}\begin{aligned} &(n-n_1) \left(\operatorname{Ind} \delta_1(\alpha)+z \operatorname{Ind}_1 \delta(\alpha) \delta_2(\alpha)\right)+\\ &+(n-n_2) \left(\operatorname{Ind} \delta_2(\alpha)-z \operatorname{Ind}_1 \delta_2(\alpha)\right)\equiv 0. \end{aligned} \tag{10.}\]

The prime \(f_2(\alpha)\) is now to be chosen as a prime of the first kind, dissimilar to \(f(\alpha)\) and hence also to \(f_1(\alpha)\), and such that
\[\operatorname{Ind}_2 f(\alpha)-z \operatorname{Ind}_2 f_1(\alpha) \text{ not } \equiv 0.\]
\NFolio{K60}{110}That there really are primes \(f_2(\alpha)\) satisfying these conditions follows immediately from theorem \Go{en-eq-1468-I}{I} of \Go{en-28-s16}{§ 16} of the 1859 memoir, according to which there are infinitely many primes for which the indices of the actual complex numbers
\[f(\alpha)^{m}, f_1(\alpha)^{m_1}, \alpha, \varepsilon_1(\alpha), \ldots \varepsilon_{\mu-1}(\alpha)\]
are proportional to arbitrarily given numerical values for the modulus \(\lambda\).

If we replace the first of the three congruences \Go{en-eq-1587-9}{(9.)} with congruence \Go{en-eq-1587-10}{(10.)}, which came from combining the first with the second, and note that \(f_1(\alpha)\) and \(f_2(\alpha)\) are dissimilar primes of the first kind, for which the indices of the units are neither all zero nor all in the same ratio, we see that these three congruences are independent of one another provided only that congruence \Go{en-eq-1587-10}{(10.)} is not an identity. That it is not follows from \(\operatorname{Ind}_2 f(\alpha)-z \operatorname{Ind}_2 f_1(\alpha)\) being nonzero. For by the case of the law of reciprocity already proved for any two dissimilar primes of the first kind, \(\operatorname{Ind}_2 f(\alpha)\equiv \operatorname{Ind} f_2(\alpha)\) and \(\operatorname{Ind}_2 f_1(\alpha)\equiv \operatorname{Ind}_1 f_2(\alpha)\). The condition that this difference is nonzero thus gives
\[\operatorname{Ind} f_2(\alpha)-z \operatorname{Ind}_1 f_2(\alpha) \text{ not } \equiv 0,\]
and after multiplying by \(m_2\) and adding \(\operatorname{Ind} e_2(\alpha)-z \operatorname{Ind}_1 e_2(\alpha)\equiv 0\), it gives
\[\operatorname{Ind} \delta_2(\alpha)-z \operatorname{Ind}_1 \delta_2(\alpha) \text{ not } \equiv 0.\]
The linear congruence \Go{en-eq-1587-10}{(10.)}, in which the coefficient of \(n-n_2\) does not vanish, is therefore not an identity.

Since these three congruences are independent, the numbers \(n\), \(n_1\), \(n_2\), \(c\), \(c_1\), \(\ldots\) \(c_{\mu-1}\) can take all the values that satisfy them, and among these there are always some for which \(n-n_1\) is not congruent to zero.

Congruence \Go{en-eq-1583-6}{(6.)} gives, in the present case where \(r=3\):
\[\EqKey{en-eq-1591-11}\begin{aligned} &(n_1-n) m_1 m \left(\operatorname{Ind} f_1(\alpha)-\operatorname{Ind}_1 f(\alpha)\right)\\ &+(n_2-n) m_2 m \left(\operatorname{Ind} f_2(\alpha)-\operatorname{Ind}_2 f(\alpha)\right)\\ &+(n_2-n_1) m_2 m_1 \left(\operatorname{Ind}_1 f_2(\alpha)-\operatorname{Ind}_2 f_1(\alpha)\right)\equiv 0. \end{aligned} \tag{11.}\]
Now, by the case of the law of reciprocity already proved between dissimilar primes of the first kind, \(\operatorname{Ind}_1 f_2(\alpha)\equiv \operatorname{Ind}_2 f_1(\alpha)\) and \(\operatorname{Ind} f_2(\alpha)\equiv \operatorname{Ind}_2 f(\alpha)\), so what remains is \NFolio{K60}{111}\[(n_1-n) m_1 m (\operatorname{Ind} f_1(\alpha)-\operatorname{Ind}_1 f(\alpha))\equiv 0.\]
Since \(n\) and \(n_1\) can be chosen so that \(n_1-n\) is not congruent to zero, and neither \(m_1\) nor \(m\) is congruent to zero, it follows that
\[\operatorname{Ind} f_1(\alpha)\equiv \operatorname{Ind}_1 f(\alpha) \tag{12.}\]
or, in Legendre symbols:
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_1(\alpha)}\right).\]
Thus \Sp{the law of reciprocity also holds between any two similar primary primes of the first kind \(f(\alpha)\) and \(f_1(\alpha)\):}
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_1(\alpha)}\right).\]

Again let \(r=3\), with \(f(\alpha)\) an arbitrary prime of the second kind, \(f_1(\alpha)\) an arbitrary prime of the first kind, and \(f_2(\alpha)\) a prime of the first kind dissimilar to \(f_1(\alpha)\) for which \(\operatorname{Ind}_2 f(\alpha)\) is not congruent to zero.

Since the indices of all units taken with respect to \(f(\alpha)\) are congruent to zero, the first of the three congruences \Go{en-eq-1587-9}{(9.)} gives here:
\[(n-n_1) m_1 \operatorname{Ind} f_1(\alpha)+(n-n_2) m_2 \operatorname{Ind} f_2(\alpha)\equiv 0. \tag{13.}\]
Since \(f_2(\alpha)\) and \(f_1(\alpha)\) are primes of the first kind, for which the law of reciprocity has already been proved, congruence \Go{en-eq-1591-11}{(11.)} gives
\[\EqKey{en-eq-1593-14}(n_1-n) m_1 \left(\operatorname{Ind} f_1(\alpha)-\operatorname{Ind}_1 f(\alpha)\right)+(n_2-n) m_2 \left(\operatorname{Ind} f_2(\alpha)-\operatorname{Ind}_2 f(\alpha)\right)\equiv 0 \tag{14.}\]
and adding the preceding congruence to this one gives:
\[\EqKey{en-eq-1593-15}(n-n_1) m_1 \operatorname{Ind}_1 f(\alpha)+(n-n_2) m_2 \operatorname{Ind}_2 f(\alpha)\equiv 0. \tag{15.}\]

Now among the \(\lambda^{\mu}\) different complex numbers \(\Delta(w)\) whose norms do not contain the factor \(\varrho\), there must also be some for which \(n\equiv n_1\) and \(n\equiv n_2\) do not both hold. For these two congruences, together with those that follow from \Go{en-eq-1587-9}{(9.)},
\[\begin{aligned} c \operatorname{Ind}_1 (\alpha)+c_1 \operatorname{Ind}_1 \varepsilon_1(\alpha)+\ldots+c_{\mu-1} \operatorname{Ind}_1 \varepsilon_{\mu-1}(\alpha)&\equiv 0,\\ c \operatorname{Ind}_2 (\alpha)+c_1 \operatorname{Ind}_2 \varepsilon_1(\alpha)+\ldots+c_{\mu-1} \operatorname{Ind}_2 \varepsilon_{\mu-1}(\alpha)&\equiv 0, \end{aligned}\]
which are not identities and are independent of one another because \(f_1(\alpha)\) and \(f_2(\alpha)\) are dissimilar primes of the first kind, would make four independent congruences \NFolio{K60}{112}\(\mo{\lambda}\) among the \(\mu+3\) exponents \(n\), \(n_1\), \(n_2\), \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\), and so would limit the total number of essentially different numbers \(\Delta(w)\) whose norms do not contain the factor \(\varrho\) to \(\lambda^{\mu-1}\).

If, then, the number \(\Delta(w)\) is chosen so that \(n\equiv n_1\) and \(n\equiv n_2\) do not both hold, and if we first consider the case where \(\operatorname{Ind}_1 f(\alpha)\equiv 0\), congruence \Go{en-eq-1593-15}{(15.)} shows that in this case we must have \(n\equiv n_2\). Since \(n\) is then not congruent to \(n_1\), it follows from congruence \Go{en-eq-1593-14}{(14.)} that \(\operatorname{Ind} f_1(\alpha)\equiv 0\). Thus: \Sp{If any prime of the second kind is a residue modulo a prime of the first kind, then the latter is also a residue modulo the former.}

Suppose now that \(\operatorname{Ind}_1 f(\alpha)\) is not congruent to zero. Then by congruence \Go{en-eq-1593-15}{(15.)} \(n-n_2\) too is not congruent to zero, and neither is \(n-n_1\). Congruence \Go{en-eq-1593-14}{(14.)} then shows that if \(\operatorname{Ind} f_2(\alpha)\equiv \operatorname{Ind}_2 f(\alpha)\), we must also have \(\operatorname{Ind} f_1(\alpha)\equiv \operatorname{Ind}_1 f(\alpha)\). That is, if the law of reciprocity holds for \(f_2(\alpha)\) and \(f(\alpha)\), it must also hold for \(f_1(\alpha)\) and \(f(\alpha)\).

Besides the conditions already imposed on the prime \(f_2(\alpha)\), that it be a prime of the first kind dissimilar to \(f_1(\alpha)\) and that \(\operatorname{Ind}_2 f(\alpha)\) not be congruent to zero, I now impose one more: all the primes conjugate to \(f(\alpha)\) are to be residues modulo \(f_2(\alpha)\), but \(f(\alpha)\) itself is to be a non-residue. If \(f(\alpha)\) is a prime factor of \(q\), and \(q\) is a prime belonging to the exponent \(f\) for the modulus \(\lambda\), so that \(q^{f}\equiv 1, \mo{\lambda}\) but no lower power of \(q\) is congruent to one, then, as is well known, \(f(\alpha)\) is composed only of the periods of \(f\) terms each that can be formed from the roots \(\alpha\), \(\alpha^{2}\), \(\ldots\) \(\alpha^{\lambda-1}\). And if \(\lambda-1=ef\), there are \(e\) conjugate numbers \(f(\alpha)\), \(f\left(\alpha^{\gamma}\right)\) \(\ldots\) \(f\left(\alpha^{\gamma^{e-1}}\right)\), where \(\gamma\) denotes a primitive root of \(\lambda\). The additional conditions that \(f_2(\alpha)\) is to satisfy, then, are that \(\operatorname{Ind}_2 f\left(\alpha^{\gamma}\right)\), \(\operatorname{Ind}_2 f\left(\alpha^{\gamma^{2}}\right)\) \(\ldots\) \(\operatorname{Ind}_2 f\left(\alpha^{\gamma^{e-1}}\right)\) be congruent to zero, but \(\operatorname{Ind}_2 f(\alpha)\) not be congruent to zero. It follows at once from the general theorem \Go{en-eq-1468-I}{I} of \Go{en-28-s16}{§ 16} of the earlier memoir that there are infinitely many primes \(f_2(\alpha)\) satisfying these conditions together with the ones above, because the complex numbers
\[f(\alpha), f\left(\alpha^{\gamma}\right), \ldots f\left(\alpha^{\gamma^{e-1}}\right), \alpha, \varepsilon_1(\alpha), \ldots \varepsilon_{\mu-1}(\alpha)\]
to which these conditions refer have the property required by the theorem: a product of their powers cannot be \NFolio{K60}{113}a \(\lambda\)th power unless all the exponents are individually multiples of \(\lambda\).

It follows from the conditions imposed on \(f_2(\alpha)\) that this complex number must be a prime factor of a prime \(p\) of the form \(n\lambda+1\). For the non-complex number \(q=f(\alpha) f\left(\alpha^{\gamma}\right)\ldots f\left(\alpha^{\gamma^{e-1}}\right)\) is a non-residue modulo \(f_2(\alpha)\), since the first factor \(f(\alpha)\) is a non-residue and the remaining factors are residues; and a non-complex number can be a non-residue only modulo complex primes whose norms are primes of the form \(n\lambda+1\).

If we now apply the one reciprocity equation that cyclotomy provides, namely
\[\EqKey{en-eq-1599-16}\left(\frac{f_2(\alpha)}{f(\alpha)}\right)\left(\frac{f_2(\alpha)}{f(\alpha^{\gamma})}\right)\ldots\left(\frac{f_2(\alpha)}{f\left(\alpha^{\gamma^{e-1}}\right)}\right)=\left(\frac{f(\alpha)}{f_2(\alpha)}\right)\left(\frac{f(\alpha^{\gamma})}{f_2(\alpha)}\right)\ldots\left(\frac{f\left(\alpha^{\gamma^{e-1}}\right)}{f_2(\alpha)}\right) \tag{16.}\]
then the conditions imposed on \(f_2(\alpha)\) give
\[\left(\frac{f\left(\alpha^{\gamma}\right)}{f_2(\alpha)}\right)=1, \quad \left(\frac{f\left(\alpha^{\gamma^{2}}\right)}{f_2(\alpha)}\right)=1, \ldots \left(\frac{f\left(\alpha^{\gamma^{e-1}}\right)}{f_2(\alpha)}\right)=1\]
and since it was proved above that if a prime of the second kind is a residue modulo a prime of the first kind, the latter must also be a residue modulo the former, we also have
\[\left(\frac{f_2(\alpha)}{f\left(\alpha^{\gamma}\right)}\right)=1, \quad \left(\frac{f_2(\alpha)}{f\left(\alpha^{\gamma^{2}}\right)}\right)=1, \ldots \left(\frac{f_2(\alpha)}{f\left(\alpha^{\gamma^{e-1}}\right)}\right)=1\]
and consequently
\[\left(\frac{f_2(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_2(\alpha)}\right)\]
or
\[\operatorname{Ind} f_2(\alpha)\equiv \operatorname{Ind}_2 f(\alpha).\]
Congruence \Go{en-eq-1593-14}{(14.)} therefore gives:
\[(n_1-n) m_1 \left(\operatorname{Ind} f_1(\alpha)-\operatorname{Ind}_1 f(\alpha)\right)\equiv 0 \tag{17.}\]
and since \(n_1-n\) and \(m_1\) are not congruent to zero:
\[\operatorname{Ind} f_1(\alpha)\equiv \operatorname{Ind}_1 f(\alpha)\]
or
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_1(\alpha)}\right)\]
where \(f(\alpha)\) and \(f_1(\alpha)\) are subject to no restrictions other than \NFolio{K60}{114}that one is a prime of the second kind, the other a prime of the first kind, and that \(\operatorname{Ind}_1 f(\alpha)\) is not congruent to zero. This equation shows that if one of the two primes is a non-residue modulo the other, then the other must also be a non-residue modulo the first. It follows at once that if one is a residue modulo the other, then the other must also be a residue modulo the first, so this reciprocity equation must remain valid even if \(\operatorname{Ind}_1 f(\alpha)\) is congruent to zero. Thus: \Sp{For any two primary primes \(f(\alpha)\) and \(f_1(\alpha)\), one of the first kind and the other of the second, the law of reciprocity holds:}
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_1(\alpha)}\right).\]

Finally, to prove the law of reciprocity between any two primes of the second kind, we must use complex numbers \(\Delta(w)\) for which the determinant \(D(\alpha)\) contains four different prime factors. So let \(D(\alpha)=\delta(\alpha) \delta_1(\alpha) \delta_2(\alpha) \delta_3(\alpha)\), let \(f(\alpha)\) and \(f_1(\alpha)\) be two arbitrary primes of the second kind, and let \(f_2(\alpha)\) and \(f_3(\alpha)\) be two primes of the first kind, with
\[\begin{aligned} N\Delta(w)&=\delta(\alpha)^{n} \delta_1(\alpha)^{n_1} \delta_2(\alpha)^{n_2} \delta_3(\alpha)^{n_3} E(\alpha),\\ E(\alpha)&=\alpha^{c} \varepsilon_1(\alpha)^{c_1}\ldots \varepsilon_{\mu-1}(\alpha)^{c_{\mu-1}}. \end{aligned}\]
Since by the cases of the law of reciprocity already proved \(\operatorname{Ind}_s f_t(\alpha)-\operatorname{Ind}_t f_s(\alpha)\equiv 0\) whenever \(f_s(\alpha)\) and \(f_t(\alpha)\) are not both primes of the second kind, only the first term of the general congruence \Go{en-eq-1583-6}{(6.)} remains here, and we have:
\[\EqKey{en-eq-1600-18}(n_1-n) m_1 m \left(\operatorname{Ind} f_1(\alpha)-\operatorname{Ind}_1 f(\alpha)\right)\equiv 0. \tag{18.}\]
This congruence gives the desired law of reciprocity unless \(n_1\equiv n\). All that remains, then, is to prove that the complex number \(\Delta(w)\) can always be chosen so that the exponents \(n\) and \(n_1\) are not congruent.

To this end, I impose the following further conditions on the two primes of the first kind \(f_2(\alpha)\) and \(f_3(\alpha)\): the prime \(f_2(\alpha)\) is to be chosen so that \(\operatorname{Ind}_2 f(\alpha)\equiv 0\) but \(\operatorname{Ind}_2 f_1(\alpha)\) is not congruent to zero, and the prime \(f_3(\alpha)\) is to be chosen so that it is dissimilar to the prime \(f_2(\alpha)\) and so that \(\operatorname{Ind}_3 f(\alpha)\) is not congruent to zero, \NFolio{K60}{115}but \(\operatorname{Ind}_3 f_1(\alpha)\equiv 0\). The existence of such primes \(f_2(\alpha)\) and \(f_3(\alpha)\) again follows immediately from the general theorem \Go{en-eq-1468-I}{I} of \Go{en-28-s16}{§ 16} of the earlier memoir. Since the law of reciprocity holds between any two primes, one of the first kind and the other of the second, the conditions imposed on \(f_2(\alpha)\) and \(f_3(\alpha)\) also imply that \(\operatorname{Ind} f_2(\alpha)\equiv 0\), that \(\operatorname{Ind}_1 f_2(\alpha)\) is not congruent to zero, that \(\operatorname{Ind} f_3(\alpha)\) is not congruent to zero, and that \(\operatorname{Ind}_1 f_3(\alpha)\equiv 0\).

The first two of the four congruences that determine the exponents \(n\), \(n_1\), \(n_2\), \(n_3\), \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\) now give, if we leave out all terms that are congruent to zero by the conditions imposed on the primes \(f(\alpha)\), \(f_1(\alpha)\), \(f_2(\alpha)\), \(f_3(\alpha)\):
\[\begin{aligned} (n_1-n) m_1 \operatorname{Ind} f_1(\alpha)+(n_3-n) m_3 \operatorname{Ind} f_3(\alpha)&\equiv 0,\\ (n-n_1) m \operatorname{Ind}_1 f(\alpha)+(n_2-n_1) m_2 \operatorname{Ind}_1 f_2(\alpha)&\equiv 0. \end{aligned}\]

Now if \(n\equiv n_1\), then by these two congruences we would also have \(n\equiv n_3\) and \(n_1\equiv n_2\), hence also \(n\equiv n_2\). In this case the third and fourth of the congruences that determine the exponents \(n\), \(n_1\), \(n_2\), \(n_3\), \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\) give:
\[\begin{aligned} 0&\equiv c \operatorname{Ind}_2 (\alpha)+c_1 \operatorname{Ind}_2 \varepsilon_1(\alpha)+\ldots+c_{\mu-1} \operatorname{Ind}_2 \varepsilon_{\mu-1}(\alpha),\\ 0&\equiv c \operatorname{Ind}_3 (\alpha)+c_1 \operatorname{Ind}_3 \varepsilon_1(\alpha)+\ldots+c_{\mu-1} \operatorname{Ind}_3 \varepsilon_{\mu-1}(\alpha). \end{aligned}\]
These are two congruences among the exponents \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\) that are not identities and are independent of one another, because \(f_2(\alpha)\) and \(f_3(\alpha)\) are dissimilar primes of the first kind. But these two congruences, together with the three congruences \(n\equiv n_1\), \(n\equiv n_2\), \(n\equiv n_3\), would make five independent congruences among the \(\mu+4\) exponents \(n\), \(n_1\), \(n_2\), \(n_3\), \(c\), \(c_1\) \(\ldots\) \(c_{\mu-1}\), which would limit the number of all their possible combinations of values to \(\lambda^{\mu-1}\). There would thus be only \(\lambda^{\mu-1}\) essentially different complex numbers \(\Delta(w)\), which is absurd, since their number is \(\lambda^{\mu}\). So there must also be complex numbers \(\Delta(w)\) for which \(n-n_1\) is not congruent to zero. It therefore follows necessarily from congruence \Go{en-eq-1600-18}{(18.)} that
\[\operatorname{Ind} f_1(\alpha)\equiv \operatorname{Ind}_1 f(\alpha)\]
or, in Legendre symbols:
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_1(\alpha)}\right).\]
\NFolio{K60}{116}Thus \Sp{this law of reciprocity also holds between any two primary primes of the second kind \(f(\alpha)\) and \(f_1(\alpha)\).}

Putting together the particular cases we have proved, we have the complete proof of the general law of reciprocity for any two primary complex primes \(f(\alpha)\) and \(f_1(\alpha)\):
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_1(\alpha)}\right).\]

\Head{\SecMark{30-s5}{§ 5. Third Proof of the General Laws of Reciprocity}§ 5.\NL Third Proof of the General Laws of Reciprocity.}
If we first apply the general theorem proved in \Go{en-30-s3}{§ 3} to the particular case in which the determinant \(D(\alpha)\) of the complex numbers in \(w\) contains only \Sp{one} prime factor, so that \(D(\alpha)=e(\alpha) f(\alpha)^{m}\), it shows that the exponents of the lowest powers to which the ideal numbers in \(w\) must be raised to become actual complex numbers in \(w\) are never divisible by \(\lambda\), provided the congruence
\[0\equiv k \operatorname{Ind} \varrho+c \operatorname{Ind} (\alpha)+c_1 \operatorname{Ind} \varepsilon_1(\alpha)+\ldots+c_{\mu-1} \operatorname{Ind} \varepsilon_{\mu-1}(\alpha)\]
is not satisfied identically and admits other values for \(k\) besides \(k=0\). These two conditions are obviously met if \(f(\alpha)\) is a prime of the first kind.

So let \(f(\alpha)\) be a primary complex prime of the first kind, and let \(\varphi(\alpha)\) be any other primary complex prime of the first kind. Then the unit \(e(\alpha)\) contained in \(D(\alpha)=e(\alpha) f(\alpha)^{m}\) can always be chosen so that
\[\EqKey{en-eq-1607-1}\left(\frac{e(\alpha) f(\alpha)^{m}}{\varphi(\alpha)}\right)=1. \tag{1.}\]
This equation is the necessary and sufficient condition for \(\varphi(\alpha)\) to be decomposable into \(\lambda\) ideal complex prime factors in \(w\). Let \(\varphi(w)\) therefore be an ideal prime factor of \(\varphi(\alpha)\), and let \(H\) be the exponent of the power to which \(\varphi(w)\) must be raised for \(\varphi(w)^{H}\) to be an actual complex number in \(w\). Then \(H\) is not divisible by \(\lambda\). Let further
\[N\varphi(w)^{H}=\varphi(\alpha)^{H} E(\alpha).\]
By the general condition \Go{en-eq-1449-29}{(29.)} derived in \Go{en-28-s14}{§ 14} of the 1859 memoir, which all actual complex numbers in \NFolio{K60}{117}\(w\) must satisfy, we have:
\[\left(\frac{E(\alpha)}{f(\alpha)^{m}}\right)=\left(\frac{e(\alpha)}{\varphi(\alpha)^{H}}\right)\]
or, what comes to the same thing:
\[\EqKey{en-eq-1607-2}\left(\frac{E(\alpha)}{f(\alpha)}\right)^{m}=\left(\frac{e(\alpha)}{\varphi(\alpha)}\right)^{H}. \tag{2.}\]
And since the norm of the actual complex number \(\varphi(w)^{H}\) is congruent to a \(\lambda\)th power with respect to the prime factor \(f(\alpha)\) of the determinant, we have
\[\EqKey{en-eq-1607-3}\left(\frac{\varphi(\alpha)^{H} E(\alpha)}{f(\alpha)}\right)=1. \tag{3.}\]
Eliminating \(\left(\frac{e(\alpha)}{\varphi(\alpha)}\right)\) and \(\left(\frac{E(\alpha)}{f(\alpha)}\right)\) from the three equations \Go{en-eq-1607-1}{(1.)}, \Go{en-eq-1607-2}{(2.)}, and \Go{en-eq-1607-3}{(3.)} now gives
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{mH}=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)^{mH}\]
and since neither \(m\) nor \(H\) is divisible by \(\lambda\):
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right). \tag{4.}\]
\Sp{This proves the law of reciprocity for any two primary complex primes \(f(\alpha)\) and \(\varphi(\alpha)\) of the first kind.}

We should note here that in the very special case where \(\varphi(\alpha)\) is a prime of the first kind for which all the units formed from the periods of two terms, \(\alpha+\alpha^{-1}\), \(\alpha^{2}+\alpha^{-2}\), are \(\lambda\)th power residues and only the unit \(\alpha^{k}\) is a non-residue, and where at the same time \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=1\), the unit \(e(\alpha)\) cannot be chosen to satisfy both equation \Go{en-eq-1607-1}{(1.)} and the condition generally imposed on the determinant \(D(\alpha)\), that \(D(\alpha)-1\) be divisible by \(\varrho\) but not by \(\varrho^{2}\). This, however, leaves no gap in the proof just given, since it is enough to have proved the law of reciprocity for all non-residues; its validity for residues then follows immediately. Cf. the first proof in the 1859 memoir, p. \Go{en-f-K52-148}{148}.

If we take \(\varphi(\alpha)\) to be a complex prime of the second kind, so that \(\left(\frac{e(\alpha)}{\varphi(\alpha)}\right)=1\) for any unit \(e(\alpha)\), then equation \Go{en-eq-1607-1}{(1.)} \NFolio{K60}{118}is still satisfied in the case where \(\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=1\). Thus the law of reciprocity holds in this case too: \Sp{If a primary prime of the first kind is a \(\lambda\)th power residue modulo a primary prime of the second kind, then the latter is also a \(\lambda\)th power residue modulo the former.}

To prove the remaining cases of the general law of reciprocity, we must use complex numbers in \(w\) whose determinant contains two different prime factors. So let
\[D(\alpha)=\delta(\alpha) \delta_1(\alpha)=e(\alpha) f(\alpha)^{m}\cdot e_1(\alpha) f_1(\alpha)^{m_1}\]
where \(f(\alpha)\) and \(f_1(\alpha)\) are to be primary, and \(m\) and \(m_1\) are not to be divisible by \(\lambda\) and are to be chosen so that \(f(\alpha)^{m}\) and \(f_1(\alpha)^{m_1}\) are actual. In addition, let \(f(\alpha)\) be a prime of the second kind and \(f_1(\alpha)\) a prime of the first kind, specifically one that is a non-residue modulo \(f(\alpha)\), so that \(\operatorname{Ind} f_1(\alpha)\) is not congruent to zero.

By the general theorem proved in \Go{en-30-s3}{§ 3}, the least exponents of the powers to which the ideal numbers in \(w\) must be raised to become representable as actual complex numbers in \(u\), \(u_1\) are never divisible by \(\lambda\), provided the two congruences
\[\begin{aligned} 0&\equiv (n_1-n) \operatorname{Ind} \delta_1(\alpha)+k \operatorname{Ind} \varrho+c \operatorname{Ind} (\alpha)+c_1 \operatorname{Ind} \varepsilon_1(\alpha)+\ldots+c_{\mu-1} \operatorname{Ind} \varepsilon_{\mu-1}(\alpha),\\ 0&\equiv (n-n_1) \operatorname{Ind}_1 \delta(\alpha)+k \operatorname{Ind}_1 \varrho+c \operatorname{Ind}_1 (\alpha)+c_1 \operatorname{Ind}_1 \varepsilon_1(\alpha)+\ldots+c_{\mu-1} \operatorname{Ind}_1 \varepsilon_{\mu-1}(\alpha), \end{aligned}\]
are not identities and are independent of one another, and admit values of \(k\) other than \(k\equiv 0\). Since \(f(\alpha)\) is a prime of the second kind, for which the indices of all units are congruent to zero, the first of these congruences gives:
\[0\equiv (n_1-n) m_1 \operatorname{Ind} f_1(\alpha)+k \operatorname{Ind} \varrho.\]
It is not satisfied identically, since \(\operatorname{Ind} f_1(\alpha)\) is not congruent to zero. Nor is the second satisfied identically, since \(f_1(\alpha)\) is a prime of the first kind, for which the indices of the units \(\alpha\), \(\varepsilon_1(\alpha)\) \(\ldots\) \(\varepsilon_{\mu-1}(\alpha)\) are not all congruent to zero. For the same reason the second is also independent of the first. Under the conditions imposed on \(f(\alpha)\) and \(f_1(\alpha)\), then, the exponents of the lowest powers to which the ideal numbers in \(w\) must be raised to be representable as actual complex numbers in \(u\), \(u_1\) are here never divisible by \(\lambda\).

\NFolio{K60}{119}Now let \(\varphi(\alpha)\) be a complex prime, to be taken as primary, that satisfies the condition \(\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=1\), that is,
\[\EqKey{en-eq-1612-5}\left(\frac{e(\alpha) f(\alpha)^{m} e_1(\alpha) f_1(\alpha)^{m_1}}{\varphi(\alpha)}\right)=1. \tag{5.}\]
Then \(\varphi(\alpha)\) is decomposable into \(\lambda\) ideal prime factors in \(w\), and if \(\varphi(w)\) is one of these prime factors of \(\varphi(\alpha)\), then \(\varphi(w)^{H}\) can be represented as an actual complex number in \(u\), \(u_1\), with \(H\) not divisible by \(\lambda\). Let, then,
\[\varphi(w)^{H}=F(u, u_1).\]
We have
\[N F(u, u_1)=\varphi(\alpha)^{H} E(\alpha)\]
where \(E(\alpha)\) is a unit. The general form of every actual complex number in \(u\), \(u_1\),
\[F(u, u_1)=\sum a_k u^{|k-n|} u_1^{|k-n_1|}\]
gives, when the norm is considered for the modulus \(\delta(\alpha)\) or \(f(\alpha)\) and for the modulus \(\delta_1(\alpha)\) or \(f_1(\alpha)\):
\[\begin{aligned} N F(u, u_1)&\equiv a_n^{\lambda} \delta_1(\alpha)^{n-n_1}, \quad \mo{\delta(\alpha)},\\ N F(u, u_1)&\equiv a_{n_1}^{\lambda} \delta(\alpha)^{n_1-n}, \quad \mo{\delta_1(\alpha)}, \end{aligned}\]
and these two congruences give
\[\EqKey{en-eq-1612-6}\left(\frac{\varphi(\alpha)^{H} E(\alpha)}{f(\alpha)}\right)=\left(\frac{e_1(\alpha) f_1(\alpha)^{m_1}}{f(\alpha)}\right)^{n-n_1} \tag{6.}\]
\[\EqKey{en-eq-1612-7}\left(\frac{\varphi(\alpha)^{H} E(\alpha)}{f_1(\alpha)}\right)=\left(\frac{e(\alpha) f(\alpha)^{m}}{f_1(\alpha)}\right)^{n_1-n}. \tag{7.}\]
Finally, \(u^{n} u_1^{n_1} F(u, u_1)\) is an actual complex number in \(w\) whose norm, equal to \(\delta(\alpha)^{n}\penalty700 \delta_1(\alpha)^{n_1}\penalty700 \varphi(\alpha)^{H}\penalty700 E(\alpha)\), contains the primary part \(f(\alpha)^{mn} f_1(\alpha)^{m_1 n_1} \varphi(\alpha)^{H}\) and the unit \(e(\alpha)^{n} e_1(\alpha)^{n_1} E(\alpha)\). Thus the general equation \Go{en-eq-1449-29}{(29.)} of \Go{en-28-s14}{§ 14} of the 1859 memoir holds for it, giving in the present case:
\[\EqKey{en-eq-1612-8}\left(\frac{e(\alpha)^{n} e_1(\alpha)^{n_1} E(\alpha)}{f(\alpha)^{m} f_1(\alpha)^{m_1}}\right)=\left(\frac{e(\alpha) e_1(\alpha)}{f(\alpha)^{mn} f_1(\alpha)^{m_1 n_1} \varphi(\alpha)^{H}}\right). \tag{8.}\]

\NFolio{K60}{120}If we use indices instead of Legendre symbols, and denote the index taken with respect to the prime \(\varphi(\alpha)\) by \(\operatorname{ind}\) and those taken with respect to \(f(\alpha)\) and \(f_1(\alpha)\), as above, by \(\operatorname{Ind}\) and \(\operatorname{Ind}_1\), the four equations \Go{en-eq-1612-5}{(5.)}, \Go{en-eq-1612-6}{(6.)}, \Go{en-eq-1612-7}{(7.)}, and \Go{en-eq-1612-8}{(8.)} just found can also be written as follows:
\[\operatorname{ind} e(\alpha)+\operatorname{ind} e_1(\alpha)+m \operatorname{ind} f(\alpha)+m_1 \operatorname{ind} f_1(\alpha)\equiv 0 \tag{9.}\]
\[\EqKey{en-eq-1613-10}H \operatorname{Ind} \varphi(\alpha)+\operatorname{Ind} E(\alpha)-(n-n_1) \operatorname{Ind} e_1(\alpha)-(n-n_1) m_1 \operatorname{Ind} f_1(\alpha)\equiv 0 \tag{10.}\]
\[H \operatorname{Ind}_1 \varphi(\alpha)+\operatorname{Ind}_1 E(\alpha)+(n-n_1) \operatorname{Ind}_1 e(\alpha)+(n-n_1) m \operatorname{Ind}_1 f(\alpha)\equiv 0 \tag{11.}\]
\[\begin{aligned} &m_1 (n-n_1) \operatorname{Ind}_1 e(\alpha)-m (n-n_1) \operatorname{Ind} e_1(\alpha)+m \operatorname{Ind} E(\alpha)+\\ &\quad +m_1 \operatorname{Ind}_1 E(\alpha)-H \operatorname{ind} e(\alpha)-H \operatorname{ind} e_1(\alpha)\equiv 0. \end{aligned} \tag{12.}\]
Multiplying these four congruences, in order, by \(H\), \(-m\), \(-m_1\), \(1\), and adding them gives:
\[\EqKey{en-eq-1613-13}\begin{aligned} &mH \left(\operatorname{ind} f(\alpha)-\operatorname{Ind} \varphi(\alpha)\right)+m_1 H \left(\operatorname{ind} f_1(\alpha)-\operatorname{Ind}_1 \varphi(\alpha)\right)+\\ &\quad +m m_1 (n-n_1) \left(\operatorname{Ind} f_1(\alpha)-\operatorname{Ind}_1 f(\alpha)\right)\equiv 0. \end{aligned} \tag{13.}\]

First let \(\varphi(\alpha)\) be a prime of the first kind. Then for the two primes \(f_1(\alpha)\) and \(\varphi(\alpha)\) the law of reciprocity \(\operatorname{ind} f_1(\alpha)\equiv \operatorname{Ind}_1 \varphi(\alpha)\) holds. Congruence \Go{en-eq-1613-13}{(13.)} therefore becomes
\[\EqKey{en-eq-1614-14}H \left(\operatorname{ind} f(\alpha)-\operatorname{Ind} \varphi(\alpha)\right)+m_1 (n-n_1) \left(\operatorname{Ind} f_1(\alpha)-\operatorname{Ind}_1 f(\alpha)\right)\equiv 0. \tag{14.}\]
Moreover, since \(f(\alpha)\) is a prime of the second kind, for which the indices of all units are congruent to zero, congruence \Go{en-eq-1613-10}{(10.)} gives
\[H \operatorname{Ind} \varphi(\alpha)-m_1 (n-n_1) \operatorname{Ind} f_1(\alpha)\equiv 0 \tag{15.}\]
and adding this congruence to the preceding one gives:
\[\EqKey{en-eq-1614-16}H \operatorname{ind} f(\alpha)-m_1 (n-n_1) \operatorname{Ind}_1 f(\alpha)\equiv 0. \tag{16.}\]

In addition to the conditions already imposed on the prime \(\varphi(\alpha)\), that it be a prime of the first kind and that \(\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=1\), that is, \(\operatorname{ind} D(\alpha)\equiv 0\), we now require that all the conjugates of \(f(\alpha)\) be residues modulo \(\varphi(\alpha)\), but that \(f(\alpha)\) itself be a non-residue. These conditions can always be met by the general theorem \Go{en-eq-1468-I}{I} of \Go{en-28-s16}{§ 16} of the 1859 memoir. The one reciprocity equation between \(\varphi(\alpha)\) and \(f(\alpha)\) that cyclotomy provides, \Go{en-eq-1599-16}{(16.)} of \Go{en-30-s4}{§ 4}, then gives, in the same way as was worked out in more detail in the first proof on p. \Go{en-f-K52-154}{154} of the 1859 memoir and also in the corresponding passage of the second proof:
\[\operatorname{ind} f(\alpha)\equiv \operatorname{Ind} \varphi(\alpha).\]
\NFolio{K60}{121}Congruence \Go{en-eq-1614-14}{(14.)} thus becomes
\[m_1 (n-n_1) \left(\operatorname{Ind} f_1(\alpha)-\operatorname{Ind}_1 f(\alpha)\right)\equiv 0. \tag{17.}\]

Now \(n-n_1\) is not congruent to zero, for if \(n-n_1\equiv 0\), then since \(H\) is not congruent to zero, congruence \Go{en-eq-1614-16}{(16.)} would force \(\operatorname{ind} f(\alpha)\equiv 0\), contrary to the assumption that \(f(\alpha)\) is a non-residue modulo \(\varphi(\alpha)\). Since \(m_1\) is moreover not divisible by \(\lambda\), it follows that
\[\EqKey{en-eq-1616-18}\operatorname{Ind} f_1(\alpha)\equiv \operatorname{Ind}_1 f(\alpha) \tag{18.}\]
or, in Legendre symbols:
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_1(\alpha)}\right)\]
where the prime of the second kind \(f(\alpha)\) is entirely arbitrary, and the prime of the first kind \(f_1(\alpha)\) is subject only to the one condition that \(\operatorname{Ind} f_1(\alpha)\) is not congruent to zero. But by the particular case of the law of reciprocity already proved between a prime of the second kind and one of the first, the same congruence \Go{en-eq-1616-18}{(18.)} is also true if \(\operatorname{Ind} f_1(\alpha)\equiv 0\), so that this restriction too falls away. Thus: \Sp{For any two primary complex numbers \(f(\alpha)\) and \(f_1(\alpha)\), one of the first kind and the other of the second, the law of reciprocity holds:}
\[\left(\frac{f_1(\alpha)}{f(\alpha)}\right)=\left(\frac{f(\alpha)}{f_1(\alpha)}\right).\]

To prove the law of reciprocity also for any two primary primes of the second kind, I take \(\varphi(\alpha)\) to be a prime of the second kind, while \(f(\alpha)\) and \(f_1(\alpha)\) retain the meanings assigned to them above: \(f(\alpha)\) is a prime of the second kind, \(f_1(\alpha)\) is a prime of the first kind, and \(\operatorname{Ind} f_1(\alpha)\) is not congruent to zero.

Since by the case of the law of reciprocity just proved \(\operatorname{Ind} f_1(\alpha)\equiv \operatorname{Ind}_1 f(\alpha)\) and \(\operatorname{ind} f_1(\alpha)\equiv \operatorname{Ind}_1 \varphi(\alpha)\), congruence \Go{en-eq-1613-13}{(13.)} now gives:
\[mH \left(\operatorname{ind} f(\alpha)-\operatorname{Ind} \varphi(\alpha)\right)\equiv0\]
and since neither \(m\) nor \(H\) is divisible by \(\lambda\):
\[\operatorname{ind} f(\alpha)\equiv\operatorname{Ind} \varphi(\alpha)\]
or, in Legendre symbols:
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right).\]
\NFolio{K60}{122}The number \(\varphi(\alpha)\) is subject here to the condition \(\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)=1\). If we substitute for \(D(\alpha)\) its value \(e(\alpha) f(\alpha)^{m} e_1(\alpha) f_1(\alpha)^{m_1}\) and note that for the prime of the second kind \(\varphi(\alpha)\) the units \(e(\alpha)\) and \(e_1(\alpha)\) are \(\lambda\)th power residues, this condition gives
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)^{m}\left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right)^{m_1}=1.\]
By a suitable choice of the prime of the first kind \(f_1(\alpha)\) and its exponent \(m_1\), this condition can always be satisfied for any primes \(f(\alpha)\) and \(\varphi(\alpha)\) of the second kind (cf. p. \Go{en-f-K52-156}{156} of the first proof). Thus: \Sp{For any two primary complex primes of the second kind \(f(\alpha)\) and \(\varphi(\alpha)\), the law of reciprocity holds:}
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right).\]

The particular cases proved here---first, where both primes are of the first kind; second, where one is of the first kind and the other of the second; and third, where both are of the second kind---together give the general law of reciprocity for any two primary complex primes \(f(\alpha)\) and \(\varphi(\alpha)\):
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right).\]

\selectlanguage{english}\frenchspacing
\UnitStart{31}{PAPER 31}{31. Class number, nth roots of unity (1862)}
\Source{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1861 (printed 1862), pp.~1051--1053}
\OurTitle{On the Number of Classes of the Complex Numbers Formed from \(n\)th Roots of Unity}
\NFolio{K59}{1051}\Center{December 9. Session of the Physical-Mathematical Class.}
Mr. \Name{Kummer} read \Sp{On the Class Number of the Complex Numbers Formed from \(n\)th Roots of Unity.}

The work of Professor \Name{Reuschle} on decomposing numbers into their complex prime factors, which he is now carrying out for the more general case as well, where the exponent of the roots of unity is a composite number, prompted me to determine the class number for these complex numbers. The expression I found for it, whose derivation I intend to communicate shortly to the Royal Academy, can be put in a form entirely analogous to the one I gave earlier for the particular case where the exponent of the root is a prime. Specifically, this more general expression likewise consists of two distinct factors, to be distinguished as the first and second factors of the class number. The first is composed only of roots of unity and integers, the other of the logarithms of the cyclotomic units and the fundamental units. If \(n\) is an arbitrary integer and \(\omega\) a primitive \(n\)th root of unity, the second factor is itself the class number of the complex \NFolio{K59}{1052}numbers formed from the quantities \(\omega+\omega^{-1}\), \(\omega^{2}+\omega^{-2}\), \(\omega^{3}+\omega^{-3}\), \(\ldots\), so it is necessarily an integer. In the special case I treated earlier, where \(n\) is a prime, and also in the cases where \(n\) is only a power of a prime, the first factor of the class number is likewise an integer. But when \(n\) is a number composed of different primes, the remarkable thing is that this first factor is no longer an integer. The class number of the complex numbers formed from the quantities \(\omega+\omega^{-1}\), \(\omega^{2}+\omega^{-2}\), \(\omega^{3}+\omega^{-3}\) \(\ldots\) is therefore no longer an exact divisor of the class number of the complex numbers formed from the simple roots of unity \(\omega\), \(\omega^{2}\), \(\omega^{3}\) \(\ldots\). The only denominators that occur in the first factor, however, are powers of the number \(2\), whose size depends chiefly (though not entirely) on the number of different primes contained in \(n\).

My first concern was to determine which idealities must occur when numbers are decomposed into their complex prime factors formed from \(n\)th roots of unity. So I calculated the numerical values of the first factor of the class number for all values up to \(n=100\). Dr. \Name{Fuchs} of this city also carried out the calculation in full, and comparing the results, reached entirely independently of one another, has given the following table, free of errors in calculation. It completes the numerical values of the first factor that I gave earlier in Liouville's Journal, vol. 16, p. \Go{en-f-K39-473}{473}, for the case where \(n\) is a prime.
\[\begin{array}{ll} P'(2)=1. & P'(13)=1.\\ P'(3)=1. & P'(14)=1.\\ P'(4)=1. & P'(15)=\frac{1}{2}.\\ P'(5)=1. & P'(16)=1.\\ P'(6)=1. & P'(17)=1.\\ P'(7)=1. & P'(18)=1.\\ P'(8)=1. & P'(19)=1.\\ P'(9)=1. & P'(20)=\frac{1}{2}.\\ P'(10)=1. & P'(21)=\frac{1}{2}.\\ P'(11)=1. & P'(22)=1.\\ P'(12)=\frac{1}{2}. & P'(23)=3. \end{array}\]
\NFolio{K59}{1053}\[\begin{array}{ll} P'(24)=\frac{1}{2}. & P'(63)=\frac{1}{2}\cdot 7.\\ P'(25)=1. & P'(64)=17.\\ P'(26)=1. & P'(65)=2^{5}.\\ P'(27)=1. & P'(66)=\frac{1}{2}.\\ P'(28)=\frac{1}{2}. & P'(67)=67\cdot 12739.\\ P'(29)=2^{3}. & P'(68)=2^{2}.\\ P'(30)=\frac{1}{2}. & P'(69)=\frac{1}{2}\cdot 3\cdot 23.\\ P'(31)=3^{2}. & P'(70)=\frac{1}{2}.\\ P'(32)=1. & P'(71)=7\cdot 7\cdot 79241.\\ P'(33)=\frac{1}{2}. & P'(72)=\frac{1}{2}\cdot 3.\\ P'(34)=1. & P'(73)=89\cdot 134353.\\ P'(35)=\frac{1}{2}. & P'(74)=37.\\ P'(36)=\frac{1}{2}. & P'(75)=\frac{1}{2}\cdot 11.\\ P'(37)=37. & P'(76)=\frac{1}{2}\cdot 19.\\ P'(38)=1. & P'(77)=2^{7}\cdot 5.\\ P'(39)=1. & P'(78)=1.\\ P'(40)=\frac{1}{2}. & P'(79)=5\cdot 53\cdot 377911.\\ P'(41)=11^{2}. & P'(80)=\frac{1}{2}\cdot 5.\\ P'(42)=\frac{1}{2}. & P'(81)=2593.\\ P'(43)=211. & P'(82)=11^{2}.\\ P'(44)=\frac{1}{2}. & P'(83)=3\cdot 279405653.\\ P'(45)=\frac{1}{2}. & P'(84)=\frac{1}{2}.\\ P'(46)=3. & P'(85)=\frac{1}{2}\cdot 5\cdot 17\cdot 73.\\ P'(47)=5\cdot 139. & P'(86)=211.\\ P'(48)=\frac{1}{2}. & P'(87)=2^{8}\cdot 3.\\ P'(49)=43. & P'(88)=\frac{1}{2}\cdot 5\cdot 11.\\ P'(50)=1. & P'(89)=113\cdot 118401449.\\ P'(51)=\frac{1}{2}\cdot 5. & P'(90)=\frac{1}{2}.\\ P'(52)=\frac{1}{2}\cdot 3. & P'(91)=2^{3}\cdot 7\cdot 13\cdot 37.\\ P'(53)=4889. & P'(92)=\frac{1}{2}\cdot 3\cdot 67.\\ P'(54)=1. & P'(93)=\frac{1}{2}\cdot 3^{2}\cdot 5\cdot 151.\\ P'(55)=5. & P'(94)=5\cdot 139.\\ P'(56)=1. & P'(95)=2\cdot 13\cdot 19\cdot 109.\\ P'(57)=\frac{1}{2}\cdot 3^{2}. & P'(96)=\frac{1}{2}\cdot 3^{2}.\\ P'(58)=2^{3}. & P'(97)=3457\cdot 118982593.\\ P'(59)=3\cdot 59\cdot 233. & P'(98)=43.\\ P'(60)=\frac{1}{2}. & P'(99)=\frac{1}{2}\cdot 3\cdot 31^{2}.\\ P'(61)=41\cdot 1861. & P'(100)=\frac{1}{2}\cdot 5\cdot 11.\\ P'(62)=3^{2}. & \end{array}\]

\selectlanguage{english}\frenchspacing
\UnitStart{32}{PAPER 32}{32. Class number, composite roots of unity (1864)}
\Source{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1863 (printed 1864), pp.~21--28}
\OurTitle{On the Number of Classes of the Ideal Complex Numbers Formed from Composite Roots of Unity}
\NFolio{K62}{21}\Center{January 8. Plenary session of the Academy.}
Mr. \Name{Kummer} read \Sp{On the Class Number of Ideal Complex Numbers Formed from Composite Roots of Unity}.

The present work can be taken as a continuation of the theory of the ideal prime factors of complex numbers formed from the roots of the equation \(\omega^{n}=1\), set out in the Academy's memoirs for 1856. The results found there on the nature and properties of the ideal prime factors in this theory are quite sufficient for applying Dirichlet's methods successfully to determine their class number; nor are the analytical difficulties of summing certain infinite series and evaluating a multiple integral any greater than in the special case where \(n\) is a single prime, which I treated in detail in Liouville's Journal, vol. XVI. But a particular difficulty of another kind arises here, namely the complication that usually comes with considering composite numbers, and that is not easy to remove even from the final result for this class number. For when \(n\) is a composite number, the class number of the ideal complex numbers formed from \(n\)th roots of unity actually contains as many different kinds of components \NFolio{K62}{22}as the number \(n\) has distinct divisors, excluding the divisor one. For example, if \(n=pp_1\) is the product of two distinct odd primes \(p\) and \(p_1\), the class number has three different components, the first and second of which are themselves the class numbers of the complex numbers formed from \(p\)th and \(p_1\)th roots of unity, while the third may in a sense be taken as a \Sp{primitive} factor for the \(pp_1\)th roots of unity. Yet all these different kinds of components can be brought together in a common form, and in such a way that they can readily be recovered from this general form as individually distinct components.

When \(n\) is even and divisible by \(4\), the expression for the class number differs somewhat from the one that holds for odd values of \(n\), so it is convenient to give it separately for the two cases. But the case where \(n\) is even and not divisible by \(4\) can be left out altogether, because in this case the \(n\)th roots of unity differ from the \(\frac{n}{2}\)th roots of unity only in sign. The complex numbers formed from the \(n\)th roots of unity are therefore no different from those formed from the \(\frac{n}{2}\)th roots of unity, and so the two class numbers are the same.

First, then, let \(n\) be an odd number
\[n=p^{\pi}\cdot p_1^{\pi_1}\cdot p_2^{\pi_2}\ldots,\]
where \(p\), \(p_1\), \(p_2\) \(\ldots\) are distinct odd primes and \(\pi\), \(\pi_1\), \(\pi_2\) \(\ldots\) are arbitrary non-negative integers. Let \(\operatorname{Ind}\), \(\operatorname{Ind}_1\), \(\operatorname{Ind}_2\), \(\ldots\) be the indices for the moduli \(p^{\pi}\), \(p_1^{\pi_1}\), \(p_2^{\pi_2}\), \(\ldots\) and for any primitive roots of these prime powers; let \(\xi\), \(\xi_1\), \(\xi_2\) \(\ldots\) be primitive roots of the equations
\[\xi^{p^{\pi-1}(p-1)}=1, \quad \xi_1^{p_1^{\pi_1-1}(p_1-1)}=1, \quad \xi_2^{p_2^{\pi_2-1}(p_2-1)}=1, \ldots,\]
\(\omega\) a primitive root of the equation \(\omega^{n}=1\), and \(e(\omega^{k})\) the so-called cyclotomic unit
\[e(\omega^{k})=\sqrt{(1-\omega^{k})(1-\omega^{-k})}.\]
\NFolio{K62}{23}Let \(K(c, c_1, c_2\ldots)\) further denote the following sum:
\[K(c, c_1, c_2, \ldots)=\sum\nolimits_{k} \xi^{c \operatorname{Ind} k} \xi_1^{c_1 \operatorname{Ind}_1 k} \xi_2^{c_2 \operatorname{Ind}_2 k}\ldots k.\]
Here the summation sign extends over all those integer values of \(k=1, 2, \ldots n-1\) for which the indices that actually occur in the sum are meaningful. Thus if none of the numbers \(c\), \(c_1\), \(c_2\) \(\ldots\) is zero, so that all the indices actually occur in the formula, \(k\) must take just those values less than \(n\) and prime to \(n\). But if, for example, \(c\) is zero and the index \(\operatorname{Ind}\) for the modulus \(p^{\pi}\) therefore does not actually occur in the formula, values of \(k\) divisible by \(p\) are allowed as well; likewise, if \(c_1=0\), the values of \(k\) divisible by \(p_1\) are allowed, etc. Similarly, let \(L(c, c_1, c_2\ldots)\) denote the sum
\[L(c, c_1, c_2\ldots)=\sum\nolimits_{k} \xi^{c \operatorname{Ind} k} \xi_1^{c_1 \operatorname{Ind}_1 k} \xi_2^{c_2 \operatorname{Ind}_2 k}\ldots l e(\omega^{k}),\]
in which \(l e(\omega^{k})\) is the natural logarithm of the cyclotomic unit and the summation sign extends over all those values of \(k\) between \(0\) and \(\frac{n}{2}\) for which the indices that actually occur in the formula are meaningful.

Further, let \(P\) be the product of all those \(\frac{1}{2}\varphi(n)\) sums \(K(c,\penalty300  c_1,\penalty300  c_2,\penalty300  \ldots)\) [\(\varphi(n)\) is the number of integers less than \(n\) and prime to \(n\)] that we get by giving the numbers \(c\), \(c_1\), \(c_2\) \(\ldots\) all those values from \(c=0, 1, \ldots \varphi(p^{\pi})-1\), \(c_1=0, 1, \ldots \varphi(p_1^{\pi_1})-1\), \(c_2=0, 1, \ldots \varphi(p_2^{\pi_2})-1\) \(\ldots\) that satisfy the condition that \(c+c_1+c_2+\ldots\) is odd. Similarly, let \(\Theta\) be the product of all those \(\frac{1}{2}\varphi(n)-1\) sums \(L(c,\penalty300  c_1,\penalty300  c_2,\penalty300  \ldots)\) that we get by giving the numbers \(c\), \(c_1\), \(c_2\) \(\ldots\) all those values from the ranges just specified that satisfy the condition that \(c+c_1+c_2+\ldots\) is even, excluding the one combination of values \(c=0\), \(c_1=0\), \(c_2=0\), \(\ldots\).

\NFolio{K62}{24}Finally, let \(\Delta\) be the determinant of the natural logarithms of the \(\frac{1}{2}\varphi(n)-1\) fundamental units and their conjugates. The class number \(H\) we seek is then given by the following expression:
\[H=\frac{P}{(2n)^{\frac{1}{2}\varphi(n)-1}}\cdot \frac{\Theta}{\Delta}.\]

Second, let \(n\) be an even number containing the factor \(2\) at least twice, so that
\[n=2^{\mu}\cdot p^{\pi}\cdot p_1^{\pi_1}\ldots,\]
where \(\mu\geqq 2\). If we retain the notation already established for the indices and roots \(\xi\), \(\xi_1\), \(\ldots\) associated with the moduli \(p^{\pi}\), \(p_1^{\pi_1}\), \(\ldots\), and in addition define an index \(\operatorname{ind}\) for the modulus \(2^{\mu}\) by the congruence
\[5^{\operatorname{ind} k}\equiv \pm k, \mo{2^{\mu}},\]
and take \(\eta\) to be a primitive root of the equation
\[\eta^{2^{\mu-2}}=1,\]
then for the two sums denoted by \(K\) and \(L\) in the preceding case we must take the following:
\[\begin{aligned} K(a, b, c, c_1\ldots)&=\sum\nolimits_{k} (-1)^{\frac{a(k-1)}{2}} \eta^{b \operatorname{ind} k} \xi^{c \operatorname{Ind} k} \xi_1^{c_1 \operatorname{Ind}_1 k}\ldots k\\ L(a, b, c, c_1\ldots)&=\sum\nolimits_{k} (-1)^{\frac{a(k-1)}{2}} \eta^{b \operatorname{ind} k} \xi^{c \operatorname{Ind} k} \xi_1^{c_1 \operatorname{Ind}_1 k}\ldots l e(\omega^{k}) \end{aligned}.\]
Here again \(k\) is to take all those values between \(0\) and \(n\) in the former sum, but only between \(0\) and \(\frac{n}{2}\) in the latter, for which the indices that actually occur in the sums are meaningful and \(\frac{a(k-1)}{2}\) is an integer. In general, then, only the values of \(k\) prime to \(n\) are taken; but in the special cases where \(a=0\) and \(b=0\) together, those divisible by \(2\), and where \(c=0\), those divisible by \(p\), etc., are to be included \NFolio{K62}{25}as well. Further, for the product denoted above by \(P\) we must take the product of all those \(\frac{1}{2}\varphi(n)\) sums \(K(a,\penalty300  b,\penalty300  c,\penalty300  c_1,\penalty300  \ldots)\) that we get by giving the numbers \(a\), \(b\), \(c\), \(c_1\) \(\ldots\) all those values from \(a=0, 1\), \(b=0, 1, \ldots 2^{\mu-2}-1\), \(c=0, 1, \ldots \varphi(p^{\pi})-1\), \(c_1=0, 1, \ldots \varphi(p_1^{\pi_1})-1\), etc., that satisfy the condition that \(a+c+c_1+\ldots\) is odd. Likewise, for \(\Theta\) we must take the product of all those \(\frac{1}{2}\varphi(n)-1\) sums \(L(a,\penalty300  b,\penalty300  c,\penalty300  c_1,\penalty300  \ldots)\) that we get by giving the numbers \(a\), \(b\), \(c\), \(c_1\), \(\ldots\) all those values from the ranges specified for which \(a+c+c_1+\ldots\) is even, excluding the one combination of values \(a=0\), \(b=0\), \(c=0\), \(c_1=0\), \(\ldots\). For even values of \(n\) divisible by \(4\), the class number \(H\) then has the following expression:
\[H=\frac{P}{2\cdot (2n)^{\frac{1}{2}\varphi(n)-1}}\cdot \frac{\Theta}{\Delta}.\]

These expressions for the class number have exactly the same form as the one I gave earlier for the special case where \(n\) is prime. They likewise contain two separate factors, the first of which can be taken as the norm of a complex number, while the second is formed from the logarithms of the cyclotomic units and of the fundamental units. I already reported to the Academy in December 1861 the numerical values of the first of these two factors that Dr. \Name{Fuchs} and I had calculated for all numbers \(n\) in the first hundred\Fn{I note here that Professor \Name{Reuschle}, who independently calculated this table of values of the first factor of the class number even beyond \(n=100\), drew my attention to a small error in it: \(P'(92)=\frac{1}{2}\cdot 3\cdot 67\), not \(\frac{1}{2}\cdot 3\cdot 67^{2}\) as that table mistakenly states, since the factor \(67\) is contained in \(P'(92)\) not twice but only once.}; I also noted there that the second factor, taken by itself, is the class number of the complex numbers formed from the periods of two terms \(\omega+\omega^{-1}\), \(\omega^{2}+\omega^{-2}\), \(\ldots\), and is therefore necessarily an integer, whereas the first factor is in general \NFolio{K62}{26}a fraction whose denominator, however, can contain only a power of \(2\). For numerical computation, though, the expressions given here are less suitable than those we get by separating the different kinds of components that they contain in a common form. This has the further advantage of removing the superfluous common factors of numerator and denominator.

If we denote the first factor of the class number by \(P'(n)\), then \(P'(2^{\mu})\), \(P'(p^{\pi})\), and in general the numerical values of the first factor in all cases where \(n\) is a single prime or a power of one, are always integers. Now if \(n\) contains only two distinct odd primes, so that \(n=p^{\pi} p_1^{\pi_1}\), this first factor can be put in the following form:
\[P'(p^{\pi} p_1^{\pi_1})=\frac{1}{2} P'(p^{\pi}) P'(p_1^{\pi_1}) Q(p^{\pi} p_1^{\pi_1}),\]
in which
\[Q(p^{\pi} p_1^{\pi_1})=\prod\nolimits_{c} \prod\nolimits_{c_1} \sum\nolimits_{h} \sum\nolimits_{h_1} \xi^{c \operatorname{Ind} h} \xi_1^{c_1 \operatorname{Ind}_1 h_1}.\]
The two product signs extend over all those values of \(c=1, 2, \ldots \varphi(p^{\pi})-1\), \(c_1=1, 2, \ldots \varphi(p_1^{\pi_1})-1\) for which \(c+c_1\) is odd, while the two summation signs extend over all those values of \(h\) and \(h_1\) that are less than \(p^{\pi}\) and prime to \(p^{\pi}\), and less than \(p_1^{\pi_1}\) and prime to \(p_1^{\pi_1}\), respectively, and at the same time satisfy the condition that
\[\frac{h}{p^{\pi}}+\frac{h_1}{p_1^{\pi_1}}<1.\]

If \(n=p^{\pi} p_1^{\pi_1} p_2^{\pi_2}\) contains three distinct odd prime factors, we similarly find:
\[\begin{aligned} P'(p^{\pi} p_1^{\pi_1} p_2^{\pi_2})&=\frac{1}{2^{2}} P'(p^{\pi}) P'(p_1^{\pi_1}) P'(p_2^{\pi_2}) Q(p^{\pi} p_1^{\pi_1}).\\ &\quad Q(p^{\pi} p_2^{\pi_2}) Q(p_1^{\pi_1} p_2^{\pi_2}) R(p^{\pi} p_1^{\pi_1} p_2^{\pi_2}), \end{aligned}\]
\NFolio{K62}{27}where \(Q(p^{\pi} p_1^{\pi_1})\), \(Q(p^{\pi} p_2^{\pi_2})\), \(Q(p_1^{\pi_1} p_2^{\pi_2})\) are the quantities defined in the preceding case, while
\[\begin{aligned} &R(p^{\pi} p_1^{\pi_1} p_2^{\pi_2})\\ &\quad =\prod\nolimits_{c} \prod\nolimits_{c_1} \prod\nolimits_{c_2} \sum\nolimits_{h} \sum\nolimits_{h_1} \sum\nolimits_{h_2} \xi^{c \operatorname{Ind} h} \xi_1^{c_1 \operatorname{Ind}_1 h_1} \xi_2^{c_2 \operatorname{Ind}_2 h_2}. \end{aligned}\]
In this expression the three product signs extend over all values of \(c=1, 2, \ldots \varphi(p^{\pi})-1\), \(c_1=1, 2, \ldots \varphi(p_1^{\pi_1})-1\), \(c_2=1, 2, \ldots \varphi(p_2^{\pi_2})-1\) that satisfy the condition that \(c+c_1+c_2\) is odd. The three summation signs extend over all those values of \(h\), \(h_1\), and \(h_2\) that are, respectively, less than \(p^{\pi}\) and prime to \(p^{\pi}\), less than \(p_1^{\pi_1}\) and prime to \(p_1^{\pi_1}\), and less than \(p_2^{\pi_2}\) and prime to \(p_2^{\pi_2}\), and that satisfy the condition that
\[\frac{h}{p^{\pi}}+\frac{h_1}{p_1^{\pi_1}}+\frac{h_2}{p_2^{\pi_2}}<1.\]

The corresponding expressions for the first factor of the class number when \(n\) is divisible by \(4\) are:
\[\begin{gathered} P'(2^{\mu} p^{\pi})=\frac{1}{2} P'(2^{\mu}) P'(p^{\pi}) Q(2^{\mu} p^{\pi}),\\ Q(2^{\mu} p^{\pi})=\prod\nolimits_{a} \prod\nolimits_{b} \prod\nolimits_{c} \sum\nolimits_{k} \sum\nolimits_{h} (-1)^{\frac{a(k-1)}{2}} \eta^{b \operatorname{ind} k} \xi^{c \operatorname{Ind} h}. \end{gathered}\]
The three product signs extend over all those values of \(a=0, 1\), \(b=0, 1, \ldots 2^{\mu-2}-1\), \(c=1, 2 \ldots \varphi(p^{\pi})-1\) for which \(a+c\) is odd and \(a\) and \(b\) are not both zero, while the summation signs extend over all values of \(k=1,\penalty300  3,\penalty300  5,\penalty300  \ldots 2^{\mu}-1\) and \(h=1, 2, \ldots p^{\pi}-1\), excluding those divisible by \(p\), that satisfy the condition that
\[\frac{k}{2^{\mu}}+\frac{h}{p^{\pi}}<1.\]
Further: \NFolio{K62}{28}\[\begin{aligned} P'(2^{\mu} p^{\pi} p_1^{\pi_1})&=\frac{1}{2^{2}} P'(2^{\mu}) P'(p^{\pi}) P'(p_1^{\pi_1})\cdot Q(2^{\mu} p^{\pi})\\ &\quad Q(2^{\mu} p_1^{\pi_1}) Q(p^{\pi} p_1^{\pi_1}) R(2^{\mu} p^{\pi} p_1^{\pi_1})\\ R(2^{\mu} p^{\pi} p_1^{\pi_1})&\\ &=\prod\nolimits_{a} \prod\nolimits_{b} \prod\nolimits_{c} \prod\nolimits_{c_1} \sum\nolimits_{k} \sum\nolimits_{h} \sum\nolimits_{h_1} (-1)^{\frac{a(k-1)}{2}} \eta^{b \operatorname{ind} k} \xi^{c \operatorname{Ind} h} \xi_1^{c_1 \operatorname{Ind}_1 h_1}. \end{aligned}\]
Here the four product signs extend over all those values of \(a=0, 1\), \(b=0, 1, \ldots 2^{\mu-2}-1\), \(c=1, 2, \ldots \varphi(p^{\pi})-1\), \(c_1=1, 2, \ldots \varphi(p_1^{\pi_1})-1\) for which \(a+c+c_1\) is odd and we do not have both \(a=0\) and \(b=0\). The summation signs extend over the values of \(k\), \(h\), and \(h_1\) that are, respectively, less than \(2^{\mu}\) and not divisible by \(2\), less than \(p^{\pi}\) and not divisible by \(p\), and less than \(p_1^{\pi_1}\) and not divisible by \(p_1\), and that satisfy the condition
\[\frac{k}{2^{\mu}}+\frac{h}{p^{\pi}}+\frac{h_1}{p_1^{\pi_1}}<1.\]

The corresponding transformations of the first factor of the class number can likewise be carried out in general when \(n\) contains not just two or three but an arbitrary number \(r\) of distinct primes. It then breaks up into a product of \(2^{r}-1\) separate factors, each of which is an integer, and the power of \(2\) that remains as denominator is \(2^{r-1}\). Thus the first factor of the class number can contain two as a factor of its denominator at most \(r-1\) times.

\selectlanguage{english}\frenchspacing
\UnitStart{33}{PAPER 33}{33. Simplest representation (1871)}
\Source{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1870 (printed 1871), pp.~409--420}
\OurTitle{On the Simplest Representation of the Complex Numbers Formed from Roots of Unity That Can Be Brought About by Multiplication by Units}
\NFolio{K78}{409}\Center{June 16. Plenary session of the Academy.}
Mr. \Name{Kummer} read \Sp{On the Simplest Representation, Attainable by Multiplication by Units, of Complex Numbers Formed from Roots of Unity}.

Among the complex prime factors that Mr. \Name{Reuschle} calculated and submitted to the Academy is an ideal prime factor whose ninth power is actual. It is an ideal prime factor of the number \(2\) for the complex numbers formed from \(31\)st roots of unity. Since \(2^{5}\equiv 1 \mo{31}\), the ninth power of this ideal prime factor of the number \(2\) is represented by an actual complex number containing only the periods of five terms of the \(31\)st roots of unity. If we denote the \(31\)st root of unity by \(\alpha\) and take the six periods of five terms \NFolio{K78}{410}\[\begin{aligned} \eta&=\alpha+\alpha^{16}+\alpha^{8}+\alpha^{4}+\alpha^{2}\\ \eta_1&=\alpha^{3}+\alpha^{17}+\alpha^{24}+\alpha^{12}+\alpha^{6}\\ \eta_2&=\alpha^{9}+\alpha^{20}+\alpha^{10}+\alpha^{5}+\alpha^{18}\\ \eta_3&=\alpha^{27}+\alpha^{29}+\alpha^{30}+\alpha^{15}+\alpha^{23}\\ \eta_4&=\alpha^{19}+\alpha^{25}+\alpha^{28}+\alpha^{14}+\alpha^{7}\\ \eta_5&=\alpha^{26}+\alpha^{13}+\alpha^{22}+\alpha^{11}+\alpha^{21} \end{aligned},\]
then the ninth power of the ideal prime factor of \(2\) found by Mr. \Name{Reuschle} can be represented in its simplest form as
\[f(\eta)^{9}=3+\eta_2+\eta_3+\eta_5. \tag{1.}\]
This complex number does indeed satisfy the condition that its norm is \(2^{9}=512\) and that it contains only \Sp{one} of the six conjugate ideal prime factors, nine times. I note also that the same ninth power of the ideal number can be represented in fractional form as follows:
\[f(\eta)^{9}=\frac{(1-\eta_4)^{2}}{1+\eta_4}. \tag{2.}\]

Since this one ideal prime factor that has been found opens the way to finding all those ideal prime factors formed from \(31\)st roots of unity whose ninth powers become actual, I have tried to use it to calculate one of those ideal prime factors formed not from periods but from the \(31\)st roots of unity themselves, and which thus have \(30\) conjugate ideal prime factors. From the \(30\) congruence roots corresponding to the roots of unity for \(p=311\), which can be taken from the Canon arithmeticus, we see at once that the complex number
\[1+\alpha^{6}-\alpha^{16}\]
contains an ideal prime factor of the number \(311\). Calculating the norm, we find
\[N(1+\alpha^{6}-\alpha^{16})=2^{5}\cdot 311, \tag{3.}\]
from which it follows that besides the \Sp{one} ideal prime factor of \(311\) this complex number contains only \Sp{one} ideal prime factor of \(2\), \NFolio{K78}{411}and, as the congruence conditions for it show, it is the same one whose ninth power is represented above. If we now denote the ideal prime factor of \(311\) by \(\varphi(\alpha)\), we have
\[\EqKey{en-eq-1640-4}\varphi(\alpha)^{9}=\frac{(1+\alpha^{6}-\alpha^{16})^{9}}{3+\eta_2+\eta_3+\eta_5}. \tag{4.}\]

The ninth power of the ideal prime factor we seek is now represented as an actual complex number, but still in fractional form. To represent it as a complex integer we must multiply the numerator and denominator by the complex number \(\psi(\eta)\), which is the product of the five complex numbers conjugate to \(3+\eta_2+\eta_3+\eta_5\) and thus has the property that
\[\psi(\eta)(3+\eta_2+\eta_3+\eta_5)=2^{9}.\]
Calculating it gives the following value:
\[\psi(\eta)=101+51\eta-31\eta_1-6\eta_2-58\eta_3+35\eta_4. \tag{5.}\]
We then have
\[\varphi(\alpha)^{9}=\frac{(1+\alpha^{6}-\alpha^{16})^{9}\psi(\eta)}{2^{9}}. \tag{6.}\]
Once the power and the multiplication in the numerator have been carried out, the denominator \(2^{9}\) cancels of its own accord, and we get the following result:
\[\EqKey{en-eq-1641-7}\begin{aligned} \varphi(\alpha)^{9}=&-254+26\alpha+792\alpha^{2}+135\alpha^{3}-414\alpha^{4}-354\alpha^{5}\\ &-695\alpha^{6}+44\alpha^{7}+629\alpha^{8}+10\alpha^{9}-108\alpha^{10}-458\alpha^{11}\\ &-831\alpha^{12}+197\alpha^{13}+480\alpha^{14}+185\alpha^{15}+285\alpha^{16}\\ &-515\alpha^{17}-634\alpha^{18}+316\alpha^{19}+330\alpha^{20}+541\alpha^{21}\\ &+502\alpha^{22}-521\alpha^{23}-383\alpha^{24}+172\alpha^{25}+150\alpha^{26}\\ &+801\alpha^{27}+403\alpha^{28}-517\alpha^{29}-295\alpha^{30}. \end{aligned} \tag{7.}\]

That the denominator \(2^{9}\) really does cancel is itself a partial check on the numerical calculation. But in addition, at every stage of this calculation and of the one that follows, I used the congruences \NFolio{K78}{412}for the modulus \(31\) that all the equations must satisfy when we put \(\alpha=1\). Finally, I also checked the result by using the fact that we must have \(\varphi(\alpha)^{9}\equiv 0, \mo{311}\) when the corresponding congruence roots are substituted for the roots of unity. Actually calculating the norm of the expression found for \(\varphi(\alpha)^{9}\) would take a disproportionate amount of work.

Since any complex number, insofar as it is determined only by the (ideal) prime factors it contains, can be encumbered with units at will, it can be represented in infinitely many different forms, among which those with the smallest possible numbers as coefficients are obviously preferable. I therefore tried to simplify the complex number I had found by multiplying it by suitably chosen units, and reached the following simpler representation:
\[\EqKey{en-eq-1643-8}\begin{aligned} \varphi(\alpha)^{9}=&-5-2\alpha+5\alpha^{2}+8\alpha^{3}+7\alpha^{4}-4\alpha^{5}+4\alpha^{6}+\alpha^{7}\\ &+5\alpha^{9}+5\alpha^{10}-6\alpha^{11}-2\alpha^{12}+\alpha^{13}-2\alpha^{14}-\alpha^{15}\\ &+4\alpha^{16}+\alpha^{17}-\alpha^{18}-2\alpha^{19}+\alpha^{20}-4\alpha^{21}-10\alpha^{22}+2\alpha^{23}\\ &-2\alpha^{24}-5\alpha^{25}+3\alpha^{26}+7\alpha^{27}-2\alpha^{28}-2\alpha^{29}-2\alpha^{30}. \end{aligned} \tag{8.}\]

The trials I had made up to that point followed a definite principle, but along that route no further simplification was possible. All the same, I was convinced that this was not yet the simplest form of this complex number, so I looked for a method that would make it possible to find directly the simplest form of any given complex number. I will explain that method here.

When above we took the complex number with smaller numbers as coefficients to be the simpler one, the criterion was imprecise in that, given two collections of \(n\) numbers each, we cannot always say with certainty which contains the larger or the smaller numbers. We must therefore first define precisely which form of the complex number is to count as the simpler or simplest. This definition must be tied to the more essential properties of the complex number.

\NFolio{K78}{413}Let \(\lambda\) be a prime, let \(\alpha^{\lambda}=1\), and let \(f(\alpha)\) be a complex number formed from \(\lambda\)th roots of unity. Then the product \(f(\alpha) f(\alpha^{-1})\), and likewise each of its conjugates, is always real and positive. If for brevity we now put \(\frac{\lambda-1}{2}=\mu\) and denote a primitive root of the prime \(\lambda\) by \(\gamma\), then the sum of these \(\mu\) conjugate complex numbers
\[M=f(\alpha) f(\alpha^{-1})+f(\alpha^{\gamma}) f(\alpha^{-\gamma})+\cdots+f(\alpha^{\gamma^{\mu-1}}) f(\alpha^{-\gamma^{\mu-1}}), \tag{9.}\]
being a symmetric function of all the roots \(\alpha\), \(\alpha^{2}\), \(\ldots\) \(\alpha^{\lambda-1}\), is a non-complex integer. This sum \(M\) takes different values as \(f(\alpha)\) is multiplied by different units, but the product of these \(\mu\) conjugate complex numbers, which equals the norm \(N f(\alpha)\), is quite independent of the units by which \(f(\alpha)\) may be multiplied. Since the product of these \(\mu\) always positive quantities remains unchanged, a familiar theorem tells us that their sum \(M\) will be least when its individual terms are as nearly equal as possible. Conversely, when \(M\) is as small as possible, the conjugate complex numbers that make up the sum will be as nearly equal as possible. Since the most essential condition for the simplicity of the complex number \(f(\alpha)\) is that these conjugate complex numbers should be as nearly equal in value as possible, I define:

Of all complex numbers \(f(\alpha)\) that differ only by unit factors, the simplest is to be the one for which the sum \(M\) of the \(\mu\) complex numbers conjugate to \(f(\alpha) f(\alpha^{-1})\) is least.

If we take
\[f(\alpha)=a+a_1\alpha+a_2\alpha^{2}+\cdots+a_{\lambda-1}\alpha^{\lambda-1},\]
we get the following expression for the sum \(M\):
\[2M=\lambda(a^{2}+a_1^{2}+a_2^{2}+\cdots+a_{\lambda-1}^{2})-(a+a_1+a_2+\cdots+a_{\lambda-1})^{2}. \tag{10.}\]
Cf. my paper in \Name{Liouville's} Journal, vol. XVI, p. 442. This expression can also be written as follows: \NFolio{K78}{414}\[\begin{aligned} 2M = (a-a_1)^2+(a-a_2)^2+(a-a_3)^2+\cdots+(a-a_{\lambda-1})^2 & \\ +(a_1-a_2)^2+(a_1-a_3)^2+\cdots+(a_1-a_{\lambda-1})^2 & \\ +(a_2-a_3)^2+\cdots+(a_2-a_{\lambda-1})^2 & \\ \vdots\qquad & \\ +(a_{\lambda-2}-a_{\lambda-1})^2. & \end{aligned}.\tag{11.}\]
Thus, in complete agreement with the definition above, we also have the following:

Of all complex numbers that differ only by unit factors, the simplest is to be the one for which the sum of the squares of the differences between any two of its \(\lambda\) coefficients is least.

The problem of finding the simplest form of a given complex number \(f(\alpha)\), that is, of finding a unit \(E(\alpha)\) such that for \(E(\alpha)f(\alpha)\) the sum of the squares of the differences between any two coefficients is least, is solved by the following direct method:

Let \(e_1\), \(e_2\), \(e_3\), \(\ldots\) \(e_{\mu-1}\) be a system of fundamental units, so that any unit can be written in the form
\[\pm \alpha^{k} e_1^{x_1} e_2^{x_2} e_3^{x_3} \ldots e_{\mu-1}^{x_{\mu-1}}.\]
The task, then, is to choose the exponents \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu-1}\) so that the result in
\[e_1^{x_1} e_2^{x_2} \ldots e_{\mu-1}^{x_{\mu-1}} f(\alpha) = f'(\alpha)\tag{12.}\]
takes the simplest form. Since the units remain unchanged when \(\alpha\) is replaced by \(\alpha^{-1}\), we have
\[e_1^{2x_1} e_2^{2x_2} \ldots e_{\mu-1}^{2x_{\mu-1}} f(\alpha)f(\alpha^{-1}) = f'(\alpha)f'(\alpha^{-1}),\]
and on taking logarithms,
\[\EqKey{en-eq-1651-13}\begin{aligned} & x_1 l(e_1^2)+x_2 l(e_2^2)+\cdots+x_{\mu-1} l(e_{\mu-1}^2) \\ & = l(f'(\alpha)f'(\alpha^{-1}))-l(f(\alpha)f(\alpha^{-1})). \end{aligned}\tag{13.}\]
Since in place of the root \(\alpha\) we can also take \(\alpha^{\gamma}\), \(\alpha^{\gamma^2}\), \(\ldots\) \(\alpha^{\gamma^{\mu-1}}\), this equation represents a system of \(\mu\) equations, \NFolio{K78}{415}of which only \(\mu-1\) are independent, because adding all \(\mu\) equations gives the identity \(0=0\).

If for the time being we drop the requirement that the quantities \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu-1}\) be integers, we can choose them so that the numerical values of the \(\mu\) conjugate complex numbers
\[\EqKey{en-eq-1652-14}f'(\alpha)f'(\alpha^{-1}), \quad f'(\alpha^{\gamma})f'(\alpha^{-\gamma}), \quad \ldots f'(\alpha^{\gamma^{\mu-1}})f'(\alpha^{-\gamma^{\mu-1}})\tag{14.}\]
are not only as nearly equal as possible but exactly equal, so that, since their product equals the norm \(Nf(\alpha)\), each takes the value \(\sqrt[\mu]{Nf(\alpha)}\). To determine the \(\mu-1\) quantities \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu-1}\), we thus get a system of \(\mu-1\) independent linear equations represented by
\[\EqKey{en-eq-1652-15}\begin{aligned} & x_1 l(e_1^2)+x_2 l(e_2^2)+\cdots+x_{\mu-1} l(e_{\mu-1}^2) \\ & = \frac{1}{\mu} l N f(\alpha)-l(f(\alpha)f(\alpha^{-1})) \end{aligned},\tag{15.}\]
where the root of unity \(\alpha\) takes the \(\mu-1\) distinct values \(\alpha\), \(\alpha^{\gamma}\), \(\alpha^{\gamma^2}\) \(\ldots\) \(\alpha^{\gamma^{\mu-2}}\). Now the noninteger values of the quantities \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu-1}\) determined from this system of \(\mu-1\) independent linear equations make the \(\mu\) conjugate complex numbers \Go{en-eq-1652-14}{(14)} exactly equal. So we will get them nearly equal, and thus get a very small value for their sum \(M\), if we take for the exponents \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu-1}\) the integers nearest to the noninteger values we have found, namely those that differ from them by less than half a unit. We cannot, however, count on getting the absolutely simplest representation of the complex number \(f(\alpha)\) by multiplying it by the unit determined by this method, the one for which \(M\) takes its absolute minimum. We can only count on getting a representation of the complex number that comes very close to the absolutely simplest one.

How well this method works necessarily depends also on the choice of the system of fundamental units in terms of which the unit we seek is expressed. \NFolio{K78}{416}From the system of equations \Go{en-eq-1652-15}{(15)} we see at once that the most advantageous fundamental units are those for which small changes in the quantities \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu-1}\) bring about the smallest possible changes in the values of \(\frac{1}{\mu} l N f(\alpha)-l(f(\alpha)f(\alpha^{-1}))\). This is obviously the case when the quantities
\[l(e_1^2), \quad l(e_2^2), \quad \ldots l(e_{\mu-1}^2)\]
and their conjugates take the smallest possible values, that is, come as close as possible to \(0\). It follows that the squares of the fundamental units we start from and of their conjugates, some greater and some less than one, must all be as close as possible to one. Thus for each of these fundamental units the number denoted above by \(M\) must be as small as possible, and so we must choose those fundamental units that are themselves the simplest in the sense defined above.

Since in the theory of the complex numbers treated here there is not yet a single case in which we know a system of independent units more fundamental than that of the conjugate cyclotomic units, for now we will have to start from such a system. But as noted above, these systems will not all be equally advantageous either, and in each case we will have to prefer those for which the number \(M\), and thus the sum of the squares of the differences between any two coefficients, is least. When \(\pm 2\) is a primitive root of the prime \(\lambda\), we should choose the independent system of units conjugate to \(\alpha+\alpha^{-1}\), for which the number \(M\) takes the value \(\lambda-2\); when \(\pm 3\) is the least primitive root of \(\lambda\), we should choose the units conjugate to \(1+\alpha+\alpha^{-1}\), for which \(M=\frac{3(\lambda-3)}{2}\), etc.

The system of linear equations that determines the exponents \(x_1\), \(x_2\), \(\ldots\) \(x_{\mu-1}\) has a very simple solution when we start from a system of conjugate cyclotomic units. If we take \NFolio{K78}{417}\[e_h^2 = \frac{(1-\alpha^{\gamma^{h+1}})(1-\alpha^{-\gamma^{h+1}})}{(1-\alpha^{\gamma^{h}})(1-\alpha^{-\gamma^{h}})},\tag{16.}\]
where \(\pm\gamma\) is a primitive root of the prime \(\lambda\), then
\[e, e_1, e_2 \ldots e_{\mu-1}\]
form a system of conjugate cyclotomic units, which, since the only equation among them is
\[e\cdot e_1\cdot e_2 \ldots e_{\mu-1} = 1,\]
is a system of \(\mu-1\) independent units. If we now take
\[E = e^{x} e_1^{x_1} e_2^{x_2} \ldots e_{\mu-1}^{x_{\mu-1}}\tag{17.}\]
as the unit by which \(f(\alpha)\) is to be multiplied to put it in its simplest form, we can increase or decrease all the \(\mu\) exponents \(x\), \(x_1\), \(\ldots\) \(x_{\mu-1}\) by one and the same quantity without changing this unit, so that one of them, or, if we wish, their sum, remains indeterminate and can be chosen arbitrarily. Now, to simplify matters, if we put
\[l(e_h^2) = \varepsilon_h, \quad \frac{1}{\mu} l N f(\alpha)-l\left(f(\alpha^{\gamma^h})f(\alpha^{-\gamma^h})\right) = A_h,\]
we have the following system of equations:
\[\begin{aligned} \varepsilon x+\varepsilon_1 x_1+\varepsilon_2 x_2+\cdots+\varepsilon_{\mu-1} x_{\mu-1} & = A \\ \varepsilon_1 x+\varepsilon_2 x_1+\varepsilon_3 x_2+\cdots+\varepsilon x_{\mu-1} & = A_1 \\ \varepsilon_2 x+\varepsilon_3 x_1+\varepsilon_4 x_2+\cdots+\varepsilon_1 x_{\mu-1} & = A_2 \\ \vdots\qquad\qquad & \quad \vdots \\ \varepsilon_{\mu-1} x+\varepsilon x_1+\varepsilon_1 x_2+\cdots+\varepsilon_{\mu-2} x_{\mu-1} & = A_{\mu-1} \end{aligned},\tag{18.}\]
where
\[\begin{aligned} \varepsilon+\varepsilon_1+\varepsilon_2+\cdots+\varepsilon_{\mu-1} & = 0 \\ A+A_1+A_2+\cdots+A_{\mu-1} & = 0 \end{aligned},\tag{19.}\]
so that only \(\mu-1\) of these \(\mu\) equations are independent of one another and one of them follows from the rest. If we now denote a primitive root of the equation \NFolio{K78}{418}\[\beta^{\mu} = 1\]
by \(\beta\), choosing
\[\beta = \cos \frac{2\pi}{\mu}+i\sin \frac{2\pi}{\mu},\]
then multiplying these linear equations by \(1\), \(\beta^{h}\), \(\beta^{2h}\) \(\ldots\) \(\beta^{(\mu-1)h}\) and adding gives
\[\begin{aligned} & (\varepsilon+\varepsilon_1\beta^{h}+\cdots+\varepsilon_{\mu-1}\beta^{(\mu-1)h})(x+x_1\beta^{-h}+\cdots+x_{\mu-1}\beta^{-(\mu-1)h}) \\ & = A+A_1\beta^{h}+\cdots+A_{\mu-1}\beta^{(\mu-1)h} \end{aligned},\]
hence
\[\begin{aligned} & x+\beta^{-h}x_1+\cdots+\beta^{-(\mu-1)h}x_{\mu-1} \\ & = \frac{A+\beta^{h}A_1+\cdots+\beta^{(\mu-1)h}A_{\mu-1}}{\varepsilon+\beta^{h}\varepsilon_1+\cdots+\beta^{(\mu-1)h}\varepsilon_{\mu-1}} \end{aligned}.\]
From this, multiplying by \(\beta^{kh}\) and summing for \(h=1\), \(2\), \(\ldots\) \(\mu-1\), we get
\[\mu x_k-S = \sum\limits_{1}^{\mu-1}{}_{h} \frac{\beta^{kh}(A+\beta^{h}A_1+\cdots+\beta^{(\mu-1)h}A_{\mu-1})}{\varepsilon+\beta^{h}\varepsilon_1+\cdots+\beta^{(\mu-1)h}\varepsilon_{\mu-1}},\tag{20.}\]
where \(S=x+x_1+\cdots+x_{\mu-1}\) denotes the sum of all the exponents, which, as shown above, can be chosen arbitrarily. It follows further that the values of the exponents \(x\), \(x_1\), \(\cdots\) \(x_{\mu-1}\) can be put in the following form:
\[\EqKey{en-eq-1655-21}\begin{aligned} \mu x & = S+CA+C_1A_1+\cdots+C_{\mu-1}A_{\mu-1} \\ \mu x_1 & = S+C_1A+C_2A_1+\cdots+CA_{\mu-1} \\ \vdots & \\ \mu x_{\mu-1} & = S+C_{\mu-1}A+CA_1+\cdots+C_{\mu-2}A_{\mu-1}. \end{aligned}\tag{21.}\]
The coefficients \(C\), \(C_1\), \(\ldots\) \(C_{\mu-1}\) are given in real form by the following expression:
\[\EqKey{en-eq-1655-22}C_n = \sum\limits_{1}^{\mu-1}{}_{h} \frac{\cos \frac{2nh\pi}{\mu}E_h+\sin \frac{2nh\pi}{\mu}E_h'}{E_h^2+E_h'^2},\tag{22.}\]
where
\[\varepsilon+\beta^{h}\varepsilon_1+\cdots+\beta^{(\mu-1)h}\varepsilon_{\mu-1} = E_h+iE_h'.\]
\NFolio{K78}{419}The sums of \(\mu-1\) terms from which \(C\), \(C_1\) \(\ldots\) \(C_{\mu-1}\) are to be calculated can be reduced to half as many terms, because any two terms the same distance from the beginning and the end are equal, as follows from
\[\begin{aligned} & E_{\mu-h} = E_h & \quad & \cos\left(\frac{2n(\mu-h)\pi}{\mu}\right) = \cos \frac{2nh\pi}{\mu}, \\ & E_{\mu-h}' = -E_h' & \quad & \sin \frac{2n(\mu-h)\pi}{\mu} = -\sin \frac{2nh\pi}{\mu}. \end{aligned}\]

Since the quantity \(S\) in expression \Go{en-eq-1655-21}{(21.)} can be chosen quite arbitrarily, or, what amounts to the same thing, since we can increase or decrease the values of \(x\), \(x_1\), \(\ldots\) \(x_{\mu-1}\) all at once by one and the same arbitrary quantity without changing the result, it follows that there is not just one definite system of integer values of these exponents that differ from the fractional values by less than half a unit. In general there are \(\mu\) such systems of values, any one of which we could choose with equal right. So in the end we must pick from among them the one that gives the smallest value for the sum \(M\).

I have now carried out all the calculations required by this method for the complex number given above, which gives the ninth power of an ideal prime factor of \(p=311\) for \(\lambda=31\), and have found that it takes the following very simple form:
\[\EqKey{en-eq-1657-23}\begin{aligned} \varphi(\alpha)^9 = {} & 2 * -2\alpha^2-2\alpha^3-\alpha^4+2\alpha^5+\alpha^6 * -\alpha^8 \\ & * * +3\alpha^{11} * * +\alpha^{14}-\alpha^{15}+2\alpha^{16} * \\ & +2\alpha^{18}+\alpha^{19}+\alpha^{20} * -\alpha^{22}-\alpha^{23} * -\alpha^{25} \\ & -\alpha^{26}+3\alpha^{27}+2\alpha^{28}+3\alpha^{29}+2\alpha^{30}. \end{aligned}\tag{23.}\]
From the somewhat simplified form given in \Go{en-eq-1643-8}{(8.)} we get this simple form by multiplying by the unit
\[E = e^{3} e_1^{4} e_2^{3} e_3^{2} e_4^{2} e_5^{3} e_6^{3} e_7^{2} e_8^{2} e_9^{2} e_{11}^{4} e_{12}^{5} e_{13}^{4} e_{14}^{4},\tag{24.}\]
where
\[e_h = 1+\alpha^{\gamma^{h}}+\alpha^{-\gamma^{h}}.\]
\NFolio{K78}{420}From the form given in \Go{en-eq-1641-7}{(7.)}, the one originally found, we get the same simple form by multiplying by the unit
\[E = e^{5} e_1^{6} e_2^{3} e_3^{1} e_4^{2} e_5^{4} e_6^{7} e_7^{5} e_8^{5} e_9^{5} e_{11}^{4} e_{12}^{5} e_{13}^{4} e_{14}^{7}.\tag{25.}\]
The number \(M\) that measures the degree of simplicity of the complex number is \(M=96625316\) for the original form \Go{en-eq-1641-7}{(7.)}, \(M=8337\) for the somewhat simplified form \Go{en-eq-1643-8}{(8.)}, and \(M=987\) for the simple form \Go{en-eq-1657-23}{(23.)}. If multiplying by units could make the terms of the sum \(M\) not just approximately but exactly equal, the value of \(M\) could be brought down to \(\mu\sqrt[\mu]{Nf(\alpha)}\), and so in this case to \(15\sqrt[15]{(311)^9}=469.621\ldots\).

In carrying out the numerical calculations with logarithms, we need only enough accuracy to make sure that we get the values of the exponents \(x\), \(x_1\), \(\ldots\) \(x_{\mu-1}\) right in the units, tenths, and hundredths places, so logarithm tables with very few places will generally suffice. But whenever the original complex number \(f(\alpha)\) is far from simple, one or more of the complex numbers conjugate to \(f(\alpha)f(\alpha^{-1})\) whose values we have to calculate become extraordinarily small. This would make it extraordinarily laborious to calculate them and their logarithms, which we need to know to a few places, if we started from their expressions as sums of \(\mu+1\) terms. In carrying out the calculation whose result I have given here, this inconvenience could be avoided by using not the expanded form \Go{en-eq-1641-7}{(7.)} but the unexpanded fractional form \Go{en-eq-1640-4}{(4.)} to calculate these numerical values.

Finally, I note that this method of cleansing complex numbers of the units that encumber them can also be applied without difficulty to complex numbers formed not from the roots of unity themselves but from the periods.

\selectlanguage{english}\frenchspacing
\UnitStart{34}{PAPER 34}{34. 31st roots of unity (1871)}
\Source{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1870 (printed 1871), pp.~755--766}
\PaperTitle{On the Complex Numbers Formed from the \(31\)st Roots of Unity.}
\NFolio{K79}{755}\Center{October 10. Session of the physical-mathematical class.}
Mr. \Name{Kummer} read: \Sp{On the Complex Numbers Formed from the \(31\)st Roots of Unity}.

For the complex numbers formed from \(31\)st roots of unity, the first factor of the class number, as I have shown before, is equal to \(9\). Since this number is a square, it remains undecided whether there are ideal complex numbers whose ninth power, and no lower power, becomes actual, or whether the third powers of all the ideal numbers in question are already actual; that is, whether there is regularity or irregularity in \Name{Gauss}'s sense for this class number \(9\). The analogy with the complex numbers formed from \(29\)th roots of unity, for which the first factor of the class number is \(8\), but for which, as I have proved from the theory of cyclotomy, the second powers of all ideal numbers are already actual, gives reason to suspect that something similar might hold in the case before us. Now Mr. \Name{Reuschle} has found, for the ideal prime factors of the number \(2\) formed from \(31\)st roots of unity, an actual representation of the \NFolio{K79}{756}ninth power, but has not succeeded in representing the third power of this ideal prime factor in actual form. And since the decompositions of all primes in the same category depend on the decomposition of the one number \(2\), it seemed important to me, especially for the work he is to publish on the decomposition of numbers into their complex prime factors, to settle whether no power of the ideal prime factor of \(2\) lower than the ninth becomes actual in this theory, or, what amounts to the same thing, whether the third power of this ideal prime factor can be represented as an actual complex number or not.

Let \(\overset{5}{\eta}\), \(\overset{5}{\eta}_{1}\), \(\overset{5}{\eta}_{2}\), \(\overset{5}{\eta}_{3}\), \(\overset{5}{\eta}_{4}\), \(\overset{5}{\eta}_{5}\) denote the six periods of five terms formed from \(31\)st roots of unity, ordered by the primitive root \(3\), and let the three periods of ten terms be
\[\overset{5}{\eta}+\overset{5}{\eta}_{3} = \overset{10}{\eta}, \quad \overset{5}{\eta}_{1}+\overset{5}{\eta}_{4} = \overset{10}{\eta}_{1}, \quad \overset{5}{\eta}_{2}+\overset{5}{\eta}_{5} = \overset{10}{\eta}_{2}.\]
These satisfy the equations:
\[\begin{aligned} \overset{5}{\eta}\overset{5}{\eta} & = *+\overset{5}{\eta}+2\overset{5}{\eta}_{1}+2\overset{5}{\eta}_{2} * * * \\ \overset{5}{\eta}\overset{5}{\eta}_{1} & = *+\overset{5}{\eta} * +\overset{5}{\eta}_{2} * +2\overset{5}{\eta}_{4}+\overset{5}{\eta}_{5} \\ \overset{5}{\eta}\overset{5}{\eta}_{2} & = * * +\overset{5}{\eta}_{1}+\overset{5}{\eta}_{2} * +\overset{5}{\eta}_{4}+2\overset{5}{\eta}_{5} \\ \overset{5}{\eta}\overset{5}{\eta}_{3} & = 5+\overset{5}{\eta}+\overset{5}{\eta}_{1} * +\overset{5}{\eta}_{3}+\overset{5}{\eta}_{4} * \\ \overset{5}{\eta}\overset{5}{\eta}_{4} & = *+\overset{5}{\eta} * +\overset{5}{\eta}_{2}+2\overset{5}{\eta}_{3} * +\overset{5}{\eta}_{5} \\ \overset{5}{\eta}\overset{5}{\eta}_{5} & = * * +\overset{5}{\eta}_{1} * +2\overset{5}{\eta}_{3}+\overset{5}{\eta}_{4}+\overset{5}{\eta}_{5} \end{aligned}\]
and
\[\begin{aligned} \overset{10}{\eta}\overset{10}{\eta} & = 10+3\overset{10}{\eta}+4\overset{10}{\eta}_{1}+2\overset{10}{\eta}_{2} \\ \overset{10}{\eta}\overset{10}{\eta}_{1} & = *+4\overset{10}{\eta}+2\overset{10}{\eta}_{1}+4\overset{10}{\eta}_{2} \\ \overset{10}{\eta}\overset{10}{\eta}_{2} & = *+2\overset{10}{\eta}+4\overset{10}{\eta}_{1}+4\overset{10}{\eta}_{2} \end{aligned}.\]
\NFolio{K79}{757}Further, the congruence roots corresponding to the periods for the modulus \(2\) are
\[\overset{5}{\eta}\equiv 1, \quad \overset{5}{\eta}_{1}\equiv 1, \quad \overset{5}{\eta}_{2}\equiv 0, \quad \overset{5}{\eta}_{3}\equiv 0, \quad \overset{5}{\eta}_{4}\equiv 1, \quad \overset{5}{\eta}_{5}\equiv 0,\]
which are to belong to the ideal prime factor \(f(\overset{5}{\eta})\) of the number \(2\).

If we now consider the complex number
\[1+\overset{5}{\eta}+\overset{5}{\eta}_{3} = 1+\overset{10}{\eta},\]
these congruence conditions show that it contains the two ideal prime factors \(f(\overset{5}{\eta})\) and \(f(\overset{5}{\eta}_{3})\) of \(2\), and since
\[(1+\overset{10}{\eta})(1+\overset{10}{\eta}_{1})(1+\overset{10}{\eta}_{2}) = 2,\]
it follows that it contains no other prime factors. We therefore have the ideal decomposition
\[1+\overset{10}{\eta} = f(\overset{5}{\eta})f(\overset{5}{\eta}_{3}).\]
Now if the third power of the ideal prime factor of \(2\) could be represented as an actual complex number \(F(\overset{5}{\eta})\), then the third power of \(1+\overset{10}{\eta}\), multiplied by a suitable unit, could also be represented as the product of the two actual complex numbers \(F(\overset{5}{\eta})\) and \(F(\overset{5}{\eta}_{3})\). We would thus have
\[(1+\overset{10}{\eta})^3 E(\overset{10}{\eta}) = F(\overset{5}{\eta})F(\overset{5}{\eta}_{3}),\]
where \(E(\overset{10}{\eta})\) is some unit that must contain only the periods of ten terms, because all units of the complex numbers formed from the periods of five terms can contain only the periods of ten terms. The three conjugate cyclotomic units here are: \NFolio{K79}{758}\[\begin{aligned} e(\overset{10}{\eta}) & = 7+4\overset{10}{\eta}+2\overset{10}{\eta}_{1} \\ e(\overset{10}{\eta}_{1}) & = 7+4\overset{10}{\eta}_{1}+2\overset{10}{\eta}_{2} \\ e(\overset{10}{\eta}_{2}) & = 7+4\overset{10}{\eta}_{2}+2\overset{10}{\eta} \end{aligned}.\]
The numerical values of the three periods of ten terms are
\[\overset{10}{\eta} = +3.08387, \quad \overset{10}{\eta}_{1} = -0.78680, \quad \overset{10}{\eta}_{2} = -3.29707,\]
so that
\[\begin{aligned} & e(\overset{10}{\eta}) = +17.76188, \quad e(\overset{10}{\eta}_{1}) = -2.74134, \quad e(\overset{10}{\eta}_{2}) = -0.02054, \\ & 1+\overset{10}{\eta} = +4.08387, \quad 1+\overset{10}{\eta}_{1} = +0.21320, \quad 1+\overset{10}{\eta}_{2} = -2.29707. \end{aligned}\]
It follows that
\[-(1+\overset{10}{\eta})^3 e(\overset{10}{\eta}_{1}), \quad -(1+\overset{10}{\eta}_{1})^3 e(\overset{10}{\eta}_{2}), \quad -(1+\overset{10}{\eta}_{2})^3 e(\overset{10}{\eta})\]
all have positive values. Now if we separate the unit \(-e(\overset{10}{\eta}_{1})\) from the unit \(E(\overset{10}{\eta})\) by putting
\[E(\overset{10}{\eta}) = -e(\overset{10}{\eta}_{1})E'(\overset{10}{\eta}),\]
so that
\[-(1+\overset{10}{\eta})^3 e(\overset{10}{\eta}_{1})E'(\overset{10}{\eta}) = F(\overset{5}{\eta})F(\overset{5}{\eta}_{3}),\]
then, since \(F(\overset{5}{\eta})F(\overset{5}{\eta}_{3})\) can only be positive, the unit \(E'(\overset{10}{\eta})\) must have the property that it and both its conjugates take only positive values. Such a unit \(E'(\overset{10}{\eta})\) must, however, be the square of a unit, as is easily shown. Though we cannot express every unit itself as a product of powers of the cyclotomic units, we can express a certain power of every unit in this way. We therefore have
\[E'(\overset{10}{\eta})^{n} = \pm e(\overset{10}{\eta})^{\alpha}\cdot e(\overset{10}{\eta}_{1})^{\beta},\]
\NFolio{K79}{759}where \(n\), \(\alpha\), \(\beta\) are integers that cannot all three be even, since otherwise the \(\frac{n}{2}\)th power of \(E'(\overset{10}{\eta})\) could already be expressed in terms of cyclotomic units. From the numerical values of \(e(\overset{10}{\eta})\), \(e(\overset{10}{\eta}_{1})\), \(e(\overset{10}{\eta}_{2})\), we see at once that the three quantities
\[e(\overset{10}{\eta})^{\alpha} e(\overset{10}{\eta}_{1})^{\beta}, \quad e(\overset{10}{\eta}_{1})^{\alpha} e(\overset{10}{\eta}_{2})^{\beta}, \quad e(\overset{10}{\eta}_{2})^{\alpha} e(\overset{10}{\eta})^{\beta}\]
cannot all have one and the same sign except when \(\alpha\) and \(\beta\) are both even and \(n\) is therefore odd, \(n=2\nu+1\). Thus \(E'(\overset{10}{\eta})^{2\nu+1}\) must be the square of a unit, and therefore \(E'(\overset{10}{\eta})\) must itself be the square of a unit, \(E'(\overset{10}{\eta})=(\varepsilon(\overset{10}{\eta}))^2\). Now substituting \(F(\overset{5}{\eta})\varepsilon(\overset{10}{\eta})\) for \(F(\overset{5}{\eta})\) and accordingly also \(F(\overset{5}{\eta}_{3})\varepsilon(\overset{10}{\eta})\) for \(F(\overset{5}{\eta}_{3})\), we get the equation
\[-(1+\overset{10}{\eta})^3 e(\overset{10}{\eta}_{1}) = F(\overset{5}{\eta})F(\overset{5}{\eta}_{3}),\]
or, on expanding,
\[-134\overset{10}{\eta}-113\overset{10}{\eta}_{1}-155\overset{10}{\eta}_{2} = F(\overset{5}{\eta})F(\overset{5}{\eta}_{3}).\]
The necessary and sufficient condition for the third power of an ideal prime factor of \(2\) to be an actual complex number, then, is that there be an actual complex number \(F(\overset{5}{\eta})\) that satisfies this equation.

If we now put
\[F(\overset{5}{\eta}) = a\overset{5}{\eta}+a_1\overset{5}{\eta}_{1}+a_2\overset{5}{\eta}_{2}+a_3\overset{5}{\eta}_{3}+a_4\overset{5}{\eta}_{4}+a_5\overset{5}{\eta}_{5}\]
and expand the product in the form
\[F(\overset{5}{\eta})F(\overset{5}{\eta}_{3}) = -A\overset{10}{\eta}-A_1\overset{10}{\eta}_{1}-A_2\overset{10}{\eta}_{2},\]
then, since we must have \(A=134\), \(A_1=113\), \(A_2=155\), we get the following three equations: \NFolio{K79}{760}\[\EqKey{en-eq-1665-A}\begin{aligned} 134 & = 5Q-P^2+a_1^2+a_4^2-(a-a_3)(a_1-a_4) \\ & \qquad +2(aa_5+a_3a_2)+aa_3, \\ 113 & = 5Q-P^2+a_2^2+a_5^2-(a_1-a_4)(a_2-a_5) \\ & \qquad +2(a_1a+a_4a_3)+a_1a_4, \\ 155 & = 5Q-P^2+a_3^2+a^2-(a_2-a_5)(a_3-a) \\ & \qquad +2(a_2a_1+a_5a_4)+a_2a_5, \end{aligned}\tag{A.}\]
where for brevity we have put
\[\begin{aligned} P & = a+a_1+a_2+a_3+a_4+a_5, \\ Q & = a^2+a_1^2+a_2^2+a_3^2+a_4^2+a_5^2. \end{aligned}\]
Adding the three equations and multiplying by \(2\) gives
\[\EqKey{en-eq-1665-B}804 = 31Q-5P^2.\tag{B.}\]
If in addition we put
\[\begin{aligned} R = (a-a_1)^2+(a-a_2)^2+(a-a_3)^2+(a-a_4)^2+(a-a_5)^2 & \\ +(a_1-a_2)^2+(a_1-a_3)^2+(a_1-a_4)^2+(a_1-a_5)^2 & \\ +(a_2-a_3)^2+(a_2-a_4)^2+(a_2-a_5)^2 & \\ +(a_3-a_4)^2+(a_3-a_5)^2 & \\ +(a_4-a_5)^2 & \end{aligned},\]
we have the identity
\[31Q-5P^2 = Q+5R,\]
and thus also
\[\EqKey{en-eq-1665-C}804 = Q+5R.\tag{C.}\]

Now that the whole question has been reduced to whether or not the three equations \Go{en-eq-1665-A}{(A.)} in \(6\) indeterminate quantities can be solved in integers, I examine the congruence conditions that these six numbers must satisfy, first for the modulus \(2\) and then for the modulus \(8\).

Since the number \(F(\overset{5}{\eta})\) is to contain the ideal prime factor \(f(\overset{5}{\eta})\) of the number \(2\) and must contain none of the other five conjugates, \NFolio{K79}{761}the congruence roots given above for the periods for the modulus \(2\) give
\[\begin{aligned} a+a_1+a_4 & \equiv 0, \\ a_1+a_2+a_5 & \equiv 1, \\ a_2+a_3+a & \equiv 1, \\ a_3+a_4+a_1 & \equiv 1, \\ a_4+a_5+a_2 & \equiv 1, \\ a_5+a+a_3 & \equiv 1, \end{aligned} \quad \mo{2}.\]
It follows that the three numbers \(a\), \(a_2\), \(a_5\) must be even and the three numbers \(a_1\), \(a_3\), \(a_4\) odd, or
\[\begin{gathered} a = 2b, \quad a_1 = 2b_1+1, \quad a_2 = 2b_2, \quad a_3 = 2b_3+1, \\ a_4 = 2b_4+1, \quad a_5 = 2b_5. \end{gathered}\]
To work out the further necessary congruence conditions for the modulus \(8\), I substitute the values found for \(a\), \(a_1\ldots\) in equations \Go{en-eq-1665-A}{(A.)} and get first of all:
\[\begin{aligned} 4(b-b_3)(b_1-b_4)+4bb_3+4b_5 & \equiv 2-2b+2b_1-2b_4, \\ 4(b_1-b_4)(b_2-b_5)+4b_1b_4+4b_3 & \equiv -2b_1+2b_4, \\ 4(b_2-b_5)(b_3-b)+4b_2b_5+4 & \equiv -2b_2+2b_5, \end{aligned} \quad \mo{8}.\]
These congruences show first that we must have
\[b_1\equiv b_4, \quad b_2\equiv b_5, \quad b\equiv 1, \mo{2},\]
which simplifies them further to
\[\begin{aligned} 4b_1+4b_5 & \equiv 2-2b, \\ 4b_3 & \equiv 2b_1+2b_4, \\ 4 & \equiv 2b_2+2b_5, \end{aligned} \quad \mo{8},\]
or, when the numbers \(a\) are reintroduced in place of the numbers \(b\): \NFolio{K79}{762}\[\begin{aligned} 2a_1+2a_5 & \equiv 4-a, \\ 2a_3 & \equiv a_1+a_4, \\ 4 & \equiv a_2+a_5, \end{aligned} \quad \mo{8}.\]

If we now turn equation \Go{en-eq-1665-B}{(B.)} into a congruence for the modulus \(31\), we have
\[2\equiv 5P^2, \mo{31},\]
hence
\[P^2\equiv 19, \quad P\equiv \pm 9, \mo{31}.\]
Since we can change the signs of all \(6\) numbers \(a\), \(a_1\ldots\) at once, we need only take \(P\) positive. If we also note that \(P\) is odd, we get the following sequence of possible values for \(P\):
\[P = 9, 53, 71, 115, \ldots.\]
The corresponding values of \(Q\) calculated from \Go{en-eq-1665-B}{(B.)} are
\[Q = 39, 479, 839, 2159, \ldots,\]
and the corresponding values of \(R\) calculated from \Go{en-eq-1665-C}{(C.)} are
\[R = 153, 65, -7, -271, \ldots.\]
But since \(R\), as a sum of squares, is necessarily positive, only the following two cases remain:
\[\begin{aligned} & \text{1)}\quad P = 9, \quad Q = 39, \quad R = 153, \\ & \text{2)}\quad P = 53, \quad Q = 479, \quad R = 65. \end{aligned}\]
Since in both cases \(P\equiv 1, \mo{4}\), we have
\[a+a_1+a_2+a_3+a_4+a_5\equiv 1 \mo{4},\]
and thus
\[2b+2b_1+2b_2+2b_3+2b_4+2b_5\equiv 2 \mo{4},\]
hence, by the congruences for the modulus \(8\) given above,
\[b_3\equiv 0, \mo{2}, \quad a_3\equiv 1, \mo{4}.\]
These congruences therefore give the following results: \NFolio{K79}{763}\[\EqKey{en-eq-1668-D}\begin{aligned} a & \equiv 2, \mo{4}, & \quad a_2+a_5 & \equiv 4, \mo{8}, \\ a_3 & \equiv 1, \mo{4}, & \quad a_1+a_4 & \equiv 2, \mo{8}. \end{aligned}\tag{D.}\]

I will first examine the first of the two cases just distinguished, namely
\[\begin{aligned} a+a_1+a_2+a_3+a_4+a_5 & = 9, \\ a^2+a_1^2+a_2^2+a_3^2+a_4^2+a_5^2 & = 39. \end{aligned}\]
If we decompose the number \(39\) in every possible way into a sum of \(6\) squares and choose the signs so that the sum of the six roots is \(9\), we get the following eight distinct cases for the values of the numbers \(a\), \(a_1\), \(a_2\), \(a_3\), \(a_4\), \(a_5\) that satisfy these two equations:
\[\begin{array}{rrrrrrr} \text{1)} & +6, & +1, & +1, & +1, & 0, & 0, \\ \text{2)} & +5, & +3, & +2, & 0, & 0, & -1, \\ \text{3)} & +5, & +2, & +2, & +2, & -1, & -1, \\ \text{4)} & +5, & +2, & +2, & +1, & +1, & -2, \\ \text{5)} & +4, & +4, & +2, & +1, & -1, & -1, \\ \text{6)} & +4, & +4, & +1, & +1, & +1, & -2, \\ \text{7)} & +4, & +3, & +3, & +1, & 0, & -2, \\ \text{8)} & +3, & +3, & +2, & +2, & +2, & -3. \end{array}\]
Cases \(1\), \(2\), \(5\), and \(6\), however, are incompatible with the two congruence conditions \Go{en-eq-1668-D}{(D.)} on the three even numbers \(a\), \(a_2\), \(a_5\). Further, cases \(3\), \(7\), and \(8\) are incompatible with the two congruence conditions \Go{en-eq-1668-D}{(D.)} on the three odd numbers \(a_1\), \(a_3\), \(a_4\). This leaves only case \(4\), which is compatible with these four congruence conditions if we take
\[\begin{gathered} a = -2, \quad a_1 = +1, \quad a_2 = +2, \quad a_3 = +5, \quad a_4 = +1, \\ a_5 = +2 \end{gathered}.\]
To see whether these values really solve the problem, we must go back to equations \Go{en-eq-1665-A}{(A.)}. For these values we get: \NFolio{K79}{764}\[\begin{aligned} & 5Q-P^2+a_1^2+a_4^2-(a-a_3)(a_1-a_4) \\ & \quad +2(aa_5+a_3a_2)+aa_3 = 118. \end{aligned}\]
They thus fail already to satisfy the first of these three equations, which requires this expression to have the value \(134\). So in the first main case, where we must have \(P=9\) and \(Q=39\), there are no numbers at all that satisfy the three equations \Go{en-eq-1665-A}{(A.)}.

It now remains to examine the second main case as well, where
\[P = 53, \quad Q = 479, \quad R = 65.\]
Let \(m\) be the least of the six numbers \(a\), \(a_1\), \(a_2\), \(a_3\), \(a_4\), \(a_5\), and let the other five be \(m+c_1\), \(m+c_2\), \(m+c_3\), \(m+c_4\), \(m+c_5\). Then \(c_1\), \(c_2\), \(c_3\), \(c_4\), \(c_5\) are positive numbers, though the value \(0\) is not ruled out. If for brevity we now put
\[\begin{aligned} & c_1+c_2+c_3+c_4+c_5 = p, \\ & c_1^2+c_2^2+c_3^2+c_4^2+c_5^2 = q, \\ & (c_1-c_2)^2+(c_1-c_3)^2+(c_1-c_4)^2+(c_1-c_5)^2+(c_2-c_3)^2 \\ & \qquad +(c_2-c_4)^2+(c_2-c_5)^2+(c_3-c_4)^2+(c_3-c_5)^2 \\ & \qquad +(c_4-c_5)^2 = r, \end{aligned}\]
we have
\[\begin{aligned} 53 & = 6m+p, \\ 479 & = 6m^2+2mp+q, \\ 65 & = q+r, \end{aligned}\]
and eliminating \(p\) and \(q\) from these three equations gives
\[414 = 106m-6m^2-r.\]
Since \(p\), \(q\), \(r\) are positive numbers, we have
\[\begin{aligned} 53 & > 6m, \\ 414 & < 106m-6m^2, \end{aligned}\]
from which it follows that \(m\) can take only the three values \(m=8\), \(m=7\), and \(m=6\).

Taking \(m=8\) first, we have for this value
\[p = 5, \quad q = 15, \quad r = 50.\]
\NFolio{K79}{765}But the only way to decompose the number \(q=15\) into five squares is
\[15 = 3^2+2^2+1^2+1^2+0^2,\]
and since none of the numbers \(c_1\), \(c_2\), \(c_3\), \(c_4\), \(c_5\) is negative, this gives not \(p=5\) but \(p=7\). The case \(m=8\) thus gives no solution to the problem.

Taking \(m=7\) next, we have
\[p = 11, \quad q = 31, \quad r = 34.\]
But the number \(q=31\) can be represented as a sum of \(5\) squares in just the following three ways:
\[\begin{aligned} 31 & = 5^2+2^2+1^2+1^2+0^2, \\ 31 & = 4^2+3^2+2^2+1^2+1^2, \\ 31 & = 3^2+3^2+3^2+2^2+0^2. \end{aligned}\]
The first must be rejected because it gives not \(p=11\) but \(p=9\); the second and third agree with this condition and give the five numbers \(c_1\), \(c_2\), \(c_3\), \(c_4\), \(c_5\) the values
\[\begin{gathered} 4, 3, 2, 1, 1, \\ 3, 3, 3, 2, 0, \end{gathered}\]
and accordingly the six numbers \(a\), \(a_1\), \(a_2\), \(a_3\), \(a_4\), \(a_5\) the values
\[\begin{gathered} 11, 10, 9, 8, 8, 7, \\ 10, 10, 10, 9, 7, 7. \end{gathered}\]
The former, however, are incompatible with the two necessary congruence conditions \Go{en-eq-1668-D}{(D.)} on the three even numbers \(a\), \(a_2\), \(a_5\), and the latter with the two congruence conditions \Go{en-eq-1668-D}{(D.)} that must hold among the three odd numbers \(a_1\), \(a_3\), \(a_4\). Thus the case \(m=7\) gives no solution to the problem either.

Finally, taking \(m=6\), we have
\[p = 17, \quad q = 59, \quad r = 6.\]
Since \(r\) is a sum of \(10\) squares, the number \(6\) must be represented as a sum of \(10\) squares, which can be done in the following two ways: \NFolio{K79}{766}\[\begin{aligned} 6 & = 2^2+1^2+1^2+7\cdot 0^2, \\ 6 & = 1^2+1^2+1^2+1^2+1^2+1^2+4\cdot 0^2. \end{aligned}\]
But it is impossible for exactly \(7\) of the \(10\) differences between any two of the five quantities \(c_1\), \(c_2\), \(c_3\), \(c_4\), \(c_5\) whose squares make up \(r=6\) to be zero; even if four of these numbers were equal, only \(6\) of these differences would be zero. So only the second representation of \(r=6\) remains to be considered. In that case \(3\) of the five numbers \(c_1\), \(c_2\), \(c_3\), \(c_4\), \(c_5\) must be equal, and so must the other two, and the first three equal numbers differ from the other two equal numbers by one. Since the sum \(p\) of these numbers must equal \(17\), the only values of \(c_1\), \(c_2\), \(c_3\), \(c_4\), \(c_5\) that will do are
\[4, 4, 3, 3, 3.\]
The corresponding values of the \(6\) numbers \(a\), \(a_1\), \(a_2\), \(a_3\), \(a_4\), \(a_5\) are therefore
\[10, 10, 9, 9, 9, 6.\]
These can indeed be assigned to the individual numbers \(a\), \(a_1\), \(a_2\), \(a_3\), \(a_4\), \(a_5\) so as to satisfy the four congruence conditions \Go{en-eq-1668-D}{(D.)}, and in just the following way:
\[a = 6, \quad a_1 = 9, \quad a_2 = 10, \quad a_3 = 9, \quad a_4 = 9, \quad a_5 = 10.\]
But these values do not satisfy the three equations \Go{en-eq-1665-A}{(A.)} either, since for them we get
\[\begin{gathered} 5Q-P^2+a_1^2+a_4^2-(a-a_3)(a_1-a_4)+2(aa_5+a_3a_2) \\ +aa_3 = 102, \end{gathered}\]
and not \(134\), the value this expression must have by the first of these equations.

In every case, then, it is impossible to determine the six numbers \(a\), \(a_1\), \(a_2\), \(a_3\), \(a_4\), \(a_5\) so that they satisfy the three equations \Go{en-eq-1665-A}{(A.)}, and therefore it is impossible to represent the third power of an ideal prime factor of the number \(2\) as an actual complex number \(F(\overset{5}{\eta})\). So there is no power of the ideal prime factor of \(2\) lower than the ninth that is actual.

\selectlanguage{english}\frenchspacing
\UnitStart{35}{PAPER 35}{35. Second factor of the class number (1871)}
\Source{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1870 (printed 1871), pp.~855--880}
\PaperTitle{On a Property of the Units of the Complex Numbers Formed from the Roots of the Equation \(\alpha^{\lambda}=1\) and on the Second Factor of the Class Number.}
\NFolio{K80}{855}\Center{December 1. Plenary session of the Academy.}
Mr. \Name{Kummer} read: \Sp{On a Property of the Units of the Complex Numbers Formed from the Roots of the Equation \(\alpha^{\lambda}=1\) and on the Second Factor of the Class Number}.

The units of the complex numbers, apart from the simple roots of unity that can be included as factors, are always real quantities. If we consider any such unit together with all its conjugates, we get a sequence of real quantities, some of which in general will be positive and some negative, but which must all be positive in the special case where the given unit is a square. This raises the converse question: must all units that take only positive values along with all their conjugates be perfect squares of units, or, if not, what further conditions are needed? This is the question I mean to examine here for the complex numbers formed from \(\lambda\)th roots of unity. It is of particular interest also because its solution gives a new property of the second factor of the class number, which is so difficult to get at, namely a condition for its divisibility by two.

\NFolio{K80}{856}Let \(\gamma\) be a primitive root of the prime \(\lambda\), let \(\gamma_k\) be the least positive residue of \(\gamma^{k}\) for the modulus \(\lambda\), and let \(\alpha^{\lambda}=1\). Then the system of conjugate cyclotomic units is represented by
\[e_k = \frac{\alpha^{\gamma_{k+1}}-\alpha^{-\gamma_{k+1}}}{\alpha^{\gamma_k}-\alpha^{-\gamma_k}}\]
for \(k=0\), \(1\), \(2\), \(\ldots\) \(\mu-1\), where \(\mu\), here and in what follows, equals \(\frac{\lambda-1}{2}\). Since
\[\alpha = \cos \frac{2\pi}{\lambda}+i\sin \frac{2\pi}{\lambda},\]
we also have
\[e_k = \frac{\sin\left(\frac{2\gamma_{k+1}\pi}{\lambda}\right)}{\sin\left(\frac{2\gamma_k\pi}{\lambda}\right)},\]
from which we see that \(e_k\) is positive if \(\gamma_k\) and \(\gamma_{k+1}\) are both less than \(\frac{\lambda}{2}\) or both greater than \(\frac{\lambda}{2}\), and that \(e_k\) is negative if of the two numbers \(\gamma_k\) and \(\gamma_{k+1}\) one is greater and the other less than \(\frac{\lambda}{2}\). Since
\[e e_1 e_2 \ldots e_{\mu-1} = -1,\]
the number of negative units among the conjugate cyclotomic units is odd, so they are never all positive.

The next question is under what conditions a unit composed of cyclotomic units, represented as a product of powers of the conjugate cyclotomic units, can take only positive values along with all its conjugates. Let the unit in question be
\[E = e^{x} e_1^{x_1} e_2^{x_2} \ldots e_{\mu-1}^{x_{\mu-1}},\]
\NFolio{K80}{857}where \(x\), \(x_1\), \(\ldots\) \(x_{\mu-1}\) are arbitrary integers. The problem is to choose these exponents so that in general
\[E_k = e_k^{x} e_{k+1}^{x_1} e_{k+2}^{x_2} \ldots e_{k-1}^{x_{\mu-1}}\]
is positive for each of the values \(k=0\), \(1\), \(2\), \(\ldots\) \(\mu-1\). I now define the number \(c_k\) so that for each value of \(k\) it takes only one of the two values \(0\) or \(1\), as follows:
\[\begin{aligned} & c_k = 0 \text{ for the values of } k, \text{ for which } e_k \text{ is positive,} \\ & c_k = 1 \text{ for the values of } k, \text{ for which } e_k \text{ is negative.} \end{aligned}\]
The condition that \(E_k\) be positive is then equivalent to the condition that
\[c_k x+c_{k+1}x_1+c_{k+2}x_2+\cdots+c_{k-1}x_{\mu-1}\]
is even, and since this condition must be satisfied for each of the \(\mu\) values of \(k\), we have the system of congruences:
\[\EqKey{en-eq-1679-C}\begin{aligned} cx+c_1x_1+c_2x_2+\cdots+c_{\mu-1}x_{\mu-1} & \equiv 0, \\ c_1x+c_2x_1+c_3x_2+\cdots+cx_{\mu-1} & \equiv 0, \\ c_2x+c_3x_1+c_4x_2+\cdots+c_1x_{\mu-1} & \equiv 0, \\ \vdots\qquad\qquad\qquad\vdots\qquad & \\ c_{\mu-1}x+cx_1+c_1x_2+\cdots+c_{\mu-2}x_{\mu-1} & \equiv 0. \end{aligned} \quad \mo{2}.\tag{C.}\]
As is well known, this system can be solved by means of the \(\mu\)th roots of unity; if we let \(w\) denote any primitive or nonprimitive root of the equation \(w^{\mu}=1\), multiply these congruences in order by \(1\), \(w\), \(w^2\), \(\ldots\) \(w^{\mu-1}\), and add, we get
\[\EqKey{en-eq-1679-D}\begin{gathered} (c+c_1w+c_2w^2+\cdots+c_{\mu-1}w^{\mu-1})(x+x_1w^{-1}+x_2w^{-2}+\cdots+x_{\mu-1}w) \\ \equiv 0, \mo{2}. \end{gathered}\tag{D}\]
For brevity I now put \NFolio{K80}{858}\[c+c_1w+c_2w^2+\cdots+c_{\mu-1}w^{\mu-1} = \psi(w).\]
The determinant of this system of congruences is then equal to the complete norm of \(\psi(w)\), taken over all primitive and nonprimitive roots of the equation \(w^{\mu}=1\), which I denote by \(N\psi(w)\). If this determinant \(N\psi(w)\) is not congruent to zero \(\mo{2}\), then, as is well known, all the values of the unknowns \(x\), \(x_1\), \(\ldots\) \(x_{\mu-1}\) must individually be congruent to zero for the modulus \(2\), so in this case the unit \(E\) must be a perfect square.

Now if \(E\) is a unit that cannot be represented as a product of powers of the cyclotomic units, a certain power of \(E\) can still always be expressed in this way, by a well-known theorem. In general, for every unit \(E\) we have an equation of the form
\[E^{n} = e^{x} e_1^{x_1} e_2^{x_2} \ldots e_{\mu-1}^{x_{\mu-1}},\]
where \(n\), \(x\), \(x_1\), \(\ldots\) \(x_{\mu-1}\) are integers, one of which can be taken to be zero, and which do not all have a common factor. If \(N\psi(w)\) is not divisible by \(2\), then \(E^{n}\) and its conjugates cannot all be positive unless \(x\), \(x_1\), \(\ldots\) \(x_{\mu-1}\) are all even. Then \(n\), which is to have no factor in common with all of them, must be odd, and since \(E^{n}\) is a square and \(n\) is odd, \(E\) itself must be a square. We thus have the following theorem:

\LineKey{en-eq-1681-I}(I.) ``For all those values of the prime \(\lambda\) for which the complete norm \(N\psi(w)\), taken over all \(\mu\) values of \(w\) satisfying the equation \(w^{\mu}=1\), is not divisible by \(2\), every unit formed from \(\lambda\)th roots of unity that takes only positive values along with all its conjugates must be the square of a unit.''

The condition that the complete norm \(N\psi(w)\) not be divisible by two is identical to the condition that the first factor of the class number of the complex numbers formed from \(\lambda\)th roots of unity not be divisible by two. To show this, I transform the expression for the complex number \(\psi(w)\) as follows:

\NFolio{K80}{859}Let \(r\) be the index of \(2\) for the primitive root \(\gamma\), or \(\gamma^{r}\equiv 2, \mo{\lambda}\). Then
\[\begin{aligned} & 2\gamma_k = \gamma_{k+r}, & \quad & \text{if } \gamma_k < \frac{\lambda}{2}, \\ & 2\gamma_k = \gamma_{k+r}+\lambda, & \quad & \text{if } \gamma_k > \frac{\lambda}{2}. \end{aligned}\]
Thus if \(\gamma_k\) and \(\gamma_{k+1}\) are both \(<\frac{\lambda}{2}\) or both \(>\frac{\lambda}{2}\), that is, if \(c_k=0\), we have
\[2\gamma_k-2\gamma_{k+1} = \gamma_{k+r}-\gamma_{k+1+r};\]
but if of the two numbers \(\gamma_k\) and \(\gamma_{k+1}\) one is greater and the other less than \(\frac{\lambda}{2}\), that is, if \(c_k=1\), we have
\[2\gamma_k-2\gamma_{k+1} = \gamma_{k+r}-\gamma_{k+1+r}\pm\lambda.\]
Thus in both cases we have in general
\[2\gamma_k-2\gamma_{k+1} = \gamma_{k+r}-\gamma_{k+1+r}\pm c_k\lambda,\]
and accordingly
\[c_k\equiv \gamma_{k+r}-\gamma_{k+1+r}, \mo{2}.\]
From this it follows that
\[\psi(w) = \sum\limits_{0}^{\mu-1}{}_{k} c_k w^{k}\equiv \sum\limits_{0}^{\mu-1}{}_{k} (\gamma_{k+r}-\gamma_{k+1+r})w^{k}, \mo{2},\]
and since for every value of \(k\) we have \(\gamma_{k+\mu}=\lambda-\gamma_k\) and accordingly \(\gamma_{k+\mu}-\gamma_{k+1+\mu}\equiv \gamma_k-\gamma_{k+1}, \mo{2}\), and since \(w^{k+\mu}=w^{k}\), this sum can also be written as follows:
\[\EqKey{en-eq-1683-E}\psi(w)\equiv w^{-r} \sum\limits_{0}^{\mu-1}{}_{k} (\gamma_k-\gamma_{k+1})w^{k}, \mo{2}.\tag{E.}\]

Consider now, on the other hand, the first factor of the class number, which I expressed (Crelle's Journal, vol. 40, p. \Go{en-f-K34-110}{110}) as
\[P' = \frac{\varphi(\beta)\varphi(\beta^3)\varphi(\beta^5) \ldots \varphi(\beta^{\lambda-2})}{2^{\mu-1} \lambda^{\mu-1}},\]
\NFolio{K80}{860}where \(\beta\) is a primitive root of the equation \(\beta^{\lambda-1}=1\) and
\[\varphi(\beta) = 1+\gamma_1\beta+\gamma_2\beta^2+\cdots+\gamma_{\lambda-2}\beta^{\lambda-2},\]
and which can also be represented, with \(\beta\) denoting any root of the equation \(\beta^{\mu}=-1\), by
\[P' = \frac{N\varphi(\beta)}{2^{\mu-1}\lambda^{\mu-1}},\]
where the norm is taken over all \(\mu\) roots of the equation \(\beta^{\mu}=-1\). We have first
\[(1-\beta^{-1})\varphi(\beta) = \sum\limits_{0}^{\lambda-2} (\gamma_k-\gamma_{k+1})\beta^{k},\]
and since
\[(\gamma_{k+\mu}-\gamma_{k+1+\mu})\beta^{k+\mu} = (\gamma_k-\gamma_{k+1})\beta^{k},\]
we have
\[(1-\beta^{-1})\varphi(\beta) = 2\sum\limits_{0}^{\mu-1}{}_{k} (\gamma_k-\gamma_{k+1})\beta^{k}.\]
Dividing by \(2\) and multiplying by \(\beta^{-r}\) therefore gives
\[\frac{1}{2}\beta^{-r}(1-\beta^{-1})\varphi(\beta) = \psi(\beta),\]
where
\[\psi(\beta) = \beta^{-r} \sum\limits_{0}^{\mu-1} (\gamma_k-\gamma_{k+1})\beta^{k}.\]
Taking the complete norm over all the values that satisfy the equation \(\beta^{\mu}=-1\), we have \(N(1-\beta^{-1})=2\), and accordingly
\[\lambda^{\mu-1}P' = N\psi(\beta),\]
or, as a congruence for the modulus \(2\),
\[P'\equiv N\psi(\beta), \mo{2}.\]

The complex number \(\psi(\beta)\) has exactly the same coefficients for the modulus \(2\) as the complex number \(\psi(w)\) above. Since, further, in the two equations of degree \(\mu\) \NFolio{K80}{861}\[\beta^{\mu} = -1 \text{ and } w^{\mu} = +1\]
all the coefficients of the one are congruent to the coefficients of the other for the modulus \(2\), it follows that any symmetric function of all the roots of the equation \(\beta^{\mu}=-1\) must likewise be congruent to the same symmetric function of the roots of the equation \(w^{\mu}=1\), for the modulus \(2\). Hence
\[N\psi(w)\equiv N\psi(\beta)\equiv P', \mo{2}.\]
The condition that \(N\psi(w)\) not be divisible by two is therefore identical to the condition that the first factor of the class number not be divisible by two. The theorem above can thus also be stated as follows:

\LineKey{en-eq-1686-II}(II.) ``For all primes \(\lambda\) for which the first factor of the class number is not divisible by two, every complex unit that takes only positive values along with its conjugates is the square of a unit.''

From this we get at once the condition for the second factor of the class number not to be divisible by \(2\). For if the second factor of the class number is divisible by two, there must be a unit \(E\) such that
\[E^2 = e^{x} e_1^{x_1} e_2^{x_2} \ldots e_{\mu-1}^{x_{\mu-1}},\]
where \(x\), \(x_1\) \(\ldots\) \(x_{\mu-1}\) are integers, one of which can be taken to be zero, and they do not all have the common factor \(2\). But if the first factor of the class number is not divisible by \(2\), there is no such unit
\[e^{x} e_1^{x_1} e_2^{x_2} \ldots e_{\mu-1}^{x_{\mu-1}}\]
that takes positive values along with all its conjugates. A product of powers of cyclotomic units of this kind cannot therefore be a square, and so cannot equal \(E^2\). It follows that:

(III.) ``The second factor of the class number is never divisible by two unless the first factor of the class number is also divisible by two.'' \NFolio{K80}{862}This theorem on the divisibility of the class number by \(2\) is entirely analogous to the theorem I proved earlier on the divisibility of the class number by \(\lambda\).

If the first factor of the class number is divisible by \(2\), so that the condition under which the theorems \Go{en-eq-1681-I}{(I.)} and \Go{en-eq-1686-II}{(II.)} above hold is not satisfied, there are always units of the form
\[E = e^{x} e_1^{x_1} e_2^{x_2} \ldots e_{\mu-1}^{x_{\mu-1}}\]
that take only positive values along with all their conjugates without the exponents \(x\), \(x_1\) \(\ldots\) all being divisible by \(2\). Such a unit \(E\) is a perfect square only when not just the first but also the second factor of the class number is divisible by \(2\), which is not the case in general, as the following worked examples show.

Among the primes \(\lambda\) in the first hundred, there is only one for which the first factor of the class number is divisible by \(2\), namely \(\lambda=29\). Of the \(14\) conjugate cyclotomic units, if we take the primitive root \(\gamma=3\), only the following five are negative:
\[e_2, e_4, e_8, e_9, e_{10}.\]
Thus
\[\begin{gathered} c_2 = c_4 = c_8 = c_9 = c_{10} = 1, \\ c = c_1 = c_3 = c_5 = c_6 = c_7 = c_{11} = c_{12} = c_{13} = 0. \end{gathered}\]
Substituting these values of the quantities \(c\) into the system of congruences \Go{en-eq-1679-C}{(C.)} and solving it, we find that all the values of the exponents \(x\) that satisfy it are given by
\[\begin{aligned} & x\equiv 1, x_1\equiv 1, x_2\equiv 1, x_3\equiv 0, x_4\equiv 1, x_5\equiv 0, x_6\equiv 0 \\ & x_7\equiv 1, x_8\equiv 1, x_9\equiv 1, x_{10}\equiv 0, x_{11}\equiv 1, x_{12}\equiv 0, x_{13}\equiv 0 \end{aligned} \quad \mo{2}\]
and by the cyclic interchanges of these, of which there are only \(7\) distinct ones. It follows that for \(\lambda=29\) all units that take only positive values along with their conjugates are given by the single unit
\[E = e e_1 e_2 e_4 e_7 e_8 e_9 e_{11}\]
\NFolio{K80}{863}and by its conjugates, apart from squares of cyclotomic units, which can be included at will, since the exponents \(x\) are determined only for the modulus \(2\). The expressions for the cyclotomic units here are:
\[\begin{aligned} e & = 1+\alpha^{2}+\alpha^{-2}, \\ e_1 & = 1+\alpha^{6}+\alpha^{-6}, \\ e_2 & = 1+\alpha^{11}+\alpha^{-11}, \\ e_3 & = 1+\alpha^{4}+\alpha^{-4}, \\ e_4 & = 1+\alpha^{12}+\alpha^{-12}, \\ e_5 & = 1+\alpha^{7}+\alpha^{-7}, \\ e_6 & = 1+\alpha^{8}+\alpha^{-8}, \\ e_7 & = 1+\alpha^{5}+\alpha^{-5}, \\ e_8 & = 1+\alpha^{14}+\alpha^{-14}, \\ e_9 & = 1+\alpha^{13}+\alpha^{-13}, \\ e_{10} & = 1+\alpha^{10}+\alpha^{-10}, \\ e_{11} & = 1+\alpha+\alpha^{-1}, \\ e_{12} & = 1+\alpha^{3}+\alpha^{-3}, \\ e_{13} & = 1+\alpha^{9}+\alpha^{-9}. \end{aligned}\]
From these it follows that
\[e e_1 e_2 = -(\alpha+\alpha^{-1}), \quad e_7 e_8 e_9 = -(\alpha^{12}+\alpha^{-12}),\]
so that
\[E = (\alpha+\alpha^{-1})(\alpha^{12}+\alpha^{-12})(1+\alpha+\alpha^{-1})(1+\alpha^{12}+\alpha^{-12}).\]
As we can see from this, the unit \(E\) depends only on the periods of four terms of the roots of the equation \(\alpha^{29}=1\). If we denote these, ordered by the primitive root \(\gamma=3\), by \(\eta\), \(\eta_1\), \(\eta_2\), \(\eta_3\), \(\eta_4\), \(\eta_5\), \(\eta_6\), then carrying out the multiplication gives
\[E(\eta) = \eta_5(\eta+\eta_5+1),\]
and from this, further,
\[E(\eta) = 4+2\eta+\eta_1+2\eta_3+\eta_4+\eta_5+\eta_6.\]
\NFolio{K80}{864}Now to see whether this unit \(E(\eta)\) is a perfect square or not, it is enough to use a congruence condition for the modulus \(4\) that every complex number \(f(\alpha)\) must satisfy if it is to be a perfect square, namely the condition
\[f(\alpha)^2-f(\alpha^2)\equiv 0, \mo{4}.\]
For if \(f(\alpha)=\varphi(\alpha)^2\), then \(f(\alpha)\equiv \varphi(\alpha^2), \mo{2}\), so \(f(\alpha)^2\equiv \varphi(\alpha^2)^2, \mo{4}\), and thus also \(f(\alpha)^2\equiv f(\alpha^2), \mo{4}\). Hence for \(E(\eta)\) to be a square we must have \(E(\eta)^2-E(\eta_3)\equiv 0, \mo{4}\). But calculation gives
\[E(\eta)^2-E(\eta_3)\equiv 2\eta_1+2\eta_4, \mo{4},\]
so that it is not \(\equiv 0\). The unit \(E(\eta)\) is therefore not a square; so for \(\lambda=29\) the second factor of the class number is not divisible by \(2\).

To get a second example of this kind, I also examined some primes \(\lambda\) in the second hundred and found among them \(\lambda=113\) as one for which the first factor of the class number is divisible by \(2\).

For \(\lambda=113\), when we take the primitive root \(\gamma=10\), \(e_k\) is negative and consequently \(c_k=1\) for the following \(29\) values of \(k\):
\[\begin{aligned} k = {} & 1, 3, 4, 9, 14, 16, 17, 18, 19, 20, 22, 24, 26, 27, 30, \\ & 31, 34, 35, 36, 37, 39, 42, 44, 45, 46, 49, 50, 51, 53. \end{aligned}\]
For the remaining \(27\) values of \(k\), \(c_k=0\). Solving the congruences \Go{en-eq-1679-C}{(C.)} gives the following values of the exponents \(x\):
\[\begin{aligned} x_k\equiv 1 \text{ for } k = {} & 0, 7, 14, 21, 28, 35, 42, 49 \\ & 1, 8, 15, 22, 29, 36, 43, 50 \\ & 2, 9, 16, 23, 30, 37, 44, 51 \\ & 5, 12, 19, 26, 33, 40, 47, 54 \end{aligned};\]
for the remaining \(24\) values of \(k\) we have \(x_k\equiv 0, \mo{2}\). If we now put \NFolio{K80}{865}\[H_k = e_k e_{k+7} e_{k+14} e_{k+21} e_{k+28} e_{k+35} e_{k+42} e_{k+49},\]
then, apart from squares of cyclotomic units,
\[E = H H_1 H_2 H_5,\]
together with its conjugates, is the only unit representable as a product of powers of the cyclotomic units that takes only positive values. To express this unit \(E\) in terms of periods---it is evidently composed only of the \(7\) periods of \(16\) terms each of the roots of the equation \(\alpha^{113}=1\), which I denote, ordered by the primitive root \(10\), by \(\eta\), \(\eta_1\), \(\eta_2\), \(\eta_3\), \(\eta_4\), \(\eta_5\), \(\eta_6\)---I first note that
\[e e_1 e_2 \ldots e_{51} = \frac{\alpha^{+2}-\alpha^{-2}}{\alpha-\alpha^{-1}} = \alpha+\alpha^{-1}.\]
If for brevity we now put
\[\alpha^{\gamma^{k}}+\alpha^{-\gamma^{k}} = e_k'\]
and
\[\varepsilon_k = e_k' e_{k+7}' e_{k+14}' e_{k+21}' e_{k+28}' e_{k+35}' e_{k+42}' e_{k+49}',\]
carrying out the multiplication shows that \(\varepsilon_k\) equals the product of two periods,
\[\varepsilon_k = \eta_k \eta_{k+5},\]
and that, expressed in terms of the units \(H\), \(H_1\) \(\ldots\), it is
\[\varepsilon_k = -H_k H_{k+1} H_{k+2}.\]
It follows further that
\[\varepsilon_1 \varepsilon_3 \varepsilon_4 \varepsilon_5 = H H_1 H_2 H_5 (H_3 H_4 H_5 H_6)^2,\]
so that, apart from the square factor,
\[\varepsilon_1 \varepsilon_3 \varepsilon_4 \varepsilon_5 = E.\]
In terms of the periods we get
\[\varepsilon_1 \varepsilon_3 \varepsilon_4 \varepsilon_5 = \eta_2 \eta_4 \eta_5 \eta_6(\eta_1 \eta_3)^2,\]
so, again leaving out the square factor, \NFolio{K80}{866}the unit that takes only positive values along with its conjugates is expressed as
\[E(\eta) = \eta_2 \eta_4 \eta_5 \eta_6.\]
Carrying out the multiplication gives:
\[E(\eta) = 12-\eta+\eta_1+2\eta_2+\eta_4-4\eta_6.\]
If this unit were a square, then, as shown in the previous example, we would have to have
\[E(\eta)^2-E(\eta_3)\equiv 0, \mo{4};\]
but we find
\[E(\eta)^2-E(\eta_3)\equiv 2\eta+2\eta_1+2\eta_4+2\eta_5+2\eta_6, \mo{4}.\]
So \(E(\eta)\) is not a square, and therefore for \(\lambda=113\) too the second factor of the class number is not divisible by two.

This method also yields a new general condition for the second factor of the class number to be divisible by \(2\). For this to be the case, there must be a unit
\[E(\alpha) = e(\alpha)^{x} e(\alpha^{\gamma})^{x_1} \ldots e(\alpha^{\gamma^{\mu-1}})^{x_{\mu-1}}\]
that is the square of a unit, without the exponents \(x\), \(x_1\), \(\ldots\), \(x_{\mu-1}\) all being divisible by \(2\) when one of them is taken to be zero. Here \(e(\alpha)\), \(e(\alpha^{\gamma})\), \(\ldots\), \(e(\alpha^{\gamma^{\mu-1}})\) are the cyclotomic units denoted above by \(e\), \(e_1\), \(\ldots\), \(e_{\mu-1}\), so that
\[e(\alpha) = \frac{\alpha^{\gamma}-\alpha^{-\gamma}}{\alpha-\alpha^{-1}}.\]
This gives
\[\begin{aligned} e(\alpha)^2-e(\alpha^2) & = \frac{\alpha^{2\gamma}+\alpha^{-2\gamma}-2}{\alpha^2+\alpha^{-2}-2}-\frac{\alpha^{2\gamma}-\alpha^{-2\gamma}}{\alpha^2-\alpha^{-2}} \\ & = \frac{2\left((\alpha^{2\gamma}-\alpha^{-2\gamma})(1-\alpha^{-2})-(\alpha^2-\alpha^{-2})(1-\alpha^{-2\gamma})\right)}{(\alpha^2+\alpha^{-2}-2)(\alpha^2-\alpha^{-2})} \end{aligned},\]
so if we put \NFolio{K80}{867}\[e(\alpha)^2\equiv e(\alpha^2)\left(1+2f(\alpha)\right), \mo{4},\]
we get
\[f(\alpha)\equiv \frac{-1}{1-\alpha^2}+\frac{1}{1-\alpha^{2\gamma}}, \mo{2}.\]
Consequently
\[E(\alpha)^2\equiv E(\alpha^2)\left(1+2\left(xf(\alpha)+x_1f(\alpha^{\gamma})+\cdots+x_{\mu-1}f(\alpha^{\gamma^{\mu-1}})\right)\right), \mo{4}.\]
Now if \(E(\alpha)\) is to be a square, then, as was shown above, we must have
\[E(\alpha)^2\equiv E(\alpha^2). \mo{4},\]
and hence also
\[xf(\alpha)+x_1f(\alpha^{\gamma})+\cdots+x_{\mu-1}f(\alpha^{\gamma^{\mu-1}})\equiv 0, \mo{2}.\]
Since this congruence must likewise hold for the \(\mu\) roots conjugate to \(\alpha\), namely \(\alpha\), \(\alpha^{\gamma}\), \(\ldots\), \(\alpha^{\gamma^{\mu-1}}\), it represents a system of \(\mu\) congruences. Substituting the value of \(f(\alpha)\) and using the summation sign, we can also write this system of congruences as follows:
\[\sum\limits_{0}^{\mu-1}{}_{k} x_k\left(\frac{-1}{1-\alpha^{2\gamma^{k}}}+\frac{1}{1-\alpha^{2\gamma^{k+1}}}\right)\equiv 0, \mo{2}.\]
Multiplying now by \(\alpha^{-2\gamma^{h+1}}\) and summing over all \(\lambda-1\) distinct values of the root \(\alpha\), we have
\[\sum\limits_{0}^{\mu-1}{}_{k} x_k\left(\sum\nolimits_{\alpha} \frac{-\alpha^{-2\gamma^{h+1}}}{1-\alpha^{2\gamma^{k}}}+\sum\nolimits_{\alpha} \frac{\alpha^{-2\gamma^{h+1}}}{1-\alpha^{2\gamma^{k+1}}}\right)\equiv 0, \mo{2}.\]
In the two sums that run over all values of the root \(\alpha\), we can take any other root in its place. So if we substitute \(\alpha\) for \(\alpha^{2\gamma^{k}}\) in the first sum and \(\alpha\) for \(\alpha^{2\gamma^{k+1}}\) in the other, we get \NFolio{K80}{868}\[\sum\limits_{0}^{\mu-1}{}_{k} x_k\left(\sum\nolimits_{\alpha} \frac{-\alpha^{-\gamma^{h-k+1}}}{1-\alpha}+\sum\nolimits_{\alpha} \frac{\alpha^{-\gamma^{h-k}}}{1-\alpha}\right)\equiv 0, \mo{2}.\]
From the equation
\[\frac{-\lambda}{1-\alpha} = \alpha+2\alpha^2+3\alpha^3+\cdots+(\lambda-1)\alpha^{\lambda-1},\]
which can also be written as
\[\frac{-\lambda}{1-\alpha} = \alpha+\gamma_1\alpha^{\gamma}+\gamma_2\alpha^{\gamma^2}+\cdots+\gamma_{\lambda-2}\alpha^{\gamma^{\lambda-2}},\]
it follows, on multiplying by \(\alpha^{-\gamma^{n}}\) and summing over all \(\lambda-1\) distinct values of the root \(\alpha\) of the equation \(\alpha^{\lambda-1}+\alpha^{\lambda-2}+\cdots+\alpha+1=0\), that
\[-\lambda\sum\nolimits_{\alpha} \frac{\alpha^{-\gamma^{n}}}{1-\alpha} = -1-\gamma_1-\gamma_2-\cdots-\gamma_{\lambda-2}+\lambda\gamma_n;\]
and since
\[1+\gamma_1+\gamma_2+\cdots+\gamma_{\lambda-2} = \frac{\lambda(\lambda-1)}{2},\]
dividing by \(\lambda\) gives
\[\sum\nolimits_{\alpha} \frac{\alpha^{-\gamma^{n}}}{1-\alpha} = \frac{\lambda-1}{2}-\gamma_n.\]
Using this sum, we have
\[\sum\limits_{0}^{\mu-1}{}_{k} x_k(\gamma_{h-k+1}-\gamma_{h-k})\equiv 0, \mo{2}.\]
By multiplying by \(w^{-h}\), where \(w\) denotes any root of the equation \(w^{\mu}=1\), primitive or not, and summing over the values \(h=k\), \(k+1\), \(\ldots\), \(k+\mu-1\), we bring this system of \(\mu\) congruences into the following form:
\[\sum\limits_{0}^{\mu-1}{}_{k} \sum\limits_{k}^{k+\mu-1}{}_{h} (\gamma_{h-k+1}-\gamma_{h-k})w^{-h+k}x_k w^{-k}\equiv 0, \mo{2},\]
\NFolio{K80}{869}from which we finally get, on replacing \(h\) by \(h+k\),
\[\sum\limits_{0}^{\mu-1}{}_{h} (\gamma_{h+1}-\gamma_h)w^{-h}\cdot \sum\limits_{0}^{\mu-1}{}_{k} x_kw^{-k}\equiv 0, \mo{2}.\]
But by congruence \Go{en-eq-1683-E}{(E.)} given above,
\[\sum\limits_{0}^{\mu-1}{}_{h} (\gamma_{h+1}-\gamma_h)w^{-h}\equiv -w^{-r}\psi(w^{-1}), \mo{2},\]
so we have
\[\EqKey{en-eq-1693-F}\psi(w^{-1})\cdot \sum\limits_{0}^{\mu-1}{}_{k} x_k w^{-k}\equiv 0, \mo{2}\tag{F.}\]
as a new condition for finding the exponents \(x\), \(x_1\), \(\ldots\), \(x_{\mu-1}\), whereas the condition found by the other method and stated in \Go{en-eq-1679-D}{(D.)} was
\[\psi(w)\cdot \sum\limits_{0}^{\mu-1}{}_{k} x_k w^{-k}\equiv 0, \mo{2}.\]
We have already deduced from this a necessary condition for there to be a choice of exponents \(x\), \(x_1\), \(\ldots\), \(x_{\mu-1}\) not all congruent to zero for the modulus \(2\), and hence for it to be possible for the second factor of the class number to be divisible by \(2\): the full norm of \(\psi(w)\) must be divisible by \(2\). But we can also state this condition by saying that the complex number \(\psi(w)\) must contain a complex (ideal) prime factor of \(2\). Comparing congruence \Go{en-eq-1693-F}{(F.)} with \Go{en-eq-1679-D}{(D.)} above now shows that the complex number \(\psi(w^{-1})\) must contain \Sp{the same} complex prime factor of \(2\) as \(\psi(w)\). Thus

(IV.) ``If the second factor of the class number is divisible by two, then the complex number \(\psi(w^{-1})\) necessarily contains \Sp{the same} complex prime factor of two that \(\psi(w)\) contains.''

\noindent It is easy to see that the necessary condition in this theorem is not met for the values \(\lambda=29\) and \(\lambda=113\), so that for these values the second factor of the class number is not divisible by two, as was shown above by explicit calculation in each case.

\NFolio{K80}{870}The method by which we found this necessary condition for the second factor of the class number to be divisible by \(2\) works just as well for divisibility of this second factor of the class number by any odd prime \(q\) other than \(\lambda\). Here the unit
\[E(\alpha) = e(\alpha)^{x} e(\alpha^{\gamma})^{x_1} \ldots e(\alpha^{\gamma^{\mu-1}})^{x_{\mu-1}}\]
must be the \(q\)th power of a unit, without the exponents \(x\), \(x_1\), \(\ldots\), \(x_{\mu-1}\) all being divisible by \(q\) when one of them is taken to be zero. But a necessary condition for \(E(\alpha)\) to be a \(q\)th power is
\[E(\alpha)^{q}\equiv E(\alpha^{q}), \mo{q^2};\]
for if we put \(E(\alpha)=\psi(\alpha)^{q}\), we have, as is well known,
\[\psi(\alpha)^{q}\equiv \psi(\alpha^{q}), \mo{q},\]
or
\[\psi(\alpha)^{q} = \psi(\alpha^{q})+q\chi(\alpha).\]
If we raise both sides of this equation to the \(q\)th power and drop the multiples of \(q^2\), we have
\[\psi(\alpha)^{q^2}\equiv \psi(\alpha^{q})^{q}, \mo{q^2},\]
and on putting back \(E(\alpha)\) for \(\psi(\alpha)^{q}\) and likewise \(E(\alpha^{q})\) for \(\psi(\alpha^{q})^{q}\), we get the stated congruence.

To apply it, we must first expand the \(q\)th power of
\[e(\alpha) = \frac{\alpha^{\gamma}-\alpha^{-\gamma}}{\alpha-\alpha^{-1}}\]
for the modulus \(q^2\). Raising \(\alpha-\alpha^{-1}\) to the \(q\)th power gives
\[(\alpha-\alpha^{-1})^{q}\equiv \alpha^{q}-\alpha^{-q}+q\varphi(\alpha), \mo{q^2},\]
where \NFolio{K80}{871}\[\varphi(\alpha)\equiv \alpha^{q-2}-\alpha^{-(q-2)}+\frac{1}{2}(\alpha^{q-4}-\alpha^{-(q-4)})+\cdots+\frac{1}{\frac{q-1}{2}}(\alpha-\alpha^{-1}), \mo{q},\]
and hence
\[e(\alpha)^{q}\equiv \frac{\alpha^{q\gamma}-\alpha^{-q\gamma}+q\varphi(\alpha^{\gamma})}{\alpha^{q}-\alpha^{-q}+q\varphi(\alpha)}, \mo{q^2},\]
which can also be put in the following form:
\[e(\alpha)^{q}\equiv e(\alpha^{q})\left(1+qf(\alpha)\right), \mo{q^2},\]
where
\[f(\alpha)\equiv \frac{\varphi(\alpha)}{\alpha^{q}-\alpha^{-q}}-\frac{\varphi(\alpha^{\gamma})}{\alpha^{q\gamma}-\alpha^{-q\gamma}}, \mo{q}.\]
It follows easily that
\[E(\alpha)^{q}\equiv E(\alpha^{q})\left(1+qF(\alpha)\right), \mo{q^2},\]
where
\[F(\alpha)\equiv xf(\alpha)+x_1f(\alpha^{\gamma})+\cdots+x_{\mu-1}f(\alpha^{\gamma^{\mu-1}}), \mo{q},\]
and since we are to have
\[E(\alpha)^{q}\equiv E(\alpha^{q}), \mo{q^2},\]
it follows that
\[F(\alpha)\equiv 0, \mo{q}.\]
The complex number \(F(\alpha)\) has the property that it remains unchanged when \(\alpha\) is replaced by \(\alpha^{-1}\); it therefore contains only the periods of two terms and can be put in the form
\[F(\alpha) = C(\alpha+\alpha^{-1})+C_1(\alpha^{\gamma}+\alpha^{-\gamma})+\cdots+C_{\mu-1}(\alpha^{\gamma^{\mu-1}}+\alpha^{-\gamma^{\mu-1}}).\]
The condition that \(F(\alpha)\) be congruent to zero for the modulus \(q\) thus requires that the coefficients \(C\), \(C_1\), \(\ldots\), \(C_{\mu-1}\) each be congruent to zero for the modulus \(q\). If we multiply \(F(\alpha)\) by \(\alpha^{\gamma^{h}}+\alpha^{-\gamma^{h}}-2\) and sum over all \(\lambda-1\) distinct roots \(\alpha\), we get \NFolio{K80}{872}\[2\lambda C_h = \sum\nolimits_{\alpha} (\alpha^{\gamma^{h}}+\alpha^{-\gamma^{h}}-2)F(\alpha).\]
If we now multiply further by \(w^{h}\), where \(w\) denotes any root of the equation \(w^{\mu}=1\), with the sole exception of \(w=1\), and sum for \(h=0\), \(1\), \(2\), \(\ldots\), \(\mu-1\), we get
\[2\lambda\sum\limits_{0}^{\mu-1}{}_{h} C_h w^{h} = \sum\nolimits_{\alpha} \sum\limits_{0}^{\mu-1}{}_{h} (\alpha^{\gamma^{h}}+\alpha^{-\gamma^{h}})w^{h}F(\alpha).\]
But
\[\sum\limits_{0}^{\mu-1}{}_{h} (\alpha^{\gamma^{h}}+\alpha^{-\gamma^{h}})w^{h} = \sum\limits_{0}^{\lambda-2}{}_{h} \alpha^{\gamma^{h}}w^{h} = (w,\alpha)\]
is the familiar Lagrange resolvent of cyclotomy, so
\[2\lambda\sum\limits_{0}^{\mu-1}{}_{h} C_h w^{h} = \sum\nolimits_{\alpha} (w,\alpha)F(\alpha).\]
If we now substitute the value of \(F(\alpha)\) given above, and in it the value of \(f(\alpha)\), and note that, by a familiar property of the Lagrange resolvent of cyclotomy,
\[(w,\alpha) = w^{k}(w,\alpha^{\gamma^{k}}) = w^{k+1}(w,\alpha^{\gamma^{k+1}}),\]
we get
\[\begin{aligned} & 2\lambda\sum\limits_{0}^{\mu-1}{}_{h} C_h w^{h} = \\ & \sum\limits_{0}^{\mu-1}{}_{k} \sum\nolimits_{\alpha} \frac{x_k w^{k}(w,\alpha^{\gamma^{k}})\varphi(\alpha^{\gamma^{k}})}{\alpha^{q\gamma^{k}}-\alpha^{-q\gamma^{k}}}-\sum\limits_{0}^{\mu-1}{}_{k} \sum\nolimits_{\alpha} \frac{x_k w^{k+1}(w,\alpha^{\gamma^{k+1}})\varphi(\alpha^{\gamma^{k+1}})}{\alpha^{q\gamma^{k+1}}-\alpha^{-q\gamma^{k+1}}}. \end{aligned}\]
If we substitute \(\alpha\) for \(\alpha^{\gamma^{k}}\) in the first of these two sums and \(\alpha\) for \(\alpha^{\gamma^{k+1}}\) in the second, which changes nothing, since the values of \(\alpha\) are exactly the same as those of \(\alpha^{\gamma^{k}}\) or \(\alpha^{\gamma^{k+1}}\), we get
\[2\lambda\sum\limits_{0}^{\mu-1}{}_{h} C_h w^{h} = (1-w)\sum\limits_{0}^{\mu-1}{}_{k} x_k w^{k}\cdot \sum\nolimits_{\alpha} \frac{(w,\alpha)\varphi(\alpha)}{\alpha^{q}-\alpha^{-q}}.\]
I now put \NFolio{K80}{873}\[2\lambda\Psi(w) = \sum\nolimits_{\alpha} \frac{(w,\alpha)\varphi(\alpha)}{\alpha^{q}-\alpha^{-q}};\]
substituting the value of \(\varphi(\alpha)\) given above then gives
\[2\lambda\Psi(w) = \sum\limits_{0}^{\mu-1}{}_{h} \sum\limits_{1}^{\frac{q-1}{2}}{}_{i} \frac{w^{h}}{i} \sum\nolimits_{\alpha} \frac{(\alpha^{\gamma^{h}}+\alpha^{-\gamma^{h}})(\alpha^{q-2i}-\alpha^{-(q-2i)})}{\alpha^{q}-\alpha^{-q}}.\]
To find the simplest expression for \(\Psi(w)\), I consider the general sum
\[S = \sum\nolimits_{\alpha} \frac{(\alpha^{c}+\alpha^{-c})(\alpha^{b}-\alpha^{-b})}{\alpha^{a}-\alpha^{-a}}.\]
In it I put \(\alpha\) in place of \(\alpha^{a}\) and write \(\left|\frac{b}{a}\right|\) for the least positive root of the congruence
\[ax\equiv b, \mo{\lambda}.\]
Then
\[S = \sum\nolimits_{\alpha} \frac{\left(\alpha^{\left|\frac{c}{a}\right|}+\alpha^{-\left|\frac{c}{a}\right|}\right)\left(\alpha^{\left|\frac{b}{a}\right|}-\alpha^{-\left|\frac{b}{a}\right|}\right)}{\alpha-\alpha^{-1}},\]
and since
\[\frac{\alpha^{\left|\frac{b}{a}\right|}-\alpha^{-\left|\frac{b}{a}\right|}}{\alpha-\alpha^{-1}} = \alpha^{\left|\frac{b}{a}\right|-1}+\alpha^{\left|\frac{b}{a}\right|-3}+\cdots+\alpha^{-\left|\frac{b}{a}\right|+3}+\alpha^{-\left|\frac{b}{a}\right|+1},\]
we get
\[S = \sum\nolimits_{\alpha} \left\{\begin{aligned} & \alpha^{\left|\frac{b}{a}\right|+\left|\frac{c}{a}\right|-1}+\alpha^{\left|\frac{b}{a}\right|+\left|\frac{c}{a}\right|-3}+\cdots+\alpha^{-\left|\frac{b}{a}\right|+\left|\frac{c}{a}\right|+1} \\ & +\alpha^{\left|\frac{b}{a}\right|-\left|\frac{c}{a}\right|-1}+\alpha^{\left|\frac{b}{a}\right|-\left|\frac{c}{a}\right|-3}+\cdots+\alpha^{-\left|\frac{b}{a}\right|-\left|\frac{c}{a}\right|+1} \end{aligned}\right\}.\]
We have to sum each of the individual terms over all values of \(\alpha\), and there are \(2\left|\frac{b}{a}\right|\) such terms. When \NFolio{K80}{874}the exponent of the power of \(\alpha\) is not divisible by \(\lambda\), the sum is \(-1\); but when that exponent is divisible by \(\lambda\), the sum is \(\lambda-1\). Now it is only in the following two cases that an exponent in the first line, and at the same time the corresponding exponent of the same magnitude but opposite sign in the second line, is divisible by \(\lambda\): first, when \(\left|\frac{b}{a}\right|+\left|\frac{c}{a}\right|\) is even and greater than \(\lambda\); second, when \(\left|\frac{b}{a}\right|-\left|\frac{c}{a}\right|\) is odd and greater than zero. The first case can also be stated by saying that \(\left|\frac{b}{a}\right|-\left(\lambda-\left|\frac{c}{a}\right|\right)\) is odd and greater than zero, or, what is the same thing, that \(\left|\frac{b}{a}\right|-\left|\frac{-c}{a}\right|\) is odd and greater than zero. Since, moreover, of the two numbers \(\left|\frac{b}{a}\right|-\left|\frac{c}{a}\right|\) and \(\left|\frac{b}{a}\right|-\left|\frac{-c}{a}\right|\) one is always even and the other odd, we get the following value for the sum \(S\):
\[S = 2\lambda\varepsilon-2\left|\frac{b}{a}\right|,\]
where \(\varepsilon=1\) if the odd one of the two numbers \(\left|\frac{b}{a}\right|-\left|\frac{c}{a}\right|\) and \(\left|\frac{b}{a}\right|-\left|\frac{-c}{a}\right|\) is positive, and otherwise \(\varepsilon\) has the value zero.

To apply this result to the expression for \(\Psi(w)\) before us, I take \(a=q\), \(b=q-2i\), \(c=\gamma^{h}\). Then
\[\left|\frac{b}{a}\right| = \left|\frac{q-2i}{q}\right|, \quad \left|\frac{c}{a}\right| = \left|\frac{\gamma^{h}}{q}\right| = \gamma_{h-\varrho}\]
if \(q\equiv \gamma^{\varrho}, \mo{\lambda}\). Consequently
\[2\lambda\Psi(w) = \sum\limits_{0}^{\mu-1}{}_{h} \sum\limits_{1}^{\frac{q-1}{2}}{}_{i} \frac{w^{h}}{i}\left(2\lambda\varepsilon-2\left|\frac{q-2i}{q}\right|\right),\]
and since \(\left|\frac{q-2i}{q}\right|\) is independent of \(h\) and \(\sum\limits_{0}^{\mu-1}{}_{h} w^{h}=0\), \NFolio{K80}{875}this part drops out, and on canceling the common factor \(2\lambda\) we have
\[\Psi(w) = \sum\limits_{0}^{\mu-1}{}_{h} \sum\limits_{1}^{\frac{q-1}{2}}{}_{i} \frac{\varepsilon w^{h}}{i}.\]
The quantity \(\varepsilon\) has only the two values \(1\) and \(0\). More precisely, if we denote \(\left|\frac{q-2i}{q}\right|\) simply by \(\nu_i\), then \(\varepsilon=1\) if, of the two numbers \(\nu_i-\gamma_{h-\varrho}\) and \(\nu_i-\gamma_{h-\varrho+\mu}\), one of which is necessarily even and the other odd, the odd one is also positive; otherwise \(\varepsilon=0\). If we put \(\gamma_{h-\varrho}=n\), then \(h-\varrho\equiv \operatorname{ind} n, \mo{\lambda-1}\); if we further put \(\gamma_{h-\varrho+\mu}=n'\), then \(h-\varrho+\mu\equiv \operatorname{ind} n', \mo{\lambda-1}\), and so \(\operatorname{ind} n'\equiv \operatorname{ind} n, \mo{\mu}\). Thus if we retain only those terms of the sum over \(h\) for which \(\varepsilon\) is not \(0\) but \(1\), we have
\[\Psi(w) = w^{\varrho} \sum\limits_{1}^{\frac{q-1}{2}}{}_{i} \frac{1}{i}(w^{\operatorname{ind}(\nu_i-1)}+w^{\operatorname{ind}(\nu_i-3)}+w^{\operatorname{ind}(\nu_i-5)}+\cdots).\tag{G.}\]
This series is to be continued as far as the term \(w^{\operatorname{ind}(1)}\) if \(\nu_i\) is even, and as far as the term \(w^{\operatorname{ind}(2)}\) if \(\nu_i\) is odd.

Thus the necessary condition for the composite cyclotomic unit \(E(\alpha)\) to be the \(q\)th power of a unit, which above was reduced to requiring that the coefficients \(C_h\) all be congruent to zero, \(\mo{q}\), takes the form
\[\Psi(w)\cdot \sum\limits_{0}^{\mu-1}{}_{k} x_k w^{k}\equiv 0, \mo{q}.\tag{H.}\]
This congruence must hold for every value of the root \(w\) of the equation
\[w^{\mu-1}+w^{\mu-2}+\cdots+w+1 = 0.\]
It follows that if \(\Psi(w)\) does not contain a complex (ideal) prime factor of \(q\), so that the full norm \(N\Psi(w)\) is not divisible by \(q\), the other factor \(\sum\limits_{0}^{\mu-1}{}_{k} x_k w^{k}\) must contain all the complex prime factors of \(q\) and \NFolio{K80}{876}therefore be divisible by \(q\), for each of the \(\mu-1\) values of \(w\). The complex number \(\sum\limits_{0}^{\mu-1}{}_{k}\, x_k w^k\) formed from the roots \(w\) of the equation \(w^{\mu-1}+w^{\mu-2}+\cdots+w+1=0\), which that equation reduces to degree \(\mu-2\), cannot, however, be congruent to zero for the modulus \(q\) at all roots \(w\) unless the \(\mu-1\) coefficients \(x-x_{\mu-1}\), \(x_1-x_{\mu-1}\), \(\ldots\), \(x_{\mu-2}-x_{\mu-1}\) are each congruent to zero, or, what amounts to the same thing, unless the \(\mu\) exponents \(x\), \(x_1\), \(\ldots\), \(x_{\mu-1}\) are all congruent to one and the same number. We can take this number to be zero as well, since we can set any one of them equal to zero. Thus:

(V.) ``If the unit
\[E(\alpha)=e(\alpha)^{x}e(\alpha^{\gamma})^{x_1}\ldots e(\alpha^{\gamma^{\mu-1}})^{x_{\mu-1}}\]
is the \(q\)th power of another, more fundamental unit, so that the exponents \(x\), \(x_1\), \(\ldots\), \(x_{\mu-1}\) of the cyclotomic units are not all congruent to zero for the modulus \(q\) when one of them is set \(=0\), then the complex number \(\Psi(w)\) must contain a complex (ideal) prime factor of \(q\), and accordingly the full norm of \(\Psi(w)\) must be divisible by \(q\).''

This gives the following theorem at once:

(VI.) ``An odd prime \(q\) cannot divide the second factor of the class number unless the complex number \(\Psi(w)\) contains a complex prime factor of \(q\), and thus the full norm of \(\Psi(w)\) is divisible by \(q\).''

When the condition that is necessary, but not sufficient, for the second factor of the class number to be divisible by the prime \(q\) is met, namely that \(\Psi(w)\) contain an ideal prime factor of \(q\), it may happen that this prime factor of \(q\) is present in \(\Psi(w)\) not for the primitive roots \(w\) of the equation \(w^{\mu}=1\), but for certain nonprimitive roots belonging to the equation of lower degree \(w'^{m}=1\), where \(m\) is a factor of \(\mu\). Let \(\mu=mm'\) and let the norm of \(\Psi(w')\), taken over \NFolio{K80}{877}all the primitive roots of the equation \(w'^{m}=1\), be divisible by \(q\). Then the congruence
\[\Psi(w)\cdot \sum\limits_{0}^{\mu-1}{}_{k}\, x_k w^k\equiv 0, \mo{q}\]
shows that, for all those values of \(w\) for which \(\Psi(w)\) contains no complex prime factor of \(q\), \(\sum\limits_{0}^{\mu-1}{}_{k}\, x_k w^k\) must be congruent to zero for the modulus \(q\). These are the values of \(w\) that satisfy the equation \(w^{mm'}=1\) but do not satisfy the equation \(w^{m}=1\), that is, the values of \(w\) that satisfy the equation
\[\frac{1-w^{mm'}}{1-w^{m}}=1+w^{m}+w^{2m}+\cdots+w^{(m'-1)m}=0.\]
We conclude from this that we must have
\[\sum\limits_{0}^{\mu-1}{}_{k}\, x_k w^k\equiv (1+w^{m}+w^{2m}+\cdots+w^{(m'-1)m})F(w),\]
where \(F(w)\) is of degree at most \(m-1\) in \(w\), and we infer further that we must have
\[x_k\equiv x_{k+m}\equiv x_{k+2m}\ldots\equiv x_{k+(m'-1)m}, \mo{q}.\]
We therefore have the following theorem:

\LineKey{en-eq-1704-VII}(VII.) ``If the complex number \(\Psi(w)\) contains an ideal prime factor of \(q\) not for the primitive roots \(w\) of the equation \(w^{\mu}=1\) but for the primitive roots of the equation \(w^{m}=1\), where \(\mu=mm'\), then the more fundamental unit whose \(q\)th power can be expressed as a product of powers of the cyclotomic units can contain only the \(m\) periods, of \(2m'\) terms each, formed from the roots of the equation \(\alpha^{\lambda}=1\).''

A simple example of the case in which the second factor of the class number is not equal to one is \(\lambda=229\). For this value of \(\lambda\), the complex numbers formed from the two periods of 114 terms each already have three distinct classes, \NFolio{K80}{878}represented by the three distinct quadratic forms \(x^2+xy-57y^2\), \(3x^2+xy-19y^2\), and \(3x^2-xy-19y^2\). The second factor of the class number for \(\lambda=229\) must therefore be divisible by three. If we denote the two periods, each containing 114 terms, by \(\eta\) and \(\eta_1\), we find that the cyclotomic unit obtained by expanding the product \(e e_2 e_4\ldots e_{112}\) is equal to
\[1823+226\eta=(8+\eta)^3.\]
The full norm of the complex number \(\Psi(w)\) is indeed divisible by 3 here, since for the value \(w=-1\) we get \(\Psi(w)=6\). The more fundamental unit \(8+\eta\), whose third power can be expressed in terms of the cyclotomic unit, also contains, as the last theorem requires, only the 2 periods of 114 terms each.

The value \(\lambda=257\) gives a second example of the same kind, in which the second factor of the class number is divisible by 3.

An example of a different kind is given by \(\lambda=163\). It is particularly noteworthy because it is not the quadratic form, as in the preceding example, but the cubic form into which the norm form can be put that makes the second factor of the class number not equal to one, but divisible by two. For \(\lambda=163\) and the primitive root \(\gamma=70\) of the Canon arithmeticus, we get the following value for the complex number \(\psi(w)\) given in \Go{en-eq-1683-E}{(E.)}:
\[\psi(w)\equiv w^{-71}\left\{\begin{aligned}&1+w^{6}+w^{8}+w^{9}+w^{10}+w^{12}+w^{14}\\&+w^{16}+w^{18}+w^{19}+w^{21}+w^{23}+w^{24}+w^{25}\\&+w^{30}+w^{31}+w^{35}+w^{38}+w^{44}+w^{46}+w^{47}\\&+w^{51}+w^{52}+w^{55}+w^{58}+w^{59}+w^{61}+w^{62}\\&+w^{63}+w^{64}+w^{65}+w^{66}+w^{67}+w^{74}+w^{76}\end{aligned}\right. \mo{2},\]
where \(w\) is any root, primitive or not, of the equation \(w^{81}=1\). If we now take \(w\) to be a cube root of unity, so that \(w^3=1\), we get \NFolio{K80}{879}\[\psi(w)\equiv 13+11w+11w^2, \mo{2},\]
hence
\[\psi(w)\equiv 0, \mo{2}.\]
Here, then, the two necessary conditions for divisibility of the second factor of the class number by 2 are met: \(\psi(w)\) must contain a complex factor of 2, and \(\psi(w^{-1})\) must contain the very same one. Thus for \(\lambda=163\) the second factor of the class number \Sp{can} be divisible by 2. We now show that this actually is the case by examining the cyclotomic units that can in fact be written as squares of more fundamental units. Here, by theorem \Go{en-eq-1704-VII}{(VII.)} proved above, these units can contain only the three periods of 54 terms each. If we denote them, in the order given by the primitive root \(\gamma=70\), by \(\eta\), \(\eta_1\), \(\eta_2\), we have the following formulas for calculating with them:
\[\begin{aligned}\eta^2&=54+20\eta+16\eta_1+17\eta_2,\\ \eta\eta_1&=16\eta+17\eta_1+21\eta_2,\\ \eta\eta_2&=17\eta+21\eta_1+16\eta_2.\end{aligned}\]
As the system of independent cyclotomic units we can take here
\[e_k=\alpha^{\gamma^{k}}+\alpha^{-\gamma^{k}}.\]
If we now form the product
\[E=-e\cdot e_3\cdot e_6\ldots e_{78},\]
carrying out the multiplication gives the cyclotomic unit formed from the 3 periods of 54 terms each:
\[E=-63\eta-62\eta_1-49\eta_2.\]
If we denote its conjugates by \(E_1\) and \(E_2\), this unit gives
\[E\cdot E_1E_2=+1.\]
\NFolio{K80}{880}The necessary and sufficient condition, then, for the second factor of the class number for \(\lambda=163\) to be divisible by 2 is that the composite cyclotomic unit
\[E^{x}\cdot E_1^{x_1}E_2^{x_2}\]
be equal to the square of a unit for some values of \(x\), \(x_1\), \(x_2\), which are to be taken equal only to 0 or 1. But here \(E\) itself is already a perfect square, for we have
\[-63\eta-62\eta_1-49\eta_2=(5+\eta_2)^2,\]
as can easily be verified with the formulas for multiplying the periods.

Thus for \(\lambda=163\) the second factor of the class number is divisible by two, and in this case we have the units \(5+\eta\), \(5+\eta_1\), \(5+\eta_2\), which are more fundamental than the cyclotomic units.

Another example of this kind, in which the cubic form makes the second factor of the class number divisible by two, is \(\lambda=937\).

\selectlanguage{english}\frenchspacing
\UnitStart{36}{PAPER 36}{36. Primes λ dividing the class number (1875)}
\Source{\emph{Monatsberichte der Königl. Preuss. Akademie der Wissenschaften zu Berlin} 1874 (printed 1875), pp.~239--248}
\PaperTitle{On Those Primes \(\lambda\) for Which the Class Number of the Complex Numbers Formed from the \(\lambda\)th Roots of Unity Is Divisible by \(\lambda\)}
\NFolio{K85}{239}\Center{March 19. Plenary session of the Academy.}
Mr. \Name{Kummer} read: \Sp{On Those Primes \(\lambda\) for Which the Class Number of the Complex Numbers Formed from the \(\lambda\)th Roots of Unity Is Divisible by \(\lambda\).}

In the theory of the complex numbers formed from the \(\lambda\)th roots of unity, the primes \(\lambda\) for which the class number is divisible by \(\lambda\) differ in many essential respects from those for which the class number does not contain the factor \(\lambda\). This difference also comes out so strongly in the applications of this theory to the proof of Fermat's theorem for \(\lambda\)th powers and to the general laws of reciprocity among the residues and non-residues of \(\lambda\)th powers, \NFolio{K85}{240}that the methods of proof I gave for these two problems hold only in the case where \(\lambda\) is a prime that the class number does not contain as a factor. I have often spent long periods looking more closely at the special properties of those primes \(\lambda\) for which the class number is divisible by \(\lambda\). I have shown that these special primes have the property that one of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers must be divisible by \(\lambda\), and that if the class number of the complex numbers formed from the \(\lambda\)th roots of unity is divisible by \(\lambda\) at all, the first of the two factors of which the class number consists must necessarily be divisible by \(\lambda\). I have also shown that the only primes with this special property among the first hundred numbers are the three primes \(\lambda=37\), \(\lambda=59\), and \(\lambda=67\), and that for \(\lambda=37\) it is the 16th, for \(\lambda=59\) the 22nd, and for \(\lambda=67\) the 29th Bernoulli number that is divisible by this prime \(\lambda\).

To widen a little the small field of experience with this special kind of prime, so far confined to the three primes just mentioned, I have continued the full calculation of the first factor of the class number beyond the primes in the first hundred, through the prime 163. I give here the results of these laborious calculations, which have some claim to reliability, since not one was carried out without repeated checks.

The first factor of the class number has the expression
\[P'=\frac{P}{(2\lambda)^{\frac{\lambda-3}{2}}},\]
where
\[P=\varphi(\beta)\varphi(\beta^{3})\varphi(\beta^{5})\ldots\varphi(\beta^{\lambda-2})\]
and
\[\varphi(\beta)=1+\gamma_1\beta+\gamma_2\beta^{2}+\gamma_3\beta^{3}+\cdots+\gamma_{\lambda-2}\beta^{\lambda-2}.\]
Here \(\beta\) is a primitive root of the equation \(\beta^{\lambda-1}=1\), and \(\gamma_1\), \(\gamma_2\), \(\gamma_3\), \(\ldots\) are the least positive residues, for the modulus \(\lambda\), of the powers \(\gamma\), \(\gamma^{2}\), \(\gamma^{3}\), \(\ldots\) of a primitive root.

The product \(P\) always breaks up into a number of distinct rational factors that are norms of complex numbers, taken \NFolio{K85}{241}over all the primitive roots of an equation of the form
\[\beta^{\frac{\lambda-1}{m}}=1.\]
For if 1, \(m\), \(m'\), \(m''\), \(\ldots\) are all the odd divisors of \(\lambda-1\), we have
\[P=N\varphi(\beta)\cdot N\varphi(\beta^{m})\cdot N\varphi(\beta^{m'})\ldots.\]
The product \(P\) thus consists of as many rational integer factors as there are odd divisors of the number \(\lambda-1\).

The complex number \(\varphi(\beta^{m})\) always contains the factor \(\lambda\) except in the case \(m=1\), when it always lacks one of the ideal prime factors of \(\lambda\). Thus \(N\varphi(\beta^{m})\) must contain the factor \(\lambda\) as many times as the equation \(\beta^{\frac{\lambda-1}{m}}=1\) has primitive roots, that is, as many times as there are numbers less than \(\frac{\lambda-1}{m}\) and relatively prime to \(\frac{\lambda-1}{m}\). Only for \(m=1\) does \(\varphi(\beta)\) not contain the factor \(\lambda\), and in general the number of times \(N\varphi(\beta)\) contains the factor \(\lambda\) is then just one less than the number of integers relatively prime to \(\lambda-1\) and smaller than \(\lambda-1\). Similarly \(\varphi(\beta^{m})\) always contains the factor 2, with the sole exception of the case where \(m\) is the greatest odd divisor of \(\lambda-1\). Thus \(N\varphi(\beta^{m})\) must contain the factor 2 as many times as there are primitive roots of the equation \(\beta^{\frac{\lambda-1}{m}}=1\), and only when \(m\) is the greatest odd divisor of \(\lambda-1\) is the number of these factors of 2 lower by one. This shows how the factors 2 and \(\lambda\) necessarily contained in \(P\), each of which must be contained in it \(\frac{\lambda-3}{2}\) times, are distributed among the individual norms of which \(P\) is composed. Apart from these factors 2 and \(\lambda\) that must occur in \(P\), both factors can occur still more often in \(P\) for particular values of \(\lambda\), and it is precisely the cases where \(\lambda\) occurs in \(P\) over and above these necessary occurrences, and so is contained in \(P'\), that hold our particular attention here.

\NFolio{K85}{242}Since for some investigations it is especially important to know not only the first factor of the class number itself but also the values of the individual norms of which \(P'\) is composed, I will give these separately as well. For the primitive roots I have used throughout the calculations those on which \Name{Jacobi}'s Canon arithmeticus is based.

\ShortRule
\Head{\SecMark{36-h1719}{For λ=101}For \(\lambda=101\)}
\noindent the odd divisors of 100 are 1, 5, and 25, and we have
\[\begin{aligned}N\varphi(\beta)&=2^{40}\cdot (101)^{39}\cdot 5^{2}\cdot 1135169401;\\ N\varphi(\beta^{5})&=2^{8}\cdot (101)^{8}\cdot 5^{2};\\ N\varphi(\beta^{25})&=2\cdot (101)^{2}\cdot 5,\end{aligned}\]
so
\[P'=5^{5}\cdot 1135169401.\]
This class number is divisible by \(\lambda=101\), and we have
\[P'=5^{5}\cdot 101\cdot 11239301.\]
It follows that the prime 101 must occur as a factor of the numerator of one of the first 49 Bernoulli numbers, and known theorems of the theory of complex numbers show that it must be the 34th Bernoulli number that contains the factor 101.

\NFolio{K85}{243}\Head{\SecMark{36-h1721}{For λ=103}For \(\lambda=103\)}
\noindent the odd divisors of 102 are 1, 3, 17, and 51, and we have
\[\begin{aligned}N\varphi(\beta)&=2^{32}\cdot (103)^{31}\cdot 2816812173;\\ N\varphi(\beta^{3})&=2^{16}\cdot (103)^{16}\cdot 1021;\\ N\varphi(\beta^{17})&=2^{2}\cdot (103)^{2}\cdot 1;\\ N\varphi(\beta^{51})&=103\cdot 5,\end{aligned}\]
so
\[P'=5\cdot 1021\cdot 2816812173.\]
This class number is divisible by \(\lambda=103\), and we have
\[P'=5\cdot 1021\cdot 103\cdot 27347691.\]
It is the 12th Bernoulli number that is divisible by 103.

\ShortRule
\Head{\SecMark{36-h1724}{For λ=107}For \(\lambda=107\)}
\noindent the two odd divisors of 106 are 1 and 53, and we have
\[\begin{aligned}N\varphi(\beta)&=2^{52}\cdot (107)^{51}\cdot 21144977847541;\\ N\varphi(\beta^{53})&=107\cdot 3,\end{aligned}\]
so
\[P'=3\cdot 21144977847541.\]
This class number is not divisible by \(\lambda=107\).

\ShortRule
\Head{\SecMark{36-h1727}{For λ=109}For \(\lambda=109\)}
\noindent the odd divisors of 108 are 1, 3, 9, and 27, and we have
\[\begin{aligned}N\varphi(\beta)&=2^{36}\cdot (109)^{35}\cdot 9431866153;\\ N\varphi(\beta^{3})&=2^{12}\cdot (109)^{12}\cdot 1009;\\ N\varphi(\beta^{9})&=2^{4}\cdot (109)^{4}\cdot 1;\\ N\varphi(\beta^{27})&=2\cdot (109)^{2}\cdot 17,\end{aligned}\]
so
\[P'=17\cdot 1009\cdot 9431866153.\]
This class number is not divisible by \(\lambda=109\).

\ShortRule
\NFolio{K85}{244}\Head{\SecMark{36-h1730}{For λ=113}For \(\lambda=113\)}
\noindent the odd divisors of 112 are 1 and 7, and we have
\[\begin{aligned}N\varphi(\beta)&=2^{48}\cdot (113)^{47}\cdot 11853470598257\cdot 2^{3};\\ N\varphi(\beta^{7})&=2^{7}\cdot (113)^{8}\cdot 17,\end{aligned}\]
so
\[P'=17\cdot 2^{3}\cdot 11853470598257.\]
This class number is not divisible by \(\lambda=113\).

\ShortRule
\Head{\SecMark{36-h1733}{For λ=127}For \(\lambda=127\)}
\noindent the odd divisors of 126 are 1, 3, 7, 9, 21, and 63, and we have
\[\begin{aligned}N\varphi(\beta)&=2^{36}\cdot (127)^{35}\cdot 553286917;\\ N\varphi(\beta^{3})&=2^{12}\cdot (127)^{12}\cdot 547;\\ N\varphi(\beta^{7})&=2^{6}\cdot (127)^{6}\cdot 3079;\\ N\varphi(\beta^{9})&=2^{6}\cdot (127)^{6}\cdot 43;\\ N\varphi(\beta^{21})&=2^{2}\cdot (127)^{2}\cdot 13;\\ N\varphi(\beta^{63})&=127\cdot 5,\end{aligned}\]
so
\[P'=5\cdot 13\cdot 43\cdot 3079\cdot 547\cdot 553286917.\]
This class number is not divisible by \(\lambda=127\).

\ShortRule
\Head{\SecMark{36-h1736}{For λ=131}For \(\lambda=131\)}
\noindent the odd divisors of 130 are 1, 5, 13, and 65, and we have
\[\begin{aligned}N\varphi(\beta)&=2^{48}\cdot (131)^{47}\cdot 796544506758131;\\ N\varphi(\beta^{5})&=2^{12}\cdot (131)^{12}\cdot 3^{3}\cdot 53;\\ N\varphi(\beta^{13})&=2^{4}\cdot (131)^{4}\cdot 5;\\ N\varphi(\beta^{65})&=131\cdot 5,\end{aligned}\]
so \NFolio{K85}{245}\[P'=5\cdot 5\cdot 3^{3}\cdot 53\cdot 796544506758131.\]
This class number is divisible by 131, and we have
\[P'=5\cdot 5\cdot 3^{3}\cdot 53\cdot 131\cdot 6080492418001.\]
It is the 11th Bernoulli number that is divisible by 131.

\ShortRule
\Head{\SecMark{36-h1739}{For λ=137}For \(\lambda=137\)}
\noindent the odd divisors of 136 are 1 and 17, and we have
\[\begin{aligned}N\varphi(\beta)&=2^{64}\cdot (137)^{63}\cdot 17\cdot 2238413737630453177;\\ N\varphi(\beta^{17})&=2^{3}\cdot (137)^{4}\cdot 17,\end{aligned}\]
so
\[P'=17\cdot 17\cdot 2238413737630453177.\]
This class number is not divisible by \(\lambda=137\).

\ShortRule
\Head{\SecMark{36-h1742}{For λ=139}For \(\lambda=139\)}
\noindent the odd divisors of 138 are 1, 3, 23, and 69, and we have
\[\begin{aligned}N\varphi(\beta)&=2^{44}\cdot (139)^{43}\cdot 318474147982831;\\ N\varphi(\beta^{3})&=2^{22}\cdot (139)^{22}\cdot 623209;\\ N\varphi(\beta^{23})&=2^{2}\cdot (139)^{2}\cdot 3;\\ N\varphi(\beta^{69})&=139\cdot 3,\end{aligned}\]
so
\[P'=3\cdot 3\cdot 623209\cdot 318474147982831.\]
This class number is not divisible by \(\lambda=139\).

\NFolio{K85}{246}\Head{\SecMark{36-h1744}{For λ=149}For \(\lambda=149\)}
\noindent the odd divisors of 148 are 1 and 37, and we have
\[\begin{aligned}N\varphi(\beta)&=2^{72}\cdot (149)^{71}\cdot 76431984409686080013689;\\ N\varphi(\beta^{37})&=2\cdot (149)^{2}\cdot 3^{2},\end{aligned}\]
so
\[P'=3^{2}\cdot 76431984409686080013689.\]
This class number is divisible by \(\lambda=149\), and we have
\[P'=3^{2}\cdot 149\cdot 512966338320040805461.\]
It is the 65th Bernoulli number that is divisible by 149.

\ShortRule
\Head{\SecMark{36-h1747}{For λ=151}For \(\lambda=151\)}
\noindent the odd divisors of 150 are 1, 3, 5, 15, 25, and 75, and we have
\[\begin{aligned}N\varphi(\beta)&=2^{40}\cdot (151)^{39}\cdot 377809313842801;\\ N\varphi(\beta^{3})&=2^{20}\cdot (151)^{20}\cdot 25951;\\ N\varphi(\beta^{5})&=2^{8}\cdot (151)^{8}\cdot 11\cdot 11;\\ N\varphi(\beta^{15})&=2^{4}\cdot (151)^{4}\cdot 281;\\ N\varphi(\beta^{25})&=2^{2}\cdot (151)^{2}\cdot 1;\\ N\varphi(\beta^{75})&=151\cdot 7,\end{aligned}\]
so
\[P'=7\cdot 281\cdot 11\cdot 11\cdot 25951\cdot 377809313842801.\]
This class number is not divisible by \(\lambda=151\).

\NFolio{K85}{247}\Head{\SecMark{36-h1749}{For λ=157}For \(\lambda=157\)}
\noindent the odd divisors of 156 are 1, 3, 13, and 39, and we have
\[\begin{aligned}N\varphi(\beta)&=2^{48}\cdot (157)^{47}\cdot 13\cdot 21136212634488121;\\ N\varphi(\beta^{3})&=2^{24}\cdot (157)^{24}\cdot 3148601;\\ N\varphi(\beta^{13})&=2^{4}\cdot (157)^{4}\cdot 13;\\ N\varphi(\beta^{39})&=2\cdot (157)^{2}\cdot 5,\end{aligned}\]
so
\[P'=5\cdot 13\cdot 3148601\cdot 13\cdot 21136212634488121.\]
This class number contains the factor \(\lambda=157\), and indeed \Sp{twice}; it gives the first example of this kind. We have
\[P'=5\cdot 13\cdot 3148601\cdot 13\cdot 157\cdot 157\cdot 857487631729.\]
The two Bernoulli numbers among the first 77 that contain the factor 157 are the 31st and the 55th Bernoulli numbers.

\ShortRule
\Head{\SecMark{36-h1752}{For λ=163}For \(\lambda=163\)}
\noindent the odd divisors of 162 are 1, 3, 9, 27, and 81, and we have
\[\begin{aligned}N\varphi(\beta)&=2^{54}\cdot (163)^{53}\cdot 10236242046207784393;\\ N\varphi(\beta^{3})&=2^{18}\cdot (163)^{18}\cdot 365473;\\ N\varphi(\beta^{9})&=2^{6}\cdot (163)^{6}\cdot 73;\\ N\varphi(\beta^{27})&=2^{2}\cdot (163)^{2}\cdot 1;\\ N\varphi(\beta^{81})&=163\cdot 1,\end{aligned}\]
so
\[P'=73\cdot 365473\cdot 10236242046207784393.\]
This class number is not divisible by \(\lambda=163\).

\ShortRule
\NFolio{K85}{248}The results given here for the calculation of the first factor of the class number show that among the first 13 primes in the second hundred, from \(\lambda=101\) to \(\lambda=163\), there are five primes \(\lambda\) for which the class number is divisible by \(\lambda\), and for one of these it even contains this factor twice, whereas among the 24 odd primes in the first hundred there are only three numbers of this kind. It seems, then, that the frequency with which this special kind of prime occurs increases with the size of the primes. This frequency might even increase so much that beyond a certain limit all primes would be of this special kind, or, what amounts to the same thing, there might be only a definite finite number of primes for which the class number is not divisible by \(\lambda\). This, however, does not seem to be the case. Rather, from simple principles of the theory of probability, though their applicability to the present question remains doubtful, we can conclude, or rather only conjecture, that the frequency of this special kind of prime increases only so far that its ratio to the frequency of the primes that do not belong to this special kind ultimately approaches one to two asymptotically.

\selectlanguage{english}\frenchspacing
\UnitStart{L1}{LETTERS}{Letters to his mother}
\Source{\emph{Festschrift zur Feier des 100. Geburtstages Eduard Kummers}, Leipzig and Berlin: Teubner, 1910, pp.~41--46}
\PaperTitle{Kummer's Letters to His Mother.}
\NFolio{KB}{41}\Letter{L1-1}{\Sp{Halle}, July 8, 1828.}{Halle, July 8, 1828}
\Center{My dearest Mother!}
You made us very happy by sending the money, but what meant most to me was that you did not put my decision down to weakness and fickleness. Truly, it is anything but that, for if I were fickle and weak, I would hardly trade the certain prospect of a quiet, carefree, comfortable life for the uncertain prospect of a livelihood as a mathematics teacher, nor would I trade the far easier studies required for a theology examination for the harder ones in mathematics. --- Do not think that I am ensnared by troubling doubts. No, it has never been clearer to my soul that we must do what is right in any circumstances, without looking for any reward. But I do not take outward good fortune to be our highest good; it is the peace of mind that comes from knowing we have done what is right. As long as I know that, I will never let some petty vexation drive me to despair of God and immortality, even if it is by way of reason that I have come to see that the spirit is immortal and that there is a God who called this spirit into being not to destroy it, but to let it rise to its highest perfection, in which its bliss will lie. As things stand, I cannot in good conscience go on studying theology. So I have given it up and chosen mathematics, because it is the science in which those who look deeper are not misunderstood by others or thought godless and wicked, but in which whatever truth someone finds must be acknowledged by everyone, and is acknowledged. I believe you will \NFolio{KB}{42}approve of my decision, for truly it comes from pure motives. \ldots{} Farewell now, my dearest Mother; your devoted son longs to hear from you soon

\Right{\Name{Eduard Kummer}.}
\Letter{L1-2}{\Sp{Halle}, Aug. 5, 1831.}{Halle, August 5, 1831}
\Center{My most dearly loved Mother!}
Well, the day before yesterday was that great day of my glory. First thing in the morning I finished my second examination paper, all of it, with the clean copy already written out too, so now I have the pleasure of seeing 2 finished papers in front of me. Then at eleven I went with \Name{Karl} to the orphanage, where one of the professors gave a speech in Latin in a very large hall. Everything was most solemn. After we had been there a little while, in came first the 3 beadles, each in a long, flame-red cloak and with a silver scepter in his hand. Behind them came Mr. \Name{Heffter}, the vice rector (the brother of the \Name{Heffter} from Sorau), with a broad hat and a ceremonial sword, and then the other professors. First a song to the king was sung with trumpets and kettledrums, and then the speaker mounted the rostrum. In his Latin speech he proceeded to trot out once again every phrase that had been worn threadbare for thousands of years, so the boredom was dreadful, especially since he spoke so indistinctly that we could make out very little even of those. When he finally finished his speech after an hour, he turned to judging the entries for the prize questions and breaking the seals on the authors' names, which were still under seal, and reading them out. The theologians were the first to fall by the wayside in disgrace, for all 4 theology papers that had come in failed. No one had tackled the medical question; the law prize was divided between two, who were not particularly praised either; two philological questions had been set, of which only one had been tackled, and the paper got the prize only as a favor. Finally, last of all, came the mathematical question, and the speaker put it this way: by some chance, the very paper that came last was the one that, of them all, deserved to be mentioned first. He then read out the verdict on it. I was paying no little attention, but I could hear almost nothing of what he read because I was sitting too far away. When he had read out the verdict, he broke open my capsule and read: \Name{Ernestus Eduardus} \NFolio{KB}{43}\Name{Kummer}, Soranus\Qm{10}\Qt{10}{``Ernst Eduard Kummer of Sorau''}. After this splendid conclusion there was another song, and when it was all over Professor \Name{Scherk} was the first to come up to me; he hugged and kissed me and was the first to congratulate me. Then a few other professors congratulated me too, and I went home still without knowing the verdict on my paper, for \Name{Karl}, \Name{Jacobi}, and several others had understood as little as I had. But today I went to see Professor \Name{Scherk}, and he told me the verdict had gone something like this: The paper was divided into 2 parts. In the first, the author had given an account of what mathematicians had written about this problem before, correcting and completing it. In the second part the author then developed his own investigations with such insight that the prize would have had to be awarded to him for this part alone. But that is only roughly what the verdict said, for it was much longer. In a week or two a program for the whole celebration will come out, with the winners and the verdicts printed in it. As soon as it appears, of course I'll buy myself a copy, and then I'll send you an exact, word-for-word translation of my verdict as well, since it is written in Latin. I'll have my 50 thalers paid out to me soon and let them sit until I get my doctorate. As soon as I have finished my examination for senior schoolteachers, I'll send you my certificates right away so that you can give them to the headmaster. He can then go ahead and write to the ministry while I take my second examination here, for it would be very good if I could start giving lessons at the school as early as Michaelmas, or at least soon after, so that if necessary I can still serve my year in the military afterward, before I turn 23. I'm now getting right to work on my philology paper; the philosophy one runs to 11 sheets again. You can tell the headmaster about my prize; he will surely be very pleased. \ldots{} Farewell now, my dear Mother. Be happy about my prize, and look forward even more to my arrival. For it won't be long now before you have in your arms

\Right{Your devoted son}
\Right{\Name{Ed. Kummer}.}
I thank you with all my heart for the lovely cloth you sent us, and for the rest.

\NFolio{KB}{44}\Letter{L1-3}{[\Sp{Halle}, August 30, 1831.]}{Halle, August 30, 1831}
\Center{My dearly loved Mother!}
I'm glad I can now also tell you that I came through my examination safely. It was on Saturday. A week ago \Name{Scherk} had already told me my examination was to be on Saturday, but I kept waiting for a summons until Friday morning. Then I threw on my tailcoat and went to see the head of the examining board myself. He had forgotten to have me summoned. He then told me who would be examining me, and that left me just enough time that morning to run around and see them all. This was the first time my prize essay stood me in good stead: the examiners had all been present when it was awarded the prize and had heard the great praise it received (which has still not appeared in print), so they began by paying me compliments on it and said they would not be so strict now about the rest. First, at ten on Saturday morning, Professor \Name{Gruber} examined me in German. He began by praising my philosophy examination paper again, saying I had combined a great knowledge of the subject with independent judgment, and then examined me a little in German literature. Then I was examined in theology from 11 to 12, and I did so brilliantly that, in all seriousness, I'll most likely be assigned to teach religion in all the grades. I had to translate from the New Testament, and since the passage spoke of justification through Christ, I had to explain it. I was also examined in moral theology and church history, where I happened to know everything I was asked. Finally, when I had to translate the second Psalm from the Hebrew (I had once known it by heart in Hebrew), I displayed a great knowledge of Hebrew, and the examiner was so pleased that he shook my hand at the end. In the afternoon I still had 3 hours of philology, history, and mathematics. At 2 o'clock I went first to the philologist, Professor \Name{Bernhardi} (for all 3 who examined me in the afternoon had made themselves comfortable and had me come to their rooms). He came out first with his true philologist's questions, but whenever I didn't know something I told him right away, so he set a Greek book in front of me to translate. Now this was just what I was best at, and I translated \NFolio{KB}{45}it for him into German and Latin quite well. He said I should just ask him if I didn't know a word, but I knew them all except one, and he said himself that it was a very rare word. In short, we had quite a good talk, because he seemed to like my frankness and saw that I showed him exactly what I knew. He said he would assign me to teach the lower classes, which was all I had wanted anyway. In history I was examined in ancient, modern, and medieval history. I did quite well in the first two, but unfortunately I didn't know much medieval history. I went to Professor \Name{Scherk} next. We sat on the sofa for a little while and talked, and he said he really wouldn't need to examine me at all if he didn't have to report on it. He had just had a letter from one of his former pupils asking his advice on a problem. He gave it to me, and I cleared up the difficulty right away; then he asked me about mechanics and physics as well, and I didn't leave a single question unanswered. All's well that ends well, I thought! \ldots{} Farewell for now, and keep looking forward to seeing your two sons again very soon.

\Right{\Name{Eduard Kummer}.}
\Letter{L1-4}{Breslau, Jan. 30, 1834.}{Breslau, January 30, 1834}
\Center{My dearly loved Mother!}
You gave me a great deal of pleasure on my birthday with that charming little pouch for my fire-lighting kit, and I thank you for it with all my heart. You needn't wish any longer to win the lottery so that you can give us presents at Christmas and on our birthdays, for we're happier, you know, with something you've made yourself than with lavish gifts. By the way, I didn't play the lottery, because I think a sparrow in the hand is better than a pigeon on the roof, or because the 9 thalers I'm sure to save that way are better than all the winnings put together if I don't get any of them. I suppose I'm just meant to stay a poor devil, for even if I ever do make it to professor, I probably won't have much of a salary then either. My Easter program is finished now. It is small, to be sure, and fills only a sheet and a half, but it is \NFolio{KB}{46}weighty in substance. I've already finished a letter, too, to a great mathematician in Königsberg, to whom I'll be sending it. Of course, this won't do me any other good, but it's all the better for that, since there's no need to do everything for the sake of what you can get out of it. I am sending it to him only because he is the very person who made the greatest discoveries in the field my program deals with, and he'll be surprised and pleased at the same time that a musketeer is working on the same subjects as he is. \ldots{}

\Right{Your devoted son}
\Right{\Name{Eduard}.}
\selectlanguage{english}\frenchspacing
\UnitStart{L2}{LETTERS}{Letters to Leopold Kronecker}
\Source{\emph{Festschrift zur Feier des 100. Geburtstages Eduard Kummers}, Leipzig and Berlin: Teubner, 1910, pp.~46--102}
\PaperTitle{Kummer's Letters to Leopold Kronecker.}
\Letter{L2-1}{}{undated}
\Center{My very dear friend and pupil!}
If you would like to see your old teacher D. K. again, which I do not doubt, come to the Berlin post office early on Sunday to meet the mail coach when it comes in (at 5 o'clock, I believe). You'll see him step down from the coach there, and I mean that in all seriousness. All the rest in person.

\Right{Yours with heartfelt affection,}
\Right{\Name{E. Kummer}.}
\Letter{L2-2}{\Sp{Liegnitz}, January 16, 1842.}{Liegnitz, January 16, 1842}
\Center{My dear friend!}
I am a little late in answering your very welcome letter about \Name{Schelling}'s lectures and other important subjects, and in telling you about my latest promotion to full professor at the University of Breslau, but I won't waste any time on apologies first. --- When I realized on my last visit to Berlin that things might get serious with Breslau, I sat down at home and worked very hard on something like a dissertation for my habilitation, and I began with something quite new to me, namely the cubic residues of the primes \(6n+1\). Since then I have found a few remarkable things \NFolio{KB}{47}in it, but I know nothing of what others did earlier, or rather of what they have done so far in this field. So as not to stay in the dark about it, I have a favor to ask: would you ask \Name{Dirichlet} about it, get as exact an account as you can, and write to me afterward to let me know? If I went to \Name{Dirichlet} myself, I'd be strong-arming him into an unpleasant business, writing a letter, and I don't want to do that to him; you'll be glad to take care of it for me, and you'll do it well. When you speak to \Name{Dirichlet} about this, give him my warmest regards, assure him of my high esteem, etc., and tell him I'll be writing to him soon; soon means something like before Easter. Now I could tell you something about my work, and I will, always by comparison with quadratic residues. Just as there we have to distinguish the numbers \(a\) and \(b\) (residues and non-residues), here we have three sequences of numbers \(\alpha\), \(\beta\), and \(\gamma\); just as there \(\left(\frac{a}{p}\right)=+1\), \(\left(\frac{b}{p}\right)=-1\), if \(p\) is the prime, so here, in a similar notation I use, \(\left(\frac{\alpha}{p}\right)=+1\), \(\left(\frac{\beta}{p}\right)=\frac{-1+\sqrt{-3}}{2}\), \(\left(\frac{\gamma}{p}\right)=\frac{-1-\sqrt{-3}}{2}\); and just as the series \(\sum\cos\frac{2a\pi}{p}\), \(\sum\cos\frac{2b\pi}{p}\) play an important part there, so do the series \(\sum\cos\frac{2\alpha\pi}{p}\), \(\sum\cos\frac{2\beta\pi}{p}\), \(\sum\cos\frac{2\gamma\pi}{p}\) here, which \Name{Gauss} showed in the last section of the disq. arith. to be the three real roots of a cubic equation. From any series \(A+A_1\cos v+A_2\cos 2v+A_3\cos 3v+\cdots\) we can find separately the sum \(\sum A_a\) of the terms whose indices are quadratic residues and the sum \(\sum A_b\), and here we can likewise find the three sums \(\sum A_\alpha\), \(\sum A_\beta\), and \(\sum A_\gamma\). Just as \(4\cdot\frac{1-x^p}{1-x}\) can be put in the form \(X^2\pm pY^2\), so \(27\cdot\frac{1-x^p}{1-x}\) can be put in a ternary cubic form of the kind \Name{Dirichlet} uses. Nor are \(\sum\alpha\), \(\sum\beta\), and \(\sum\gamma\) lacking here, or \(\sum\alpha^n\), \(\sum\beta^n\), \(\sum\gamma^n\) either, and they give very interesting results. In short, there is nothing in the theory of quadratic residues that does not have its counterpart in the theory of cubic residues. In specie\Qm{11}\Qt{11}{``In particular''}, I would also like to know whether the theorem is known that if \(4p=t^2+27u^2\), then \(t\) and \(u\) are both cubic residues of the prime \(p\). A second difficulty, once you have told me what the sources for the history of cubic residues are, will be how I am to get hold of them, but I'm already counting \NFolio{KB}{48}on your help with that too. Until I am disabused of the idea, I take the introduction of the symbols and notions \(\left(\frac{n}{p}\right)=1\) when \(n^{\frac{p-1}{3}}\equiv 1\), and \(\left(\frac{n}{p}\right)=\frac{-1\pm\sqrt{-3}}{2}\) when \(n^{\frac{p-1}{3}}\) is not \(\equiv 1\), to be one of my inventions, and quite a fruitful one at that.

That concludes the mathematical part of my epistle. Now I come to the philosophical part, that is, to \Name{Schelling}. From all you write, the most essential difference between the philosophies of \Name{Schelling} and \Name{Hegel} is that \Name{Schelling} posits being and thought as originally distinct and only then lets them approach each other, or rather seeks only to bring thought closer to being, whereas for \Name{Hegel} they form an undivided unity from the outset. It seems to me that the separation of thought and being belongs to an earlier, lower stage in the development of philosophy, and that \Name{Schelling} does too, insofar as he holds to this separation. Apart from that, though, \Name{Schelling} is certainly the most interesting and greatest figure in philosophy today, and sitting and listening in his lecture course is one of the greatest philosophical pleasures one can have today. For even if another philosopher lectures better, or can say things as true as his or truer, he is still the only world-historical philosopher alive, and in that sense a word spoken by him carries more weight than a word from anyone else. If before I heard \Name{Schelling} I thought it would be enough for the honor of Prussia and for reviving interest in philosophy if he were buried in the Oranienburg churchyard, I think differently now, for a lecture course like his, more than any other, sets a great mass of intellectual energies into activity and motion, and on that account alone is of incalculable benefit. \ldots{}

Farewell, and stay as fond as ever of your friend who loves you with all his heart

\Right{\Name{E. Kummer}.}
\Letter{L2-3}{\Sp{Liegnitz}, Feb. 9, 1842.}{Liegnitz, February 9, 1842}
\Center{My dear friend!}
My warmest thanks for so kindly and promptly taking care of what I asked you to do in my last letter. I have since read \Name{Jacobi}'s article \NFolio{KB}{49}commentatio de resid. cub. in vol. 2 of Crelle's Journal, but I'm far more eager to see \Name{Jacobi}'s Berlin Academy paper where he uses complex numbers, if only you could get it for me somehow. I'm not so keen on \Name{Lebesque}, for my way of doing things is still unfamiliar to the French, since it is closer to \Name{Dirichlet}'s way of dealing with residues and such things for the 2nd degree. I could hardly have taken everything I wrote to you in my last letter to be new, since a good deal of it is bound to present itself to anyone who works on cubic residues. I meant only to give you an overview of the subjects to be taken up, and it was only a few things I singled out that I thought were new. Today I want to go on telling you what I have worked on since, and as you and \Name{Dirichlet} both seem eager to hear about \(\sum\alpha\), \(\sum\beta\), \(\sum\gamma\), I will start by telling you what I know about them. It rests on the solution of the following problem: Given \(f(v)=A_1\cos v+A_2\cos 2v+A_3\cos 3v+\cdots\) etc., find the sum of the following series:
\[\left(\frac{1}{p}\right)_3A_1+\left(\frac{2}{p}\right)_3A_2+\left(\frac{3}{p}\right)_3A_3+\cdots\text{ where }\left(\frac{\varkappa}{p}\right)_3=1, \frac{-1+\sqrt{-3}}{2}, \frac{-1-\sqrt{-3}}{2}\]
according as \(\varkappa\) belongs to the sequence of the \(\alpha\), \(\beta\), or \(\gamma\), respectively. The solution is very easy. We have
\[3\sum\limits_{1}^{p-1}{}_{\varkappa}\left(\frac{\varkappa}{p}\right)_3^2f\left(\frac{2\varkappa\pi}{p}\right)=(z_1+h^2z_2+hz_3)\cdot\sum\limits_{1}^{\infty}{}_{m}\left(\frac{m}{p}\right)_3A_m,\]
where
\[h=\frac{-1+\sqrt{-3}}{2},\quad\text{ or }h^3=1\]
and
\[z_1=\sum\limits_{0}^{p-1}{}_{\varkappa}\cos\frac{2\alpha\varkappa^3\pi}{p},\quad z_2=\sum\limits_{0}^{p-1}{}_{\varkappa}\cos\frac{2\beta\varkappa^3\pi}{p},\quad z_3=\sum\limits_{0}^{p-1}{}_{\varkappa}\cos\frac{2\gamma\varkappa^3\pi}{p}.\]
This theorem is the source of the following results, for which I still need to give you some notation. If by \(\sum\alpha\), \(\sum\beta\), \(\sum\gamma\) we mean the sums of all the \(\alpha\), \(\beta\), \(\gamma\) between 0 and \(p\), then the sums are of no interest; they are all equal, namely \(=\frac{p(p-1)}{6}\). So they are to mean only the sums between 0 and \(\frac{p}{2}\). The sums of the squares, however, \(\sum\alpha^2\), \(\sum\beta^2\), \(\sum\gamma^2\), are different and \NFolio{KB}{50}can be taken between the limits 0 and \(p\). On this understanding, \(\sum\alpha^2\), \(\sum\beta^2\), \(\sum\gamma^2\) can be expressed in terms of \(\sum\alpha\), \(\sum\beta\), \(\sum\gamma\), and the expressions are quite different according as the number 2 belongs to the sequence of the \(\alpha\), \(\beta\), or \(\gamma\). It is much the same as with the quadratic residues of the numbers \(4n+1\). Summing the series \(\sum\nolimits_{0}\left(\frac{2m+1}{p}\right)_3\frac{1}{(2m+1)^2}\) by the theorem above now shows how the three sets of three quantities \(z_1\), \(z_2\), \(z_3\); \(\sum\alpha\), \(\sum\beta\), \(\sum\gamma\); and \(\sum\frac{1}{\alpha_1^2}\), \(\sum\frac{1}{\beta_1^2}\), \(\sum\frac{1}{\gamma_1^2}\) (in the last three, \(\alpha_1\) denotes all the odd cubic residues from 1 to infinity, \(\beta_1\) all the etc., etc.) are related: from \(z_1\), \(z_2\), \(z_3\) and \(\sum\alpha\), \(\sum\beta\), \(\sum\gamma\) we can determine the other three, namely \(\sum\frac{1}{\alpha_1^2}\), \(\sum\frac{1}{\beta_1^2}\), \(\sum\frac{1}{\gamma_1^2}\), and likewise we can determine \(\sum\alpha\), \(\sum\beta\), \(\sum\gamma\) from the other six, and also \(z_1\), \(z_2\), \(z_3\) from the other six. That is an example of using the method above, and one of the most interesting examples at that. The formulas we get this way also let us solve, \Sp{in a sense}, the problem of which of the three roots of the cubic equation belongs to, or is equal to, \(z_1\), which to \(z_2\), and which to \(z_3\). I say in a sense because for that we need the computed values of \(\sum\alpha\), \(\sum\beta\), and \(\sum\gamma\), which is not good, since we would rather be able to decide just from the number \(p\) or from \(4p=t^2+27u^2\) which root belongs to each of \(z_1\), \(z_2\), and \(z_3\). I have calculated all the values of \(\sum\alpha\), \(\sum\beta\), and \(\sum\gamma\) for the primes of the form \(6n+1\) below 200 and determined the values of \(z_1\), \(z_2\), \(z_3\) for all these primes, to find by induction what law prevails, but I have not been able to find any from the factors of \(p-1\) or from the numbers \(t\) and \(u\). Of the three roots of the cubic equation, one lies between \(-2\sqrt{p}\) and \(-\sqrt{p}\), another between \(-\sqrt{p}\) and \(+\sqrt{p}\), and the third between \(+\sqrt{p}\) and \(+2\sqrt{p}\). And \(z_1=\sum\limits_{0}^{p-1}{}_{\varkappa}\cos\frac{2\varkappa^3\pi}{p}\) lies between \(-2\sqrt{p}\) and \(-\sqrt{p}\) for \(p=97\), 139, 151, 199; but \(z_1\) lies between \(-\sqrt{p}\) and \(+\sqrt{p}\) for \(p=13\), 19, 37, 61, 109, 157, 193; and \(z_1\) lies between \(+\sqrt{p}\) and \(+2\sqrt{p}\) for \(p=31\), 43, 67, 73, 79, 103, 127, 163, 181. I am writing you this so that you can try your hand at induction, if you like. The linear form of \(p\), as in \(\sum\cos\frac{2\varkappa^2\pi}{p}\), or in the case of quadratic residues, gets us \NFolio{KB}{51}nowhere here. Nor do the results here carry over to composite numbers as they do there; for composite numbers they turn out quite differently. For if \(P\) stands for a composite number, then \(\sum\limits_{0}^{P-1}\cos\frac{2\varkappa^3\pi}{P}\), when \(P=2^r\cdot 3^s\cdot a^\alpha\cdot b^\beta\cdot c^\gamma\cdots\), is zero in the following cases: 1) as soon as one of the prime factors \(a\), \(b\), \(c\) has the form \(6n-1\); 2) if the exponent of 2, namely \(r\), is of the form \(3n+1\); and 3) if \(s\) is of the form \(3n+1\). If none of the exponents \(r\), \(s\), \(\alpha\), \(\beta\), \(\gamma\) \(\ldots\) has the form \(3n+1\), then \(\sum\limits_{0}^{P-1}\cos\frac{2\varkappa^3\pi}{P}=\) an integer that contains only the factors 2, 3, \(a\), \(b\), \(c\), \(\ldots\); but if any of the factors \(a\), \(b\), \(c\) have an exponent of the form \(3n+1\), for example if \(\alpha=3n+1\) and \(\gamma=3m+1\), then
\[\sum\limits_{0}^{P-1}\cos\frac{2\varkappa^3\pi}{P}=M\sum\limits_{0}^{a-1}\cos\frac{2\varkappa^3\pi}{a}\cdot\sum\limits_{0}^{c-1}\cos\frac{2\varkappa^3\pi}{c},\]
where \(M\) is an integer. The thing to notice about the three infinite series
\[\sum\frac{1}{{\alpha_1}^2}, \sum\frac{1}{{\beta_1}^2}, \sum\frac{1}{{\gamma_1}^2}\]
is that they too are the three roots of a cubic equation with integer coefficients and that they are equal to the following finite series:
\[c\cdot\sum\limits_{0}^{p-1}{}_{\varkappa}\frac{1}{\left(\cos\frac{2\alpha\varkappa^3\pi}{p}\right)^2},\quad c\cdot\sum\limits_{0}^{p-1}{}_{\varkappa}\frac{1}{\left(\cos\frac{2\beta\varkappa^3\pi}{p}\right)^2},\quad c\cdot\sum\limits_{0}^{p-1}{}_{\varkappa}\frac{1}{\left(\cos\frac{2\gamma\varkappa^3\pi}{p}\right)^2}.\]

I also set out in search of a law of reciprocity for cubic residues right from the start, when I first took up cubic residues as the subject of my investigations. Now that I know \Name{Jacobi} has stated it in its simplest form for complex numbers, I have been looking for the time being at complex numbers of the form \(\frac{a+b\sqrt{-3}}{2}\), for it is this kind of number that belongs with cubic residues, or the kind \(a+bh+ch^2\), where \(h^3=1\). But this took me away from my series \(z_1=\sum\cos\frac{2\varkappa^3\pi}{p}\) etc., which I've grown fond of through all the work I've put into them. Only very recently have I begun to look on the complex numbers \(\frac{a+b\sqrt{-3}}{2}\) more fondly again, since they have promised me \NFolio{KB}{52}an equivalent for my lost \(z_1\), \(z_2\), \(z_3\), namely in series formed from elliptic functions in much the same way those were formed from circular functions. You see, elliptic functions have both a real and an imaginary period, and just as \(\cos\frac{2\varkappa\pi}{p}\) stays the same if we replace \(\varkappa\) with another number \(\varkappa'\) such that \(\varkappa\equiv\varkappa' \mon{p}\), so something similar holds for complex numbers with \(\operatorname{cos am}\frac{Km+K'ni}{p}\). But just as complex numbers of the form \(a+b\sqrt{-1}\) have associated with them the lemniscate, or the integral \(\int\frac{dx}{\sqrt{1-x^4}}\) from the theory of elliptic functions, I have found that for complex numbers of the form \(\frac{a+b\sqrt{-3}}{2}\) the integral \(\int\frac{dx}{\sqrt{1-x^6}}\) plays the same part. It is the elliptic integral of the first kind with modulus \(=\sqrt{\frac{2-\sqrt{3}}{4}}=\sin 15^{0}\). I would be very surprised if this had escaped \Name{Jacobi}. In general, when someone like him has already dealt with a subject and the likes of us take it up, there is little more left to do than work out the ideas he has already put into words, or at least already entertained. With these complex numbers in mind I am now going back to the study of elliptic functions, especially \Name{Abel}'s first paper in Crelle's Journal. I think something can be done, but so far nothing has been done, by me in this field, that is. I have now once again put you fully au fait with the state of my affairs, and if \Name{Dirichlet} is interested too, tell him as much of it as you like. I only wish it were something better, more worthy of his attention. If you happen to see his Red Eagle in his cigar box sometime (for that is said to be its usual home, as \Name{Arnold} wrote to me), congratulate him in my name on this knighthood. If \Name{Dirichlet} gives you a course on the theory of complex numbers next summer, accept it gratefully. I would be glad to sit in myself if I could, for you can believe it is rather hard work to work all this out on your own when, as in my case, you've heard little more than the main ideas from others. \ldots{}

Farewell, and write to me again very soon. It goes without saying that you will give my regards to \Name{Dirichlet} and my cousins in Berlin. Yours with heartfelt affection,

\Right{\Name{E. Kummer}.}
\NFolio{KB}{53}\Letter{L2-4}{\Sp{Breslau}, April 10, 1844.}{Breslau, April 10, 1844}
\Center{My dear friend!}
Since I do not have you here now to talk over our complex numbers in person, I'm sending you some things in writing that I think will interest you all the more because they have to do specifically with what you were working on last while you were here. But I'll start with something else, namely the theorem:

If \(f(\alpha)\) has norm \(p\) (\(p\) a prime \(\lambda n+1\)), then every complex number is congruent to a real number for the modulus \(f(\alpha)\).

Here all we have to show is that \(\alpha\equiv\xi \mon{f(\alpha)}\), where \(\xi\) is real. This seems obvious, because \(\xi-\alpha\), when
\[1+\xi+\xi^2+\cdots+\xi^{\lambda-1}\equiv 0 \mon{p},\]
always has a factor in common with \(p\), as is shown in proving that every prime \(p\) can be decomposed into \(\lambda-1\) complex factors. But on closer inspection it is not obvious, and it needs the following proof. I begin the proof with a lemma which, if you have not already proved it in general yourself, you will be glad to have. Namely, if
\[f\alpha^2\cdot f\alpha^3\cdot f\alpha^4\cdots f\alpha^{\lambda-1}=A+A_1\alpha+A_2\alpha^2+\cdots+A_{\lambda-1}\alpha^{\lambda-1},\]
then in general, for every value of \(n\), we have
\[(A_n-A_{n+1})^2\equiv(A_{n-1}-A_n)(A_{n+1}-A_{n+2}) \mon{p}.\]

Let
\[A+A_1\alpha+A_2\alpha^2+\cdots+A_{\lambda-1}\alpha^{\lambda-1}=f\alpha^2f\alpha^3f\alpha^4\cdots f\alpha^{\lambda-1}=\Psi(\alpha).\]
Then by very familiar methods it follows that
\[\begin{aligned}&\lambda A_n-(A+A_1+A_2+\cdots+A_{\lambda-1})\\&=\alpha^n\Psi\alpha+\alpha^{2n}\Psi\alpha^2+\alpha^{3n}\Psi\alpha^3+\cdots+\alpha^{(\lambda-1)n}\Psi\alpha^{\lambda-1}\end{aligned},\]
so that if we substitute \(n+1\) for \(n\) and subtract, we have
\[\begin{aligned}&\lambda(A_n-A_{n+1})=\alpha^n(1-\alpha)\Psi\alpha\\&+\alpha^{2n}(1-\alpha^2)\Psi\alpha^2+\alpha^{3n}(1-\alpha^3)\Psi\alpha^3+\cdots+\alpha^{(\lambda-1)n}(1-\alpha^{\lambda-1})\Psi\alpha^{\lambda-1}.\end{aligned}\]
If we now substitute in this, first \(n+1\) for \(n\), and second \(n-1\) for \(n\), and form the expression
\[\lambda^2(A_n-A_{n+1})^2-\lambda^2(A_{n-1}-A_n)(A_{n+1}-A_{n+2}),\]
it is indeed very easy to see that the terms which \NFolio{KB}{54}contain the square of a \(\Psi\), namely \((\Psi\alpha)^2\), \((\Psi\alpha^2)^2\), \((\Psi\alpha^3)^2\) etc., all vanish, and that only those terms remain that contain products of two different \(\Psi\). But every product of two different \(\Psi\) contains the factors \(f\alpha f\alpha^2f\alpha^3\cdots f\alpha^{\lambda-1}\) and hence the factor \(p\). This expression is therefore divisible by \(p\), which proves the congruence above.

From here I maneuver on toward my goal. I set
\[\frac{A_n-A_{n+1}}{A_{n+1}-A_{n+2}}\equiv\xi \mon{p}.\]
By the congruence above, \(\xi\) is then independent of \(n\), so we have the congruences
\[\begin{aligned}A\xi-A_{\lambda-1}&\equiv A_1\xi-A\equiv A_2\xi-A_1\equiv A_3\xi-A_2\equiv\cdots\\&\equiv A_{\lambda-1}\xi-A_{\lambda-2}, \mon{p},\end{aligned}\]
which for what follows I also write this way:
\[\EqKey{en-eq-1797-A}\begin{gathered}A_{\lambda-1}-A\equiv(A-A_1)\xi,\quad A_{\lambda-2}-A_{\lambda-1}\equiv(A-A_1)\xi^2,\\ A_{\lambda-3}-A_{\lambda-2}\equiv(A-A_1)\xi^3,\quad\ldots A_1-A_2\equiv(A-A_1)\xi^{\lambda-1}.\end{gathered}\tag{A}\]

I also write these congruences as equations:
\[\begin{aligned}A\xi-A_{\lambda-1}&=mp+\mu\\ A_1\xi-A&=m_1p+\mu\\ A_2\xi-A_1&=m_2p+\mu\\ \vdots\\ A_{\lambda-1}\xi-A_{\lambda-2}&=m_{\lambda-1}p+\mu.\end{aligned}\]

I multiply these equations by 1, \(\alpha\), \(\alpha^2\), \(\ldots\) \(\alpha^{\lambda-1}\), respectively, and add them, which gives me
\[\begin{aligned}&(\xi-\alpha)(A+A_1\alpha+A_2\alpha^2+\cdots+A_{\lambda-1}\alpha^{\lambda-1})\\&=p(m+m_1\alpha+m_2\alpha^2+\cdots+m_{\lambda-1}\alpha^{\lambda-1})\end{aligned}.\]
If we then substitute for \(p\) its value
\[p=f(\alpha)\cdot(A+A_1\alpha+A_2\alpha^2+\cdots+A_{\lambda-1}\alpha^{\lambda-1})\]
and cancel, we finally have
\[\xi-\alpha=f(\alpha)\cdot(m+m_1\alpha+m_2\alpha^2+\cdots+m_{\lambda-1}\alpha^{\lambda-1}),\]
or
\[\xi-\alpha\equiv 0 \mon{f(\alpha)}.\]
It goes without saying that the number \(\xi\) is a root of the congruence \(1+\xi+\xi^2+\cdots+\xi^{\lambda-1}\equiv 0 \mon{p}\).

I now move another step \NFolio{KB}{55}closer to your theorem that two different decompositions of \(p\) differ only by units, but first I'll settle another important matter.

Let
\[\begin{gathered}f(\alpha)=a+a_1\alpha+a_2\alpha^2+\cdots+a_{\lambda-1}\alpha^{\lambda-1};\\ f\alpha^2f\alpha^3f\alpha^4\cdots f\alpha^{\lambda-1}=A+A_1\alpha+A_2\alpha^2+\cdots+A_{\lambda-1}\alpha^{\lambda-1}\end{gathered}.\]
Then
\[(a+a_1\alpha+a_2\alpha^2+\cdots+a_{\lambda-1}\alpha^{\lambda-1})(A+A_1\alpha+A_2\alpha^2+\cdots+A_{\lambda-1}\alpha^{\lambda-1})=p.\]
If we expand this product and subtract the term containing \(\alpha\) from the one that contains no \(\alpha\), we obviously get
\[(A-A_1)a+(A_{\lambda-1}-A)a_1+(A_{\lambda-2}-A_{\lambda-1})a_2+\cdots+(A_1-A_2)a_{\lambda-1}=p.\]
If we now use the congruences given at \Go{en-eq-1797-A}{(A)}, we get
\[(A-A_1)(a+a_1\xi+a_2\xi^2+\cdots+a_{\lambda-1}\xi^{\lambda-1})\equiv 0 \mon{p},\]
and so also
\[a+a_1\xi+a_2\xi^2+\cdots+a_{\lambda-1}\xi^{\lambda-1}\equiv 0 \mon{p}.\]
In other words, if \(f(\alpha)\) is a divisor of \(\xi-\alpha\), then \(f(\xi)\) is divisible by \(p\).

Now at last I consider two different decompositions of the prime \(p\), namely
\[p=f\alpha f\alpha^2f\alpha^3\cdots f\alpha^{\lambda-1}\text{ and }p=\varphi(\alpha)\varphi(\alpha^2)\varphi(\alpha^3)\cdots\varphi(\alpha^{\lambda-1}).\]
It was proved above that each factor \(f\) must be a divisor of \(\xi-\alpha\) or \(\xi^2-\alpha\) or \(\xi^3-\alpha\) \(\ldots\) \(\xi^{\lambda-1}-\alpha\), where \(1+\xi+\xi^2+\cdots+\xi^{\lambda-1}\equiv 0, \mon{p}\). Likewise, each factor \(\varphi\) must be a divisor of one of these quantities, and in such a way that, for a given value of \(\xi\), the number \(\xi-\alpha\) must have a divisor among the \(f\) and also a divisor among the \(\varphi\). As these divisors, which are both divisible in \(\xi-\alpha\), I take \(f(\alpha)\) and \(\varphi(\alpha)\) (which is essentially the same as if I had taken \(f(\alpha^\mu)\) and \(\varphi(\alpha^\nu)\)). I now form the product
\[\begin{gathered}\varphi(\alpha)\cdot f\alpha^2f\alpha^3f\alpha^4\ldots f\alpha^{\lambda-1}\\=(b+b_1\alpha+b_2\alpha^2+\cdots+b_{\lambda-1}\alpha^{\lambda-1})(A+A_1\alpha+A_2\alpha^2+\cdots+A_{\lambda-1}\alpha^{\lambda-1})\end{gathered}\]
and let its expansion be
\[C+C_1\alpha+C_2\alpha^2+\cdots+C_{\lambda-1}\alpha^{\lambda-1}.\]
Carrying out the multiplication then gives the following values of \(C\), \(C_1\), \(C_2\), \(\ldots\) \(C_{\lambda-1}\): \NFolio{KB}{56}\[\begin{aligned}Ab+A_{\lambda-1}b_1+A_{\lambda-2}b_2+\cdots+A_1b_{\lambda-1}&=C\\ A_1b+Ab_1+A_{\lambda-1}b_2+\cdots+A_2b_{\lambda-1}&=C_1\\ A_2b+A_1b_1+Ab_2+\cdots+A_3b_{\lambda-1}&=C_2\\ \vdots\\ A_{\lambda-1}b+A_{\lambda-2}b_1+A_{\lambda-3}b_2+\cdots+Ab_{\lambda-1}&=C_{\lambda-1}\end{aligned}\]
and from these, by subtraction:
\[\begin{aligned}(A-A_1)b+(A_{\lambda-1}-A)b_1+(A_{\lambda-2}-A_{\lambda-1})b_2+\cdots+(A_1-A_2)b_{\lambda-1}&=C-C_1\\ (A_1-A_2)b+(A-A_1)b_1+(A_{\lambda-1}-A)b_2+\cdots+(A_2-A_3)b_{\lambda-1}&=C_1-C_2\\ (A_2-A_3)b+(A_1-A_2)b_1+(A-A_1)b_2+\cdots+(A_3-A_4)b_{\lambda-1}&=C_2-C_3\\ \vdots\\ (A_{\lambda-2}-A_{\lambda-1})b+(A_{\lambda-3}-A_{\lambda-2})b_1+(A_{\lambda-4}-A_{\lambda-3})b_2+\cdots+(A_{\lambda-1}-A)b_{\lambda-1}&=C_{\lambda-2}-C_{\lambda-1}\end{aligned}.\]
Applying the congruences \Go{en-eq-1797-A}{(A)} then gives
\[\begin{aligned}(A-A_1)(b+b_1\xi+b_2\xi^2+\cdots+b_{\lambda-1}\xi^{\lambda-1})&\equiv C-C_1\\ \xi^{\lambda-1}(A-A_1)(b+b_1\xi+b_2\xi^2+\cdots+b_{\lambda-1}\xi^{\lambda-1})&\equiv C_1-C_2\\ \xi^{\lambda-2}(A-A_1)(b+b_1\xi+b_2\xi^2+\cdots+b_{\lambda-1}\xi^{\lambda-1})&\equiv C_2-C_3\\ \vdots\\ \xi^2(A-A_1)(b+b_1\xi+b_2\xi^2+\cdots+b_{\lambda-1}\xi^{\lambda-1})&\equiv C_{\lambda-2}-C_{\lambda-1}.\end{aligned}\]
But by assumption \(\varphi(\alpha)\) is a divisor of \(\xi-\alpha\), so \(\varphi(\xi)\equiv 0\), that is,
\[b+b_1\xi+b_2\xi^2+\cdots+b_{\lambda-1}\xi^{\lambda-1}\equiv 0 \mon{p},\]
and hence
\[C\equiv C_1\equiv C_2\equiv C_3\equiv\cdots\equiv C_{\lambda-1} \mon{p}.\]
So the product \(\varphi(\alpha)\cdot f\alpha^2f\alpha^3f\alpha^4\ldots f\alpha^{\lambda-1}\) is a multiple of \(p\). This lets us write
\[\varphi(\alpha)f\alpha^2f\alpha^3f\alpha^4\cdots f\alpha^{\lambda-1}=p\cdot\Psi(\alpha),\]
and if we multiply by \(f(\alpha)\) and cancel \(p\), we have
\[\varphi(\alpha)=f(\alpha)\cdot\Psi(\alpha).\]
Taking the norm and then canceling \(p\) on both sides, we have
\[1=\Psi\alpha\Psi\alpha^2\Psi\alpha^3\cdots\Psi\alpha^{\lambda-1}.\]
Thus \(\Psi(\alpha)\) is a unit, and the factors of one decomposition of \(p\) do indeed differ from those of another decomposition only in that units can be introduced as factors.

\NFolio{KB}{57}If I am to give you my own judgment of these methods, neither modestly nor immodestly, but just as they strike me, then, although they are only proofs of things that are in a way obvious, I find them quite edifying and elegant. If a few more things take shape just as easily, I intend to share these things with those attending my lectures on cyclotomy next semester.

As a reward for this long letter, I expect you to write me from Liegnitz sometime soon, too. And if circumstances, as they might well do, keep you from looking for and finding pretty things about our complex numbers, then write me at least the nonmathematical part of a letter: news of the state of society in Liegnitz, of particular people, of the secondary school and the Academy, of \Name{Köhler} and \Name{Müller}, of \Name{Matthäus}'s copied program, and of how you and your family are doing. I should say at the same time that everyone in my household is as well as I could wish. My cold came back the other day, and I cured it very thoroughly with a good warm punch, so that I was perfectly well again from that moment on, and I advise you to use the same remedy in similar cases. \ldots{} Farewell now, and give my regards to your parents and all the other acquaintances and friends. Yours with heartfelt affection,

\Right{\Name{E. Kummer}.}
\Letter{L2-5}{\Sp{Breslau}, Oct. 2, '44.}{Breslau, October 2, 1844}
\Center{Dear friend!}
Since you have probably neglected the work on complex numbers and, in particular, units a little in your travels, and so may not yet have anything new to write to me about it, I will get our new correspondence going again myself.

I have worked out a few things since we parted, beginning with a little article for \Name{Crelle}: ``Ueber die Divisoren gewisser Formen der Zahlen, welche aus der Theorie der Kreistheilung entstehen'' \ldots{} The point is that if \(p-1=e\cdot f\) and we divide the roots of the equation \(x^p=1\) into \(e\) periods of \(f\) terms each, which I denote by \(\eta\), \(\eta_1\), \(\eta_2\), \(\ldots\) \(\eta_{e-1}\), then, as is well known,
\[(y-\eta)(y-\eta_1)(y-\eta_2)\cdots(y-\eta_{e-1})=y^e+c_1y^{e-1}+c_2y^{e-2}+\cdots+c_e=\Phi(y)\]
is a polynomial with integer coefficients. I first investigate the \NFolio{KB}{58}divisors of this form \(\Phi(y)\) and find the following theorems: I. Every prime \(q\) that is an \(e\)th power residue of \(p\) is a divisor of \(\Phi(y)\), or, more precisely, the congruence \(\Phi(y)\equiv 0 \Mon{q}\) always has \(e\) real roots if \(q\) is an \(e\)th power residue of \(p\) and is prime. II. \(p\) itself is also a divisor of \(\Phi(y)\). III. If the degree \(e\) of the form \(\Phi(y)\) is prime, then \(\Phi(y)\) has no divisors other than those that are \(e\)th power residues of \(p\) and the divisor \(p\) itself. IV. If \(e\) is composite and has the divisors \(d\), \(d'\), \(d''\) \(\ldots\) other than one, then \(\Phi(y)\), besides the prime factors that are \(e\)th power residues of \(p\) and \(p\) itself, may also contain a \Sp{finite number} of other prime factors that are only \(d\)th or \(d'\)th etc. power residues of \(p\). The same theorems also hold for the form
\[F(\eta)F(\eta_1)F(\eta_2)\cdots F(\eta_{e-1})=\Psi,\]
in which \(F(\eta)=z\eta+z_1\eta_1+z_2\eta_2+\cdots+z_{e-1}\eta_{e-1}\). The little article also touches on a number of other things along the way.

Also, in the last few days I have looked for and found a truly rigorous proof that every prime \(p=5m+1\) can be put in the form \(p=f(\alpha)f(\alpha^2)f(\alpha^3)f(\alpha^4)\). According to \Go{en-4-s9}{§ 9} of my dissertation, it all depends only on proving that if \(c\), \(c_1\), \(c_2\), \(c_3\), \(c_4\) are arbitrary quantities, we can always make the complex number \(c+c_1\alpha+c_2\alpha^2+c_3\alpha^3+c_4\alpha^4\) have norm less than one by increasing or decreasing these quantities by integers. To choose integers that will do this, we first make sure that \(c-\varkappa\), \(c_1-\varkappa_1\), \(c_2-\varkappa_2\), \(c_3-\varkappa_3\), \(c_4-\varkappa_4\) all lie in an interval of length less than one, or, in other words, that the difference between the largest and the smallest is less than one. It is easy to see that this can be done in 5 essentially different ways; of these 5 I choose the one that makes the whole interval as small as possible. Or, if we put the coefficients after changing them by integers in order of size, and call the difference between the largest and the next largest \(\delta_1\), the difference between that one and the next \(\delta_2\), etc., then the whole interval is \(\delta_1+\delta_2+\delta_3+\delta_4\), which is \(<1\) (the \(\delta\) are all positive). If we make the largest coefficient the smallest by subtracting 1 from it, the interval in which they all lie is still less than 1, etc. Now if we set \(1=\delta+\delta_1+\delta_2+\delta_3+\delta_4\), we can always arrange things so that \(\delta\) is larger than all of \(\delta_1\), \(\delta_2\), \(\delta_3\), \(\delta_4\). All of this was already known to me and to you too, but here at last comes the application.

\NFolio{KB}{59}We have
\[f(\alpha)f(\alpha^4)=-P(\alpha+\alpha^4)-Q(\alpha^2+\alpha^3)\]
if
\[f(\alpha)=a+a_1\alpha+a_2\alpha^2+a_3\alpha^3+a_4\alpha^4,\]
where
\[\begin{aligned}P&=a^2+a_1^2+a_2^2+a_3^2+a_4^2-aa_1-a_1a_2-a_2a_3-a_3a_4-a_4a\\ Q&=a^2+a_1^2+a_2^2+a_3^2+a_4^2-aa_2-a_1a_3-a_2a_4-a_3a-a_4a_1\end{aligned},\]
or
\[\begin{aligned}2P&=(a-a_1)^2+(a_1-a_2)^2+(a_2-a_3)^2+(a_3-a_4)^2+(a_4-a)^2\\ 2Q&=(a-a_2)^2+(a_1-a_3)^2+(a_2-a_4)^2+(a_3-a)^2+(a_4-a_1)^2\end{aligned}.\]
Furthermore, \(Nf(\alpha)=-P^2-Q^2+3PQ=PQ-(P-Q)^2\). It follows first that if \(P\) and \(Q\) are both less than 1, then \(Nf(\alpha)\) must also be less than 1. If we now solve the equation \(-P^2-Q^2+3PQ-Nf(\alpha)=0\), we get \(P=\frac{3Q\pm\sqrt{5Q^2-4Nf(\alpha)}}{2}\), from which it follows that \(Nf(\alpha)<\frac{5}{4}Q^2\), so if \(Q^2<\frac{4}{5}\), then \(Nf(\alpha)<1\), and likewise if \(P^2<\frac{4}{5}\), then \(Nf(\alpha)<1\).

Now without changing \(Nf(\alpha)\) we can make the first coefficient the largest and the second the next largest (namely by multiplying by a suitable power of \(\alpha\) and substituting \(\alpha^\varkappa\) for \(\alpha\)). So let \(a\) be the largest and \(a_1\) the next largest coefficient. The sizes of the remaining coefficients give us the following 6 cases to distinguish:
\[\begin{aligned}\text{1.}\quad&a>a_1>a_2>a_3>a_4; a-a_1=\delta_1, a_1-a_2=\delta_2, a_2-a_3=\delta_3, a_3-a_4=\delta_4;\\&2P=\delta_1^2+\delta_2^2+\delta_3^2+\delta_4^2+(\delta_1+\delta_2+\delta_3+\delta_4)^2;\\&2Q=(\delta_1+\delta_2)^2+(\delta_2+\delta_3)^2+(\delta_3+\delta_4)^2+(\delta_1+\delta_2+\delta_3)^2+(\delta_2+\delta_3+\delta_4)^2.\end{aligned}\]
\[\begin{aligned}\text{2.}\quad&a>a_1>a_2>a_4>a_3, a-a_1=\delta_1, a_1-a_2=\delta_2, a_2-a_4=\delta_3, a_4-a_3=\delta_4;\\&2P=\delta_1^2+\delta_2^2+(\delta_3+\delta_4)^2+\delta_4^2+(\delta_1+\delta_2+\delta_3)^2;\\&2Q=(\delta_1+\delta_2)^2+(\delta_2+\delta_3+\delta_4)^2+\delta_3^2+(\delta_1+\delta_2+\delta_3+\delta_4)^2+(\delta_2+\delta_3)^2.\end{aligned}\]
\[\begin{aligned}\text{3.}\quad&a>a_1>a_3>a_2>a_4; a-a_1=\delta_1, a_1-a_3=\delta_2, a_3-a_2=\delta_3, a_2-a_4=\delta_4;\\&2P=\delta_1^2+(\delta_2+\delta_3)^2+\delta_3^2+(\delta_3+\delta_4)^2+(\delta_1+\delta_2+\delta_3+\delta_4)^2;\\&2Q=(\delta_1+\delta_2+\delta_3)^2+\delta_2^2+\delta_4^2+(\delta_1+\delta_2)^2+(\delta_2+\delta_3+\delta_4)^2.\end{aligned}\]
\[\begin{aligned}\text{4.}\quad&a>a_1>a_3>a_4>a_2, a-a_1=\delta_1, a_1-a_3=\delta_2, a_3-a_4=\delta_3, a_4-a_2=\delta_4;\\&2P=\delta_1^2+(\delta_2+\delta_3+\delta_4)^2+(\delta_3+\delta_4)^2+\delta_3^2+(\delta_1+\delta_2+\delta_3)^2;\\&2Q=(\delta_1+\delta_2+\delta_3+\delta_4)^2+\delta_2^2+\delta_4^2+(\delta_1+\delta_2)^2+(\delta_2+\delta_3)^2.\end{aligned}\]
\[\begin{aligned}\text{5.}\quad&a>a_1>a_4>a_2>a_3, a-a_1=\delta_1, a_1-a_4=\delta_2, a_4-a_2=\delta_3, a_2-a_3=\delta_4;\\&2P=\delta_1^2+(\delta_2+\delta_3)^2+\delta_4^2+(\delta_3+\delta_4)^2+(\delta_1+\delta_2)^2;\\&2Q=(\delta_1+\delta_2+\delta_3)^2+(\delta_2+\delta_3+\delta_4)^2+\delta_3^2+(\delta_1+\delta_2+\delta_3+\delta_4)^2+\delta_2^2.\end{aligned}\]
\NFolio{KB}{60}\[\begin{aligned}\text{6.}\quad&a>a_1>a_4>a_3>a_2, a-a_1=\delta_1, a_1-a_4=\delta_2, a_4-a_3=\delta_3, a_3-a_2=\delta_4;\\&2P=\delta_1^2+(\delta_2+\delta_3+\delta_4)^2+\delta_4^2+\delta_3^2+(\delta_1+\delta_2)^2;\\&2Q=(\delta_1+\delta_2+\delta_3+\delta_4)^2+(\delta_2+\delta_3)^2+(\delta_3+\delta_4)^2+(\delta_1+\delta_2+\delta_3)^2+\delta_2^2.\end{aligned}\]
For cases 1, 2, 5, 6 it is very easy to prove that \(P<(\delta_1+\delta_2+\delta_3+\delta_4)^2\), since \(\delta_1\), \(\delta_2\), \(\delta_3\), \(\delta_4\) are positive in all cases. But \(\delta_1+\delta_2+\delta_3+\delta_4\) is always less than \(\frac{4}{5}\), since \(1=\delta+\delta_1+\delta_2+\delta_3+\delta_4\) and \(\delta\) is larger than \(\delta_1\), \(\delta_2\), \(\delta_3\), \(\delta_4\); so \(P<(\frac{4}{5})^2\), hence also \(P<\frac{4}{5}\), and therefore \(Nf(\alpha)<1\).

For cases 3 and 4 this is not enough. But here it is just as easy to prove that \(P\) and \(Q\) are both \(<1\). For in case 3 we have
\[\begin{gathered}P=\delta_1^2+\delta_2^2+2\delta_3^2+\delta_4^2+2\delta_2\delta_3+2\delta_3\delta_4+\delta_1\delta_2+\delta_1\delta_3+\delta_1\delta_4+\delta_2\delta_4,\\ \text{so }P<(\delta_1+\delta_2+2\delta_3+\delta_4)^2\\ Q=\delta_1^2+2\delta_2^2+\delta_3^2+\delta_4^2+2\delta_1\delta_2+2\delta_2\delta_3+\delta_1\delta_3+\delta_2\delta_4+\delta_3\delta_4,\\ \text{so }Q<(\delta_1+2\delta_2+\delta_3+\delta_4)^2,\end{gathered}\]
and in case 4
\[\begin{gathered}P=\delta_1^2+\delta_2^2+2\delta_3^2+\delta_4^2+2\delta_2\delta_3+2\delta_3\delta_4+\delta_2\delta_4+\delta_1\delta_2+\delta_1\delta_3,\\ \text{so }P<(\delta_1+\delta_2+2\delta_3+\delta_4)^2,\\ Q=\delta_1^2+2\delta_2^2+\delta_3^2+\delta_4^2+2\delta_1\delta_2+\delta_1\delta_3+\delta_1\delta_4+2\delta_2\delta_3+\delta_2\delta_4+\delta_3\delta_4,\\ \text{so }Q<(\delta_1+2\delta_2+\delta_3+\delta_4)^2.\end{gathered}\]
But
\[\delta_1+2\delta_2+\delta_3+\delta_4<\delta+\delta_1+\delta_2+\delta_3+\delta_4\quad\text{ so }<1\]
and likewise
\[\delta_1+\delta_2+2\delta_3+\delta_4<(\delta+\delta_1+\delta_2+\delta_3+\delta_4)\quad\text{ so }<1.\]
So since \(P\) and \(Q\) are less than 1 in both cases, here too \(Nf(\alpha)<1\), which was to be proved.

I have already done some work toward a similar proof for \(\lambda=7\). Of course, the 120 different cases analogous to the 6 above would have to be grouped by what they have in common. I think the following simple theorem will help me with the proof. We always have
\[c^2+c_1^2+c_2^2+\cdots+c_n^2>\frac{(c+c_1+c_2+\cdots+c_n)^2}{n+1},\]
whatever the \(n+1\) quantities \(c\), \(c_1\), etc. may be.

It is not elegant, the proof I've found that the primes \(p=5m+1\) are decomposable into four complex factors, but it is a rigorous proof all the same. And if I manage to go further along these lines, I think the proof for the \NFolio{KB}{61}case \(\lambda=7\) will already help improve the one for \(\lambda=5\), since in going further one is forced to set aside what is more incidental and hold on to what is essential.

Now I expect a really detailed letter from you soon, not only about your work in our field but also about the Berlin mathematicians in general and what they are trying to do, etc., and about your visit to \Name{Scherk} in Kiel and how you found my little godchild there. \Name{Jacobi} has not yet written to me, but he has promised me through \Name{Rosenhain} to do so soon after his arrival in Berlin. I really do envy you for sitting right at the source of mathematical knowledge now in Berlin, though on the other hand I am not at all sorry that, far from the direct influence of the great mathematicians, I have been able to preserve my mathematical independence better than many others like me. Farewell now, my dear friend, and write very soon

\Right{to your}
\Right{\Name{Kummer}.}
\Letter{L2-6}{\Sp{Breslau}, October 16, 1844.}{Breslau, October 16, 1844}
\Center{My dear friend!}
I worked fairly hard toward the end of the vacation, and I am sending you, as my fellow worker in the realm of complex numbers, some results of my labors, which you will find in the enclosed supplement to my program. Once you have read it through, please give it to \Name{Jacobi} with my compliments; the supplement, like the program itself, is dedicated to him. You will see from it that the proof that primes of the form \(5m+1\) can be decomposed into 4 complex factors did indeed still admit of some fine simplifications, and that the case \(\lambda=7\) can be dealt with on exactly the same principles. In these two cases we can disregard altogether the different positions of the coefficients \(a\), \(a_1\), \(a_2\), \(\ldots\) \(a_{\lambda-1}\) in the complex number \(a+a_1\alpha+a_2\alpha^2+\cdots+a_{\lambda-1}\alpha^{\lambda-1}\), because the proof rests on a quantity that is a symmetric function of all these coefficients and also of the differences between any two of them. This kind of proof can be extended \NFolio{KB}{62}no further, but I have no doubt that similarly simple proofs will be found for \(\lambda=11\), 13, 17, 19 as well.

I have now also proved all the main results of my program for those complex numbers that are formed not from the roots \(\alpha\) of the equation \(\alpha^\lambda=1\), but from the \Sp{periods} of these roots. These more general results turn out to be as simple as, and in some cases even more elegant than, the results for the special case in which the periods consist of a single term and so are the roots themselves.

Now that I have been so diligent in sending you news, it is surely about time you wrote to me for once. Do write very soon, or you will incur my full displeasure. Give my greetings to \Name{Joachimsthal}, \Name{Arnold}, and all those I love and esteem. Yours with warm affection,

\Right{\Name{E. Kummer}.}
\Letter{L2-7}{\Sp{Breslau}, December 26, 1844.}{Breslau, December 26, 1844}
\Center{My dear friend!}
A thousand thanks for both your letters. Unfortunately I will have little or nothing mathematical to write to you about this time, for I have been very lazy for quite a while and have been content to do a proper job not only of giving my two lecture courses but also of writing them out. I also gave a talk at the Philomathie, which you probably know by name (a society of professors who get together once every two weeks, hear one of their number give a talk or read a paper, and then eat), and my subject was the quantitative infinite. It had two parts, a general one that I had written down and read aloud, and a special one that I gave without notes. The talk took up all my time for a while and interested me greatly. It was philosophical in form throughout, and among those of my listeners who are not afraid to think at all, I really did manage to arouse not only interest in mathematics but respect for it.

Before I go into the particulars of what you have told me, let me repeat my good advice to you to make an epoch with your mathematical investigations, in the proper sense, that is, of ἐπ-οχή from ἐπέχω\Qm{12}\Qt{12}{\emph{Epochē}, from \emph{epechō}, ``I hold back.'' In Greek an \emph{epoch} is a stop.}: to stop, to bring to a close. Pause for a moment over what you have and shape it \NFolio{KB}{63}into a whole---if not all of it, at least the main part. Then get your doctorate as quickly as you can. I advise you to hurry mainly because I can see that you are not only out of sorts in Berlin but bored there as well, in spite of all your work. You lack one of the chief conditions for success there: working at leisure and taking pleasure in everything you bring to light. You can and must enjoy that pleasure for its own sake, without any need at all to be vain or to overrate your own work. A few days ago I received, to supplement part of what you told me, \Name{Crelle}'s Journal with \Name{Eisenstein}'s paper on cubic forms. It is an excellent paper that clears up a number of things we had so far only, as it were, vaguely suspected. On a cursory reading there was only one point I still found missing, and to my mind it is a main one: that every prime that is a cubic residue modulo \(p\) can be represented either by the principal form or by one of the non-equivalent associated forms, and by only one.

As for the number of the numbers \(\Psi(\alpha)\) that cyclotomy yields, it is given by the following extremely simple rule: ``The number of essentially different numbers \(\Psi(\alpha)\) is always equal to the integer that exceeds \(\frac{\lambda}{6}\) by only a proper fraction''; thus for \(\lambda=5\) the number is 1, for \(\lambda=7\) it is 2, for \(\lambda=11\) it is 2, \(\lambda=13\) gives 3, \(\lambda=17\) also gives 3, \(\lambda=19\) gives 4, etc. Already for \(\lambda=11\), cyclotomy no longer gives all the \(\Psi(\alpha)\) that can possibly be formed from the \(f(\alpha)\) and that satisfy the equation \(\Psi(\alpha)\Psi(\alpha^{-1})=p\).

The point of view you shared with me seems especially important: if \(p\) cannot be represented as \(Nf(\alpha)\), there are always some numbers (finitely many, and only a few) such that \(mp\) can be represented as \(Nf(\alpha)\) for every possible value of \(p=2\varkappa\lambda+1\). It is also easy to show in another way that finitely many of these \(m\) are enough; but finding how many are necessary and sufficient is probably about as hard as finding the number of quadratic forms for a given determinant.

I do not much like \Name{Eisenstein}'s way of arriving at the associated forms. I think one has to get at them by solving the following problem: investigate which forms of degree \(e\) in \(e\) indeterminates have the property \NFolio{KB}{64}that their only divisors are \(e\)th power residues modulo a given prime \(p\) (where for the time being \(e\) too is prime), with \(p\equiv 1 \mon{e}\).

Give my warmest greetings to \Name{Joachimsthal}, \Name{Rühle}, and \Name{Eisenstein}. I will not stay in their debt: at the next suitable occasion, on my birthday, for instance, I will drink to their health and yours too. I am taking your birthday and the New Year together and giving you nothing less than my warm affection, as always.

\Right{Yours,}
\Right{\Name{Kummer}.}
\Letter{L2-8}{\Sp{Breslau}, October 18, 1845.}{Breslau, October 18, 1845}
\Center{My dear friend!}
It is not only to acquaint you with my work so that you can use it in your own wherever possible, but especially for my own sake, to bring some order and clarity to it for myself, that I am writing to you about it again. Today I will write only about the general theory of complex numbers, without applications. For the most part all I will be able to give you is a collection of propositions, but in a well-ordered sequence, so that if need be you can work out the proofs yourself step by step. I will probably add a few glosses here and there as well. The notation I use will probably already be familiar to you from my previous letter and from elsewhere: namely, \(\lambda-1=e\cdot f\), and \(q\) is a prime belonging to the exponent \(f\) modulo \(\lambda\) \Sp{but not a factor of} \(N(\eta-\eta_r)\). Here too I no longer make any distinction between the primes \(p\) and the \(q\), but treat the primes belonging to the exponent 1 on exactly the same footing as the others. The only difference is that for these the periods have a single term and \(f=1\).

Now for the sequence of propositions:

1. Theorem: Every complex number \(f(\alpha)\) can be written in the following form in one and only one way:
\[f(\alpha)=\Phi(\eta)+\alpha\Phi_1(\eta)+\alpha^2\Phi_2(\eta)+\cdots+\alpha^{f-1}\Phi_{f-1}(\eta).\]

2. Definition: If for \(\eta=u\) (\(u\) a root of the known congruence) we have all the congruences
\[\Phi(u)\equiv 0, \Phi_1(u)\equiv 0, \Phi_2(u)\equiv 0, \ldots \Phi_{f-1}(u)\equiv 0 \mon{q},\]
\NFolio{KB}{65}we will write this briefly as \(f(\alpha)\equiv 0 \mon{q}\), for \(u=\eta\).

3. Theorem: If \(f(\alpha)\equiv 0 \mon{q}\) for \(u=\eta\), then \(Nf(\alpha)\equiv 0 \mon{q^f}\); and conversely, if \(Nf(\alpha)\equiv 0 \mon{q^f}\), then \(f(\alpha)\equiv 0 \mon{q}\) for \(\eta=u\) (that is, for some congruence root \(u\), not for any particular one). This is the theorem I already told you about when you were in Breslau. \ldots{}

Remark: The following theorems about the divisibility of a complex number by an integer all concern only the case where the complex number has not already been worked out in expanded form but is given as a product of complex factors.

4. Theorem: If a complex number is a product of factors and one factor is found to be \(\equiv 0 \mon{q}\) for \(u=\eta_r\), then the number retains this property once the multiplication has been carried out. Conversely, if an expanded complex number is \(\equiv 0 \mon{q}\) for \(u=\eta_r\) and can be decomposed into factors, then one of the factors must also be \(\equiv 0 \mon{q}\) for \(u=\eta_r\).

An important theorem, which seems almost self-evident but needs a proof just as much as the others. I took it to be self-evident and tacitly carried it over to the case where two factors are congruent to zero \(\mon{q}\) for \(u=\eta\), so that the product is \(\equiv 0 \mon{q^2}\), and that kept me for a long time from understanding the subject properly. For in that case, for \(u=\eta\), the product in its unexpanded form is divisible by \(q^2\), but in its expanded form it is divisible only by \(q\).

Theorem: If a complex number (given in the form of a product) is congruent to zero \(\mon{q}\) separately for each of the different congruence roots \(u=\eta\), \(u_1=\eta\), \(u_2=\eta\), \(\ldots\) \(u_{e-1}=\eta\), then the number itself is divisible by \(q\); but if there is even one congruence root \(u_r=\eta\) for which this complex number is not \(\equiv 0\) \(\mon{q}\), then the number is not divisible by \(q\) either.

Now let \(f(\eta)\) denote a complex number formed from periods alone, of such a kind that \(f(\eta)f(\eta_1)f(\eta_2)\ldots f(\eta_{e-1})\) is divisible by \(q\) but not by \(q^2\). Further, let \(f(\eta_1)f(\eta_2)\ldots f(\eta_{e-1})=F(\eta)\), and let \(u\) be the congruence root that satisfies the condition \(f(\eta)\equiv 0 \mon{q}\) \NFolio{KB}{66}for \(\eta=u\) (one of these roots must, as we know, satisfy this condition).

Definition of the expression \Sp{ideal prime factor} of a complex number:

If a complex number is divisible by \(q\) after it is multiplied by \(F(\eta_r)\), we will express this as follows: \Sp{it contains the ideal prime factor of \(q\) belonging to \(\eta_r=u\).}

If, furthermore, after multiplication by an arbitrarily high power of \(F(\eta_r)\), say \(\{F(\eta_r)\}^m\), a complex number contains the real factor \(q^{\mu}\) but not \(q^{\mu+1}\), where \(\mu<m\), we will express this as follows: \Sp{it contains the ideal prime factor of \(q\) belonging to \(\eta_r=u\)} \(\mu\) times.

This definition will leave you rather cold at first sight, and you may think it would be simpler to say that if \(\Phi(\alpha)\) contains \(\mu\) times the real factor \(q\) for \(\eta=u\), it is to count as containing the corresponding ideal factor just as often. For \(\mu=1\) this agrees perfectly with the definition I gave, but for \(\mu>1\) it is quite useless, since then the very same complex number would contain the ideal factor more times in one case than in the other, depending on whether it appeared as a product or in expanded form. With the definition I have chosen, the ideal factors of a number are quite fixed, as the following theorems establish.

Theorem: If by multiplying by \((F(\eta_r))^m\) we have found that a complex number contains \(\mu\) times the ideal prime factor of \(q\) belonging to \(u=\eta_r\), the result still holds if we choose any other value for \(m\), provided that \(m\geqq\mu\).

Theorem: If, in looking for the ideal prime factors, we choose any other complex number with the same properties as those stated above in place of the complex number \(f(\eta)\) from which \(F(\eta)\) is formed, we always get the same ideal prime factors.

Theorem: The expanded product of several complex numbers has exactly the same ideal prime factors as the factors of the product taken together, each occurring exactly as many times.

Theorem: If \(\Phi(\alpha)\) contains \(m\) ideal prime factors of \(q\) (different or the same), then \(N\Phi(\alpha)\) contains the factor \NFolio{KB}{67}\(q^{mf}\); and conversely, if \(N\Phi(\alpha)\) contains the factor \(q^{mf}\), then \(\Phi(\alpha)\) contains \(m\) ideal prime factors of \(q\).

Theorem: Every given complex number contains a finite number of ideal prime factors, which occur in it in only one way (the complex units are an exception).

Theorem: If two complex numbers \(\Phi(\alpha)\) and \(\Psi(\alpha)\) have the same ideal prime factors, they are equal except that one of the numbers may have a complex unit as an extra factor.

Theorem: A complex number \(\Phi(\alpha)\) is divisible by another \(\Psi(\alpha)\) if the former contains all the ideal prime factors of the latter, each at least as many times, and this condition is not only sufficient for divisibility but also necessary. The quotient contains the excess of the ideal factors of the dividend over those of the divisor.

This last theorem fully justifies the name \Sp{ideal prime factor}, for we can now calculate with them just as we do with numerical prime factors that are integers. Ideal prime factors are about as necessary for complex integers as imaginary roots are for the theory of equations or for decomposing a polynomial in \(x\) into its linear factors. If you want to understand them in a philosophical sense, they are quite abstruse things; mathematically, though, they are quite simple ways of expressing definite properties of given complex numbers. I will add this: if a complex number contains just one ideal prime factor of \(q\), the one belonging to \(u=\eta_r\), then it is a real prime factor of \(q\) rather than an ideal one. Often, too, several ideal factors in a complex number combine in various ways into a single real factor. But the laws of this combination, which still have to be traced, are not as simple as the way the two imaginary factors \(a+bi\) and \(a-bi\) combine into the real factor \(a^2+b^2\). With this last theorem the whole theory of complex numbers formed from \(\lambda\)th roots of unity or their periods now seems to me complete and settled, so far as we leave aside the question of the reality or mere ideality of the prime factors, and apart from a few minor points and details still to be worked out. \(\ldots\)

\NFolio{KB}{68}My lectures begin the day after tomorrow, Monday, and three of them all at once, which I still have to prepare for. Getting started is always difficult if you do not want to, or cannot, plunge straight in medias res.

Take good care of yourself.

\Right{Yours,}
\Right{E. \Name{Kummer}.}
\Letter{L2-9}{\Sp{Breslau}, June 14, 1846.}{Breslau, June 14, 1846}
My dear friend!

\(\ldots\) I have talked quite a bit about ideal factors with \Name{Dirichlet}, and a little with \Name{Jacobi}. I always used the figurative language borrowed from chemistry: the prime factors are the elements; the \Sp{ideal} prime factors are those elements that cannot be obtained on their own and occur only in combination with others; equivalent ideal complex numbers are in themselves the same thing as equivalent amounts by weight of chemical substances. Looking for the ideal prime factors is chemical analysis; the complex numbers denoted in my article by \(\psi\) or \(\Psi\) are the reagents, and the integer \(q\) that emerges as a real factor is the precipitate that appears after the right reagent is applied. In short, the whole sphere of concepts in chemistry matches, in a striking way, the one in which the theory of complex numbers moves. \Name{Dirichlet} strongly urged me to finish working out the theory soon and send it to \Name{Crelle} to be printed. He also told me, and showed me from things \Name{Gauss} had said and written, that when \Name{Gauss} was preparing the section de compositione formarum of the Disqu. arith. he already had something like ideal factors for his own private use, but had not put them on a firm footing. For in a note to his paper on decomposing polynomials into linear factors he says roughly this: ``If I had chosen to proceed in the same way as earlier mathematicians did with the imaginary, another investigation of mine, a very difficult one, could have been carried out quite easily.'' \Name{Dirichlet} later learned from \Name{Gauss} in conversation that he meant the compositio formarum. I also told \Name{Dirichlet} of my conjecture that there might be certain simple relations between \NFolio{KB}{69}the numbers of forms as \Name{Dirichlet} had found them and the sums of power residues, and I promised to show him my work on the exponents to which ideal prime factors must be raised to become actual complex numbers. I should add that my cousin \Name{Dirichlet} and I have drunk to brotherhood. I visited \Name{Borchardt} and got to know him. \Name{Eisenstein} did not make a particularly good impression on me this time. He plays the eccentric too much, he is still looking for his fourth dimension, and as his fatherly friend I warned him more generally against the kind of \Sp{idolatry} that tries to give a spatial image to what is purely analytical in nature. It may become easier to grasp and more intuitive that way, but it is brought down from its higher position. Meanwhile \Name{Joachimsthal} has become a very famous mathematician, the comptes rendus are full of his glory, and \Name{Liouville}'s Journal has an article with his name flourishing in the title. \(\ldots\)

Let me mention one more rather nice thing from my own work. I have solved, in full generality, the problem of finding quadrilaterals whose sides and diagonals are rational. What makes it interesting is that \Name{Chasles} thinks (wrongly) that the Indians set themselves this problem and solved it in their own way, and also that the whole thing hinges on making a root \(\sqrt{a+bx+cx^2+dx^3+ex^4}\) rational, a problem that \Name{Euler} already treated in his Algebra and that \Name{Jacobi} later showed could be solved by the theory of elliptic functions. Each individual solution to this problem gives a general solution, containing three arbitrary rational numbers, to the problem about the quadrilateral. The quadrilaterals one gets in this way are quadrilaterals \Sp{without properties}, or rather without other ordinary properties, alongside others that are, for example, inscribed in a circle, and the like. But now I will write nothing more except to ask you again to come here very soon, so that we can talk in person about everything we have to tell one another.

Your affectionate friend,

\Right{E. \Name{Kummer}.}
\NFolio{KB}{70}\Letter{L2-10}{\Sp{Breslau}, August 13, 1846.}{Breslau, August 13, 1846}
My dear friend!

\(\ldots\) Your investigations into the most general decomposable forms are of very great interest to me, because they remove the arbitrariness from the choice of forms to investigate. So too are your investigations into \Name{Abel}ian equations.

Our mathematical literature, as you know, is made up of papers, some shorter and some longer. So I wanted to give you a teacher's well-meant advice: pursue your mathematical studies from early on so that papers come out of them. That is, work on particular subjects until they are reasonably rounded out, so that, even if they still call for further progress in many directions, they can stand as self-contained wholes. What I am saying here has a general bearing. It applies to everything that is \Sp{development}, and so to world history too, to the life of states and of individuals, etc. In all these things, any particular state, or anything achieved so far, is unsatisfying, and necessarily so, because that is a necessary condition for progress. But there is just as much need to give lasting form to what we have achieved, in the relative completeness it has attained. Everywhere there is not merely progress but also something that endures, everywhere \emph{mouvement} and stability. Pay homage to the latter in the right measure, then, and fine papers will come of it. And to make them readable, as \Name{Dirichlet} says, you must put in something of the epic, only not too much, or they will be as dull as many an epic effort in \Name{Crelle}'s Journal.

I am now writing up my rational quadrilateral. Besides that, I have found something else. You may know that two years ago I gave one of my students, named \Name{Wittiber}, the following problem for his dissertation: ``Find systems of curves that intersect one another everywhere at right angles,'' like the conic sections that have the same two foci. Well, after two years' work he has finally found such a system of curves of the fourth degree. It interested me greatly, and I took up the problem myself once again and found a general formula for such systems that still contains a completely arbitrary function. Among other things, the systems contained in this general formula \NFolio{KB}{71}always have a number of foci (by \Name{Plücker}'s definition) that are the same for all the curves of a system, as with confocal conics. \(\ldots\)

Yours with warm affection,

\Right{E. \Name{Kummer}.}
\Letter{L2-11}{}{undated}
Dear friend!

I accept your kind invitation, of course. I will take the first train on Saturday and get to Haynau about 10 o'clock, where I will be very glad to find you with a ``dragon-drawn carriage.'' I am bringing, first, good waterproof boots and, second, three papers I have made clean copies of since you were last here: 1. on Gamma, 2. systems of curves intersecting at right angles, 3. the decomposition of complex numbers. We will not find the time dragging, even if the weather is not always good for hunting. The rest by word of mouth on Saturday the 26th.

\Right{Yours,}
\Right{E. \Name{Kummer}.}
\Letter{L2-12}{}{Breslau, September 23, 1846}
\Sp{Breslau}, September 23, 1846.

My dear friend!

I have been waiting rather too long for the opportunity you promised me to send you the books, which I did get for you, so I have decided to send them by mail and at the same time to tell you that the exertions of the hunt agreed with me very well. One of the two hares you sent back with me, which tasted very good, by the way, as \Name{Cauer} can testify, must evidently have been shot, or at least wounded, by me too. For on the way, as it lay at my feet, its wounds began bleeding again so profusely that the blood even seeped through the bag, a sure sign, as everyone knows, of the murderer's presence. Since I am on the subject of hunting, let me add at once a request to give the enclosed hunting knife to Mr. \Name{Hönel}, the forester, on my behalf and thank him again for the pains he so tirelessly took for my sake.

\NFolio{KB}{72}I have read through \Name{Vandermonde}'s paper, though not yet with the proper reverence, and found the exposition, too, full of ideas and excellent. You will find the entry on \Name{Bernoulli} numbers in \Name{Klügel}'s mathematical dictionary less satisfactory, so I am also enclosing \Name{Scherk}'s paper, which contains more, as far as I know.

I have worked out the decomposition of \((\alpha,x)\) into factors completely. First take the example where \(\beta^{21}=1\), \(\alpha^3=1\), \(x^7=1\), or \(\alpha=\beta^7\), \(x=\beta^3\). Here
\[(\alpha,x)=x+x^6+\alpha(x^3+x^4)+\alpha^2(x^2+x^5)=(\alpha^2-x-x^2)^2(\alpha-x-x^2)^4E(\beta),\]
where \(E(\beta)\) is a complex unit. The six numbers that belong together,
\[\alpha-x-x^2,\quad \alpha-x^2-x^4,\quad \alpha-x^3-x^6,\quad \alpha-x^4-x,\quad \alpha-x^5-x^3,\quad \alpha-x^6-x^5,\]
can be treated as equal, since they differ only by complex units; in other words, each is divisible by every other and the quotient is a unit, just as with \(1-x\), \(1-x^2\), \(1-x^3\ldots\). But now for the general case: let \(\beta^{p\lambda}=1\), \(\alpha^{\lambda}=1\), \(x^p=1\), \(p=\mu\lambda+1\), with \(p\) and \(\lambda\) primes and \(\alpha=\beta^p\), \(x=\beta^{\lambda}\). Then \(p\) can always be decomposed, actually or ideally, into a product of \((p-1)\cdot(\lambda-1)\) factors as follows:
\[\begin{gathered}p=\{f(\alpha x)f(\alpha x^2)f(\alpha x^3)\cdots f(\alpha x^{p-1})\}\cdot\{f(\alpha^2x)f(\alpha^2x^2)f(\alpha^2x^3)\cdots f(\alpha^2x^{p-1})\}\ldots\\ \{f(\alpha^{\lambda-1}x)f(\alpha^{\lambda-1}x^2)f(\alpha^{\lambda-1}x^3)\cdots f(\alpha^{\lambda-1}x^{p-1})\}.\end{gathered}\]
In each set of braces the \(p-1\) factors differ only by complex units, or in general \(f(\alpha^{\varkappa}x^m)=f(\alpha^{\varkappa}x^n)E(\beta)\). So we can replace them by a \((p-1)\)th power, and we also have
\[p=f(\alpha x)^{p-1}f(\alpha^2x)^{p-1}f(\alpha^3x)^{p-1}\cdots f(\alpha^{\lambda-1}x)^{p-1}\cdot E(\beta)\FnM{en2}\]\FnT{en2}{NB. The complex units denoted by \(E(\beta)\) are not the same everywhere; they are just all units, quod vix monendum erat\Qm{13}.}\Qt{13}{``which scarcely needed pointing out''} or
\[p=\{f(\alpha x)f(\alpha^2x)f(\alpha^3x)\cdots f(\alpha^{\lambda-1}x)\}^{p-1}E(\beta).\]
With these actual or ideal factors of \(p\), we can now decompose \((\alpha,x)\) as follows:
\[(\alpha,x)=f(\alpha x)^{\mu m_1}\cdot f(\alpha^2x)^{\mu m_2}\cdot f(\alpha^3x)^{\mu m_3}\cdots f(\alpha^{\lambda-1}x)^{\mu m_{\lambda-1}}\cdot E(\beta),\]
where \(\mu=\frac{p-1}{\lambda}\) and \(m_1\), \(m_2\), \(m_3\) \(\ldots\) \(m_{\lambda-1}\) are the same numbers as in the \NFolio{KB}{73}Königsberg program, namely \(\varkappa\cdot m_{\varkappa}\equiv 1, \mon{\lambda}\), and they all lie between \(0\) and \(\lambda\), exclusive.

As for your remark intended to show how absurd such a decomposition would be, let us now take \((\alpha,x)\) as a function of \(\beta\) alone, so that \((\alpha,x)=F(\beta)\). Then we always have \(F(\beta^{p(\lambda-2)+1})=(\alpha^{-1},x)\); the reciprocal expression \((\alpha^{-1},x)\) really can always be represented, then, simply by putting a suitable power of \(\beta\) in place of \(\beta\). As you see, \((\alpha,x)\) does indeed have certain factors in common with \((\alpha^{-1},x)\), but that does no harm, since the factors differ only from group to group.

For now it seems to me that this decomposition of \((\alpha,x)\) does not have the same significance as the decomposition of \((\alpha,x)^{\lambda}\) into prime factors depending on \(\alpha\) alone, but I am rather glad to have worked it out. \(\ldots\)

Take care. Come and visit me as soon as you can, and if that is not possible, at least let me hear from you in writing soon.

\Right{Your affectionate friend,}
\Right{E. \Name{Kummer}}
\Sp{Breslau}, October 17, 1846.

\Letter{L2-13}{\Sp{Breslau}, December 7, 1846.}{Breslau, December 7, 1846}
My dear friend!

Happy birthday! And even if you do not get my good wishes until tomorrow, I have still wished you a happy birthday on time. \(\ldots\) I was very glad to hear your mathematical news. Do go about editing your work with real love and care, and remember the epic breadth that works so well in moderation. In particular, spell out the ideas in the papers so that the reader knows at once what matters at every point. I had lent the 19th volume of \Name{Crelle}'s Journal to \Name{Morbach}, but I got it back some time ago so I would have it ready when you send someone. As we agreed, I expect you will send me the books from the library here before Christmas or bring them yourself at Christmas. A few days ago I finally got from our library the volume of the St. Petersburg Academy \NFolio{KB}{74}that contains \Name{Euler}'s paper on the rationality of \(\sqrt{A+Bx+Cx^2+Dx^3+Ex^4}\). \Name{Euler}'s method is better suited to the purpose than the one I found myself, and much simpler than the use of elliptic functions. It coincides with that only in a certain sense, which I cannot specify offhand. I am still working away at the rational quadrilateral, and I will be able to go on working on it for a long time yet, if I include interesting special cases as well.

My reflections on number theory are leading me just now to consider the number of your years, namely 23. You have reached the number of years for which, as everyone knows, decomposition into 22 complex factors no longer holds. But decomposition into two reciprocal complex factors always holds, so if you wish to decompose yourself into two reciprocal complex factors this year, from the point of view of number theory there is nothing to stop you. \(\ldots\) Now take care, and always keep a place in your affections for your affectionate friend,

\Right{E. \Name{Kummer}.}
\Letter{L2-14}{\Sp{Breslau}, February 20, 1847.}{Breslau, February 20, 1847}
My dear friend!

This little letter comes rather late in answer to your last kind letter, but I still want to write to you, particularly about the change you have made in your plans for the future, for now and for an indefinite time. To begin with, let me just say this: I think all the more of you for making this sacrifice for your family. Nor need your banking business do any lasting harm to your scientific work. Take me as an example: when my teaching load in Liegnitz was 24 hours, scarcely any of them mathematics, I did at least as much in my first years there as I did later in the most favorable outward circumstances. Then there is \Name{Lavoisier}, the famous chemist: before the Revolution he was a farmer-general in Paris and at the same time one of the chief ornaments of the Academy. If you now give yourself wholly to business for a while so as to learn the work properly, you will be able to turn back to science all the sooner. Farming \NFolio{KB}{75}does seem more favorable to scientific studies, but financial business does not rule them out either. This year I myself have perhaps done even less mathematics than you. I have not yet found anything new to work on, so to be doing something at least I will write a review of the papers edited by \Name{Jacobi} and dedicated to the King. \(\ldots\) --- I kept hoping to see you here soon, for I imagine business is bound to bring you here before long. If it does not, do come of your own accord, and quite soon. Best greetings from my family to you and yours. Yours with warm affection,

\Right{E. \Name{Kummer}.}
\Letter{L2-15}{\Sp{Breslau}, April 2, 1847.}{Breslau, April 2, 1847}
My dear friend!

Go back for a moment to the complex numbers and units, where \(\lambda\), \(\alpha\), etc. are all familiar symbols. And for now take the following theorem as proved:

I. ``If a unit \(E(\alpha)\) has the form \(E(\alpha)=c+\lambda f(\alpha)\) (\(c\) a real integer), then \(E(\alpha)\) is a \(\lambda\)th power of another unit.''

The converse goes entirely without saying, but this theorem too is very easy to prove for \(\lambda=5\) and \(\lambda=7\), and likewise wherever one knows the fundamental units. So far I have no general proof.

II. \Sp{Let \(\lambda\) further be a prime for which the number of all non-equivalent forms} (or, as I see it, of non-equivalent ideal complex numbers) \Sp{is not divisible by \(\lambda\) itself.} Clearly this again holds for \(\lambda=5\) and \(\lambda=7\), and for infinitely many primes \(\lambda\); I do not know whether it holds for all of them. Under this assumption, if \((f(\alpha))^{\lambda}\) is an \Sp{actual} complex number, then \(f(\alpha)\) itself will always be an \Sp{actual} complex number too; for the power to which the ideal number must be raised to make it actual always has a factor in common with the number of non-equivalent forms.

For all primes \(\lambda\) satisfying these two conditions I and II, I can now give the following complete proof that the equation \(x^{\lambda}-y^{\lambda}=z^{\lambda}\) is impossible.

\NFolio{KB}{76}First I prove that if \(x^{\lambda}-y^{\lambda}=z^{\lambda}\) is to hold, one of the three numbers must be divisible by \(\lambda\). Suppose \(x\) is not divisible by \(\lambda\). Then \(x^{\lambda}=z^{\lambda}+y^{\lambda}\) gives the following equations:
\[z+y=a^{\lambda}\text{ and }z+\alpha^ry=E(\alpha)f(\alpha)^{\lambda}.\]
I change \(\alpha\) to \(\alpha^{-1}\), which gives
\[z+\alpha^{-r}y=E(\alpha^{-1})f(\alpha^{-1})^{\lambda}.\]
But
\[E(\alpha^{-1})=\pm\alpha^{\varkappa}E(\alpha),\text{ so }z+\alpha^{-r}y=\pm\alpha^{\varkappa}E(\alpha)f(\alpha^{-1})^{\lambda},\]
so eliminating \(E(\alpha)\) gives
\[\pm\alpha^{\varkappa}(z+\alpha^ry)f(\alpha^{-1})^{\lambda}=(z+\alpha^{-r}y)f(\alpha)^{\lambda}.\]
Taking this as a congruence \(\mon{\lambda}\), we have \(f(\alpha)^{\lambda}\equiv c \mon{\lambda}\), and likewise \(f(\alpha^{-1})^{\lambda}\equiv c \mon{\lambda}\), so, since \(c\) is not divisible by \(\lambda\),
\[\pm\alpha^{\varkappa}(z+\alpha^ry)\equiv z+\alpha^{-r}y \mon{\lambda},\]
or
\[0\equiv z+\alpha^{-r}y\mp\alpha^{\varkappa}z\mp\alpha^{\varkappa+r}y \mon{\lambda}.\]
This congruence cannot hold unless one of the numbers \(z\) or \(y\) is divisible by \(\lambda\). q. e. d. Let \(z\), then, be the number divisible by \(\lambda\).

Instead of the equation \(x^{\lambda}-y^{\lambda}=z^{\lambda}\), where \(z\) is divisible by \(\lambda\), I treat the more general equation for complex numbers:
\[\EqKey{en-eq-1908-1}u^{\lambda}-v^{\lambda}=E(\alpha)(1-\alpha)^{m\lambda}w^{\lambda}\quad(E(\alpha)\text{ a unit}),\tag*{1)}\]
where \(u\), \(v\), \(w\) are complex numbers, \(w\) contains no further factor \(1-\alpha\), and the only assumption I make about \(u\) and \(v\) is that they can be put in the following form:
\[\EqKey{en-eq-1908-2}u=c+(1-\alpha)^{m\lambda-\lambda+1}\cdot\Phi(\alpha);\quad v=c+(1-\alpha)^{m\lambda-\lambda+1}\cdot\Psi(\alpha).\quad(c\text{ real}).\tag*{2)}\]

I now decompose \(u^{\lambda}-v^{\lambda}\) into its \(\lambda\) complex factors, \(u-v\), \(u-\alpha v\), \(u-\alpha^2v\), etc. These factors have no factor in common with one another except \(1-\alpha\). They all have that factor, each just once except for one that has it all the remaining times, and by hypothesis (see 2)) that one is \(u-v\). Thus
\[u-v=e(\alpha)(1-\alpha)^{m\lambda-\lambda+1}\cdot w_1^{\lambda}\tag*{3)}\]
and
\[\EqKey{en-eq-1909-4}u-\alpha^rv=e_r(\alpha)(1-\alpha^r)t_r^{\lambda},\tag*{4)}\]
where \(e(\alpha)\) and \(e_r(\alpha)\) are units, and \(w_1\) and \(t_r\) are complex numbers.

(The theorem ``if a power of a complex number is decomposed into relatively prime factors, then those factors must \NFolio{KB}{77}themselves be such powers, multiplied by units'' follows clearly from my earlier investigations. I should also point out that since \(w_1^{\lambda}\) and \(t_r^{\lambda}\) are actual complex numbers, \(w_1\) and \(t_r\) themselves must be so too, by the assumption above.)

I substitute the values of \(u\) and \(v\) from 2) into 4), and on dividing by \(1-\alpha^r\) we have
\[\EqKey{en-eq-1911-5}c+(1-\alpha)^{m\lambda-\lambda}\cdot\left(\frac{1-\alpha}{1-\alpha^r}\right)(\Phi(\alpha)-\alpha^r\Psi(\alpha))=e_r(\alpha)t_r^{\lambda}.\tag*{5)}\]

I make this into a congruence modulo \(\lambda\) and note that \((1-\alpha)^{m\lambda-\lambda}\) is divisible by \(\lambda\) \Sp{if} \(m>1\), as we are assuming here. Thus
\[c\equiv e_r(\alpha)t_r^{\lambda} \mon{\lambda}.\]
But the \(\lambda\)th power of a complex number is always congruent to a real number, so \(t_r^{\lambda}\equiv b \mon{\lambda}\) and hence
\[c\equiv e_r(\alpha)b \mon{\lambda}.\]
And since \(e_r(\alpha)\) is congruent to a real number modulo \(\lambda\), it follows from the theorem assumed above that \(e_r(\alpha)\) is equal to a \(\lambda\)th power of another unit. Hence \(e_r(\alpha)t_r^{\lambda}\) is equal to a \(\lambda\)th power, namely \(u_1^{\lambda}\).

Substituting this in equation \Go{en-eq-1909-4}{(4)} gives
\[u-\alpha^rv=(1-\alpha^r)u_1^{\lambda}.\tag*{6)}\]
Likewise, for any other value of \(r\), which I call \(s\), we have
\[u-\alpha^sv=(1-\alpha^s)v_1^{\lambda}.\tag*{7)}\]
If we now take equation 3) as well,
\[u-v=e(\alpha)(1-\alpha)^{m\lambda-\lambda+1}\cdot w_1^{\lambda},\tag*{3)}\]
and eliminate \(u\) and \(v\) from these equations, we get
\[u_1^{\lambda}-v_1^{\lambda}=\frac{(\alpha^r-\alpha^s)e(\alpha)(1-\alpha)^{m\lambda-\lambda+1}\cdot w_1^{\lambda}}{(1-\alpha^r)(1-\alpha^s)},\]
and on setting
\[\frac{(\alpha^r-\alpha^s)(1-\alpha)}{(1-\alpha^r)(1-\alpha^s)}e(\alpha)=E_1(\alpha)\]
we have
\[\EqKey{en-eq-1913-8}u_1^{\lambda}-v_1^{\lambda}=E_1(\alpha)(1-\alpha)^{(m-1)\lambda}\cdot w_1^{\lambda}.\tag*{8)}\]
This equation 8) is now the same as 1), only with \(m-1\) in place of \(m\). But to show that we can make the same transformation again with this equation, we still have to prove that the \NFolio{KB}{78}conditions \Go{en-eq-1908-2}{(2)} imposed on \(u\) and \(v\) hold in the same way for \(u_1\) and \(v_1\), or that
\[u_1=c_1+(1-\alpha)^{(m-2)\lambda+1}\Phi_1(\alpha),\quad v_1=c_1+(1-\alpha)^{(m-2)\lambda+1}\Psi_1(\alpha).\]
For this purpose I use equation \Go{en-eq-1911-5}{(5)}, in which, as shown above, we are to set \(e_r(\alpha)t_r^{\lambda}=u_1^{\lambda}\); it then gives
\[\EqKey{en-eq-1913-9}c\equiv u_1^{\lambda} \mon{(1-\alpha)^{(m-1)\lambda}}.\tag*{9)}\]

I also set
\[u_1=a+(1-\alpha)\Theta\]
(where \(a\) is real and \(\Theta\) is complex; any complex number can be put in this form). Then
\[u_1^{\lambda}=a^{\lambda}+\lambda(1-\alpha)a^{\lambda-1}\Theta+\lambda\left(\frac{\lambda-1}{2}\right)(1-\alpha)^2a^{\lambda-2}\Theta^2+\cdots+(1-\alpha)^{\lambda}\Theta^{\lambda},\tag*{10)}\]
and since
\[\lambda=(1-\alpha)^{\lambda-1}e(\alpha),\]
it follows that
\[\EqKey{en-eq-1914-11}u_1^{\lambda}\equiv a^{\lambda} \mon{(1-\alpha)^{\lambda}}.\tag*{11)}\]

It now follows from \Go{en-eq-1913-9}{(9)} and \Go{en-eq-1914-11}{(11)} that
\[c\equiv a^{\lambda} \mon{(1-\alpha)^{\lambda}},\]
and from this that
\[c\equiv a^{\lambda} \mon{\lambda^2}.\]
(I think this inference will be clear to you.)

But if \(c\equiv a^{\lambda} \mon{\lambda^2}\), we also have \(c\equiv c_1^{\lambda} \mon{\lambda^n}\), where \(n\) can be as large as we please, and so also
\[c\equiv c_1^{\lambda} \mon{(1-\alpha)^{(m-1)\lambda}}.\]

Combining this congruence with 9 gives
\[u_1^{\lambda}\equiv c_1^{\lambda}, \mon{(1-\alpha)^{(m-1)\lambda}}.\]
It follows that each of the \(\lambda\) factors of \(u_1^{\lambda}-c_1^{\lambda}\) must contain a factor \(1-\alpha\). Only one of these factors, which we can plainly take to be \(u_1-c_1\), must contain the excess, and so it contains \(((m-1)\lambda-\lambda+1)\) times the factor \(1-\alpha\). Thus
\[u_1=c_1+(1-\alpha)^{(m-2)\lambda+1}\Phi_1(\alpha).\]
Now what has been proved for \(u_1\) plainly holds for \(v_1\) as well, so we also have
\[v_1=c_1+(1-\alpha)^{(m-2)\lambda+1}\Psi_1(\alpha).\]

\NFolio{KB}{79}So from equation \Go{en-eq-1908-1}{(1)} with its conditions on \(u\) and \(v\) we get an equation \Go{en-eq-1913-8}{(8)} of the same kind, in which \(m\) has decreased by one, with the corresponding conditions on \(u_1\) and \(v_1\). From this in turn we get a new equation with its conditions, and so on until we finally reach the value \(m=1\), or the equation
\[u^{\lambda}-v^{\lambda}=E_{m-1}(\alpha)(1-\alpha)^{\lambda}w^{\lambda},\]
where \(w\) contains no factor \(1-\alpha\). \Sp{But this equation is impossible, because if \(u^{\lambda}-v^{\lambda}\) is divisible by \(1-\alpha\) at all, it must contain this factor at least \(\lambda+1\) times.}

Finally, I prove this as follows: if one of the \(\lambda\) factors of \(u^{\lambda}-v^{\lambda}\), namely \(u-v\), \(u-\alpha v\), \(u-\alpha^2v\), etc., is divisible by \(1-\alpha\), then all of them are. Thus
\[u-v=(1-\alpha)\Theta,\quad u-\alpha v=(1-\alpha)\Theta_1,\quad u-\alpha^2v=(1-\alpha)\Theta_2\quad\text{etc.}\]
But from \(u=v+(1-\alpha)\Theta\) it follows that
\[\begin{gathered}u^{\lambda}=v^{\lambda}+\lambda(1-\alpha)v^{\lambda-1}\Theta+\lambda\left(\frac{\lambda-1}{2}\right)(1-\alpha)^2v^{\lambda-2}\Theta^2+\cdots\\ +\lambda(1-\alpha)^{\lambda-1}v\Theta^{\lambda-1}+(1-\alpha)^{\lambda}\Theta^{\lambda}.\end{gathered}\]
Reducing this modulo \((1-\alpha)^{\lambda+1}\) gives
\[\begin{gathered}u^{\lambda}\equiv v^{\lambda}+\lambda(1-\alpha)v^{\lambda-1}\Theta+(1-\alpha)^{\lambda}\Theta^{\lambda};\\ u^{\lambda}-v^{\lambda}\equiv(1-\alpha)^{\lambda}\left\{\frac{(1-\alpha)(1-\alpha^2)(1-\alpha^3)\ldots(1-\alpha^{\lambda-1})}{(1-\alpha)(1-\alpha)(1-\alpha)\ldots(1-\alpha)}v^{\lambda-1}\Theta+\Theta^{\lambda}\right\} \mon{(1-\alpha)^{\lambda+1}}.\end{gathered}\]
Now consider the expression in braces once more, modulo \(1-\alpha\), and we find that it is divisible by that modulus. Indeed,
\[\frac{(1-\alpha)(1-\alpha^2)(1-\alpha^3)\ldots(1-\alpha^{\lambda-1})}{(1-\alpha)(1-\alpha)(1-\alpha)\ldots(1-\alpha)}\equiv 1\cdot 2\cdot 3\cdots(\lambda-1) \mon{(1-\alpha)},\]
so by \Name{Wilson}'s theorem it is congruent to \(-1\). Furthermore, \(\Theta\equiv b \mon{(1-\alpha)}\) and \(v\equiv c \mon{(1-\alpha)}\), so the expression in braces is, as is easy to see, divisible by \(1-\alpha\), and hence \(u^{\lambda}-v^{\lambda}\) is divisible by \((1-\alpha)^{\lambda+1}\).

The equation
\[u^{\lambda}-v^{\lambda}=E(\alpha)(1-\alpha)^{\lambda}w^{\lambda},\]
in which \(w\) is not divisible by \(1-\alpha\), cannot hold, then; nor, therefore, can the equation
\[u^{\lambda}-v^{\lambda}=E(\alpha)(1-\alpha)^{m\lambda}w^{\lambda}\]
\NFolio{KB}{80}if
\[u=c+(1-\alpha)^{m\lambda-\lambda+1}\cdot\Phi\text{ and }v=c+(1-\alpha)^{m\lambda-\lambda+1}\cdot\Psi,\]
and so neither can the equation that is a special case of it,
\[x^{\lambda}-y^{\lambda}=z^{\lambda},\]
where \(z\) is divisible by \(\lambda\). q. e. d.

\ShortRule
If you want to do me a favor, read this proof through, but be as distrustful as you can and set out to find a mistake, something that will not stand up, somewhere. I myself think it is proved as securely as any theorem in number theory. \(\ldots\)

The proof above of \(x^{\lambda}+y^{\lambda}=z^{\lambda}\) is only three days old: it was only after finishing the review that it occurred to me to take up this old equation once again, and this time I soon found the right path. Let me repeat my admonitions about punctuality, with the remark that I really care much more about hearing from you than about getting the review itself, which can surely wait a few more days before it is sent to Jena.

Remember me to your parents, and greet \Name{Aulich} for me.

\Right{Yours,}
\Right{E. \Name{Kummer}.}
\Letter{L2-16}{\Sp{Breslau}, May 17, 1847.}{Breslau, May 17, 1847}
My dear friend!

\(\ldots\) Now a little more about assumption II, concerning the number of forms, and assumption I, concerning units that are \(\lambda\)th powers. Since you left here I think I have gained another important insight into the matter, contained in the following theorem, which I have \Sp{not fully} proved yet:

``For every prime \(\lambda\) that occurs as a factor of one of the first \(\frac{\lambda-3}{2}\) \Name{Bernoulli} numbers, the number of forms is divisible by \(\lambda\).''

But I have proved the following theorem in full:

``If \(f(\alpha)\) is an \Sp{ideal} complex number and \(f(\alpha)\) is not equivalent to \(f(\alpha^{-1})\), but instead \(f(\alpha)\varphi(\alpha)\) is equivalent to \(f(\alpha^{-1})\), where \(\varphi(\alpha)\) is \Sp{ideal}, then the \(\lambda\)th power of \(\varphi(\alpha)\), that is, \(\varphi(\alpha)^{\lambda}\), can become an actual \NFolio{KB}{81}complex number only if \(\lambda\) is a prime that occurs as a factor of one of the first \(\frac{\lambda-3}{2}\) \Name{Bernoulli} numbers.''

If the first of these two theorems should turn out to be true, as it indeed is in the special case covered by the second theorem, then the identity of assumption I with assumption II would be proved, and at the same time we would know for which primes my proof is valid.

\Right{Yours,}
\Right{E. \Name{Kummer}.}
\Letter{L2-17}{\Sp{Breslau}, February 25, 1848.}{Breslau, February 25, 1848}
My dear friend!

If you could come and visit me again soon, I could treat you, besides our usual friendly conversation, to some fine and interesting mathematics. For I have found the value of
\[\left(\frac{e(\alpha^{\gamma^i})}{f(\alpha)}\right),\text{ where }e(\alpha)=\sqrt{\frac{(1-\alpha^{\gamma})(1-\alpha^{-\gamma})}{(1-\alpha)(1-\alpha^{-1})}}\text{ and }Nf(\alpha)=p\text{ holds}\]
in general and \Sp{proved} it. Indeed, I have not only proved it but found it by a genetic method. The value is as follows:

If we set
\[\left(\frac{e(\alpha^{\gamma^i})}{f(\alpha)}\right)\equiv e(\alpha^{\gamma^i})^{\frac{p-1}{\lambda}}\equiv\alpha^{\varkappa},\]
then \(\Mod{\lambda}\) we have
\[\varkappa\equiv\frac{\gamma^{2i}(\gamma^2-1)B_1m_{\lambda-3}}{2\cdot s^2\cdot h}-\frac{\gamma^{4i}(\gamma^4-1)B_2m_{\lambda-5}}{4\cdot s^2\cdot h}+\cdots+\frac{(-1)^{\frac{\lambda-1}{2}}\gamma^{(\lambda-3)i}(\gamma^{\lambda-3}-1)B_{\frac{\lambda-3}{2}}m_2}{(\lambda-3)s^2\cdot h},\]
where \(B_1\), \(B_2\), \(\ldots\) \(B_{\frac{\lambda-3}{2}}\) are the \Name{Bernoulli} numbers, \(h\) is the exponent of the power to which \(f(\alpha)\) must be raised to become actual, and
\[\begin{aligned}f(\alpha)^h&=c+c_1\alpha+c_2\alpha^2+\cdots+c_{\lambda-1}\alpha^{\lambda-1}\\ s&=c+c_1+c_2+\cdots+c_{\lambda-1}\\ m_{2\varkappa}&=K_1+2^{2\varkappa}K_2+3^{2\varkappa}K_3+\cdots+(\lambda-1)^{2\varkappa}K_{\lambda-1}\\ K_r&=rcc_r+(r+1)c_1c_{r+1}+\cdots+(r+\lambda-1)c_{\lambda-1}c_{r+\lambda-1}\end{aligned},\]
or
\[m_{2\varkappa}=\sum\limits_{0}^{\lambda-1}{}_{r}\sum\limits_{0}^{\lambda-1}{}_{t}r^{2\varkappa}(r+t)c_tc_{r+t}.\]

\(\gamma\) is a primitive root modulo \(\lambda\). \NFolio{KB}{82}\(\varkappa\) is of the \Sp{second} degree in the coefficients of \(f(\alpha)^h\). We can also express \(\varkappa\) in terms of the coefficients of \(\psi_1(\alpha)\), \(\psi_2(\alpha)\), etc., where \(\psi_r(\alpha)=\frac{(\alpha,x)(\alpha^r,x)}{(\alpha^{r+1},x)}\), and do so as a \Sp{linear} function of them. But I prefer the expression in terms of the coefficients of \(f(\alpha)^h\).

Now that I have captured this not unimportant point and brought it under the dominion of science, you can imagine that I am trying to press on from here against my chief enemy, the simple law of reciprocity. Nor do I lack the courage for it, since my successes so far have made me bolder, and I know that even now my understanding of the subject grows deeper every day.

\(\ldots\) Take care, give my regards to your fiancée and all your family, and do come very soon to see your friend,

\Right{E. \Name{Kummer}.}
\Letter{L2-18}{\Sp{Breslau}, May 5, 1848.}{Breslau, May 5, 1848}
\(\ldots\) Can you imagine that in the past eight days I have twice tried my hand as a public speaker? I made my first appearance at a meeting of our electoral district and spoke about the qualities of a good elector, which went over very well. I was then unanimously elected to chair the next meeting. At that first meeting I had also reconnoitered my ground and found that the Democratic Club had things entirely its own way, and solely through people of no consequence who wanted to put themselves forward as electors. They flattered the workers to get ahead, cast suspicion on the officials, and used all the usual tricks. So I decided to displace at least one of these people myself, and at the second meeting I gave a second speech, directed chiefly to the workers. Though I used precisely the opposite means to those of the Democrats, showing the workers what they had really gained since March 18 and trying to inspire confidence in the present government, I succeeded completely all the same. The Democrats did hold another meeting on Sunday, where they tried to displace me, but they did not succeed, as you will have seen from the list of electors. It is true that, apart from me and two local citizens, only members \NFolio{KB}{83}of the Democratic Club were elected for Berlin and Frankfurt; in fact, the Democrats won here across the board. I myself am not at all prejudiced against Democrats as such. So long as they are sincere for now about consolidating a thoroughly liberal constitutional monarchy and do not take the field against kingship or try to undermine it in secret, I prefer the Democrats at bottom to the philistine citizens, who took almost no part at all in the elections for Frankfurt, because they had little or no interest in them. What I require of a deputy to Berlin is 1. genuine love of country, 2. insight and intelligence, 3. firmness of character. I make no more specific demands, because we must take the candidates who are left as the ballots narrow the field and then narrow it again. We will be fortunate if in the end we can choose the better of two good candidates, but it may turn out that in the end we still have to choose the lesser of two evils. For a deputy to Frankfurt the requirements would be the same, except that his love of country should have its main root in a united Germany rather than in Prussia, and that his insight, too, should extend more to broader concerns. --- I am very proud of my dignity as an elector, as you can see from the fact that in Fürstenstein, where we were on Wednesday, I entered myself in the register as E. \Name{Kummer}, \Sp{Elector}, my wife as \Sp{Electress}, the cousin as \Sp{Primary Voter}, and \Name{Louise Cauer} as Elective Affinity. I really am glad I succeeded, though, especially because it was only genuine patriotism that could make me overcome my shyness and get up to speak before so mixed a gathering. As soon as I have done my duty as a citizen, that is, right after the elections to the Frankfurt Assembly, I will turn back at once to my mathematical work with all my energy, because then I will have nothing more to do in politics for the time being. When you come to see me next week, which I am very much looking forward to, I will tell you more about the elections here and also show you the draft of my first speech; the second I gave almost entirely extemporaneously, having thought it out only in broad outline. Farewell, \(\ldots\) and accept \(\ldots\) the warmest greetings from my family

Your friend who loves you dearly

\Right{E. \Name{Kummer}.}
\NFolio{KB}{84}\Letter{L2-19}{\Sp{Breslau}, September 17, 1849.}{Breslau, September 17, 1849}
\(\ldots\) The prize question set by the Paris Academy reads: Trouver pour un exposant entier \Sp{quelconque} \(n\) les solutions en nombres entiers et inégaux de l'équation \(x^n+y^n=z^n\), ou prouver qu'elle n'en a pas.\Qm{14}\Qt{14}{``Find, for an \Sp{arbitrary} integer exponent \(n\), the solutions in unequal integers of the equation \(x^n+y^n=z^n\), or prove that it has none.''} So it asks for something I cannot do and that probably no one but me will manage, since I am, after all, the one who has made the most progress on it so far. Still, I will make a few more attempts, and for that I will have to look more deeply into the complex numbers in the case where my \(\lambda\) occurs as a factor in the numerator of one of the first \Name{Bernoulli} numbers. \(\ldots\)

\Letter{L2-20}{\Sp{Breslau}, December 28, 1849.}{Breslau, December 28, 1849}
My dear friend!

1. If \(\lambda\) is not an exceptional number like 37, then both assumptions I and II always hold. 2. If \(\lambda\) is an exceptional number like 37, then the class number, specifically its first factor, is always divisible by \(\lambda\). Assumption I may or may not hold; I have not yet got to the bottom of that. For \(\lambda=37\) I have calculated that assumption I does not hold, because there really is a unit in this case that is congruent to the integer \(c\), \(\Mon{\lambda}\), without being the \(\lambda\)th power of another unit. 3. For the exceptional numbers the expression \(\frac{D}{\Delta}\) is not necessarily divisible by \(\lambda\). In fact, I am trying to prove that this second factor of the number of forms is \Sp{never} divisible by \(\lambda\), and so is not divisible by it for any of the known exceptional numbers either.

When you write to me, ``Do you not also suspect that it is precisely for all numbers \(\lambda\) that your assumption I holds, and that therefore \(\frac{D}{\Delta}\) is nowhere divisible by \(\lambda\) either?'' you are making a serious mistake, for this much is rock solid: If assumption I holds for an exceptional number \(\lambda\), then \(\frac{D}{\Delta}\) is always divisible by \(\lambda\) as well. If the \(n\)th \Name{Bernoulli} number, with \(n<\frac{\lambda-1}{2}\), is divisible by \(\lambda\), and \(\gamma\) is a primitive root modulo \(\lambda\), then we always have
\[e(\alpha)e(\alpha^{\gamma})^{\gamma^{-2n}}e(\alpha^{\gamma^2})^{\gamma^{-4n}}\ldots e(\alpha^{\gamma^{\mu-1}})^{\gamma^{-2(\mu-1)n}}\equiv c, \Mon{\lambda},\quad\left(\mu=\frac{\lambda-1}{2}\right).\]
\NFolio{KB}{85}But if we had
\[e(\alpha)e(\alpha^{\gamma})^{\gamma^{-2n}}\ldots e(\alpha^{\gamma^{\mu-1}})^{\gamma^{-2(\mu-1)n}}=E(\alpha)^{\lambda},\]
then \(\frac{D}{\Delta}\) would be divisible by \(\lambda\).

So the conclusions you draw from this mistaken view fall away of their own accord. I mean instead to base the proof of \Name{Fermat}'s theorem on the following:

1. On the theorem, still to be proved, that for the exceptional numbers \(\lambda\) there are always units congruent to integers for the modulus \(\lambda\) without being \(\lambda\)th powers of other units, or, what amounts to the same thing, that in these cases \(\frac{D}{\Delta}\) is never divisible by \(\lambda\).

2. That for these exceptional numbers \(\lambda\), however, there is never a unit congruent to an integer for the modulus \(\lambda^2\) without being the \(\lambda\)th power of another unit.

If there are several numbers \(n\), \(n'\), \(n''\) that are \(<\frac{\lambda-1}{2}\) and for which \(B_n\equiv 0\), \(B_{n'}\equiv 0\), \(B_{n''}\equiv 0\) all hold \(\mon{\lambda}\), then on setting
\[m(\beta)=1+\gamma^{-2n}\beta+\gamma^{-4n}\beta^2+\cdots+\gamma^{-2(\mu-1)n}\beta^{\mu-1}\]
and similarly
\[m'(\beta)=1+\gamma^{-2n'}\beta+\gamma^{-4n'}\beta^2+\cdots+\gamma^{-2(\mu-1)n'}\beta^{\mu-1},\]
and likewise
\[m''(\beta)=1+\gamma^{-2n''}\beta+\cdots,\]
I can easily prove that
\[e(\alpha)^{r\cdot m(\beta)}\cdot e(\alpha)^{r'\cdot m'(\beta)}\cdot e(\alpha)^{r''\cdot m''(\beta)}\cdots\equiv c \Mon{\lambda}\text{ always holds},\]
where \(r\), \(r'\), \(r''\) are arbitrary integers. But the unit
\[e(\alpha)^{r\cdot m(\beta)}\cdot e(\alpha)^{r'\cdot m'(\beta)}\cdot e(\alpha)^{r''\cdot m''(\beta)}\cdots\]
can never be the \(\lambda\)th power of another unit unless \(e(\alpha)^{r\cdot m(\beta)}\), \(e(\alpha)^{r'\cdot m'(\beta)}\), \(e(\alpha)^{r''\cdot m''(\beta)}\) are each, on their own, equal to \(\lambda\)th powers of units. (A very important theorem that removes a great difficulty!)

I think this will give you the clarification you need on the questions you asked me. Apart from this, I have a great deal more I could tell you, but I do not know where to begin. I have finished my investigation of the logarithms of complex numbers, or of those complex numbers to which the logarithms of others are congruent for the modulus \(\lambda\), \NFolio{KB}{86}or \(\lambda^2\), or \(\lambda^3\), etc., and reduced it to the simplest expressions. Here is a theorem on the subject:

Let
\[F(\alpha)=A+A_1(\alpha+\alpha^{-1})+A_2(\alpha^2+\alpha^{-2})+\cdots+A_{\mu}(\alpha^{\mu}+\alpha^{-\mu}),\]
and let also
\[\begin{gathered}\Psi_r(\alpha)=\alpha+\alpha^{-1}+\gamma^{-2r\lambda}(\alpha^{\gamma}+\alpha^{-\gamma})+\gamma^{-4r\lambda}(\alpha^{\gamma^2}+\alpha^{-\gamma^2})+\cdots\\ +\gamma^{-2(\mu-1)r\lambda}(\alpha^{\gamma^{\mu-1}}+\alpha^{-\gamma^{\mu-1}})\end{gathered}\]
(so that in fact \(\Psi_r(\alpha)=(\beta,\alpha)\) when we set \(\beta\) equal to \(\gamma^{-2r\lambda}\)).

Let also
\[\Phi(v)=A+2A_1\cos v+2A_2\cos 2v+\cdots+2A_{\mu}\cos\mu v,\]
where \(v\) is a variable. Then
\[\sum\limits_{0}^{\mu-1}{}_{h}\gamma^{-2r\lambda h}l\left(\frac{F(\alpha^{\gamma^h})}{F(1)}\right)\equiv(-1)^r\Psi_r(\alpha)\frac{d^{2r\lambda}l\left(\frac{\Phi(v)}{\Phi(0)}\right)}{dv^{2r\lambda}} \Mon{\lambda^2}\]
if we set \(v=0\) after differentiation.

For \(r=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\mu-1\) this congruence represents \(\mu-1\) congruences, from which you can also get \(l\left(\frac{F(\alpha)}{F(1)}\right)\) directly if you want it separately.

When \(F(\alpha)=e(\alpha)\) is the cyclotomic unit, we have \(\frac{\Phi(v)}{\Phi(0)}=\frac{\sin\gamma\frac{v}{2}}{\gamma\sin\frac{v}{2}}\), and since the expansion of \(l\left(\frac{\sin\gamma\frac{v}{2}}{\gamma\sin\frac{v}{2}}\right)\) in powers of \(v\) is known, we get at once
\[\sum\limits_{0}^{\mu-1}{}_{h}\gamma^{-2r\lambda h}l\left(\frac{e(\alpha^{\gamma^h})}{e(1)}\right)\equiv(-1)^{r-1}\Psi_r(\alpha)\frac{B_{r\lambda}(\gamma^{2r\lambda}-1)}{2r\lambda}\cdots \Mon{\lambda^2}.\]
Note that \(B_{r\lambda}\) (where \(B_{r\lambda}\) is the \(r\lambda\)th \Name{Bernoulli} number) is always divisible by \(\lambda\) (except for \(\lambda=3\)), and that
\[\frac{B_{r\lambda}}{r\lambda}\equiv\frac{(-1)^{\mu}\cdot 2rB_{r+\mu}}{r+\mu}-\frac{(2r-1)B_r}{r} \Mon{\lambda^2}\quad(r<\mu).\]
If only you could give me a simple proof of this congruence, and one of the congruence
\[\frac{B_r}{r}\equiv\frac{(-1)^{\mu}B_{r+\mu}}{r+\mu}, \Mon{\lambda}.\]
as well. You still owe me your expression for the \Name{Bernoulli} numbers, too!

\NFolio{KB}{87}Do write back very soon about this and about all your observations on the whole matter; since I cannot talk to you in person, I am very glad to write to you about what is on my mind. \(\ldots\) Soon after I get the letter I am expecting from you, I will give you another report on my studies; until then, farewell. Your faithful friend

\Right{E. \Name{Kummer}.}
\Letter{L2-21}{\Sp{Breslau}, January 14, 1850.}{Breslau, January 14, 1850}
Dear friend!

Thank you warmly for what you tell me in today's letter about the theorems on the \Name{Bernoulli} numbers. I should mention that I have already used a kind of proof similar to the one you suggest. But I went much deeper into the matter afterward and saw that this property of the \Name{Bernoulli} numbers is a completely general property of the coefficients in the expansions of functions. Here you have it all in the following theorem.

Theorem: If \(\Phi(v)\) is a function of \(v\) that can be expanded in a series in ascending integer powers of \(\left(2\sin\frac{v}{2}\right)^2\) in such a way that the coefficients of this expansion are rational numbers whose denominators do not contain the prime \(\lambda\) as a factor, and if in addition
\[\Phi(v)=A+\frac{A_1v^2}{1\cdot 2}+\frac{A_2v^4}{1\cdot 2\cdot 3\cdot 4}+\text{ etc.},\]
then
\[\begin{gathered}A_m-(-1)^{\mu}A_{m+\mu}\equiv 0, \Mon{\lambda}\quad\left(\mu=\frac{\lambda-1}{2}\right)\\ A_m-2\cdot(-1)^{\mu}A_{m+\mu}+A_{m+2\mu}\equiv 0, \Mon{\lambda^2}\quad\text{if }m>1\\ A_m-3\cdot(-1)^{\mu}A_{m+\mu}+3A_{m+2\mu}-(-1)^{\mu}A_{m+3\mu}\equiv 0, \Mon{\lambda^3}\quad m>1\end{gathered},\]
and in general
\[\begin{gathered}A_m-\frac{r}{1}(-1)^{\mu}A_{m+\mu}+\frac{r(r-1)}{1\cdot 2}A_{m+2\mu}-(-1)^{\mu}\frac{r(r-1)(r-2)}{1\cdot 2\cdot 3}A_{m+3\mu}+\cdots\\ \pm A_{m+r\mu}\equiv 0, \Mon{\lambda^r}\quad\text{if }2m>r\end{gathered}.\]
This applies directly to the secant coefficients. \NFolio{KB}{88}I apply it to the \Name{Bernoulli} numbers by taking
\[\Phi(v)=\frac{d^2l\left(\frac{\sin\gamma\frac{v}{2}}{\gamma\sin\frac{v}{2}}\right)}{dv^2}\]
(\(\gamma\) a primitive root modulo \(\lambda\)). There are still a number of other things one can do with it.

The congruence for the \Name{Bernoulli} numbers
\[\frac{B_{n\lambda}}{n\lambda}\equiv(-1)^{\mu}\frac{2nB_{n+\mu}}{n+\mu}-\frac{(2n-1)B_n}{n}, \Mon{\lambda^2}\]
comes from repeated use of the congruence
\[\frac{B_n}{n}-2(-1)^{\mu}\frac{B_{n+\mu}}{n+\mu}+\frac{B_{n+2\mu}}{n+2\mu}\equiv 0, \Mon{\lambda^2},\]
which the general theorem gives.

I think the general theorem I sent you is quite a nice little fruit of my investigations. As for the fruit of 3000 francs, though, as far as I can see at present I will probably have to do without it. I do expect to manage to carry the proof of \Name{Fermat}'s theorem further, to include the primes \(\lambda\) for which \(B_n\equiv 0 \mon{\lambda}\) and \(n<\frac{\lambda-1}{2}\), but again the proof will not extend to all these primes \(\lambda\); the exceptions this time will be those for which, in addition, \(B_{n\lambda}\equiv 0 \mon{\lambda^3}\) and \(B_n\equiv 0\), \(n<\frac{\lambda-1}{2}\). Once I have got to the bottom of whether this is so or not, I will drop my greedy plans altogether and go back to working for science alone, particularly on the laws of reciprocity, for which I already have some new ideas.

Farewell, give my regards to your dear wife and to your parents, and go on taking delight in your little boy with all your heart; you know how highly I too prize that kind of love. My family are all well and send warm greetings. Your faithful friend

\Right{E. \Name{Kummer}.}
\NFolio{KB}{89}\Letter{L2-22}{\Sp{Breslau}, December 4, 1851.}{Breslau, December 4, 1851}
Dear friend!

I congratulate you on your birthday and wish you and your whole family all the best, from the bottom of my heart. But besides the usual wishes for health, well-being, and the like, I wish you one thing in particular: time, time for scientific work and time to come and pay your friend \Name{Kummer} a proper visit, for I have not seen you in who knows how long, and it is almost a year since we talked at leisure. Since I last saw you, I have sent off another substantial paper, and I would very much have liked to show it to you first. Only in person can I give you a full account of its contents and of the advances it makes in our knowledge of the laws of reciprocity. Here are the headings of its five sections. The first section determines the symbols \(\left(\frac{\lambda}{f(\alpha)}\right)\), \(\left(\frac{1-\alpha^{\varkappa}}{f(\alpha)}\right)\), \(\left(\frac{\varepsilon(\alpha)}{f(\alpha)}\right)\) in the case where \(f(\alpha)\) is an ideal complex prime of such a kind that \(Nf(\alpha)=p\) is a prime of the form \(n\lambda+1\). This section develops what I outlined in my last communication to the Academy in Berlin. \Sp{The second section} is entitled An Extension of the Theory of Cyclotomy. As you know, the complex numbers generated by cyclotomy all contain only prime factors of the real prime \(p\) of the form \(n\lambda+1\). Here, though, I generate in an entirely analogous way complex numbers that contain only complex prime factors of \(q\), where \(q\) is a prime belonging to some exponent \(t\), \(q^t\equiv 1, \Mon{\lambda}\). In this new method the numbers that correspond to the \(\psi_r(\alpha)\) of cyclotomy have analogous properties and an analogous rule of formation. \Sp{The third section}, drawing on the method developed in the preceding section, determines the symbols \(\left(\frac{\lambda}{f(\alpha)}\right)\), \(\left(\frac{1-\alpha^{\varkappa}}{f(\alpha)}\right)\), \(\left(\frac{E(\alpha)}{f\alpha}\right)\) in the general case where \(f(\alpha)\) is an arbitrary ideal prime factor, though still a prime factor of a prime \(q\) belonging to the exponent \(t\) for the modulus \(\lambda\). This section, like the one before it, is entirely new. \Sp{The fourth section} gives my method, which you know, for expanding and using the logarithms of complex numbers for the modulus \(\lambda\) or \(\lambda^n\).

\NFolio{KB}{90}\Sp{The fifth section} applies the results to the general law of reciprocity by giving a complete solution to one particular problem. If the reciprocity ratio of two complex primes in their \Sp{primary} form (as I define what is primary) is taken as given, find the reciprocity ratio of the same two numbers when they are not primary but are laden with arbitrary units. The result of this problem is very remarkable, and here it is: If \(f(\alpha)\) and \(\varphi(\alpha)\) are two arbitrary complex numbers, and \(f_1(\alpha)\), \(\varphi_1(\alpha)\) are the same numbers in primary form, then
\[\frac{\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)}{\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)}=\frac{\left(\frac{f_1(\alpha)}{\varphi_1(\alpha)}\right)}{\left(\frac{\varphi_1(\alpha)}{f_1(\alpha)}\right)}\cdot\alpha^{\sum},\]
where
\[\begin{gathered}\sum=\frac{d_0^{2}lf(e^{v})}{dv^{2}}\cdot\frac{d_0^{\lambda-2}l\varphi(e^{v})}{dv^{\lambda-2}}-\frac{d_0^{3}lf(e^{v})}{dv^{3}}\cdot\frac{d_0^{\lambda-3}l\varphi(e^{v})}{dv^{\lambda-3}}+\frac{d_0^{4}lf(e^{v})}{dv^{4}}\cdot\frac{d_0^{\lambda-4}l\varphi(e^{v})}{dv^{\lambda-4}}\\ -\cdots-\frac{d_0^{\lambda-2}lf(e^{v})}{dv^{\lambda-2}}\cdot\frac{d_0^{2}l\varphi(e^{v})}{dv^{2}},\end{gathered}\]
with the derivatives taken at the value \(v=0\).

NB. If \(f(\alpha)\) or \(\varphi(\alpha)\) is ideal, take \(\sqrt[H]{(f(\alpha)^H)}\) in its place, where \(f(\alpha)^H\) is actual. The same applies in the derivatives \(\frac{d_0^{\varkappa}lf(e^{v})}{dv^{\varkappa}}\) etc.

If the law of reciprocity I found is correct, according to which \(\left(\frac{f_1(\alpha)}{\varphi_1(\alpha)}\right)=\left(\frac{\varphi_1(\alpha)}{f_1(\alpha)}\right)\), then in general, for arbitrary complex primes that are not primary,
\[\left(\frac{f(\alpha)}{\varphi(\alpha)}\right)=\left(\frac{\varphi(\alpha)}{f(\alpha)}\right)\cdot\alpha^{\sum}.\]

I suspect that this agrees with \Name{Eisenstein}'s result in vol. 39 of \Name{Crelle}'s Journal, where, however, it is presented neither in its simplest nor in its best form, and so confusedly that it is hard to make out the agreement. If that is true, then \Name{Eisenstein} really could have found my simple law of reciprocity by his method, if he had gone about it more skillfully and known a little more about how units affect complex numbers. But the conditions he gives for simple reciprocity to hold between two numbers, though not wrong, cannot be met.

\NFolio{KB}{91}A draft of the whole paper will be laid before you as soon as you come to see me. For now, just the news that yesterday I received a large letter with a black seal, out of which unfolded a letter with a broad black mourning border, along with a diploma. The mourning was for the late \Name{Ernest Augustus} of Hanover; the diploma, signed by \Name{Gauss}, appoints me a corresponding member of the Göttingen Academy. Farewell, give my regards to your dear wife and come and see your friend soon

\Right{E. \Name{Kummer}.}
\Letter{L2-23}{\Sp{Breslau}, January 2, 1852.}{Breslau, January 2, 1852}
Dearest friend!

I am very grateful for your interesting mathematical communications. Had they reached me half a year earlier, they would have helped me shorten and improve by no small amount the new version of my theory of complex numbers that is to appear in \Name{Liouville}. I am especially eager, though, to see the proof you promised that in \(x^{\lambda}+y^{\lambda}=z^{\lambda}\) one of the numbers \(x\), \(y\), \(z\) must be divisible by \(\lambda\). There is as yet no general proof of this theorem. My assumption that \(\lambda\) is not an exceptional number, that is, that \(B_n\) is not \(\equiv 0 \Mon{\lambda}\) for any of the values \(n=1,\penalty300 2,\penalty300 3,\penalty300 \ldots\frac{\lambda-3}{2}\), has already been reduced by \Name{Cauchy} to the requirement that the sum \(1^{\lambda-4}+2^{\lambda-4}+\cdots+\left(\frac{\lambda-1}{2}\right)^{\lambda-4}\) not be divisible by \(\lambda\). This amounts to requiring only that \(B_{\frac{\lambda-3}{2}}\) not be \(\equiv 0 \Mon{\lambda}\); but it does not work without that assumption. I later narrowed the assumption still further: as long as the two \Name{Bernoulli} numbers \(B_{\frac{\lambda-3}{2}}\) and \(B_{\frac{\lambda-5}{2}}\) are not both divisible by \(\lambda\) at the same time, one of the numbers \(x\), \(y\), \(z\) must be divisible by \(\lambda\). I can add still more conditions, but my method has not yielded a proof without assumptions either, for I cannot prove that \(B_{\frac{\lambda-3}{2}}\) is never divisible by \(\lambda\), nor that there is no number \(\lambda\) for which \(B_{\frac{\lambda-3}{2}}\) and \(B_{\frac{\lambda-5}{2}}\) are both divisible by \(\lambda\) at the same time. \(\ldots\)

Yours with heartfelt affection

\Right{E. \Name{Kummer}.}
\NFolio{KB}{92}\Letter{L2-24}{\Sp{Breslau}, March 12, 1853.}{Breslau, March 12, 1853}
Dearest friend!

I have been reproaching myself all week for not having answered your first letter yet, and now I am doubly ashamed that you have sent a second one after it \(\ldots\) I am as delighted by the progress of your work as if it were my own. It was really clear to me from the outset that ideal primes are not essential to an \Sp{algebraic} investigation, and could at most make it easier and serve as aids. I can only approve, then, of your leaving them out here as inessential, especially since without them you reach your goal more simply. Only when we want to apply the algebraic results we have found to number theory will the ideal primes come fully into their own, for that is their real calling, and they fulfill it so admirably that I do not doubt they will be a lasting acquisition of the mathematical sciences for all time to come. Of course I think the results you have found are right. I have not the slightest reason to doubt them, though they are objectively beyond all doubt only once we have the proofs written out in full before us and have reproduced them step by step in our own minds. Until then we can always think that something might have escaped us, or that some necessary foundation for the whole chain of reasoning might be missing. Finding the simplest form of the roots of the \Name{Abel}ian equations whose coefficients are given irrationalities still looks to me like a great deal of work to carry through completely, especially if you do not happen to find a method here too that avoids ideal numbers, for I myself have no very clear idea of the ideal prime factors of complex numbers formed from the roots of an arbitrary irreducible equation of degree \(n\). That reminds me that I still owe you an answer to a question you asked me earlier, how an ideal prime factor can be \Sp{defined} as a root of an actual complex number. The definition is as simple as can be: If we have an actual complex number \(\Phi(\eta)\), where \(\eta\) is a period of \(t\) terms, and the norm of the number, taken with respect to the periods, is the \(h\)th power of the prime \(q\) \NFolio{KB}{93}belonging to the exponent \(t\), and if the product
\[\Phi(\eta_1)\Phi(\eta_2)\ldots\Phi\left(\eta_{\frac{\lambda-1}{t}-1}\right)\]
(that is, the product of all but one of the factors of the norm) is not divisible by \(q\), then \(\sqrt[h]{\Phi(\eta)}\) is an ideal prime factor of \(q\). \(\ldots\)

Now farewell, come and see me soon, set limits to your mathematical work so that it makes a complete whole and does not take too much work to finish soon, and then work within the limits you have set yourself until you understand everything fully. And what you have understood, write \Sp{out} as soon as possible.

\Right{Yours}
\Right{E. \Name{Kummer}.}
\Letter{L2-25}{\Sp{Breslau}, April 24, 1853.}{Breslau, April 24, 1853}
Dearest friend!

\(\ldots\) I have something sad to report about my own mathematical work: a good long stretch of wasted effort. I set about writing out the proof of the law of reciprocity for \Sp{conjugate} complex primes and was already making the \Sp{fair copy} for \Name{Crelle}'s Journal when I noticed a very small oversight. Looking into it further, I found that the proof is in fact valid \Sp{not for all} primes but only for those for which \(\operatorname{Ind} E_n(\alpha)\) is not congruent to zero, even though my numerical examples, which I made particularly numerous for this purpose, always show the law of reciprocity to be right. Connected with this is also the fact that one of my main results, on which I had been building for the past three months, namely that the second factor of the class number \(\frac{D}{\Delta}\) is never divisible by \(\lambda\), is \Sp{false}, or at least unproved. The very small oversight that brought all this about is simply this: I took units \(E(\alpha,\eta)\) whose norms, taken with respect to the periods, are actually not one but units \(E(\alpha)\), and used them as the basis for the expression \(P\varepsilon(\alpha,\eta)\) I wanted to form, thinking that \(N_{\eta}\varepsilon(\alpha,\eta)=1\). These were the cases where the cyclotomic units in this expression do not \NFolio{KB}{94}give the desired result and where there are always more fundamental units. It is quite true that they really do exist in those cases, but unfortunately it is just as true that, fine units though they are in their own right, they do not have the property we need here, that their norms should already be equal to one when taken with respect to the periods alone. I have gained some understanding, too, through this disappointment, which would have remained hidden from me for a long time yet if I had not set about writing out my results in full. I have also seen from this that my expressions \(P\varepsilon(\alpha,\eta)\), however fine they are, are not enough for an adequate proof of the law of reciprocity. So if I am not to give up altogether on this problem that has occupied me for a long time, I must come up with some fruitful new ideas, and that is something I have no control over. For the time being, then, I will mainly confine my efforts to carrying the theory of complex numbers further, and see whether anything comes out of it that sheds light on the other problem too. \(\ldots\)

\Right{Yours}
\Right{E. \Name{Kummer}.}
\Letter{L2-26}{\Sp{Berlin}, November 29, 1856.}{Berlin, November 29, 1856}
Dearest friend!

\(\ldots\) In your mathematical work you have had a hope disappointed, but you have gained some understanding, and so have made progress after all. Besides, the disappointment concerns only a subordinate point, for as far as I have understood, it does not affect your prospects of finding in the \Name{Abel}ian transcendents the true resolving equations for all degrees, particularly for degree \(5\) in the modular equations of elliptic functions. Before I write to you in more detail about the connection between the units \(e(z)\) and the ambiguous units \(e(w)\), I must tell you I have had a promotion: the Göttingen Academy has moved me up from corresponding to foreign member. You know how I take such things. It makes me a little uneasy at times, because I know that my merits and honors are already in the right proportion without any further promotions, and I worry that this right \NFolio{KB}{95}proportion might be upset by further promotion, or that obligations might come of it that I am not able to meet.

Now for the units. Every unit \(e(z)\), like every actual number \(f(z)\), has the property that \(Ne(z)\equiv c \mon{\lambda}\), where \(c\) is a non-complex integer containing neither \(z\) nor \(\alpha\). Now since \(Ne(z)\) is also \(=E(\alpha)\), so that \(E(\alpha)\equiv c \mon{\lambda}\), \(E(\alpha)\) must be a \(\lambda\)th power of a unit. So \(Ne(z)=\varepsilon(\alpha)^{\lambda}\), and hence \(\frac{e(z)}{\varepsilon(\alpha)}\) is a unit \(e(z)\) whose norm is one. Now, defining the expression as follows gives
\[\begin{gathered}Pe(z)=1+\alpha^re(z)+\alpha^{2r}e(z)e(z_1)+\cdots+\alpha^{(\lambda-1)r}e(z)e(z_1)\cdots e(z_{\lambda-2})\\ e(z)\cdot Pe(z_1)=Pe(z),\text{ so }e(z)=\frac{Pe(z)}{Pe(z_1)}.\end{gathered}\]
I express \(Pe(z)\) in terms of \(w\), and certain factors \(1-\alpha\) then come out of it. Let
\[Pe(z)=\varrho^{\varkappa}F(w);\]
then
\[Pe(z_1)=\varrho^{\varkappa}F(w\alpha),\]
so
\[e(z)=\frac{F(w)}{F(w\alpha)}.\]
From this equation it follows that, once we cancel the factors common to \(F(w)\) and \(F(w\alpha)\) that contain only \(\alpha\), the remaining \(F(w)\) can only be such that \(NF(w)\) contains nothing but \(1-\alpha\) and the factors of \(w^{\lambda}\). I show further that when \(w^{\lambda}\) is just a power of a prime \(f(\alpha)\), \(NF(w)\) does not contain the factor \(f(\alpha)\) if in \(Pe(z)\) the simple unit \(\alpha^r\) is chosen correctly, and second, that \(NF(w)\) cannot be divisible by \(\varrho=1-\alpha\), so that \(F(w)\) is nothing but a unit \(E(w)\), an ambiguous one at that, since
\[e(z)=\frac{E(w)}{E(w\alpha)}.\]
I am working on a similar way of climbing back from every unit \(e(w)\) whose norm is one (or, what comes to the same thing, \(Ne(w)=E(\alpha)^{\lambda}\)) to a unit \(\varepsilon(w)\) such that
\[e(w)=\frac{\varepsilon(w)}{\varepsilon(w\alpha)}.\]
This climb back to more fundamental units will have to go on until we reach a unit \(\varepsilon(w)\) whose norm is a unit \(\varepsilon(\alpha)\) that is not a \(\lambda\)th power. All I still lack \NFolio{KB}{96}for this is a complete proof of the theorem that if \(Ne(w)=1\), then \(e(w)=1+(1-\alpha)\Phi(w)\) must hold. I am quite sure this theorem is right, since I can easily prove that if \(Ne(w)=1\) and we set \(e(w)=1+\Psi(w)\), then the norm must satisfy \(N\Psi(w)\equiv 0 \mon{\lambda}\).

Farewell, dear friend, give my regards to your wife and mother and accept the warmest greetings from my wife.

\Right{Yours}
\Right{E. \Name{Kummer}.}
\Letter{L2-27}{\Sp{Berlin}, December 10, 1856.}{Berlin, December 10, 1856}
Dearest friend!

\(\ldots\) In my mathematical studies I have got to the bottom of a number of things again, and among them I have found that the way I proved the law of reciprocity for \(5\)th power residues from the actual representation of the independent ambiguae \Sp{applies only to the \(5\)th power residues}, not to the higher ones. The reason is that in the general case \(\lambda>5\), if \(w^{\lambda}=D(\alpha)\) contains only a single prime or a power of a single prime, then of the \(\frac{\lambda-1}{2}\) independent ambiguae, \Sp{only} the two obvious ones, namely \(w\) and \(1-w\), do not belong to the principal genus. All the others must belong to the principal genus, since they even have the form
\[f(w)=a+\varrho\Phi(w),\text{ hence }Nf(w)\equiv a^{\lambda} \mon{\lambda},\]
so that the characters are all \(\equiv 0\). I must say, though, that for a full proof of this not exactly welcome fact I still have to put down on paper or write out what is finished in my head, and there might yet be a loophole for other ambiguae that I have missed and that could still turn up when I write it out. I have now tamed that system of \((\lambda-1)+(\lambda-2)+(\lambda-3)+\cdots+2+1\) congruences, though only for the case on which everything here depends for the moment, the one where all these congruences are considered only for the simple modulus \(\varrho\). Things have gone much the same way for me with my investigation as they have for you with \NFolio{KB}{97}yours, but I am no more losing heart over it than you are. I am still firmly convinced that in my present work I have the ingredients for getting to the bottom of the laws of reciprocity, and that if not by the first way, then by another, I will manage to prove the law of reciprocity for \(\lambda=7\), \(11\), \(13\), etc. too by considering the complex numbers \(F(z)\) together with the complex numbers \(f(w)\). All I still need is a full understanding of the ambiguae and the units related to them, so that is what I am steering toward now. \(\ldots\)

\Right{Yours}
\Right{E. \Name{Kummer}.}
\Letter{L2-28}{\Sp{Berlin}, July 6, 1860.}{Berlin, July 6, 1860}
Dear friend!

\(\ldots\) I have \(\ldots\) written out in full and made a clean copy of what I have to present at the Academy next Thursday: \Sp{on atmospheric refraction}. I have treated it very briefly, so it is only meant for the Monatsberichte, where it will fill about one sheet. Unfortunately I cannot give it to you to look over before it goes to press. In three weeks, at the next session of our class of the Academy, I want to present something else, namely on the three kinds of bundles of rays (I will show their models) and the extent to which they actually occur in nature. I do not know whether I have already told you the main theorem, which settles this completely and in a way that is especially easy to visualize. It goes something like this: If a crystal has the wave surface \(W=0\) (which can be \Name{Fresnel}'s, or the ellipsoid of revolution, or any other), imagine this wave surface drawn at any scale around the crystal and properly oriented (so that the axes are in the right position). At any point of the wave surface imagine the infinitesimal \Name{Dupin} conic, the indicatrix, and any two of its \Sp{conjugate diameters}. Then the two planes drawn through the center of the wave surface and through these two conjugate diameters are the focal planes of a bundle of rays that actually exists in the crystal in the direction in question (that is, from the center of the \Name{Dupin} conic toward the center of the wave surface) and can be produced in the crystal by a suitably positioned normal bundle of rays incident on \NFolio{KB}{98}the crystal. In that direction the crystal has no other bundle of rays than one whose focal planes cut these conjugate directions out of the wave surface. If the indicatrix is a hyperbola, there are also imaginary conjugate directions, and so also bundles of rays with imaginary focal planes.

\(\ldots\) With warm greetings from me and my family to you and your wife

\Right{Yours}
\Right{E. \Name{Kummer}.}
\Letter{L2-29}{\Sp{Berlin}, December 2, 1860 (evening).}{Berlin, December 2, 1860}
Dear friend!

The product
\[\begin{gathered}P_{\varkappa}=\sin\frac{2\varkappa\pi}{29}\cdot\sin\frac{2\cdot 5\varkappa\pi}{29}\cdot\sin\frac{2\cdot 11\varkappa\pi}{29}\cdot\sin\frac{2\cdot 12\varkappa\pi}{29}\cdot\sin\frac{2\cdot 15\varkappa\pi}{29}\cdot\sin\frac{2\cdot 16\varkappa\pi}{29}\\ \cdot\sin\frac{2\cdot 23\varkappa\pi}{29}\cdot\sin\frac{2\cdot 27\varkappa\pi}{29}\end{gathered}\]
is always positive for all values of \(\varkappa=1,\penalty300 2,\penalty300 3,\penalty300 \ldots 14\), and hence also for the remaining \(\varkappa=15,16,\ldots 28\). The easiest way to show this is to multiply the numbers \(1\), \(5\), \(11\), \(12\), \(15\), \(16\), \(23\), \(27\) successively by \(1\), \(3\), \(3^2\), \(3^3\) \(\ldots\) instead of by \(1\), \(2\), \(3\), \(4\) \(\ldots\), and drop the multiples of \(29\). This gives:
\[\begin{array}{rrrrrrrrrc}1,&5,&11,&12,&\underline{15},&\underline{16},&\underline{23},&\underline{27},&-\ 4&\text{neg.}\\ 3,&\underline{15},&4,&7,&\underline{16},&\underline{19},&11,&\underline{23},&-\ 4&\text{„}\\ 9,&\underline{16},&12,&\underline{21},&\underline{19},&\underline{28},&4,&11,&-\ 4&\text{„}\\ \underline{27},&\underline{19},&7,&5,&\underline{28},&\underline{26},&12,&4,&-\ 4&\text{„}\\ \underline{23},&\underline{28},&\underline{21},&\underline{15},&\underline{26},&\underline{20},&7,&12,&-\ 6&\text{„}\\ 11,&\underline{26},&5,&\underline{16},&\underline{20},&2,&\underline{21},&7,&-\ 4&\text{„}\\ 4,&\underline{20},&\underline{15},&\underline{19},&2,&6,&5,&\underline{21},&-\ 4&\text{„}\\ 12,&2,&\underline{16},&\underline{28},&6,&\underline{18},&\underline{15},&5,&-\ 4&\text{„}\\ 7,&6,&\underline{19},&\underline{26},&\underline{18},&\underline{25},&\underline{16},&\underline{15},&-\ 6&\text{„}\\ \underline{21},&\underline{18},&\underline{28},&\underline{20},&\underline{25},&\underline{17},&\underline{19},&\underline{16},&-\ 8&\text{„}\\ 5,&\underline{25},&\underline{26},&2,&\underline{17},&\underline{22},&\underline{28},&\underline{19},&-\ 6&\text{„}\\ \underline{15},&\underline{17},&\underline{20},&6,&\underline{22},&8,&\underline{26},&\underline{28},&-\ 6&\text{„}\\ \underline{16},&\underline{22},&2,&\underline{18},&8,&\underline{24},&\underline{20},&\underline{26},&-\ 6&\text{„}\\ \underline{19},&8,&6,&\underline{25},&\underline{24},&14,&2,&\underline{20},&-\ 4&\text{„}\end{array}\]
\NFolio{KB}{99}Numbers greater than \(\frac{29}{2}\) give negative sines, the rest positive ones, and the number of negative ones, which are underlined, is always even.

Perhaps you have long since found for yourself that the condition that cyclotomic units, if they are to be squares of units, must always be positive for all their conjugates gives nothing beyond what we both know: if we put
\[\varepsilon(\alpha)^2=e(\alpha)^{m(\beta)}=e(\alpha)^me(\alpha^{\gamma})^{m_1}\ldots e(\alpha^{\gamma^{\mu-1}})^{m_{\mu-1}},\]
where \(e(\alpha)\) is the cyclotomic unit and \(\beta\) is \Sp{some} root of the equation \(\beta^{\mu}=+1\) \(\left(\mu=\frac{\lambda-1}{2}\right)\), then \(m(\beta)\) must contain an ideal or actual prime factor of \(2\). From the requirement that
\[e(\alpha^{\gamma^h})^me(\alpha^{\gamma^{h+1}})^{m_1}e(\alpha^{\gamma^{h+2}})^{m_2}\ldots e(\alpha^{\gamma^{h+\mu-1}})^{m_{\mu-1}}\]
be positive for all values of \(h\), I inferred directly that
\[m+m_1\beta+m_2\beta^2+\cdots+m_{\mu-1}\beta^{\mu-1}\]
must contain a complex prime factor of \(2\). But the converse of this theorem does not hold; only the following does:

If \(b_0+b_1\beta+b_2\beta^2+\cdots+b_{\mu-1}\beta^{\mu-1}\) contains a complex prime factor of \(2\) (where \(b_0\), \(b_1\), \(\ldots\) \(b_{\mu-1}\) are the same numbers as in my memoir, namely \(\lambda b_{\varkappa}=\gamma\gamma_{\varkappa-1}-\gamma_{\varkappa}\), and the primitive root \(\gamma\) is taken to be odd), then we can always choose the exponents \(m\), \(m_1\), \(\ldots\) \(m_{\mu-1}\) so that
\[e(\alpha)^me(\alpha^{\gamma})^{m_1}\ldots e(\alpha^{\gamma^{\mu-1}})^{m_{\mu-1}}\]
is always positive along with all its conjugates. It also follows that this is never the case unless the first factor of the class number is divisible by \(2\). That is why I only needed to take \(\lambda=29\) to have a striking example.

Incidentally, I worked all this out in the two hours that have gone by since I sent you my first letter by the city post, so you can see that it was easy to show.

Farewell. I expect to hear from you soon.

\Right{Yours}
\Right{E. \Name{Kummer}.}
\NFolio{KB}{100}\Letter{L2-30}{\Sp{Berlin}, January 14, 1861, 12 in the morning.}{Berlin, January 14, 1861}
Dear friend!

Thank you warmly for your message, which I have just received. I can report that last night I worked out in full what you suggest. The expression for the class number of complex numbers formed from \(n\)th roots of unity, when \(n=p^{\pi}p_1^{\pi_1}p_2^{\pi_2}\ldots\) (I have set aside the case where \(n\) is even for now), is as follows:
\[H=\frac{(p-1)(p_1-1)\ldots}{(p^{\tau}-1)^{\theta}(p_1^{\tau_1}-1)^{\theta_1}\ldots}\frac{P}{(2n)^{\frac{1}{2}\varphi(n)-1}}\cdot\frac{D}{\Delta}\]
\[\begin{array}{cccccll}\text{when}&p&\text{belongs to exp.}&\tau&\text{for}&\mon{\frac{n}{p^{\pi}}}&\tau\theta=\varphi\left(\frac{n}{p^{\pi}}\right)\\ \text{,,}&p_1&\text{,,}&\tau_1&\text{,,}&\mon{\frac{n}{p_1^{\pi_1}}}&\tau_1\theta_1=\varphi\left(\frac{n}{p_1^{\pi_1}}\right)\\ &&&\text{etc.}&&\text{etc.}&\end{array}\]
\[P=\prod\sum\nolimits_{m}w^{c\operatorname{ind}m}w_1^{c_1\operatorname{ind}_1m}w_2^{c_2\operatorname{ind}_2m}\ldots m.\]
Here the product sign \(\prod\) runs over all combinations of values of \(c\), \(c_1\), \(c_2\) \(\ldots\) in the ranges
\[c=0,1,2,\ldots,\varphi(p^{\pi})-1,\quad c_1=0,1,2,\ldots\varphi(p_1^{\pi_1})-1,\text{ etc.}\]
for which \(c+c_1+c_2\ldots\) is \Sp{odd}; \(w\) is a primitive root of \(w^{\varphi(p^{\pi})}=1\), etc., and \(m\) runs over all numbers less than \(n\) and relatively prime to \(n\).

It is quite pleasant to have everything under one hat like this. The only nuisance is the first factor, which involves not \(n\) but \(p\), \(p_1\), \(p_2\) individually. This form is not really usable for calculation, though, because the superfluous factors in \(P\) get too much in the way. Yours

\Right{E. \Name{Kummer}.}
\Letter{L2-31}{\Sp{Berlin}, July 25, 1862.}{Berlin, July 25, 1862}
Dear friend!

\(\ldots\) Now I have a few scientific things to tell you, though not about my own work, which has brought no results worth mentioning, but more about books. \Name{Salmon} in Dublin has published a Geometry of Three Dimensions, which I have bought and am studying with diligence and pleasure. I find that it sheds light on many of the very questions \NFolio{KB}{101}that interest me particularly, among them the theory of algebraic curves of double curvature and the algebraic questions connected with it. \Name{Salmon} bases this theory on a very simple theorem, but he does not prove it adequately, so I do not know whether it is true in general: A space curve of degree \(r\) and a surface of degree \(p\) have \(pr\) points in common (if the curve has more points in common with the surface, it lies wholly on it, provided that the curve and the surface are irreducible). \Name{Salmon}'s treatment of algebraic space curves is not exhaustive, but much of what we discussed then is developed very neatly and simply. Do get this book yourself at once, and perhaps some of the others by the same author as well: Treatise on Conic Sections and Treatise on Higher Plane Curves, which I have, and Lessons on Higher Algebra, which I have ordered. He often refers to these in the geometry, and they deal not just with the formal stuff of \Name{Cayley} and \Name{Sylvester}, but with more substantial questions, as I gather from the citations. Another work by the same author, Sermons Preached in the Chapel of Trinity College, will be of less interest to us. \(\ldots\)

Dr. \Name{Quincke} has carried out an experimental investigation of narrow optical bundles of rays. Throughout it he shows that my theoretical results for the angles of the two focal planes in singly refracting media, in uniaxial calcite, and in biaxial aragonite are correct; the angles he observed differ from those I calculated by at most half a degree. He experimented with remarkable accuracy. I presented his very well-written paper on this to the Academy last Thursday, and it is appearing in the Monatsberichte for July. \(\ldots\)

Warm greetings to you and your wife from my family. Yours

\Right{E. \Name{Kummer}.}
\Letter{L2-32}{\Sp{Berlin}, June 10, 1865.}{Berlin, June 10, 1865}
Dear friend!

The six systems of rays of the second order and second class that lie on a surface of degree four with 16 singular points do in fact each have 16 singular \NFolio{KB}{102}points, from which pencils of rays issue that lie in the 16 singular tangent planes. One fixed system out of the six has at each of the 16 singular points only \Sp{one} pencil of rays, which lies in \Sp{one} of the 6 planes through that point; the other five systems of rays distribute their pencils issuing from this singular point among the other five singular tangent planes through it. If you start from an arbitrary point of the surface and approach any point of the curve along which a singular tangent plane touches the surface of degree \(4\), the six rays issuing from your point, which belong to the 6 different systems, approach the directions leading to the 6 singular points in that singular tangent plane, and as soon as you reach this curve of contact, the 6 rays go to those six singular points. These 6 singular points are thus the centers of 6 pencils of rays that lie in this singular tangent plane and belong to the 6 different systems. This completely resolves the difficulty we ran into in thinking the matter through.

I have not yet been able to prove a priori that every system of order \(2\) and class \(2\) must have singular points with plane pencils of rays.

\Right{Your faithful friend}
\Right{E. \Name{Kummer}.}
\selectlanguage{english}\frenchspacing
\UnitStart{L3}{LETTERS}{Leopold Kronecker to Kummer}
\Source{\emph{Festschrift zur Feier des 100. Geburtstages Eduard Kummers}, Leipzig and Berlin: Teubner, 1910, pp.~102--103}
\PaperTitle{Leopold Kronecker to E. Kummer.}
\Letter{L3-1}{After midnight on September 9, 1881,}{Berlin, September 9, 1881}
\Right{still in \Sp{Berlin}, Bellevuestr. 13.}
Dearest friend!

In the first hour of the day that marks the anniversary of your doctorate I am writing these lines, which I mean to take to your home myself in the course of the day. In the first hour of this day I want to \Sp{write down} my congratulations to you, since I cannot bring them to you in person. You know how heartfelt my good wishes are, but far more than a wish --- for you hardly need one --- I bring you thanks! Early on you gave me love, and then friendship; you \NFolio{KB}{103}gave me my life in mathematics, indeed, the most essential part of my whole intellectual life. And so I have always loved and revered you just like a father, and I have felt the need to give voice to my filial devotion on your anniversary. That is why I have undertaken to sum up all the mathematical thinking you once taught me and to publish a Festschrift for your anniversary, in which my love for you shows itself in my love for the science to which you consecrated me. I have worked as joyfully and as hard as I could, and with success too --- for a blessing rests on works of love and devotion! Dearest friend, I did not want to dedicate to you anything less than the best I can do. So I have been working it out in my mind for months and writing for weeks, and now I really have finished in time for the day itself and already have the first printed sheet in hand. \(\ldots\) Along with the paper that I now dedicate to you on your anniversary, entitled ``Grundzüge einer arithmetischen Theorie der algebraischen Größen,'' there appears a new and more complete reprint of my dissertation, which I dedicated to you. The earliest token of my love and gratitude and this late one are to bear witness together to their depth and constancy; they are to mark the two points 36 years apart in the life of a rare friendship that forms an essential part of my happiness.

\Right{Your faithful friend of longest standing}
\Right{\Name{Leopold Kronecker}.}

\clearpage\endgroup
\pagestyle{guide}
\Drop{glossary}{0}{Glossary}
\Banner{EDITORIAL APPENDIX \quad / \quad 1}{Glossary}
\noindent Kummer wrote in three languages. An entry gives his German words first, then the French and the Latin ones, and beside them the English of the translation. It leads to a page of the print on which one of the words stands, in both texts. The two numbers on the right are pages of this reader. The reference leads to a \Go{sources}{work in English} that uses the term, in most cases H.~J.~S.~Smith's \emph{Report on the Theory of Numbers}, which set out Kummer's theory for English readers in 1860. Where that work has another word, the word stands in parentheses. Where no work is named, the word is ordinary mathematical English or our own rendering.\par
\medskip
\newcommand{\TermHeading}{\noindent{\small\sffamily\bfseries\color{Ochre}%
\makebox[.066\linewidth][l]{No.}\makebox[.368\linewidth][l]{Term of the original}English equivalent\hfill
\makebox[.082\linewidth][r]{Original}\makebox[.091\linewidth][r]{English}}\par\smallskip\Rule}
\TermHeading
% \TermRow{number}{original}{English}{page of the print}{page, reference and remark}
\newcommand{\TermRow}[5]{\par\nointerlineskip\noindent\begin{minipage}{\linewidth}
\vspace*{4pt}%
\noindent\AtKey{g-#1}\makebox[.066\linewidth][l]{\textcolor{Ochre}{\sffamily\small #1}}%
\parbox[t]{.352\linewidth}{\raggedright{\Go{or-f-#4}{\bfseries\boldmath\strut#2\strut}}}%
\hspace{.016\linewidth}\parbox[t]{.374\linewidth}{\raggedright\Go{en-f-#4}{\itshape\strut#3\strut}}%
\hfill\makebox[.082\linewidth][r]{\sffamily\Go{or-f-#4}{\PageFor{or-f-#4}}}%
\makebox[.091\linewidth][r]{\sffamily\Go{en-f-#4}{\PageFor{en-f-#4}}}\par
\vskip 1pt
\begingroup\raggedright\leftskip=.066\linewidth\small\color{Ink}\noindent\strut #5\strut\par\endgroup
\vskip 4pt\Rule\end{minipage}\par\penalty0}

\Subhead{Complex numbers, norms, units}
\TermRow{1}{complexe Zahl; complexe ganze Zahl; nombre complexe; nombre entier complexe; numerus complexus}{complex number; complex integer}{K21-319}{6, p.~319. \Go{ref-1}{[1] Smith}, art.~41. Always a whole number formed from roots of unity, \(a+a_1\alpha+a_2\alpha^2+\ldots\) with whole coefficients: today an integer of a cyclotomic field.}
\TermRow{2}{Einheitswurzel, Wurzel der Einheit; Wurzelexponent; racine de l'unité; radix unitatis}{root of unity; exponent of the root}{K44-1}{22, p.~1. \Go{ref-1}{[1] Smith}, art.~41 (\emph{roots of unity}); \Go{ref-2}{[2] Mathews}, p.~185 (\emph{roots of unity})}
\TermRow{3}{real; reale ganze Zahl, reale Primzahl; nombre entier réel; numerus realis}{real; real integer, real prime}{K23-107}{5, p.~107. \Go{ref-1}{[1] Smith}, art.~41. Without roots of unity; for a whole number the same as an ordinary integer.}
\TermRow{4}{nichtcomplexe ganze Zahl}{non-complex integer}{K40-94}{17, p.~94. \Go{ref-1}{[1] Smith}, art.~50 (\emph{real integer}). His later word for an ordinary integer.}
\TermRow{5}{conjugirte complexe Zahlen; nombres complexes conjugués; numeri complexi conjuncti}{conjugate complex numbers}{K39-379}{16, p.~379. \Go{ref-1}{[1] Smith}, art.~41 (\emph{conjugate}); \Go{ref-3}{[3] Reid}, p.~156 (\emph{conjugate})}
\TermRow{6}{reciproke complexe Zahl; reciproke Factoren; facteurs réciproques}{reciprocal complex number; reciprocal factors}{K27-352}{7, p.~352. \Go{ref-1}{[1] Smith}, art.~50 (\emph{reciprocal}). \(f(\alpha)\) and \(f(\alpha^{-1})\); today the complex conjugate.}
\TermRow{7}{Norm; Normalform; norme; norma}{norm; normal form}{K20-3}{4, p.~3. \Go{ref-1}{[1] Smith}, art.~41; \Go{ref-3}{[3] Reid}, p.~156}
\TermRow{8}{partielle Norm}{partial norm}{K44-23}{22, p.~23. Today the relative norm.}
\TermRow{9}{Einheit; complexe Einheit; unité; unité complexe; unitas complexa}{unit; complex unit}{K20-6}{4, p.~6. \Go{ref-1}{[1] Smith}, art.~42. A complex number with the norm 1.}
\TermRow{10}{einfache Einheit; unité simple}{simple unit}{K39-383}{16, p.~383. \Go{ref-1}{[1] Smith}, art.~57. \(\pm\alpha^k\).}
\TermRow{11}{Kreistheilungs-Einheit}{cyclotomic unit}{K33-162}{14, p.~162. \Go{ref-1}{[1] Smith}, art.~50 (\emph{trigonometrical unit}). The English word of today is a translation of his.}
\TermRow{12}{unabhängige Einheiten; vollständiges System; système indépendant}{independent units; complete system}{K52-101}{28, p.~101. \Go{ref-1}{[1] Smith}, art.~42}
\TermRow{13}{Fundamentaleinheiten, Fundamental-Einheiten; Fundamentalsystem; système fondamental; unités fondamentales}{fundamental units; fundamental system}{K39-399}{16, p.~399. \Go{ref-1}{[1] Smith}, art.~42; \Go{ref-3}{[3] Reid}, p.~423}
\TermRow{14}{beziehungsweise fundamentales System}{relatively fundamental system}{K52-108}{28, p.~108. Fundamental with respect to the prime \(\varrho\): he explains it there.}
\TermRow{15}{Unterschied; Umformung, Verwandlung; Vertauschung}{difference; transformation, change; interchange}{K23-108}{5, p.~108}
\Subhead{Ideal numbers and classes}
\TermRow{16}{ideale complexe Zahl; idealer Primfactor, Primfaktor; nombre complexe idéal; facteur premier idéal}{ideal complex number; ideal prime factor}{K21-319}{6, p.~319. \Go{ref-1}{[1] Smith}, art.~46 (\emph{ideal prime factor}); \Go{ref-3}{[3] Reid}, p.~256 (\emph{ideal factor})}
\TermRow{17}{wirkliche complexe Zahl; Wirklichkeit}{actual complex number; actuality}{K21-319}{6, p.~319. \Go{ref-1}{[1] Smith}, art.~48 (\emph{actual}). The opposite of ideal: a number that can be written down.}
\TermRow{18}{nombre complexe existant}{existing complex number}{K39-429}{16, p.~429. \Go{ref-1}{[1] Smith}, art.~47 (\emph{actually existent}). His French for „wirklich``.}
\TermRow{19}{Idealität}{ideality}{K59-1052}{31, p.~1052}
\TermRow{20}{Congruenzbedingung; Congruenz-Bedingung; condition de congruence}{congruence condition}{K27-341}{7, p.~341. \Go{ref-1}{[1] Smith}, art.~48 (\emph{congruential condition})}
\TermRow{21}{enthalten, vorkommen; genau μmal; contenir}{contain, occur; exactly μ times}{K27-342}{7, p.~342. \Go{ref-1}{[1] Smith}, art.~47}
\TermRow{22}{äquivalent; Äquivalenz; équivalent}{equivalent; equivalence}{K27-353}{7, p.~353. \Go{ref-1}{[1] Smith}, art.~48}
\TermRow{23}{Classe, Klasse; Classification, Eintheilung; classe; classification}{class; classification, division}{K27-353}{7, p.~353. \Go{ref-1}{[1] Smith}, art.~48; \Go{ref-3}{[3] Reid}, p.~433}
\TermRow{24}{Hauptclasse, Hauptklasse; classe principale}{principal class}{K27-354}{7, p.~354. \Go{ref-1}{[1] Smith}, art.~48; \Go{ref-3}{[3] Reid}, p.~432}
\TermRow{25}{Zusammensetzung; zusammensetzen; composition; composer}{composition; compose}{K21-323}{6, p.~323. \Go{ref-1}{[1] Smith}, art.~48 (\emph{compounded}); \Go{ref-2}{[2] Mathews}, p.~143. Of classes and of ideal numbers; also of substances in chemistry.}
\TermRow{26}{Multiplicator, Multiplikator; multiplicateur}{multiplier}{K44-40}{22, p.~40. \Go{ref-1}{[1] Smith}, art.~48}
\TermRow{27}{Repräsentant; représentant}{representative}{K21-324}{6, p.~324. \Go{ref-2}{[2] Mathews}, p.~66}
\TermRow{28}{zum Exponenten \(h\) gehörende ideale Zahl}{ideal number belonging to the exponent \(h\)}{K48-51}{25, p.~51. Its \(h\)th power is the lowest that is actual.}
\TermRow{29}{Exponent der Irregularität; Irregularität der Determinante}{exponent of irregularity; irregularity of the determinant}{K40a-195}{18, p.~195. \Go{ref-1}{[1] Smith}, art.~117. Gauss's word: the class group is not cyclic.}
\TermRow{30}{Classenanzahl, Klassenanzahl, Klassenzahl; Anzahl der Classen; nombre des classes}{class number; number of classes}{K34-93}{11, p.~93. \Go{ref-2}{[2] Mathews}, p.~239; \Go{ref-1}{[1] Smith}, art.~50 (\emph{number of classes}). ``Class number'' stands for the single word, ``number of classes'' for the phrase.}
\TermRow{31}{erster Factor, zweiter Factor der Klassenzahl; premier, second facteur}{first factor, second factor of the class number}{K24c-311}{9, p.~311. Today the relative class number and the class number of the real subfield.}
\TermRow{32}{Ausnahmszahl, Ausnahmezahl}{exceptional number}{K33-157}{14, p.~157. \Go{ref-1}{[1] Smith}, art.~52 (\emph{exceptional prime}). Today an irregular prime: \(\lambda\) divides the numerator of one of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers.}
\Subhead{Division of the circle, periods, congruences}
\TermRow{33}{Kreistheilung; Theorie, Lehre der Kreistheilung; division du cercle; sectio circuli}{cyclotomy, division of the circle; theory of cyclotomy}{K23-107}{5, p.~107. \Go{ref-2}{[2] Mathews}, p.~186; \Go{ref-1}{[1] Smith}, art.~60 (\emph{division of the circle}). The theory and its numbers are ``cyclotomy''. ``Division of the circle'' stands for the Latin and French words and where he explains the name.}
\TermRow{34}{Periode; \(f\)gliedrige Periode; période; periodus}{period; period of \(f\) terms}{K23-107}{5, p.~107. \Go{ref-1}{[1] Smith}, art.~43; \Go{ref-2}{[2] Mathews}, p.~194. Gauss's sums of roots of unity.}
\TermRow{35}{Congruenz; congruent; Modul; congruence; congru; module; congruentia; congruus; modulus}{congruence; congruent; modulus}{K23-107}{5, p.~107. \Go{ref-3}{[3] Reid}, p.~30; \Go{ref-1}{[1] Smith}, art.~45 (\emph{congruous}). He writes ``for the modulus \(q\)'' (für den Modul \(q\)).}
\TermRow{36}{Congruenzwurzel; racine de la congruence; radix congruentiae}{congruence root; root of the congruence}{K21-320}{6, p.~320. \Go{ref-1}{[1] Smith}, art.~44 (\emph{root of the congruence})}
\TermRow{37}{zum Exponenten \(f\) gehören; appartenir à l'exposant}{belong to the exponent \(f\)}{K21-321}{6, p.~321. \Go{ref-4}{[4] Dickson~I}, p.~107; \Go{ref-1}{[1] Smith}, art.~45 (\emph{appertaining to the exponent}). \(q^f\) is the lowest power of \(q\) that is congruent to 1.}
\TermRow{38}{primitive Wurzel; Index, Indices; racine primitive; indice; radix primitiva; index}{primitive root; index, indices}{K23-107}{5, p.~107. \Go{ref-1}{[1] Smith}, art.~13; \Go{ref-2}{[2] Mathews}, p.~18. In the formulas \(\operatorname{Ind.}\) and \(\operatorname{ind.}\) stay.}
\TermRow{39}{kleinster positiver Rest; kleinster nicht negativer Rest; moindre reste positif; plus petit reste}{least positive residue; least non-negative residue}{K27-364}{7, p.~364. \Go{ref-2}{[2] Mathews}, p.~10 (\emph{least positive residue})}
\TermRow{40}{Restensystem; Werthsystem, Werthverbindung, Werthcombination}{system of residues; system of values, combination of values}{K44-37}{22, p.~37. \Go{ref-1}{[1] Smith}, art.~43 (\emph{system of residues})}
\TermRow{41}{gebrochener Werth; ganze rationale Function}{fractional value; polynomial}{K23-107}{5, p.~107. \emph{Ganze rationale Function} is what is now called a polynomial.}
\TermRow{42}{Lagrangescher Ausdruck; Resolvente; résolvante de Lagrange}{expression of Lagrange; resolvent}{K42-215}{19, p.~215. \Go{ref-1}{[1] Smith}, art.~60. Now also called Gauss sum or Lagrange resolvent.}
\TermRow{43}{Zerlegung, Zerfällung; zerlegbar; décomposition; décomposable; dissolvere, diffindere, discerpere}{decomposition; decomposable}{K27-327}{7, p.~327. \Go{ref-1}{[1] Smith}, art.~38 (\emph{decomposition}). The three Latin verbs have three English ones: \emph{dissolvere} resolve, \emph{diffindere} split, \emph{discerpere} break up.}
\TermRow{44}{relative Primzahl; relativ prim; nombres premiers entre eux; premier à; numeri inter se primi}{relatively prime; prime to}{K44-2}{22, p.~2. \Go{ref-4}{[4] Dickson~I}, p.~52; \Go{ref-1}{[1] Smith}, art.~53 (\emph{prime to})}
\Subhead{Residues of powers and reciprocity}
\TermRow{45}{Reciprocitätsgesetz; allgemeine Reciprocitätsgesetze; loi de réciprocité; lex reciprocitatis}{law of reciprocity; general laws of reciprocity}{K33-155}{14, p.~155. \Go{ref-1}{[1] Smith}, art.~54; \Go{ref-2}{[2] Mathews}, p.~38}
\TermRow{46}{Ergänzungssatz}{supplementary theorem}{K40-93}{17, p.~93. \Go{ref-1}{[1] Smith}, art.~55 (\emph{complementary theorem}). For the prime \(\lambda\) itself and for the units, which the law of reciprocity leaves out.}
\TermRow{47}{Potenzrest; \(\lambda\)ter Potenzrest; Nichtrest; reste de puissance; residuum potestatis}{power residue; \(\lambda\)th power residue; non-residue}{K23-109}{5, p.~109. \Go{ref-2}{[2] Mathews}, p.~21; \Go{ref-3}{[3] Reid}, p.~98}
\TermRow{48}{cubischer Rest, kubischer Rest; Nichtrest; residuum cubicum; nonresiduum}{cubic residue; non-residue}{K16-285}{2, p.~285. \Go{ref-1}{[1] Smith}, art.~37; \Go{ref-2}{[2] Mathews}, p.~219}
\TermRow{49}{Reciprocitätsgleichung; Umkehrungsfactor}{reciprocity equation; inversion factor}{K40-145}{17, p.~145. The inversion factor is the power of \(\alpha\) by which the two symbols differ; Eisenstein's word.}
\TermRow{50}{primäre complexe Zahl, primäre Form; nombre primaire}{primary complex number, primary form}{K33-158}{14, p.~158. \Go{ref-1}{[1] Smith}, art.~52}
\TermRow{51}{Primzahl der ersten, der zweiten Art}{prime of the first, of the second kind}{K52-129}{28, p.~129. He explains it there.}
\TermRow{52}{ähnliche Primzahlen; unähnliche Primzahlen}{similar, dissimilar primes}{K60-108}{30, p.~108. He explains it there.}
\TermRow{53}{Grund-Eigenschaft, Grundeigenschaft; propriété fondamentale}{fundamental property}{K33-157}{14, p.~157}
\TermRow{54}{Induction, Induktion}{induction}{K16-286}{2, p.~286. \Go{ref-1}{[1] Smith}, art.~24. The law is found from calculated examples; not a proof.}
\Subhead{The higher theory of 1858 and 1859}
\TermRow{55}{höhere Theorie, niedere Theorie; Stufe}{higher theory, lower theory; level}{K52-31}{28, p.~31. The numbers in \(w=\sqrt[\lambda]{D(\alpha)}\) over the numbers in \(\alpha\): today a Kummer extension.}
\TermRow{56}{Determinante \(D(\alpha)\); déterminant}{determinant \(D(\alpha)\)}{K50-162}{26, p.~162. \Go{ref-1}{[1] Smith}, art.~85 (\emph{determinant}). Named after the determinant of Gauss's quadratic forms.}
\TermRow{57}{Ambige; ambige ideale Zahl, ambige Klasse; Classis anceps}{ambiguous number; ambiguous ideal number, ambiguous class; Classis anceps}{K50-164}{26, p.~164. \Go{ref-1}{[1] Smith}, art.~94. Equivalent to its conjugates. He makes a noun of it, „die Ambige``, after Gauss's Latin.}
\TermRow{58}{ambige Einheit}{ambiguous unit}{K52-99}{28, p.~99. He explains it there.}
\TermRow{59}{Charakter; Gesamtcharakter; caractère}{character; total character}{K52-67}{28, p.~67. \Go{ref-1}{[1] Smith}, art.~98}
\TermRow{60}{Gattung, Genus, Genera; Hauptgattung, Genus principale}{genus, genera; principal genus}{K52-69}{28, p.~69. \Go{ref-1}{[1] Smith}, art.~98}
\TermRow{61}{Gruppe von Klassen; wesentlich verschiedene Klassen}{group of classes; essentially different classes}{K52-70}{28, p.~70. „Gruppe`` is here a set of classes that differ by a number of the lower theory.}
\TermRow{62}{wirklich vorhandene Genera; wirklich vorhandene Gattungen}{genera that actually exist}{K50-163}{26, p.~163. \Go{ref-1}{[1] Smith}, art.~116 (\emph{actually existing}). The opposite of the merely assignable ones („angebbar``).}
\Subhead{Numbers and analysis}
\TermRow{63}{Bernoullische Zahlen, Bernouillische Zahlen; nombres bernoulliens, nombres de Bernoulli}{Bernoulli numbers}{K24c-309}{9, p.~309. \Go{ref-4}{[4] Dickson~I}, p.~274. \(B_1=\frac16\), \(B_2=\frac1{30}\), \(B_3=\frac1{42}\), \(\ldots\), all positive: his \(B_n\) is now \((-1)^{n-1}B_{2n}\).}
\TermRow{64}{Differentialquotient, Differenzialquotient; Differentiation}{derivative; differentiation}{K40-145}{17, p.~145. \Go{ref-1}{[1] Smith}, art.~55 (\emph{differential coefficient})}
\TermRow{65}{Functional-Determinante, Funktional-Determinante}{functional determinant}{K34-103}{11, p.~103. Jacobi's determinant.}
\TermRow{66}{Reihe; unendliche Reihe; Gränze, Grenze; Integral; série; limite; series; limites}{series; infinite series; limit; integral}{K34-95}{11, p.~95. \Go{ref-6}{[6] Whittaker and Watson}, p.~12 (\emph{limit}). A finite run of numbers („die Reihe der Zahlen 1, 2, 3``) is a sequence or row of numbers.}
\TermRow{67}{Summenzeichen; Produktzeichen; Doppelsumme; Glied; Vorzeichen}{summation sign; product sign; double sum; term; sign}{K34-94}{11, p.~94}
\TermRow{68}{Größe; unbestimmt; Coëfficient, Coefficient; quantité; indéterminé; quantitas; indeterminatus}{quantity; indeterminate; coefficient}{K23-107}{5, p.~107}
\TermRow{69}{letzter Fermatscher Lehrsatz; Fermatscher Satz; dernier théorème de Fermat; théorème de Fermat}{Fermat's last theorem; Fermat's theorem}{K24a-132}{9, p.~132. \Go{ref-1}{[1] Smith}, art.~61; \Go{ref-4}{[4] Dickson~I}, p.~270 (\emph{last theorem}). In 1847 „Fermatscher Satz`` is his name for the last theorem.}
\TermRow{70}{Pellsche Gleichung; quadratische Form; Hauptform}{Pell's equation; quadratic form; principal form}{K60-85}{30, p.~85. \Go{ref-1}{[1] Smith}, art.~96; \Go{ref-2}{[2] Mathews}, p.~90}
\TermRow{71}{Canon arithmeticus; Canon arithmeticus; canon arithmeticus}{Canon arithmeticus}{K27-364}{7, p.~364. \Go{ref-1}{[1] Smith}, art.~14. Jacobi's tables of indices, 1839; the title stays.}
\Subhead{Rational quadrilaterals}
\TermRow{72}{Viereck; rationales Viereck; Diagonale}{quadrilateral; rational quadrilateral; diagonal}{K30-1}{8, p.~1. \Go{ref-5}{[5] Dickson~II}, p.~216}
\TermRow{73}{rechtwinkliges Dreieck; Kathete, Hypotenuse; Höhe; Grundlinie}{right triangle; leg, hypotenuse; altitude; base}{K30-2}{8, p.~2. \Go{ref-5}{[5] Dickson~II}, p.~170 (\emph{right triangle}); \Go{ref-5}{[5] Dickson~II}, p.~172 (\emph{hypotenuse})}
\TermRow{74}{Paralleltrapez; Parallelogramm; Rechteck; Viereck im Kreise}{trapezoid; parallelogram; rectangle; quadrilateral in a circle}{K30-3}{8, p.~3}
\TermRow{75}{Abschnitte der Diagonalen; Durchschnittspunct}{segments of the diagonals; point of intersection}{K30-7}{8, p.~7}
\TermRow{76}{Brahmegupta}{Brahmagupta}{K30-1}{8, p.~1. \Go{ref-5}{[5] Dickson~II}, p.~216 (\emph{Brahmegupta}). In titles and in quotations the name stays as printed.}
\Subhead{Journals, Academy, letters}
\TermRow{77}{Hr., Herr; Prof.; las; Gesammtsitzung; Sitzung der physikalisch-mathematischen Klasse}{Mr.; Professor; read; plenary session; session of the physical-mathematical class}{K50-158}{26, p.~158}
\TermRow{78}{Monatsberichte, Bericht der Akademie; Abhandlungen; Crelles Journal; Liouvilles Journal; Comptes rendus; Journal de Crelle; Diarium Crellianum}{Monatsberichte, report of the Academy; memoirs; Crelle's Journal; Liouville's Journal}{K33-157}{14, p.~157. An \emph{Abhandlung} is a paper, in the yearly volumes of the Academy also a memoir, an \emph{Aufsatz} an article.}
\TermRow{79}{Programm, Gratulationsschrift; dissertation; commentatio}{program; dissertation}{K21-323}{6, p.~323. A treatise printed with the yearly report of a school or for a festival of a university.}
\TermRow{80}{Preisfrage, Preisschrift; Examen; Prüfungscommission; Citation}{prize question, prize essay; examination; examining board; summons}{KB-44}{Letters, p.~44}
\TermRow{81}{ordentlicher Professor; Avancement; Colleg, Collegien; ausarbeiten; Recension}{full professor; promotion; lecture course, lecture courses; write out; review}{KB-46}{Letters, p.~46. \emph{Colleg lesen} is to give a course.}
\TermRow{82}{Du; Sie; Geliebtester Freund; Herzlich geliebter Freund}{you; you; dearest friend; my dear friend}{KB-86}{Letters, p.~86. He says „Sie`` to Kronecker until 1849 and „Du`` from 28 December 1849 on.}
\clearpage\Drop{symbols}{0}{Notation}
\Banner{EDITORIAL APPENDIX \quad / \quad 2}{Notation}
\noindent Both languages have the signs of the print. This page explains those that have gone out of use or have a meaning of their own in these papers, and gives today's form. The links on the right open the page on which a sign is introduced or explained.\par
\Subhead{Conventions of this edition}
\noindent The numbers of the formulas stand on the right; the prints have them on either side. The notes at the foot of the page are numbered through each piece; in the prints they have stars or numbers that begin again on every page. Words that the print spaces out or sets in italics are in italics here, and names of persons that it sets apart are in small capitals. The names of functions, such as \(\sin\) and \(\cos\), are upright. Titles and signatures keep the wording of the print but not its arrangement on the page. In the English a product of numbers has a raised point, a decimal number a point on the line, and ``mod'' no full stop.\par
\noindent Quotations and titles in a third language stay in that language in the translation. There a raised \textsf{\textbf{\small\textcolor{Ochre}{Q}}} with a number leads to an English version at the foot of the same page. A small circle in the original text marks a \Go{misprints}{misprint}.
\par
\Subhead{Complex numbers, norms, periods}
\KSym{K20-2}{4, p.~2}{\(\lambda,\quad\alpha\)}{\(\lambda\) is an odd prime number, \(\alpha\) an imaginary root of \(\alpha^\lambda=1\). For a composite exponent \(n\) he writes \(\omega^n=1\) (\Go{en-f-K44-1}{paper~22, p.~1}). A complex number \(f(\alpha)\) is a sum of powers of \(\alpha\) with whole coefficients; for him it is a form of expression, so that \(f(1)\) and \(f(e^v)\) have a meaning too.}
\KSym{K20-3}{4, p.~3}{\(Nf(\alpha)\)}{The norm: the product of the \(\lambda-1\) numbers \(f(\alpha),\ f(\alpha^2),\ldots\ f(\alpha^{\lambda-1})\).}
\KSym{K42-217}{19, p.~217}{\(N_\alpha\)}{A partial norm: the product over the values of \(\alpha\) only, in a number that contains a further root.}
\KSym{K27-327}{7, p.~327}{\(\eta,\ \eta_1,\ldots\ \eta_{e-1}\)}{The \(e\) periods of \(f\) terms, \(ef=\lambda-1\). In 1844 he writes Gauss's \((f,1)\), \((f,g)\) (\Go{en-f-K20-16}{paper~4, p.~16}); in 1870 the number of terms stands above the letter, as in \(\overset{10}{\eta}_1\) (\Go{en-f-K79-756}{paper~34, p.~756}). For composite \(n\) the periods are \(\varpi_k\) (\Go{en-f-K44-4}{paper~22, p.~4}).}
\KSym{K27-336}{7, p.~336}{\(q\) belongs to the exponent \(f\)}{\(f\) is the least number for which \(q^f\equiv1\), mod \(\lambda\); today the order of \(q\). An ideal prime factor of \(q\) then has the norm \(q^f\).}
\KSym{K27-330}{7, p.~330}{\(u,\ u_1,\ldots\ u_{e-1}\)}{The congruence roots: whole numbers that satisfy modulo \(q\) the equations of the periods. Putting \(u_r\) for \(\eta\), \(u_{r+1}\) for \(\eta_1\) and so on, one finds whether a number contains the ideal prime factor that belongs to \(u_r\).}
\KSym{K27-334}{7, p.~334}{\(\Psi(\eta)\)}{A number chosen so that it contains every ideal prime factor of \(q\) but one. With it he tells how often this one occurs in a given number.}
\KSym{K44-44}{22, p.~44}{\(\left|\frac{b}{a}\right|\)}{The least positive number \(z\) with \(az\equiv b\), mod \(n\); in 1851 for the modulus \(\lambda\) (\Go{en-f-K39-451}{paper~16, p.~451}). In the memoir of 1859 \(|c|\) is the least residue of \(c\), mod \(\lambda\), that is not negative (\Go{en-f-K52-87}{paper~28, p.~87}).}
\KSym{K78-419}{33, p.~419}{\(\ast\)}{The place of a power of \(\alpha\) that does not occur.}
\Subhead{Primitive roots, indices, power residues}
\KSym{K27-365}{7, p.~365}{\(\gamma,\ \gamma_r;\quad g,\ g_r\)}{\(\gamma\) is a primitive root of \(\lambda\) and \(\gamma_r\) the least positive residue of \(\gamma^r\). In the papers of 1847 and 1850 on Fermat's theorem and the class number it is \(g\) and \(g_r\) (\Go{en-f-K24c-306}{paper~9, p.~306}); elsewhere \(g\) is a primitive root of the prime number \(p\).}
\KSym{K33-161}{14, p.~161}{\(\operatorname{Ind.}y,\quad\operatorname{ind.}y\)}{The index of \(y\), the exponent of the primitive root whose power is congruent to \(y\). With a capital letter it refers to \(p\) or to a complex prime number \(f(\alpha)\), with a small one to \(\lambda\) or to a second prime number.}
\KSym{K40-144}{17, p.~144}{\(\left(\frac{F(\alpha)}{f(\alpha)}\right)\)}{The power residue symbol, formed after Legendre's sign: the root \(\alpha^{\operatorname{Ind.}F(\alpha)}\) to which \(F(\alpha)^{\frac{1}{\lambda}(Nf(\alpha)-1)}\) is congruent, mod \(f(\alpha)\) (\Go{en-f-K48-57}{paper~25, p.~57}). For a composite \(f(\alpha)\) it is the product of the symbols for its prime factors (\Go{en-f-K48-58}{paper~25, p.~58}).}
\KSym{K20-24}{4, p.~24}{\((\alpha,x)\)}{\(x+\alpha x^g+\alpha^2x^{g^2}+\ldots+\alpha^{p-2}x^{g^{p-2}}\) with \(x^p=1\), Lagrange's resolvent; today a Gauss sum.}
\KSym{K27-361}{7, p.~361}{\(\psi_k(\alpha),\quad\Psi_r(\alpha)\)}{\(\frac{(\alpha,x)(\alpha^k,x)}{(\alpha^{k+1},x)}\), today a Jacobi sum. \(\Psi_r(\alpha)\) is the same for prime numbers \(q\) that are not of the form \(m\lambda+1\) (\Go{en-f-K40-110}{paper~17, p.~110}).}
\Subhead{Units, logarithms, class numbers}
\KSym{K34-98}{11, p.~98}{\(e(\alpha)\)}{The cyclotomic unit \(\sqrt{\frac{(1-\alpha^{\gamma})(1-\alpha^{-\gamma})}{(1-\alpha)(1-\alpha^{-1})}}\). It is real.}
\KSym{K33-164}{14, p.~164}{\(E_n(\alpha)\)}{The product \(e(\alpha)\,e(\alpha^{\gamma})^{\gamma^{-2n}}e(\alpha^{\gamma^2})^{\gamma^{-4n}}\cdots\) of \(\frac{\lambda-1}{2}\) factors. \(E(\alpha)\) without an index is any unit.}
\KSym{K34-100}{11, p.~100}{\(lx\)}{The natural logarithm of \(x\). In the papers on the law of reciprocity \(l\) is mostly the logarithmic series taken modulo a power of \(\lambda\), broken off where the terms become congruent to zero (\Go{en-f-K40-131}{paper~17, p.~131}).}
\KSym{K40-101}{17, p.~101}{\(\frac{d_0^n\,lF(e^v)}{dv^n}\)}{The \(n\)th derivative at \(v=0\). In the complex number \(F(\alpha)\) the variable \(e^v\) has taken the place of \(\alpha\). These numbers, taken modulo \(\lambda\), are now called Kummer's logarithmic derivatives.}
\KSym{K34-110}{11, p.~110}{\(H=\frac{P.D}{(2\lambda)^{\mu-1}.\Delta}\)}{The class number, with \(\mu=\frac{\lambda-1}{2}\). \(\frac{P}{(2\lambda)^{\mu-1}}\) is the first factor, later written \(P'\) (\Go{en-f-K85-240}{paper~36, p.~240}) and today \(h^-\); \(\frac{D}{\Delta}\) is the second factor, today \(h^+\), the class number of the real subfield. \(D\) and \(\Delta\) are determinants of logarithms, \(D\) of cyclotomic units, \(\Delta\) of fundamental units.}
\KSym{K35-120}{12, p.~120}{\(B_n\)}{The \(n\)th Bernoulli number, \(B_1=\frac16\), \(B_2=\frac1{30}\), \(B_3=\frac1{42}\), all positive; his \(B_n\) is now \((-1)^{n-1}B_{2n}\).}
\KSym{K35-120}{12, p.~120}{\(\Pi r\)}{The product \(1\cdot2\cdot3\cdots r\), after Gauss.}
\KSym{K60-84}{30, p.~84}{\(\left(\frac{p}{q}\right)\)}{Legendre's sign: \(+1\) or \(-1\) as \(p\) is a quadratic residue or a non-residue of \(q\).}
\Subhead{Numbers with a \(\lambda\)th root}
\KSym{K52-32}{28, p.~32}{\(w,\quad D(\alpha)\)}{\(w\) is a root of \(w^\lambda=D(\alpha)\), and \(D(\alpha)\) is called the determinant. A complex number in \(w\) is a polynomial in \(w\) and \(\alpha\) with whole coefficients. Its norm is the product over the \(\lambda\) values of \(w\), and so a number in \(\alpha\) (\Go{en-f-K52-33}{paper~28, p.~33}).}
\KSym{K52-33}{28, p.~33}{\(\varrho,\quad z_k\)}{\(\varrho=1-\alpha\), and \(z_k=\varrho(1+\alpha^kw+\alpha^{2k}w^2+\ldots+\alpha^{(\lambda-1)k}w^{\lambda-1})\). A complex number in \(z\) is a polynomial in these numbers. The ideal numbers of the memoir are formed for this narrower domain.}
\KSym{K52-86}{28, p.~86}{\(u,\ u_1,\ u_2,\ldots\)}{Roots of the single prime powers in \(D(\alpha)\), so that \(w=uu_1u_2\ldots\)}
\KSym{K52-66}{28, p.~66}{\(C_3,\ C_5,\ldots\ C_{\lambda-1},\quad K,\ K_1,\ldots\)}{The characters of an ideal number, on which the division of the classes into genera rests.}
\Subhead{Words}
\KSym{K20-1}{4, p.~1}{\emph{Cl.}, \emph{Clo.}}{\emph{clarissimus}, \emph{clarissimo}: the title that a Latin paper gives to a scholar.}

\clearpage\Drop{misprints}{0}{Misprints}
\Banner{EDITORIAL APPENDIX \quad / \quad 3}{Misprints}
\noindent The original text keeps the misprints of the print. A small circle marks the place and leads to this list, and the page number leads back. The wrong part stands in color, and beside it the reading. The translation has the right reading at once. ``Uncertain'' means that something is wrong, but that the reading is only the likeliest one. A few places are slips of the pen of Kummer himself or, in the letters, perhaps of the copy made for the print of 1910. The spelling of the time is no misprint.\par
\noindent AI models found these places while they worked through all formulas of the volume. A hundred of the misprints, drawn by lot, were worked out again by other runs, which did not know that false entries were hidden among them. They confirmed all hundred and recognized all twenty-two false ones. The misprints that A.~Weil corrects in the reprint of 1975 are in the list; only an index that he changes on p.~857 of \Go{en-35}{paper~35} is not, because both ways of writing it give the same number.
At the end of the paper of 1852 Kummer gives corrections of his own (\Go{en-f-K40-146}{paper~17, p.~146}); the translation follows them, and the list names them at their places.\par
\noindent In the volumes 30 to 40 of \emph{Crelle}'s Journal at Göttingen a reader has corrected about twenty-five places in ink. All pages were therefore laid by program over the facsimile in the reprint of 1975, which was made from other copies, and the text gives what was printed. In those other copies, too, someone has corrected the French memoir and \Go{en-22}{paper~22} in ink, at seventeen places. Fifteen of them stand in this list; at the other two (\Go{en-f-K39-389}{paper~16, p.~389}) what is printed has the same value.\par\medskip
\noindent{\small\sffamily\bfseries\color{Ochre}\makebox[.095\linewidth][l]{Page}\makebox[.31\linewidth][l]{Print}\makebox[.30\linewidth][l]{Read}\hfill\makebox[.28\linewidth][l]{Note}}\par\smallskip\Rule

\MisW{1}{or-f-K08-203}{1, p.~203}{\(\frac{a^{n}\pm b^{n}}{a\pm b}\) non \Hl{habet} factorem communem,}{\(\frac{a^{n}\pm b^{n}}{a\pm b}\) non \Hl{habent} factorem communem,}{the subject is the plural quantitates}
\Mis{2}{or-f-K08-204}{1, p.~204}{\(\displaystyle ab+\frac{n(n-3}{1.2.}(a\pm b\)}{\(\displaystyle ab+\frac{n(n-3\Hl{)}}{1.2.}(a\pm b\)}{}
\Mis{3}{or-f-K08-205}{1, p.~205}{\(\Hl{z^{2\lambda}}\)}{\(\Hl{y^{2\lambda}}\)}{\(2^{\nu}\) is contained in \(y\); \(z\) is odd}
\Mis{4}{or-f-K08-205}{1, p.~205}{\(=2^{2\lambda\nu-1}.\lambda^{2\lambda\mu-1}.\Hl{q}\)}{\(=2^{2\lambda\nu-1}.\lambda^{2\lambda\mu-1}.\Hl{q^{2\lambda}}\)}{so in (13.) III.}
\Mis{5}{or-f-K08-205}{1, p.~205}{\(\lambda^{2\lambda\mu-1}p^{2\lambda}\text{ et } z\Hl{\pm} x=2^{2\lambda\nu-1}\)}{\(\lambda^{2\lambda\mu-1}p^{2\lambda}\text{ et } z\Hl{\mp} x=2^{2\lambda\nu-1}\)}{so in (13.) IV.}
\Mis{6}{or-f-K08-205}{1, p.~205}{quo neuter \Hl{numerornm} \(x\) et \(y\)}{quo neuter \Hl{numerorum} \(x\) et \(y\)}{}
\Mis{7}{or-f-K08-205}{1, p.~205}{\(z\Hl{+}y=\omega^{2\lambda}\)}{\(z\Hl{-}y=\omega^{2\lambda}\)}{so in (5.) and in I. and III.}
\Mis{8}{or-f-K08-206}{1, p.~206}{\(z=p^{2\lambda}+2^{2\lambda \Hl{n}-2}.q^{2\lambda}\)}{\(z=p^{2\lambda}+2^{2\lambda \Hl{\nu}-2}.q^{2\lambda}\)}{from (13.); so in II. and IV.}
\Mis{9}{or-f-K08-206}{1, p.~206}{\(x=p^{2\lambda}-2^{2\lambda \Hl{n}-2}.q^{2\lambda}\)}{\(x=p^{2\lambda}-2^{2\lambda \Hl{\nu}-2}.q^{2\lambda}\)}{from (13.); so in II. and IV.}
\Mis{10}{or-f-K08-206}{1, p.~206}{\(p^{2\lambda}+2^{2\lambda \Hl{n}-2}.\lambda^{2\lambda\mu-1}\)}{\(p^{2\lambda}+2^{2\lambda \Hl{\nu}-2}.\lambda^{2\lambda\mu-1}\)}{from (13.) III.; so in the formula for \(\pm x\) beside it}
\Mis{11}{or-f-K08-206}{1, p.~206}{\(2^{2\lambda\nu-2}.\lambda^{2\Hl{\nu}\mu-1}.q^{2\lambda}\)}{\(2^{2\lambda\nu-2}.\lambda^{2\Hl{\lambda}\mu-1}.q^{2\lambda}\)}{from (13.) III.}
\Mis{12}{or-f-K08-206}{1, p.~206}{\(p^{2\lambda}+2^{2\lambda \Hl{n}-1}.\lambda^{2\lambda\mu-1}\)}{\(p^{2\lambda}+2^{2\lambda \Hl{\nu}-1}.\lambda^{2\lambda\mu-1}\)}{so in the other three lines}
\Mis{13}{or-f-K08-206}{1, p.~206}{numeris \(\lambda\) \Hl{locnm} habituros esse,}{numeris \(\lambda\) \Hl{locum} habituros esse,}{}
\Mis{14}{or-f-K08-206}{1, p.~206}{et pro \Hl{alliis} innumeris. Quo posito}{et pro \Hl{aliis} innumeris. Quo posito}{}
\MisW{15}{or-f-K08-206}{1, p.~206}{aequationum (\Hl{13}.) utraeque partes}{aequationum (\Hl{15}.) utraeque partes}{\emph{Uncertain.} In (13.) \(z\) and \(y\) are still free, so that a comparison modulo \(2\lambda+1\) excludes nothing. The test is made on (15.), named in the next sentence.}
\Mis{16}{or-f-K08-208}{1, p.~208}{\(\displaystyle \frac{\Hl{z}\mp x^{\lambda}}{z\mp x}=(z\mp x)^{\lambda-1}\)}{\(\displaystyle \frac{\Hl{z^{\lambda}}\mp x^{\lambda}}{z\mp x}=(z\mp x)^{\lambda-1}\)}{so in (22.)}
\Mis{17}{or-f-K08-208}{1, p.~208}{\(z^{\lambda}\mp x^{\lambda}=2^{2\lambda\nu-\Hl{2}}D^{2\lambda}\)}{\(z^{\lambda}\mp x^{\lambda}=2^{2\lambda\nu-\Hl{1}}D^{2\lambda}\)}{from (17.)}
\Mis{18}{or-f-K08-208}{1, p.~208}{formis numerorum \Hl{\(\mp x\)} et \(z\), ad}{formis numerorum \Hl{\(\pm x\)} et \(z\), ad}{(14.) gives \(\pm x\), and \(\pm xz\) follows}
\Mis{19}{or-f-K08-208}{1, p.~208}{\(z^{\lambda}\mp \Hl{x}\)}{\(z^{\lambda}\mp \Hl{x^{\lambda}}\)}{from (17.)}
\Mis{20}{or-f-K08-208}{1, p.~208}{\(z\mp x=2^{2\lambda\nu-\Hl{2}}q^{2\lambda}\)}{\(z\mp x=2^{2\lambda\nu-\Hl{1}}q^{2\lambda}\)}{from (13.); (28.) requires it}
\Mis{21}{or-f-K08-208}{1, p.~208}{\(C^{\Hl{2\lambda}}\mp x=2^{2\lambda\nu-2}.\lambda^{2\lambda\mu-1}\)}{\(C^{\Hl{2}}\mp x=2^{2\lambda\nu-2}.\lambda^{2\lambda\mu-1}\)}{so in (26.)}
\Mis{22}{or-f-K08-208}{1, p.~208}{\(2^{2\lambda\nu-2}.\lambda^{2\lambda\mu-\Hl{2}}.(r^{2\lambda}\)}{\(2^{2\lambda\nu-2}.\lambda^{2\lambda\mu-\Hl{1}}.(r^{2\lambda}\)}{from (29.)}
\Mis{23}{or-f-K08-208}{1, p.~208}{\(r^{2\lambda}+s^{2\lambda}=2.q^{2\Hl{k}}\)}{\(r^{2\lambda}+s^{2\lambda}=2.q^{2\Hl{\lambda}}\)}{so in (28.)}
\Mis{24}{or-f-K08-208}{1, p.~208}{\Hl{ideoque etiam numeri \(D\), }ideoque}{ideoque}{words set twice}
\MisW{25}{or-f-K08-208}{1, p.~208}{et \(q\), numeri \(y\), ejusmodi ut}{et \(q\), \Hl{factores }numeri \(y\), ejusmodi ut}{\(r\), \(s\), \(q\) are factors of \(y\), as said just before}
\Mis{26}{or-f-K08-209}{1, p.~209}{\(2^{2\lambda\nu-2}.\lambda^{2\lambda\mu-1}.r^{2\Hl{\nu}}\)}{\(2^{2\lambda\nu-2}.\lambda^{2\lambda\mu-1}.r^{2\Hl{\lambda}}\)}{so in (29.) and (32.)}
\Mis{27}{or-f-K08-209}{1, p.~209}{\(\displaystyle \frac{z^{\lambda}\pm x^{\lambda}}{2})^{\frac{1}{\lambda}}\Hl{\pm} x=2^{2\lambda\nu-2}\)}{\(\displaystyle \frac{z^{\lambda}\pm x^{\lambda}}{2})^{\frac{1}{\lambda}}\Hl{\mp} x=2^{2\lambda\nu-2}\)}{from (29.); so in (33.)}
\Mis{28}{or-f-K08-209}{1, p.~209}{poterunt. \Hl{Praeterae} contendo,}{poterunt. \Hl{Praeterea} contendo,}{}
\Mis{29}{or-f-K16-285}{2, p.~285}{\(g^{\Hl{n}-2}\)}{\(g^{\Hl{p}-2}\)}{the three rows end with \(g^{p-4}\), \(g^{p-3}\), \(g^{p-2}\)}
\Mis{30}{or-f-K16-285}{2, p.~285}{\(z^{3}=\Hl{2}pz+pt\)}{\(z^{3}=\Hl{3}pz+pt\)}{so in Crelle 32, p.~\Go{en-f-K17-343}{343}, (1.); confirmed by calculation}
\Mis{31}{or-f-K17-341}{3, p.~341}{cohaerent, ut \Hl{these} aliqua omissa,}{cohaerent, ut \Hl{thesi} aliqua omissa,}{ablative}
\Mis{32}{or-f-K17-341}{3, p.~341}{\Hl{Lebesque}}{\Hl{Lebesgue}}{the name}
\Mis{33}{or-f-K17-342}{3, p.~342}{classes \Hl{distributae} inveniuntur,}{classes \Hl{distributi} inveniuntur,}{belongs to numeri}
\Mis{34}{or-f-K17-343}{3, p.~343}{\(\displaystyle \sum\cos\frac{2\Hl{a}\pi}{p}=y_{1}\)}{\(\displaystyle \sum\cos\frac{2\Hl{\alpha}\pi}{p}=y_{1}\)}{The first sum runs over the cubic residues \(\alpha\), as the other two over \(\beta\) and \(\gamma\); so in the sum \(z_{1}\) further down. The letter \(a\) stands on p.~\Go{en-f-K17-342}{342} for a number of terms.}
\Mis{35}{or-f-K17-344}{3, p.~344}{\(\Hl{3^{3}}\cdot p^{3}\)}{\(\Hl{2^{3}}\cdot p^{3}\)}{the second multiple of \(p\)}
\MisW{36}{or-f-K17-345}{3, p.~345}{\(\displaystyle \sum\cos\frac{2m\varkappa \Hl{3}\pi}{p^{n}}=p^{2}\sum\cos\frac{2m\lambda^{3}\pi}{p^{n-3}}\)}{\(\displaystyle \sum\cos\frac{2m\varkappa ^{3}\pi}{p^{n}}=p^{2}\sum\cos\frac{2m\lambda^{3}\pi}{p^{n-3}}\)}{so in (6.)}
\Mis{37}{or-f-K17-345}{3, p.~345}{\(\nu+\mu \Hl{p}\)}{\(\nu+\mu \Hl{q}\)}{The modulus is a power of \(q\); so on p.~\Go{en-f-K17-346}{346}. In the Göttingen copy corrected by hand.}
\Mis{38}{or-f-K17-345}{3, p.~345}{\(\Hl{q^{n-1}}-1\)}{\(\Hl{q}-1\)}{so on p.~\Go{en-f-K17-346}{346}}
\Mis{39}{or-f-K17-346}{3, p.~346}{\(\displaystyle q^{2}\sum\cos\frac{2m\lambda^{3}\pi}{q^{n-\Hl{1}}}+\sum\sum\)}{\(\displaystyle q^{2}\sum\cos\frac{2m\lambda^{3}\pi}{q^{n-\Hl{3}}}+\sum\sum\)}{so in the simplified formula below}
\Mis{40}{or-f-K17-346}{3, p.~346}{\(27r^{3}\Hl{+}27r^{2}+9r\pm 1\equiv A\)}{\(27r^{3}\Hl{\pm}27r^{2}+9r\pm 1\equiv A\)}{the cube of \(3r\pm 1\)}
\Mis{41}{or-f-K17-346}{3, p.~346}{\(2\cdot 3^{n-\Hl{3}}\)}{\(2\cdot 3^{n-\Hl{2}}\)}{There are \(3^{n}-3^{n-1}\) cubes, each three times. In the Göttingen copy corrected by hand.}
\Mis{42}{or-f-K17-346}{3, p.~346}{\(1^{3}\cdot 3^{\Hl{2}}\)}{\(1^{3}\cdot 3^{\Hl{3}}\)}{}
\Mis{43}{or-f-K17-348}{3, p.~348}{\(\beta=3r+2\), \Hl{praeterae} adjicendus}{\(\beta=3r+2\), \Hl{praeterea} adjicendus}{}
\Mis{44}{or-f-K17-348}{3, p.~348}{praeterae \Hl{adjicendus} est factor}{praeterae \Hl{adjiciendus} est factor}{}
\MisW{45}{or-f-K17-348}{3, p.~348}{factor \(1+2\cos\frac{2m\pi}{9}\); \Hl{deniqne} si qui}{factor \(1+2\cos\frac{2m\pi}{9}\); \Hl{denique} si qui}{}
\Mis{46}{or-f-K17-348}{3, p.~348}{\(R=\Hl{42375500}=2^{2}\cdot 3^{3}\)}{\(R=\Hl{421375500}=2^{2}\cdot 3^{3}\)}{the value of the product; a figure 1 has dropped out}
\MisW{47}{or-f-K17-350}{3, p.~350}{\(A_{2}\cos 2v+A_{3}\cos 3v+A_{4}\cos 4v\)}{\(A_{2}\cos 2v+A_{3}\cos 3v+A_{4}\cos 4v\Hl{+\ldots}\)}{an infinite series; so on p.~\Go{en-f-K17-349}{349}}
\Mis{48}{or-f-K17-350}{3, p.~350}{\(\varphi(v)=\Hl{A}\cos v+A_{2}\cos 2v+A_{3}\)}{\(\varphi(v)=\Hl{A_{1}}\cos v+A_{2}\cos 2v+A_{3}\)}{so in (17.) and above}
\Mis{49}{or-f-K17-351}{3, p.~351}{\(\displaystyle h\sum\gamma)=(\Hl{z}+h^{2}z_{2}+hz^{3})\)}{\(\displaystyle h\sum\gamma)=(\Hl{z_{1}}+h^{2}z_{2}+hz^{3})\)}{the index 1 is missing in the print; so in (18.) and (20.)}
\Mis{50}{or-f-K17-351}{3, p.~351}{\(z+h^{2}z_{2}+h\Hl{z^{3}})(A+hB\)}{\(z+h^{2}z_{2}+h\Hl{z_{3}})(A+hB\)}{so in (18.) and (20.)}
\Mis{51}{or-f-K17-352}{3, p.~352}{\(\displaystyle \Hl{\frac{-2p((A-B)m_{3}+(A-C)m_{2})}{\pi(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})}}\)}{\(\displaystyle \Hl{\frac{-2p^{2}((A-B)m_{3}+(A-C)m_{2})}{\pi^{2}(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})}}\)}{from the first fraction with \(m_{1}+m_{2}+m_{3}=0\)}
\Mis{52}{or-f-K17-352}{3, p.~352}{\(\displaystyle \Hl{\frac{-2p((A-B)m_{1}+(A-C)m_{3})}{\pi(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})}}\)}{\(\displaystyle \Hl{\frac{-2p^{2}((A-B)m_{1}+(A-C)m_{3})}{\pi^{2}(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})}}\)}{from the first fraction with \(m_{1}+m_{2}+m_{3}=0\)}
\Mis{53}{or-f-K17-352}{3, p.~352}{\(\displaystyle \Hl{\frac{-2p((A-B)m_{2}+(A-C)m_{1})}{\pi(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})}}\)}{\(\displaystyle \Hl{\frac{-2p^{2}((A-B)m_{2}+(A-C)m_{1})}{\pi^{2}(m_{1}^{2}+m_{2}^{2}+m_{3}^{2})}}\)}{from the first fraction with \(m_{1}+m_{2}+m_{3}=0\)}
\MisW{54}{or-f-K17-353}{3, p.~353}{desideratur, ut ex \Hl{ispsius} numeri primi \(p\)}{desideratur, ut ex \Hl{ipsius} numeri primi \(p\)}{}
\MisW{55}{or-f-K17-353}{3, p.~353}{secundam 14, \Hl{ed} ad classem tertiam}{secundam 14, \Hl{et} ad classem tertiam}{}
\Mis{56}{or-f-K17-354}{3, p.~354}{\(\displaystyle \frac{1}{1-\frac{2}{r^{2}}+\frac{1}{r^{4}}}\prod\frac{1}{1\Hl{-}\frac{1}{n^{2}}+\frac{1}{n^{4}}}=\delta\)}{\(\displaystyle \frac{1}{1-\frac{2}{r^{2}}+\frac{1}{r^{4}}}\prod\frac{1}{1\Hl{+}\frac{1}{n^{2}}+\frac{1}{n^{4}}}=\delta\)}{\(-h-h^{2}=1\); so in (26.) and (27.)}
\Mis{57}{or-f-K17-356}{3, p.~356}{dignae \Hl{iuveniuntur}, statuendo}{dignae \Hl{inveniuntur}, statuendo}{}
\Mis{58}{or-f-K17-357}{3, p.~357}{\(\displaystyle \frac{3}{4}\sum\left(\frac{\varkappa}{\Hl{\pi}}\right)^{2}\sec^{2}\frac{4\varkappa\pi}{p}\)}{\(\displaystyle \frac{3}{4}\sum\left(\frac{\varkappa}{\Hl{p}}\right)^{2}\sec^{2}\frac{4\varkappa\pi}{p}\)}{from (17.)}
\Mis{59}{or-f-K17-357}{3, p.~357}{\(\displaystyle \left(\frac{\varkappa}{p}\right)=1\Hl{\cdot}\left(\frac{\varkappa}{p}\right)=h\)}{\(\displaystyle \left(\frac{\varkappa}{p}\right)=1\Hl{,\;}\left(\frac{\varkappa}{p}\right)=h\)}{a comma between two equations; so on p.~\Go{en-f-K17-358}{358}}
\Mis{60}{or-f-K17-357}{3, p.~357}{\(\displaystyle \frac{3}{4}(\sum\sec^{2}\frac{4\Hl{\varkappa}\pi}{p}+h^{2}\sum\sec^{2}\)}{\(\displaystyle \frac{3}{4}(\sum\sec^{2}\frac{4\Hl{\alpha}\pi}{p}+h^{2}\sum\sec^{2}\)}{so in the next formula}
\MisW{61}{or-f-K17-357}{3, p.~357}{\(\displaystyle +h^{2}\sum\sec^{2}\frac{4\Hl{\varkappa}\pi}{p}+h\sum\sec^{2}\frac{4\varkappa\pi}{p}\)}{\(\displaystyle +h^{2}\sum\sec^{2}\frac{4\Hl{\beta}\pi}{p}+h\sum\sec^{2}\frac{4\varkappa\pi}{p}\)}{so in the next formula}
\Mis{62}{or-f-K17-357}{3, p.~357}{\(\displaystyle \sec^{2}\frac{4\varkappa\pi}{p}+h\sum\sec^{2}\frac{4\Hl{\varkappa}\pi}{p})\)}{\(\displaystyle \sec^{2}\frac{4\varkappa\pi}{p}+h\sum\sec^{2}\frac{4\Hl{\gamma}\pi}{p})\)}{so in the next formula}
\Mis{63}{or-f-K17-357}{3, p.~357}{\(\displaystyle \frac{1}{\Hl{2}}(p-1)\)}{\(\displaystyle \frac{1}{\Hl{6}}(p-1)\)}{so many \(\alpha\), \(\beta\) or \(\gamma\) lie below \(\frac{1}{2}p\); so on p.~\Go{en-f-K17-358}{358}}
\MisW{64}{or-f-K17-357}{3, p.~357}{summas reducuntur, \Hl{qui} eos tantum}{summas reducuntur, \Hl{quae} eos tantum}{belongs to summas}
\Mis{65}{or-f-K17-358}{3, p.~358}{\(\displaystyle =\frac{-3\pi^{2}\varkappa}{\Hl{4}}+\frac{5\pi^{2}}{32}\)}{\(\displaystyle =\frac{-3\pi^{2}\varkappa}{\Hl{4p}}+\frac{5\pi^{2}}{32}\)}{from \(v=\frac{2\varkappa\pi}{p}\); so in (33.)}
\Mis{66}{or-f-K17-358}{3, p.~358}{\(\displaystyle \frac{2\varkappa\pi}{p})=\frac{-\pi^{2}\varkappa}{\Hl{4}}+\frac{\pi^{2}}{32}\)}{\(\displaystyle \frac{2\varkappa\pi}{p})=\frac{-\pi^{2}\varkappa}{\Hl{4p}}+\frac{\pi^{2}}{32}\)}{from \(v=\frac{2\varkappa\pi}{p}\); so in (33.)}
\Mis{67}{or-f-K17-358}{3, p.~358}{\(\displaystyle \frac{\varkappa}{p})^{2}(\frac{-\varkappa}{4p}+\frac{1}{32})\Hl{+}\)}{\(\displaystyle \frac{\varkappa}{p})^{2}(\frac{-\varkappa}{4p}+\frac{1}{32})\)}{nothing follows; the next line begins with the sign of equality}
\MisW{68}{or-f-K17-358}{3, p.~358}{numerus \Hl{terminornm} summae \(\sum\nolimits_{1}\alpha\),}{numerus \Hl{terminorum} summae \(\sum\nolimits_{1}\alpha\),}{}
\Mis{69}{or-f-K17-359}{3, p.~359}{serie \Hl{numerorm} \(\beta\) reperitur:}{serie \Hl{numerorum} \(\beta\) reperitur:}{}
\Mis{70}{or-f-K20-3}{4, p.~3}{unde hae \Hl{propositones} tali modo}{unde hae \Hl{propositiones} tali modo}{}
\MisW{71}{or-f-K20-5}{4, p.~5}{qua \Hl{conditone} fit \(Nf(\alpha)\equiv 0\mo{\lambda}\).}{qua \Hl{conditione} fit \(Nf(\alpha)\equiv 0\mo{\lambda}\).}{}
\Mis{72}{or-f-K20-8}{4, p.~8}{\(+A_{2}\alpha^{2}+\ldots A_{\lambda-1}\alpha^{\lambda-1}=1\)}{\(+A_{2}\alpha^{2}+\ldots \Hl{+}A_{\lambda-1}\alpha^{\lambda-1}=1\)}{the plus sign is missing}
\Mis{73}{or-f-K20-8}{4, p.~8}{\((a+a_{1}+\Hl{\alpha_{2}}+\ldots+a_{\lambda-1})^{2}\)}{\((a+a_{1}+\Hl{a_{2}}+\ldots+a_{\lambda-1})^{2}\)}{the sum of the coefficients, as in the line before}
\Mis{74}{or-f-K20-10}{4, p.~10}{paragrapho \Hl{tertia} propositum,}{paragrapho \Hl{secunda} propositum,}{the theorem on the form \(m\lambda+1\) of the norm stands in § 2, pp.~\Go{en-f-K20-4}{4} and \Go{en-f-K20-5}{5}}
\MisW{75}{or-f-K20-10}{4, p.~10}{\(\lambda=p\), qui \Hl{talimodo} in \(\lambda-1\) factores}{\(\lambda=p\), qui \Hl{tali modo} in \(\lambda-1\) factores}{two words, as three lines before}
\Mis{76}{or-f-K20-10}{4, p.~10}{\(\Hl{f\alpha^{\mu})}=f(\alpha^{\nu})\)}{\(\Hl{f(\alpha^{\mu})}=f(\alpha^{\nu})\)}{the opening bracket is missing}
\Mis{77}{or-f-K20-11}{4, p.~11}{\(\alpha^{3})=A+\Hl{A_{2}}\alpha^{3}+A_{2}\alpha^{6}+\ldots\)}{\(\alpha^{3})=A+\Hl{A_{1}}\alpha^{3}+A_{2}\alpha^{6}+\ldots\)}{\(\alpha\) is replaced by \(\alpha^{3}\) in \(F(\alpha)\)}
\MisW{78}{or-f-K20-11}{4, p.~11}{\(+\ldots+\alpha^{-(\lambda-1)n}F(\alpha^{\lambda-1}\)}{\(+\ldots+\alpha^{-(\lambda-1)n}\Hl{(1-\alpha^{\lambda-1})}F(\alpha^{\lambda-1}\)}{the factor is missing in the last term; compare the first two terms}
\Mis{79}{or-f-K20-13}{4, p.~13}{\(\xi).f(\xi^{2})\Hl{,}f(\xi^{3})\ldots f\)}{\(\xi).f(\xi^{2})\Hl{.}f(\xi^{3})\ldots f\)}{sign of multiplication, as after the first factor}
\MisW{80}{or-f-K20-13}{4, p.~13}{complexi eandem \Hl{normum}, quae numerus}{complexi eandem \Hl{normam}, quae numerus}{}
\Mis{81}{or-f-K20-13}{4, p.~13}{\(\Hl{\varphi(\alpha)}\)}{\(\Hl{\psi(\alpha)}\)}{the second number is called \(\psi(\alpha)\) in the formula that follows and on p.~\Go{en-f-K20-14}{14}}
\Mis{82}{or-f-K20-14}{4, p.~14}{\(+(\Hl{A_{\lambda-1}}-A_{\lambda-3})c_2\)}{\(+(\Hl{A_{\lambda-4}}-A_{\lambda-3})c_2\)}{difference of the coefficients of \(c_2\) in \(C_{\lambda-2}\) and \(C_{\lambda-1}\)}
\Mis{83}{or-f-K20-14}{4, p.~14}{\(\Hl{\alpha+c_2\alpha^{2}+\ldots+c_{\lambda-1}\alpha^{\lambda-1}}\)}{\(\Hl{\xi+c_2\xi^{2}+\ldots+c_{\lambda-1}\xi^{\lambda-1}}\)}{\(\xi\) in place of \(\alpha\) three times, as in the lines before; from (B) p.~\Go{en-f-K20-12}{12}}
\Mis{84}{or-f-K20-14}{4, p.~14}{\(\Hl{\varphi(\alpha)}=f(\alpha).\varphi(\alpha)\)}{\(\Hl{\psi(\alpha)}=f(\alpha).\varphi(\alpha)\)}{from \(\psi(\alpha).F(\alpha)=p\varphi(\alpha)\) and \(p=f(\alpha).F(\alpha)\)}
\Mis{85}{or-f-K20-14}{4, p.~14}{\(N\psi(\alpha)=N\Hl{f\alpha)}N\varphi(\alpha)\)}{\(N\psi(\alpha)=N\Hl{f(\alpha)}N\varphi(\alpha)\)}{the opening bracket is missing}
\Mis{86}{or-f-K20-15}{4, p.~15}{normae, quae \Hl{uumerus} primus est,}{normae, quae \Hl{numerus} primus est,}{}
\Mis{87}{or-f-K20-15}{4, p.~15}{quibus \Hl{multiplicatae} esse possunt.}{quibus \Hl{multiplicati} esse possunt.}{belongs to numeri complexi}
\MisW{88}{or-f-K20-15}{4, p.~15}{Ad \Hl{diverstitatem} numerorum conjunctorum,}{Ad \Hl{diversitatem} numerorum conjunctorum,}{}
\Mis{89}{or-f-K20-15}{4, p.~15}{\(\psi(\Hl{a})=pP-(\xi-\alpha)\varphi(\alpha)\)}{\(\psi(\Hl{\alpha})=pP-(\xi-\alpha)\varphi(\alpha)\)}{\(\psi\) is a function of \(\alpha\); \(a\) is its first coefficient}
\Mis{90}{or-f-K20-15}{4, p.~15}{\(1+\xi+\xi^{2}+\ldots\xi^{\lambda-1}\)}{\(1+\xi+\xi^{2}+\ldots\Hl{+}\xi^{\lambda-1}\)}{the plus sign is missing}
\Mis{91}{or-f-K20-15}{4, p.~15}{\(1+x+\Hl{x^{3}}+\ldots+x^{\lambda-1}\)}{\(1+x+\Hl{x^{2}}+\ldots+x^{\lambda-1}\)}{so in the next line}
\Mis{92}{or-f-K20-15}{4, p.~15}{per \(p\) \Hl{divisibisis} est; inde si}{per \(p\) \Hl{divisibilis} est; inde si}{}
\MisW{93}{or-f-K20-16}{4, p.~16}{complexos exstent \Hl{quarum} norma sit}{complexos exstent \Hl{quorum} norma sit}{belongs to numeros complexos, as two lines before}
\Mis{94}{or-f-K20-17}{4, p.~17}{determinantis \Hl{\(\mp\lambda\)}, locum habent.}{determinantis \Hl{\(\pm\lambda\)}, locum habent.}{\(a^{2}\mp\lambda b^{2}\) has the determinant \(\pm\lambda\) in the sense of Gauss, which is also that of p.~\Go{en-f-K20-6}{6}}
\Mis{95}{or-f-K20-17}{4, p.~17}{\(\Hl{f\alpha^{2}}\)}{\(\Hl{f(\alpha^{2})}\)}{the brackets are missing}
\MisW{96}{or-f-K20-19}{4, p.~19}{omnes \Hl{aqualiter} crescentes accipimus,}{omnes \Hl{aequaliter} crescentes accipimus,}{}
\Mis{97}{or-f-K20-20}{4, p.~20}{iis numeris, \Hl{quarum} normae per}{iis numeris, \Hl{quorum} normae per}{belongs to numeris, as on p.~\Go{en-f-K20-15}{15}}
\Mis{98}{or-f-K20-20}{4, p.~20}{\Hl{eam eligimus quae} simplicissima}{\Hl{eum eligimus qui} simplicissima}{belongs to numeris}
\MisW{99}{or-f-K20-21}{4, p.~21}{numeris complexis \Hl{quarum} normae per}{numeris complexis \Hl{quorum} normae per}{belongs to numeris}
\Mis{100}{or-f-K20-22}{4, p.~22}{\(=N(2+\alpha+\alpha^{2}-\Hl{\alpha^{5}})\)}{\(=N(2+\alpha+\alpha^{2}-\Hl{2\alpha^{5}})\)}{\emph{Uncertain.} The number printed has the norm 113. With \(-2\alpha^{5}\) the norm is 617; no other change of a single term gives it.}
\Mis{101}{or-f-K20-22}{4, p.~22}{\(=N(2+\alpha-\alpha^{2}-\alpha^{4})\)}{\(=N(2+\alpha-\alpha^{2}-\alpha^{4}\Hl{+\alpha^{5}})\)}{\emph{Uncertain.} The number printed has the norm 344. The norm is 337 with a further term \(+\alpha^{5}\), but also with \(-\alpha^{6}\) in place of \(-\alpha^{2}\).}
\Mis{102}{or-f-K20-22}{4, p.~22}{\(\Hl{97}\)}{\(\Hl{67}\)}{the norm is 67; 97 has not the form \(11m+1\)}
\Mis{103}{or-f-K20-22}{4, p.~22}{\(=\Hl{N1+\alpha-\alpha^{2})}\)}{\(=\Hl{N(1+\alpha-\alpha^{2})}\)}{the opening bracket is missing}
\Mis{104}{or-f-K20-23}{4, p.~23}{\(\Hl{\alpha^{14}}=1\)}{\(\Hl{\alpha^{13}}=1\)}{\(\lambda=13\)}
\Mis{105}{or-f-K20-23}{4, p.~23}{\(=N(1+\alpha-\alpha^{7}+\alpha^{8}\Hl{+}\alpha^{11})\)}{\(=N(1+\alpha-\alpha^{7}+\alpha^{8}\Hl{-}\alpha^{11})\)}{\emph{Uncertain.} The number printed has the norm 547. The norm is 599 with \(-\alpha^{11}\), but also with \(\alpha^{10}\) in place of \(\alpha^{8}\).}
\Mis{106}{or-f-K20-23}{4, p.~23}{\(\Hl{959}\)}{\(\Hl{859}\)}{the norm is 859; 959 is \(7\cdot 137\)}
\Mis{107}{or-f-K20-25}{4, p.~25}{\((\alpha)\psi_2(\alpha)\ldots\Hl{\psi_{\lambda-1}(\alpha)}\)}{\((\alpha)\psi_2(\alpha)\ldots\Hl{\psi_{\lambda-2}(\alpha)}\)}{the product of the \(\lambda-2\) equations above}
\Mis{108}{or-f-K20-25}{4, p.~25}{\(f(\alpha^{2})\Hl{f\alpha^{3})}\ldots f(\alpha^{\lambda-1})\)}{\(f(\alpha^{2})\Hl{f(\alpha^{3})}\ldots f(\alpha^{\lambda-1})\)}{the opening bracket is missing}
\Mis{109}{or-f-K20-25}{4, p.~25}{\((\alpha^{3})^{m_3}\ldots \Hl{f\alpha^{\lambda-1})^{m_{\lambda-1}}}\)}{\((\alpha^{3})^{m_3}\ldots \Hl{f(\alpha^{\lambda-1})^{m_{\lambda-1}}}\)}{the opening bracket is missing}
\Mis{110}{or-f-K20-26}{4, p.~26}{\(\displaystyle +\frac{\Hl{r.n_k}}{k}-\frac{(r+1)n_\nu}{k}\)}{\(\displaystyle +\frac{\Hl{r.n_\mu}}{k}-\frac{(r+1)n_\nu}{k}\)}{from the value of \(m_\mu\) just before; so also in the next formula}
\MisW{111}{or-f-K20-27}{4, p.~27}{\(m_k\equiv\frac{1}{k} \mo{\lambda}\) \Hl{determinatur}; praeterea}{\(m_k\equiv\frac{1}{k} \mo{\lambda}\) \Hl{determinantur}; praeterea}{the subject is exponentes}
\Mis{112}{or-f-K20-27}{4, p.~27}{\(m_2+\Hl{m_{\lambda-1}}=\lambda\)}{\(m_2+\Hl{m_{\lambda-2}}=\lambda\)}{so on p.~\Go{en-f-K20-25}{25}}
\Mis{113}{or-f-K23-107}{5, p.~107}{der \Hl{Kreistheilung.} entstehen.}{der \Hl{Kreistheilung} entstehen.}{the title goes on in the next line}
\MisW{114}{or-f-K23-107}{5, p.~107}{\(\eta_2\), \(\ldots\) \Hl{\(\eta_e\)} vorkommen, und darum}{\(\eta_2\), \(\ldots\) \Hl{\(\eta_{e-1}\)} vorkommen, und darum}{The \(e\) periods are \(\eta\), \(\eta_1\), \(\ldots\), \(\eta_{e-1}\).}
\Mis{115}{or-f-K23-108}{5, p.~108}{Coëfficienten \Hl{\(b\), }\(b_1\), \(b_2\),}{Coëfficienten \(b_1\), \(b_2\),}{The product has only the coefficients \(b_1\), \(\ldots\), \(b_{q-1}\); there is no \(b\) in it.}
\MisW{116}{or-f-K23-108}{5, p.~108}{\(b_3\equiv\ldots\equiv b_{q-2}\equiv b_{q-1}+1 \Mo{q}\)}{\(b_3\equiv\ldots\equiv b_{q-2}\equiv b_{q-1}+1\Hl{\equiv 0} \Mo{q}\)}{All coefficients of the congruence are divisible by \(q\), not only congruent to each other.}
\Mis{117}{or-f-K23-108}{5, p.~108}{\((y-\eta_k)^{\Hl{k}}\equiv y^{q}-\eta_k^{q}\)}{\((y-\eta_k)^{\Hl{q}}\equiv y^{q}-\eta_k^{q}\)}{From (A.); so on p.~\Go{en-f-K23-109}{109}. In the Göttingen copy corrected by hand.}
\Mis{118}{or-f-K23-109}{5, p.~109}{\((\varphi(y))^{p}\Hl{=}(y-f)^{e} \Mo{p}\)}{\((\varphi(y))^{p}\Hl{\equiv}(y-f)^{e} \Mo{p}\)}{A congruence for the modulus \(p\). In the Göttingen copy corrected by hand.}
\Mis{119}{or-f-K23-109}{5, p.~109}{\(q\Hl{=}g^{r} \Mo{p}\)}{\(q\Hl{\equiv}g^{r} \Mo{p}\)}{So farther down on the page. In the Göttingen copy corrected by hand.}
\Mis{120}{or-f-K23-109}{5, p.~109}{theilbar ist, \Hl{daß} heißt, wenn \(q\)}{theilbar ist, \Hl{das} heißt, wenn \(q\)}{}
\Mis{121}{or-f-K23-109}{5, p.~109}{der Primzahl \Hl{\(q\)} ist. Hieraus erhält}{der Primzahl \Hl{\(p\)} ist. Hieraus erhält}{\(q\equiv g^r\), Mod. \(p\); so in the theorem that follows.}
\MisW{122}{or-f-K23-111}{5, p.~111}{\(\eta_k-\eta_{r+k})^{1+q+q^{2}+\ldots+q^{e'-1}}\equiv(\eta_k-\eta_{r+k})(\eta_{r+k}-{}_{2r+k})\ldots(\eta_{(e'-1)r+k}-\eta_{e'r+k}).\)}{\(\Hl{(}\eta_k-\eta_{r+k})^{1+q+q^{2}+\ldots+q^{e'-1}}\equiv(\eta_k-\eta_{r+k})(\eta_{r+k}-{}_{2r+k})\ldots(\eta_{(e'-1)r+k}-\eta_{e'r+k}).\)}{The opening bracket is missing.}
\Mis{123}{or-f-K23-111}{5, p.~111}{\((\eta_{r+k}-\Hl{{}_{2r+k}})\ldots(\eta_{(e'-1)r+k}\)}{\((\eta_{r+k}-\Hl{\eta_{2r+k}})\ldots(\eta_{(e'-1)r+k}\)}{From (C.) with \(h=1\).}
\Mis{124}{or-f-K23-111}{5, p.~111}{\(e=\Hl{e}\alpha\)}{\(e=\Hl{e'}\alpha\)}{So a few lines earlier.}
\Mis{125}{or-f-K23-111}{5, p.~111}{\(\ldots(\eta_{\Hl{\alpha+1}}-\eta_{\alpha+r-1})\}^{q^{e'}}\)}{\(\ldots(\eta_{\Hl{\alpha-1}}-\eta_{\alpha+r-1})\}^{q^{e'}}\)}{So in the two formulas before it and on p.~\Go{en-f-K23-112}{112}.}
\MisW{126}{or-f-K23-112}{5, p.~112}{\(x^{m\cdot g^{p-2}})=z^{p-1}+z^{p-2}+\ldots z+1\)}{\(x^{m\cdot g^{p-2}})=z^{p-1}+z^{p-2}+\ldots\Hl{+} z+1\)}{}
\MisW{127}{or-f-K23-114}{5, p.~114}{zweite Periode \Hl{\(\eta\)} als ganze rationale}{zweite Periode \Hl{\(\eta_1\)} als ganze rationale}{\(\eta_1=\Theta(\eta)\) follows.}
\Mis{128}{or-f-K23-114}{5, p.~114}{\(y)F(\Theta y)\Hl{(F}\Theta\Theta y)\ldots F(\Theta^{(e-1)}\)}{\(y)F(\Theta y)\Hl{F(}\Theta\Theta y)\ldots F(\Theta^{(e-1)}\)}{So in the formula before it.}
\Mis{129}{or-f-K23-114}{5, p.~114}{\(\varphi(y)\Hl{=}0 \Mo{q}\)}{\(\varphi(y)\Hl{\equiv}0 \Mo{q}\)}{``Congruenz'' stands before it. In the Göttingen copy corrected by hand.}
\Mis{130}{or-f-K23-114}{5, p.~114}{\(\varphi(\Hl{g})=0\)}{\(\varphi(\Hl{y})=0\)}{}
\Mis{131}{or-f-K23-115}{5, p.~115}{\(r\Hl{\equiv} r'\alpha\)}{\(r\Hl{=} r'\alpha\)}{So on p.~\Go{en-f-K23-111}{111}; \(\alpha\) is a divisor of \(r\).}
\Mis{132}{or-f-K23-116}{5, p.~116}{\(F(\Hl{\eta_k^{q^{h}})}\equiv F(\eta_{rh+k})\)}{\(F(\Hl{\eta_k)^{q^{h}}}\equiv F(\eta_{rh+k})\)}{The power is taken of \(F(\eta_k)\), so on p.~\Go{en-f-K23-115}{115}.}
\Mis{133}{or-f-K21-319}{6, p.~319}{Wiss. zu Berlin vom März \Hl{1845}.)}{Wiss. zu Berlin vom März \Hl{1846}.)}{The report is in the volume for 1846 of the academy; it cites Kronecker's dissertation, which appeared in 1845.}
\Mis{134}{or-f-K21-320}{6, p.~320}{\(m\lambda\Hl{-}1\)}{\(m\lambda\Hl{+}1\)}{The print of 1846 has the plus sign (K. Chemla, \emph{SIGMA}~20 (2024), 066, note~79). In the Göttingen copy corrected by hand.}
\MisW{135}{or-f-K21-323}{6, p.~323}{bestimmte Anzahl idealer \Hl{Primfatoren}.}{bestimmte Anzahl idealer \Hl{Primfactoren}.}{}
\MisW{136}{or-f-K21-324}{6, p.~324}{complexen Zahlen \Hl{machen}, nenne ich}{complexen Zahlen \Hl{werden}, nenne ich}{\emph{Uncertain.} The verb has no object. Perhaps a word is missing instead: "welche dieselbe \(\ldots\) machen".}
\Mis{137}{or-f-K21-324}{6, p.~324}{Disquisitiones \Hl{arihmeticae}}{Disquisitiones \Hl{arithmeticae}}{}
\MisW{138}{or-f-K27-328}{7, p.~328}{also, vermöge (\Hl{1}.), und weil \(ef=\lambda-1\)}{also, vermöge (\Hl{3}.), und weil \(ef=\lambda-1\)}{The sum of the coefficients \(m\) is taken from (3.). An old hand corrects the figure.}
\Mis{139}{or-f-K27-330}{7, p.~330}{\(u_r+\Hl{\overset{k+1}{m}_{1}}u_{r+1}+\overset{k}{m}_{2}\)}{\(u_r+\Hl{\overset{k}{m}_{1}}u_{r+1}+\overset{k}{m}_{2}\)}{From (2.).}
\Mis{140}{or-f-K27-333}{7, p.~333}{nun die \Hl{sieben} gefundenen Sätze}{nun die \Hl{so eben} gefundenen Sätze}{There are two theorems, just proved. An old hand corrects the word.}
\Mis{141}{or-f-K27-334}{7, p.~334}{\(N\psi(\eta) \Hl{=} \lambda^{e}-\lambda^{e-1}(\varphi(\eta\)}{\(N\psi(\eta) \Hl{\equiv} \lambda^{e}-\lambda^{e-1}(\varphi(\eta\)}{It is a congruence, mod. \(q\).}
\MisW{142}{or-f-K27-335}{7, p.~335}{zum Exponenten \Hl{von }\(f\) (einem Divisor}{zum Exponenten \(f\) (einem Divisor}{\(f\) itself is the exponent, so on p.~\Go{en-f-K27-336}{336}.}
\Mis{143}{or-f-K27-336}{7, p.~336}{\(\alpha^{q^2})\ldots f(\alpha^{\Hl{p^{f-1}}}), \mo{q}\)}{\(\alpha^{q^2})\ldots f(\alpha^{\Hl{q^{f-1}}}), \mo{q}\)}{From (2.) with \(h=f-1\).}
\Mis{144}{or-f-K27-336}{7, p.~336}{\(\Hl{p}\equiv\gamma^{re}, \mo{\lambda}\)}{\(\Hl{q}\equiv\gamma^{re}, \mo{\lambda}\)}{\(q\) is the prime whose value as a power of \(\gamma\) is sought.}
\Mis{145}{or-f-K27-336}{7, p.~336}{\((\alpha^{\Hl{g^m}}))^{1+q+q^2+\cdots+q^{f-1}}\)}{\((\alpha^{\Hl{\gamma^m}}))^{1+q+q^2+\cdots+q^{f-1}}\)}{The primitive root of \(\lambda\) is \(\gamma\), so in (4.) and (5.).}
\Mis{146}{or-f-K27-336}{7, p.~336}{\(\prod f(\alpha^{\Hl{g^m}}) \equiv 0, \mo{q}\)}{\(\prod f(\alpha^{\Hl{\gamma^m}}) \equiv 0, \mo{q}\)}{The primitive root of \(\lambda\) is \(\gamma\).}
\Mis{147}{or-f-K27-336}{7, p.~336}{\(f(\alpha^{\Hl{g}})\)}{\(f(\alpha^{\Hl{\gamma}})\)}{The primitive root of \(\lambda\) is \(\gamma\).}
\Mis{148}{or-f-K27-336}{7, p.~336}{\(f(\alpha^{\Hl{g^2}})\)}{\(f(\alpha^{\Hl{\gamma^2}})\)}{The primitive root of \(\lambda\) is \(\gamma\).}
\Mis{149}{or-f-K27-337}{7, p.~337}{\((\eta)+\ldots+\alpha^{f-1}\varphi_{\Hl{e}-1}(\eta)\)}{\((\eta)+\ldots+\alpha^{f-1}\varphi_{\Hl{f}-1}(\eta)\)}{so in (7.)}
\Mis{150}{or-f-K27-338}{7, p.~338}{\(\eta_{e-1})+\overset{e-1}{C}_{\Hl{1}}\varphi_2(\eta_{e-1}\)}{\(\eta_{e-1})+\overset{e-1}{C}_{\Hl{2}}\varphi_2(\eta_{e-1}\)}{}
\Mis{151}{or-f-K27-338}{7, p.~338}{\(\overset{e-1}{C}_{f-1}\varphi_{f-1}\Hl{\varphi_{f-1}}(\eta_{e-1}\)}{\(\overset{e-1}{C}_{f-1}\varphi_{f-1}(\eta_{e-1}\)}{\(\varphi_{f-1}\) is printed twice.}
\Mis{152}{or-f-K27-338}{7, p.~338}{\(+\ldots+C_{f-1}\varphi_{\Hl{(f-1)}}(\eta)\)}{\(+\ldots+C_{f-1}\varphi_{\Hl{f-1}}(\eta)\)}{}
\Mis{153}{or-f-K27-339}{7, p.~339}{\(\varphi(\eta)\), \Hl{\(\varphi(\eta_1)\), \(\varphi(\eta_2)\)}, \(\ldots\)}{\(\varphi(\eta)\), \Hl{\(\varphi_1(\eta)\), \(\varphi_2(\eta)\)}, \(\ldots\)}{The \(f\) conditions belong to \(\varphi\), \(\varphi_1\), \(\ldots\), \(\varphi_{f-1}\).}
\Mis{154}{or-f-K27-339}{7, p.~339}{\(\Hl{+}\varphi_{f-1}(u_r) \equiv 0, \mo{q}\)}{\(\varphi_{f-1}(u_r) \equiv 0, \mo{q}\)}{The congruences are listed, not added.}
\Mis{155}{or-f-K27-341}{7, p.~341}{\(\Hl{u=\eta_r}\)}{\(\Hl{\eta=u_r}\)}{so everywhere else on this page and in § 5}
\Mis{156}{or-f-K27-341}{7, p.~341}{\(f(\alpha)\Hl{=}0, \mo{q}\)}{\(f(\alpha)\Hl{\equiv}0, \mo{q}\)}{}
\Mis{157}{or-f-K27-342}{7, p.~342}{\(\varphi(\eta)=f(\alpha)\)}{\(\varphi(\eta)=f(\alpha)\Hl{g(\alpha)}\)}{two factors are meant; three lines further on \(\varphi(\eta)=f(\alpha)g(\alpha)\)}
\Mis{158}{or-f-K27-343}{7, p.~343}{\(\Hl{\Psi'}(\eta)\)}{\(\Hl{\psi'}(\eta)\)}{the number whose norm contains \(q\) once is the small \(\psi'\); \(\Psi'\) is formed from it only afterwards}
\Mis{159}{or-f-K27-343}{7, p.~343}{\(\Hl{\Psi'(\eta)\Psi'(\eta_1)\Psi'(\eta_2)\ldots\Psi'(\eta_{e-1})}\)}{\(\Hl{\psi'(\eta)\psi'(\eta_1)\psi'(\eta_2)\ldots\psi'(\eta_{e-1})}\)}{the norm of \(\psi'(\eta)\), as in the definition at the top of the page}
\Mis{160}{or-f-K27-343}{7, p.~343}{\(\Hl{\Psi'}(u)\equiv 0, \mo{q}\)}{\(\Hl{\psi'}(u)\equiv 0, \mo{q}\)}{as \(\psi(u)\equiv 0\) in the definition; \(\Psi'(u)\) is not divisible by \(q\)}
\Mis{161}{or-f-K27-343}{7, p.~343}{\(\Hl{\psi(\eta_1)\psi(\eta_2)\ldots\psi(\eta_{e-1})}\)}{\(\Hl{\psi'(\eta_1)\psi'(\eta_2)\ldots\psi'(\eta_{e-1})}\)}{otherwise \(\Psi'\) would be the same as \(\Psi\)}
\Mis{162}{or-f-K27-344}{7, p.~344}{\(f(\alpha)\Psi'(\eta_r))^{\mu}P^{\mu} = q^{\mu}\)}{\(f(\alpha)\Hl{(}\Psi'(\eta_r))^{\mu}P^{\mu} = q^{\mu}\)}{the opening bracket is missing}
\Mis{163}{or-f-K27-344}{7, p.~344}{\(f(\alpha)(\Hl{\Psi}(\eta_r))^{\mu}\)}{\(f(\alpha)(\Hl{\Psi'}(\eta_r))^{\mu}\)}{from the formula before it; for \(\Psi\) it is the assumption}
\Mis{164}{or-f-K27-344}{7, p.~344}{\(\Hl{\Psi'}(\eta)\)}{\(\Hl{\Psi}(\eta)\)}{the comparison is between \(\Psi\) and \(\Psi'\)}
\Mis{165}{or-f-K27-345}{7, p.~345}{\(\Hl{\varphi(\eta_r)}(\Psi(\eta_r))^{\mu}\)}{\(\Hl{\varphi_k(\eta)}(\Psi(\eta_r))^{\mu}\)}{so in the three formulas before it}
\Mis{166}{or-f-K27-345}{7, p.~345}{Modul \Hl{\(q^{n}\)} ausgedrückt, welche}{Modul \Hl{\(q^{\mu}\)} ausgedrückt, welche}{the congruences just found hold for the modulus \(q^{\mu}\)}
\Mis{167}{or-f-K27-345}{7, p.~345}{für die \Hl{Rechnnng} mit den realen}{für die \Hl{Rechnung} mit den realen}{}
\Mis{168}{or-f-K27-345}{7, p.~345}{\(\alpha)(\Psi(\eta_r))^{\nu}=\Hl{q_{\nu}}R(\alpha)\)}{\(\alpha)(\Psi(\eta_r))^{\nu}=\Hl{q^{\nu}}R(\alpha)\)}{as \(q^{\mu}Q(\alpha)\) before it}
\Mis{169}{or-f-K27-346}{7, p.~346}{\(h(\alpha)(\Psi(\eta_r\Hl{)^{\mu+\nu+1}}\)}{\(h(\alpha)(\Psi(\eta_r\Hl{))^{\mu+\nu+1}}\)}{a closing bracket is missing}
\Mis{170}{or-f-K27-346}{7, p.~346}{\(f(\alpha)(\Psi(\eta_1\Hl{)^{\mu}} \equiv 0\)}{\(f(\alpha)(\Psi(\eta_1\Hl{))^{\mu}} \equiv 0\)}{a closing bracket is missing}
\Mis{171}{or-f-K27-346}{7, p.~346}{\((\Psi(\eta_{e-1}\Hl{)^{\mu}} \equiv 0, \mo{q^{\mu}}\)}{\((\Psi(\eta_{e-1}\Hl{))^{\mu}} \equiv 0, \mo{q^{\mu}}\)}{a closing bracket is missing}
\Mis{172}{or-f-K27-347}{7, p.~347}{Primzahl \Hl{\(q\)}, \(m''\) Primfactoren}{Primzahl \Hl{\(q'\)}, \(m''\) Primfactoren}{the second prime number is called \(q'\) in the formula that follows}
\Mis{173}{or-f-K27-347}{7, p.~347}{\(\Hl{\varphi(\alpha^{g})\varphi(\alpha^{g^2})\ldots\varphi(\alpha^{g^{\lambda-2}})}\)}{\(\Hl{\varphi(\alpha^{\gamma})\varphi(\alpha^{\gamma^2})\ldots\varphi(\alpha^{\gamma^{\lambda-2}})}\)}{The primitive root of \(\lambda\) is \(\gamma\), as further up on the page; \(g\) is not introduced. The same in the four products that follow, here and on p.~\Go{en-f-K27-348}{348}.}
\Mis{174}{or-f-K27-347}{7, p.~347}{\(\Hl{\varphi(\alpha^{g})\varphi(\alpha^{g^2})\ldots\varphi(\alpha^{g^{\lambda-2}})}\)}{\(\Hl{\varphi(\alpha^{\gamma})\varphi(\alpha^{\gamma^2})\ldots\varphi(\alpha^{\gamma^{\lambda-2}})}\)}{\(\gamma\) for \(g\), as before}
\Mis{175}{or-f-K27-347}{7, p.~347}{\(\Hl{\varphi(\alpha^{g})\varphi(\alpha)^{g^2})\ldots\varphi(\alpha^{g^{\lambda-2}})}\)}{\(\Hl{\varphi(\alpha^{\gamma})\varphi(\alpha^{\gamma^2})\ldots\varphi(\alpha^{\gamma^{\lambda-2}})}\)}{a bracket has slipped in, and \(g\) stands for \(\gamma\)}
\Mis{176}{or-f-K27-348}{7, p.~348}{\(\Hl{\varphi(\alpha^{g})\varphi(\alpha^{g^2})\ldots\varphi(\alpha^{g^{\lambda-2}})}\)}{\(\Hl{\varphi(\alpha^{\gamma})\varphi(\alpha^{\gamma^2})\ldots\varphi(\alpha^{\gamma^{\lambda-2}})}\)}{\(\gamma\) for \(g\), as on p.~\Go{en-f-K27-347}{347}}
\Mis{177}{or-f-K27-348}{7, p.~348}{\(\Hl{\varphi(\alpha^{g})\varphi(\alpha^{g^2})\ldots\varphi(\alpha^{g^{\lambda-2}})}\)}{\(\Hl{\varphi(\alpha^{\gamma})\varphi(\alpha^{\gamma^2})\ldots\varphi(\alpha^{\gamma^{\lambda-2}})}\)}{\(\gamma\) for \(g\), as before}
\MisW{178}{or-f-K27-348}{7, p.~348}{zwar jeden \Hl{\(m\)mal}; weshalb er denn}{zwar jeden \Hl{\(m f \)mal}; weshalb er denn}{so on p.~\Go{en-f-K27-347}{347}; only then does divisibility by \(q^{mf}\) follow}
\Mis{179}{or-f-K27-348}{7, p.~348}{zwar jeden \Hl{\(m'\)mal}, weshalb er}{zwar jeden \Hl{\(m'f'\)mal}, weshalb er}{so on p.~\Go{en-f-K27-347}{347}; only then does divisibility by \(q'^{m'f'}\) follow}
\Mis{180}{or-f-K27-349}{7, p.~349}{\((f(\alpha))^{\lambda} \Hl{=} f(1), \mo{\lambda}\)}{\((f(\alpha))^{\lambda} \Hl{\equiv} f(1), \mo{\lambda}\)}{}
\Mis{181}{or-f-K27-349}{7, p.~349}{eine \Hl{belibige} veränderliche Größe}{eine \Hl{beliebige} veränderliche Größe}{}
\Mis{182}{or-f-K27-349}{7, p.~349}{dem \Hl{vohergehenden} Paragraphen}{dem \Hl{vor hergehenden} Paragraphen}{}
\Mis{183}{or-f-K27-350}{7, p.~350}{\(I(\alpha^{\gamma^2})\ldots I(\alpha^{\gamma^{\Hl{\lambda-1}}})\)}{\(I(\alpha^{\gamma^2})\ldots I(\alpha^{\gamma^{\Hl{\lambda-2}}})\)}{\(\lambda-1\) factors, from \(\gamma^0\) to \(\gamma^{\lambda-2}\), as on p.~\Go{en-f-K27-346}{346}; \(\alpha^{\gamma^{\lambda-1}}\) is \(\alpha\) again}
\Mis{184}{or-f-K27-350}{7, p.~350}{\(\alpha^{\gamma})I(\alpha^{\gamma^2})\ldots I(\alpha^{\gamma^{\Hl{\lambda-1}}})\)}{\(\alpha^{\gamma})I(\alpha^{\gamma^2})\ldots I(\alpha^{\gamma^{\Hl{\lambda-2}}})\)}{The norm has \(\lambda-1\) factors, with exponents from \(\gamma^{0}\) to \(\gamma^{\lambda-2}\), as on p.~\Go{en-f-K27-346}{346}. The formula for \(NI(\alpha)\) further up on the page has the same misprint.}
\MisW{185}{or-f-K27-351}{7, p.~351}{\(\Hl{\Phi = 0, \quad \Phi_1 = 0, \quad \Phi_2 = 0, \quad \ldots \quad \Phi_{f-1} = 0}\)}{\(\Hl{\Phi \equiv 0, \quad \Phi_1 \equiv 0, \quad \Phi_2 \equiv 0, \quad \ldots \quad \Phi_{f-1} \equiv 0}\)}{these are congruences}
\Mis{186}{or-f-K27-351}{7, p.~351}{\(\Hl{\Phi' = 0, \quad \Phi_1' = 0, \quad \Phi_2' = 0}\)}{\(\Hl{\Phi' \equiv 0, \quad \Phi_1' \equiv 0, \quad \Phi_2' \equiv 0}\)}{these are congruences}
\Mis{187}{or-f-K27-351}{7, p.~351}{\(\Phi_{\Hl{f-1}}' = 0, \mo{q'^{\mu'}}\)}{\(\Phi_{\Hl{f'-1}}' = 0, \mo{q'^{\mu'}}\)}{there are \(f'\) congruences; so further down the page}
\Mis{188}{or-f-K27-351}{7, p.~351}{\(\Phi_{f-1}' \Hl{=} 0, \mo{q'^{\mu'}}\)}{\(\Phi_{f-1}' \Hl{\equiv} 0, \mo{q'^{\mu'}}\)}{this is a congruence}
\Mis{189}{or-f-K27-351}{7, p.~351}{\(q^{\mu}\), \(\Phi'\), \Hl{\(\Phi_1\)}, \(\ldots\) \(\Phi_{f'-1}'\),}{\(q^{\mu}\), \(\Phi'\), \Hl{\(\Phi_1'\)}, \(\ldots\) \(\Phi_{f'-1}'\),}{}
\Mis{190}{or-f-K27-352}{7, p.~352}{\(\displaystyle \alpha^{\frac{1}{2}(\lambda-1)})F(\alpha^{\frac{1}{2}(\lambda+1)}\)}{\(\displaystyle \alpha^{\frac{1}{2}(\lambda-1)})F(\alpha^{\frac{1}{2}(\lambda+1)}\Hl{)}\)}{the closing bracket is missing}
\Mis{191}{or-f-K27-353}{7, p.~353}{\(\Hl{I}(\alpha)\cdot M(\alpha)\)}{\(\Hl{f}(\alpha)\cdot M(\alpha)\)}{by assumption \(f(\alpha)M(\alpha)\) is actual, and the next product is formed from it}
\MisW{192}{or-f-K27-355}{7, p.~355}{eine bestimmte \Hl{Zahl}, welche, mit}{eine bestimmte \Hl{Classe}, welche, mit}{\emph{Uncertain.} What is determined, and is composed with the class, is a class and not a single number; perhaps his own loose wording.}
\Mis{193}{or-f-K27-358}{7, p.~358}{Periode von \Hl{\(f\)} Gliedern bildenden}{Periode von \Hl{\(f'\)} Gliedern bildenden}{only the equation of degree \(f'\) removes the powers above \(\alpha^{f'-1}\)}
\Mis{194}{or-f-K27-358}{7, p.~358}{\(F_2(\Hl{u})\)}{\(F_2(\Hl{\alpha})\)}{}
\Mis{195}{or-f-K27-358}{7, p.~358}{\(\Hl{u_1}=\eta\)}{\(\Hl{u}=\eta\)}{\(u_1=\eta\) belongs to \(F_1(\alpha)\)}
\Mis{196}{or-f-K27-362}{7, p.~362}{\(r^{-\Hl{m}} = \alpha\)}{\(r^{-\Hl{\mu}} = \alpha\)}{with \(m\equiv h\mu\) only this gives \(\psi(r)=\psi_k(\alpha^{h})\); so in the French memoir of 1851, \(r^{-\frac{p-1}{\lambda}}=\alpha\)}
\Mis{197}{or-f-K27-362}{7, p.~362}{\(g^{p-1-\Hl{m}} \equiv u, \mo{p}\)}{\(g^{p-1-\Hl{\mu}} \equiv u, \mo{p}\)}{\(u\) corresponds to \(\alpha=r^{-\mu}\); checked by calculation for \(\lambda=5\), \(p=11\) and \(31\)}
\Mis{198}{or-f-K27-362}{7, p.~362}{\(\text{ also auch } \psi(\Hl{\alpha}) \equiv \psi_k\)}{\(\text{ also auch } \psi(\Hl{g}) \equiv \psi_k\)}{\(g\) is put for \(r\), as on p.~\Go{en-f-K27-361}{361}}
\Mis{199}{or-f-K27-362}{7, p.~362}{ferner \Hl{\(m^{h}\)} diejenige positive}{ferner \Hl{\(m_h\)} diejenige positive}{so in the congruence that follows}
\MisW{200}{or-f-K27-362}{7, p.~362}{\Hl{seinen idealen Primfactor} bestimmt}{\Hl{seine idealen Primfactoren} bestimmt}{\emph{Uncertain.} The product consists of \(\frac{1}{2}(\lambda-1)\) ideal prime factors, not of one.}
\Mis{201}{or-f-K27-363}{7, p.~363}{\((\alpha^2)^{m_2}\Hl{\cdot} f(\alpha^{\lambda-1})^{m_{\lambda-1}}\)}{\((\alpha^2)^{m_2}\Hl{\ldots} f(\alpha^{\lambda-1})^{m_{\lambda-1}}\)}{the dots for the factors between are missing}
\Mis{202}{or-f-K27-364}{7, p.~364}{\(hm_h, \mo{\lambda}\)}{\(hm_h\Hl{\equiv 1}, \mo{\lambda}\)}{so on p.~\Go{en-f-K27-362}{362}}
\Mis{203}{or-f-K27-366}{7, p.~366}{\(\displaystyle x^2-xy+\frac{1}{4}(\lambda\Hl{-}1)y^2\)}{\(\displaystyle x^2-xy+\frac{1}{4}(\lambda\Hl{+}1)y^2\)}{So twice above. In the Göttingen copy corrected by hand.}
\Mis{204}{or-f-K27-367}{7, p.~367}{\(\Hl{\varphi(\alpha)}\)}{\(\Hl{f(\alpha)}\)}{\(\varphi(\alpha)\) is to be equivalent to the quotient \(\frac{f(\alpha)}{f(\alpha^{-1})}\), a power of which is actual}
\MisW{205}{or-f-K30-2}{8, p.~2}{diagonal (of \Hl{te} oblong). The fourth}{diagonal (of \Hl{the} oblong). The fourth}{}
\Mis{206}{or-f-K30-2}{8, p.~2}{are four \Hl{dissimmilar} sides of a}{are four \Hl{dissimilar} sides of a}{}
\Mis{207}{or-f-K30-3}{8, p.~3}{\(\displaystyle \frac{1}{2}(\frac{a^2}{b}-\Hl{c})+\frac{1}{2}(\frac{a^2}{c}\)}{\(\displaystyle \frac{1}{2}(\frac{a^2}{b}-\Hl{b})+\frac{1}{2}(\frac{a^2}{c}\)}{the base is the sum of the two legs, as in the construction on p.~\Go{en-f-K30-4}{4}}
\Mis{208}{or-f-K30-4}{8, p.~4}{\(\displaystyle AD=(\frac{a^2}{b}-b)+\frac{1}{2}(\frac{a^2}{c}\)}{\(\displaystyle AD=\Hl{\frac{1}{2}}(\frac{a^2}{b}-b)+\frac{1}{2}(\frac{a^2}{c}\)}{\(AD=DE+AE\), and so in no. 36 on p.~\Go{en-f-K30-3}{3}}
\MisW{209}{or-f-K30-4}{8, p.~4}{nach \Hl{den} pythagoräischen Lehrsatze}{nach \Hl{dem} pythagoräischen Lehrsatze}{}
\MisW{210}{or-f-K30-5}{8, p.~5}{\(BE\) \Hl{entsprechenden} Kathete gleich}{\(BE\) \Hl{entsprechende} Kathete gleich}{}
\Mis{211}{or-f-K30-5}{8, p.~5}{Dreiecks \Hl{\(AE\)} verlängert, bis}{Dreiecks \Hl{\(BE\)} verlängert, bis}{the height of the triangle \(ABC\) is \(BE\); its prolongation meets the circle in \(D\)}
\Mis{212}{or-f-K30-5}{8, p.~5}{sind, und \Hl{mnltiplicirt}, um zwei}{sind, und \Hl{multiplicirt}, um zwei}{}
\Mis{213}{or-f-K30-6}{8, p.~6}{\(f(a^{2}-b^{2})\Hl{-}ab(e^{2}-f^{2}\)}{\(f(a^{2}-b^{2})\Hl{+}ab(e^{2}-f^{2}\)}{In Fig. 4 the point \(E\) lies between \(F\) and \(C\), so \(AE=AF+FE\) and \(CE=CF-FE\): minus in \(CD\), plus in \(DA\).}
\Mis{214}{or-f-K30-7}{8, p.~7}{gültig. Daß \Hl{namentlieh} viele der}{gültig. Daß \Hl{namentlich} viele der}{}
\MisW{215}{or-f-K30-8}{8, p.~8}{andern Diagonal \Hl{\(AE\)}. Wir erhalten}{andern Diagonal \Hl{\(AC\)}. Wir erhalten}{}
\Mis{216}{or-f-K30-9}{8, p.~9}{\(\displaystyle \frac{2r^{2}\alpha'}{\Hl{\beta}}=\frac{py}{z}+2m-\frac{qz}{y}\)}{\(\displaystyle \frac{2r^{2}\alpha'}{\Hl{\beta'}}=\frac{py}{z}+2m-\frac{qz}{y}\)}{From (5.); so in the next line. In the Göttingen copy corrected by hand.}
\Mis{217}{or-f-K30-11}{8, p.~11}{\(\gamma xy^{2}-(\Hl{a}x^{2}-2c(\alpha+\gamma)\)}{\(\gamma xy^{2}-(\Hl{\alpha}x^{2}-2c(\alpha+\gamma)\)}{as in (14.) and (19.)}
\Mis{218}{or-f-K30-11}{8, p.~11}{\(2c(\alpha+\gamma)\Hl{x}-\gamma k^{2})x-k^{2}\)}{\(2c(\alpha+\gamma)\Hl{y}-\gamma k^{2})x-k^{2}\)}{from (12.), ordered by powers of \(x\)}
\MisW{219}{or-f-K30-13}{8, p.~13}{und nothwendig, \Hl{das} \(c\) eine rationale}{und nothwendig, \Hl{daß} \(c\) eine rationale}{}
\Mis{220}{or-f-K30-13}{8, p.~13}{\(\xi=\Hl{2}\)}{\(\displaystyle \xi=\Hl{\frac{3}{4}}\)}{\(\alpha=\frac{3}{8}\) and all the numbers that follow belong to \(\xi=\frac{3}{4}\); \(\xi=2\) would give \(\alpha=\frac{21}{16}\)}
\Mis{221}{or-f-K30-13}{8, p.~13}{\(\displaystyle \Hl{\gamma}=\frac{21}{64}\)}{\(\displaystyle \Hl{\delta}=\frac{21}{64}\)}{}
\Mis{222}{or-f-K30-13}{8, p.~13}{\(\displaystyle \eta=\Hl{\frac{4}{5}}\)}{\(\displaystyle \eta=\Hl{\frac{12}{5}}\)}{\(\gamma=\frac{7}{15}\) and all the numbers that follow belong to \(\eta=\frac{12}{5}\); \(\eta=\frac{4}{5}\) would give \(\gamma=-\frac{3}{5}\)}
\Mis{223}{or-f-K30-15}{8, p.~15}{\(\gamma)zx-z(\gamma z+k^{2}\Hl{z})=0\)}{\(\gamma)zx-z(\gamma z+k^{2}\Hl{\alpha})=0\)}{from (19.); so in (22.)}
\Mis{224}{or-f-K30-15}{8, p.~15}{\(zz=-k^{2}x^{2}\)}{\(zz\Hl{'}=-k^{2}x^{2}\)}{product of the two roots of (19.)}
\Mis{225}{or-f-K30-15}{8, p.~15}{\((4c^{2}\alpha^{2}+k^{2}(\alpha-\gamma)^{2})^{2}\)}{\(\Hl{\gamma}(4c^{2}\alpha^{2}+k^{2}(\alpha-\gamma)^{2})^{2}\)}{from (21.) with \(x''\) and \(z'\); only so does (25.) follow}
\Mis{226}{or-f-K30-16}{8, p.~16}{\(\displaystyle = (\frac{(\eta\Hl{+}c)^{2}-1}{2\eta})\cdot(\frac{y^{2}+k^{2}}{2y}\)}{\(\displaystyle = (\frac{(\eta\Hl{-}c)^{2}-1}{2\eta})\cdot(\frac{y^{2}+k^{2}}{2y}\)}{this factor is \(\gamma\); so in (11.)}
\Mis{227}{or-f-K30-18}{8, p.~18}{wenn \Hl{\(-\frac{k^{2}}{\eta}\) statt \(\eta\)} gesetzt}{wenn \Hl{\(-\frac{k^{2}}{\xi}\) statt \(\xi\)} gesetzt}{this change turns each value in (28.) into the other; the one with \(\eta\) does not}
\Mis{228}{or-f-K30-19}{8, p.~19}{\(\displaystyle +c\gamma)z\Hl{-\alpha z^{2}}]x-\frac{k^{2}}{\eta}\)}{\(\displaystyle +c\gamma)z\Hl{+\alpha\eta z^{2}}]x-\frac{k^{2}}{\eta}\)}{from (31.); only so is \(x=\eta\) a root for the value of \(z\) that follows}
\Mis{229}{or-f-K30-19}{8, p.~19}{\(((\xi+\Hl{c^{2})}-1)(\xi-\eta)(\eta^{2}\)}{\(((\xi+\Hl{c)^{2}}-1)(\xi-\eta)(\eta^{2}\)}{as in (33.)}
\Mis{230}{or-f-K30-19}{8, p.~19}{\(\displaystyle \frac{(\xi+c)^{2}-1}{2\xi})\cdot(\frac{x^{2}+k}{2x})\)}{\(\displaystyle \frac{(\xi+c)^{2}-1}{2\xi})\cdot(\frac{x^{2}+k^{2}}{2x})\)}{as in (11.)}
\Mis{231}{or-f-K24a-134}{9, p.~134}{\(x^{\lambda}-z^{\lambda}\Hl{\equiv} y^{\lambda}\)}{\(x^{\lambda}-z^{\lambda}\Hl{=} y^{\lambda}\)}{it is the equation itself in another form}
\MisW{232}{or-f-K24a-138}{9, p.~138}{\(u-v\), \(u-\alpha v\), \Hl{\(u-\alpha^{2}v\)} den Factor}{\(u-v\), \(u-\alpha v\), \Hl{\(u-\alpha^{2}v\) etc.} den Factor}{there are \(\lambda\) factors; with etc. on p.~\Go{en-f-K24a-135}{135}}
\Mis{233}{or-f-K24c-306}{9, p.~306}{\(\Delta\) die \Hl{Determinente} der Größen:}{\(\Delta\) die \Hl{Determinante} der Größen:}{}
\Mis{234}{or-f-K24c-307}{9, p.~307}{\(+gg_{\lambda-3}-g_{\lambda-2})\beta^{\lambda-2}\)}{\(+\Hl{\ldots+(}gg_{\lambda-3}-g_{\lambda-2})\beta^{\lambda-2}\)}{the dots and the opening bracket are missing}
\Mis{235}{or-f-K24c-309}{9, p.~309}{liegen. Bezeichnet \Hl{nnn} \(t_{s}\) die}{liegen. Bezeichnet \Hl{nun} \(t_{s}\) die}{}
\Mis{236}{or-f-K24c-309}{9, p.~309}{\(\displaystyle \ldots\frac{(-1)^{n}B_{n-1}x^{2}}{\Pi_{2}\Pi_{2n-2}}\)}{\(\displaystyle \ldots\Hl{+}\frac{(-1)^{n}B_{n-1}x^{2}}{\Pi_{2}\Pi_{2n-2}}\)}{The sign before the last term is missing. The term with \(B_k\) has the sign \((-1)^{k-1}\), so for \(k=n-1\) the sign \((-1)^{n}\), which already stands in the numerator.}
\Mis{237}{or-f-K24c-309}{9, p.~309}{als \(g\) ist. \Hl{Hierdnrch} erhält man}{als \(g\) ist. \Hl{Hierdurch} erhält man}{}
\MisW{238}{or-f-K24c-310}{9, p.~310}{wobei zu \Hl{bemerhen} ist, daß \(X(0)=0\),}{wobei zu \Hl{bemerken} ist, daß \(X(0)=0\),}{}
\Mis{239}{or-f-K24c-310}{9, p.~310}{\(\displaystyle -\frac{(-1)^{n}2g}{(2\pi)^{\Hl{n}}}(\frac{1}{g^{2n}}\)}{\(\displaystyle -\frac{(-1)^{n}2g}{(2\pi)^{\Hl{2n}}}(\frac{1}{g^{2n}}\)}{from the series before}
\Mis{240}{or-f-K24c-311}{9, p.~311}{\(g^{2n}-1\) nicht \Hl{dusch} \(\lambda\) theilbar}{\(g^{2n}-1\) nicht \Hl{durch} \(\lambda\) theilbar}{}
\Mis{241}{or-f-K24c-311}{9, p.~311}{\(\frac{D}{\Delta}\), die \Hl{Untersuchnng} zu führen,}{\(\frac{D}{\Delta}\), die \Hl{Untersuchung} zu führen,}{}
\Mis{242}{or-f-K24c-312}{9, p.~312}{wirklich \Hl{zn} \Sp{ganzen} complexen}{wirklich \Hl{zu} \Sp{ganzen} complexen}{}
\Mis{243}{or-f-K24c-313}{9, p.~313}{\(r_{\Hl{\mu\mu 1}}^{k}\)}{\(r_{\Hl{\mu-1}}^{k}\)}{}
\Mis{244}{or-f-K24c-313}{9, p.~313}{unter \Hl{einer} gemeinschaftlichen,}{unter \Hl{einen} gemeinschaftlichen,}{goes with ``Nenner''}
\Mis{245}{or-f-K24c-313}{9, p.~313}{\(\alpha^{g})^{m_{2}}\ldots e(\alpha^{g^{\Hl{\mu-1}}})^{m_{\mu-1}}\)}{\(\alpha^{g})^{m_{2}}\ldots e(\alpha^{g^{\Hl{\mu-2}}})^{m_{\mu-1}}\)}{so in the next formula}
\Mis{246}{or-f-K24c-314}{9, p.~314}{\(\alpha^{2}+\ldots+(\lambda-1)\alpha^{\lambda-1})=-\)}{\(\alpha^{2}+\ldots+(\lambda-1)\alpha^{\lambda-1})=-\Hl{\lambda}\)}{so on p.~\Go{en-f-K24c-315}{315}}
\Mis{247}{or-f-K24c-315}{9, p.~315}{\(\alpha^{g^{2}}+\ldots+2g_{\lambda-2}\alpha^{g^{\Hl{\lambda-1}}})\)}{\(\alpha^{g^{2}}+\ldots+2g_{\lambda-2}\alpha^{g^{\Hl{\lambda-2}}})\)}{}
\Mis{248}{or-f-K24c-315}{9, p.~315}{\(\displaystyle \frac{g(1+\alpha^{g})}{1-\Hl{a^{g}}}\)}{\(\displaystyle \frac{g(1+\alpha^{g})}{1-\Hl{\alpha^{g}}}\)}{italic a for Greek alpha}
\Mis{249}{or-f-K24c-316}{9, p.~316}{\(\ldots+m_{\mu-1}g^{\Hl{(\mu-2)(\mu-1)}}\)}{\(\ldots+m_{\mu-1}g^{\Hl{2(\mu-2)(\mu-1)}}\)}{from the general form with \(n=\mu-1\)}
\Mis{250}{or-f-K24c-317}{9, p.~317}{Klassen der \Hl{ans} \(\lambda^{\text{ten}}\) Wurzeln}{Klassen der \Hl{aus} \(\lambda^{\text{ten}}\) Wurzeln}{}
\Mis{251}{or-f-K24c-318}{9, p.~318}{ist jede \Hl{ans} \(\lambda^{\text{ten}}\) Wurzeln der}{ist jede \Hl{aus} \(\lambda^{\text{ten}}\) Wurzeln der}{}
\Mis{252}{or-f-K34-96}{11, p.~96}{\(\displaystyle \cdot\frac{1}{\Hl{q_{d'}^{d's}}}+\frac{\delta'(\delta'+1)}{1.2}\)}{\(\displaystyle \cdot\frac{1}{\Hl{q_{d'}'^{d's}}}+\frac{\delta'(\delta'+1)}{1.2}\)}{so in the next term}
\Mis{253}{or-f-K34-99}{11, p.~99}{\(\displaystyle le(\alpha^{g^{\Hl{\frac{1}{2}(\lambda-5)}}})\)}{\(le(\alpha^{g^{\Hl{\lambda-5}}})\)}{on p.~306 of the Berlin reports 1847 the same term has the exponent \(2\mu-4\)}
\Mis{254}{or-f-K34-100}{11, p.~100}{\(m_{\Hl{3}}l\varepsilon_1(\alpha)+m_2l\varepsilon_2(\alpha)\)}{\(m_{\Hl{1}}l\varepsilon_1(\alpha)+m_2l\varepsilon_2(\alpha)\)}{}
\Mis{255}{or-f-K34-102}{11, p.~102}{\(\displaystyle \sum\frac{s-1}{(Nf\Hl{a})^{s}}\)}{\(\displaystyle \sum\frac{s-1}{(Nf\Hl{\alpha})^{s}}\)}{italic a for Greek alpha}
\Mis{256}{or-f-K34-103}{11, p.~103}{\(\displaystyle \sum\frac{s-1}{(Nf\Hl{a})^{s}}\)}{\(\displaystyle \sum\frac{s-1}{(Nf\Hl{\alpha})^{s}}\)}{so in (20.)}
\Mis{257}{or-f-K34-103}{11, p.~103}{\(Nf(\Hl{a})<1\)}{\(Nf(\Hl{\alpha})<1\)}{italic a for Greek alpha}
\Mis{258}{or-f-K34-104}{11, p.~104}{\(\beta^{\Hl{\lambda-1}}\)}{\(\beta^{\Hl{\lambda-2}}\)}{\(\beta^{\lambda-1}=1\) already stands at the beginning}
\Mis{259}{or-f-K34-105}{11, p.~105}{\(\displaystyle c_1^{2}c_2^{4}\ldots c_{\mu-1}^{\Hl{2\mu-1}}.\sum\)}{\(\displaystyle c_1^{2}c_2^{4}\ldots c_{\mu-1}^{\Hl{2\mu-2}}.\sum\)}{below it is \(c_{\mu-1}^{\lambda-3}\)}
\MisW{260}{or-f-K34-105}{11, p.~105}{dem Producte je zweier der Größen}{dem Producte \Hl{der Differenzen }je zweier der Größen}{as in the line before}
\Mis{261}{or-f-K34-105}{11, p.~105}{\((\beta^{2},\alpha)\ldots(\beta^{\lambda-2},\alpha)\)}{\((\beta^{2},\alpha)\ldots(\beta^{\lambda-2},\alpha)\Hl{.i^{\mu}}\)}{the factor stands in the lines before and after}
\Mis{262}{or-f-K34-106}{11, p.~106}{\(\frac{\partial u_k}{\partial w_h}\), mit \Hl{Ansnahme} der beiden}{\(\frac{\partial u_k}{\partial w_h}\), mit \Hl{Ausnahme} der beiden}{}
\Mis{263}{or-f-K34-107}{11, p.~107}{\(l\Hl{\varepsilon}(\alpha^{g^{\mu-2}})z_1+l\varepsilon_2(\alpha^{g^{\mu-2}}\)}{\(l\Hl{\varepsilon_1}(\alpha^{g^{\mu-2}})z_1+l\varepsilon_2(\alpha^{g^{\mu-2}}\)}{}
\Mis{264}{or-f-K34-107}{11, p.~107}{\(x_{\Hl{\lambda-1}}\)}{\(x_{\Hl{\lambda-2}}\)}{there are \(\lambda-1\) variables, the last is \(x_{\lambda-2}\)}
\Mis{265}{or-f-K34-107}{11, p.~107}{\(e^{2v_{\mu-1}}dv\,dv_1\ldots d\Hl{a_{\mu-1}}\)}{\(e^{2v_{\mu-1}}dv\,dv_1\ldots d\Hl{v_{\mu-1}}\)}{}
\Mis{266}{or-f-K34-109}{11, p.~109}{\(\Hl{q_{d'}^{m'd'}}\)}{\(\Hl{q_{d'}'^{m'd'}}\)}{the prime number is \(q_{d'}'\), as in the lines before and after}
\Mis{267}{or-f-K34-110}{11, p.~110}{\(\varepsilon_{\mu-1}(\Hl{a})\)}{\(\varepsilon_{\mu-1}(\Hl{\alpha})\)}{}
\Mis{268}{or-f-K34-112}{11, p.~112}{\(\displaystyle \Hl{\frac{1}{2}(e-1)^{2}}\)}{\(\displaystyle \Hl{(\frac{1}{2}e-1)^{2}}\)}{the scheme has \(\frac{1}{2}e-1\) rows; rightly given for \(\Delta\) below}
\Mis{269}{or-f-K34-112}{11, p.~112}{\(\displaystyle \ldots(1-\alpha^{g^{(2f-1)\frac{1}{2}e}}\)}{\(\displaystyle \ldots(1-\alpha^{g^{(2f-1)\frac{1}{2}e}}\Hl{)}\)}{closing bracket missing}
\Mis{270}{or-f-K34-112}{11, p.~112}{\(=\varphi(\beta)\varphi\beta^{3})\varphi(\beta^{5})\ldots\varphi\)}{\(=\varphi(\beta)\varphi\Hl{(}\beta^{3})\varphi(\beta^{5})\ldots\varphi\)}{opening bracket missing}
\Mis{271}{or-f-K34-112}{11, p.~112}{\(g_{e}+g_{2e}+\ldots+\Hl{A_{(f-1)e}})\)}{\(g_{e}+g_{2e}+\ldots+\Hl{g_{(f-1)e}})\)}{the sum runs over the residues \(g_k\), as in \(A_1\)}
\Mis{272}{or-f-K34-114}{11, p.~114}{\((g\beta^{2n-1})\varphi(\beta^{2n-1})\)}{\((g\beta^{2n-1}\Hl{-1})\varphi(\beta^{2n-1})\)}{the factor is \(g\beta^{2n-1}-1\), as in the first line of the page}
\Mis{273}{or-f-K34-114}{11, p.~114}{\((g\beta^{2n-1})\varphi(\beta^{2n-1})\)}{\((g\beta^{2n-1}\Hl{-1})\varphi(\beta^{2n-1})\)}{as in the formula before}
\Mis{274}{or-f-K34-115}{11, p.~115}{\(\Phi_r(\eta)\Hl{\varphi_r}(\eta)\)}{\(\Phi_r(\eta)\Hl{\varphi_s}(\eta)\)}{\(\varphi_s(\eta)\) multiplied by \(\Phi_r(\eta)\); \(\Phi_r(\eta)\varphi_r(\eta)\) is an actual number}
\Mis{275}{or-f-K35-117}{12, p.~117}{\(\Hl{G}\)}{\(\Hl{P}\)}{\(P\) as in (1.); \(G\) is defined otherwise on p.~\Go{en-f-K35-118}{118}}
\Mis{276}{or-f-K35-118}{12, p.~118}{\(\displaystyle 2^{\mu-1}\Hl{g}\cdot\frac{P}{(2\lambda)^{\mu-1}}=\psi\)}{\(\displaystyle 2^{\mu-1}\Hl{G}\cdot\frac{P}{(2\lambda)^{\mu-1}}=\psi\)}{\(g^{\mu}+1=\lambda G\)}
\Mis{277}{or-f-K35-118}{12, p.~118}{sein; und \Hl{umgekekrt}, wenn keine}{sein; und \Hl{umgekehrt}, wenn keine}{}
\Mis{278}{or-f-K35-119}{12, p.~119}{\(\ldots+(\lambda-1)^{\Hl{2n-2}}\equiv 0, \mo{\lambda}\)}{\(\ldots+(\lambda-1)^{\Hl{2n-1}}\equiv 0, \mo{\lambda}\)}{all terms have the exponent \(2n-1\)}
\Mis{279}{or-f-K35-121}{12, p.~121}{\(\Hl{2^{2\mu}}-1\)}{\(\Hl{g^{2\mu}}-1\)}{the factor \(g^{2n}-1\) of (13.) for \(n=\mu\); so on p.~\Go{en-f-K35-122}{122}}
\Mis{280}{or-f-K35-122}{12, p.~122}{\(g^{2\mu}-1=\lambda K\), wo \Hl{\(k\)} nicht weiter}{\(g^{2\mu}-1=\lambda K\), wo \Hl{\(K\)} nicht weiter}{\(g^{2\mu}-1=\lambda K\)}
\MisW{281}{or-f-K35-122}{12, p.~122}{und da nun \Hl{\(k\)} nicht durch \(\lambda\) theilbar}{und da nun \Hl{\(K\)} nicht durch \(\lambda\) theilbar}{\(g^{2\mu}-1=\lambda K\)}
\Mis{282}{or-f-K35-124}{12, p.~124}{beliebigen Werth \Hl{das} \(x\) geltende}{beliebigen Werth \Hl{des} \(x\) geltende}{}
\Mis{283}{or-f-K35-124}{12, p.~124}{\(x^{g})^{m_2}\ldots e(\Hl{\alpha^{g^{\mu-2}}})^{m_{\mu-1}}\)}{\(x^{g})^{m_2}\ldots e(\Hl{x^{g^{\mu-2}}})^{m_{\mu-1}}\)}{\(\alpha\) has been replaced by \(x\) throughout}
\Mis{284}{or-f-K35-125}{12, p.~125}{\(\displaystyle \Hl{\left(\frac{(1-x^{g})(1-x^{-g})}{(1-x)(1-x^{-1})}\right.}\)}{\(\displaystyle \Hl{\left(\frac{(1-x^{g})(1-x^{-g})}{(1-x)(1-x^{-1})}\right)}\)}{closing bracket missing}
\Mis{285}{or-f-K35-126}{12, p.~126}{\(n=1\), \(2\), \Hl{\(2\)}, \(\ldots\) \(\mu-1\) erfüllt}{\(n=1\), \(2\), \Hl{\(3\)}, \(\ldots\) \(\mu-1\) erfüllt}{}
\Mis{286}{or-f-K35-127}{12, p.~127}{\(\ldots+\Hl{b^{(\lambda-2)(2n-1)}}\equiv 0\)}{\(\ldots+\Hl{b_{\lambda-2}g^{(\lambda-2)(2n-1)}}\equiv 0\)}{as in (3.), p.~\Go{en-f-K35-118}{118}}
\Mis{287}{or-f-K36-133}{13, p.~133}{\(\alpha^{-(k-1)})\Hl{+}(\alpha^{2(k-1)}\)}{\(\alpha^{-(k-1)})\Hl{-}(\alpha^{2(k-1)}\)}{the second congruence is subtracted; so in the next line}
\Mis{288}{or-f-K36-135}{13, p.~135}{\(u+\alpha^{r}v\Hl{=}a+b-rb(1-\alpha)\)}{\(u+\alpha^{r}v\Hl{\equiv}a+b-rb(1-\alpha)\)}{a congruence, so called in the text; so in (33.), p.~\Go{en-f-K36-137}{137}}
\Mis{289}{or-f-K36-136}{13, p.~136}{\(e(\alpha^{r}-\alpha^{s})(1-\alpha)\)}{\(e\Hl{(\alpha)}(\alpha^{r}-\alpha^{s})(1-\alpha)\)}{\(e(\alpha)\) from (26.); so in the formula for \(E_1(\alpha)\) below}
\Mis{290}{or-f-K33-160}{14, p.~160}{\(7n\Hl{+}1\)}{\(7n\Hl{-}1\)}{the form \(7n+1\) was settled in the sentence before; \(7n-1\) is the only form not named}
\Mis{291}{or-f-K33-161}{14, p.~161}{\(+\ldots\operatorname{Ind.}(g^{\varkappa+(\nu-1)\lambda}\)}{\(+\ldots\Hl{+}\operatorname{Ind.}(g^{\varkappa+(\nu-1)\lambda}\)}{the sign is missing after the dots; so on p.~\Go{en-f-K33-162}{162}}
\Mis{292}{or-f-K33-163}{14, p.~163}{\(\displaystyle \overset{s}{a}_{h+s\varkappa}-\Hl{\frac{(\lambda-1)(\lambda-3)}{2}}+1\)}{\(\displaystyle \overset{s}{a}_{h+s\varkappa}-\Hl{\frac{(p-1)(\lambda-3)}{\lambda}}+1\)}{The coefficients \(\overset{r}{a}_{h}\) are those which multiplying out gives; their sum is \(p-2\). For \(h\) not 0 the number to be subtracted is then \(\frac{(p-1)(\lambda-3)}{\lambda}\), which grows with \(p\). For \(\lambda=5\), \(p=31\) it is 12, the printed expression gives 4. The same holds for the two formulas on p.~\Go{en-f-K33-164}{164}.}
\Mis{293}{or-f-K33-164}{14, p.~164}{\(\displaystyle \overset{s}{a}_{h(1+s)}-\Hl{\frac{(\lambda-1)(\lambda-3)}{2}})\)}{\(\displaystyle \overset{s}{a}_{h(1+s)}-\Hl{\frac{(p-1)(\lambda-3)}{\lambda}})\)}{as in the formula on p.~\Go{en-f-K33-163}{163}; recomputed}
\Mis{294}{or-f-K33-164}{14, p.~164}{\(\displaystyle \overset{s}{a}_{h}-\Hl{\frac{(\lambda-1)(\lambda-3)}{2}})\)}{\(\displaystyle \overset{s}{a}_{h}-\Hl{\frac{(p-1)(\lambda-3)}{\lambda}})\)}{as in the formula on p.~\Go{en-f-K33-163}{163}; recomputed}
\Mis{295}{or-f-K33-165}{14, p.~165}{\(+\ldots+(\lambda-1)b_{\lambda-1}\equiv \Hl{1} \Mo{\lambda}\)}{\(+\ldots+(\lambda-1)b_{\lambda-1}\equiv \Hl{0} \Mo{\lambda}\)}{the second condition of the primary form, p.~\Go{en-f-K33-158}{158}}
\Mis{296}{or-f-K33-165}{14, p.~165}{\(\Hl{d^{\lambda-2n}}l\left(f(e^{v})^{h}\right)\)}{\(\Hl{d_{0}^{\lambda-2n}}l\left(f(e^{v})^{h}\right)\)}{\(v=0\) is to be put after the differentiation; so on p.~\Go{en-f-K33-164}{164}}
\Mis{297}{or-f-K33-165}{14, p.~165}{\(\displaystyle _{0}^{\lambda-1}{}_{s}\sum\limits_{0}^{\lambda-1}s^{\lambda-2n-1}(s\)}{\(\displaystyle _{0}^{\lambda-1}{}_{s}\sum\limits_{0}^{\lambda-1}\Hl{{}_{t}}s^{\lambda-2n-1}(s\)}{the second sum runs over \(t\)}
\Mis{298}{or-f-K33-165}{14, p.~165}{\(s^{\lambda-2n-1}(s+t)b_{\Hl{s}}b_{s+t}\)}{\(s^{\lambda-2n-1}(s+t)b_{\Hl{t}}b_{s+t}\)}{from \(\varphi(\alpha)\varphi(\alpha^{-1})\equiv c\); recomputed for \(\lambda=5,7\)}
\Mis{299}{or-f-K38-368}{15, p.~368}{E. \Hl{F}. Kummer}{E. \Hl{E}. Kummer}{Ernst Eduard Kummer}
\Mis{300}{or-f-K38-369}{15, p.~369}{\(\displaystyle \frac{n(n-1)}{1.2}A_{m+2\lambda-\Hl{1}}\)}{\(\displaystyle \frac{n(n-1)}{1.2}A_{m+2\lambda-\Hl{2}}\)}{as in the first formula of the page}
\Mis{301}{or-f-K38-369}{15, p.~369}{\(1-(r(k-h)+sh)^{\lambda-1})\)}{\(1-(r(k-h)+sh)^{\lambda-1})^{n}\)}{only the \(n\)th power is divisible by \(\lambda^{n}\); so in the formula before}
\Mis{302}{or-f-K38-371}{15, p.~371}{\(\displaystyle \frac{n(n-1)}{1.2}\frac{B_{\nu+2\mu}}{\nu+2\Hl{\nu}}\)}{\(\displaystyle \frac{n(n-1)}{1.2}\frac{B_{\nu+2\mu}}{\nu+2\Hl{\mu}}\)}{}
\MisW{303}{or-f-K38-372}{15, p.~372}{\(C_{\nu+\lambda-1}\equiv 0, \Mo{\lambda^{2}}, \text{ wenn } \nu\geqq \Hl{0}\)}{\(C_{\nu+\lambda-1}\equiv 0, \Mo{\lambda^{2}}, \text{ wenn } \nu\geqq \Hl{1}\)}{from \(m=2\nu\geqq 2\); false for \(\nu=0\)}
\Mis{304}{or-f-K38-372}{15, p.~372}{\(\cdots\pm C_{\nu+n\mu}\Hl{=}0\)}{\(\cdots\pm C_{\nu+n\mu}\Hl{\equiv}0\)}{a congruence for the modulus \(\lambda^{n}\)}
\Mis{305}{or-f-K39-381}{16, p.~381}{\(b+\Hl{a_{\lambda-2}b_{1}+a_{\lambda-3}b_{2}}+\ldots\)}{\(b+\Hl{a_{\lambda-2}b_{2}+a_{\lambda-3}b_{3}}+\ldots\)}{the sum of the indices is \(\lambda\), as in \(a_{2}b_{\lambda-2}\)}
\Mis{306}{or-f-K39-381}{16, p.~381}{\(ab_{1}+a_{\lambda-2}b_{\Hl{2}}+\ldots+a_{3}b_{\lambda-2}\)}{\(ab_{1}+a_{\lambda-2}b_{\Hl{3}}+\ldots+a_{3}b_{\lambda-2}\)}{the sum of the indices is \(\lambda+1\), as in \(a_{3}b_{\lambda-2}\)}
\Mis{307}{or-f-K39-387}{16, p.~387}{\(c_{2}(\alpha)^{n_{\Hl{3}}}\ldots c_{\mu-1}(\alpha\)}{\(c_{2}(\alpha)^{n_{\Hl{2}}}\ldots c_{\mu-1}(\alpha\)}{}
\Mis{308}{or-f-K39-389}{16, p.~389}{\(+x_{1}l c\left(\alpha^{\Hl{\gamma}}\right)+\ldots+x_{\mu-2}l\)}{\(+x_{1}l c\left(\alpha^{\Hl{\gamma^{\mu-1}}}\right)+\ldots+x_{\mu-2}l\)}{the exponent of \(\gamma\) is missing, its place is left blank}
\Mis{309}{or-f-K39-391}{16, p.~391}{\((\Hl{\beta^{-2h}-\beta^{2}})\psi(\beta^{2})\)}{\((\Hl{\beta^{2h}-\beta^{-2}})\psi(\beta^{2})\)}{the factor \(\beta^{2kh}-\beta^{-2k}\) of p.~\Go{en-f-K39-390}{390} with \(k=1\)}
\Mis{310}{or-f-K39-391}{16, p.~391}{\(+\ldots+\beta^{2(\mu-1)}l c(\alpha^{\gamma^{\mu-1}}\)}{\(+\ldots+\beta^{2(\mu-1)\Hl{k}}l c(\alpha^{\gamma^{\mu-1}}\)}{so on p.~\Go{en-f-K39-390}{390}}
\Mis{311}{or-f-K39-393}{16, p.~393}{\(\alpha^{-\gamma^{2}})+\ldots+a_{\mu-1}(\alpha+\Hl{a^{-1}})\)}{\(\alpha^{-\gamma^{2}})+\ldots+a_{\mu-1}(\alpha+\Hl{\alpha^{-1}})\)}{}
\Mis{312}{or-f-K39-395}{16, p.~395}{\((\alpha)^{m_2}\Hl{.c_{\mu-1}}(\alpha)^{m_{\mu-1}}\)}{\((\alpha)^{m_2}\Hl{\ldots c_{\mu-1}}(\alpha)^{m_{\mu-1}}\)}{The dots of the omitted factors are missing; so in the last display of the page.}
\Mis{313}{or-f-K39-395}{16, p.~395}{\((\alpha)^{\delta_2}\ldots c_{\Hl{\;}-1}(\alpha)^{\delta_{\mu-1}}\)}{\((\alpha)^{\delta_2}\ldots c_{\Hl{\mu}-1}(\alpha)^{\delta_{\mu-1}}\)}{The letter is missing in both copies that we have seen.}
\Mis{314}{or-f-K39-396}{16, p.~396}{\(\Hl{\left(c^{\gamma^{2}}\right)},\ldots\)}{\(\Hl{c\left(\alpha^{\gamma^{2}}\right)},\ldots\)}{So on p.~\Go{en-f-K39-397}{397}.}
\Mis{315}{or-f-K39-396}{16, p.~396}{\(c\left(\alpha^{\gamma^{\Hl{\mu-1}}}\right)\)}{\(c\left(\alpha^{\gamma^{\Hl{\mu-2}}}\right)\)}{The independent system has \(\mu-1\) units and ends with \(\mu-2\), so on p.~\Go{en-f-K39-389}{389} and \Go{en-f-K39-391}{391}; the product of all \(\mu\) conjugates is \(\pm 1\).}
\Mis{316}{or-f-K39-397}{16, p.~397}{\(c\left(\alpha^{\gamma^{\Hl{\mu-1}}}\right)\)}{\(c\left(\alpha^{\gamma^{\Hl{\mu-2}}}\right)\)}{The system has \(\mu-1\) units; the equations that follow end with \(\mu-2\), as on p.~\Go{en-f-K39-389}{389}.}
\Mis{317}{or-f-K39-403}{16, p.~403}{\(\eta_2,\)}{\(\eta_2,\Hl{\ldots,}\)}{The dots are missing; so in the same series further down the page.}
\Mis{318}{or-f-K39-404}{16, p.~404}{\(y\) qui satisfont à la \Hl{conguence}}{\(y\) qui satisfont à la \Hl{congruence}}{}
\Mis{319}{or-f-K39-406}{16, p.~406}{elles comme \Hl{snperflue}, on trouvera}{elles comme \Hl{superflue}, on trouvera}{Turned u.}
\MisW{320}{or-f-K39-408}{16, p.~408}{\(\Hl{\alpha^{\gamma q^{k}}+\alpha^{\gamma q^{k+e}}+\alpha^{\gamma q^{k+2e}}+\ldots+\alpha^{\gamma q^{k+(f-1)e}}}\)}{\(\Hl{\alpha^{q\gamma^{k}}+\alpha^{q\gamma^{k+e}}+\alpha^{q\gamma^{k+2e}}+\ldots+\alpha^{q\gamma^{k+(f-1)e}}}\)}{The \(q\)-th power multiplies each exponent \(\gamma^{k}\) by \(q\); \(q\) and \(\gamma\) have changed places in all four terms.}
\Mis{321}{or-f-K39-409}{16, p.~409}{\((y-\Hl{\eta_e})(y-1-\eta_k)(y\)}{\((y-\Hl{\eta_k})(y-1-\eta_k)(y\)}{So in the other factors and on p.~\Go{en-f-K39-408}{408}.}
\Mis{322}{or-f-K39-410}{16, p.~410}{\(u+m_1^{e-1}\Hl{u}+\ldots+m_{e-1}^{e-1}\)}{\(u+m_1^{e-1}\Hl{u_1}+\ldots+m_{e-1}^{e-1}\)}{So in the other lines and in (A), p.~\Go{en-f-K39-404}{404}.}
\MisW{323}{or-f-K39-411}{16, p.~411}{\(u_1+u_2+\ldots+\Hl{u_{e+1}}\equiv -1 \Mod{q}\)}{\(u_1+u_2+\ldots+\Hl{u_{e-1}}\equiv -1 \Mod{q}\)}{The sum runs over all \(e\) roots \(u\), \(\ldots\), \(u_{e-1}\); so for the periods on p.~\Go{en-f-K39-403}{403}.}
\MisW{324}{or-f-K39-412}{16, p.~412}{ce but, nous \Hl{ferous} usage de ce théorème:}{ce but, nous \Hl{ferons} usage de ce théorème:}{Turned n.}
\Mis{325}{or-f-K39-413}{16, p.~413}{\(u_{k-1}-f)F(u_{e-1}) \Hl{\Mod{\lambda}}\)}{\(u_{k-1}-f)F(u_{e-1}) \Hl{\Mod{q}}\)}{The roots \(u\) satisfy congruences modulo \(q\); on p.~\Go{en-f-K39-414}{414} the formula is used modulo \(q\).}
\Mis{326}{or-f-K39-419}{16, p.~419}{\(c+\alpha^{2\gamma^{e}}\Hl{c_2}+\alpha^{2\gamma^{2e}}c_2\)}{\(c+\alpha^{2\gamma^{e}}\Hl{c_1}+\alpha^{2\gamma^{2e}}c_2\)}{So in the lines of \(C_1\) and \(C_{f-1}\).}
\Mis{327}{or-f-K39-422}{16, p.~422}{\(\Hl{\eta=u_r}\)}{\(\Hl{\eta=u}\)}{The substitutions are \(u\), \(u_1\), \(\ldots\), \(u_{e-1}\); so on p.~\Go{en-f-K39-425}{425}.}
\Mis{328}{or-f-K39-425}{16, p.~425}{\(\eta=\Hl{n_{e-1}}\)}{\(\eta=\Hl{u_{e-1}}\)}{Turned u.}
\Mis{329}{or-f-K39-426}{16, p.~426}{\(\varphi(\Hl{\;}).\varphi(\eta_1).\varphi(\eta_2)\ldots\varphi\)}{\(\varphi(\Hl{\eta}).\varphi(\eta_1).\varphi(\eta_2)\ldots\varphi\)}{The letter is missing in both copies that we have seen.}
\Mis{330}{or-f-K39-428}{16, p.~428}{\(\Hl{f}(\alpha)\)}{\(\Hl{F}(\alpha)\)}{the number is called \(F(\alpha)\) in the congruence and to the end of the proof}
\Mis{331}{or-f-K39-432}{16, p.~432}{\(\eta)+(\Psi\eta_{\Hl{e-r}})^{n}\varphi_k(\eta_1)\)}{\(\eta)+(\Psi\eta_{\Hl{e-r+1}})^{n}\varphi_k(\eta_1)\)}{the terms are conjugate: both indices rise by 1; the last term has \(e-r-1\) with \(\eta_{e-1}\)}
\MisW{332}{or-f-K39-434}{16, p.~434}{En \Hl{mulipliant} de nouveau par \(\Psi(\eta_{e-r})\),}{En \Hl{multipliant} de nouveau par \(\Psi(\eta_{e-r})\),}{}
\Mis{333}{or-f-K39-435}{16, p.~435}{\(f(\alpha)[\Psi(\eta_{\Hl{e-r}})]^{n}\equiv 0\)}{\(f(\alpha)[\Psi(\eta_{\Hl{e-1}})]^{n}\equiv 0\)}{the last of the \(e\) congruences; so in the sum that follows}
\MisW{334}{or-f-K39-435}{16, p.~435}{\(\Hl{[\Psi(\eta)]^{n}+[\Psi(\eta_1)]^{n}+\ldots+[\Psi(\eta_{e-1})]^{n}}\)}{\(\Hl{\left\{[\Psi(\eta)]^{n}+[\Psi(\eta_1)]^{n}+\ldots+[\Psi(\eta_{e-1})]^{n}\right\}}\)}{the brackets around the sum are missing; the text calls it the second factor of the product}
\Mis{335}{or-f-K39-438}{16, p.~438}{\(=\lambda^{n}.q^{mf}.q'^{\Hl{n'}f'}\ldots\)}{\(=\lambda^{n}.q^{mf}.q'^{\Hl{m'}f'}\ldots\)}{so on p.~\Go{en-f-K39-437}{437} and further down on this page}
\Mis{336}{or-f-K39-440}{16, p.~440}{\(\eta'=\Hl{u^{r'}}\)}{\(\eta'=\Hl{u_{r'}'}\)}{so on p.~\Go{en-f-K39-441}{441}; \(r'\) is an index and the root belongs to \(q'\)}
\Mis{337}{or-f-K39-441}{16, p.~441}{\(\Hl{k_{\lambda-1}}\)}{\(\Hl{k^{\lambda-1}}\)}{\(\lambda-1\) coefficients with \(k\) values each; so further down on this page}
\Mis{338}{or-f-K39-449}{16, p.~449}{\(\psi_2(\alpha).\Hl{\psi_2}(\alpha)\ldots\psi_{\lambda-2}\)}{\(\psi_2(\alpha).\Hl{\psi_3}(\alpha)\ldots\psi_{\lambda-2}\)}{the index runs through 1, 2, 3, \(\ldots\), \(\lambda-2\); so on p.~\Go{en-f-K39-451}{451}}
\Mis{339}{or-f-K39-452}{16, p.~452}{\(\displaystyle \left|\frac{1}{h}\right|+\left|\frac{k}{\Hl{k}}\right|>\lambda,\text{ ou }\)}{\(\displaystyle \left|\frac{1}{h}\right|+\left|\frac{k}{\Hl{h}}\right|>\lambda,\text{ ou }\)}{so in the display above and later in the same line}
\Mis{340}{or-f-K39-453}{16, p.~453}{publiée en \Hl{1834}, et réimprimée}{publiée en \Hl{1844}, et réimprimée}{so on p.~\Go{en-f-K39-378}{378}}
\MisW{341}{or-f-K39-453}{16, p.~453}{réimprimée dans ce Journal en \Hl{1837}.}{réimprimée dans ce Journal en \Hl{1847}.}{in vol. XII, named on p.~\Go{en-f-K39-378}{378}, which is of 1847.}
\Mis{342}{or-f-K39-458}{16, p.~458}{\(\gamma_1\beta^{k}+\gamma_2\Hl{+}\beta^{2k}+\gamma_3\beta^{3k}\)}{\(\gamma_1\beta^{k}+\gamma_2\beta^{2k}+\gamma_3\beta^{3k}\)}{\(\gamma_2\) is the coefficient of \(\beta^{2k}\); compare \(\varphi(\beta)\) on p.~\Go{en-f-K39-459}{459}}
\Mis{343}{or-f-K39-458}{16, p.~458}{\(\beta^{2k}+\gamma_3\beta^{3k}\ldots+\gamma_{\lambda-2}\beta^{(\lambda-2)k}\)}{\(\beta^{2k}+\gamma_3\beta^{3k}\Hl{+}\ldots+\gamma_{\lambda-2}\beta^{(\lambda-2)k}\)}{a plus sign is missing before the dots}
\Mis{344}{or-f-K39-459}{16, p.~459}{\(+\beta^{2}l e(\Hl{\alpha})+\beta^{4}l e(\alpha^{\gamma^{2}}\)}{\(+\beta^{2}l e(\Hl{\alpha^{\gamma}})+\beta^{4}l e(\alpha^{\gamma^{2}}\)}{the exponent has fallen out; an empty place is left}
\Mis{345}{or-f-K39-460}{16, p.~460}{\(\beta^{6})\ldots L(\beta^{\Hl{2-\mu-2}})=\mu D\)}{\(\beta^{6})\ldots L(\beta^{\Hl{2\mu-2}})=\mu D\)}{so on pp.~\Go{en-f-K39-391}{391} and \Go{en-f-K39-459}{459}}
\Mis{346}{or-f-K39-460}{16, p.~460}{\(=(-1, \alpha)=\pm\sqrt{\Hl{(-1)^{\mu\lambda}}}\)}{\(=(-1, \alpha)=\pm\sqrt{\Hl{(-1)^{\mu}\lambda}}\)}{\(\lambda\) is a factor under the root: the square of the sum is \(\pm\lambda\)}
\Mis{347}{or-f-K39-460}{16, p.~460}{\(\displaystyle \alpha)=\pm\lambda^{\mu\Hl{+}\frac{1}{2}}\sqrt{(-1)^{\mu}}\)}{\(\displaystyle \alpha)=\pm\lambda^{\mu\Hl{-}\frac{1}{2}}\sqrt{(-1)^{\mu}}\)}{\(\mu-1\) pairs give \(\lambda^{\mu-1}\), the middle factor \(\sqrt{\lambda}\); so also from the value of \(R\) below}
\Mis{348}{or-f-K39-460}{16, p.~460}{\(\beta^{-4})\ldots(1-\beta^{\Hl{2-\mu-2}})=\mu\)}{\(\beta^{-4})\ldots(1-\beta^{\Hl{-(2\mu-2)}})=\mu\)}{so in the denominator of \(R\) on p.~\Go{en-f-K39-459}{459}}
\Mis{349}{or-f-K39-462}{16, p.~462}{\(m_1 l\varepsilon_1(\alpha)+m_2 l\varepsilon_2(\alpha)\)}{\(m_1 l\varepsilon_1(\alpha)+m_2 l\varepsilon_2(\alpha)\Hl{+\ldots}\)}{so in the next equation}
\Mis{350}{or-f-K39-462}{16, p.~462}{\(+m_{\mu-1}l\Hl{\varepsilon^{\mu-1}}\left(\alpha^{\gamma^{\mu-2}}\right)\)}{\(+m_{\mu-1}l\Hl{\varepsilon_{\mu-1}}\left(\alpha^{\gamma^{\mu-2}}\right)\)}{}
\Mis{351}{or-f-K39-462}{16, p.~462}{\(\alpha^{\gamma^{\mu-2}}).f'(\Hl{\alpha^{\gamma^{\mu-2}}})]=y_1 l\)}{\(\alpha^{\gamma^{\mu-2}}).f'(\Hl{\alpha^{-\gamma^{\mu-2}}})]=y_1 l\)}{so in the first system}
\Mis{352}{or-f-K39-462}{16, p.~462}{\((\alpha)+(m_2+y_2)l\varepsilon_2(\alpha)\)}{\((\alpha)+(m_2+y_2)l\varepsilon_2(\alpha)\Hl{+\ldots}\)}{so in the last equation}
\Mis{353}{or-f-K39-462}{16, p.~462}{\(\alpha^{\gamma})+(m_2+y_2)l\varepsilon_2(\alpha^{\gamma})\)}{\(\alpha^{\gamma})+(m_2+y_2)l\varepsilon_2(\alpha^{\gamma})\Hl{+\ldots}\)}{so in the last equation}
\Mis{354}{or-f-K39-463}{16, p.~463}{\(\displaystyle \alpha^{-1})]\text{ et }\frac{1}{2}l\Hl{ r}[rf(\alpha)\)}{\(\displaystyle \alpha^{-1})]\text{ et }\frac{1}{2}l[rf(\alpha)\)}{the factor \(r\) already stands in the bracket}
\Mis{355}{or-f-K39-463}{16, p.~463}{\(\Hl{z^{\mu-1}}\)}{\(\Hl{z_{\mu-1}}\)}{}
\Mis{356}{or-f-K39-464}{16, p.~464}{\(\Hl{x_{\lambda-1}}\)}{\(\Hl{x_{\lambda-2}}\)}{the coefficients are \(x\), \(x_1\), \(\ldots\), \(x_{\lambda-2}\)}
\Mis{357}{or-f-K39-464}{16, p.~464}{\(\Hl{x_{\lambda-1}}\)}{\(\Hl{x_{\lambda-2}}\)}{the coefficients are \(x\), \(x_1\), \(\ldots\), \(x_{\lambda-2}\)}
\Mis{358}{or-f-K39-465}{16, p.~465}{\(N f(\alpha)\Hl{>}1\)}{\(N f(\alpha)\Hl{<}1\)}{so on p.~\Go{en-f-K39-464}{464} and p.~\Go{en-f-K39-468}{468}}
\Mis{359}{or-f-K39-466}{16, p.~466}{\(\Hl{x^{\lambda-2}}\)}{\(\Hl{x_{\lambda-2}}\)}{}
\Mis{360}{or-f-K39-466}{16, p.~466}{\(\Hl{\alpha\gamma}\)}{\(\Hl{\alpha^{\gamma}}\)}{}
\Mis{361}{or-f-K39-466}{16, p.~466}{\(\displaystyle \Hl{\left(\pm\frac{dy}{dx}\cdot\frac{dy_1}{dx_1}\cdots\frac{dy_{\lambda-2}}{dx_{\lambda-2}}=\lambda^{\frac{\lambda-2}{2}}\right)}\)}{\(\displaystyle \Hl{\left(\pm\frac{dy}{dx}\cdot\frac{dy_1}{dx_1}\cdots\frac{dy_{\lambda-2}}{dx_{\lambda-2}}\right)=\lambda^{\frac{\lambda-2}{2}}}\)}{the bracket closes before the sign of equality}
\Mis{362}{or-f-K39-467}{16, p.~467}{\(l y_{\Hl{2\mu+1}}=\upsilon_{\mu-1}-\omega_{\mu-1}\sqrt{-1}\)}{\(l y_{\Hl{2\mu-1}}=\upsilon_{\mu-1}-\omega_{\mu-1}\sqrt{-1}\)}{\(y_{k+\mu}\) for \(k=\mu-1\)}
\Mis{363}{or-f-K39-468}{16, p.~468}{\(e^{-2\upsilon}.e^{-2\upsilon_1}\ldots \Hl{e^{2\upsilon_{\mu-2}}}\)}{\(e^{-2\upsilon}.e^{-2\upsilon_1}\ldots \Hl{e^{-2\upsilon_{\mu-2}}}\)}{the product with the other factors has to be 1}
\Mis{364}{or-f-K39-468}{16, p.~468}{\(\displaystyle \frac{2^{\Hl{2\mu-2}}\pi^{\mu}}{\lambda^{\frac{\lambda-2}{2}}}\int^{(\mu-1)}\)}{\(\displaystyle \frac{2^{\Hl{2\mu-1}}\pi^{\mu}}{\lambda^{\frac{\lambda-2}{2}}}\int^{(\mu-1)}\)}{\(2^{2\mu}\) times \(\frac{1}{2}\); so on p.~\Go{en-f-K39-469}{469}}
\Mis{365}{or-f-K39-469}{16, p.~469}{\(\Hl{\upsilon_2}\)}{\(\Hl{\upsilon_1}\)}{so on p.~\Go{en-f-K39-467}{467}}
\Mis{366}{or-f-K39-469}{16, p.~469}{\(\displaystyle +\ldots\sum\frac{s-1}{[N f_{H-1}(\alpha)]^{s}}\)}{\(\displaystyle +\ldots\Hl{+}\sum\frac{s-1}{[N f_{H-1}(\alpha)]^{s}}\)}{so on p.~\Go{en-f-K39-460}{460}}
\Mis{367}{or-f-K39-472}{16, p.~472}{\(l\Hl{\varepsilon}(\alpha^{\gamma}),\ldots\)}{\(l\Hl{\varepsilon_2}(\alpha^{\gamma}),\ldots\)}{}
\Mis{368}{or-f-K39-473}{16, p.~473}{\(=\Hl{411322823001}=3457\)}{\(=\Hl{411322824001}=3457\)}{\(3457.118982593=411322824001\)}
\Mis{369}{or-f-K39-476}{16, p.~476}{\(\ldots+b_{\lambda-2}\gamma_{\lambda-3}^{\Hl{3n-1}}\equiv 0\)}{\(\ldots+b_{\lambda-2}\gamma_{\lambda-3}^{\Hl{2n-1}}\equiv 0\)}{}
\Mis{370}{or-f-K39-476}{16, p.~476}{\(\displaystyle +\frac{B_1 \Hl{x^{2n}}}{\Pi_{2n-2}\Pi_2}-\frac{B_2 x^{2n-2}}{\Pi_{2n-4}\Pi_4}\)}{\(\displaystyle +\frac{B_1 \Hl{x^{2n-2}}}{\Pi_{2n-2}\Pi_2}-\frac{B_2 x^{2n-2}}{\Pi_{2n-4}\Pi_4}\)}{the exponent goes with the index of \(\Pi\); the formula at the foot of the page requires it}
\Mis{371}{or-f-K39-476}{16, p.~476}{\(\displaystyle -\frac{B_2 \Hl{x^{2n-2}}}{\Pi_{2n-4}\Pi_4}\)}{\(\displaystyle -\frac{B_2 \Hl{x^{2n-4}}}{\Pi_{2n-4}\Pi_4}\)}{the exponent goes with the index of \(\Pi\); the formula at the foot of the page requires it}
\Mis{372}{or-f-K39-478}{16, p.~478}{\(\displaystyle \chi(\frac{1}{\gamma})\Hl{-}\chi(\frac{2}{\gamma})+\chi(\frac{3}{\gamma}\)}{\(\displaystyle \chi(\frac{1}{\gamma})\Hl{+}\chi(\frac{2}{\gamma})+\chi(\frac{3}{\gamma}\)}{all values are added; so further down the page}
\Mis{373}{or-f-K39-479}{16, p.~479}{\(\displaystyle +\chi\left(\frac{2}{\gamma}\right)\Hl{\cdots}\chi\left(\frac{\gamma-1}{\gamma}\right)\)}{\(\displaystyle +\chi\left(\frac{2}{\gamma}\right)\Hl{+\cdots+}\chi\left(\frac{\gamma-1}{\gamma}\right)\)}{a sum, as on p.~\Go{en-f-K39-478}{478}}
\Mis{374}{or-f-K39-480}{16, p.~480}{\(\alpha)^{n_1}=\Hl{e(\alpha^{\gamma})^{r_1'}}.e(\alpha^{\gamma}\)}{\(\alpha)^{n_1}=\Hl{e(\alpha)^{r_1'}}.e(\alpha^{\gamma}\)}{so in the next lines}
\Mis{375}{or-f-K39-480}{16, p.~480}{\(+a_2\alpha^{2}+\ldots+a_{\lambda-2}\Hl{\alpha_{\lambda-2}}\)}{\(+a_2\alpha^{2}+\ldots+a_{\lambda-2}\Hl{\alpha^{\lambda-2}}\)}{}
\Mis{376}{or-f-K39-482}{16, p.~482}{\(e\left(\alpha^{\gamma^{\mu-2}}\right)^{r_{\mu-1}}\Hl{\equiv} c+\lambda\varphi\)}{\(e\left(\alpha^{\gamma^{\mu-2}}\right)^{r_{\mu-1}}\Hl{=} c+\lambda\varphi\)}{he calls it an equation, and the multiple of \(\lambda\) is written out}
\Mis{377}{or-f-K39-482}{16, p.~482}{\(\Hl{\equiv} c+\lambda\varphi(x)+(1+x+x^{2}\)}{\(\Hl{=} c+\lambda\varphi(x)+(1+x+x^{2}\)}{an equation, as the text after it says}
\Mis{378}{or-f-K39-482}{16, p.~482}{\(\displaystyle r_2\gamma\frac{\alpha^{\gamma}e'(\alpha^{\gamma})}{\Hl{e(\alpha)}}+\ldots\)}{\(\displaystyle r_2\gamma\frac{\alpha^{\gamma}e'(\alpha^{\gamma})}{\Hl{e(\alpha^{\gamma})}}+\ldots\)}{}
\Mis{379}{or-f-K39-482}{16, p.~482}{\(\displaystyle \frac{\Hl{2e'(\alpha)}}{e(\alpha)}=F(\alpha)\)}{\(\displaystyle \frac{\Hl{2\alpha e'(\alpha)}}{e(\alpha)}=F(\alpha)\)}{from the equation before it; so on p.~\Go{en-f-K39-483}{483}}
\Mis{380}{or-f-K39-484}{16, p.~484}{\(\displaystyle \frac{\gamma(1\Hl{-}\alpha^{\gamma})}{1-\alpha^{\gamma}}\)}{\(\displaystyle \frac{\gamma(1\Hl{+}\alpha^{\gamma})}{1-\alpha^{\gamma}}\)}{so on p.~\Go{en-f-K39-483}{483}}
\Mis{381}{or-f-K39-484}{16, p.~484}{\((\Hl{\gamma}+2\gamma\gamma_{\lambda-2}\alpha+2\gamma\alpha^{\gamma}+2\)}{\((\Hl{\gamma\lambda}+2\gamma\gamma_{\lambda-2}\alpha+2\gamma\alpha^{\gamma}+2\)}{\(\gamma\) times \(\lambda\); the print has a gap after \(\gamma\)}
\Mis{382}{or-f-K39-484}{16, p.~484}{\(+2b_1\alpha^{\gamma}+\Hl{2b_3}\alpha^{\gamma^{2}}+\ldots+2\)}{\(+2b_1\alpha^{\gamma}+\Hl{2b_2}\alpha^{\gamma^{2}}+\ldots+2\)}{}
\Mis{383}{or-f-K39-484}{16, p.~484}{\(\gamma\alpha^{\gamma}+\gamma^{2}\Hl{\alpha^{2\gamma^{2}}}+\ldots+\gamma^{\lambda-2}\)}{\(\gamma\alpha^{\gamma}+\gamma^{2}\Hl{\alpha^{\gamma^{2}}}+\ldots+\gamma^{\lambda-2}\)}{}
\Mis{384}{or-f-K39-484}{16, p.~484}{\(+\gamma r_2\Hl{b_{\lambda-2}}+\gamma^{2}r_3b_{\lambda-4}\)}{\(+\gamma r_2\Hl{b_{\lambda-3}}+\gamma^{2}r_3b_{\lambda-4}\)}{the index falls by 1 from term to term}
\Mis{385}{or-f-K39-485}{16, p.~485}{\(+\gamma^{\Hl{(\mu-2)(\mu-1)}}r_{\mu-1}\)}{\(+\gamma^{\Hl{2(\mu-2)(\mu-1)}}r_{\mu-1}\)}{\(\gamma^{2(\mu-2)n}\) for \(n=\mu-1\)}
\MisW{386}{or-f-K39-487}{16, p.~487}{un nombre complexe pour le module}{un nombre \Hl{non }complexe pour le module}{so in the statement of the problem on p.~\Go{en-f-K39-486}{486} and on p.~\Go{en-f-K39-488}{488}}
\Mis{387}{or-f-K39-489}{16, p.~489}{les puissances \(1-\alpha\), prendra la}{les puissances \Hl{de }\(1-\alpha\), prendra la}{the word ``de'' is missing}
\Mis{388}{or-f-K39-489}{16, p.~489}{\(1-\alpha)^{2}+\ldots+A_{\lambda-2}\Hl{\alpha^{\lambda-2}}\)}{\(1-\alpha)^{2}+\ldots+A_{\lambda-2}\Hl{(1-\alpha)^{\lambda-2}}\)}{\(u\) is ordered by the powers of \(1-\alpha\)}
\Mis{389}{or-f-K39-491}{16, p.~491}{\((\Hl{\alpha}+b)\varrho\equiv br [\mo{(1-\alpha)}]\)}{\((\Hl{a}+b)\varrho\equiv br [\mo{(1-\alpha)}]\)}{so in the congruence mod. \(\lambda\) that follows}
\Mis{390}{or-f-K39-492}{16, p.~492}{\(\alpha^{-(k-1)r}-\alpha^{(k-\Hl{r})r}]v\)}{\(\alpha^{-(k-1)r}-\alpha^{(k-\Hl{1})r}]v\)}{so with \(r=1\) and \(r=2\) in the next lines}
\Mis{391}{or-f-K39-492}{16, p.~492}{\(\alpha^{k})[\alpha^{\Hl{-k(-1)}}-\alpha^{k-1}]\)}{\(\alpha^{k})[\alpha^{\Hl{-(k-1)}}-\alpha^{k-1}]\)}{so in the two congruences before}
\Mis{392}{or-f-K39-495}{16, p.~495}{\(u+\alpha^{\Hl{k}}v\)}{\(u+\alpha^{\Hl{r}}v\)}{so on the right side and with \(s\) on p.~\Go{en-f-K39-496}{496}}
\Mis{393}{or-f-K39-496}{16, p.~496}{\((1-\Hl{\alpha^{s}})^{(m-1)\lambda}w_1^{\lambda}\)}{\((1-\Hl{\alpha})^{(m-1)\lambda}w_1^{\lambda}\)}{so in the equation from which this one comes, and on p.~\Go{en-f-K39-497}{497}}
\Mis{394}{or-f-K39-497}{16, p.~497}{\((\alpha)(1-\alpha)^{(m-1)\lambda}\Hl{w_1}\)}{\((\alpha)(1-\alpha)^{(m-1)\lambda}\Hl{w_1^{\lambda}}\)}{so on p.~\Go{en-f-K39-496}{496}}
\Mis{395}{or-f-K39-497}{16, p.~497}{\(\Hl{v^{\lambda}}+v^{\lambda}\)}{\(\Hl{u^{\lambda}}+v^{\lambda}\)}{}
\MisW{396}{or-f-K40-94}{17, p.~94}{gefundenen Resultate \Hl{anf} das \emph{allgemeine}}{gefundenen Resultate \Hl{auf} das \emph{allgemeine}}{}
\Mis{397}{or-f-K40-95}{17, p.~95}{\(\Hl{r}-1\)}{\(\Hl{\nu}-1\)}{a period has \(\nu\) terms, so \(r\) runs from 0 to \(\nu-1\)}
\Mis{398}{or-f-K40-95}{17, p.~95}{\(\Hl{s}-1\)}{\(\Hl{\nu}-1\)}{a period has \(\nu\) terms, so \(s\) runs from 0 to \(\nu-1\)}
\Mis{399}{or-f-K40-96}{17, p.~96}{\(\Hl{r}-1\)}{\(\Hl{\nu}-1\)}{\(r\) runs from 0 to \(\nu-1\), as in the product further down}
\Mis{400}{or-f-K40-96}{17, p.~96}{\(\Hl{r}-1\)}{\(\Hl{\nu}-1\)}{\(r\) runs from 0 to \(\nu-1\), as in the product further down}
\Mis{401}{or-f-K40-97}{17, p.~97}{\(\displaystyle \frac{(1-\alpha^{\gamma})(1-\alpha^{-\gamma})}{(1-\alpha)(1-\alpha^{-1})}\)}{\(\displaystyle \frac{(1-\alpha^{\gamma})(1-\alpha^{-\gamma})}{(1-\alpha)(1-\alpha^{-1})})\)}{the bracket opened after the root sign is not closed}
\Mis{402}{or-f-K40-97}{17, p.~97}{\(\overset{k}{m}_{3}-\cdots-(\lambda-)\overset{k}{m}_{\lambda-1}\)}{\(\overset{k}{m}_{3}-\cdots-(\lambda-\Hl{1})\overset{k}{m}_{\lambda-1}\)}{the figure 1 is missing}
\Mis{403}{or-f-K40-98}{17, p.~98}{\(\displaystyle \overset{k}{m}_{h}=\sum\limits^{\lambda-2}{}_{r}\overset{r}{a}_{h+kr}\)}{\(\displaystyle \overset{k}{m}_{h}=\sum\limits_{1}^{\lambda-2}{}_{r}\overset{r}{a}_{h+kr}\)}{the lower limit 1 is missing; confirmed by calculation for \(p=11\), \(\lambda=5\) and other cases}
\Mis{404}{or-f-K40-99}{17, p.~99}{so einfach \Hl{uud} elegant, daß sie}{so einfach \Hl{und} elegant, daß sie}{}
\Mis{405}{or-f-K40-99}{17, p.~99}{\((\alpha)\equiv(\gamma^{2n})(\operatorname{Ind.}(1\)}{\((\alpha)\equiv(\gamma^{2n}\Hl{-1})(\operatorname{Ind.}(1\)}{so in the next formula}
\Mis{406}{or-f-K40-100}{17, p.~100}{\(\displaystyle \eta_{i+k}=\sum\limits^{\lambda-1}{}_{h}\overset{k}{m}_{h}\eta_{i+h}\)}{\(\displaystyle \eta_{i+k}=\sum\limits_{0}^{\lambda-1}{}_{h}\overset{k}{m}_{h}\eta_{i+h}\)}{the lower limit 0 is missing; it stands in the formula before}
\Mis{407}{or-f-K40-100}{17, p.~100}{\Hl{zweiten \(\operatorname{Ind.}E_n(\alpha)\)} verwandelt}{\Hl{\(2\operatorname{Ind.}E_n(\alpha)\)} verwandelt}{the factor 2 was set as an ordinal number; the formula for it follows}
\Mis{408}{or-f-K40-100}{17, p.~100}{also \(k-i\) statt \Hl{\(i\)}, so erhält man}{also \(k-i\) statt \Hl{\(k\)}, so erhält man}{\(k\) gets the values \(-i\), \(-i+1\), \(\ldots\); so in the next formula}
\Mis{409}{or-f-K40-101}{17, p.~101}{\(\displaystyle k^{r}\eta_k=\sum\limits_{0}^{\lambda-\Hl{2}}{}_{i}i^{r}\eta_i=D_r\)}{\(\displaystyle k^{r}\eta_k=\sum\limits_{0}^{\lambda-\Hl{1}}{}_{i}i^{r}\eta_i=D_r\)}{both sums are \(D_r\), over all \(\lambda\) periods}
\Mis{410}{or-f-K40-101}{17, p.~101}{verwandle \(\alpha\) in \Hl{\(\varepsilon^{v}\)}, wo \(v\) eine}{verwandle \(\alpha\) in \Hl{\(e^{v}\)}, wo \(v\) eine}{so in all formulas that follow}
\Mis{411}{or-f-K40-101}{17, p.~101}{\(\displaystyle \frac{d_0^{r}F(e^{v}, x)}{dv^{r}}\equiv 1^{r}\Hl{\eta_2}+2^{r}\eta_2\)}{\(\displaystyle \frac{d_0^{r}F(e^{v}, x)}{dv^{r}}\equiv 1^{r}\Hl{\eta_1}+2^{r}\eta_2\)}{from the definition of \(D_r\)}
\Mis{412}{or-f-K40-101}{17, p.~101}{\(\displaystyle \frac{d_0^{r}F(e^{-v}, x)}{dv^{r}}\equiv(-1)^{r}\Hl{D^{r}}\)}{\(\displaystyle \frac{d_0^{r}F(e^{-v}, x)}{dv^{r}}\equiv(-1)^{r}\Hl{D_r}\)}{so in the formula before}
\Mis{413}{or-f-K40-101}{17, p.~101}{\(\displaystyle \frac{p}{F(e^{v}, x)}+\frac{VW}{F(\Hl{c^{v}}, x)}\)}{\(\displaystyle \frac{p}{F(e^{v}, x)}+\frac{VW}{F(\Hl{e^{v}}, x)}\)}{so in the fraction before}
\Mis{414}{or-f-K40-102}{17, p.~102}{\(\displaystyle =\frac{dlF(e^{v}, x)}{\Hl{dx}}(p\)}{\(\displaystyle =\frac{dlF(e^{v}, x)}{\Hl{dv}}(p\)}{the derivative is taken with respect to \(v\), as on the left side}
\Mis{415}{or-f-K40-102}{17, p.~102}{\(\displaystyle d_0^{m}(\frac{dF(e^{v}, x)}{\Hl{dx}}F\)}{\(\displaystyle d_0^{m}(\frac{dF(e^{v}, x)}{\Hl{dv}}F\)}{so on p.~\Go{en-f-K40-101}{101}}
\Mis{416}{or-f-K40-103}{17, p.~103}{\(d_0^{\lambda-2n} l\psi_r(\Hl{\alpha})\)}{\(d_0^{\lambda-2n} l\psi_r(\Hl{e^{v}})\)}{so in the congruence before}
\Mis{417}{or-f-K40-103}{17, p.~103}{\(\gamma_{\mu-h}+\gamma_{\mu-h+\Hl{\operatorname{Ind.}} r}>\lambda\)}{\(\gamma_{\mu-h}+\gamma_{\mu-h+\Hl{\operatorname{ind.}} r}>\lambda\)}{Kummer corrects this himself on p.~\Go{en-f-K40-146}{146}: from here to the end of p.~\Go{en-f-K40-104}{104} ``ind.'' is to be read for ``Ind.''. It is the index for the modulus \(\lambda\) and the primitive root \(\gamma\).}
\Mis{418}{or-f-K40-103}{17, p.~103}{\(\psi_r(e^{v})^{H}=\prod f(e^{v\gamma^{h}})^{H}\)}{\(\psi_r(e^{v})^{H}=\Hl{\pm}\prod f(e^{v\gamma^{h}})^{H}\)}{The sign \(\pm\) of the equation before is lost. It falls away only in the next formula, when the logarithms are differentiated.}
\Mis{419}{or-f-K40-104}{17, p.~104}{\(\Hl{\gamma_{\mu-1}+\gamma_{\mu-1+\operatorname{Ind.} r}}\)}{\(\Hl{\gamma_{\mu-i}+\gamma_{\mu-i+\operatorname{Ind.} r}}\)}{the condition is that for \(h\), with \(i\) in its place}
\Mis{420}{or-f-K40-104}{17, p.~104}{\(\gamma_{\mu\Hl{+}i+\operatorname{Ind.} r}\gamma^{\lambda(\lambda-2n)i}\)}{\(\gamma_{\mu\Hl{-}i+\operatorname{Ind.} r}\gamma^{\lambda(\lambda-2n)i}\)}{so in the formulas before and after}
\Mis{421}{or-f-K40-104}{17, p.~104}{\(\lambda(\Hl{k}-2n)(i+\mu+\operatorname{Ind.}\)}{\(\lambda(\Hl{\lambda}-2n)(i+\mu+\operatorname{Ind.}\)}{so in the sum before and in the next line}
\Mis{422}{or-f-K40-105}{17, p.~105}{\(\lambda T\Hl{=}(-1)^{m}(1+r^{\lambda(\lambda-2n)}\)}{\(\lambda T\Hl{\equiv}(-1)^{m}(1+r^{\lambda(\lambda-2n)}\)}{a congruence for the modulus \(\lambda^{2}\)}
\Mis{423}{or-f-K40-107}{17, p.~107}{\(g(\alpha), g(\alpha)^{2}, g(\alpha)^{3}, \ldots g(\alpha)^{q^{t}-2},\)}{\(\Hl{1,}g(\alpha), g(\alpha)^{2}, g(\alpha)^{3}, \ldots g(\alpha)^{q^{t}-2},\)}{\emph{Uncertain.} The residue 1 is missing among the \(q^{t}-1\) residues; perhaps the last exponent should be \(q^{t}-1\) instead}
\Mis{424}{or-f-K40-109}{17, p.~109}{\(\Psi_{\Hl{v}}(\alpha)=-1\)}{\(\Psi_{\Hl{0}}(\alpha)=-1\)}{the definition gives \(-1\) for \(r=0\)}
\MisW{425}{or-f-K40-110}{17, p.~110}{\(\displaystyle \Psi_r(\alpha^{-1})=q^{\Hl{l}}-2+\sum\sum\alpha^{(r+1)k'-h'}\)}{\(\displaystyle \Psi_r(\alpha^{-1})=q^{\Hl{t}}-2+\sum\sum\alpha^{(r+1)k'-h'}\)}{so in the formulas before}
\Mis{426}{or-f-K40-112}{17, p.~112}{\(\displaystyle \frac{\lambda-\Hl{t}}{t}\)}{\(\displaystyle \frac{\lambda-\Hl{1}}{t}\)}{\(q\) has \(\lambda-1\) factors, \(t\) by \(t\) equal; so in the next line}
\MisW{427}{or-f-K40-114}{17, p.~114}{\(\displaystyle \Psi_{\Hl{1}}(\alpha^{\gamma^{-i}})\equiv\sum\sum\frac{\Pi(\gamma_{-i}\nu q^{nt})}{\Pi(k)\Pi(\gamma_{-i}\nu q^{nt}-k)}\)}{\(\displaystyle \Psi_{\Hl{r}}(\alpha^{\gamma^{-i}})\equiv\sum\sum\frac{\Pi(\gamma_{-i}\nu q^{nt})}{\Pi(k)\Pi(\gamma_{-i}\nu q^{nt}-k)}\)}{the \(\Psi_r\) of the lines before and after}
\Mis{428}{or-f-K40-114}{17, p.~114}{\(-\gamma_{\varrho-i}\nu\Hl{ q^{nt}}+k=l\)}{\(-\gamma_{\varrho-i}\nu+k=l\)}{the exponent before it is \((-\gamma_{\varrho-i}\nu+k)hq^{nt}\); the denominators below need \(k=\gamma_{\varrho-i}\nu+s\lambda\nu\)}
\Mis{429}{or-f-K40-114}{17, p.~114}{\(l=-\gamma_{\varrho-i}\nu\Hl{ q^{nt}}+k=s(q^{t}\)}{\(l=-\gamma_{\varrho-i}\nu+k=s(q^{t}\)}{as in the definition of \(l\) before; the denominators below have \(k=\gamma_{\varrho-i}\nu+s\lambda\nu\)}
\Mis{430}{or-f-K40-114}{17, p.~114}{\(\Mo{f(\alpha)^{\Hl{\lambda n}+1}}\)}{\(\Mo{f(\alpha)^{\Hl{nt}+1}}\)}{the modulus of all the congruences before it}
\Mis{431}{or-f-K40-115}{17, p.~115}{\(f(\alpha^{\gamma^{i}})^{\Hl{n\lambda}+1}\)}{\(f(\alpha^{\gamma^{i}})^{\Hl{nt}+1}\)}{the modulus is \(f(\alpha)^{nt+1}\) with \(\alpha^{\gamma^{i}}\) for \(\alpha\), p.~\Go{en-f-K40-114}{114}}
\Mis{432}{or-f-K40-115}{17, p.~115}{\((\Hl{n\lambda}+1)\)}{\((\Hl{nt}+1)\)}{the modulus is the power \(nt+1\), p.~\Go{en-f-K40-114}{114}}
\Mis{433}{or-f-K40-115}{17, p.~115}{\(a_1q+a_2\Hl{q_2}+\cdots+a_{k-1}q^{k-1}\)}{\(a_1q+a_2\Hl{q^{2}}+\cdots+a_{k-1}q^{k-1}\)}{}
\Mis{434}{or-f-K40-116}{17, p.~116}{Zahlen \(a\), \Hl{\(\alpha_1\)}, \(a_2\), \(\ldots\) \(a_{k-1}\),}{Zahlen \(a\), \Hl{\(a_1\)}, \(a_2\), \(\ldots\) \(a_{k-1}\),}{}
\MisW{435}{or-f-K40-116}{17, p.~116}{\(+b_{k-1}-c-c_1-\cdots-c_{k-1}\)}{\(+b_{k-1}-c-c_1-\cdots-c_{k-1}\Hl{-\varepsilon_{k-1}}\)}{The term \(-\varepsilon_{k-1}\) of the formula before is lost. It is missing in the same way on the left side of the next formula; so the result \(N=\varepsilon+\varepsilon_1+\cdots+\varepsilon_{k-1}\) is right. The term is absent only when \(\varepsilon_{k-1}=0\).}
\MisW{436}{or-f-K40-116}{17, p.~116}{\(+b_{k-1}-c-c_1-\cdots-c_{k-1}\)}{\(+b_{k-1}-c-c_1-\cdots-c_{k-1}\Hl{-\varepsilon_{k-1}}\)}{the sum of the equations has \(\varepsilon+\cdots+\varepsilon_{k-2}\) on the left, \(q(\varepsilon+\cdots+\varepsilon_{k-1})\) on the right}
\Mis{437}{or-f-K40-117}{17, p.~117}{\((\Hl{\gamma}-\gamma_{\varrho-i})\nu q^{nt}+\lambda\nu z\)}{\((\Hl{\gamma_{-i}}-\gamma_{\varrho-i})\nu q^{nt}+\lambda\nu z\)}{this is \(B\), p.~\Go{en-f-K40-116}{116}}
\Mis{438}{or-f-K40-117}{17, p.~117}{\(\gamma_{-i}-\gamma_{\Hl{\varrho-1}}\)}{\(\gamma_{-i}-\gamma_{\Hl{\varrho-i}}\)}{the assumption of p.~\Go{en-f-K40-115}{115}}
\Mis{439}{or-f-K40-118}{17, p.~118}{\(q^{nt})\Pi\Hl{(\gamma_{-i}-\gamma_{\varrho-i})\nu q^{nt}}\)}{\(q^{nt})\Pi\Hl{((\gamma_{-i}-\gamma_{\varrho-i})\nu q^{nt})}\)}{\(\Pi\) belongs to the whole product; so printed on p.~\Go{en-f-K40-114}{114}}
\Mis{440}{or-f-K40-118}{17, p.~118}{\(\delta\equiv\gamma^{h\Hl{+}m\tau}, \delta_1\equiv\gamma^{h-2m\tau}\)}{\(\delta\equiv\gamma^{h\Hl{-}m\tau}, \delta_1\equiv\gamma^{h-2m\tau}\)}{from \(\gamma^{h}\equiv\delta\gamma^{m\tau}\); two lines below \(\delta=\gamma_{h-m\tau}\)}
\Mis{441}{or-f-K40-119}{17, p.~119}{\(\gamma_{h-2m\tau}+\gamma_{h-3m\tau}+\cdots+\gamma_{h-\Hl{t\tau}}\)}{\(\gamma_{h-2m\tau}+\gamma_{h-3m\tau}+\cdots+\gamma_{h-\Hl{tm\tau}}\)}{the last of the \(t\) terms; the value is the same, both are \(\gamma_h\), since \(t\tau=\lambda-1\)}
\Mis{442}{or-f-K40-119}{17, p.~119}{\(\Hl{\Pi(\gamma_{\varrho-i}\nu q^{nt}\Pi(\gamma_{-i}-\gamma_{\varrho-i})\nu q^{nt}}\)}{\(\Hl{\Pi(\gamma_{\varrho-i}\nu q^{nt})\Pi((\gamma_{-i}-\gamma_{\varrho-i})\nu q^{nt})}\)}{brackets are missing; right on p.~\Go{en-f-K40-114}{114}}
\Mis{443}{or-f-K40-119}{17, p.~119}{\(\sigma+i-\mu\equiv\Hl{\operatorname{Ind.}} r\)}{\(\sigma+i-\mu\equiv\Hl{\operatorname{ind.}} r\)}{Kummer corrects this himself on p.~\Go{en-f-K40-146}{146}: from here to p.~\Go{en-f-K40-120}{120}, line 6 from below, ``ind.'' is to be read for ``Ind.''.}
\Mis{444}{or-f-K40-120}{17, p.~120}{\(\displaystyle m_i+m_{\Hl{\frac{1}{2}\tau}}=t\)}{\(\displaystyle m_i+m_{\Hl{i+\frac{1}{2}\tau}}=t\)}{so in the equations on p.~\Go{en-f-K40-112}{112}}
\Mis{445}{or-f-K40-121}{17, p.~121}{\(\Hl{E\alpha)}E(\alpha^{-1})=1\)}{\(\Hl{E(\alpha)}E(\alpha^{-1})=1\)}{}
\Mis{446}{or-f-K40-122}{17, p.~122}{\(q^{t}\Hl{=}2\)}{\(q^{t}\Hl{-}2\)}{}
\Mis{447}{or-f-K40-122}{17, p.~122}{\(\displaystyle \frac{d\Psi_r(e^{v})}{dv}\Hl{\Big)}\cdot\frac{1}{\Psi_r(e^{v})}\)}{\(\displaystyle \frac{d\Psi_r(e^{v})}{dv}\cdot\frac{1}{\Psi_r(e^{v})}\)}{the product as a whole is differentiated; one bracket too many}
\Mis{448}{or-f-K40-122}{17, p.~122}{\(1+e^{v}+e^{2v}+\cdots e^{(\lambda-1)v}\)}{\(1+e^{v}+e^{2v}+\cdots\Hl{+} e^{(\lambda-1)v}\)}{}
\Mis{449}{or-f-K40-123}{17, p.~123}{\(\Hl{\mathrm{D}i}\)}{\(\Hl{\mathrm{D}_i}\)}{the index as in the formula before}
\Mis{450}{or-f-K40-123}{17, p.~123}{\(\displaystyle \Hl{\mathrm{D}^{i}}=\sum(-(r+1)h+\operatorname{Ind.}\)}{\(\displaystyle \Hl{\mathrm{D}_i}=\sum(-(r+1)h+\operatorname{Ind.}\)}{The \(i\)th differential quotient, not a power. Kummer corrects this himself on p.~\Go{en-f-K40-146}{146}.}
\Mis{451}{or-f-K40-123}{17, p.~123}{\((g^{h}+1)\Hl{+}\operatorname{Ind.}(g^{k}+1\)}{\((g^{h}+1)\Hl{-}\operatorname{Ind.}(g^{k}+1\)}{this factor is \(C_h-C_k\)}
\Mis{452}{or-f-K40-123}{17, p.~123}{\(((r+1)k'-\Hl{h})^{\lambda-2n-1}\)}{\(((r+1)k'-\Hl{h'})^{\lambda-2n-1}\)}{so on p.~\Go{en-f-K40-124}{124}}
\Mis{453}{or-f-K40-125}{17, p.~125}{\(\displaystyle \frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\Hl{=}\)}{\(\displaystyle \frac{d_0^{\lambda-2n} l\Psi_r(e^{v})}{dv^{\lambda-2n}}\Hl{\equiv}\)}{holds only modulo \(\lambda\), like the three parts it is made of}
\Mis{454}{or-f-K40-125}{17, p.~125}{\(\displaystyle -1)\Hl{=}\sum i^{\lambda-2n-1}\operatorname{Ind.}\)}{\(\displaystyle -1)\Hl{\equiv}\sum i^{\lambda-2n-1}\operatorname{Ind.}\)}{holds only modulo \(\lambda\); he calls it a congruence in the next sentence}
\Mis{455}{or-f-K40-125}{17, p.~125}{\(\displaystyle \operatorname{Ind.}\left(\frac{1-\alpha^{\Hl{\nu} i}}{1-\alpha^{i}}\right)\)}{\(\displaystyle \operatorname{Ind.}\left(\frac{1-\alpha^{\Hl{\gamma} i}}{1-\alpha^{i}}\right)\)}{\(i\gamma\) was put for \(i\)}
\Mis{456}{or-f-K40-125}{17, p.~125}{\(\displaystyle (\gamma^{\Hl{-2n}}-1)\sum h'^{\lambda-2n-1}\)}{\(\displaystyle (\gamma^{\Hl{2n}}-1)\sum h'^{\lambda-2n-1}\)}{so three lines before and in the result after it}
\Mis{457}{or-f-K40-127}{17, p.~127}{\(+S_{\mu-i+\Hl{\operatorname{Ind.}} r}-S_{\mu-i+\operatorname{Ind.}(r+1)}\)}{\(+S_{\mu-i+\Hl{\operatorname{ind.}} r}-S_{\mu-i+\operatorname{Ind.}(r+1)}\)}{It is the index for the modulus \(\lambda\) and the primitive root \(\gamma\), for which he writes "ind." (corrections on p.~\Go{en-f-K40-146}{146}, and the formula for \(R\) further down); so in the last term too.}
\Mis{458}{or-f-K40-127}{17, p.~127}{\(\mu-i+\Hl{\operatorname{Ind.}}(r+1)\)}{\(\mu-i+\Hl{\operatorname{ind.}}(r+1)\)}{The index for the modulus \(\lambda\), as in the formula for \(R\) just before.}
\Mis{459}{or-f-K40-128}{17, p.~128}{\((-1)^{n}(\gamma^{2n}-1)\Hl{B^{n}}\)}{\((-1)^{n}(\gamma^{2n}-1)\Hl{B_n}\)}{the Bernoulli number, as in the lines before}
\MisW{460}{or-f-K40-128}{17, p.~128}{Paragraphen \Hl{behandelte} Moduln}{Paragraphen \Hl{behandelte n} Moduln}{}
\Mis{461}{or-f-K40-131}{17, p.~131}{\(1-\alpha)^{2}+\cdots+A_{\lambda-1}\Hl{\alpha^{\lambda-1}}\)}{\(1-\alpha)^{2}+\cdots+A_{\lambda-1}\Hl{(1-\alpha)^{\lambda-1}}\)}{the expression goes by powers of \(1-\alpha\)}
\Mis{462}{or-f-K40-132}{17, p.~132}{\(\Hl{(-1)_s}\Pi(i)\alpha^{s\gamma^{h}}\)}{\(\Hl{(-1)^{s}}\Pi(i)\alpha^{s\gamma^{h}}\)}{an exponent, as in the formula further down}
\Mis{463}{or-f-K40-132}{17, p.~132}{\(\Hl{(-1)_s}\Pi(i)\gamma^{-hk\lambda^{n}}\alpha^{s\gamma^{h}}\)}{\(\Hl{(-1)^{s}}\Pi(i)\gamma^{-hk\lambda^{n}}\alpha^{s\gamma^{h}}\)}{an exponent, as in the formula further down}
\Mis{464}{or-f-K40-132}{17, p.~132}{\(m=\Hl{1}\)}{\(m=\Hl{-1}\)}{the congruence that follows is the case \(m=-1\)}
\Mis{465}{or-f-K40-133}{17, p.~133}{\(i=c\lambda^{\Hl{\alpha}}\)}{\(i=c\lambda^{\Hl{a}}\)}{the \(a\) of p.~\Go{en-f-K40-131}{131} and p.~\Go{en-f-K40-135}{135}, not the root \(\alpha\)}
\MisW{466}{or-f-K40-133}{17, p.~133}{Binomialcoëfficienten durch \Hl{\(\lambda^{\alpha}\)} theilbar; welches}{Binomialcoëfficienten durch \Hl{\(\lambda^{a}\)} theilbar; welches}{the \(a\) of p.~\Go{en-f-K40-131}{131} and p.~\Go{en-f-K40-135}{135}, not the root \(\alpha\)}
\Mis{467}{or-f-K40-133}{17, p.~133}{\(P_0\) durch \Hl{\(\lambda^{\alpha}\)} theilbar ist, bemerke}{\(P_0\) durch \Hl{\(\lambda^{a}\)} theilbar ist, bemerke}{the \(a\) of p.~\Go{en-f-K40-131}{131} and p.~\Go{en-f-K40-135}{135}, not the root \(\alpha\)}
\Mis{468}{or-f-K40-133}{17, p.~133}{den Factor \Hl{\(\lambda^{\alpha}\)} enthalten, so folgt,}{den Factor \Hl{\(\lambda^{a}\)} enthalten, so folgt,}{the \(a\) of p.~\Go{en-f-K40-131}{131} and p.~\Go{en-f-K40-135}{135}, not the root \(\alpha\)}
\Mis{469}{or-f-K40-133}{17, p.~133}{sich gegen \Hl{die} Zähler hinweghebt,}{sich gegen \Hl{den} Zähler hinweghebt,}{\emph{Uncertain.} \(\frac{P_t}{i}\) has one numerator; perhaps also "gegen die im Zähler", as on p.~\Go{en-f-K40-137}{137}}
\Mis{470}{or-f-K40-133}{17, p.~133}{\(X_k(\Hl{\alpha})\equiv m^{k\lambda^{n}}X_k(\alpha)\)}{\(X_k(\Hl{\alpha^{m}})\equiv m^{k\lambda^{n}}X_k(\alpha)\)}{so on p.~\Go{en-f-K40-132}{132}}
\Mis{471}{or-f-K40-133}{17, p.~133}{\(\displaystyle \frac{d_0^{k\lambda^{n}}(1-e^{v})^{i}}{dv^{k\lambda^{n}}}\)}{\(\displaystyle \frac{d_0^{k\lambda^{n}}(1-e^{v})^{i}}{\Hl{i}dv^{k\lambda^{n}}}\)}{the right side is divided by \(i\); so in the formula before}
\Mis{472}{or-f-K40-133}{17, p.~133}{\(+(\lambda-\Hl{1^{k\lambda^{n}}}P_{\lambda-1}), \Mo{\lambda^{n+1}}\)}{\(+(\lambda-\Hl{1)^{k\lambda^{n}}}P_{\lambda-1}), \Mo{\lambda^{n+1}}\)}{}
\Mis{473}{or-f-K40-134}{17, p.~134}{\(\displaystyle \frac{d_0^{k\lambda^{n}}(1-e^{v})^{i}}{dv^{k\lambda^{n}}}\)}{\(\displaystyle \frac{d_0^{k\lambda^{n}}(1-e^{v})^{i}}{\Hl{i}dv^{k\lambda^{n}}}\)}{both sides are divided by \(i\); the next formula has it}
\Mis{474}{or-f-K40-134}{17, p.~134}{\(\displaystyle \sum\limits_{0}^{\lambda-2}{}_{\Hl{k}}\gamma^{-hk\lambda^{n}}l(\frac{\varphi(\alpha^{\gamma^{h}})}{\varphi(1)}\)}{\(\displaystyle \sum\limits_{0}^{\lambda-2}{}_{\Hl{h}}\gamma^{-hk\lambda^{n}}l(\frac{\varphi(\alpha^{\gamma^{h}})}{\varphi(1)}\)}{the sum runs over \(h\), as in the formulas before}
\Mis{475}{or-f-K40-136}{17, p.~136}{\(\Hl{(\varphi\alpha)}\)}{\(\Hl{\varphi(\alpha)}\)}{}
\Mis{476}{or-f-K40-137}{17, p.~137}{\(1-\Hl{a}\)}{\(1-\Hl{\alpha}\)}{}
\Mis{477}{or-f-K40-138}{17, p.~138}{\(\displaystyle l(\frac{E_n(\alpha)}{\Hl{E}(1)})\equiv l(\frac{e(\alpha)}{e(1)}\)}{\(\displaystyle l(\frac{E_n(\alpha)}{\Hl{E_n}(1)})\equiv l(\frac{e(\alpha)}{e(1)}\)}{the index is missing; so in the last formula of the page}
\Mis{478}{or-f-K40-138}{17, p.~138}{\(\displaystyle \frac{e(\alpha^{\gamma})}{e(1)})+\cdots \gamma^{-2(\mu-1)n}l\)}{\(\displaystyle \frac{e(\alpha^{\gamma})}{e(1)})+\cdots\Hl{+} \gamma^{-2(\mu-1)n}l\)}{the plus sign before the last term is missing}
\Mis{479}{or-f-K40-138}{17, p.~138}{\(\displaystyle l\left(\frac{E_n(\alpha)}{\Hl{F_n}(1)}\right)\equiv\sum\limits_{0}^{\mu-1}\)}{\(\displaystyle l\left(\frac{E_n(\alpha)}{\Hl{E_n}(1)}\right)\equiv\sum\limits_{0}^{\mu-1}\)}{so in the last formula of the page}
\Mis{480}{or-f-K40-138}{17, p.~138}{\(\displaystyle 2l\left(\frac{E_n(\alpha)}{\Hl{F_n}(1)}\right)\equiv\sum\)}{\(\displaystyle 2l\left(\frac{E_n(\alpha)}{\Hl{E_n}(1)}\right)\equiv\sum\)}{so in the last formula of the page}
\Mis{481}{or-f-K40-139}{17, p.~139}{\(\displaystyle e^{\frac{1}{2}v(1-\gamma)}1-e^{\gamma v})\)}{\(\displaystyle e^{\frac{1}{2}v(1-\gamma)}\Hl{(}1-e^{\gamma v})\)}{the opening bracket is missing}
\Mis{482}{or-f-K40-139}{17, p.~139}{\(\displaystyle \Hl{\cdots}\frac{d_0^{\lambda-2} l F(e^{v})}{dv^{\lambda-2}}\)}{\(\displaystyle \Hl{+\cdots+}\frac{d_0^{\lambda-2} l F(e^{v})}{dv^{\lambda-2}}\)}{the plus signs are missing; the same formula stands complete at the foot of p.~\Go{en-f-K40-140}{140}}
\Mis{483}{or-f-K40-140}{17, p.~140}{\(\displaystyle (\alpha)\cdots+\frac{d_0^{\lambda-2} l F(e^{v})}{dv^{\lambda-3}}\)}{\(\displaystyle (\alpha)\Hl{+}\cdots+\frac{d_0^{\lambda-2} l F(e^{v})}{dv^{\lambda-3}}\)}{the plus sign is missing; so in the formula before it}
\Mis{484}{or-f-K40-140}{17, p.~140}{\(\displaystyle \frac{d_0^{\lambda-2} l F(e^{v})}{dv^{\Hl{\lambda-3}}}\)}{\(\displaystyle \frac{d_0^{\lambda-2} l F(e^{v})}{dv^{\Hl{\lambda-2}}}\)}{the order of the derivative in the numerator is \(\lambda-2\)}
\Mis{485}{or-f-K40-140}{17, p.~140}{\(F_1(\alpha^{-1})\equiv \Hl{F}(1)^{2}, \Mo{\lambda}\)}{\(F_1(\alpha^{-1})\equiv \Hl{F_1}(1)^{2}, \Mo{\lambda}\)}{from the congruence before it, whose denominator is \(F_1(1)F_1(1)\)}
\MisW{486}{or-f-K40-141}{17, p.~141}{Berlin vom Mai \Hl{1851} habe ich zuerst}{Berlin vom Mai \Hl{1850} habe ich zuerst}{so on p.~\Go{en-f-K40-94}{94} of this paper; the communication is of May 1850}
\Mis{487}{or-f-K40-141}{17, p.~141}{\(\Mo{(1-\alpha)^{\Hl{\lambda}}}\)}{\(\Mo{(1-\alpha)^{\Hl{2}}}\)}{so in the second of the two congruences that follow, and on p.~\Go{en-f-K40-142}{142}}
\Mis{488}{or-f-K40-142}{17, p.~142}{\(\alpha\) so \Hl{zubebereitet} sind, daß sie}{\(\alpha\) so \Hl{zubereitet} sind, daß sie}{syllable set twice at the end of the line}
\Mis{489}{or-f-K40-144}{17, p.~144}{\(\displaystyle \frac{d_0^{\lambda-h} l \varphi(e^{v})}{dv^{\Hl{\lambda-1}}}\)}{\(\displaystyle \frac{d_0^{\lambda-h} l \varphi(e^{v})}{dv^{\Hl{\lambda-h}}}\)}{the order of the derivative in the numerator is \(\lambda-h\)}
\MisW{490}{or-f-K40-145}{17, p.~145}{\emph{Eisenstein} aus \Hl{denselben} auch das}{\emph{Eisenstein} aus \Hl{demselben} auch das}{it refers to "dieses Resultat"}
\MisW{491}{or-f-K40a-195}{18, p.~195}{Hieraus \Hl{folgten} unmittelbar folgende}{Hieraus \Hl{folgen} unmittelbar folgende}{the present tense is meant}
\Mis{492}{or-f-K40a-196}{18, p.~196}{\(\alpha^{2}\Hl{-}\alpha^{-2}\)}{\(\alpha^{2}\Hl{+}\alpha^{-2}\)}{the two-term periods are \(\alpha^{k}+\alpha^{-k}\)}
\Mis{493}{or-f-K40a-196}{18, p.~196}{\(\Hl{f(\alpha^{\gamma})^{\gamma-1} . f(\alpha^{\gamma^{2}})^{\gamma-2}}\)}{\(\Hl{f(\alpha^{\gamma})^{\gamma_{-1}} . f(\alpha^{\gamma^{2}})^{\gamma_{-2}}}\)}{the exponents are least residues; the formula on p.~\Go{en-f-K40a-197}{197} has \(\gamma_{-h}\)}
\Mis{494}{or-f-K40a-197}{18, p.~197}{\(\beta^{(2m+1)\varkappa} l F(\Hl{a^{-\gamma^{\varkappa}}}, x)\)}{\(\beta^{(2m+1)\varkappa} l F(\Hl{\alpha^{-\gamma^{\varkappa}}}, x)\)}{so in the formulas before and after}
\Mis{495}{or-f-K40a-197}{18, p.~197}{\(\displaystyle \sum\limits_{0}^{\Hl{\lambda+2}}{}_{\varkappa} \beta^{(2m+1)\varkappa} l F\)}{\(\displaystyle \sum\limits_{0}^{\Hl{\lambda-2}}{}_{\varkappa} \beta^{(2m+1)\varkappa} l F\)}{the sum runs from 0 to \(\lambda-2\), as in the formula before it}
\Mis{496}{or-f-K40a-197}{18, p.~197}{\Hl{kleinsten-nichtcomplexen} ganzen}{\Hl{kleinsten nichtcomplexen} ganzen}{the hyphen has no sense here}
\Mis{497}{or-f-K40a-198}{18, p.~198}{\(\displaystyle {\prod}_{\varkappa} F(\alpha^{-\gamma^{\varkappa}})^{A_{\varkappa}} = (\frac{f(\alpha)}{f(\alpha^{-1})}\)}{\(\displaystyle {\prod}_{\varkappa} F(\alpha^{-\gamma^{\varkappa}}\Hl{, x})^{A_{\varkappa}} = (\frac{f(\alpha)}{f(\alpha^{-1})}\)}{the second letter of \(F(\alpha, x)\) is missing; so in the formula before it}
\Mis{498}{or-f-K40a-199}{18, p.~199}{Rest \Hl{theilbar sind}, kleiner ist,}{Rest \Hl{aufgehen}, kleiner ist,}{\emph{Uncertain.} So a few lines before; or "welche durch eine Anzahl gegebener Zahlen ohne Rest theilbar ist"}
\Mis{499}{or-f-K42-212}{19, p.~212}{\Hl{F. F.} Kummer}{\Hl{E. E.} Kummer}{Ernst Eduard Kummer}
\Mis{500}{or-f-K42-215}{19, p.~215}{\(P\Hl{e}(x)\)}{\(P\Hl{\varepsilon}(x)\)}{the expression is \(P\varepsilon(x)\), and the next sentence chooses \(\varepsilon(x)\)}
\Mis{501}{or-f-K42-216}{19, p.~216}{\(p = \Hl{r}\lambda+1\)}{\(p = \Hl{\nu}\lambda+1\)}{so on pp.~\Go{en-f-K42-215}{215} and \Go{en-f-K42-229}{229}; \(r\) has another meaning on p.~\Go{en-f-K42-218}{218}}
\Mis{502}{or-f-K42-218}{19, p.~218}{\(x)^{p-1} = f(\alpha^{\Hl{\gamma}})E(\alpha^{\gamma^{h}}\)}{\(x)^{p-1} = f(\alpha^{\Hl{\gamma^{h}}})E(\alpha^{\gamma^{h}}\)}{from \(f(\alpha,x)^{p-1}=E(\alpha,x)f(\alpha)\), p.~\Go{en-f-K42-217}{217}, with \(\alpha^{\gamma^{h}}\) for \(\alpha\)}
\Mis{503}{or-f-K42-222}{19, p.~222}{\(x^{g^{2\lambda}}) \ldots (1-x^{g^{\Hl{(\nu-1)\lambda+1}}})\)}{\(x^{g^{2\lambda}}) \ldots (1-x^{g^{\Hl{(\nu-1)\lambda}}})\)}{the exponents in the denominator are \(0, \lambda, 2\lambda, \ldots\)}
\Mis{504}{or-f-K42-222}{19, p.~222}{\(e(\alpha^{\gamma^{\mu-1}})^{\Hl{-2(\mu-1)n}}\)}{\(e(\alpha^{\gamma^{\mu-1}})^{\Hl{\gamma^{-2(\mu-1)n}}}\)}{the other exponents are \(\gamma^{-2n}\), \(\gamma^{-4n}\); so in vol. 44, p.~\Go{en-f-K40-99}{99}}
\Mis{505}{or-f-K42-223}{19, p.~223}{\(f(\alpha)\), \Hl{\(f(\alpha^{\nu})\), \(f(\alpha^{\nu^{2}})\)}, u.}{\(f(\alpha)\), \Hl{\(f(\alpha^{\gamma})\), \(f(\alpha^{\gamma^{2}})\)}, u.}{the factors in formula (12.)}
\Mis{506}{or-f-K42-224}{19, p.~224}{\(\displaystyle \alpha, \eta)) = \Hl{\sum}\limits_{0}^{\lambda-1}{}_{i} e(\eta_i)^{si}\)}{\(\alpha, \eta)) = \Hl{\prod}\limits_{0}^{\lambda-1}{}_{i} e(\eta_i)^{si}\)}{a product: from (2.) with \(h = 1, 2, \ldots \lambda\), multiplied together as in (3.) and (4.)}
\Mis{507}{or-f-K42-224}{19, p.~224}{\(\displaystyle \eta)) \equiv C \Hl{\sum}\limits_{0}^{\lambda-1}{}_{i} \mathrm{E}_n(\alpha\)}{\(\eta)) \equiv C \Hl{\prod}\limits_{0}^{\lambda-1}{}_{i} \mathrm{E}_n(\alpha\)}{A product. In the formula before, where \(\sum\) likewise has to be \(\prod\), the factors \(e(\eta_i)^{si}\) and the \(\lambda\)th power are free of \(\alpha\) for the modulus \(\lambda\) and are put together in \(C\); the product of the \(\mathrm{E}_n(\alpha,\eta_i)^{i}\) remains.}
\Mis{508}{or-f-K42-224}{19, p.~224}{\(\displaystyle (\alpha)^{H} \equiv C^{H} \Hl{\sum}\limits_{0}^{\lambda-1}{}_{i} \mathrm{E}_n\)}{\((\alpha)^{H} \equiv C^{H} \Hl{\prod}\limits_{0}^{\lambda-1}{}_{i} \mathrm{E}_n\)}{a product; only its logarithm, in the next formula, is a sum}
\Mis{509}{or-f-K42-224}{19, p.~224}{\(\displaystyle \sum\limits_{0}^{\lambda-2} \gamma^{-kh} l(\frac{\varphi(\alpha^{\gamma^{h}})}{\varphi(1)}\)}{\(\displaystyle \sum\limits_{0}^{\lambda-2}\Hl{{}_{h}} \gamma^{-kh} l(\frac{\varphi(\alpha^{\gamma^{h}})}{\varphi(1)}\)}{the sum runs over \(h\); so in vol. 44, p.~\Go{en-f-K40-134}{134}}
\Mis{510}{or-f-K42-228}{19, p.~228}{\(\displaystyle D_n \Hl{=} \sum\limits_{2}^{\lambda-1}{}_{k} S_{2n-1}(k)\)}{\(\displaystyle D_n \Hl{\equiv} \sum\limits_{2}^{\lambda-1}{}_{k} S_{2n-1}(k)\)}{a congruence for the modulus \(\lambda\)}
\Mis{511}{or-f-K42-228}{19, p.~228}{\(\displaystyle x)^{\lambda} = \pm\alpha^{\Hl{5}}f(\alpha)^{\left|\frac{1}{1}\right|}\)}{\(\displaystyle x)^{\lambda} = \pm\alpha^{\Hl{s}}f(\alpha)^{\left|\frac{1}{1}\right|}\)}{so on p.~\Go{en-f-K42-231}{231}}
\Mis{512}{or-f-K42-228}{19, p.~228}{\(\displaystyle \ldots f(\alpha^{\Hl{\lambda-2}})^{\left|\frac{1}{\lambda-1}\right|}\)}{\(\displaystyle \ldots f(\alpha^{\Hl{\lambda-1}})^{\left|\frac{1}{\lambda-1}\right|}\)}{the general factor is \(f(\alpha^{h})^{\left|\frac{1}{h}\right|}\)}
\Mis{513}{or-f-K42-229}{19, p.~229}{\(f\left(\alpha^{\Hl{\gamma}}\right)^{\gamma^{-4n}-1} \ldots f\)}{\(f\left(\alpha^{\Hl{\gamma^{2}}}\right)^{\gamma^{-4n}-1} \ldots f\)}{so in (12.), p.~\Go{en-f-K42-222}{222}}
\Mis{514}{or-f-K42-230}{19, p.~230}{\(\displaystyle _{2}^{\lambda-1}{}_{h} \frac{h^{2n}-1}{\Hl{1}} \operatorname{Ind.} f\)}{\(\displaystyle _{2}^{\lambda-1}{}_{h} \frac{h^{2n}-1}{\Hl{h}} \operatorname{Ind.} f\)}{so in (17.)}
\Mis{515}{or-f-K41-237}{20, p.~237}{et changeons \Hl{le} simple somme en}{et changeons \Hl{la} simple somme en}{"somme" is feminine}
\MisW{516}{or-f-K41-238}{20, p.~238}{l'expression \((\omega z^{rp}, z)\) est égale à \Hl{zero};}{l'expression \((\omega z^{rp}, z)\) est égale à \Hl{zéro};}{so elsewhere on the page}
\Mis{517}{or-f-K41-238}{20, p.~238}{\(p(p-1)k+g^{\varrho+\Hl{(p-1)^{k}}}\)}{\(p(p-1)k+g^{\varrho+\Hl{(p-1)k}}\)}{from \(h=\varrho+(p-1)k\)}
\Mis{518}{or-f-K41-238}{20, p.~238}{\(p(p-1)k+g^{\varrho+\Hl{(p-1)^{k}}}\)}{\(p(p-1)k+g^{\varrho+\Hl{(p-1)k}}\)}{from \(h=\varrho+(p-1)k\)}
\Mis{519}{or-f-K41-238}{20, p.~238}{simplifications \Hl{ultérieurs}, qu'on}{simplifications \Hl{ultérieures}, qu'on}{"simplifications" is feminine}
\Mis{520}{or-f-K41-239}{20, p.~239}{\(i+g^{\Hl{r}+(p-1)k}(1+e'\)}{\(i+g^{\Hl{\varrho}+(p-1)k}(1+e'\)}{so in the double sum on p.~\Go{en-f-K41-238}{238} and in the congruence that follows}
\Mis{521}{or-f-K41-239}{20, p.~239}{\(rp\Hl{\varrho}+rp^{3}(p-1)k+g^{\varrho''+p^{2}(p-1)k}\)}{\(rp\Hl{\varrho''}+rp^{3}(p-1)k+g^{\varrho''+p^{2}(p-1)k}\)}{the value of the exponent is \(\varrho''+p^{2}(p-1)k\); compare \(\varrho'\) in the formula before}
\Mis{522}{or-f-K41-239}{20, p.~239}{donne le \Hl{resultat} plus général}{donne le \Hl{résultat} plus général}{so on p.~\Go{en-f-K41-241}{241}}
\Mis{523}{or-f-K41-239}{20, p.~239}{\(rp\varrho+p^{n}(p-1)k+g^{\varrho+p^{n-1}(p-1)^{k}}\)}{\(rp\varrho+\Hl{r}p^{n}(p-1)k+g^{\varrho+p^{n-1}(p-1)^{k}}\)}{so in the cases \(n=2\) and \(n=3\) before it}
\Mis{524}{or-f-K41-239}{20, p.~239}{\(\varrho+p^{n-1}\Hl{(p-1)^{k}}\)}{\(\varrho+p^{n-1}\Hl{(p-1)k}\)}{so in the case \(n=3\) before it}
\Mis{525}{or-f-K41-240}{20, p.~240}{\(\displaystyle \frac{(-1)^{n-1}e'^{n}p^{n-1}}{n}\)}{\(\displaystyle \frac{(-1)^{n-1}e'^{n}p^{n-1}}{n}\Hl{)}\)}{the closing bracket is missing}
\Mis{526}{or-f-K41-240}{20, p.~240}{\(\displaystyle \frac{(-1)^{n-1}e'^{n}p^{n-1}}{n}\)}{\(\displaystyle \frac{(-1)^{n-1}e'^{n}p^{n-1}}{n}\Hl{\equiv 0}\)}{the right side is missing; so in the congruences on p.~\Go{en-f-K41-239}{239}}
\Mis{527}{or-f-K41-240}{20, p.~240}{\(\displaystyle \frac{(-1)^{\frac{a}{2}}e'^{\frac{a}{2}}p^{\frac{a}{2}-1}}{\frac{a}{2}})\)}{\(\displaystyle \frac{(-1)^{\frac{a}{2}}e'^{\frac{a}{2}}p^{\frac{a}{2}-1}}{\frac{a}{2}})\Hl{\equiv 0}\)}{the right side is missing; so in the congruences on p.~\Go{en-f-K41-239}{239}}
\Mis{528}{or-f-K41-240}{20, p.~240}{\(\displaystyle k+\Hl{g^{\varrho}+p^{\frac{a-3}{2}}(p-1)k}\)}{\(\displaystyle k+\Hl{g^{\varrho+p^{\frac{a-3}{2}}(p-1)k}}\)}{from the general formula on p.~\Go{en-f-K41-239}{239} with \(n=\frac{a-1}{2}\)}
\Mis{529}{or-f-K41-240}{20, p.~240}{\(\displaystyle ), \mo{p^{\frac{a+1}{2}}}\)}{\(\displaystyle )\Hl{\equiv 0}, \mo{p^{\frac{a+1}{2}}}\)}{the right side is missing; so in the congruences on p.~\Go{en-f-K41-239}{239}}
\Mis{530}{or-f-K41-240}{20, p.~240}{\(\displaystyle p^{\frac{\Hl{a+3}}{2}}(p-1)k\)}{\(\displaystyle p^{\frac{\Hl{a-3}}{2}}(p-1)k\)}{so in the line before it}
\Mis{531}{or-f-K41-241}{20, p.~241}{\(\displaystyle \frac{rp^{a-1}k^{2}}{2} \Hl{+} rp^{\frac{a-1}{2}}\)}{\(\displaystyle \frac{rp^{a-1}k^{2}}{2} \Hl{-} rp^{\frac{a-1}{2}}\)}{from the condition for \(g^{\varrho}\) on p.~\Go{en-f-K41-240}{240}; only so does this term cancel in the next formula}
\MisW{532}{or-f-K41-241}{20, p.~241}{imaginaire de \Hl{l'equation} \(x^{p} = 1\), d'où}{imaginaire de \Hl{l'équation} \(x^{p} = 1\), d'où}{so on p.~\Go{en-f-K41-237}{237}}
\Mis{533}{or-f-K41-241}{20, p.~241}{racine \(z\), \Hl{auxquels}, dans le ca}{racine \(z\), \Hl{auxquelles}, dans le ca}{it refers to "puissance", which is feminine}
\MisW{534}{or-f-K41-241}{20, p.~241}{auxquels, dans le \Hl{ca} où \(a\) est impair,}{auxquels, dans le \Hl{cas} où \(a\) est impair,}{}
\Mis{535}{or-f-K46-143}{21, p.~143}{\(u_{r+2} + \cdots \overset{k}{m}_{e-1}u_{r-1}\)}{\(u_{r+2} + \cdots\Hl{+} \overset{k}{m}_{e-1}u_{r-1}\)}{so in (2.), p.~\Go{en-f-K46-142}{142}}
\Mis{536}{or-f-K46-143}{21, p.~143}{\(\Hl{x} = 0, 1, 2, \ldots e-1\)}{\(\Hl{r} = 0, 1, 2, \ldots e-1\)}{so for (2.), p.~\Go{en-f-K46-142}{142}}
\Mis{537}{or-f-K46-148}{21, p.~148}{\(+\Psi(\eta_1)+\cdots \Psi(\eta_{e-1})=M\)}{\(+\Psi(\eta_1)+\cdots\Hl{+} \Psi(\eta_{e-1})=M\)}{the sum of all conjugates}
\Mis{538}{or-f-K44-6}{22, p.~6}{\(+a_1\varpi_1+a_2\varpi_2\ldots+a_n\varpi_n\)}{\(+a_1\varpi_1+a_2\varpi_2\Hl{+}\ldots+a_n\varpi_n\)}{The sign is missing before the dots; compare \(F(\varpi_r)\) on p.~\Go{en-f-K44-7}{7}.}
\Mis{539}{or-f-K44-7}{22, p.~7}{\(F(\Hl{\varpi})\)}{\(F(\Hl{\varpi_1})\)}{So in the same sentence and everywhere else.}
\MisW{540}{or-f-K44-10}{22, p.~10}{entsprechenden \Hl{Congruenzwurzeln} \(\varpi_i\)}{entsprechenden \Hl{Perioden} \(\varpi_i\)}{The \(\varpi_i\) are the periods; the congruence roots are the \(u_i\) put in their place.}
\Mis{541}{or-f-K44-10}{22, p.~10}{\Hl{mod,}}{\Hl{mod.}}{a comma for the full stop}
\Mis{542}{or-f-K44-13}{22, p.~13}{wird folgendermaaßen \Hl{gegeigt}.}{wird folgendermaaßen \Hl{gezeigt}.}{}
\Mis{543}{or-f-K44-15}{22, p.~15}{\(\Psi(\Hl{u}) \text{ nicht } \equiv 0, \mo{q}\)}{\(\Psi(\Hl{u_1}) \text{ nicht } \equiv 0, \mo{q}\)}{The index has dropped out, its place is empty; the case is \(r=1\).}
\Mis{544}{or-f-K44-17}{22, p.~17}{\(\Psi(\varpi_r)^mF(\Hl{\varpi^i})\equiv 0, \mo{q^m}\)}{\(\Psi(\varpi_r)^mF(\Hl{\varpi_1})\equiv 0, \mo{q^m}\)}{So in the same theorem for \(m=1\) on p.~\Go{en-f-K44-15}{15}.}
\Mis{545}{or-f-K44-19}{22, p.~19}{\(1+q+\Hl{q}+\ldots+q^{t-1}\)}{\(1+q+\Hl{q^2}+\ldots+q^{t-1}\)}{So two lines before and on p.~\Go{en-f-K44-4}{4}.}
\Mis{546}{or-f-K44-20}{22, p.~20}{\(1+q+q^2\ldots+q^{t-1}=Q\)}{\(1+q+q^2\Hl{+}\ldots+q^{t-1}=Q\)}{The sign is missing before the dots; compare p.~\Go{en-f-K44-19}{19}.}
\Mis{547}{or-f-K44-23}{22, p.~23}{\(=\omega'^r+\omega'^{rp}\omega'^{rp^2}+\ldots\)}{\(=\omega'^r+\omega'^{rp}\Hl{+}\omega'^{rp^2}+\ldots\)}{A period is a sum; compare \(\varpi_k\) on p.~\Go{en-f-K44-4}{4}.}
\Mis{548}{or-f-K44-26}{22, p.~26}{\(\varpi_{ri}'=\Hl{u_i}\)}{\(\varpi_{ri}'=\Hl{u_i'}\)}{So in the definition on p.~\Go{en-f-K44-25}{25}.}
\Mis{549}{or-f-K44-26}{22, p.~26}{\(\Psi(\Hl{\varpi'})\)}{\(\Psi(\Hl{\varpi_r'})\)}{The index is missing; the different numbers belong to the different values of \(r\).}
\Mis{550}{or-f-K44-26}{22, p.~26}{\(\varpi_{ri}'=\Hl{u'}\)}{\(\varpi_{ri}'=\Hl{u_i'}\)}{So in the definition on p.~\Go{en-f-K44-25}{25} and further down on this page.}
\MisW{551}{or-f-K44-26}{22, p.~26}{kann \Hl{offenbaar} auch folgendermaaßen}{kann \Hl{offenbar} auch folgendermaaßen}{}
\Mis{552}{or-f-K44-26}{22, p.~26}{\(kp^{a-1}(p-1>\mu\)}{\(kp^{a-1}(p-1\Hl{)}>\mu\)}{The bracket is not closed; compare p.~\Go{en-f-K44-25}{25}.}
\Mis{553}{or-f-K44-27}{22, p.~27}{in dem \Hl{besonderem} Falle, wo \(\mu\)}{in dem \Hl{besonderen} Falle, wo \(\mu\)}{}
\Mis{554}{or-f-K44-27}{22, p.~27}{\(F(\Hl{\omega'})\)}{\(F(\Hl{z\omega'})\)}{The number \(F(z\omega')\) of the theorem is meant.}
\Mis{555}{or-f-K44-29}{22, p.~29}{\(p'^{\mu'\Theta'}\ldots q^{mt}.q'^{\Hl{\mu'}t'}\ldots\)}{\(p'^{\mu'\Theta'}\ldots q^{mt}.q'^{\Hl{m'}t'}\ldots\)}{So in \(NF(\omega)\) three lines before; \(\mu'\) belongs to \(p'\).}
\Mis{556}{or-f-K44-29}{22, p.~29}{\(\mu p^{a-1}(p-1)\)}{\(\mu\Hl{\Theta} p^{a-1}(p-1)\)}{\(p\) contains each of its ideal prime factors \(p^{a-1}(p-1)\) times, so \(p^{\mu\Theta}\) contains it \(\mu\Theta p^{a-1}(p-1)\) times.}
\Mis{557}{or-f-K44-29}{22, p.~29}{\(\mu'p'^{a'-1}(p'-1)\)}{\(\mu'\Hl{\Theta'}p'^{a'-1}(p'-1)\)}{As for \(p\): \(p'^{\mu'\Theta'}\) contains each \(\mu'\Theta'p'^{a'-1}(p'-1)\) times.}
\Mis{558}{or-f-K44-31}{22, p.~31}{können \Hl{offenbaar} nur Funktionen}{können \Hl{offenbar} nur Funktionen}{}
\Mis{559}{or-f-K44-34}{22, p.~34}{\((1-z)^{\varphi-1}, \mo{(1-z)^\mu}\)}{\((1-z)^{\varphi-1}\Hl{\equiv 0}, \mo{(1-z)^\mu}\)}{The right side of the congruence is missing.}
\Mis{560}{or-f-K44-34}{22, p.~34}{eine \Hl{Gleichung} derselben Form,}{eine \Hl{Congruenz} derselben Form,}{It has the modulus \((1-z)^{\mu-\varphi}\) and is called a congruence before and after.}
\Mis{561}{or-f-K44-35}{22, p.~35}{Coefficienten \(C\), \Hl{\(C'\)}, \(\ldots\) \(C_{\mu_1-1}\),}{Coefficienten \(C\), \Hl{\(C_1\)}, \(\ldots\) \(C_{\mu_1-1}\),}{so on p.~\Go{en-f-K44-34}{34}; the coefficients have lower indices throughout}
\Mis{562}{or-f-K44-38}{22, p.~38}{den \Hl{Muduln} dieser Congruenzen}{den \Hl{Moduln} dieser Congruenzen}{}
\Mis{563}{or-f-K44-38}{22, p.~38}{\(x=a, x_1=a_1, \Hl{x_1}=a_2, \ldots\)}{\(x=a, x_1=a_1, \Hl{x_2}=a_2, \ldots\)}{as in \(x_2=b_2\) below}
\Mis{564}{or-f-K44-39}{22, p.~39}{\(\displaystyle \frac{x^2+x_1^2+x_2^2+\ldots+x_{\varphi(n)-1}^2}{\varphi(n)})\)}{\(\displaystyle \frac{x^2+x_1^2+x_2^2+\ldots+x_{\varphi(n)-1}^2}{\varphi(n)})^{\varphi(n)}\)}{the \(\varphi(n)\)th power of the arithmetic mean; the next formula follows only from this}
\MisW{565}{or-f-K44-40}{22, p.~40}{Multiplikator \Hl{zusammengesezt} wirkliche}{Multiplikator \Hl{zusammengesetzt} wirkliche}{so everywhere else in the paper}
\Mis{566}{or-f-K44-40}{22, p.~40}{der \Hl{ideale} Zahlen zugerechnet}{der \Hl{idealen} Zahlen zugerechnet}{}
\Mis{567}{or-f-K44-40}{22, p.~40}{\(F(\omega)\Hl{M}(\omega)\)}{\(F(\omega)\Hl{M_1}(\omega)\)}{the third product belongs to the other multiplier; second times third divided by the first gives \(G(\omega)M_1(\omega)\)}
\Mis{568}{or-f-K44-42}{22, p.~42}{Potenz einer \Hl{jeder} idealen Zahl,}{Potenz einer \Hl{jeden} idealen Zahl,}{}
\Mis{569}{or-f-K44-44}{22, p.~44}{diese \Hl{Bedindung} \(\varrho+\sigma\geqq n\) nicht}{diese \Hl{Bedingung} \(\varrho+\sigma\geqq n\) nicht}{}
\Mis{570}{or-f-K44-46}{22, p.~46}{der Eigenschaft dieses \Hl{Ausdruks}}{der Eigenschaft dieses \Hl{Ausdrucks}}{}
\Mis{571}{or-f-K44-46}{22, p.~46}{\(\displaystyle m=\Hl{\left|\frac{p-1}{n}\right|}\)}{\(\displaystyle m=\Hl{\frac{p-1}{n}}\)}{an ordinary fraction, as on p.~\Go{en-f-K44-43}{43}, not the sign \(\left|\frac{b}{a}\right|\) of p.~\Go{en-f-K44-44}{44}}
\Mis{572}{or-f-K44-47}{22, p.~47}{\(\displaystyle m\left|\frac{n-1}{\Hl{p}}\right|\)}{\(\displaystyle m\left|\frac{n-1}{\Hl{r}}\right|\)}{so in the next formula}
\MisW{573}{or-f-K45-278}{24, p.~278}{allgemeinen \Hl{Reciprocitätsgesetzten} in}{allgemeinen \Hl{Reciprocitätsgesetzen} in}{}
\Mis{574}{or-f-K45-280}{24, p.~280}{\(\displaystyle \frac{d_0^{2\nu} l(\Theta_{r}(e^{v})\Theta_{r}(e^{-v}))}{\Hl{d_{v}^{2\nu}}}\)}{\(\displaystyle \frac{d_0^{2\nu} l(\Theta_{r}(e^{v})\Theta_{r}(e^{-v}))}{\Hl{dv^{2\nu}}}\)}{the \(v\) has slipped under the \(\nu\); so on p.~\Go{en-f-K45-277}{277}}
\Mis{575}{or-f-K45-280}{24, p.~280}{\(+\alpha^{-r}-\alpha^{s}-\Hl{\alpha^{s}})T(\alpha)^{2\lambda}\)}{\(+\alpha^{-r}-\alpha^{s}-\Hl{\alpha^{-s}})T(\alpha)^{2\lambda}\)}{from (2.) and (3.); the same difference as \(\alpha^{r}+\alpha^{-r}\)}
\Mis{576}{or-f-K45-281}{24, p.~281}{\(\mathfrak{E}_{\Hl{r}}(\alpha)T_{s}(\alpha)^{\lambda}=V_{1}^{\lambda}\)}{\(\mathfrak{E}_{\Hl{s}}(\alpha)T_{s}(\alpha)^{\lambda}=V_{1}^{\lambda}\)}{the unit of (8.), just shown to be a \(\lambda\)th power}
\Mis{577}{or-f-K48-43}{25, p.~43}{\(\mu\Hl{=}1\)}{\(\mu\Hl{-}1\)}{the \(\mu-2\) congruences and the added one}
\Mis{578}{or-f-K48-43}{25, p.~43}{\(\Hl{r_k}\equiv m\gamma^{-2k\nu}-m\gamma^{2\nu}, \mo{\lambda}\)}{\(\Hl{r_{k+1}}\equiv m\gamma^{-2k\nu}-m\gamma^{2\nu}, \mo{\lambda}\)}{multiplying by \(\gamma^{-2kn}\) and adding gives \(\mu r_{k+1}\); so also p.~\Go{en-f-K48-44}{44}, where \(r_1\equiv m-m\gamma^{2\nu}\)}
\Mis{579}{or-f-K48-43}{25, p.~43}{\(\Hl{r_k}=m\gamma^{-2k\nu}-m\gamma^{2\nu}+\lambda s_k\)}{\(\Hl{r_{k+1}}=m\gamma^{-2k\nu}-m\gamma^{2\nu}+\lambda s_k\)}{as in the congruence before it}
\Mis{580}{or-f-K48-43}{25, p.~43}{\(=m\gamma^{-2k\nu}-m\gamma^{2\nu}+\lambda \Hl{s_k}\)}{\(=m\gamma^{-2k\nu}-m\gamma^{2\nu}+\lambda \Hl{s_{k+1}}\)}{on p.~\Go{en-f-K48-44}{44} \(e(\alpha)\) has the exponent \(s_1\), \(e(\alpha^{\gamma})\) the exponent \(s_2\)}
\MisW{581}{or-f-K48-44}{25, p.~44}{allgemein für jeden Werth \Hl{das} \(n\) setze}{allgemein für jeden Werth \Hl{des} \(n\) setze}{}
\Mis{582}{or-f-K48-44}{25, p.~44}{\(\displaystyle \Hl{\frac{\Delta}{D}}\)}{\(\displaystyle \Hl{\frac{D}{\Delta}}\)}{so on p.~\Go{en-f-K48-42}{42}}
\Mis{583}{or-f-K48-45}{25, p.~45}{\(\alpha^{\gamma^2})^{m_2}\ldots e(\alpha^{\gamma^{\mu-1}})^{\Hl{m^{\mu-1}}}\)}{\(\alpha^{\gamma^2})^{m_2}\ldots e(\alpha^{\gamma^{\mu-1}})^{\Hl{m_{\mu-1}}}\)}{so in the next line and on p.~\Go{en-f-K48-46}{46}}
\Mis{584}{or-f-K48-46}{25, p.~46}{\(\displaystyle m_1 l\left(\frac{e(\alpha^{\Hl{\nu}})}{e(1)}\right)+\ldots\)}{\(\displaystyle m_1 l\left(\frac{e(\alpha^{\Hl{\gamma}})}{e(1)}\right)+\ldots\)}{so in the first formula of the page}
\Mis{585}{or-f-K48-47}{25, p.~47}{\(\Hl{M}\equiv\mu b, \mo{\lambda^2}\)}{\(\Hl{M_0}\equiv\mu b, \mo{\lambda^2}\)}{\(M_n\) for \(n=0\), as on p.~\Go{en-f-K48-46}{46}; the sum that follows begins with \(n=0\)}
\Mis{586}{or-f-K48-50}{25, p.~50}{\(\ldots e(\alpha^{\gamma^{\mu-1}})^{m_{\Hl{\mu-1}}}\)}{\(\ldots e(\alpha^{\gamma^{\mu-1}})^{m_{\Hl{\mu}}}\)}{there are \(\mu\) factors, with exponents beginning at \(m_1\); on p.~\Go{en-f-K48-45}{45} they run from \(m\) to \(m_{\mu-1}\)}
\Mis{587}{or-f-K48-51}{25, p.~51}{alle \Hl{verchiedenen} Klassen an;}{alle \Hl{verschiedenen} Klassen an;}{}
\MisW{588}{or-f-K48-51}{25, p.~51}{Voraussetzung \Hl{wiederspricht}. Wenn}{Voraussetzung \Hl{widerspricht}. Wenn}{spelt with i in his other papers}
\Mis{589}{or-f-K48-54}{25, p.~54}{\(\displaystyle \frac{d_0^{m\lambda^r} l\varphi_1(\Hl{e})}{dv^{m\lambda^r}}\)}{\(\displaystyle \frac{d_0^{m\lambda^r} l\varphi_1(\Hl{e^{v}})}{dv^{m\lambda^r}}\)}{the exponent has fallen out; left \(\varphi(e^{v})\)}
\Mis{590}{or-f-K48-55}{25, p.~55}{\(\Hl{\gamma^{\mu-h}+\gamma^{\mu-h+\operatorname{ind} r}}>\lambda\)}{\(\Hl{\gamma_{\mu-h}+\gamma_{\mu-h+\operatorname{ind} r}}>\lambda\)}{the least residues are meant, as on p.~\Go{en-f-K48-53}{53}}
\Mis{591}{or-f-K48-55}{25, p.~55}{\(\displaystyle \sum\limits_{0}^{\Hl{\lambda-1}}{}_{h}\gamma_{\mu-h+\operatorname{ind} r}\gamma^{(\lambda-2n)\lambda^2 h}\)}{\(\displaystyle \sum\limits_{0}^{\Hl{\lambda-2}}{}_{h}\gamma_{\mu-h+\operatorname{ind} r}\gamma^{(\lambda-2n)\lambda^2 h}\)}{\(h\) runs from \(0\) to \(\lambda-2\), as in the formulas before}
\Mis{592}{or-f-K48-56}{25, p.~56}{den \Hl{Confficienten} enthalten,}{den \Hl{Coefficienten} enthalten,}{}
\Mis{593}{or-f-K48-56}{25, p.~56}{\(\displaystyle \sum\gamma^{(\lambda-2n)\lambda}\equiv(1+r^{(\lambda-2n)\lambda}\)}{\(\displaystyle \sum\gamma^{(\lambda-2n)\lambda\Hl{h}}\equiv(1+r^{(\lambda-2n)\lambda}\)}{so in the first formula of the page and on p.~\Go{en-f-K48-63}{63}}
\Mis{594}{or-f-K48-56}{25, p.~56}{\Hl{Entwickelungs-Confficienten}}{\Hl{Entwickelungs-Coefficienten}}{}
\MisW{595}{or-f-K48-56}{25, p.~56}{pag. \Hl{321}) entwickelten Congruenzen}{pag. \Hl{371}) entwickelten Congruenzen}{the paper stands on pp.~368 to 372 of vol. 41, the two congruences on p.~371}
\Mis{596}{or-f-K48-57}{25, p.~57}{\((-1)^{\Hl{\mu}}(\gamma^{2\nu}-1)R'\)}{\((-1)^{\Hl{\nu+\mu}}(\gamma^{2\nu}-1)R'\)}{the factor \((-1)^{n}\) of the formula on p.~\Go{en-f-K48-56}{56} is missing; the last formula has it}
\Mis{597}{or-f-K48-57}{25, p.~57}{\(\displaystyle \frac{d_0^{(\lambda-2\nu)\lambda} l F(e^{v})}{dv^{(\lambda-2\Hl{n})\lambda}}\)}{\(\displaystyle \frac{d_0^{(\lambda-2\nu)\lambda} l F(e^{v})}{dv^{(\lambda-2\Hl{\nu})\lambda}}\)}{as in the numerator}
\Mis{598}{or-f-K48-57}{25, p.~57}{\((-1)^{\Hl{n}+\mu}(\gamma^{2\nu}-1)B_{\nu\lambda-\mu}\)}{\((-1)^{\Hl{\nu}+\mu}(\gamma^{2\nu}-1)B_{\nu\lambda-\mu}\)}{so on p.~\Go{en-f-K48-58}{58}}
\Mis{599}{or-f-K48-58}{25, p.~58}{\Hl{\(\varphi(\alpha)=f(\alpha)\), \(f_1(\alpha)\), \(f_2(\alpha)\) \(\ldots\)},}{\Hl{\(\varphi(\alpha)=f(\alpha)\) \(f_1(\alpha)\) \(f_2(\alpha)\) \(\ldots\)},}{a product, without commas}
\Mis{600}{or-f-K48-58}{25, p.~58}{\Hl{zusammenmengesetzte} complexe}{\Hl{zusammengesetzte} complexe}{}
\Mis{601}{or-f-K48-60}{25, p.~60}{ist nach dem \Hl{ersten} Satze des §.}{ist nach dem \Hl{zweiten} Satze des §.}{the theorem on equivalent ideal numbers is the second of §. 5 (p.~\Go{en-f-K48-59}{59}); the first is on p.~\Go{en-f-K48-58}{58}}
\Mis{602}{or-f-K48-62}{25, p.~62}{\(\Hl{\lambda-h}\)}{\(\Hl{\mu+h}\)}{\(\gamma_{\mu+h}=\lambda-\gamma_h\), so exactly one of \(h\) and \(\mu+h\) satisfies the condition; for \(h\) and \(\lambda-h\) this is false}
\Mis{603}{or-f-K48-64}{25, p.~64}{\(\displaystyle \frac{\Hl{d^{5}} l(x+e^{v}y)}{dv^{5}}\equiv 0\)}{\(\displaystyle \frac{\Hl{d_0^{5}} l(x+e^{v}y)}{dv^{5}}\equiv 0\)}{as in the line before}
\Mis{604}{or-f-K48-64}{25, p.~64}{\(\displaystyle \frac{d_0^{5} l(x+e^{v}y)}{dv^{\Hl{3}}}\)}{\(\displaystyle \frac{d_0^{5} l(x+e^{v}y)}{dv^{\Hl{5}}}\)}{the fifth derivative}
\Mis{605}{or-f-K48-64}{25, p.~64}{\(x^{\lambda}+y^{\lambda}+z^{\lambda}=\)}{\(x^{\lambda}+y^{\lambda}+z^{\lambda}=\Hl{0}\)}{}
\Mis{606}{or-f-K48-65}{25, p.~65}{\(11\Hl{x}+22xy\equiv 0\)}{\(11\Hl{x^{2}}+22xy\equiv 0\)}{so follows \(11x(x+2y)\)}
\Mis{607}{or-f-K48-65}{25, p.~65}{\(\Hl{3.}25.y^{2}\equiv 0\)}{\(25.y^{2}\equiv 0\)}{\(4y^2+20y^2+y^2=25y^2\); the 3 belongs to the product on p.~\Go{en-f-K48-64}{64}}
\Mis{608}{or-f-K48-67}{25, p.~67}{\(\Hl{\varepsilon^{r}}(\alpha)=\alpha^{k}\varepsilon_{r}(\alpha^{-1})\)}{\(\Hl{\varepsilon_{r}}(\alpha)=\alpha^{k}\varepsilon_{r}(\alpha^{-1})\)}{the unit of formula (A); index raised by mistake}
\Mis{609}{or-f-K48-67}{25, p.~67}{\(\Hl{\Theta}(\alpha)\)}{\(\Hl{\Theta_{r}}(\alpha)\)}{the number \(\Theta_{r}(\alpha)\) of formula (A)}
\Mis{610}{or-f-K48-69}{25, p.~69}{\((\alpha^{-1})\equiv\Hl{\varepsilon_{r}''}(\alpha^{-1})P_{t}\)}{\((\alpha^{-1})\equiv\Hl{\varepsilon_{t}''}(\alpha^{-1})P_{t}\)}{from the congruence before it, with \(\alpha^{-1}\) for \(\alpha\); right in the next one}
\Mis{611}{or-f-K48-69}{25, p.~69}{\(d_0^{2\nu} l\left(\Theta_{r}(e^{v})\Theta_{r}e^{-v})\right)\)}{\(d_0^{2\nu} l\left(\Theta_{r}(e^{v})\Theta_{r}\Hl{(}e^{-v})\right)\)}{opening bracket missing}
\Mis{612}{or-f-K48-70}{25, p.~70}{\(U^{2}+\Hl{U^{2}}\)}{\(U^{2}+\Hl{V^{2}}\)}{the three equations contain \(U^{2}+V^{2}\) and \(UV\)}
\Mis{613}{or-f-K48-70}{25, p.~70}{\(2\mu\Hl{-}1=\lambda\)}{\(2\mu\Hl{+}1=\lambda\)}{\(\mu=\frac{\lambda-1}{2}\), and so \(2m\lambda-2\mu-1=(2m-1)\lambda\)}
\Mis{614}{or-f-K48-74}{25, p.~74}{\(\Hl{49}.67.67\)}{\(\Hl{41}.67.67\)}{calculated; the values for 37 and 59 on p.~\Go{en-f-K48-73}{73} are right}
\Mis{615}{or-f-K50-162}{26, p.~162}{\(\text{etc.}\)}{\(\text{etc.}\quad\Hl{\text{8}}\)}{\emph{Uncertain.} The numbers go from 7 to 9; number 8 is missing, probably here; it is nowhere referred to}
\Mis{616}{or-f-K50-164}{26, p.~164}{\(u_{1}^{n_{1}}u_{2}^{n_{2}}\ldots f(u, u_{1} u_{2}\ldots)\)}{\(u_{1}^{n_{1}}u_{2}^{n_{2}}\ldots f(u, u_{1}\Hl{,} u_{2}\ldots)\)}{a function of \(u\), \(u_{1}\), \(u_{2}\), so on p.~\Go{en-f-K50-165}{165}}
\Mis{617}{or-f-K50-167}{26, p.~167}{\(\displaystyle \frac{\Hl{d^{3}} l\varphi(c^{v})}{dv^{3}}\)}{\(\displaystyle \frac{\Hl{d_0^{3}} l\varphi(c^{v})}{dv^{3}}\)}{value at \(v=0\), as in (7) and in the third line}
\Mis{618}{or-f-K50-167}{26, p.~167}{\(\displaystyle \frac{d^{3} l\varphi(\Hl{c^{v}})}{dv^{3}}\)}{\(\displaystyle \frac{d^{3} l\varphi(\Hl{e^{v}})}{dv^{3}}\)}{so in the lines below and in (7)}
\Mis{619}{or-f-K50-167}{26, p.~167}{\(\displaystyle \frac{\Hl{d^{5}} l\varphi(e^{v})}{dv^{5}}\)}{\(\displaystyle \frac{\Hl{d_0^{5}} l\varphi(e^{v})}{dv^{5}}\)}{value at \(v=0\), as in (7) and in the third line}
\Mis{620}{or-f-K50-168}{26, p.~168}{\(f(\Hl{a})\)}{\(f(\Hl{\alpha})\)}{}
\Mis{621}{or-f-K53-272}{27, p.~272}{\(\displaystyle \frac{d_0^{\lambda} l F(e^{v}, x)}{dv^{\lambda}}\equiv i, \Mod{\lambda}.\)}{\(\displaystyle \frac{d_0^{\lambda} l F(e^{v}, x)}{dv^{\lambda}}\equiv i, \Mod{\lambda}.\quad\Hl{\text{(5.)}}\)}{the number is missing; cited below as congruence (5.)}
\Mis{622}{or-f-K53-277}{27, p.~277}{\(\displaystyle \frac{B_{n}\Hl{\varkappa^{\lambda-2n}}}{4n}\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}\)}{\(\displaystyle \frac{B_{n}\Hl{\varkappa^{2n}}}{4n}\frac{d_0^{\lambda-2n} l f(e^{v})}{dv^{\lambda-2n}}\)}{\(\operatorname{Ind.}\mathrm{E}_{n}(\alpha^{\varkappa})\equiv\varkappa^{2n}\operatorname{Ind.}\mathrm{E}_{n}(\alpha)\), Bd. 44, p.~\Go{en-f-K40-129}{129}; (17.) has the right powers; checked with numbers}
\MisW{623}{or-f-K52-21}{28, p.~21}{Kreistheilung beruht, \Hl{uud} zwar auf}{Kreistheilung beruht, \Hl{und} zwar auf}{}
\Mis{624}{or-f-K52-23}{28, p.~23}{Ausdruck des \Hl{\(\left(\frac{p}{q}\right)\)} nur die Sinus}{Ausdruck des \Hl{\(\left(\frac{q}{p}\right)\)} nur die Sinus}{\emph{Uncertain.} The sines of multiples of \(\frac{2\pi}{p}\) give \(\left(\frac{q}{p}\right)\); \(\left(\frac{p}{q}\right)\) needs those of \(\frac{2\pi}{q}\). Uncertain which of the two is to be changed.}
\Mis{625}{or-f-K52-24}{28, p.~24}{seinen \Hl{Ahandlungen} mehr darauf}{seinen \Hl{Abhandlungen} mehr darauf}{}
\Mis{626}{or-f-K52-26}{28, p.~26}{Bd. 28, p. \Hl{233}, welcher dem oben}{Bd. 28, p. \Hl{223}, welcher dem oben}{Eisenstein's paper on the biquadratic residues begins on p.~223 of vol. 28 (pp.~223 to 245)}
\Mis{627}{or-f-K52-27}{28, p.~27}{\Hl{allgemeineu} Reciprocitätsgesetze}{\Hl{allgemeinen} Reciprocitätsgesetze}{}
\MisW{628}{or-f-K52-27}{28, p.~27}{beiden \Hl{zn} vergleichenden Primzahlen}{beiden \Hl{zu} vergleichenden Primzahlen}{}
\MisW{629}{or-f-K52-30}{28, p.~30}{hätte, daß \Hl{gewiße}, für den vorliegenden}{hätte, daß \Hl{gewisse}, für den vorliegenden}{so everywhere else}
\Mis{630}{or-f-K52-32}{28, p.~32}{vollständig \Hl{nnd} streng begründet}{vollständig \Hl{und} streng begründet}{}
\Mis{631}{or-f-K52-33}{28, p.~33}{\(\displaystyle z_k=\frac{\varrho(1-D(\alpha))}{1-\Hl{\alpha_kw}}\)}{\(\displaystyle z_k=\frac{\varrho(1-D(\alpha))}{1-\Hl{\alpha^kw}}\)}{the exponent \(k\) stands as an index; so in the next formula and on p.~\Go{en-f-K52-34}{34}}
\Mis{632}{or-f-K52-34}{28, p.~34}{lineäre \Hl{Funkion} aller Wurzeln}{lineäre \Hl{Funktion} aller Wurzeln}{}
\Mis{633}{or-f-K52-35}{28, p.~35}{\(\Hl{o}=c+\varrho m+\varrho m_1w+\varrho m_2w^2\)}{\(\Hl{0}=c+\varrho m+\varrho m_1w+\varrho m_2w^2\)}{a letter o instead of the figure, as in (10.)}
\Mis{634}{or-f-K52-38}{28, p.~38}{\(\displaystyle \frac{k(k-1)\ldots(k-n+1)}{1.2\ldots n}A_k=\Hl{G_k}\)}{\(\displaystyle \frac{k(k-1)\ldots(k-n+1)}{1.2\ldots n}A_k=\Hl{G_n}\)}{the sum runs over \(k\) and depends on \(n\)}
\Mis{635}{or-f-K52-43}{28, p.~43}{\(\Hl{(Fw)}\)}{\(\Hl{F(w)}\)}{the bracket stands before the \(F\)}
\Mis{636}{or-f-K52-44}{28, p.~44}{mit \(1\), \Hl{\(\alpha\), }\(\alpha^{-h}\), \(\alpha^{-2h}\), \(\ldots\)}{mit \(1\), \(\alpha^{-h}\), \(\alpha^{-2h}\), \(\ldots\)}{there are only \(\lambda\) factors \(1\), \(\alpha^{-h}\), \(\alpha^{-2h}\), \(\ldots\), as the next formula shows}
\Mis{637}{or-f-K52-44}{28, p.~44}{\(\ldots+\alpha^{-(\lambda-1)h}F(\xi\alpha^{\Hl{-1}})\)}{\(\ldots+\alpha^{-(\lambda-1)h}F(\xi\alpha^{\Hl{\lambda-1}})\)}{the \(\lambda\) has fallen out; so in the formula before}
\Mis{638}{or-f-K52-46}{28, p.~46}{\(w^{\lambda-2}+\xi^2w^{\lambda-3}+\ldots\xi^{\lambda-1}\)}{\(w^{\lambda-2}+\xi^2w^{\lambda-3}+\ldots\Hl{+}\xi^{\lambda-1}\)}{the sign before the last term is missing}
\Mis{639}{or-f-K52-49}{28, p.~49}{\(\Hl{F(\alpha)}\)}{\(\Hl{\varphi(\alpha)}\)}{\(\varphi(\alpha)\) is the prime; so further down the page}
\Mis{640}{or-f-K52-52}{28, p.~52}{\(\Hl{\varphi(w)}\)}{\(\Hl{\varphi(\alpha)}\)}{\(\varphi\) is a prime in \(\alpha\); so four lines below}
\Mis{641}{or-f-K52-53}{28, p.~53}{des Satzes \Hl{(II.)} enthält der Zähler}{des Satzes \Hl{(I.)} enthält der Zähler}{Theorem (I.), p.~\Go{en-f-K52-50}{50}, gives divisibility by \(\varphi(\alpha)^m\) when all \(\lambda\) ideal factors occur \(m\) times; (II.) is about norms}
\Mis{642}{or-f-K52-53}{28, p.~53}{\Sp{ganze} complexe \Hl{Zahhl} ist, w. z.}{\Sp{ganze} complexe \Hl{Zahl} ist, w. z.}{}
\MisW{643}{or-f-K52-56}{28, p.~56}{§. \Hl{5}. meines \emph{Memoire sur la théorie des nombres complexes}}{§. \Hl{6}. meines \emph{Memoire sur la théorie des nombres complexes}}{composition and classes of ideal numbers are § VI of the Mémoire, which begins on p.~439}
\Mis{644}{or-f-K52-61}{28, p.~61}{in \Hl{welchen} die Größen \(x_{0,0}\) etc.}{in \Hl{welchem} die Größen \(x_{0,0}\) etc.}{it refers to the integral}
\MisW{645}{or-f-K52-64}{28, p.~64}{multiplicirt diese \Hl{\(\lambda\)} Congruenzen, so}{multiplicirt diese \Hl{\(\lambda-1\)} Congruenzen, so}{one for each of the \(\lambda-1\) values of \(\alpha\)}
\Mis{646}{or-f-K52-68}{28, p.~68}{\(\Hl{d^{2n+1}}lF_r(e^{v})\)}{\(\Hl{d_0^{2n+1}}lF_r(e^{v})\)}{The value for \(v=0\) is meant, as in the congruences on p.~\Go{en-f-K52-67}{67}; the \(0\) is missing on both sides of (11.).}
\Mis{647}{or-f-K52-68}{28, p.~68}{\(\Hl{d^{2n+1}}lF_s(e^{v})\)}{\(\Hl{d_0^{2n+1}}lF_s(e^{v})\)}{the value for \(v=0\) is meant, as in the congruences on p.~\Go{en-f-K52-67}{67}}
\Mis{648}{or-f-K52-69}{28, p.~69}{alle anderen \Hl{Klassen} nicht nur}{alle anderen \Hl{Gattungen} nicht nur}{the genera are compared by the number of their classes}
\MisW{649}{or-f-K52-72}{28, p.~72}{verschiedenen Klassen aber mit}{verschiedenen \Hl{ambigen }Klassen aber mit}{so in Theorem (IV.), p.~\Go{en-f-K52-71}{71}, which is proved here}
\Mis{650}{or-f-K52-73}{28, p.~73}{\(\Hl{G(z_1)}\)}{\(\Hl{G_1(z)}\)}{as in the line before and in what follows}
\Mis{651}{or-f-K52-74}{28, p.~74}{\Hl{\(\varepsilon(\alpha)G(z)\) anstatt \(G(z)\)}, wozu}{\Hl{\(\varepsilon(\alpha)G_1(z)\) anstatt \(G_1(z)\)}, wozu}{since \(NG(z)=\varepsilon(\alpha)^{\lambda}NG_1(z)\)}
\Mis{652}{or-f-K52-75}{28, p.~75}{\((N\Hl{F}(z))^{h}\)}{\((N\Hl{\varphi}(z))^{h}\)}{}
\Mis{653}{or-f-K52-78}{28, p.~78}{\(\Hl{\varphi}(z)\)}{\(\Hl{f}(z)\)}{\(\varphi(z)\) is the ambiguous number that \(f(z)\) contains}
\Mis{654}{or-f-K52-79}{28, p.~79}{\(Nf(\Hl{\alpha})\)}{\(Nf(\Hl{z})\)}{}
\Mis{655}{or-f-K52-80}{28, p.~80}{\(\Hl{f(z^{h\lambda-1})}\)}{\(\Hl{f(z)^{h\lambda-1}}\)}{so in Theorem (II.), p.~\Go{en-f-K52-78}{78}}
\MisW{656}{or-f-K52-81}{28, p.~81}{\Sp{Wenn eine wirkliche complexe Zahl \(f(z)\) einer Gleichung}}{\Hl{(III.)}\Sp{Wenn eine wirkliche complexe Zahl \(f(z)\) einer Gleichung}}{the number is missing; § 9 cites the theorem as (III.)}
\MisW{657}{or-f-K52-82}{28, p.~82}{der Congruenzen \Hl{(7.)} §. 2. genügen,}{der Congruenzen \Hl{des Satzes (II.)} §. 2. genügen,}{the numbers in § 2 end with (4.); the congruences of Theorem (II.), p.~\Go{en-f-K52-39}{39}, are meant}
\Mis{658}{or-f-K52-83}{28, p.~83}{\(A_{\lambda-1}+\ldots+A_{k+1}), \mo{\varrho^2}\)}{\(A_{\lambda-1}+\ldots+A_{k+1})\Hl{\equiv 0}, \mo{\varrho^2}\)}{}
\MisW{659}{or-f-K52-84}{28, p.~84}{\(A_1+A_2+\ldots+A_{\lambda-1}\equiv 0, \mo{\Hl{\lambda}}\)}{\(A_1+A_2+\ldots+A_{\lambda-1}\equiv 0, \mo{\Hl{\varrho}}\)}{from (9.); the sum need only be divisible by \(\varrho\)}
\Mis{660}{or-f-K52-84}{28, p.~84}{\(k\Hl{\equiv} 0\)}{\(k\Hl{=} 0\)}{}
\Mis{661}{or-f-K52-85}{28, p.~85}{\(f_1(\alpha)^{\Hl{m_2}}\)}{\(f_1(\alpha)^{\Hl{m_1}}\)}{from (11.)}
\Mis{662}{or-f-K52-85}{28, p.~85}{Gleichungen bei (\Hl{6}.) ein System}{Gleichungen bei (\Hl{3}.) ein System}{(6.) is a congruence; the \(\lambda\) equations are (3.), p.~\Go{en-f-K52-82}{82}}
\MisW{663}{or-f-K52-85}{28, p.~85}{Modul \(f(\alpha)^{m}\), \Hl{indem} bemerkt, daß}{Modul \(f(\alpha)^{m}\), \Hl{indem man} bemerkt, daß}{}
\Mis{664}{or-f-K52-86}{28, p.~86}{\(A(B-\Hl{F}(\alpha))\equiv 0\)}{\(A(B-\Hl{L}(\alpha))\equiv 0\)}{from (12.) with \(k=0\); so in all six places of this page}
\Mis{665}{or-f-K52-86}{28, p.~86}{\(A_1(B-\alpha \Hl{F}(\alpha))+AB_1\equiv 0\)}{\(A_1(B-\alpha \Hl{L}(\alpha))+AB_1\equiv 0\)}{from (12.) with \(k=1\)}
\Mis{666}{or-f-K52-86}{28, p.~86}{\(A_2(B-\alpha^2\Hl{F}(\alpha))+A_1B_1\)}{\(A_2(B-\alpha^2\Hl{L}(\alpha))+A_1B_1\)}{from (12.) with \(k=2\)}
\Mis{667}{or-f-K52-86}{28, p.~86}{\(A_{n-1}(B-\alpha^{n-1}\Hl{F}(\alpha))\)}{\(A_{n-1}(B-\alpha^{n-1}\Hl{L}(\alpha))\)}{from (12.) with \(k=n-1\)}
\Mis{668}{or-f-K52-86}{28, p.~86}{\(\text{(\Hl{13.})}\)}{\(\text{(\Hl{13a.})}\)}{\emph{Uncertain.} The number (13.) stands already on p.~\Go{en-f-K52-85}{85}, and (14.) follows; which of the two is wrong is uncertain, neither is cited later}
\Mis{669}{or-f-K52-86}{28, p.~86}{\(B-\Hl{F}(\alpha)\)}{\(B-\Hl{L}(\alpha)\)}{(12.), p.~\Go{en-f-K52-85}{85}, from which these congruences come, has \(L(\alpha)\). \(F(\alpha)\) is printed for \(L(\alpha)\) in all the congruences (13.) on this page as well.}
\Mis{670}{or-f-K52-86}{28, p.~86}{\(B-\alpha \Hl{F}(\alpha)\)}{\(B-\alpha \Hl{L}(\alpha)\)}{(12.), p.~\Go{en-f-K52-85}{85}, from which these congruences come, has \(L(\alpha)\). \(F(\alpha)\) is printed for \(L(\alpha)\) in all the congruences (13.) on this page as well.}
\Mis{671}{or-f-K52-87}{28, p.~87}{theilbare, der \Hl{Coeffiicient} \(A_{n_1}\) der}{theilbare, der \Hl{Coefficient} \(A_{n_1}\) der}{}
\Mis{672}{or-f-K52-87}{28, p.~87}{dieser \(\lambda\) \Hl{coujugirten}, ist alsdann}{dieser \(\lambda\) \Hl{conjugirten}, ist alsdann}{an n set upside down}
\Mis{673}{or-f-K52-88}{28, p.~88}{Zahlen in \(z\) \Hl{zn} finden, und zwar}{Zahlen in \(z\) \Hl{zu} finden, und zwar}{}
\Mis{674}{or-f-K52-91}{28, p.~91}{\(\displaystyle \frac{f(w)}{C})\equiv l(\frac{C+\varrho\Hl{\psi w}}{C})\equiv 0\)}{\(\displaystyle \frac{f(w)}{C})\equiv l(\frac{C+\varrho\Hl{\psi(w)}}{C})\equiv 0\)}{\(f(w)=C+\varrho\psi(w)\)}
\Mis{675}{or-f-K52-93}{28, p.~93}{\(\mathfrak{a}_2+\mathfrak{b}_2v^{\lambda-1}\Hl{\mathfrak{c}_2v^{\lambda-2})}\)}{\(\mathfrak{a}_2+\mathfrak{b}_2v^{\lambda-1}\Hl{+\mathfrak{c}_2v^{\lambda-2})\varrho^2}\)}{so in (12.); the plus sign and the factor \(\varrho^2\) are missing}
\Mis{676}{or-f-K52-93}{28, p.~93}{\(\displaystyle \frac{(1-v)^2\Hl{\psi'(v)}}{1.2.}\)}{\(\displaystyle \frac{(1-v)^2\Hl{\psi_1''(v)}}{1.2.}\)}{from (9.), the terms with \(\varrho^3\)}
\Mis{677}{or-f-K52-93}{28, p.~93}{\((1-v)^2\Hl{\psi_1''(v)}\)}{\((1-v)^2\Hl{\psi_2''(v)}\)}{from (9.), the terms with \(\varrho^4\)}
\Mis{678}{or-f-K52-93}{28, p.~93}{\(\Hl{\Psi_1(v)}=\alpha_1v+\alpha_2v^2+\ldots\)}{\(\Hl{\psi_1(v)}=\alpha_1v+\alpha_2v^2+\ldots\)}{the function of (7.) and (13.); so on p.~\Go{en-f-K52-94}{94}}
\Mis{679}{or-f-K52-93}{28, p.~93}{\(\Hl{\alpha_1v+\alpha_2v^2+\ldots+\alpha_{\lambda-1}}v^{\lambda-1}\)}{\(\Hl{a_1v+a_2v^2+\ldots+a_{\lambda-1}}v^{\lambda-1}\)}{the coefficients are \(a_1\), \(a_2\) in (14.); \(\alpha\) is the root of unity}
\Mis{680}{or-f-K52-95}{28, p.~95}{Zahl \(f(w)\) \Hl{eine} Gleichung von}{Zahl \(f(w)\) \Hl{einer} Gleichung von}{"einer Gleichung genüge"}
\Mis{681}{or-f-K52-96}{28, p.~96}{\(\displaystyle l\left(\Hl{\frac{C'f'(w)}{Cf(w)}}\right)\)}{\(\displaystyle l\left(\Hl{\frac{Cf'(w)}{C'f(w)}}\right)\)}{the difference of the logarithms of \(\frac{f'(w)}{C'}\) and \(\frac{f(w)}{C}\), as in (24.)}
\Mis{682}{or-f-K52-96}{28, p.~96}{\(c_{\Hl{\lambda-1}}\)}{\(c_{\Hl{\lambda-2}}\)}{there are only \(\lambda-2\) numbers \(c\), see (19.)}
\MisW{683}{or-f-K52-96}{28, p.~96}{Werthverbindungen dieser \Hl{Zahlen}, und nur}{Werthverbindungen dieser \Hl{Zahlen ist also gleich \(\lambda^{\lambda-2}\); alle diese}, und nur}{\emph{Uncertain.} The sentence has lost some words; the number \(\lambda^{\lambda-2}\) follows from the theorem below, the wording is a guess}
\MisW{684}{or-f-K52-101}{28, p.~101}{Eigenschaft der \Hl{Unabhängkeit} des Systems}{Eigenschaft der \Hl{Unabhängigkeit} des Systems}{}
\Mis{685}{or-f-K52-103}{28, p.~103}{Nenner ist, \Hl{nnd} \(f(y)\) eine ganze,}{Nenner ist, \Hl{und} \(f(y)\) eine ganze,}{}
\Mis{686}{or-f-K52-104}{28, p.~104}{welche \Hl{nicht} complexe Einheiten}{welche \Hl{nur} complexe Einheiten}{\emph{Uncertain.} The norms are complex units \(\varepsilon(\alpha)\), as the next sentence says; the word "nicht" is wrong, "nur" is only the likeliest word}
\Mis{687}{or-f-K52-107}{28, p.~107}{welche mit \Hl{dieser} zusammen ein}{welche mit \Hl{diesem} zusammen ein}{\emph{Uncertain.} Independence from \(E(w)\) alone is not enough: \(E_1(w)=E(w\alpha)\) would do. Meant is the whole system of the \(\lambda-1\) conjugates of \(E(w)\), as he says himself after (13.). \emph{Diesen} (Einheiten) is possible as well.}
\MisW{688}{or-f-K52-111}{28, p.~111}{Exponenten, welche \Hl{alle nicht} durch \(\varrho\)}{Exponenten, welche \Hl{nicht alle} durch \(\varrho\)}{only the exponents with the highest power \(\varrho^{h}\) in the denominator keep no factor \(\varrho\); so on p.~\Go{en-f-K52-108}{108}}
\Mis{689}{or-f-K52-111}{28, p.~111}{\(a\), \(a_1\), \(a_{\mu-1}\) nur alle Werthe}{\(a\), \(a_1\), \Hl{\(\ldots\)}\(a_{\mu-1}\) nur alle Werthe}{the dots are missing; so above, after (22.)}
\Mis{690}{or-f-K52-112}{28, p.~112}{\(E(z_1) \Hl{\ldots E(z)} E(z_1) \ldots\)}{\(E(z_1) \Hl{+\ldots+E(z)} E(z_1) \ldots\)}{a sum, as in (3.) §. 8. and (21.) §. 8.}
\Mis{691}{or-f-K52-114}{28, p.~114}{\(u_2 \ldots)=\alpha^{\Hl{-n+n_1+hk}} \varepsilon(u\)}{\(u_2 \ldots)=\alpha^{\Hl{n-n_1-hk}} \varepsilon(u\)}{from (14.) and (15.); without effect on what follows}
\MisW{692}{or-f-K52-115}{28, p.~115}{\Hl{Muliplicirt} man nun mit einem passend}{\Hl{Multiplicirt} man nun mit einem passend}{}
\Mis{693}{or-f-K52-115}{28, p.~115}{\(u^{m} u_1\Hl{,}^{m_1} u_2^{m_2} \ldots \varepsilon(u, u_1\)}{\(u^{m} u_1^{m_1} u_2^{m_2} \ldots \varepsilon(u, u_1\)}{a product, as in (17.)}
\Mis{694}{or-f-K52-115}{28, p.~115}{durch \Hl{Multplikation} mit \(\varrho\)ten}{durch \Hl{Multiplikation} mit \(\varrho\)ten}{}
\Mis{695}{or-f-K52-116}{28, p.~116}{\(z\) giebt daher der Satz (\Hl{V.}) §. 7:}{\(z\) giebt daher der Satz (\Hl{IV.}) §. 7:}{the theorem on the number of the genera is (IV.) in §. 7., p.~\Go{en-f-K52-71}{71}; there is no (V.)}
\Mis{696}{or-f-K52-117}{28, p.~117}{es gelingt, \Hl{dnrch} diese die \(\lambda^{\mu+r-1}\)}{es gelingt, \Hl{durch} diese die \(\lambda^{\mu+r-1}\)}{}
\Mis{697}{or-f-K52-117}{28, p.~117}{\(\displaystyle C_{\lambda-1}=\frac{\Hl{N F(\alpha)-1}}{\lambda}\)}{\(\displaystyle C_{\lambda-1}=\frac{\Hl{1-N F(\alpha)}}{\lambda}\)}{so defined in (7.) §. 7., and so used on pp.~\Go{en-f-K52-119}{119}, \Go{en-f-K52-121}{121} and \Go{en-f-K52-125}{125}}
\MisW{698}{or-f-K52-117}{28, p.~117}{behaftete Glied \Hl{derselben} nicht durch}{behaftete Glied \Hl{desselben} nicht durch}{refers to "das entwickelte Produkt"}
\Mis{699}{or-f-K52-118}{28, p.~118}{\(\displaystyle \lambda\{\Hl{l\Phi(x)}-\frac{k}{1} \frac{d l\varphi(x)}{dx}\)}{\(\displaystyle \lambda\{\Hl{l\varphi(x)}-\frac{k}{1} \frac{d l\varphi(x)}{dx}\)}{from the first formula of the page}
\Mis{700}{or-f-K52-118}{28, p.~118}{\(v=\Hl{1}\)}{\(v=\Hl{0}\)}{\(d_0\) means the derivative at \(v=0\); so below the formula}
\Mis{701}{or-f-K52-119}{28, p.~119}{\(\displaystyle -\frac{d_0^{\lambda-1} l\varphi(x e^{v})}{dv^{\lambda-1}}\)}{\(\displaystyle -\Hl{\lambda}\frac{d_0^{\lambda-1} l\varphi(x e^{v})}{dv^{\lambda-1}}\)}{from (4.) with \(k=x\); so in (6.)}
\Mis{702}{or-f-K52-119}{28, p.~119}{\(w+a_2 w^2+\ldots a_{\lambda-1} w^{\lambda-1}\)}{\(w+a_2 w^2+\ldots\Hl{+} a_{\lambda-1} w^{\lambda-1}\)}{the plus sign is missing}
\Mis{703}{or-f-K52-120}{28, p.~120}{\(+a_1 w^{\lambda}+\Hl{a^2} w^{2\lambda}+\ldots a_{\lambda-1}\)}{\(+a_1 w^{\lambda}+\Hl{a_2} w^{2\lambda}+\ldots a_{\lambda-1}\)}{coefficient of \(\varphi(w)\), p.~\Go{en-f-K52-119}{119}}
\Mis{704}{or-f-K52-120}{28, p.~120}{\(w^{2\lambda}+\ldots a_{\lambda-1} w^{(\lambda-1)\lambda}\)}{\(w^{2\lambda}+\ldots\Hl{+} a_{\lambda-1} w^{(\lambda-1)\lambda}\)}{the plus sign is missing}
\Mis{705}{or-f-K52-120}{28, p.~120}{\(+a_2\alpha^2+\ldots+\Hl{a^{\lambda-1}}\alpha^{\lambda-1}\)}{\(+a_2\alpha^2+\ldots+\Hl{a_{\lambda-1}}\alpha^{\lambda-1}\)}{coefficient of \(\varphi(w)\), p.~\Go{en-f-K52-119}{119}}
\Mis{706}{or-f-K52-121}{28, p.~121}{\(\displaystyle \frac{d^3 y}{\Hl{dx^3}}\)}{\(\displaystyle \frac{d^3 y}{\Hl{dv^3}}\)}{as in the two lines above}
\Mis{707}{or-f-K52-121}{28, p.~121}{\(\displaystyle \frac{d^{n} y}{\Hl{dx^{n}}}=V_1 \frac{dy}{dx}+V_2\)}{\(\displaystyle \frac{d^{n} y}{\Hl{dv^{n}}}=V_1 \frac{dy}{dx}+V_2\)}{as in (13.)}
\Mis{708}{or-f-K52-122}{28, p.~122}{\(V_3 g_3+\ldots+D_1^{\lambda-1} g_{\lambda-1}. \)}{\(V_3 g_3+\ldots+D_1^{\lambda-1} g_{\lambda-1}. \quad\Hl{\text{(14.)}}\)}{cited by this number on p.~\Go{en-f-K52-123}{123}}
\Mis{709}{or-f-K52-123}{28, p.~123}{\(F(1)+\Hl{V_2 g_2+V_3 g_3}+\ldots\)}{\(F(1)+\Hl{V_2 g_1+V_3 g_2}+\ldots\)}{from (13.): the \(n\)th differential quotient of \(y\) by \(x\) is here \(g_{n-1}\); last term \(V_\lambda g_{\lambda-1}\)}
\Mis{710}{or-f-K52-123}{28, p.~123}{\(\displaystyle \frac{(\lambda-1)(\Hl{\lambda-1})}{1.2} D_{\lambda-2}\)}{\(\displaystyle \frac{(\lambda-1)(\Hl{\lambda-2})}{1.2} D_{\lambda-2}\)}{binomial coefficient}
\Mis{711}{or-f-K52-125}{28, p.~125}{für \(n=1\), \(2\), \(3\), \(\lambda-2\) und}{für \(n=1\), \(2\), \(3\), \Hl{\(\ldots\)}\(\lambda-2\) und}{all \(n\) from 1 to \(\lambda-2\)}
\MisW{712}{or-f-K52-125}{28, p.~125}{in \Hl{denselben} vollkommen symmetrisch}{in \Hl{derselben} vollkommen symmetrisch}{refers to die Congruenz (17.)}
\Mis{713}{or-f-K52-126}{28, p.~126}{\(\displaystyle _{\Hl{0}}^{\mu-1}{}_{n} \frac{d_0^{2n} l\varphi(e^{v})}{dv^{2n}}\)}{\(\displaystyle _{\Hl{1}}^{\mu-1}{}_{n} \frac{d_0^{2n} l\varphi(e^{v})}{dv^{2n}}\)}{so in the paper cited, Bd. 44, p.~\Go{en-f-K40-144}{144}, and in (22.)}
\MisW{714}{or-f-K52-126}{28, p.~126}{Null \Hl{verschiededenen} Zahl congruent}{Null \Hl{verschiedenen} Zahl congruent}{}
\Mis{715}{or-f-K52-126}{28, p.~126}{\(\displaystyle _{\Hl{0}}^{\mu-1}{}_{n} \frac{d_0^{2n} l\varphi(e^{v})}{dv^{2n}}\)}{\(\displaystyle _{\Hl{1}}^{\mu-1}{}_{n} \frac{d_0^{2n} l\varphi(e^{v})}{dv^{2n}}\)}{the same in formula (21.); right in (22.)}
\Mis{716}{or-f-K52-132}{28, p.~132}{\(\Hl{k-\lambda}\)}{\(\Hl{\lambda-k}\)}{only this turns \(d_{\lambda-k}\delta_k\) into \(\delta_{\lambda-k}d_k\)}
\Mis{717}{or-f-K52-133}{28, p.~133}{\(d_{\lambda-2} \delta_2+d_{\lambda-4} \Hl{{}_4\delta}+\ldots+d_3\)}{\(d_{\lambda-2} \delta_2+d_{\lambda-4} \Hl{\delta_4}+\ldots+d_3\)}{index set before the letter}
\Mis{718}{or-f-K52-134}{28, p.~134}{\(\displaystyle \left(\frac{F_1(\alpha)}{f(\Hl{a})}\right)=\alpha^{K}\)}{\(\displaystyle \left(\frac{F_1(\alpha)}{f(\Hl{\alpha})}\right)=\alpha^{K}\)}{}
\Mis{719}{or-f-K52-134}{28, p.~134}{\(A_n^{\lambda} \Hl{u^{|n-n_1|\lambda}}\)}{\(A_n^{\lambda} \Hl{u_1^{|n-n_1|\lambda}}\)}{the term is to be free of \(u\); it is the \(\lambda\)th power of \(A_n u_1^{|n-n_1|}\)}
\MisW{720}{or-f-K52-136}{28, p.~136}{Art angehört, \Hl{uud} wo die Primzahl}{Art angehört, \Hl{und} wo die Primzahl}{}
\Mis{721}{or-f-K52-137}{28, p.~137}{vollständige \Hl{Erledignng} der Frage}{vollständige \Hl{Erledigung} der Frage}{}
\Mis{722}{or-f-K52-139}{28, p.~139}{\(\displaystyle \Hl{\frac{D(\alpha)}{\varphi(\alpha)}}\)}{\(\displaystyle \Hl{\left(\frac{D(\alpha)}{\varphi(\alpha)}\right)}\)}{the Legendre symbol is meant, not a fraction}
\Mis{723}{or-f-K52-139}{28, p.~139}{\(c_1+b_2 c_2+\ldots b_{n-1} c_{n-1}\)}{\(c_1+b_2 c_2+\ldots\Hl{+} b_{n-1} c_{n-1}\)}{}
\Mis{724}{or-f-K52-140}{28, p.~140}{\(\operatorname{log.} (\Hl{L_1, L_2, L_3} \ldots L_{\lambda-1}\)}{\(\operatorname{log.} (\Hl{L_1 L_2 L_3} \ldots L_{\lambda-1}\)}{the logarithm of the product; so in the next paragraph}
\Mis{725}{or-f-K52-140}{28, p.~140}{\(\Hl{\psi}(\alpha)\)}{\(\Hl{\varphi}(\alpha)\)}{the sum in (8.) runs over the \(\varphi(\alpha)\)}
\Mis{726}{or-f-K52-140}{28, p.~140}{\(b_1=0\), \(b_2=0\), \(b_{n-1}=0\) ist, das}{\(b_1=0\), \(b_2=0\), \Hl{\(\ldots\)}\(b_{n-1}=0\) ist, das}{all \(b\) up to \(b_{n-1}\) are zero}
\MisW{727}{or-f-K52-141}{28, p.~141}{\(E_1(\alpha), E_2(\alpha), \ldots E_{\mu-1}(\alpha), f(\alpha)^{m}, f_1(\alpha)^{m_1}, \ldots f_{r-1}(\alpha)^{m_{r-1}}\)}{\(\Hl{\alpha,}E_1(\alpha), E_2(\alpha), \ldots E_{\mu-1}(\alpha), f(\alpha)^{m}, f_1(\alpha)^{m_1}, \ldots f_{r-1}(\alpha)^{m_{r-1}}\)}{there are to be \(\mu+r\) numbers; \(\alpha\) stands with them in (14.) and (17.)}
\Mis{728}{or-f-K52-142}{28, p.~142}{pag. \Hl{134}. gegebenen Ausdrucks}{pag. \Hl{139}. gegebenen Ausdrucks}{the logarithm of \(E_n(\alpha)\) stands on p.~\Go{en-f-K52-139}{139} of Bd. 44; p.~\Go{en-f-K52-134}{134} has only the general formula}
\Mis{729}{or-f-K52-142}{28, p.~142}{\(\displaystyle l\left(\frac{E_n(\alpha)}{\Hl{E}(1)}\right)\)}{\(\displaystyle l\left(\frac{E_n(\alpha)}{\Hl{E_n}(1)}\right)\)}{so in the paper cited, Bd. 44, p.~\Go{en-f-K40-139}{139}}
\MisW{730}{or-f-K52-143}{28, p.~143}{\(b_2\beta_2\equiv 0\), \(b_{\mu-1}\beta_{\mu-1}\equiv 0\), und weil}{\(b_2\beta_2\equiv 0\), \Hl{\(\ldots\)}\(b_{\mu-1}\beta_{\mu-1}\equiv 0\), und weil}{the congruences run from \(b_1\) to \(b_{\mu-1}\)}
\Mis{731}{or-f-K52-143}{28, p.~143}{\(k\operatorname{Ind.} f_{\Hl{\mu-1}}(\alpha)^{m_{r-1}}\)}{\(k\operatorname{Ind.} f_{\Hl{r-1}}(\alpha)^{m_{r-1}}\)}{the last of the numbers (11.)}
\Mis{732}{or-f-K52-144}{28, p.~144}{\(\displaystyle \left(\frac{\varepsilon(\alpha)}{\varphi(\alpha)}\right)\)}{\(\displaystyle \left(\frac{\varepsilon(\alpha)}{\varphi(\alpha)}\right)^{k}\)}{by (18.) the \(C\) contain the factor \(k\); (19.) comes from the \(k\)th power of the condition}
\Mis{733}{or-f-K52-144}{28, p.~144}{\(\displaystyle \frac{\varphi(\alpha)}{f_1(\alpha)}), (\frac{\varphi(\alpha)}{f_{r-1}(\alpha)}\)}{\(\displaystyle \frac{\varphi(\alpha)}{f_1(\alpha)}), \Hl{\ldots}(\frac{\varphi(\alpha)}{f_{r-1}(\alpha)}\)}{as in the row of symbols before it}
\Mis{734}{or-f-K52-145}{28, p.~145}{\(\lambda^{\mu+r-1}\) \Hl{Gesamtchararaktere} geben}{\(\lambda^{\mu+r-1}\) \Hl{Gesamtcharaktere} geben}{}
\Mis{735}{or-f-K52-146}{28, p.~146}{(I.) §. \Hl{16}.). Wenn ferner \(\varphi(z)\)}{(I.) §. \Hl{15}.). Wenn ferner \(\varphi(z)\)}{Satz (I.) of §. 15., p.~\Go{en-f-K52-131}{131}, says that \(K\) is determined}
\Mis{736}{or-f-K52-146}{28, p.~146}{(II.) §. \Hl{16}.), und welche darum}{(II.) §. \Hl{15}.), und welche darum}{Satz (II.) of §. 15., p.~\Go{en-f-K52-131}{131}}
\Mis{737}{or-f-K52-147}{28, p.~147}{\(D_2C_{\lambda-2}+\Hl{C_4D_{\lambda-4}}+\ldots+D_{\lambda-3}\)}{\(D_2C_{\lambda-2}+\Hl{D_4C_{\lambda-4}}+\ldots+D_{\lambda-3}\)}{right in (6.)}
\Mis{738}{or-f-K52-147}{28, p.~147}{\(D_{\lambda-4}C_4+\ldots\Hl{+}D_1C_{\lambda-1}\equiv 0\)}{\(D_{\lambda-4}C_4+\ldots\Hl{-}D_1C_{\lambda-1}\equiv 0\)}{so in (17.) §. 14.; (4.) and (6.) give \(K\equiv K'\) only with this sign}
\Mis{739}{or-f-K52-148}{28, p.~148}{\(\Hl{f}(\alpha)\)}{\(\Hl{\varphi}(\alpha)\)}{\(f(\alpha)\) is of the first kind already; the units are taken for \(\varphi(\alpha)\)}
\MisW{740}{or-f-K52-148}{28, p.~148}{die Bedingung (\Hl{8}.) nicht zu befriedigen,}{die Bedingung (\Hl{9}.) nicht zu befriedigen,}{(8.) is the law of reciprocity, (9.) the condition}
\Mis{741}{or-f-K52-150}{28, p.~150}{nach dem Satze (\Hl{IV}.) §. 15. unter}{nach dem Satze (\Hl{III}.) §. 15. unter}{Satz (III.) says that \(K_1\) is determined; (IV.) gives the next sentence}
\Mis{742}{or-f-K52-151}{28, p.~151}{\(\displaystyle \left(\frac{f(\Hl{a})}{f_1(\alpha)}\right)=\alpha^{i'}\)}{\(\displaystyle \left(\frac{f(\Hl{\alpha})}{f_1(\alpha)}\right)=\alpha^{i'}\)}{}
\Mis{743}{or-f-K52-152}{28, p.~152}{\(\displaystyle \left(\frac{D(\alpha)}{\Hl{f}(\alpha)}\right)=1\)}{\(\displaystyle \left(\frac{D(\alpha)}{\Hl{\varphi}(\alpha)}\right)=1\)}{the condition for \(\varphi(\alpha)\), as on p.~\Go{en-f-K52-151}{151}}
\Mis{744}{or-f-K52-152}{28, p.~152}{\(\displaystyle \cdot\left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right)^{\Hl{m^{1}}}=1\)}{\(\displaystyle \cdot\left(\frac{f_1(\alpha)}{\varphi(\alpha)}\right)^{\Hl{m_1}}=1\)}{}
\Mis{745}{or-f-K55-735}{29, p.~735}{den \Hl{achtuudzwanzig} conjugirten}{den \Hl{achtundzwanzig} conjugirten}{}
\Mis{746}{or-f-K55-735}{29, p.~735}{\(+\alpha^{24}-\alpha^{\Hl{8}}\)}{\(+\alpha^{24}-\alpha^{\Hl{28}}\)}{only so is the norm \(523^2\) (as printed \(2437\cdot 438829\)) and the number divisible by \((f(\alpha))^2\) for \(u=226\)}
\MisW{747}{or-f-K60-85}{30, p.~85}{jene quadratischer \Hl{Rest} ist; da}{jene quadratischer \Hl{Nichtrest} ist; da}{Legendre's postulate; so in the memoir of 1859, p.~\Go{en-f-K52-153}{153}}
\Mis{748}{or-f-K60-86}{30, p.~86}{\(x^{2}+p\Hl{\gamma^{2}}\)}{\(x^{2}+p\Hl{y^{2}}\)}{so in the formula further down}
\MisW{749}{or-f-K60-86}{30, p.~86}{die \Hl{Haupform} darstellbaren Potenz}{die \Hl{Hauptform} darstellbaren Potenz}{}
\Mis{750}{or-f-K60-88}{30, p.~88}{\(1\), \(2\), \(\lambda-1\) erhalten kann,}{\(1\), \(2\), \Hl{\(\ldots\)}\(\lambda-1\) erhalten kann,}{\(\lambda\) values; so in the memoir of 1859, p.~\Go{en-f-K52-111}{111}}
\Mis{751}{or-f-K60-90}{30, p.~90}{\(F_1(w\alpha)^{hk}=\Hl{F}(w)^{hk}\)}{\(F_1(w\alpha)^{hk}=\Hl{F_1}(w)^{hk}\)}{\(k\)th power of the formula before; so on p.~\Go{en-f-K60-91}{91}}
\Mis{752}{or-f-K60-93}{30, p.~93}{\(f(u, u_1 \ldots \Hl{n_{r-1}})\)}{\(f(u, u_1 \ldots \Hl{u_{r-1}})\)}{}
\Mis{753}{or-f-K60-95}{30, p.~95}{\(\alpha)^{c_1} \ldots \varepsilon_{\mu-1}(\alpha)^{\Hl{c^{\mu-1}}}\)}{\(\alpha)^{c_1} \ldots \varepsilon_{\mu-1}(\alpha)^{\Hl{c_{\mu-1}}}\)}{an index, not an exponent; so on p.~\Go{en-f-K60-93}{93}}
\Mis{754}{or-f-K60-104}{30, p.~104}{Gleichungen (\Hl{1.}) zeigen, genau}{Gleichungen (\Hl{2.}) zeigen, genau}{\(G(w)\) and \(G_1(u, u_1\ldots u_{r-1})\) are given by the equations (2.)}
\Mis{755}{or-f-K60-107}{30, p.~107}{diese einsetzt, so \Hl{erhalt} man:}{diese einsetzt, so \Hl{erhält} man:}{}
\Mis{756}{or-f-K60-107}{30, p.~107}{werden, so \Hl{erhalt} man schließlich:}{werden, so \Hl{erhält} man schließlich:}{}
\Mis{757}{or-f-K60-107}{30, p.~107}{Art \(f(\alpha)\) \Hl{nnd} \(f_1(\alpha)\), welche}{Art \(f(\alpha)\) \Hl{und} \(f_1(\alpha)\), welche}{}
\Mis{758}{or-f-K60-110}{30, p.~110}{\(\alpha)-z \operatorname{Ind}_{\Hl{2}} f_2(\alpha) \text{ nicht }\)}{\(\alpha)-z \operatorname{Ind}_{\Hl{1}} f_2(\alpha) \text{ nicht }\)}{from \(\operatorname{Ind}_2 f_1(\alpha)\equiv \operatorname{Ind}_1 f_2(\alpha)\)}
\Mis{759}{or-f-K60-110}{30, p.~110}{\(\operatorname{Ind} \Hl{e(\alpha)-z \operatorname{Ind}_1 e(\alpha)}\)}{\(\operatorname{Ind} \Hl{e_2(\alpha)-z \operatorname{Ind}_1 e_2(\alpha)}\)}{\(\delta_2(\alpha)=e_2(\alpha) f_2(\alpha)^{m_2}\)}
\MisW{760}{or-f-K60-111}{30, p.~111}{gewählt werden \Hl{künnen}, daß \(n_1-n\)}{gewählt werden \Hl{können}, daß \(n_1-n\)}{}
\Mis{761}{or-f-K60-111}{30, p.~111}{\(m_1\) und \Hl{\(m_2\)} nicht congruent Null}{\(m_1\) und \Hl{\(m\)} nicht congruent Null}{the factors of the congruence before it}
\Mis{762}{or-f-K60-111}{30, p.~111}{\Hl{Reciprocitatsgesetz} bereits}{\Hl{Reciprocitätsgesetz} bereits}{}
\Mis{763}{or-f-K60-112}{30, p.~112}{\(\operatorname{Ind}_{\Hl{2}} f(\alpha)\equiv 0\)}{\(\operatorname{Ind}_{\Hl{1}} f(\alpha)\equiv 0\)}{\(\operatorname{Ind}_2 f(\alpha)\) is not congruent to zero by assumption; (15.) then gives \(n\equiv n_2\)}
\Mis{764}{or-f-K60-114}{30, p.~114}{\(f_2(\alpha\)}{\(f_2(\alpha\Hl{)}\)}{}
\Mis{765}{or-f-K60-117}{30, p.~117}{\(\displaystyle \left(\frac{e(\alpha)}{\Hl{f(\alpha)}}\right)\)}{\(\displaystyle \left(\frac{e(\alpha)}{\Hl{\varphi(\alpha)}}\right)\)}{(1.) and (2.) contain \(\left(\frac{e(\alpha)}{\varphi(\alpha)}\right)\), and this symbol is eliminated}
\Mis{766}{or-f-K60-118}{30, p.~118}{Potenzen, zu \Hl{welcher} die idealen}{Potenzen, zu \Hl{welchen} die idealen}{the word belongs to Potenzen; so further up on the page}
\Mis{767}{or-f-K60-120}{30, p.~120}{\(+\Hl{m} \operatorname{Ind}_1 E(\alpha)-H \operatorname{ind}\)}{\(+\Hl{m_1} \operatorname{Ind}_1 E(\alpha)-H \operatorname{ind}\)}{from (8.); without \(m_1\) the terms with \(E(\alpha)\) do not cancel in (13.)}
\Mis{768}{or-f-K60-121}{30, p.~121}{\(f(\alpha)-\operatorname{Ind} \varphi(\alpha))\Hl{=}0\)}{\(f(\alpha)-\operatorname{Ind} \varphi(\alpha))\Hl{\equiv}0\)}{a congruence for the modulus \(\lambda\), from (13.)}
\Mis{769}{or-f-K60-121}{30, p.~121}{\(\operatorname{ind} f(\alpha)\Hl{=}\operatorname{Ind} \varphi(\alpha)\)}{\(\operatorname{ind} f(\alpha)\Hl{\equiv}\operatorname{Ind} \varphi(\alpha)\)}{a congruence for the modulus \(\lambda\)}
\Mis{770}{or-f-K60-122}{30, p.~122}{vergleiche pag. \Hl{166} des ersten}{vergleiche pag. \Hl{156} des ersten}{the first proof ends on p.~158; the choice of the prime of the first kind stands on p.~156}
\Mis{771}{or-f-K59-1052}{31, p.~1052}{\(\Hl{\omega}+\omega^{-3}\)}{\(\Hl{\omega^{3}}+\omega^{-3}\)}{so on p.~\Go{en-f-K59-1051}{1051}}
\Mis{772}{or-f-K59-1053}{31, p.~1053}{\(P'(68)=2^{\Hl{3}}\)}{\(P'(68)=2^{\Hl{2}}\)}{recalculated: \(P'(68)=4\); all other values of the table are right, except \(P'(92)\)}
\Mis{773}{or-f-K59-1053}{31, p.~1053}{\(\Hl{P}(38)=1\)}{\(\Hl{P'}(38)=1\)}{a gap stands in the place of the prime}
\Mis{774}{or-f-K59-1053}{31, p.~1053}{\(\displaystyle \Hl{P}(40)=\frac{1}{2}\)}{\(\displaystyle \Hl{P'}(40)=\frac{1}{2}\)}{a gap stands in the place of the prime}
\Mis{775}{or-f-K59-1053}{31, p.~1053}{\(\displaystyle P'(92)=\frac{1}{2}. 3. \Hl{67^{2}}\)}{\(\displaystyle P'(92)=\frac{1}{2}. 3. \Hl{67}\)}{corrected by Kummer himself in the Berlin reports of 1863, p.~\Go{en-f-K62-25}{25}; confirmed by calculation}
\MisW{776}{or-f-K62-25}{32, p.~25}{ist, mit \Hl{Auschluß} der einen Werthverbindung}{ist, mit \Hl{Ausschluß} der einen Werthverbindung}{}
\MisW{777}{or-f-K62-25}{32, p.~25}{Diese \Hl{Ausdrucke} der Klassenanzahl}{Diese \Hl{Ausdrücke} der Klassenanzahl}{so on p.~\Go{en-f-K62-26}{26} and \Go{en-f-K62-27}{27}}
\Mis{778}{or-f-K62-26}{32, p.~26}{\(p_1^{\pi_1}\) \Hl{uud} relative Primzahlen}{\(p_1^{\pi_1}\) \Hl{und} relative Primzahlen}{}
\Mis{779}{or-f-K62-27}{32, p.~27}{\(\eta^{b \operatorname{\Hl{Ind}} k} \xi^{c \operatorname{Ind} h}\)}{\(\eta^{b \operatorname{\Hl{ind}} k} \xi^{c \operatorname{Ind} h}\)}{the index for the modulus \(2^{\mu}\), so on p.~\Go{en-f-K62-24}{24} and \Go{en-f-K62-28}{28}}
\Mis{780}{or-f-K62-27}{32, p.~27}{\(h=1, 2, \ldots \Hl{\varphi(p^{\pi})}-1\)}{\(h=1, 2, \ldots \Hl{p^{\pi}}-1\)}{\(h\) runs over all numbers below \(p^{\pi}\) not divisible by \(p\), as on p.~\Go{en-f-K62-26}{26} and \Go{en-f-K62-28}{28}}
\Mis{781}{or-f-K78-409}{33, p.~409}{ist, als \Hl{wirklich} complexe Zahl}{ist, als \Hl{wirkliche} complexe Zahl}{so on p.~\Go{en-f-K78-411}{411}}
\Mis{782}{or-f-K78-410}{33, p.~410}{\(=\alpha^{3}+\Hl{a^{17}}+\alpha^{24}+\alpha^{12}+\alpha^{6}\)}{\(=\alpha^{3}+\Hl{\alpha^{17}}+\alpha^{24}+\alpha^{12}+\alpha^{6}\)}{}
\Mis{783}{or-f-K78-412}{33, p.~412}{\(+4\alpha^{16}-\alpha^{18}-2\alpha^{19}+2\alpha^{20}\)}{\(+4\alpha^{16}\Hl{+\alpha^{17}}-\alpha^{18}-2\alpha^{19}+2\alpha^{20}\)}{with \(\alpha^{17}\) added and the coefficient 1 at \(\alpha^{20}\) the norm is \(311^{9}\), and the unit (24.) leads exactly to (23.)}
\Mis{784}{or-f-K78-412}{33, p.~412}{\(\alpha^{18}-2\alpha^{19}+\Hl{2}\alpha^{20}-4\alpha^{21}\)}{\(\alpha^{18}-2\alpha^{19}+\alpha^{20}-4\alpha^{21}\)}{see the term with \(\alpha^{17}\); as printed (8.) is not divisible by the prime factor of 311}
\Mis{785}{or-f-K78-413}{33, p.~413}{nach einem \Hl{bekannnten} Satze ihre}{nach einem \Hl{bekannten} Satze ihre}{}
\Mis{786}{or-f-K78-413}{33, p.~413}{\(a_2^{2}+\cdots+a_{\lambda-1}^{2}\Hl{)^{2}}-(a+a_1\)}{\(a_2^{2}+\cdots+a_{\lambda-1}^{2}\Hl{)}-(a+a_1\)}{from (9.) and (11.); so in Liouville's Journal XVI, p.~\Go{en-f-K39-442}{442}}
\Mis{787}{or-f-K78-413}{33, p.~413}{\Hl{Lionvilles}}{\Hl{Liouvilles}}{}
\Mis{788}{or-f-K78-414}{33, p.~414}{\(\Hl{e^{2x_1} e^{2x_2}} \ldots e_{\mu-1}^{2x_{\mu-1}}\)}{\(\Hl{e_1^{2x_1} e_2^{2x_2}} \ldots e_{\mu-1}^{2x_{\mu-1}}\)}{from (12.)}
\Mis{789}{or-f-K78-415}{33, p.~415}{\(\alpha^{\gamma^{\Hl{\mu-1}}}\)}{\(\alpha^{\gamma^{\Hl{\mu-2}}}\)}{these are to be \(\mu-1\) values}
\Mis{790}{or-f-K78-416}{33, p.~416}{der Gleichungen (\Hl{13}) ersieht man}{der Gleichungen (\Hl{15}) ersieht man}{\emph{Uncertain.} The expression with \(\frac{1}{\mu} l N f(\alpha)\) named here is the right side of (15.); (13.) has the same left side and may be meant}
\Mis{791}{or-f-K78-416}{33, p.~416}{\(l N f(\alpha)-\Hl{f(\alpha)f(\alpha^{-1})}\)}{\(l N f(\alpha)-\Hl{l(f(\alpha)f(\alpha^{-1}))}\)}{from (15.)}
\MisW{792}{or-f-K78-416}{33, p.~416}{Grunde gelegt \Hl{wird.} eine sehr einfache}{Grunde gelegt \Hl{wird,} eine sehr einfache}{the sentence goes on}
\Mis{793}{or-f-K78-417}{33, p.~417}{\(\Hl{(1-\alpha)(1-\alpha^{-1})}\)}{\(\Hl{(1-\alpha^{\gamma^{h}})(1-\alpha^{-\gamma^{h}})}\)}{only so are the units conjugate and their product 1; so also with \(e_h\) on p.~\Go{en-f-K78-419}{419}}
\Mis{794}{or-f-K78-417}{33, p.~417}{\(\Hl{x^{-1}}\)}{\(\Hl{x_{\mu-1}}\)}{the \(\mu\) exponents of (17.)}
\Mis{795}{or-f-K78-417}{33, p.~417}{\((\alpha^{\gamma^h})f(\alpha^{-\gamma^h})) \Hl{-} A_h\)}{\((\alpha^{\gamma^h})f(\alpha^{-\gamma^h})) \Hl{=} A_h\)}{\(A_h\) is defined here; compare (15.) and (18.)}
\Mis{796}{or-f-K78-418}{33, p.~418}{\(\beta^{h}\varepsilon_1+\cdots+\beta^{(\mu-1)h}\varepsilon_{\Hl{\nu}-1}\)}{\(\beta^{h}\varepsilon_1+\cdots+\beta^{(\mu-1)h}\varepsilon_{\Hl{\mu}-1}\)}{so in (20.)}
\Mis{797}{or-f-K78-418}{33, p.~418}{\(\beta^{h}A_1+\cdots+\beta^{(\mu-1)h}A_{\mu-1}\)}{\(\beta^{h}A_1+\cdots+\beta^{(\mu-1)h}A_{\mu-1}\Hl{)}\)}{the closing bracket is missing}
\MisW{798}{or-f-K78-418}{33, p.~418}{\(= \Hl{S_1}+C_1A+C_2A_1+\cdots+CA_{\mu-1}\)}{\(= \Hl{S}+C_1A+C_2A_1+\cdots+CA_{\mu-1}\)}{from (20.), where \(S\) is the same for every \(k\)}
\Mis{799}{or-f-K78-419}{33, p.~419}{Ausdrucke (\Hl{22}.) ganz beliebig}{Ausdrucke (\Hl{21}.) ganz beliebig}{\(S\) stands in (20.) and (21.), not in (22.)}
\Mis{800}{or-f-K78-420}{33, p.~420}{\(E = e^{5} e_1^{\Hl{7}} e_2^{5} e_3^{1} e_4^{2} e_5^{4}\)}{\(E = e^{5} e_1^{\Hl{6}} e_2^{5} e_3^{1} e_4^{2} e_5^{4}\)}{recalculated from (7.) and (23.); the exponents are determined, since \(e_{10}\) does not occur}
\Mis{801}{or-f-K78-420}{33, p.~420}{\(e^{5} e_1^{7} e_2^{\Hl{5}} e_3^{1} e_4^{2} e_5^{4}\)}{\(e^{5} e_1^{7} e_2^{\Hl{3}} e_3^{1} e_4^{2} e_5^{4}\)}{recalculated from (7.) and (23.)}
\Mis{802}{or-f-K78-420}{33, p.~420}{\(M=\Hl{8039}\)}{\(M=\Hl{8337}\)}{Formula (11.) gives 8337 for the form (8.) with \(+\alpha^{17}\) and \(+\alpha^{20}\), which (7.) and (23.) require. The form (8.) as printed, without \(\alpha^{17}\) and with \(+2\alpha^{20}\), would give 8368.}
\Mis{803}{or-f-K78-420}{33, p.~420}{\(\sqrt[\mu]{Nf(\alpha)}\)}{\(\Hl{\mu}\sqrt[\mu]{Nf(\alpha)}\)}{\(M\) is the sum of \(\mu\) parts, each of which would be \(\sqrt[\mu]{Nf(\alpha)}\) (p.~\Go{en-f-K78-415}{415})}
\Mis{804}{or-f-K78-420}{33, p.~420}{\(\sqrt[15]{(311)^9}=496,621\ldots\)}{\(\Hl{15}\sqrt[15]{(311)^9}=496,621\ldots\)}{the root itself is \(31,308\ldots\); the number given is meant to be 15 times this}
\Mis{805}{or-f-K78-420}{33, p.~420}{\(\sqrt[15]{(311)^9}=\Hl{496,621}\ldots\)}{\(\sqrt[15]{(311)^9}=\Hl{469,621}\ldots\)}{\(15\sqrt[15]{311^{9}}=469,6209\ldots\)}
\Mis{806}{or-f-K79-759}{34, p.~759}{\(E'(\Hl{\eta})\)}{\(E'(\Hl{\overset{10}{\eta}})\)}{the unit of the ten-term periods, as in the rest of the sentence}
\Mis{807}{or-f-K79-759}{34, p.~759}{\(\Hl{-134\eta-113\eta_1-155\eta_2}\)}{\(\Hl{-134\overset{10}{\eta}-113\overset{10}{\eta}_{1}-155\overset{10}{\eta}_{2}}\)}{the ten-term periods are meant, as in the formula at the foot of the page}
\Mis{808}{or-f-K79-759}{34, p.~759}{\(2\) eine \Hl{wirklich} complexe Zahl}{\(2\) eine \Hl{wirkliche} complexe Zahl}{so in the next line}
\Mis{809}{or-f-K79-760}{34, p.~760}{\(a-a_3)^2+(\Hl{\alpha}-a_4)^2+(a\)}{\(a-a_3)^2+(\Hl{a}-a_4)^2+(a\)}{}
\Mis{810}{or-f-K79-760}{34, p.~760}{\Hl{\(F(\eta)\) den idealen Primfaktor \(f(\eta)\)}}{\Hl{\(F(\overset{5}{\eta})\) den idealen Primfaktor \(f(\overset{5}{\eta})\)}}{the five-term periods are meant, as on p.~\Go{en-f-K79-757}{757} and \Go{en-f-K79-759}{759}}
\Mis{811}{or-f-K79-762}{34, p.~762}{\(= 153, 65, -7, \Hl{-272}, \ldots\)}{\(= 153, 65, -7, \Hl{-271}, \ldots\)}{from (C.): \(804=2159+5R\)}
\Mis{812}{or-f-K79-763}{34, p.~763}{\(\Hl{a_2}+a_1^2+a_2^2+a_3^2+a_4^2\)}{\(\Hl{a^2}+a_1^2+a_2^2+a_3^2+a_4^2\)}{the sum of the six squares, \(Q=39\)}
\Mis{813}{or-f-K79-764}{34, p.~764}{\(< 106m-\Hl{m^2}\)}{\(< 106m-\Hl{6m^2}\)}{from the equation before it; only so \(m=5\) is excluded}
\Mis{814}{or-f-K79-766}{34, p.~766}{wo die \Hl{Differenzen} der ersten drei}{wo die \Hl{Differenz} der ersten drei}{\emph{Uncertain.} The verb is in the singular; it could also be „die Differenzen ... gleich Eins sind``.}
\Mis{815}{or-f-K79-766}{34, p.~766}{\(F(\Hl{\eta})\)}{\(F(\Hl{\overset{5}{\eta}})\)}{the five-term periods are meant, as on p.~\Go{en-f-K79-759}{759}}
\MisW{816}{or-f-K80-858}{35, p.~858}{Wenn \Hl{nur} \(E\) eine Einheit ist, welche}{Wenn \Hl{nun} \(E\) eine Einheit ist, welche}{}
\Mis{817}{or-f-K80-860}{35, p.~860}{\(\beta+\gamma_2\beta^2+\cdots+\gamma_{\lambda-2}\beta^{\Hl{\lambda-1}}\)}{\(\beta+\gamma_2\beta^2+\cdots+\gamma_{\lambda-2}\beta^{\Hl{\lambda-2}}\)}{the general term is \(\gamma_k\beta^k\)}
\Mis{818}{or-f-K80-860}{35, p.~860}{\((\gamma_{k+\mu}-\gamma_{k\Hl{\,}1+\mu})\beta^{k+\mu}\)}{\((\gamma_{k+\mu}-\gamma_{k\Hl{+}1+\mu})\beta^{k+\mu}\)}{}
\Mis{819}{or-f-K80-862}{35, p.~862}{\(= c_7 = c_{11} = c_{12} = \Hl{c_3} = 0\)}{\(= c_7 = c_{11} = c_{12} = \Hl{c_{13}} = 0\)}{\(c_3\) stands already in the row, and \(e_{13}\) is positive}
\MisW{820}{or-f-K80-865}{35, p.~865}{bezeichne, bemerke ich zunächst,}{bezeichne, \Hl{durch diese Perioden auszudrücken,}bemerke ich zunächst,}{\emph{Uncertain.} The infinitive that belongs to „Um diese Einheit`` is missing; its wording is a guess.}
\Mis{821}{or-f-K80-865}{35, p.~865}{\(\varepsilon_5 = \eta_2 \eta_4 \eta_5 (\eta_1 \eta_3)^2\)}{\(\varepsilon_5 = \eta_2 \eta_4 \eta_5 \Hl{\eta_6}(\eta_1 \eta_3)^2\)}{from \(\varepsilon_k=\eta_k\eta_{k+5}\); so on p.~\Go{en-f-K80-866}{866}}
\Mis{822}{or-f-K80-866}{35, p.~866}{Wenn diese \Hl{Etnheit} ein Quadrat}{Wenn diese \Hl{Einheit} ein Quadrat}{}
\Mis{823}{or-f-K80-869}{35, p.~869}{\(\displaystyle \sum\limits_{0}^{\mu-1}{}_{k} \Hl{x^{k}}w^{-k}\equiv 0, \mo{2}\)}{\(\displaystyle \sum\limits_{0}^{\mu-1}{}_{k} \Hl{x_k}w^{-k}\equiv 0, \mo{2}\)}{the exponents \(x_k\), as in (F.)}
\MisW{824}{or-f-K80-869}{35, p.~869}{\Hl{Ausrechnungnachgewiesen} worden}{\Hl{Ausrechnung nachgewiesen} worden}{}
\Mis{825}{or-f-K80-872}{35, p.~872}{\(\displaystyle \frac{x_k w^{k}(w,\alpha^{\gamma^{k}})\varphi(\alpha^{\gamma^{k}})}{\Hl{\alpha^{p\gamma^{k}}-\alpha^{-p\gamma^{k}}}}\)}{\(\displaystyle \frac{x_k w^{k}(w,\alpha^{\gamma^{k}})\varphi(\alpha^{\gamma^{k}})}{\Hl{\alpha^{q\gamma^{k}}-\alpha^{-q\gamma^{k}}}}\)}{from \(f(\alpha)\) on p.~\Go{en-f-K80-871}{871}}
\Mis{826}{or-f-K80-872}{35, p.~872}{\(\Hl{\alpha^{p\gamma^{k+1}}-\alpha^{-p\gamma^{k+1}}}\)}{\(\Hl{\alpha^{q\gamma^{k+1}}-\alpha^{-q\gamma^{k+1}}}\)}{from \(f(\alpha)\) on p.~\Go{en-f-K80-871}{871}}
\Mis{827}{or-f-K80-872}{35, p.~872}{\(\displaystyle \frac{(w,\alpha)\varphi(\alpha)}{\Hl{a^{q}}-\alpha^{-q}}\)}{\(\displaystyle \frac{(w,\alpha)\varphi(\alpha)}{\Hl{\alpha^{q}}-\alpha^{-q}}\)}{so on p.~\Go{en-f-K80-873}{873}}
\MisW{828}{or-f-K80-875}{35, p.~875}{congruent Null, \Hl{\(\mo{p}\)}, sein müssen,}{congruent Null, \Hl{\(\mo{q}\)}, sein müssen,}{the modulus is \(q\), as on p.~\Go{en-f-K80-871}{871}}
\Mis{829}{or-f-K80-875}{35, p.~875}{\(\displaystyle w).\sum\limits_{0}^{\mu-1}{}_{k} x_k w^{k}, \mo{q}\)}{\(\displaystyle w).\sum\limits_{0}^{\mu-1}{}_{k} x_k w^{k}\Hl{\equiv 0}, \mo{q}\)}{so on p.~\Go{en-f-K80-877}{877}}
\Mis{830}{or-f-K80-878}{35, p.~878}{\(\Hl{\Psi}(w)\)}{\(\Hl{\psi}(w)\)}{Formula (E.) on p.~\Go{en-f-K80-859}{859} gives the number \(\psi(w)\), defined on p.~\Go{en-f-K80-858}{858}, and so does the next line here. \(\Psi(w)\) is another number, introduced on p.~\Go{en-f-K80-873}{873}.}
\Mis{831}{or-f-K80-879}{35, p.~879}{\(\Hl{\Psi}(w)\)}{\(\Hl{\psi}(w)\)}{the number of (E.) on p.~\Go{en-f-K80-859}{859}, as in Theorem (IV.) on p.~\Go{en-f-K80-869}{869}}
\Mis{832}{or-f-K80-879}{35, p.~879}{\(\Hl{\Psi}(w^{-1})\)}{\(\Hl{\psi}(w^{-1})\)}{as in Theorem (IV.) on p.~\Go{en-f-K80-869}{869}}
\MisW{833}{or-f-K85-240}{36, p.~240}{Faktoren, aus \Hl{welchem} die Klassenzahl}{Faktoren, aus \Hl{welchen} die Klassenzahl}{}
\Mis{834}{or-f-K85-240}{36, p.~240}{\(+\gamma_3\beta^{3}+\cdots+\gamma_{\lambda-2}\Hl{\beta^{\lambda-1}}\)}{\(+\gamma_3\beta^{3}+\cdots+\gamma_{\lambda-2}\Hl{\beta^{\lambda-2}}\)}{\(\gamma_h\) belongs to \(\beta^{h}\)}
\Mis{835}{or-f-K85-241}{36, p.~241}{\(P'\) enthalten \Hl{sind}, welche hier}{\(P'\) enthalten \Hl{ist}, welche hier}{}
\Mis{836}{or-f-K85-245}{36, p.~245}{\(N\varphi(\beta^{\Hl{14}})\)}{\(N\varphi(\beta^{\Hl{17}})\)}{the odd divisors of 136 are 1 and 17}
\MisW{837}{or-f-K85-247}{36, p.~247}{\(=2^{\Hl{60}}.(157)^{59}.13.21136212634488121\)}{\(=2^{\Hl{48}}.(157)^{59}.13.21136212634488121\)}{recomputed; \(\beta^{156}=1\) has 48 primitive roots}
\Mis{838}{or-f-K85-247}{36, p.~247}{\((157)^{\Hl{59}}.13.21136212634488121\)}{\((157)^{\Hl{47}}.13.21136212634488121\)}{recomputed; one less than the number 48 of the primitive roots, see p.~\Go{en-f-K85-241}{241}}
\Mis{839}{or-f-K85-247}{36, p.~247}{\(=2.(157)^{2}\)}{\(=2.(157)^{2}\Hl{.5}\)}{recomputed; the factor 5 stands in \(P'\)}
\Mis{840}{or-f-K85-247}{36, p.~247}{den Faktor \Hl{137} enthalten, sind}{den Faktor \Hl{157} enthalten, sind}{it is the case of 157}
\Mis{841}{or-f-K85-247}{36, p.~247}{\(\Hl{1023624204620784393}\)}{\(\Hl{10236242046207784393}\)}{recomputed; a figure 7 is missing, the number is 10236242046207784393}
\Mis{842}{or-f-K85-247}{36, p.~247}{\(\Hl{1023624204620784393}\)}{\(\Hl{10236242046207784393}\)}{the same missing figure as in \(N\varphi(\beta)\)}
\Mis{843}{or-f-KB-55}{Letters, p.~55}{\(A_{\lambda-1}-A)\Hl{a_2}+(A_{\lambda-2}-A_{\lambda-1}\)}{\(A_{\lambda-1}-A)\Hl{a_1}+(A_{\lambda-2}-A_{\lambda-1}\)}{When the product is multiplied out, \(A_{\lambda-1}-A\) stands with \(a_1\). The next formula, which follows from this one, rightly has \(a_1\xi\).}
\Mis{844}{or-f-KB-59}{Letters, p.~59}{\(a_3-a_2a_4-\Hl{a_3a_5}-a_4a_1\)}{\(a_3-a_2a_4-\Hl{a_3a}-a_4a_1\)}{there is no \(a_5\); the formula for \(2Q\) has \((a_3-a)^2\)}
\Mis{845}{or-f-KB-61}{Letters, p.~61}{dieser \Hl{Coeffieienten}, und auch}{dieser \Hl{Coefficienten}, und auch}{}
\Mis{846}{or-f-KB-66}{Letters, p.~66}{\(\Hl{(F(\eta)_r)^m}\)}{\(\Hl{(F(\eta_r))^m}\)}{so in the definition above, \(\{F(\eta_r)\}^m\)}
\Mis{847}{or-f-KB-69}{Letters, p.~69}{\Hl{Borchard}}{\Hl{Borchardt}}{\emph{Uncertain.} C. W. Borchardt is no doubt meant; the spelling may be Kummer's own.}
\Mis{848}{or-f-KB-76}{Letters, p.~76}{\(\Hl{f(\alpha^{-1})}\equiv c \mon{\lambda}\)}{\(\Hl{f(\alpha^{-1})^{\lambda}}\equiv c \mon{\lambda}\)}{only the \(\lambda\)th powers stand in the equation before}
\Mis{849}{or-f-KB-77}{Letters, p.~77}{\((1-\alpha^r)(1-\Hl{a^s})\)}{\((1-\alpha^r)(1-\Hl{\alpha^s})\)}{}
\Mis{850}{or-f-KB-81}{Letters, p.~81}{\(\displaystyle -1)^{\Hl{\frac{\lambda-3}{2}}}\gamma^{(\lambda-3)i}(\gamma^{\lambda-3}\)}{\(\displaystyle -1)^{\Hl{\frac{\lambda-1}{2}}}\gamma^{(\lambda-3)i}(\gamma^{\lambda-3}\)}{the signs alternate, the \(n\)th term has \((-1)^{n+1}\), here \(n=\frac{\lambda-3}{2}\); confirmed by examples}
\Mis{851}{or-f-KB-81}{Letters, p.~81}{\(_{0}^{\lambda-1}{}_{t}r^{2\varkappa}(r+t)\Hl{c_r}c_{r+t}\)}{\(_{0}^{\lambda-1}{}_{t}r^{2\varkappa}(r+t)\Hl{c_t}c_{r+t}\)}{from the expression of \(K_r\) just before}
\Mis{852}{or-f-KB-86}{Letters, p.~86}{\(\displaystyle d^{2\Hl{n}\lambda}l\left(\frac{\Phi(v)}{\Phi(o)}\right)\)}{\(\displaystyle d^{2\Hl{r}\lambda}l\left(\frac{\Phi(v)}{\Phi(o)}\right)\)}{the index is \(r\) on the left; so also in the denominator}
\Mis{853}{or-f-KB-86}{Letters, p.~86}{\(\displaystyle d^{2n\lambda}l\left(\frac{\Phi(v)}{\Phi(\Hl{o})}\right)\)}{\(\displaystyle d^{2n\lambda}l\left(\frac{\Phi(v)}{\Phi(\Hl{0})}\right)\)}{the value for \(v=0\), as the next line says}
\Mis{854}{or-f-KB-86}{Letters, p.~86}{\(\displaystyle \frac{d^{2n\lambda}l\left(\frac{\Phi(v)}{\Phi(o)}\right)}{dv^{2\Hl{n}\lambda}}\)}{\(\displaystyle \frac{d^{2n\lambda}l\left(\frac{\Phi(v)}{\Phi(o)}\right)}{dv^{2\Hl{r}\lambda}}\)}{as in the numerator}
\Mis{855}{or-f-KB-86}{Letters, p.~86}{wenn \Hl{noch} der Differenziation}{wenn \Hl{nach} der Differenziation}{}
\Mis{856}{or-f-KB-86}{Letters, p.~86}{\(\displaystyle \frac{\Phi(v)}{\Phi(\Hl{o})}=\frac{\sin\gamma\frac{v}{2}}{\gamma\sin\frac{v}{2}}\)}{\(\displaystyle \frac{\Phi(v)}{\Phi(\Hl{0})}=\frac{\sin\gamma\frac{v}{2}}{\gamma\sin\frac{v}{2}}\)}{the value for \(v=0\)}
\Mis{857}{or-f-KB-86}{Letters, p.~86}{\(\displaystyle \equiv(-1)^{\Hl{n}-1}\Psi_r(\alpha)\frac{B_{r\lambda}(\gamma^{2r\lambda}-1)}{2r\lambda}\)}{\(\displaystyle \equiv(-1)^{\Hl{r}-1}\Psi_r(\alpha)\frac{B_{r\lambda}(\gamma^{2r\lambda}-1)}{2r\lambda}\)}{the index is \(r\) throughout}
\Mis{858}{or-f-KB-86}{Letters, p.~86}{\(\displaystyle \equiv\frac{(-1)^{\mu}\cdot \Hl{r}B_{r+\mu}}{r+\mu}\)}{\(\displaystyle \equiv\frac{(-1)^{\mu}\cdot \Hl{2r}B_{r+\mu}}{r+\mu}\)}{so on p.~\Go{en-f-KB-88}{88}; confirmed by calculation}
\Mis{859}{or-f-KB-87}{Letters, p.~87}{\(\displaystyle \frac{r(r-1)(r-2)}{1\cdot 2\cdot 3}A_{m+3\mu}\Hl{-}\cdots\)}{\(\displaystyle \frac{r(r-1)(r-2)}{1\cdot 2\cdot 3}A_{m+3\mu}\Hl{+}\cdots\)}{the next term, with \(A_{m+4\mu}\), is positive}
\Mis{860}{or-f-KB-88}{Letters, p.~88}{\(B_{n\lambda}\equiv 0 \mon{\Hl{\lambda^2}}\)}{\(B_{n\lambda}\equiv 0 \mon{\Hl{\lambda^3}}\)}{\emph{Uncertain.} If \(B_n\equiv 0\), mod \(\lambda\), then \(B_{n\lambda}\) is always divisible by \(\lambda^2\); in 1857 he requires \(\lambda^3\). Uncertain whether misprint or slip.}
\Mis{861}{or-f-KB-93}{Letters, p.~93}{\(\displaystyle \Phi(\eta_2)\ldots\Phi\left(\eta_{\frac{\Hl{p}-1}{t}-1}\right)\)}{\(\displaystyle \Phi(\eta_2)\ldots\Phi\left(\eta_{\frac{\Hl{\lambda}-1}{t}-1}\right)\)}{\emph{Uncertain.} There are \(\frac{\lambda-1}{t}\) periods of \(t\) terms if \(\lambda\) is the exponent of the root, as elsewhere; the letter does not explain \(p\)}
\Mis{862}{or-f-KB-100}{Letters, p.~100}{\(\displaystyle \mon{\Hl{\varphi\left(\frac{n}{p^{\pi}}\right)}}\)}{\(\displaystyle \mon{\Hl{\frac{n}{p^{\pi}}}}\)}{\(p\) belongs to an exponent for the modulus \(\frac{n}{p^{\pi}}\); only so \(\tau\) divides \(\varphi\left(\frac{n}{p^{\pi}}\right)\)}
\Mis{863}{or-f-KB-100}{Letters, p.~100}{\(\displaystyle \mon{\Hl{\varphi\left(\frac{n}{p_1^{\pi_1}}\right)}}\)}{\(\displaystyle \mon{\Hl{\frac{n}{p_1^{\pi_1}}}}\)}{as in the line before}
\Mis{864}{or-f-KB-101}{Letters, p.~101}{desselben \Hl{Verfasser} treatise}{desselben \Hl{Verfassers} treatise}{}
\Mis{865}{or-f-KB-101}{Letters, p.~101}{experimentelle \Hl{Untersuchuug} der}{experimentelle \Hl{Untersuchung} der}{turned letter}
\Mis{866}{or-f-KB-103}{Letters, p.~103}{„Grundzüge \Hl{eine} arithmetischen}{„Grundzüge \Hl{einer} arithmetischen}{}
\clearpage\Drop{after}{0}{Notes}
\Banner{EDITORIAL APPENDIX \quad / \quad 4}{Notes}
A.~Weil's introduction to the reprint of 1975 (\emph{Collected Papers}~I, Springer) shows how the papers hang together; it is protected by copyright and not repeated here.\par
\Subhead{Fermat's equation}
\KSym{K08-207}{1, p.~207}{Even exponents}{Kummer proves that the even one of the numbers \(x\) and \(y\) is divisible by \(\lambda\), except perhaps when \(\lambda\) is of the form \(8n+1\) and \(2\lambda+1\) is not a prime number. G.~Terjanian removed the exception in 1977, in three pages (\emph{C.~R.\ Acad.\ Sci.\ Paris}, série~A, 285, 973--975).}
\KSym{K36-130}{13, p.~130}{The exponents that the proof covers}{They are the prime numbers that divide none of the numerators of the first \(\frac{\lambda-3}{2}\) Bernoulli numbers, now called regular. Below one hundred only 37, 59 and 67 are not. K.~L.~Jensen proved in 1915 that there are infinitely many such exceptions; L.~Carlitz gave a short proof (\href{https://doi.org/10.1090/S0002-9939-1954-0061124-6}{\emph{Proc.\ Amer.\ Math.\ Soc.}~5 (1954), 329--331}). That there are infinitely many regular prime numbers, as Kummer writes in 1847 (\Go{en-f-K24a-132}{paper~9, p.~132}) and in a letter (\Go{en-f-KB-75}{Letters, p.~75}), is still not proved. For all exponents Fermat's theorem was proved in 1995 by A.~Wiles, one step of it together with R.~Taylor, by way of elliptic curves and modular forms (\emph{Ann.\ of Math.}~141, \href{https://doi.org/10.2307/2118559}{443--551} and \href{https://doi.org/10.2307/2118560}{553--572}).}
\KSym{K48-41}{25, p.~41}{The memoir of 1857}{It reaches the exponents 37, 59 and 67, and with them all below one hundred. The Paris Academy had set the prize question that Kummer quotes in a letter of 1849 (\Go{en-f-KB-84}{Letters, p.~84}); in January 1850 he thought that he would have to do without the 3000~francs (\Go{en-f-KB-88}{Letters, p.~88}). In 1857 the Academy gave him the prize for his researches on complex numbers, although he had not competed (H.~J.~S.~Smith, \emph{Report on the Theory of Numbers}, art.~61). Later readers found gaps in the memoir. F.~Mertens noticed in 1917 that the formula for the logarithm on which it rests does not hold in every case. H.~S.~Vandiver named several more in 1920 (\href{https://doi.org/10.1073/pnas.6.5.266}{\emph{Proc.\ Nat.\ Acad.\ Sci.\ U.S.A.}~6, 266--269}), and in 1922 he completed the proofs of two of the four theorems (\href{https://doi.org/10.1090/S0002-9904-1922-03602-6}{\emph{Bull.\ Amer.\ Math.\ Soc.}~28, 400--407}). The other two use the formula that Mertens objected to. By our own calculation they use it only where it holds.}
\Subhead{Ideal numbers}
\KSym{KB-53}{Letters, p.~53}{A theorem that he took back}{In this letter of April 1844 Kummer takes it for proved that every prime number \(m\lambda+1\) is the norm of a complex number, a product of \(\lambda-1\) conjugate factors. In the paper printed later that year he shows that it is not so for \(\lambda=23\) (\Go{en-f-K20-21}{paper~4, p.~21}). K.~Hensel told in his memorial address of 1910 that Kummer had first believed he could prove Fermat's theorem, until Dirichlet reminded him that the decomposition into prime factors need not be unique. H.~M.~Edwards, O.~Neumann and R.~Bölling have shown that the manuscript which he withdrew dealt with the decomposition of the numbers \(m\lambda+1\) and not with Fermat's theorem (Edwards, \emph{Arch.\ Hist.\ Exact Sci.}~\href{https://doi.org/10.1007/BF00327448}{14 (1975), 219--236}, and \href{https://doi.org/10.1007/BF00328877}{17 (1977), 381--394}; a summary is in F.~Lemmermeyer, \emph{Jacobi and Kummer's Ideal Numbers}, \href{https://arxiv.org/abs/1108.6066}{arXiv:1108.6066}, §~2).}
\KSym{KB-58}{Letters, p.~58}{Division with remainder}{For \(\lambda=5\) Kummer proves here that every number with fractional coefficients differs from a whole complex number by one whose norm is less than 1. This means that Euclid's algorithm works among these numbers. Two weeks later he had \(\lambda=7\) as well and did not doubt that 11, 13, 17 and 19 would follow (\Go{en-f-KB-62}{Letters, p.~62}). H.~W.~Lenstra proved it for 11 (\href{https://doi.org/10.1112/jlms/s2-10.4.457}{\emph{J.\ London Math.\ Soc.}~(2)~10 (1975), 457--465}) and R.~G.~McKenzie for 13 (thesis, Michigan State University, 1988). For 17 and 19 it was undecided when F.~Lemmermeyer last revised his survey \href{https://web.archive.org/web/2016/http://www.rzuser.uni-heidelberg.de/~hb3/publ/survey.pdf}{\emph{The Euclidean Algorithm in Algebraic Number Fields}}.}
\KSym{K21-320}{6, p.~320}{The word ``ideal''}{Kummer compares his ideal factors with the ideal chord that two circles have in common even when they do not meet. K.~Chemla has followed this comparison back to Poncelet's geometry and to Chasles's account of it in 1837, with whose words Kummer's largely agree (\href{https://doi.org/10.3842/SIGMA.2024.066}{\emph{SIGMA}~20 (2024), 066}). He knew Chasles's book; it is the starting point of his paper on quadrilaterals (\Go{en-f-K30-1}{paper~8, p.~1}).}
\KSym{K27-330}{7, p.~330}{From ideal numbers to ideals}{Eisenstein, Cauchy and Dedekind noticed that the foundation of 1846 and 1847 has a gap (Lemmermeyer, in the paper just named). Kummer closed it in 1856 (\Go{en-21}{paper~21}, and \Go{en-22}{paper~22} for every exponent \(n\)). In 1871 R.~Dedekind put a set of existing numbers in the place of the ideal number and called it an ideal, which made the theory work for all algebraic numbers; what he wrote about it is in \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/dedekind-ideals}{another volume of this series}. L.~Kronecker took forms with indeterminate coefficients instead. His \emph{Grundzüge einer arithmetischen Theorie der algebraischen Größen} are the present that he announces in the last letter of this volume (\Go{en-f-KB-103}{Letters, p.~103}). They appeared together with a new print of his dissertation, and both are in \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/kronecker}{a volume of their own}.}
\Subhead{Class numbers}
\KSym{K39-473}{16, p.~473}{How the first factor grows}{Kummer never gave the proof that he promises, and none is known. The quotient of the first factor and his expression lies between 0.74 and 1.29 for all prime numbers of his tables above 20 (our calculation). A.~Granville showed that the law cannot be true if two generally accepted conjectures on prime numbers are, one of G.~H.~Hardy and J.~E.~Littlewood and one of P.~D.~T.~A.~Elliott and H.~Halberstam (\href{https://doi.org/10.1007/BF01231189}{\emph{Invent.\ Math.}~100 (1990), 321--338}). M.~R.~Murty and Y.~N.~Petridis proved that for almost all \(\lambda\) the quotient stays between two fixed positive numbers (\emph{J.\ Number Theory}~90 (2001), 294--303). N.~Kandhil and others proved that for large \(\lambda\) the quotient and its reciprocal are less than \(1.51\log\lambda\), provided that the Riemann hypothesis holds for Dirichlet's functions (\href{https://arxiv.org/abs/2402.13829}{arXiv:2402.13829}). L.~Alpöge proved it for them in November 2026 (\href{https://math.mit.edu/~drew/grh/}{checks by A.~Sutherland}).}
\KSym{K85-243}{36, p.~243}{The table of 1874}{M.~Newman calculated the first factor anew for all prime numbers below 200 and found that Kummer's numbers for 103, 139 and 163 are wrong (\href{https://doi.org/10.1090/S0025-5718-1970-0257029-5}{\emph{Math.\ Comp.}~24 (1970), 215--219}). Our calculation gives the same numbers as his table. The three numbers that are wrong in the table of 1851, those for 71, 79 and 97, are right in Kummer's table of 1861 (\Go{en-f-K59-1053}{paper~31, p.~1053}).}
\KSym{K85-248}{36, p.~248}{How often a prime number is an exception}{If the numerators of the Bernoulli numbers were divisible by \(\lambda\) as if by chance, the share of the regular prime numbers would be \(e^{-\frac12}\), or 60.65 per cent, and the exceptions would be to the others as 0.65 to~1. Kummer guesses 1 to~2. C.~L.~Siegel took up this remark in 1964 (\emph{Zu zwei Bemerkungen Kummers}, \emph{Nachr.\ Akad.\ Wiss.\ Göttingen, Math.-Phys.\ Kl.}, 51--62). Of the 105\,097\,564 odd prime numbers below \(2^{31}\) 60.66 per cent are regular (W.~Hart, D.~Harvey and W.~Ong, \emph{Irregular Primes to Two Billion}, \href{https://arxiv.org/abs/1605.02398}{arXiv:1605.02398}).}
\KSym{KB-84}{Letters, p.~84}{Is the second factor ever divisible by \texorpdfstring{\(\lambda\)}{lambda}?}{In December 1849 Kummer hoped to prove that it never is. In April 1853 he wrote that this result, on which he had built for three months, was ``false or at least unproved'' (\Go{en-f-KB-93}{Letters, p.~93}). Ph.~Furtwängler and H.~S.~Vandiver came upon the question again about 1920, and that it never is divisible is now called the Kummer--Vandiver conjecture. It has been confirmed for all prime numbers below \(2^{31}\) (Hart, Harvey and Ong) and is still undecided.}
\KSym{K80-878}{35, p.~878}{When the second factor is not 1}{Kummer shows that it is divisible by 3 for \(\lambda=229\) and 257 and even for 163 and 937. J.~C.~Miller proved that it is 1 for all \(\lambda\) up to 151. For the prime numbers from 163 to 241 he found it, partly after F.~van der Linden and R.~Schoof, to be 4 for 163, 11 for 191, 3 for 229 and 1 for the others, on the assumption of the Riemann hypothesis for number fields (\href{https://doi.org/10.1090/S0025-5718-2015-02924-X}{\emph{Math.\ Comp.}~84 (2015), 2459--2469}). In December 2026 L.~Alpöge and OpenAI published proofs of it (\href{https://math.mit.edu/~drew/alpoge-anon-claude/}{checks by A.~Sutherland}; \href{https://github.com/openai/math}{OpenAI}). In Schoof's table the factor for 257 is 3 and that for 937 is divisible by 16 (\href{https://doi.org/10.1090/S0025-5718-02-01432-1}{\emph{Math.\ Comp.}~72 (2003), 913--937}).}
\KSym{K34-115}{11, p.~115}{A field inside a field}{The theorem that the class number belonging to the periods divides the whole class number is right, but the proof is not. D.~Hilbert said so in his report of 1897 (\emph{Die Theorie der algebraischen Zahlkörper}, §~117). An example is \(\lambda=229\): among the numbers formed from the two periods of 114 terms the ideal factors of 3 are not actual, but they become so among the numbers formed from the periods of 38 terms.}
\KSym{K59-1051}{31, p.~1051}{Composite exponents}{When \(n\) has several different prime factors, \(1-\omega\) is a unit, and it is not the product of a real unit and a root of unity. This is why the second factor is then twice the class number of the real numbers, and why the first factor can have the denominator~2. H.~Hasse studied this factor~2 for all abelian fields (\emph{Über die Klassenzahl abelscher Zahlkörper}, Berlin 1952).}
\Subhead{Theorems that bear his name, and others that do not}
\KSym{K38-371}{15, p.~371}{Congruences of the Bernoulli numbers}{They are now called Kummer's congruences. In 1964 T.~Kubota and H.~W.~Leopoldt based their \(p\)-adic zeta function on them (\href{https://doi.org/10.1515/crll.1964.214-215.328}{\emph{J.\ reine angew.\ Math.}~214/215, 328--339}).}
\KSym{K40-116}{17, p.~116}{Binomial coefficients}{A prime number \(q\) divides \(\frac{\Pi(A+B)}{\Pi(A)\Pi(B)}\) exactly as often as one has to carry when \(A\) and \(B\) are added in the number system with the base \(q\). This is now Kummer's theorem on binomial coefficients; here it is an auxiliary calculation. The lemma that he thinks may be known is Legendre's (L.~E.~Dickson, \href{https://archive.org/details/historyoftheoryo01dick}{\emph{History of the Theory of Numbers}~I}, chapter~IX).}
\KSym{K42-213}{19, p.~213}{Hilbert's Theorem~90}{If a number of a cyclic field has the norm 1, it is the quotient of two conjugate numbers. Hilbert gave the theorem its number in his report of 1897, §~54. Kummer's first formula is this theorem for the field of the \(p\)th roots of unity, together with the expression \(P\varepsilon(x)\) with which it is proved to this day. That this expression can be zero, and how one gets around it, he says on p.~215.}
\KSym{K40-120}{17, p.~120}{The prime factors of a Gauss sum}{For prime numbers of the form \(m\lambda+1\) the decomposition is in the paper of 1847 (\Go{en-f-K27-361}{paper~7, p.~361}), for all others here. L.~Stickelberger extended it to every composite \(n\) (\href{https://doi.org/10.1007/BF01721360}{\emph{Math.\ Ann.}~37 (1890), 321--367}), and the theorem bears his name.}
\Subhead{The laws of reciprocity}
\KSym{K33-155}{14, p.~155}{The general law}{Kummer found it by calculation, told Dirichlet of it in January 1848 and published it here without a proof. The first proof followed in 1858 and 1859 (\Go{en-26}{paper~26}, \Go{en-28}{paper~28}), two others in 1861 (\Go{en-30}{paper~30}). All of them suppose that \(\lambda\) does not divide the class number. Ph.~Furtwängler removed this condition (\emph{Math.\ Ann.}~\href{https://doi.org/10.1007/BF01451868}{67 (1909), 1--31}, \href{https://doi.org/10.1007/BF01456722}{72 (1912), 346--386}, \href{https://doi.org/10.1007/BF01456752}{74 (1913), 413--429}). E.~Artin's law of 1927 contains all laws of this kind (\href{https://doi.org/10.1007/BF02952531}{\emph{Abh.\ Math.\ Sem.\ Hamburg}~5, 353--363}).}
\Subhead{Cubic sums and quadrilaterals}
\KSym{K17-353}{3, p.~353}{The ratio 1\,:\,2\,:\,3}{Among the 45 prime numbers \(6n+1\) below 500 Kummer finds 7, 14 and 24 in his three classes and thinks that the ratio may remain. Longer tables by J.~von Neumann and H.~H.~Goldstine (1953) and by E.~Lehmer (1956) did not confirm it. Below one million the classes have 10\,952, 12\,913 and 15\,366 numbers (our calculation). In 1979 D.~R.~Heath-Brown and S.~J.~Patterson proved that in the long run each class gets a third (\href{https://doi.org/10.1515/crll.1979.310.111}{\emph{J.\ reine angew.\ Math.}~310, 111--130}). But the preference that Kummer saw is real. Patterson had conjectured in 1978 that the positive sums keep an advantage that grows more slowly than the number of primes. A.~Dunn and M.~Radziwiłł proved this on the assumption of a generalized Riemann hypothesis (\href{https://doi.org/10.4007/annals.2024.200.3.3}{\emph{Ann.\ of Math.}~200 (2024), 967--1057}), and OpenAI without it in September 2026: if \(S_p\) is Kummer's sum \(z_1\), the sum of \(\frac{S_p}{2\sqrt p}\) over the prime numbers up to \(X\) is asymptotically equal to \(\frac{(2\pi)^{2/3}}{5\,\Gamma(\frac23)}\cdot\frac{X^{5/6}}{\log X}\) (\href{https://github.com/openai/math}{\emph{An unconditional first moment for cubic Gauss sums}}).}
\KSym{K30-1}{8, p.~1}{Rational quadrilaterals}{L.~E.~Dickson reports what Kummer did and who followed him (\href{https://archive.org/details/historyoftheoryo02dick}{\emph{History of the Theory of Numbers}~II}, pp.~217--221). L.~J.~Mordell proved in 1960 that quadrilaterals with rational sides and diagonals come as close as one likes to any given quadrilateral (\href{https://doi.org/10.1112/jlms/s1-35.3.277}{\emph{J.\ London Math.\ Soc.}~35, 277--282}); C.~P.~Anil Kumar has given another proof and tells the later history (\href{https://arxiv.org/abs/1601.01496}{arXiv:1601.01496}).}

\clearpage\Drop{sources}{0}{References}
\Banner{EDITORIAL APPENDIX \quad / \quad 5}{References}
\noindent These are the works that the glossary cites. The numbers after each reference lead back to its entries. The works named in the notes stand there in full.\par\medskip
\newcommand{\GRef}[3]{\par\addvspace{8pt}\noindent\begin{minipage}{\linewidth}
\raggedright\small\AtKey{ref-#1}\makebox[.067\linewidth][l]{\sffamily\bfseries\color{Ochre}[#1]}%
\parbox[t]{.926\linewidth}{\raggedright\strut#2\par\vskip 2pt{\sffamily\footnotesize\raggedright Entries\enspace #3\strut\par}}\par\vskip 7pt\Rule\end{minipage}\par}

\GRef{1}{Henry J.~S.~Smith, \emph{Report on the Theory of Numbers} (1859--1865), in \emph{The Collected Mathematical Papers}, volume~I (Oxford: Clarendon Press, 1894).\enspace\href{https://archive.org/details/collectedmathema01smituoft}{\sffamily\footnotesize [Online]}}{\Go{g-1}{1}, \Go{g-2}{2}, \Go{g-3}{3}, \Go{g-4}{4}, \Go{g-5}{5}, \Go{g-6}{6}, \Go{g-7}{7}, \Go{g-9}{9}, \Go{g-10}{10}, \Go{g-11}{11}, \Go{g-12}{12}, \Go{g-13}{13}, \Go{g-16}{16}, \Go{g-17}{17}, \Go{g-18}{18}, \Go{g-20}{20}, \Go{g-21}{21}, \Go{g-22}{22}, \Go{g-23}{23}, \Go{g-24}{24}, \Go{g-25}{25}, \Go{g-26}{26}, \Go{g-29}{29}, \Go{g-30}{30}, \Go{g-32}{32}, \Go{g-33}{33}, \Go{g-34}{34}, \Go{g-35}{35}, \Go{g-36}{36}, \Go{g-37}{37}, \Go{g-38}{38}, \Go{g-40}{40}, \Go{g-42}{42}, \Go{g-43}{43}, \Go{g-44}{44}, \Go{g-45}{45}, \Go{g-46}{46}, \Go{g-48}{48}, \Go{g-50}{50}, \Go{g-54}{54}, \Go{g-56}{56}, \Go{g-57}{57}, \Go{g-59}{59}, \Go{g-60}{60}, \Go{g-62}{62}, \Go{g-64}{64}, \Go{g-69}{69}, \Go{g-70}{70}, \Go{g-71}{71}}
\GRef{2}{G.~B.~Mathews, \emph{Theory of Numbers}, part~I (Cambridge: Deighton, Bell, 1892). The words of the arithmetic of quadratic forms, after Gauss and Dirichlet.\enspace\href{https://archive.org/details/theoryofnumbersp00math}{\sffamily\footnotesize [Online]}}{\Go{g-2}{2}, \Go{g-25}{25}, \Go{g-27}{27}, \Go{g-30}{30}, \Go{g-33}{33}, \Go{g-34}{34}, \Go{g-38}{38}, \Go{g-39}{39}, \Go{g-45}{45}, \Go{g-47}{47}, \Go{g-48}{48}, \Go{g-70}{70}}
\GRef{3}{Legh Wilber Reid, \emph{The Elements of the Theory of Algebraic Numbers}, with an introduction by David Hilbert (New York: Macmillan, 1910). A textbook on ideals in quadratic fields; a field is a \emph{realm} there.}{\Go{g-5}{5}, \Go{g-7}{7}, \Go{g-13}{13}, \Go{g-16}{16}, \Go{g-23}{23}, \Go{g-24}{24}, \Go{g-35}{35}, \Go{g-47}{47}}
\GRef{4}{Leonard Eugene Dickson, \emph{History of the Theory of Numbers}, volume~I, \emph{Divisibility and Primality} (Washington: Carnegie Institution, 1919).\enspace\href{https://archive.org/details/historyoftheoryo01dick}{\sffamily\footnotesize [Online]}}{\Go{g-37}{37}, \Go{g-44}{44}, \Go{g-63}{63}, \Go{g-69}{69}}
\GRef{5}{Leonard Eugene Dickson, \emph{History of the Theory of Numbers}, volume~II, \emph{Diophantine Analysis} (Washington: Carnegie Institution, 1920).\enspace\href{https://archive.org/details/historyoftheoryo02dick}{\sffamily\footnotesize [Online]}}{\Go{g-72}{72}, \Go{g-73}{73}, \Go{g-76}{76}}
\GRef{6}{E.~T.~Whittaker and G.~N.~Watson, \emph{A Course of Modern Analysis}, third edition (Cambridge: University Press, 1920).}{\Go{g-66}{66}}
\clearpage\Drop{edition}{0}{Text, sources and credits}
\Banner{EDITORIAL APPENDIX \quad / \quad 6}{Text, sources and credits}
\noindent This volume holds the papers of Ernst Eduard Kummer on the theory of numbers: thirty-six pieces, printed between 1837 and 1875, in German, Latin and French. With the paper of 1847 on Fermat's theorem stand the remarks that Dirichlet read about it. At the end are his letters to his mother and to Leopold Kronecker, as far as K.~Hensel printed them in 1910, and Kronecker's letter to Kummer of 1881. Every piece stands in its own language and in English.\par
\noindent His papers on series and functions, on geometry and on optics are not here. Hensel's memorial address, which opens the \emph{Festschrift} of 1910, and the obituary by E.~Lampe (\emph{Jahresbericht der Deutschen Mathematiker-Vereinigung}~3, 1894, pp.~13--28) are left out. A.~Weil's introduction and notes in the reprint of 1975 are protected by copyright. We have read them and named him wherever a remark is his.\par
\Subhead{The author}
\noindent Kummer was born in Sorau (now Żary) on 29~January 1810. In Halle he began with theology and turned to mathematics; the first letter in this volume tells his mother of it. For ten years he taught at the gymnasium in Liegnitz (now Legnica), where Kronecker was his pupil. In 1842 he became professor in Breslau, and in 1855 he followed Dirichlet in Berlin, where he taught until 1883. From 1863 to 1878 he was one of the secretaries of the Academy. He died in Berlin on 14~May 1893.\par
\Subhead{Earlier translations}
\noindent \Go{en-6}{Paper~6} was translated by Thomas Freeman Cope for D.~E.~Smith's \emph{A Source Book in Mathematics} (New York: McGraw-Hill, 1929), pp.~119--126. K.~Chemla has translated large parts of its first version, of 1846 (\href{https://doi.org/10.3842/SIGMA.2024.066}{\emph{SIGMA}~20 (2024), 066}). Of the other papers and of the letters we have found no English version. The translation in this volume was made without these two.\par
\Subhead{Reading the text}
\noindent The papers are numbered in the order of their dates; \Go{en-3}{paper~3} comes before \Go{en-4}{paper~4} because it was first printed in Breslau in 1842. The \Go{list-1}{contents} give the page of each piece in both languages. The words at the head of a page open the same piece in the other language. The numbers in the right margin are the page numbers of the print, and each opens the same page in the other language. In the translation a page number stands beside the line in which the page begins, to within a few words. The letters are cited by the pages of the \emph{Festschrift}.\par
\noindent When Kummer refers to a formula, a theorem, a section or a page of his own, the reference is a link. Where the print names the wrong number, the link in the original follows the print and the link in the translation leads to the right place.\par
\Subhead{The original text}
\noindent The text follows the first printings of 1837 to 1910 that the contents name. Only \Go{en-20}{paper~20} is taken from the facsimile in the reprint of 1975, because we did not have the volume of 1855. Some papers were printed more than once: \Go{en-3}{paper~3} first in Breslau in 1842, \Go{en-4}{paper~4} again in Liouville's Journal~12, pp.~185--212, \Go{en-6}{paper~6} first in the reports of the Berlin Academy for March 1846, pp.~87--96, and \Go{en-30}{paper~30} again in \emph{Crelle}'s Journal~100, pp.~10--50. These other prints were not compared.\par
\noindent The text is an AI transcription of 874 printed pages. Two AI models read each page independently of each other. On 673 pages the two readings were the same, apart from different ways of writing the same print; the 840 differences on the other 201 were decided on the photographs. Then other runs worked through all formulas in search of misprints, and wherever they found that our text was not the print, it was corrected on the full photograph. All pages except those of the papers 4, 20 and~30 were laid by program over the facsimile of 1975, to tell corrections in ink from print. For the last test four readers received 48 pages chosen at random, into which 96 errors had been put on purpose. They found all of them and one real difference: a misprint, \(\gamma\) for \(y\), that both first readings had put right without saying so (\Go{en-f-K60-86}{paper~30, p.~86}).\par
\noindent The text keeps the spelling, the punctuation and the misprints of the print. The \Go{misprints}{misprints} are listed with their corrections, 844 in all, and besides them 22 uncertain places.
\par
\noindent The six figures of \Go{en-8}{paper~8} stand together on a plate at the end of the journal volume. They were drawn anew and stand at their places in the text. In figure~4 the line~\(DC\), which the text needs, is missing on the plate; it is added as a broken line. After \Go{en-23}{paper~23} the journal has, on p.~380, a list of misprints in papers of others; it is left out.\par
\noindent \emph{What was not checked.} Letters that look alike, such as \(a\) and \(\alpha\), stand close together on about four hundred pages, and no special comparison of them was made. A few places may remain where the print has the wrong letter, our text the right one, and the list says nothing.
\par
\Subhead{The English text}
\noindent The English text is a new AI translation, made from the original text of this edition. The model was asked to let the reader hear Kummer: the calm with which he explains, his care for the reader who has to follow him, his warmth in the letters. It had a glossary of his terms, with the words that H.~J.~S.~Smith used for them in 1859 to 1865. The formulas were not given to the model to write. A program carried them over from the original, and formulas, page marks and notes were compared by program afterwards. The translation was then read beside the original, paragraph by paragraph. In the text that these readers received, 116 changes had been made on purpose; they found all of them. Titles of works stay in their own language, and so do quotations in a third language, with an English version at the foot of the page. The notes with a~Q are ours. The \Go{glossary}{glossary} names works in English that use its terms.\par
\Subhead{Transcription, translation and editing}
\begingroup\small
\noindent All steps were taken on 28~December 2026. Claude Opus 5.6 at effort low, in 23 runs, made the first reading, Claude Sonnet 5.6 at effort low, in 23 runs, the second. Claude Opus 5.6 at effort high searched for misprints and errors in 28 runs, checked these findings in five, and made the last test in four. Claude Opus 5.6 at effort max wrote the programs, decided the differences, assembled the original text, compiled the glossary, the guide to the notation and the notes, recalculated the tables, drew the figures and set the reader. OpenAI GPT-6.2 Sol at reasoning effort max (Batch API) translated the text into English. Claude Opus 5.6 at effort medium, in 29 runs, read the English beside the original; besides the changes made on purpose these readers had 148 suggestions, which were taken in, about twenty of them in other words.
\par\smallskip
\noindent The photographs come from the \href{https://gdz.sub.uni-goettingen.de}{Göttinger Digitalisierungszentrum} (\emph{Journal für die reine und angewandte Mathematik}), the \href{https://bibliothek.bbaw.de/digitalisierte-sammlungen/akademieschriften}{library of the Berlin-Brandenburg Academy of Sciences} (the reports and memoirs of the Academy) and the \href{https://archive.org}{Internet Archive} (\emph{Journal de mathématiques pures et appliquées}, the Breslau paper of 1844, the \emph{Festschrift} of 1910). The text was newly transcribed and typeset from them and the figures were drawn anew. No photographs are reproduced here, which agrees with the terms of the Göttingen library for its reproductions. The editable source is \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/editions/kummer}{on GitHub}.\par\smallskip
\noindent The writings are in the public domain in the European Union and in the United States. The project dedicates its rights in the transcription, translation, editing and typesetting to \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. The works cited in the glossary and in the notes keep their own terms. The edition is published for educational, non-profit purposes. If you hold rights in a part of it and object to its publication, please \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/issues}{open an issue on GitHub}, and we will take that part down.\par\endgroup

\end{document}